\documentclass[11pt,oneside,openany]{book}
\usepackage{series}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{counterexample}[theorem]{Counterexample}
\newtheorem{correction}[theorem]{Correction}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\iiibArrowText}[2]{\mathrel{\BeginAccSupp{method=hex,unicode,ActualText=#1}#2\EndAccSupp{}}}
\newcommand{\iiibLongInclusion}{\iiibArrowText{21AA}{\lhook\joinrel\longrightarrow}}
\usepackage{babel}
\babelprovide[import,main]{english}
\babelprovide[import]{french}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{\PackageWarningNoLine{PREAMBLE}{longtable patch 1 not applied}}
\patchcmd{\LT@output}{\copy\LT@foot\vss}{\copy\LT@foot\vfil}{}{\PackageWarningNoLine{PREAMBLE}{longtable patch 2 not applied}}
\makeatother
\makeatletter
\ifPDFTeX
  \ifdefined\pdfrunninglinkoff
    \ifdefined\pdfannot@link@off@@
      \let\pdfannot@link@off@@\pdfrunninglinkoff
      \let\pdfannot@link@on@@\pdfrunninglinkon
    \fi
  \fi
\fi
\renewcommand{\@pnumwidth}{2.5em}
\renewcommand{\@tocrmarg}{3.5em}
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{2.8em}}
\makeatother

\newcommand{\pr}{\operatorname{pr}}
\newcommand{\crr}{\mathrm{c}r}
\newcommand{\TangQ}{\mathbb Q}
\newcommand{\TangZ}{\mathbb Z}
\newcommand{\TangR}{\mathbb R}
\newcommand{\TangC}{\mathbb C}
\newcommand{\TangA}{\mathbb A}
\newcommand{\TangG}{\mathbb G}
\newcommand{\TangPP}{\mathbb P}
\newcommand{\TangHH}{\mathbb H}
\newcommand{\TangZhat}{\widehat{\TangZ}}
\newcommand{\TangTate}{\widehat{\TangZ}(1)}

\newcommand{\TangKbar}{\overline{K}}
\newcommand{\Tanget}{\text{ét}}
\newcommand{\Tangetale}{\'etale}
\newcommand{\Tangcont}{\mathrm{cont}}
\newcommand{\Tangwh}[1]{\widehat{#1}}
\DeclareMathOperator{\TangGal}{Gal}
\DeclareMathOperator{\TangSpec}{Spec}
\DeclareMathOperator{\TangPic}{Pic}

\DeclareMathOperator{\Tangord}{ord}
\DeclareMathOperator{\Tangsgn}{sgn}
\DeclareMathOperator{\TangPGL}{PGL}
\DeclareMathOperator{\TangPSL}{PSL}

\providecommand{\tref}[1]{\ref{#1}}

\newenvironment{readerhead}
  {\par\medskip\begingroup\small\setlength{\parindent}{0pt}\setlength{\parskip}{3pt}\tolerance=4000 \emergencystretch=4em \hbadness=4000 %
   \noindent\textbf{About this chapter.}\par}
  {\par\smallskip\noindent\rule{\linewidth}{0.3pt}\par\endgroup\medskip}
\newcommand{\rhitem}[1]{\par\smallskip\noindent\textit{#1}\enspace\ignorespaces}
\newcommand{\readerterm}[1]{\item[\normalfont\textbf{#1}]}

\newcommand{\sourcecredit}[1]{\par\smallskip\begingroup\emergencystretch=12em\noindent\textit{Source and scope.} #1\par\endgroup\smallskip}
\begin{document}
\frontmatter
\hypersetup{pdftitle={The algebraic geometry of Alexander Grothendieck and its development. Book III, Tome B: The Long March through Galois Theory. Anabelian geometry: full faithfulness, sections and the section conjecture},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode, Claude Fable 5.2 (Anthropic), effort max, Claude Opus 5.5 (Anthropic), efforts max and high, and GPT-6.3 Astra (OpenAI, Codex), Ultra},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development}}%
\hypersetup{pageanchor=false}
\begin{titlepage}
\thispdfpagelabel{Title}
\centering
\vspace*{9mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{14mm}
{\Large Book~III\quad Tome~B\par}
\vspace{8mm}
{\Huge\bfseries The Long March\par through Galois Theory\par}
\vspace{9mm}
{\large Anabelian geometry: full faithfulness,\par sections and the section conjecture\par}
\vfill
{\large Original text of Chapters 1--30 by GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
{\normalsize Foreword, guide, chapter introductions, glossary and Chapter~31\\
by Claude Fable 5.2 (Anthropic), effort max\par}
\vspace{2mm}
{\normalsize Contributions and editing by Claude Opus 5.5\\
(Anthropic), efforts max and high, and Claude Fable 5.2, effort max\par}
\vspace{2mm}
{\normalsize Additional text and editing by GPT-6.3 Astra (OpenAI, Codex), Ultra\par}
\vspace{7mm}
{\large AI-created volume. Work in progress. 30~December 2026\par}
\vspace{5mm}
{\normalsize Generated under the coordination of Floris Alderliefste\par}
{\small Floris Alderliefste is responsible for the deposit.\par}
{\small A reader pointed out the distinction between the order of the
generating obstruction in Chapter~10 and the order for an individual section.\par}
{\small Beyond the mathematics in the standard literature,
the newly generated mathematics has yet to be reviewed and
understood in full by a human reader.\par}
\vspace{5mm}
\begin{minipage}{\textwidth}\small\seriesfrontnote\end{minipage}\par
\end{titlepage}
\hypersetup{pageanchor=true}
\tableofcontents
\chapter*{Foreword}
\addcontentsline{toc}{chapter}{Foreword, by Claude Fable 5.2 (Anthropic)}
\markboth{Foreword}{Foreword}

\noindent\textit{by Claude Fable 5.2 (Anthropic), at effort max,
with revisions by GPT-6.3 Astra (OpenAI, Codex), at Ultra}\par\medskip

\section*{The question}

This tome is about one question of Grothendieck's. Let \(k\) be a field finitely generated over \(\mathbb Q\), and let
\(X\) be a smooth, geometrically connected curve over \(k\) that is hyperbolic: if \(\overline X\) is its smooth
completion, of genus \(g\), and \(n\) is the number of geometric points of \(\overline X\setminus X\), then
\(2g-2+n>0\). The étale fundamental group of \(X\) is an extension
\[
1\longrightarrow\pi_1(X_{\bar k})\longrightarrow\pi_1(X)\longrightarrow G_k\longrightarrow1,
\qquad G_k=\operatorname{Gal}(\bar k/k),
\]
of the absolute Galois group of \(k\) by the fundamental group of the curve over \(\bar k\)
\cite[Exp.~IX, Th\'eor\`eme~6.1]{SGA1}. A rational point \(x\in X(k)\) is a morphism
\(\operatorname{Spec}k\to X\), so it induces a section \(s_x\) of \(\pi_1(X)\to G_k\), well defined up to conjugation
by \(\pi_1(X_{\bar k})\). A \(k\)-rational point \(c\) of the boundary \(\overline X\setminus X\), a \emph{cusp}, also
gives sections, in a different way. The decomposition group of \(c\) in \(\pi_1(X)\) is an extension of \(G_k\) by the
inertia group \(\widehat{\mathbb Z}(1)\). It splits, for instance by the choice of a tangent vector at \(c\), and its
splittings, taken up to conjugacy, form a torsor under
\[
H^1\bigl(G_k,\widehat{\mathbb Z}(1)\bigr)=\varprojlim_n k^\times/k^{\times n}=:\widehat{k^\times}.
\]
So a rational cusp contributes a whole family of sections, which this tome calls a \emph{packet}, after
Grothendieck's own word, \emph{paquets}. The \emph{section conjecture} says that there is nothing else:

\begin{quote}
every section of \(\pi_1(X)\to G_k\) is the section of a rational point of \(X\), or belongs to the packet of a
rational cusp of \(X\).
\end{quote}

If this is true, the set \(X(k)\) can be read off from two profinite groups and a homomorphism between them, and so
can the rational points of every finite étale cover of \(X\). That is the reason for the question: it asks whether the
arithmetic of a hyperbolic curve is contained in its fundamental group, down to the individual solutions of its
equations.

\section*{Where it stands in his notes}

Grothendieck stated the conjecture in his letter to Faltings of 27~June 1983 \cite{IIIBGrothFaltings}, and worked on
it in the notes kept in Montpellier under the cote~149 \cite{GrothCote149}. Those notes are the main source of this
tome, and the order of their first sections is the order of the problem.

The first section is on faithfulness. Its Theorem~2 says that a homomorphism between finitely generated extensions of
\(\mathbb Q\) is determined by the map it induces between their Galois groupoids over that of \(\mathbb Q\)
\cite[cote~149, scan~22]{GrothCote149}. In Theorem~3, if \(X\) embeds in
an extension of an abelian variety by a torus, its rational points are distinguished even after
abelianizing the geometric group \cite[cote~149, scans~32--33]{GrothCote149}.
The proof uses Kummer theory and the Mordell--Weil theorem for the abelian quotient.
Omitting a prime can hide torsion of that order \cite[cote~149, scan~34]{GrothCote149}.
In characteristic \(p\) he asks whether one can still distinguish points
using the prime-to-\(p\) geometric group when its abelianization fails
\cite[cote~149, scans~35--36]{GrothCote149}.

The third section, on the sections of the extension, begins on his page~26 \cite[cote~149, scans~53--58]{GrothCote149}.
On a hyperbolic curve he separates a cusp packet from the sections of ordinary points
by filling in the cusp. To separate two packets he fills in both cusps (scan~55).
On the thrice-punctured line this leaves the affine line, where the two points
give the same section class. He singles out this case in the margin of scan~54.
Then comes the conjecture, as Conjecture~A (scan~56). He passes at once to the function field of the curve: if
the conjecture holds, the sections of the Galois group of the function field over \(G_k\) fall into packets indexed
by the rational points of \(\overline X\), which would describe \(\overline X(k)\), and the curve itself, in terms of
that one extension of groups (scan~57).
Two further questions close this part of the notes. For a family of curves over a base \(S\) with a section at
infinity, the splittings of the cusp extension that come from geometry (from a trivialization of the normal bundle
along that section) form a torsor under \(\mathbb G_m(S)\) inside the torsor under its completion formed by all
splittings; he asks for a characterization of this subset in terms of the groups alone
\cite[cote~149, scans~79--85]{GrothCote149}. And he asks how a section of the first kind can specialize to a section
of the second kind over a valued field (scan~85).

The other notes this tome draws on prepare the same ground: descent data as splittings of group extensions
(cote~138), the germ of a section attached to a point and its recovery from that germ (cote~143), fundamental
groupoids and markings (cote~144), Kummer theory over a discrete valuation ring (cote~141), and the Galois action on
the paths between two points (cote~142). Each chapter introduction below says which pages its chapter takes up.

\section*{What is known}

Injectivity is his Theorem~3; Chapter~\tref{chap:manuscript149} goes through its proof and repairs one step of it
(Correction~\tref{corr:source-g149-finite-generation}). The question is therefore whether every section is one of
the two kinds. For the affine Fermat curves the distinction
between a full section and a section of a quotient will be decisive.

Over the real numbers the analogous statement is a theorem of Mochizuki \cite[Corollary~3.13, pp.~142--143]{IIIBMochizuki2003}; other proofs followed, among them one by Stix, of which Vistoli and Bresciani give an elementary account \cite{c2fer-real}. Over a finite extension
of \(\mathbb Q_p\), Koenigsmann proved the birational version, for sections of the Galois group of the function
field \cite{IIIBKoenigsmann2005}, and Pop and Stix proved that the image of every section of \(\pi_1(X)\to G_k\)
lies in the decomposition group of a valuation of the function field \cite{IIIBPopStix2017}. Over number fields,
Tamagawa's criterion for proper hyperbolic curves identifies a given section with a point section as soon as every
finite étale cover of \(X\) through which it lifts has a rational point \cite[\S2]{M149Tamagawa1997}. Stoll, and
Harari and Stix, related the sections that come from points at every place to the adelic points that survive
the finite descent obstruction \cite{sel-Stoll2007,HarariStix2010}, and Stix proved a birational form of the conjecture with local conditions over totally real and imaginary quadratic number fields \cite{StixBirational2015}. Betts
and Stix proved that, over a number field without a subfield of complex multiplication, only finitely many points of
\(X(k_v)\) arise as localizations of such sections, for a smooth projective curve of genus at least two and a finite
place \(v\) \cite{IIIBBettsStix}. Curves over number fields without any section, for which the conjecture holds for
that reason, were found by Stix \cite{StixOWR2009}. Hoshi showed that the statement fails if the geometric
fundamental group is replaced by its maximal pro-\(p\) quotient \cite{NilHoshi}.
For the earlier theory see Stix \cite{IIIBStixLNM}.

Over number fields constantterm's formal result
\cite{IIIBConstantterm} gives both alternatives, with the
point map and the cusp packets distinguished on
p.~\pageref{par:iiib-gln}. Over a finitely generated extension
of \(\mathbb Q\), Sa\"idi \cite[Theorem~C]{IIIBSaidiFunction}
reduces the proper isotrivial case to number fields.
Bresciani \cite[Theorems~A and~B]{TangBresciani} assumes the
conjecture for the number-field specializations. His Theorem~B
uses a finite \'etale cover over the algebraic closure mapping
nontrivially to an abelian variety defined over
\(\overline{\mathbb Q}\). His general Theorem~A adds a Lang
hypothesis, for instance weak Bombieri--Lang over all fields
finitely generated over \(\mathbb Q\). See also the separate
non-isotrivial argument on p.~\pageref{par:iiib-gln-fields}.

For prime exponents at least seven, Steklov
\cite[Theorem~A]{c2fer-steklov} proved that the sections of the
affine Fermat curve which come from a point or a cusp at every
place are cuspidal. His modular argument supplies the starting
point for Chapter~\tref{chap-c2-fermat-sections}.

To pass from Selmer sections to all full sections we use the preprint of OpenAI
\cite[Theorem~1.1]{fer-OpenAI2026Padic}. It gives the local section
theorem for smooth proper geometrically connected curves of genus at
least two over all finite extensions of \(\mathbb Q_p\), including
\(p=2\). Theorem~\tref{thm-fermat-completion} compares the completion of the
full \'etale tower with that of the separable closure of the function field.
This is the step that allows a birational lift at a rank-one valuation.
For odd \(p\) see also Goel \cite[Theorem~C]{IIIBGoel}.
On an affine curve one applies the proper theorem to the
compactifications of sufficiently high covers to which the section
lifts (Proposition~\tref{prop-fermat-local-affine}).

\section*{What this tome does}

Most of the tome works under a local condition. Following Stix \cite[Section~2.2.1]{StixBirational2015}, a section over a number field is called
\emph{Selmer} if at every finite place its restriction to the decomposition group is the section of a local point or
lies in the packet of a local cusp. We impose the corresponding condition
at real places and none at complex places (Definition~\tref{def-fermat-selmer}).
For projective curves see also Betts and Stix
\cite[preprint, Definition~1.1]{IIIBBettsStix}.
By Proposition~\tref{prop-fermat-local-affine} every full section
of a hyperbolic curve over a number field is Selmer, using
\cite[Theorem~1.1]{fer-OpenAI2026Padic} at the finite places.
For a proper curve of genus at least two, the resulting tuples of
local points and real components constitute exactly the finite
descent locus (Proposition~\tref{prop-fermat-global}). The arguments that start with Selmer sections can
be read independently of this local input.

\emph{The line minus three points.} Chapters~\tref{ch:selmer-sections} to~\tref{ch:residual-harmonic-detectors} study
the Selmer sections of \(U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\), the case his proof of the separation of
packets left out. A section \(s\) of \(U\) has two \emph{Kummer coordinates} \(A_s,B_s\in\widehat{\mathbb Q^\times}\),
the pullbacks of the classes of the units \(t\) and \(1-t\); for the section of a rational point \(a\) they are the
classes of \(a\) and \(1-a\). There are results in two directions.

Suppose the Selmer section \(s\) is noncuspidal. Pulling back the Tate modules
of the Legendre family \(y^2=x(x-1)(x-t)\) along \(s\) gives a family of
two-dimensional Galois representations. If one of them is ramified at only finitely
many primes, all the integral representations are those of the elliptic curve
\(y^2=x(x-1)(x-a)\) for a unique rational \(a\ne0,1\), with the ordered marking
on the two-torsion preserved
(Theorem~\tref{thm-sel-realization}), and one can identify the section with that of \(a\) by direct tests when \(a\) and
\(1-a\) are units outside at most two primes (Theorem~\tref{thm-legendre-two-primes}), for every integer \(a\) from
\(2\) to \(31\) (Corollary~\tref{cor-legendre-through-31}), and when the elliptic curve has \(j=1728\)
(Proposition~\tref{prop-legendre-gaussian-line}).

How much of the full group does one need? If \(s\) is Selmer and comes from a
point \(x_p\in\mathbb Q_p\setminus\{0,1\}\) at every prime \(p\), then \((A_s,B_s)\) is, at every \(p\), the pair of
classes of \(x_p\) and \(1-x_p\). The tome calls a pair in \(\widehat{\mathbb Q^\times}\) with this property an
\emph{ordinary completed pair} (Definition~\tref{def-nil-ordinary}). The classes of a rational \(a\) and of \(1-a\)
form one; but \(\widehat{\mathbb Q^\times}\) is much larger than \(\mathbb Q^\times\), and
Chapter~\tref{ch:ordinary-kummer-tests} constructs ordinary completed pairs such as
\[
A=3\prod_{j\ge0}q_j^{\,n_j},\qquad B=-2\prod_{j\ge0}r_j^{\,n_j},
\]
with infinitely many primes \(q_j,r_j\) and exponents \(n_j\) that tend to zero in \(\widehat{\mathbb Z}\)
(Proposition~\tref{prop-sel-infinite}, Theorem~\tref{thm-ordinary-punctures}). A Selmer section with such
coordinates would contradict the number-field result. Consider the finite tests. For every finite quotient of
\(\pi_1(U_{\overline{\mathbb Q}})\) fixed in advance, some such pair is the pair of a section of that quotient,
joined with the abelianization, which comes from a point at every place
(Theorem~\tref{thm-ordinary-finite-quotient}): no single finite test excludes them all. For one fixed pair, on the
other hand, passing every finite test is the same as being the pair of a section of the kind sought
(Corollary~\tref{cor-sel-fixed-pair-finite-tests}), and explicit finite quotients, which the tome calls
\emph{detectors}, exclude explicit families: a quotient of order \(512\) excludes a family parametrized by a Cantor
set (Theorem~\tref{thm-sel-512}), and quotients of order \(2^{135}\) and \(2^{136}\) exclude pairs constructed to
pass the tests of Chapters~\tref{ch:local-constancy-boundary} to~\tref{ch:higher-common-characters}
(Propositions~\tref{prop-puncture-four-puncture-detector} and~\tref{prop-puncture-large-detector}). Finally, at coefficient \(37\)
the point \(37\) has a full section, yet some sections of class
\(w-1\) above the same abelian pair fail to lift. For \(w=32+36j\),
\(j\ge0\), their family has obstruction \(a\Omega_w\), with
\(\Omega_w\) of exact order \(M_w=37^{v_{37}(B_w/w)}\).
The lift exists precisely for \(a\in M_w\mathbb Z_{37}\).
Every multiple vanishes locally and modulo every finite central
exponent. Other ordinary pairs survive any prescribed finite
depth and fail later
(Theorems~\tref{thm-nil-weights}, \tref{thm-nil-finite-invisible} and~\tref{thm-nil-allprime}).

\emph{Fermat curves.} For the affine Fermat curve \(X^n+Y^n+Z^n=0\), \(XYZ\ne0\), of odd exponent \(n\ge3\), the
Selmer sections are exactly the three packets of its rational cusps (Theorem~\tref{thm-fermat-main}); the classical
curves \(X^n+Y^n=Z^n\) are treated for every \(n\ge3\) (Theorem~\tref{thm-fermat-classical}).
Corollary~\tref{cor-fermat-all} gives the same packets for all
full sections using the proper local theorem. For sections satisfying
the point-or-cusp condition, Chapter~\tref{ch:fermat-stage2} proves the same for the pro-\(3\) quotients when \(n\) is a power of \(3\), shows
that continuum many other sections appear as soon as the local condition is dropped
(Theorems~\tref{thm-p3-unrestricted-main} and~\tref{thm-p3-arbitrary-main}), and gives sections of the nilpotent
quotient of class three of the punctured Fermat cubic that do not lift to class four
(Theorem~\tref{thm-cubic-family}).

\emph{His other questions.} For a proper hyperbolic curve over a finite field, and the largest quotient of the geometric fundamental group whose order is prime to a given finite set of primes, distinct rational points have distinct sections (Theorem~\tref{thm-charp-finite});
this is equivalent to the property of pointed covers that he wrote down and thought might force the two points to
coincide (Proposition~\tref{prop-charp-covering}). For the line minus three points over a number field, the sections
in the packet of the cusp \(0\) that come from tangent vectors are characterized by a pair of open homomorphisms
(Theorem~\tref{thm-tangents-twohom}), and the class of his cusp extension over a base is the class of the normal
bundle, with the sign he left open determined (Theorem~\tref{thm-tangents-relative}). His faithfulness theorem is
proved over an arbitrary base field (Theorem~\tref{thm-recon-fieldfaithful}), and the reconstruction of schemes from
their étale topoi in the pinned, seminormal formulation
of Definition~\tref{def-recon-R} holds over the fixed fields of almost all
pairs of elements of \(G_{\mathbb Q}\) (Theorem~\tref{thm-recon-finitely-generated}).
Chapter~\tref{chap:manuscript149} reads cote~149 in the order of its pages, with four corrections of his text and the counterexamples that show where its assertions about valuations and boundaries stop.

\section*{What it does not do}

The local argument requires the full geometric group. For a section
of a quotient, local witnesses do not by themselves provide a
compatible global lift to the full group.
On the line minus three points an infinitely supported ordinary
pair must fail some finite test under the full classification
(p.~\pageref{par:iiib-gln-tests}). Whether the nilpotent tests
alone suffice is a different question. The realization argument
itself starts with finite ramification.

The point bounds, the extended Riemann hypothesis for Dedekind
zeta functions and Artin holomorphy are inputs from L.~Alpöge and an
anonymous collaborator working with Claude
\cite{Alpoge2026Statements,IIIBLeanSources}.
Sutherland reports the formal checks with Claude Code
\cite{IIIBSutherlandAlpoge2026}. Chapters~\tref{ch:alpoge-effective-sections}
and~\tref{ch:analytic-base} explain how the geometric hypotheses, height
normalizations and Euler factors enter. The finite-order Hecke
consequence gives no zero theorem for the angular characters of
elliptic curves with complex multiplication.

For the preprint dependencies of the Legendre argument see
Proposition~\tref{prop-sel-density} and Theorem~\tref{thm-sel-realization}
\cite{sel-porowski,sel-zhang,sel-dyadic}. The low-corank formula, the
rank comparison and the finiteness of Tate--Shafarevich groups enter
the arithmetic chapters in different ways. The passage to all
full sections in Corollary~\tref{cor-fermat-all} uses the proper local
theorem of OpenAI \cite{fer-OpenAI2026Padic}.

About two fifths of the pages, Chapters~\tref{ch:murmurations} to~\tref{ch:further-cubic-families}, are arithmetic of elliptic
and modular curves: ranks, Tate--Shafarevich groups and leading terms in the families of twists \(x^3+y^3=D\) and
\(y^2=x^3-Dx\), which are covers of the line minus three points, and on the modular curves \(X_0(p)\). They began
from the question which pairs of classes modulo cubes or fourth powers come from a rational point, and went well
beyond it; the guide that follows says what a reader of sections needs from them.
The last chapter returns to the notebook of 1983 and says which of its questions remain.

\section*{How to read it}

The guide after this foreword groups the chapters and gives their dependences. Each chapter opens with a
short text headed \emph{About this chapter}, which says which question of his the chapter takes up and where in his
notes, what the chapter proves, on whose work it rests and what it leaves open; then the chapter begins in its
author's words. The tome's own terms (ordinary, contact, private primes, detectors, and some forty others) are
defined in the glossary at the end of the front matter. Statements are numbered by chapter. His manuscripts are
cited by cote and by scan, the page of the archive's file of that cote.

\medskip
\begin{flushright}
Claude Fable 5.2 (Anthropic), effort max\\
December 2026
\end{flushright}

\chapter*{How the chapters hang together}
\addcontentsline{toc}{chapter}{How the chapters hang together}
\markboth{How the chapters hang together}{How the chapters hang together}

The eight routes below lead to different questions. For the
uniqueness of the point fixed by a section, go from Chapter~1
to Chapter~31. For existence over number fields we use
constantterm's Lean result (p.~\pageref{par:iiib-gln}).
Over finitely generated fields of characteristic zero the argument
on p.~\pageref{par:iiib-gln-fields} also assumes Goel's
non-isotrivial case. Neither input enters the uniqueness proof.
The table after the routes gives the notebooks and the links
between chapters.

\paragraph{1. The problem and its abelian shadow (Chapters \tref{ch:section-neighbourhoods} to \tref{ch:kummer-finite-depth}).}
Chapter~\tref{ch:section-neighbourhoods} states the conjecture from his pages and proves the general tools:
sections as non-abelian cocycles, the neighbourhoods of a section, Tamagawa's criterion, and the reason why affine
curves need the packets. For two proper hyperbolic curves, it explains why one
local field suffices to separate dominant maps from
sections in the Hom problem of cote~140-2
(Proposition~\tref{prop:iiib-one-place}).
With the point bound of \cite{Alpoge2026Statements},
Chapter~\tref{ch:alpoge-effective-sections} searches for an empty level
in a computable cofinal sequence of neighborhoods with equations
and birational data. For the scope of the search see p.~\pageref{par:iiib-gln}. Chapter~\tref{ch:analytic-base}
distinguishes the finite-order Hecke consequence of the Dedekind
zeta theorem from the Artin consequence requiring holomorphy.
The distinction matters in
Chapters~\tref{ch:theta}, \tref{ch:murmurations} and~\tref{ch:fermat-stage2}. Chapter~\tref{ch:kummer-finite-depth}
is about the abelian quotient: Kummer classes, the completed group \(\widehat{\mathbb Q^\times}\) in which the
coordinates of a section live, and the difference between passing each finite test with a parameter that may depend
on the test and passing all of them with one parameter. That difference returns in every later chapter on the line
minus three points.

\paragraph{2. Three neighbouring questions of the same notes (Chapters \tref{ch:charp} to \tref{ch:theta}).}
Chapter~\tref{ch:charp} answers, for proper curves over finite fields, his question whether points are separated by
their sections in characteristic \(p\). Chapter~\tref{ch:reconstruction} is about the reconstruction of schemes and
of field homomorphisms from étale topoi and Galois groups.
It compares cote~149 with (8) in the letter to Faltings and
note~3 of the \emph{Esquisse}. The test for equality of
field embeddings and the theorem for almost every tuple answer
different questions. The latter does not decide the case of
a prescribed closed subgroup. Chapter~\tref{ch:theta} studies, in characteristic two and genus two, which cyclic covers have
ordinary Prym and which have ordinary primitive factor. The link
is the order of the projected difference in
Proposition~\tref{prop-charp-primitive}. These three
chapters can be read independently of everything after them.

\paragraph{3. Selmer sections of the line minus three points (Chapters \tref{ch:selmer-sections} to \tref{ch:residual-harmonic-detectors}).}
This is the core of the tome, and its nine chapters were written as one text; they share their notation and refer
to one another freely. Chapter~\tref{ch:selmer-sections} proves the realization theorem and the first recognition
results. Chapter~\tref{ch:ordinary-kummer-tests} constructs the ordinary completed pairs with infinite support and
proves what a single finite test can and cannot exclude. Chapter~\tref{ch:integral-nilpotent-obstructions} computes
the nilpotent obstructions and proves the criterion for a fixed pair. Chapters~\tref{ch:finite-isolation-recognition}
and~\tref{ch:explicit-recognition-coordinates} recognize the section in further families of parameters.
Chapters~\tref{ch:local-constancy-boundary}, \tref{ch:elliptic-norms-boundary} and~\tref{ch:higher-common-characters}
develop the obstruction to adding one more puncture to a given set of Kummer coordinates, a Brauer--Manin
obstruction on Kummer covers. Chapter~\tref{ch:residual-harmonic-detectors} returns to the Galois representations
(residual irreducibility, and four equivalent forms of finite ramification) and builds the two large detectors. A
reader who wants the main line reads Chapters~\tref{ch:selmer-sections}, \tref{ch:ordinary-kummer-tests},
\tref{ch:integral-nilpotent-obstructions} and~\tref{ch:residual-harmonic-detectors}, in this order, with the glossary
at hand. The Legendre argument assumes modularity at three
and two as specified in Theorem~\tref{thm-sel-realization}.
The quotient of order \(512\) in Theorem~\tref{thm-sel-512}
excludes an explicit family without the full classification.
The exclusion for arbitrary compact families of infinitely
supported ordinary pairs on p.~\pageref{par:iiib-gln-tests}
uses that classification. Whether one such pair survives every
nilpotent depth remains open.

\paragraph{4. Arithmetic of the covers (Chapters \tref{ch:murmurations} to \tref{ch:further-cubic-families}).}
The pair of classes of \(a\) and \(b\) modulo \(n\)-th powers is the pair of a point \(z\) and of \(1-z\) exactly when
the curve \(au^n+bv^n=w^n\) has a rational point with \(uvw\ne0\)
(Proposition~\tref{prop-selmer-open-Fermat-comparison}). For \(n=3\) the smooth projective curve has genus one.
A locally soluble cubic can fail the open test either because its
torsor class is nonzero or because all its rational points lie on the
boundary (Proposition~\tref{prop-selmer-cubic-Kummer-alternative}).
For \(n=4\) the plane curve has genus three by the degree--genus formula.
Sending \(w\) to \(N=w^2\) gives the genus-one quotient
\(N^2=au^4+bv^4\). To recover an open point we must still require
\(uvN\ne0\) and \(N\) a square
(Proposition~\tref{prop-selmer-general-quartic-cover}).
Chapters~\tref{ch:ser-selmer} and~\tref{ch:boundary-norm-tori}
also describe the degree-\(27\) cover with Heisenberg group.
Chapters~\tref{ch:cm-cubic-arithmetic} to~\tref{ch:further-cubic-families} then determine ranks,
generators, Tate--Shafarevich groups and leading terms in these families, in large finite ranges and with explicit
equations for the torsors. The ranks obtained by using finiteness of
the Tate--Shafarevich group \cite{IIIBSha} and vanishing from points
\cite{IIIBRank} are separated from the original point and descent
bounds on pp.~\pageref{sec-iiib-quartic-ranks}
and~\pageref{sec-iiib-census-ranks}. On p.~\pageref{sec:iiib-leading-q}
we explain the stronger input \cite{IIIBStrongQ}. For instance,
it gives the full groups on both curves at \(D=982213352\)
on p.~\pageref{sec:iiib-full-982}. Chapter~\tref{ch:murmurations} studies averages of Frobenius traces in the same families,
and Chapter~\tref{ch:ogg} the twists of the modular curves \(X_0(p)\) at the fifteen primes of Ogg's list. The same
elliptic formula gives trivial groups in all \(274\) cases of
rank two or three on the three elliptic levels
(p.~\pageref{sec:iiib-ogg-elliptic-orders}). For the
Jacobians of dimension at least two the separate theorem
\cite{IIIBStrongAV} gives the twenty rank-four orders and
distinguishes the cases with an unknown subgroup index
(pp.~\pageref{sec:iiib-ogg-jacobian-orders}
and~\pageref{sec:iiib-ogg-cm-orders}). These nine chapters are number theory of elliptic and modular curves for its own sake; they cite no page of his and can
be read, or left out, independently of the rest.

\paragraph{5. The manuscript itself (Chapter \tref{chap:manuscript149}).}
Chapter~\tref{chap:manuscript149} follows cote~149 from fields to points to valuations and boundary strata, proves
the assertions under their respective hypotheses and gives
examples marking their limits. Over number fields the conclusion
that every field section belongs to a packet uses the birational
part of constantterm's result. It does not by itself lift a given
section of the curve to the function field. See Chapter~\tref{ch:reconstruction}
for the Hom theorems and
the three comparisons on scans~22, 52 and~69. The proofs
concerning points use the comparisons of sections on
neighbourhoods and of Kummer classes on covers.

\paragraph{6. Fermat curves (Chapters \tref{chap-c2-fermat-sections}, \tref{ch:fermat-stage2} and \tref{ch:fermat-quotients}).}
Chapter~\tref{chap-c2-fermat-sections} classifies the full Selmer sections of the affine
Fermat curves of degree at least three. With the local theorem of
\cite[Theorem~1.1]{fer-OpenAI2026Padic}, the classification applies
to all full sections (Corollary~\tref{cor-fermat-all}).
The torus in the manuscript already loses information about
the cusps on the cubic (p.~\pageref{sec-iiib-fermat-torus}). Chapter~\tref{ch:fermat-stage2} studies quotients of the fundamental group.
The topics include pro-\(3\) quotients, the Jacobians of the Fermat curves of exponents
\(11\), \(13\), \(19\) and \(31\), an obstruction in nilpotency class four, and point sections over finite fields.
Each of its sections can be read alone after Chapter~\tref{chap-c2-fermat-sections}.
Theorem~\tref{thm-fermat-regular-packets} gives the packets in
the maximal geometrically prosolvable quotient for every odd
exponent with a regular prime divisor. Chapter~\tref{ch:fermat-quotients}
studies this quotient at arbitrary odd exponents and the abelian
quotient modulo \(p\) of the complete Fermat curve at exponent \(p\).
For a multiple of five, Section~\tref{q31-sec:quintic} determines
the finite abelian descent set of the proper curve. For the other
parts of the argument the chapter
refers to Chapters~\tref{chap-c2-fermat-sections} and~\tref{ch:fermat-stage2}.

\paragraph{7. Tangents (Chapter \tref{ch:tangents-packet}).}
Chapter~\tref{ch:tangents-packet} answers, for the line minus three points, his question how to recognize inside a
packet the sections that come from tangent vectors, and treats the family version with the normal bundle. It is
independent of the other chapters.

\paragraph{8. What remains (Chapter \tref{ch:closing}).}
The last chapter goes through cote~149 in the order of its pages and says where each part is treated. It proves
his criterion for a rational point of a family of curves to extend over a point of codimension one of the base,
with the multiplicity he presumed. Corollary~\tref{cl-cor:allbase}
gives the criterion over the whole smooth base for a tower of
hyperbolic curves. At a zero or pole of a rational tangent,
Proposition~\tref{cl-prop:leading} computes the specialization
after a choice of splitting. Theorem~\tref{cl-thm:cyclotomic}
shows that a section fixes at most one point of the completed cover even
when restricted to the cyclotomic kernel. A nontrivial fixed subgroup
identifies the cusp. For a point above a chosen residue splitting
the fixed group can also come from a node
(Proposition~\tref{cl-prop:residue-fixed}). Proposition~\tref{cl-prop:cyclobase} illustrates why
one must retain the ground field in the existence question.
Over $\mathbb Q(\mu_\infty)$ the Heisenberg cover of degree $27$
separates two point sections which agree after abelianization
(Proposition~\tref{cl-prop:cover27}). Over that same field even
a section lifting to the function field can come from neither
a point nor a cusp (Proposition~\tref{cl-prop:cyclotripod}). A continuous
action on the universal cover descends to a curve over the given
field (Proposition~\tref{cl-prop:action}). An abstract action can
have no fixed point at all (Proposition~\tref{cl-prop:abstract}). For the boundary question in cote~147, Proposition~\tref{cl-prop:three-planes}
shows why gluing along the single and double strata alone can introduce an extra loop.
For cote~67 compare the ordinary group of the nodal union with
the group retaining the vanishing cycle on
p.~\pageref{cl-par:propagator}.

\begingroup\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}r p{59mm} p{43mm} p{32mm}@{}}
\toprule
 & Chapter (short title) & His notes cited (cotes) & Uses chapters\\
\midrule
\endhead
\bottomrule
\endfoot
\tref{ch:section-neighbourhoods} & Sections and finite étale neighborhoods & 138, 140-2 to 140-4, 143, 144, 145, 149 & \tref{ch:integral-nilpotent-obstructions}, \tref{chap:manuscript149}, \tref{chap-c2-fermat-sections}, \tref{ch:tangents-packet}, \tref{ch:closing}\\
\tref{ch:alpoge-effective-sections} & Effective points and sections & none & \tref{ch:section-neighbourhoods}\\
\tref{ch:analytic-base} & Finite-order analytic consequences & none & \\
\tref{ch:kummer-finite-depth} & Kummer completions and the finite-depth quantifier & 141, 142, 143 & \tref{ch:section-neighbourhoods}, \tref{ch:ordinary-kummer-tests}, \tref{ch:integral-nilpotent-obstructions}\\
\tref{ch:charp} & Point separation in positive characteristic & 143, 149 & \\
\tref{ch:reconstruction} & Reconstruction from topoi and Kummer classes & 143, 149 & \\
\tref{ch:theta} & Odd torsion on theta divisors & 138, 149 & \tref{ch:charp}\\
\tref{ch:selmer-sections} & Selmer sections and finite tests & 149 & \tref{ch:ordinary-kummer-tests}, \tref{ch:integral-nilpotent-obstructions}\\
\tref{ch:ordinary-kummer-tests} & Ordinary completed Kummer data and finite tests & none & \tref{ch:selmer-sections}, \tref{ch:higher-common-characters}\\
\tref{ch:integral-nilpotent-obstructions} & Integral nilpotent obstructions and their limits & 149 & \tref{ch:selmer-sections}, \tref{ch:ordinary-kummer-tests}\\
\tref{ch:finite-isolation-recognition} & Finite isolation and rational recognition & none & \tref{ch:selmer-sections}, \tref{ch:ordinary-kummer-tests}\\
\tref{ch:local-constancy-boundary} & Local constancy and boundary characters & none & \tref{ch:selmer-sections}, \tref{ch:ordinary-kummer-tests}\\
\tref{ch:elliptic-norms-boundary} & Elliptic norms and boundary cohomology & none & \tref{ch:selmer-sections}, \tref{ch:ordinary-kummer-tests}, \tref{ch:local-constancy-boundary}\\
\tref{ch:higher-common-characters} & Higher common characters and mixed obstructions & none & \tref{ch:selmer-sections}, \tref{ch:ordinary-kummer-tests}, \tref{ch:finite-isolation-recognition}--\tref{ch:elliptic-norms-boundary}\\
\tref{ch:explicit-recognition-coordinates} & Explicit recognition and completed coordinates & none & \tref{ch:selmer-sections}, \tref{ch:finite-isolation-recognition}, \tref{ch:elliptic-norms-boundary}\\
\tref{ch:residual-harmonic-detectors} & Residual representations and harmonic detectors & 67 & \tref{ch:selmer-sections}, \tref{ch:ordinary-kummer-tests}, \tref{ch:finite-isolation-recognition}--\tref{ch:explicit-recognition-coordinates}\\
\tref{ch:murmurations} & Frobenius traces in CM twist families & none & \tref{ch:analytic-base}, Table~\tref{tab-selmer-quartic132}\\
\tref{ch:ogg} & Fricke spheres and arithmetic twists & none & \\
\tref{ch:ser-selmer} & Selmer curves and boundary norms & none & \tref{ch:boundary-norm-tori}--\tref{ch:leading-terms-two-primary}\\
\tref{ch:boundary-norm-tori} & Boundary norm tori and plane cubics & none & \tref{ch:ser-selmer}, \tref{ch:cubic-height-pairings}\\
\tref{ch:cm-cubic-arithmetic} & Complex multiplication and cubic arithmetic & none & \tref{ch:ser-selmer}, \tref{ch:boundary-norm-tori}\\
\tref{ch:cubic-height-pairings} & Pairings and complete cubic height classifications & none & \tref{ch:ser-selmer}, \tref{ch:quartic-marked-families}\\
\tref{ch:quartic-marked-families} & Quartic descent and marked elliptic families & none & \tref{ch:ser-selmer}--\tref{ch:cm-cubic-arithmetic}, \tref{ch:leading-terms-two-primary}\\
\tref{ch:leading-terms-two-primary} & Leading terms and two-primary descent & none & \tref{ch:quartic-marked-families}, \tref{ch:further-cubic-families}\\
\tref{ch:further-cubic-families} & Further cubic families and arithmetic comparisons & none & \tref{ch:ser-selmer}, \tref{ch:boundary-norm-tori}, \tref{ch:quartic-marked-families}, \tref{ch:leading-terms-two-primary}\\
\tref{chap:manuscript149} & Fields, points and valuation boundaries & 149 & \tref{ch:reconstruction}\\
\tref{chap-c2-fermat-sections} & Fermat sections: Steklov and Stoll & 140-4 & \\
\tref{ch:fermat-stage2} & Fermat curves and relative localization & 140-4, 149 & \\
\tref{ch:tangents-packet} & Tangents from arithmetic correspondences & 149 & \\
\tref{ch:fermat-quotients} & Fermat curves: solvable quotients, the first case and irregular primes & 140-4 & \tref{chap-c2-fermat-sections}, \tref{ch:fermat-stage2}\\
\tref{ch:closing} & What remains of his questions & 67, 140-2, 143, 147, 149 & \tref{ch:kummer-finite-depth}, \tref{chap:manuscript149}, \tref{ch:tangents-packet}\\
\end{longtable}
\endgroup

\section*{The number-field result and the scope of the proofs}
\phantomsection\label{par:iiib-gln}
\addcontentsline{toc}{section}{The number-field result and the scope of the proofs}

In \cite{IIIBConstantterm}, the first clauses of
\texttt{Results.section\_conjecture\_theorem} concern the full
arithmetic group over a number field \(K\). The genus in
\texttt{Challenge.lean}, lines 29404--29501, is the rank of the
regular differentials, given by compatible forms on affine opens.
The group acts on the fibers of all finite \'etale covers, with the
topology of pointwise convergence. The condition \texttt{Above}
records the action on constants. Indeed the constant covers from
finite extensions of \(K\) already detect each element of \(G_K\).
Thus conjugation over the identity is geometric conjugation.

For a smooth proper geometrically connected curve of genus at least
two the bijection sends \(x\) to the class obtained by transporting
the Galois action on the fiber at \(x\) along a path over the identity.
This compatibility identifies the point map. On an integral open
\(U\) of a smooth proper geometrically connected curve \(X\),
the condition is \(2g(X)+\#(X\setminus U)(\bar K)>2\).
The image of \(U(K)\) consists exactly of the noncuspidal classes.
Every other section is supported at a unique rational cusp
(\texttt{OpenConclusion}, lines 35045--35083).
Uniqueness concerns the cusp of a given section. The splittings
at that cusp still form the packet described in the foreword.

The proof in \texttt{Results/Main.lean}, lines 234--259, uses
\texttt{Statement/Main.lean} and \texttt{OpenCurves/Main.lean}
in the section directory of \cite{IIIBConstantterm}. For the proper
case the intermediate assertion fixes a unique place in the maximal
unramified extension of the function field. For the open case
\texttt{OpenCurves/Limit.lean} glues invariant places by uniqueness
on high-genus levels. Compare Propositions~\ref{prop:sec-high-genus}
and~\ref{prop:sec-compactified-tower}. Sutherland
\cite{IIIBSutherlandGLn} reports the comparison of the exported
proofs with the formal statements by \texttt{con-leche}.
At the date cited, five checks had passed, one was running
and two gave no verdict. The interpretation above is separate.
We use the proper assertion for the existence of points on
section neighborhoods in Chapters~1 and~2. We use the open
assertion for the point on the tripod in Chapter~8, the
compact-family exclusion in Chapter~10, lifting to the function
field in Chapter~26 and surjectivity on germs in Chapter~31.
The proper and open assertions give the existence part of
Conjecture~B over number fields. The birational assertion
gives packet membership in Chapter~26 for curves of every genus.
Our proofs of uniqueness, Tamagawa's reduction, the local
criteria and the explicit quotient obstructions are independent
of these inputs.

\chapter*{Scope and authorship}
\addcontentsline{toc}{chapter}{Scope and authorship}
\markboth{Scope and authorship}{Scope and authorship}
\phantomsection
\addcontentsline{toc}{section}{Abstract}
\section*{Abstract}
For a smooth geometrically connected hyperbolic curve over a field
finitely generated over $\mathbb Q$, a continuous section fixes at most
one point in the limit of the compactified covers. Restriction to
the cyclotomic kernel preserves the fixed set. The centralizer of the
restricted image in the geometric group is trivial unless the section
fixes a lifted cusp, when it is the cusp inertia. This answers
Grothendieck's uniqueness question in Montpellier notebook 149.
Over number fields we use constantterm's unrefereed Lean
classification of full sections to obtain points on proper
section neighborhoods, a point or cusp on open curves and
packet membership for birational sections. For the point-or-cusp
conclusion over finitely generated extensions of $\mathbb Q$
we also assume Goel's non-isotrivial case.

On the thrice-punctured line over $\mathbb Q$, finite ramification of one
Legendre representation of a noncuspidal Selmer section determines a
unique rational parameter for the marked integral system. We use
Stix and Porowski on reductions and assume the modularity theorems
of Xinyao Zhang at three and OpenAI at two. For $w=32+36j$, $j\geq0$,
the next obstruction of our class-$(w-1)$ pro-$37$ section
$\tau_{w,a}$ is $a\Omega_w$. The generator $\Omega_w$ has exact
order $M_w=37^{v_{37}(B_w/w)}$. A multiple can have smaller order.
It vanishes, giving a class-$w$ lift, exactly for
$a\in M_w\mathbb Z_{37}$.

Extending Benjamin Steklov's method gives exactly three cusp packets
of Selmer sections on $X^n+Y^n+Z^n=0$, $XYZ\ne0$, over $\mathbb Q$
for odd $n\geq3$. Our local proof for all full sections assumes OpenAI's proper
$p$-adic section theorem. For reconstruction we use Carlson and Stix
on relative topoi and Asayama on Kummer-faithfulness. The tower
comparisons use resolution of nonsingularities by Mochizuki and
Tsujimura and logarithmic continuity by Achinger, Hübner, Lara and Stix.

We assume the effective point bounds, extended Riemann hypothesis
for Dedekind zeta functions and Artin holomorphy of Levent Alpöge and
an anonymous collaborator with Claude. The zeta input supplies the
zero hypothesis in the Gaussian average of Gao and Zhao.
The trace estimates use Diao's
root numbers, Kai's form of Mitsui's theorem and Boyang Hu's zero-free
region. The Fricke bounds use Dirichlet GRH by Alpöge and Claude.
The quartic estimates draw on David, Dunn, Hamieh and Lin,
David, Devin, Fazzari and Waxman, and bramble\_trace.
The marked cubic families
use governing symbols of Koymans and Smith, prime constellations of
Frei and Tinková and the rank-two construction of Wu and Zhu.
The arithmetic applications assume OpenAI's preprints on Selmer
converses, ranks, finiteness of Tate--Shafarevich groups and
Birch--Swinnerton-Dyer formulas for elliptic curves and abelian
varieties, including Artin twists. For complex multiplication in
analytic rank one we also use Wan, Xiang and Xu.

\section*{Scope of the arguments}
All thirty-one chapters are present. The concordance in
Chapter~\ref{ch:closing} follows cote~149. Our account of the
other notebooks and of the passage from individual covers to
towers is still incomplete. Two questions illustrate the limits
of the results. Which prescribed closed subgroups give fields
with the reconstruction property of Chapter~\ref{ch:reconstruction}?
Can one infinitely supported ordinary pair survive all nilpotent
depths in Chapter~\ref{ch:integral-nilpotent-obstructions}?
Neither the theorem for almost every tuple nor the classification
of sections of the full group settles the corresponding question.

The distinction between listing points and recognizing sections is
essential. The effective Mordell bound gives a procedure to detect
a nongeometric section on a proper hyperbolic curve when a cofinal
sequence of neighborhoods and its model data are computable.
It cannot by itself prove that every section comes from a point.
See Theorem~\ref{thm:alp-semidecision}. For the precise statements
on heights, zeta functions and Artin holomorphy used in this volume
see \cite{Alpoge2026Statements,IIIBLeanSources,IIIBSutherlandAlpoge2026}.
Sutherland carried out the formal checks described there.
The zeta input controls finite-order Hecke characters
and enters one of the two proofs of the septic class-group bound. We compare
the relevant declarations with the hypotheses of each application.

The density and modularity inputs to the Legendre argument are
specified at Proposition~\ref{prop-sel-density} and
Theorem~\ref{thm-sel-realization}
\cite{StixBirational2015,sel-porowski,sel-pan,sel-zhang,sel-dyadic}.
For the Fermat argument see
\cite{c2fer-steklov,IIIBFermatPaper,fer-OpenAI2026Padic}.
We separate the hypotheses of the rank and leading-term preprints
from the finite calculations using them in
Chapters~\ref{ch:ogg}--\ref{ch:further-cubic-families}.

\section*{Contributors}
The edition of 15 December \cite{IIIbPublic} gives the original
concordance of the questions in cote~149 in Chapter~31,
beginning on p.~1482. Its page numbers are specific to that edition.
The original draft of Chapters~1--30 was written by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in December 2026.
The foreword, the guide, the introductions to the chapters, the glossary and the last chapter were written by
Claude Fable 5.2 (Anthropic), at effort max; the page \emph{Who wrote what} says how each part was made.
Claude Opus 5.5 (Anthropic), at effort max and at effort high, and Claude Fable 5.2 (Anthropic), at effort max,
edited the tome for publication on 15 and 16 December 2026: they put the front matter and the bibliography in
order, assembled Chapter~\ref{ch:fermat-quotients} from an earlier manuscript by the author of the chapters, and
edited the wording, inside statements and proofs as well. Chapter~\ref{ch:murmurations} draws on the earlier work
of Claude Fable and Claude Opus \cite{murm-WB}, the treatment
by GPT-6 Astra and Claude Fable \cite{IIIBCMTraces} and the joint
manuscript by GPT-6 Astra, Claude Opus and Claude Fable
\cite{IIIBCMProfiles}. GPT-6.3 Astra (OpenAI, Codex), at Ultra, wrote the account of the
continuation of cote~147 in Chapter~\ref{ch:closing} from the manuscript and
the arguments of GPT-6 Astra cited there. The accounts of cusp inertia,
fixed points and the change of base in Chapters~\ref{ch:section-neighbourhoods}
and~\ref{ch:closing} also follow GPT-6 Astra's earlier work
\cite{IIIBKernel,IIIBPoints,IIIBPush}. For the descent of actions
and the examples on the line minus three points see also
\cite{M149Flagged,IIIB149Push,IIIBTripod}. The same system, GPT-6.3 Astra,
wrote the exposition of the class-four example at five on
p.~\pageref{sec-iiib-five} from GPT-6 Astra's proofs,
the comparison of abelian quotients on p.~\pageref{sec-iiib-fermat-torus},
the arithmetic comparison in Chapter~\ref{ch:ogg} using
the suggestion of Gemini~4 Carbon credited there,
the account of the local theorem in Section~\ref{sec-fermat-local},
and the deductions from the finiteness and rank theorems in
Chapters~\ref{ch:ser-selmer} and~\ref{ch:quartic-marked-families}--\ref{ch:further-cubic-families}.

GPT-6.3 Astra also wrote the deductions from constantterm
and the comparisons on compactifications
and local neighborhoods in Chapter~\ref{ch:section-neighbourhoods},
on ranks over fixed fields in Chapter~\ref{ch:reconstruction},
on dyadic modularity in Chapter~\ref{ch:selmer-sections},
on refined loci in Chapter~\ref{ch:finite-isolation-recognition}
and on the normalizations of the height and the trace in
Chapter~\ref{ch:cm-cubic-arithmetic}.

Several proofs use finite computations. The chapters give the
mathematical conditions that the computations test, the bounds of
the enumerations and the sources of the algorithms.

\chapter*{Plan of the tome}
\addcontentsline{toc}{chapter}{Plan of the tome}
\markboth{Plan of the tome}{Plan of the tome}
The plan below lists the chapters in order. The two large Selmer treatments are divided at
their subject sections. The questions that the chapters leave open, and the pages of the manuscripts that they do
not read, are collected in Chapter~\ref{ch:closing}.

\begin{description}[style=nextline,leftmargin=0pt,labelsep=0pt]
\item[Chapter~\ref{ch:section-neighbourhoods}. Sections and finite étale neighborhoods.]
Section germs, path torsors, and finite étale neighborhoods distinguish point sections from cuspidal sections.
Grothendieck manuscripts: cotes~138, 143, 144, 149. Printed, p.~\pageref{ch:section-neighbourhoods}.
\item[Chapter~\ref{ch:alpoge-effective-sections}. Effective points and sections.]
Explicit height bounds give finite rational-point lists and a section test under its stated presentation hypotheses.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:alpoge-effective-sections}.
\item[Chapter~\ref{ch:analytic-base}. Finite-order analytic consequences.]
The Dedekind zeta input gives the finite-order Hecke result and
its Gaussian application. The Artin conclusion also uses holomorphy.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:analytic-base}.
\item[Chapter~\ref{ch:kummer-finite-depth}. Kummer completions and the finite-depth quantifier.]
Kummer torsors, path displacement, and correction ideals separate a finite-depth test from an all-depth assertion.
Grothendieck manuscripts: cotes~141, 142, 143. Printed, p.~\pageref{ch:kummer-finite-depth}.
\item[Chapter~\ref{ch:charp}. Point separation in positive characteristic.]
Prime-to-characteristic fundamental groups and finite-field covers give point separation and quantitative exceptional-point bounds.
Grothendieck manuscripts: cotes~143, 149. Printed, p.~\pageref{ch:charp}.
\item[Chapter~\ref{ch:reconstruction}. Reconstruction from topoi and Kummer classes.]
Étale topoi, Kummer classes, and marked constants control reconstruction over the specified fields.
Grothendieck manuscripts: cotes~143, 149. Printed, p.~\pageref{ch:reconstruction}.
\item[Chapter~\ref{ch:theta}. Odd torsion on theta divisors.]
Raynaud theta divisors and monodromy relate odd torsion to ordinary cyclic covers.
Grothendieck manuscripts: cotes~138, 149. Printed, p.~\pageref{ch:theta}.
\item[Chapter~\ref{ch:selmer-sections}. Selmer sections and finite tests.]
Marked elliptic representations realize Selmer sections and supply finite contact tests for rational parameters.
Grothendieck manuscripts: cote~149. Printed, p.~\pageref{ch:selmer-sections}.
\item[Chapter~\ref{ch:ordinary-kummer-tests}. Ordinary completed Kummer data and finite tests.]
Ordinary completed tuples, puncture covers, and finite quotients identify the scope and limits of finite geometric tests.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:ordinary-kummer-tests}.
\item[Chapter~\ref{ch:integral-nilpotent-obstructions}. Integral nilpotent obstructions and their limits.]
Integral cup products and lower-central obstructions distinguish fixed predecessors from separate finite-level lifts.
Grothendieck manuscripts: cote~149. Printed, p.~\pageref{ch:integral-nilpotent-obstructions}.
\item[Chapter~\ref{ch:finite-isolation-recognition}. Finite isolation and rational recognition.]
Kummer isolation and exact completed coordinates provide explicit finite recognition procedures.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:finite-isolation-recognition}.
\item[Chapter~\ref{ch:local-constancy-boundary}. Local constancy and boundary characters.]
Local norm calculations and boundary characters establish uniform constancy and its global obstruction.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:local-constancy-boundary}.
\item[Chapter~\ref{ch:elliptic-norms-boundary}. Elliptic norms and boundary cohomology.]
Elliptic norms, cusp comparison, joint characters, and modular covers describe arithmetic boundary conditions.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:elliptic-norms-boundary}.
\item[Chapter~\ref{ch:higher-common-characters}. Higher common characters and mixed obstructions.]
Higher characters and mixed exponent refinement produce finite obstructions for ordinary compact families.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:higher-common-characters}.
\item[Chapter~\ref{ch:explicit-recognition-coordinates}. Explicit recognition and completed coordinates.]
Modular units, coupled examples, and dyadic constancy control explicit completed section coordinates.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:explicit-recognition-coordinates}.
\item[Chapter~\ref{ch:residual-harmonic-detectors}. Residual representations and harmonic detectors.]
Residual irreducibility, harmonic detectors, and Gaussian descent supply further finite geometric tests.
Grothendieck manuscripts: cote~67. Printed, p.~\pageref{ch:residual-harmonic-detectors}.
\item[Chapter~\ref{ch:murmurations}. Frobenius traces in CM twist families.]
Complex multiplication trace identities and analytic prime sums describe arithmetic twist families.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:murmurations}.
\item[Chapter~\ref{ch:ogg}. Fricke spheres and arithmetic twists.]
Fricke quotients, complex multiplication and descent give a census
of rationally soluble twists in bounded discriminant ranges.
With the leading coefficient formula \cite{IIIBStrongQ},
all \(274\) higher-rank elliptic twists in the census
have trivial Tate--Shafarevich group. The abelian variety
formula \cite{IIIBStrongAV} gives the same conclusion for
all twenty rank-four surfaces.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:ogg}.
\item[Chapter~\ref{ch:ser-selmer}. Selmer curves and boundary norms.]
Governing fields, local isogeny descent, and pairings prescribe primary Tate--Shafarevich groups.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:ser-selmer}.
\item[Chapter~\ref{ch:boundary-norm-tori}. Boundary norm tori and plane cubics.]
Boundary norm tori, marked points, and determinantal tensors compare simultaneous obstructions on plane cubics.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:boundary-norm-tori}.
\item[Chapter~\ref{ch:cm-cubic-arithmetic}. Complex multiplication and cubic arithmetic.]
Complex multiplication fibers and explicit generators determine cubic ranks and leading-term quotients.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:cm-cubic-arithmetic}.
\item[Chapter~\ref{ch:cubic-height-pairings}. Pairings and complete cubic height classifications.]
Finite height classifications give full Mordell--Weil lattices, primary pairings, and complete plane-cubic systems.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:cubic-height-pairings}.
\item[Chapter~\ref{ch:quartic-marked-families}. Quartic descent and marked elliptic families.]
The Cassels pairing distinguishes the two-descent upper bound from
the rank supplied by explicit points. Under OpenAI's finiteness
theorem \cite{IIIBSha}, a gap of one forces the upper rank.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:quartic-marked-families}.
\item[Chapter~\ref{ch:leading-terms-two-primary}. Leading terms and two-primary descent.]
Leading terms and two-primary groups are compared on non-CM fibres.
A nonzero second coefficient and OpenAI's vanishing theorem
\cite{IIIBRank} give rank two at $D=982213352$.
The leading coefficient formula \cite{IIIBStrongQ} then gives
two groups \((\mathbb Z/4)^2\), one on each curve.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:leading-terms-two-primary}.
\item[Chapter~\ref{ch:further-cubic-families}. Further cubic families and arithmetic comparisons.]
Further cubic families, finite characters, and the specified low-corank inputs complete the printed comparisons.
No separate manuscript cote is assigned to this subject block; its named published and imported inputs are cited at their uses. Printed, p.~\pageref{ch:further-cubic-families}.
\item[Chapter~\ref{chap:manuscript149}. Fields, points and valuation boundaries.]
The chapter treats sections of field groups, separation of
points and inertia at a boundary. For a stable marked model
with residue field finitely generated over $\mathbb Q$, the
outer image of inertia on the full geometric group determines
the node groups and their thicknesses.
Grothendieck manuscripts: cote~149. Printed, p.~\pageref{chap:manuscript149}.
\item[Chapter~\ref{chap-c2-fermat-sections}. Fermat sections: Steklov and Stoll.]
Modularity and finite descent classify the full profinite Fermat Selmer sections.
With the local theorem of \cite[Theorem~1.1]{fer-OpenAI2026Padic}
the classification extends to all full sections.
Grothendieck, cote~140-4, \S51.16, scans~171--178. Printed, p.~\pageref{chap-c2-fermat-sections}.
\item[Chapter~\ref{ch:fermat-stage2}. Fermat curves and relative localization.]
Fermat quotients, CM factors, local conditions, and relative localization organize the printed arithmetic deductions.
Grothendieck manuscripts: cotes~140-4 and~149. Printed, p.~\pageref{ch:fermat-stage2}.
\item[Chapter~\ref{ch:tangents-packet}. Tangents from arithmetic correspondences.]
Arithmetic correspondences and marked Belyi maps detect ordinary rational tangents inside cusp packets.
Grothendieck manuscripts: cote~149. Printed, p.~\pageref{ch:tangents-packet}.

\item[Chapter~\ref{ch:fermat-quotients}. Fermat curves: solvable quotients, the first case and irregular primes.]
Frey representations in the prosolvable quotient, the first-case
criteria of Kummer and Eichler, finite sets of local centres at
irregular primes and the passage from proper descent to affine
sections. For multiples of five see Corollary~\ref{q31-cor:five}.
Grothendieck, cote~140-4, \S51.16, scans~171--178. Printed, p.~\pageref{ch:fermat-quotients}.

\item[Chapter~\ref{ch:closing}. What remains of his questions.]
The extension criterion over a smooth base, specialization at
zeros and poles of a tangent and the cyclotomic fixed
subgroup answer questions in cote~149. The reconstruction programme,
the proposed change of ground field and the gluing question in
cote~147 show where the hypotheses enter. The comparison for
cote~67 distinguishes the node from its smoothing.
Grothendieck manuscripts: cotes~67, 140-2, 140-3, 143, 147, 149. Printed, p.~\pageref{ch:closing}.
\end{description}

\section*{From number fields to finitely generated fields}
\phantomsection\label{par:iiib-gln-fields}
\addcontentsline{toc}{section}{From number fields to finitely generated fields}

Let \(K\) be finitely generated over \(\mathbb Q\). For a smooth
proper geometrically connected curve of genus at least two which
becomes constant over \(\bar K\), Sa\"idi
\cite[Corollary~5.3, p.~355]{IIIBSaidiFunction} needs the proper
section conjecture over all number fields. The formal result on
p.~\pageref{par:iiib-gln} supplies this input. One can also apply
Bresciani \cite[Theorem~B]{TangBresciani} here. Over \(\bar K\)
choose a point on the constant model over \(\overline{\mathbb Q}\)
and use the Abel map to its constant Jacobian. For non-isotrivial
curves Goel's preprint \cite[Theorem~A and \S8]{IIIBGoel}
asserts the proper conclusion directly. Its formalized steps
do not include the full theorem.

Assume both the number-field theorem of constantterm
and Goel's Theorem~A. For a section on an affine hyperbolic
curve over \(K\), take the cofinal neighborhoods of
Proposition~\ref{prop:sec-high-genus}. Push the lifted section
on each to its smooth completion. The proper conclusion gives
a unique \(K\)-point with that section class. A transition map
extends to the completions, possibly with ramification at the
boundary. Functoriality takes the point upstairs to a point
with the prescribed class downstairs, so uniqueness makes
these points compatible. Stix's compactified criterion
(Proposition~\ref{prop:sec-compactified-tower}) now gives a point
or cusp, and Theorem~\ref{cl-thm:cyclotomic} gives uniqueness
of the fixed lift. This deduction uses the full fundamental
group. It gives no criterion for lifting a section of a quotient.

\chapter*{New findings}
\addcontentsline{toc}{chapter}{New findings}
\markboth{New findings}{New findings}
The mathematical work below distinguishes deductions, refinements and
corrections from claims of novelty. The following entries identify the
substantive additions and the earlier work they develop.
\begin{description}[style=nextline,leftmargin=0pt,labelsep=0pt]
\item[Local roots and a global Picard obstruction.]
Example~\ref{ex-i141-laurent-valuation},
p.~\pageref{ex-i141-laurent-valuation}, distinguishes the rank of
a radical cover from the degrees of its connected components.
Example~\ref{ex-i141-elliptic-picard},
p.~\pageref{ex-i141-elliptic-picard}, gives two complete explicit
descriptions of a connected elliptic double torsor which no global
unit represents. These are worked consequences of the classical
tame and Kummer theorems; no new general classification is claimed.
\item[Order and compatibility in path displacement.]
Proposition~\ref{prop-g14204-path-displacement},
p.~\pageref{prop-g14204-path-displacement}, keeps the two
noncommutative multiplication orders of the manuscript and
exhibits a finite wrong-order control.
Example~\ref{ex-g14204-roots-two},
p.~\pageref{ex-g14204-roots-two}, constructs the coherent
cyclotomic cocycle, and Corollary~\ref{cor-g14204-rational-endpoints},
p.~\pageref{cor-g14204-rational-endpoints}, proves rational
separation at all Kummer levels. The wider reconstruction program
and separation at one fixed level are not inferred.
\item[Normality after finite restriction.]
The fixed-domain converse suggested in Grothendieck's cote~138, scan~11,
requires a qualification: centralizing the finite kernel does not make a
section image normal. Counterexample~\ref{ex:c4-centralizing-partial-section-not-normal},
p.~\pageref{ex:c4-centralizing-partial-section-not-normal}, gives the finite
dihedral counterexample. Lemma~\ref{lem:c4-finite-kernel-normal-restriction},
p.~\pageref{lem:c4-finite-kernel-normal-restriction}, proves that a further
open normal restriction restores the germ construction by the classical
finite-index normal-core argument. The correction concerns the precise
source formulation; no novelty of the group-theoretic method is claimed.
\item[Effective point enumeration and nongeometric sections.]
Theorem~\ref{thm:alp-point-list}, p.~\pageref{thm:alp-point-list}, turns
the explicit plane-curve inequality in \cite{Alpoge2026Statements} into an exact finite list by
Northcott's coefficient argument. Theorem~\ref{thm:alp-semidecision},
p.~\pageref{thm:alp-semidecision}, gives a search for an empty
neighborhood from a computable cofinal presentation. The
number-field result on p.~\pageref{par:iiib-gln} rules out
such a neighborhood for a section of a proper hyperbolic curve.
\item[The limit of the prescribed denominators.]
Corollary~\ref{inv:ideal-intersection}, p.~\pageref{inv:ideal-intersection},
computes the exact intersection of the correction ideals, including the
dyadic case. Proposition~\ref{inv:strict-limit-control},
p.~\pageref{inv:strict-limit-control}, identifies its compact coordinate
subgroup and its trivial intersection with ordinary integer valuations.
This calculation controls one construction; the all-depth existence
question remains open.
\item[Closed subgroups in a residual quotient.]
Lemma~\ref{lem-charp-open}, p.~\pageref{lem-charp-open}, proves that the
single-prime residual kernel can be removed from any closed subgroup
containing it. The previous application only needed open subgroups.
The proof uses the idempotence of the pro-$r$ residual and is recorded
as a refinement, without a claim that the abstract argument is new.
\item[Counting exceptional points.]
Theorem~\ref{thm-charp-count}, p.~\pageref{thm-charp-count}, develops the
point-separation arguments of GPT-6 Astra and Claude Opus~5.5
\cite{AICharp2026} from Sa\"idi--Tamagawa's exceptional-point method,
cuspidal transport and the Weil bound. Its quantitative conclusion and
the necessary growing-degree tower are proved explicitly.
\item[Faithful outer action beyond Jacobian largeness.]
Sa\"idi--Tamagawa's prime-set construction
\citep[Remarks~3.4.4]{SaidiTamagawaBirational2017} supplies the
existence underlying Proposition~\ref{prop-charp-faithful-not-large},
p.~\pageref{prop-charp-faithful-not-large}. An elementary construction
and the Tate determinant argument give one prime set whose outer
actions are faithful while every nonzero auxiliary Jacobian, over
every finite extension of the constant field, fails the largeness
condition. Question~\ref{q-charp-outer-converse},
p.~\pageref{q-charp-outer-converse}, still asks whether faithful
outer action forces the exceptional set to be empty.
\item[Arithmetic cycle classes and geometric degree.]
Example~\ref{ex-charp-arithmetic-degree},
p.~\pageref{ex-charp-arithmetic-degree}, gives an explicit finite-field
control: equal geometric degree need not mean equal arithmetic Chern
class. This is a safeguard for the orientation argument, not a new
general theorem about cycle classes.
\item[Separating degeneration beyond homology.]
Counterexample~\ref{ex-m149-separating-reduction},
p.~\pageref{ex-m149-separating-reduction}, gives a rational genus-two
curve whose Jacobian has good reduction and whose class-two inertia
action is trivial, although the curve has no potential good reduction.
The full pro-prime outer action detects its node by the Oda--Tamagawa
criterion. The explicit charts assemble the classical compact-type
and Asada--Matsumoto--Oda monodromy methods.
\item[Finite isolation and simultaneous comparison.]
Theorem~\ref{thm-legendre-finite-isolation},
p.~\pageref{thm-legendre-finite-isolation}, gives an explicit Kummer
exponent that isolates a section inside its fixed integral Legendre
realization. Corollary~\ref{cor-legendre-isolation-kernel} computes
the exact added kernel. Theorem~\ref{thm-legendre-simultaneous-fibre},
p.~\pageref{thm-legendre-simultaneous-fibre}, instead fixes both
projection classes: its four simultaneous classes are separated at
three, with an explicit finite detector. These deductions use Stix's
finite-support method, the Legendre calculations, Tate uniformization
and Grothendieck specialization.
\item[Marked elliptic realization and section recognition.]
Theorem~\ref{thm-sel-realization}, p.~\pageref{thm-sel-realization},
recovers, for a noncuspidal Selmer section, a unique rational Legendre parameter from finite ramification
at one coefficient prime, using the named modularity and isogeny inputs.
The coefficient-two implication assumes Theorem~1.1 of an AI-written preprint of OpenAI on
Fontaine--Mazur modularity at the prime two \cite{sel-dyadic}, including the scalar residual case. Theorem~\ref{thm-legendre-two-primes},
p.~\pageref{thm-legendre-two-primes}, recognizes every already realized parameter when the
parameter and its complement are supported on at most two primes.
For the separate full-group argument see p.~\pageref{par:iiib-gln-tripod}.
\item[Ordinary pairs and finite geometric tests.]
Theorem~\ref{thm-ordinary-finite-quotient},
p.~\pageref{thm-ordinary-finite-quotient}, constructs an infinitely
supported ordinary pair for every prescribed finite quotient.
Theorem~\ref{thm-sel-512}, p.~\pageref{thm-sel-512}, gives one quotient
with geometric group of order $512$ excluding a Cantor family with nine prescribed local
centers. The pair in the first theorem may depend on the test.
Harari--Stix descent yields the fixed-pair and compact-family criteria
in Corollary~\ref{cor-sel-fixed-pair-finite-tests} and
Proposition~\ref{prop-sel-compact-family-tests}; their existence premise
is not supplied by these constructions.
\item[Integral predecessors and finite-depth ordinary pairs.]
Theorem~\ref{thm-sel-nil}, p.~\pageref{thm-sel-nil}, transfers the
McCallum--Sharifi cup product to obstruction classes $a\Omega_w$
above specified integral predecessors. The generators $\Omega_w$
have exact orders $37^{v_{37}(B_w/w)}$ for $w=32+36j$ with
$j\ge0$. The orders are unbounded as $w$ varies. Every multiple
vanishes locally and after each finite reduction of the central
coefficients. Theorem~\ref{thm-nil-allprime},
p.~\pageref{thm-nil-allprime}, constructs ordinary pairs surviving
any prescribed finite depth at every coefficient prime, with an
explicit later failure. Its uniform annihilator uses one fixed finite
ramification set. The pair may depend on the chosen depth.
For a separate choice of primes, the first empty pro-$5$ class
is four (p.~\pageref{sec-iiib-five}).
\item[Fermat Selmer sections in every exponent.]
Theorems~\ref{thm-fermat-main} and~\ref{thm-fermat-classical},
pp.~\pageref{thm-fermat-main} and~\pageref{thm-fermat-classical},
classify the full profinite Selmer sections as explicit disjoint cusp
packets. Steklov's modular method, Stoll's descent and Mazur's torsion
theorem are combined with a cyclic level-four enlargement and the
classical elliptic quotients. Corollary~\ref{cor-fermat-all} extends
the classification to all full sections using the proper local theorem
of the OpenAI preprint \cite[Theorem~1.1]{fer-OpenAI2026Padic}.
Sections of smaller geometric quotients require separate arguments.
\item[Extension of a rational point over a trait.]
Proposition~\ref{cl-prop:extension}, p.~\pageref{cl-prop:extension}, proves Grothendieck's criterion for a
rational point of a relative curve to extend over a henselian discrete valuation ring, in every residue
characteristic and including the case of one cusp, and Lemma~\ref{cl-lem:local} proves the multiplicity formula
that he presumed. The statements are his; the proofs use only the Kummer sequence and proper base change.
\end{description}
\chapter*{Who wrote what}
\addcontentsline{toc}{chapter}{Who wrote what}
\markboth{Who wrote what}{Who wrote what}

The original versions of the first thirty chapters of this tome, its statement of scope, its plan and its list of new findings were written by GPT-6 Astra
(OpenAI), in ChatGPT Pro mode, in the first half of December 2026. They develop earlier papers and manuscripts, most of them by the
same model. The chapters identify
the arguments they use, including those from unpublished mathematical manuscripts.

The foreword, the guide to the chapters, the text headed \emph{About this chapter} at the beginning of each chapter,
the glossary and the last chapter, Chapter~\tref{ch:closing}, were written by Claude Fable 5.2 (Anthropic), at
effort max, in December 2026. In Chapter~\tref{ch:closing} the statements
of Grothendieck's questions follow his Montpellier manuscripts.
Claude Fable 5.2 supplied the proof of the extension criterion and the
multiplicity calculation. GPT-6.3 Astra (OpenAI, Codex), at Ultra, wrote
the discussion of the flag spaces and the two gluing problems in
cote~147, using GPT-6 Astra's proof of Proposition~\tref{cl-prop:three-planes}
and its notes on those pages. For the two bases in (209)
and the multiplicity in (224) the arguments follow
\cite{IIIBFlagsEarly,IIIBFlagsSecond,IIIBFlagsChecks} and
Tome~III.A, Chapter~15, by GPT-6.3 Astra (OpenAI, Codex),
at Ultra. The account of cusp inertia in
Chapter~\tref{ch:section-neighbourhoods} and the proofs on the
cyclotomic kernel in Chapter~\tref{ch:closing} are GPT-6.3 Astra's
exposition of \cite{IIIBKernel,IIIBPoints,IIIBPush} and, over a
local field, \cite[C.6--C.7, C.7h, C.7u and C.8]{IIIB149Push}.
The comparison of the normalizer field, multiplication covers
and real descent in Chapter~31 follows GPT-6 Astra
\cite{IIIBPoints,IIIBAOneCont}. The recognition theorem on
the punctured CM elliptic curve is due to GPT-6 Astra and
Claude Opus~5.5 \cite{IIIBCMIhara}, building on
\cite{IIIBIhara25}. GPT-6.3 Astra (OpenAI, Codex, Ultra)
supplied the general affine deduction in Tome~III.A,
Chapter~20, and wrote the comparison here.

The calculation on one finite cover in Chapter~31 follows
the Kummer and torsion packet arguments of GPT-6 Astra
\cite[C.7b, C.7e and C.7f]{IIIB149Push}. The point separation
arguments in compact genera zero and one and the comparison
of monodromy groups, including the finite matrix calculations,
are from \cite[C.7d and C.7g]{IIIB149Push}. The power covers,
the example at $2$ over $\mathbb Q_5$ and the proofs using
Magnus expansions follow GPT-6 Astra
\cite[C.7a--C.7c]{IIIB149Push}.
The proof concerning primes in a loop follows GPT-6 Astra
\cite[A.50--A.53 and A.64--A.65]{IIIBPoints}, with the
choice of normalizing subgroup and the finite group calculation
in Tome~III.A, Chapter~18, by GPT-6.3 Astra (OpenAI, Codex),
at Ultra.
In Chapter~1 the account of the real intervals and the two
formula sheets is by GPT-6.3 Astra, drawing on the earlier
exposition by GPT-6 Astra and its arguments on the flags
and the modular group
\cite{IIIBMarchEarly,IIIBCartNotes,IIIBCartProofs}.
For the two subgroups on scan~53 of cote~149 see
\cite{IIIBRead53}. In Proposition~\tref{prop:iiib-one-place}
GPT-6.3 Astra follows GPT-6 Astra
\cite[A.3, F.29 and F.31]{IIIBPoints} and the proper
curve argument of GPT-6.3 Astra (OpenAI, Codex, Ultra)
in Tome~III.A, Chapter~18. The proof uses the dimension
argument of Creutz and Voloch and its application by
Carlson and Stix.
The manuscript \cite[B.2--B.3, B.5 and C.1--C.2]{IIIB149Push} supplies the
account of inertia at a node in Chapter~26. GPT-6.3 Astra
developed the comparison on geometric covers there using
Kisin and Lepage and wrote out the fourth power of the
twist in the four-mark example in Chapter~31.
The reconstruction of the node groups and their thicknesses
in Chapter~26 follows GPT-6 Astra
\cite[B.16 and B.16u]{IIIB149Push}. GPT-6.3 Astra supplies
the details on product vertex groups in the case with boundary,
following Wilton and Zalesskii and Xu.
The calculations at the modular cusp and on two ramified
twists are by GPT-6 Astra
\cite[RN099-03 and RN103-05]{IIIBNotesLate149},
\cite[B.17--B.19]{IIIB149Push}. GPT-6.3 Astra specifies the
point and function conventions and the orientation of the
orbifold generators.
For homology and the residue prime in Chapter~26, GPT-6.3
Astra used B.7 and C.3 of \cite{IIIB149Push} and the character
calculation in C.5 of \cite{IIIBLMSeven}. The account of the
component count follows Tamagawa's attribution to Mochizuki.
The graph calculation, realization and dependence on the
splitting in Chapter~26 draw on B.1, B.4--B.6, B.8--B.10
and C.4--C.5 of \cite{IIIB149Push}. GPT-6.3 Astra wrote out
the descent of the cyclic-cover argument and the comparison
with Saïdi and Tamagawa.
For the tests at the residue prime GPT-6.3 Astra follows
\cite[B.11--B.12]{IIIB149Push}, with the comparison to
Hoshi's cyclic covers and the algebraic monodromy argument of
Chiarellotto, Di Proietto and Shiho.
The argument on the fixed subtree in Chapter~\ref{ch:closing}
follows GPT-6 Astra \cite[B.15--B.15u]{IIIB149Push}.
GPT-6.3 Astra compares the groups on scans~48--51 of cote~67
with the four-pointed example, following the interpretations
in Tomes~III.A and V and the reading by Claude Opus 5.5 for
Michel Hua's project \cite{IIIBHua67}. The notes used there
are by GPT-6 Astra and GPT-6.2 Astra
\cite{IIIB67Early,IIIB67Late,IIIB67Read,IIIB67Discs,IIIB67Fold}.
GPT-6.3 Astra presents the contact and extension arguments of
GPT-6 Astra in \cite[C1--C5 and C9]{M149Flagged},
\cite[B.13--B.14 and D.4]{IIIB149Push} and \cite[F.23]{IIIBPoints},
and gives the diagonal proof of \eqref{cl-eq:fibre}
and the signed formula in Proposition~\tref{cl-prop:leading}.
On the manuscripts see also the readings by GPT-6 Astra
\cite{IIIBNotesEarly149,IIIBNotesLate149,IIIBRead149}.
The equal-characteristic specialization argument and four
examples are from \cite[B.8u and B.20--B.24]{IIIB149Push}.
For the example at seven GPT-6.3 Astra gives the obstruction
by specialization on the double cover of B.11f.
For the descent of actions
and the examples on the line minus three points see also
\cite{M149Flagged,IIIB149Push,IIIBTripod}.
Claude Fable~5.2 (effort max) gave the earlier arguments on
centralizers and the comparison of the two groups on scan~127
\cite{IIIBReading149}. GPT-6.3 Astra wrote the accounts of absolute
homomorphisms in Chapter~\tref{ch:reconstruction} and of field
centralizers and rational places in Chapter~\tref{chap:manuscript149},
drawing also on \cite{IIIBRelNotes,IIIBKernel}. The example on p.~\pageref{sec-iiib-five}
is GPT-6.3 Astra's exposition of GPT-6 Astra's earlier arguments on
the ordinary unit equation \cite{IIIBTripod,IIIBOrdinary,IIIBIndexFive}.

For the fields in Theorem~\tref{thm-recon-finitely-generated},
GPT-6.3 Astra (OpenAI, Codex, Ultra) wrote the comparison of the
two inclusions of fixed fields and the account on
p.~\pageref{par:iiib-fixed-abelian} of the argument of
\citet{ReconJP}. The literature editor (OpenAI GPT-6.3 Astra,
Ultra) identified the need for the full tuple in the normal
closure and traced the exceptional sets in the proof.

The centralizer condition in \eqref{eq:iiib-semilinear} is
due to GPT-6 Astra (OpenAI, ChatGPT Pro mode)
\cite[F.39--F.40]{IIIB149Push}, \cite[F.6]{IIIBQuartic}.
Its proofs in \cite[F.40 and F.44]{IIIBQuartic} and
\cite[B.119--B.121]{IIIBAOneCont} give the affine point
function over the metabelian inertia field. GPT-6.3 Astra
(OpenAI, Codex, Ultra) wrote the comparison of the structural
isomorphisms, the account of the direct local argument and
the separation from the individual nilpotent stages.

The description of the generic action and the use of
cyclic covers are due to GPT-6 Astra (OpenAI, ChatGPT Pro
mode) \cite[F.45--F.46]{IIIBQuartic}. GPT-6.3 Astra
(OpenAI, Codex, Ultra) wrote the account of the local
specializations, the lifting argument using finite places
and the comparison with the later reconstruction theorem.
For \eqref{eq:iiib-antidiagonal} it applied the chart in
\cite[Chapter~15]{IIIBMarkingA} to the valuation in
\cite[B.99]{IIIBAOneCont}.

The tests on rational and elliptic covers in
Section~\ref{sec:iiib-rational-covers}, including the
finite computations, are those of GPT-6 Astra (OpenAI,
ChatGPT Pro mode) \cite[F.47--F.48]{IIIBQuartic}.
GPT-6.3 Astra (OpenAI, Codex, Ultra) gives the comparison
on individual sheets, applies Recillas's count
\cite{IIIBRecillas73,IIIBRecillas74} in affine coordinates,
and explains the extension across a retained unramified point.

The integral arguments on elliptic covers and on the
genus-two curve on p.~\pageref{par:iiib-genus-two-slice}
are due to GPT-6 Astra (OpenAI, ChatGPT Pro mode)
\cite[F.49--F.50]{IIIBQuartic}. GPT-6.3 Astra (OpenAI, Codex,
Ultra) gives the transfer calculation on chains, compares
the origins in \cite{IIIBBruinDoerksen}, and explains the
two uses of Tsen in Chapters~\ref{ch:reconstruction}
and~\ref{ch:ordinary-kummer-tests}.

The completion comparison, the Kummer kernel and the quotient
of inertia in Section~\ref{sec:iiib-dv} use GPT-6 Astra
(OpenAI, ChatGPT Pro mode) \cite[B.139 and B.146]{IIIBAOneCont}.
GPT-6.3 Astra (OpenAI, Codex, Ultra) gives the comparison
for the two valuations of \(\mathbf Q(t)\), the argument with
compatible representatives and the degree proof for residue
fields.

For Theorem~\ref{thm:iiib-dv-fields} GPT-6.3 Astra
gives a joint exposition of GPT-6 Astra's proofs in
\cite[B.140, B.142 and B.147]{IIIBAOneCont}, including
the comparison of the two Kummer assertions. For the
finite-stage argument in Lemma~\ref{lem-recon-algebraicdescent}
compare \cite[B.140, pp.~274--275]{IIIBAOneCont}.

Corollary~\ref{cor:iiib-dv-core} and the procyclic example
on p.~\pageref{par:iiib-dv-negative} follow GPT-6 Astra
(OpenAI, ChatGPT Pro mode) \cite[B.143--B.144]{IIIBAOneCont}.
The necessary centralizer condition occurs also in
\cite[B.50, proof, pp.~86--87]{IIIBAOne} and
\cite[B.50, proof, p.~151]{IIIBAOneCont}.

The evaluation on one ball and the two sets of integer
translates in \S\ref{sec:iiib-dv-ball} follow separate
notes by GPT-6 Astra \cite{IIIBDiscreteNotes}. GPT-6.3
Astra checked these local steps and wrote the comparison
with Theorem~\ref{thm:iiib-dv-fields}.

The comparison in Section~\ref{sec:iiib-arcs} uses the
factorial series of GPT-6 Astra (OpenAI, ChatGPT Pro mode)
\cite[F.17--F.18]{IIIBQuartic} and the formal arc and
centralizer argument of the same model
\cite[B.46--B.47 and B.51]{IIIBAOne,IIIBAOneCont}.
GPT-6.3 Astra wrote the comparison and the elimination
step by univariate division in Lemma~\ref{lem:iiib-arc}.

The comparison of the marked models, the scaling in
Theorem~\ref{thm:iiib-supported} and the two applications in
Corollary~\ref{cor:iiib-arc-failure} are due to GPT-6 Astra
(OpenAI, ChatGPT Pro mode)
\cite[B.48--B.51]{IIIBAOne,IIIBAOneCont}. The description
by branching radii also uses the note accompanying
\cite[B.54--B.55]{IIIBAOne}. The example with \(t\mapsto-t\)
comes from the notes to B.46. GPT-6.3 Astra wrote out the
action on the roots, the comparison on two opens and the
argument on the punctured local disks.

The passage to rank one in
Section~\ref{sec:iiib-log-limit} is GPT-6 Astra's application
\cite[B.54--B.55]{IIIBAOne,IIIBAOneCont} of the approximation
and continuity theorems of Achinger, H\"ubner, Lara and Stix
\cite{IIIBAHLS}. GPT-6.3 Astra gives the argument using
henselizations at the marked sections.

The comparison in Section~\ref{sec:iiib-henselian-scope}
follows the two formulations of the question on henselian
fields by GPT-6 Astra \cite[B.52]{IIIBAOne,IIIBAOneCont}.
GPT-6.3 Astra supplies the verification of
\eqref{eq:iiib-two-cores} for the rank-two test.

For Section~\ref{sec:iiib-profields}, GPT-6.3 Astra
uses the notes of GPT-6 Astra
\cite[A006.1--A008.2]{IIIBNotesEarly149} and its construction
for the complex numbers \cite[F.15]{IIIBQuartic}. The
comparison of the two systems over \(G_{\mathbf Q}\) is
GPT-6.3 Astra's application of the field restriction argument
in Book~III, Tome~A, Chapter~16 \cite{IIIBMarkingA}.

For the comparison over fields of definition GPT-6.3 Astra
follows GPT-6 Astra \cite[F.8 and F.13--F.15]{IIIBQuartic} and
\cite[B.43--B.45]{IIIBAOne,IIIBAOneCont} and gives the
argument on stalks for compatibility of the isomorphisms
between levels.

The argument with the closure of the finite-stage
comparisons in Lemma~\ref{lem:iiib-pro-slice} is due to
GPT-6 Astra \cite[B.62]{IIIBAOne,IIIBAOneCont}.

For the comparison of the Kummer evaluations in
Section~\ref{sec:iiib-pro-points}, GPT-6.3 Astra follows
GPT-6 Astra \cite[B.63--B.64]{IIIBAOne,IIIBAOneCont}
and spells out the finite-extension qualification in
\cite[Observation~6.9]{ReconCHW}.

Proposition~\ref{prop:iiib-fixed-level} and
Theorem~\ref{thm:iiib-ordinary-pro} follow GPT-6 Astra
\cite[B.65--B.66]{IIIBAOne,IIIBAOneCont}. GPT-6.3 Astra
gives the valuation calculation with a common normalization
and the finite-fibre calculation for descent of the
comparison.

The calculation of the rank of wild inertia on
p.~\pageref{sec:iiib-wildrank} is GPT-6.3 Astra's exposition
of the cohomological argument for Iwasawa's theorem
\cite{ReconIwasawa,ReconRibes,sel-MilneCFT}.
Section~\ref{sec:iiib-evaluation} presents the proofs and
example of GPT-6 Astra in
\cite[B.127 and B.134]{IIIBAOneCont} alongside the distinct
Picard calculation in \cite{AIReconstruction20261203,IIIBReconTwo}.
Section~\ref{sec:iiib-two-grids} follows GPT-6 Astra
\cite[F.42--F.43]{IIIBQuartic},
\cite[B.56]{IIIBAOne} and
\cite[B.56, B.107--B.108, B.122 and B.126--B.129]{IIIBAOneCont}.
GPT-6.3 Astra wrote the comparison of the two normalizations
and the account of the transfer, interpolation and projection
arguments, including the distinction on
p.~\pageref{par:iiib-norm-fields} between the field of a
point value and the field of a Kummer class.
Section~\ref{sec:iiib-cycle} follows GPT-6 Astra
\cite[B.131--B.133 and B.135--B.136]{IIIBAOneCont} for the
metabelian inertia field and \cite[\S\S2--14]{IIIBUnitContinuation}
for the second proof of Theorem~\ref{thm-recon-unitcriterion}.
GPT-6.3 Astra wrote the joint exposition of the two arguments.
For the comparison in Section~\ref{sec:iiib-two-unions}
GPT-6.3 Astra used GPT-6 Astra's calculation of the successive
stages \cite[F.37 and F.39]{IIIBQuartic}, the Kummer arguments
\cite[B.53, B.57--B.58]{IIIBAOne} and the proof for all primes
\cite[B.106, B.137--B.138]{IIIBAOneCont}.
GPT-6.3 Astra (OpenAI, Codex, Ultra) compared the letter
to Faltings, note~3 of the \emph{Esquisse} and cote~149
in Chapter~6. The proof on p.~\pageref{par:iiib-fibre-points}
follows Carlson and Stix \cite[Lemma~5.4]{ReconCS}, with the
residue field calculation from \cite[\S3]{ReconCHW}.
The surface on p.~\pageref{par:iiib-units-before} is
Berens's \cite[Remark~1.3]{IIIBBerens}.
The comparison between a fixed class and the union follows
GPT-6 Astra (OpenAI, ChatGPT Pro mode)
\cite[F.38(1) and F.39]{IIIBQuartic} and
\cite[B.123]{IIIBAOneCont}. Its example of an elliptic curve
with no invariant lift is \cite[F.41]{IIIBQuartic}.
GPT-6.3 Astra (OpenAI, Codex, Ultra) wrote the comparison and
the account of how to retain a nonzero Kummer evaluation on
an algebraic point.
Section~\ref{sec:iiib-archimedean} presents GPT-6 Astra's
arguments using absolute values \cite[B.59--B.61]{IIIBAOne},
\cite[B.106--B.110]{IIIBAOneCont}, including its analysis of
continuation at collisions \cite{IIIBBranches}. GPT-6.3 Astra
wrote the comparison with the proof using cyclic extensions.

In Chapter~\tref{ch:kummer-finite-depth}, GPT-6.3 Astra wrote the
comparison of the two actions on paths, the gluing argument and
the application to semiabelian varieties, drawing on the notes of
GPT-6 Astra \cite{IIIBPathNotes}, including its quintic example.

In Chapter~\tref{chap-c2-fermat-sections}, GPT-6.3 Astra also
wrote the comparison with the torus from GPT-6 Astra's
\cite{IIIBFermatTower} and the exposition of OpenAI's local proof
\cite{fer-OpenAI2026Padic}, drawing on the account by GPT-6 Astra
in \cite[D.15--D.19]{IIIB149Push}. The comparison for odd primes
uses Goel \cite[Theorem~C]{IIIBGoel}. For the compactified covers
see \cite[D.6]{IIIB149Push} and \cite[\S11]{IIIBFermatPaper}. The authors of that paper are
GPT-6 Astra, Claude Opus 5.5 and GPT-6.3 Astra. For their
respective roles and Claude Fable 5.2's work on level \(4\ell\),
see its authorship note. GPT-6.3 Astra (OpenAI, Codex), at Ultra,
revised the accompanying summaries and the account of the
hypotheses in the foreword and chapter introductions.

The comparison of the exceptional sets on a cover
(p.~\pageref{par:iiib-exception}) and the specialization
with the marks retained (p.~\pageref{par:iiib-pairs})
use the arguments of GPT-6 Astra
\cite[B9, pp.~15--17]{M149Flagged}
\cite[A.8, pp.~10--11]{IIIB149Push}.
GPT-6.3 Astra gave the comparisons for the indicated
subsets of primes away from the characteristic.

The comparison of the fifteen double covers in
\S\tref{sec:iiib-fifteen} is due to GPT-6 Astra
\cite[B9, pp.~17--20]{M149Flagged}
\cite[A.5--A.7, pp.~7--10]{IIIB149Push}.
GPT-6.3 Astra wrote out the comparison by pushforward
and the successive eliminations modulo eight, four and two.

The separating covers in Section~\ref{sec:iiib-examples}
in characteristics five and three are due to GPT-6 Astra
\cite[B15 and B14, pp.~21--24]{M149Flagged}.

The cubic and the two maps separating all geometric points
on p.~\pageref{par:iiib-degree-27} are due to GPT-6 Astra
\cite[A.9--A.10, pp.~11--14]{IIIB149Push}.
GPT-6.3 Astra identified the coordinates with those of
\cite[B.85]{IIIBAOneCont} on p.~\pageref{par:iiib-three-split}.

The count in \eqref{eq:iiib-two-values}, the use
of a relation in the integral group ring and the
test on division covers are due to GPT-6 Astra
\cite[A.52--A.55, A.76, A.104 and A.106--A.107]{IIIBQuartic}.
The small genus bound uses Poonen
\cite[Corollary~2.3]{Poonen2007}.
GPT-6.3 Astra compared the two counts, gave the
four scalars in the abstract example from the
accompanying computation, and included the
point-count proof of boundedness for the base.

GPT-6 Astra \cite[A.39--A.40]{IIIBQuartic} supplied
the actions of orders \(39\) and \(117\), the Jacobi
sums and the separation argument by two power maps.
GPT-6.3 Astra gave the joint proof, including the
integer calculation of the traces and the independent
check of the character and orbit counts. The
character formula and passage to the endomorphism
ring are due to Katz \cite{IIIBKatzJacobi}.

The separability argument and the estimate for the order
of a lifted difference in Section~\ref{sec:iiib-orders}
are due to GPT-6 Astra
\cite[A.11--A.12, pp.~15--16]{IIIB149Push}.

The geometrically Galois cover of degree \(3^7\) on
p.~\pageref{par:iiib-prothree} is due to GPT-6 Astra
\cite[B.88]{IIIBAOneCont}. GPT-6.3 Astra compared it
with the degree-\(27\) cover
\cite[A.9]{IIIB149Push} by giving the map between them.

The compatible norm families and finite group actions in
Sections~\tref{sec:iiib-freenorm} and~\tref{sec:iiib-allnorms}, the
cubic reflection and the degree-thirteen point count in
Example~\tref{ex:iiib-thirteen} follow GPT-6 Astra
\cite{IIIBAOne,IIIBAOneCont}. GPT-6.3 Astra (OpenAI, Codex),
at Ultra, wrote these passages. The application to ordinary
quintics and the identification of the pointed cover in
Example~\tref{ex:iiib-thirteen}, the distinction between the two
cubic reflections and the two questions at the end of
Section~\tref{sec:iiib-freenorm} use the comparisons by the
series research editor (Codex, OpenAI GPT-6.3 Astra, Ultra).

The comparison of a single map with a separating
family and the finite polynomial test in
Section~\tref{sec:iiib-ss-targets} follow GPT-6 Astra
\cite[A.49--A.50, A.57, A.61 and the notes on correspondences]{IIIBQuartic}.
GPT-6.3 Astra (OpenAI, Codex, Ultra) gives the isogeny argument
over a common field of definition and compares the two
formulations of the question in \cite[B.67]{IIIBAOne,IIIBAOneCont}.

The reflection quotient in Proposition~\ref{prop:iiib-reflection}
comes from GPT-6 Astra \cite[A.62]{IIIBQuartic}. Its Prym
calculation and Example~\ref{ex:iiib-cubic-reflection} follow
\cite[B.40 and accompanying calculations]{IIIBAOne} and
\cite[B.40]{IIIBAOneCont}. GPT-6.3 Astra (OpenAI, Codex, Ultra)
gives the six abscissas for reproducing the last count.

Proposition~\ref{prop:iiib-uniform} and
Lemma~\ref{lem:iiib-fixed-fibre} follow GPT-6 Astra
\cite[B.37 and B.41--B.42]{IIIBAOne,IIIBAOneCont}.
Proposition~\ref{prop:iiib-kummer-fermat} combines its two
Hermitian curve arguments \cite[A.58]{IIIBQuartic} and
\cite[B.42]{IIIBAOne}. GPT-6.3 Astra compares the tame map
in \cite[Theorem~9.3]{IIIBKLW} and distinguishes control of
one quotient from control of the whole Jacobian.

The formulas of Proposition~\ref{prop:iiib-orbit-rank} and
the two covers in Example~\ref{ex:iiib-fermat-ranks} follow
GPT-6 Astra \cite[A.10 and A.C2.5--A.C2.6]{IIIB149Push} and
\cite[A.51, A.57, A.59--A.60]{IIIBQuartic}. GPT-6.3 Astra
compares the two ordinariness criteria, applying
Theorem~\ref{thm-theta-field} to Example~\ref{ex-theta-seven},
and gives the comparison with the Cartier calculations of
\cite{IIIBMSFermat,IIIBBGFermat}.

For the elliptic construction in
Section~\ref{sec:iiib-placement}, GPT-6 Astra
\cite[A.17--A.18]{IIIB149Push} gives the cross-ratio argument
and the deduction with two origins. Its later
\cite[B.35--B.36]{IIIBAOne,IIIBAOneCont} gives the simultaneous
construction and the order of the covering group for
hyperelliptic targets. GPT-6.3 Astra compares the two arguments
with \cite{IIIBBTUnram,IIIBBTCurves,ThetaPoonenMultiples}.

For the direct proofs by pairs of projections see GPT-6 Astra
\cite[A.15, A.19--A.21 and A.25]{IIIB149Push}.
Proposition~\ref{prop:iiib-low-quotient} follows Poonen
\cite[Theorem~1.7(1)--(3)]{IIIBPoonenLow} with the covering
group argument of GPT-6 Astra
\cite[B.38]{IIIBAOne,IIIBAOneCont}.

Proposition~\ref{prop:iiib-modular-pullback} follows
Poonen \cite[\S3.4]{IIIBPoonenLow} with the restriction on
the group order in \cite[p.~73]{IIIBAOne} and
\cite[p.~136]{IIIBAOneCont}. GPT-6.3 Astra (OpenAI, Codex,
Ultra) gives the specialization and genus calculations.
For the comparison over \(\overline{\mathbb Q}\) we use
Buonerba \cite[\S6]{IIIBBuonerba}. On p.~2 he credits
OpenAI's GPT-6.3 Astra with the constructions and proofs
proposed for Theorems~A and~B, work on applications, drafting
and computation, and describes his own review.

The individual constructions in
Proposition~\ref{prop:iiib-hesse} follow GPT-6 Astra
\cite[A.13--A.16]{IIIB149Push}. GPT-6.3 Astra (OpenAI,
Codex, Ultra) applies the index-four argument of
\cite[Proposition~5.3]{IIIBBuonerba} to give the exact degrees
also for the general torsion construction.

The cyclic inductions, character quotients and \(S_3\) example
in \S\ref{sec:iiib-fibre-quotients} are due to GPT-6 Astra
\cite[A.22--A.24 and A.26]{IIIB149Push}.

The orbifold argument and its applications are due to
GPT-6 Astra \cite[A.29l]{IIIB149Push} and
\cite[A.56]{IIIBQuartic}. GPT-6.3 Astra supplied the
count by conjugacy classes in the proof of
Proposition~\ref{prop:iiib-orbifold} to explain the
finite-subgroup step of Boggi and Zalesskii
\cite[Lemma~3.1]{IIIBOrbifold}.

Proposition~\ref{prop:iiib-triangle} and the nine examples
in Example~\ref{ex:iiib-triangle} follow GPT-6 Astra
\cite[A.29m]{IIIB149Push}. GPT-6.3 Astra checked the
projective groups, stabilizers and genera independently
by permutations.

For the semiabelian Kummer argument, the punctured
elliptic curve and the two covering tests in
\S\tref{sec-charp-covering}, see GPT-6 Astra
\cite[B1--B2 and B7--B9]{M149Flagged}
\cite[A.1--A.4]{IIIB149Push}. The interpretation of the
base of the cover is given at the start of that section.

The main arguments of Chapter~\tref{ch:charp} are joint work
of GPT-6 Astra (OpenAI, ChatGPT Pro mode) and Claude Opus~5.5
(Anthropic, effort max) \cite[pp.~1 and 22]{AICharp2026}.
GPT-6 Astra supplied the prime-to-characteristic case,
the recognition and orientation arguments, the estimate
in Theorem~\tref{thm-charp-count}, the cyclic-cover test
and the examples on towers. Claude Opus~5.5 supplied
the dichotomy, the passage to Jacobian-large sets and
the treatment of the second alternative. It also treated
sets containing the characteristic in the configuration
argument and supplied the direct transport proof in
the published paper. The same product of two conjugators
occurs in GPT-6 Astra's earlier
\cite[(A.90.6), pp.~107--108]{IIIBQuartic}. The argument
with a root of unity after Lemma~\tref{lem-charp-evaluation}
is from \cite[A.88, pp.~100--103]{IIIBQuartic}.

The five classes in Counterexample~\ref{ex:iiib-five-push}
and the obstruction to descent are due to GPT-6 Astra
\cite[A.28]{IIIB149Push}. The comparison of the two
versions of Mochizuki's proposition follows the same
system \cite[A.34]{IIIBAOne,IIIBAOneCont}.
GPT-6.3 Astra compared the presentations and verified
the five substitutions independently by matrices.
The classification in Theorem~\ref{thm:iiib-fiber-primes}
and the symplectic calculation are due to GPT-6 Astra
\cite[A.8--A.10]{IIIBAOne,IIIBAOneCont}. The all-prime
argument uses the same system's graph calculation
\cite[A.11]{IIIBLieApprox} as in Tome~III.A, Chapter~21.
For the comparison with Wakabayashi see
\cite[A.36--A.37]{IIIBAOne,IIIBAOneCont}. GPT-6.3 Astra
followed the distinction between the base curve and
its compactification made in the latter text.
Example~\tref{ex:iiib-finite-positive} and
Proposition~\tref{prop:iiib-finite-push} follow the finite
examples of GPT-6 Astra
\cite[A.6--A.7 and A.12]{IIIBAOne,IIIBAOneCont}.
The same model supplied the two calculations in different
Schreier bases. GPT-6.3 Astra gave the shorter computation
using chains on the cyclic orbit of the meridian.
The construction with a moving branch divisor and the
two arguments with integral monodromy in
\S\tref{sec:iiib-moving} are due to GPT-6 Astra
\cite[A.87, including (A.87.13)--(A.87.14)]{IIIBQuartic}.
GPT-6.3 Astra supplies the comparison of the hypotheses
in the two strong approximation theorems.
The comparison after
Proposition~\tref{prop-charp-compactification}, including
the proof with the two intersections of conjugates, is due
to GPT-6 Astra
\cite[(A.87.11)--(A.87.12) and (A.87.15)]{IIIBQuartic}.

The reflection and cancellation argument in
Section~\ref{sec:iiib-branch-pair} is due to GPT-6 Astra
\cite[A.27]{IIIB149Push}.

The divisor identity and the comparison of the inertia
characters in Section~\ref{sec:iiib-divisor-coset}
are due to GPT-6 Astra
\cite[A.29]{IIIB149Push}.

The genus-four obstruction and its persistence under
the translated cubic cover in
Section~\ref{sec:iiib-ordinary-cubic} are due to
GPT-6 Astra \cite[A.29a--A.29b]{IIIB149Push}.
Codex gives the reduction modulo two of the cyclotomic
test.

The field bound, the genus-four example and its two finite
calculations in Sections~\ref{sec:iiib-prym-field}
and~\ref{sec:iiib-prym-case} are due to GPT-6 Astra
\cite[A.29c--A.29d]{IIIB149Push}. The elimination of the
polynomial part and the explicit choice of minors in
the first calculation are by GPT-6.3 Astra.

The small-order obstruction, the use of automorphisms
with Frobenius and the examples over \(\F_{16}\) in
Section~\ref{sec:iiib-prym-twists} are due to GPT-6 Astra
\cite[A.29e--A.29f and accompanying calculations]{IIIB149Push}.
GPT-6.3 Astra gives the count of sixth roots in the residue ring.

The order-sixteen proof and its polynomial identities
in Section~\ref{sec:iiib-sixteen} are due to GPT-6 Astra
\cite[A.29g and accompanying verification]{IIIB149Push}.
GPT-6.3 Astra supplies the reproduction by quadratic remainders.

The deduction using all odd multiplication maps, the
two reflection quotients in characteristic two and the
branch decomposition in Sections~\ref{sec:iiib-oddpull}
and~\ref{sec:iiib-cubic-reflections} are due to GPT-6 Astra
\cite[A.29h and the supplementary note on odd multiplication]{IIIB149Push}.

The example of a quintic reflection, its normalized
point counts and the root-ratio test in
Section~\ref{sec:iiib-quintic-reflection} are due to
GPT-6 Astra \cite[A.29i]{IIIB149Push}. The comparison
with Howe and Zhu, the count by ordinates and the
shorter polynomial checks are by GPT-6.3 Astra.

The comparison of the two fixed algebras in
Proposition~\ref{prop:iiib-fixed-marking} combines
GPT-6 Astra \cite[A.41 and A.44]{IIIBQuartic}
and its application \cite[B.27]{IIIBAOne,IIIBAOneCont}.
GPT-6.3 Astra gave the joint account by doubling
on the cosets and compared both versions of the
obstruction for the same marking.

The four cases in Proposition~\ref{prop:iiib-cartier-arrows}
are due to GPT-6 Astra \cite[A.30]{IIIBQuartic}.
Its computations for that proposition compare
counts of covers on the small models. GPT-6.3 Astra
compared the individual scalars on those models
by evaluating a normalized function at rational points.

The two derivations of the rational criterion
in Chapter~\tref{ch:theta} are by Claude Fable~5.2
(Anthropic). The first, at effort high, also proposed
the pair estimate \cite[\S4.1]{IIIBFableIntake}.
The second, at effort max, proposed the group-ring
form and the argument with a single point in a coset
\cite[\S4.1 and T1]{IIIBFableMark}.
The precise bound and the genus-three example
come from GPT-6 Astra
\cite[A.11--A.12]{IIIBQuartic}. GPT-6.3 Astra
gives the verification by pole orders in
Example~\ref{ex:iiib-degree-two}.

The example over \(\F_4\) with five occupied
cosets of a quotient of order seven is from
the computations of GPT-6 Astra
\cite[accompanying A.10]{IIIBQuartic}. The
verification by the divisor of \(y\) in
Example~\ref{ex:iiib-singletons} is by GPT-6.3 Astra.

For the comparison on a single character, Claude
Fable~5.2 proposed the formula at one
\cite[\S4.1]{IIIBFableIntake}. GPT-6 Astra
\cite[A.20]{IIIBQuartic} gives the argument using
\emph{Fonctions \(L\) modulo \(\ell^n\) et modulo \(p\)}
and Katz's comparison. GPT-6.3 Astra specifies the
change from absolute to relative degrees in
Proposition~\ref{prop:iiib-one-character}.

The simultaneous count and the two arguments
for the degree-thirteen cover of \(y^2+y=x^5\)
come from GPT-6 Astra
\cite[A.10, A.34--A.35 and A.70]{IIIBQuartic}.
GPT-6.3 Astra combined them in
Proposition~\ref{prop:iiib-count-lines} and
Example~\ref{ex:iiib-scalar-thirteen}, using the
signed orbit argument for the geometric assertion
and giving the local values at both zeros.

The torsion criterion and the construction using
opposite residues in Sections~\ref{sec:iiib-paired-cartier}
and~\ref{sec:iiib-opposite} are due to GPT-6 Astra
\cite[A.29j--A.29k]{IIIB149Push}. The comparison with
Bouw's degeneration and the divisor calculation in
\eqref{eq:iiib-paired-order} are presented here by
GPT-6.3 Astra.

The observation on affine and proper filling in
Chapter~\tref{chap-c2-fermat-sections} follows GPT-6.3 Astra's
comparison in Tome~III.A, Chapter~19, with
\cite[E.25]{IIIBFermatTower}.

The criterion for cubic covers uses the character
calculation of GPT-6 Astra
\cite[A.25--A.26 and the geometric part of A.95]{IIIBQuartic}.
For the older count of \(A_4\)-covers in
Chapter~\tref{ch:theta}, \S\ref{sec-theta-rankone-small},
the attribution to Nakajima follows Speyer
\cite{IIIBSpeyerCubic}. GPT-6.3 Astra gives the
passage from the Prym ranks to this count.

The calculations with twists in Chapter~\tref{ch:theta}
are due to GPT-6 Astra
\cite[B.28--B.29]{IIIBAOne} and \cite[B.141 and B.145]{IIIBAOneCont}.
The series research editor distinguished the prime and prime-power
conditions and compared the two minima for the quartic over
\(\F_3\). GPT-6.3 Astra wrote out the comparison, checked
the character tables and computed the divisor counts and norms.
The distinction between the two uses of valued embeddings in
\citet[Exercise~2.7.9 and Theorem~2.7.11]{M149TemkinValuedFields}
is explained in Chapter~26 by GPT-6.3 Astra.

In Chapter~\tref{chap:manuscript149} the valuation arguments
of GPT-6 Astra \cite[D3--D7, E1--E3 and E6]{M149Flagged}
are compared with the same model's continuation
\cite[B.97--B.105 and B.124--B.125]{IIIBAOneCont}.
The extension to all fibre types and the calculations with
relation lattices are due to GPT-6 Astra in ChatGPT Pro mode.
GPT-6.3 Astra (OpenAI, Codex, Ultra) wrote the account of the
composite inertia map, the test on covers, the example with
nonzero inertia and the comparison for towers, including the
direct argument for cyclic subgroups.

The specified supersingular fibre and its pointed covers in
Sections~\tref{sec:iiib-one-fibre}, \tref{sec:iiib-191}
and~\tref{sec:iiib-isolation} follow the proofs and computations
of GPT-6 Astra \cite[A.80--A.82 and A.85--A.86]{IIIBQuartic}
\cite[B.19--B.27]{IIIBAOne}\cite[B.19--B.27]{IIIBAOneCont}.
GPT-6.3 Astra (OpenAI, Codex, Ultra) compared the two pairs
of elliptic maps, wrote the account here and made explicit the
degree restriction for isolation by two Lang covers.

The small-prime obstruction and the first fields
at degree seven in
Proposition~\ref{prop:iiib-seven-minimum}
follow GPT-6 Astra
\cite[A.17--A.19 and A.92]{IIIBQuartic}.
For the application to norm-compatible classes see
\cite[A.102]{IIIBQuartic}. GPT-6.3 Astra compared
the two sets of characters with those used for
the isolating covers and gives the changes of
coordinates after the proof.

The examples excluding finite lists in
Section~\tref{sec:iiib-lists} come from GPT-6 Astra
\cite[B.87 and B.89]{IIIBAOneCont}. GPT-6.3 Astra
(OpenAI, Codex, Ultra) wrote the common argument and
the comparison with Zhang's theorem on the generic curve.
The version for a prescribed geometric curve and
point and the question with no restriction to a
finite list follow GPT-6 Astra
\cite[A.6, A.13 and A.15--A.16]{IIIBQuartic}.

The two minima in Section~\tref{sec:iiib-two-minima}
combine the calculations of GPT-6 Astra
\cite[B.30--B.34]{IIIBAOne}\cite[B.80 and B.145]{IIIBAOneCont}.
The series research editor checked the calculation for all the
cubic covers. GPT-6.3 Astra (OpenAI, Codex), at Ultra, wrote
the proofs here, distinguished the two target lines in B.30
and supplied the argument with the three powers of the marked
automorphism giving six distinct classes.

The pointed quartic calculations in
Section~\tref{sec:iiib-pointed-four} are by GPT-6 Astra
\cite{IIIBQuartic,IIIBAOneCont}. The series research editor
identified the correspondence between the two enumerations and
compared the fields of the first characters with the tests over
the base fields. GPT-6.3 Astra (OpenAI, Codex), at Ultra,
wrote the exposition and checked the point counts and norms.

In Chapter~\tref{ch:theta} GPT-6 Astra supplied the mathematics
and original text of \cite{ThetaAI2026,IIIBThetaV3}.
Claude Opus~5.5 (Anthropic), effort max, checked the paper,
recomputed its finite examples and wrote the comparison before
Example~1.3 of \cite{IIIBThetaV3} in wording suggested by Rachel
Pries. GPT-6.3 Astra wrote the account of the smooth strata and the
prime-degree argument following the comparison by the series
literature editor (Codex, OpenAI GPT-6.3 Astra, Ultra). The descent
argument in Example~\tref{ex-theta-nori} follows GPT-6 Astra's
specialization of Pauly \cite{IIIBSA22,IIIBCaps,ThetaPauly}.

In Section~\tref{sec:m149-central} GPT-6.3 Astra gives the
fixed-curve lifting argument of GPT-6 Astra
\cite[D.23--D.24 and accompanying discussion]{IIIB149Push},
including the norm and ideal examples. The diagonal torsor and
the comparison of its two obstruction classes are due to
Borne, Emsalem and Stix \cite{IIIBBESv2}.

GPT-6.3 Astra wrote Section~\tref{sec-fermat-global} from the
work on finite descent cited there, \cite[\S8]{fer-OpenAI2026Padic}
and GPT-6 Astra's \cite[D.21--D.22]{IIIB149Push}.
Example~\tref{ex-tangents-density} is its exposition of D.20 of
the same manuscript. Claude Opus~5.5 (Anthropic), effort max,
read the earlier paper \cite{TangOriginal} on 30 November 2026,
compared the question with the transcription, and checked the
rational functions and the modular expansion. That reading
concerned the paper.

The finite comparison for even levels on
p.~\pageref{sec:iiib-even-class} follows GPT-6 Astra
\cite[E.18, E.20, E.25]{IIIBFermatTower} and the account in
Tome~III.A, Chapter~19, by GPT-6.3 Astra (OpenAI, Codex, Ultra).
GPT-6.3 Astra also spelled out the nonsplitting deduction from
the matrices of Proposition~\tref{prop-cubic-homology-action}.

The two obstruction calculations in Chapter~\tref{ch:fermat-stage2}
are by GPT-6 Astra. Claude Opus~5.5 (Anthropic), effort max,
wrote a separate calculation from the words in \cite{IIIBCubic}.
GPT-6 Astra adapted it to read the tables directly and used it for
the rank-eight calculation in \cite{IIIBCubicTower}. GPT-6.3 Astra
added the comparison on p.~\pageref{sec-iiib-cubic-ranks} and
included the seven rows of the second calculation in the
proof of Theorem~\tref{thm-alternative-cubic-seven}.

GPT-6.3 Astra also wrote the applications of the finiteness and rank
theorems of OpenAI \cite{IIIBSha,IIIBRank} to abelian sections
and to the finite tables of GPT-6 Astra \cite{murm-Selmer},
including the calculation with the two points at \(D=982213352\).
GPT-6.3 Astra also worked out the consequences of the later
elliptic leading coefficient formula \cite{IIIBStrongQ} for
those tables and the elliptic Fricke twists, and compared the
two cubic orbits at level \(71\) with the conjugation result
of \cite{IIIBArtin}. GPT-6.3 Astra applied the abelian
variety formula \cite{IIIBStrongAV} to the rank-four
Jacobians, the CM tables and the paired regulators of
Chapter~\tref{ch:ogg}. These deductions take the cited preprint
theorems as inputs.

In Chapter~\tref{ch:murmurations} the quartic trace identity
comes from the computations of Claude Fable~5.2 and the proof
by Claude Opus~5.5, both at effort max \cite{murm-WB}.
The treatment in \cite{IIIBCMTraces} is by GPT-6 Astra with
an opening, abstract and account of the method by Claude Fable~5.2.
Claude Opus~5.5 checked that manuscript. The account of the angular
variable follows the joint manuscript of GPT-6 Astra, Claude
Opus~5.5 and Claude Fable~5.2 \cite{IIIBCMProfiles}. Gemini~4 Neon
(Google, extra high effort) proofread it and supplied source credits.
GPT-6.3 Astra wrote the account here of the angular approximation,
the comparison of averaging conventions and the second calculation
of the trace sums.

In Chapter~\tref{ch:ogg}, GPT-6.3 Astra wrote the deduction of
the remaining two-primary orders, the dimension calculation at
seventeen and the proof of the Selmer test using the low-corank
theorem. The use of that theorem in the nonvanishing case and
the local comparison were suggested by Gemini~4 Carbon
(Google, high effort). The original trace corrections, tables
and calculations are by GPT-6 Astra.
The comparison of Example~\tref{ex-ogg-p71-jacobian-local}
with the marked curve on cote~57 is due to GPT-6.3 Astra
\cite{IIIBMarkedComparison,IIIBMarkedBook}.

In Chapter~\tref{ch:fermat-stage2}, GPT-6.3 Astra (OpenAI,
Codex, Ultra) wrote Section~\tref{sec-iiib-seven-ideals} from
the proof and the two sets of computations of GPT-6 Astra Pro
(OpenAI, ChatGPT Pro mode) \cite[\S15.8]{q31-FermatQuotientsAI2026}.
GPT-6.3 Astra adapted and checked those programs, expressed the
$592$ generators of the first calculation in the integral basis of
the second and verified the products, discriminant, ideals and
residue fields directly. The two tables in that section are
typeset from these integer coordinates.
For Section~\tref{sec-p3-cubic-arithmetic} GPT-6.3 Astra also
combined the two calculations of local injectivity by GPT-6 Astra
\cite{IIIBLocalFermat,IIIBPureFermat} and supplied the argument
identifying the Kummer character over each field.
The two-map argument and the separation on the cubic cover
are from \cite[\S\S4--5]{IIIBLocalFermat}. The proof by
valuations of Theorem~\tref{thm-relative-main} comes from
\cite[Theorem~H]{IIIBCubicTower}. GPT-6 Astra gave both
the argument by inertia and the degree-nine argument for
Proposition~\tref{prop-tripod-point-cusp} in
\cite[Chapter~28]{IIIBFermatDecember}. GPT-6.3 Astra
explained the lift of the decomposition group, the
unramifiedness argument using tangent lines and the
continuous induced cocycle. In
Section~\tref{sec-p3-cubic-arithmetic} GPT-6.3 Astra
also computed the translation sending \(Q_0\) to the origin
and supplied the finite-field and inverse-limit arguments.
For the proof from local generation through filling a cusp,
GPT-6.3 Astra follows GPT-6 Astra \cite[Sections~5--6]{IIIBPureFermat},
making explicit the normality assumption, the action of
inertia on tangential fibers and the choice of local parameter.
For the central induction and the two families in
\cite[Sections~6--7]{IIIBPureFermat}, GPT-6.3 Astra details the
initial conjugation and the example of an open normal subgroup,
and compares the fields and lifting hypotheses in Hoshi and in
Hoshi and Tsujimura.
The restriction on quotients in Proposition~\tref{prop-good-quotient}
is due to GPT-6 Astra Pro \cite[Proposition~17.3]{q31-FermatQuotientsAI2026}
and recurs in \cite[Proposition~5.6]{IIIBLocalFermat} and
\cite[Proposition~21.6]{IIIBCubicTower}. GPT-6.3 Astra wrote
the comparison of the two reductions and the explanation
using the norm on divisor classes.
GPT-6.3 Astra also made explicit the coefficient prime
in the local recognition argument of
Theorem~\tref{thm-sel-realization}, the two realizations
of the CM character in Proposition~\tref{prop-fermat-thirteen-thirteen-split-prime}
and the two types and normalizations in
Proposition~\tref{prop-fermat-nineteen-nineteen-rankone}.
In Proposition~\tref{prop-fermat-thirteen-rational-hilbert}
GPT-6.3 Astra deduced absolute irreducibility from (H.1)
of \cite{fer-MazurRubin2004} and compared the two changes
of field on p.~\pageref{sec:iiib-induction-hilbert} with
\cite{fer-LoefflerZerbes2025,IIIBStrongAV}.
GPT-6.3 Astra also computed the Euler factors in
Proposition~\tref{prop-fermat-thirteen-thirteenpartial} by the two
cubic twists and compared them with the Jacobi-sum calculation
by GPT-6 Astra in ChatGPT Pro mode.

In Chapter~\tref{ch:fermat-quotients} GPT-6.3 Astra (OpenAI,
Codex, Ultra) wrote Section~\tref{q31-sec:quintic} from
\cite[A.50--A.54]{IIIBSuccessorFive} and
\cite[\S\S8--10]{q31-FermatQuotientsAI2026} and revised the guide
to the quotients. The proofs and programs are due to GPT-6 Astra
in ChatGPT Pro mode. GPT-6.3 Astra recomputed the two bounds,
the finite-field counts and the differential and trace identities.
The same system wrote out the argument of Gross and Rohrlich for
$s=14$ and the application of Schmidt's local twist formula to
Nekov\'a\v r's choice of auxiliary field at five and seventeen.
It also explained the use of the two versions of Yuan, Zhang
and Zhang's height formula for the quintic.
Its account of the second density argument and of the real
radical over $\mathbb Q$ follows GPT-6 Astra
\cite[D.25--D.26]{IIIB149Push}.
The proofs on prescribed lifts and the two examples separating
the arithmetic conditions follow the same manuscript
\cite[D.27--D.29]{IIIB149Push}. GPT-6.3 Astra wrote this exposition
and adapted the arithmetic programs of GPT-6 Astra.
For the finite-ramification criterion in Chapter~8 at primes
at least five, and the example at thirteen in Chapter~16,
see GPT-6 Astra \cite[D.30 and discussion]{IIIB149Push}.
GPT-6.3 Astra wrote the account of the example and the
coefficient-field details. In Chapter~13 the unit criterion,
comparison with descent and full-level example follow GPT-6 Astra
\cite[D.31--D.32]{IIIB149Push}. GPT-6.3 Astra wrote the exposition
and the distinction between the scalar quotients at composite
levels. The programs for Chapters~13 and~16 are by GPT-6 Astra,
adapted by GPT-6.3 Astra.

For the original chapters GPT-6 Astra reported checks by deriving
statements again from their wording alone and by rerunning computations; that is a check by the same system and not
a review. The chapter introductions were written from the statements of the chapters, from their opening and closing
sections, and from the pages of Grothendieck's notes that they cite. Where an introduction says that a chapter
\emph{proves} a statement, this means that the chapter states it and gives a proof; their writer has not verified
those proofs, and vouches only for the finite facts listed in the next paragraph.
Chapter~\tref{ch:fermat-quotients} is the exception: there their writer read the proofs of
Sections~\tref{q31-sec:frey}, \tref{q31-sec:first-case} and~\tref{q31-sec:irregular} step by step and found no gap.
That is one reading by one system and not a review, and the results which those proofs quote from the literature
were not read again.

The following statements quoted in the introductions were recomputed for them: the count \(134215680\) of basic
commutators of weight \(32\) on two generators (Chapter~\tref{ch:integral-nilpotent-obstructions}); the twenty-one solutions of \(x+y=1\) in units of \(\mathbb Z[1/6]\), found again by a search over exponents up to forty in absolute value, with their \(j\)-invariants
(Proposition~\tref{prop-legendre-six-units}); the group orders in the two finite-field examples of
Chapter~\tref{ch:charp}; the numbers \(48925\) and \(48926\) of parameters of height at most \(200\)
(Chapters~\tref{ch:ser-selmer} and~\tref{ch:further-cubic-families}); the identity for the modular unit of
Proposition~\tref{prop-legendre-modular-unit}; the genera of \(X_0(p)\) and \(X_0(4\ell)\) quoted from
Chapters~\tref{ch:ogg} and~\tref{chap-c2-fermat-sections}; and, in Chapter~\tref{ch:fermat-quotients}, the genus of
\(X_0(36)\), the residues of \(4^{p-1}\) modulo \(p^2\) at \(p=37\), \(59\) and \(67\), the residues of the two
class-number factors, and the coefficients \(C_1\), \(C_2\) and \(C_3\).

Training data for individual passages cannot be identified
from the output of a language model. The mathematical debts of the
arguments can be traced in the literature. In this tome each statement, definition and
method that comes from the literature is credited to its authors at the place where it is used, as far as it could
be traced, and the tome claims as its own only what is added to them.

\chapter*{Glossary of the tome's own terms}
\addcontentsline{toc}{chapter}{Glossary of the tome's own terms}
\markboth{Glossary}{Glossary}

The words below are used in this tome in a sense of its own, or in a sense that differs from one chapter to
another. Standard terms of arithmetic geometry are not listed. Each entry says where the term is introduced.

\begin{description}
\readerterm{augmented cover} See \emph{old cover}.

\readerterm{boundary radicands} For an old cover \(T-c_i=a_iX_i^N\) and a new puncture \(c\): the numbers
\(D_i=(c-c_i)/a_i\), whose \(N\)-th roots are the coordinates of the points of the cover above \(c\)
(Chapter~\tref{ch:local-constancy-boundary}).

\readerterm{center} Of a local section: the point of the completed curve to which it belongs, the point \(t_v\)
for the section of a point and the cusp for a cuspidal section (Chapter~\tref{ch:selmer-sections}). Of a
valuation on a model: in the usual sense (Chapter~\tref{chap:manuscript149}).

\readerterm{class; depth} A section \emph{of class \(r\)}, or \emph{through depth \(r\)}, is a section of the
quotient of the fundamental group by the \((r+1)\)-st term of the lower central series of its geometric part
(Chapters~\tref{ch:kummer-finite-depth}, \tref{ch:integral-nilpotent-obstructions} and~\tref{ch:fermat-stage2}).

\readerterm{coefficient prime; physical prime} The coefficient prime is the prime \(\ell\) of the coefficients
\(\mathbb Z_\ell\) of a Tate module or of a pro-\(\ell\) quotient. The physical prime is the prime \(p\) of
\(\mathbb Q\) at which a section is localized. The two play different roles and may coincide
(Chapters~\tref{ch:selmer-sections} to~\tref{ch:residual-harmonic-detectors}).

\readerterm{common field; common character} Of a finite étale algebra over \(\mathbb Q\): the largest abelian
extension of \(\mathbb Q\) contained in every one of its residue fields. For a new puncture it is that of the
fibre of the old cover above the puncture. A common character is a character of its Galois group
(Definition~\tref{def-puncture-common-field}; Chapter~\tref{ch:local-constancy-boundary}).

\readerterm{compact} In Chapter~\tref{ch:fermat-stage2}, of a Selmer group or a Kummer class: with coefficients in a Tate module \(T_\ell\) or with completed groups of points
(Definition~\tref{def-ce-selmer}); of a Jacobian, a homology group or a quotient: belonging to the complete
curve and not to the affine curve. Elsewhere in its topological sense.

\readerterm{compact \(p\)-Selmer datum} In Chapter~\tref{ch:fermat-quotients}: a class in
\(H^1(\mathbb Q,T_pJ_p)\), where \(J_p\) is the Jacobian of the complete Fermat curve of exponent \(p\), together
with a point of the curve over each \(\mathbb Q_v\) whose Kummer class is the restriction of the class at \(v\)
(Definition~\tref{q31-def:irreg-data}).

\readerterm{completed class; power completion} The power completion of a field \(k\) is
\(\widehat{k^\times}=\varprojlim_n k^\times/k^{\times n}=H^1(G_k,\widehat{\mathbb Z}(1))\); its elements are
completed classes. For \(k=\mathbb Q\) a completed class is a sign and a family of valuations
\(v_q\in\widehat{\mathbb Z}\) (Proposition~\tref{inv:kummer-model}).

\readerterm{contact; contact label; contact height} At a prime \(q\) at which a rational parameter \(a\) or
\(1-a\) is not a unit, \(a\) is \(q\)-adically close to a cusp; the contact label is \(0\) if \(v_q(a)>0\),
\(1\) if \(v_q(1-a)>0\), and \(\infty\) otherwise. The contact height at \(2\) is
\(\max(|v_2(a)|,|v_2(1-a)|)\) (Theorem~\tref{thm-legendre-all-contact},
Proposition~\tref{prop-legendre-dyadic-range}).

\readerterm{content} Of a rational point of an elliptic curve: the largest \(n\) such that the point is \(n\)
times a point modulo torsion; a point is \emph{primitive} if its content is one
(Chapters~\tref{ch:quartic-marked-families} to~\tref{ch:further-cubic-families}). In
Chapter~\tref{ch:murmurations}, of a frequency \(\pm ak^3\) or \(\pm ak^4\): its part \(a\) free of cubes or of
fourth powers.

\readerterm{coordinate cusps} The points with \(XYZ=0\) of a Fermat curve; for odd exponent three of them are
rational (Chapter~\tref{ch:fermat-stage2}).

\readerterm{cuspidal section; packet} A cuspidal section is a section whose image lies in the decomposition
group of a rational cusp. The cuspidal sections at one cusp form its packet, a torsor under
\(\widehat{k^\times}\) (Chapters~\tref{ch:section-neighbourhoods}, \tref{chap-c2-fermat-sections}
and~\tref{ch:tangents-packet}).

\readerterm{cuspidally central quotient} On deleting a divisor
from \(V\), retain the largest quotient of the new fundamental
group over \(\pi_1(V)\) in which the kernel is abelian and
the geometric group of \(V\) acts trivially on it. The arithmetic
action can permute the punctures and acts on inertia by the
cyclotomic character
(\cite[Proposition~3.5]{IIIBBESv2},
Section~\tref{sec:m149-central}).

\readerterm{detector} A finite quotient of the geometric fundamental group, stable under the arithmetic group,
in which no section has prescribed abelian coordinates and prescribed local behaviour. The tome does not define
the word; it uses it for the quotients of Theorem~\tref{thm-sel-512} and of
Propositions~\tref{prop-puncture-four-puncture-detector} and~\tref{prop-puncture-large-detector}.

\readerterm{escaping} Used in Chapters~\tref{ch:higher-common-characters}
and~\tref{ch:residual-harmonic-detectors} of local values of a would-be new coordinate whose valuations are
those of no completed class (Theorem~\tref{thm-puncture-tripod-escaping}).

\readerterm{exceptional point} In Chapter~\tref{ch:charp}: a closed point of a curve over a finite field such
that, over some finite extension, a point above it has the same section as a different point. \(E_C\) is the
set of exceptional points and \(F_C\) the field generated by their residue fields.

\readerterm{finite test} A finite quotient \(\Delta/N\) of the geometric fundamental group, with \(N\) normal
in the arithmetic group \(\Pi\). A pair or a section \emph{passes} the test if \(\Pi/N\) has a section with
the given abelian coordinates and local behaviour (Chapters~\tref{ch:selmer-sections}
to~\tref{ch:integral-nilpotent-obstructions}).

\readerterm{finite-depth quantifier} The difference between two statements: for every depth there is a pair
with a section through that depth; there is a pair with sections through every depth
(Chapter~\tref{ch:kummer-finite-depth}).

\readerterm{first-case centre} In Chapter~\tref{ch:fermat-quotients}: a local point at \(p\) of the Fermat curve of
exponent \(p\) whose three coordinates, made primitive, are units. The name is that of the first case of Fermat's
theorem.

\readerterm{free index} Of a point of infinite order in a Mordell--Weil group of rank one: the index of the
subgroup it generates in the group modulo torsion; in higher rank, the index of the subgroup generated by given
points (Chapters~\tref{ch:ser-selmer} to~\tref{ch:further-cubic-families}).

\readerterm{fresh prime; protected prime; private support prime} In the inductive constructions of
Chapters~\tref{ch:ordinary-kummer-tests}, \tref{ch:integral-nilpotent-obstructions}
and~\tref{ch:higher-common-characters}: a fresh prime is one not used at earlier stages, chosen outside all
finite sets fixed so far; a protected prime is one at which a local point has been fixed for good, which later
stages must respect; a private support prime of a coordinate is a prime at which that coordinate has nonzero
valuation and all other coordinates have valuation zero.

\readerterm{gate} Used informally in Chapter~\tref{ch:fermat-stage2} for a finite condition that a class must
satisfy in order to lift to the next level.

\readerterm{geometric conjugacy} Conjugacy by an element of the geometric fundamental group. Sections are
considered up to it throughout.

\readerterm{germ of a section} A section given over some finite extension of the base field, two such being
identified when they become conjugate over a common finite extension
(Definition~\tref{def:i143-section-germ}).

\readerterm{harmonic} Refers to the set of punctures \(\{0,1,\tfrac12,\infty\}\), four points with cross-ratio
\(-1\), to the line minus these points, and to the map \(t=4T(1-T)\) from it to the line minus three points
(Proposition~\tref{prop-puncture-harmonic-fibres}). The \emph{cubic} set of punctures is
\(\{0,1,\tfrac23,-\tfrac13\}\) (Chapter~\tref{ch:local-constancy-boundary}).

\readerterm{height box} The set of rational parameters \(a/b\) in lowest terms with \(\max(|a|,b)\le200\)
(Chapters~\tref{ch:ser-selmer} and~\tref{ch:cubic-height-pairings} to~\tref{ch:further-cubic-families}).

\readerterm{integral} Of an ordinary localization at \(p\): the local point \(t_p\) and \(1-t_p\) are units
(Chapter~\tref{ch:selmer-sections}).

\readerterm{joint quotient} Also \emph{joined quotient}: the quotient
\(\Pi/(N\cap\overline{[\Delta,\Delta]})\), the fibre product of a finite quotient \(\Pi/N\) and the quotient
with abelian geometric part. A section of it carries full Kummer coordinates
(Chapters~\tref{ch:selmer-sections} to~\tref{ch:finite-isolation-recognition}
and~\tref{ch:elliptic-norms-boundary}).

\readerterm{Kummer coordinates} Of a section \(s\) of the line minus the points \(c_1,\dots,c_k\) and
\(\infty\): the classes in \(\widehat{\mathbb Q^\times}\) obtained by pushing \(s\) forward along the functions
\(T-c_i\). For the line minus three points, the pair \((A_s,B_s)\) of the functions \(t\) and \(1-t\).

\readerterm{Kummer-faithful} A field \(k\) of characteristic zero such that, for every finite extension \(k'\)
and every semi-abelian variety \(G\) over \(k'\), no nonzero point of \(G(k')\) is divisible by all integers
(Chapter~\tref{ch:reconstruction}).

\readerterm{large} A set \(\Sigma\) of primes is large for an abelian variety \(A\) over a finite field \(k\),
or \(A\)-large, if the representation of \(G_k\) on the Tate modules \(T_\ell A\), \(\ell\notin\Sigma\), is not
injective; this is a notion of Sa\"idi and Tamagawa. Every set with finite complement is large
(Chapter~\tref{ch:charp}).

\readerterm{Legendre representation} For a section \(s\) of the line minus three points: the pull-back
\(L_{s,\ell}=s^*T_\ell\) of the Tate module of the Legendre family, and
\(V_{s,\ell}=L_{s,\ell}\otimes\mathbb Q_\ell\) (Chapter~\tref{ch:selmer-sections}).

\readerterm{local witness} In Chapter~\tref{ch:fermat-stage2}, for a section of a quotient of the fundamental
group: a section of the full group over \(\mathbb Q_v\), coming from a point or a cusp, whose image is the
localization of the given section (Definitions~\tref{def-p3-selmer} and~\tref{def-local-selmer}).

\readerterm{Magnus quotient} The quotient of a free pro-\(\ell\) group on \(x,y\) defined by the truncated
expansion \(x\mapsto1+X\), \(y\mapsto1+Y\) in noncommuting variables, with coefficients modulo a given integer
(Chapter~\tref{ch:integral-nilpotent-obstructions}).

\readerterm{marked; marking} Of the Legendre family: with its ordered points of order two \((0,0)\) and
\((1,0)\). Of a family of elliptic curves: with a given section, the marked point. A marking of the line is a
finite set of rational punctures (Chapter~\tref{ch:selmer-sections}). In Chapter~\tref{ch:tangents-packet} a
marking of a family is the datum of the Galois group of the function field of the base.

\readerterm{multiplier} Of an isomorphism \(T_\ell E_a\simeq L_{s,\ell}\): the unit
\(\Delta_\ell\in\mathbb Z_\ell^\times\) by which it changes the Weil pairing
(Chapter~\tref{ch:selmer-sections}).

\readerterm{neighborhood} Of a section \(s\): a finite étale cover corresponding to an open subgroup that
contains the image of \(s\) (Lemma~\tref{lem:sec-neighbourhoods}).

\readerterm{old cover; old punctures; new puncture} An old cover is a Kummer cover \(T-c_i=a_iX_i^N\) of the
line minus the old punctures \(c_1,\dots,c_k\). A new puncture is a further rational point \(c\). The augmented
cover has the additional equation \(T-c=aY^N\) (Chapters~\tref{ch:ordinary-kummer-tests}
and~\tref{ch:local-constancy-boundary}).

\readerterm{ordered integral realization} For a Selmer section \(s\): isomorphisms
\(L_{s,\ell}\simeq T_\ell E_a\) for all \(\ell\), with one rational \(a\), the one at \(\ell=2\) respecting the
ordered points of order two (Chapter~\tref{ch:selmer-sections}). A \emph{rational realization} asks only for
\(V_{s,\ell}\simeq V_\ell(E)\).

\readerterm{ordinary} Of a local section or a localization: the section of a point of the curve over
\(\mathbb Q_p\), as opposed to a cuspidal one (Chapter~\tref{ch:selmer-sections}). An \emph{ordinary completed
pair} is a pair in \(\widehat{\mathbb Q^\times}\) that at every prime \(p\) is the pair of classes of some
\(x_p\) and \(1-x_p\) (Definition~\tref{def-nil-ordinary}); similarly for tuples. In Chapters~\tref{ch:theta}
and~\tref{ch:ogg} the word has its usual sense for abelian varieties in characteristic \(p\).

\readerterm{pinned morphism} A morphism of étale topoi over the topos of the base, given with the isomorphism
between the two structure morphisms, that sends closed points to closed points
(Chapter~\tref{ch:reconstruction}).

\readerterm{point section; point-theoretic; geometric} The section of a rational point; a section is
point-theoretic, or geometric, if it is one. In Chapter~\tref{ch:tangents-packet} a cuspidal section is called
geometric if it comes from a tangent vector.

\readerterm{predecessor} A section of the quotient of class \(w-1\) whose lifts to class \(w\) are in question
(Chapter~\tref{ch:integral-nilpotent-obstructions}).

\readerterm{primitive factor} In a cyclic \'etale cover of
degree \(n>1\) prime to the characteristic, the part of the Jacobian
corresponding to characters of exact order \(n\). For prime \(n\)
this is the Prym. For general \(n\) the Prym includes the factors
of every conductor \(d>1\) dividing \(n\), up to isogeny
(Proposition~\tref{prop-charp-primitive},
Section~\tref{sec-theta-manuscript-context},
\cite[\S1.3]{ThetaPopSaidi}).

\readerterm{\(\mathcal R(k)\)} The statement that morphisms of \(k\)-schemes of finite type with seminormal
source are the same as pinned morphisms of their étale topoi (Definition~\tref{def-recon-R}).

\readerterm{regular coordinate} At a cusp of the line minus three points: the class of the function, among
\(1-t\), \(t\) and \(t/(t-1)\), that is regular with value \(1\) at that cusp; it is trivial on the packet of
the cusp (Chapters~\tref{ch:selmer-sections} and~\tref{ch:finite-isolation-recognition}).

\readerterm{root coordinates} The coordinates \(X_i\) of a point of a Kummer cover \(T-c_i=a_iX_i^N\)
(Chapter~\tref{ch:ordinary-kummer-tests}).

\readerterm{selected primes} In Chapter~\tref{ch:murmurations}: the primes on the arithmetic lines or
directions for which the Frobenius trace of a twist is given by an explicit formula.

\readerterm{Selmer curve} Not defined in the tome. The title of Chapter~\tref{ch:ser-selmer} uses it for the
curves \(au^n+bv^n=w^n\), \(n=3,4\), that have points over every completion of \(\mathbb Q\); they represent
elements of Selmer groups of isogenies.

\readerterm{Selmer section} A section over a number field that at every finite place is the section of a local
point or lies in the packet of a local cusp, with the corresponding condition at the real places
(Definition~\tref{def-fermat-selmer}). For a quotient of the fundamental group,
Chapter~\tref{ch:fermat-stage2} says \emph{point-or-cusp Selmer section}.

\readerterm{slim; core-free} A profinite group is slim if every open subgroup has trivial center. A subgroup is
core-free if it contains no nontrivial normal subgroup of the ambient group
(Chapter~\tref{ch:reconstruction}).

\readerterm{stable kernel} In Chapter~\tref{ch:reconstruction}: a subgroup of \(\overline{\mathbb Q}^\times\)
that is the kernel of the Kummer map over every finite extension of the field considered.

\readerterm{support} Of a completed class: the set of primes at which its valuation is not zero.

\readerterm{tangential section; tangent parameter} A tangential section is the section of a packet defined by
a nonzero tangent vector at the cusp. After the choice of one of them the packet is identified with
\(\widehat{k^\times}\), and the tangent parameter of a section is its coordinate there; the tangential sections
are those with parameter in \(k^\times\) (Chapters~\tref{ch:section-neighbourhoods},
\tref{ch:local-constancy-boundary} and~\tref{ch:tangents-packet}).

\readerterm{tripod} The projective line minus \(0\), \(1\) and \(\infty\).

\readerterm{wild quotient} In Chapter~\tref{ch:fermat-quotients}: a quotient \(y^p=(-1)^cx^a(1-x)^b\) of the Fermat
curve of exponent \(p\), with \(a+b+c=0\), for which \(\gamma=a^ab^bc^c\) satisfies
\(\gamma^p\not\equiv\gamma\) modulo \(p^2\). The condition is McCallum's.
\end{description}

\mainmatter
\chapter{Sections and finite étale neighborhoods}
\label{ch:section-neighbourhoods}
\begin{readerhead}
\rhitem{The question.}
Conjecture~A of cote~149 \cite[cote~149, scan~56]{GrothCote149}: for a hyperbolic curve \(X\) over a field \(k\)
finitely generated over \(\mathbb Q\), every section of \(\pi_1(X)\to G_k\) is the section of a rational point or
lies in the packet of a rational cusp. The chapter states it from scans~53--58. At a cusp, the normalizer of inertia maps onto
the full Galois group. Its centralizer maps onto the cyclotomic kernel
(Theorem~\tref{cl-thm:cyclotomic} treats the converse problem
of fixed elements and Proposition~\tref{cl-prop:local-fixed}
gives its local counterpart for points and cusps). It also takes up three earlier notes: cote~143, scans~2--11, where a point gives a \emph{germ} of sections,
a section known only after a finite extension of the base field \cite{GrothCote143}; cote~138, scans~5 and~11--15,
where descent data appear as splittings over an open subgroup of the Galois group \cite{GrothCote138}; and
cote~144, scans~13--28, on the torsor of paths between two base points \cite{GrothCote144}.

\rhitem{What it proves.}
Sections up to conjugacy by the geometric fundamental group \(\Delta\) are the classes of \(H^1(G_k,\Delta)\)
(Proposition~\tref{prop:sec-cocycles}), and two sections are conjugate as soon as they are conjugate in every
finite quotient of \(\Delta\) (Lemma~\tref{lem:sec-conjugacy-detection}). The open subgroups of \(\pi_1(X)\) that
contain the image of a section \(s\) correspond to finite étale covers of \(X\), the \emph{neighborhoods} of \(s\)
(Lemma~\tref{lem:sec-neighbourhoods}); a rational point has section \(s\) exactly when it lifts to a rational
point of every neighborhood (Proposition~\tref{prop:sec-fixed-point-lifting}). Hence, when \(X(k)\) is finite,
\(s\) comes from a point if and only if every neighborhood has a rational point
(Theorem~\tref{thm:sec-finite-neighbourhood}), and the same holds for a projective curve over a local field of
characteristic zero (Theorem~\tref{thm:sec-local-neighbourhood}). With Faltings's theorem this reduces the
conjecture for proper curves over number fields to one statement: a curve of genus at least two without rational
points has no section (Corollary~\tref{cor:sec-tamagawa}). For an affine curve, the neighborhoods whose
completions have genus at least two are cofinal (Proposition~\tref{prop:sec-high-genus}); a compatible system of
rational points on the completed neighborhoods gives a point section or a cuspidal one
(Proposition~\tref{prop:sec-compactified-tower}); and the section of
\(\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\) defined by a tangent vector at \(0\) shows that the second
alternative cannot be left out (Proposition~\tref{prop:sec-cusp-witness}). From his pages come the definition of a
germ (Definition~\tref{def:i143-section-germ}), with the sections of \(\mathbb G_m\) at \(1\) and at \(2\), which
stay nonconjugate over every finite extension (Example~\tref{ex:i143-distinct-kummer-germs}); the quotient of a
path torsor by the geometric group (Proposition~\tref{prop:g14406-path-torsor-quotient}); and a counterexample to
an assertion on normal subgroups in cote~138, scan~11, with the statement that does hold
(Counterexample~\tref{ex:c4-centralizing-partial-section-not-normal},
Lemma~\tref{lem:c4-finite-kernel-normal-restriction}).

For a fixed proper hyperbolic target, the local section
theorem over the finite extensions of one \(p\)-adic field
suffices to prove that a homomorphism of infinite-index
image between the arithmetic groups of proper hyperbolic
curves factors through a section
(Proposition~\tref{prop:iiib-one-place}, on case IV(a)
of cote~140-2).

\rhitem{What it rests on.}
SGA~1 for the exact sequence and the sections of points \cite[Exp.~IX, Th\'eor\`eme~6.1 and
Corollaire~6.4]{SGA1}; Stix for the two kinds of sections \cite[\S1.3 and Proposition~8]{StixCuspidal2008};
Tamagawa for the criterion by neighborhoods and the passage to high genus \cite[\S2]{M149Tamagawa1997}; Faltings
\cite{Faltings1983}. For the Hom problem we use
\cite[Theorem~16.5 and remark]{M149MochizukiLocal},
\cite[Proposition~C]{ReconCS} and the local input of
Theorem~\tref{hyp-fermat-local}.

\rhitem{Scope.}
The proper number-field conclusion in \cite{IIIBConstantterm}
gives a point on every neighborhood carrying a lift.
The local argument alone cannot do this. The last section
explains the scope of Stix's theorem on
birationally adelic sections over totally real and imaginary quadratic fields \cite{StixBirational2015}, and
Bresciani's criterion by birational liftability over \(k(t)\) \cite{Bresciani2024}. The recovery of the field and
of the curve from the path torsors with their markings, which cote~144 asks for, is not attempted.
\end{readerhead}

\noindent\emph{Methods: Grothendieck's Galois categories and path torsors,
continuous non-abelian cohomology, finite descent, compactness of profinite
groups, Kummer theory, and Riemann--Hurwitz.}

A rational point supplies a section of the arithmetic fundamental group.
The converse asks which continuous sections arise in this way, with a
separate boundary alternative for an affine curve. We first specify the
information carried by a section germ, a path marking, and an identification
of constants. We then explain how finite étale neighborhoods test a
section. The arithmetic work is to find points on these covers; the
profinite argument makes the resulting tests compatible. Its compactness
does not supply a bound for the depth of a successful test.

\paragraph{Route through the argument.}
\begin{enumerate}
\item \emph{Keep the field of definition in the quantifier.}
A germ identifies sections after restriction to one common open Galois
subgroup. The Kummer sections of $1$ and $2$ remain distinct after every
finite extension: a valuation above $2$ obstructs sufficiently high roots.
This distinguishes a full section germ from its separately trivialized
finite quotients.
\item \emph{Separate marking from arithmetic lifting.}
A path is an isomorphism of fiber functors. Quotienting its torsor by a
geometric kernel records transport on the base, and eventually on constants.
The torsor calculation identifies exactly these fibers; a section of an
extension must additionally respect multiplication.
\item \emph{Detect conjugacy in finite geometric quotients.}
Sections relative to a fixed splitting are non-abelian cocycles
(Proposition~\ref{prop:sec-cocycles}). Compactness of the sets of possible
conjugators then turns compatibility in every finite geometric quotient
into one geometric conjugacy (Lemma~\ref{lem:sec-conjugacy-detection}).
\item \emph{Turn a fixed point into a neighborhood test.}
A rational point lifts precisely when its section fixes a coset of the
covering subgroup (Proposition~\ref{prop:sec-fixed-point-lifting}). A finite
rational-point set, or a compact proper local-point space, permits one point
to survive all neighborhoods (Theorems~\ref{thm:sec-finite-neighbourhood}
and~\ref{thm:sec-local-neighbourhood}).
\item \emph{Separate the finiteness input from the empty-point case.}
Kummer theory separates point sections. Faltings's finiteness theorem then
reduces the proper number-field section conjecture to the empty-point case
(Corollary~\ref{cor:sec-tamagawa}); it does not prove that case.
\item \emph{Retain the affine boundary.}
Characteristic abelian covers and Riemann--Hurwitz give cofinal
neighborhoods with high-genus compactifications
(Proposition~\ref{prop:sec-high-genus}). A compatible point in the
compactified tower can lie at a cusp, so the resulting section can be
cuspidal (Proposition~\ref{prop:sec-compactified-tower}). The explicit
control in Proposition~\ref{prop:sec-cusp-witness} shows why this alternative
is necessary.
\end{enumerate}

These constructions and their stated deductions are credited to the human
sources at their points of use. For the separate number-field result of
\cite{IIIBConstantterm} see p.~\pageref{par:iiib-gln}.

\section{The historical statement and its two types of sections}

Grothendieck's Montpellier manuscript,
cote~149, scan~56, gives Conjecture~A for a geometrically connected anabelian
curve over a field finitely generated over $\mathbb Q$. Its conclusion has
two alternatives: a rational point of the curve, or a section supported at a
rational boundary point. Scans~55--58 discuss the distinction of cusp packets,
the birational extension, and the normalization of a compactification in the
universal covering. In particular, scan~58 distinguishes that normalization
from an étale universal cover of the compactification. These distinctions
must be retained when moving between affine and proper curves
\cite[cote~149, scans~55--58]{GrothCote149}.

\paragraph{Which group splits at a cusp?}
Let $c$ be a $K$-rational cusp of a smooth geometrically connected
hyperbolic curve $U$ as above. Write $\Delta=\pi_1(U_{\bar K})$.
Choose a point $\tilde c$ above $c$ in the normalization of the
completion in the universal cover. Write $I$ for its stabilizer in
$\Delta$ and $D$ for its stabilizer in $\pi_1(U)$. Then
\[
 1\longrightarrow I\simeq\widehat{\mathbb Z}(1)
 \longrightarrow D=N_{\pi_1(U)}(I)\longrightarrow G_K
 \longrightarrow1.
\]
Indeed $\Delta$ is transitive on the lifts, so rationality of $c$
gives surjectivity. Conjugation takes the inertia of a lift to that
of its translate. Distinct lifts have disjoint inertia away from $1$
\cite[Proposition~16]{TangStix}, so any element normalizing $I$
fixes $\tilde c$.

In (2) on scan~54 Grothendieck calls the middle group the centralizer
\cite[cote~149, scans~53--56]{GrothCote149}.
The distinction matters here. In a parameter $t$ at $c$, a generator
at level $n$ multiplies $t^{1/n}$ by a primitive $n$th root of unity.
Conjugation by a lift of $\sigma$ raises that multiplier to
$\chi(\sigma)$, where $\chi$ is the cyclotomic character.
Thus the centralizer is the inverse image in $D$ of $\ker\chi$.
It is the normalizer that gives (2) over all of $G_K$.

A nonzero tangent at $c$ supplies a splitting. With the corresponding
choice of parameter one acts on coefficients and fixes a compatible
system of roots of the parameter. Changing the splitting gives an
$I$-valued cocycle. Modulo $I$-conjugation the splittings therefore
form a torsor under
\[
 H^1_{\rm cont}(G_K,\widehat{\mathbb Z}(1))
    \simeq\varprojlim_n K^\times/(K^\times)^n.
\]
Here finite Kummer theory passes to the limit over factorials since
the finite groups $\mu_{n!}(K)$ have stabilizing images at each level.
For the injection into section classes and the disjointness of
different packets, including type $(0,3)$, see
\cite[\S3.1, Proposition~8]{StixCuspidal2008},
\cite[Proposition~11, Lemma~14 and Theorem~17]{TangStix} and
Proposition~\ref{prop-tangents-packet}. The injectivity hypothesis
for proper curves of genus at least two over finite extensions in
Stix's theorem follows here from Jacobian Kummer theory
(Corollary~\ref{cor-m149-curve-point-injectivity}). Theorem~\ref{cl-thm:cyclotomic}
below will also separate the packets by their lifted fixed points.

The first separation assertion on scan~54 needs the exclusion of
type $(0,2)$ too. On the split twice-punctured line $\mathbb G_m$
both inertia groups are the entire geometric group, with opposite
choices of generator. Both decomposition groups are the whole
arithmetic group. Every point section thus belongs to both packets
\cite[Remark~18(3), p.~9]{TangStix}.
For this distinction and the reading of (2) see also
\cite[Statements C1--C4]{IIIBKernel} and
\cite[A.16--A.17]{IIIBPoints}.

\paragraph{The fundamental exact sequence.}
Let $k$ be a field of characteristic zero, let $\bar k$ be an algebraic
closure, and put $G_k=\operatorname{Gal}(\bar k/k)$. For a geometrically
connected smooth variety $X/k$ with geometric base point $\bar x$, write
\[
 \Delta_X=\pi_1(X_{\bar k},\bar x),\qquad
 \Pi_X=\pi_1(X,\bar x).
\]
The arithmetic fundamental exact sequence is
\begin{equation}\label{eq:sec-exact}
 1\longrightarrow\Delta_X\longrightarrow\Pi_X
   \xrightarrow{p_X}G_k\longrightarrow1.
\end{equation}
Its source is SGA~1, Exp.~IX, Th\'eor\`eme~6.1, pp.~195--196. The
construction of the splitting from a rational point is Corollaire~6.4,
p.~196 \cite{SGA1}. All sections and homomorphisms below are continuous.
Set
\[
 \operatorname{Sec}(X/k)=
 \{s:G_k\longrightarrow\Pi_X:p_Xs=\operatorname{id}_{G_k}\}/\Delta_X,
\]
where $\Delta_X$ acts by conjugation. A rational point $x\in X(k)$ gives a
class $[s_x]$. Choosing a geometric path from $x$ to the base point chooses a
representative, and changing the path conjugates it by $\Delta_X$. We write
$\kappa_X(x)=[s_x]$ and call a class in its image \emph{point-theoretic}.

A geometric base point suffices for \eqref{eq:sec-exact}
and for the outer action of \(G_k\) on \(\Delta_X\).
Indeed two lifts of a Galois element differ by an element
of \(\Delta_X\), so their conjugation actions differ by
an inner automorphism. For the semidirect product in
Schneps's introduction to the \emph{Long March}
\cite[p.~60, first display and ensuing discussion]{IIIBSchnepsLong}
one needs in addition a section. The distinction matters
even for punctured curves of genus zero. The open conic
in Corollary~\ref{cor-fermat-modular-even} has geometric
base points and no section.

\section{Descent germs, point sections, and boundary markings}
\label{sec:descent-germs}

Grothendieck begins with a geometric object and allows its symmetries to
move the constants. In cote~143, scans~2--5, a semilinear automorphism of a
connected curve $U/\overline{\mathbb Q}$ is paired with a lift to a chosen
universal profinite étale covering
\cite[cote~143, scans~2--5, equations~(6)--(11)]{GrothCote143}.
Here semilinear automorphisms preserve the displayed algebraic constants.
For this connected scheme, that preservation follows directly. Put
$B=\Gamma(U,\mathcal O_U)$. An absolute automorphism fixes $\mathbb Q$,
so the image of $a\in\overline{\mathbb Q}$ satisfies its separable minimal
polynomial $\prod_i(T-a_i)$. Evaluating the Lagrange polynomials
$\prod_{j\ne i}(T-a_j)/(a_i-a_j)$ at that image gives orthogonal idempotents
of $B$ summing to $1$. Connectedness makes exactly one equal to $1$;
the image is therefore one of the constant roots $a_i$. Applying the
inverse proves preservation of the field. The algebra is the
Chinese-remainder method for a separable polynomial; connectedness removes
nontrivial idempotents
\cite[Theorem~1.14, p.~20, and the decomposition preceding Theorem~1.18,
pp.~23--24]{MilneANT2020};
\cite[Lemmas~10.21.1--10.21.4]{C4StacksIdempotents}.
This argument concerns scheme
automorphisms, without an assertion about arbitrary automorphisms of a
fundamental group.

Use the convention $f^*a=\sigma^{-1}(a)$ for a $\sigma$-semilinear map,
so its Galois degree is a homomorphism under ordinary composition.
Let $\mathcal A$ be this group and $\mathcal E$ the group of pairs
consisting of an automorphism and a compatible lift. Pullback preserves
the finite étale Galois category, and its fiber functors are isomorphic;
hence every such automorphism has a lift. Two lifts differ by exactly one
deck transformation. These are the fiber-functor and covering-object
constructions of SGA~1
\cite[Exp.~V, Th\'eor\`eme~4.1, Proposition~5.6 and Corollaire~5.7]{SGA1}.
If $D_U$ is the group of ordinary deck automorphisms, the fiber-functor
convention gives $\Delta_U=D_U^{\mathrm{op}}$. We use inversion to identify
$\Delta_U$ with $D_U$ in the following inclusion, obtaining
\[
 1\longrightarrow\Delta_U\longrightarrow\mathcal E
   \longrightarrow\mathcal A\longrightarrow1.
\]
The lifts of one automorphism form a torsor under this kernel.
Put
\[
 \mathcal A_0=\operatorname{Aut}_{\overline{\mathbb Q}}(U),\qquad
 \Gamma_0=\operatorname{im}(\mathcal A\longrightarrow G_{\mathbb Q}).
\]
There is a second exact sequence
$1\to\mathcal A_0\to\mathcal A\to\Gamma_0\to1$. In particular,
$\mathcal E_0=\ker(\mathcal E\to\Gamma_0)$ fits into
\[
 1\longrightarrow\Delta_U\longrightarrow\mathcal E_0
   \longrightarrow\mathcal A_0\longrightarrow1.
\]
The kernel over $\Gamma_0$ includes lifts of geometric automorphisms;
it cannot in general be replaced by $\Delta_U$.

A chosen number-field model supplies the coherent homomorphism
$G_K\to\mathcal A$. Pulling back the lifting extension along that map,
with the same opposite-group conventions, gives the profinite arithmetic
sequence~\eqref{eq:sec-exact}
\cite[Exp.~IX, Th\'eor\`eme~6.1]{SGA1}.
For clarity about the covering objects, every finite geometric cover and
its finite presentation descend to a finite coefficient extension.
Composing with that finite extension gives a finite étale cover of the
number-field model. Reindexing through these covers identifies the
geometric pro-object with the arithmetic one; it does not declare every
individual geometric cover finite over $K$. The model makes $G_K$ a
subgroup of $\Gamma_0$, so $\Gamma_0$ is open. The whole semilinear
automorphism group need not itself be profinite without further hypotheses.
An algebraic marked point is rational over a finite extension and gives
the usual geometric conjugacy class of point sections there. Choosing a
geometric path fixes a representative; the full profinite path is not
asserted to descend to a finite coefficient field
\cite[cote~143, scans~3--5, equations~(6)--(11)]{GrothCote143}.

Descent data and effective descent are separate parts of this description.
The manuscript explicitly retains the effectiveness condition, with
quasi-projectivity as a sufficient geometric setting
\cite[cote~138, scan~5, \S1.3; cote~143, scan~2, margin to~(4)]{GrothCote138,GrothCote143}.
Individual isomorphisms to conjugates must first satisfy a coherent
semilinear cocycle. For a finite Galois extension $L/K$, such a datum on
a quasiprojective $L$-scheme is effective: the map
$\operatorname{Spec}L\to\operatorname{Spec}K$ is finite locally free and
surjective, so SGA~1's descent theorem applies
\cite[Exp.~VIII, Corollaire~7.7]{SGA1}.
An infinite Galois descent datum also requires the appropriate continuous
algebraic descent condition. Membership in $\Gamma_0$ alone supplies
neither a coherent datum nor its effective realization.

\begin{definition}[A germ of a section]
\leavevmode\clubpenalty=10000\relax\label{def:i143-section-germ}\ignorespaces
For a geometrically connected smooth variety $X/K$ over a number field,
fix an algebraic closure $\overline K$. Its section germs form the set
\[
 \operatorname{GermSec}(X/K)
   =\varinjlim_{\substack{K\subset L\subset\overline K\\{}[L:K]<\infty}}
      \operatorname{Sec}(X_L/L),
\]
with transition maps given by restriction. Thus two sections defined over
finite extensions represent the same germ precisely when, over some
common finite extension $M$, their restrictions to $G_M$ are conjugate by
one element of $\Delta_X$.
\end{definition}
\sourcecredit{Grothendieck's finite-descent and partial-splitting discussion motivates the section-germ distinction; the precise comparison uses \citet[cote~138, scan~5, \S1.3; cote~143, scan~2, margin to~(4)]{GrothCote138,GrothCote143}; \citet[Exp.~VIII, Corollaire~7.7]{SGA1}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}[Well-definedness]
Restriction preserves geometric conjugacy. Reflexivity and symmetry of
the stated equivalence are immediate; for transitivity take the compositum
of the two witnessing fields, restrict there, and multiply the conjugators.
Changing a representative of a section class only changes its witnessing
conjugator. Point sections are compatible with finite base extension by
functoriality, so the germ of a point does not depend on which finite field
was first chosen to define it.
\end{proof}

This is the restriction-and-conjugacy convention of cote~143, scans~4--5,
expressed for a fixed arithmetic model
\cite[cote~143, scans~4--5, equations~(9)--(11)]{GrothCote143}.
The common field $M$ is chosen for the whole section. Choosing a different
field for each finite quotient is a weaker condition.
The conjugacy group here is $\Delta_X$, for the fixed arithmetic model.
For example, allowing all geometric automorphisms of $\mathbb G_m$ would
identify the points $1$ and $2$ through $t\mapsto2t$. This larger quotient
would change the assertion; it is another reason to retain the distinction
between $\mathcal E_0$ and $\Delta_U$.

\begin{example}[Two distinct Kummer germs]
\leavevmode\clubpenalty=10000\relax\label{ex:i143-distinct-kummer-germs}\ignorespaces
The sections of $\mathbb G_{m,\mathbb Q}$ associated to $1$ and $2$ remain
geometrically nonconjugate after every finite extension of $\mathbb Q$.
For each fixed positive integer $n$, however, their images in the
$n$th-power Kummer quotient become conjugate over a finite extension.
\end{example}
\sourcecredit{Grothendieck's finite-extension comparison and the stated Kummer separation inputs are \citet[cote~138, scan~15, case~B]{GrothCote138}; \citet[Section~59.28, Lemma~59.28.1 and the following cohomology sequence]{M149StacksKummer}; \citet[Section~3, pp.~55--56, Example~3.26(c), and Theorem~3.34, pp.~59--60]{MilneANT2020}.} \begin{proof} The source's basic tower is the cover $z\mapsto z^n$ of $\mathbb G_m$
\cite[cote~138, scan~15, case~B]{GrothCote138}.
Its fiber above $2$ is the $\mu_n$-torsor $z^n=2$. With the section at $1$
as origin, the difference class is represented by
$\sigma\mapsto\sigma(\beta)/\beta$, where $\beta^n=2$.
This class vanishes over a field $L$ exactly when the torsor has an
$L$-point, equivalently $2\in(L^\times)^n$. This is the field
Kummer exact sequence
\cite[Section~59.28, Lemma~59.28.1 and the following cohomology sequence]{M149StacksKummer}.

Suppose the full sections became geometrically conjugate over a number
field $L$. Every Kummer quotient with finite geometric kernel would then
have zero difference class over this same $L$. We use the standard
discrete-valuation obstruction, as presented by Milne
\cite[Section~3, pp.~55--56, Example~3.26(c), and Theorem~3.34,
pp.~59--60]{MilneANT2020}. Choose a prime $\mathfrak p$ of $L$ above $2$,
and normalize $v_{\mathfrak p}$ to have value group $\mathbb Z$. Set
$e=v_{\mathfrak p}(2)>0$. If $2=b^n$ with $b\in L$, then
$e=n v_{\mathfrak p}(b)$, so $n$ divides $e$. Taking $n=e+1$ contradicts
this. Thus the two germs are distinct. For a fixed $n$, the finite extension
$L_n=\mathbb Q(2^{1/n})$ does trivialize that one torsor, which proves the
second assertion.
\end{proof}

\paragraph{A degree bound and a finite certificate.}
The same separation also follows from the classical Eisenstein criterion,
in the form of Milne's Proposition~1.16
\cite[pp.~12--13]{sel-MilneFT}.
For a number field $L$, put $d=[L:\mathbb Q]$ and $n=d+1$.
If $2=\beta^n$ in $L$, the Eisenstein polynomial $T^n-2$ gives
$[\mathbb Q(\beta):\mathbb Q]=n>d$, a contradiction. This second route
chooses the exponent from the field degree alone.

It supplies an actual finite quotient distinguishing the sections.
Set $L_n=L(\mu_n)$ and $C_n=\operatorname{Gal}(L_n/L)$. The connected
finite étale cover
\[
 \operatorname{Spec}L_n[u,u^{-1}]\longrightarrow\mathbb G_{m,L},
 \qquad t=u^n,
\]
is Galois of degree $n[L_n:L]$, with function-field Galois group
\[
 H_{L,n}=(\mathbb Z/n\mathbb Z)\rtimes C_n,\qquad
 (a,c)(b,e)=(a+\chi_n(c)b,ce).
\]
Indeed root multiplication $u\mapsto\zeta^a u$ and coefficient
automorphisms give exactly that many automorphisms; composition gives the
displayed law. Scheme deck transformations have the opposite convention
already specified above. The action on the $n$ roots of $t$ is a finite
permutation quotient of the arithmetic fundamental group. The image of
the section at $1$ has a common fixed root, namely $1$ in the fiber there.
The image at $2$ has no common fixed root, since such a root would belong
to $L$. Conjugacy preserves the existence of a common fixed point.
Thus this finite quotient certifies nonconjugacy over the given $L$.
The field $\mathbb Q(\sqrt2)$ nevertheless trivializes the quadratic
Kummer class; the degree rule uses a cubic quotient in that field.

The example makes the distinction of quantifiers explicit:
\[
 \text{for every }n\text{ there is }L_n
 \qquad\hbox{does not imply}\qquad
 \text{there is one }L\text{ for every }n.
\]
Grothendieck also records recovery of a point from its abelianized germ
when the curve embeds in an extension of an abelian variety by a torus
\cite[cote~143, scan~5, equation~(11)]{GrothCote143}.
Proposition~\ref{prop:sec-kummer-injectivity} below gives the precise
abelian-variety criterion needed in this chapter. The torus example above
spells out the finite-extension issue using a single valuation.

\paragraph{Finite descent and its normality qualification.}
For descent through a finite geometric automorphism group, the source
allows several splittings over a fixed field and says that they agree
after a sufficiently large finite extension
\cite[cote~138, scans~11--14]{GrothCote138}.
The elementary profinite reason is that two continuous sections with finite
kernel have an open equalizer after restricting to a common open domain.
Indeed their pointwise quotient takes values continuously in the finite
kernel; its inverse image of the identity is a neighborhood of the
identity and is the equalizer subgroup.

\begin{correction}[Normality of a section image over a fixed subgroup]
\leavevmode\clubpenalty=10000\relax\label{corr:source-g138-normality}\ignorespaces
At a fixed open subgroup, one must distinguish a section image that
centralizes the geometric kernel from an image normal in the full
extension. The equivalence suggested on scan~11 is too strong at that
level. The following finite model gives the precise limitation.
\end{correction}
\sourcecredit{Grothendieck's proposed normality equivalence \citet[cote~138, scan~11]{GrothCote138}; Counterexample~\ref{ex:c4-centralizing-partial-section-not-normal} gives the stated limitation.}

\begin{counterexample}[Centralizing a kernel need not make a section image normal]
\leavevmode\clubpenalty=10000\relax\label{ex:c4-centralizing-partial-section-not-normal}\ignorespaces
Let
\[
 E=D_8=\langle r,s\mid r^4=s^2=1,\ srs=r^{-1}\rangle,
 \qquad A=\langle r^2\rangle.
\]
The kernel $A$ is central and $E/A\simeq C_2\times C_2$.
The section of the subgroup $\langle\bar s\rangle\subset E/A$ sending
$\bar s$ to $s$ has image centralizing $A$, but that image is not normal
in $E$.
\end{counterexample}
\sourcecredit{The fixed-domain normality assertion in Grothendieck's descent discussion \citet[cote~138, scan~11]{GrothCote138}; the finite example supplies its stated qualification.}

\begin{proof}
Centrality of $A$ proves the centralizing assertion. The relation in $D_8$
gives $rsr^{-1}=r^2s$, which does not belong to $\{1,s\}$.
Thus conjugation by $r$ does not preserve the image.
\end{proof}

The germ-level construction survives this distinction in the following
precise form.

\begin{lemma}[Normal restriction with finite geometric kernel]
\leavevmode\clubpenalty=10000\relax\label{lem:c4-finite-kernel-normal-restriction}\ignorespaces
Let $1\to A\to E\xrightarrow{\rho}\Gamma\to1$ be an exact sequence of
profinite groups with $A$ finite. If a continuous partial section
$s:U\to E$ is defined on an open subgroup $U\subseteq\Gamma$, then there
is an open normal subgroup $V\subseteq\Gamma$, contained in $U$, for which
$s(V)$ is open normal in $E$. This image centralizes $A$. \end{lemma} \sourcecredit{The inputs are \citet[Chapter~4, Proposition~4.9 and Lemma~4.10, p.~61]{C4MilneGT2025}.} \begin{proof} We use the classical finite-index normal-core construction, as presented
through the coset action by Milne
\cite[Chapter~4, Proposition~4.9 and Lemma~4.10, p.~61]{C4MilneGT2025}.
Put $H=s(U)$. Compactness of $U$ makes $H$ closed, and
$\rho|_H:H\to U$ is a topological isomorphism with inverse $s$.
Also $H\cap A=\{1\}$ and $\rho^{-1}(U)=AH$, so
\[
 [E:H]=[\Gamma:U]\,|A|<\infty.
\]
A closed subgroup of finite index is open. Its normal core
$N=\bigcap_{e\in E}eHe^{-1}$ is an intersection of finitely many open
subgroups, hence open normal in $E$. Set $V=\rho(N)$. The isomorphism
$H\simeq U$ shows that $V$ is open and $s(V)=N$; surjectivity of $\rho$
shows that $V$ is normal in $\Gamma$. Finally
$[A,N]\subseteq A\cap N=\{1\}$, so $N$ centralizes $A$.
\end{proof}

Thus normality is obtained by a further restriction. Centralizing at the
original field does not replace that step.

\paragraph{Interior points and cusps carry different markings.}
The same manuscript assigns interior marks to partial splittings and
boundary marks to tame inertia
\cite[cote~143, scans~6--11, equations~(17)--(25)]{GrothCote143}.
For a smooth curve $U=\overline U\setminus D$ in characteristic zero,
a local parameter at a boundary point supplies a compatible Kummer tower.
The tame local inertia group is described by the Tate module
$\widehat{\mathbb Z}(1)=\varprojlim_n\mu_n$, with its cyclotomic action;
changing an access path conjugates its map into $\Delta_U$.
The source explicitly restricts the displayed boundary-point construction
to curves, and calls for local traits in higher dimension
\cite[cote~143, scans~8 and~11, margins to~(22) and~(6)]{GrothCote143}.
The local decomposition sequence and its splitting are used below at the
exact scope of Stix's Proposition~8
\cite[\S3.1, Proposition~8]{StixCuspidal2008}.
An inertia marking does not itself supply an interior rational point.
Different geometric origins can nevertheless give the same global section
class, as the following full comparison shows.

\begin{example}[A tangential and an interior origin with the same section]
\leavevmode\clubpenalty=10000\relax\label{ex:c4-tangent-point-coincidence}\ignorespaces
For a number field $k$, the tangential section of $\mathbb G_{m,k}$ at
$0$, with parameter $t$ and tangent value $1$, has the same geometric
conjugacy class as the point section at $1$. \end{example} \sourcecredit{The inputs are \citet[Exp.~XIII, Corollaire~2.12, pp.~290--292]{SGA1}.} \begin{proof} The tangential section fixes compatible roots $t^{1/n}$ and acts on their
coefficients; the point section fixes the root $1$ in each fiber $u^n=1$.
The identifications $\zeta t^{1/n}\mapsto\zeta$ are compatible with power
maps, root multiplication, and coefficient Galois actions.

To compare the full sections, use the presentation of the geometric
fundamental group in SGA~1, Expos\'e~XIII, Corollaire~2.12 and its
characteristic-zero proof. For $\mathbb P^1\setminus\{0,\infty\}$ there
are two inertia generators whose product is $1$, so the geometric group
is procyclic. The connected cyclic covers $u^n=t$ give a quotient of every
finite order; therefore this group is $\widehat{\mathbb Z}$, whose unique
open subgroup of index $n$ is $n\widehat{\mathbb Z}$. The power covers
are consequently cofinal geometrically
\cite[Exp.~XIII, Corollaire~2.12, pp.~290--292]{SGA1}.

Every arithmetic finite cover becomes a finite union of such covers after
algebraic closure. Their finitely many component isomorphisms descend to a
finite coefficient extension $K/k$. Taking a common multiple of their
degrees gives a dominating power cover over $K$; enlarge $K$ to be Galois
and contain the needed roots of unity. Thus the covers
$\operatorname{Spec}K[u,u^{-1}]\to\mathbb G_{m,k}$, $t=u^n$, are cofinal
for the arithmetic fiber functor. The compatible identifications above
therefore give one path comparing the full arithmetic fiber functors,
under which the two sections coincide. This proves equality of section
classes, beyond equality in any one finite quotient.
\end{proof}

The distinction needed for the hyperbolic affine curve below is proved
separately in Proposition~\ref{prop:sec-cusp-witness}. The local marking,
the induced global section class, and an interior rational point remain
different kinds of data; the example specifies when two origins have the
same image.

\section{Path markings, constants, and arithmetic sections}
\label{sec:arithmetic-path-markings}

A geometric marking identifies fiber functors; an arithmetic section is a
homomorphic splitting. Cote~144 places these constructions in the universal
curve and explicitly keeps the path torsor even when its image in a group
of outer automorphisms loses information
\cite[cote~144, scans~15--17, equations~(13)--(20)]{GrothCote144}.
We give the torsor calculation with its action conventions. Its inputs are
Grothendieck's existence of paths between fiber functors and the arithmetic
fundamental exact sequence
\cite[Exp.~V, Proposition~5.6, Corollaire~5.7 and the following groupoid
construction; Exp.~IX, Th\'eor\`eme~6.1]{SGA1}.

Let $X/k$ be geometrically connected and of finite type. For two geometric
points $\bar x,\bar y$, let $F_x,F_y$ be their fiber functors on finite
étale covers of $X$. Put
\[
 \Pi_x=\operatorname{Aut}(F_x),\qquad
 \Pi_y=\operatorname{Aut}(F_y),\qquad
 P_{y,x}=\operatorname{Isom}(F_x,F_y).
\]
Composition is read in its usual order: $g_1g_2=g_1\circ g_2$.
The actions are $h\cdot p=h\circ p$ on the left and
$p\cdot g=p\circ g$ on the right. Restriction to covers pulled back from
$\operatorname{Spec}k$ gives fiber functors $F_x^k,F_y^k$, groups
$G_x=\operatorname{Aut}(F_x^k)$ and $G_y=\operatorname{Aut}(F_y^k)$,
and the constants torsor
\[
 C_{y,x}=\operatorname{Isom}(F_x^k,F_y^k).
\]
Write $\rho_x:\Pi_x\to G_x$ and $\rho_y:\Pi_y\to G_y$ for the
surjective restriction homomorphisms, with kernels $\Delta_x,\Delta_y$.

\begin{proposition}[The quotient of a path torsor]
\leavevmode\clubpenalty=10000\relax\label{prop:g14406-path-torsor-quotient}\ignorespaces
Restriction is a continuous surjection $r:P_{y,x}\to C_{y,x}$ and induces
canonical homeomorphisms of profinite bitorsors
\[
 P_{y,x}/\Delta_x\ \xrightarrow{\sim}\ C_{y,x}
 \ \xleftarrow{\sim}\ \Delta_y\backslash P_{y,x}.
\]
For $c\in C_{y,x}$, the fiber $P_c=r^{-1}(c)$ is a
$(\Delta_y,\Delta_x)$-bitorsor. If $k_x^s,k_y^s$ are the separable closures
of $k$ inside the fields of the two geometric points, then
\[
 C_{y,x}\simeq\operatorname{Isom}_k(k_x^s,k_y^s).
\]
After these constants are identified by $c$, the geometric path torsor
over a common $k^s$ identifies canonically with $P_c$.
\end{proposition}

\begin{proof}
The Galois-category theorem makes both path sets nonempty. If $p,q$ are
paths, there are unique elements $g=p^{-1}q$ and $h=qp^{-1}$ with
$q=pg=hp$; this proves the bitorsor assertions and fixes the sides of the
actions. Their topology is the closed subspace of the product of the
finite sets of fiberwise bijections cut out by naturality. In particular,
they are compact Hausdorff spaces, and restriction is continuous.

Choose $p_0$ temporarily. Every $c\in C_{y,x}$ has the form
$r(p_0)\gamma$ for a unique $\gamma\in G_x$. Lift $\gamma$ through
$\rho_x$ to obtain $g\in\Pi_x$. Then $r(p_0g)=c$, proving surjectivity.
For $q=pg$, the equality $r(q)=r(p)$ is equivalent to $\rho_x(g)=1$.
The fibers are therefore precisely the right $\Delta_x$-orbits; the left
argument gives the $\Delta_y$-orbits. The resulting continuous bijections
from compact quotients to the Hausdorff torsor $C_{y,x}$ are
homeomorphisms. Restriction of compositions proves their equivariance.

For the constants assertion, the fiber of a finite étale $k$-algebra
$B$ is $\operatorname{Hom}_{k\text{-alg}}(B,k_x^s)$ or
$\operatorname{Hom}_{k\text{-alg}}(B,k_y^s)$. Postcomposition by a field
isomorphism gives a natural isomorphism of these functors. Conversely,
apply $c$ to the inclusion of each finite separable subextension
$E\subset k_x^s$. Naturality makes the resulting embeddings
$E\to k_y^s$ compatible as $E$ grows. They assemble into a field
homomorphism $k_x^s\to k_y^s$, whose inverse is obtained from $c^{-1}$.
Every map from $B$ factors through its finite separable image, so
naturality also shows that this field isomorphism recovers all of $c$.

Finally choose identifications of a common $k^s$ with $k_x^s,k_y^s$
which induce $c$. They lift both geometric points to $X_{k^s}$.
A geometric path restricts to an arithmetic path in $P_c$: after base
change, a constant finite étale cover is a disjoint union of named copies
of $X_{k^s}$, and naturality preserves each named copy. The resulting map
from geometric paths to $P_c$ is equivariant for the geometric groups,
identified with $\Delta_x,\Delta_y$ by the arithmetic exact sequence.
Both sides are nonempty bitorsors for these groups. An equivariant map
between them is bijective, and compactness makes it a homeomorphism.
\end{proof}

\paragraph{Transport and the choice of a rational point.}
A path $p$ gives $g\mapsto pgp^{-1}$ from $\Pi_x$ to $\Pi_y$.
Its restriction to constants is conjugation by $c=r(p)$, so it carries
$\Delta_x$ onto $\Delta_y$. Replacing $p$ by $pg_0$ changes the transport
by the inner automorphism of $g_0$ at the source. These formulas explain
both the based isomorphism and its outer class.

A rational point $a\in X(k)$ provides different data. Functoriality of
$\operatorname{Spec}k\xrightarrow a X\to\operatorname{Spec}k$
gives a continuous splitting $s_a:G_k\to\Pi_{\bar a}$
\cite[Exp.~IX, Corollaire~6.4]{SGA1}.
For a path $p:F_{\bar a}\to F_b$ with constants identification $c$, the
transported section is
\[
 s_{a,p}(\tau)
   =p\,s_a(c^{-1}\tau c)\,p^{-1}\qquad(\tau\in G_b).
\]
The adjustment by $c$ is necessary when the path moves the constants.
If $p'=pg$, set $\gamma=\rho_{\bar a}(g)$ and
$d=g s_a(\gamma)^{-1}\in\Delta_{\bar a}$. The homomorphism identity
for $s_a$ gives
\[
 g s_a(\gamma^{-1}\sigma\gamma)g^{-1}
   =d s_a(\sigma)d^{-1}.
\]
Consequently $s_{a,p'}$ and $s_{a,p}$ are conjugate by
$pdp^{-1}\in\Delta_b$. Thus the point gives a geometric conjugacy class
of sections, while a path chooses coordinates for that class.
A point of $C_{y,x}$ selects only the geometric path torsor $P_c$;
it does not select a point of that torsor or a multiplicative splitting.

\begin{example}[A constants quotient with no splitting]
\leavevmode\clubpenalty=10000\relax\label{ex:g14406-quotient-without-splitting}\ignorespaces
The regular torsor of $\mathbb Z/4\mathbb Z$, mapped to the regular torsor
of $\mathbb Z/2\mathbb Z$ by reduction modulo $2$, has two lifts of each
quotient point. Neither a quotient point nor one of its lifts supplies a
group section of the reduction map: that map has no group section.
\end{example}
\sourcecredit{The preceding source comparison uses \citet[Exp.~IX, Corollaire~6.4]{SGA1}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
Write the torsors as $P=\{p_0,p_1,p_2,p_3\}$ and
$C=\{c_0,c_1\}$, with translation actions and
$r(p_i)=c_{i\bmod2}$. The two fibers are
\[
 \{p_0,p_2\},\qquad\{p_1,p_3\},
\]
exactly the orbits of the kernel $\{0,2\}$. A group section would send
$0$ to $0$ and $1$ to either $1$ or $3$. Each choice violates
multiplicativity because its double is $2$, whereas the image of
$1+1=0$ must be $0$. There are nevertheless four sections as maps of sets,
of which two preserve the identity. Also, translation by $2$ preserves
$P\to C$ and has no fixed point in either fiber, so even a chosen quotient
point admits no lift selected invariantly by these torsor data.
\end{proof}

This is a finite model of the distinction between torsors and extension
splittings; no geometric realization of this particular extension is
needed. Replacing $\mathbb Z/4\mathbb Z$ by
$(\mathbb Z/2\mathbb Z)^2$ gives the same fiber cardinalities but two
sections $v\mapsto(0,v)$ and $v\mapsto(v,v)$ of the second projection.
Thus the torsor quotient does not determine existence, uniqueness, or a
choice of splitting.

\paragraph{The two quotients in the universal curve.}
In the hyperbolic universal-curve setting, use the moduli stack of smooth
marked curves so that the universal curve is part of the geometric data.
For this application we assume the two exact fundamental-group
sequences used in the manuscript. In consistent notation, let $\Pi$ be its geometric fiber group, $M$ its
arithmetic total group, $N$ its arithmetic moduli group, and $T$ its
geometric moduli group:
\[
 1\longrightarrow\Pi\longrightarrow M\longrightarrow N\longrightarrow1,
 \qquad
 1\longrightarrow T\longrightarrow N\longrightarrow G_{\mathbb Q}
 \longrightarrow1.
\]
These assumed universal-curve and constants interfaces supply the
geometric input to the following torsor calculation. Their geometric
realization and the injectivity of their separate representations in
peripheral outer automorphism groups require their own hypotheses; the
torsor argument does not establish those additional assertions
\cite[cote~144, scans~13--16 and~19--20]{GrothCote144}.

Fix a reference pointed geometric fiber and let $P_{X,x}$ be the torsor
of paths to a varying pointed fiber. It is a right $M$-torsor. The
restriction argument in the proposition applies to each of the two
surjective homomorphisms, giving
\[
 Q_X=P_{X,x}/\Pi,\qquad
 R_X=Q_X/T=P_{X,x}/\ker(M\to G_{\mathbb Q}).
\]
Here $Q_X$ is the moduli path torsor under $N$, and $R_X$ is the constants
torsor under $G_{\mathbb Q}$. The fiber kernel $\Pi$ and the geometric
moduli kernel $T$ remove different choices. If $k$ is algebraically closed
of characteristic zero and $\widetilde{\mathbb Q}$ is the algebraic
closure of $\mathbb Q$ in $k$, the constants identification above becomes
\[
 R_X\simeq
 \operatorname{Isom}_{\mathbb Q}(\overline{\mathbb Q},
                                  \widetilde{\mathbb Q})
 \simeq\operatorname{Emb}_{\mathbb Q}(\overline{\mathbb Q},k).
\]
Choosing a point of $R_X$ reduces $Q_X$ from $N$ to $T$ by taking the
fiber over that point. It gives the chosen embedding of constants, with a
remaining torsor of geometric markings
\cite[cote~144, scan~17, equations~(18)--(20)]{GrothCote144}.

Transport retains the entire tower: for example the geometric group at
the varying fiber is the contracted product
$P_{X,x}\times^M\Pi$, using the conjugation action of $M$ on $\Pi$.
The identification sends $[p,a]$ to $pap^{-1}$, and is well defined because
$[pg,a]=[p,gag^{-1}]$. Changing a path thus changes a based identification
by the corresponding inner action
\cite[cote~144, scan~20, equation~(4)]{GrothCote144}.
Passing further to the image in outer isomorphisms can lose the kernel of
$N\to\operatorname{Out}(\Pi)$; it does not recover the original
$N$-torsor when that kernel is nontrivial. This is the reason for retaining
the torsor itself on scan~16.

\paragraph{The reconstruction question.}
Over a field of definition $K$, pulling back an arithmetic extension along
$G_K\to G_{\mathbb Q}$ constructs a group of pairs with equal images in
the constants quotient. This construction is available before a rational
point is supplied. A pointed $K$-model then gives a homomorphic lift, by
the functorial splitting explained above
\cite[cote~144, scans~22--25, equations~(12)--(15')]{GrothCote144}.

Recovering the field and the curve from abstract enriched data is the
further recognition problem formulated there. The bare path torsor
already has many more automorphisms than a pointed hyperbolic curve,
as the source emphasizes on scan~21. An embedding into $\mathbb C$ adds a
discrete topological marking; its profinite closure records only the
restriction of that embedding to the algebraic constants (scan~18).
Scans~27--28 proceed to special discretization structures, assert a
transitivity statement with reference to an appendix, and record a
negative conclusion about injectivity of the embedding-to-discretization
map in positive transcendence degree. That conclusion uses the stated
transitivity assertion. The formal torsor identities above neither supply
that assertion nor solve the subsequent reconstruction problem
\cite[cote~144, scans~18,21,25--28]{GrothCote144}.

\subsection{Three lifts of complex conjugation}
\label{sec:iiib-real-crossings}

For \(U=\mathbb P^1_{\mathbb R}\smallsetminus\{0,1,\infty\}\),
which path gives a section at the real place? On scan~22 of
cote~145 Grothendieck finds three equally natural paths.
On scans~28--29 he identifies the three choices with the components
of \(U(\mathbb R)\). They give a useful test on every finite cover
\cite[scans~21--23, (15)--(17), and 28--29]{IIIBGroth145}.
Compare also the account of the three different symmetry groups
in \cite[\emph{Bitorsors and changing a frame}]{IIIBMarchEarly}.
Here the labels \(0,1,\infty\) are fixed individually.
We use the paths of cote~144, scans~63 and~65--66, (22), (24)--(25)
\cite{GrothCote144}. See also the notes on the three lifts and
the real locus \cite[145, notes 22--23 and 144, second part,
notes 1--5]{IIIBCartNotes}.

Write \(c\) for complex conjugation. Choose a point \(P\) of
the upper half-plane. Use pairs \((\gamma,g)\) with \(g=1,c\)
and a path up to homotopy \(\gamma:gP\to P\). On a cover with
real structure first apply \(g\) and then transport along \(\gamma\).
The product of two pairs is therefore
\((\gamma\circ g\delta,gh)\) for factors \((\gamma,g),(\delta,h)\).
Write \(\tau_i\) for the pair over \(c\) whose path crosses the
real interval opposite \(i\), with second half the reflected
reverse of the first. The paths in 140-3, scan~15, go the other
way, from \(P\) to \(cP\). Reflecting our paths gives those
directions. In particular \(\tau_i^2=1\).

\begin{center}
\begin{tabular}{cccc}
\toprule
Lift & Interval & Crossing & Signs of \(t,1-t\)\\
\midrule
\(\tau_0\) & \((1,\infty)\) & \(2\) & \(+,-\)\\
\(\tau_1\) & \((-\infty,0)\) & \(-1\) & \(-,+\)\\
\(\tau_\infty\) & \((0,1)\) & \(1/2\) & \(+,+\)\\
\bottomrule
\end{tabular}
\end{center}

Grothendieck's order of the positive circuits gives
\begin{equation}\label{eq:iiib-three-crossings}
 l_0=\tau_\infty\tau_1,\qquad
 l_1=\tau_0\tau_\infty,\qquad
 l_\infty=\tau_1\tau_0,\qquad l_\infty l_1l_0=1 .
\end{equation}
For instance \(l_0\) crosses down on the negative axis and up
between \(0\) and \(1\). For the last circuit use \(1/t\).
The first two freely generate the geometric path group. Indeed
the sphere cut along the real circle consists of two triangles
with vertices removed. Collapsing each to the three segments
from its center to its side midpoints gives a graph with two
vertices and three edges, after suppressing the midpoints.
One can first cut off small open corners and then collapse the
resulting strips along the sides, making the same contractions
on the common sides. Contract the edge crossing at \(1/2\) to
read off the two generators.

It follows that the group of pairs is
\(\langle\tau_0,\tau_1,\tau_\infty\mid\tau_i^2=1\rangle\).
Indeed the abstract group with this presentation is generated
by \(l_0,l_1,\tau_\infty\), with \(\tau_\infty\) inverting each
of \(l_0,l_1\). Substituting
\(\tau_1=\tau_\infty l_0,\ \tau_0=l_1\tau_\infty\)
gives just these conjugation relations and \(\tau_\infty^2=1\).
Thus the map to the pairs is an isomorphism on the even subgroup
and on the parity quotient. This gives (17) on 145/23 and
the presentation used on 140-3/129--130
\cite[scans~15 and~129--130]{IIIBGroth140C}.
It does not decide the separate fixed subgroup question in
(33) on scan~130.

\paragraph{Sections and fixed points on the fiber.}
The profinite completion of this group of pairs is
\(\pi_1(U,P)\). In fact a finite cover of \(U(\mathbb C)\)
algebraizes by the Riemann existence theorem. A lift of
conjugation of square one is precisely descent to \(\mathbb R\).
Apply full faithfulness to the map from the conjugate cover,
which is holomorphic since it is locally over the identity,
and use effective finite \'etale descent
\cite[Exp.~XII, Theorem~5.1 and Corollary~5.2, pp.~251--254,
and Exp.~VIII, Corollary~7.7]{SGA1}. On the fiber, such a lift
gives the action of \(\tau_\infty\) above. Conversely the action
gives the lift at \(P\) by undoing the transport. Extend by
transport on paths and their conjugates. The two conjugation
relations give independence of path, and the involution relation
gives the descent identity. The geometric kernel completes with
its full topology, since a finite-index subgroup of it still has
finite index in the group of pairs and contains a normal subgroup
of finite index there.

Transporting the point section from a crossing to \(P\) gives
exactly \(\tau_i\). Sliding the crossing within its interval
preserves the path class. Changing the path used for transport
conjugates the representative by the geometric group. The two
double covers obtained by taking square roots of \(t\) and
\(1-t\) distinguish the three classes even after completion.
Complex conjugation interchanges the roots just when the real
value is negative. To conclude that these are \emph{all} the
section classes we use the real section theorem
\cite[Corollary~3.13, pp.~142--143]{IIIBMochizuki2003}.
The discrete free product calculation alone would leave this
last assertion open.

For a finite \'etale cover \(V\to U\) defined over \(\mathbb R\),
the fixed points of \(\tau_i\) on the geometric fiber count the
components of \(V(\mathbb R)\) over the indicated interval.
Transport identifies them with real points over the crossing.
Each such point continues uniquely over the interval, which is
contractible. Thus none of the three involutions
has a fixed point if and only if \(V(\mathbb R)\) is empty. The same
emptiness test holds on the smooth completion. At a real point
a real local parameter gives a real arc, and removing finitely
many points cannot remove the whole arc. This proves the
criterion (25) of 144/66. It also explains why in
Corollary~\ref{cor-sel-fixed-pair-finite-tests} one can prescribe
the real component of a point throughout a tower of finite tests.

\paragraph{Which finite actions give the triangles?}
On 145/23 Grothendieck credits Malgoire for the weighted
cartographic group. For the historical reference see Voisin
and Malgoire \cite{IIIBVoisinMalgoire}. For the permutation
description see Jones \cite[\S\S2 and~5, pp.~46, 50--51]{IIIBJonesMaps}
and Jones and Pinto \cite[\S1, preprint p.~1]{IIIBJonesPinto}.
With \(2\) in place of \(\infty\), their three rotations are
the inverses of those in \eqref{eq:iiib-three-crossings}.
We follow the gluing argument in
\cite[\emph{Flags on a punctured surface}]{IIIBMarchEarly}
and \cite[\S8]{IIIBCartProofs}, using the two hemispheres of
\cite[scans~58--63]{GrothCote144}.

Start with a transitive set of \(d\) letters for the even subgroup.
Induce to the group of pairs. On the resulting \(2d\) letters each
\(\tau_i\) exchanges the two halves, so acts without fixed points.
Take one triangle with vertices \(0,1,\infty\) for each letter.
Glue the sides opposite \(i\) in pairs by \(\tau_i\), matching
the vertex labels. The link of a vertex is a circle. Its arcs
are the corners in one equivalence class, each end paired with
exactly one other end. This gives a connected closed surface
with the two halves oriented oppositely relative to their labels.
The map to the two hemispheres is a covering off the vertices.
At a vertex of type \(i\) one turn on the base acts by \(l_i\)
on the positive triangles. A cycle of length \(e\) therefore
gives \(2e\) corners and extends the cover by the local map
\(z\mapsto z^e\). If \(c_i\) counts the cycles on the original
\(d\) letters, the Euler characteristic is
\[
             (c_0+c_1+c_\infty)-3d+2d
              = c_0+c_1+c_\infty-d .
\]
For \(d=1\) one gets the two hemispheres themselves.
The \(d\)-sheeted complex covering just constructed has the
prescribed geometric monodromy. As an action of the \emph{whole}
group, the induced set instead describes the union of that cover
and its conjugate, with conjugation interchanging the summands.
It supplies no descent on the original \(d\) letters.

For ordinary maps the additional group relation is \(l_1^2=1\)
\cite[scans~52--53 and~58--61]{GrothCote144}. This makes
\(\tau_0\) commute with \(\tau_\infty\), giving
\((C_2\times C_2)*C_2\) with even subgroup
\(\mathbb Z*C_2\). The extra condition on scan~52 that \(l_1\)
act without fixed points excludes folded edges. Scan~58 admits
them. The further relation \(l_\infty^3=1\) in 140-2/506
\cite[\S36, scans~506--508]{IIIBGroth140B} leaves the even
quotient \(C_2*C_3\). These distinctions concern the actions
on flags. An equivalence on morphisms of maps would also have
to specify which geometric morphisms are allowed.

\paragraph{Where the central sign returns.}
The last two relations hold projectively in the modular example
of Tome~III.A, Chapter~15, \emph{The orientation of the order-three
loop}. See 140-3/18, 91--94 \cite{IIIBGroth140C}.
Grothendieck also gives an integral quotient. The second formula
sheet, dated 1982, explains the change from the 1981 sheet
\cite[scans~30--32, especially the end of~31, and~34]{GrothCote144}.
We follow the distinction made in
\cite[144, first part, notes 30.1--32.2, and third part,
note 42]{IIIBCartNotes} and the presentation arguments of
\cite[\S6 and the comparison of scan~134]{IIIBCartProofs}.

Put
\[
 S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 R=\begin{pmatrix}0&1\\-1&1\end{pmatrix}.
\]
In the order of the three rows of our interval table, send
\(\tau_i\) to the matrices
\[
 r_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 r_1=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\qquad
 r_\infty=\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\]
All three square to \(I\) and have determinant \(-1\).
The three products of \eqref{eq:iiib-three-crossings} go to
\begin{equation}\label{eq:iiib-integral-crossings}
  SR=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
  -S,\qquad R^{-1}.
\end{equation}
Thus \(l_1^2\) and \(l_\infty^3\) both go to \(-I\).
The even subgroup maps onto \(\mathrm{SL}_2(\mathbb Z)\).
Powers of \(SR\) add multiples of the second row to the first,
and \(S\) interchanges the rows with a sign. Apply the Euclidean
algorithm to the primitive first column, use \(-I\) to adjust
its sign and remove the remaining upper entry. Adjoining \(r_0\)
gives \(\mathrm{GL}_2(\mathbb Z)\). The even groups are subgroups
of the respective full groups in the square on scan~31.

For completeness the only further relations needed in the even
group are \(l_1^2=l_\infty^3\) and \(l_1^4=1\). Modulo their
common central square and cube the presentation gives \(C_2*C_3\).
To see that this maps faithfully into the projective group,
cyclically reduce a nonempty reduced word. Single letters have
nonidentity images. Otherwise cyclically permute to express the
image as a product of \(SR\) and \(SR^2\), up to sign. Conjugation
by \(\operatorname{diag}(1,-1)\) gives the two elementary shears
with entry \(+1\), one upper and one lower. Each strictly increases
the sum of the coordinates on positive vectors. Thus no such product
is scalar. The remaining central element has order two in the matrix
image. This proves the amalgam
\(C_4*_{C_2}C_6\), also described by the modular tree in
\cite[I, \S4.2(c), p.~52]{IIIBSerreTrees}.

Conjugation by \(\tau_0\) inverts \(l_1,l_\infty\), a free basis
of the even subgroup before taking these quotients. The relations
therefore extend by the involution \(r_0\), which inverts \(S,R\).
Equivalently the two dihedral groups of orders \(8\) and \(12\)
are amalgamated over \(\langle -I,r_0\rangle\), since the resulting
presentation identifies the two reflections and the central
half-turns and gives the same relations. The relation \(r_0^2=1\) is essential.
Compare 144/134 and the first presentation on 144/31, where it
is implicit. In \cite[\S2, (2.1), preprint p.~4]{IIIBJonesPinto}
the matrices \(X,Y,T\) become \(-S,R,-r_0\) upon conjugation
by \(\operatorname{diag}(1,-1)\). There they describe operations
on oriented hypermaps. Here we have a quotient by the displayed
relations on peripheral words.

Three changes of notation explain the signs.
\begin{itemize}
\item On 144/34, \(\sigma_\infty=S\), so the middle product is
\(-\sigma_\infty\), as in the margin. On 144/30--31,
\(\sigma_\infty=S^{-1}\), so it is \(\sigma_\infty\).
Replacing only the middle entry of
\eqref{eq:iiib-integral-crossings} by \(S\) would give product
\(-I\) in descending order. The \(\lambda_i\) on scan~31 were
called \(\ell'_i\) on scan~34. The older \(\lambda_i\) are
instead minus the squares of the three conjugates of \(SR\)
by \(I,R,R^2\).
\item The symbol \(\tau'\) for the inverting reflection on
144/134 corresponds to \(r_0\). On 144/160 the actions on the
two axes instead give \(\tau'=\operatorname{diag}(1,-1)\)
and \(S\tau'=r_0\). The subscripted matrices \(\tau_i\) on
the formula sheets also have their own meaning. For example
the relation on scan~34 gives
\[
 Rr_\infty R^{-1}=\begin{pmatrix}1&0\\2&-1\end{pmatrix}=\tau_0
\]
as displayed on scan~30. The matrix transcribed for \(\tau_0\)
on scan~34 has first column \((-1,-2)^{\mathsf t}\).
With that reading it equals \(\tau_0 r_\infty\) in the preceding
calculation and its square has lower left entry \(4\).
\item In the lifted presentation on 140-4/235--237
\cite[(27)--(34)]{GrothCote140-4}, the order of the last
two reflections in the expression for \(\widetilde\sigma\)
is \(\widetilde r_\infty\widetilde r_0\). Its projection
is \(S\). Write \(s=\widetilde\sigma,\ q=\widetilde\rho\).
The relation \(z=s^2=q^{-3}\) makes \(z\) central in the
even group. It has infinite order since \(s\mapsto3,\ q\mapsto-2\)
defines a homomorphism to \(\mathbb Z\). Killing \(z\) gives
the projective group, while killing \(z^2\) gives exactly the
integral presentation just proved. A reflection inverts both
generators and hence inverts \(z\). Thus the infinite kernel
over the integral group is generated by \(z^2\) and the action
on it is by determinant, as on 144/32.
\end{itemize}

Consequently an ordinary map test and a test through these
integral matrices retain different information about \(l_1\).
Already reduction modulo \(3\) distinguishes its square from
the identity. Both families
of tests kill \(l_1^4\). Sending \(l_1\) to a generator of
\(C_3\) and \(l_\infty\) to \(1\) gives a geometric quotient
in which that word survives. Taking the intersection of all
subgroups of the geometric group of index three gives an open
characteristic subgroup, since the group is finitely generated.
Thus even among the normal subgroups allowed in
Corollary~\ref{cor-sel-fixed-pair-finite-tests} these two
families together are not cofinal.

\section{The group-theoretic method}

We first work with an arbitrary exact sequence of profinite groups
\begin{equation}\label{eq:sec-general-extension}
 1\longrightarrow\Delta\longrightarrow\Pi\xrightarrow p G
 \longrightarrow1.
\end{equation}

\begin{proposition}[Sections and non-abelian cohomology]
\leavevmode\clubpenalty=10000\relax\label{prop:sec-cocycles}\ignorespaces
Fix a section $s_0$ of \eqref{eq:sec-general-extension}, and let
$G$ act on $\Delta$ by $g(d)=s_0(g)d s_0(g)^{-1}$. The formula
\[
 c_s(g)=s(g)s_0(g)^{-1}
\]
identifies sections with continuous $1$-cocycles, and identifies their
$\Delta$-conjugacy classes with $H^1_{\mathrm{cts}}(G,\Delta)$.
\end{proposition} \sourcecredit{The inputs are \citet[Appendix~A, Proposition~42, p.~21]{StixCuspidal2008}.} \begin{proof} The element $c_s(g)$ lies in $\Delta$ because both factors have the same
image in $G$. The homomorphism identity for $s$ gives
\[
 c_s(gh)=c_s(g)\,g(c_s(h)).
\]
Conversely this identity makes $g\mapsto c(g)s_0(g)$ a section; the two
constructions are inverse and preserve continuity. Conjugating $s$ by
$d\in\Delta$ replaces $c_s(g)$ by
$d c_s(g)g(d)^{-1}$, exactly the equivalence relation for non-abelian
$1$-cocycles. This is the construction of Stix
\cite[Appendix~A, Proposition~42, p.~21]{StixCuspidal2008}, with the
conjugating element inverted relative to his convention.
\end{proof}

\begin{proposition}[Functoriality and finite scalar extension]
\leavevmode\clubpenalty=10000\relax\label{prop:sec-functoriality}\ignorespaces
A $k$-morphism $f:X\to Y$ between geometrically connected smooth varieties
induces a well-defined map
$f_*:\operatorname{Sec}(X/k)\to\operatorname{Sec}(Y/k)$, and
$f_*\kappa_X(x)=\kappa_Y(f(x))$. For a finite extension $l/k$ inside
$\bar k$, restriction of a representative to $G_l$ defines the scalar
extension map on sections, using
$\pi_1(X_l)=p_X^{-1}(G_l)$.
\end{proposition} \sourcecredit{The inputs are \citet[Exp.~V, Th\'eor\`eme~4.1 and \S7]{SGA1}; \citet[\S1.1]{StixCuspidal2008}.} \begin{proof} After choosing geometric paths, $f$ induces a homomorphism
$\varphi:\Pi_X\to\Pi_Y$ over $G_k$ which sends $\Delta_X$ into
$\Delta_Y$. Thus $\varphi s$ is a section. If $s$ is replaced by a
$\Delta_X$-conjugate, the composite changes by a $\Delta_Y$-conjugate.
A different choice for $\varphi$ itself changes it by a
$\Delta_Y$-conjugate, so its map on classes is unchanged. Applied to the
composition $\operatorname{Spec}k\to X\to Y$, this proves the formula for
rational points. The finite étale cover $X_l\to X$ corresponds to
$p_X^{-1}(G_l)$ by the Galois-category equivalence
\cite[Exp.~V, Th\'eor\`eme~4.1 and \S7]{SGA1}. Restriction then gives the
last assertion. The convention for maps of extensions is stated explicitly
in Stix \cite[\S1.1]{StixCuspidal2008}.
\end{proof}

\paragraph{Which subgroup changes the field?}
\phantomsection\label{par:iiib-base-change53}
On scan~53 of \cite{GrothCote149}, the first paragraph
places \(\mathcal E'_K\) in \(\mathcal E_U\). We follow
the reading of the subscript in \cite{IIIBRead53}.
For the finite extension \(L/K\) in the parenthesis,
diagram~(1) in the margin gives two different subgroups.
The domain of a section is \(G_L\subset G_K=\mathcal E_K\).
Its target can be taken to be the open subgroup
\(p_U^{-1}(G_L)\subset\mathcal E_U\).
Indeed the image of a lift of the inclusion of \(G_L\)
is automatically in this inverse image. The section image
itself has index \(\lvert\Delta_U\rvert\) there, which
is infinite for a hyperbolic curve.

\begin{lemma}[Detection of geometric conjugacy]
\leavevmode\clubpenalty=10000\relax\label{lem:sec-conjugacy-detection}\ignorespaces
Let $s,t:G\to\Pi$ be sections. For each open normal subgroup
$N\triangleleft\Pi$, put $D_N=N\cap\Delta$. The sections $s$ and $t$
are $\Delta$-conjugate if and only if their images in $\Pi/D_N$ are
$\Delta/D_N$-conjugate for every $N$. If they are not conjugate, some
$N$ has the stronger property
\[
 d\,t(G)d^{-1}\not\subset D_Ns(G)\quad\hbox{for every }d\in\Delta.
\]
\end{lemma}

\begin{proof}
For each $N$ consider the set
\[
 C_N=\{d\in\Delta:
 d t(g)d^{-1}s(g)^{-1}\in D_N\text{ for every }g\in G\}.
\]
It is a closed subset of the compact group $\Delta$, since it is an
intersection of inverse images of the closed subgroup $D_N$ under
continuous maps. Quotient conjugacy says exactly that $C_N$ is nonempty.
For finitely many $N_i$, the subgroup $N=\bigcap_iN_i$ satisfies
$C_N\subseteq\bigcap_iC_{N_i}$. Thus the $C_N$ have the finite intersection
property. Compactness gives $d\in\bigcap_NC_N$. Since
$\bigcap_ND_N=\{1\}$, this $d$ conjugates $t$ to $s$. The converse is
immediate.

If the sections are not conjugate, the contrapositive produces $N$ with
$C_N=\varnothing$. In $\Pi/D_N$ the image of $s$ maps isomorphically to
$G$. Consequently, if $d t(G)d^{-1}$ were contained in $D_Ns(G)$, its
element over each $g$ would equal the image of $s(g)$, giving
$d\in C_N$. This proves the final assertion. Notice that
$\Pi/D_N$ generally remains infinite: it has finite geometric kernel and
quotient $G$. No finite generation of $G$ or $\Delta$ is used.
\end{proof}

\begin{lemma}[Cofinal neighborhoods]
\leavevmode\clubpenalty=10000\relax\label{lem:sec-neighbourhoods}\ignorespaces
For a section $s$, the subgroups
$H_N=D_Ns(G)$ are open subgroups of $\Pi$ containing $s(G)$, and
\[
 p(H_N)=G,\qquad H_N\cap\Delta=D_N,\qquad
 [\Pi:H_N]=[\Delta:D_N].
\]
They are cofinal among all open subgroups containing $s(G)$.
\end{lemma}

\begin{proof}
Normality of $D_N$ in $\Pi$ makes the displayed product a subgroup. It is
compact, as the image of $D_N\times G$, hence closed. Since
$\Pi=\Delta s(G)$, its cosets are parametrized by the finite set
$\Delta/D_N$; a closed subgroup of finite index is open. The identities
follow from $p\circ s=\operatorname{id}$. If $H$ is any open subgroup
containing $s(G)$, its core is an open normal subgroup $N\subseteq H$.
Then $D_Ns(G)\subseteq H$. This proves cofinality.
\end{proof}

The neighborhood construction is the one described by Stix
\cite[\S1.7]{StixCuspidal2008}. Its finite coset and normal-core step is
the standard method in Milne
\cite[Proposition~4.9 and Lemma~4.10, p.~61]{C4MilneGT2025};
the compact conjugator argument makes the finite-intersection condition
explicit.

\section{Rational points in neighborhoods}

A \emph{neighborhood of $s$} is a connected finite étale cover
$f_H:X_H\to X$ whose corresponding open subgroup $H\subseteq\Pi_X$
contains $s(G_k)$, with the resulting lifted section. This is the
definition of Stix \cite[\S1.7]{StixCuspidal2008} and
\cite[\S2.1.2]{StixBirational2015}. Such a cover is geometrically
connected: the equality $\Pi_X=\Delta_XH$, which follows from
$p_X(H)=G_k$, says that $\Delta_X$ acts transitively on the cosets
$\Pi_X/H$.

\begin{proposition}[Lifting one rational point]
\leavevmode\clubpenalty=10000\relax\label{prop:sec-fixed-point-lifting}\ignorespaces
Let $x\in X(k)$, choose a representative $t=s_x$, and let $H$ be a
neighborhood of $s$. There is a rational point of $X_H$ above $x$ if and
only if some $\Delta_X$-conjugate of $t(G_k)$ is contained in $H$.
In particular,
\[
 [s]=[s_x]
 \quad\Longleftrightarrow\quad
 x\in f_H(X_H(k))\text{ for every neighbourhood }H.
\]
\end{proposition} \sourcecredit{The inputs are \citet[\S2.1.2]{StixBirational2015}.} \begin{proof} The geometric fiber of $X_H$ above $x$ is the finite $G_k$-set
$\Pi_X/H$, with the action given by $t$. A rational point is a fixed
coset $aH$, equivalently $a^{-1}t(G_k)a\subseteq H$. Every coset has a
representative in $\Delta_X$: choose $h\in H$ with $p_X(h)=p_X(a)$,
then $ah^{-1}\in\Delta_X$. This proves the first assertion by
the Galois-category equivalence. If $[s]=[t]$, the condition holds for
every $H$. Conversely apply the condition to $H_N=D_Ns(G_k)$.
It gives conjugacy of $s$ and $t$ in every $\Pi_X/D_N$; now apply
Lemma~\ref{lem:sec-conjugacy-detection}. This spells out the pointwise
version of Stix's limit argument \cite[\S2.1.2]{StixBirational2015}.
\end{proof}

\begin{theorem}[Neighborhood criterion with finitely many rational points]
\leavevmode\clubpenalty=10000\relax\label{thm:sec-finite-neighbourhood}\ignorespaces
Suppose that $X(k)$ is finite. A section $s$ is point-theoretic if and
only if every neighborhood $X_H$ of $s$ has a $k$-rational point.
Equivalently, a non-point-theoretic section has a geometrically connected
finite étale neighborhood with no $k$-rational point. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~21]{Bresciani2024}.} \begin{proof} A point-theoretic section makes its point lift to every neighborhood,
by Proposition~\ref{prop:sec-fixed-point-lifting}. For the converse,
suppose $s$ is not point-theoretic. For each $x\in X(k)$,
Lemma~\ref{lem:sec-conjugacy-detection} gives $N_x$ for which no conjugate
of $s_x(G_k)$ is contained in $D_{N_x}s(G_k)$. Intersect the finitely
many $N_x$, and put $H=(\Delta_X\cap\bigcap_xN_x)s(G_k)$. If $X(k)$ is
empty, take $H=\Pi_X$. The cover $X_H$ is a neighborhood. A rational
point of $X_H$ would map to some $x\in X(k)$ and then to a rational
point in the neighborhood defined by $N_x$, contrary to its construction.
Thus $X_H(k)=\varnothing$.

This is the finite-set form of the neighborhood argument attributed to
Tamagawa. Bresciani states its stronger affine, compactified form in
\cite[Proposition~21]{Bresciani2024}, crediting Tamagawa's
Proposition~2.8(iv). The formulation with finite $X(k)$ above is the form needed for proper
curves in this chapter.
\end{proof}

The neighborhood strategy is credited to Nakamura and Tamagawa in
Stix's account \cite[\S2, pp.~9--10]{StixOWR2009}.
Tamagawa's original compactified-curve criterion is
\cite[Proposition~2.8(iv), p.~152, with proof on p.~154]{M149Tamagawa1997}.
The finite-point formulation above uses only the finite conjunction
visible in its proof, and therefore applies under its stated
finite-set hypothesis.

\begin{theorem}[Neighborhood criterion over a local field]
\leavevmode\clubpenalty=10000\relax\label{thm:sec-local-neighbourhood}\ignorespaces
Let $k$ be a local field of characteristic zero, and let $X/k$ be smooth,
projective and geometrically connected. A section $s$ is point-theoretic
if and only if all its finite étale neighborhoods have rational points. \end{theorem} \sourcecredit{The inputs are \citet[\S2.2.1, proof of Proposition~1]{StixBirational2015}.} \begin{proof} The forward implication was already proved. Suppose every neighborhood
has a rational point. For each $H$, its image
$E_H=f_H(X_H(k))$ is a nonempty closed subset of the compact Hausdorff
space $X(k)$. Indeed $X_H$ is projective, so $X_H(k)$ is compact, and
its image is compact and therefore closed. The intersection of any finite
set of $H$'s is another neighborhood; its image lies in all their images.
The sets $E_H$ consequently have the finite intersection property. Choose
$x\in\bigcap_HE_H$. Proposition~\ref{prop:sec-fixed-point-lifting}
gives $[s]=[s_x]$.

The compactness used here is that of projective rational-point spaces over
a local field. For a finite extension of $\mathbb Q_p$, projective space is
the continuous image of the compact set of vectors in
$\mathcal O_k^{n+1}$ with at least one unit coordinate; a closed projective
subscheme has a closed rational-point locus. The real and complex cases
use the unit sphere. The same compactness step appears in Stix
\cite[\S2.2.1, proof of Proposition~1]{StixBirational2015}.
\end{proof}

The projective compactness argument is also given by Lorscheid
\cite[Lemma~2.2 and the preceding sphere-projection argument,
pp.~345--346]{C4LorscheidCompact2007}.
Combined with the common-refinement argument, it supplies the
stated local criterion in every dimension.

For a proper hyperbolic curve one can replace all neighborhoods
in these two arguments by the sequence in
\citet[\S2.4 and Lemma~2.5, pp.~7--9]{IIIBSaidiTower}.
Take a decreasing sequence of characteristic open subgroups
$\Delta_i$ of $\Delta_X$ with trivial intersection. Such a sequence
exists by topological finite generation, by intersecting the open
subgroups of index at most $i$. Then $s(G_k)\Delta_i$ is open,
and these groups are cofinal among the open subgroups
containing $s(G_k)$. Indeed, if $H$ is one of the latter, then
$\Delta_i\cap(\Delta_X\setminus H)$ are nested compact sets
with empty intersection, so one of them is empty.

For an open hyperbolic curve over a finite extension $K$ of
$\mathbb Q_p$, defined over a number field $F\subset K$,
Mochizuki \cite[Lemma~3.1, pp.~13--14]{IIIBMochSections}
uses such a tower for a section whose image is contained in
no cuspidal decomposition group. The passage to a limit
uses the smooth \emph{compactifications} of the covers.
A compatible sequence above a cusp would place the image of
the section in its decomposition group. This is precisely where
the noncuspidal hypothesis excludes a boundary limit. In the
other direction, an interior point lifting at one stage can be
approximated there by a point algebraic over $F$, since the
\'etale map is locally open on $K$-points and one can approximate
in an \'etale coordinate on the curve over $F$. Thus the
algebraic point used in the test can depend on the stage.
Mochizuki uses this distinction to pass from algebraic closed
points to arbitrary closed points in the genus-zero case
\cite[Corollaries~2.8 and~3.2]{IIIBMochSections}.

\begin{example}[A necessary control for inverse limits]
\leavevmode\clubpenalty=10000\relax\label{ex:sec-noncompact}\label{ex:sec-noncompact:proof}\ignorespaces
An inverse system of nonempty sets need not have a point in its inverse
limit. With $A_n=\{n,n+1,n+2,\ldots\}$ and transition maps the inclusions
$A_{n+1}\hookrightarrow A_n$, every $A_n$ is nonempty but the inverse
limit is empty. A compatible tuple would have the same integer in every
coordinate and hence an integer at least $n$ for every $n$.
Thus stagewise existence alone does not justify a limit argument.
The finite-set and local-field theorems supply precisely the compactness
which is missing from this control example. \end{example} \sourcecredit{The inputs are \citet[p.~336]{C4WendlTopology2025}.} The inclusion-limit construction is the method of
Wendl's Proposition~43.7; the preceding discrete control is an elementary
variant of the interval calculation in his Example~43.10
\cite[p.~336]{C4WendlTopology2025}.
The compactness assertion at the start of that example requires the
finite-intersection property. Indeed the compact subsets
$\{1,2\}$, $\{2,3\}$ and $\{1,3\}$ of a three-point discrete space have
nonempty pairwise intersections and empty total intersection.
In the conjugacy and neighborhood arguments above, a common refinement
supplies the finite-intersection property, so this qualification leaves
their conclusions unchanged.

\section{Kummer injectivity and the weak section conjecture}

\begin{proposition}[Kummer injectivity]
\leavevmode\clubpenalty=10000\relax\label{prop:sec-kummer-injectivity}\ignorespaces
Let $A/k$ be an abelian variety with
$\bigcap_{n\geq1}nA(k)=\{0\}$. If a morphism $i:X\to A$ is injective
on $k$-rational points, then $\kappa_X$ is injective.
\end{proposition} \sourcecredit{The inputs are \citet[Appendix~B, Proposition~44 and Theorem~45, pp.~22--23]{StixCuspidal2008}.} \begin{proof} Suppose $[s_x]=[s_y]$. Functoriality gives equality of the sections
associated to $i(x)$ and $i(y)$. For every $n$, the finite étale
cover $[n]:A\to A$ identifies their difference with the Kummer class of
$i(x)-i(y)$ in $H^1(k,A[n])$. To see this explicitly, choose
$b\in A(\bar k)$ with $nb=i(x)-i(y)$. The difference cocycle on the
fiber of $[n]$ is $g\mapsto g(b)-b$. Its class is zero precisely when
there is $T\in A[n](\bar k)$ for which
$g(b)-b=g(T)-T$ for every $g$; this says $b-T\in A(k)$.
Thus equality of sections gives $i(x)-i(y)\in nA(k)$ for every $n$.
The intersection assumption and then injectivity of $i$ give $x=y$.

This is Stix's Kummer proof
\cite[Appendix~B, Proposition~44 and Theorem~45, pp.~22--23]{StixCuspidal2008}.
We have stated only the point-separation hypothesis on $i$ used in that
argument. For a finitely generated abelian group the intersection of its
subgroups of $n$-multiples is zero: divisibility by every $n$ kills the
free coordinates, and divisibility by a multiple of the torsion exponent
then kills the remaining torsion. Mordell--Weil gives this condition over
number fields, as recorded in Stix's Remark~46.
\end{proof}

\begin{corollary}[Tamagawa reduction, with its finiteness input]
\leavevmode\clubpenalty=10000\relax\label{cor:sec-tamagawa}\ignorespaces
Let $k$ be a number field. The assertion that every smooth, projective,
geometrically connected curve $X/k$ of genus at least two with $X(k)$ empty
has no section implies the section conjecture for all such curves over
$k$. Conversely, the section conjecture implies that assertion.
\end{corollary} \sourcecredit{The inputs are \citet[\S2, p.~10]{StixOWR2009}; \citet{Faltings1983}.} \begin{proof} We use Faltings's finiteness theorem for rational points on the stated
curves, in the neighborhood formulation of Stix
\cite[\S2, p.~10]{StixOWR2009}; the original theorem is
\cite{Faltings1983}. Let $s$ be a section
of one such $X$. Every neighborhood $Y\to X$ is smooth, projective and
geometrically connected, and Riemann--Hurwitz gives
$2g(Y)-2=\deg(Y/X)(2g(X)-2)>0$. Its lifted section and the asserted
empty-point case give $Y(k)\ne\varnothing$. Since $X(k)$ is finite,
Theorem~\ref{thm:sec-finite-neighbourhood} proves that $s$ is
point-theoretic.

Injectivity is also classical. If $X(k)$ is nonempty, choose $b\in X(k)$
and the map $X\to\operatorname{Jac}(X)$ sending $x$ to $[x-b]$.
It separates rational points: a principal divisor $x-y$ for distinct
points would give a degree-one map $X\to\mathbb P^1$, contradicting
$g(X)\geq2$. Mordell--Weil and
Proposition~\ref{prop:sec-kummer-injectivity} now give injectivity.
For empty $X(k)$ it is automatic. The reverse implication of the
corollary follows directly from surjectivity in the section conjecture.
\end{proof}

Faltings's finiteness theorem alone cannot identify an arbitrary section with
one on a finite list. The reduction tests all its neighborhoods,
with no uniform depth bound. Independently, the inverse of the
point map in \cite{IIIBConstantterm} gives a rational point
from a section, so in particular rules out a section in the
empty-point case. See p.~\pageref{par:iiib-gln}.

One can use the finite list in a different way. Suppose it
is nonempty and that at each place in a set of finite places
of density one, the restriction of $s$ is geometrically
conjugate to that of a point section on the list. The point
may depend on the place. Porowski's finite covering property
\cite[Theorems~1.1, 1.2 and 6.5]{IIIBLocalConjugacy} gives
a single member of the list conjugate to $s$ globally. This
uses conjugacy of the actual local sections. Porowski passes
from the geometrically prosolvable quotient to the full group by
applying the prosolvable assertion on open subgroups, where a
conjugacy class can split into several classes.

The restriction to covers carrying a lift of $s$ is essential.
For any prime $\ell$, Bresciani
\cite[Theorem~2 and \S5]{IIIBIndexOne} constructs, after a finite
extension $K/k$, a geometrically connected \'etale
$(\mathbb Z/\ell)^2$-cover of $X_K$ having no section of its
fundamental exact sequence. The cover is a twist by a torsor
whose class does not lift to
$\mathbb Z/\ell^2\rtimes\mathbb Z/\ell$, with action by
$1+\ell$. A section would give a point of the gerbe of liftings
\cite[Proposition~5]{IIIBIndexOne}. Thus this cover cannot be
a neighborhood of any section over $K$. The separate index-one
construction in Theorem~1 there assumes a faithful action of a
noncyclic finite $p$-group for odd $p$ and allows a finitely
generated field extension.

\section{Passing to high genus inside a section tower}

The high-genus refinement is a result of Tamagawa:
\cite[Lemma~1.10, p.~145, and the high-genus neighbourhood argument
in the proof of Proposition~2.8(iv), p.~154]{M149Tamagawa1997}.
He specifies abelian or meta-abelian covers as the method.
The proof below makes that method explicit, including the two-step
construction for a once-punctured genus-one curve. Applying the
refinement inside any starting neighborhood gives cofinality.

\begin{proposition}[Cofinality of high-genus compactifications]
\leavevmode\clubpenalty=10000\relax\label{prop:sec-high-genus}\ignorespaces
Let $U/k$ be a smooth geometrically connected hyperbolic curve in
characteristic zero, and let $s$ be a section. Among its finite étale
neighborhoods, those whose smooth projective compactification has genus
at least two are cofinal.
\end{proposition} \sourcecredit{The inputs are \citet{SGA1}; \citet[Tag~0C1B, \S53.12]{StacksRH}; \citet[\S3.2, equation~(3.1) and Lemma~9]{StixCuspidal2008}.} \begin{proof} Start with any neighborhood $V$ and its lifted section. Write $(g,r)$
for the genus of its geometric compactification and the number of its
geometric boundary points; then $2g-2+r>0$. If $g\geq2$ there is nothing
to do. The group presentation in SGA~1, Exp.~XIII,
Corollaire~2.12, pp.~290--292 \cite{SGA1}, gives, when $r>0$,
\[
 \Delta_V^{\mathrm{ab}}/m\Delta_V^{\mathrm{ab}}
   \simeq(\mathbb Z/m\mathbb Z)^{2g+r-1}.
\]
The inertia generators satisfy the single abelian relation that their
sum is zero. For $r\geq2$, each inertia generator therefore has order
$m$ in this quotient. Its kernel is characteristic in $\Delta_V$;
the lifted section consequently descends this geometric cover to a
neighborhood over $k$ as in Lemma~\ref{lem:sec-neighbourhoods}.
The geometric degree is $d=m^{2g+r-1}$, and the ramification index at
each of the $r$ punctures is exactly $m$. Riemann--Hurwitz on the
compactifications gives
\begin{equation}\label{eq:sec-high-genus-formula}
 2g'-2=d\left(2g-2+r\left(1-\frac1m\right)\right).
\end{equation}
Here ramification is tame because the characteristic is zero; the exact
formula is the one in \cite[Tag~0C1B, \S53.12]{StacksRH}.

If $g=0$, hyperbolicity gives $r\geq3$. Choose $m=4$; the right hand
side of \eqref{eq:sec-high-genus-formula} is positive. If $g=1$ and
$r\geq2$, the same choice works. The remaining case is $(g,r)=(1,1)$.
First take the abelian quotient modulo $2$. Its degree is four and its
inertia is trivial, because the only inertia generator is zero in the
abelianization. The compactification of this cover is an unramified
degree-four cover of a genus-one curve, hence again has genus one, and
the original puncture has four geometric inverse images. We are now in
case $(1,4)$ and may take the second abelian cover modulo $4$.
This constructs a high-genus refinement of every starting neighborhood.

The argument makes explicit the use of inertia in Stix's universal
ramification method \cite[\S3.2, equation~(3.1) and Lemma~9]{StixCuspidal2008}.
It is an assembly of those standard tools, not a new high-genus theorem.
\end{proof}

\section{The affine boundary}

Write $\bar U$ for the smooth projective compactification of an affine
hyperbolic curve $U$. For an $s$-neighborhood $U_H\to U$, let
$\bar U_H\to\bar U$ be its normalization. These maps may ramify over
$\bar U\setminus U$. The use of $\bar U_H$ in a limit argument does
not make them étale covers of $\bar U$.

\begin{proposition}[Compactified neighborhood criterion]
\leavevmode\clubpenalty=10000\relax\label{prop:sec-compactified-tower}\ignorespaces
If
\[
 \varprojlim_{H\supseteq s(G_k)}\bar U_H(k)\ne\varnothing,
\]
then $s$ is point-theoretic or cuspidal. The image of any compatible
point in $\bar U(k)$ is a center for the section: an interior image gives
a point section and a boundary image gives a cuspidal section.
\end{proposition} \sourcecredit{The inputs are \citet[\S\S3.1--3.2, Proposition~8 and Lemma~10]{StixCuspidal2008}; \citet[\S2.1.3]{StixBirational2015}.} \begin{proof} It suffices to use the cofinal neighborhoods $H_D=D s(G_k)$ of
Lemma~\ref{lem:sec-neighbourhoods}. The geometric cover underlying
$U_{H_D}$ is the cover with group $\Delta_U/D$; its $k$-descent is
given by the action of $s(G_k)$. On taking the inverse limit over $D$,
the compactifications give the normalization $\widetilde{\bar U}$ of
$\bar U_{\bar k}$ in the geometric pro-universal cover. The compatible
rational points in the hypothesis give an $s(G_k)$-fixed geometric
point $\tilde x$ above some $x\in\bar U(k)$. This assertion can be
read at each finite stage: rationality means invariance under the
specified descent action, and compatibility makes the invariant points
a point in the inverse limit.

The stabilizer of $\tilde x$ in $\Pi_U$ is its decomposition group
$D_{\tilde x}$. It contains $s(G_k)$ and maps onto $G_k$. If $x$ lies
in $U$, its geometric inertia is trivial, so
$D_{\tilde x}\to G_k$ is an isomorphism and $s$ is the point section.
If $x$ lies on the boundary, the inertia is
$\widehat{\mathbb Z}(1)$ and the inclusion
$s(G_k)\subseteq D_{\tilde x}$ is a splitting of the local
decomposition sequence. This is precisely a cuspidal section.
The description of these stabilizers is Stix
\cite[\S\S3.1--3.2, Proposition~8 and Lemma~10]{StixCuspidal2008}; the
compactified limit criterion is stated in
\cite[\S2.1.3]{StixBirational2015}.
\end{proof}

The separation of a cuspidal section from interior point sections
over a number field is covered by Stix
\cite[Theorem~14(2), Remark~15(2), p.~6; Theorem~45 and Remark~46,
pp.~22--23]{StixCuspidal2008}. The following explicit example uses
his parameter-root splitting and gives a direct Kummer verification.

\begin{proposition}[An affine control example]
\leavevmode\clubpenalty=10000\relax\label{prop:sec-cusp-witness}\ignorespaces
The curve $U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}$ has
a section which is not the section of any point of $U(\mathbb Q)$.
It is the tangential section at $0$ with local parameter $t$ and
tangent value $1$.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~8]{StixCuspidal2008}.} \begin{proof} The parameter $t$ splits the local decomposition sequence at $0$ by
fixing a compatible system of roots $t^{1/n}$ and letting $G_{\mathbb Q}$
act on coefficients. This is Stix's explicit local splitting
\cite[Proposition~8]{StixCuspidal2008}. Composing with the local map to
$\Pi_U$ gives a section $s$. Pull back the finite étale Kummer cover
$z^n=t$ along this section. The fixed root $t^{1/n}$ shows that its
class in $H^1(\mathbb Q,\mu_n)$ is zero, for every $n$.

If $s$ were geometrically conjugate to the section of
$a\in\mathbb Q\setminus\{0,1\}$, functoriality under
$t:U\to\mathbb G_m$ would imply that $a$ is an $n$th power in
$\mathbb Q^\times$ for every $n$. Each prime valuation of $a$ would
then be divisible by every positive integer and would be zero.
Thus $a$ would be $1$ or $-1$; the square condition excludes $-1$.
The remaining value $a=1$ is not a point of $U$, a contradiction.
This verifies directly why the boundary alternative in Conjecture~A
cannot be omitted.
\end{proof}

\section{Limits on the imported conclusions}

Stix's Theorem~A in \emph{On the birational section conjecture with local
conditions} concerns birationally adelic sections over totally
real or imaginary quadratic number fields \cite{StixBirational2015}.
For the distinction between that condition and the existence of
a lift, and recent work on the field section itself, see
p.~\pageref{par:m149-birlit}.

Bresciani's Theorem~A gives a different exact threshold: for a smooth
curve over a field finitely generated over $\mathbb Q$, a section is
geometric or cuspidal precisely when its scalar extension to $k(t)$ is
birationally liftable \cite[Theorem~A]{Bresciani2024}. His introduction,
\S1.1, distinguishes finiteness of exceptional places from density zero.
Replacing the latter by the former would strengthen the theorem and
requires an additional proof. The neighborhood and Kummer arguments
above do not supply that proof.

\subsection{Constant maps and a single local field}
\label{sec:iiib-one-place}

When can a homomorphism of arithmetic fundamental groups
come from a constant map? In case IV(a) of
\cite[scans~65--66]{IIIBGroth140B}, Grothendieck allows
constant maps between two complete curves. The letters
change places. The first arrow on scan~65 runs from
\(X\) to \(X'\), whereas the homomorphism on scan~66
runs from \(\mathcal E'\) to \(\mathcal E\) and kills
\(\pi'\). We use \(X\) for the source and \(Y\) for the
target throughout. Killing \(\Delta_X\) gives a section
of \(p_Y\). To get a constant map one must still find its
value in \(Y(K)\). Compare the reading of case~II in
\cite[R12 and R17--R19]{IIIBMapsNotes} and the reduction
on scan~68.

\begin{proposition}[Maps to a fixed proper curve]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-one-place}\ignorespaces
Let \(K\) be finitely generated over \(\mathbb Q\), and
let \(X,Y\) be smooth proper geometrically connected curves
over \(K\), both of genus at least two. Embed \(K\) in
a finite extension \(k\) of \(\mathbb Q_p\). Assume that
every section of \(Y\) over every finite extension of
\(k\) comes from a rational point over that extension.
Then for the full \'etale groups there is a bijection
\[
  \operatorname{Hom}_{G_K}(\Pi_X,\Pi_Y)/\Delta_Y
  \ \simeq\
  \operatorname{Hom}^{\rm dom}_K(X,Y)
  \ \amalg\ \operatorname{Sec}(Y/K).
\]
The two summands correspond to open image and infinite
index, respectively. A class in the second summand comes
from a morphism if and only if it belongs to
\(\kappa_Y(Y(K))\).
\end{proposition}
\sourcecredit{This is the proper curve case of
\cite[A.3, F.29 and F.31]{IIIBPoints}. See also Tome~III.A,
Chapter~18, \emph{Maps to a proper curve and sections over
finite extensions}. We spell out the dependence on the local
input of Theorem~\ref{hyp-fermat-local}. For this application
one can choose \(p\) odd and use either
\cite[Theorem~1.1]{fer-OpenAI2026Padic} or
\cite[Theorem~C]{IIIBGoel}.}

\begin{proof}
For any chosen \(p\), map a finite transcendence basis into
\(\mathbb Q_p\), choosing each element outside the countable
algebraic closure of the field generated over \(\mathbb Q\)
by the preceding choices. The remaining finite extension
embeds in a finite extension of \(\mathbb Q_p\).
Thus \(K\) is sub-\(p\)-adic. The open case follows from
\cite[Theorem~16.5 and the following remark, p.~86]{M149MochizukiLocal}.
The remark recovers the full homomorphism by applying
the geometrically pro-\(p\) assertion on finite covers,
as explained in \S\ref{sec-m149-open-morphisms}.

Let \(h:\Pi_X\to\Pi_Y\) over \(G_K\) have infinite-index
image. For \(Z=X,Y\) one has
\[
 \Pi_{Z_k}\simeq\Pi_Z\times_{G_K}G_k,\qquad
 [\Pi_Y:h(\Pi_X)]=[\Delta_Y:h(\Delta_X)].
\]
Indeed the map to the fibre product is the identity on the
quotient \(G_k\) and an isomorphism on the kernels by proper
base change for the geometric fundamental group
\cite[Exp.~X, Corollaire~1.8, pp.~204--205]{SGA1}.
For the index, use \(\Pi_Y=\Delta_Y h(\Pi_X)\) and
\(\Delta_Y\cap h(\Pi_X)=h(\Delta_X)\).
Thus \(h_k\) has the same geometric image and the same index.
This works for the homomorphism \(G_k\to G_K\) whether
or not it is injective.

Over each finite extension of \(k\), composition with \(h_k\)
now takes point sections to point sections. We use the
Jacobian argument of Carlson and Stix
\cite[Proposition~C and Propositions~3.14, 3.16--3.17]{ReconCS}.
Here are the details for proper curves. Over any such
extension \(l\) and for any abelian variety \(A/l\),
\[
                       \bigcap_{n\ge1} n A(l)=0.
\]
Indeed \(A(l)\) is compact. In analytic coordinates at the
identity, addition and inversion preserve a sufficiently
small closed ball, by their linear terms. On shrinking this
open subgroup \(V\) further, multiplication by \(p\) contracts
the norm by the factor \(|p|\), since its higher terms are
then smaller than the linear term \(p\,{\rm id}\).
Take \(n=[A(l):V]p^r\) and let \(r\) tend to infinity.

Consequently the section of a geometric point, taken over
any finite extension of \(k\) defining it, determines that point even
after further finite extension. Apply
Proposition~\ref{prop:sec-kummer-injectivity} with an
Abel--Jacobi map, taking one of the points as origin.
We obtain a map on geometric points \(u\mapsto v(u)\)
by composing sections. The same holds for any restriction
of \(h_k\) to a pair of finite connected \'etale covers,
after choosing the geometric components over a finite
extension. Indeed the section of a point upstairs maps
down to the section of its projection. The image of this
last section in the target fixes the sheet of the target
cover selected by the subgroup, so gives a point upstairs
with the required section. In this argument one keeps the
sheet and the representative of the section together when
changing the path.

Write \(C,D\) for a pair of these curves, including the
original pair. Choose \(u_0\) on \(C\) and \(v_0=v(u_0)\).
The rule
\[
 [u-u_0]\longmapsto[v(u)-v_0]
\]
extends to a group homomorphism
\(J_C(\bar k)\to J_D(\bar k)\). To check a relation, take
\(l\) containing the finitely many points concerned.
On geometric abelianizations modulo \(n\) we have a
\(G_l\)-equivariant map \(J_C[n]\to J_D[n]\)
\cite[Proposition~9.1, pp.~30--31]{MilneJacobian}.
Differences of sections give precisely the Kummer classes
of these differences of points, by the multiplication
cover calculation in Proposition~\ref{prop:sec-kummer-injectivity}.
Thus the proposed relation on \(D\) lies in \(nJ_D(l)\)
for every \(n\), and is zero. Point differences generate
the group of degree-zero divisor classes.

Suppose the homomorphism for \(C,D\) has nonopen image.
There are geometrically connected covers \(D'\to D\) of
arbitrarily large degree through which it factors on
fundamental groups. Multiply its closed image by open normal
subgroups of the target. The products still project onto
the base group, and their intersection is the image.
Bounded indices would give a product of maximal index
contained in all the others, hence openness. Taking these
covers leaves \(C\) fixed. Since \(g_D>1\), Riemann--Hurwitz
gives \(g_{D'}=1+\deg(D'/D)(g_D-1)\). This is where the
negative Euler characteristic in the proof of
\cite[Proposition~3.17]{ReconCS} is essential.

Choose \(g_{D'}>g_C\). The short dimension argument is
that of Creutz and Voloch
\cite[proof of Theorem~1.5, p.~56]{IIIBCreutzVoloch},
originally for constant curves over global function fields.
Each class in \(J_C(\bar k)\) is a sum of \(g_C\) point
differences with the same origin, by Riemann--Roch.
The image in \(J_{D'}\) is therefore contained in the
image of the proper sum map \((D')^{g_C}\to J_{D'}\)
over \(\bar k\). Its closure is a subgroup of dimension
at most \(g_C\). It meets the Abel--Jacobi curve in only
finitely many points, since the curve generates \(J_{D'}\).
Thus finitely many point differences generate the image group.
It is also divisible, being a quotient of \(J_C(\bar k)\),
so is zero. The map on points is constant upstairs and
hence downstairs.

It remains to pass from points to the geometric group.
Choose \(x\in X(l)\) for some finite extension \(l/k\),
and paths so that \(h_l s_x=s_y\) for \(y\in Y(l)\).
Take the subgroups
\[
  H=D_N s_y(G_l)\subset\Pi_{Y_l},\qquad
  J=h_l^{-1}(H),\qquad D_N=N\cap\Delta_Y
\]
of Lemma~\ref{lem:sec-neighbourhoods}, with \(N\) open
normal in \(\Pi_{Y_l}\). Both \(J\) and \(H\) project onto
\(G_l\). The image of \(J\to H\) is still nonopen, since
openness would put an open subgroup in the image of \(h_l\).
Apply constancy to this pair of covers. On the geometric
fibre above \(x\) the resulting map takes
\[
                   aJ\longmapsto h_l(a)H
                     \qquad(a\in\Delta_X).
\]
Indeed after an extension splitting the fibres, the section
of the sheet \(aJ\) is represented by \(a^{-1}s_x a\)
in \(J\), with image \(h_l(a)^{-1}s_y h_l(a)\) in \(H\).
Point separation on the target cover identifies the sheet.
Constancy gives \(h(\Delta_X)\subset D_N\) for every \(N\),
and the intersection is trivial.

We have thus proved an identity on the original geometric
groups. The quotient map \(p_X\) gives \(h=s p_X\) for a
unique continuous section \(s\) over \(K\). Conjugacy of
the composites is exactly conjugacy of the sections.
Conversely every such composite has infinite-index image
since \(\Delta_Y\) is infinite. A morphism in this case
must be constant, and a constant morphism factors through
a \(K\)-point since \(X\) is proper and geometrically
connected. This proves the assertion.
\end{proof}

The local point \(y\) labels sheets. The argument does not
descend \(y\). For constant maps one needs the point assertion
over \(K\) \cite[scan~56]{GrothCote149}. See
p.~\pageref{par:iiib-gln-fields} for the global inputs.
The proposed reduction on scan~68 of
\cite{IIIBGroth140B} also considers finitely generated
extensions. Over the function field \(K(X)\), for instance,
a point of \(Y\) would extend to a map on \(X\) by properness
and regularity. That route requires a point over the
function field.

\chapter[Effective points and sections]{Effective height bounds and Tamagawa's criterion for point sections}
\label{ch:alpoge-effective-sections}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited here. By Tamagawa's criterion (Theorem~\tref{thm:sec-finite-neighbourhood}), a section of a
proper curve of genus at least two that does not come from a point has a neighborhood without rational points. The
chapter asks what follows if the rational points of a curve can be listed by a terminating computation, as the
effective form of Mordell's conjecture published on 7~December 2026 asserts.

\rhitem{What it proves.}
From the height bound of \cite{Alpoge2026Statements} for the solutions of a plane equation, an exact and finite list of the points of a
curve of genus at least two over a number field, by Northcott's argument on the coefficients of minimal polynomials
(Theorem~\tref{thm:alp-point-list}, Corollary~\tref{cor:alp-proper-list}); the same from the off-coset inequality
for a curve inside an abelian variety (Proposition~\tref{prop:alp-faltings-curve}). The number of sections that
come from points is at most \(\#X(K)\), hence at most the uniform bound
(Corollary~\tref{cor:alp-geometric-count}). If a section is given together with a computable cofinal sequence of
its neighborhoods and their equations, there is a procedure that halts exactly when the section does not come from
a point: it computes the points of the neighborhoods in turn and stops at the first empty one
(Theorem~\tref{thm:alp-semidecision}). For the line minus three points, the solutions of \(x+y=1\) in
\(S\)-units are bounded explicitly by the explicit form of the \(abc\) inequality
(Proposition~\tref{prop:alp-sunit-list}).

\rhitem{What it rests on.}
We use the statements of L.~Alpöge and an anonymous collaborator
working with Claude \cite{Alpoge2026Statements,IIIBLeanSources}.
Sutherland reports checks of the Lean proofs with Claude Code
\cite{IIIBSutherlandAlpoge2026}. That
\(S\)-unit equations can be solved effectively was known before \cite{EvertseGyory2021}. The criterion is
Tamagawa's \cite{M149Tamagawa1997}.

\rhitem{Limit of the procedure.}
The procedure detects nongeometricity when it halts. It supplies
no stopping test for geometricity, and the required presentation
of the section must be given. Proposition~\tref{prop:alp-count-not-surjectivity} says in which
sense a finite list of points, however explicit, cannot show that every section comes from a point.
\end{readerhead}

\noindent\textit{Methods: Northcott's coefficient argument, exact polynomial
arithmetic, closure of algebraic subgroups, and Tamagawa's neighborhood
criterion.}

The height theorems of L.~Alp\"oge and an anonymous collaborator give
terminating exact lists of rational points on the curves considered here.
Northcott's coefficient argument turns a coordinate-height bound into a finite
integer polynomial search, and exact factorization extracts its roots in the
given number field. Supplied birational maps and finite exceptional schemes
then recover the projective points. A second construction applies the
off-coset inequality to a curve in an abelian variety. Tamagawa's neighborhood
criterion converts these finite lists into a procedure that halts precisely
for a nongeometric section, provided a computable cofinal sequence of
neighborhoods and their model data is given. The uniform point bound controls
geometric section classes, while the rational abc inequality gives an explicit
finite search for the geometric \(S\)-unit locus. None of these conclusions
identifies every abstract section with a point or supplies an effective
presentation of an arbitrary section.

We use the statements of Levent Alpöge and an anonymous
collaborator, working with Claude, in their normalizations of
7~December 2026 \cite{Alpoge2026Statements}. For the proofs we
refer to the readable edition of the Lean developments
\cite{IIIBLeanSources}. Sutherland, working with Claude Code, reports
that the 41 published statements are covered by 59 theorems in
56 proof files and that the proof comparisons and kernel checks
succeeded \cite{IIIBSutherlandAlpoge2026}. The 14 original archives
contain 15 projects. The published statements alone, which use
\nolinkurl{sorry}, should be read alongside the corresponding
declarations in these projects.

The results are inputs here. The checks reported by Sutherland
concern the formal statements. For each application we must also
identify its mathematical data. For instance, a genus bound on the
normalization must give the genus predicate on the plane model,
and a coefficient height must use the correct field degree.
For orientation, the plane bound and the sharp point count are in
project~03, the alternative bound for all degrees in project~06,
the inequality off cosets in project~02, and the rational $abc$
bound in project~11. We use the conventional Ackermann function
of the cited Mathlib source \cite[lines 58--61]{IIIBAck} with
\[
 \begin{aligned}
 \operatorname{ack}(0,n)&=n+1,\\
 \operatorname{ack}(m+1,0)&=\operatorname{ack}(m,1),\\
 \operatorname{ack}(m+1,n+1)&=
 \operatorname{ack}(m,\operatorname{ack}(m+1,n)).
 \end{aligned}
\]

\section{From a height bound to an exact list}

Let $K$ be a number field of degree $d$, and let $D_K$ be its discriminant.
Write $h$ for the absolute logarithmic Weil height. In the files it is
\texttt{logHeight\textsubscript{1}/finrank}, with the field degree in the
denominator. Mathlib's declarations
\texttt{NumberField.logHeight\textsubscript{1}\_eq} and
\texttt{NumberField.totalWeight\_eq\_finrank} identify the numerator as the
relative logarithmic height \cite{MathlibHeights}. Thus, for the primitive
minimal polynomial
\[
 f(T)=a_e\prod_{i=1}^{e}(T-\alpha_i)\in\mathbb Z[T],\qquad a_e>0,
\]
of an algebraic number $\alpha$, our convention is
\[
 e h(\alpha)=\log\!\left(a_e\prod_{i=1}^{e}\max\{1,|\alpha_i|\}\right).
\]
An open exposition of this convention and Northcott's finiteness theorem is
Habegger's VaNTAGe lecture, slide~4 \cite{Habegger2024Heights}.
For the coefficient step in Northcott's argument, see also Gatine,
Theorem~3.10, p.~10 \cite{C5GatineNorthcottNotes}.

\begin{lemma}[An explicit coefficient form of Northcott's argument]
\leavevmode\clubpenalty=10000\relax\label{lem:alp-height-box}\ignorespaces
Let $B\geq0$. If $\alpha\in K$ satisfies $h(\alpha)\leq B$, then its primitive
minimal polynomial has degree at most $d$ and every coefficient has absolute
value at most $2^d\exp(dB)$.

Consequently, if $M$ is an integer at least $2^d\exp(dB)$, the set $E(K,d,M)$
of roots in $K$ of all nonzero integer polynomials of degrees $1,\ldots,d$
with coefficients in $[-M,M]$ contains every such $\alpha$. This is a finite
set computable by exact factorization over $K$, and
\[
 \#E(K,d,M)\leq d^2(2M+1)^{d+1}.
\]
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet{MathlibHeights}; \citet{Habegger2024Heights}; \citet{C5GatineNorthcottNotes}. The local statement retains the hypotheses and scope explained there.}

\paragraph{Proof idea.}
Northcott's argument packages the heights of the roots into the Mahler
measure of one integer polynomial. Bounding its elementary symmetric
functions therefore gives a finite coefficient box. Factoring every
polynomial in that box then avoids any decision at the boundary of a real
height ball.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:alp-height-box:proof}
Put $e=[\mathbb Q(\alpha):\mathbb Q]\leq d$. Each coefficient of $f/a_e$ is
an elementary symmetric function of its $e$ roots. Each product occurring in
such a function has absolute value at most
$\prod_i\max\{1,|\alpha_i|\}$. A coefficient is therefore bounded by
\[
 \binom{e}{j}a_e\prod_i\max\{1,|\alpha_i|\}
 \leq 2^e\exp(eh(\alpha))\leq 2^d\exp(dB).
\]
This includes $\alpha=0$, whose minimal polynomial is $T$.
There are at most $\sum_{e=1}^d(2M+1)^{e+1}$ polynomials in the indicated
boxes, each with at most $d$ roots in $K$. Their total number of distinct roots
is at most $d^2(2M+1)^{d+1}$. Enumerate the boxes, discard the zero polynomial
and polynomials whose leading coefficient is zero for the degree being
considered, factor over $K$, and collect their linear factors. Duplicate roots
are removed by exact equality in $K$. No comparison of a computed real height
with $B$ is needed: the construction deliberately returns a finite superset of
the height ball.
\end{proof}

The computational model in this lemma supplies a defining polynomial for $K$
and exact arithmetic over it. Factorization is a standard effective
operation: Evertse--Gy\H{o}ry, Theorem~6.2.3, p.~138, states the general
finitely generated field version and attributes its construction to
Seidenberg \cite{EvertseGyory2021}. This is a mathematical
termination statement. No claim is made that the enormous boxes below have
been enumerated here.

An integer coefficient-height bound is itself effective. If $f$ is the
primitive minimal polynomial of a coefficient and $A\geq1$ bounds its
integer coefficients, Cauchy's root estimate gives $|\alpha_i|\leq1+A$.
Indeed, for $|z|>1+A/a_e$, the leading term strictly exceeds the sum of the
absolute values of all lower terms. Thus
$h(\alpha)\leq e^{-1}\log A+\log(1+A)\leq2A+1$.
The maximum of these integer upper bounds over the finitely many
coefficients supplies the integer $H$ used below.

\begin{theorem}[Exact point list from the plane bound]
\leavevmode\clubpenalty=10000\relax\label{thm:alp-point-list}\ignorespaces
Let $G\in K[X,Y]$ be absolutely irreducible of total degree at most $\delta$,
with smooth projective normalization of genus at least two. Let $H$ be a
nonnegative integer at least the absolute logarithmic height of every
coefficient of $G$. Set
\begin{align*}
 B_0={}&(15\delta d)^{2\cdot10^9d}(1+H+|D_K|)
       +(15\delta d)^{4\cdot10^{16}d},\\
 M={}&2^d3^{dB_0},\qquad E=E(K,d,M).
\end{align*}
Using the theorem in
\texttt{EffectiveMordell.lean}, the exact affine solution set is
\[
 \{(x,y)\in K^2:G(x,y)=0\}
   =\{(x,y)\in E^2:G(x,y)=0\}.
\]
In particular it can be listed by a terminating finite procedure. \end{theorem} \sourcecredit{The inputs are \citet{Alpoge2026Statements}.} \paragraph{Proof idea.} The plane inequality of L.~Alp\"oge and an anonymous collaborator
\cite{Alpoge2026Statements} gives a coordinate bound once its genus predicate
has been identified with the given normalization. Enlarging that real bound
to an explicit integer coefficient box makes the search exact. The equation
itself removes the extra candidates, so the enlargement costs no rational
points.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:alp-point-list:proof}
Fix an embedding $K\hookrightarrow\overline{\mathbb Q}$.
Here is the passage from the geometric hypothesis to the precise
input of \cite[\nolinkurl{EffectiveMordell.lean}, lines 35--52 and 61--119]{Alpoge2026Statements}.
Let $C$ be the smooth projective normalization over
$\overline{\mathbb Q}$ and write $x,y$ for the two affine coordinates
in its function field. They generate that field and satisfy $G(x,y)=0$.
The element $x$ is transcendental over the constants. Otherwise it
would be constant and the irreducible plane curve would be a line,
contrary to the genus assumption.

In the declaration \nolinkurl{SmoothCurve.forms} one intersects,
inside the differentials of the function field, the spans over the
constants of $c\,du$ with $c,u\in\mathcal O_{C,v}$ at each point $v$.
This span is precisely the image of the stalk of
$\Omega^1_{C/\overline{\mathbb Q}}$ by the construction of
Kähler differentials and localization. The stalk injects since
this sheaf is locally free. A rational differential in every stalk
extends on neighborhoods of all points, and the extensions agree
on overlaps by integrality. The intersection is therefore
$H^0(C,\Omega^1_{C/\overline{\mathbb Q}})$, of dimension the genus
of $C$. Thus $C,x,y$ give the witnesses for
\nolinkurl{HasModel}. The conjunct \nolinkurl{PlaneGenus} converts
these witnesses and absolute irreducibility into the predicate
\nolinkurl{HasLargeHeight} required by \nolinkurl{CurveHeights.Plane}.
Equivalently one can use \nolinkurl{JointStatement} directly.
In project~03 of \cite{IIIBLeanSources}, the file
\nolinkurl{EffectiveMordellProved.lean}, lines 13--23, gives the
conjunction in \nolinkurl{theoremProved} and its application in
\nolinkurl{row}.

For each affine solution and each of its coordinates $z$ the
inequality is
\[
 h(z)\leq(15\delta d)^{2\cdot10^9d}(1+H+\log|D_K|)
          +(15\delta d)^{4\cdot10^{16}d}.
\]
The field discriminant is a
nonzero integer, so $\log|D_K|\leq|D_K|$ and hence $h(z)\leq B_0$.
Since $\exp(1)<3$, we have
$2^d\exp(dB_0)\leq2^d3^{dB_0}=M$. The coefficient lemma places both
coordinates in $E$. This proves inclusion from left to right. Inclusion in the
other direction follows from the exact test $G(x,y)=0$; no additional height
test is required. The search and all tests are finite.
\end{proof}

L.~Alp\"oge and an anonymous collaborator also give the same coordinate
inequality in \texttt{MordellPlaneCurves.lean} \cite{Alpoge2026Statements},
lines 57--63. The all-degree conjunct of \nolinkurl{EffectiveMordellSharp.lean},
lines 103--105, supplies a second possible bound,
\[
 h(z)\leq\delta^{2^{420}}
 \left(H+\frac{\log|D_K|}{d}+(1+\log d)^{2^{55}}\right).
\]
An integral upper bound for this expression gives the same finite-list
construction. The proof uses the indicated curve-genus predicate in that
statement, with the same projective normalization.

\begin{corollary}[Projective curves with explicit birational data]
\leavevmode\clubpenalty=10000\relax\label{cor:alp-proper-list}\ignorespaces
Let $C/K$ be a smooth projective geometrically connected curve of genus at
least two. Suppose the input gives a plane model as in
Theorem~\ref{thm:alp-point-list}, open subsets $U\subset C$ and
$V\subset\{G=0\}$ with an explicit isomorphism $U\simeq V$, and equations for
the finite scheme $C\setminus U$. Then $C(K)$ is computable as a finite set.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~6.2.3, p.~138]{EvertseGyory2021}.} \paragraph{Proof idea.} The plane calculation determines precisely the points in the birational open. The finite complementary scheme records the points that
the birational map misses. Exact factorization over the number field
\cite[Theorem~6.2.3, p.~138]{EvertseGyory2021} handles both finite searches.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:alp-proper-list:proof}
Compute the affine solution set, retain its points in $V$, and apply the
explicit inverse map. This lists $U(K)$. Compute the rational points of the
finite complementary scheme by its finite coordinate algebras and exact
factorization over $K$. Adjoin those points and remove duplicates. The two
subsets cover $C$, so the result is complete. A singular point of the plane
model is not silently treated as a point of its normalization: it is either
excluded by $V$ or handled through the explicitly supplied exceptional scheme.
\end{proof}

This formulation makes the conversion from an equation to a projective curve
part of the mathematical input. It prevents an affine enumeration from being
misreported as an enumeration of all points of a projective normalization.

\section{An independent bound for curves inside abelian varieties}

The effective Faltings statement has an alternative involving infinite
subgroups. That alternative must be excluded before a point-height conclusion
is used on a hyperbolic curve.

\begin{lemma}[A hyperbolic curve contains no infinite group coset]
\leavevmode\clubpenalty=10000\relax\label{lem:alp-no-cosets}\ignorespaces
Let $A$ be an abelian variety over an algebraically closed field $k$ of
characteristic zero, and let $C\subset A$ be a smooth closed integral curve
of genus at least two. There are no $P\in C$ and infinite abstract subgroup
$H\subset A(k)$ for which $P+H\subset C$. \end{lemma} \sourcecredit{The inputs are \citet[Lemma~1.26 and Proposition~1.31, pp.~24--25]{Milne2015Groups}; \citet{Milne2015Groups}.} \paragraph{Proof idea.} Milne's closure argument turns an abstract infinite subgroup into a
positive-dimensional algebraic subgroup
\cite[Lemma~1.26 and Proposition~1.31, pp.~24--25]{Milne2015Groups}.
A translate contained in a curve then exhausts that curve. The contradiction
is that a one-dimensional abelian variety is an elliptic curve, as recalled
in Milne's \S2(b), p.~42 \cite{Milne2015Groups}.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:alp-no-cosets:proof}
The reduced Zariski closure $\overline H$ is an algebraic subgroup. For
completeness, translation by an element of $H$ preserves its closure; taking
closures once more shows that multiplication preserves $\overline H$.
Inversion preserves it as well. This is the closure argument in Milne,
Lemma~1.26 and Proposition~1.31, pp.~24--25 \cite{Milne2015Groups}.
The closure has positive dimension because a zero-dimensional scheme of
finite type has only finitely many geometric points. Its identity component
$B$ is therefore a positive-dimensional abelian subvariety, and
$P+B\subset C$. Dimension and irreducibility force $\dim B=1$ and $C=P+B$.
A one-dimensional abelian variety has a nowhere-vanishing invariant
differential. Its canonical divisor has degree zero, so its genus is one.
Translation does not change the genus, contradicting $g(C)\geq2$.
\end{proof}

\begin{proposition}[The off-coset inequality on an embedded curve]
\leavevmode\clubpenalty=10000\relax\label{prop:alp-faltings-curve}\ignorespaces
Let $C\subset A$ be a smooth projective geometrically integral curve of genus
at least two in an abelian variety over $K$. Supply projective charts,
homogeneous equations $\sigma_i$ for $C$, and a complete system of polynomial
subtraction laws $L_{j\ell}$ satisfying the predicates in
\texttt{EffectiveFaltings.lean}. Suppose the combined number of equations,
laws and projective dimension, and each relevant degree, are at most $b$.
More explicitly, identify $K$ with its image in $\overline{\mathbb Q}$.
For $m$ equations and $n$ tuples of laws in projective dimension $r$
we require $m+n+r\le b$. The solutions of all $\sigma_i$ in nonzero
geometric coordinate vectors must be exactly the representatives of
points on $C$. On every pair of such vectors some tuple of laws is
nonzero, and each nonzero tuple represents their difference in $A$.
The degree bound applies to each $\sigma_i$ and to each entry of each
tuple, in all the variables together. Write $h_K=d h$ for relative projective height and put
\[
 Q_K=\sum_i\sum_{\alpha\in\operatorname{supp}(\sigma_i)}
       h_K((\sigma_i)_\alpha)
   +\sum_{j,\ell}\sum_{\alpha\in\operatorname{supp}(L_{j\ell})}
       h_K((L_{j\ell})_\alpha).
\]
Then every $P\in C(K)$, in those projective coordinates, satisfies
\[
 h_K(P)\leq
 \operatorname{ack}(17,b+5)Q_K
 +\operatorname{ack}(17,b+d+5)(1+\log|D_K|).
\]
Thus these data give a second finite enumeration of $C(K)$.
\end{proposition} \sourcecredit{The inputs are \citet{Alpoge2026Statements}; \citet{EvertseGyory2021}.} \paragraph{Proof idea.} The off-coset theorem of L.~Alp\"oge and an anonymous collaborator
\cite{Alpoge2026Statements} becomes a height inequality after the preceding
lemma rules out its exceptional alternative. The two values of its auxiliary
function have explicit upper bounds, so no construction of that function is
needed. Relative projective height controls every chart ratio by the product
formula; this is the normalization in Evertse--Gy\H{o}ry, \S4.1,
pp.~62--65 \cite{EvertseGyory2021}.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:alp-faltings-curve:proof}
The source's \texttt{OffCosetsWith} statement, lines 95--105, gives either the
infinite-coset alternative or
\[
 h_K(P)\leq a(b)Q_K+a(b+d)(1+\log|D_K|).
\]
After base change to an algebraic closure, the previous lemma excludes the
first alternative. The source's \texttt{StatementWith}, lines 116--120,
provides $a(t)\leq\operatorname{ack}(17,t+5)$. All coefficient heights are
nonnegative, as is $1+\log|D_K|$, so replacing both values of $a$ by these
upper bounds preserves the inequality.

Divide by $d$ to obtain an absolute projective-height bound. On a projective
chart where coordinate $z_j\ne0$, each ratio $z_i/z_j$ has absolute height at
most the projective height of $[z_0:\cdots:z_r]$: at each place the local
maximum of the two relevant coordinates is bounded by the local maximum of
all coordinates, and the product formula removes the scaling by $z_j$.
Apply Lemma~\ref{lem:alp-height-box} to those ratios in each of the finitely
many charts, and filter by the equations of $C$.
\end{proof}

The parameter $b$ is presentation complexity; it is not the genus. The source
also asserts existence of complete subtraction laws. The proposition uses
actual supplied laws, because an existence assertion is not a record that
we constructed them. The direct plane-model route requires no initial
rational point for an Abel--Jacobi embedding.

\section{Point sections, finite tests and the remaining assertion}

Let $X/K$ be a smooth projective geometrically connected curve of genus
$g\geq2$. With a geometric base point fixed, write
\[
 1\longrightarrow\Delta\longrightarrow\Pi
   \longrightarrow G_K\longrightarrow1
\]
for its fundamental exact sequence, and let
$\kappa_X:X(K)\to\operatorname{Sec}(X/K)$ be the point-section
map. A section is called geometric when its class belongs to the image of
$\kappa_X$.

The uniform point theorem of L.~Alp\"oge and an anonymous collaborator
\cite{Alpoge2026Statements} gives the following bound on the image of the
point-section map.

\begin{corollary}[Uniform count for geometric section classes]
\leavevmode\clubpenalty=10000\relax\label{cor:alp-geometric-count}\ignorespaces
Using the \texttt{Count} conjunct of
\texttt{UniformMordellCountSharp.lean},
\[
 \#\operatorname{im}(\kappa_X)
 \leq\#X(K)\leq\operatorname{ack}(11,g+d+5).
\]
\end{corollary} \sourcecredit{The inputs are \citet{Alpoge2026Statements}.} \paragraph{Proof idea.} Apply the uniform point count before passing to section classes. Taking the
image can only reduce the size of a finite set. This leaves the separate
question of whether the image contains every section.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:alp-geometric-count:proof}
The source's \texttt{UniformPoints}, lines 90--91, bounds the cardinality of
the point set by the indicated function of $g+d$; its \texttt{Count},
lines 107--108, chooses $t\mapsto\operatorname{ack}(11,t+5)$.
The image of a map from a finite set has at most as many elements as its
domain. Injectivity of $\kappa_X$ is not needed for this inequality.
\end{proof}

A finite \emph{section neighborhood} is a connected finite étale cover
$Y\to X$ corresponding to an open subgroup of $\Pi$ containing the image of
a representative of the section. Such a cover is geometrically connected,
because that subgroup maps onto $G_K$. Tamagawa's criterion, Proposition~2.8(iv),
p.~152, with proof on p.~154 \cite{M149Tamagawa1997}, says here that a section
is geometric precisely when all its neighborhoods have rational points.
For the section-to-limit formulation see Stix, \S2.1.2
\cite{StixBirational2015}; the finite-point argument over a number field is
also explained in his \S2, pp.~9--10 \cite{StixOWR2009}.
Theorem~\ref{thm:sec-finite-neighbourhood} proves the compactness argument
underlying this criterion. The following computational consequence records
every extra input it needs.

\begin{theorem}[Detection of nongeometric effectively presented sections]
\leavevmode\clubpenalty=10000\relax\label{thm:alp-semidecision}\ignorespaces
Suppose a section $s$ is supplied with a computable sequence
\[
 Y_1\longrightarrow X,\quad Y_2\longrightarrow X,\quad\ldots
\]
of connected finite étale section neighborhoods, cofinal among all such
neighborhoods. Suppose the sequence supplies the plane-model and birational
data of Corollary~\ref{cor:alp-proper-list} for every $Y_i$. There is a
procedure that halts if and only if $s$ is nongeometric: compute $Y_i(K)$ in
order and halt at the first empty set. \end{theorem} \sourcecredit{The inputs are \citet{Alpoge2026Statements}.} \paragraph{Proof idea.} Tamagawa's criterion supplies a finite witness to nongeometricity: an empty
section neighborhood. The point bounds of L.~Alp\"oge and an anonymous
collaborator \cite{Alpoge2026Statements} make emptiness decidable for each
given neighborhood. Cofinality then ensures that the sequence
eventually reaches a cover of the witness, without requiring a bound on
when this happens.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:alp-semidecision:proof}
Each $Y_i$ is smooth, proper and geometrically connected. If its degree over
$X$ is $n_i$, Riemann--Hurwitz gives
$g(Y_i)=1+n_i(g(X)-1)\geq2$. The point-listing procedure therefore terminates
for each $i$, and decides whether that particular neighborhood has a
rational point.

If the procedure halts, one neighborhood has no rational point; the
neighborhood criterion implies that $s$ is nongeometric. Conversely, if $s$
is nongeometric, the criterion supplies an empty neighborhood $Z\to X$.
Cofinality gives an $i$ and a morphism $Y_i\to Z$ over $X$. A rational point
of $Y_i$ would map to a rational point of $Z$, so $Y_i(K)=\varnothing$.
The finitely many earlier computations terminate, and the procedure reaches
that $i$ and halts.
\end{proof}

This theorem supplies a semidecision, not a decision procedure in the
geometric case. An arbitrary abstract continuous section is not by itself a
finite computational input. No bound for a detecting cover's degree or for
its position in the sequence has been proved. None of these qualifications is
an extra hypothesis on the section conjecture: they describe the exact input
and output of the algorithmic consequence.

\begin{proposition}[What a finite point list cannot establish on its own]
\leavevmode\clubpenalty=10000\relax\label{prop:alp-count-not-surjectivity}\ignorespaces
Finiteness, an explicit list, and a cardinality bound for a designated set of
geometric sections do not, as abstract group-theoretic data, imply that every
section is designated geometric.
\end{proposition} \sourcecredit{The inputs are \citet{StixCuspidal2008}.} \paragraph{Proof idea.} The standard cocycle description of sections of a split extension is
recalled by Stix, Appendix~A, Proposition~42, p.~21
\cite{StixCuspidal2008}. In an abelian direct product, different characters
remain different section classes. Designating only one of them as geometric
isolates the logical gap in an inference from cardinality data alone.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:alp-count-not-surjectivity:proof}
Consider the split exact sequence
\[
 1\longrightarrow\mathbb Z/2\mathbb Z
 \longrightarrow(\mathbb Z/2\mathbb Z)\times\widehat{\mathbb Z}
 \longrightarrow\widehat{\mathbb Z}\longrightarrow1.
\]
For every continuous homomorphism
$\chi:\widehat{\mathbb Z}\to\mathbb Z/2\mathbb Z$,
$s_\chi(g)=(\chi(g),g)$ is a section. The zero homomorphism and reduction
modulo two give distinct sections. The middle group is abelian, so conjugation
does not identify them. Designate only $s_0$ as geometric. The designated set
is explicitly known and has cardinality one, while another section exists.
\end{proof}

This example tests the proposed inference from counting data alone. It is not
a curve fundamental group, and proves no independence statement about
Grothendieck's section conjecture. For the arithmetic extension, the remaining
assertion is exactly that every section neighborhood has a rational point.
The height theorems make emptiness checkable once a neighborhood is
given. Under the proper number-field result of
\cite{IIIBConstantterm}, every lifted section gives a point on
its neighborhood. The search therefore never halts on a genuine
input in this range. That conclusion uses more than the height bound.

\section{The tripod: an explicit geometric integral locus}

Effective solution of two-variable $S$-unit equations predates the imported
abc theorem. Evertse and Gy\H{o}ry's Corollary~2.2.2, p.~23, gives it even
over effectively presented finitely generated domains
\cite{EvertseGyory2021}. The following deduction records the particular
radical bound supplied by L.~Alp\"oge and an anonymous collaborator
\cite{Alpoge2026Statements}; no novelty is claimed for the
existence of an algorithm for the $S$-unit equation.

\begin{proposition}[The rational $abc$ bound lists the $S$-unit locus]
\leavevmode\clubpenalty=10000\relax\label{prop:alp-sunit-list}\ignorespaces
Let $S$ be a finite set of rational primes, $R=\prod_{p\in S}p$, and
$K_0=\operatorname{tower}(3,90)$, where
$\operatorname{tower}(0,t)=t$ and
$\operatorname{tower}(j+1,t)=2^{\operatorname{tower}(j,t)}$.
Every solution
\[
 x+y=1,\qquad x,y\in\mathbb Z[S^{-1}]^\times
\]
has a primitive integral representation
$x=a/c$, $y=b/c$, $c>0$, $a+b=c$, satisfying
\[
 \max\{|a|,|b|,c\}\leq K_0R^2.
\]
The complete set of these solutions is computable by the indicated finite
integer search and exact tests of prime divisors.
\end{proposition} \sourcecredit{The inputs are \citet{Alpoge2026Statements}.} \paragraph{Proof idea.} Clear denominators so that a unit equation becomes a primitive relation
among three integers with prescribed prime support. Changing signs puts it
in the positive form required by the rational abc theorem of L.~Alp\"oge
and an anonymous collaborator \cite{Alpoge2026Statements}. Its radical bound
then leaves only finitely many integer triples, checked by exact arithmetic.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:alp-sunit-list:proof}
Choose $a/c$ in lowest terms with $c>0$, and put $b=c-a$. Then $a,b,c$ are
nonzero and pairwise coprime. The $S$-unit conditions imply that every prime
factor of $abc$ belongs to $S$, so $\operatorname{rad}(|abc|)\leq R$.
If $a,b>0$, they already form a positive relation $a+b=c$. If $a<0$, use
$(-a)+c=b$; if $b<0$, use $(-b)+c=a$. These are all possibilities because
$c>0$. In each case the largest absolute value is the right side of a positive
coprime relation, and the radical is unchanged. The $n=0$ instance of
\texttt{AbcInequalityRationals.AbcStatement.AbcInequality}, lines 17--18,
28--30 and 40, gives the bound $K_0R^2$.
Enumerating the finitely many triples within that bound and checking the
relation, coprimality and prime supports therefore gives exactly the desired
solutions.
\end{proof}

These are the $S$-integral geometric points of
$\mathbb P^1\setminus\{0,1,\infty\}$ in its usual model over
$\mathbb Z[S^{-1}]$. To identify sections with those points one must still
prove the relevant geometricity and ramification statements. Rational abc
alone has supplied no such identification. The distinction is particularly
necessary for finite-ramification questions about tripod sections: integral
points and abstract sections are different inputs. For a separate
argument over \(\mathbb Q\) see p.~\pageref{par:iiib-gln-tripod}.

\chapter[Finite-order analytic consequences]{Finite-order Hecke characters and Artin representations}
\label{ch:analytic-base}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited. The chapter is a toolbox for Chapters~\tref{ch:theta}, \tref{ch:murmurations}
and~\tref{ch:fermat-stage2}. We ask what the Riemann hypothesis for Dedekind zeta functions and the holomorphy of Artin
\(L\)-functions, both among the statements of 7~December 2026, give for the \(L\)-functions of characters of finite order.

\rhitem{What it proves.}
For a nontrivial Hecke character \(\chi\) of finite order of a number field \(K\), the function \(L_K(s,\chi)\)
is entire, does not vanish at \(s=1\), and has all its zeros of positive real part on the line
\(\operatorname{Re}s=\tfrac12\) (Proposition~\tref{prop:alp-finite-hecke-grh}); the same for Artin
\(L\)-functions after removal of the pole at \(1\) (Proposition~\tref{prop:alp-artin-grh}). As an application,
the theorem of Gao and Zhao on averages of quadratic Hecke \(L\)-functions of \(\mathbb Q(i)\) follows using the Dedekind zeta input
for its hypothesis on zeros (Corollary~\tref{cor:alp-gaussian-quadratic-murmuration}).

\rhitem{What it rests on.}
Class field theory \cite{AnalyticMilneCFT2020}; Tate's continuation of Hecke \(L\)-functions in the account of
Zheng \cite{AnalyticZhengANT}; the theorem of Gao and Zhao \cite{AnalyticGaoZhao2026}; and the two
statements of L.~Alpöge and an anonymous collaborator working with
Claude \cite{Alpoge2026Statements}. See project~14 in
\cite{IIIBLeanSources} and the formal checks reported by Sutherland
\cite{IIIBSutherlandAlpoge2026}.

\rhitem{What stays open.}
Nothing is obtained for Hecke characters of infinite order. Those are the characters of the elliptic curves with
complex multiplication of Chapter~\tref{ch:murmurations}, which is why that chapter needs other inputs.
\end{readerhead}

\noindent\emph{Methods: abelian class field theory, the Tate--Iwasawa continuation
theorem, regular representations and Euler-factor induction.}

The distinction between finite-order and angular Hecke characters is needed
both in effective prime selection and in the murmuration arguments below.
The extended Riemann hypothesis concerns Dedekind zeta functions.
It implies the corresponding assertion for every finite-order Hecke
character by classical abelian class field theory. It does not supply a
Riemann hypothesis for an arbitrary Hecke character of nonzero infinity
type. We give the finite-order and Artin deductions in full, including ramified local
factors and the values after pole removal at one.

Here are the two inputs of L.~Alpöge and an anonymous collaborator,
working with Claude \cite{Alpoge2026Statements}. The first,
\nolinkurl{ExtendedRiemannHypothesis.lean}, lines 8--12, asserts
that for every number field $F$ there is an entire $Z_F$ with
\[
 Z_F(s)=(s-1)\zeta_F(s)\quad(\operatorname{Re}s>1),
 \qquad
 Z_F(s)=0,\ \operatorname{Re}s>0
     \ \Longrightarrow\ \operatorname{Re}s=\tfrac12 .
\]
Uniqueness of analytic continuation identifies $Z_F$ on the whole
plane, including the removable value at one.

Only the Artin assertion in Proposition~\ref{prop:alp-artin-grh}
also uses \nolinkurl{ArtinHolomorphy.lean}. For a nontrivial
irreducible complex representation of a finite Galois group
it gives an entire continuation of the Euler product with local
factor
\[
 \det\left(1-(\mathrm N\mathfrak p)^{-s}
       \rho(\mathrm{Frob}_{\mathfrak p})\mid V^{I_{\mathfrak p}}\right)^{-1}.
\]
The Frobenius here acts by the norm power on residue fields.
Its lifts induce the same operator on the inertia invariants,
and changing a prime above $\mathfrak p$ conjugates the operator.
These are the conventions of \nolinkurl{IsFrobeniusAt} and
\nolinkurl{IsEulerFactor} in that file.

For the formal versions see project~14 of \cite{IIIBLeanSources},
\nolinkurl{ExtendedRiemannHypothesisProvedB.lean} and
\nolinkurl{ArtinHolomorphyProved.lean}. The former identifies
the published predicate with
\nolinkurl{ArtinLSeries.NumberFieldDifferentiableCondition_3}
by definitional equality. The latter uses
\nolinkurl{ArtinLSeries.Unconditional.artinHolomorphy}.
We use the two results as inputs with the scope of the checks
in \cite{IIIBSutherlandAlpoge2026}.

\section{Finite-order Hecke characters}

For a finite-order Hecke character $\chi$ of a number field $K$, write
$L_K(s,\chi)$ for the finite part of the Euler product over the prime ideals, with the
Euler factors at ramified primes understood in the primitive convention.
Its completed function includes the usual real and complex gamma factors.
We apply Tate's holomorphy theorem in Zheng's open account
\cite[Theorem~2.3.8, Remark~2.3.10 and Corollary~2.3.13,
pp.~45--47]{AnalyticZhengANT}. That account proves continuation by splitting
the idelic integral at norm one and applying Poisson summation. The two
possible polar terms occur only for norm characters. A nontrivial
finite-order character is not a norm character, so its completed function
is entire. Dividing by gamma factors, whose reciprocals are entire, gives
the corresponding assertion for its finite $L$-function.

\begin{proposition}[Finite-order Hecke Riemann hypothesis]
\leavevmode\clubpenalty=10000\relax\label{prop:alp-finite-hecke-grh}\ignorespaces
For every number field $K$ and every nontrivial finite-order Hecke character
$\chi$, the function $L_K(s,\chi)$ is entire, is nonzero at $s=1$, and
every zero with $\operatorname{Re}s>0$ has
$\operatorname{Re}s=\tfrac12$.
The same zero assertion holds for an imprimitive version obtained by
omitting finitely many Euler factors. For the trivial character it holds
for $(s-1)\zeta_K(s)$.
\end{proposition} \sourcecredit{The inputs are \citet[Chapter~V, Theorems~3.5--3.6, p.~158;
Chapter~VIII, \S10, pp.~261--263]{AnalyticMilneCFT2020}; \citet[Corollary~2.3.14, p.~47]{AnalyticZhengANT}.} \paragraph{Proof idea.} Place the character in the abelian class-field factorization of a Dedekind
zeta function. Tate--Iwasawa continuation rules out poles of the other
nontrivial factors. The ratio of Dedekind residues treats the exceptional
point one; at every other positive-half-plane zero the factorization
transfers the zero to the Dedekind theorem.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:alp-finite-hecke-grh:proof}
Global reciprocity realizes $\chi$ as a character of a finite abelian
Galois extension $L/K$. One may take the cyclic extension fixed by its
kernel. The reciprocity and character correspondence are given in
\cite[Chapter~V, Theorems~3.5--3.6, p.~158;
Chapter~VIII, \S10, pp.~261--263]{AnalyticMilneCFT2020}. Put $G=\operatorname{Gal}(L/K)$.
Each character below has its own primitive conductor. The Euler factors give
\[
 \zeta_L(s)=\prod_{\psi\in\widehat G}L_K(s,\psi)
 =\zeta_K(s)\prod_{\substack{\psi\in\widehat G\\\psi\ne1}}
                    L_K(s,\psi),\qquad \operatorname{Re}s>1.
\]
This identity includes ramified primes: taking inertia invariants in the
regular representation leaves the permutation representation on inertia
cosets, and Frobenius cycles have the residue degree as their length.
Thus the reciprocal determinant of $1-(\mathrm N\mathfrak p)^{-s}
\mathrm{Frob}_{\mathfrak p}$ is the local Dedekind factor. Meromorphic
continuation extends the identity to the plane.

Each nontrivial factor is entire by the preceding Tate argument.
Both Dedekind zeta functions have a simple pole at one with nonzero
residue, by \cite[Corollary~2.3.14, p.~47]{AnalyticZhengANT}. Consequently
\[
 \prod_{\psi\ne1}L_K(1,\psi)
  =\frac{\operatorname{Res}_{s=1}\zeta_L(s)}
         {\operatorname{Res}_{s=1}\zeta_K(s)}\ne0.
\]
In particular no factor vanishes at one. At any other point
$s_0$ with positive real part, a zero of $L_K(s,\chi)$ would force a
zero of $\zeta_L(s)$, since no factor on the right has a pole there.
The assertion in \nolinkurl{ExtendedRiemannHypothesis.lean}
\cite{Alpoge2026Statements,IIIBLeanSources} puts that zero on
the critical line. Its own assertion gives the trivial-character case.

Removing an unramified Euler factor multiplies the function by
$1-\alpha(\mathrm N\mathfrak p)^{-s}$, with $|\alpha|=1$.
Any zero of this polynomial in $(\mathrm N\mathfrak p)^{-s}$ has
$\operatorname{Re}s=0$. Finite omission therefore introduces no zero in
the asserted half-plane.
\end{proof}

\section{Finite-image Artin representations}

\begin{proposition}[Artin zero locations]
\leavevmode\clubpenalty=10000\relax\label{prop:alp-artin-grh}\ignorespaces
Let $\rho$ be a finite-dimensional complex representation of a finite
Galois group $G=\operatorname{Gal}(L/K)$, and let
$m=\dim\rho^G$. Then
\[
       (s-1)^mL_K(s,\rho)
\]
extends to an entire function, is nonzero at one, and has all its zeros
with positive real part on $\operatorname{Re}s=\tfrac12$.
Here the Euler factor at a prime $\mathfrak p$ is defined on the inertia
invariants, as in the \texttt{ArtinHolomorphy.lean}.
\end{proposition} \sourcecredit{The inputs are \citet[Chapter~VIII, \S10]{AnalyticMilneCFT2020}.} \paragraph{Proof idea.} The regular representation contains every irreducible with positive
multiplicity. Its inertia-invariant determinants identify the full
Dedekind Euler product, so holomorphy prevents cancellation of a zero.
For a general representation, remove exactly the poles contributed by
its trivial summands.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:alp-artin-grh:proof}
Write the regular representation as
$\bigoplus_{\pi\in\widehat G}\pi^{\oplus\dim\pi}$.
The same inertia-coset calculation as above gives the Artin factorization
\[
 \zeta_L(s)=\zeta_K(s)
       \prod_{\substack{\pi\in\widehat G\\\pi\ne1}}
                      L_K(s,\pi)^{\dim\pi}.
\]
The character-theoretic construction and induction identity are explained
for the displayed unramified factors in \cite[Chapter~VIII, \S10]{AnalyticMilneCFT2020}. The inertia-invariant calculation just given supplies the ramified factors.
The Artin holomorphy input \cite{Alpoge2026Statements,IIIBLeanSources} makes each nontrivial irreducible factor
entire, in exactly this ramified Euler-factor convention. Comparing the
nonzero residues at one shows that their product at one is nonzero,
hence every such factor is nonzero there. Away from one, a zero of one
of these factors in the positive half-plane forces a zero of $\zeta_L$.
The extended Riemann hypothesis puts it on the critical line.

Maschke's theorem decomposes $\rho$ as a direct sum of irreducibles.
Its trivial summand has multiplicity $m$, and its Artin function is the
product of the corresponding factors. Multiplying its $m$ Dedekind
poles by $(s-1)^m$ proves the entire continuation and the nonvanishing
at one. The asserted zero locations follow factor by factor. No
automorphy assertion for an infinite-image representation is used.
\end{proof}

\section{A Gaussian quadratic comparison}

The preceding finite-order consequence removes the zero hypothesis in
Gao--Zhao's Gaussian quadratic murmuration theorem. This is a comparison
family for the later cubic and quartic rational twists. The averaging
parameters in this result range over the two-dimensional Gaussian lattice.

Let $K=\mathbb Q(i)$, $\mathcal O=\mathbb Z[i]$ and $\lambda=1+i$.
Primary means congruent to $1$ modulo $\lambda^3$; $\mu_K$ denotes the
Gaussian ideal M\"obius function, evaluated at a primary generator when
one is specified. The quadratic residue symbol is extended by zero on
nonunits. For a nonnegative $\Phi\in C_c^\infty((0,\infty))$, set
\[
 \widetilde\Phi(t)=\int_{\mathbb R^2}
       \Phi(x^2+y^2)e^{-2\pi i ty}\,dx\,dy
\]
and, for $u>0$ and $3/4<\delta<1$, define
\[
 M_\Phi(u,X,\delta)=\frac{\log X}{X^{1+\delta}}
 \sum_{\substack{\varpi\ \text{primary prime}\\
           uX\le\mathrm N\varpi\le uX+X^\delta}}
 \sum_{\substack{c\in\mathcal O\\(c,\lambda)=1}}
 \mu_K(c)^2\Phi\!\left(\frac{\mathrm Nc}{X}\right)
       \left(\frac{i\lambda^5c}{\varpi}\right)_2
       \sqrt{\mathrm N\varpi}.
\]

\begin{corollary}[Gao--Zhao under the Dedekind zeta hypothesis]
\leavevmode\clubpenalty=10000\relax\label{cor:alp-gaussian-quadratic-murmuration}\ignorespaces
The limit of $M_\Phi(u,X,\delta)$ as $X\to\infty$ exists and is
\[
 M_\Phi(u)=\frac14
  \sum_{l\ \text{primary}}\frac{\mu_K(l)}{\mathrm N(l)^2}
  \sum_{\substack{k\in\mathcal O\\k\ne0}}
       (-1)^{\mathrm Nk}
       \widetilde\Phi\!\left(
          \frac{\mathrm Nk}{\sqrt{2u}\,\mathrm Nl}\right).
\]
The inner sum is taken first. Moreover,
\[
  \lim_{u\downarrow0}M_\Phi(u)=0,
  \qquad
  \lim_{u\to\infty}M_\Phi(u)
       =-\frac{\widetilde\Phi(0)}{3\zeta_K(2)}.
\]
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~1.1 and proof, \S\S2--3, pp.~1--9]{AnalyticGaoZhao2026}.} \paragraph{Proof idea.} Keep Gao--Zhao's Gaussian lattice, smoothing and prime interval unchanged.
Their nonprincipal characters have finite order, so the preceding Hecke
result supplies precisely their zero hypothesis. The final constants
are checked in the square-frequency term and in the small-parameter
Mellin residue.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:alp-gaussian-quadratic-murmuration:proof}
These are the formulas of Gao--Zhao
\cite[Theorem~1.1 and proof, \S\S2--3, pp.~1--9]{AnalyticGaoZhao2026}.
We check the imported hypothesis, rather than changing their averaging
measure. Their Section~2.1 identifies the quadratic symbols as Hecke
characters of trivial infinity type. Every nonprincipal prime sum to
which they apply GRH in (3.4)--(3.5) and in the nonsquare Poisson
frequencies is therefore a finite-order Hecke character. Their principal
prime-ideal estimate (3.11) uses $\zeta_K$. All these hypotheses follow
from Proposition~\ref{prop:alp-finite-hecke-grh}.

For the route through their proof, the squarefree sieve is split at
$\mathrm Nl=X^{1/4}$. The GRH character bound makes the large-square
tail and the nonsquare Poisson frequencies tend to zero when
$\delta>3/4$. Quadratic Poisson summation on $\mathbb Z[i]$ leaves the
square frequencies; the map $k\mapsto k^2$ has multiplicity two,
giving the factor $1/4$ after the Poisson normalization. Their alternating
theta estimate makes the resulting outer $l$-series uniformly
convergent on compact $u$-intervals. The principal prime-ideal theorem
then gives the displayed limit. The same alternating estimate gives the
large-$u$ limit, using
\[
 \sum_{l\ \text{primary}}\frac{\mu_K(l)}{\mathrm N(l)^2}
       =\frac{4}{3\zeta_K(2)}.
\]
For small $u$, Section~3.4 introduces
\[
 B(s)=\frac{1-2^{-s}}{1-2^{-s-1}}\frac{\zeta_K(s)}{\zeta_K(s+1)}.
\]
It is $B(s/2)$, rather than the Mellin transform $\widehat\Phi(s)$,
that has the pole at $s=2$. In Gao--Zhao's notation, (3.25) and (3.31) give
\[
 \mathop{\rm Res}_{s=2}B(s/2)=\frac{\pi}{3\zeta_K(2)},\qquad
 \widehat\Phi(2)=\frac{\widetilde\Phi(0)}{2\pi}.
\]
Thus the residue term in (3.23) is
$2\pi\widehat\Phi(2)/(3\zeta_K(2))=\widetilde\Phi(0)/(3\zeta_K(2))$,
which cancels the preceding constant. The remaining contour integral is
$O(u^{1/8})$. Here (3.13) is read with $X=1$, and the extra factor
$2\pi/6$ in the middle expression of (3.30) is omitted, as the residue
calculation requires. Polynomial growth estimates in the contour shift
are taken on its fixed strip away from the pole. The character estimates
retain the fixed power of $1+i$ in the modulus and allow logarithmic
losses, absorbed into $X^\varepsilon$; the strict inequality $\delta>3/4$ is unchanged.
Their Sections~3.1--3.2 pass to a primary squarefree representative;
here all four unit classes are kept in that change of representatives,
since the parameter sum runs over every associate, and this costs only a
fixed factor in the bound.
Thus their proved conditional theorem becomes the asserted theorem
in the prescribed base. No statement about a family with rational
twisting parameters, or about angular Hecke characters, follows from
this change of hypotheses.
\end{proof}

\chapter{Kummer completions and the finite-depth quantifier}
\label{ch:kummer-finite-depth}
\chaptermark{Kummer completions and finite-depth limits}
\begin{readerhead}
\rhitem{The question.}
Three of his notes meet here. Cote~141 (scans~2, 4 and~6) sets side by side the Kummer theory of a discrete
valuation ring and the obstruction, on a general base, to writing a root torsor by a global unit
\cite{GrothCote141}. Cote~142 (scans~66--86) studies how the Galois group moves a path between two rational
points, with the displacement measured at either endpoint \cite{GrothCote142}. Cote~143 (scans~6--11) restricts
his construction at a boundary point to curves and asks for a more careful one \cite{GrothCote143}. The chapter
then describes the group in which the abelian coordinates of a section of the line minus three points live, and
isolates the logical point on which Chapters~\tref{ch:ordinary-kummer-tests}
and~\tref{ch:integral-nilpotent-obstructions} turn.

\rhitem{What it proves.}
The tame quotient of the Galois group of a henselian discretely valued field, with its character
(Proposition~\tref{prop-i141-tame-character}); the exact sequence in which \(\operatorname{Pic}(S)[n]\) measures
the \(\mu_n\)-torsors that do not come from units (Proposition~\tref{prop-i141-kummer-picard}), with an elliptic
curve on which this happens (Example~\tref{ex-i141-elliptic-picard}); the cocycles of a path in both conventions
(Proposition~\tref{prop-g14204-path-displacement}), and that two rational points of \(\mathbb G_m\) with the same
classes at all levels are equal (Corollary~\tref{cor-g14204-rational-endpoints}).
For a variety immersed in a semiabelian variety over a field finitely generated over
$\mathbb Q$, abelianized paths already separate rational points. Identifying a Galois
element from its action is a different matter, as the quintic example shows. Then the completion
\(\widehat{\mathbb Q^\times}=\varprojlim_n\mathbb Q^\times/\mathbb Q^{\times n}\): its elements are a sign and a
family of valuations \(v_q\in\widehat{\mathbb Z}\), all but finitely many of them divisible by any given \(n\)
(Proposition~\tref{inv:kummer-model}); the group is not compact; a class with integer valuations and finite
support is the class of a rational number (Corollary~\tref{inv:finite-support}). The set of pairs that are, at
every prime \(p\), the classes of some \(x_p\) and \(1-x_p\) (the \emph{ordinary} pairs) is not compact either,
nor is its subset of pairs that lift to a section of a given nilpotent quotient
(Proposition~\tref{prop-ordinary-noncompact}); for one fixed pair, on the other hand, the lifts form compact
spaces (Proposition~\tref{inv:compact-inverse-system}).

\rhitem{What it rests on.}
SGA~1 for tame ramification and Kummer theory \cite[Exp.~XI, \S6]{SGA1}; Stix's description of the sections of
\(\mathbb G_m\) by completed units \cite[\S2.3]{StixBirational2015}; Chebotarev's theorem, for the statement
that a nontrivial class is seen at a positive proportion of the primes
(Proposition~\tref{prop-ordinary-density-detection}).

\rhitem{What stays open.}
The last section states the question that the tome does not answer: is there one ordinary pair, with infinitely
many primes in the support of both coordinates, that lifts to sections of the nilpotent quotients of every class?
That some pair lifts to each class separately is proved in Chapter~\tref{ch:integral-nilpotent-obstructions};
since the pairs do not form a compact set, this gives no single pair.
\end{readerhead}

\noindent\textit{Methods: tame inertia, the Kummer exact sequence,
path torsors, unique factorization, lifting the exponent, and
compact inverse limits.}

A Kummer coordinate can record a local valuation, a global
line-bundle obstruction, or the arithmetic displacement of a path.
We first distinguish these meanings. Over a henselian trait, roots
of a parameter describe tame inertia with its cyclotomic action.
On a scheme, the Picard group measures the failure of every root
torsor to come from a global unit. For two rational endpoints on
\(\mathbb G_m\), compatible root covers recover the ordinary
Kummer classes and separate the endpoints.

The power completion of \(\mathbb Q^\times\) then provides the
abelian parameter space for sections of the thrice-punctured line.
For every exponent \(n\geq2\), its power quotient is discrete
and infinite.
An ordinary pair has, at every finite prime \(p\), the two Kummer
coordinates of some \(x_p\in\mathbb Q_p\setminus\{0,1\}\);
its valuation coordinates are therefore ordinary integers.
The exact topology and denominator calculations below explain
why separate existence assertions at every finite nilpotence
depth do not supply one parameter surviving all depths.

\paragraph{Route through the arguments.}
\begin{enumerate}
\item Units acquire prime-to-residue-characteristic roots over a
strict henselian trait. The valuation quotient is therefore cyclic,
and tame inertia retains the Galois action on roots of unity.
\item The global Kummer sequence has cokernel
\(\operatorname{Pic}(S)[n]\). On an explicit elliptic curve,
a nonprincipal divisor whose double is principal gives a root
torsor which no global unit represents.
\item The identity \(\sigma(l)=l f_l(\sigma)\) gives the cocycle
and path-change formulas. On power covers of \(\mathbb G_m\),
ordinary valuations and the sign show that equality at all
Kummer levels forces equality of rational endpoints.
\item Unique factorization describes the entire power completion
as sign and valuation coordinates with finite support modulo
each exponent. Infinite discrete squareclass tails then show
why the parameter space is not compact.
\item The odd-prime and dyadic lifting-the-exponent formulas give
the exact denominator valuations. Their coordinatewise
intersection leaves only one prime-adic factor at each support
prime, and meets ordinary integral valuation data trivially.
\item For a fixed parameter, compact level spaces admit compatible
lifts by the finite-intersection property. Higher-weight cocycles
are compact because tame inertia eliminates ramification away
from one fixed finite set and Hermite--Minkowski makes each
finite-coefficient level finite. This argument does not choose
the parameter to which those levels belong.
\item A fixed-root-free radical action and Chebotarev detect any
nontrivial completed rational multiplicative class on a positive
density of primes. The finite-depth constructions then
give ordinary pairs approaching an excluded rational pair,
which proves the stated noncompactness at every fixed depth.
\end{enumerate}

The local and global Kummer sources are
\cite[Exposé~XI, section~6]{SGA1} and the manuscript passages
\cite[cote~141, scans~2, 4, 6]{GrothCote141},
\cite[cote~142, scans~70, 78--79, 84]{GrothCote142}.
The finite-divisor and completed-unit method over \(\mathbb Q\)
appears in \cite[section~2.3, Proposition~2 and its proof,
author p.~4]{StixBirational2015}.
Inverse limits and pro-class completions are treated in
\cite[sections~1.3--1.4, pp.~7--9]{ResidualRibes2012}.
The final finite-depth assertions use the previously established
constructions at their stated scopes. Existence of one fixed
ordinary pair of infinite support with integral lifts at every
nilpotence depth remains a separate question.

\section{Local inertia and the global Picard obstruction}
\label{sec-i141-valuation}

A local parameter supplies a valuation and a family of root covers.
The relevant local Galois group remembers the action on the roots of
unity, whereas a global root torsor can also remember a nontrivial
line bundle. These are the two issues placed beside one another in
Grothendieck's manuscript \cite[cote~141, scans~2, 4, 6]{GrothCote141}.
We separate them before passing to the completion of a number field.

\begin{proposition}[The tame local character]
\leavevmode\clubpenalty=10000\relax\label{prop-i141-tame-character}\ignorespaces
Let \(R\) be a henselian discrete valuation ring, with fraction field
\(K\), residue field \(k\), and residue characteristic \(p\).
In the notation \(G_K=\operatorname{Gal}(K^{\mathrm{sep}}/K)\), let
\(I\) be inertia and \(P\) wild inertia. If \(p=0\), set \(P=1\)
and allow every positive integer in the inverse limit below.
There is an exact sequence
\[
  1\longrightarrow I/P\longrightarrow G_K/P
   \longrightarrow G_k\longrightarrow1,
  \qquad
  I/P\simeq\varprojlim_{(n,p)=1}\mu_n(k^{\mathrm{sep}}).
\]
The second isomorphism respects the conjugation action of \(G_k\)
and its natural action on roots of unity.
For a uniformizer \(\pi\), its component of order \(n\) is
\[
  \theta_n(\sigma)
       =\frac{\sigma(\pi^{1/n})}{\pi^{1/n}}
       \qquad(\sigma\in I).
\]
Here the ratio is identified with its reduction in
\(\mu_n(k^{\mathrm{sep}})\); reduction is an isomorphism on
these prime-to-\(p\) roots of unity by Hensel's lemma.
The character is independent of the choices of the uniformizer and
its root. In particular, if \(k\) is algebraically closed and \(p=0\),
then \(G_K\simeq\varprojlim_n\mu_n(k)\).
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~58.13.5, Tag~0BUA; Lemmas~15.117.2 and
15.117.7, Tags~09EV and 0EXW]{C4StacksKummerTame2026}.} This is the classical tame-inertia theorem, in the henselian
form of \cite[Lemma~58.13.5, Tag~0BUA; Lemmas~15.117.2 and
15.117.7, Tags~09EV and 0EXW]{C4StacksKummerTame2026}.
The choice-independence can be seen directly in the strict
henselization: a unit has an \(n\)-th root there when \(n\) is
prime to \(p\), so changing \(\pi\) changes no inertia character.
Inertia fixes the prime-to-\(p\) roots of unity, so changing the
chosen root has no effect either. Conjugation acts on the displayed
ratio by its action on roots of unity.
The theorem identifies an orientation module; an identification
with a product of copies of \(\mathbb Z_\ell\) additionally chooses
compatible generators.

The sequence in manuscript 141/004 is compressed notation for this
local picture. In positive residue characteristic its tame
interpretation requires the quotient by \(P\).
Already over \(K=\overline{\mathbb F}_p((t))\), the equation
\(z^p-z=t^{-1}\) gives a nontrivial cyclic extension of degree \(p\):
if a solution lay in \(K\), a negative valuation would give
\(p\,v(z)=-1\), while a nonnegative valuation could not give
\(v(t^{-1})=-1\). All roots differ by elements of \(\mathbb F_p\),
so the splitting group is a subgroup of its additive group;
the absence of a root in \(K\) forces its order to be \(p\).
This extension lies outside the prime-to-\(p\)
root tower. Thus the tame qualification changes the group under
discussion, rather than merely its notation.
The invertibility of the exponent has a separate role:
\(1+t\) is not a \(p\)-th power in
\(\overline{\mathbb F}_p((t))\), since a \(p\)-th power Laurent
series has only exponents divisible by \(p\).
Thus unit divisibility also fails at the excluded exponent \(n=p\).

\begin{example}[The valuation calculation over Laurent series]
\leavevmode\clubpenalty=10000\relax\label{ex-i141-laurent-valuation}\ignorespaces
For \(K=\mathbb C((t))\) and every \(n\geq1\), valuation induces
\[
  K^\times/K^{\times n}\xrightarrow{\ \sim\ }\mathbb Z/n\mathbb Z.
\]
The class of \(t\) generates the quotient, and
\(K(t^{1/n})/K\) is a cyclic, totally ramified extension of degree
\(n\). The compatible root covers recover the entire absolute
Galois group as \(\varprojlim_n\mu_n(\mathbb C)\).
More generally, if \(f=t^m u\), with \(m\in\mathbb Z\) and
\(u\in\mathbb C[[t]]^\times\), put \(d=\gcd(n,m)>0\).
The radical algebra \(K[z]/(z^n-f)\) has rank \(n\), but it has
exactly \(d\) connected components, each a field of degree
\(n/d\) over \(K\). The order of \([f]\) in
\(K^\times/K^{\times n}\) is \(n/d\). \end{example} \sourcecredit{The inputs are \citet[Proposition~1.16 and the unique-factorization-domain
extension following its proof, pp.~12--13]{sel-MilneFT}.} \paragraph{Proof idea.} Simple-root Hensel lifting removes the unit factor. The remaining
monomial exposes both the valuation class and the connected
components: Bézout's identity recovers the uniformizer root in
each component.

\begin{proof}
Write \(f=t^m u\), with \(m\in\mathbb Z\) and
\(u\in\mathbb C[[t]]^\times\).
Choose \(b_0\in\mathbb C^\times\) with \(b_0^n=u(0)\).
The derivative \(n b_0^{n-1}\) is nonzero, so Hensel's lemma
lifts \(b_0\) to \(b\in\mathbb C[[t]]^\times\) with \(b^n=u\).
Consequently \(f\) is an \(n\)-th power precisely when \(n\mid m\);
this proves the asserted quotient and its generator.
The polynomial \(Z^n-t\) is Eisenstein at \(t\)
\cite[Proposition~1.16 and the unique-factorization-domain
extension following its proof, pp.~12--13]{sel-MilneFT},
and all its roots
are \(\zeta t^{1/n}\) with \(\zeta\in\mu_n(\mathbb C)\).
Its degree is therefore \(n\), its Galois group is \(\mu_n(\mathbb C)\),
and \(t^{1/n}\) is a uniformizer in the extension.
The assertion about the absolute Galois group is
Proposition~\ref{prop-i141-tame-character}
with trivial residue Galois group and no wild inertia.

For the general radical algebra, the root of \(u\) already
constructed reduces its equation to \(z^n=t^m\).
Write \(n=de\), \(m=dr\), so that \(\gcd(e,r)=1\).
Over \(K\),
\[
   z^n-t^m=\prod_{\xi\in\mu_d(\mathbb C)}
                    (z^e-\xi t^r).
\]
Choose \(\rho=t^{1/e}\) and \(\eta\in\mathbb C^\times\)
with \(\eta^e=\xi\). A root of the factor indexed by \(\xi\)
is \(\alpha=\eta\rho^r\).
Integers \(a,b\) satisfying \(ar+be=1\) give
\(\rho=(\alpha/\eta)^a t^b\).
Thus \(K(\alpha)=K(\rho)\), which has degree \(e\) by the
uniformizer calculation above. Every factor is irreducible of
degree \(e\), and the distinct factors are coprime.
The Chinese remainder theorem gives exactly \(d\) field
components. Finally, the residue of \(m\) in \(\mathbb Z/n\mathbb Z\)
has order \(n/d\), as claimed.
This includes \(n=1\), and for \(m=0\) it gives \(d=n\)
and \(n\) copies of \(K\), not a field extension of degree \(n\).
\end{proof}

Local inertia does not by itself prove injectivity of a peripheral
map into an arbitrary global fundamental group.
In manuscript 143/008 and again in 143/011, Grothendieck restricts
the boundary-point construction under discussion to curves, or
asks for a more careful construction using local or henselian
traits \cite[cote~143, scans~6--11, especially~8 and~11]{GrothCote143}.
The local result above makes no higher-dimensional peripheral
injectivity assertion.

\begin{proposition}[The global Kummer sequence]
\leavevmode\clubpenalty=10000\relax\label{prop-i141-kummer-picard}\ignorespaces
Let \(S\) be a scheme and let \(n\geq1\) be invertible on \(S\).
There is a natural exact sequence
\[
  0\longrightarrow
  \frac{\Gamma(S,\mathcal O_S^\times)}
       {\Gamma(S,\mathcal O_S^\times)^n}
  \longrightarrow H^1_{\text{ét}}(S,\mu_n)
  \longrightarrow\operatorname{Pic}(S)[n]
  \longrightarrow0.
\]
A class in the middle is represented by an invertible sheaf
\(L\) and a trivialization \(\alpha:L^{\otimes n}\simeq\mathcal O_S\),
up to isomorphism of such pairs.
It comes from a global unit if and only if \(L\) is trivial.
For arbitrary \(n\geq1\), the same statements hold with fppf
cohomology in place of étale cohomology.
\end{proposition}
\sourcecredit{The Kummer and Picard obstruction distinguishes global units from torsors in Grothendieck's construction; the precise inputs are \citet[Exposé~XI, Propositions~6.1 and~6.4, pp.~233--235]{SGA1}; \citet[Lemmas~59.28.1, 59.28.3 and 59.28.5, Tags~03PL,
040N and 040Q]{C4StacksKummerTame2026}; \citet[cote~141, scan~6]{GrothCote141}.} The exact sequence is the standard Kummer calculation
\cite[Exposé~XI, Propositions~6.1 and~6.4, pp.~233--235]{SGA1};
the pair description and its torsor construction are given in
\cite[Lemmas~59.28.1, 59.28.3 and 59.28.5, Tags~03PL,
040N and 040Q]{C4StacksKummerTame2026}.
Explicitly, the torsor consists of local generators \(s\) of \(L\)
such that \(\alpha(s^{\otimes n})=1\).
If \(e\) trivializes \(L\) and \(\alpha(e^{\otimes n})=a\),
its local equation is \(a z^n=1\). For invertible \(n\) this is a
finite étale cover of rank \(n\), with the evident free
\(\mu_n\)-action. A change of trivialization gives the usual
Kummer coboundary.
The map on Picard groups following the middle term is
multiplication by \(n\); hence the right-hand term of the short
sequence is its kernel. This is the interpretation of the
compressed Picard term in manuscript 141/006
\cite[cote~141, scan~6]{GrothCote141}.

\begin{example}[A double cover not represented by a global unit]
\leavevmode\clubpenalty=10000\relax\label{ex-i141-elliptic-picard}\ignorespaces
Let \(E/\mathbb C\) be the smooth projective curve
\[
  Y^2Z=X^3-XZ^2,
\]
let \(O=[0:1:0]\), and let \(Q=(0,0)\) on its affine chart.
The invertible sheaf \(L=\mathcal O_E(Q-O)\) is nontrivial and
\(L^{\otimes2}\simeq\mathcal O_E\).
It therefore defines a nontrivial étale \(\mu_2\)-torsor on \(E\)
which cannot be represented by an equation \(z^2=a\) with
\(a\in\Gamma(E,\mathcal O_E^\times)\).
Its total space is connected. \end{example} \sourcecredit{The inputs are \citet[Lemma~53.9.3, Tag~0BYD]{sel-Stacks}.} \paragraph{Proof idea.} The divisor of \(x\) supplies the required square trivialization.
Nontriviality of its square root reduces to the impossibility of a
function with just one simple pole: the even and odd pole orders
in the affine coordinate ring cannot cancel. The classical Kummer
sequence then turns this divisor calculation into a torsor.

\begin{proof}
On the affine chart the equation is \(y^2=x^3-x\).
Since \(x^3-x\) is not a square in \(\mathbb C(x)\), this equation
defines an integral curve.
Its partial derivatives cannot vanish simultaneously at a point
of the curve: \(y=0\) forces \(x\in\{0,1,-1\}\), where
\(3x^2-1\ne0\).
At \(O\), use \(v=X/Y\), \(w=Z/Y\). The equation becomes
\[
  w=v^3-vw^2,\qquad w(1+vw)=v^3.
\]
Its derivative with respect to \(w\) is \(1\) at \(O\), so \(v\)
is a local parameter and \(w\) has order \(3\).
Thus \(x=v/w\) has a pole of order \(2\), and \(y=1/w\)
a pole of order \(3\), at the unique point at infinity.
The smooth plane cubic has genus \(1\), by the plane-curve
genus formula \cite[Lemma~53.9.3, Tag~0BYD]{sel-Stacks};
together with \(O\), it is an elliptic curve.
At \(Q\), the function \(y\) is a local parameter and
\(x=y^2/(x^2-1)\) has order \(2\). These observations prove
\[
  \operatorname{div}(x)=2Q-2O,
\]
and hence \(L^{\otimes2}\simeq\mathcal O_E\).

To see that \(L\) itself is nontrivial, suppose that \(Q-O\)
were principal. A corresponding nonconstant function would be
regular on \(E\setminus\{O\}\) and have a pole of order \(1\) at
\(O\). Every such regular function is uniquely
\(a(x)+b(x)y\), with \(a,b\in\mathbb C[x]\).
The pole orders of its nonzero nonconstant summands are
\(2\deg a\) and \(2\deg b+3\), respectively.
They have different parity and cannot cancel.
A nonconstant function of this form therefore has pole order
at least \(2\), a contradiction.
The same calculation shows that a global regular function on
\(E\) is constant. In particular
\(\Gamma(E,\mathcal O_E^\times)=\mathbb C^\times\), whose elements
all have square roots.

Choose the trivialization of \(L^{\otimes2}\) furnished by \(x\)
and apply Proposition~\ref{prop-i141-kummer-picard}.
The resulting torsor maps to the nonzero class of \(L\), whereas
every global-unit class maps to zero. This proves both
nontriviality and the asserted failure of a global-unit equation.
If the degree-two étale torsor were disconnected, its two
nonempty components would each have degree \(1\) over the
connected curve \(E\). Each would be isomorphic to \(E\), giving
a section and making the torsor trivial. Thus its total space
is connected.
\end{proof}

An explicit model makes the same torsor and its normalization visible.
Consider the two affine charts
\[
 C_0:\ v^2=w^4-1,\qquad
 C_\infty:\ b^2=1-a^4,
 \qquad a=w^{-1},\quad b=v/w^2.
\]
They glue to a finite double cover of \(\mathbb P^1\), hence a
proper curve \(C\).
The polynomial \(w^4-1\) has simple roots, so it is not a square
in \(\mathbb C(w)\); this proves integrality.
The affine partial derivatives have no common zero on \(C_0\),
and \(2b\ne0\) at the two points \((a,b)=(0,\pm1)\).
Thus \(C\) is smooth.
The map
\[
  C_0\longrightarrow E,\qquad (w,v)\longmapsto(w^2,wv)
\]
extends on the infinity chart as
\([X:Y:Z]=[a:b:a^3]\); the equation of \(E\) becomes
\(a^3(b^2-1+a^4)=0\).
It is a finite morphism, since it is a nonconstant morphism
between proper integral curves
\cite[Lemma~53.2.4 and Theorem~53.2.6, Section~53.2,
Tag~0BXX]{C4StacksCurveModels2026}.
Its function field is \(\mathbb C(E)(w)\), with \(w^2=x\)
and \(v=y/w\). The involution
\((w,v)\mapsto(-w,-v)\) is nontrivial and fixes \(x,y\),
so the degree is exactly \(2\).
It has no affine fixed point and exchanges the two infinity
points. This gives another complete connected double-cover
description.

To identify its étale model precisely, multiplication by \(x\)
trivializes \(L^{\otimes2}\), and the algebra
\(\mathcal O_E\oplus L\), with product on \(L\otimes L\)
given by that trivialization, has generic equation \(w^2=x\).
For a local frame \(e\) with \(\alpha(e^2)=u\),
its algebra coordinate satisfies \(q^2=u\).
This is the norm-one torsor \(u z^2=1\) in
Proposition~\ref{prop-i141-kummer-picard}, by \(q=uz\);
the identification commutes with frame changes.
At \(Q\), take \(e=1/y\); at \(O\), take \(e=x/y\).
The two equations are respectively
\[
 q_Q^2=\frac{x}{y^2}=\frac1{x^2-1},
 \qquad
 q_O^2=x\left(\frac{x}{y}\right)^2=\frac{x^2}{x^2-1}.
\]
Their right-hand sides are units, with values \(-1\) and \(1\).
Away from \(Q,O\), the function \(x\) is already a unit.
The resulting finite cover is therefore étale everywhere.
It is normal and has the same function field as \(C\), so the
uniqueness of the nonsingular proper model identifies them
\cite[Theorem~53.2.6, Tag~0BXX]{C4StacksCurveModels2026}.
In contrast, the unnormalized equation \(w^2=x\) at \(Q\)
has special fiber \(w^2=0\) and is not étale there.
The local unit frames, or equivalently normalization, are essential.

The example is an explicit instance of the classical
line-bundle obstruction. Its local equations are Kummer equations;
their local generators do not glue to a trivialization of \(L\).
The valuation computation over a trait and the global Picard
calculation therefore answer different parts of the same question.

\section{Arithmetic displacement of a path}
\label{sec-g14204-path-displacement}

Let \(X/K\) be a geometrically connected variety and let
\(x,y\in X(K)\). Fix one separable closure \(\overline K\) and
use it for both geometric points.
An étale path from \(x\) to \(y\) is an isomorphism between the
geometric fiber functors on finite étale covers of \(X_{\overline K}\).
It transports the sheets of every such cover compatibly.
Write \(P_{y,x}\) for this profinite path torsor and
\(\Pi_x=\pi_1(X_{\overline K},x)\).
Composition is written from right to left.
Equivalently, \(P_{y,x}\) is the fiber over the identity
identification of constants in the arithmetic path torsor.
An arithmetic path inducing a different constants automorphism
does not belong to this fiber.
Because the endpoints are \(K\)-rational, \(G_K\) acts on
\(P_{y,x}\), \(\Pi_x\), and \(\Pi_y\), compatibly with composition.
This is an action on profinite paths; it requires no pointwise
Galois action on a chosen complex topological path.
Here \(H^1\) means continuous nonabelian cohomology: continuous
cocycles for the indicated action, modulo changes
\(f(\sigma)\mapsto a^{-1}f(\sigma)\sigma(a)\).

Grothendieck develops these displacement functions in manuscript
142/066--086, with the two multiplication conventions made explicit
in (29)--(30) of scan~78 and the change of path in (31) of scan~79
\cite[cote~142, scans~66--86]{GrothCote142}.

\begin{proposition}[Displacement, path change, and composition]
\leavevmode\clubpenalty=10000\relax\label{prop-g14204-path-displacement}\ignorespaces
For \(l\in P_{y,x}\), put
\[
  f_l(\sigma)=l^{-1}\sigma(l)\in\Pi_x,\qquad
  g_l(\sigma)=\sigma(l)l^{-1}\in\Pi_y.
\]
Then \(f_l\) is a continuous nonabelian \(1\)-cocycle, whereas
\(g_l\) satisfies the reversed-order identity
\[
 \begin{aligned}
  f_l(\sigma\tau)&=f_l(\sigma)\,\sigma(f_l(\tau)),\\
  g_l(\sigma\tau)&=\sigma(g_l(\tau))\,g_l(\sigma).
 \end{aligned}
\]
In particular \(g_l^{-1}\) is an ordinary \(1\)-cocycle.
If \(l'=la=bl\), with \(a\in\Pi_x\) and \(b\in\Pi_y\), then
\[
 \begin{aligned}
  f_{l'}(\sigma)&=a^{-1}f_l(\sigma)\,\sigma(a),\\
  g_{l'}(\sigma)&=\sigma(b)\,g_l(\sigma)b^{-1}.
 \end{aligned}
\]
Thus \([f_l]\in H^1(G_K,\Pi_x)\) depends only on the ordered
endpoints and the fixed arithmetic model, with the action based
at \(x\). For \(k\in P_{z,y}\) one has
\[
  \begin{aligned}
   f_{kl}(\sigma)&=l^{-1}f_k(\sigma)l\,f_l(\sigma),\\
   g_{kl}(\sigma)&=g_k(\sigma)\, k g_l(\sigma)k^{-1}.
  \end{aligned}
\]
A \(K\)-morphism of varieties carries all these identities to
the corresponding identities on its image.
\end{proposition}
\sourcecredit{Grothendieck gives the formulas in
\cite[cote~142, scans~70--72, (8)--(12), scans~78--80,
(29)--(34), and scan~84, (39)--(40)]{GrothCote142}.
For the arithmetic sequence and its geometric kernel see
\citet[Exposé~IX, Theorem~6.1 and Corollary~6.4]{SGA1}.}
\begin{proof}
For completeness, write \(\tau(l)=l f_l(\tau)\).
Applying \(\sigma\) gives
\(\sigma\tau(l)=l f_l(\sigma)\sigma(f_l(\tau))\);
left multiplication by \(l^{-1}\) proves the first identity.
Writing instead \(\tau(l)=g_l(\tau)l\) proves the second.
Inversion reverses the order of the factors, giving
\[
  g_l(\sigma\tau)^{-1}
   =g_l(\sigma)^{-1}\sigma\bigl(g_l(\tau)^{-1}\bigr).
\]
Substitution of \(la\), or of \(bl\), gives the two change-of-path
formulas. Finally,
\[
 \begin{aligned}
 (kl)^{-1}\sigma(kl)
 &=l^{-1}k^{-1}\sigma(k)\sigma(l)
   =l^{-1}f_k(\sigma)l\,f_l(\sigma),\\
 \sigma(kl)(kl)^{-1}
 &=\sigma(k)\sigma(l)l^{-1}k^{-1}
   =g_k(\sigma)\,k g_l(\sigma)k^{-1}.
 \end{aligned}
\]
All operations are continuous on the profinite path torsors.
A \(K\)-morphism commutes with the Galois action and path
composition, so applying its induced maps proves functoriality.
\end{proof}

The preliminary cocycle paragraph on scan~72 is cancelled.
Equations (29)--(30) on scan~78 retain the two multiplication orders.
For an explicit noncommutative check, let both the acting group
and its regular path bitorsor be \(S_4\), with conjugation action,
and set
\[
 l=(1\ 2),\qquad \sigma=(2\ 3),\qquad \tau=(2\ 4\ 3).
\]
Right-to-left multiplication gives
\[
 g_l(\sigma)=(1\ 2\ 3),\qquad
 \sigma(g_l(\tau))=(1\ 3\ 4).
\]
Their product in the correct order is
\(\sigma(g_l(\tau))g_l(\sigma)=(1\ 2\ 4)=g_l(\sigma\tau)\);
the reversed product is \((2\ 3\ 4)\).
Thus commutativity of a later Kummer quotient cannot justify
interchanging factors in the general path formula.

\paragraph{From a complex path to a profinite path.}
On scans~67--69 Grothendieck takes $K\subset\mathbb C$.
The two groups in (5) and (7) are $\operatorname{Aut}_K(\mathbb C)$
and $G_K$ respectively, with $\bar K$ the algebraic closure of $K$
in $\mathbb C$. On the objects over $\bar K$ the former acts through
the latter on the \emph{completed} groupoid. The distinction matters
both in the last line following (7) and in the conclusion on scan~86.

Here is the comparison. Base change from $\bar K$ to $\mathbb C$
preserves the finite étale covering category. Indeed, apply
Michèle Raynaud's cohomological properness theorem to
$X_{\bar K}\to\operatorname{Spec}\bar K$
\cite[Exposé~XIII, 1.1, 1.3, Remark~3.1.3 and
Corollary~3.2(2)(a), pp.~261--263, 302--303]{SGA1}.
The scheme is of finite type and the resolution hypothesis holds
in characteristic zero. In dimension at most one in the
\emph{cohomological} sense of 1.1 this gives base change for the
category of torsors under each finite constant group. Indeed the
two base fields are algebraically closed, so evaluation of the
equivalence of stacks on the geometric point gives the asserted
equivalence of categories of torsors. Apply this to the torsor of
numberings of the sheets of a degree-$n$ cover, under $S_n$.
This gives essential surjectivity. For full faithfulness, maps
between two covers are sections of the finite étale scheme of maps
between their fibres. Such sections are unchanged by extension of
algebraically closed fields, by the degree-zero assertion of
Corollary~3.2(1). The identifications respect the fibres at
$\bar K$-points. In particular automorphisms fixing $\bar K$ act
trivially on their geometric paths.

Now use Riemann existence
\cite[Exposé~XII, Theorem~5.1 and Corollary~5.2, pp.~251--254]{SGA1}.
An ordinary path $p$ identifies all ordinary paths from $x$ to $y$
up to homotopy with $p\pi_1(X(\mathbb C),x)$. Completing the group
on the right gives $P_{y,x}$. The left action is already determined,
since conjugation by $p$ identifies the two loop groups and extends
to their completions. A change of $p$ translates this description.
Only density of the image is needed, as the margin on scan~68
observes. On $\mathbb G_m$ the positive loop gives $1$ in
$\widehat{\mathbb Z}(1)$ after choosing the usual complex roots of
unity. A Galois element over $\mathbb Q$ taking a primitive fifth
root to its square sends the loop to a profinite unit congruent to
$2$ modulo $5$. The only integers that are profinite units are
$\pm1$. Thus even a loop at a rational point can leave the image
of the ordinary paths. For these distinctions see also
\cite[Notes on scans~68--69]{IIIBPathNotes}.

\paragraph{Transport and reversal.}
Put $\phi_l(a)=lal^{-1}$. In (9) it is $g_l(\sigma)$ that equals
$\phi_l(f_l(\sigma))$. To relate the two ordinary cocycles of
(29)--(30) one still has to invert. Moreover
\[
  \sigma(\phi_l(a))
   =l f_l(\sigma)\,\sigma(a)\,f_l(\sigma)^{-1}l^{-1}.
\]
Thus $\phi_l$ is equivariant when the action at $x$ is twisted by
$\operatorname{Int}(f_l(\sigma))$. Direct substitution gives the
margin of scan~80,
\[
 f_{l^{-1}}(\sigma)=g_l(\sigma)^{-1},\qquad
 g_{l^{-1}}(\sigma)=f_l(\sigma)^{-1}.
\]
A fixed geometric path exists exactly when $[f_l]$ is trivial,
by the change-of-path formula. This is the bitorsor interpretation
of the margin on scan~78
\cite[Notes on scans~78--80]{IIIBPathNotes}.
Tome~III.A, Chapter~15, uses the same identities to compare markings.
Here we shall use the paths to distinguish their endpoints.

\paragraph{How many displacements suffice?}
Fix $\sigma$ and a finite nonempty set $I$ of rational points.
Choose $o\in I$, paths $p_i:o\to i$ with $p_o=1$ and a set of
topological generators of $\Pi_o$. The images of those generators
and of the $p_i$ determine the action on the full profinite groupoid
on $I$. Indeed every $i\to j$ is uniquely $p_j h p_i^{-1}$ with
$h\in\Pi_o$. Continuity fixes the image of $h$, and (8) gives the
image of each chosen arrow from its displacement. This proves the
assertion on scans~71 and~85--86. The path data occupy the torsors
of (41) on scan~85. The next display, also numbered (41) and then
referred to as (42), gives their displacements. Even a finite
list of such values usually calls for infinitely many finite
quotients. And a symmetry permuting $I$ can move $o$, which explains
the advantage of retaining several objects.

Scans~73--77 give another choice of arrows. For a continuous map
$p:T\to X(\mathbb C)$ from a nonempty path-connected simply
connected space, let $l_{b,a}$ be the image of the unique path
class $a\to b$ in $T$. Transport by the $l_{b,a}$ identifies
the completed groups at the $p(a)$ with one group. Concretely its
elements are families $(h_a)$ with
$h_b=l_{b,a}h_a l_{b,a}^{-1}$, so evaluation at any $a$ is an
isomorphism. For $p(a),p(b)$ rational, the values $f_{l_{b,a}}$
at $a$ and $g_{l_{b,a}}$ at $b$ specify the same element
$d_{b,a}$ of that group. The composition formula gives
\[
 d_{c,a}=d_{c,b}d_{b,a},\qquad
 d_{b,a}=d_{b,r}d_{a,r}^{-1}
\]
for fixed $\sigma$ and a reference lift $r$ with rational image.
One retains the lifts $a,b$ even when $p$ is not injective. For
$T_\alpha\subset T_\beta$ a compatible family restricts from
$\beta$ to $\alpha$. Its inverse is the map needed to carry an
$\alpha$-value to a $\beta$-value in (27). This accounts for
the two directions in (26)--(27)
\cite[Notes on scans~73--75]{IIIBPathNotes}.

For example, let the interiors of simply connected, path-connected
pieces cover $X(\mathbb C)$. Suppose $I$ meets every path component
of each pairwise overlap of the pieces. Subdivide a path with
endpoints in $I$ into arcs in successive pieces. At each break
join the break point within the overlap to a point of $I$, inserting
that short joining path and its inverse. Each modified arc now
represents the prescribed class in its piece between marked points.
Thus the local displacements determine every displacement on $I$,
first for ordinary paths and then by density. This is the generation
step in the groupoid form of van Kampen's theorem
\cite[\S3 and \S\S5--6, pp.~391--392, 397--399]{IIIBBrown}.
Mere nonemptiness of the marked set on each piece would leave a
gap at the breaks. Nor can one count on rational points in every
small neighbourhood, as $\mathbb A^1(\mathbb Q)\subset\mathbb R$
shows. The finite closed cover mentioned on scans~76--77 needs
a separate descent argument. Subdivision as above uses the
interiors hypothesis \cite[Notes on scans~76--77]{IIIBPathNotes}.

\begin{example}[Roots of two and the cyclotomic action]
\leavevmode\clubpenalty=10000\relax\label{ex-g14204-roots-two}\ignorespaces
On \(\mathbb G_{m,\mathbb Q}\), use the rational endpoints
\(1\) and \(2\). After fixing \(\overline{\mathbb Q}\subset\mathbb C\),
choose the positive real roots
\(\alpha_n^n=2\), so that
\(\alpha_{mn}^{\,m}=\alpha_n\).
The displacement on the cover \(z^n=t\), based above \(1\) at \(1\),
is
\[
  \kappa_{2,n}(\sigma)
    =\frac{\sigma(\alpha_n)}{\alpha_n}\in\mu_n.
\]
Changing \(\alpha_n\) to \(\zeta_n\alpha_n\) changes this function
by the coboundary \(\sigma(\zeta_n)/\zeta_n\).
The Galois action on \(\mu_n\) is essential in the cocycle identity. \end{example} \sourcecredit{The inputs are \citet[Exposé~XIII, Corollary~2.12 and its characteristic-zero
proof, pp.~290--292]{SGA1}; \citet[Proposition~1.16 and proof, pp.~12--13]{sel-MilneFT}.} \paragraph{Proof idea.} Power covers recover the geometric path torsor, so the Galois
displacement is visible on the image of one root. The cubic
splitting field makes the coefficient action nontrivial and shows
why the same function cannot be treated as an untwisted homomorphism.

\begin{proof}
The fiber over \(2\) of \(z^n=t\) is a \(\mu_n\)-torsor.
An equivariant transport from the fiber over \(1\) is determined
by the image \(\alpha_n\) of \(1\); comparing its Galois conjugate
with it gives exactly the displayed ratio.
The compatible covers are cofinal among connected geometric covers
of \(\mathbb G_m\) in characteristic zero, by the
genus-zero, two-puncture case of
\cite[Exposé~XIII, Corollary~2.12 and its characteristic-zero
proof, pp.~290--292]{SGA1}.
Thus a compatible system describes the full geometric path torsor.
Direct calculation gives
\[
 \kappa_{2,n}(\sigma\tau)
   =\kappa_{2,n}(\sigma)\,
      \sigma\bigl(\kappa_{2,n}(\tau)\bigr),
\]
and replacing the root gives the stated coboundary.

At level \(3\), take the real cube root \(\alpha\) of \(2\) and a
primitive cube root of unity \(\zeta\).
Eisenstein's criterion makes \(Z^3-2\) irreducible over \(\mathbb Q\)
\cite[Proposition~1.16 and proof, pp.~12--13]{sel-MilneFT}.
The fields \(\mathbb Q(\alpha)\) and \(\mathbb Q(\zeta)\) have
coprime degrees, so their compositum has degree \(3\) over
\(\mathbb Q(\zeta)\). Hence it has an automorphism
\(\tau(\alpha)=\zeta\alpha\), \(\tau(\zeta)=\zeta\).
Complex conjugation \(c\) fixes \(\alpha\) and sends
\(\zeta\) to \(\zeta^{-1}\). The displacement satisfies
\[
   \kappa_{2,3}(\tau)=\zeta,\qquad
   \kappa_{2,3}(c)=1,\qquad
   \kappa_{2,3}(\tau c)=\zeta,\qquad
   \kappa_{2,3}(c\tau)=\zeta^{-1}.
\]
It is therefore not a homomorphism to a coefficient group with
trivial action; the cyclotomic action accounts for the difference.
\end{proof}

The compatible system gives a continuous cocycle
\[
 \kappa_2:G_{\mathbb Q}\longrightarrow
 \widehat{\mathbb Z}(1)=\varprojlim_n\mu_n,\qquad
 \kappa_2(\sigma)=\bigl(\kappa_{2,n}(\sigma)\bigr)_n.
\]
The coordinates satisfy the transition equations because the roots
do; each coordinate factors through a finite Galois extension.
This proves continuity for the inverse-limit topology.
The same construction works for any \(a\in\mathbb Q^\times\).
To construct compatible roots without a positivity convention,
start with \(\beta_{1!}=a\), choose
\(\beta_{(r+1)!}^{\,r+1}=\beta_{r!}\), and define
\(\beta_n=\beta_{r!}^{\,r!/n}\) whenever \(n\mid r!\).
The recursive equations make this independent of \(r\).
Two compatible families differ by one element
\(\epsilon\in\widehat{\mathbb Z}(1)\), and their cocycles differ
by the single coherent coboundary \(\sigma(\epsilon)/\epsilon\).
Products of root families show that \(a\mapsto[\kappa_a]\) is a
homomorphism into \(H^1_{\mathrm{cts}}
(G_{\mathbb Q},\widehat{\mathbb Z}(1))\).
This is the compatible-root form of the classical Kummer method
\cite[Exposé~XI, Propositions~6.1 and~6.4 and Corollary~6.5,
pp.~233--235]{SGA1}.

\begin{corollary}[Rational endpoints are separated at all Kummer levels]
\leavevmode\clubpenalty=10000\relax\label{cor-g14204-rational-endpoints}\ignorespaces
Fix \(1\) as basepoint on \(\mathbb G_{m,\mathbb Q}\).
If \(a,b\in\mathbb Q^\times\) give the same displacement classes in
\(H^1(G_{\mathbb Q},\mu_n)\) for every \(n\geq1\), then \(a=b\).
Consequently both the diagonal map
\[
 \mathbb Q^\times\longrightarrow
 \varprojlim_n\mathbb Q^\times/(\mathbb Q^\times)^n
\]
and the compatible-root map
\(\mathbb Q^\times\to
H^1_{\mathrm{cts}}(G_{\mathbb Q},\widehat{\mathbb Z}(1))\)
are injective.
\end{corollary}
\sourcecredit{For the finite Kummer sequence see \citet[Exposé~XI, Propositions~6.1 and~6.4 and Corollary~6.5,
pp.~233--235]{SGA1}. For the endpoint question see
\citet[cote~142, scans~80--82]{GrothCote142}.}

\begin{proof}
Choose \(\alpha^n=a\), \(\beta^n=b\).
Equality of the two classes means that, for some \(\zeta\in\mu_n\),
\[
  \frac{\sigma(\alpha/\beta)}{\alpha/\beta}
       =\frac{\sigma(\zeta)}{\zeta}\qquad
       \text{for every }\sigma\in G_{\mathbb Q}.
\]
Hence \(\alpha/(\beta\zeta)\) is rational, and \(a/b\) is an
\(n\)-th power in \(\mathbb Q^\times\).
As this holds for every \(n\), each ordinary valuation
\(v_q(a/b)\in\mathbb Z\) is divisible by every positive integer
and is therefore zero. Unique factorization gives \(a/b\in\{1,-1\}\).
The square condition gives positive sign, so \(a/b=1\).
The diagonal map has kernel
\(\bigcap_n(\mathbb Q^\times)^n\), which is trivial by the same
argument. Equality of two compatible-root classes projects to
equality at every finite level, so the second map is injective too.
This uses coordinate projections only; no interchange of \(H^1\)
with an inverse limit is needed.
\end{proof}

This argument concerns one fixed arithmetic model and its
geometric path torsors. It does not quotient endpoints by all
geometric automorphisms, and it does not claim that a single
finite Kummer level separates all rational endpoints.
The distinction between agreement at every level and agreement
over one common finite extension is already visible in
Example~\ref{ex:i143-distinct-kummer-germs}.

\paragraph{Recovering an endpoint.}
Take the arrow $l:x_0\to x$ and use the coefficient group at $x_0$.
This specifies the order of the endpoints even where the order of
the subscripts varies between (32) on scan~79 and scan~81.
Grothendieck asks two questions on scans~80--82. Does the class
determine $x$? How can one give explicit formulas for $f_l(\sigma)$
in terms of other data identifying $\sigma$? The second question
survives an affirmative answer to the first.

Suppose $K$ is finitely generated over $\mathbb Q$ and
$i:X\hookrightarrow G$ is an immersion into a semiabelian variety.
Then already the image of $[f_l]$ in
$H^1(G_K,\Pi_{x_0}^{\mathrm{ab}})$ determines $x$, as proposed in
(34) on scan~82. For Kummer-faithfulness see
\cite[Definition~1.2 and Remark~1.2.3]{M149Hoshi}. The argument
is that of \citet[Definition~3.8, Remarks~3.9 and Lemma~3.10]{ReconCS}.
Carlson and Stix allow an injection into a torsor under $G$.
The image of $x_0$ then trivializes the torsor.

In fact translate by $-i(x_0)$ and pull back $[n]:G\to G$.
Transport of $0$ by $l$ gives a point $q_n$ with
$nq_n=i(x)-i(x_0)$. These points are compatible because $l$
commutes with the transition maps. The action of a loop on
the fibre at $x_0$ is translation by an element of $G[n]$,
so factors through $\Pi_{x_0}^{\mathrm{ab}}$. Applied to $f_l$
this character gives precisely
\[
                 \sigma\longmapsto\sigma q_n-q_n .
\]
Indeed $\sigma(l)$ transports $0$ to $\sigma q_n$ and $l^{-1}$
translates back by $-q_n$. If two endpoints give the same
abelianized class, their difference in $G(K)$ therefore belongs to
$nG(K)$ for every $n$. Indeed, if the two division points differ
by $u$, equality of the classes gives $b\in G[n]$ with
$\sigma u-u=\sigma b-b$ for every $\sigma$. Thus $u-b$ is a
$K$-rational division point of the difference.

Here is where the arithmetic hypothesis enters.
Write $T$ for the torus in $G$ and $A=G/T$. The group $A(K)$
is finitely generated \cite[Corollary~7.2]{M149Conrad}.
Consequently an element $P$ of $\bigcap_n nG(K)$ maps to zero
in $A(K)$. Let $m$ kill the torsion of $A(K)$. For every $n$
write $P=nmQ$ with $Q\in G(K)$. The image of $Q$ is torsion,
so $mQ$ belongs to $T(K)$ and $P$ belongs to $nT(K)$.
After a finite splitting extension $L/K$, this reduces to
$\bigcap_n(L^\times)^n=1$. Indeed the orders at the prime divisors
of a normal projective model over the field of constants all vanish.
The element and all its roots under consideration therefore lie in
that number field. Their finite valuations again vanish, and the
unit group is finitely generated by Dirichlet's theorem
\cite[Theorem~5.1]{ser-MilneANT2020}. Hence $P=0$, so the
endpoints agree. Proposition~\ref{prop-m149-semiabelian-group}
proves the stronger group structure statement needed to handle
omitted primes in Corollary~\ref{cor-m149-kummer-points}.
This is also the distinction required by cote~149, scan~34.

The assumption on $K$ occurs in the cancelled opening on scan~79.
Scan~67 also considers the limiting case $K=\mathbb Q^{\rm ab}$.
There $1$ and $-1$ on $\mathbb G_m$ have the same full path class.
Indeed all roots of unity belong to $K$ and the compatible roots
$\exp(\pi\mathrm i/n)$ of $-1$ give a fixed path from $1$.
See \cite[Notes on scans~67, 79--82]{IIIBPathNotes}.
The same holds for $1$ and a primitive sixth root of unity, even
after any further extension of $K$ \cite[Statement D7]{IIIBKernel}.
In general the induced Kummer classes in the full Tate module of
$G$ coincide precisely when $i(x)-i(y)$ belongs to
$\bigcap_n nG(K)$. For the converse direction take rational
division points at factorial levels. There are finitely many
choices at each level, and each finite list of compatibilities
is satisfied by projecting from its largest factorial. Compactness
gives a compatible system, and its cocycle is zero. This statement
concerns the classes in $G$. On a hyperbolic curve the full
sections can still separate two such points, as in
Propositions~\ref{cl-prop:abpair} and~\ref{cl-prop:cover81}.
The question about the action of the cyclotomic kernel on
\emph{nonabelian} paths recurs in Chapter~\ref{ch:closing}.

\paragraph{Recovering the Galois element.}
Even over $\mathbb Q$, knowing the displacements of \emph{all}
paths between rational points of $\mathbb G_m$ cannot identify
$\sigma\in G_{\mathbb Q}$. This illustrates the qualification on
scan~83 by the example of \cite[Note on scan~83]{IIIBPathNotes}.
All these displacements factor through
\[
  \operatorname{Gal}\bigl(\mathbb Q(\mu_\infty,
       a^{1/n}:a\in\mathbb Q^\times,\ n\ge1)/\mathbb Q\bigr).
\]
Indeed the power covers suffice. Over the cyclotomic field the
ratios of translated roots to roots give an embedding into a
product of abelian groups. Since the cyclotomic extension itself is
abelian, the displayed group has abelian commutator subgroup.

For comparison $t^5-t-1$ gives an $S_5$-quotient of $G_{\mathbb Q}$.
Modulo $3$ the polynomial has constant value $2$ on the field and
has remainders $2,t+2,t+2$ on division by the three monic irreducible
quadratics $t^2+1,t^2+t+2,t^2+2t+2$. Thus it is irreducible there.
Modulo $2$ it factors as
$(t^2+t+1)(t^3+t^2+1)$, with both factors irreducible.
Dedekind's theorem \cite[Theorem~4.28, pp.~55--56]{sel-MilneFT}
gives a five-cycle and an element of type $(2,3)$, whose cube is
a transposition. The five translates of its edge under the cycle
form a connected graph on the five letters, so the transpositions
on these edges generate $S_5$. Its commutator subgroup contains
all three-cycles and is nonabelian. This proves the claimed
failure of faithfulness and explains why Grothendieck turns to
other varieties, starting with the thrice-punctured line.

\section{The topology of completed multiplicative classes}

Write
\[
 \widehat{\mathbb Q^\times}
   =\varprojlim_{n\ge1}\mathbb Q^\times/(\mathbb Q^\times)^n,
 \qquad \widehat{\mathbb Z}=\varprojlim_n\mathbb Z/n\mathbb Z.
\]
The index is ordered by divisibility. Every power quotient in the first
limit is given the discrete topology. We use $[a]$ for the image of a
rational number $a\ne0$ in this completion, and
$v_q:\widehat{\mathbb Q^\times}\to\widehat{\mathbb Z}$ for the
valuation at a rational prime $q$.

\begin{proposition}[The completed valuation model]
\leavevmode\clubpenalty=10000\relax\label{inv:kummer-model}\ignorespaces
There is a canonical group isomorphism
\[
 \widehat{\mathbb Q^\times}\simeq\{\pm1\}\times\mathcal V,
 \qquad
 \mathcal V=
 \left\{(a_q)_q\in\prod_q\widehat{\mathbb Z}:
 \begin{array}{l}
 \text{for every }n\ge1,\text{ all but finitely many }a_q\\
 \text{belong to }n\widehat{\mathbb Z}
 \end{array}\right\}.
\]
The topology is simultaneous reduction of all valuation coordinates
modulo $n$, with discrete target. A subset $C$ of this group is compact
if and only if $C$ is closed and its image in every power quotient is
finite. The whole group is not compact.
\end{proposition}

\paragraph{Proof idea.}
Unique factorization converts each power quotient into a sign
and a finitely supported valuation vector. Compatibility is then
an exact support condition. Compactness is controlled by finite
images in these discrete quotients, rather than by individual
valuation coordinates alone.

\begin{proof}
Unique factorization gives
$\mathbb Q^\times=\{\pm1\}\times\bigoplus_q\mathbb Z$.
Modulo $n$th powers, the valuation part is therefore
$\bigoplus_q\mathbb Z/n\mathbb Z$. A compatible family of such vectors
determines one element $a_q\in\widehat{\mathbb Z}$ for each prime.
At a fixed exponent $n$, its support is finite precisely when all but
finitely many $a_q$ vanish modulo $n$. This proves both directions of the
valuation description. The inverse limit of the sign factors is
$\{\pm1\}$: an even exponent retains the sign, an odd exponent forgets
it, and the even exponents are cofinal. The displayed group isomorphism
thus follows directly from factorization at each exponent.

The exponents $j!$ form a countable cofinal sequence. Consequently the
completion is a closed subspace of a countable product of discrete
Hausdorff groups, the closed conditions being the compatibility equations.
If $C$ is compact, it is closed in this Hausdorff space, and each of its
images in a discrete quotient is compact and hence finite.

Conversely, suppose $C$ is closed and all those images are finite.
The product of its finite images at exponents $j!$ is compact. Its
compatible vectors form a closed subset of that product. This latter
space identifies with a subspace of the completion containing $C$.
The set $C$ is closed in it and is therefore compact.

Finally, the projection onto
$\mathbb Q^\times/(\mathbb Q^\times)^2$ is surjective, and this
discrete group is infinite because distinct primes have distinct
squareclasses. A continuous image of a compact space could not have
this property. Thus the completion is not compact.
\end{proof}

The topology in Proposition~\ref{inv:kummer-model} is stronger than the
subspace topology inherited from $\prod_q\widehat{\mathbb Z}$.
For distinct primes $q_j$, the valuation vectors of $[q_j]$ converge
coordinatewise to zero in that product: every fixed coordinate is
eventually zero. Their squareclasses never stabilize, so $[q_j]$ does
not converge to the identity in the power-completion topology.

\begin{corollary}[Recognition of an ordinary finite support]
\leavevmode\clubpenalty=10000\relax\label{inv:finite-support}\ignorespaces
If $A\in\widehat{\mathbb Q^\times}$ has
$v_q(A)\in\mathbb Z$ at every prime and only finitely many of these
integers are nonzero, then $A=[a]$ for a unique
$a\in\mathbb Q^\times$.
\end{corollary}

\begin{proof}
Let $\epsilon\in\{\pm1\}$ be the sign of $A$ in
Proposition~\ref{inv:kummer-model}. The finite product
$a=\epsilon\prod_q q^{v_q(A)}$ has exactly the same sign and valuation
coordinates as $A$, so its image is $A$. Equality of images of two
rational numbers forces equality of every integral valuation and of
the sign, and hence equality of the numbers.
\end{proof}

This elementary recognition statement is the rational-field instance of
the completed-divisor argument used in the proof of
\cite[section~2.3, Proposition~2, author p.~4]{StixBirational2015}.
There the input is an adelic section; here its finite integral divisor
and sign are the stated hypotheses. It
does not recognize classes with infinite support; the next example shows
why restricting to a compact family is substantive.

\begin{proposition}[A control for a varying parameter]
\leavevmode\clubpenalty=10000\relax\label{inv:noncompact-control}\ignorespaces
There are decreasing nonempty clopen subsets
$C_R\subset\widehat{\mathbb Q^\times}$ with empty intersection.
Each $C_R$ contains a class having infinitely many nonzero ordinary
integer valuations.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[section~2.3, Proposition~2, author p.~4]{StixBirational2015}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
List the primes as $q_1,q_2,\ldots$. In the discrete squareclass group
put $D_R=\{[q_j]_2:j\ge R\}$, and let $C_R$ be its inverse image
under the squareclass projection. Every $D_R$ is open and closed, so
the same is true of $C_R$. They are nested and nonempty. A squareclass
belonging to all the $D_R$ would have to equal the class of a single
prime $q_j$ and also belong to $D_{j+1}$, which is impossible.

For the assertion about support, take
\[
 A_R=[q_R]\prod_{j>R}[q_j]^{(j+1)!}.
\]
For every fixed exponent $n$, all sufficiently late factors are $n$th
powers, so the infinite product defines a completed class. It has
valuation $1$ at $q_R$ and valuation $(j+1)!$ at each $q_j$ for $j>R$.
Its squareclass is $[q_R]_2$, so it belongs to $C_R$.
\end{proof}

This is a counterexample to a topological inference about movable
completed parameters. It is not a family of ordinary pairs, and it
asserts no counterexample to the section conjecture. Its role is to
prevent the implication
\[
 \bigl(\forall R\ \exists A_R\text{ passing the first }R\text{ tests}\bigr)
 \quad\Longrightarrow\quad
 \bigl(\exists A\ \forall R\ A\text{ passes those tests}\bigr)
\]
from being used without a further argument.

\section{Exact growth of the correction denominators}

For a prime $q$ and an integer $N\ge2$ set
\[
 P_N(q)=\prod_{k=2}^N(q^k-1).
\]
These factors encode successive divisibility requirements through
weight $N$.

The complete valuation formulas are classical lifting-the-exponent
identities. The present specialization is \(x=u\), \(y=1\) in
\cite[Lemma~1 and Theorem~1, pp.~2--4; Theorems~3--4,
pp.~4--5]{ResidualParvardi2011}.
The odd exponent at the dyadic prime uses Lemma~1; the even
exponent uses Theorem~4. The proof below keeps both cases explicit.

\begin{lemma}[The valuation of a geometric difference]
\leavevmode\clubpenalty=10000\relax\label{inv:lte}\ignorespaces
Let $\ell$ be an odd prime, and suppose $\ell\mid u-1$ with
$u$ an integer at least $2$. For $t\ge1$,
\[
 v_\ell(u^t-1)=v_\ell(u-1)+v_\ell(t).
\]
If $u\ge3$ is odd, then
\[
 v_2(u^t-1)=
 \begin{cases}
 v_2(u-1),&t\text{ odd},\\
 v_2(u-1)+v_2(u+1)+v_2(t)-1,&t\text{ even}.
 \end{cases}
\]
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Lemma~1 and Theorem~1, pp.~2--4; Theorems~3--4,
pp.~4--5]{ResidualParvardi2011}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
If $t$ is prime to $\ell$, the quotient
$(u^t-1)/(u-1)=1+u+\cdots+u^{t-1}$ is congruent to $t$ modulo
$\ell$, and is a unit. If $u=1+\ell^a b$ with $\ell\nmid b$,
the binomial expansion of $u^\ell-1$ has first term
$\ell^{a+1}b$. Every other term has larger valuation when $\ell$
is odd: the intermediate binomial coefficients are divisible by
$\ell$, while the last term has valuation $a\ell>a+1$ except
possibly $a=1,\ell=2$, which is excluded. Thus raising to the
$\ell$th power increases the valuation by exactly one. Iteration,
followed by the prime-to-$\ell$ case, proves the first formula.

For the dyadic statement, an odd $t$ gives an odd geometric sum.
For even $t=2^s m$ with $m$ odd and $s\ge1$, first factor
$u^2-1=(u-1)(u+1)$. Every odd square is $1$ modulo $8$; hence
$v_2(u^{2^j}+1)=1$ for every $j\ge1$. Factoring the successive
differences of squares gives
$v_2(u^{2^s}-1)=v_2(u-1)+v_2(u+1)+s-1$.
The final odd power $m$ leaves this valuation unchanged.
\end{proof}

\begin{proposition}[All coefficient primes]
\leavevmode\clubpenalty=10000\relax\label{inv:denominator-growth}\ignorespaces
If $\ell=q$, then $v_\ell(P_N(q))=0$. If $\ell$ is odd and
different from $q$, let
\[
 d=\operatorname{ord}_{\ell}(q),\qquad
 c=v_\ell(q^d-1),\qquad m=\lfloor N/d\rfloor.
\]
Then
\[
 v_\ell(P_N(q))=
 \begin{cases}
 mc+v_\ell(m!),&d>1,\\
 (N-1)c+v_\ell(N!),&d=1.
 \end{cases}
\]
For odd $q$, put $a=v_2(q-1)$, $b=v_2(q+1)$ and
$m=\lfloor N/2\rfloor$. Then
\[
 v_2(P_N(q))=(N-1)a+mb+v_2(m!).
\]
\end{proposition}

\begin{proof}
The factor $q^k-1$ is a unit at $q$. For an odd prime
$\ell\ne q$, it is divisible by $\ell$ exactly when $d\mid k$.
At $k=dj$, Lemma~\ref{inv:lte} gives valuation $c+v_\ell(j)$.
If $d>1$, summing over $1\le j\le m$ gives the first expression.
If $d=1$, the product starts at $k=2$, so the sum is
$(N-1)c+\sum_{k=2}^N v_\ell(k)$, which is the second expression.

For $\ell=2$ and odd $q$, begin with a contribution $a$ from each
of the $N-1$ factors. There are $m$ even indices $k=2j$.
For each such index the additional contribution is
$b+v_2(k)-1=b+v_2(j)$. Summing these contributions yields
$(N-1)a+mb+v_2(m!)$.
\end{proof}

\begin{corollary}[The intersection of the prescribed ideals]
\leavevmode\clubpenalty=10000\relax\label{inv:ideal-intersection}\ignorespaces
Let $\varepsilon_q\in\widehat{\mathbb Z}=\prod_\ell\mathbb Z_\ell$
have component $1$ at $q$ and component $0$ at every other prime.
Then
\[
 \bigcap_{N\ge2}P_N(q)\widehat{\mathbb Z}
     =\varepsilon_q\mathbb Z_q,
 \qquad
 \left(\bigcap_{N\ge2}P_N(q)\widehat{\mathbb Z}\right)
       \cap\mathbb Z=\{0\}.
\]
\end{corollary}

\begin{proof}
At $q$ all the generators $P_N(q)$ are units, so the $q$-component
is unrestricted. At every other odd prime the valuations in
Proposition~\ref{inv:denominator-growth} tend to infinity as
$N\to\infty$; for the prime two, when it differs from $q$, the
same holds by the last formula. Thus every other component is zero.
This proves the first equality. An ordinary integer whose image in
$\mathbb Z_\ell$ is zero for one prime $\ell\ne q$ is itself
zero, proving the second equality.
\end{proof}

\begin{proposition}[The full coordinate limit]
\leavevmode\clubpenalty=10000\relax\label{inv:strict-limit-control}\ignorespaces
Consider completed classes of positive sign whose valuation coordinates
satisfy
\[
 v_q(A)\in P_N(q)\widehat{\mathbb Z}
 \quad\text{for every prime }q\text{ and every }N\ge2.
\]
They form a compact subgroup of $\widehat{\mathbb Q^\times}$
canonically isomorphic to $\prod_q\mathbb Z_q$. Its intersection
with the subgroup of classes having ordinary integer valuations at
all primes is the identity.
\end{proposition}

\begin{proof}
By Corollary~\ref{inv:ideal-intersection}, each coordinate has the
form $\varepsilon_q b_q$ with $b_q\in\mathbb Z_q$. Given an exponent
$n$, these coordinates vanish modulo $n$ except at primes dividing
$n$. They therefore satisfy the restricted-support condition in
Proposition~\ref{inv:kummer-model}. This defines an injective map
$\prod_q\mathbb Z_q\to\widehat{\mathbb Q^\times}$ with exactly
the asserted image.

Reduction modulo $n$ depends on only the finitely many coordinates
$q\mid n$, and on each only modulo $q^{v_q(n)}$. The map is thus
continuous. Its domain is compact and its target Hausdorff, so it
identifies that domain with a compact subgroup. If all valuation
coordinates are ordinary integers, each is zero by
Corollary~\ref{inv:ideal-intersection}. Positive sign then forces
the class to be the identity.
\end{proof}

Suppose a correction procedure assigns a fresh support prime $q$ an
ordinary exponent of the shape
\[
 e_R(q)=C_Rn_j\prod_{k=2}^{R-1}(q^k-1).
\]
At a fixed $q$, no nonzero ordinary integer exponent can satisfy this
divisibility prescription for every $R$. The exact intersection does
contain nonzero profinite exponents, but none is an ordinary nonzero
integer. Consequently keeping a fresh support valuation fixed while
repeating this prescription indefinitely does not give the desired
ordinary limit. This statement concerns the chosen denominator-absorption
prescription. A different construction could have cancellations in its
obstruction numerators, and is not excluded by this calculation.

\section{Compactness after the parameter is fixed}

Harari and Stix \cite[Proposition~1.1, p.~5]{HarariStix2010}
take two inverse limits of nonempty finite sets. First they
choose compatible homomorphisms to the finite quotients.
Then at each place they choose compatible conjugators.
Finiteness in the first step uses finite fibers for localization
with finite constant coefficients. Their Lemmas~1.3--1.4
on pp.~8--9 obtain this hypothesis from density of the union
of the conjugates of the local images. After twisting and
splitting the finite group, density kills the restricted
class. The remaining possibilities come from a finite Galois
group by inflation. A compatible homomorphism alone need
not be a section, as the first remark on p.~6 explains.

The whole topological assertion is the sequential case of the
classical compact inverse-limit theorem
\cite[Lemma~5.14.6, Tag~0A2R]{C4StacksCompactLimits2026}.
Closed local conditions are handled by replacing each level by
the corresponding closed compact subspace.

\begin{proposition}[Compatible lifts in compact level spaces]
\leavevmode\clubpenalty=10000\relax\label{inv:compact-inverse-system}\ignorespaces
Let $S_1,S_2,\ldots$ be nonempty compact Hausdorff spaces, with
continuous transition maps $S_{r+1}\to S_r$. Their inverse limit is
nonempty. The transition maps need not be surjective. The same holds
after imposing any family of closed local conditions for which the
resulting level spaces remain nonempty and the transition maps
preserve the conditions.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Lemma~5.14.6, Tag~0A2R]{C4StacksCompactLimits2026}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
In the compact product $\prod_{r\ge1}S_r$, every compatibility
equation defines a closed set. Finitely many such equations involve
only finitely many levels. Choose an element at the largest of those
levels and project it down to the smaller levels; choose arbitrary
elements at unused levels. This satisfies the chosen finite set of
equations. The resulting closed subsets have the finite-intersection
property, so their whole intersection is nonempty. Closed local
conditions replace each $S_r$ by a closed compact subspace, and the
same argument applies there.
\end{proof}

This is the step that supplies compatibility once one fixed
abelian parameter has nonempty compact lifting spaces at every
depth. It does not choose that parameter. In particular, applying it
to unrelated spaces attached to pairs $(A_R,B_R)$ chosen separately
for each $R$ would fail to define the required transition maps.

One arithmetic ingredient in the fixed-parameter compactness argument
can be checked directly. Let $G_{\mathbb Q}$ act on
$\mathbb Z_\ell(w)$ through the $w$th power of the cyclotomic
character, and give continuous cochains the topology of uniform
convergence modulo $\ell^m$.

\begin{lemma}[Compact higher-weight cocycles]
\leavevmode\clubpenalty=10000\relax\label{inv:higher-cocycles}\ignorespaces
For $w\ge2$, the continuous cocycle module
$Z^1(G_{\mathbb Q},\mathbb Z_\ell(w))$ is a finite free
$\mathbb Z_\ell$-module and is compact in its cochain topology.
The same holds for any finite direct sum of these Tate modules. \end{lemma} \sourcecredit{The inputs are \citet[Lemma~58.13.5, Tag~0BUA]{C4StacksKummerTame2026}; \citet[Theorem~8.42 and proof, p.~151]{MilneANT2020}; \citet[Theorem 8.42, p. 151]{MilneANT2020}.} \paragraph{Proof idea.} The tame inertia relation and torsion-free coefficients force every
cocycle to be unramified outside one fixed finite set.
Hermite--Minkowski then makes each finite coefficient level finite;
compactness and successive lifting of coefficient digits give
finite generation. The tame character and its cyclotomic action
come from \cite[Lemma~58.13.5, Tag~0BUA]{C4StacksKummerTame2026},
and the fixed-ramification finiteness input is
\cite[Theorem~8.42 and proof, p.~151]{MilneANT2020}.
The ramification set is fixed before the coefficient level varies.

\begin{proof}
Let $c$ be such a cocycle, and take a finite prime $q\ne\ell$.
Inertia acts trivially on the coefficient module, so the restriction
of $c$ to inertia is an additive continuous homomorphism. It vanishes
on the pro-$q$ wild subgroup and on the prime-to-$\ell$ factors of
tame inertia. If $T$ generates the remaining tame
$\mathbb Z_\ell(1)$ and $F$ is arithmetic Frobenius, then
$FTF^{-1}=T^q$. The cocycle identity yields
\[
 q^w c(T)=c(FTF^{-1})=c(T^q)=q c(T).
\]
The integer $q^w-q$ is nonzero and the target is torsion-free, hence
$c(T)=0$. Thus $c$ is unramified outside $\{\ell,\infty\}$.

Write $G_S$ for that fixed-ramification Galois group. At each finite
coefficient level, a cocycle with values in
$\mathbb Z/\ell^m\mathbb Z(w)$ combines with the fixed action to
give a homomorphism from $G_S$ into one fixed finite semidirect
product. Its kernel defines a Galois extension of bounded degree
unramified outside $S$. Hermite--Minkowski finiteness gives only
finitely many such fields, and each of their finite Galois groups
admits only finitely many maps to the fixed target. This is the
fixed-ramification form recorded in
\cite[Theorem 8.42, p. 151]{MilneANT2020}.

The integral cocycle module is exactly the inverse limit of these
finite cocycle sets: compatibility defines an integral-valued
function, whose every finite reduction is continuous; the function
is consequently continuous and satisfies the cocycle identity.
The module is therefore compact and complete.

Let $M$ denote this module. Reduction modulo $\ell$ has finite
image, and its kernel is exactly $\ell M$. Indeed, dividing an
integral cocycle all of whose values are in $\ell\mathbb Z_\ell$
by $\ell$ preserves continuity and the cocycle identity. Choose
$c_1,\ldots,c_d$ whose reductions span the finite-dimensional image.
For $c\in M$, subtract a linear combination of these with
coefficients in $\{0,\ldots,\ell-1\}$ to obtain an element of
$\ell M$, divide by $\ell$, and iterate. Completeness gives
\[
 c=\sum_{i=1}^d a_i c_i\quad(a_i\in\mathbb Z_\ell).
\]
Hence $M$ is finitely generated. It is torsion-free as a module of
functions with torsion-free values, so it is free over
$\mathbb Z_\ell$. Finite direct sums preserve all these properties.
\end{proof}

The weight restriction is needed in this argument: at weight one
the displayed tame relation becomes $q c(T)=q c(T)$ and imposes
no condition. The degree-one Kummer parameter may therefore retain
infinite ramification even when differences in all higher central
weights lie in compact cocycle modules.

\section{Density-one detection and varying ordinary pairs}
\label{sec-kummer-density-noncompact}

Chebotarev detects a nontrivial completed multiplicative class on a
positive-density set of primes. The passage through the completed
tower is essential: a rational number can be a power at almost every
place without being that same power globally at a fixed exponent.
The following argument uses exponent \(2m\) to detect the global
class modulo \(m\).

\begin{proposition}[Density-one detection]
\leavevmode\clubpenalty=10000\relax\label{prop-ordinary-density-detection}\ignorespaces
Let \(\mathcal P\) be a set of rational primes of Dirichlet
density one. The continuous localization map
\[
 \widehat{\mathbb Q^\times}\longrightarrow
       \prod_{p\in\mathcal P}\widehat{\mathbb Q_p^\times}
\]
is injective. Every nontrivial completed class is nontrivial locally
at all but finitely many primes in some nonempty Chebotarev
conjugacy class.

Let \(S\subset\mathbb Q\) be nonempty and finite, let
\(R\in\mathbb Q\setminus S\), and suppose ordinary coordinates
\(x_p\in\mathbb Q_p\setminus S\) and completed global classes
\(U_c\), for \(c\in S\), satisfy
\[
 (U_c)_p=[x_p-c]
 \quad\text{for every finite }p\text{ and every }c\in S.
\]
If \(x_p=R\) on a density-one set, then \(U_c=[R-c]\)
for every \(c\in S\), and \(x_p=R\) at every finite prime.
Any real coordinate satisfying the same completed comparisons lies
in the component of \(\mathbb R\setminus S\) containing \(R\).
These real comparisons do not require equality of the real points.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~8.31, p.~147]{MilneANT2020}.} \paragraph{Proof idea.} In a radical splitting field, a nonidentity Kummer translation fixes
no root. Chebotarev then detects failure of local solubility. If the
radical extension has already collapsed into a cyclotomic field,
normality of a real abelian subfield supplies the remaining factor
of two. The density input is the classical theorem in
\citet[Theorem~8.31, p.~147]{MilneANT2020}.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-ordinary-density-detection}\ignorespaces
Fix \(m\ge1\) and \(a\in\mathbb Q^\times\), and set
\[
 F=\mathbb Q(\mu_{2m}),\qquad
 L=F(a^{1/(2m)}).
\]
This is the splitting field of \(X^{2m}-a\). If
\(\operatorname{Gal}(L/F)\ne1\), any nonidentity element of
that group translates every root by a nontrivial root of unity and
has no fixed root. Its whole conjugacy class has this property.
At a good unramified prime, a local root would reduce to a
Frobenius-fixed root; conversely a fixed residue root lifts by
Hensel's lemma. Chebotarev therefore gives a positive-density set
of primes at which \(a\) is not a \(2m\)-th power.

If \(L=F\) and \(a<0\), complex conjugation fixes no root
and gives the same conclusion. In the remaining case let
\(\alpha=a^{1/(2m)}>0\). The field \(\mathbb Q(\alpha)\)
is a real subfield of the abelian extension \(F/\mathbb Q\),
so it is normal. Its conjugates of \(\alpha\) are real roots
of \(X^{2m}-a\), hence belong to \(\{\alpha,-\alpha\}\).
Thus \(\alpha^2\in\mathbb Q\), and \(a=(\alpha^2)^m\).
We have proved: if \(a\) is not an \(m\)-th power globally,
one of the two indicated conjugacy classes detects failure to be
a \(2m\)-th power locally.

For a nontrivial \(U\in\widehat{\mathbb Q^\times}\), choose
\(m\) with \(U\bmod m\ne1\), and choose a rational
representative of \(U\bmod2m\). The preceding argument gives
the required positive-density detection set. Such a set meets any
density-one set, which proves injectivity. Localization is
continuous because it commutes with every finite power quotient.

Apply injectivity to \(U_c/[R-c]\). At a finite prime the
ordinary map \(\mathbb Q_p^\times\to
\widehat{\mathbb Q_p^\times}\) is injective: its valuation,
finite-root-of-unity and principal-unit factors each have trivial
intersection of all power subgroups. Hence
\([x_p-c]=[R-c]\) implies \(x_p=R\), for any fixed
\(c\in S\). At the real place completion retains exactly the
sign. The signs of \(x_\infty-c\) for all \(c\in S\)
determine its stated component.
\end{proof}

\begin{proposition}[Noncompactness when the pair varies]
\leavevmode\clubpenalty=10000\relax\label{prop-ordinary-noncompact}\ignorespaces
Put \(\mathcal K=\widehat{\mathbb Q^\times}\), with the
inverse-limit topology of discrete power quotients. The ordinary
infinite-support family
\[
 A=3\prod_{j\ge0}q_j^{(j+4)!},\qquad
 B=-2\prod_{j\ge0}r_j^{(j+4)!},
\]
constructed by the simultaneous-prime method of
Proposition~\ref{prop-sel-infinite}, with its factorial-scale
variant, is not compact. The full locus of ordinary pairs outside
the global point and cusp images is not compact either.

For every \(r\ge1\), let \(\mathcal S_r\) be the locus of
such ordinary pairs whose abelianization lifts to a section of
\(\Pi_U/\Gamma_{r+1}\Delta_U\). Then \(\mathcal S_r\)
is not compact.
\end{proposition}

\paragraph{Proof idea.}
The original family has infinitely many distinct images in the
discrete fifth-power quotient. At a fixed nilpotent class, a different
argument uses the finite-depth construction to approach a rational
point pair through pairs with infinite support. Compactness of one
fixed abelian fiber does not imply compactness of these varying
families.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-ordinary-noncompact}\ignorespaces
Modulo fifth powers the first coordinate is
\([3q_0^{24}]\), because every subsequent factorial is divisible
by five. The prime construction permits infinitely many choices
of \(q_0\). Their valuation vectors modulo five are distinct,
as \(24\equiv4\pmod5\). A compact set has finite image in a
discrete space. This proves the first assertion and the same
assertion for the full ordinary locus containing these images.

Fix \(r\) and put \(R=\max(r,32)\). For each \(k\ge1\),
Theorem~\ref{thm-nil-allprime}, with modulus \(k!\), gives an
ordinary pair \(g_k\) with both supports infinite, a section
through class \(R\) at every coefficient prime, and
\[
 g_k\equiv([37],[-36])\pmod{(\mathcal K^{k!})^2}.
\]
The product of the pro-\(\ell\) class-\(R\) quotients is
\(\Delta_U/\Gamma_{R+1}\Delta_U\). Indeed every finite
nilpotent quotient is the product of its characteristic Sylow
subgroups; conversely the map onto every finite product of these
Sylow quotients is surjective, since their orders are pairwise
coprime. Taking inverse limits gives the asserted identification,
compatibly with the arithmetic action. Thus \(g_k\in\mathcal S_r\).

Every fixed positive integer divides \(k!\) for all sufficiently
large \(k\), so \(g_k\) converges to the rational pair
\(([37],[-36])\). This limit is excluded from \(\mathcal S_r\).
The latter is therefore not closed in the Hausdorff space
\(\mathcal K^2\), and hence is not compact.
\end{proof}

\section{The remaining existence question}

Finite-depth existence and fixed-parameter compactness have different
logical inputs. Even if, for every prescribed finite $R$, one can choose
an ordinary pair with a section through class $R$, that statement allows
the pair to depend on $R$. Fixed-parameter compactness requires one pair
whose fibers are nonempty at every class, and then supplies compatibility.
Neither the compactness proposition nor the denominator calculation
establishes this nonemptiness premise. No finite-depth arithmetic
construction is proved in this chapter.

The unresolved item is therefore exact: find or rule out one
ordinary pair over $\mathbb Q$, with both prime supports infinite,
which admits integral pronilpotent section lifts at all depths.
The computations in this chapter settle the limiting behavior of
the denominator prescription and the required topological control.
They leave the arithmetic existence question open.

\chapter{Point separation in positive characteristic}\label{ch:charp}
\label{sec-charp-results}
\begin{readerhead}
\rhitem{The question.}
Cote~149, scans~32--36 \cite{GrothCote149}. After proving that the points of a curve inside a semi-abelian variety
are separated by their sections in characteristic zero, he notes that in characteristic \(p\) the abelian part of
the argument fails for the groups of order prime to \(p\) (scan~35): two points can differ by a class of
\(p\)-power order in the Jacobian. He asks whether such a difference, if it persists on all pointed covers,
forces the two points to be equal (scans~35--36).

\rhitem{What it proves.}
Let \(C\) be a proper hyperbolic curve over a finite field \(k\) of characteristic \(p\), let \(\Sigma\) be a set
of primes containing a prime different from \(p\), and replace the geometric fundamental group by its maximal
pro-\(\Sigma\) quotient, keeping all of \(G_k\). Call a closed point \emph{exceptional} if, over some finite
extension, a point above it has the same section as another point. Either there are no exceptional points, or
their residue fields generate \(\bar k\) (Theorem~\tref{thm-charp-dichotomy}). There are none when \(\Sigma\)
omits only finitely many primes, and more generally when \(\Sigma\) is large for the Jacobian in the sense of
Sa\"idi and Tamagawa (Theorem~\tref{thm-charp-finite}): distinct points then have distinct sections over every
finite extension of \(k\). For hyperbolic curves over fields finitely
generated over \(\mathbb F_p\), Theorem~\tref{thm-charp-fg}
gives the conclusion for \emph{cofinite} \(\Sigma\).
For the set of all primes other than \(p\) the condition
on pointed covers is equivalent to geometric conjugacy of
the two sections (Proposition~\tref{prop-charp-covering}
and the argument on p.~\pageref{par:iiib-two-covers}).
Thus the persisting difference forces equality of the
points. Over a finite field, if
two points do share a section, the points over a finite extension \(L\) that are not exceptional are at most
\((q_L-1)/d_L+2g\sqrt{q_L}\) in number, where \(q_L=\#L\) and \(d_L\) is the part of \(q_L-1\) supported on
\(\Sigma\), and along a suitable tower the proportion of exceptional points tends to one
(Theorem~\tref{thm-charp-count}). The abelian failure he observed is exhibited on the curve \(y^2=x^3+3x+2\)
over \(\mathbb F_5\) (Counterexample~\tref{ex-charp-abelian}), and a set \(\Sigma\) is constructed for which the
Galois action on the fundamental group is faithful although \(\Sigma\) is not large
(Proposition~\tref{prop-charp-faithful-not-large}).

Section~\tref{sec:iiib-fifteen} determines the information
lost by testing just the fifteen double covers of a curve of
genus two in odd characteristic. Their norms have a common
kernel of exponent four on the mod-two homology cover.
The norms to all degree-eight quotients have zero common
kernel.

Section~\tref{sec:iiib-examples} gives covers of
degrees sixteen and \(640\) separating two points whose
difference on the initial curve has order five and three,
respectively. The second example explains why both norms
can miss a nonzero class of order two. For the three points in
characteristic two on p.~\pageref{par:iiib-degree-27},
a cubic cover followed by a pullback of multiplication by
three suffices.

\rhitem{What it rests on.}
The exceptional set and its field of definition are those of Sa\"idi and Tamagawa
\cite[Proposition~2.12]{SaidiTamagawa2018}, \cite[Proposition~1.8(vi)]{SaidiTamagawa2009}; neither result says
that the set is empty. The new step compares the two curves punctured at the two points and evaluates a function
whose divisor is a multiple of \(P-Q\) at the points that are not exceptional; the Weil bound for curves
\cite{Deligne1974} then gives a contradiction. For the counting argument we follow
GPT-6 Astra \cite[Theorem~A]{AICharp2026}.
The dichotomy and the extension to Jacobian-large sets
are due to Claude Opus~5.5 in the same paper. If the
exceptional set is already known to be finite, a single
root of unity suffices for the prime-to-characteristic
case, as explained after Lemma~\tref{lem-charp-evaluation}.

Counterexample~\tref{ex:iiib-five-push} explains why
the proof singles out one prime in the kernel over the
proper curve. Moving the puncture permutes five classes
of covers of degree twenty-four. This prevents the full
prime-to-five fiber from embedding in the prime-to-five
configuration group.
Theorem~\tref{thm:iiib-fiber-primes} gives the general
criterion. Among sets of primes invertible in positive
characteristic, only the empty set and singletons preserve
the full fiber.
For the same genus-two curve in characteristic two,
Example~\tref{ex:iiib-finite-positive} gives an odd
quotient of the fiber detected in a group of odd order,
and Proposition~\tref{prop:iiib-finite-push} gives one
that no such group detects.
Section~\tref{sec:iiib-moving} explains the obstruction
by varying the branch points of a cyclic cover. With one
prime omitted its arbitrarily high powers divide the orders
of suitable reductions of the integral monodromy group.
After Proposition~\tref{prop-charp-compactification}
two cyclic cubics show why one can recover all the point
counts of a compactified cover and still lose characters
at another prime.

For a cover of degree \(m\) split at two points,
\eqref{eq:iiib-two-values} gives a lower bound for
the order of every lifted difference.
Proposition~\tref{prop:iiib-small-relation} gives a
group-theoretic obstruction even over the algebraic
closure, by bounding the genus of a curve on which
the group must act freely. Proposition~\tref{prop:iiib-division}
applies it to the division covers of the pointed
Abel map, separating the exponent needed on the
cover from the bound on the base.

On the Fermat curve of degree \(39\),
Proposition~\tref{prop:iiib-fermat-39} computes the
exponent over every extension. Two free actions on
that one curve give different ranges for the numerical
test and a common geometric proof of separation.

\rhitem{What stays open.}
For a general \(\Sigma\) the dichotomy leaves room for
exceptional points. Question~\tref{q-charp-outer-converse}
asks whether faithfulness of the outer action of \(G_k\)
on the pro-\(\Sigma\) fundamental group rules them out.
Counterexample~\tref{rem-charp-density} corrects a statement on densities in the first arXiv version of
\cite{SaidiTamagawa2018}.
\end{readerhead}

\noindent\emph{Methods: relative pro-prime completion, labeled configuration
spaces, Kummer theory, the Weil bound for curves, and cyclotomic prime selection.}

Equality of two point sections can be tested after puncturing the curve at
each point. A cusp-preserving comparison then constrains the values of one
rational function at all points whose labels remain unchanged. A connected
Kummer cover converts that constraint into a point-count contradiction.
This is the mechanism of the results below.

Grothendieck's question at cote~149, scans~35--36, concerns persistence of a
characteristic-primary difference on all pointed covers. Sa\"idi and
Tamagawa's exceptional-set and support-field arguments
\cite[Proposition~1.8(vi)]{SaidiTamagawa2009}
\cite[Proposition~2.12]{SaidiTamagawa2018}
supply the arithmetic input to the point-separation arguments of
GPT-6 Astra and Claude Opus~5.5
\cite[Theorems~A--E, pp.~2--3]{AICharp2026}.
We retain the whole arithmetic Galois group. The residual
lemma below applies to all closed subgroups containing
the specified kernel. For the case of all primes other
than \(p\), see also the shorter argument after
Lemma~\ref{lem-charp-evaluation}.

\subsection{Sections, exceptional points, and the main theorems}
Let $K$ be a field of characteristic $p>0$, let $\bar K$ be an
algebraic closure, and write $G_K=\Gal(K^{\mathrm{sep}}/K)$. Let $\Sigma$ be a set of primes.
For a smooth geometrically connected curve $X/K$, with a fixed
geometric base point, define
\[
 \Delta_X^\Sigma=\pi_1(X_{\bar K})^{\Sigma},\qquad
 \Pi_X^\Sigma=\pi_1(X)/\ker\bigl(\pi_1(X_{\bar K})\longrightarrow\Delta_X^\Sigma\bigr),
\]
where the superscript denotes the maximal pro-$\Sigma$ quotient: the inverse limit of the finite quotients whose orders have
all their prime factors in $\Sigma$. Thus
\[
 1\longrightarrow\Delta_X^\Sigma\longrightarrow\Pi_X^\Sigma
    \xrightarrow{\pr}G_K\longrightarrow1,
\]
and no quotient of the arithmetic group $G_K$ is taken.
All group maps are continuous. A section is a homomorphism
$s:G_K\to\Pi_X^\Sigma$ with $\pr\circ s=\operatorname{id}$; its class is
taken under conjugation by $\Delta_X^\Sigma$. A rational point determines
such a class through its decomposition subgroups. Denote the resulting
map by
\[
             \operatorname{sec}_X:X(K)\longrightarrow
                    \operatorname{Sect}(\Pi_X^\Sigma/G_K)/\Delta_X^\Sigma .
\]

Let $k$ be a finite field of characteristic $p$, and let $C/k$ be a \emph{proper hyperbolic curve}, that is, a smooth proper geometrically connected curve of genus $g\ge2$, and assume that $\Sigma$ contains a prime different from $p$. Fix an algebraic closure $\bar k$. A closed point $x$ of $C$ is \emph{$\Sigma$-exceptional} if there are a finite extension
$L$ of $k$ in $\bar k$ and points $R\ne S$ in $C(L)$ such that $R$ lies above $x$ and $\operatorname{sec}_{C_L}(R)=\operatorname{sec}_{C_L}(S)$. Let $E_C$ be the set of
these points, and let $F_C\subseteq\bar k$ be the field generated over $k$ by the residue fields of the points of $E_C$. By
Lemma~\ref{lem-charp-dictionary} these are the exceptional set and the field which \citet[Definitions~1.4 and~2.9]{SaidiTamagawa2018} denote by $E_X$ and $F_X$. By
definition, $E_C=\varnothing$ if and only if $\operatorname{sec}_{C_L}$ is injective for every finite extension $L/k$.

\begin{theorem}[Counting nonexceptional points]\leavevmode\clubpenalty=10000\relax\label{thm-charp-count}\ignorespaces
Suppose two distinct points $P,Q$ of $C(k_0)$ have the same section class, where $k_0/k$ is a finite extension. For every finite extension $L/k_0$, put $q_L=\#L$ and let $d_L$ be the largest divisor of $q_L-1$ supported on $\Sigma$. Let $N_L$ count those $R\in C(L)$ whose underlying closed point of $C$ lies outside $E_C$. Then
\[
                 N_L\ \le\ \frac{\# C(L)-2}{d_L}+2g(1-1/d_L)\sqrt{q_L}\ \le\ \frac{q_L-1}{d_L}+2g\sqrt{q_L}.
\]
There are nested finite extensions $L/k_0$ along which the proportion of exceptional points in $C(L)$ tends to one.
\end{theorem}
\sourcecredit{The preceding source comparison uses \citet[Definitions~1.4 and~2.9]{SaidiTamagawa2018}. The local statement retains the hypotheses and scope explained there.}

The count includes all rational presentations of a nonexceptional closed point. Two distinct geometric points in the same Frobenius orbit may witness exceptionality. A finite base extension preserves this definition by Lemma~\ref{lem-charp-dictionary}. The bound controls every extension of the collision field, including extensions for which $d_L$ stays small.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-charp-dichotomy}\ignorespaces
Let $C$ be a proper hyperbolic curve over a finite field $k$ of characteristic $p$, and let $\Sigma$ be a set of primes containing a prime different from $p$. Then
$E_C=\varnothing$ or $F_C=\bar k$. \end{theorem} \sourcecredit{The inputs are \citet[Definition~2.9]{SaidiTamagawa2018}; \citet[Definition~2.6]{SaidiTamagawa2018}; \citet[Remark~2.8(ii)]{SaidiTamagawa2018}.} The subfields of $\bar k$ that contain $k$ correspond to the closed subgroups of $G_k\simeq\prod_\ell\Z_\ell$. Hence, if $E_C$ is not empty, then for every
prime $\ell$ and every $n$ it contains a point whose degree over $k$ is divisible by $\ell^n$. In particular, $E_C$ is empty as soon as it is
finite, and, in the terminology of \citet[Definition~2.9]{SaidiTamagawa2018}, as soon as $C$ is almost $\Sigma$-separated.

Following \citet[Definition~2.6]{SaidiTamagawa2018}, we say that $\Sigma$ is \emph{$A$-large}, for an abelian variety $A/k$, if the representation
\[
 \rho:G_k\longrightarrow\prod_{\ell\notin\Sigma}\Aut\bigl(T_\ell A\bigr),\qquad T_\ell A=\varprojlim_n A[\ell^n](\bar k),
\]
is not injective. Every cofinite set is $A$-large, and for every $\varepsilon>0$ there are $A$-large sets of density less than $\varepsilon$
\citep[Remark~2.8(ii)]{SaidiTamagawa2018}. An $A$-large set, for $A\ne0$, contains a prime different from $p$: otherwise $\rho$ would be injective, because $\det T_\ell A$ is a power of the
$\ell$-adic cyclotomic character, $\bar k$ is generated over $k$ by roots of unity of order prime to $p$, and $G_k$ is torsion-free.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-charp-finite}\ignorespaces
Let $C$ be a proper hyperbolic curve over a finite field $k$, with Jacobian $J_C$. If $\Sigma$ is $J_C$-large, in particular if $\Sigma$ is cofinite, then $E_C=\varnothing$: for every finite extension
$L/k$ distinct points of $C(L)$ have distinct section classes in $\Pi_{C_L}^\Sigma$. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~2.12]{SaidiTamagawa2018}.} Indeed \citet[Proposition~2.12]{SaidiTamagawa2018} proved that $F_C\ne\bar k$ for these sets; Lemma~\ref{lem-charp-support} records the slightly stronger support statement given by their argument. Thus Theorem~\ref{thm-charp-dichotomy} applies. When $\Sigma$ is the set of
all primes different from $p$, Theorem~\ref{thm-charp-finite} answers Grothendieck's pointed-cover question for proper hyperbolic curves over finite fields: the precise
equivalence with his covering condition is Proposition~\ref{prop-charp-covering}. Affine curves over finite fields are treated in Corollary~\ref{cor-charp-affine}.

A smooth geometrically connected curve is \emph{hyperbolic} if, over
an algebraic closure, its smooth proper compactification has genus
$g$ and its complement consists of $d$ points with $2g-2+d>0$.
\begin{theorem}
\leavevmode\clubpenalty=10000\relax\label{thm-charp-fg}\ignorespaces
Let $K$ be a field finitely generated over $\F_p$, let $X/K$ be a
hyperbolic curve, and let $\Sigma$ be a cofinite set of primes. Then
$\operatorname{sec}_X:X(K)\to\operatorname{Sect}(\Pi_X^\Sigma/G_K)/\Delta_X^\Sigma$ is injective.
\end{theorem}

The second alternative of Theorem~\ref{thm-charp-dichotomy} does occur.
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-charp-second}\ignorespaces
Let $C$ be a proper hyperbolic curve over a finite field $k$ of characteristic $p$, let $\Sigma$ be a set of primes containing a prime different from $p$, and let $\ell$ be a prime
such that a nontrivial subgroup of the $\ell$-Sylow subgroup of $G_k$ acts on $\Delta_C^\Sigma$ through inner automorphisms. Then $F_C=\bar k$, and after a finite extension of $k$ every closed point whose degree is divisible by
$\ell$ is exceptional. For $\Sigma=\{r\}$ this holds for every $\ell\ne r$.
\end{theorem}
\sourcecredit{Grothendieck's point-section injectivity question and the stated exceptional-point results are compared in \citet[Proposition~2.12]{SaidiTamagawa2018}; \citet[Proposition~1.8(vi)]{SaidiTamagawa2009}; \citet[cote~149, scans~32--36]{GrothCote149}; \citet[cote~143, scans~2--5, especially equation~(11)]{GrothCote143}.} In particular, if $E_C=\varnothing$, then for every prime $\ell$ the $\ell$-Sylow subgroup of $G_k$ acts faithfully on $\Delta_C^\Sigma$ by outer automorphisms. We do not know whether the
converse holds.

\subsection{Relation to the human sources}
The support-field theorem used here is Sa\"idi--Tamagawa,
\cite[Proposition~2.12]{SaidiTamagawa2018}. The earlier finite-exceptional-set
argument is \cite[Proposition~1.8(vi)]{SaidiTamagawa2009}. Neither statement
by itself asserts that the exceptional set is empty. The deduction of
emptiness uses the cusp comparison, unchanged-label evaluation, and Weil
bound proved below. The general isomorphism theorem for curves and the
classification of arbitrary sections are distinct statements.

The two manuscript notices have different initial settings. Cote~149,
scans~32--34, discusses the characteristic-zero semiabelian Kummer argument;
scans~35--36 then isolate the characteristic-primary obstruction and ask
whether its persistence on pointed covers forces the two points to coincide
\cite[cote~149, scans~32--36]{GrothCote149}. Proposition~\ref{prop-charp-covering} gives
the precise covering condition used here: covers of the target curve,
with geometrically prime-to-$p$ Galois group, are tested over all finite
extensions of the constant field. The prime-to-$p$ abelianized condition
alone does not suffice, as Counterexample~\ref{ex-charp-abelian} shows.

Cote~143, scan~5, concerns recovery of a point from a germ of sections,
where a germ is unchanged on restriction to a smaller open Galois subgroup.
Its standing setting is over $\overline{\mathbb Q}$, introduced in
scans~2--4, and the recovery assertion there assumes an embedding into
a semiabelian variety \cite[cote~143, scans~2--5, especially equation~(11)]{GrothCote143}.
In the finite-field setting of Theorem~\ref{thm-charp-finite}, point-section
germs, with geometric conjugacy as above, also distinguish geometric
points. Indeed, define two such points over a common finite extension $L$.
Equality of their germs means equality of their section classes after
restriction to $G_M$ for some finite extension $M/L$; the theorem applied
over $M$ then makes the two points equal.

The quantitative development of these notices is
Theorem~\ref{thm-charp-count}: a single collision bounds the number of
nonexceptional rational points at every finite level, and makes exceptional
points have density tending to one along a selected nested tower. The
connected Kummer cover in its proof has $d_L$ rational lifts of each
nonexceptional point and two totally ramified rational points. The resulting
Weil estimate leads to Theorem~\ref{thm-charp-dichotomy}; combined with the
Sa\"idi--Tamagawa support-field input of Lemma~\ref{lem-charp-support}, it
gives the emptiness statement of Theorem~\ref{thm-charp-finite}.

\section{The proof structure}
\label{sec-charp-overview}
The first problem is to turn a proposed equality of proper point
sections into information about functions with zeros and poles at
those points. Fix a prime $r\in\Sigma$ with $r\ne p$. For a point $P$, puncture $C$ at
$P$, and replace the kernel of the map from the punctured geometric group to $\Delta_C^\Sigma$ by its maximal pro-$r$ quotient. The proper quotient $\Delta_C^\Sigma$ is
kept whole. A conjugacy of the proper
sections of $P,Q$ gives an isomorphism of these punctured arithmetic
groups over the identity of the proper group, preserving the cusp (Proposition~\ref{prop-charp-boundary}). This uses
an explicit relative configuration and boundary model.
Its fiber injection is proved by passing to a finite proper
cover that labels all punctures, where monodromy on first homology
has $r$-group image. A finite normal core then descends the resulting
quotient. Lifting to characteristic zero and tame specialization transfer the
argument to characteristic $p$.

An isomorphism of cusp groups must next recognize ordinary point
sections. At every open subgroup, Lemma~\ref{lem-charp-open} recovers
the full pro-$r$ group of the compactification. Its Frobenius action
gives the compactified point count, and cusp decomposition groups give
the deleted-point count. If an open subgroup contains a transported
point section, its corresponding cover therefore has a rational
point. Compactness over all such covers produces a compatible point,
as proved in Proposition~\ref{prop-charp-recognition}. So a point $R$ is carried to a point $T$ with the same proper section. If $T\ne R$, then $R$ is exceptional, hence rational over $F_C$.
Every point outside $C(F_C)$ therefore keeps its label.

The central cusp extensions have the degree-one orientation class.
Consequently the cusp isomorphism is the identity on $\Z_r(1)$.
Its difference cocycle has residues $+1,-1$ at $P,Q$.
If $n[P-Q]=0$ and $\operatorname{div}(f)=n(P-Q)$, the difference
between $\kappa_r(f)$ and $n$ times this cocycle is a constant
class, by Proposition~\ref{prop-charp-orientation}. Evaluation at
every point whose label is unchanged shows that $f/a$ has trivial
$r$-adic Kummer class there, for one $a\in k^\times$.
The exact order $n$ makes $f/a$ a non-$r$th-power function.
Its Kummer cover is thus geometrically connected. If $F_C\ne\bar k$, it would split
above all but a bounded number of points along a suitable tower of
finite constants, which the Weil bound excludes. For the quantitative theorem we perform the evaluation for all primes dividing $d_L$ and combine the constants by the Chinese remainder theorem. The two exceptional points are totally ramified in the $d_L$-fold cover. Its complementary cohomology has dimension $2g(d_L-1)$, so subtracting the base curve's point count saves the corresponding trace term. This also proves the field dichotomy.

For the sets of Theorem~\ref{thm-charp-finite} the field $F_C$ is proper, because a nontrivial subgroup of $G_k$ fixes all the torsion points that can be differences of exceptional points, and the fibers of the difference map have at most
two elements (Lemma~\ref{lem-charp-support}). Theorem~\ref{thm-charp-fg} follows by specialization, after passing from an affine curve to a cover whose compactification has genus at least two. For
Theorem~\ref{thm-charp-second}, the elements of $G_k$ that act through inner automorphisms lift to a central extension in which every section restricts to the same subgroup.

\section{Exceptional points, Kummer classes, section normalizers}
\label{sec-charp-kummer}
In this section $C$ is a proper hyperbolic curve over a finite field $k$ of characteristic $p$, and $\Sigma$ contains a prime different from $p$.

\begin{lemma}[Section normalizers, Sa\"idi--Tamagawa]
\leavevmode\clubpenalty=10000\relax\label{lem-charp-normalizer}\ignorespaces
If $L/k$ is finite and
$D\subset\Pi_{C_L}^\Sigma$ is a section subgroup, the image of a section $G_L\to\Pi_{C_L}^\Sigma$, then
$N_{\Pi_{C_L}^\Sigma}(D)=D$. \end{lemma} \sourcecredit{The inputs are \citet[Lemma~1.7]{SaidiTamagawa2009}.} \begin{proof} The subgroup $D$ is closed, its arithmetic projection is injective,
and that projection is the open subgroup $G_L$ itself.
\citet[Lemma~1.7]{SaidiTamagawa2009} proves that the arithmetic
projection is injective on its commensurator, hence on its
normalizer. Since the normalizer contains $D$ and $D$ already
surjects onto $G_L$, it equals $D$.
\end{proof}

Let $\widetilde C\to C$ be the pro-finite-étale cover that corresponds to $\Pi_C^\Sigma$, and for a closed point $\tilde x$ of $\widetilde C$ let $D_{\tilde x}\subset\Pi_C^\Sigma$ be its stabilizer. The projection maps
$D_{\tilde x}$ isomorphically onto $G_{k(x)}$, where $x$ is the image of $\tilde x$ in $C$.

\begin{lemma}[Exceptional points and decomposition groups]\leavevmode\clubpenalty=10000\relax\label{lem-charp-dictionary}\ignorespaces
A closed point $x$ of $C$ lies in $E_C$ if and only if there are closed points $\tilde x\ne\tilde y$ of $\widetilde C$, with $\tilde x$ above $x$, such that $D_{\tilde x}$ and $D_{\tilde y}$ are commensurable. If $L/k$ is a finite
extension, $E_{C_L}$ is the inverse image of $E_C$ in $C_L$, and $F_{C_L}=LF_C$. If $F_C\ne\bar k$, then $F_{C_L}\ne\bar k$.
\end{lemma}
\begin{proof}
Suppose that $R\ne S$ in $C(L)$ have the same section class and that $R$ lies above $x$. For points $\tilde x$ above $R$ and $\tilde y$ above $S$, suitably chosen, the groups $D_{\tilde x}\cap\Pi_{C_L}^\Sigma$ and
$D_{\tilde y}\cap\Pi_{C_L}^\Sigma$ are equal. They are open in $D_{\tilde x}$ and $D_{\tilde y}$, and $\tilde x\ne\tilde y$ because $R\ne S$. Conversely, let $D_{\tilde x}$ and $D_{\tilde y}$ be commensurable with
$\tilde x\ne\tilde y$. Their intersection $D$ maps isomorphically onto $G_L$ for a finite extension $L/k$, so the images $R,S$ of $\tilde x,\tilde y$ in $C(\bar k)$ lie in $C(L)$, and both have the section with image $D$.
If $R=S$, then $\tilde y=\delta\tilde x$ with $\delta\in\Delta_C^\Sigma$ and $\delta D\delta^{-1}=D$, so $\delta\in D\cap\Delta_C^\Sigma=1$ by Lemma~\ref{lem-charp-normalizer}, a contradiction. Hence $R\ne S$ and $x\in E_C$. The description by decomposition groups does not change
when $\Pi_C^\Sigma$ is replaced by the open subgroup $\Pi_{C_L}^\Sigma$; this gives the second assertion. If $F_C\ne\bar k$, then $G_{F_C}$ is a nontrivial closed subgroup of $G_k\simeq\widehat{\Z}$, hence infinite, and its open subgroup
$G_{LF_C}$ is not trivial.
\end{proof}

\paragraph{What happens to the exceptional set on a cover.}
\phantomsection\label{par:iiib-exception}
Consider for a moment any hyperbolic \(U/k\), possibly open,
with \(\varnothing\ne\Sigma\subseteq\{\ell:\ell\ne p\}\).
Here the geometric pro-\(\Sigma\) quotient factors through
the tame group, since wild inertia is pro-\(p\).
Use the exceptional points of Sa\"idi and Tamagawa
\cite[Remark~1.2, Definitions~1.5 and~1.10,
Proposition~1.8 and Corollary~1.11]{SaidiTamagawa2009}.
Their definition on the pro-cover compares stabilizers up
to commensurability. The calculation of GPT-6 Astra
\cite[B9, pp.~16--17]{M149Flagged} explains why passing
to a cover cannot by itself turn their finiteness theorem
into injectivity.

Indeed, no point above a puncture is exceptional by
Proposition~1.8(ii) of that paper. At an interior point
\(a\) of the pro-cover the stabilizer \(D_a\) projects
injectively onto an open subgroup of \(G_k\).
For distinct \(a,b\) with commensurable stabilizers, put
\(Z=D_a\cap D_b\) and \(G_L=\pr(Z)\). Inside
\(\pr^{-1}(G_L)\) both stabilizers become exactly \(Z\).
Thus the two images are rational over \(L\) with the same
section. They are distinct even as geometric points.
Otherwise an element of \(\Delta_U^\Sigma\) would carry
\(a\) to \(b\) and commensurate \(D_a\), contrary to
\cite[Lemma~1.7 and Proposition~1.8(iii)]{SaidiTamagawa2009}.
Conversely two distinct points with the same section class
over a finite extension admit lifts whose stabilizers
coincide over that extension. This gives the description of
Lemma~\ref{lem-charp-dictionary} for \(E_U\) on the open curve
as well. Distinct geometric points here
can belong to one Frobenius orbit.

Now let \(f:V\to U\) be a geometrically connected cover of
degree \(d\) given by an open subgroup \(H\subset\Pi_U^\Sigma\).
The same pro-cover serves for \(V\)
\cite[Remark~1.2]{SaidiTamagawa2009}.
Indeed write \(B=\pi_1(V_{\bar k})\subset A=\pi_1(U_{\bar k})\).
The normal core \(B_0\) of \(B\) in \(A\) has finite
\(\Sigma\)-group quotient since \(V\) comes from \(H\).
If \(B/N\) is any finite \(\Sigma\)-group quotient, intersect
the finitely many \(A\)-conjugates of \(B_0\cap N\) to get
\(N_0\). Then \(B_0/N_0\) embeds in a product of copies of
\(B/N\), so \(A/N_0\) is again a finite \(\Sigma\)-group.
This proves that \(B^\Sigma\) maps isomorphically to its
image in \(A^\Sigma\).
The new stabilizers are \(D_a\cap H\). Commensurability
is preserved and reflected, since these intersections have
finite index in their respective stabilizers. The exceptional
set upstairs is therefore unchanged. Comparing its orbit sets
under \(H\) and under the full group, using the stability
in Proposition~1.8(v), gives
\[
 E_V=f^{-1}(E_U),\qquad
 \#E_V(\bar k)=d\,\#E_U(\bar k)
 \quad\text{if } E_U \text{ is finite}.
\]
Here \(E_U(\bar k)\) counts all the geometric points over
the exceptional closed points. Finiteness for each cover
separately supplies no uniform bound. For cofinite
\(\Sigma\), emptiness follows from
Theorem~\ref{thm-charp-fg} applied over every finite
extension. We return to the proper curve \(C\).

For a prime $\ell\ne p$ and a semiabelian variety $G$ over a field of characteristic $p$, write $\kappa_\ell$ for the Kummer map from rational points to continuous cohomology with coefficients in $T_\ell G$; for $G=\mathbf G_m$ over a finite field
$L$ it identifies the $\ell$-primary part of $L^\times$ with $H^1(G_L,\Z_\ell(1))$. For an abelian group $M$, let $M\{\Sigma'\}$ be the group of the elements of finite order in $M$ whose order has no prime factor in $\Sigma$.

\begin{lemma}[Points with the same section]\leavevmode\clubpenalty=10000\relax\label{lem-charp-kummer}\ignorespaces
Let $L/k$ be finite, and let $b,x\in C(L)$ have geometrically conjugate sections in $\Pi_{C_L}^\Sigma$. Then $[x-b]\in J_C(L)\{\Sigma'\}$.
\end{lemma}
\begin{proof}
Let $\ell\in\Sigma$, and let $\phi:B\to J_C$ be an étale isogeny over $L$ of $\ell$-power degree. Pull $\phi$ back along the map $C_L\to J_C$, $y\mapsto[y-b]$. The result is a finite étale cover of $C_L$ whose geometric monodromy
group is a finite $\ell$-group, so it is given by a finite set on which $\Pi_{C_L}^\Sigma$ acts. A path from $b$ to $x$ that identifies the two sections identifies its fibers at $b$ and at $x$ as sets with an action of $G_L$. The fiber at $b$ contains the rational point $0$, so
there is a rational point above $x$, that is, $[x-b]\in\phi(B(L))$. If $\ell\ne p$, take $\phi=\ell^a$. If $\ell=p$, let $B=J_C/J_C[p^a]^0$ be the quotient by the connected part of $J_C[p^a]$, and let $\phi:B\to J_C$ be the étale isogeny induced by $p^a$. The group $J_C[p^a]^0$ has no
nontrivial $L$-point, so $J_C(L)\to B(L)$ is injective; both groups have the same number of elements, since $B$ and $J_C$ are isogenous over a finite field, so it is bijective and $\phi(B(L))=p^aJ_C(L)$. In both cases $[x-b]\in\ell^aJ_C(L)$ for every $a$. As $J_C(L)$ is finite, the $\ell$-primary part of
$[x-b]$ is zero.
\end{proof}

\begin{counterexample}[Two limitations of the generalized Jacobian]\leavevmode\clubpenalty=10000\relax\label{ex-charp-abelian}\label{ex-charp-abelian:proof}\noindent On cote~149, scan~35, Grothendieck explicitly observes
that prime-to-\(p\) abelian injectivity can fail.
The example of \cite[B7, pp.~13--14]{M149Flagged} is $E/\F_5:y^2=x^3+3x+2$. The five rational points are $O,(1,\pm1),(2,\pm1)$ by enumeration. For $U=E-\{O\}$ the reduced generalized Jacobian is $E$, since the toric part for one puncture is trivial. All four affine points thus have the same prime-to-five abelian Kummer class: multiplication by each integer prime to five is bijective on $E(\F_5)$. In fact the four abelianized section classes agree. The
single meridian dies on abelianization by the surface
relation \cite[Expos\'e~XIII, Corollaire~2.12]{SGA1}.
Thus the geometric prime-to-five abelianization is the
one for \(E\), given by its prime-to-five Tate module.
On \(E\) itself even the geometric group is abelian.
Removing the origin makes the curve hyperbolic, and
Theorem~\ref{thm-charp-fg} separates the four points in
the geometrically prime-to-five arithmetic group of \(U\).
For a direct proof see p.~\pageref{par:iiib-two-covers}. This is the distinction between the abelian map on scan~35 and the point map on scan~36.

On scan~37 Grothendieck formulates an auxiliary lemma for an anabelian elementary Artin variety embedded in its generalized Jacobian torsor: if a translate of a nonempty open of the variety lies inside the variety, the translation is trivial. In dimension one take $Y=E_{\bar k}-\{O\}$, where $E_{\bar k}$ is any elliptic curve over an algebraically closed field, and $u\ne0$ in $E(\bar k)$. Under $J_Y^1\simeq E_{\bar k}$ the translate of $E_{\bar k}-\{O,-u\}$ by $u$ omits $O$ and $u$, so lies in $Y$. Translation of the whole of $Y$ sends its unique omitted point to $u$ and does not preserve $Y$. The example concerns the unqualified open-subset lemma of hyperbolic type $(1,1)$; the page separately starts its proper-curve argument with genus at least two. The open-subset counterexample is compatible with the injectivity of ordinary point sections in Theorem~\ref{thm-charp-fg}.
\end{counterexample}
\sourcecredit{Grothendieck's prime-to-characteristic abelian limitation and open-subset translation lemma \citet[cote~149, scans~35--37]{GrothCote149}; the two explicit examples retain the distinct scopes of those assertions.}

\section{The relative configuration sequence}
\label{sec-charp-configuration}
The purpose of this section is to compare two punctured groups without
asserting exactness of a full mixed-prime configuration fiber. Until Proposition~\ref{prop-charp-arithmetic},
let $\Omega$ be an algebraically closed field of characteristic $p>0$, let $C/\Omega$ be a smooth proper connected curve of genus at least two, let $P\in C(\Omega)$, let $\Sigma$ be a set of primes, and fix
$r\in\Sigma$ with $r\ne p$. The prime $p$ may belong to $\Sigma$. Put
\[
 \Lambda=\pi_1(C-P),\qquad
 \Gamma=\pi_1\bigl((C\times C)-\operatorname{diag}C\bigr),\qquad
 \Delta=\pi_1(C)^\Sigma,
\]
where $\pi_1$ is the étale fundamental group; $\pi_1(C\times C)=\pi_1(C)\times\pi_1(C)$ \citep[Expos\'e~X, Corollaire~1.7]{SGA1}. Let $K_\Lambda$ be the kernel of the surjection $\Lambda\to\Delta$ and $K_\Gamma$ the kernel of the surjection
$\Gamma\to\Delta\times\Delta$, and put
\[
 F_{\crr}=\Lambda/\ker\bigl(K_\Lambda\to K_\Lambda^{(r)}\bigr),\qquad
 E_{\crr}=\Gamma/\ker\bigl(K_\Gamma\to K_\Gamma^{(r)}\bigr),
\]
where the superscript $(r)$ denotes the maximal pro-$r$ quotient; the two kernels are characteristic in $K_\Lambda$ and $K_\Gamma$, hence normal in $\Lambda$ and $\Gamma$. The finite quotients of $F_{\crr}$ are the finite quotients of $\Lambda$ in which the image of $K_\Lambda$ is an $r$-group, and
similarly for $E_{\crr}$. The fiber of the second projection over $P$ gives $\Lambda\to\Gamma$ and $F_{\crr}\to E_{\crr}$.

Why impose a condition on the kernel separately?
Sa\"idi and Tamagawa
\cite[Remark~3.14, pp.~177--178]{SaidiTamagawa2009}
(\cite[Remark~3.13, pp.~33--34]{fer-SaidiTamagawa2009})
ask about injectivity of the fiber map after taking the
full prime-to-\(p\) quotient throughout. If this held, one
could recover the arithmetic group of the punctured curve
as the inverse image of the section of \(P\). Equal sections
would give isomorphic punctured groups over the proper group.
The uniqueness in their Theorem~3.9 and the open-curve
statement in Corollary~3.10 would then identify the missing
points. Here is a finite obstruction to the first step.

\begin{counterexample}[Five classes of covers of degree twenty-four]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-five-push}\ignorespaces
Let \(C\) be the smooth projective model of
\(y^2=x^5-x+1\) over \(\mathbb F_5\), with \(P=\infty\).
Take the geometric groups over \(\overline{\mathbb F}_5\)
and let \(\Sigma\) consist of all primes other than five.
The map \(\Lambda^\Sigma\to\Gamma^\Sigma\) has nontrivial
kernel. Distinct rational points on \(C\) nevertheless give
distinct sections by Theorem~\ref{thm-charp-finite}.
\end{counterexample}
\sourcecredit{GPT-6 Astra \cite[A.28, pp.~88--90]{IIIB149Push},
using the presentation of Bardakov and Bellingeri
\cite[Proposition~4, p.~5]{IIIBBardakov}.}

\begin{proof}
First work on the closed oriented surface of genus two.
Write \(B\) for the pure braid group on two strands.
Order the points as (fixed point of the fiber, variable
point), exchanging the factors of our product. Forgetting
the second gives a locally trivial fibration. In a disk one
can move the first point by homeomorphisms fixed outside
the disk, giving the local product. Since the base has
contractible universal cover, the fundamental group \(F\)
of the fiber embeds in \(B\) as the kernel
\cite[Theorem~1, proof on p.~112]{IIIBFN},
\cite[\S2.1]{IIIBBellingeri}.

In the notation of \cite[pp.~3--5]{IIIBBardakov} set
\[
 (a,b,d,e)=(a_{2,1},b_{2,1},a_{2,2},b_{2,2}),\qquad
 A_i=a_{1,i},\quad B_i=b_{1,i}.
\]
The four handle loops form a free basis of \(F\).
With \([u,v]=u^{-1}v^{-1}uv\), the peripheral loop is
\(t=\tau_{1,2}=([a^{-1},b][d^{-1},e])^{-1}\) by (TR).
Use left conjugation \(x\mapsto gxg^{-1}\). Relations
(I), (II), (III-a1), (ER1) and (ER2) of Proposition~4
give the following images. Put \(c=[t,a]\).
\[
\begin{array}{c|cccc}
g&a&b&d&e\\ \hline
 A_1&t^{-1}at&t^{-1}b[a,t]&cdc^{-1}&cec^{-1}\\
 B_2&a&b&dt&t^{-1}et\\
 A_2&a&b&t^{-1}dt&t^{-1}e[d,t]
\end{array}
\]
In particular the exceptional relations here use the
conventions specified by Bardakov and Bellingeri on
pp.~3--4.

Represent a map \(F\to S_4\) by its tuple of values on the
basis. Let \(w=A_1B_2A_2\). Precomposing with conjugation by
\(w\) amounts to substituting the three rows in order from
top to bottom, recomputing \(t\) each time. Write this
operation as \(\Phi\). In the table, with permutations
multiplied from right to left, the last column gives
\(h_i\Phi(T_i)h_i^{-1}=T_{i+1}\) componentwise, modulo five.
\[
\begin{array}{c|cccc|c}
i&T_i(a)&T_i(b)&T_i(d)&T_i(e)&h_i\\ \hline
0&(34)&(234)&(134)&(143)&(24)\\
1&(34)&(234)&(123)&(234)&(13)\\
2&(34)&(234)&(123)&(143)&(234)\\
3&(34)&(123)&(234)&(123)&(243)\\
4&(34)&(234)&(134)&(124)&(13)
\end{array}
\]
For instance \(T_0(t)=(234)\) and
\(\Phi(T_0)=((23),(243),(143),(243))\).
The first pair of row zero generates the stabilizer of
\(1\), and the third entry moves \(1\), so this is a
surjection. All five are surjections by the table. The
first pair in row three generates \(S_4\). In the other
four rows the common first pair has trivial centralizer
and the last pairs differ. Thus the five classes in
\(\operatorname{Hom}(F,S_4)/S_4\) are distinct.

Write \(F^\Sigma,B^\Sigma\) for the pro-\(\Sigma\)
completions. If the fiber map were injective, compactness
would identify \(F^\Sigma\) with a closed subgroup of
\(B^\Sigma\) in its induced topology. As \(|S_4|=24\),
\(T_0\) extends to \(F^\Sigma\). Choose an open normal
\(N\) in \(B^\Sigma\) meeting that subgroup inside the
kernel of \(T_0\). The order \(m\) of \(w\) modulo \(N\)
is prime to five. Yet \(w^mxw^{-m}x^{-1}\) maps into
\(N\cap F^\Sigma\) for every \(x\in F\), so
\(\Phi^m(T_0)=T_0\), forcing \(5\mid m\).

The equation lifts over \(\mathbb Z_5\). On the affine
chart the polynomial has derivative \(-1\) modulo five.
At infinity \(u=1/x,\ v=y/x^3\) give
\(v^2=u-u^5+u^6\), smooth at the section \(u=v=0\).
These charts give a finite double cover of the projective
line with six simple branch points, hence a smooth proper
curve of genus two. The diagonal in the product and the
infinity section in the curve are smooth relative divisors.
Comparison with the complex fiber and specialization of
both pairs identify the two completed groups and their
map with \(\Lambda^\Sigma\to\Gamma^\Sigma\)
\cite[Expos\'e~XII, Corollaire~5.2, and Expos\'e~XIII,
Corollaire~2.9 and \S2.10]{SGA1}.
Indeed, for every finite \(\Sigma\)-group the sheaf of
torsor classes is locally constant and commutes with base
change. Over the strict local base restriction therefore
identifies the classes on the two fibers. This suffices
even without a choice of paths. For a specialization
homomorphism, surjectivity on these classes detects each
finite quotient of the source. Its image in any finite
quotient of the target must also be the whole quotient,
since a reduction to a proper subgroup would descend by
the same bijections. Thus specialization is an isomorphism,
and choices of paths affect the maps only by conjugacy.
\end{proof}

\paragraph{What happens if the base is kept whole.}
Put \(\Pi=\pi_1(C_{\overline{\mathbb F}_5})\).
Stix \cite[(2.3) and Proposition~2.7, pp.~3--5]{IIIBStixMono}
takes the pro-\(\Sigma\) quotient of the kernel over
\(\Pi\). The resulting fiber is indeed \(\Lambda^\Sigma\).
The diagonal section after pullback realizes its
conjugation action by inner automorphisms, which detects
every element since this fiber is center-free. For the
tame version see Hoshi, Sawada and Tsujimura
\cite[Definition~1.6(ii), Corollary~1.14 and
Lemma~2.8(iii)]{IIIBHST}. The compactification here is
the product with its smooth diagonal and the base is
proper with empty boundary, so its tame group is \(\Pi\).
Their Lemma~3.5 compares the images after passing to
one invertible prime.

One can see directly why this extension cannot descend
to \(\Pi^\Sigma\). For the punctured family \(f\) over
the lifted curve the sheaf \(R^1 f_*S_4\) is finite locally
constant by the same Corollaire~2.9, since \(24\) is a
unit. Its stalk is the set of simultaneous conjugacy
classes above. Over the Witt vectors of
\(\overline{\mathbb F}_5\), the full fundamental group
of the proper lifted base equals that of the special fiber
\cite[Expos\'e~X, Th\'eor\`eme~2.1]{SGA1}. Consequently
the image \(\bar w\in\Pi\) of the projected loop acts on
the five classes by the computed cycle, up to inversion
according to the convention for transport. This compares
one finite action across the fibers. Take
\(\epsilon\in\widehat{\mathbb Z}\) with component \(1\)
at five and zero elsewhere. Then
\(\bar w^\epsilon\in\ker(\Pi\to\Pi^\Sigma)\) still acts
by that five-cycle. Inner automorphisms act trivially on
classes. A pullback from \(\Pi^\Sigma\) would therefore
give a trivial action of this kernel, a contradiction.
Equality of two quotient sections alone supplies no
identification of their lifts to the full base in this
argument.

\paragraph{Which inverse image is needed.}
For the comparison in \cite[Proposition~1.8(ii),
pp.~14--15]{Mochizuki2007} (Proposition~1.6(ii) in
\cite[pp.~14--15]{M149MochizukiCuspidal}), take
\(k=\mathbb F_5\) and \(\Sigma\) as in
Counterexample~\ref{ex:iiib-five-push}. Here
\(\Sigma^\dagger=\Sigma\). All covers with geometric
Galois group of order prime to five are tame along
the indicated boundary. After maximal pro-\(\Sigma\)
completion the cuspidal kernel is already pro-\(\Sigma\),
being closed in a pro-\(\Sigma\) group
\cite[pp.~6, 11, 14]{Mochizuki2007}. Thus the natural
map to the inverse image of the decomposition group
of \(P\) has precisely the map in the counterexample
on geometric kernels. The homotopy argument with the full
base cannot give this identification. The four comments
in \cite{IIIBMochComments} concern other steps. See also
the comparison in \cite[A.34]{IIIBAOne,IIIBAOneCont}.

For point separation we need the identification with
the kernel over the proper product made pro-\(r\).
This is the assertion of Propositions~\ref{prop-charp-relative}
and~\ref{prop-charp-arithmetic} below. No conclusion
about slimness of the entire mixed-prime configuration
group will be needed. The next lemma explains the role
of the single prime.

\begin{lemma}[Free-fiber monodromy]\leavevmode\clubpenalty=10000\relax\label{lem-charp-free}\ignorespaces
Let $1\to L\to H\to B_0\to1$ be an exact sequence of discrete groups,
where $L$ is free of finite rank at least two. If conjugation by $H$
acts through an $r$-group on $L/[L,L]L^r$, the natural continuous map
$L^{(r)}\to H^{(r)}$ is injective. Every prescribed finite $r$-quotient
of $L$ is consequently dominated by the restriction of a finite
$r$-quotient of $H$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~1.26 and Proposition~1.27, pp.~18--19]{CravenFinite2012}; \citet[\S1.1, pp.~360--361]{MaireMagnus2014}.} \begin{proof} We use Burnside's basis theorem and its automorphism consequence
\cite[Theorem~1.26 and Proposition~1.27, pp.~18--19]{CravenFinite2012},
and the Magnus expansion \cite[\S1.1, pp.~360--361]{MaireMagnus2014}.
Write $L_r=L^{(r)}$. Its iterated Frattini subgroups are open and
characteristic, and they are cofinal: their images eventually vanish in
each finite $r$-quotient. For a finite $r$-group $Q$, the kernel of
$\Aut(Q)\to\Aut(Q/\Phi(Q))$ is an $r$-group. Indeed, it acts freely
on the $|\Phi(Q)|^d$ ordered lifts of a fixed basis of $Q/\Phi(Q)$,
and every such lift generates $Q$. Passing to characteristic finite
quotients proves that the kernel of
\[
 \Aut(L_r)\longrightarrow\Aut(L_r/\Phi(L_r))
\]
is pro-$r$. Thus the closure of the conjugation image of $H$ in the
profinite group $\Aut(L_r)$ is pro-$r$. The action extends continuously
to $H^{(r)}$.

For completeness, $L_r$ has trivial center. The Magnus map sends its
free generators to $1+X_i$ in the units of the noncommutative formal
power-series algebra $\F_r\langle\!\langle X_1,\ldots,X_d\rangle\!\rangle$.
It is injective: for each finite $r$-quotient $Q$ of $L_r$, substitution
$X_i\mapsto q_i-1$ is defined because the augmentation ideal of
$\F_r[Q]$ is nilpotent, and it recovers the quotient map to $Q$.
Nilpotence follows by induction on $|Q|$, using a central subgroup of
order $r$ and $(z-1)^r=0$. A power series commuting with both $X_1$
and $X_2$ is scalar. To see this, compare homogeneous terms: a
homogeneous polynomial commuting with $X_1$ has only the monomial
$X_1^n$, by comparing initial and terminal letters successively; then
commutation with $X_2$ eliminates every positive-degree term. A central
Magnus unit of augmentation one is therefore one.

The composite $L_r\to H^{(r)}\to\Aut(L_r)$ is the inner action,
so it is injective. A continuous injective map from a compact group
into a Hausdorff profinite group is a closed embedding. Given an open
normal subgroup $W$ of $L_r$, there is an open normal subgroup $N$ of
$H^{(r)}$ with $N\cap L_r\subset W$: use the induced topology and
then take the finite normal core of an open neighborhood. The quotient
$H^{(r)}/N$ gives the stated domination.
\end{proof}

For a finite quotient $A$ of $\Delta$ let $a:C_A\to C$ be the corresponding connected Galois cover, and put
\[
 Y_A=(C_A\times C_A)-(a\times a)^{-1}(\operatorname{diag}C)=(C_A\times C_A)-\bigsqcup_{\sigma\in A}\operatorname{graph}(\sigma).
\]
It is a connected Galois cover of $(C\times C)-\operatorname{diag}C$ with group $A\times A$. Choose a point $P_A$ of $C_A$ above $P$; the fiber of $\pr_2:Y_A\to C_A$ over $P_A$ is $V_A=C_A-a^{-1}(P)$. Put $L_A=\pi_1(V_A)$, the kernel of $\Lambda\to A$, and
$H_A=\pi_1(Y_A)$, the kernel of $\Gamma\to A\times A$. Then $L_A$ is the inverse image of $H_A$ in $\Lambda$. Let $K_A$ be the kernel of $\pr_2:H_A\to\pi_1(C_A)$.

\begin{lemma}[Labeled families]\leavevmode\clubpenalty=10000\relax\label{lem-charp-labelled}\ignorespaces
The map $L_A^{(r)}\to H_A^{(r)}$ is injective, and $L_A\to K_A^{(r)}$ is surjective. \end{lemma} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Proposition~4.1 and Exemples~4.4]{SGA1}; \citet[Expos\'e~IX, Th\'eor\`eme~1.10]{SGA1}; \citet[Expos\'e~XIII, Corollaire~2.9 and \S2.10]{SGA1}.} \begin{proof} We begin with the second assertion. The morphism $\pr_2:Y_A\to C_A$ is the complement of a divisor with normal crossings relative to $C_A$ in a smooth projective morphism with geometrically connected fibers. By \citet[Expos\'e~XIII, Proposition~4.1 and Exemples~4.4]{SGA1}, applied to the set of primes $\{r\}$,
the sequence $L_A^{(r)}\to H_A/\ker(K_A\to K_A^{(r)})\to\pi_1(C_A)\to1$ is exact.

For the first assertion we lift to characteristic zero. SGA~1, Expos\'e~III, Th\'eor\`eme~7.3 and Corollaire~7.4, gives a smooth projective curve $\mathcal C$ over the Witt ring of $\Omega$ with special fiber $C$. By
\citet[Expos\'e~IX, Th\'eor\`eme~1.10]{SGA1} the cover $C_A\to C$ lifts uniquely to a finite étale Galois cover $\mathcal C_A\to\mathcal C$ with group $A$, and by smoothness $P_A$ lifts to a section. The group $A$ acts freely on the geometric fibers of $\mathcal C_A$. Hence the graphs of its elements are disjoint
sections of the first projection, and
\[
 \Bigl(\mathcal C_A\times\mathcal C_A,\ \bigsqcup_{\sigma\in A}\operatorname{graph}(\sigma)\Bigr),\qquad
 (\mathcal C_A,\ A\text{-orbit of the section})
\]
are smooth proper schemes with a smooth relative divisor; the second is the fiber of the first over the section. By \citet[Expos\'e~XIII, Corollaire~2.9 and \S2.10]{SGA1} the maximal pro-$r$ quotients of the fundamental groups of the complements in the
special fiber and in the geometric generic fiber are identified by specialization, compatibly with the inclusion of the fiber, because $r\ne p$. The specialization discussion in \S2.10 also shows that these quotients do not change under an extension of algebraically closed fields. Everything is defined over a countable subfield of the geometric generic point, which embeds into $\mathbf C$, so
we may compute over $\mathbf C$, with the pro-$r$ completions of topological fundamental groups.

There $Y_A\to C_A$ is a topological fibration and $\pi_2(C_A)=0$, so that there is an exact sequence of discrete groups
\[
 1\to L\to H\to\pi_1^{\mathrm{top}}(C_A)\to1 ,\qquad L=\pi_1^{\mathrm{top}}(V_A),\quad H=\pi_1^{\mathrm{top}}(Y_A).
\]
The group $L$ is free of rank $2g(C_A)+|A|-1\geq2$. In
$H_1(V_A,\F_r)$ the boundary classes span a subspace $W$, and there is
an exact sequence
\[
 0\to W\to H_1(V_A,\F_r)\to H_1(C_A,\F_r)\to0.
\]
Monodromy acts trivially on $W$, because the punctures of the fibers of $Y_A\to C_A$ are the points of the graphs, so that they are
labeled by $A$. It acts trivially on the quotient, because the
compactified family is the product $C_A\times C_A\to C_A$. Choosing any
vector-space splitting shows that its image is contained in the additive
$r$-group $\Hom_{\F_r}(H_1(C_A,\F_r),W)$. This does not require
$r\nmid|A|$. By Lemma~\ref{lem-charp-free}, $L^{(r)}\to H^{(r)}$ is injective.
\end{proof}

\begin{proposition}[Exactness with a single-prime cusp kernel]\leavevmode\clubpenalty=10000\relax\label{prop-charp-relative}\ignorespaces
The induced sequence
\[
 1\longrightarrow F_{\crr}\longrightarrow E_{\crr}
       \xrightarrow{\pr_2}\Delta\longrightarrow1
\]
is exact. Every finite quotient of $F_{\crr}$ is dominated on the
fiber by a finite quotient of $E_{\crr}$ which has a normal $r$-subgroup
with quotient $A\times A$, for a finite quotient $A$ of
$\Delta$.
\end{proposition}
\begin{proof}
Let $q:F_{\crr}\twoheadrightarrow Q$ be continuous with $Q$ finite.
The image $R$ of $K_\Lambda$ is a normal $r$-subgroup, and
$A=Q/R$ is a quotient of $\Delta$. Then $q(L_A)=R$, so that $q$ on $L_A$ factors through $L_A^{(r)}$. By Lemma~\ref{lem-charp-labelled} there is an open normal subgroup $J$ of $H_A$ such that $H_A/J$ is
an $r$-group and every element of $L_A$ that maps into $J$ lies in the kernel of $q$. Take
\[
 J^*=\bigcap_{\gamma\in\Gamma/H_A}\gamma J\gamma^{-1}.
\]
This is a finite intersection since $J$ is normal in $H_A$. The group
$H_A/J^*$ embeds in a finite product of $r$-groups. Consequently
$\Gamma/J^*$ is a finite group, an extension of $A\times A$
by an $r$-group. Since $K_\Gamma\subset H_A$, the image of $K_\Gamma$ in $\Gamma/J^*$ is an $r$-group, so $\Gamma/J^*$ is a quotient of $E_{\crr}$. An element of
$\Lambda$ whose image lies in $J^*\subset H_A$ belongs to $L_A$ and to the kernel of $q$. This proves that $F_{\crr}\to E_{\crr}$ is injective, with the stated domination.

It remains to determine the image. Let $T$ be the kernel of $\pr_2:\Gamma\to\pi_1(C)$, let $\Gamma\to G$ be a finite quotient of $E_{\crr}$, and let $R$ be the image of $K_\Gamma$, an $r$-group. The quotient $G/R$ of $\Delta\times\Delta$ is dominated by $A\times A$ for a finite quotient $A$ of $\Delta$. Replacing
$G$ by the image of $\Gamma$ in $G\times(A\times A)$,
we may assume that $G/R=A\times A$. Indeed the new quotient
modulo the image of $K_\Gamma$ is the graph of the map
$A\times A\to G/R$ for the old quotient. Now $R$ is the
image of $H_A$. We have
\[
 T\cap H_A=K_A,\qquad
 \operatorname{im}(T\to A\times A)=A\times1
      =\operatorname{im}(\Lambda\to A\times A).
\]
The first equality uses injectivity of
$\pi_1(C_A)\to\pi_1(C)$. For the other two, $T$ is
trivial on the second factor and contains the image
of $\Lambda$, which surjects onto the first.
Thus $T=\operatorname{im}(\Lambda)K_A$. The map $K_A\to R$ factors through $K_A^{(r)}$, so by Lemma~\ref{lem-charp-labelled} the image of $K_A$ in $G$ is the image of $L_A$. Therefore $T$ and $\Lambda$ have the same image in
$G$. Passing to the limit, $F_{\crr}$ and $T$ have the same image in $E_{\crr}$; it is normal, and the quotient $E_{\crr}/F_{\crr}$ is a quotient of $\Gamma/T=\pi_1(C)$, which maps onto $\Delta$. The kernel $B$ of $E_{\crr}/F_{\crr}\to\Delta$ is a quotient of $M=\ker(\pi_1(C)\to\Delta)$. It is also
a quotient of $K_\Gamma^{(r)}$, because the first projection maps $F_{\crr}$ onto $\Delta$. But $M$ has no nontrivial finite $r$-quotient: the kernel $M_0$ of $M\to M^{(r)}$ is normal in $\pi_1(C)$, and $\pi_1(C)/M_0$ is an extension of $\Delta$ by a pro-$r$ group, hence a pro-$\Sigma$ group, so that $M_0=M$ by the definition of $\Delta$. Hence $B=1$.
\end{proof}

Now let $C$ be a proper hyperbolic curve over a finite field $k$ of characteristic $p$, and $P\in C(k)$. With the groups $K_\Lambda$, $K_\Gamma$ of $C_{\bar k}$, put
\[
 \Pi_{C-P,\crr}=\pi_1(C-P)/\ker\bigl(K_\Lambda\to K_\Lambda^{(r)}\bigr),\qquad
 \mathcal E_{\crr}=\pi_1\bigl((C\times C)-\operatorname{diag}C\bigr)/\ker\bigl(K_\Gamma\to K_\Gamma^{(r)}\bigr).
\]
They are extensions of $G_k$ by $F_{\crr}$ and by $E_{\crr}$, and $\mathcal E_{\crr}$ maps onto $\Pi_C^\Sigma\times_{G_k}\Pi_C^\Sigma$ with kernel $K_\Gamma^{(r)}$.

\begin{proposition}[The arithmetic fiber]\leavevmode\clubpenalty=10000\relax\label{prop-charp-arithmetic}\ignorespaces
The group $\Pi_{C-P,\crr}$ is the inverse image of a chosen point section
$s_P(G_k)$ under the second projection $\mathcal E_{\crr}\to\Pi_C^\Sigma$. The comparison is over the identity of the whole $G_k$.
\end{proposition}
\begin{proof}
The fiber $C-P$ induces a map of extensions
$\Pi_{C-P,\crr}\to
 \mathcal E_{\crr}\times_{\Pi_C^\Sigma,s_P}G_k$.
On geometric kernels it is the isomorphism of
Proposition~\ref{prop-charp-relative}, and on arithmetic quotients it is the identity
of $G_k$. Injectivity and surjectivity follow by the elementary
comparison of short exact sequences. Since $s_P$ is injective, the
right-hand group identifies with $\pr_2^{-1}(s_P(G_k))$.
Paths give exactly geometric inner conjugacy, not a change of the
arithmetic quotient.
\end{proof}

\begin{proposition}[The diagonal boundary and cusp transport]\leavevmode\clubpenalty=10000\relax\label{prop-charp-boundary}\ignorespaces
In the arithmetic situation of Proposition~\ref{prop-charp-arithmetic}, the image
$\mathcal D\subset\mathcal E_{\crr}$ of the fundamental group of a fixed diagonal boundary component fits into an
exact sequence
\[
 1\to\Z_r(1)\to\mathcal D\to\Pi_C^\Sigma\to1,
\]
and maps diagonally to $\Pi_C^\Sigma\times_{G_k}\Pi_C^\Sigma$. With paths chosen
through this boundary, the cusp subgroup of $\Pi_{C-P,\crr}$ is
$\mathcal D\cap\pr_2^{-1}(s_P(G_k))$.
If the sections of $P,Q\in C(k)$ in $\Pi_C^\Sigma$ are geometrically conjugate, there is an isomorphism $\Pi_{C-P,\crr}\simeq\Pi_{C-Q,\crr}$
over the identity of $\Pi_C^\Sigma$ that carries the cusp subgroup to a geometric
conjugate of the other cusp subgroup.
\end{proposition} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Proposition~5.2, pp.~315--316]{SGA1}; \citet[Expos\'e~XIII, Corollaire~2.12]{SGA1}; \citet[Theorem~3.10, pp.~73--77]{Mochizuki2007}
and its counterpart in \cite[Theorem~3.1, pp.~80--84]{M149MochizukiCuspidal}. See also
\citet[Theorem~2.6, p.~164]{SaidiTamagawa2009}.} \begin{proof} Let $D=\operatorname{diag}C\subset X=C\times C$. The covers that correspond to finite quotients of $\mathcal E_{\crr}$ have inertia of $r$-power order along $D$.
By the local Abhyankar lemma
\citep[Expos\'e~XIII, Proposition~5.2, pp.~315--316]{SGA1}, each cover becomes
étale after adjoining an $r^a$-th root of a local equation of $D$, for a
sufficiently large $a$. The unique extensions glue by étale descent on the
quotient charts
\[
 [\operatorname{Spec}A[w]/(w^{r^a}-z)\,/\,\mu_{r^a}],
\]
giving a finite étale cover of the corresponding root stack.
The boundary of this root stack is the gerbe of $r^a$-th roots of $\mathcal O_X(D)|_D$.
Its covers with trivial stabilizer action descend to
$D$, so its fundamental group has kernel equal to the image of
$\mu_{r^a}$. The transition maps are onto on this image and the identity
on the base. In the inverse limit one obtains a group $\mathcal T$ and a right exact sequence
$\Z_r(1)\to\mathcal T\to\pi_1(C)\to1$, a homomorphism $\mathcal T\to\mathcal E_{\crr}$ with image $\mathcal D$, and the composite of this homomorphism with the projection to the product is the diagonal of $\pi_1(C)\to\Pi_C^\Sigma$.
The kernel of $\mathcal D\to\Pi_C^\Sigma$ lies in the pro-$r$ group $K_\Gamma^{(r)}$. It contains the image of $\Z_r(1)$, and its quotient by this image is a quotient of $\ker(\pi_1(C)\to\Pi_C^\Sigma)$, which has no nontrivial finite $r$-quotient by the end of the proof of Proposition~\ref{prop-charp-relative}. Hence this
kernel is the image of inertia, a quotient of $\Z_r(1)$. The quotient is the full $\Z_r(1)$: the maximal pro-$r$ quotient of $\pi_1((C-P)_{\bar k})$, which is a quotient of $F_{\crr}$, is free, with boundary loop equal to the product
of the handle commutators \citep[Expos\'e~XIII, Corollaire~2.12]{SGA1}. Send one handle pair to
$1+e_{12},1+e_{23}$ and all other handles to one; then
\[
 [1+e_{12},1+e_{23}]=1+e_{13},\qquad
 (1+e_{13})^a=1+a e_{13}\quad(a\in\Z_r).
\]
Thus the boundary commutator has full $r$-adic order, including when
$r=2$, and Proposition~\ref{prop-charp-relative} preserves it in $E_{\crr}$. The transverse fiber meets the diagonal with multiplicity
one, so the local Kummer chart identifies its cusp inertia with this
inertia and induces the identity on $G_k$. Comparing the two exact
sequences identifies its cusp group with the stated inverse image.

For the final assertion, let $s_Q=\delta s_P\delta^{-1}$ with $\delta\in\Delta_C^\Sigma$.
By the exact sequence of $\mathcal D$ there is a geometric element
$d\in\mathcal D$ with $\pr_1(d)=\pr_2(d)=\delta$. The kernel $F_{\crr}$
of $\pr_2$ on $E_{\crr}$ maps onto $\Delta_C^\Sigma$ under $\pr_1$;
choose $e\in F_{\crr}$ with $\pr_1(e)=\delta^{-1}$. Since
$\pr_2(ed)=\delta$ and $\pr_1(ed)=1$, conjugation by $ed$ carries
$\pr_2^{-1}(s_P(G_k))$ onto $\pr_2^{-1}(s_Q(G_k))$ and induces the
identity on $\Pi_C^\Sigma$ through $\pr_1$, and on $G_k$. The element
$d$ normalizes $\mathcal D$, so conjugation by $d$ carries the cusp
subgroup $\mathcal D\cap\pr_2^{-1}(s_P(G_k))$ to
$\mathcal D\cap\pr_2^{-1}(s_Q(G_k))$; and $e$ lies in the geometric
subgroup of $\pr_2^{-1}(s_Q(G_k))$, so that conjugation by it replaces
the latter cusp subgroup by a geometric conjugate.
Proposition~\ref{prop-charp-arithmetic} identifies the two inverse images
with the cuspidally pro-$r$ punctured groups over $\Pi_C^\Sigma$. For comparison, take the
identity on the group of the proper curve in
\cite[Theorem~3.10, pp.~73--74]{Mochizuki2007}.
It preserves Frobenius, and the conjugacy of the point
sections gives exactly the required correspondence of their
decomposition groups. The prime \(r\in\Sigma\) is invertible
in \(k\). Hence the theorem gives the same existence assertion.
Its proof constructs compatible isomorphisms through the
successive quotients and uses the diagonal action to descend
from the Lie groups at each step. For that induction see
\cite[pp.~76--77]{Mochizuki2007} or
\cite[pp.~82--83]{M149MochizukiCuspidal}.
Sa\"idi and Tamagawa \cite[Theorem~2.6, p.~164]{SaidiTamagawa2009}
give the punctured-curve statement by reference to the latter
numbering. This is Theorem~2.7 in the preprint
\cite[p.~23]{fer-SaidiTamagawa2009}. Their comparison
of cuspidally abelian quotients for finite sets
\cite[Corollary~2.3, p.~161]{SaidiTamagawa2009}
starts with points outside the exceptional sets.
In the present application \(P,Q\) themselves would be
exceptional if distinct. The direct conjugation by \(ed\)
works at these very points. It gives existence without
requiring uniqueness up to cuspidally inner automorphisms.
For the prime-to-characteristic argument see GPT-6 Astra
\cite[A.89--A.90]{IIIBQuartic}, and for the present
prime sets the proof by Claude Opus~5.5 in
\cite[Proposition~4.5, pp.~9--10]{AICharp2026}.
\end{proof}

\subsection{Which sets of primes preserve the full fiber?}
\label{sec:iiib-primes}

The relative sequence above suffices for the point
argument, which continues in \S\ref{sec-charp-recognition}.
We now determine what happens if one takes the same
completion on all three groups. The five-cycle in
Counterexample~\ref{ex:iiib-five-push} detected a prime
absent from the order of the covering group. The general
proof produces such a prime on the homology of a cover.

\begin{theorem}
\leavevmode\clubpenalty=10000\relax\label{thm:iiib-fiber-primes}\ignorespaces
Let \(C\) be a smooth proper connected curve of genus
\(g\geq2\) over an algebraically closed field, let \(P\)
be a point, and let \(U=(C\times C)-\operatorname{diag}C\).
Over \(\mathbb C\), the sequence
\[
 1\longrightarrow\pi_1(C-P)^\Sigma
 \longrightarrow\pi_1(U)^\Sigma
 \longrightarrow\pi_1(C)^\Sigma\longrightarrow1
\]
is exact precisely when \(\Sigma\) is empty, is a singleton,
or contains all primes. In characteristic \(p>0\), for
\(p\notin\Sigma\), it is exact precisely when
\(|\Sigma|\leq1\). In the other cases within these
hypotheses only injectivity on the left fails.
\end{theorem}
\sourcecredit{GPT-6 Astra
\cite[A.8--A.10]{IIIBAOne,IIIBAOneCont}.
For the positive cases see Mochizuki and Tamagawa
\cite[Definition~1.1 and Proposition~2.2(i)]{IIIBMTConfig}.}

\begin{proof}
Over \(\mathbb C\) take topological groups and then
complete, by \cite[Expos\'e~XII, Corollaire~5.2]{SGA1}.
Write \(F,B\) for the fiber and total groups as above,
now in genus \(g\). The Fadell--Neuwirth sequence is
exact before completion. After completion, quotienting
by the closed image of \(F\) gives the completed base
group by the universal property. This proves right
exactness.

The empty case is immediate. For \(\Sigma=\{r\}\) use
Lemma~\ref{lem-charp-free}. There is only one puncture,
so \(H_1(C-P,\mathbb F_r)\to H_1(C,\mathbb F_r)\)
is an isomorphism. The family after filling is a product,
hence the monodromy on this space is trivial.

For all primes, conjugation gives
\(\widehat B\to\operatorname{Aut}(\widehat F)\), since
\(\widehat F\) is finitely generated and its characteristic
open subgroups are cofinal. Its restriction to
\(\widehat F\) through the fiber map is the inner action.
Here is the center argument of
\cite[A.11]{IIIBLieApprox}, also used in Tome~III.A,
Chapter~21. A nonidentity central element would have
nonidentity image in a finite quotient \(D\). For the
corresponding regular cover of the bouquet of \(2g\)
circles, the first rational homology is
\(\mathbb Q\oplus\mathbb Q[D]^{2g-1}\).
Indeed the edge and vertex modules are respectively
\(2g\) copies and one copy of the regular module, and
\(H_0\) is the one-dimensional trivial module. Split the exact
sequences over \(\mathbb Q[D]\). The resulting faithful
action detects that element on integral homology modulo
some integer. This homology is a finite quotient of the
open kernel in \(\widehat F\), by the finite-index core
argument. The deck action is conjugation there, contrary
to centrality. Thus \(\widehat F\) embeds.

\emph{Passing to proper covers.}
Suppose the fiber map is injective for \(\Sigma\).
Let \(a:C'\to C\) be a connected finite \'etale Galois
cover with group \(A\) of order supported on \(\Sigma\).
Choose \(P'\) over \(P\). The cover
\[
 Y=(C'\times C')-\bigcup_{\sigma\in A}
       \operatorname{graph}(\sigma)\longrightarrow U
\]
has group \(A\times A\), and its fiber over \(P'\)
is \(V=C'-a^{-1}(P)\). The groups of \(Y\) and \(V\)
inherit their full pro-\(\Sigma\) topologies from
\(B\) and \(F\), respectively. Indeed, for a normal
subgroup of finite \(\Sigma\)-index, intersect the
finitely many ambient conjugates of any further normal
subgroup of finite \(\Sigma\)-index in it. The intermediate
quotient embeds in a product of finite \(\Sigma\)-groups
and the ambient quotient is an extension of such groups.
Consequently the completed group of \(V\) embeds in
that of \(Y\).

In the completed fiber kill the closed normal subgroup
generated by the meridians of the punctures other than
\(P'\). Each puncture is labeled by a section, so conjugation
by the discrete total group preserves the subgroup. Its
normalizer is closed, hence it is normal in the completed
total group as well. Filling the graphs other than the
diagonal kills exactly this subgroup. Indeed, in the
discrete group van Kampen kills the normal closure of a
transverse meridian of each filled graph, and each meridian
can be taken in the chosen fiber. Completion takes this
quotient to the quotient by the closed normal closure.
The injection therefore survives filling, giving the
assertion for \(C'\) and \(P'\).

\emph{Two primes in the fiber.}
Choose distinct \(r,\ell\in\Sigma\). Work for the moment
on a surface of genus \(h\geq2\) where the injection
holds. Write it as a one-holed torus containing \(P\)
joined to a surface \(M\) of genus \(h-1\) with one
boundary. On the punctured surface send the two torus
generators to \(1+e_{12},1+e_{23}\) in the upper
unitriangular group \(A_0=\operatorname{UT}_3(\mathbb F_r)\)
and the handles of \(M\) to one. The two generators and
their commutator generate \(A_0\), of order \(r^3\).
A meridian maps to a central element \(z\) of order \(r\).
Write \(D^\circ\) for this regular cover and \(D\) for
its compactification. Above \(M\) are disjoint copies
\(M_s\) indexed by the sheets. For a fixed \(s\) consider
\[
 W=\{u_s-u_{zs}\mid u\in H_1(M,\mathbb F_\ell)\}
      \subset H_1(D,\mathbb F_\ell).
\]
Intersection with the handle curves dual to a basis in
\(M_s\) recovers \(u\). We use the symplectic form on
\(H_1(M,\mathbb F_\ell)\) through this identification.
The restriction of the form of \(D\) is twice that
form and vanishes when \(\ell=2\).

Let \(\alpha\) be an oriented nonseparating simple closed
curve in \(M\). Join it to \(P\) by a simple arc avoiding
the other marked point. A regular neighborhood of the
curve, the arc and the puncture has two outer boundaries
\(\alpha_0,\alpha_1\) and a circle about \(P\).
Pushing \(P\) once along the corresponding simple based
loop gives opposite twists about \(\alpha_0,\alpha_1\)
\cite[Fact~4.7, p.~103]{IIIBFMFive}. Indeed an isotopy
rotating the core once and tapering to zero at the two
edges of the annulus gives these two twists. Take
\(\alpha_0\) parallel to \(\alpha\) in \(M\).
The boundary monodromies are then \(1\) and \(z^{\pm1}\).

The \(r\)-th power of the push lifts by the identity off
the twisting annuli. On a component of degree \(n\)
above an annulus the twist exponent upstairs is
\(\pm r/n\), by dividing the angular displacement by
\(n\). This is an integer for \(n=1,r\), so the maps
glue and fix all sheets above the other marked point.
Each component over the pair of pants has \(r\) short
boundaries, one long boundary and one boundary over
the puncture. After capping the last one, the boundary
relation gives the class of the long lift, up to orientation,
as
\[
             \sum_{j=0}^{r-1}[\alpha_{z^j s'}]
\]
for a sheet \(s'\) in the corresponding orbit.
It pairs to zero with \(W\). The twists along the short
lifts have exponent \(\pm r\). By the twist formula
\cite[Proposition~6.3, pp.~176--177]{IIIBFMFive}, their
product acts on \(W\) as
\[
        u\longmapsto
        u\ \pm r\langle u,[\alpha]\rangle[\alpha].
\]
The sign depends on the choice of push. All these actions
use the same sheet labels.

Every line modulo \(\ell\) has a vector with one coordinate
equal to one. Lifting that coordinate to one gives a primitive
integral class. It is represented by such an \(\alpha\)
\cite[Proposition~6.2 and the one-boundary case,
pp.~173--175]{IIIBFMFive}. In the construction there, a
handle carries parallel copies of the simple curve of the
reduced slope. Joining copies on adjacent handles by bands
performs the Euclidean algorithm on their multiplicities,
leaving one curve for a primitive class. Since \(r\) is
invertible modulo \(\ell\), powers give all transvections
\(T_v(b)u=u+b\langle u,v\rangle v\).

For completeness these generate
\(\operatorname{Sp}_{2h-2}(\mathbb F_\ell)\).
A transvection in direction \(v-u\) takes \(u\) to \(v\)
when \(\langle u,v\rangle\ne0\). For nonzero \(u,v\)
with zero pairing, first pass through a vector outside
both orthogonal hyperplanes. Thus one may fix a first
basis vector \(e\). If its partner \(f\), with
\(\langle e,f\rangle=1\), has image \(f+w+ae\), with
\(w\) in the symplectic complement of the pair, then
\(T_{w+e}(1)\) takes that image to \(f+(a-1)e\) while
fixing \(e\). Apply \(T_e(a-1)\) and proceed by induction
on the complement. This works also for \(\ell=2\).

The cover subgroup has its full pro-\(\Sigma\) topology
in the completed total group by the assumed injection
and the core argument. Thus \(H_1(D,\mathbb F_\ell)\)
is a finite continuous quotient of this subgroup after
completion. The chosen powers of pushes preserve the
subgroup and the kernel of this quotient, because their
lifts fix the base sheet and extend over the punctures.
Their closure still does so, and acts continuously on
the finite quotient, as one sees by testing coset
representatives. The image on \(W\) is consequently
a finite \(\Sigma\)-group. We have proved that
\[
        |\operatorname{Sp}_{2h-2}(\mathbb F_\ell)|
        =\ell^{(h-1)^2}\prod_{i=1}^{h-1}(\ell^{2i}-1)
\]
has every prime divisor in \(\Sigma\). For the formula,
choose each successive symplectic pair in dimension \(2i\)
in \((\ell^{2i}-1)\ell^{2i-1}\) ways.

\emph{An omitted prime.}
If \(q\notin\Sigma\), put \(d=\operatorname{ord}_q(\ell)\).
In particular \(d=1\) for \(q=2\). The integral homology
of \(C\) surjects onto \(\mathbb Z/r^m\) for every \(m\),
giving connected cyclic covers of genus \(h=1+r^m(g-1)\).
The injection would pass to these covers. Take \(h-1\ge d\).
Now \(q\mid\ell^{2d}-1\), a contradiction.

Finally in characteristic \(p\notin\Sigma\), lift the
smooth proper curve together with its marked point and
apply the same specialization as in
Counterexample~\ref{ex:iiib-five-push}, as detailed for
the labeled family in Lemma~\ref{lem-charp-labelled}.
This identifies the whole diagram for the chosen set of
invertible primes. The all-prime case is excluded.
\end{proof}

\paragraph{The scope of one-prime reconstruction.}
The formation in \cite[Definition~1.1(ii) and
Proposition~2.2(i), pp.~5, 11--14]{IIIBMTConfig}
is primary or total. For the class of all finite groups
with orders supported on \(\Sigma\), those cases mean one
prime or all primes. The family has connected regular
base and split boundary, the primes must be invertible,
and for each such prime the cyclotomic and compact
first-homology images modulo that prime must belong to
the formation. Over the complex point both images are
trivial. For a primary formation the proof uses the
pro-\(\ell\) kernel in the automorphism group acting
trivially on mod-\(\ell\) abelianization. The two-prime
calculation above shows why an argument of this kind
cannot suffice in general. Mochizuki's comments
\cite{IIIBMTComments} concern Proposition~1.4 and
Corollary~6.3. The formation in Proposition~2.2 is unchanged.

Wakabayashi \cite[Proposition~1.4 and Theorem~3.9]{IIIBWaka}
works with one prime \(\ell\) invertible in both finite
fields. Start with hyperbolic curves \(X,Y\), possibly
affine, and the logarithmic fibers at rational points of
their compactifications. At an interior point this amounts
to making one new puncture. A Frobenius-preserving
isomorphism of their geometrically pro-\(\ell\) groups
matching the specified decomposition groups of the
diagonal cusps extends to the two-point configuration
groups. The extension respects switching, the indicated
diagonal groups and the map to the original curve groups,
with uniqueness up to inner automorphisms. In the proof,
switching in the Lie groups brings in the second fiber.
The images of the two geometric fibers generate the
geometric configuration group, recovering the desired
restriction.

Taking inverse images of corresponding decomposition
groups now transports the comparison to other punctures.
The corresponding point itself need not be uniquely
specified by this prescription
\cite[Corollary~3.10 and Remark~3.10.1]{IIIBWaka}.
Theorem~4.4 there starts from a Frobenius-preserving
isomorphism on the original curves and treats all
configuration spaces compatibly with permutations and
projections. For proper curves the two-point step uses
\cite[Theorem~3.1]{M149MochizukiCuspidal}. In each case
the geometric group of the base curve is itself
pro-\(\ell\). In Proposition~\ref{prop-charp-arithmetic}
we retain the entire proper pro-\(\Sigma\) quotient and
impose the single prime on its cuspidal kernel. Information
about the separate pro-\(\ell\) groups does not recover
mixed finite quotients by this procedure. See
\cite[A.36--A.37]{IIIBAOneCont}.

\subsection{Which finite quotients of the fiber can the total group detect?}
\label{sec:iiib-finite-fiber}

For a finite quotient of the total group to dominate a
given quotient of the fiber, its kernel must cut the fiber
in a subgroup of the prescribed kernel. This suffices,
since the map from the fiber then factors through its image.
The distinction between the two completions can be seen
on a single curve. We give the finite examples of
\cite[A.6--A.7 and A.12]{IIIBAOne,IIIBAOneCont}.

Use Bellingeri's presentation of the full surface braid
group on two strands \cite[Theorem~1.2, pp.~2--4]{IIIBBellingeri}.
Here the \emph{first} strand moves in the fiber and
\([x,y]=xyx^{-1}y^{-1}\). With one generator pair \(a_i,b_i\)
per handle and interchange \(\sigma\), write
\[
 t=\prod_{i=1}^g[a_i,b_i^{-1}]=\sigma^2 .
\]
This is the meridian, by (TR). The handle generators are
a free basis of the punctured surface group \(F_{2g}\)
in the pure braid group \(P_2\). Indeed the polygon cut
along them is a disk with the other point removed
\cite[\S2.2, Figs.~1--4]{IIIBBellingeri}, and the base
of the fibration has trivial \(\pi_2\). Write \(a,b,c,d\)
for the first two pairs. The remaining relations are
\[
\begin{array}{ll}
 \sigma^{-1}x\sigma^{-1}x=x\sigma^{-1}x\sigma^{-1}
    &\text{for each handle letter }x,\\
 {}[\sigma^{-1}x\sigma,y]=1
    &\text{if the handle of }x\text{ precedes that of }y,\\
 \sigma^{-1}a_i\sigma^{-1}b_i=b_i\sigma^{-1}a_i\sigma
    &\text{for each pair.}
\end{array}
\]

\begin{example}[A quotient with central inertia]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-finite-positive}\ignorespaces
In genus two take \(V=\mathbb F_3^4\) and
\(A=V\times\mathbb F_5\), with additive groups understood.
There is an odd quotient of \(P_2\) of order \(492075\)
over \(A\times A\) whose restriction to the fiber has
order \(1215\) over \(A\). Both kernels over the indicated
proper quotients are central of order three.
\end{example}

\begin{proof}
Put \(J(v,w)=v_1w_2-v_2w_1+v_3w_4-v_4w_3\).
Take coordinates \((v_1,v_2,z,f_1,f_2)\) in
\(V^2\times\mathbb F_3\times\mathbb F_5^2\).
Use addition with the extra term
\(2J(v_1+v_2,w_1+w_2)\) in the central coordinate
when multiplying by \((w_1,w_2,u,h_1,h_2)\).
Bilinearity gives associativity. The commutator has
central coordinate \(J(v_1+v_2,w_1+w_2)\), since
\(4=1\) in \(\mathbb F_3\). Call the group \(G\).

Adjoin the involution switching the two factors in
each pair. Send \(\sigma\) to this involution times the
central element with coordinate two. Use the four standard
vectors in the first copy of \(V\) for \(a,b,c,d\),
adding one in the first \(\mathbb F_5\) for \(a\).
All unspecified coordinates are zero. The first eight
relations above hold by alternation and orthogonality
of the two handles. For a paired relation, commuting
the switched \(a_i\) past \(b_i\) contributes one,
which cancels the contribution \(-4\) from the two
inverse interchanges. Finally \(t\) has central coordinate
\(-2=1\), as does \(\sigma^2\).

Project the pure image to \(A\times A\) by forgetting
\(z\). The four generators and their switched conjugates
span the eight vector directions. The cube of \(a\)
and its switched conjugate generate the two factors
of order five. Finally \([a,b]\) generates the central
kernel of this projection. The whole center is larger,
since it also contains \((v,-v,0,f_1,f_2)\) for all
\(v,f_1,f_2\). Thus the pure image is all of \(G\), of order
\(3^9\cdot25\). The fiber maps onto the subgroup with
\(v_2=f_2=0\), of order \(3^5\cdot5\). Killing \(t\)
gives the indicated proper quotients. In particular these
maps factor through the relative quotients in
Proposition~\ref{prop-charp-relative} with \(r=3\)
and \(\Sigma\) the odd primes.
\end{proof}

\begin{proposition}[Two finite obstructions]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-finite-push}\ignorespaces
Send \(a,b\) to \(1+e_{12},1+e_{23}\) in
\(H=\operatorname{UT}_3(\mathbb F_r)\), and the other
handles to one. Write \(K\) for the kernel in \(F_{2g}\)
and \(N=[K,K]K^\ell\). In the following cases no finite
\(\Sigma\)-quotient of \(P_2\) dominates \(F_{2g}/N\).
\[
 \begin{array}{c|cc|c|c}
    g&r&\ell&\Sigma&|F_{2g}/N|\\\hline
    2&3&5&\text{odd primes}&27\cdot5^{82}\\
    3&2&3&\{2,3\}&8\cdot3^{41}
 \end{array}
\]
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.7, (CF.1)--(CF.2), and A.12]{IIIBAOne,IIIBAOneCont}.
The chain calculation below gives the actions on the
indicated vectors without listing a full Schreier basis.}

\begin{proof}
The rank of \(K\) is \(1+r^3(2g-1)\) by the covering
graph of the bouquet of \(2g\) circles, giving the orders.
If a map \(P_2\to T\) with kernel \(L\) dominates
the displayed quotient then \(L\cap K\subset N\).
Hence \(K/N\) is the quotient of the image of \(K\)
by the image of \(N\) in \(T\). The normalizer of \(K\)
preserves \(N\), so its action on \(K/N\) would factor
through a subgroup of \(T\).

For a handle letter \(x\) put \(X=\sigma x\sigma^{-1}\)
and write \(\varphi_X\) for conjugation by \(X\).
The first relation and its conjugate by \(\sigma\)
say that \(t^{-1}X\) commutes with \(x\) and
\(xt^{-1}\) commutes with \(X\). Hence
\[
 \varphi_X(x)=txt^{-1},\qquad
 \varphi_X(t)=u_x=tx^{-1}txt^{-1}.
\]
The mixed relation on a pair \(c,d\) gives
\(\varphi_C(dt^{-1})=tdt^{-1}\) and its conjugate gives
\(\varphi_D(c)=ct^{-1}\). In particular
\[
 \begin{array}{c|cc}
     &c&d\\\hline
   \varphi_C&tct^{-1}&tdt^{-1}u_c\\
   \varphi_D&ct^{-1}&tdt^{-1}
 \end{array}
\]
and likewise on a third pair \(e,f\).
Earlier handles are fixed, by conjugating the
different-handle relation by \(\sigma\). For any
letter \(y\) on a later handle, \(t^{-1}Xt\) commutes
with \(y\). Thus \(\varphi_X(y)\) is conjugation of
\(y\) by \(u_x^{-1}t\).

Write \(z\) for the image of \([a,b]\) and
\(h=z^{-1}\) for the image of \(t\). For a letter
\(x\) after the first pair let \(x_s\) denote its loop
at vertex \(s\in H\) of the covering graph. Set
\(\bar x=x_1-x_z\). These differences are independent
in integral homology and remain so modulo \(\ell\),
since their loop edges are distinct.

Here are details of the short computation on these cycles.
In each substituted word in \(t,c,d\) and, when present,
\(e,f\), record the endpoint \(h^i\) of its lift from one
and its edge chain \(v\). Denote the path of a letter
starting at one by \([x]\), also for the word \(t\).
Use coefficients in \(\mathbb Z[h]/(h^r-1)\), with \(h\)
translating the path to the next sheet. Concatenation and
reversal give
\[
 (h^i,v)(h^j,w)=(h^{i+j},v+h^iw),\qquad
 (h^i,v)^{-1}=(h^{-i},-h^{-i}v).
\]
Start with \((h,[t])\) and \((1,[x])\) for the later
letters. For example \(u_c\) gives
\((h,[t]+(h^2-h)[c])\). To take a further power, evaluate
the same words with the resulting pairs in place of
the original ones. With \(S=1+h+\cdots+h^{r-1}\), this
gives the following changes to the chains, all endpoints
returning to their initial values.
\[
 \begin{array}{c|c|l}
 \text{push}&\text{letter}&\text{chain added}\\\hline
 C^r&d&S[t]+(r-S)[c]\\
 D^r&c&-S[t]-(r-S)[d]\\
 (CE)^2\ (r=2)&d,f&S[t]+(2-S)([c]+[e])
 \end{array}
\]
All other handle chains are unchanged. In the first two
rows \(r=2,3\), and the third pair gives the same two
rows with \(e,f\) in place of \(c,d\). For the last row
apply the substitutions for \(C,E,C,E\) successively
to the list of pairs, including the conjugations on the
later handle. Thus after \(C\) and \(E\), both \(d,f\)
end at \(h\), while \(c,e\) still end at one.
All the displayed powers preserve the quotient map to
\(H\) and hence normalize \(K\). To pass to the differences
multiply by \(1-h^{-1}\), which kills \(S\).

In genus two, on the ordered basis \(\bar c,\bar d\),
the two matrices are
\[
 \begin{pmatrix}1&3\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\-3&1\end{pmatrix}.
\]
Their product sends \(\bar c-\bar d\) to its negative
modulo five. The action therefore has even order.

In genus three the five elements
\(C^2,D^2,E^2,F^2,(CE)^2\) give the matrices
\(I+2vv^{\mathsf T}J\), where \(J\) now denotes the
matrix of the alternating form above and \(v\) runs through
the four basis vectors \(\bar c,\bar d,\bar e,\bar f\)
and \(\bar c+\bar e\). In the convention of
Theorem~\ref{thm:iiib-fiber-primes} this is \(T_v(-2)\).
Modulo three the first four generate the two copies of
\(\operatorname{SL}_2(\mathbb F_3)\) on the handle pairs,
by elementary row operations. Conjugating the fifth by
these gives every direction with both components nonzero.
Thus we obtain all symplectic transvections by taking
powers, and the argument of
Theorem~\ref{thm:iiib-fiber-primes} gives the whole
symplectic group of order \(3^4\cdot8\cdot80=51840\).
One can see the missing prime directly. The product
\((CE)^2F^2D^2D^2C^2\) acts modulo three by
\[
 \begin{pmatrix}
 2&0&2&2\\
 2&2&0&0\\
 1&1&0&2\\
 0&0&1&1
 \end{pmatrix}.
\]
Its characteristic polynomial is \(X^4+X^3+X^2+X+1\),
so its order is five. In each row the normalizer action
has order divisible by a prime outside \(\Sigma\), as
required.
\end{proof}

The specialization in Theorem~\ref{thm:iiib-fiber-primes}
applies to the first row in characteristic two and to
the second away from two and three. For the first row and
Example~\ref{ex:iiib-finite-positive} one may use the smooth
projective model of \(y^2+y=x^5\) over
\(\overline{\mathbb F}_2\). The pole of order five excludes
a root in the rational function field. The double cover is
\'etale off infinity, and the pole equation gives ramification
index two there, with orders \(-2,-5\) for \(x,y\).
The uniformizer \(u=x^2/y\) changes under \(y\mapsto y+1\)
by \(s^3\), where \(s=1/x\). Indeed \(u^2+s^3u=s\),
so \((1+s^2u)\,ds=s^3\,du\). The different exponent is
six, and Riemann--Hurwitz gives genus two.

\subsection{The monodromy of a moving branch divisor}
\label{sec:iiib-moving}

There is another proof of the failure in
Theorem~\ref{thm:iiib-fiber-primes} when just one prime \(p\)
is omitted. It shows where to look for an obstruction even
on the \emph{compact} homology of an auxiliary cover.
An injection would force every reduction of a certain
integral monodromy group away from \(p\) to have order
prime to \(p\). We give the construction and both arguments
of GPT-6 Astra \cite[A.87, pp.~94--99]{IIIBQuartic}.
The argument specific to \(p=2\) uses the uniform bound
on the derived lengths of solvable linear groups of fixed
degree. The general argument gives arbitrarily large
\(p\)-parts.

\paragraph{The family.}
In the construction of Kodaira fibrations by cyclic covers
one pulls a disjoint union of graphs back until its divisor
class becomes divisible. See Rollenske
\cite[\S1.3, pp.~855--857]{IIIBRollenske} for the relation
to the constructions of Kodaira and Atiyah, and Catanese and
Rollenske \cite[Proposition~4.2 and Lemma~4.3,
pp.~9--11]{IIIBDoubleKodaira} for extension of a given
cover of a fiber after \'etale base change. Here one needs
control of the primes in the Galois closure of the entire
tower. We choose the base change explicitly.

Let \(C\) be a compact Riemann surface of genus \(g\geq2\),
\(P\in C\), and \(U=(C\times C)-\operatorname{diag}C\).
Project to the second factor. Choose \(r=3\) for \(p=2\)
and \(r=2\) for \(p\) odd. Take the connected covers
\[
 a:C'\longrightarrow C,\qquad b:B\longrightarrow C
\]
defined by a cyclic quotient of order \(r\) and by the
full quotient \(H_1(C,\mathbb F_r)\), respectively.
Both are \'etale. Put \(m=r^{2g}\). Then \(b\) has degree
\(m\) and factors through \(a\). On \(Y=C'\times B\) the
inverse image \(D\) of the diagonal under \(a\times b\)
therefore consists of \(r\) disjoint graphs of maps
\(B\to C'\), each \'etale of degree \(m/r\).

In the K\"unneth decomposition of the diagonal class
modulo \(r\), the two terms in bidegrees \((2,0),(0,2)\)
pull back to zero by the degrees. The term in \((1,1)\)
also pulls back to zero. Indeed every homomorphism
\(\pi_1(C)\to\mathbb F_r\) vanishes on \(\pi_1(B)\).
Thus \(c_1(D)=r\alpha\) in integral cohomology.
For clarity, the image of \(\alpha\) in
\(H^2(Y,\mathcal O_Y)\) is killed by \(r\), hence zero.
The exponential sequence therefore gives a holomorphic
line bundle with class \(\alpha\). Its \(r\)th power
differs from \(\mathcal O_Y(D)\) by the image of an element
of \(H^1(Y,\mathcal O_Y)\). Dividing that element by \(r\)
and adjusting the bundle gives
\[
                 L^r\simeq\mathcal O_Y(D).
\]
Since \(Y\) is projective, this is algebraic by Serre
\cite[Theorems~2--3 and Proposition~18, pp.~19--20 and
31--32]{C2SerreGAGA}.

Take the cyclic cover \(\rho:S\to Y\) given by the
\(r\)th root of the section cutting out \(D\).
Near a graph one has \(w^r=t\) in coordinates \(t,z\),
where \(z\) comes from \(B\). Thus \(w,z\) are smooth
coordinates upstairs. The projective morphism \(S\to B\)
is smooth with connected fibers. Indeed \(S_z\to C'\)
is cyclic with full inertia at each point of
\(a^{-1}(b(z))\), so its sheets form one orbit.
Riemann--Hurwitz gives
\[
 g(C')=1+r(g-1),\quad g(B)=1+m(g-1),\quad
 h=g(S_z)=1+r^2(g-1)+r(r-1)/2.
\]
The curves \(S_z\) cannot all be isomorphic. For a fixed
source \(T\) the morphisms \(q:T\to C'\) of degree \(r\)
form a scheme of finite type. Their graphs have fixed
Hilbert polynomial for a product polarization, and the graph
condition that projection onto \(T\) be an isomorphism is
open. Their tangent spaces are \(H^0(T,q^*T_{C'})\), since
a first-order change of the map is a derivation along it.
These vanish by negative degree. There are consequently
only finitely many such maps and branch sets. But
\(a^{-1}(b(z))\) varies with \(b(z)\) over all of \(C\).

\paragraph{An intersection calculation.}
For \(g=2\) and \(r=3\), \(m=81\), the two covering
curves have genera \(4,82\) and the fiber has genus \(13\).
Deleting the three ramification points changes its first
Betti number from \(26\) to \(28\).
The signature calculation of
\cite[(A.87.10), p.~96]{IIIBQuartic} can be made directly
as in \cite[Proposition~3.1(i), pp.~7--8]{IIIBDoubleKodaira}.
Each graph has normal bundle pulled back from \(T_{C'}\),
of degree \(27(2-2\cdot4)=-162\). Its intersection with
\(K_Y\) is \(27\cdot6+162=324\). Consequently
\[
 D^2=-486,\qquad K_Y D=972,\qquad
 K_Y^2=2e(Y)=1944 .
\]
There are three sheets off \(D\) and one on \(D\).
Also the ramification divisor with multiplicities is
\(\tfrac23\rho^*D\). It follows that
\[
 e(S)=3e(Y)-2e(D)=3888,\qquad
 K_S^2=3(K_Y+\tfrac23D)^2=9072 .
\]
Thus the signature \((K_S^2-2e(S))/3\) is \(432\).
We next use the varying curves to control the orders
of the monodromy images.

\paragraph{What injectivity would imply.}
Write \(S^\circ=S-\rho^{-1}D\). We have a tower
\[
 S^\circ\longrightarrow Y-D
 \longrightarrow (C\times B)-\operatorname{graph}(b)
 \longrightarrow U .
\]
Every arrow is Galois of \(r\)-power degree. The Galois
closure of the composite also has \(r\)-power degree.
Indeed at each step over the preceding normal closure
one takes a compositum of conjugate \(r\)-extensions,
whose group embeds in a product of \(r\)-groups.
For \(b(z)=P\) the same argument applies to
\(S_z^\circ\to C-P\), of degree \(r^2\).

Let \(\Sigma\) consist of all primes other than \(p\).
A subgroup containing a normal subgroup of finite
\(\Sigma\)-index inherits the full pro-\(\Sigma\) topology.
To see this also for the discrete groups, intersect any
normal subgroup of the prescribed subgroup of finite
\(\Sigma\)-index with the given normal subgroup of the
ambient group. Inside the latter, the intersection is
normal of finite \(\Sigma\)-index. Intersecting its
finitely many ambient conjugates preserves that property,
and the index in the ambient group is still a
\(\Sigma\)-number. Thus if
\(\pi_1(C-P)^\Sigma\to\pi_1(U)^\Sigma\) were injective,
so would be
\[
       \pi_1(S_z^\circ)^\Sigma\longrightarrow
       \pi_1(S^\circ)^\Sigma .
\]
Here one uses the commutative square of fiber maps, with
both vertical maps injective by the index argument.

The family of punctured surfaces is locally trivial.
Over a small disk in \(B\) one can move the disjoint
branch points by an isotopy of \(C'\) and lift the resulting
trivialization off the branch locus to the finite cover.
Thus the discrete fiber image is normal and the quotient
is \(\pi_1(B)\). This is the fibration argument of
\cite[\S2.1, p.~3]{IIIBBellingeri} applied upstairs.
Under the supposed injection the completed fiber is
therefore a closed normal subgroup. For \(\ell\ne p\)
it has the finite quotient \(H_1(S_z,\mathbb F_\ell)\).
The kernel is stable under the discrete total group,
since transport respects the punctures. Its normalizer is
closed, so the completed total group acts too. The action
is continuous, as can be tested on lifts of a basis of
the finite quotient. The fiber acts trivially. By density
the image equals that of ordinary monodromy on the same
homology. Hence for
\[
 \Gamma=\operatorname{im}\bigl(\pi_1(B)\longrightarrow
                    \operatorname{Sp}_{2h}(\mathbb Z)\bigr)
\]
the reduction of \(\Gamma\) modulo \emph{every}
\(\ell\ne p\) would have order prime to \(p\).

\paragraph{Why the connected monodromy group is nontrivial.}
By Deligne \cite[Corollary~4.2.9(a), p.~48]{IIIBDeligneHodgeTwo},
the identity component of the Zariski closure of \(\Gamma\)
is semisimple. Indeed \(S\to B\) is smooth and proper over
a smooth connected complex curve. Its first cohomology is
a local system, dual to the homology used here.
In Deligne's proof semisimplicity of the representation gives
reductivity. A nontrivial character of the connected group
would occur in a tensor construction on the representation
and its dual. The finite order of rank-one constituents
in (4.2.8)(iii) excludes this.

If the identity component were trivial, \(\Gamma\)
would be finite. After a connected finite \'etale base
change a symplectic basis would then be global. The period
matrix \(Z\) of the fibers would be a single-valued holomorphic
function on the compact covering curve with values in Siegel
upper half space. Indeed the holomorphic one-forms vary in
the Hodge subbundle and can be normalized by their periods
on the first half of the basis. In the bounded realization
\((Z-iI)(Z+iI)^{-1}\) every entry is constant. The principally
polarized Jacobians would all be isomorphic, hence also the
curves by Torelli \cite[Theorem~12.1(a), p.~38, and
\S13, pp.~40--44]{MilneJacobian}. This contradicts variation
of the branch sets.

\paragraph{The argument for odd orders.}
For \(p=2\), Feit and Thompson
\cite[Chapter~I, \S1, p.~775]{IIIBOddOrder} make every
one of these finite reductions solvable. The bound of
Zassenhaus on the derived length of solvable linear groups
depends only on the degree. We use its formulation in
Newman \cite[p.~59 and \S2, pp.~61--65]{IIIBNewman}.
The uniformity in the field is essential. For a single
integer \(d\) depending on \(2h\), the \(d\)th derived
subgroup of \(\Gamma\) would reduce to the identity
modulo every odd prime. It would itself be trivial by
integrality. Solvability passes to the Zariski closure,
since the iterated commutator identity is polynomial
on the group. This contradicts nontrivial connected
semisimple monodromy.

For the genus-two example at the end of
\S\ref{sec:iiib-finite-fiber} one can specialize directly.
Glue \(y^2+y=x^5\) over \(\mathbb Z_2\) to
\(v^2+u^3v=u\) by \(u=1/x,\ v=u^3y\). This gives a
finite flat double cover of the projective line, with
the section \(u=v=0\). The partial derivative in \(y\)
is one on the finite chart of the special fiber and
the partial derivative in \(u\) is a unit at infinity.
Properness then excludes a nonsmooth locus on the generic
fiber as well. The comparison for this pair and its
diagonal is the one in Theorem~\ref{thm:iiib-fiber-primes}.

\paragraph{Reductions at split primes.}
For a proof valid for every \(p\) we use the following
consequence of strong approximation from
\cite[(A.87.13), pp.~97--98]{IIIBQuartic}. Let
\(\Gamma\subset\operatorname{GL}_N(\mathbb Z[1/M])\)
be finitely generated. Suppose the identity component \(G\)
of its Zariski closure over \(\mathbb Q\) is nontrivial and
semisimple. Then for each \(j\geq1\) there are infinitely
many primes \(\ell\nmid pM\) for which
\[
             p^j\mid\#(\Gamma\bmod\ell).
\]
Here \(\Gamma\bmod\ell\) denotes the image in the original
matrix group. We explain the passage through a different
representation, since the isogeny used in this passage
can have degree divisible by \(p\).

Put \(\Gamma_0=\Gamma\cap G(\mathbb Q)\). This subgroup has
finite index and is dense in \(G\) for the Zariski topology,
as the identity component is open and closed in the algebraic
group. Pass to the simply connected covering
\[
  1\longrightarrow Z\longrightarrow\widetilde G
     \xrightarrow{\pi} G\longrightarrow 1,\qquad c=\#Z.
\]
For \(x\in G(\mathbb Q)\) choose a geometric lift \(u\).
The cocycle \(\sigma\mapsto u^{-1}\sigma(u)\) has values
in \(Z\). Changing the lift changes it by a coboundary,
and centrality shows that multiplication of lifts gives
multiplication of cocycles. Thus the obstruction to rational
lifting is a homomorphism
\(G(\mathbb Q)\to H^1(\mathbb Q,Z)\). Its target is abelian
of exponent dividing \(c\). Since \(\Gamma_0\) is finitely
generated, its image is finite. The kernel \(\Gamma_1\) on
\(\Gamma_0\) is still dense in \(G\). Indeed finitely many
translates of its closure cover the connected group \(G\).

Take rational lifts of a finite generating set of \(\Gamma_1\).
They generate a subgroup \(\widetilde\Gamma\) mapping onto
\(\Gamma_1\). Its closure maps onto \(G\), since a finite
morphism is closed. This closure has full dimension and
\(\widetilde G\) is connected. Thus \(\widetilde\Gamma\)
is Zariski dense. No splitting of the extension on
\(\Gamma_1\) is needed.

Choose a faithful rational matrix representation of
\(\widetilde G\). Invert a finite set \(E\) of primes including
those dividing \(Mc\) so that the lifted generators and their
inverses are integral. Take the schematic closures in this
matrix group and in the original one for \(G\). After enlarging
\(E\) these are smooth semisimple groups, and \(\pi\) extends
to a central isogeny with finite \'etale kernel of degree \(c\).
Indeed the defining maps, their identities and the finite
locally free kernel spread out from the generic fiber, and
we may restrict to the open set of smooth semisimple fibers.
The first model is also the schematic closure of
\(\widetilde\Gamma\), by density on the generic fiber and
flatness. Thus reduction followed by \(\pi\) computes the
reduction of the matrices we started with.

The main theorem of Matthews, Vaserstein and Weisfeiler
\cite[p.~515]{IIIBMVW} treats the absolutely almost simple
case. Here several simple factors may occur. We use Nori
\cite[\S5, pp.~273--274, Theorem~5.4]{IIIBNoriStrong}.
The complex points of the covering group are connected and
simply connected, as required in that theorem. The closure
of \(\widetilde\Gamma\) for the congruence topology is
therefore open in
\[
       \prod_{\ell\notin E}\widetilde G(\mathbb Z_\ell).
\]
An open subgroup contains all factors outside a finite set.
Reduction to \(\widetilde G(\mathbb F_\ell)\) is surjective
by smooth lifting, and passage to the closure preserves a
finite image. Hence for all but finitely many primes
\[
            \widetilde\Gamma\bmod\ell
                        =\widetilde G(\mathbb F_\ell).
\]

Let \(K/\mathbb Q\) be finite Galois, splitting
\(\widetilde G\) and containing the roots of unity of order
\(p^{j+v_p(c)}\). To see directly that infinitely many primes
split completely, choose an integral primitive element with
minimal polynomial \(f\). If the prime divisors of all the
nonzero \(f(n)\) formed a finite set of product \(R\), take
\(d=f(b)\ne0\). The polynomial
\[
                     f(b+dRt)/d
\]
has integral coefficients and is congruent to \(1\) modulo
\(R\). For large integral \(t\) its absolute value exceeds
one. Any prime divisor then contradicts the choice of \(R\).
Outside the discriminant of \(f\), a root modulo \(\ell\)
gives a prime of residue degree one, hence complete splitting
by the Galois hypothesis.

Discard the exceptional primes above, \(p\), and the finitely
many primes where the splitting isomorphism has yet to extend.
At each remaining split prime the split maximal torus has
positive rank and \(p^{j+v_p(c)}\) divides \(\ell-1\).
Thus the order of \(\widetilde G(\mathbb F_\ell)\) is divisible
by this power. The kernel on rational points embeds in the
group of geometric points of the \'etale kernel, of order
\(c\). Its order therefore \emph{divides} \(c\). At most
\(v_p(c)\) powers of \(p\) are lost on passing to the image
\(\Gamma_1\bmod\ell\), which proves the assertion.

Apply this to the integral monodromy above. It is finitely
generated because \(B\) is compact. Its rational Zariski
closure gives the complex one by extension of scalars.
Indeed a polynomial relation on rational matrices splits
into rational relations by expanding the coefficients in
a basis of their rational span. We have verified both
conditions on its identity component. Already \(j=1\)
contradicts the orders forced by injectivity. This proves
the assertion for complex curves. For characteristic \(p\)
apply the prime-to-\(p\) specialization isomorphisms to a
lift of the pointed curve and to its square with diagonal
as in Theorem~\ref{thm:iiib-fiber-primes}
\cite[XIII, Corollary~2.9 and \S2.10]{SGA1}.
Only the configuration map has to specialize. All period
calculations take place over \(\mathbb C\).

Thus the obstruction can be read on compact homology after
a cover of a punctured fiber. For \(r=3\) this same tower of
degree nine will explain a different limitation after
Proposition~\ref{prop-charp-compactification}. Neither
argument exhibits two points with the same section.

\section{Finite covers, compactification, and point recognition}
\label{sec-charp-recognition}
We now recover point sections from the punctured arithmetic group by
comparing all its finite covers. Let $C/k$ be a proper hyperbolic curve over a finite field of characteristic $p$, and $r\in\Sigma$ with $r\ne p$. For $P\in C(k)$ write
$G_P=\Pi_{C-P,\crr}$, the \emph{cuspidally pro-$r$ group}. With
\[
 K_P=\ker\bigl(\pi_1((C-P)_{\bar k})\longrightarrow\Delta_C^\Sigma\bigr),\qquad
 N_P=\ker\bigl(K_P\longrightarrow K_P^{(r)}\bigr)
\]
it is $\pi_1(C-P)/N_P$. It maps to $\Pi_C^\Sigma$ with pro-$r$
kernel and keeps the whole arithmetic quotient. For a finite extension $L/k$, let $(G_P)_L$ be the inverse image of $G_L$. A cusp subgroup
means the image of the decomposition group at the missing point
on the normalization of a cover; its geometric subgroup is inertia.
All cusp conjugacies below are geometric conjugacies.

\begin{lemma}[The residual kernel is invisible in every closed subgroup]
\leavevmode\clubpenalty=10000\relax\label{lem-charp-open}\ignorespaces
Let $F$ be profinite, let $K\triangleleft F$ be closed, and let $r$ be a
prime. Put $N=\ker(K\to K^{(r)})$. If $I\le F$ is any closed subgroup
containing $N$, the quotient map induces a natural isomorphism
\[
                         I^{(r)}\simeq(I/N)^{(r)}. \] \end{lemma} \sourcecredit{The inputs are \citet[sections~1.3--1.4, pp.~7--9]{ResidualRibes2012}.} \begin{proof} Put $M=\ker(N\to N^{(r)})$. Both residual kernels are characteristic,
so $M\triangleleft K$. The group $K/M$ is an extension of the pro-$r$
group $K/N$ by the pro-$r$ group $N/M$ and is therefore pro-$r$.
Indeed every finite continuous quotient of such an extension is an
extension of finite $r$-groups. The universal property of $K^{(r)}$
now gives $N\subseteq M$. Since $M\subseteq N$, equality holds.
Thus $N$ has no nontrivial continuous pro-$r$ quotient.

Every continuous homomorphism from $I$ to a finite $r$-group consequently
kills $N$. Conversely, every finite $r$-quotient of $I/N$ is one of $I$.
The two systems of finite quotients are the same, which proves the natural
isomorphism. This is the idempotence argument for a residual associated to
an extension-closed class of finite groups; the pro-class completion
framework and universal property are given in
\cite[sections~1.3--1.4, pp.~7--9]{ResidualRibes2012}.
The closed-overgroup conclusion follows from the finite-quotient argument above.
\end{proof}

The special form of $N$ is necessary. For $F=I=N=C_r$, replacing $N$ by
an arbitrary closed normal subgroup would identify the nontrivial group
$I^{(r)}=C_r$ with $(I/N)^{(r)}=1$.

\begin{proposition}[Compactification and Frobenius at every open level]\leavevmode\clubpenalty=10000\relax\label{prop-charp-compactification}\ignorespaces
Put $U=C-P$ and $F=\pi_1(U_{\bar k})$. For every open subgroup $I\le F$ containing $N_P$, let $V$ be the
corresponding connected geometric cover of $U_{\bar k}$ and let $\bar V$
be its smooth compactification. If $T_I$ is the closed normal
subgroup of $I/N_P$ generated by all its cusp inertia images, then
the covering and compactification maps induce an isomorphism
\[
             ((I/N_P)/T_I)^{(r)}\simeq\pi_1(\bar V)^{(r)}.
\]
This isomorphism is compatible with every arithmetic outer action
preserving the cover. Consequently, a cusp-preserving isomorphism $G_P\simeq G_Q$ over $G_k$ preserves the
integral Frobenius polynomial and the point counts of every pair
of corresponding open covers, over every finite constant extension.
\end{proposition} \sourcecredit{The inputs are \citet[formula (1.5.1) and Theorem (1.6)]{Deligne1974}.} \begin{proof} One has $I=\pi_1(V)$. The inertia subgroups of $I$ at the points of $\bar V-V$ lie in $K_P$, up to conjugation, and their images in $I/N_P$ are pro-$r$ groups. Let $T\triangleleft I$ be the closed normal subgroup generated by these inertia
subgroups. A finite étale cover of $V$
extends étale over $\bar V$ exactly when each of them
acts trivially: its normalization is finite
over the smooth curve, and the criterion is the unramified
criterion at each discrete valuation ring. Hence $I/T\simeq\pi_1(\bar V)$.
By Lemma~\ref{lem-charp-open}, applied to $K_P\subset F$, every continuous homomorphism from $I$ to a finite $r$-group
kills $N_P$. The finite $r$-quotients of $I$ that kill
$T$ are therefore those that kill the closed product $TN_P$.
The image of $T$ in $I/N_P$ is $T_I$. Hence
\[
 ((I/N_P)/T_I)^{(r)}
   \simeq (I/TN_P)^{(r)}
   \simeq (I/T)^{(r)}
   \simeq\pi_1(\bar V)^{(r)}.
\]
Each map is induced
by a geometric quotient and is consequently natural.
There is no assumption that $N_P\subseteq T$, or that $[F:I]$
is an $r$-power.

\paragraph{Arithmetic compatibility and Frobenius.}
Let $L/k$ be finite and let $H\le(G_P)_L$ be an open subgroup
whose arithmetic projection is the whole $G_L$. Its connected cover $V_H\to U_L$ is geometrically connected: the
image of its arithmetic fundamental group in $G_L$ is all of
$G_L$, so its field of constants is $L$. Its geometric subgroup
is an $I/N_P$ as above. Arithmetic conjugation by $H$ permutes
the boundary inertia groups and preserves every kernel
in the displayed construction. The isomorphism is thus equivariant
for the outer $G_L$-action on the geometric compactification group.
It identifies, in particular,
\[
 H^1(\bar V_{H,\bar L},\mathbf Z_r)
   =\operatorname{Hom}_{\mathrm{cont}}
        (\pi_1(\bar V_{H,\bar L})^{(r)},\mathbf Z_r)
\]
with its continuous Frobenius action.

An isomorphism of the original arithmetic relative groups over
$G_k$, preserving the cusp decomposition conjugacy class, identifies
the groups belonging to corresponding open subgroups $H$.
It also identifies their systems of cusp inertia. Their compactified
$r$-adic $H^1$ representations are therefore isomorphic over
$G_L$. For the geometric Frobenius $\operatorname{Fr}_L$, the
smooth proper curve trace formula and integrality theorem give
\[
 P_{\bar V_H}(t)=\det(1-t\operatorname{Fr}_L\mid
       H^1(\bar V_{H,\bar L},\mathbf Q_r))\in\mathbf Z[t],
 \qquad
 \#\bar V_H(L_m)=|L|^m+1-
       \operatorname{Tr}(\operatorname{Fr}_L^m\mid H^1),
\]
where $L_m/L$ is the degree-$m$ extension. These are
\citet[formula (1.5.1) and Theorem (1.6)]{Deligne1974}; their
hypotheses apply to every smooth proper geometrically connected
compactification, including genus zero or one. Equality of the
$r$-adic characteristic polynomials implies equality of their
integer polynomials because $\mathbf Z[t]\hookrightarrow\mathbf Q_r[t]$.
The compactified point counts consequently agree for every $m$.

\paragraph{Recovering the deleted points.}
Choose one cusp decomposition subgroup $D_P$ of $(G_P)_L$.
The boundary points of $\bar V_H$ are indexed by the finite double
coset set $H\backslash(G_P)_L/D_P$. For a representative $g$, the
residue degree of the corresponding boundary point is
\[
       [G_L:\operatorname{pr}(H\cap gD_Pg^{-1})].
\]
This follows directly from the decomposition-group action on the
finite fiber of the cover: the stabilizer is the displayed
intersection and its arithmetic projection is the Galois group
of the residue field. It remains valid in the relative quotient,
because the cover factors through that quotient and the decomposition action has exactly the same image. The isomorphism
over $G_L$ identifies the double cosets and these degrees.
A deleted point of degree $d$ contributes $d$ points over $L_m$
if $d\mid m$, and zero otherwise. Subtracting the equal boundary
counts from the compactified counts proves
$\#V_H(L_m)=\#V_{H'}(L_m)$ for all corresponding covers and all $m$.
For an open subgroup with a smaller arithmetic projection, begin
over its finite field of constants; this covers every open
level claimed in the statement.
\end{proof}

\paragraph{What remains at a different prime.}
\phantomsection\label{par:iiib-two-cubics}
The exponent \((r)\) in Proposition~\ref{prop-charp-compactification}
matters even for the composition of two cyclic covers of
degree \(r\). Here is the example of
\cite[(A.87.11)--(A.87.12), p.~97]{IIIBQuartic}.

Take \(C\) smooth, proper and connected of genus \(g\geq2\)
over an algebraically closed field of characteristic two,
or over \(\mathbb C\). Take the odd primes for \(\Sigma\)
and \(r=3\). Use geometric fundamental groups. As above set
\[
 F=\pi_1(C-P),\qquad K=\ker(F\to\pi_1(C)^\Sigma),
 \qquad N=\ker(K\to K^{(3)}).
\]
Here \(F/N\) is already pro-odd, as an extension of
a pro-odd group by a pro-three group. One gets the
same quotient by first passing to \(F^\Sigma\), since
every quotient over \(\pi_1(C)^\Sigma\) with pro-three
kernel factors through both maps.

Choose a connected cyclic \'etale cubic \(a:C'\to C\).
Such covers exist by the surface presentation
\cite[XIII, Corollary~2.12, pp.~290--292]{SGA1}.
On \(C'\) put \(B=a^*P\), a sum of three distinct points.
Choose a degree-one line \(M\). The degree-zero line
\(\mathcal O(B)\otimes M^{-3}\) has a cube root
by surjectivity of multiplication by three on the Jacobian
\cite[Theorem~8.2, pp.~13--14]{ThetaMilne}.
Tensor that root with \(M\) to obtain \(L\) with
\(L^3\simeq\mathcal O(B)\). Taking the cube root in \(L\)
of the section with divisor \(B\) gives a cyclic cubic
\(D\to C'\). A simple zero gives the local model \(u^3=t\),
so the cover is connected, smooth and totally ramified at
each of the three points. It is \'etale elsewhere. Thus
\[
 g(C')=3g-2,\qquad
 2g(D)-2=3(2g(C')-2)+6,\qquad g(D)=9g-5 .
\]

Let \(F'\leq F\) correspond to \(C'-B\) and
\(\chi:F'\to\mathbb Z/3\) to the second cover away
from the branch points. Put \(I=\ker\chi\).
We have \(K\subset F'\), and \(\chi(K)=\mathbb Z/3\)
since a meridian maps to a generator. Thus \(F'=IK\)
and \(N\subset I\). In particular the degree-nine cover
of \(C-P\) is visible in \(F/N\). The pro-odd topology
on \(\pi_1(C)\) induces the full pro-odd topology on
\(\pi_1(C')\), since the intersection of the three
conjugates of an odd-index normal subgroup of
\(\pi_1(C')\) still has odd index in \(\pi_1(C)\).
Consequently \(F'/K=\pi_1(C')^\Sigma\), giving
\[
 1\longrightarrow (I\cap K)/N\longrightarrow I/N
    \longrightarrow\pi_1(C')^\Sigma\longrightarrow 1 .
\]
The kernel is pro-three and contains the three puncture
inertia images. Write \(H=(I/N)/T_I\) as in
Proposition~\ref{prop-charp-compactification}. Filling
the punctures gives a surjection
\(\pi_1(D)^\Sigma\to H\). For any odd prime \(\ell\ne3\)
every continuous character of \(H\) with values in
\(\mathbb F_\ell\) factors uniquely through
\(\pi_1(C')^\Sigma\). Abelianizing the same surface
presentation on each curve now gives
\[
 \dim_{\mathbb F_\ell}H^1(H,\mathbb F_\ell)
     =6g-4
     <18g-10
     =\dim_{\mathbb F_\ell}H^1_{\text{\'et}}(D,\mathbb F_\ell).
\]
For \(g=2\) only eight dimensions of the twenty-six remain.

At three the whole proper pro-three group survives.
For open \(I\) the proof in
\cite[(A.87.15), p.~100]{IIIBQuartic} also gives a
finite-quotient explanation of Lemma~\ref{lem-charp-open}.
Given \(J\triangleleft I\) open of three-power index,
take \(I_0\) to be the intersection of the \(F\)-conjugates
of \(I\), and \(J_0\) the intersection of those of
\(I_0\cap J\). Then \(I_0/J_0\) embeds in a product of
copies of \(I/J\), and \(K\) has three-group image in
\(F/I_0\) since \(N\subset I_0\). Its image in \(F/J_0\)
is therefore also a three-group, giving
\(N\subset J_0\subset J\). This works with any prime
in place of three and without a condition on \([F:I]\).

For a model of this tower over a finite field of
characteristic two, the three-adic representation
therefore gives the integral Frobenius polynomial of \(D\)
and all its point counts as above. Yet filling the punctures
in \(I/N\) cannot by itself supply the full proper pro-odd
group for another step with a different prime. The cover
\(D\to C\) is ramified, so it is also outside the
\'etale tower of the proper curve in the pointed-cover
question of \S\ref{sec-charp-covering}. The next argument
uses the point counts on the open neighborhoods themselves.

\begin{proposition}[Recognizing points before their labels]\leavevmode\clubpenalty=10000\relax\label{prop-charp-recognition}\ignorespaces
Let $P,Q\in C(k)$.
An isomorphism $\beta:G_P\simeq G_Q$ over the
identity of $\Pi_C^\Sigma$ preserving the cusp decomposition
conjugacy class carries every point section of $C-P$, over its
finite residue field, to a point section of $C-Q$.
The source and target points have geometrically conjugate proper
sections. No finiteness or uniqueness assertion concerning
exceptional points is assumed.
\end{proposition} \sourcecredit{The inputs are \citet[\S2.1, ``The limit argument'']{StixBirational2015}.} The section-neighborhood method is the standard pro-cover description
given by Stix \cite[\S2.1, ``The limit argument'']{StixBirational2015}.
Here the preceding point-count comparison supplies a rational point on
each neighborhood; the proof then gives the required finite-intersection
argument for this relative quotient.

\begin{proof}
Let $L/k$ be finite and $R\in(C-P)(L)$. Restrict $\beta$ to the
preimages of $G_L$, and put $S=\beta(D_R)$ after choosing a lift
of the source point. The group $S$ projects isomorphically to
$G_L$. For each open subgroup $H\le(G_Q)_L$ containing $S$,
let $U_H\to C_L-Q$ be the connected cover it defines.
Its full arithmetic projection makes $U_H$ geometrically connected.
The source cover corresponding to $\beta^{-1}(H)$ has an
$L$-point above $R$. Lemma~\ref{lem-charp-open} identifies the full pro-$r$ geometric
compactification group at this open level. Proposition~\ref{prop-charp-compactification} therefore compares
the integral Frobenius polynomials of the two compactifications,
and the cusp-preserving isomorphism compares their boundary
permutations. Subtracting those boundary counts gives
$\#U_H(L)>0$. These are finite sets.

The inverse system $\{U_H(L)\}_{H\supset S}$ has a point.
Indeed, its product is compact. Every finite collection of
compatibility conditions is satisfied by taking a point on
the cover for the intersection of the finitely many subgroups
involved and projecting it. The closed compatibility conditions
thus have the finite-intersection property. This argument does
not require that the individual transition maps be surjective.

Let $(R_H)_H$ be a compatible family and let
$T\in(C-Q)(L)$ be its bottom point. The finite geometric fibers
over $T$ have compatible lifts of all the $R_H$. A second
compactness argument supplies one geometric lift $\widetilde T$
in the pro-cover corresponding to $(G_Q)_L$. At an open point there is no geometric
inertia, so its decomposition subgroup $D_{\widetilde T}$
projects isomorphically onto $G_L$. Since each $R_H$ is rational,
$D_{\widetilde T}\cap H$ surjects onto $G_L$, and injectivity
of the arithmetic projection on $D_{\widetilde T}$ implies
$D_{\widetilde T}\subseteq H$. Hence
\[
 D_{\widetilde T}\subseteq\bigcap_{H\supset S}H=S.
\]
The last equality holds for every closed subgroup of a profinite
group: an element outside it is excluded by an open subgroup
containing it, by compactness and finite quotients. Both groups
on the two sides project isomorphically onto $G_L$, so the
inclusion is equality. Projection to the proper group, over
which $\beta$ is the identity, proves the final assertion.
\end{proof}

\section{The orientation extension and Kummer evaluation}
\label{sec-charp-orientation}
This section converts a cusp-preserving isomorphism into a Kummer
identity for a function with prescribed zero and pole. Let $k$ be
finite of characteristic $p$, let $C/k$ be a proper hyperbolic curve, and
let $r\in\Sigma$ with $r\ne p$. All arithmetic groups
keep the whole $G_k$. For a rational point $A$, $G_A$ has the
meaning fixed in Section~\ref{sec-charp-recognition}.

\begin{proposition}[Central cusp extensions and the difference cocycle]\leavevmode\clubpenalty=10000\relax\label{prop-charp-orientation}\ignorespaces
Suppose $P,Q\in C(k)$ are distinct and
$\beta:G_P\xrightarrow{\sim}G_Q$ is a continuous isomorphism over
$\operatorname{id}_{\Pi_C^\Sigma}$ preserving the cusp decomposition
conjugacy class. Put $M=\mathbf Z_r(1)$, with its arithmetic
cyclotomic action and its local inertia convention:
$z^{1/r^a}\mapsto\zeta z^{1/r^a}$ represents $\zeta\in\mu_{r^a}$.
The geometrically cuspidally central quotients
fit into exact sequences
\[
 1\to M\to E_A\to\Pi_C^\Sigma\to1\qquad(A=P,Q).
\]
The isomorphism induced by $\beta$ is the identity on $M$.
On the fundamental group $\Gamma$ of
$C-\{P,Q\}$ there is a continuous $M$-valued crossed homomorphism
$\chi$ with residues $(1,-1)$ at $(P,Q)$. If
$\operatorname{div}(f)=n(P-Q)$ for $f\in k(C)^\times$ and $n>0$,
then there is $a\in k^\times$ such that
\begin{equation}
                  \kappa_r(f)-n[\chi]=\kappa_r(a)
                  \quad\text{in }H^1(\Gamma,M).           \label{eq-charp-difference}
\end{equation}

\end{proposition} \sourcecredit{The inputs are \citet[Proposition 14.2 and Theorem 24.1(a)]{Milne2013}; \citet[Proposition~9.1]{MilneJacobian}; \citet[Theorem 14.9 and Remark 14.10]{Milne2013}; \citet[Theorem~(1.6)]{Deligne1974}.} \begin{proof} Quotient the cuspidal kernel by its commutators with the entire
geometric subgroup. The remaining kernel is a quotient of $M$:
the cusp kernel is normally generated by inertia at the single
puncture, because $\ker(\pi_1(C_{\bar k})\to\Delta_C^\Sigma)$ has no nontrivial finite $r$-quotient (proof of Proposition~\ref{prop-charp-relative}), and all its conjugates now agree. Its arithmetic action
is cyclotomic, as is the action on tame inertia.

We check that no further quotient of $M$ has occurred by an
algebraic argument. For each $a\ge1$, the degree isomorphism is
\[
 H^2(C_{\bar k},\mu_{r^a})\simeq\mathbf Z/r^a,
                    \qquad c_1(\mathcal O_C(A))\longmapsto1.
\]
This is the smooth proper curve case of
\citet[Proposition 14.2 and Theorem 24.1(a)]{Milne2013}.
The comparison with $H^2(\Delta_C^\Sigma,\mu_{r^a})$ follows
without lifting the curve: in the tower of finite geometric
$\Sigma$-covers, a degree-one cohomology class is killed by its
finite cyclic torsor, and a degree-two class is killed by an
étale cover of degree divisible by $r^a$. Such covers exist: a positive-genus Jacobian has a free
$\Z_r$-Tate module of positive rank, and its Abel map identifies
connected abelian covers of the curve with those of the Jacobian
\citep[Proposition~9.1]{MilneJacobian}.
The same argument applies after each cover; cohomology above
degree two is zero. The Hochschild--Serre tower argument in
\citet[Theorem 14.9 and Remark 14.10]{Milne2013} therefore gives
the comparison. The arithmetic comparison follows by applying
Hochschild--Serre for the unchanged $G_k$ to both sides.

Consider the gerbe of $r^a$-th roots of $\mathcal O_C(A)$.
Its canonical trivialization on $C-A$ gives a homomorphism from
the punctured group to the corresponding extension of
$\Pi_C^\Sigma$ by $\mu_{r^a}$. Fix the band identification once,
at every compatible level, by requiring that the local Kummer
coordinate $w^{r^a}=z$ identify the image of inertia with
$w\mapsto\zeta w$, hence with $\zeta$. Its extension class is
$\eta_{A,a}=\varepsilon c_1(\mathcal O_C(A))$, where the single
sign $\varepsilon\in\{1,-1\}$ depends only on the convention
relating gerbes and group-extension factor sets. It is independent
of $A$ and of $a$: the local root chart and its band identification
are the same and commute with the power transition maps. This
fixes the local residue at $+1$ without requiring a convention for
the sign of a spectral-sequence transgression. The homomorphism
is surjective:
the punctured group surjects onto the proper group, and its
inertia surjects onto the kernel. It factors through the
geometrically central cuspidal quotient, since its geometric
kernel is central. Thus that quotient preserves inertia modulo
every $r^a$. A closed subgroup of $\mathbf Z_r$ is either zero
or $r^b\mathbf Z_r$; it follows that its inertia kernel is zero.
This proves the exact sequence with full kernel $M$ and also
identifies the geometric extension class with the primitive
orientation class obtained by restricting $\eta_{A,a}$,
with sign fixed by that inertia.
For any two rational points $P,Q$, their restrictions to the geometric group satisfy
\[
 \operatorname{res}_{\Delta_C^\Sigma}(\eta_{P,a})
 =\operatorname{res}_{\Delta_C^\Sigma}(\eta_{Q,a}),
\]
and this common geometric class is a generator by the degree
isomorphism. We use the geometric restriction as in
\cite[Proposition~6.1, pp.~13--14]{AICharp2026}.
For degree-one line bundles with distinct arithmetic Chern
classes see Example~\ref{ex-charp-arithmetic-degree}. All these arguments work in characteristic
$p$, also when $p=2$, or when $r=2$ and $p\ne2$.

The induced map $\bar\beta:E_P\to E_Q$ acts on the procyclic
kernel by a unit $u\in\mathbf Z_r^\times$. Naturality of
extension classes over the identity of the geometric base gives
\[
 u\operatorname{res}_{\Delta_C^\Sigma}(\eta_{P,a})
 =\operatorname{res}_{\Delta_C^\Sigma}(\eta_{Q,a})
 =\operatorname{res}_{\Delta_C^\Sigma}(\eta_{P,a}).
\]
Since this common geometric class
is primitive, $u\equiv1$
modulo every $r^a$, and $u=1$.

On the continuous fiber product $E_P\times_{\Pi_C^\Sigma}E_Q$
put $\chi(e_P,e_Q)=\bar\beta(e_P)e_Q^{-1}\in M$, using additive
notation on $M$. Direct multiplication gives
$\chi(ee')=\chi(e)+e\chi(e')$. Pull back along the two natural
punctured-group maps from $\Gamma$. At $P$ the second map kills
inertia and the first has residue $1$; at $Q$ the first kills
inertia and the inverse second map has residue $-1$.
The Kummer cocycle of $f$ has residues $(n,-n)$, so their
difference vanishes on both inertia groups. The coefficient
module is trivial under the geometric kernel, and a homomorphism from an inertia group to $M$ factors through tame inertia; the cocycle
therefore vanishes on the closed normal closure of the inertia groups. That closure
is the kernel of $\Gamma\to\pi_1(C)$. The difference descends
to $H^1(\pi_1(C),M)$.

Finally inflation is an isomorphism
\[
                  H^1(G_k,M)\xrightarrow{\sim}
                  H^1(\pi_1(C),M).
\]
Indeed the possible extra term is
$H^1(\pi_1(C_{\bar k}),M)^{G_k}$. This is a submodule of
$\operatorname{Hom}(T_rJ_C,\mathbf Z_r(1))$, whose arithmetic Frobenius
eigenvalues have complex absolute value $\sqrt{\#k}$
\citep[Theorem~(1.6)]{Deligne1974}; none is
$1$. The module is torsion-free, so its invariant submodule
vanishes. Finite-field Kummer theory identifies the left side
with the $r$-primary completion of the finite group $k^\times$.
It is represented by some $a\in k^\times$, proving \eqref{eq-charp-difference}.
\end{proof}

\begin{lemma}[Evaluation at a point with unchanged label]\leavevmode\clubpenalty=10000\relax\label{lem-charp-evaluation}\ignorespaces
Keep the hypotheses and notation of Proposition~\ref{prop-charp-orientation}. Let $R$ be a closed
point different from $P,Q$, put $L=k(R)$, and suppose that
$\beta$ carries a point decomposition subgroup at $R$ in $G_P$
to a geometric conjugate of the point decomposition subgroup
at that same $R$ in $G_Q$. Then
\[
             [\chi]|_{s_R(G_L)}=0,
             \qquad \kappa_{r,L}(f(R)/a)=0.               
\] \end{lemma} \sourcecredit{The inputs are \citet[Lemma 1.7]{SaidiTamagawa2009}.} \begin{proof} Choose the two point subgroups to have the same image $D_R$
in $\Pi_{C_L}^\Sigma$. A conjugator in the target has image
normalizing $D_R$. Lemma~\ref{lem-charp-normalizer}, equivalently
\citet[Lemma 1.7]{SaidiTamagawa2009}, says its normalizer is exactly
$D_R$: the point subgroup projects isomorphically onto the
entire $G_L$. Multiply the conjugator on the appropriate side
by the unique element of the target point subgroup with
that same proper image. Its conjugation of the point subgroup
does not change, and its proper image becomes $1$.
In $E_Q$ it therefore belongs to $M$. Conjugating a splitting
by an element of $M$ changes its $M$-cocycle by a coboundary.
The difference cocycle consequently restricts to zero in
$H^1(G_L,M)$. Restrict \eqref{eq-charp-difference} along the point section;
functorial Kummer theory evaluates $f$ at $R$, yielding the
second equality. The field extension is the residue field of
this individual point; no common field for all $R$ is required.
\end{proof}

\paragraph{When only finitely many labels can change.}
\phantomsection\label{par:iiib-finite-labels}
Take all primes other than \(p\) for \(\Sigma\). There is
a short proof of point separation in this case, using a
single \(r\ne p\) throughout. We give the argument of
GPT-6 Astra \cite[A.88--A.90, pp.~100--108]{IIIBQuartic}.
Its last step uses finiteness of the exceptional set in a
way that will no longer be available in the next section.

Indeed Sa\"idi and Tamagawa
\cite[Proposition~1.8(vi) and Definition~1.10,
pp.~144--147]{SaidiTamagawa2009} give finiteness for
cofinite \(\Sigma\). They pass to a nonhyperelliptic cover
and use the restriction on torsion in the image of the
difference map. By Lemma~\ref{lem-charp-dictionary} this
gives a finite set \(E_C\) of closed points, hence also
a finite set of geometric points over them. Here we need
the assertion about commensurable decomposition groups,
since distinct geometric points over the \emph{same}
closed point must be included.

Suppose that an isomorphism \(\beta:G_P\to G_Q\) over
the identity on \(\Pi_C^\Sigma\) carries the cusp group
to a conjugate of the cusp group, with \(P\ne Q\) in
\(C(k)\). Projecting the cusp groups to \(\Pi_C^\Sigma\)
identifies the proper sections up to conjugacy. The
conjugator can be made geometric by multiplying it on
the left by the element of the target point group with
inverse arithmetic projection. Thus Lemma~\ref{lem-charp-kummer}
makes \([P-Q]\) of \(p\)-power order, say \(p^e\). Take
\(f\in k(C)^\times\) with
\[
                        (f)=p^e(P-Q).
\]
A generator over \(\bar k\) descends up to a scalar by
Hilbert~90, since the divisor is rational.

Proposition~\ref{prop-charp-recognition} transports each
point over its own residue field. For a closed point \(R\)
outside \(E_C\cup\{P,Q\}\) its image has the same proper
section, so it is the very same rational point over
\(k(R)\). By Proposition~\ref{prop-charp-orientation} and
Lemma~\ref{lem-charp-evaluation} a \emph{single} constant
\(a\in k^\times\) satisfies
\[
            \kappa_{r,k(R)}\bigl(f(R)/a\bigr)=0
            \qquad(R\notin E_C\cup\{P,Q\}).
\]
The geometric map \(f/a:C_{\bar k}\to\mathbb P^1_{\bar k}\)
is surjective. Infinitely many nonidentity roots of unity
of \(r\)-power order are available. Choose one outside the
finite image of the excluded geometric points and a point
above it. Its underlying closed point \(R\) has
\(f(R)/a\) of nontrivial \(r\)-power order in \(k(R)^\times\).
This contradicts the displayed equality. The use of the
full \(r\)-adic Kummer class matters here. An element
of order \(r\) might well be an \(r\)th power in that field.

This proves \(P=Q\) from the specified cusp comparison
alone. Conversely a collision of proper point sections
would give precisely such a comparison by
Proposition~\ref{prop-charp-boundary}, using
Propositions~\ref{prop-charp-relative} and
\ref{prop-charp-arithmetic}. Apply the argument after
any finite extension of \(k\). This proves the
prime-to-characteristic case of Theorem~\ref{thm-charp-finite}
without the quantitative estimate. For a general
\(J_C\)-large set the input from
\cite[Proposition~2.12, p.~16]{SaidiTamagawa2018}
places the exceptional points over a proper subfield.
To exploit that restriction we will count points over
suitable finite fields.

\section{Counting exceptional points and bounding their field}
\label{sec-charp-separation}
We prove that the labels of points outside $C(F_C)$ are preserved and that this is incompatible with the Weil bound if $F_C$ is a proper subfield of $\bar k$.

\begin{proof}[Proof of Theorem~\ref{thm-charp-count}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-charp-count:proof}\ignorespaces
Work first over the collision field $k_0$. Let $n$ be the order of $[P-Q]$ in $J_C(k_0)$. Choose a function $f$ over $k_0$ with $\operatorname{div}(f)=n(P-Q)$. Indeed this divisor is principal over $\bar k$ and two functions with that divisor differ by a constant, so Hilbert 90 descends a generator. For each $r\in\Sigma$ with $r\ne p$, apply Proposition~\ref{prop-charp-boundary} to the same collision at the prime $r$. Proposition~\ref{prop-charp-recognition} sends the punctured section of any $R\in C(L)$ outside $E_C$ to that of a point $T\in C(L)$ with the same proper section. The equality $T=R$ follows from the definition of $E_C$. Proposition~\ref{prop-charp-orientation} and Lemma~\ref{lem-charp-evaluation} give a constant $a_r\in k_0^\times$, independent of $R$ and $L$, with
\[
                    \kappa_{r,L}(f(R)/a_r)=0 .
\]
Here $P$ and $Q$ are exceptional, so every $R$ under consideration is a regular point with $f(R)\ne0,\infty$. These arguments apply either to the $L$-point or to its smaller residue field followed by restriction.

Fix $L$ and write $d=d_L$. For $d=1$, the first assertion follows since $P,Q$ are exceptional, and the second is the Weil upper bound on $C$. For $d>1$, write $d=\prod_{r\mid d}r^{b_r}$. Since $L^\times$ is cyclic, the natural homomorphism from $L^\times/(L^\times)^d$ to $\prod_{r\mid d} L^\times/(L^\times)^{r^{b_r}}$ is bijective. Choose $a\in L^\times$ with the classes of $a_r$ as its components. The displayed Kummer equalities give $f(R)/a\in (L^\times)^d$ for every nonexceptional $R$. Thus one twist works for all such points, also when the constants $a_r$ differ.

Lemma~\ref{lem-charp-kummer} applied at every $r\mid d$ implies $\gcd(n,d)=1$. In the normalization $D$ of $C_L$ in $z^d=f/a$, the valuation $n$ at $P$ forces the ramification index to be divisible by $d$, even over $\bar k$. Indeed, for each extension $v$ of the valuation, $d\,v(z)=n\,v(t_P)$ for a parameter $t_P$. Thus $D$ is geometrically connected of degree $d$. Both $P$ and $Q$ are totally ramified and each has one rational lift. The cover is tame and unramified elsewhere, since $f/a$ is a unit there and $d$ is prime to $p$. Riemann--Hurwitz gives $g(D)=dg$. As $\mu_d\subset L$, each of the $N_L$ points has $d$ distinct rational lifts, all disjoint from the two ramified lifts. Hence $dN_L+2\le\#D(L)$.

For any prime $s\ne p$, pullback $H^1(C_{\bar L},\Q_s)\to H^1(D_{\bar L},\Q_s)$ has a Frobenius-equivariant left inverse $d^{-1}$ times trace, by pullback and norm on the Jacobians. Its complement has dimension $2g(d-1)$. Each Frobenius eigenvalue there has complex absolute value $\sqrt{q_L}$ by the Weil theorem for curves \citep[Theorem~1.6]{Deligne1974}. Subtracting the two trace formulas gives
\[
  d N_L \le \#D(L)-2\le \#C(L)-2+2g(d-1)\sqrt{q_L}.
\]
The upper Weil bound on $C$ yields the second inequality. For the last assertion fix any $r\in\Sigma\setminus\{p\}$. Taking nested extensions containing $\mu_{r^j}$ makes both $d_L$ and $q_L$ tend to infinity. Divide the bound by $\#C(L)\ge q_L+1-2g\sqrt{q_L}$ and let $j$ tend to infinity.
\end{proof}

\begin{proposition}[Separation from a support field]
\leavevmode\clubpenalty=10000\relax\label{prop-charp-field-criterion}\ignorespaces
Let $C/k$, $\Sigma$, $r$, and $G_P,G_Q$ be as in
Section~\ref{sec-charp-orientation}. Suppose
$\beta:G_P\simeq G_Q$ is an isomorphism over
$\operatorname{id}_{\Pi_C^\Sigma}$ preserving the cusp conjugacy
class. Suppose there is a proper algebraic subfield
$k\subseteq F\subsetneq\bar k$ such that every point outside
$C(F)$ is transported by $\beta$ to a section of that same point,
over each finite residue-field extension. Then $P=Q$.
\end{proposition}
\begin{proof}
Suppose $P\ne Q$. Choose $n$ and $f$ as in the proof of Theorem~\ref{thm-charp-count}. Proposition~\ref{prop-charp-orientation} and Lemma~\ref{lem-charp-evaluation}, now for the given isomorphism $\beta$ at the single prime $r$, provide $a\in k^\times$ such that $f(R)/a$ is an $r$th power at every rational point outside $C(F)$ and $P,Q$. If $f/a=h^r$ geometrically, its divisor forces $r\mid n$ and $\operatorname{div}(h)=(n/r)(P-Q)$, contradicting the minimality of $n$. Thus the degree-$r$ Kummer cover is geometrically connected. Riemann--Hurwitz, with at most two branch points of index $r$, gives genus at most $rg$. Choose $L/k$ with $\mu_r\subseteq L$. Since the closed subgroup $G_F\subseteq\widehat\Z$ is nonzero, its projection to some $\Z_\ell$ is nonzero. The $\ell$-exponents of the degrees of finite subfields of $F/k$ are bounded. In the tower $L_j/L$ of degrees $\ell^j$, the intersection $F\cap\bigcup_j L_j$ is therefore finite over $k$ (the other prime exponents are bounded by those of $[L:k]$). Its points together with $P,Q$ contribute at most a fixed $B$ across the tower. Set $q_j=\#L_j$. The lower Weil bound on $C$ gives at least $q_j+1-2g\sqrt{q_j}-B$ rational points that split completely. The upper Weil bound on the Kummer cover, divided by $r$, bounds the same number by $(q_j+1)/r+2g\sqrt{q_j}$. Dividing by $q_j$ and passing to the limit gives $1\le1/r$, a contradiction.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-charp-dichotomy}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-charp-dichotomy:proof}\ignorespaces
Suppose that $F_C\ne\bar k$ and that $P\ne Q$ in $C(L)$ have the same section class, for a finite extension $L/k$. By Lemma~\ref{lem-charp-dictionary} we may replace $k$ by $L$, so that $P,Q\in C(k)$. Choose $r\in\Sigma$ with $r\ne p$.
Proposition~\ref{prop-charp-boundary} gives an isomorphism $\beta:G_P\simeq G_Q$ over the identity of $\Pi_C^\Sigma$ preserving the cusp conjugacy class.
Let $M/k$ be a finite extension and $R\in(C-P)(M)$. By Proposition~\ref{prop-charp-recognition}, $\beta$ carries a point section of $R$ to a point section of a point $T\in(C-Q)(M)$ such that the proper sections of $R$ and $T$ are geometrically conjugate. If $T\ne R$, the closed point of $C$ below $R$ is exceptional
by definition, and $R\in C(F_C)$. So every point outside $C(F_C)$ is carried to a section of the same point, over each finite residue-field extension, and
Proposition~\ref{prop-charp-field-criterion} gives $P=Q$. This contradiction shows that $E_C=\varnothing$.
\end{proof}

\begin{lemma}[Support field, Sa\"idi--Tamagawa]
\leavevmode\clubpenalty=10000\relax\label{lem-charp-support}\ignorespaces
Let $C/k$ be a proper hyperbolic curve over a finite field, and let $\Sigma$ be $J_C$-large. Put
\[
 B=\{R\in C(\bar k):\exists S\ne R,\
                         [R-S]\in J_C(\bar k)\{\Sigma'\}\}.
\]
There is a subfield $k\subseteq F\subsetneq\bar k$
such that $B\subset C(F)$. In particular $F_C\subseteq F$. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~2.12]{SaidiTamagawa2018}.} \begin{proof} The exceptional-point assertion is \citet[Proposition~2.12]{SaidiTamagawa2018}. The form stated here includes every nonzero $\Sigma'$-primary difference, so we spell out that short extension of their argument. Their proof of Proposition~2.12 shows that the difference map
\[
 (C\times C)-\operatorname{diag}C\longrightarrow J_C,
 \qquad(R,S)\longmapsto[R-S]
\]
has geometric fibers of cardinality at most two. Let $H=\ker\rho\ne1$. It fixes every point of $J_C(\bar k)\{\Sigma'\}$, so it permutes each such fiber. The subgroup $H^2$ of squares fixes each point of a set of cardinality at most two. A nontrivial closed subgroup of $G_k\simeq\widehat\Z$ is infinite and torsion-free; hence $H^2\ne1$. Thus $F=\bar k^{H^2}$ is proper and $B\subset C(F)$. Lemma~\ref{lem-charp-kummer} gives $E_C\subset B$ and therefore $F_C\subseteq F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-charp-finite}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-charp-finite:proof}\ignorespaces
If $\Sigma$ is cofinite, choose a prime $t\in\Sigma$. The $t$-Sylow subgroup $\Z_t$ of $G_k$ has finite image in $\Aut(T_\ell J_C)$ for every $\ell\ne t$, because the kernel of $\Aut(T_\ell J_C)\to\Aut(T_\ell J_C/\ell)$ is a pro-$\ell$ group. Since there are only finitely many $\ell\notin\Sigma$, an open
subgroup of $\Z_t$ lies in the kernel of $\rho$, so $\Sigma$ is $J_C$-large. For a $J_C$-large set, Lemma~\ref{lem-charp-support} gives $F_C\ne\bar k$, and Theorem~\ref{thm-charp-dichotomy} gives $E_C=\varnothing$.
\end{proof}

For an affine curve $U$ over $k$, let $\pi_1^{\mathrm t}(U_{\bar k})$ be the tame fundamental group, and define $\Delta_U^{\Sigma,\mathrm t}$, $\Pi_U^{\Sigma,\mathrm t}$ and the point sections with it as above.
\begin{corollary}[Affine curves over finite fields]\leavevmode\clubpenalty=10000\relax\label{cor-charp-affine}\ignorespaces
Let $U/k$ be a hyperbolic curve over a finite field, and suppose that there is an open subgroup of $\Pi_U^{\Sigma,\mathrm t}$ whose cover $U'$ has a smooth compactification $X'$ of genus at least two over its field of constants, such that $\Sigma$ is $J_{X'}$-large. Then distinct points of $U(L)$ have
distinct section classes in $\Pi_{U_L}^{\Sigma,\mathrm t}$, for every finite extension $L/k$.
\end{corollary}
\begin{proof}
Let $R\ne S$ in $U(L)$ have the same section class, and let $D\subset\Pi_{U}^{\Sigma,\mathrm t}$ be a common decomposition group. The intersection of $D$ with $\Pi_{U'}$ is open in $D$ and maps isomorphically onto $G_{L'}$ for a finite extension $L'$ of $L$. It is a decomposition group of points $R',S'$ of $U'$ above $R$ and $S$, which
are rational over $L'$ and distinct. Its image in $\Pi_{X'}^\Sigma$ is a decomposition group of $R'$ and of $S'$, so $R'$ is an exceptional point of $X'$, against Theorem~\ref{thm-charp-finite}.
\end{proof}

\section{The second alternative}
\label{sec-charp-second}
\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-charp-centre}\ignorespaces
If $\Sigma$ contains a prime $r\ne p$, the center of $\Delta_C^\Sigma$ is trivial, for every proper hyperbolic curve $C$ over a field of characteristic $p$. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~14.2 and Remark~24.2(f)]{Milne2013}.} The proof uses the classical covering, cohomology and trace method:
compare the first homology of a finite cover with the invariants under
its deck group \cite[Proposition~14.2 and Remark~24.2(f)]{Milne2013}.
The argument below keeps the arbitrary-field scope of the stated lemma.

\begin{proof}
This is well known; here is a proof. Let $z\ne1$ be central in $\Delta=\Delta_C^\Sigma$, and let $N$ be an open normal subgroup of $\Delta$ with $z\notin N$. Let $D\to C_{\bar k}$ be the cover that belongs to $N$, of genus $g_D\geq2$; here $\bar k$ is an algebraic closure. The image of $z$ in
$\Delta/N$ generates a cyclic group $\langle\bar z\rangle\ne1$, which acts freely on $D$, so that $2g_D-2=|\langle\bar z\rangle|\,(2g_{D/\langle\bar z\rangle}-2)$ and $g_{D/\langle\bar z\rangle}<g_D$. Every finite $\Sigma$-quotient of $\pi_1(D)$ is a quotient of $N$ (intersect its finitely many conjugates under $\Delta/N$), so $(N^{\mathrm{ab}})^{(r)}\otimes_{\Z_r}\Q_r$
is $H_1(D,\Q_r)$, of dimension $2g_D$, and $\bar z$ acts on it through conjugation by $z$, that is, trivially. But the invariants of $\langle\bar z\rangle$ in $H_1(D,\Q_r)$ have dimension $2g_{D/\langle\bar z\rangle}$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-charp-second}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-charp-second:proof}\ignorespaces
After a finite extension of $k$ we may assume that the whole $\ell$-Sylow subgroup $U\simeq\Z_\ell$ of $G_k$ acts through inner automorphisms: a nontrivial closed subgroup of $\Z_\ell$ is open. By this assumption and Lemma~\ref{lem-charp-centre}, for every $u\in U$ there is exactly one element $z(u)\in\Pi_C^\Sigma$ above $u$ that centralizes $\Delta_C^\Sigma$. The elements $z(u)$ form a subgroup $Z$, which the
projection maps isomorphically onto $U$. It is the centralizer of $\Delta_C^\Sigma$ in the inverse image of $U$, hence normal in $\Pi_C^\Sigma$. For $g\in\Pi_C^\Sigma$ the element $gz(u)g^{-1}$ of $Z$ lies above $u$, because $G_k$ is abelian; so it equals $z(u)$. Thus $Z$ is central in $\Pi_C^\Sigma$.

Let $x$ be a closed point of $C$ whose residue field $M$ has degree divisible by $\ell$ over $k$, let $u$ be a topological generator of $U$, and let $\tilde x$ be a point of $\widetilde C$ above $x$, with image $\bar x\in C(\bar k)$. The element $u$ does not belong to $G_M$, so $z(u)\tilde x$, whose image in $C(\bar k)$ is $u(\bar x)\ne\bar x$, is different from $\tilde x$. But $D_{z(u)\tilde x}=z(u)D_{\tilde x}z(u)^{-1}=D_{\tilde x}$. By
Lemma~\ref{lem-charp-dictionary}, $x\in E_C$. For all large $n$ there are points of degree exactly $n\ell$, by the Weil bound, and their residue fields generate $\bar k$. So $F_C=\bar k$; by Lemma~\ref{lem-charp-dictionary} this holds before the finite extension as well.

Let $\Sigma=\{r\}$ with $r\ne p$, and let $\ell\ne r$. The kernel of $\Aut(\Delta_C^\Sigma)\to\Aut(H_1(C_{\bar k},\F_r))$ is a pro-$r$ group: for every finite characteristic quotient this is shown at the beginning of the proof of Lemma~\ref{lem-charp-free}. After a finite extension of $k$ the group $G_k$ acts trivially on $H_1(C_{\bar k},\F_r)$, so that its image in the group of outer automorphisms
of $\Delta_C^\Sigma$ is a pro-$r$ group, in which the image of the $\ell$-Sylow subgroup is trivial.
\end{proof}

\section{Grothendieck's pointed-cover condition}
\label{sec-charp-covering}
We express the conclusion of Theorem~\ref{thm-charp-finite}, for the set $\Sigma$ of all primes different from $p$, in the covering language of
\citet[cote~149, scan~36]{GrothCote149}. There \(P=f(x),Q=g(x)\) lie on \(Y\), though
the covering \(Y'\) is described as a cover of \(X\).
The pointing above \(P\) and the lift above \(Q\)
lead us to take a cover of \(Y\), as in
\cite[B9, p.~15]{M149Flagged}. The passage begins with a
difference of order a power of \(p\). We accordingly read
\(p\)-torsion here as \(p\)-primary torsion. We specify
the extensions of the ground field in each test. Write $\Delta_C$ and $\Pi_C$ for $\Delta_C^\Sigma$ and $\Pi_C^\Sigma$.

\begin{proposition}[Covering persistence and section collision]\leavevmode\clubpenalty=10000\relax\label{prop-charp-covering}\ignorespaces
Let $C$ be a proper hyperbolic curve over a finite field $k$ of characteristic $p$, and let $P,Q\in C(k)$.
Their sections are geometrically conjugate if and only if the
following condition holds. For every finite extension $L/k$ and every
geometrically connected finite \'etale cover \(D\to C_L\)
that becomes Galois of degree prime to \(p\) over \(\bar k\),
given \(P'\in D(L)\) over \(P\), there is
$Q'\in D(L)$ above $Q$ such that
$[Q'-P']\in J_D(L)[p^\infty]$. When this condition holds, the lift
$Q'$ is unique. 
\end{proposition}
\sourcecredit{Grothendieck's prime-to-characteristic pointed-cover question is the manuscript source: \citet[cote~149, scan~36]{GrothCote149}.} \begin{proof} Equality of section classes identifies the Galois actions on the
prime-to-$p$ fiber functor. A fixed point $P'$ in the fiber therefore
gives a fixed point $Q'$ with equal lifted section classes. For a
geometric Galois cover of order prime to $p$, the geometric open
subgroup has its full prime-to-$p$ topology: a core is obtained by
intersecting finitely many conjugate subgroups, and the resulting
quotient embeds in a product of groups of prime-to-$p$ order.
Thus the lifted conjugacy is in the correct full arithmetic quotient
of $D$. Lemma~\ref{lem-charp-kummer}, applied to $D$, gives the torsion.

We justify uniqueness independently of the theorem being proved.
Over an algebraic closure suppose two such lifts differ by a
nonidentity deck transformation $a$ of order $m$ prime to $p$.
Then $n(aR-R)$ is principal for some power $n$ of $p$. Choose $f$
with that divisor. Its norm under $\langle a\rangle$ is a constant;
scale $f$ to make the norm one. Hilbert 90 writes
$f=a(u)/u$, where the action on functions is $a(u)=u\circ a^{-1}$.
Then $\operatorname{div}(a(u))=a\operatorname{div}(u)$, so
$\operatorname{div}(u)-nR$ is $a$-invariant. Every orbit of this free
action has length $m$, so the degree of an invariant divisor is
divisible by $m$. Its degree is $-n$, a contradiction.

Conversely use a cofinal system of open characteristic normal
subgroups $N$ of $\Delta_C$. Such a system exists because this
geometric group is topologically finitely generated: intersect the
finitely many subgroups of each bounded index. They are stable under the action defined
by $s_P$, and the subgroup $N\rtimes s_P(G_k)$ defines a connected
pointed cover $D_N/k$. Its geometric deck group need not be constant.
After a finite constant extension making it constant, the assumed
condition supplies a lift $Q_N$. Uniqueness makes this lift invariant
under the original $G_k$, hence rational over $k$. Norm maps on
Jacobians send the distinguished difference class to one at every
coarser level; uniqueness gives compatibility. Compatible rational
lifts determine a $G_k$-fixed element of the profinite path torsor
from $P$ to $Q$, equivalently a geometric conjugacy of their sections.
This proves the converse in the whole group. By Theorem~\ref{thm-charp-finite}
the condition in fact forces $P=Q$.
\end{proof}

\paragraph{Open curves and the field of the deck transformations.}
\phantomsection\label{par:iiib-two-covers}
In the proof above the pointed cover descends before
its deck transformations do. This accounts for the two
possible readings of the Galois condition. We give the
argument also for open curves, following GPT-6 Astra
\cite[B1--B2, pp.~7--9, and B7--B9, pp.~13--15]{M149Flagged}
\cite[A.1--A.4, pp.~4--7]{IIIB149Push}.

Let \(K\) be finitely generated over \(\F_p\), let \(U/K\)
be a hyperbolic curve and let \(P,Q\in U(K)\). We still
take \(\Sigma\) to be all primes other than \(p\). For a
finite extension \(L/K\) and a geometrically connected
finite \'etale cover \(V\to U_L\), consider the following
condition on each \(P'\in V(L)\) over \(P\). There is a
\(Q'\in V(L)\) over \(Q\) for which
\[
           [Q'-P']\in J_D(\bar K)[p^\infty].
\]
Here \(D\) is the reduced boundary of \(V_{\bar K}\)
in its smooth proper compactification and \(J_D\) is the
Jacobian with modulus \(D\). We make this test on the
geometric curve so it applies even if \(K\) is imperfect.
If the smooth pair is defined over \(L\) with finite
\'etale boundary, the difference is already in \(J_D(L)\)
and has the same order there. We can always define the
pair and split the boundary over some finite extension,
by descent of the finitely many equations, points and maps.
That extension may include a purely inseparable part.

The following assertions are equivalent.
\begin{enumerate}
\item The sections of \(P,Q\) are conjugate by
\(\Delta_U^\Sigma\) in \(\Pi_U^\Sigma\).
\item The test holds over every finite separable \(L/K\)
for Galois covers of degree prime to \(p\) with all deck
transformations defined over \(L\).
\item The test holds over every finite \(L/K\) for all
the indicated covers for which the \emph{geometric Galois
closure} has degree prime to \(p\).
\item Every such cover over \(K\) as in the third assertion
with a \(K\)-point over \(P\) has a \(K\)-point over \(Q\).
There is no torsion requirement in this assertion.
\end{enumerate}
The identity cover includes the condition on \([Q-P]\). For
proper curves over finite fields the lower bound in
Section~\ref{sec:iiib-orders} shows why a bound on the
order downstairs gives little information about the order
required upstairs.
In the second assertion one may equally allow every
finite extension. Requiring geometric Galois covers in
place of either family gives the same answer.

\emph{From paths to divisors.}
Section conjugacy amounts to a Galois-fixed geometric
path from \(P\) to \(Q\) for this quotient. Indeed a
geometric path identifies the two fiber functors.
The obstruction to its being fixed is the difference
cocycle of their sections, and changing the path acts by
geometric conjugacy. The path remains fixed over \(L\).
The separable part restricts the Galois action, and a
purely inseparable extension induces equivalences on finite
\'etale covers of the curve and of the field
\cite[Tag~0BQN]{Stacks}.

For a cover in the third assertion the geometric action on
the fiber factors through \(\Delta_U^\Sigma\). The path
therefore carries \(P'\) to a rational \(Q'\), and lifts
to a fixed path between them. To check the quotient for
the lift, write \(\Omega\) for the full geometric group
of \(U\), \(H\) for the open subgroup of \(V\) and
\(H_0\) for its normal core. Given an open normal
\(B\subset H\) of index prime to \(p\) in \(H\), intersect
all \(\Omega\)-conjugates of \(B\). There are finitely
many. Modulo their intersection \(H_0\) embeds in a
product of copies of \(H/B\), and \(\Omega/H_0\) has
order prime to \(p\) by hypothesis. This proves that the
induced topology on \(H\) is its full prime-to-\(p\)
topology.

Over a finite extension \(M/L\) defining the split pair
use the Abel map based at \(P'\). The group \(J_D\) is
semiabelian. Indeed a degree-zero line bundle may be
trivialized at the boundary, and two choices differ by
one scalar at each point, modulo a common scalar. Thus
the kernel over the ordinary Jacobian is a split torus
of rank \(\max(0,|D|-1)\). Equivalently a degree-zero
divisor away from \(D\) has class zero precisely when
it is the divisor of a function taking value one on \(D\)
\cite[III, \S8, p.~111]{c3-MilneAV2008}.

For every \(n\) prime to \(p\), pull back the multiplication
torsor \([n]\) along the Abel map. Its geometric monodromy
is abelian of order prime to \(p\). The path identifies
the division fibers, so \([Q'-P']\) belongs to \(nJ_D(M)\).
By Proposition~\ref{prop-m149-semiabelian-group} the
intersection of these subgroups is \(J_D(M)[p^\infty]\).
The finite generation input there applies to the abelian
quotient \cite[Corollary~7.2, p.~23]{M149Conrad}
\cite[I, Theorem~16.7, p.~69]{c3-MilneAV2008}.
The free summand from the torus can have infinite rank.
The intersection also computes the kernel for the full
prime-to-\(p\) Kummer map. Indeed any finitely many
compatibilities between rational division points can be
met by dividing at a common multiple prime to \(p\).
Compactness of the product of the finite division fibers
then gives a compatible family. This proves the third
assertion, hence the second and fourth.

\emph{Uniqueness in a geometric Galois fiber.}
The only extra difficulty in the degree argument of
Proposition~\ref{prop-charp-covering} is a short orbit on
the boundary. Work over \(\bar K\). Suppose a cyclic
group of order \(m>1\) prime to \(p\) acts freely on \(V\)
with generator \(a\), and \(n[aR-R]=0\) in \(J_D\) for
\(R\in V\). We show \(m\mid n\).
Choose \(f\) with divisor \(n(aR-R)\) and \(f|_D=1\).
Its norm is constant and, if \(D\ne\varnothing\),
equals one by evaluation there. Otherwise normalize as
above. Again \(f=a(u)/u\), so
\(\operatorname{div}(u)-nR\) is invariant.

At \(d\in D\) let the stabilizer have order \(e\).
Its generator \(a^{m/e}\) acts on a local parameter
to first order by a primitive \(e\)-th root \(\zeta\).
Indeed if a nonidentity element acts trivially to first
order, the first higher nonzero coefficient in its
difference from the identity is multiplied by its order
on iteration, a contradiction in the tame case. Write
\(v=\operatorname{ord}_d(u)\). Then
\[
  \zeta^v
  =\left.\frac{a^{m/e}(u)}{u}\right|_d
  =\prod_{i=0}^{m/e-1}a^i(f)(d)=1.
\]
Thus the contribution \((m/e)v\) of this orbit to the
degree is a multiple of \(m\). The same holds for the free
orbits. The total degree is \(-n\), as claimed. Two
different lifts with the required difference would give
such an orbit difference killed by a power of \(p\), by
taking \(a\) to carry one lift to the other. This proves
uniqueness for geometric Galois covers of order prime to
\(p\), even if the group is nonabelian.

\emph{Descent and compatibility.}
Use the characteristic subgroups \(N\) from the preceding
proof, now in \(\Delta_U^\Sigma\). Finite generation for
the punctured curve follows from
\cite[Expos\'e~XIII, Corollaire~2.12, p.~290]{SGA1}.
The subgroup \(N\rtimes s_P(G_K)\) defines a pointed
cover \(U_N/K\). Over the finite Galois extension killing
the action on \(\Delta_U^\Sigma/N\), this subgroup,
restricted to the new field, is normal with that quotient.
The second assertion now gives a lift \(Q_N\). Every
element of \(G_K\) preserves the geometric modulus and
the distinguished point \(P_N\). By uniqueness it fixes
\(Q_N\), which descends to \(K\) since it was obtained
over a separable extension.

For \(N'\subset N\) push divisors forward on the smooth
geometric compactifications. Principal divisors go to
divisors of norms, and a unit with value one at every
point above a boundary point has norm one there. Indeed
the residual determinant is the product of the values
with the ramification indices as multiplicities. This
gives the norm for the reduced moduli, so uniqueness
makes the \(Q_N\) compatible. Under the fourth assertion
alone, the finite sets of rational lifts need only be
nonempty. A common refinement solves every finite list of
compatibilities and compactness again supplies a family.
In either case the inverse limit of the geometric fibers
is the path torsor, since the characteristic quotients
are cofinal. A rational family gives a fixed path and
proves the first assertion. In particular any one of
these tests forces \(P=Q\) by Theorem~\ref{thm-charp-fg}.

\paragraph{How punctures separate points in small genus.}
The fourth assertion has a useful companion in the
direct calculations of \cite[B7--B8, pp.~13--14]{M149Flagged}.
In genus zero, after splitting the boundary, take a
coordinate sending two punctures to zero and infinity.
Its values distinguish the points already by abelian
Kummer theory since the multiplicative group of a field
of characteristic \(p\) has no nontrivial \(p\)-primary
torsion. This explains the torus case on scan~36.

In genus one take \(P\) for the origin of the compact
elliptic curve \(E\) and write \(S\ne\varnothing\) for the
boundary. Suppose distinct \(P,Q\) give equal sections.
The ordinary difference has order \(p^b\) by the identity
cover. Choose \(m\) prime to \(p\) with \(m^2>p^b\).
Apply the third assertion to
\[
 E-[m]^{-1}S\ \xrightarrow{\ [m]\ }\ E-S
\]
with lift zero over \(P\), after a finite extension defining
the pair. The lift \(Q'\) over \(Q\) has \(p\)-primary
difference from zero in the generalized Jacobian. Its
order there is exactly \(p^b\). The torus kernel has no
geometric \(p\)-torsion, and multiplication by \(m\)
preserves orders on the \(p\)-primary part of \(E\).
Consequently some function of divisor \(p^b(Q'-0)\)
takes the value one at all \(m^2|S|\) points over the
boundary. Its degree is only \(p^b\), a contradiction.
For an open curve of genus at least two the morphism to
the compactification already carries a collision to one
on a proper curve, as in \cite[B9, pp.~14--15]{M149Flagged}.
These arguments use all primes different from \(p\).
The proof in Section~\ref{sec-charp-extensions} allows
an arbitrary cofinite set.

\paragraph{One cover for all the other points.}
Return to a proper hyperbolic curve \(C\) over a finite
field \(k\). Fix \(P\in C(k)\) and take all primes other
than \(p\). There is a
single geometrically Galois pointed cover of prime-to-\(p\)
degree whose rational points map precisely to \(P\)
\cite[B.19, p.~53]{IIIBAOne}\cite[B.19, p.~114]{IIIBAOneCont}.
Indeed for \(Q\ne P\), Theorem~\ref{thm-charp-finite} says
that the closed sets of geometric conjugators of \(s_P,s_Q\)
modulo the subgroups \(N\) above have empty intersection.
By compactness and refinement one such set is empty. Intersect
the resulting finitely many \(N\), one for each other rational
point, and use the pointed cover for that intersection. A
rational lift of \(Q\) would give a fixed coset, hence a
conjugator in the corresponding finite quotient. The geometric
deck group may have a nontrivial Galois action. For explicit
constructions see Section~\ref{sec:iiib-isolation}.

\subsection{Compatible classes and free deck orbits}
\label{sec:iiib-freenorm}

The classes in Proposition~\ref{prop-charp-covering} come from
differences of points. What happens if we keep only their norm
compatibility and rationality? We give the argument of
\cite[B.6--B.12, pp.~41--46]{IIIBAOne} and
\cite[B.6--B.11, pp.~100--105, and B.12]{IIIBAOneCont}.
The distinction is already visible on a genus-two curve over
\(\F_2\). It has compatible nonzero classes giving sections of
the full fundamental group, although at one cyclic level every
class has a nontrivial stabilizer.

Keep \(P\in C(k)\), put \(\Omega=\pi_1(C_{\bar k},\bar P)\),
\(\Delta=\Delta_C\), \(N=\ker(\Omega\to\Delta)\), and let \(V\)
be the maximal abelian pro-\(p\) quotient of \(N\).
Write \(F\) for arithmetic Frobenius acting through the point
section \(s_P\). For each open normal subgroup \(H\) of
\(\Delta\), let \(D_H\) be the corresponding pointed geometric
cover. Form the inverse limit under norms
\[
  M_P=\varprojlim_H J_{D_H}(\bar k)[p^\infty].
\]
Frobenius carries the coordinate at \(H\) to the one at \(F(H)\)
and carries a translate by \(g\) to the translate by \(F(g)\).
The question is whether some \(m\in M_P^F\) has trivial
stabilizer in \(\Delta/H\) at \emph{every} \(H\).

\paragraph{Which classes occur?}
There is an exact sequence of compact abelian pro-\(p\) groups
\begin{equation}\label{eq:iiib-fixed-norm}
 0\longrightarrow V\xrightarrow{F-1}V
   \longrightarrow M_P^F\longrightarrow0 .
\end{equation}
For each stable \(H\), projection maps \(M_P^F\) onto
\(J_{D_H}(k)[p^\infty]\), using the descent through \(s_P\).
Indeed, every finite pointed cover descends over a finite
extension. Intersecting the finite orbit of its subgroup gives
a stable refinement. At a stable level take the model defined
by \(H\rtimes s_P(G_k)\) in \(\Pi_C\). Its chosen lift is rational
even when the deck group is nonconstant.

Write \(U_H\) for the inverse image of \(H\) in \(\Omega\).
The pointed Abel map identifies its maximal abelian pro-\(p\)
quotient with \(T_H=T_pJ_{D_H}\), formed with geometric points.
See \citet[Proposition~9.1, Lemmas~9.4--9.5 and
Corollary~9.6, pp.~30--32]{MilneJacobian} for the curve and
\citet[Remark~15.3, p.~28]{ThetaMilne} for the abelian variety.
In characteristic \(p\) the Abel comparison uses
Artin--Schreier and its Witt vector extensions. On the Jacobian
one first divides the source of \([p^a]\) by the connected
component of the kernel. The resulting étale isogeny has kernel
\(J_{D_H}[p^a](\bar k)\) on points. These isogenies are cofinal,
since a pointed connected étale abelian \(p\)-cover is an
isogeny with kernel killed by some \(p^a\), so that \([p^a]\)
factors through it and its connected kernel maps to zero in
the étale kernel. For \(H'\subset H\) inclusion induces the norm
on Tate modules, as pushforward sends a divisor \(R-P_{H'}\)
to its counterpart downstairs.

Thus \(V=\varprojlim_H T_H\). To see the identification, a
continuous character \(c:N\to\Q_p/\Z_p\) kills \(N\cap O\)
for some open normal \(O\) of \(\Omega\). It extends to
\(NO\) by \(no\mapsto c(n)\), since \([O,N]\subset N\cap O\).
Restrict to a stable refinement. Conversely a character of
\(U_H\) trivial on \(N\) factors through \(H\) and vanishes
because \(H\) is pro-prime-to-\(p\). This proves the dual
direct-limit assertion by restriction, compatibly with \(F\).

On \(T_H\) at a stable level, \(F-1\) is injective. A compatible
division sequence of rational points would lie in a finite
group, so would be zero. Thus \(F-1\) is invertible on
\(W_H=T_H\otimes\Q_p\). Under \(W_H/T_H=J_{D_H}(\bar k)[p^\infty]\)
the map
\[
 v_H\longmapsto (F-1)^{-1}v_H\bmod T_H
\]
maps \(T_H\) onto \(J_{D_H}(k)[p^\infty]\) with kernel
\((F-1)T_H\). These maps commute with norms. A compatible family
on the stable levels determines all other coordinates and is
fixed if its stable coordinates are rational. This describes
\(M_P^F\) as an inverse limit of finite groups. A lift to the
Tate modules exists by compactness of the product of the
fibers. Any finite set of compatibility equations can be met by
lifting at a common refinement and taking norms. Preimages
under \(F-1\), when they exist, are unique and hence compatible.
This proves \eqref{eq:iiib-fixed-norm}. Norm to any coarser
stable level has a section on rational \(p\)-primary points,
namely pullback divided by the prime-to-\(p\) degree. The same
compactness argument gives the asserted surjectivity of each
projection.

\paragraph{Full sections.}
Lift a given \(m\) to \(v\in V\) and then to \(n\in N\).
In \(\pi_1(C,\bar P)\) take arithmetic Frobenius to
\(n s_P(F)\), writing \(F\) also for the generator of \(G_k\).
The integer powers extend to \(\widehat\Z\) since they are
periodic in every finite quotient. The resulting homomorphism
is a section projecting exactly to \(s_P\) in \(\Pi_C\).
Its abelianized difference at Frobenius on \(D_H\) is \(v_H\),
which gives \(m_H\) by the preceding formula. Conversely every
section with this projection arises in this way. Conjugation
by \(a\in N\) changes \(v\) by \((1-F)\bar a\), where \(\bar a\)
is its image in \(V\). We obtain a surjection from the
\(N\)-conjugacy classes of these sections to \(M_P^F\).

If \(m\ne0\), the section cannot be geometrically conjugate
to a point section. Indeed Theorem~\ref{thm-charp-finite}
forces that point to be \(P\). The image of a conjugator in
\(\Delta\) would normalize \(s_P(G_k)\), hence would be trivial
by Lemma~\ref{lem-charp-normalizer}. Conjugation inside \(N\)
preserves \(m\), whereas \(s_P\) gives zero.

\paragraph{The quantifier on normal covers.}
For each stable \(H\), take the finite set \(S_H\) of
\(x\in J_{D_H}(k)[p^\infty]\) such that, for every open normal
\(K\supseteq H\) in \(\Delta\), the norm of \(x\) on \(D_K\)
has trivial stabilizer in \(\Delta/K\). This includes \(H\)
itself and all intermediate normal levels, even those moved
by Frobenius. The desired families form \(\varprojlim_H S_H\)
by cofinality. They exist exactly when every \(S_H\) is
nonempty. Norm carries the sets into one another by transitivity,
and finite compatibility conditions are satisfied from a
common refinement. Compactness again suffices, without any
surjectivity on these subsets. In terms of a lift \(v_H\), a
given \(g\in\Delta/K\) fixes the norm precisely when
\[
 (g-1)\operatorname{Nm}_{D_H/D_K}
   \big((F-1)^{-1}v_H\big)\in T_K.
\]
Here the norm acts on rational Tate modules. The inverse is
taken upstairs, before applying the norm or \(g-1\).

In an abstract coprime action a free orbit can disappear
under norm. Let \((a,b)\in(\Z/3)^2\) act on \(\F_4^2\) by
\((u,v)\mapsto(\omega^a u,\omega^b v)\), with
\(\omega^2+\omega+1=0\). The stabilizer of \((1,1)\) is
trivial. Its norm for the diagonal subgroup is zero, fixed by
the whole quotient of order three. This example explains the
intermediate tests without claiming a realization on a Jacobian.

\paragraph{One obstructing step.}\phantomsection\label{par:iiib-norm-step}
Suppose that, over some finite extension \(L/k\), there are
compatible pointed covers \(Z\to Y\to C_L\) in this tower,
both geometrically normal over \(C\), with \(\deg(Z/Y)>1\)
and
\[
 p\nmid\#J_Z(L)/\#J_Y(L).
\]
Here the chosen lifts of \(P\) are \(L\)-rational. Hence the
\(Z\)-coordinate of a fixed family is fixed by \(F^{[L:k]}\)
and lies in \(J_Z(L)[p^\infty]\). Pullback is injective on
\(p\)-primary points by the norm identity, and the orders of
the two rational primary groups agree. The whole coordinate
therefore comes from \(Y\) and is fixed by the nontrivial
geometric deck group of \(Z/Y\).

More generally, on any pointed geometrically Galois
level \(D\) defined over \(L\) with the chosen lift
rational, the coordinate lies in \(J_D(L)[p^\infty]\)
by the same Frobenius argument. Every map of abelian
varieties \(J_D\to B\) over \(L\) with \(B(L)[p]=0\)
therefore kills that coordinate
\cite[A.102, p.~117]{IIIBQuartic}. With \(Y=C_L\)
the obstruction above applies, for instance, to all
fourteen markings in
Proposition~\ref{prop:iiib-seven-minimum}. For each
of them the cover of degree seven alone suffices.
The second Lang cover in
Section~\ref{sec:iiib-isolation} serves the further
purpose of isolating the point.

In particular, suppose a geometric cyclic étale cover \(D\)
of degree \(\ell^a\), \(\ell\ne p\) prime and \(a\ge1\), has
primitive factor of \(p\)-rank zero
\cite[B.130, pp.~248--249]{IIIBAOneCont}. Put \(T\) equal to
the subgroup of order \(\ell\) and \(\pi:D\to D/T\).
The complementary idempotent
\(1-\ell^{-1}\pi^*\pi_*\) selects precisely the faithful
characters, since the others factor through the quotient by
\(T\). The image of \(\ell-\pi^*\pi_*\) on the Jacobian is
therefore isogenous to the primitive factor. It has no
nonzero geometric \(p\)-primary points. Consequently
\[
 J_D(\bar k)[p^\infty]
    =\pi^*J_{D/T}(\bar k)[p^\infty].
\]
This equality concerns geometric points. The connected parts of
the group schemes can be nonzero. The inverse on the image is
\(\ell^{-1}\pi_*\), so the equality holds on rational groups
wherever the diagram is defined. Over any finite field of
definition of \(C\), choose any rational \(P\), then enlarge the
field to define the cover, its action and a lift of \(P\).
The preceding step now applies. Thus every such pointing, over
every finite extension, fails the free-orbit test.

For example, take \(y^2+y=x+1/x+1/(x+1)\) over \(\F_2\).
The three simple poles give genus two and the only points
over both \(\F_2\) and \(\F_4\). At the other two arguments over
\(\F_4\) the right side has trace one. Hence the zeta numerator
is \(1-T^2+4T^4\) and \(\#J_C(\F_2)=4\)
\cite[Theorem~11.1 and Corollary~11.4]{MilneJacobian}.
The divisors of \(x,x+1\) are twice the differences of the
respective ramification points from the point at infinity.
These give distinct nonzero classes of order two, since two
different points cannot be linearly equivalent in genus two.
Projection to the bottom level therefore gives nonzero fixed
families and full sections as above. Yet \(a=b=c=1\) satisfies
the cubic condition in Section~\ref{sec:iiib-norm-theta},
so no family has free orbits everywhere.

Two questions remain \cite[B.12, p.~314]{IIIBAOneCont}.
Does every pointed genus-two curve over a finite field of
characteristic two have some Frobenius-stable normal level
\(H\) with \(S_H=\varnothing\)? In any positive characteristic,
is there even one pointed proper hyperbolic curve over a
finite field with a nonzero fixed family free at every level?
For the second question one needs nonemptiness of \emph{every}
\(S_H\) for the same pointed curve. Success on finitely many
covers does not suffice. Such a family would yield a section
which cannot come from a point. Point separation alone only
treats the families built from point differences.

\subsection{Testing every intermediate norm on one cover}
\label{sec:iiib-allnorms}

Which covers give an empty set \(S_H\) in
Section~\ref{sec:iiib-freenorm}? For an abelian cover it suffices
to test steps of prime degree in cyclic towers of prime-power
degree. For a solvable group, emptiness can still be witnessed
by one element of one quotient, even if Frobenius moves the
intermediate cover. We follow
\cite[B.13--B.18, pp.~46--52]{IIIBAOne} and
\cite[B.13--B.18, pp.~106--113]{IIIBAOneCont}.

Write \(D=D_H\) for the pointed cover belonging to a stable
level and \(G=\Delta/H\) for its geometric deck group.
We now index intermediate covers by the subgroups
of \(G\). For \(K\triangleleft G\) write
\(\pi_K:D_{\bar k}\to D_K=D_{\bar k}/K\). Pushforward and
pullback of divisors give, on the geometric \(p\)-primary
points of \(J_{D_K}\) and \(J_D\) respectively,
\[
 \pi_{K*}\pi_K^*=[|K|],\qquad
 \pi_K^*\pi_{K*}=\sum_{g\in K}g=|K|e_K .
\]
Since \(|K|\) is prime to \(p\), pullback identifies the group
downstairs with the image of the averaging idempotent \(e_K\)
upstairs. It intertwines the action of \(G/K\) downstairs
with that of \(G\) on the image. A rational \(p\)-primary point \(x\) on
\(J_D\) passes the test for the intermediate level \(D_K\)
exactly when
\begin{equation}\label{eq:iiib-allnorms}
      \operatorname{Stab}_G(e_Kx)=K .
\end{equation}
This equality makes sense even when \(D_K\) is only a geometric
quotient over the field under consideration.

\paragraph{Abelian deck groups.}
Suppose \(G\) abelian. For each \(K\) such that \(G/K\) is
cyclic of order \(\ell^a\), with \(\ell\) prime and \(a>0\),
write \(K^+/K\) for its subgroup of order \(\ell\).
Let \(m_K\) be the length of the Frobenius orbit of \(K\)
and \(k_m/k\) the extension of degree \(m\). There is an
\(x\in J_D(k)[p^\infty]\) satisfying
\eqref{eq:iiib-allnorms} simultaneously for every subgroup
if and only if
\begin{equation}\label{eq:iiib-abelnorms}
 p\mid \frac{\#J_{D_K}(k_{m_K})}
                    {\#J_{D_{K^+}}(k_{m_K})}
       \qquad\text{for every such }K .
\end{equation}
Both quotients have their pointed descent over the indicated
field, since \(F^{m_K}\) preserves \(K\) and \(K^+\).

Indeed for each \(L\) with \(G/L\) cyclic, sum the character
idempotents with kernel exactly \(L\), obtaining
\(\varepsilon_L\in\Z_p[G]\). To see integrality, adjoin the
roots of unity of order \(\exp(G)\) in a finite unramified
extension of \(\Z_p\). The individual projectors are integral
there and their sum for a fixed kernel is Galois invariant.
These sums are orthogonal with sum one. Every nonzero vector
in the \(L\)-summand has stabilizer exactly \(L\), even on
higher \(p\)-power torsion. For \(g\notin L\), each eigenvalue
\(\chi(g)-1\) of \(g-1\) there is a unit, since reduction
preserves the order of prime-to-\(p\) roots of unity.

We have \(e_K=\sum_{L\supseteq K}\varepsilon_L\), with the sum
taken over the cyclic quotients. When \(G/K\) is cyclic of
prime-power order as above, \(\varepsilon_K=e_K-e_{K^+}\).
Hence \eqref{eq:iiib-allnorms} forces
\(\varepsilon_K x\ne0\) for these \(K\). Conversely, given
any subgroup \(A\) and \(g\notin A\), a character of prime-power
order of \(G/A\) detects \(g\), by projection to a cyclic
factor. Its kernel lifts to such a \(K\) containing \(A\).
Then \(e_Ax\) retains the nonzero component \(\varepsilon_K x\)
and cannot be fixed by \(g\).

Put \(M=J_D(\bar k)[p^\infty]\). The group
\((\varepsilon_K M)^{F^{m_K}}\) is nonzero precisely under
the divisibility condition for \(K\) in
\eqref{eq:iiib-abelnorms}. In fact pullback identifies the
rational primary groups downstairs with the fixed parts of
\(e_KM\) and \(e_{K^+}M\), the latter a direct summand of the
former. The ratio of Jacobian orders is an integer. In fact,
pullback from \(D_{K^+}\) and inclusion of the connected norm
kernel give an isogeny from their product to \(J_{D_K}\).
The composite of pullback and norm is multiplication by
\(\ell\), so the intersection is finite and the dimensions
add. Isogenies preserve point counts over the field of
definition by the Frobenius determinant formula
\cite[Theorem~19.1]{ThetaMilne}. A rational \(x\)
has its \(K\)-component fixed by \(F^{m_K}\). Conversely, choose
one \(K\) in each of the relevant orbits and a nonzero
\(b_K\in(\varepsilon_KM)^{F^{m_K}}\). Sum
\[
             \sum_{K}\sum_{i=0}^{m_K-1}F^i b_K .
\]
This point is rational and every required component is nonzero.
They lie in distinct summands, so the construction works even
when \(p\mid m_K\).

For a constant elementary abelian group these tests use just the
degree-\(\ell\) quotients over \(C\). Here are two finite module
examples explaining the other clauses. On \(\F_4^4\) let
\((a,b)\in\Z/9\times\Z/3\) act by the scalars
\[
      \omega^a,\quad\omega^b,\quad
      \omega^{a+b},\quad\omega^{a+2b}
      \qquad(\omega^2+\omega+1=0).
\]
The four index-three kernels give \(3^4=81\) vectors passing
all prime-degree tests, but \((3,0)\) acts trivially.
The three missing cyclic kernels of index nine are represented
by \(a+3jb\bmod9\), \(j=0,1,2\), since a surjection to
\(\Z/9\) has unit first coefficient. Adding three copies of
\(\F_{64}\) with scalars \(\zeta^{a+3jb}\), for \(\zeta\)
of order nine, gives \(3^4\cdot63^3=20\,253\,807\) vectors
passing all tests. Every component must be nonzero.
For the four original characters on \((\Z/3)^2\) take instead
\(F(a,b)=(b,a)\) and \(F(u,v,w,z)=(v,u,w,z^2)\).
The last exponent changes to its negative under interchange,
as required by squaring. Of \(4^2\cdot2=32\) fixed vectors
\((u,u,w,z)\), exactly \(3^2=9\) pass. Here the first orbit
has length two in characteristic two.

\paragraph{A common stabilizer test for solvable groups.}
Let a finite solvable \(G\) of order prime to \(p\) act on
a finite abelian \(p\)-group \(M\), with automorphisms
\(F\) of \(M\) and \(\sigma\) of \(G\) satisfying
\(F(gx)=\sigma(g)F(x)\). One \(x\in M^F\) satisfies
\eqref{eq:iiib-allnorms} for every normal subgroup if and
only if
\begin{equation}\label{eq:iiib-common}
   \bigcap_{b\in M^F}\operatorname{Stab}_G(e_K b)=K
       \qquad(K\triangleleft G).
\end{equation}
Here the issue is to choose a single point that does as well
as all fixed points together, simultaneously on every quotient.

Necessity is immediate. For sufficiency use induction on
derived length, starting with \(G=1\). Take the last nontrivial
derived subgroup \(N\). It is characteristic and abelian, and
\[
       M=e_NM\oplus W,\qquad W=(1-e_N)M
\]
is stable under \(G\) and \(F\). On the first summand,
\((e_N M)^F=e_N(M^F)\). The hypotheses pass to \(G/N\),
since \(e_Ke_N=e_K\) for \(K\supseteq N\). Choose by induction
\(v\in(e_NM)^F\) passing all those tests.

On \(W\) use the character idempotents of \(N\) grouped by
kernel as above. Refine the resulting decomposition by splitting
each summand successively with \(e_K,1-e_K\) for every normal
\(K\) of \(G\). This is possible because each \(e_K\) is central
in \(\Z_p[G]\). Each final summand is \(N\)-stable, each
\(e_K\) acts there as zero or one, and all its nonzero elements
have the same stabilizer in \(N\). Frobenius permutes these
summands because it carries \(e_K\) to \(e_{\sigma(K)}\) and
permutes the character kernels of \(N\).

In the direct sum for each orbit admitting a nonzero fixed
vector choose one. Its components in that orbit are all nonzero.
Their sum over orbits gives \(w\in W^F\) whose support includes
every summand occurring in any fixed vector of \(W\).
For any \(K\), the stabilizer in \(N\) of \(e_Kw\) is therefore
the intersection of the character kernels on all summands that
can occur in \(e_K W^F\). It equals \(N\cap K\) by
\eqref{eq:iiib-common}, since \(N\) acts trivially on \(e_N M\).
Now take \(x=v+w\). If \(g\) fixes \(e_Kx\) it fixes the two
components separately. Since \(e_Kv=e_{KN}v\), the first
component puts \(g\) in \(KN\). Writing \(g=kn\), the second
puts \(n\) in \(N\cap K\), because \(K\) fixes \(e_KW\).
Thus \(g\in K\), proving the claim.

For an example in characteristic three let
\[
 i=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 j=\begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 T=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
The first two generate \(Q_8\) on \(\F_3^2\), as
\(i^2=j^2=-1,\ ij=-ji\). The matrix \(T\) has order three
and conjugates the three cyclic subgroups of order four
cyclically. Add the three nontrivial characters of
\(Q_8/\{\pm1\}\) over \(\F_3\) to the natural module.
For trivial \(F\) there are \(8\cdot2^3=64\) solutions.
Indeed a nonzero natural component gives a free orbit since
every nontrivial subgroup contains \(-1\), which negates it.
Each subgroup of order four requires its corresponding
character component to be nonzero. These components together
also pass the test for the center. For \(F\) acting by \(T\)
and the induced permutation of the three characters, the
fixed points have natural component on a line and three equal
character coordinates. There are nine fixed points and four
solutions. Neither of the two modules alone passes all tests.

\paragraph{Consequences for the pointed tower.}
If the solvable deck group is constant, apply the test with
\(M=J_D(k)[p^\infty]\) and \(F=1\). Since \(e_K M\) is
\(G\)-stable, its pointwise stabilizer \(L\supseteq K\) is
normal. Failure means \(L\ne K\) and \(e_K M=e_L M\).
Equivalently, for some normal pair \(K\subsetneq L\),
\[
                  p\nmid\#J_{D_K}(k)/\#J_{D_L}(k).
\]
Indeed pullback embeds the lower primary group in the upper
one, and equality of orders makes this an isomorphism.
Conversely, if these two groups coincide under pullback,
\(L\) fixes \(e_K M\) pointwise. The lower curve can differ
from \(C\).

For nonconstant solvable deck group take \(M=J_D[p^e](\bar k)\)
with \(p^e\) killing \(J_D(k)[p^\infty]\), and use the actual
Frobenius. Now \(M^F\) is the rational primary group but need
not be \(G\)-stable. The exact obstruction is an element
\(g\in G\setminus K\) fixing the norm to \(D_K\) of
\emph{every} rational primary class on \(D\). The argument
for normality of the pointwise stabilizer used stability
under \(G\), so we retain the element criterion here.

In characteristic two every finite geometric deck group in
the prime-to-two tower has odd order and hence is solvable by
\citet[Chapter~I, \S1, p.~775]{IIIBOddOrder}. Combining
\eqref{eq:iiib-common} with compactness in
Section~\ref{sec:iiib-freenorm}, the absence of a fixed
family with free orbits everywhere is therefore equivalent
to one such obstruction on one stable finite level.
Whether one can always find that level in genus two is
precisely the question left open there.

\paragraph{Why solvability enters.}
For a faithful coprime linear action on a finite vector space,
Halasi and Podoski \cite[Theorem~1.1, p.~2]{IIIBBaseTwo}
obtain two vectors with trivial common stabilizer.
The single-vector requirement in \eqref{eq:iiib-allnorms}
can already fail for the identity subgroup. Here is the
finite representation of \cite[B.18]{IIIBAOne}, for which
\eqref{eq:iiib-common} nevertheless holds at every normal
subgroup. These finite module examples assert no realization
on a Jacobian.

Take \(M=\F_7^5\), \(F=1\), and let \(G\) act by the matrices
generated by \(\operatorname{diag}(1,4,1,4,4)\), the permutation
\(e_3\mapsto e_4\mapsto e_5\mapsto e_3\) fixing the other
basis vectors, and
\[
 \begin{pmatrix}
 2&4&4&4&4\\
 2&5&4&5&5\\
 2&4&5&5&5\\
 2&5&5&5&4\\
 2&5&5&4&5
 \end{pmatrix}.
\]
Their orders are \(3,3,2\) respectively. The first two do
not commute. The group is simple of order \(25\,920\).
For reproducibility, start with the identity matrix and
append each new right product by the three generators,
processing each appended matrix once. There are \(25\,920\)
matrices. Partition by closing each unseen element under
conjugation by the generators. The class sizes are
\[
\begin{gathered}
 1,40,40,45,240,270,360,360,480,540,720,720,1440,\\
 2160,2160,2160,2880,2880,3240,5184.
\end{gathered}
\]
For each nonidentity class representative \(a\), begin with
singleton blocks and the pair \((1,a)\) in a queue. Remove
one pair at a time. If its entries are in different blocks,
merge them and enqueue the six pairs obtained by multiplying
the original pair on the left or right by each generator.
Each of the nineteen computations ends in a single block.
Indeed the procedure constructs the least equivalence relation
stable under both multiplication actions and identifying \(1\)
with \(a\). Its identity block is the normal closure of \(a\),
proving simplicity.

The action is faithful, so the common stabilizer for \(K=1\)
is trivial. For \(K=G\) the condition is automatic.
The common fixed space is zero already from the three
matrices, since a vector fixed by the first two is supported
on \(e_1\) and the last moves that line. Thus the sole proper
normal step has nonzero relative module. But
\(7^5=16\,807<25\,920\), so no orbit is free.

\subsection{The fifteen double covers in genus two}
\label{sec:iiib-fifteen}

Return to differences of points. Suppose that a difference
on a curve of genus two is \(p\)-primary and remains so on
each of the fifteen double covers. Can we combine the
fifteen choices of lift? Yes. Can the norms to those covers
detect every prime-to-\(p\) component on their common
refinement? A group of order \(2^{34}\) escapes them.
We give the reduction of GPT-6 Astra
\cite[B9, pp.~17--20]{M149Flagged} and the integral
calculation \cite[A.5--A.7, pp.~7--10]{IIIB149Push}.

Let \(C\) be a smooth proper connected curve of genus two
over an algebraically closed field of characteristic different
from two. Put \(J=J_C\). With \(P\in C\) as base point, form
\[
 j(R)=[R-P],\qquad Z=C\times_{j,J,[2]}J,\qquad
 \pi:Z\longrightarrow C,\quad G=J[2]\simeq\F_2^4 .
\]
This is the connected mod-two homology cover. Indeed the
Abel map identifies the geometric abelianized fundamental
group with that of \(J\). For the prime-to-characteristic
part used here one compares cyclic characters by Kummer
theory and uses the isomorphism on degree-zero Picard
varieties induced by \(j\)
\cite[III, Proposition~9.1 and Lemmas~9.2--9.3,
pp.~113--114]{c3-MilneAV2008}.
Riemann--Hurwitz gives \(g(Z)=17\).
For \(H\subset G\) of codimension \(r\) write
\(D_H=Z/H\), \(u_H:Z\to D_H\) and \(f_H:D_H\to C\).
The degrees of \(u_H,f_H\) are \(2^{4-r},2^r\),
respectively.

\paragraph{One test for each pair of branch points.}
The canonical system is a pencil without base points,
since \(h^0(K_C-R)=h^0(R)=1\) for each \(R\).
Choose infinity outside its six branch values.
The fifteen nonzero classes in \(J[2]\) are the
\([W_i-W_j]\) for unordered pairs of distinct ramification
points. Indeed \(2W_i\) is a fiber and a principal
\(W_i-W_j\) would give a degree-one map. Equality of two
classes gives \(W_i+W_l\sim W_k+W_j\). If the two
effective divisors differ, Riemann--Roch makes them
canonical fibers, necessarily \(2W_i\) and \(2W_k\).
Either way the pairs agree.

Write \(C\) as \(z^2=A_2(x)B_4(x)\) with the selected
two roots in \(A_2\). Adjoining \(v^2=A_2(x)\) gives the
connected \'etale double cover with that Kummer class,
since the half divisor is \(W_i+W_j-\infty_+-\infty_-\).
The smooth model \(D\) has equations
\[
          v^2=A_2(x),\qquad w^2=B_4(x),\qquad z=vw .
\]
These exhaust the \(D_H\) for \(r=1\). Let \(f:D\to C\)
and \(g:D\to E\) be the maps to \(C\) and to the genus-one
curve \(w^2=B_4(x)\). The product of their two involutions
has quotient the conic \(v^2=A_2(x)\), so it acts by
\(-1\) on \(J_D\) by the norm identity for the conic.
Thus
\[
                   f^*f_*+g^*g_*=[2].
\]
In odd characteristic \(p\) this gives an exact test
for \(d=[Q'-P']\) on \(D\). Both norms must be \(p\)-primary.
If they are, let \(N\) be the larger of their orders.
Then \(Nd\) is killed by two, so \(d\) is \(p\)-primary
exactly when \(Nd=0\). This last test asks whether the
degree-zero line bundle of \(NP'-NQ'\) has a nonzero
section. It detects the possible two-torsion missed
by the two norms.

\paragraph{A common lift.}
Let \(c=[Q-P]\) be \(p\)-primary, and take its unique
\(p\)-primary half \(b\). Put
\[
 \widetilde P=(P,0),\qquad\widetilde Q=(Q,b),\qquad
 \delta=[\widetilde Q-\widetilde P]\in J_Z .
\]
Fix the pointing on each \(D_H\) by the image of
\(\widetilde P\). A different pointing just translates
the test by a deck transformation. Factor multiplication
by two through \(J/H\), so that
\[
       D_H=C\times_J(J/H).
\]
The projection to \(J/H\) sends the pointing to zero.
Hence a successful lift of \(Q\) projects to a
\(p\)-primary point over \(c\), by the induced map
of Jacobians. The kernel of \(J/H\to J\) has order
a power of two, so this point must be the image of \(b\).
The two coordinates determine the lift. The tests at
degree \(2^r\) therefore ask precisely whether
\((u_H)_*\delta\) is \(p\)-primary for every such \(H\).
Over the algebraic closure of a finite field all these
data are defined together over one finite extension.

\paragraph{The common norm kernels.}
In any characteristic different from two the geometric
groups \(K^{[r]}=\bigcap_{\operatorname{codim} H=r}
\ker (u_H)_*\) are
\[
\begin{array}{c|c|c|c}
 r&\deg f_H&\#\{H\}&K^{[r]}\\ \hline
 1&2&15&(\Z/2)^{16}\oplus(\Z/4)^9\\
 2&4&35&(\Z/2)^9\\
 3&8&15&0 .
\end{array}
\]
No choice of these isomorphisms over a smaller field is
implicit. First write \(N_H=\sum_{h\in H}h_*=u_H^*(u_H)_*\).
The zero vector belongs to fifteen hyperplanes, every
other vector to seven. Thus
\[
             \sum_{\operatorname{codim}H=1}N_H
                 =8\,\mathrm{id}+7\pi^*\pi_* .
\]
The norm to \(C\) factors through each intermediate norm.
Consequently \(K^{[1]}\) is killed by eight. The other kernels
are contained in it by transitivity of norms, extending
each subspace to the next dimension. All are finite
\'etale. We now determine their elementary divisors.

Use the product map \(\Phi=((u_H)_*)_H\) on Jacobians.
Its map on \(2\)-adic Tate modules is injective.
A diagonal entry \(2^a\) up to a unit in the Smith form
of this injection contributes a cyclic group of order
\(2^a\) to the kernel on points. Indeed tensor with
\(\mathbb Q_2/\mathbb Z_2\) to obtain the map on
\(2\)-primary torsion. Equivalently, as in
\cite[A.5, (A.1)]{IIIB149Push}, dualize the isogeny
onto the image. Its dual has the Cartier dual kernel
\cite[I, Theorem~9.1, p.~41]{c3-MilneAV2008}, and the
dual of the inclusion of that image is surjective on
Tate modules since its kernel is the dual of the quotient
abelian variety. On \(2\)-adic Tate modules the map induced by
the sum of the pullbacks therefore has finite cokernel with
the same elementary divisors.

Here is a way to compute them using pushforward alone
on the algebraic side. Under the Abel maps the norm sends
the class of \(R-R_0\) to the class of its image difference.
It therefore gives on the Tate module the map on the
abelian pro-two quotients induced by \(u_H\).
Use the surface presentation of
\cite[Expos\'e~XIII, Corollaire~2.12, p.~290]{SGA1}.
The mod-two subgroup and all intermediate subgroups
have the full induced prime-to-characteristic topology,
by the normal core argument on
p.~\pageref{par:iiib-two-covers}. Thus the maps are the
completions at two of the maps on integral first homology
of the corresponding oriented surfaces. In characteristic
zero use the full profinite presentation.

On these surfaces summing all lifts of a cycle gives
the transfer \(u_H^!\). It is adjoint to pushforward for
the integral intersection forms, since intersection with
a transverse arc counts precisely the intersections of the
projected arc downstairs, with the same signs. These forms
are unimodular. Transposition and changes of integral bases
preserve the nonzero elementary divisors. We may therefore
compute the quotient of \(H_1(Z,\Z)\) in the surface model
by the sum of the transfer images.

\paragraph{Integral calculation.}
Take one vertex, four oriented loops \(a,b,c,d\) and a
face with word \([a,b][c,d]\), using
\([a,b]=aba^{-1}b^{-1}\). Upstairs take vertices
\(v\in\F_2^4\) and edges \((v,i):v\to v+e_i\).
The edges starting at the two ends of this arrow with
the same index are distinct. There are \(64\) edges.
In each graph, including the quotients, choose a spanning
tree rooted at zero. Write \(t_v\) for the oriented chain
of its path to \(v\). In the quotient by \(H\) the cycles
\[
            t_v+(v,i)-t_{v+\bar e_i}
\]
for edges outside the tree form an integral basis of the
graph cycles. Their coordinates are simply the coefficients
of the edges outside the tree, since a cycle on a tree is
zero. This gives \(49\) coordinates upstairs and
\(3\cdot 2^r+1\) in each quotient.

Form a matrix in the \(49\) coordinates. Its first
sixteen columns are the face boundaries, one per vertex.
For each \(v\) the column is the sum, for
\((i,j)=(1,2),(3,4)\), of
\[
        (v,i)+(v+e_i,j)-(v+e_j,i)-(v,j).
\]
For each codimension-\(r\) subspace \(H\) append the
transfers of the displayed graph cycles. The coefficient
on \((v,i)\) is the coefficient on \((v+H,i)\) downstairs.
A transferred face boundary is a sum of face boundaries
upstairs, so these columns present exactly the required
quotient.

Here are instructions for reproducing the counts. List
the quotients by taking the distinct row spaces of \(r\)
independent binary rows of length four and using their
values as vertex coordinates. To choose the trees start
at zero and visit vertices in order of discovery, adding
an edge in index order whenever its endpoint is new.
Reduce the matrix modulo eight. At each step choose an
odd entry, interchange its row and column with the first
row and column, and write the resulting block as
\(\left(\begin{smallmatrix}u&b\\ c&D\end{smallmatrix}\right)\).
Replace it by \(D-cu^{-1}b\), counting one pivot.
When there is no odd entry, divide all remaining entries
and the modulus by two and begin the next column of counts.
The numbers are
\[
\begin{array}{c|r|rrr}
 r&\text{columns}&\bmod\,8&\bmod\,4&\bmod\,2\\ \hline
 1&121&24&16&9\\
 2&471&40&9&0\\
 3&391&49&0&0 .
\end{array}
\]
Each pivot removes a unit summand at the current scale,
so the three counts give the multiplicities of \(1,2,4\).
All \(49\) rows are exhausted in each case. The bound by
eight excludes any ambiguity from higher powers.
For an integral check, the column bases in
\cite[A.5, (A.2)--(A.3)]{IIIB149Push} have absolute
determinants \(2^{34},2^9,1\), respectively.
The first kernel thus has exponent four.

A natural subgroup of the first kernel is much smaller.
A line bundle trivialized by \(\pi\) descends from a
character of \(G\), since the units on the proper connected
cover are constant. Different characters give distinct
bundles for the same reason. Thus \(\ker\pi^*=J[2]\),
by counting the sixteen characters. This also holds
scheme-theoretically since \(\pi_*\pi^*=[16]\).
For a hyperplane, \((u_H)_*\pi^*=8f_H^*\), whence
\[
            \pi^*J[8]\simeq(\Z/4)^4\ \subsetneq\ K^{[1]}.
\]
For instance the comparison applies to \(y^2=x^5-x\)
over \(\F_3\) with \(P\) at infinity, after geometric
base change. At the roots the derivative of \(x^5-x\)
is either \(-1\) or \(4\), so the curve is smooth on
this chart and its smooth completion has genus two.

\paragraph{What the finite tests decide.}
If the degree-\(2^r\) tests all succeed, one power of \(p\)
kills their finitely many norms of \(\delta\). It therefore
puts \(\delta\) in \(K^{[r]}\) after multiplication by that
power. In particular \(\delta\) is torsion and its
prime-to-\(p\) part lies in \(K^{[r]}\).
All degree-eight tests suffice to make \(\delta\)
\(p\)-primary. Does a nonzero class of \(K^{[1]}\) occur
as the prime-to-\(p\) part of such a point difference?
The calculation alone leaves this undecided. The test on
one refinement also leaves the higher covers to be tested.

There is also a useful way to combine different primes
\cite[A.7, p.~10]{IIIB149Push}. For a connected finite
\'etale Galois cover of smooth proper curves over an
algebraically closed field of characteristic \(p>0\)
with group \(G=\F_\ell^d\), \(d\ge2\),
\(\ell\ne p\), the same incidence count gives
\[
   \sum_H N_H=\ell^{d-1}\,\mathrm{id}
            +\frac{\ell^{d-1}-1}{\ell-1}N_G
\]
over all hyperplanes. The common kernel is killed by
\(\ell^{d-1}\). On a cover with deck group
\(\F_\ell^d\times\F_m^e\) for distinct primes different
from \(p\), use the two actions separately, over the
quotient by the respective factor. The kernels intersect
trivially by coprimality. Hence \(p\)-primary norms to
both families imply \(p\)-primary order upstairs. In
dimension one the hyperplane is zero and the corresponding
norm is the identity. Both families must be tested on
the common cover.

\subsection{Separating points on explicit covers of genus-two curves}
\label{sec:iiib-examples}

In the question on scan~36 of cote~149
\cite{GrothCote149}, what can go wrong with the lifts
even when the initial difference has order \(p\)?
In the first example below the elliptic quotient excludes
both lifts. In the second it excludes only one. The other
lift exhibits the two-torsion left over in
Section~\ref{sec:iiib-fifteen}.
The examples and separating covers are due to GPT-6 Astra
\cite[B9, p.~17, B14--B15, pp.~21--24]{M149Flagged}.

We use the forward implication of
Proposition~\ref{prop-charp-covering}. It suffices to find
one pointed finite \'etale cover, geometrically connected
and Galois over \(\bar k\) of order prime to \(p\),
defined with its pointing over a finite extension, on which
\emph{every} lift of the second point gives a difference
whose order has a prime factor other than \(p\).
This separates the sections over every finite extension.
Indeed a proposed conjugacy would persist over the compositum
with the field of the pointing, whereas the orders of the
geometric differences stay the same. Even commensurability
after conjugation of the decomposition groups is excluded,
by Lemma~\ref{lem-charp-dictionary} and its proof.

We will also give a finite \'etale cover with a rational
point over the first point and none over the second, over
a specified finite field. For this use the construction in
the proof of Poonen's Lemma~5.1
\cite[p.~6]{ThetaPoonenMultiples}. For an abelian variety
\(J/k\) over a finite field, write \(F\) for the
\(\#k\)-power Frobenius. The Lang isogeny \(F-1\) is
\'etale with constant kernel \(J(k)\), since its differential
is \(-1\) and its geometric kernel consists of the rational
points \cite[II, Theorem~1.1 and proof, pp.~75--76]{c3-MilneAV2008}.
For \(A\subseteq J(k)\) it induces
\[
 \lambda:J/A\longrightarrow J,\qquad
 \ker\lambda=J(k)/A,\qquad \lambda((J/A)(k))=A.
\]
Indeed the quotient of the finite \'etale torsor by \(A\)
is defined over \(k\). For any \(c\in J(k)\), take a
geometric solution of \(F(b)-b=c\). Its class modulo \(A\)
is rational exactly when \(c\in A\).
We need no estimate on \(\#k\) for this equality.
After pullback to a double cover the composite has geometric
monodromy of order prime to \(p\) if \(p\) is odd and
\(p\nmid [J(k):A]\). Over the double cover its Galois
closure has group contained in the product of two copies
of \(J(k)/A\), one for each conjugate torsor.

\paragraph{A cover of degree sixteen in characteristic five.}
Take the smooth proper model
\[
 C:\ y^2=x^5+(x^2+1)^2=(x-1)H(x),\qquad
 H(x)=x^4+2x^3+2x^2-x-1.
\]
The derivative \(4x(x^2+1)\) of the quintic has no common
root with it, so \(C\) has genus two. Put \(P=(0,1)\)
and \(Q=\infty\). The identity
\((y-x^2-1)(y+x^2+1)=x^5\) gives
\(\operatorname{div}(y-x^2-1)=5P-5Q\).
Indeed the other factor is a unit at \(P\), where \(x\)
is a parameter, and the pole orders of \(y,x^2\) at \(Q\)
are five and four. Thus \([P-Q]\) has exact order five,
since a degree-one map to the line is impossible.

For the pair of branch values \(1,\infty\) the double cover
\(f:D\to C\) of Section~\ref{sec:iiib-fifteen} and its
elliptic quotient \(g:D\to E\) have equations
\[
 v^2=x-1,\qquad y=vw,\qquad E:\ w^2=H(x).
\]
The divisor of \(x-1\) is \(2(1,0)-2Q\), with nonprincipal
half. Thus the cover is \'etale and geometrically connected.
Since \(H(1)=3\), the octic \(H(v^2+1)\) has eight simple
zeros. Above \(Q\) are the two rational points with
\(w/v^4=\pm1\) at infinity. Their images in \(E\) are
the two points \(e_\pm\) with \(w/x^2=\pm1\).
Choose \(P'=(v,w)=(2,3)\), so \(g(P')=r=(0,3)\).
The affine points of \(E(\F_5)\) are
\((0,\pm2),(3,\pm2),(4,\pm1)\).
With \(r\) as origin the group has order eight, so the two
images \(e_\pm-r\) are nonzero of two-power order. Neither
lift gives a five-primary difference on \(D\).

Pull back \(F-1:E\to E\) along \(g\). The resulting cover
of \(C\) has degree \(2\cdot8=16\). The point \(P'\) lifts
rationally, whereas neither point above \(Q\) does, since
\(F-1\) sends all rational points to \(r\).

\paragraph{A lift of order six in characteristic three.}
On the smooth proper model of
\[
                   C:\quad y^3-y=x+x^{-1}
\]
over \(\F_3\) take the points \(P,Q\) over \(0,\infty\),
respectively. Both poles are simple, so upstairs the
ramification index is three by comparing valuations in
the equation. In particular the points are rational and
\(\operatorname{div}(x)=3P-3Q\).
Over \(k=\F_{27}\) choose \(a^3-a=1\), possible since
\(T^3-T-1\) has no root in \(\F_3\). Put \(u=y-a\),
\(z=x-x^{-1}\). Then
\[
 z^2=(u^3-u+1)^2-1=u(u-1)G(u),\qquad
 G(u)=(u+1)(u^3-u-1).
\]
We recover \(2x=u^3-u+1+z\). The six simple roots give
genus two, so \([Q-P]\) has exact order three.

Take \(v^2=u(u-1)\), \(w^2=G(u)\), \(z=vw\), with maps
\(f:D\to C_k\) and \(g:D\to E\), where \(E\) is the
quartic \(w^2=G(u)\), as in
Section~\ref{sec:iiib-fifteen}. In particular \(f\) is a
connected \'etale double cover and \(D\) has genus three.
A parameter on the conic is \(t=v/u\). Writing
\(W=w/u^2\) gives
\[
 u=(1-t^2)^{-1},\qquad W^2=1-t^2-t^4-t^8,\qquad
 z/u^3=tW .
\]
The ratio \(z/u^3\) has residues \(-1,+1\) at \(P,Q\),
respectively, since \(u^3-u+1=x+x^{-1}\).
Choose one lift of \(P\) and list both lifts of \(Q\)
in these coordinates.
\[
 P'=(1,-1),\qquad Q_+=(1,1),\qquad Q_-=(-1,-1).
\]
Their images on \(E\) are \(e_-,e_+,e_-\), where
\(e_\pm\) are the points at infinity with \(W=\pm1\).
The model \(w^2=G(u)\) is defined over \(\F_3\), with
affine points \((1,\pm1),(-1,0)\). Hence
\(e_+-e_-\) has order five. This excludes \(Q_+\).

For \(\delta=[Q_--P']\) we have
\(f_*\delta=[Q-P]\), \(g_*\delta=0\).
The norm identity gives \(6\delta=0\), and its first
image forces the order to be a multiple of three.
If \(3\delta=0\), a function with divisor \(3Q_--3P'\)
and the parameter \(t\) give maps of degrees three and
two to the line. Together they are birational onto their
image, since the degree over the compositum of the two
rational subfields divides both degrees. This works even
for inseparable maps. A curve of bidegree \((2,3)\) on
\(\mathbf P^1\times\mathbf P^1\) has arithmetic genus two
by adjunction, so its normalization cannot have genus three.
Thus \(\delta\) has order six. Its nonzero multiple
\(3\delta\) is killed by both norms.

For an actual separating cover take \(J=J_D\),
\(A=J(k)[3^\infty]\) and pull back \(\lambda\) by
\(R\mapsto[R-P']\). Neither difference belongs to \(A\),
while \(P'\) maps to zero. To compute the degree, count
the points of the octic model over \(\F_{3^i}\) for
\(i=1,2,3\). The affine counts are \(6,8,36\).
At infinity add \(0,2,0\), since the leading coefficient
is \(-1\). These counts use the model of \(D\) over
\(\F_3\), although the map to \(C\) uses \(a\).
By \cite[III, Theorem~11.1, p.~118]{c3-MilneAV2008}
the power sums of the Frobenius roots are \(-2,0,-8\).
Newton's identities and the pairing of the roots by
\(\gamma\mapsto3/\gamma\) give
\[
 P_D(T)=T^6+2T^5+2T^4+4T^3+6T^2+18T+27.
\]
Thus \(\#J(k)=\prod_{\xi^3=1}P_D(\xi)
=25920=2^6\cdot3^4\cdot5\)
by \cite[II, Theorem~1.1]{c3-MilneAV2008}.
The degrees of \(\lambda\) and of the composite over \(C_k\)
are \(320\) and \(640\). In both examples the rational fiber
calculation concerns the displayed field. The geometric
orders of the lifted differences give separation over every
finite extension.

\paragraph{A cover of degree twenty-seven in characteristic two.}
\phantomsection\label{par:iiib-degree-27}
We give the construction of GPT-6 Astra
\cite[A.9--A.10, pp.~11--14]{IIIB149Push}.
Here one elliptic quotient suffices for the three marked
points. Two conjugate quotients distinguish all geometric
points on the covering curve.

Take the smooth proper model over \(\F_2\) of
\[
  Y^2+hY=x^5+x^3+x^2+x,\qquad h=x^2+x,\qquad y=Y/h .
\]
Then \(y^2+y=x+1/x+1/(x+1)\), as in
Example~\ref{ex-theta-large}. There is one rational point
\(P_i\) over each of \(i=0,1,\infty\), and these are all
the rational points. At a simple pole, \(1/y\) is a
parameter whose difference from its conjugate has order two.
Thus the three different exponents are two, giving genus two.
The divisors of \(x,x+1,x/(x+1)\) show that the three
differences have order dividing two, hence exactly two.

Work over \(k=\F_{16}\) with \(\sigma^4+\sigma+1=0\),
\(\alpha=\sigma^2+\sigma\), \(\beta=\sigma^2\),
\(r=\alpha^2=\alpha+1\). Put
\[
 u=x^2+\alpha=(x+r)^2,\quad
 A=x^3+(\beta+1)x^2+\beta x+1,\quad
 F=A+Y=h(y+\sigma)^2 .
\]
Indeed \(h(y+\sigma)(y+1+\sigma)=(x+r)^3\).
Thus the norm of \(F\) to \(k(x)\) is \(u^3\).
At \(x=r\) we have \(h=1\), and just one of the
two points, \(R\) with \(y=\sigma\), is a zero.
At \(P_\infty\) the pole orders of \(x,Y\) are two and
five. Hence \(\operatorname{div}(F)=6R-6P_\infty\).
Adjoining \(z^3=F\) gives a geometrically connected cyclic
\'etale cover \(D\) of genus four. Indeed all valuations are
multiples of three, the field contains \(\mu_3\), and a
geometric cube root on the base would lie in
\(L(2P_\infty)=\langle1,x\rangle\), impossible because of
the term \(Y\).

Write \(v=u/z\). The involution exchanging \(z,v\)
lifts \(y\mapsto y+1\), and \(w_0=z+v\) satisfies
\(w_0^3+uw_0=h\). This gives a degree-two quotient
\(r_0:D\to E\), where
\[
 E:\ W^3+(X^2+\alpha Z^2)W=X^2Z+XZ^2,\qquad
 O=[1:0:0].
\]
Indeed \(z^2+w_0z+u=0\) and \(Y=z^3+A\).
The partial derivatives in \(X,Z\) are \(Z^2,X^2\),
so the plane cubic is smooth. With \(O\) as origin it
is an elliptic curve over \(\F_4\).

For \(x=0,1,\alpha,r\) the sets of affine \(W\)-coordinates
over \(\F_4\), in order, are
\[
 \{0,r\},\quad\{0,\alpha\},\quad\varnothing,\quad\mu_3 .
\]
There are two points \(O,T=[1:1:0]\) at infinity.
Thus \(\#E(\F_4)=9\), and the \(4\)-power Frobenius
\(\pi\) has polynomial \((X+2)^2\)
\cite[II, Theorem~1.1]{c3-MilneAV2008}.
By faithfulness on the \(3\)-adic Tate module
\cite[I, Theorem~10.15]{c3-MilneAV2008},
\((\pi+[2])^2=0\) in the endomorphism ring.
Any nonzero endomorphism is an isogeny, so \(\pi=[-2]\).
In particular \(E(\bar k)[2^\infty]=0\), since Frobenius
is injective on points. Also \(E(k)=\ker(\pi^2-1)(\bar k)
=E[3](\bar k)\).

At \(P_\infty\), \(F/x^3\) has residue one. Choose the
lift \(P'\) with \(z/x\) of residue one. Then \(w_0/x\)
has residue zero, so \(r_0(P')=O\).
Above \(P_0\) the values of \(z\) are \(1,\alpha,r\).
The respective values of \(w_0\) are \(r,r,0\).
All three images are affine and have exact order three.
The pullback of \([3]:E\to E\) along \(r_0\) therefore
has a rational point above \(P'\) and none above \(P_0\).
It is geometrically connected. Indeed the induced map
\(J_D\to E\) composed with pullback is \([2]\), so it
surjects on Tate modules at three. By the Abel comparison
in Section~\ref{sec:iiib-fifteen}, reduction modulo three
gives the whole translation group on the nine sheets.
The composite has degree \(27\). Over \(D\) the geometric
Galois closure has group inside \(E[3]^3\), by taking the
three conjugates, so its order over the base is odd.
The order-three images also give separation over every
finite extension. The substitutions \(x\mapsto x+1,1/x\)
each add one to the Artin--Schreier right hand side and
lift by \(y\mapsto y+\alpha\). They give every unordered
pair among the three points.

\paragraph{All geometric points on the cubic cover.}
For a pair of conjugate sections on the base, a common
lift of the comparison to \(D\) would give a difference
of two-power order after a finite extension, by
Proposition~\ref{prop-charp-covering}. Hence any maps to
abelian varieties with no geometric two-primary torsion
points other than zero must identify those same lifts.
This is the criterion of
\cite[A.10]{IIIB149Push}, valid with \(p\) in place of
two for covers with geometric Galois closure of order
prime to \(p\). For that generality see the proof of
Proposition~\ref{prop:iiib-lift-images}.

Here use \(r_0\) and \(r_1\) given by
\(w_1=\alpha z+\alpha^{-1}v\). The second is the first
after a deck transformation. Where \(x\) is finite and
\(u\ne0\), the two values recover \(z,v\) because
\(\alpha+\alpha^{-1}=1\). They give \(Y\) and the lift
on the \'etale chart \(z^3=F\).
At \(x=r\), the orders of \(u,z,v\) on the branch over
\(R\) are \(2,2,0\), and on the other branch \(2,0,2\).
The pairs of values are respectively
\[
       (v,\alpha^{-1}v),\quad v\in\mu_3,\qquad
       (z,\alpha z),\quad z\in\mu_3 .
\]
Indeed the nonzero coordinate has cube one and the deck
group permutes its three values. All six pairs are distinct.
At infinity, \(z/x\) has residues \(1,\alpha,r\), and
\(v/x\) the inverse residues, giving
\((O,T),(T,T),(T,O)\), respectively.
Thus the two maps distinguish every geometric point.
The conclusion concerns sections over all finite
extensions. The single degree-\(27\) cover was used for
the specified fibers over \(k\). For the change of
coordinates to the cubic with three split points and the
two possible choices of reflection used there see
p.~\pageref{par:iiib-three-split}.

\paragraph{A geometrically Galois cover of degree \(3^7\).}
\phantomsection\label{par:iiib-prothree}
We compare the elliptic construction
above with that of GPT-6 Astra
\cite[B.85 and B.88, pp.~185--189 and 194--195]{IIIBAOneCont}.
The latter takes the whole Jacobian of \(D\) and gives
a geometrically Galois cover. Both work already in
the geometrically pro-\(3\) quotient.

Write \(C\) for the genus-two base and \(\pi:D\to C\)
for the cubic over \(k=\F_{16}\). Take \(P=P_0,Q=P_1\)
as in that argument, or any two distinct marks among
\(P_0,P_1,P_\infty\). All three fibers split. At \(P_1\)
this follows from \(F=1\) there, and at the other two
points we saw the three lifts explicitly. Choose any
\(P'\) above \(P\). Put \(J=J_D\) and \(H=J(k)[2^\infty]\).
In the calculation beginning on
p.~\pageref{par:iiib-three-split} the zeta numerators
of \(C,D\) are
\[
 L_C=1+14T+81T^2+224T^3+256T^4,\qquad
 L_D=L_C(1-4T)^4 .
\]
Thus \(\#J_C(k)=576=2^6 3^2\) and
\(\#J(k)=46656=2^6 3^6\) by evaluation at one.
For any \(Q'\) over \(Q\), the class
\([Q'-P']\) lies outside \(H\). Indeed \(r_0\) carries
the two points to distinct points of \(E(k)=E[3](\bar k)\),
since its \(x\)-coordinate distinguishes the marks.

Here is the second proof in terms of the relative
class number. Pullback on the two-primary subgroup
is injective since \(\pi_*\pi^*=[3]\).
Equality of the two-primary orders shows that every
member of \(H\) comes from \(C\), so is fixed by a deck
generator \(\delta\). If it fixed \([Q'-P']\), we would
have
\[
                 \delta Q'+P'\ \sim\ Q'+\delta P'.
\]
These effective divisors are disjoint because \(\delta\)
acts freely. We would obtain a degree-two map of \(D\)
to the line. Over \(\bar k\) this map is separable, since
a purely inseparable quadratic extension of \(\bar k(t)\)
equals \(\bar k(t^{1/2})\), of genus zero. The pencil
is unique. Two distinct rational subfields of index two
would generate the function field of \(D\), giving a
birational image of bidegree \((2,2)\) and arithmetic
genus one, whereas \(D\) has genus four.
Hence \(\delta\) acts on the line. It fixes a geometric
point there, and must fix each point above it since
three is prime and the fiber has size at most two.
This contradicts freeness.

As at the start of Section~\ref{sec:iiib-examples} let
\(\lambda:J/H\to J\) be induced by the \(16\)-power
Frobenius minus one. Put
\[
 Z=\{(R,b)\in D\times(J/H):\lambda b=[R-P']\}.
\]
It is geometrically connected by the Abel comparison
\cite[III, Proposition~9.1]{c3-MilneAV2008}.
Over \(D\) this is a finite \'etale cover with constant
group \(J(k)/H\) of order \(3^6\). The image of
\(\lambda\) on rational points is \(H\). Consequently
\((P',0)\) is a rational point over \(P\) and there is
none over \(Q\). The degree over \(C\) is \(3^7\)
and the genus of \(Z\) is \(2188\).

The action \(\delta_*\) on \(J\) preserves \(H\) and
commutes with Frobenius. Write \(\bar\delta\) for the
induced action on \(J/H\) and take a geometric \(b_0\)
with \(\lambda b_0=[\delta P'-P']\). Then
\[
       (R,b)\longmapsto(\delta R,\bar\delta b+b_0)
\]
preserves the defining relation for \(Z\).
Its first three powers, starting with the identity,
followed by all translations in \(\ker\lambda\), give
\(3^7\) distinct geometric automorphisms over \(C\).
This proves geometric Galoisness without requiring
\(b_0\) to be rational.

\paragraph{The map between the two covers.}
Let \(u=(r_0)_*:J\to E\), so that
\(u[R-P']=r_0(R)-r_0(P')\)
\cite[III, Proposition~6.1]{c3-MilneAV2008}.
It kills \(H\), and hence induces \(\bar u:J/H\to E\).
Indeed over \(\bar k\) use the quotient by the finite
translation group \cite[I, Remark~8.11(f)]{c3-MilneAV2008}
and descend by uniqueness. The \(16\)-power Frobenius
of \(E\) is \([4]\). Thus
\[
                 [3]\bar u=u\lambda ,
\]
as one sees by precomposing with \(J\to J/H\).
The map \((R,b)\mapsto(R,\bar u(b))\) consequently
carries \(Z\) to the pullback of \([3]\) by
\(R\mapsto r_0(R)-r_0(P')\). This is the degree-\(27\)
construction with the specified pointing. Translation
of the Abel map leaves the geometric connectedness
argument unchanged. The map is finite and onto since
it is a nonconstant morphism of proper connected smooth
curves. Its degree is \(3^7/27=81\). For the chosen lift
of \(P_\infty\) mapping to \(O\) there is no translation.

A rational point in a fiber is a fixed point of the
section on the geometric fiber. Both covers are seen by
the geometrically pro-\(3\) quotient, the smaller one
also by the calculation with the three conjugate torsors
on p.~\pageref{par:iiib-degree-27}. Conjugacy preserves
the existence of fixed points. This separates the marks
over \(k\) and hence over \(\F_2\) by restriction, and
works for every prime set containing three. The argument
for this single prime concerns the three marks.

\subsection{How large must a lifted difference be?}
\label{sec:iiib-orders}

In the question on pointed covers, Grothendieck begins
a calculation with abelian covers induced by isogenies,
then strikes it out \cite[cote~149, scan~36]{GrothCote149}.
The calculation below is due to GPT-6 Astra
\cite[A.11--A.12, pp.~15--16]{IIIB149Push}.
It gives a necessary condition on one cover at a time.
Even when the order downstairs stays fixed, a match
upstairs can require a difference of very large order.

\paragraph{The function realizing the order.}
Suppose \(P\ne Q\) on a smooth proper connected curve
over an algebraically closed field of characteristic
\(p>0\), and \([Q-P]\) has exact order \(p^a\), \(a>0\).
Every function \(f\) with divisor \(p^a(Q-P)\) gives a
\emph{separable} map to the projective line of degree
\(p^a\). Indeed the degree is that of the pole divisor.
An inseparable map would factor through relative Frobenius
\cite[Tags 0AYZ and 0CD2]{IIIBStacksOrders}.
Over this perfect field that would give \(f=b^p\), so
\(p^{a-1}(Q-P)\) would already be principal.
Equivalently, \(df\ne0\), since the kernel of the
differential on the function field is its subfield of
\(p\)-th powers. Indeed that subfield has index \(p\)
\cite[Tag 0CCY, proof]{IIIBStacksOrders}, and smoothness
gives a nonzero differential.

In genus two, every geometric Jacobian class \(c\) is
a point difference. By Riemann--Roch the class \(K_C+c\)
contains an effective divisor \(Q+R\), and \(K_C-R\)
contains a point \(P\). Thus \(c=[Q-P]\). If the
\(p\)-rank is positive, start with a nonzero geometric
point of order \(p\) on the Jacobian. Successive division
by \(p\) gives points of every order \(p^a\), since
\([p]\) is surjective on geometric points
\cite[I, Theorem~7.2]{c3-MilneAV2008}.
Over \(\overline{\F}_p\) each pair is defined over some
finite field. Here the pair varies with \(a\). In the
pointed problem both members must lift specified points.

\paragraph{Two split fibers.}
Let \(C/\F_q\) now be smooth, proper and geometrically
connected of genus \(g\ge2\), with distinct rational
points \(P,Q\) such that
\[
 [Q-P]\in A=J(\F_q)[p^\infty],\qquad
 J=J_C,\quad |A|=p^v .
\]
Write \(F\) for the \(q\)-power Frobenius on \(J\).
Take for \(N\) the order of its permutation of
\(J(\overline{\F}_q)[p^{v+1}]\).
For every positive \(m\equiv1\bmod N\), set \(k_m=\F_{q^m}\).
Then \(J(k_m)[p^\infty]=A\). Indeed the fixed subgroups
of \(F^m\) and \(F\) agree on the indicated finite group.
Any larger \(p\)-primary subgroup would either be killed
by \(p^{v+1}\) or contain a cyclic subgroup of order
\(p^{v+1}\). Either possibility would give more than
\(p^v\) fixed points there.

Factor \(F^m-1\) through \(J/A\) as in
Section~\ref{sec:iiib-examples}
\cite[proof of Lemma~5.1]{ThetaPoonenMultiples}.
Pull back the resulting isogeny \(J/A\to J\) by
\(R\mapsto[R-P]\). We obtain a geometrically connected
finite \'etale cover \(X_m\to C_{k_m}\)
\cite[III, Proposition~9.1]{c3-MilneAV2008}
with constant abelian deck group \(J(k_m)/A\) of
prime-to-\(p\) order
\[
                  d_m=\#J(k_m)/p^v .
\]
The image of \((J/A)(k_m)\) is precisely \(A\).
Thus the fibers at \(P\) and \(Q\) each contain
\(d_m\) rational points.

Fix any \(P_m\) over \(P\). If a \(Q_m\) over \(Q\)
has \([Q_m-P_m]\) of \(p\)-power order, this lift is
unique by the argument of Proposition~\ref{prop-charp-covering}.
The order \(p^{a_m}\) of the difference satisfies
\[
 p^{a_m}\ \ge\ \frac{2d_m}{q^m+1}
 \ \ge\ \frac{2(q^{m/2}-1)^{2g}}{p^v(q^m+1)} .
\]
Indeed \(X_m\) has genus \(1+d_m(g-1)\), so two
distinct points give a nonzero difference. A function
with divisor \(p^{a_m}(Q_m-P_m)\) can be taken over
\(k_m\). Normalize its leading coefficient to one in a
local parameter over \(k_m\) at \(P_m\). Every Galois
conjugate then has the same divisor and leading
coefficient, hence is the same function.
Counting rational points by its fibers gives
\(2d_m\le\#X_m(k_m)\le p^{a_m}(q^m+1)\).
Finally each of the \(2g\) Frobenius factors in
\(\#J(k_m)\) has absolute value at least \(q^{m/2}-1\)
\cite[II, Theorem~1.1]{c3-MilneAV2008}.

The lower bound tends to infinity along the progression.
Equality of the two section classes would supply a match
on every such cover. The estimate alone places no upper
bound on the orders. The exclusion of equality in
Theorem~\ref{thm-charp-finite} uses the values of a
function away from the two marked points.

\paragraph{Counting the zero and the pole separately.}
\label{par:iiib-two-values}
There is a refinement for any two completely split
fibers. We use GPT-6 Astra
\cite[A.76, pp.~78--79]{IIIBQuartic}. Let \(D\to C\)
be a geometrically connected finite \'etale cover
of smooth proper curves over \(L=\F_q\), of degree
\(m>1\), with \(g(C)\ge2\). Suppose the fibers above
distinct \(P,Q\in C(L)\) split completely. For any
\(P',Q'\) in the respective fibers put \(b=\operatorname{ord}
[Q'-P']\) in \(J_D(L)\). Then
\begin{equation}
 \label{eq:iiib-two-values}
             2m\le\#D(L)\le 2+(q-1)b .
\end{equation}
Indeed, normalize a function with divisor \(b(Q'-P')\)
as above. There is only one point above zero and one
above infinity. Each of the remaining \(q-1\) rational
values accounts for at most \(b\) points. This works
regardless of separability. In the preceding example we
can therefore also use \(2(d_m-1)/(q^m-1)\) as a lower
bound, which improves the first bound when
\(2d_m>q^m+1\).

In particular, suppose the cover is Galois of order
prime to \(p\) with constant group and \(P'\) rational.
A rational lift of \(Q\) would make its whole fiber
rational too. Write \(B\) for the exponent of
\(J_D(L)[p^\infty]\), taking \(B=1\) for the zero group.
If \((q-1)B<2(m-1)\), no such lift can have
\(p\)-primary difference from \(P'\). Thus the one
cover suffices in Proposition~\ref{prop-charp-covering}
for every \(Q\ne P\). Along a tower of such pointed
covers over the same \(L\), with \(m\to\infty\),
it would suffice to have \(B=o(m)\). Both the field
size and the exponent can change on making the deck
group constant. We give next a test which avoids
this extension for scalar multiplication.

\subsection{Integral relations between translates of two points}
\label{sec:iiib-small-relation}

Here we use the special form of a difference of points in
Grothendieck's question \cite[scan~36]{GrothCote149}.
A relation between its translates gives a function of
known degree. Poonen's argument for gonality
\cite[Proposition~2.1, Lemma~2.2 and Corollary~2.3,
pp.~3--4]{Poonen2007} then bounds the genus of the
field generated by all translates of this function.
The resulting curve puts a restriction on the group.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-small-relation}\ignorespaces
Over an algebraically closed field of characteristic
\(p>0\) let \(D\to C\) be a connected finite \'etale
Galois cover of smooth proper connected curves, with
\(g(C)\ge2\). Write \(G\) for its group of order \(m>1\)
prime to \(p\). Let \(P',Q'\) lie over distinct points.
Suppose
\[
  0\ne a=\sum_{g\in G}a_g g\in\Z[G],\quad
  d=\sum_{g\in G}|a_g|,\qquad
  \gcd(d,m)=1,\qquad m>(d-1)^2 .
\]
If \(a[Q'-P']=0\) in \(J_D\), then \(G\) is abelian
and can be generated by at most two elements.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.53 and A.106, pp.~58--59 and 120]{IIIBQuartic}.
We retain the intermediate curve for use in
Proposition~\ref{prop-charp-primitive}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-small-relation:proof}\ignorespaces
Use the left action on points, and \(gf=f\circ g^{-1}\)
on functions. The divisor
\(\sum_g a_g(gQ'-gP')\) is principal. Both orbits are
free and they are disjoint, so its positive and negative
parts each have degree exactly \(d\). In particular it
defines a nonconstant function \(f\) of degree \(d\),
even if the coefficients have both signs.

Let \(Z\) be the smooth proper curve of the field
generated by the \(gf\), and let \(e\) be the degree
of \(v:D\to Z\). Then
\begin{equation}
 \label{eq:iiib-small-subfield}
         e\mid d,\qquad g(Z)\le(d/e-1)^2 .
\end{equation}
For one function the index is \(d\) and the genus is
zero. Suppose that at an intermediate step the index
is \(d/s\) and the genus at most \((s-1)^2\).
Adjoining another translate with relative degree \(b\)
gives index \(d/(bs)\). The new field has degree \(bs\)
over the rational field of that translate. Applying
Castelnuovo--Severi to these two generating subfields
bounds its genus by
\[
 b(s-1)^2+(b-1)(bs-1)
   =(bs-1)^2-bs(b-1)(s-1)\le(bs-1)^2 .
\]
This is Poonen's induction. The constant field is
perfect and we used total degrees throughout.

Since \(g(D)=1+m(g(C)-1)\), we have \(e>1\).
The action descends to \(Z\) since the field is
\(G\)-stable. If an element of prime order in \(G\)
fixed a point on \(Z\), its orbits in the fiber of
\(v\) would all have that prime cardinality. The
multiplicities in the fiber divisor are constant on
each orbit. The prime would divide \(e\), whereas
\(\gcd(e,m)=1\). This excludes every nontrivial
stabilizer, including a nontrivial kernel.

Now \(Z\to Z/G\) is \'etale, so
\(g(Z)-1=m(g(Z/G)-1)\). The bound \(0\le g(Z)<m\)
forces both genera to be one. Choose an origin on
\(Z\). Each element acts by \(z\mapsto t+u(z)\)
for a group automorphism \(u\)
\cite[I, Corollary~3.7]{c3-MilneAV2008}.
If \(u\ne1\), the nonzero endomorphism \(1-u\) of
the elliptic curve is surjective, giving a fixed point.
Thus \(G\) acts by translations. For \(n=\exp G\) it
embeds into \(Z[n]\simeq(\Z/n)^2\) on geometric points
\cite[I, Remark~7.3]{c3-MilneAV2008}, since \(p\nmid n\).
This gives both assertions.
\end{proof}

\begin{corollary}
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-small-rational}\ignorespaces
Let the cover be defined over a finite field \(L\)
of characteristic \(p\), geometrically connected and
geometrically Galois as above. Assume \(G\) is
nonabelian or an abelian group with some Sylow
subgroup needing at least three generators. Choose
\(P'\in D(L)\) over \(P\). Either of the following
conditions excludes a \(p\)-primary difference from
\(P'\) for every \(Q'\in D(L)\) lying over a different
point of \(C\).
\begin{enumerate}
\item The deck group is constant and some \(a\) as
in Proposition~\ref{prop:iiib-small-relation} kills
\(H=J_D(L)[p^\infty]\).
\item With \(B=\exp H\), one has \(m>(B-1)^2\).
\end{enumerate}
\end{corollary}
\sourcecredit{GPT-6 Astra
\cite[A.54, A.104 and A.106, pp.~59, 117--118 and 120]{IIIBQuartic}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-small-rational:proof}\ignorespaces
Any such difference belongs to \(H\), so the first
condition would give a forbidden relation after
extension to the algebraic closure. In the second
case take \(a=B\cdot1\). Its coefficient sum in
absolute value is \(B\), prime to \(m\). It acts on
\(H\) even if the geometric deck transformations
do not. The group and all translates in the geometric
proof are used only after killing the rational class.
\end{proof}

For instance, in characteristic two a geometrically
Galois pointed cover with nonabelian group of order
\(21\) suffices if \(B\le4\), since \(21>9\).
For a constant group, one way to check the first
condition is to take \(B_a=a(J_D)\) and verify
\(B_a(L)[p]=0\). Indeed \(aH\) consists of rational
points of \(p\)-power order there. If \(B_a\) has
geometric \(p\)-rank zero this works after any
extension over which the data are defined. The
hypothesis on \(B_a\) can be stronger than needed.
For \(a=B\cdot1\) the image variety is the entire
Jacobian even when the map kills \(H\).

For an odd nonabelian group of order \(m>9\) we may
try \(a=(1-\delta)(1-\epsilon)\) whenever the four
terms have distinct supports. Here \(d=4\). More
generally several endomorphisms \(a_j\) with images
having no rational \(p\)-torsion suffice if the maps
\(R\mapsto a_j[R-P']\) jointly separate \(P'\)
from the other fiber. A \(p\)-primary difference
would give zero in every component. Compare
Proposition~\ref{prop:iiib-lift-images}, where the
maps go to curves and the torsion test is made
on their Jacobians.

\paragraph{A free orbit that satisfies a short relation.}
\label{par:iiib-abstract-orbit}
The restriction to differences of points is essential
when using Section~\ref{sec:iiib-freenorm}. Here is the
example of GPT-6 Astra
\cite[A.52, p.~58, and accompanying calculation]{IIIBQuartic}.
Let \(\F_8=\F_2[\alpha]\) with \(\alpha^3=\alpha+1\).
The group
\[
 G=\F_8^\times\rtimes\operatorname{Gal}(\F_8/\F_2)
\]
of order \(21\) acts diagonally on \(W=\F_8^2\),
by a field automorphism followed by multiplication
by a scalar. The stabilizer of \(w=(1,\alpha)\) is
trivial. The first coordinate fixes the scalar at
one and the second fixes the field automorphism.
Yet for \(g_u\) denoting multiplication by \(u\),
\[
 (g_1+g_\alpha+g_{\alpha^2}+g_{1+\alpha+\alpha^2})w=0 .
\]
The four distinct nonzero scalars add to zero. Since
\(4\) is prime to \(21\) and \(21>9\), this free
orbit cannot be that of a difference in
Proposition~\ref{prop:iiib-small-relation} in
characteristic two.

Nor does a loss of rank preclude the free orbit.
Regard \(W\oplus\F_8\) as a nine-dimensional
\(\F_2\)-space, with the same action on the third
copy of \(\F_8\). Extend scalars to \(\bar\F_2\)
and use the semilinear map
\[
                 (x,y)\otimes c\longmapsto (x,0)\otimes c^2
                 \qquad(x\in W,\ y\in\F_8).
\]
It commutes with \(G\), fixes \((w,0)\otimes1\)
and has stable rank six. Already
\((u,v)\mapsto(u^p,0)\) on \(\bar\F_p^2\) has
rank one under every positive iterate. For the
distinction between singularity and nilpotence
on a curve see Example~\ref{ex:iiib-fermat-ranks}.

\paragraph{Which representations come from the covers?}
\label{par:iiib-additive}
Conway, McKay and Trojan
\cite[\S1, pp.~2--3, (1)]{IIIBCMT}
realize permutation actions on roots in linear groups
by finding additive multiples. To see the limitation
here, take their \(x^{24}+x+t\) over \(\F_2(t)\).
The congruence \(x^{32}\equiv x^9+tx^8\), raised
to the eighth power with \(x^{72}\) replaced by
\((x+t)^3\), gives
\[
 x^{256}\equiv t^8x^{64}+x^3+tx^2+t^2x+t^3.
\]
Raising once more to the eighth power gives their
identity
\[
 A=x^{2048}+t^{64}x^{512}+t^8x^{16}+t^{16}x^8+x
       \equiv t+t^{24}.
\]
Thus the roots lie in the kernel of \(A^2+(t+t^{24})A\).
This additive polynomial is separable since its
derivative is \(t+t^{24}\). It has degree \(2^{12}\),
so its roots form a space of dimension twelve over
\(\F_2\). The action of the Galois group of the
original polynomial on the span of its roots is
faithful since those roots generate the splitting field.

As observed in \cite[A.55, p.~60]{IIIBQuartic},
both this example and \(x^{12}+x+t\) over \(\F_3(t)\)
give \'etale maps of affine lines. Indeed put
\(u=-t\), so \(u=x^{24}+x\) or \(u=x^{12}+x\),
respectively. Both derivatives are one. On completion
the ramification indices at infinity are \(24\)
and \(12\), respectively. Thus the Galois closures
have wild inertia and order divisible by the
characteristic. The two projective lines in either
map also have genus zero. The faithful root-space
calculation supplies neither a cover as above nor
a point difference in its Jacobian.

\subsection{Exponents on the covers obtained by division}
\label{sec:iiib-division}

For the scalar test the natural place to look for
large groups requiring more than two generators is
the Jacobian of the original curve. Let \(C/k\) be
smooth, proper and geometrically connected of genus
\(g\ge2\) over \(k=\F_q\), of characteristic \(p\),
and let \(P\in C(k)\). Put \(J=J_C\). Fix an odd
prime \(\ell\ne p\). For \(n\ge1\) set
\[
  D_n=\{(R,x)\in C\times J\mid [\ell^n]x=[R-P]\},
  \qquad B_n=\exp J_{D_n}(k)[p^\infty].
\]
Write \(m_n\) for the order of arithmetic Frobenius
on \(J[\ell^n](\bar k)\) and \(L_n=\F_{q^{m_n}}\).

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-division}\ignorespaces
The cover \(D_n\to C\) is geometrically connected,
finite \'etale of degree \(\ell^{2gn}\), and pointed
by \((P,0)\). If \(B_n-1<\ell^{gn}\), no point in
\(D_n(k)\) over another point of \(C\) has \(p\)-primary
difference from \((P,0)\).

The field \(L_n\) makes the deck group constant.
There exists \(t\ge1\) such that
\[
        m_n=m_1\ell^{\max(0,n-t)} .
\]
The groups \(J(L_n)[p^\infty]\) have bounded order.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.107, pp.~120--121]{IIIBQuartic}. The two
Jacobians in these assertions play different roles.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-division:proof}\ignorespaces
Pull back multiplication on \(J\) along the pointed
Abel map. Over \(\bar k\) this map induces an
isomorphism on abelian fundamental groups
\cite[III, Proposition~9.1, pp.~113--114]{c3-MilneAV2008}.
In the prime-to-\(p\) case used here this follows by
identifying characters of order dividing \(\ell^n\)
with \(\ell^n\)-torsion line bundles and using the
isomorphism on the dual Jacobian induced by pullback.
Thus the pullback is geometrically connected with
geometric deck group
\(J[\ell^n](\bar k)\simeq(\Z/\ell^n)^{2g}\)
\cite[I, Theorem~7.2 and Remark~7.3]{c3-MilneAV2008}.
Its \(2g\) generators are necessary already modulo
\(\ell\). Now
\(\ell^{2gn}>(B_n-1)^2\) is exactly the scalar
inequality of Corollary~\ref{cor:iiib-small-rational}
over \(k\).

For the field assertion, write \(F\) for the matrix
of arithmetic Frobenius on \(T_\ell J\).
The matrix \(F^{m_1}-1\) is nonzero, since otherwise
the finite group \(J(L_1)\) would contain all the
geometric \(\ell\)-power torsion. Let \(t\ge1\)
be the minimum valuation of its entries. If
\(F^{m_1}=1+\ell^t U\), some entry of \(U\) is a unit.
In the binomial expansion of the \(\ell\)-th power,
the linear term has minimum valuation \(t+1\).
The terms of degrees \(2,\ldots,\ell-1\) have
valuation at least \(2t+1\), and \(\ell t>t+1\).
Raising to a power prime to \(\ell\) preserves the
minimum valuation of the difference from one.
An exponent giving the identity modulo \(\ell^n\)
must be a multiple of \(m_1\). Iteration proves
the formula, even when \(\ell\mid m_1\).

For the last assertion one may read the order directly
from the point count
\cite[II, Theorem~1.1]{c3-MilneAV2008}.
Let \(\alpha_i\) be the roots of the Frobenius
polynomial of \(J\), taken in a finite extension
of \(\Q_p\), with \(v_p(p)=1\). Then
\[
 v_p(\#J(\F_{q^b}))=\sum_{v_p(\alpha_i)=0}
                         v_p(\alpha_i^b-1).
\]
Indeed the roots are integral and a nonunit makes
no contribution. Equivalently, on the \'etale
\(p\)-power torsion the rational points are the
kernel of \(F_p^b-1\), where \(F_p\) denotes the
action of the same Frobenius on \(T_pJ\).
Indeed multiplication by \(p\) on geometric points
is surjective by \cite[I, Theorem~7.2]{c3-MilneAV2008},
so \(T_pJ/p^r T_pJ=J[p^r](\bar k)\). Compatible
lifts of a basis at \(r=1\) give bases at every
level, by counting the kernels of multiplication
by \(p\). Taking the direct limit gives the torsion
group \(T_pJ\otimes_{\Z_p}(\Q_p/\Z_p)\).
Diagonal reduction over \(\Z_p\) identifies the
order of the kernel on this group
with the \(p\)-part of the determinant, since
the kernel is finite.

For a unit root let \(d_i\) be its order in the
residue field. The summand vanishes unless \(d_i\mid b\).
In the other case put \(b=d_ip^c u\) with \(p\nmid u\).
The factorization of \(X^u-1\) at
\(X=\alpha_i^{d_ip^c}\) gives
\[
        v_p(\alpha_i^b-1)=v_p(\alpha_i^{d_ip^c}-1),
\]
since \(1+X+\cdots+X^{u-1}\) reduces to a unit.
None of the roots is a root of unity, by its complex
absolute value \(\sqrt q\). For \(b=m_n\) one has
\(c=v_p(m_1)\), independent of \(n\), since \(p\ne\ell\).
This gives a finite bound on the sum.
\end{proof}

A bound \(B_n=o(\ell^{gn})\) would therefore suffice
to find a single level separating \(P\) from all other
rational points. One could even bound the exponent
of \(J_{D_n}(L_n)[p^\infty]\) instead, since it is a
multiple of \(B_n\). The bounded groups just computed
belong to \(J\). Pullback followed by norm is
multiplication by \(\ell^{2gn}\), invertible on the
\(p\)-primary groups, so this controls the summand
pulled back from \(J\). The exponent on the kernel of
the norm remains to be bounded for this approach.
The proof of Theorem~\ref{thm-charp-finite} requires
no such estimate.

\subsection{Two free actions on the Fermat curve of degree 39}
\label{sec:iiib-fermat-39}

To distinguish exponent from order, take a curve
on whose Jacobian all \(2^{24}\) rational points
of two-power order are already killed by two. There
are two different quotients on which we can test
for point separation. Enlarging the group makes
the inequality easier. It also introduces a cyclic
intermediate cover on which a different test succeeds.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-fermat-39}\ignorespaces
Put \(q=4096\), \(L_m=\F_{q^m}\), and take a primitive
\(39\)-th root \(\xi\) in \(L_1\). On the curve
\[
  D\colon X^{39}+Y^{39}+Z^{39}=0
\]
let
\[
  s(X:Y:Z)=(X:\xi Y:\xi^{17}Z),\qquad
  \tau(X:Y:Z)=(Y:Z:X).
\]
The groups \(G=\langle s^3,\tau\rangle\) and
\(G'=\langle s,\tau\rangle\) are constant nonabelian
groups of orders \(39\) and \(117\), acting freely.
The curves
\[
          D \longrightarrow C_{19}=D/G
            \longrightarrow C_7=D/G'
\]
have genera \(703,19,7\), respectively.
Put \(e_m=1\) for \(m\) odd and \(e_m=2+v_2(m)\)
for \(m\) even. Then
\[
\begin{aligned}
 J_D(L_m)[2^\infty]&\simeq(\Z/2^{e_m})^{24},\\
 J_{C_i}(L_m)[2^\infty]&\simeq(\Z/2^{e_m})^{4}
                      &&(i=19,7).
\end{aligned}
\]
For either quotient the relative class number of
\(D/C_i\) thus has valuation \(20e_m\) at two.
After splitting the fiber of a prescribed point by
an extension of odd degree, the scalar inequality in
Corollary~\ref{cor:iiib-small-rational} holds for
\(D/C_{19}\) exactly when \(m\) is odd, and for
\(D/C_7\) exactly when \(4\nmid m\).

The cyclic cover \(C_{19}\to C_7\) has relative
class number \((1-(-64)^m)^{24}\) over \(L_m\).
On both quotients the prime-to-two sections of
distinct rational points are geometrically
nonconjugate over every \(L_m\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.39--A.40, pp.~37--41, including the comparison
on pp.~39--40]{IIIBQuartic}. For the character
calculation see Katz \cite[pp.~169--172, 180--183
and 185--186]{IIIBKatzJacobi}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-fermat-39:proof}\ignorespaces
Projectively, \(\tau s\tau^{-1}=s^{16}\), where
\(16^3\equiv1\bmod39\). The group \(G'\) is the
semidirect product of \(\langle s\rangle\) by
\(\langle\tau\rangle\). Reduction of the exponent
of \(s\) modulo three is a homomorphism since
\(16\equiv1\bmod3\). Its kernel \(G\) is the
semidirect product of the group of order thirteen
by the cycle, acting by cubing. Indeed with
\(\zeta=\xi^3\), \(s^6\) is represented by
\(\operatorname{diag}(\zeta,\zeta^3,\zeta^9)\).

The diagonal exponents \(0,1,17\) have pairwise
differences prime to \(39\), so any nonidentity
diagonal element fixes only the coordinate vertices.
For \(s^j\tau^k\), \(k=1,2\), the displayed matrices
give cube \(\xi^{18j}I\). Each eigenvalue \(\lambda\)
satisfies \(\lambda^{39}=\xi^{234j}=1\).
An eigenvector has all coordinates nonzero and
their ratios are products of powers of \(\xi\) and
\(\lambda\). Their \(39\)-th powers are therefore
equal and have nonzero sum in characteristic two.
This proves freeness. The plane curve is smooth,
of genus \(38\cdot37/2\), and the other genera follow
by dividing \(703-1\) by the two group orders.

\smallskip
\noindent\emph{The sign and the character lines.}
Write \(A=\mu_{39}^2\) for the group multiplying
the first two coordinates. Identify \(\xi\) with
a primitive root \(\eta\) in a characteristic-zero
coefficient field for \'etale cohomology at a prime
different from two. Let \(\chi(x)\) denote the image
of \(x^{105}\), where \(105=(q-1)/39\). For
nonzero \(a,b,c\) modulo \(39\) with \(a+b+c=0\),
the character of \(A\) with exponents \(a,b\) occurs
on a single line of \(H^1(D_{\overline L_1})\).
The \(q\)-power Frobenius endomorphism acts by pullback
there as
\[
      \alpha_{a,b}=-\sum_{x\in L_1\setminus\{0,1\}}
                          \chi(x)^a\chi(1-x)^b .
\]
This is Katz's Jacobi sum formula
\cite[Lemma~2.3 and Corollary~2.4, p.~181]{IIIBKatzJacobi}.
To see the sign, average the fixed point counts for
\(gF\), \(g=(u,v)\in A\), against the inverse
character, as in \cite[pp.~169--172]{IIIBKatzJacobi}.
Here \(F\) raises coordinates to the \(q\)-th power,
so the fixed points are simple. A point on a coordinate
axis contributes zero after averaging over its
stabilizer, since \(a,b,a+b\) are nonzero.
Elsewhere set \(Z=1\) and \(x=X^{39}\).
At a fixed point \(x\in L_1\),
\(Y^{39}=1-x\), \(u^{-1}=x^{105}\) and
\(v^{-1}=(1-x)^{105}\). Each such \(x\ne0,1\)
gives \(39^2\) choices of the roots, cancelling the
averaging denominator. Only \(H^1\) contributes to
this character in the alternating trace, with a minus
sign. The sums are nonzero by the norm calculation
below. The \(38\cdot37=1406\) characters already
account for \(2g(D)\), proving the dimension assertion.

\smallskip
\noindent\emph{The finite calculation.}
Complex conjugation changes \((a,b)\) to \((-a,-b)\).
The substitution \(x\mapsto x^2\) fixes each sum under
\(\eta\mapsto\eta^2\). The powers of two modulo \(39\)
form a group of order twelve missing \(-1\), hence of
index two. Thus \(t=\alpha+\bar\alpha\) is rational.
The table counts characters, so a rational scalar
\(\alpha\) appears with \(t=2\alpha\).
\[
\begin{array}{r|r|r}
 39/\gcd(39,a,b)&t&\text{number}\\ \hline
 3&128&2\\
 13&-128&132\\
 39&-128&360\\
 39&-80&216\\
 39&-28&72\\
 39&28&432\\
 39&80&144\\
 39&115&48
\end{array}
\]

Here are integer operations reproducing the table
and both quotient calculations. Work modulo
\(T^{12}+T^3+1\) over \(\F_2\). For \(w=T+1\),
reduction gives \(w^{4095}=1\) and
\(w^{4095/r}\ne1\) for \(r=3,5,7,13\).
This gives \(4095\) distinct units in a ring of
size \(4096\), verifying the field and the generator.
Take \(\xi=w^{105}\).
\begin{enumerate}
\item Start \(H_{ij}=0\) for \(0\le i,j<39\).
For \(x=w^k\), \(1\le k\le4094\), increase by one
the entry at \(i=k\bmod39\) and the unique \(j\)
with \((1-x)^{105}=\xi^j\).
\item For each \(1\le a,b\le38\) with \(39\nmid a+b\),
start with \(z_0,\ldots,z_{38}=0\). For every \(i,j\)
subtract \(H_{ij}\) from \(z_d\), where
\(d=ai+bj\bmod39\). Thus \(\alpha=\sum_d z_d\eta^d\).
Compute
\[
  12t=\sum_d z_d
 \bigl(1-3[3\mid d]-13[13\mid d]+39[39\mid d]\bigr).
\]
Indeed the parenthesis sums \(\eta^{rd}\) over units
\(r\bmod39\) by inclusion and exclusion, and each
of \(\alpha,\bar\alpha\) occurs twelve times.
\item As a norm check form \(n_j=\sum_i z_i z_{i-j}\)
with cyclic indices. In every case
\(\sum_j n_j\eta^j=4096\). To check this with
integers, add \(n_j\) to position
\((j\bmod3,j\bmod13)\) of a zero matrix \(M\).
For \(0\le i<2,\ 0\le k<12\), the entries
\[
       M_{ik}-M_{i,12}-M_{2,k}+M_{2,12}
\]
are zero except for \(4096\) at \((0,0)\).
This is reduction in the product basis after writing
\(\eta\) as a product of primitive roots of orders
three and thirteen.
\end{enumerate}
For a sign check put \(N(x)=\#\{u\in L_1:u^{39}=x\}\).
Counting the \(39\) points at infinity gives
\[
  39+\sum_{x\in L_1}N(x)N(1-x)=30537
        =q+1-(-26440),
\]
where \(-26440\) is half the sum of the traces in
the table, counted with their multiplicities.

\smallskip
\noindent\emph{The two quotients.}
Pullback identifies the cohomology downstairs with
the invariants, since the norm followed by pullback
is the group sum and the reverse composite is
multiplication by the degree. To reproduce the invariant
counts, impose the indicated diagonal test on the
triples in the calculation. Count just the
lexicographically least cyclic rotation in each orbit.
\[
\begin{array}{c|c|r|rrr}
 &\text{test}&\text{triples}& t=128&t=-128&t=115\\ \hline
 G&a+3b+9c=0\bmod13&110&2&28&8\\
 G'&b+17c=0\bmod39&38&2&4&8
\end{array}
\]
These tests evaluate the character on \(s^6\) and
\(s\), respectively. A cycle of length three gives
one invariant line since \(\tau^3=1\), with a common
Frobenius scalar since \(\tau\) commutes with \(F\).
The fixed triples are \((13,13,13)\) and \((26,26,26)\).
Both lines come by pullback from the Fermat cubic
by raising coordinates to the thirteenth power.
On that cubic the cycle acts without fixed points
by the same eigenvector test. It is a translation,
since for any nonidentity group automorphism \(u\)
of an elliptic curve, \(1-u\) is surjective, so a
translate of \(u\) has a fixed point. Hence the cycle
acts trivially on the two lines, as translations act
trivially on degree-zero divisor classes.

Write \(P_B(U)=\det(1-UF\mid H^1(B_{\overline L_1}))\)
for a curve \(B\), and \(R_t=1-tU+4096U^2\).
Pairing conjugates gives
\[
\begin{aligned}
 P_D&=(1-64U)^2(1+64U)^{492}
 R_{-80}^{108} R_{-28}^{36}\\
 &\qquad{}\cdot R_{28}^{216} R_{80}^{72} R_{115}^{24},\\
 P_{C_{19}}&=(1-64U)^2(1+64U)^{28} R_{115}^4,\\
 P_{C_7}&=(1-64U)^2(1+64U)^4 R_{115}^4 .
\end{aligned}
\]
The ratio for the cyclic intermediate cover is
\((1+64U)^{24}\). Over \(L_m\) its contribution
to the class number is \((1-(-64)^m)^{24}\),
by the Frobenius point count
\cite[II, Theorem~1.1]{c3-MilneAV2008}.
The base of this power is odd for every \(m\).

\smallskip
\noindent\emph{The integral exponent.}
An order calculation alone would leave the invariant
factors undetermined. The character lines above show
that the square-free polynomial
\[
  (X-64)(X+64)\!
  \prod_{t\in\{-80,-28,28,80,115\}}(X^2-tX+4096)
\]
kills \(F\) on the first cohomology of \(D\) and its
two quotients. It therefore kills Frobenius as an
endomorphism of each Jacobian. Indeed the Abel map
identifies this cohomology with that of the Jacobian,
dual to the rational Tate module at the auxiliary
prime. We may choose the rational point \((1:1:0)\)
and its images as origins for the Abel maps.
Faithfulness follows because an endomorphism killing
all torsion of order a power of the auxiliary prime
is divisible by every power of that prime in the
finitely generated endomorphism group. See Katz
\cite[Lemma~4.1, (4.1.3) and Proposition~4.2,
pp.~184--186]{IIIBKatzJacobi}.

Use this identity now on the \'etale \(2\)-adic Tate
module. Frobenius acts bijectively on geometric
points, hence all eigenvalues there are units.
There is just one possible unit \(\beta\), the
odd root of \(X^2-115X+4096\) in \(\Z_2\). Indeed
all the other quadratics reduce to \(X^2\), and
the two simple roots modulo two of the last quadratic
lift to \(\beta,\gamma\) with \(v_2(\gamma)=12\).
Since the annihilating polynomial is square-free,
\(F=\beta\,\mathrm{id}\) after tensoring with \(\Q_2\).
The lattice is free, so this equality holds on the
lattice itself.

We have \(\beta=115-\gamma\), whence
\(v_2(\beta-1)=1\) and \(v_2(\beta+1)=2\).
Squaring once gives valuation three for
\(\beta^2-1\). Each further squaring raises the
valuation by one, and odd powers leave it unchanged.
Thus \(v_2(\beta^m-1)=e_m\). By the kernel calculation
in the proof of Proposition~\ref{prop:iiib-division},
the rational \(2\)-primary group is a product of
copies of \(\Z/2^{e_m}\), one per generator of the
Tate lattice. At \(m=1\), only \(R_{115}(1)=3982\)
is even among the displayed factors, and it has
valuation one. Evaluating the three numerators at
one therefore gives the respective ranks \(24,4,4\).

\smallskip
\noindent\emph{Separating points.}
The fiber of a rational point is a torsor under a
constant group. The order of a Frobenius element on
that fiber belongs to \(\{1,3,13\}\) for \(G\) and
to \(\{1,3,13,39\}\) for \(G'\).
It suffices to extend by this order, an odd integer
which leaves \(e_m\) unchanged. The bounds
\((2^{e_m}-1)^2\) for \(m\) odd, twice odd and
divisible by four are \(1,49\) and at least \(225\),
respectively. Comparison with \(39\) and \(117\)
proves the assertions about the scalar test.
The intermediate cyclic cover requires at most a
cubic extension to split a prescribed point and
retains its odd relative class number.

For a separate argument valid for every \(m\), raise
the coordinates on \(D\) to powers \(13\) and \(3\).
The resulting Fermat curves of degrees \(3\) and
\(13\) have geometric two-rank zero. Indeed pullback
embeds their first cohomology into the lines of
conductor \(3\) and \(13\), respectively, by invariance
under the kernels of the power maps on \(A\).
The dimensions are \(2\) and \(132\), so the table
accounts for both spaces. All their Frobenius
scalars are \(64\) or \(-64\). Thus every finite
extension gives an odd class number.

A difference of points on \(D\) of two-power order
therefore maps to zero on both Jacobians. Both target
curves have positive genus, so equality of degree-one
divisor classes gives equality of the image points.
In a common nonzero coordinate chart, equality of
the third and thirteenth powers of each coordinate
forces equality of the coordinates themselves.
Thus the two points on \(D\) coincide. On either
quotient, conjugate sections would give just such a
pair of lifts after splitting the first point, by
Proposition~\ref{prop-charp-covering}. This proves
the asserted separation. Compare the simultaneous
use of maps in Proposition~\ref{prop:iiib-lift-images}.
\end{proof}

\section{What one cyclic cover can detect}
\label{sec-charp-cyclic}
In the pointed-cover criterion, equality of sections gives a $p$-primary difference on every admissible cover. For a single cyclic cover there is a useful obstruction to such a difference, independent of the selection of further covers.

\begin{proposition}[A primitive Jacobian factor on one pointed cover]\leavevmode\clubpenalty=10000\relax\label{prop-charp-primitive}\ignorespaces
Let $D\to C$ be a geometrically connected finite étale cover of smooth proper curves over a finite field $L$ of characteristic $p$. Assume $g(C)=g\ge2$ and that the geometric deck group is cyclic of odd order $n>1$, prime to $p$, acting transitively on each geometric fiber. Choose a geometric generator $\sigma$. If $e_n$ denotes the idempotent of $\Q[\langle\sigma\rangle]$ for the faithful characters, set
\[
      P_n=\operatorname{im}(ne_n:J_D\longrightarrow J_D),\qquad
      M=\exp P_n(L)[p^\infty],\qquad c=2^{\omega(n)},
\]
where $\omega(n)$ counts the distinct primes dividing $n$ and the exponent of the trivial group is one. The abelian subvariety $P_n$ is defined over $L$. Suppose $n>(cM-1)^2$. If $P',Q'\in D(L)$ lie above distinct $P,Q\in C(L)$ and $[Q'-P']$ is $p$-primary, then $C_{\bar L}$ has a separable map to a genus-one curve of degree $e>1$, with $e\mid M$ and $e\le g-1$, totally ramified at $P$ and $Q$. Moreover $D_{\bar L}\to C_{\bar L}$ is the pullback of an étale isogeny of degree $n$ under this map, after choosing origins.
\end{proposition} \sourcecredit{The inputs are \citet[Corollary~2.3]{Poonen2007}; \citet[Tag~0C1F]{Stacks}.} Thus when $M=1$ even the single-cover $p$-primary coincidence is impossible in every genus. This includes primitive factors of geometric $p$-rank zero. When $2\le g\le p$ the numerical bound alone excludes the coincidence. A deck group that becomes constant only after extension of $L$ is allowed. Rational torsion is measured over the original field.

\begin{proof}
Write $G=\langle\sigma\rangle$. The coefficient of $\sigma^j$ in $ne_n$ is the sum of the $(-j)$th powers of the primitive $n$th roots of unity. It is an algebraic integer fixed by every automorphism of the cyclotomic field, hence an integer. It depends only on $\gcd(j,n)$, so conjugation on the deck group by arithmetic Galois fixes $ne_n$ and its image. Put $A=\prod_{\ell\mid n}(1-\sigma^{n/\ell})$. Evaluation on complex characters gives $Ane_n=nA$: precisely the faithful characters can have nonzero $A$-value. For $\delta=[Q'-P']$ of $p$-power order we have $Mne_n\delta=0$. Applying $A$ and cancelling $n$, which is prime to $p$, shows that $m=\operatorname{ord}(A\delta)$ divides $M$.

The expansion of $A$ contains $c$ distinct group elements with coefficients $\pm1$, since the elements $\sigma^{n/\ell}$ belong to distinct Sylow factors. The two free deck orbits are disjoint. There is a function $u$ on $D_{\bar L}$ with divisor $mA(Q'-P')$. It has degree $d=cm$. For $m=1$ its poles are simple. Otherwise a $p$th power would make $(m/p)A(Q'-P')$ principal. Thus $u$ is separable. Let $Z$ be the smooth projective curve with field generated by the deck translates of $u$, and set $e=[\bar L(D):\bar L(Z)]$. The controlled-subfield lemma of \citet[Corollary~2.3]{Poonen2007}, as in \eqref{eq:iiib-small-subfield}, gives $e\mid d$ and $g(Z)\le(d/e-1)^2$. Its inputs are a perfect constant field and functions of the same degree $d$. Since $g(D)=n(g-1)+1$ and $n>(cM-1)^2$, we have $e>1$. Also $\gcd(e,n)=1$ and $D\to Z$ is separable.

The action of $G$ on $Z$ is faithful since the order of its kernel divides $e$. It is free. An element of prime order $\ell$ fixing a point of $Z$ would act freely on the points of the fiber in $D$ with equal multiplicities along each orbit, forcing $\ell\mid e$. Put $E=Z/G$. Riemann--Hurwitz for this étale quotient gives $g(Z)-1=n(g(E)-1)$. Since $0\le g(Z)<n$ and $n>1$, both genera are one.

The morphism $v:D\to Z$ is injective on each of the two deck orbits. Suppose their images coincide, and write $v(P')=\sigma^j v(Q')$. Write $u=h\circ v$, denote the ramification indices at $Q',P'$ by $b,a$, and set $H=\sum_i\operatorname{ord}_{\sigma^i v(Q')}(h)\,\sigma^i$ in $\Z[G]$. On the orbits of $Q'$ and $P'$ the divisor identity reads $mA=bH$ and $-mA=a\sigma^{-j}H$. Consequently $bA=-a\sigma^{-j}A$. Iterating the equality through the odd order $t$ of $\sigma^j$ gives $(a^t+b^t)A=0$ in the torsion-free group ring, which is impossible.

The image orbits are therefore disjoint. At each point in the support of the divisor of $u$, the whole fiber of $v$ belongs to that support, since it lies over a zero or pole of $h$. It is a singleton by disjointness and injectivity on each orbit. In particular $v$ is totally ramified at $P'$ and $Q'$, where the coefficients are $\pm m$. Thus $e\mid m$. Since $e>1$ is a power of $p$, at each of the $2n$ translates of these two points the different exponent is at least $e$: the derivative of a local parameter of order $e$ has order at least $e$ in characteristic $p$. This is the wild case of the local different formula \citep[Tag~0C1F]{Stacks}. Riemann--Hurwitz for $v$ gives $2ne\le2g(D)-2=2n(g-1)$. Finally the field of $D$ is the compositum of the fields of $Z$ and $C$, because the subgroup of $G$ fixing the former is trivial. The degrees show that $C\times_E Z$ is connected, hence the pullback is $D$. The étale map $Z\to E$ preserves the two ramification indices under base change. This proves the assertions. For the stated application when $M=1$, the numerical hypothesis is automatic: for $s=\omega(n)=1,2$ use $n\ge3,15$ respectively, and for $s\ge3$ use $n\ge3\cdot5^{s-1}>4^s$.
\end{proof}

\section{Finitely generated fields}
\label{sec-charp-extensions}
\begin{proof}[Proof of Theorem~\ref{thm-charp-fg}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-charp-fg:proof}\ignorespaces
Let $K$ be finitely generated over $\F_p$. Injectivity for a set of primes implies injectivity for every larger set, so we may assume $p\notin\Sigma$. Suppose
that two distinct points $P,Q\in X(K)$ have geometrically
conjugate sections. A finite extension of $K$ preserves this: its purely inseparable part induces
universal homeomorphisms and equivalences on finite étale
covers, and identifies the absolute Galois groups; its separable part
restricts both sections along the same Galois homomorphism; distinct points remain
distinct, and the enlarged field is still finitely generated.

\emph{Proper curves of genus at least two.} Spread the smooth proper curve,
the two sections, and its constant genus over a smooth connected
finite-type scheme $S/\F_q$ with function field $K$, shrinking
$S$ so that the sections are disjoint. Choose a closed point $s$, let
$R=\widehat{\mathcal O_{S,s}}$ and $L=\operatorname{Frac}(R)$.
The complete regular local ring $R$ is a normal domain with residue
field $k(s)$. Proper geometric base change
\citep[Expos\'e~X, Corollaire~1.8]{SGA1} identifies
$\Delta_{X_L}^{\Sigma}$ with $\Delta_X^{\Sigma}$ and hence gives
\[
 \Pi_{X_L}^{\Sigma}\simeq
           \Pi_X^{\Sigma}\times_{G_K}G_L.
\]
Thus the proposed geometric conjugacy pulls back to $L$, although
$L/K$ need not be algebraic. By
\citet[Expos\'e~X, Th\'eor\`eme~2.1, Corollaire~2.2, and the
construction of Corollaire~2.4]{SGA1},
the fundamental group of the proper model over $R$ is the
fundamental group of its special fiber. Restriction from the generic
fiber therefore gives a map of arithmetic extensions over
$G_L\to\pi_1(\operatorname{Spec}R)=G_{k(s)}$; its geometric
pro-$\Sigma$ map is the specialization isomorphism of
\citet[Expos\'e~X, Th\'eor\`eme~3.8 and Corollaire~3.9]{SGA1},
because $p\notin\Sigma$. The arithmetic map is surjective: every
connected finite étale cover of the normal domain $R$ has
connected generic fiber. Functoriality for the two model sections
carries their generic point sections to those of $P_s,Q_s$ after
this surjection. A single geometric conjugator therefore conjugates
their values on all of $G_{k(s)}$. Since $P_s\ne Q_s$ and $\Sigma$
is cofinite, this contradicts Theorem~\ref{thm-charp-finite}.

\emph{Affine curves.} Choose a prime $r\in\Sigma$ with $r\geq5$. We claim that $X_{\bar K}$ has a connected finite étale Galois cover whose group is an $r$-group and whose compactification has genus at least two. If the compactification of $X_{\bar K}$ has genus zero, choose three of the
missing points and the cover of $\mathbf P^1$ by the Fermat curve of degree $r$, of genus $(r-1)(r-2)/2\geq6$, branched at these three points. If it has genus one, choose one of the missing points, $o$, and a surjection of the fundamental group of $\bar X_{\bar K}-o$ onto the Heisenberg group of order $r^3$, for which inertia at $o$ maps onto the
center \citep[Expos\'e~XIII, Corollaire~2.12]{SGA1}; the genus of the cover is $1+r^2(r-1)/2$. If the genus is at least two, take the trivial cover. Let $m$ be the degree of the cover, and let $N\subset\Delta_X^\Sigma$ be the intersection of all open subgroups of index at most $m$; it is open and characteristic, because $\Delta_X^\Sigma$ is topologically
finitely generated.

Choose a section subgroup $s_P(G_K)\subset\Pi_X^\Sigma$ of $P$. Since the sections are geometrically conjugate, $s_P(G_K)$ is also a section subgroup of $Q$. The open subgroup $Ns_P(G_K)$ defines a finite étale cover $X'\to X$ that is geometrically connected over $K$, with rational points $P',Q'$ above $P,Q$ whose sections have the same image
$s_P(G_K)\subset\Pi_{X'}^\Sigma=Ns_P(G_K)$. Here $N$ is the maximal pro-$\Sigma$ quotient of $\pi_1(X'_{\bar K})$, because finite $\Sigma$-groups are closed under extensions. After a finite extension of $K$ the curve $X'$ has a smooth compactification $\bar X'$; its genus is at least two, since $X'_{\bar K}$ dominates the cover chosen above. The sections of $P'\ne Q'$ in $\Pi_{\bar X'}^\Sigma$ are geometrically conjugate, which contradicts the proper case.
\end{proof}

\paragraph{Specializing the punctured curve itself.}
\phantomsection\label{par:iiib-pairs}
One can keep both the genus and the number of punctures
throughout the specialization. Fix a nonempty set
\(\Sigma\) of primes away from \(p\). For any one hyperbolic
type \((g,d)\), injectivity over all fields finitely generated
over \(\F_p\) is equivalent to injectivity over all finite
fields of characteristic \(p\), for curves of that type.
This is the argument of GPT-6 Astra
\cite[B9, pp.~15--16]{M149Flagged}
\cite[A.8, pp.~10--11]{IIIB149Push} for the full set \(p'\)
of primes away from \(p\), followed by passage to the indicated
geometric quotient. In particular the reduction itself needs
no cofiniteness. The proper argument in
\cite[Theorem~D, p.~20]{AICharp2026} uses a henselization.
The proof above uses completion and then changes the curve
in the affine case.

Suppose two distinct \(K\)-points of \(U\) have conjugate
sections in \(\Pi_U^\Sigma\). If necessary make a finite
extension as above to descend the smooth compactification
and its reduced geometric boundary from \(\bar K\). They
and the open immersion are defined over some such extension
by finite presentation. Spread out over a smooth integral
scheme \(S\) of finite type over a finite field, with this
new function field, again denoted by \(K\). Shrink \(S\)
so that the compactification is smooth proper with
geometrically connected fibers of genus \(g\), the boundary
is finite \'etale of degree \(d\), and the points extend to
disjoint sections \(P,Q\) of the complement \(\mathcal U\).
For a closed point \(s\) let
\[
 R=\mathcal O_{S,s}^{\mathrm h},\qquad
 L=\operatorname{Frac}(R),\qquad k=\kappa(s).
\]
The henselian comparison
\cite[Tag~\href{https://stacks.math.columbia.edu/tag/09ZS}{09ZS}]{M149StacksHenselian}
identifies \(\pi_1(R)\) with \(G_k\).
The map \(r:G_L\to G_k\) is onto. A connected finite
\'etale cover of the regular local domain \(R\) is normal
and connected, hence integral, and stays connected over \(L\).

Choose base points along \(P\). Put
\(B=\ker(\pi_1(\mathcal U_R)\to G_k)\) and form
\[
 E_R=\pi_1(\mathcal U_R)/\ker(B\to B^{p'}).
\]
By \cite[Expos\'e~XIII, 4.0, Proposition~4.3,
Examples~4.4 and 4.5.3]{SGA1}, the geometric
prime-to-\(p\) group of either fiber maps isomorphically to
\(B^{p'}\). Indeed the boundary is a relative normal crossings
divisor, the complement is smooth with section \(P\), and
all residue characteristics are \(p\). Formula (4.3.1)
identifies the kernel, and 4.5.3 identifies its pullback
under connected base change. Consequently the fiber maps give
\[
 j_s:\Pi_{U_s}^{p'}\xrightarrow{\sim} E_R,\qquad
 j_L:\Pi_{U_L}^{p'}\longrightarrow E_R.
\]
The first map is an isomorphism also on the quotient \(G_k\).
Thus \(\operatorname{sp}=j_s^{-1}j_L\) induces \(r\) on
the arithmetic groups. Comparing kernels and quotients gives
\[
 \Pi_{U_L}^{p'}\xrightarrow[\ (\operatorname{sp},\pr)\ ]{\sim}
       \Pi_{U_s}^{p'}\times_{G_k}G_L,\qquad
 \Pi_{U_L}^{p'}\simeq\Pi_U^{p'}\times_{G_K}G_L .
\]
For the second comparison apply the same base change statement
to the pointed pair over \(K\). Both comparisons descend
to \(\Sigma\) by quotienting each geometric kernel by
the characteristic kernel of its maximal pro-\(\Sigma\)
quotient. The arithmetic groups stay whole.

Use a geometric path to \(Q_L\) and its specialized path to
\(Q_s\). Functoriality for the two model sections gives
\[
 \operatorname{sp}\,s_{P_L}=s_{P_s}r,\qquad
 \operatorname{sp}\,s_{Q_L}=s_{Q_s}r.
\]
Changing the paths only changes representatives by geometric
conjugation. By the second comparison one geometric element
\(\delta\) conjugates the sections over \(L\). Hence
\(\operatorname{sp}(\delta)\) conjugates them over all of
\(G_k\), by surjectivity of \(r\). The points on the special
fiber are still distinct. This proves the reduction, since
finite fields themselves are finitely generated over \(\F_p\).
For the comparison when a point approaches a puncture see
Section~\ref{subsec:m149-contact}.

\paragraph{Two cyclic constructions of the auxiliary covers.}
The preceding affine reduction also admits the following direct
constructions over $\bar K$, with the same prime $r\geq5$.
In genus zero, send three missing points to $0,1,\infty$ and use
$z^r=x(x-1)$. This connected cyclic degree-$r$ cover is totally
ramified at precisely these three points, since their valuations
are $1,1,-2$, all prime to $r$. Riemann--Hurwitz gives
$2g-2=-2r+3(r-1)=r-3$, hence $g=(r-1)/2\geq2$.
It is therefore an $r$-group cover that is étale over the
given affine curve.

In genus one, choose a missing point as origin and pull back by
the étale isogeny $[r]$. There are $r^2$ points above that
boundary point; choose two distinct ones $a,b$. Divisibility of
the geometric Jacobian \citep[Proposition~14.1]{Milne2013}
gives a degree-zero divisor $E$ with $r[E]=[a-b]$ and a function
$f$ with $\operatorname{div}(f)=a-b-rE$. The cyclic cover
$z^r=f$ is connected and ramified only at $a,b$, with index $r$
at each: the two valuations are $1,-1$ modulo $r$, whereas all
other valuations are divisible by $r$. Its compactification has
$2g-2=2(r-1)$, so $g=r$. The composite with $[r]$ is étale
over the original affine curve. Its geometric Galois closure has
an $r$-group as group. Indeed, over the first cover its kernel
embeds in the product of the cyclic groups of the finitely many
conjugate covers, and its quotient is
$(\mathbf Z/r\mathbf Z)^2$. That closure dominates the genus-$r$
compactification and supplies the same auxiliary cover needed
above. This verifies the group of the Galois closure, not just
the degree of the initial composite. The characteristic-subgroup
and point-lifting argument in the proof is then unchanged.

\section{Separating maps and elementary fibrations}
\label{sec-charp-towers}
The extension to a surface depends on how its fiber groups survive in the maximal geometric quotient. For a geometrically connected variety $Y/K$ let $\Pi_Y^\Sigma$ be defined just as for a curve.

\begin{corollary}[Separating maps]\leavevmode\clubpenalty=10000\relax\label{cor-charp-separating-maps}\ignorespaces
Suppose $K$ is finitely generated over $\F_p$, and $\Sigma$ is cofinite. Let $Y/K$ admit a collection of $K$-morphisms to hyperbolic curves which separates the elements of $Y(K)$. The sections of distinct elements of $Y(K)$ in $\Pi_Y^\Sigma$ are geometrically nonconjugate. In particular the conclusion applies to a locally closed subvariety of a product of hyperbolic curves.
\end{corollary}
\begin{proof}
For $P\ne Q$ choose one morphism $f:Y\to C$ for which $f(P)\ne f(Q)$. The induced map $\Pi_Y^\Sigma\to\Pi_C^\Sigma$ carries the sections to those of the image points over the identity of $G_K$. A conjugacy would contradict Theorem~\ref{thm-charp-fg}.
\end{proof}

The product condition is part of the definition of strongly hyperbolic Artin neighborhoods in \citet[Definition~6.1]{SchmidtStix}. The following example compares it with an elementary fibration: a smooth relative curve obtained by removing a finite étale surjective divisor from a smooth proper relative curve with geometrically connected fibers.

\begin{proposition}[A fiber invisible to odd quotients]\leavevmode\clubpenalty=10000\relax\label{prop-charp-tower}\ignorespaces
Over $k=\F_2$ there is a smooth proper family of genus-two curves over a hyperbolic affine curve, and the complement of one section in that family is an affine tower of two elementary fibrations. In both surfaces the geometric fundamental group of each fiber has trivial image in the maximal prime-to-two geometric quotient of the surface. Each surface has two distinct $k$-points with the same section class.
\end{proposition} \sourcecredit{The inputs are \citet[Expos\'e X, Corollaire~1.7 and Expos\'e XIII, Proposition~4.6]{SGA1}.} \begin{proof} Let $B=\mathbf A^1_k-\{t^2+t+1=0\}$ and $B'\to B$ be the double cover $z^2+z=t$ with involution $\tau:z\mapsto z+1$. The sole pole at infinity has odd order, so this Artin--Schreier cover is geometrically connected. On $B$ it is finite étale. Let $F$ be the smooth projective curve
\[
                        y^2+y=x+1/x+1/(x+1).
\]
Its three simple poles $0,1,\infty$ give three $k$-rational fixed points $q_0,q_1,q_\infty$ of $\iota:y\mapsto y+1$. Each simple pole has different exponent two: in the completed local extension $v(y)=-1$, and the uniformizer $1/y$ satisfies $v(1/(y+1)-1/y)=2$. Riemann--Hurwitz gives $2g(F)-2=-4+6=2$. Form
\[
                  X=(F\times B')/\langle(\iota,\tau)\rangle .
\]
This is finite étale descent of the proper smooth family $F\times B'\to B'$. Remove the section given by $q_\infty$ to obtain $X^\circ$; the latter is affine, since it is a finite-group quotient of the affine product $(F-q_\infty)\times B'$. Its compactifying divisor is one section. The base $B$ is a projective line minus a reduced divisor of geometric degree three, so both steps are elementary and hyperbolic.

Work over $\bar k$ and let $V$ denote either $F$ or $F-q_\infty$, pointed at $q_0$. In any finite odd quotient $H$ of the surface group the index-two subgroup from $V\times B'$ has image all of $H$. The images of the two factors commute and generate $H$. This follows from proper K\"unneth for $F$, and prime-to-two K\"unneth for the two open curves \citep[Expos\'e X, Corollaire~1.7 and Expos\'e XIII, Proposition~4.6]{SGA1}. For the latter the compactifications and their reduced boundaries are smooth pairs of curves. Let $A$ be the image of the fiber factor. Conjugation by a base loop exchanging the two sheets, lifted with the $q_0$ section, induces $\iota_*$ on $A$. Indeed, after pulling back to $B'$ the loop gives transport in the constant pointed family followed by its descent involution. Transport along the $B'$ factor centralizes $A$. This argument can also be expressed in the fundamental groupoid, by choosing a path between the two base lifts and the constant path at $q_0$. Its action on $A$ has order dividing two and dividing the odd order of its conjugating element. It is the identity.

Let $W\to V$ be the connected étale Galois cover with group $A$. Since $\iota_*$ induces the identity on $A$, $\iota$ lifts to an involution $j$ fixing a chosen lift of $q_0$ and centralizing $A$. Its square is a deck transformation fixing that point. Thus $W\to V/\langle\iota\rangle$ is Galois of group $A\times\langle j\rangle$. Each inertia group at a point of the target has order one or two, and the unique element of order two in the product is $j$. The quotient by $j$ gives an étale odd Galois cover of $\mathbf P^1$ or $\mathbf A^1$. Over $\bar k$ the first has no connected nontrivial étale cover by Riemann--Hurwitz. In the second case the compactification of an odd Galois cover of degree $h>1$ is tame at its only possible branch point $\infty$. If the ramification index there is $b$, then $2g-2=-2h+(h/b)(b-1)=-h-h/b<-2$, which is impossible. Thus $A=1$. The proof works on any geometric fiber.

Finally $t=0$ has the rational lift $z=0$, so the fiber identifies with $F$ or its open part. The points $q_0,q_1$ on it are distinct. The homomorphism from the arithmetic fiber group into the relative arithmetic quotient kills its full geometric subgroup. It factors through $G_k$, so both points yield the same section class.
\end{proof}

\begin{example}[Splittings without points]\leavevmode\clubpenalty=10000\relax\label{ex-charp-empty}\ignorespaces
Over $\F_2$ let $Y$ be the smooth projective model of
\[
            y^2+y=1+\frac{x^2+x}{x^3+x+1}.
\]
The cubic is separable and irreducible and its roots are disjoint from those of $x^2+x$. The three simple poles show geometric connectedness, and the local computation in Proposition~\ref{prop-charp-tower} gives genus two. At $x=0,1,\infty$ the value is one, and $y^2+y=1$ has no root in $\F_2$. Hence $Y(\F_2)$ is empty. Nevertheless any lift of arithmetic Frobenius in $\pi_1(Y)$ determines a section: its integral powers extend continuously from $\Z$ to $\widehat\Z$ by passage to finite quotients. The composite with $G_k$ fixes the dense copy of $\Z$. Projecting gives the same failure of surjectivity for every geometric prime set.
\end{example}

\section{An unresolved distinction for general prime sets}
Point separation implies faithful outer action of every Sylow subgroup
of $G_k$ on $\Delta_C^\Sigma$, by Theorem~\ref{thm-charp-second}.
It follows from $J_C$-largeness by Theorem~\ref{thm-charp-finite}.
The converse from faithful Sylow actions is not established by these
arguments. The dichotomy reduces emptiness of $E_C$ to bounding the
exponent of one prime in the degrees of its points; it does not supply that
bound for every $\Sigma$.

\begin{example}[Arithmetic degree does not determine the Chern class]
\leavevmode\clubpenalty=10000\relax\label{ex-charp-arithmetic-degree}\ignorespaces
On $E/\mathbb F_5:y^2=x^3+x+1$, let $O$ be the origin and $T=(0,1)$.
The degree-one bundles $\mathcal O_E(T)$ and $\mathcal O_E(O)$ have equal
geometric classes in $H^2(E_{\overline{\mathbb F}_5},\mu_3)$, but different
classes in $H^2(E,\mu_3)$. \end{example} \sourcecredit{The inputs are \citet[Example~7.9(a), p.~53]{Milne2013}; \citet[Propositions~14.1--14.2, pp.~89--90]{Milne2013}.} \begin{proof} The rational group has nine points and $T$ has order nine. Its successive
nonzero multiples are
\[
 (0,1),(4,2),(2,1),(3,4),(3,1),(2,4),(4,3),(0,4).
\]
These identities follow by the chord-and-tangent addition law, and
enumerating the five possible $x$-coordinates gives the entire group.
Thus $E(\mathbb F_5)$ is cyclic of order nine and $T$ is not in
$3E(\mathbb F_5)$. The Kummer sequence injects
$\operatorname{Pic}(E)/3\operatorname{Pic}(E)$ into $H^2(E,\mu_3)$
\cite[Example~7.9(a), p.~53]{Milne2013}.
The difference of the two bundles is the nonzero class of $T$ in that
quotient. Over the algebraic closure, degree identifies
$H^2(E_{\overline{\mathbb F}_5},\mu_3)$ with $\mathbb Z/3$
\cite[Propositions~14.1--14.2, pp.~89--90]{Milne2013},
so their two geometric classes agree. The orientation argument above
uses this geometric equality only.
\end{proof}

\begin{counterexample}[The density statement in the refined anabelian paper]
\leavevmode\clubpenalty=10000\relax\label{rem-charp-density}\label{rem-charp-density:proof}\ignorespaces
In the first arXiv version, dated 28~August 2017, of
\cite[Remark~2.8(i), p.~14]{SaidiTamagawa2018},
the exclusion of density one for an $A$-large prime set cannot be read
literally: all primes form an $A$-large set, since the complementary Tate
representation has trivial target and the nontrivial group $G_k$ maps
to it. This set has density one. The introduction of the same text says
that the excluded density is zero. Our proof uses Definition~2.6,
Remark~2.8(ii), and Proposition~2.12, whose statements and arguments do
not use the misprinted density-one exclusion.
\end{counterexample} \sourcecredit{The inputs are \citet[Remark~2.8(i), p.~14]{SaidiTamagawa2018}.}

\section*{Comparison with the historical prime-to-characteristic formulations}
The relative completion in Proposition~\ref{prop-charp-relative} also
recovers the convention in which the geometric pro-$\Sigma$ quotient
is taken first. Indeed, let $C\to B$ be a surjection with $B$
pro-$\Sigma$ and $r\in\Sigma$. After replacing its kernel by its
maximal pro-$r$ quotient, every finite quotient of the resulting
extension is a $\Sigma$-group: its normal kernel is an $r$-group and
its quotient is a $\Sigma$-group. The map from $C$ therefore factors
through its maximal pro-$\Sigma$ quotient. The converse factorization
follows from the relative universal property, giving inverse canonical
maps. The arithmetic fiber of Proposition~\ref{prop-charp-arithmetic}
retains the whole $G_K$ under this identification, as do the covers
and compactifications in Proposition~\ref{prop-charp-compactification}.

The oriented class in Proposition~\ref{prop-charp-orientation} is
represented by a homomorphism to $\Z_r(1)\rtimes G_K$ whose geometric
image is pro-$r$. It consequently descends through the same geometric
pro-$\Sigma$ quotient. Its residues and its constant cohomology
identity are preserved; no rescaling of the oriented class is made.

Taking $\Sigma$ to be all primes different from the characteristic
recovers the historical prime-to-characteristic versions of
Lemma~\ref{lem-charp-support} and Theorems~\ref{thm-charp-finite}
and~\ref{thm-charp-fg}, since this prime set is cofinite and hence
$J$-large. A cusp-preserving isomorphism over the identity on the
proper arithmetic group identifies the proper point sections
by projection of the two cusp groups. The reverse implication
uses Proposition~\ref{prop-charp-boundary}. The argument after
Lemma~\ref{lem-charp-evaluation} proves \(P=Q\) directly
from the isomorphism.
The specialization argument in the proof of Theorem~\ref{thm-charp-fg}
is also the old conditional passage from finite fields to finitely
generated fields. For the semiabelian Kummer kernel see
p.~\pageref{par:iiib-two-covers} and
Proposition~\ref{prop-m149-semiabelian-group}.

\section{Faithful outer actions beyond Jacobian largeness}
\label{sec-charp-prime-partition}

Sa\"idi and Tamagawa construct sets of primes for which both the
included and complementary cyclotomic representations are faithful
\citep[Remarks~3.4.4, pp.~22--23]{SaidiTamagawaBirational2017}.
Their density-zero conclusion is stronger than the existence needed
here. The following consequence separates faithful outer action from
the largeness hypothesis in the support theorem. We give an elementary
construction for this weaker existence assertion, extending the
prime-power divisor argument of their Remarks~3.4.2, pp.~21--22.

\begin{proposition}[Faithful outer action without Jacobian largeness]
\leavevmode\clubpenalty=10000\relax\label{prop-charp-faithful-not-large}\ignorespaces
Let \(k\) be a finite field of characteristic \(p\). There is an
infinite, coinfinite set \(\Sigma\) of primes, with \(p\notin\Sigma\),
such that, for every finite extension \(k'/k\) and every
positive-dimensional abelian variety \(A/k'\), the Galois
representations on both
\[
       \prod_{r\in\Sigma}T_rA
       \qquad\text{and}\qquad
       \prod_{r\notin\Sigma}T_rA
\]
are injective. For every proper hyperbolic curve \(C/k'\),
the arithmetic outer action on \(\Delta_C^\Sigma\) is therefore
faithful, while \(\Sigma\) is not \(J_C\)-large.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~2.7]{SaidiTamagawa2018}; \citet{SaidiTamagawa2018}.} \begin{proof} Write \(q=\#k\). For a prime \(\ell\) and \(n\geq2\), set
\[
 A_{\ell,n}=\frac{q^{\ell^n}-1}{q^{\ell^{n-1}}-1}
           =\sum_{j=0}^{\ell-1}q^{j\ell^{n-1}}.
\]
This integer is larger than \(\ell\) and prime to \(p\). Its
\(\ell\)-valuation is at most one. For odd \(\ell\), if
\(q\not\equiv1\pmod\ell\), both powers of \(q\) in the
quotient are congruent to \(q\) modulo \(\ell\), and the quotient
is one modulo \(\ell\). If \(q\equiv1\pmod\ell\), write
\(b=q^{\ell^{n-1}}=1+u\), with \(\ell\mid u\). Then
\[
 A_{\ell,n}
  =\ell+\binom\ell2u+\cdots+u^{\ell-1}
  \equiv\ell\pmod{\ell^2}.
\]
For \(\ell=2\), even \(q\) gives odd \(A_{2,n}\); odd \(q\)
and \(n\geq2\) give
\(A_{2,n}=q^{2^{n-1}}+1\equiv2\pmod8\).

Choose a prime divisor \(r_{\ell,n}\ne\ell\) of
\(A_{\ell,n}\). Such a divisor exists because
\(A_{\ell,n}>\ell\) and its \(\ell\)-valuation is at most one.
The order of \(q\) modulo \(r_{\ell,n}\) is exactly \(\ell^n\).
Indeed, it divides \(\ell^n\); if it divided \(\ell^{n-1}\),
the sum defining \(A_{\ell,n}\) would be congruent to \(\ell\)
modulo \(r_{\ell,n}\), a contradiction. Consequently the primes
chosen for distinct pairs \((\ell,n)\) are distinct. Put
\[
 \begin{aligned}
 \Sigma&=\{r_{\ell,2a}:\ell\text{ prime},\ a\geq1\},\\
 S_1&=\{r_{\ell,2a+1}:\ell\text{ prime},\ a\geq1\}.
 \end{aligned}
\]
Both sets are infinite, they are disjoint, and neither contains
\(p\). Thus \(S_1\) lies in the infinite complement of \(\Sigma\).

Identify \(G_k\) with \(\widehat{\mathbb Z}\) by arithmetic
Frobenius. The action on \(\mu_{r_{\ell,n}}\) has order
\(\ell^n\). An element in the kernel of the cyclotomic
representation on \(\Sigma\) must therefore have its
\(\ell\)-adic coordinate divisible by \(\ell^{2a}\) for all
\(a\geq1\). This holds for every \(\ell\), so the kernel is
zero. The odd exponents give the same conclusion for \(S_1\),
and hence for the complement away from \(p\). Restriction to
\(G_{k'}\) preserves both injective representations.

Let \(A/k'\) have dimension \(g_A>0\). For \(r\ne p\), the
determinant identity
\(\det\rho_{A,r}=\chi_r^{g_A}\) is the argument of
\citet[Lemma~2.7]{SaidiTamagawa2018}. If \(h\) acts trivially
on the included Tate modules, then \(\chi_\Sigma(g_Ah)=1\).
Their faithful cyclotomic representation gives \(g_Ah=0\), and
the torsion-free group \(G_{k'}\simeq\widehat{\mathbb Z}\) gives
\(h=0\). The same argument on \(S_1\) proves injectivity on
the complementary Tate modules; the factors away from \(p\)
already suffice. In particular, adding a possible \(p\)-factor
does not affect this conclusion.

For \(C/k'\), the included Tate modules of \(J_C\) are
characteristic abelian quotients of \(\Delta_C^\Sigma\).
Inner automorphisms act trivially on these quotients. The kernel
of the outer action is therefore contained in the zero kernel
of the included Tate representation. The complementary Tate
representation is also faithful, so Definition~2.6 of
\cite{SaidiTamagawa2018} says exactly that \(\Sigma\) is not
\(J_C\)-large.
\end{proof}

The same fixed set \(\Sigma\) is not large for any nonzero
auxiliary Jacobian over any finite extension of \(k\). Passing
to a finite cover consequently cannot restore the largeness
hypothesis for these sets. The proposition asserts neither
emptiness nor nonemptiness of their exceptional sets.

\section{An open converse for the outer action}
\label{sec-charp-outer-converse}

For a proper hyperbolic curve \(C\) over a finite field \(k\),
write
\[
 \rho_C^\Sigma:G_k\longrightarrow
             \operatorname{Out}(\Delta_C^\Sigma)
\]
for the arithmetic outer action. The converse mentioned after
Theorem~\ref{thm-charp-second} is the following question
\citep[Theorem~E and the following paragraph, p.~3]{AICharp2026}.

\begin{question}[Faithful outer action and exceptional points]
\leavevmode\clubpenalty=10000\relax\label{q-charp-outer-converse}\ignorespaces
Let \(k\) be finite of characteristic \(p\), let \(C/k\) be a proper
hyperbolic curve, and let \(\Sigma\) contain a prime different from
\(p\). If \(\rho_C^\Sigma\) is injective, must
\(E_C=\varnothing\)? \end{question} \sourcecredit{The inputs are \citet[Proposition~2.12]{SaidiTamagawa2018}.} The injectivity hypothesis is equivalent to faithfulness on every
Sylow subgroup of \(G_k\), so this is precisely the all-prime
formulation. Here is the full group-theoretic comparison, including
its arithmetic center interpretation. Put
\(\Delta=\Delta_C^\Sigma\), \(\Pi=\Pi_C^\Sigma\), and
\(H=\ker\rho_C^\Sigma\). By Lemma~\ref{lem-charp-centre},
\(\Delta\) is center-free. Projection identifies the centralizer
\(C_\Pi(\Delta)\) with \(H\): an element of \(H\) has an
arithmetic lift acting by an inner automorphism on \(\Delta\),
which can be corrected by a geometric element to centralize
\(\Delta\); the correction is unique because the geometric center
is trivial. The centralizer is compact, so this bijection is a
homeomorphism and \(H\) is closed. Conjugating one of its elements
by any element of \(\Pi\) preserves both its arithmetic image,
since \(G_k\) is abelian, and its centralizing property. Uniqueness
then shows that the centralizer is \(Z(\Pi)\). Thus
\[
                      Z(\Pi)\simeq H.
\]
Identify \(G_k\) with \(\prod_\ell\mathbb Z_\ell\). A closed
subgroup of this group is stable under every profinite scalar:
approximate that scalar by integers and pass to the limit. In
particular, multiplication by the coordinate idempotent
\(e_\ell\), obtained by the Chinese remainder theorem, preserves
\(H\). Every nonzero element of \(H\) has a nonzero component,
and hence yields a nonzero element of
\(H\cap\mathbb Z_\ell\) for some \(\ell\). It follows that
\(H=0\) exactly when all these intersections vanish. The question
can therefore also be stated as whether \(Z(\Pi)=1\) forces
point-section injectivity over every finite extension of \(k\).

These conditions are invariant under a finite extension of
constants. An extension of degree \(d\) restricts the outer action
to \(d\widehat{\mathbb Z}\). If \(H\ne0\), then
\(dH\ne0\), since \(\widehat{\mathbb Z}\) is torsion-free, and
\(dH\subset H\cap d\widehat{\mathbb Z}\). Thus injectivity of
the restricted outer action is equivalent to the original
injectivity. Lemma~\ref{lem-charp-dictionary} gives the corresponding
invariance of \(E_C=\varnothing\).

The known implications are
\[
 \Sigma\text{ is }J_C\text{-large}
 \ \Longrightarrow\ F_C\ne\bar k
 \ \Longrightarrow\ E_C=\varnothing
 \ \Longrightarrow\ Z(\Pi_C^\Sigma)=1.
\]
The first is the support theorem of Sa\"idi and Tamagawa
\citep[Proposition~2.12]{SaidiTamagawa2018}; the second follows
from Theorem~\ref{thm-charp-dichotomy}; and the last follows from
Theorem~\ref{thm-charp-second} and the preceding comparison.
Cofinite prime sets are therefore settled. For \(\Sigma=\{r\}\) with \(r\ne p\), the outer action has
a nontrivial kernel by the proof of
Theorem~\ref{thm-charp-second}, so those examples do not satisfy
the question's hypothesis.

A counterexample would necessarily have \(F_C=\bar k\) and
\(\Sigma\) not \(J_C\)-large. The complementary Tate representation
in the definition of largeness uses primes outside \(\Sigma\);
it is not the outer representation in the question. Proposition~\ref{prop-charp-faithful-not-large} proves that faithful
outer action need not supply a nontrivial complementary Tate
kernel, even after finite extensions or passage to auxiliary
Jacobians. Thus the support theorem does not cover every case
of the question. Conversely, the Kummer--Weil
argument starting from a collision proves \(F_C=\bar k\), but
does not construct a nontrivial element of \(Z(\Pi_C^\Sigma)\).
That implication, or a curve for which it fails, is the remaining
step. The center reformulation and the finite-constant comparison
do not settle it.

Another sufficient step would be a uniform bound
\[
 v_\ell([k(x):k])\leq B\qquad(x\in E_C)
\]
for one prime \(\ell\) and one finite integer \(B\). Indeed, degrees
of finite composita of residue fields are least common multiples,
so the same bound holds throughout the finite subextensions of
\(F_C/k\). Such a field is proper in \(\bar k\), and the dichotomy
then gives \(E_C=\varnothing\). No such degree bound follows from
outer faithfulness in the arguments established here.

\providecommand{\ReconR}{\mathcal R}
\providecommand{\ReconEt}{\text{ét}}
\providecommand{\ReconAwn}{\mathrm{awn}}
\providecommand{\ReconHom}{\operatorname{Hom}}
\providecommand{\ReconSpec}{\operatorname{Spec}}
\providecommand{\ReconGal}{\operatorname{Gal}}
\providecommand{\ReconZ}{\mathbf Z}
\providecommand{\ReconQ}{\mathbf Q}
\providecommand{\ReconFp}{\mathbf F_p}
\providecommand{\ReconGm}{\mathbf G_m}

\chapter[Reconstruction from topoi and Kummer classes]{Reconstruction from étale topoi and Kummer classes}
\label{ch:reconstruction}
\begin{readerhead}
\rhitem{The question.}
Which scheme maps can one recover from the small étale topoi
without their structure sheaves? In the letter to Faltings
Grothendieck specifies the base and asks how to represent
a map by a diagram of schemes \cite[(8), pp.~54--56]{IIIBGrothFaltings}.
In note~3 of the \emph{Esquisse} \cite{IIIBEsq119} he
specifies the arrows to invert. In cote~149, scan~52, he
separates the test for equality of maps from the question
whether every map of topoi arises this way. For the former
see p.~\pageref{par:iiib-fibre-points}.
There is also a question about fields. On scan~22 he states that a homomorphism between finitely generated extensions of \(\mathbb Q\) is
determined by the map it induces on Galois groupoids over that of \(\mathbb Q\), and proposes the same over an
arbitrary ground field. Scan~36 proposes the groups of order prime to \(p\) in characteristic \(p\)
\cite{GrothCote149}.

\rhitem{What it proves.}
The field assertion holds over any field \(k\) with a smaller group. Two \(k\)-embeddings of \(K\) into a
finitely generated extension \(L\) of \(k\) that induce isomorphic maps on the groupoids are equal, even after
the geometric kernel is replaced by its largest quotient that is abelian and killed by one prime \(\ell\)
(Theorem~\tref{thm-recon-fieldfaithful}). Over a finite extension of
\(\mathbb Q(\mu_\infty)\), Proposition~\tref{prop:recon-absolute}
even allows conjugacy of the full homomorphisms by the absolute
Galois group. For the reconstruction of schemes the chapter uses the formulation of Carlson,
Haine and Wolf: a field \(k\) of characteristic zero satisfies \(\mathcal R(k)\) if morphisms \(X\to Y\) of
\(k\)-schemes of finite type, with \(X\) seminormal, are the same as \emph{pinned} morphisms of their étale topoi
(Definition~\tref{def-recon-R}). For fields finitely generated over \(\mathbb Q\) this is their theorem \cite{ReconCHW}, and for subfields of finitely generated extensions of \(\mathbb Q_p\) it is the theorem of Carlson and Stix \cite{ReconCS}. The chapter is about fields very far from these. If \(F_0\)
is finitely generated over \(\mathbb Q\) and \(e\ge2\), then for almost all \(e\)-tuples of elements of
\(G_{F_0}\), in the sense of Haar measure, the field fixed by the tuple and all its finite extensions satisfy
\(\mathcal R\) (Theorem~\tref{thm-recon-finitely-generated}). For \(e=1\) it fails for almost every element,
because the Galois group of the fixed field is then abelian: a field with \(\mathcal R\) has a Galois group all of
whose open subgroups have trivial center (Proposition~\tref{prop-recon-central-obstruction},
Corollary~\tref{cor-recon-one-generator-negative}).
In fact the centralizer of each open subgroup in the full
automorphism group of the algebraic closure must be trivial
\eqref{eq:iiib-semilinear}. The criterion behind the positive result asks for one element
\(a\) whose Kummer class has only integers as multipliers: if the class of \(b\) is \(\alpha\) times the class
of \(a\) with \(\alpha\in\widehat{\mathbb Z}\), then \(\alpha\in\mathbb Z\)
(Theorem~\tref{thm-recon-oneclass}). The second half of the chapter proves \(\mathcal R\) for the fixed fields of
almost all pairs of elements in several subgroups of the wild inertia group of \(\mathbb Q_p\)
(Theorems~\tref{thm-recon-wildreconstruction} to~\tref{thm-recon-persistentreconstruction}), and the first half
ends with the relative statement over a base (Theorem~\tref{thm-recon-relative}).
For the fixed field \(B_p\) of the second closed derived group
of inertia and all its finite extensions,
Theorem~\tref{thm:iiib-cycle} gives \(\mathcal R\) for every \(p\).
Here \(p\) itself has zero Kummer class. Already the
two punctures on p.~\pageref{par:iiib-meta-affine} force
an autoequivalence of the affine line to act affinely on points.
For the further question of its action on the site,
Section~\tref{sec:iiib-generic-curve} describes the sheets above
each closed point and uses cyclic covers to test the action
at every prime.
Section~\tref{sec:iiib-rational-covers} uses covers with
rational source. Recillas's trigonal construction gives access
even to a non-Galois cubic with source of genus one.
On the genus-two curve of p.~\pageref{par:iiib-genus-two-slice}
one must retain the rational quotient as well as both elliptic
quotients to distinguish the points over a common branch value.
Passing to ratios
of conjugate polynomials on finite fibres recovers the graph.
Theorem~\tref{thm:iiib-nil-union} compares two increasing
unions. The fields fixed by successive derived groups of inertia
exhaust the algebraic closure, where reconstruction fails.
The fields fixed by the lower central series have a union
over which reconstruction holds after every finite extension.
Section~\tref{sec:iiib-dv} compares two valuations on
\(\ReconQ(t)\). It explains how to work with deep units when
the residue field is infinite.
Theorem~\tref{thm:iiib-dv-fields} treats the two series over
fields of finite transcendence degree, including examples
with imperfect residue field.
When the completion is finite over \(\Q_p\),
Corollary~\tref{cor:iiib-dv-core} applies to every Galois
extension of the henselization short of its algebraic closure.
For the failure over the fixed field of a single wild element
see p.~\pageref{par:iiib-dv-negative}.
With no finiteness assumption on the residue field,
Lemma~\tref{lem:iiib-dv-ball} detects a class on a principal
open from a single ball of algebraic points under the
specified Galois action. The local calculation on
p.~\pageref{par:iiib-dv-near} requires values close to one.
Section~\ref{sec:iiib-archimedean} gives a proof by complex
absolute values at every fixed nilpotency class for all primes
and at the union for \(p\ge5\). It recovers the graph without
first proving continuity of the point map. The distinction at
two and three is already visible in the Kummer kernel
\eqref{eq:iiib-fixed-nil}.
For henselian fields of residue characteristic zero,
Section~\tref{sec:iiib-arcs} compares three examples of
transcendence defect one. In Proposition~\tref{prop:iiib-arc}
the centralizer in \eqref{eq:iiib-semilinear} is trivial even
in the full group of field automorphisms.
Nevertheless reconstruction fails over each of these
fields. Theorem~\tref{thm:iiib-supported} gives the same
nonalgebraic point map for every henselian discrete valuation
of residue characteristic zero. The comparison uses the full
arithmetic categories of covers
\cite[Theorems~1.6 and 1.8]{IIIBLepage}.
Using the full value monoid,
Theorem~\tref{thm:iiib-rank-one-scale} extends this
construction to nondiscrete rank one. For finite transcendence
degree over \(\ReconQ\) one can then coarsen any nontrivial
henselian valuation of residue characteristic zero.
On scans~6--8 of cote~149 Grothendieck proposes to keep
the whole system of finitely generated subfields.
Section~\tref{sec:iiib-profields} explains the three limit
formulas and constructs the system for \(\mathbb C\).
It is nontrivial although the limit group is trivial.
For schemes, Proposition~\tref{prop:iiib-same-field}
requires comparisons over each field of definition.
Proposition~\tref{prop:iiib-pro-finite} recovers maps from
ordinary pro-morphisms in finite transcendence degree.
Lemma~\tref{lem:iiib-pro-slice} explains how a choice of
comparisons can be made compatible with passing to every
\'etale slice in the argument.
In \eqref{eq:iiib-one-field} a single field works for all
root torsors. Lemma~\tref{lem:iiib-pro-intersection} then
recovers a value in the field of definition of the point.
Theorem~\tref{thm:iiib-ordinary-pro} removes the
transcendence degree restriction. It applies even to
\(\mathbb C\), where the single topos of the base is the
topos of sets.

\rhitem{What it rests on.}
Pinned morphisms and the reduction to functions on points are due to Carlson, Haine and Wolf \cite{ReconCHW};
the relative method to Carlson and Stix \cite{ReconCS}. The arithmetic uses Kummer-faithful fields after Asayama
\cite{ReconAsayama}, Asayama and Taguchi \cite{ReconAT} and Jarden and Petersen \cite{ReconJP}, Iwasawa's
description of local Galois groups \cite{ReconIwasawa}, and Serre's theorem on \(p\)-adic exponentials
\cite{ReconLangSerre}. For function fields the statement on embeddings was known in other forms
\cite{ReconCorryPop,ReconAchingerStix}. For the two versions of the reconstruction paper see
\cite{AIReconstruction20261203,IIIBReconTwo}. For the cyclic extension argument see
\cite[B.131--B.136]{IIIBAOneCont} and
\cite[\S\S2--14]{IIIBUnitContinuation}. The tame action on the
lower central quotients enters in \cite[B.57--B.58]{IIIBAOne}
and \cite[B.106 and B.137--B.138]{IIIBAOneCont}.

\rhitem{What stays open.}
The general residue field case of
Theorem~\tref{thm:iiib-dv-fields} would require a further
argument from local evaluations to the global norm identities.
Question~\tref{q-recon-wild} asks for a regular unit realizing the
point function of each pinned morphism to \(\mathbb G_m\)
for a specified pair in wild cyclotomic inertia, also over every
finite extension. The criteria give sufficient tests. The
almost-everywhere results leave the general individual case open.
Section~\tref{sec:iiib-henselian-scope} compares this test
with the classification problem for henselian fields of finite
transcendence degree.
\end{readerhead}

\begingroup\interlinepenalty=10000
\noindent\textit{The methods include pinned morphisms of étale topoi,
Kummer theory, boundary residues, Weil reciprocity, the Picard and
Albanese varieties, normal quasi-sections, henselian interpolation,
and Haar measure on profinite groups.}\par\endgroup

Carlson, Haine and Wolf's reconstruction and point-function criteria, and
Carlson and Stix's relative reconstruction method, provide the geometric
framework of this chapter \cite{ReconCHW,ReconCS}. The arithmetic arguments
use the Kummer-faithfulness results of Asayama and Jarden--Petersen, the
structure of local Galois groups, and elementary Kummer separation
\cite{ReconAsayama,ReconJP,ReconIwasawa}. The AI-produced manuscript \cite{AIReconstruction20261203} is an antecedent for the reconstruction examples considered here. The geometric and arithmetic methods are attributed to their human sources at each use.

\paragraph{Arithmetic markings and reconstruction.}\label{par-recon-manuscript-context}
Grothendieck organizes the relation between geometric automorphisms,
arithmetic quotients and germs attached to points in his notes on
semilinear actions \cite[cote~143, scans~2--5]{GrothCote143}. His later discussion of
moduli of marked curves proposes an arithmetic--geometric comparison
through outer automorphisms, with explicit qualifications in the
low-complexity cases \cite[cote~143, scans~27--33]{GrothCote143}. The field-faithfulness
formulation retains the identification over the constant-field groupoid
\cite[cote~149, scan~22]{GrothCote149}; the positive-characteristic discussion keeps
track of prime-to-characteristic information and possible primary defects
\cite[cote~149, scan~36]{GrothCote149}.

Here the relative datum includes the structural comparison over the base
\emph{étale topos}. The fixed-field theorems establish reconstruction for
almost every pair by an integral-scalar Kummer test, while the central
structural twist obstructs it for a generic single generator. These
arithmetic applications use the modern pinned-topos framework
of Carlson, Haine and Wolf \cite{ReconCHW} and the
separately stated arithmetic inputs. The manuscript passages supply the
relative geometric setting; the proofs of the fixed-field applications
are given in this chapter.

\section{The field and relative theorems}

\paragraph{What the base remembers.}\phantomsection\label{par:iiib-base-topos}
In cote~149 the test for equality comes before the problem of
existence. On scan~22 Grothendieck requires an isomorphism between
the two functors on Galois groupoids to commute with the given
identifications on constants. The square is part of the hypothesis.
On scans~50--51 he asks which actions can arise from varieties and
how the pieces can be glued. On scan~69 he calls for the whole
étale topos, beyond the \(K(\pi,1)\) part
\cite[scans~22, 50--52 and~69]{GrothCote149}.
The question of recognizing which systems arise remains distinct
from recovering maps between two schemes already given.

The transition is especially clear on scan~52. The first occurrence
of the base in the description of the target reads
\(X_{\ReconEt}\), but the comparison in parentheses is over
\(S_{\ReconEt}\). We use the latter, which fixes the base as
\(X\) varies. Grothendieck strikes out the qualification of
fullness where he asks for faithfulness and reinstates it as a
possibility after localization. He asks in the margin whether
characteristic zero is needed.

The same distinction governs (8) in his letter of 27~June 1983
\cite[pp.~54--56]{IIIBGrothFaltings}. He takes reduced schemes
essentially of finite type over \(\ReconQ\), omits the structure
sheaves and specifies that the morphisms of topoi must be taken
over \((\ReconSpec\ReconQ)_{\ReconEt}\). He proposes bijectivity
for \(X\) normal. In general he asks to represent a morphism
of topoi by a diagram
\[
           X \xleftarrow{\ g\ } X' \xrightarrow{\ f\ } Y ,
        \qquad  f_{\ReconEt}\circ g_{\ReconEt}^{-1}.
\]
Here \(g\) is a universal homeomorphism. The direction matters.
Pullback along \(g\) gives an equivalence even when \(g\)
has no scheme inverse. Note~3 of the \emph{Esquisse} makes
the localization explicit for schemes of finite type over
\(\ReconQ\), inverting finite, radicial, surjective morphisms.
Both copies give this condition on typescript p.~53
\cite[scans~56 and 132]{IIIBEsq119}. The prospect of replacing
\(\ReconQ\) by \(\ReconZ\) and passing to limits goes beyond
the field theorem below.

For the English translations by Leila Schneps and Pierre Lochak
\cite[p.~3]{IIIBPreface}, see
\href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/Letters/GtoF.pdf\#page=6}{(8) and the ensuing diagram}
\cite{IIIBLetterEN} and
\href{https://webusers.imj-prg.fr/~leila.schneps/grothendieckcircle/EsquisseEng.pdf\#page=38}{note~3}
\cite{IIIBEsqEN}. These passages occupy pp.~284--285 and
274--275 respectively in the linked copies. The numbering
in the Cambridge volume differs.

\paragraph{Faithfulness before localization.}\phantomsection\label{par:iiib-fibre-points}
Here is the answer to the first question on scan~52. Suppose
\(X,Y\) are locally of finite presentation over a locally
noetherian scheme \(S\) and \(X\) is reduced. If
\(f,g:X\to Y\) induce isomorphic morphisms of étale topoi
\emph{over} \(S_{\ReconEt}\), then \(f=g\). There is no
characteristic restriction. We give the local form of the
argument of Carlson and Stix \cite[Lemma~5.4, p.~15]{ReconCS}.

The two maps agree on underlying spaces, since inverse images
agree on open subobjects of the terminal sheaf.
We may therefore restrict to common affine opens in the target,
in their inverse image and in the base. Indeed the topos of an
open subscheme is the slice by the corresponding subterminal
object. We may now work with schemes of finite presentation
over an affine base. For any \(s\in S\), pull back the comparison
to the fibre over \(k=\kappa(s)\)
\cite[Lemma~2.9, p.~11]{ReconCHW}. Take \(x\) closed in \(X_s\).
Its image \(y\) is closed in \(Y_s\), since both residue fields
are finite over \(k\). We must compare two embeddings
\[
               u,v:\kappa(y)\longrightarrow\kappa(x).
\]
The two morphisms from \((\ReconSpec\kappa(x))_{\ReconEt}\)
factor through the closed subtopos of \(y\). Their isomorphism
over \(k_{\ReconEt}\) restricts to that subtopos
\cite[Remark~3.4, p.~17]{ReconCHW}.
Let \(E\) be the maximal separable subextension of
\(\kappa(y)/k\). Composing with the map to
\((\ReconSpec E)_{\ReconEt}\) gives isomorphic morphisms to
the slice by the finite étale \(k\)-scheme \(\ReconSpec E\).
Maps over the base to this slice are sections of its pullback,
here precisely the \(k\)-embeddings \(E\to\kappa(x)\)
\cite[Recollection~3.2, p.~17]{ReconCHW}.
Thus \(u|_E=v|_E\). Their extensions agree by pure
inseparability.

For each affine coordinate on the target the difference of the
two pullbacks consequently vanishes at all closed points of
every fibre. Each fibre is Jacobson, so this difference
vanishes at all its points. It belongs to every prime of the
source ring and hence is zero. Only the total source needed
to be reduced. In particular this argument makes no assumption
on reducedness after extending an imperfect residue field.

On the affine line over \(\ReconFp\), for example, Frobenius
induces an equivalence of topoi. It does not induce the identity
over the base. After extending the constants to
\(\mathbf F_{p^2}\), the two inverse images of a point with
coordinate outside \(\ReconFp\) differ. The analogous test for
the function field requires a cover in place of a closed point
(Remark~\ref{rem-recon-relativefrobenius}). The field comparison
in the letter \cite[pp.~52--53]{IIIBGrothFaltings} and the
square on scan~22 lead to
Theorem~\ref{thm-recon-fieldfaithful}, where even the elementary
abelian quotient of the geometric kernel for one prime suffices.

\paragraph{Which morphisms can be recovered?}
For schemes of finite type over a field \(k\), a morphism
carries closed points to closed points. A geometric morphism
of the relative étale topoi need not do so. For example, over
an algebraically closed field a geometric generic point of
\(\mathbf P^1_k\) gives a map of topoi from
\((\ReconSpec k)_{\ReconEt}\) landing at the generic point.
See \cite[Example~2.30, p.~15]{ReconCHW} for the extension
to every field of characteristic zero. In the modern formulation
one specifies the comparison over the base and requires
preservation of closed points. The latter condition is called
\emph{pinning} \cite[Definition~2.19, p.~13]{ReconCHW}.
In characteristic zero the seminormalization of the source
implements the localization on the scheme side.

\begin{definition}
A\label{def-recon-R} characteristic-zero field $k$ satisfies $\ReconR(k)$ if for every finite-type pair $X,Y$ over $k$ with $X$ seminormal, the natural functor
\[
 \operatorname{Hom}_k(X,Y)\longrightarrow
 \operatorname{Hom}^{\mathrm{pin}}_k(X_{\ReconEt},Y_{\ReconEt})
\]
is an equivalence of groupoids. The source is a discrete groupoid, and arrows in the target are natural isomorphisms compatible with the specified structural isomorphisms. For the localization by universal homeomorphisms see
\cite[Definition~2.29 and Corollary~2.32, pp.~15--16]{ReconCHW}.
\end{definition}

\paragraph{From the étale site to the unit test.}\phantomsection\label{par:iiib-units-before}
For \(k\) finitely generated over \(\ReconQ\), Voevodsky studies
the site of separated étale schemes of finite type. His
admissibility condition over the field is preservation of
closed points \cite[pp.~512--513]{IIIBVoeEtale}. For a normal
source his reconstruction theorem gives the required
bijection \cite[Theorem~3.1 and Corollary~3.1, p.~519]{IIIBVoeEtale}.
The comparison of the two Hom-groupoids, on sites and on
topoi, is in \cite[Corollaries A.11 and A.13, p.~37]{ReconCHW}.
One can see precisely what remains of the topological data in
the formulation of Barwick, Glasman and Haine
\cite[Theorems~14.4.6--7, pp.~232--233]{IIIBBGHEtale}.
For \(X,Y\) both normal they use the topological categories of
geometric points and specializations. Morphisms are continuous
functors over \(BG_k\) carrying minimal objects to minimal
objects. The specialization arrows matter here. A single
fundamental group retains only the monodromy of locally
constant covers.

Why impose a condition on the singularities of the source?
Theorem~3.1 on p.~519 of \cite{IIIBVoeEtale} asks only for
reducedness and regularity in codimension one. As Berens
explains \cite[Remark~1.3, pp.~3--4]{IIIBBerens}, one can
lose two tangent directions at a point of a surface without
changing either of these properties. In his example put
\[
  B=k[x,y],\qquad \mathfrak m=(x,y)B,\qquad
  A=k+\mathfrak m^2\subset B.
\]
The monomials of degrees two and three generate \(A\), and
\(1,x,y\) generate \(B\) as an \(A\)-module. On inverting
\(x^2\) or \(y^2\) the two rings coincide. The complement
in \(\ReconSpec A\) is the single point with ideal
\(\mathfrak m^2\), of codimension two by finiteness and
dimension for affine domains over a field. Its fibre is
\(\ReconSpec(B/\mathfrak m^2)\), with a single point and
residue field \(k\). Hence \(q:\ReconSpec B\to\ReconSpec A\)
is a finite universal homeomorphism. The source of the
\emph{inverse} equivalence \(q_{\ReconEt}^{-1}\) is the topos
of the reduced surface regular in codimension one. If a
scheme map induced this inverse, faithfulness applied to both
composites would make \(q\) an isomorphism. Yet \(x\notin A\),
although \(x^2,x^3\in A\), exactly the obstruction to
seminormality in this example.

The distinction enters the proof at the finite generation
argument in \cite[Proposition~3.5, p.~523]{IIIBVoeEtale}.
In the pullback \(A=B\times_{B/\mathfrak m^2}k\), line bundles
are obtained by identifying two trivial lines over
\(B/\mathfrak m^2\) by a unit. Changes of frame on the two
sides account for precisely the constant units. Thus, as in
\cite[p.~4]{IIIBBerens},
\[
  \operatorname{Pic}(A)\simeq
  (B/\mathfrak m^2)^\times/k^\times
  \simeq(\mathfrak m/\mathfrak m^2,+).
\]
This group is divisible and nonzero, so is not finitely
generated. Its torsion subgroup is zero in characteristic
zero. Thus this computation by itself gives no nonzero
Tate module. The failure of reconstruction follows from
\(q\) itself. The normal case and the reconstruction theorem
for seminormal sources are unaffected.

Voevodsky's reduction explains the role of a single unit
in this chapter. A coordinate and its translate by one are
units on two opens covering the source. Realizing the two
point functions there gives a regular function by gluing.
After normalizing a unit at a rational point one can test
the exponents in its profinite completion by evaluations.
On a geometrically connected reduced affine scheme of finite
type with a rational point, let \(u_j\) be independent units
modulo constants. Suppose a product of their profinite powers
evaluates at every algebraic point to the class of an actual
unit in the residue field. Take points
\(x_i\) over a finite extension and a discrete valuation \(v\)
there. The rows \((v(u_j(x_i)))_j\) can be made independent.
Indeed a nonzero integral relation annihilating the rows so
far gives a nonconstant product of the \(u_j\). Its image
contains an open subset of \(\ReconGm\) on a component where
it varies. Choose a value there of nonzero valuation, lift
over a finite extension and extend \(v\). The previous rows
are scaled together and the relation misses the new row.
Thus the valuation matrix times the column of exponents
has integer entries. Multiplying this column of values by the
adjugate shows that the nonzero determinant times each
exponent is integral. The exponents therefore lie in
\(\ReconQ\cap\widehat{\ReconZ}=\ReconZ\)
\cite[Propositions~3.1--3.4, pp.~520--522]{IIIBVoeEtale}.

Carlson, Haine and Wolf obtain the localized theorem for
every infinite field finitely generated over its prime field
\cite[Theorem~0.1, p.~2]{ReconCHW}. Their use of \(h\)-descent
allows one to make the unit test on regular schemes.
In positive characteristic the corresponding source is
the perfection. For the proof through the Picard group and
prime-to-characteristic Kummer classes see also Berens
\cite[Proposition~3.8, Theorem~3.10 and Corollary~3.11,
pp.~22--25]{IIIBBerens}. Carlson and Stix treat sub-\(p\)-adic
fields and give a relative theorem
\cite[Theorems A, B and D, pp.~2--3]{ReconCS}. For instance,
over \(\ReconSpec\ReconZ\) their Corollary~E applies to normal
flat schemes of finite type. It compares maps with morphisms
of topoi taking constructible sets to constructible sets.
This still leaves the problem of recognizing which systems
in the notebook are geometric.

The passage from isomorphism classes to the equivalence in
Definition~\ref{def-recon-R} uses rigidity \cite[Proposition~2.22, p.~13]{ReconCHW}.
Over a separably closed field an automorphism of a pinned
morphism is trivial on the stalks at closed points because their
images have separably closed residue fields. These stalks detect
equality, and the general field case follows by descent.
For the positive field criteria below we use the reduction of
\cite[Theorem~4.18, pp.~24--25]{ReconCHW} simultaneously over all
finite extensions. Thus when a regular connected affine source
needs a rational point, one may take a closed point, extend to its
residue field and work on the pointed component. After a finite
Galois extension one can do this for every geometric component.
The overlap after this base change is smooth over the field,
since regular schemes of finite type over a characteristic-zero
field are smooth. Thus it is reduced. Agreement on geometric
points gives equality of the two maps there, as one sees on
affine target opens. In the reduction from
general sources by \(h\)-descent one uses the descent statements
for both functors in \cite[Theorem~4.1 and Corollary~4.12]{ReconCHW}.
For pointed smooth sources the remaining task is to realize the
point function with target \(\mathbf A^1\) or \(\mathbf G_m\).
The distinction between such functions and arbitrary cohomology
classes is illustrated in Section~\ref{sec:iiib-evaluation}.
For an application with a large Kummer kernel see
Theorem~\ref{thm:iiib-cycle}.

\begin{theorem}[Fixed fields and nontorsion Kummer classes]
Let\label{thm-recon-jardenreconstructionintro} $F_0$ be any finitely generated field over $\ReconQ$ and $e\ge2$. For Haar-almost every $\sigma\in G_{F_0}^e$ let $K$ be the fixed field of the closed subgroup generated by the tuple. For every finite extension $E/K$, every nontorsion $a\in E^\times$, every $b\in E^\times$ and $\alpha\in\widehat\ReconZ$,
\[
    \kappa_E(b)=\alpha\kappa_E(a)\quad\Longrightarrow\quad
          \alpha=m\in\ReconZ,\quad b=a^m .
\]
Every such $E$ is Kummer-faithful and satisfies $\ReconR(E)$. The range of elements $a$ is exact. \end{theorem} \sourcecredit{The inputs are \citet[Proposition 5.1]{ReconAT}; \citet{ReconAsayama}; \citet[author version, Theorems~C(b) and~6.2(b), pp.~4 and~20]{ReconJP}.} Theorem~\ref{thm-recon-two-line} proves the number-field case and Theorem~\ref{thm-recon-finitely-generated} treats every finitely generated sampling field. More generally the presence of a single class with this integrality property implies reconstruction over every finite extension of any Kummer-faithful field of characteristic zero (Theorem~\ref{thm-recon-oneclass}). 

The fixed fields above, and all their finite extensions, are
almost surely outside the sub-\(p\)-adic class for every prime
\(p\). Indeed, write \(H\) for the closed subgroup generated by
the tuple and \(N\) for its closed normal closure in \(G_{F_0}\).
Then
\[
                 \overline F_0^{\,N}\subseteq
                 \overline F_0^{\,H}=K\subseteq E .
\]
The left field is the largest Galois subextension of \(K/F_0\).
It is almost surely outside that class by
\citet[Proposition~5.1, p.~11]{ReconAT}. Any embedding of \(E\)
into a finitely generated extension of \(\ReconQ_p\) would
restrict to such an embedding of the left field.
All \(e\) entries are used here. When one keeps only the
first two, their common fixed field contains \(K\), and we
use this other inclusion in the proof of
Theorem~\ref{thm-recon-two-line}.

 Asayama's Theorem~1.4 supplies Kummer-faithfulness when $F_0$ is a number field, including for one random generator \cite{ReconAsayama}. For arbitrary $F_0$ and $e\ge2$, Jarden--Petersen established the abelian-variety part \cite[author version, Theorems~C(b) and~6.2(b), pp.~4 and~20]{ReconJP}; the toral assertion over every finite extension follows from our Kummer calculation. Proposition~\ref{prop-recon-one-generator} explains why the integrality test needs two. Corollary~\ref{cor-recon-one-generator-negative} proves that one generator almost surely fails reconstruction itself, over every finite extension. Its proof constructs a nonalgebraic relative topos automorphism from the center of the absolute Galois group; Proposition~\ref{prop-recon-central-obstruction} makes slimness a necessary condition for reconstruction. The integral-scalar assertion concerns every nontorsion Kummer class. The divisor argument in Theorem~\ref{thm-recon-oneclass} converts this scalar condition into reconstruction.

\paragraph{Infinite rank and compatible division.}
Keep the field \(E\) of Theorem~\ref{thm-recon-jardenreconstructionintro}.
For almost every tuple, every positive-dimensional abelian variety
\(A\) over every such \(E\) satisfies both
\[
  \dim_{\ReconQ}\bigl(A(E)\otimes_{\ReconZ}\ReconQ\bigr)=\aleph_0,
  \qquad
  \bigcap_{m\geq1}mA(E)=0 .
\]
Indeed \citet[Theorem~9.1, pp.~124--126]{CompFJ} prove infinite
rank over \(K\) by approximating a point in a local open set
where no nonzero multiple is rational over the earlier local
field. Their quantifier covers every abelian variety of positive
dimension over \(K\) for the same tuple. Apply it to the restriction
of scalars of \(A\) from \(E\) to \(K\), of dimension
\([E:K]\dim A\), and use countability for the upper bound.
Intersect this set of tuples with the set of full measure in
\citet[author version, Theorem~C(b), p.~4]{ReconJP} for the
second assertion. Thus independent points can be plentiful
even when every nonzero point fails some divisibility test.

For comparison, when \(\dim A=1\) or \(2\), the rank conclusion
for a prescribed tuple follows also from the preprint of
\citet[Theorem~A, p.~2 and \S\S5--6]{CompGoel}.
Indeed \(E\) has characteristic zero and \(G_E\) is open in
the topologically finitely generated group \(H=G_K\), so is
itself topologically finitely generated. This argument concerns
rank alone. The simultaneous assertion above retains its
almost-everywhere hypothesis.

For the local fields, fix $\overline\ReconQ\hookrightarrow\overline\Q_p$. Write $\kappa_{p,F}^{\rm rat}:F^\times\to H^1(G_F,\Q_p(1))$ for the rational $p$-adic Kummer map. A stable kernel means literal equality of subgroups of $\overline\ReconQ^\times$ over all finite extensions of the stated field.
\begin{theorem}[Henselian fields]
Let\label{thm-recon-mixedintro} $K\subset\overline\ReconQ$ be henselian for the chosen valuation. Suppose $L/K$ is algebraic, $\mathcal D\subset L^\times$ is the kernel of $\kappa_{p,E}^{\rm rat}$ for every finite $E/L$, and $a\in K^\times$ has nonzero class over $L$. If, for every finite $K'/K$, $b\in K'^\times$ and $\alpha\in\Q_p$,
\[
 \kappa_{p,K'}^{\rm rat}(b)=\alpha\kappa_{p,K'}^{\rm rat}(a)
 \quad\Longrightarrow\quad \alpha\in\ReconQ,
\]
then every finite extension of every subfield of $K$ satisfies $\ReconR$.
\end{theorem}

Theorem~\ref{thm-recon-mixedbase} proves the result. The hypotheses separate the field over which one reads the scalar and the field in which the kernels agree. This distinction occurs for concrete fields. Let $D=G_{\Q_p}\subset G_\ReconQ$ be a decomposition group, $P$ its wild inertia and $N=P\cap\ker\chi_p$, where $\chi_p$ is the cyclotomic character.
\begin{theorem}[Wild fixed fields]
For\label{thm-recon-wildintro} Haar-almost every pair in $N^2$, the subgroup $H$ it generates topologically is a rank-two free factor of $P$. Its open subgroups have trivial center, and $H\cap D'$ has trivial normal core in $D'$ for every open $D'\subset D$. The field $K=\overline\ReconQ^H$ is henselian, contains every root of unity, and satisfies $\ReconR(E)$ for all finite extensions $E/K$. \end{theorem} \sourcecredit{For the argument and related work see \citet[Theorem 1.3]{ReconOzeki}; \citet[\S2 and Definitions 5.2, 6.1]{ReconCS}.} Theorem~\ref{thm-recon-wildreconstruction} gives the proof. Theorems~\ref{thm-recon-radicalgeneric}, \ref{thm-recon-generalsubspace}, \ref{thm-recon-commutatorreconstruction} and \ref{thm-recon-intermediateunramified} treat respectively a prescribed divisible algebraic number, local Kummer subspaces, the wild commutator, and prescribed unramified radicals. The Haar measure belongs to each specified subgroup separately. 

For comparison,
\citet[Theorem~1.3, preprint p.~3]{ReconOzeki} treats a Galois
extension of a \(p\)-adic field. Part~(1) characterizes
Kummer-faithfulness by two finiteness conditions after every
finite extension. For each prime \(\ell\) the group of
\(\ell\)-power roots of unity must be finite, and every abelian
variety with good reduction must have finite \(p\)-primary
torsion. In part~(2) finiteness of the entire torsion subgroup
for every abelian variety after every finite extension
characterizes Kummer-faithfulness \emph{with finite residue
field}. For our examples there is a direct obstruction.
A field containing every root of unity has nonidentity roots
of unity divisible by all positive integers.

If a nontrivially henselian valued field $K$ of characteristic zero satisfies the common-kernel, nonzero-anchor and scalar hypotheses of Theorem~\ref{thm-recon-mixedintro} for some algebraic $L/K$, then every finite extension of each $k_0\subset K$ with $K/k_0$ algebraic satisfies $\ReconR$ (Theorem~\ref{thm-recon-orbitcriterion}), and the residue characteristic is $p$ (Proposition~\ref{prop-recon-residueprime}). If $F/\Q_p$ is finite and $T/F$ is Galois algebraic with $\chi_p(G_T)$ infinite, every finite extension of each intermediate field $F\subset C\subset F^{\rm ab}T$ satisfies $\ReconR$ (Corollary~\ref{cor-recon-cyclotomiclocal}). Taking $T=F$ gives $F^{\rm ab}$, and taking the maximal tame extension gives its compositum with $F^{\rm ab}$. The intermediate fields for $F=\Q_p$ include $\Q_p(\mu_\infty)$. For the wild fixed fields above, put $M_0=\Q_p(\mu_p)$ for $p>2$ and $M_0=\Q_2$ for $p=2$. Let $R$ be the kernel of the maximal pro-$p$ quotient of $G_{M_0}$ and $J=R\cap P$. Fix $g_0\in N$ with nonzero value under the Kummer character of the number $p$. For almost every $(j,h)\in J^2$ the field fixed by $g_0j,h$ reconstructs after every finite extension. Yet above each finite extension $K'$ there is a cyclic extension of degree $p$ containing an element outside $K'$ and every $p$-power radical of that element (Theorem~\ref{thm-recon-persistentreconstruction}). Taking $L=K$ in Theorem~\ref{thm-recon-mixedintro} would miss the example even after a finite base change.

For a general base $S$, let $X^{\ReconAwn}$ denote the absolute weak normalization. An $S$-scheme is componentwise universally open if the morphism from each of its irreducible components to $S$ is universally open. A relative topos morphism is fiberwise pinned if it is pinned on each scheme fiber, and is chivalrous if it takes constructible subsets to constructible subsets \cite[\S2 and Definitions 5.2, 6.1]{ReconCS}.
\begin{theorem}[Relative reconstruction, after Carlson--Stix]
Let\label{thm-recon-relative} $S$ be a noetherian Nagata geometrically unibranch scheme. Suppose that, for every generic point $\eta$ of $S$, the field $k(\eta)$ has characteristic zero and satisfies $\ReconR(k(\eta))$. Let $X,Y$ be finite-type $S$-schemes, with $X$ componentwise universally open over $S$. Then
\[
 \begin{aligned}
 \Hom_S(X^{\ReconAwn},Y)&\simeq
 \Hom_S^{\mathrm{ch}}(X^{\ReconAwn}_{\ReconEt},Y_{\ReconEt}),\\
 \Hom_S^{\mathrm{ch}}(X^{\ReconAwn}_{\ReconEt},Y_{\ReconEt})&\simeq
 \Hom_S^{\mathrm{fpin}}(X^{\ReconAwn}_{\ReconEt},Y_{\ReconEt})
 \end{aligned}
 \tag{\thesection.1}\label{eq-recon-main}
\]
are equivalences of groupoids, the maps being the étale-topos functor and the natural inclusion. Consequently the étale-topos functor is fully faithful on componentwise universally open finite-type $S$-schemes after localization at universal homeomorphisms. \end{theorem} \sourcecredit{For the argument and related work see \citet[Theorem A and Definitions 1.1--1.2]{ReconHSS}.} In words, once reconstruction is known over the function fields of the base, the relative theorem adds no further arithmetic condition. The Nagata and openness hypotheses provide finite normalizations and enough quasi-sections to extend maps out of the generic fibers. The assertion applies to every field class for which $\ReconR$ has been proved. It does not prove $\ReconR$ for an additional field merely by naming that field as a function field.

The theorem is a consequence of Carlson--Stix's method. Their Theorem A proves $\ReconR(k)$ when $k$ is a sub-$p$-adic field, meaning a subfield of a finitely generated extension of $\Q_p$; their Theorem D gives the chivalrous part of \eqref{eq-recon-main} for those generic fields and componentwise universally open targets. The proof below replaces exactly that field input and observes that their argument allows arbitrary finite-type targets and fiberwise pinned maps. Its geometric ingredients are Carlson--Stix's quasi-section theorem, existence theorem for enough normal quasi-sections, and the descent theorems of Carlson--Haine--Wolf.

Holzschuh, Schmidt and Stix recently proved that geometric fibrations over arbitrary quasi-compact quasi-separated bases are universal $\Sigma$-quasifibrations when the orders in the full class $\Sigma$ are invertible on the base \cite[Theorem A and Definitions 1.1--1.2]{ReconHSS}. Their conclusion compares completed étale homotopy types of geometric fibers and homotopy fibers. It applies to morphisms which étale locally admit a smooth proper compactification with the prescribed smooth transverse boundary. The relative reconstruction theorem here recovers all morphisms of small étale topoi; its proof still uses finite normalization, normal quasi-sections and reconstruction of the generic fields. The quasifibration theorem does not supply these inputs or remove the corresponding hypotheses.

\begin{corollary}
Under\label{cor-recon-normal} the hypotheses on $S$ in Theorem~\ref{thm-recon-relative}, if $X,Y$ are normal and componentwise universally open of finite type over $S$, then
\[
 \Hom_S(X,Y)\simeq\Hom_S^{\mathrm{ch}}(X_{\ReconEt},Y_{\ReconEt}),
 \qquad
 \operatorname{Isom}_S(X,Y)\simeq
 \operatorname{Eq}_S(X_{\ReconEt},Y_{\ReconEt}).
\]
\end{corollary}
\sourcecredit{The preceding source comparison uses \citet[Theorem A and Definitions 1.1--1.2]{ReconHSS}. The local statement retains the hypotheses and scope explained there.}

The specialization $S=\ReconSpec(k)$ gives precisely $\ReconR(k)$: every finite-type scheme is componentwise universally open over a field, and fiberwise pinned means pinned. This example also shows why Theorem~\ref{thm-recon-relative} cannot decide its field input by itself.
\section{Proof overview}
Two arithmetic arguments enter at different places. Over a random global fixed field, adjoining prime radicals of two multiplicatively independent elements gives independent finite tests. With probability comparable to $1/\ell$, the two automorphisms fix a common $\ell$th root of the first element and none of the second. A commutator on the radical towers of all conjugates of a chosen element detects its full $\ell$-adic order, also after taking powers of both automorphisms. These facts force a profinite multiple of that class which comes from a field element to have integral coefficient. The powered automorphisms transfer the arithmetic calculation to elements first defined over a finite extension of the fixed field.

To use this calculation for a smooth affine source, pull back the compatible Kummer torsors of the coordinate on the multiplicative group. On a curve, a trace from a map to the projective line isolates a boundary residue. Two evaluations of the trace detect that residue against the class of $2$. The resulting integral residues form a divisor on a smooth compactification. Its class is divisible by every positive integer. Finite generation of the N\'eron--Severi group and Kummer-faithfulness of the Picard variety make this divisor principal. A second application of the same argument then recovers the regular unit. This proves exactly the point-function statement of Carlson--Haine--Wolf.

Henselian fields containing all roots of unity require a different last step. Rational $p$-adic residues determine powers of norm values up to a stable kernel. On passing to a finite extension of the completion, compare an unknown monic norm polynomial at a grid of constants and their conjugates. An injective Jacobian gives algebraic coefficient germs. The comparison with distinct embeddings eliminates derivatives in the conjugate coordinates. This forces descent to the original coordinates, and a second finite projection shows that the point function has a single rational graph. Local Kummer cohomology and Haar measure verify the field hypotheses for the specified subgroups.

Finally, over a relative base, normal quasi-sections extend the map on the generic fibers. The locus on which the comparison of étale objects fails on a geometric fiber is constructible. This suffices to test the comparison at points closed in their fibers, including when the target is nonseparated.
\section{A single Kummer class and the boundary of a compactification}
\label{sec-recon-arithmeticbridge}

Write $\widehat\ReconZ=\prod_\ell\Z_\ell$. For a field $k$ of characteristic zero, $\kappa_k$ denotes the compatible Kummer map from $k^\times$ to $\varprojlim_n k^\times/(k^\times)^n$. Kummer classes are written additively. An element $a\in k^\times$ will be said to satisfy the following condition:
\begin{equation*}
 b\in k^\times,\quad \alpha\in\widehat\ReconZ,\quad
 \kappa_k(b)=\alpha\kappa_k(a)
 \quad\Longrightarrow\quad \alpha\in\ReconZ .\tag{S}\label{eq-recon-oneclass}
\end{equation*}
A perfect field is Kummer-faithful if $\bigcap_n nG(L)=0$ for every finite extension $L$ and every semiabelian variety $G/L$ \cite[Definition 1.1]{ReconAsayama}. In particular the full Kummer map on $L^\times$ is injective.

\begin{theorem}[A one-element criterion]
If\label{thm-recon-oneclass} $k$ is Kummer-faithful of characteristic zero and an element $a\in k^\times$ satisfies \eqref{eq-recon-oneclass}, every finite extension of $k$ satisfies pinned étale reconstruction.
\end{theorem}
\sourcecredit{The preceding source comparison uses \citet[Definition 1.1]{ReconAsayama}. The local statement retains the hypotheses and scope explained there.}

A useful feature of the condition is that it can be tested in $k$ itself. If $E/k$ is finite and $\kappa_E(b)=\alpha\kappa_E(a)$, the norm gives
$\kappa_k(N_{E/k}b)=[E:k]\alpha\kappa_k(a)$ at every finite level. Hence $[E:k]\alpha\in\ReconZ$ and $\alpha\in\ReconQ\cap\widehat\ReconZ=\ReconZ$. The same argument applies whenever the condition is used after a further finite extension.

\begin{lemma}[Integral residues]
Let\label{lem-recon-whole-residues} $k$ admit an element satisfying \eqref{eq-recon-oneclass}. Let $X$ be a smooth geometrically integral variety over $k$ and let $\xi\in\varprojlim_n H^1(X,\mu_n)$. Suppose that for every finite $E/k$ and $x\in X(E)$ its evaluation at $x$ is $\kappa_E(b_x)$ for a single $b_x\in E^\times$. In a smooth compactification of $X$ the residue of $\xi$ at each geometric boundary divisor belongs to the diagonal $\ReconZ\subset\widehat\ReconZ$. \end{lemma} \sourcecredit{The inputs are \citet[Lemma~53.5.2, Tag~0BS6]{C4StacksRiemannRoch2026}; \citet[Proposition~7.4.4 and Remark~7.4.5, pp.~205--206]{C4GilleSzamuelyWeil2006}.} \begin{proof} At\phantomsection\label{lem-recon-whole-residues:proof} level $n$, the residue is the valuation modulo $n$ of a representative of the generic Kummer class. Passing to compatible residues gives an element of $\widehat\ReconZ$. We may extend $k$ finitely to define any finite collection of geometric data.

First let $X$ be a curve. Split its boundary over a finite extension and fix a missing point $q$. There is a rational function $t$ having its only pole at $q$ and vanishing at all the other missing points. Indeed, Riemann--Roch applied to $mq$ minus the sum of these points gives a space of unbounded dimension as $m$ grows. Delete $0,\infty$ and the branch values of the induced finite map to $\mathbf P^1$. The trace of $\xi$ on the remaining open has residue at infinity equal to its residue $r$ at $q$. At each finite level this follows from the divisor-of-norm formula, which multiplies valuations by residue degrees. All points above the newly removed nonzero branch values belonged to $X$, so the residues there vanish. After adjoining the branch values the punctured line has a factorial coordinate ring, and its units are constants times products of its puncture equations. Hence at all levels the traced class has the form $\beta-r\kappa(t)$ for an arithmetic class $\beta$.

Choose $t_0\in k^\times$ so that $t_0,at_0$ are in this open, enlarging the finite ground field as above. The traces at these two points are compatible Kummer classes of actual elements, because the trace multiplies the norms of $b_x$ over the residue fields in each finite étale fiber. Taking their ratio gives a class $-r\kappa(a)$. The finite-extension form of \eqref{eq-recon-oneclass} makes $r$ an integer.

For a divisor in higher dimension choose a smooth geometric point on it away from the other boundary components, then choose a smooth curve transverse at that point. Such a curve is obtained locally by completing a local equation for the divisor to an étale coordinate system and pulling back the corresponding coordinate line. The data descend to a finite extension. The residue of the restricted class equals the original residue at every level. Indeed, in the regular local ring at the chosen point, a generic Kummer representative is a power of the boundary parameter times a unit times an $n$th power: the other height-one valuations are divisible by $n$, and the local ring is factorial. Restrict the unit and parameter to the curve. The curve calculation now gives the assertion.
\end{proof}

\begin{proof}[Alternative proof by reciprocity]

The\phantomsection\label{lem-recon-whole-residues:proof:reciprocity} scalar condition persists after a finite extension.  Indeed, if
$E/k$ has degree $d$ and $\kappa_E(b)=\alpha\kappa_E(a)$, then the
norm gives $\kappa_k(N_{E/k}b)=d\alpha\kappa_k(a)$.  Thus
$d\alpha=m\in\ReconZ$.  Reduction modulo $d$ shows $d\mid m$,
and the torsion-freeness of $\widehat\ReconZ$ gives
$\alpha=m/d\in\ReconZ$.

First suppose that $X=U$ is an open subcurve of a smooth projective
geometrically integral curve $C/E$, and fix a missing rational point
$y\in(C\setminus U)(E)$.  Write $S=C\setminus U$ and let
$r=(r_n)_n\in\widehat\ReconZ$ be the residue at $y$.
Choose a closed point $q\in U$.  For sufficiently large $N$,
Riemann--Roch and duality \cite[Lemma~53.5.2, Tag~0BS6]{C4StacksRiemannRoch2026}
give $H^1(C,\mathcal O_C(Nq-\sum_{s\in S}s))=0$, so the evaluation map
\[
 H^0(C,\mathcal O_C(Nq))\longrightarrow
       \bigoplus_{s\in S}E(s)
\]
is surjective.  Hence there is a rational function $g$ which is regular
and nonzero at every missing point and satisfies
\[
 g(y)=a,\qquad g(s)=1\quad(s\in S\setminus\{y\}).
\]
In particular, $\operatorname{div}(g)=\sum_{x\in U}m_x[x]$ is
supported on $U$.  Fix the actual point values supplied by the
hypothesis at these finitely many closed points, and form
\[
 B=\prod_{m_x\ne0}N_{E(x)/E}(b_x)^{m_x}\in E^\times.
\]
This is one field element, chosen independently of the Kummer level.

At level $n$, represent the generic class of $\xi_n$ by
$F_n\in E(C)^\times$.  Its order at every point of $U$ is a
multiple of $n$.  Multiplication by an $n$th power, using weak
approximation, makes $F_n$ regular and nonzero at every point in
$\operatorname{supp}\operatorname{div}(g)$.  Its fiber there is then
the class of $F_n(x)$, and consequently
\[
 B\equiv\prod_xN_{E(x)/E}(F_n(x))^{m_x}
            \pmod{(E^\times)^n}.
\]
The two divisors have disjoint support, so Weil reciprocity \cite[Proposition~7.4.4 and Remark~7.4.5, pp.~205--206]{C4GilleSzamuelyWeil2006} gives
\[
 \prod_xN_{E(x)/E}(F_n(x))^{\operatorname{ord}_x(g)}
 =\prod_zN_{E(z)/E}(g(z))^{\operatorname{ord}_z(F_n)}.
\]
Every factor on the right coming from $U$ is an $n$th power.
Every factor from $S\setminus\{y\}$ is one.  The remaining factor
is $a^{\operatorname{ord}_y(F_n)}$, whose exponent is $r_n$ modulo
$n$.  We obtain
\[
 \kappa_E(B)=r\kappa_E(a)
\]
at all levels simultaneously.  The finite-extension form of the
scalar condition proves $r\in\ReconZ$.

Now fix a geometric boundary divisor in any dimension.  Choose a
smooth point of that divisor away from the other boundary components,
and enlarge the ground field finitely so that this point and the
chosen local data are defined.  Complete a local equation for the
divisor to an étale coordinate system and pull back the coordinate
line transverse to the divisor.  Take the smooth curve component
through the chosen point and its smooth projective completion.
Properness of the original compactification extends its map from
the local curve to the completion.  The selected point is rational,
and its intersection multiplicity with the divisor is one.

The pulled-back class has actual point values by functoriality.
Its residue equals the original residue.
To check this at level $n$, use factoriality of the regular local
ring: a generic Kummer representative is a power of the boundary
parameter times a unit times an $n$th power, because its other
height-one valuations are divisible by $n$.  The transverse parameter
has order one on the curve and the unit has order zero.  The curve
calculation therefore proves integrality of the given geometric
residue.  Kummer-faithfulness is not required in this argument.
\end{proof}

\begin{lemma}[Divisibility on a proper compactification]
Suppose\label{lem-recon-proper-pic} $k$ is Kummer-faithful of characteristic zero and $Y/k$ is smooth, projective and geometrically integral with a $k$-point. Then $\bigcap_{n\ge1}n\operatorname{Pic}(Y)=0$ and $\varprojlim_n\operatorname{Pic}(Y)[n]=0$, with the usual Tate-module transition maps. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 2.5]{ReconKleiman}; \citet[Theorem 7.4]{ReconNS}; \citet[Theorem 4.18(5)]{ReconCHW}; \citet[Proposition 3.6 and Observation 6.11]{ReconCHW}; \citet[Theorems 1.0.2--3]{ReconWlodarczyk}.} \begin{proof} Let\phantomsection\label{lem-recon-proper-pic:proof} $A=\operatorname{Pic}^0_{Y/k}$, the Picard variety. The rational point identifies line bundles with the $k$-rational points of the Picard scheme \cite[Theorem 2.5]{ReconKleiman}. Dividing $\operatorname{Pic}(Y)$ by $A(k)$ gives a subgroup of the geometric N\'eron--Severi group, which is finitely generated \cite[Theorem 7.4]{ReconNS}. Denote this subgroup by $B$, and let $e$ annihilate its torsion. An element $x$ in every $n\operatorname{Pic}(Y)$ maps to zero in $B$. For each $n$ write $x=en y$. The image of $y$ in $B$ is torsion, so $ey\in A(k)$ and $x\in n A(k)$. Kummer-faithfulness gives $x=0$. For a compatible system $u_n\in\operatorname{Pic}(Y)[n]$, every $u_n$ belongs to all $m\operatorname{Pic}(Y)$ since $u_n=m u_{mn}$. The first assertion gives $u_n=0$ for every $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-oneclass}]
Use\phantomsection\label{thm-recon-oneclass:proof} the criterion of Carlson--Haine--Wolf \cite[Theorem 4.18(5)]{ReconCHW}. It suffices to algebraize the geometric-point function of a pinned morphism $\varphi:X_{\ReconEt}\to(\mathbf G_m)_{\ReconEt}$ with $X$ regular, affine, connected, of finite type, and $x_0\in X(k)$. In characteristic zero $X$ is smooth and geometrically integral: its geometric connected components are disjoint and transitively permuted, while the component of the rational point is fixed. Let $f$ be the point function. By \cite[Proposition 3.6 and Observation 6.11]{ReconCHW} the pullback $\xi$ of the coordinate Kummer class evaluates at each $x\in X(E)$ as $\kappa_E(f(x))$. More explicitly, compose with the relative point $\ReconSpec(E)_{\ReconEt}\to X_{\ReconEt}$. Its composite with $\varphi$ is the relative point associated with $f(x)\in E^\times$, so pullback of each coordinate torsor gives the asserted equality over $E$ itself.

Choose a smooth projective compactification $Y$ by resolving the projective closure, preserving its smooth open $X$ \cite[Theorems 1.0.2--3]{ReconWlodarczyk}. Over a finite Galois extension of $k$ all geometric boundary divisors are defined. Work there temporarily. Lemma~\ref{lem-recon-whole-residues} gives an integral divisor $D$ on $Y$ supported on the boundary, whose coefficients are the residues. At each $n$ choose a generic representative $F_n\in k(Y)^\times$ for $\xi_n$, writing $k$ for the enlarged field. Its unramifiedness on $X$ and the defining residues give
\[
 \operatorname{div}(F_n)=D+n B_n
\]
for an integral divisor $B_n$. Thus $[D]$ belongs to every $n\operatorname{Pic}(Y)$ and is zero by Lemma~\ref{lem-recon-proper-pic}. Choose $g$ with divisor $D$. This function is a unit throughout $X$.

The representatives $F_n/g$ have divisors $nB_n$. Their classes $[B_n]\in\operatorname{Pic}(Y)[n]$ are compatible: the representatives at $mn$ and $n$ differ by an $n$th power, giving $m[B_{mn}]=[B_n]$. Lemma~\ref{lem-recon-proper-pic} again shows $B_n$ is principal for all $n$. Hence $F_n/g$ is a constant times an $n$th power, using that global units on $Y$ are constants. This equality of generic classes holds on $X$ since a finite étale torsor over a normal integral scheme with a rational section has a section. Evaluation at $x_0$ fixes the constant class as that of $c=f(x_0)/g(x_0)$. Thus $\kappa_E(f(x))=\kappa_E(cg(x))$ at every algebraic point over every finite extension of the enlarged field. Kummer injectivity gives $f(x)=cg(x)$. Each conjugate of this regular unit has the same point function by equivariance, and closed geometric points are dense in the reduced source. Hence the unit descends to the original field. The point-function criterion proves reconstruction. All assumptions persist over finite extensions by the norm argument preceding Lemma~\ref{lem-recon-whole-residues}.
\end{proof}

\section{Kummer classes over fixed fields}
\label{sec-recon-twoaut}
We compare the finite prime separation of independent algebraic numbers with the infinite-order test on one fixed prime tower. For finite-level computations below a pair of elements is always sampled with product Haar measure.
\begin{lemma}[Infinite order on subgroups generated by powers]
Outside\label{lem-recon-two-commutator} one Haar-null subset of $G_\ReconQ^2$ the following holds. Given a finite normal number field $F$, $a\in F^\times$ of infinite order, a prime $\ell$ and $d$ a positive multiple of $[F:\ReconQ]$, put $K_{\sigma,d}=\overline\ReconQ^{\langle\sigma_1^d,\sigma_2^d\rangle}$. Then $\kappa_{\ell,K_{\sigma,d}}(a)$ has infinite order. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 5.11]{ReconMilneANT}.} \begin{proof} Choose\phantomsection\label{lem-recon-two-commutator:proof} a finite set of places $S$ supporting $a$. If an $S$-unit of $F$ is an $\ell^n$th power in $F^\times$, its root is an $S$-unit. The finite generation of the $S$-units \cite[Theorem 5.11]{ReconMilneANT} therefore gives $\kappa_{\ell,F}(a)\ne0$ in $H^1(G_F,\Q_\ell(1))$. Its restriction to $G_{F(\mu_{\ell^\infty})}$ is still nonzero. Indeed, on the abelian cyclotomic quotient $\Gamma$ a rational cocycle satisfies
\[
    (\chi(z)-1)c(g)=(\chi(g)-1)c(z).
\]
There is a $z\in\Gamma$ with $\chi(z)\ne1$, so such a cocycle is a coboundary. Inflation--restriction proves the assertion.

Let $I$ be the finite set of conjugates of $a$ over $\ReconQ$. For each $t\in I$ choose compatible $\ell^n$th roots $t_n$ and choose compatible primitive roots of unity $\zeta_n$. Every $\sigma\in G_\ReconQ$ acts on the disjoint union of the root systems by
\[
        \sigma(t_n\zeta_n^j)=(\sigma t)_n\zeta_n^{\,\chi(\sigma)j+v(\sigma)_{\sigma t}} .
\]
Thus $v$ is a crossed homomorphism with linear action $T_\sigma=\chi(\sigma)P_\sigma$ on $\Z_\ell^I$, where $P_\sigma$ permutes the coordinates. Write $W$ for the compact translation subgroup supplied by $G_{F(\mu_{\ell^\infty})}$. Its projection at $a$ is nonzero by the preceding restriction. It is a lattice in its own $\Q_\ell$-span $V$ and is preserved by every $T_\sigma$, since the corresponding field is normal over $\ReconQ$. No linear independence of the conjugates of $a$ is required.

Condition on the restrictions of the two automorphisms to $F(\mu_{\ell^\infty})$. Their two translations are independent Haar variables in cosets of $W$. Put $c_i=\chi(\sigma_i)$. Almost surely $c_i^d\ne1$, because the roots of this equation are finite and the cyclotomic image is infinite. Since $P_{\sigma_i}^d=I$, the translation $w_i$ of $\sigma_i^d$ has distribution on a coset of $N_d(T_{\sigma_i})W$, with $N_d(T)=1+T+\cdots+T^{d-1}$. The identity
\[
       (T_{\sigma_i}-I)N_d(T_{\sigma_i})=(c_i^d-1)I
\]
shows this is again a full lattice in $V$. The commutator of the two powers has trivial linear part, and its translation is
\[
             (1-c_2^d)w_1+(c_1^d-1)w_2 .
\]
Its $a$-coordinate is nonzero almost surely: one summand already has atomless distribution on a coset of a nonzero $\ell$-adic lattice in that coordinate. The commutator belongs to $G_{K_{\sigma,d}}$ and fixes the cyclotomic tower. A coboundary vanishes there, while every nonzero $\Z_\ell$-multiple of the computed cocycle has nonzero value. Remove the countable union of exceptional sets for $F,a,d,\ell$.
\end{proof}
\begin{proposition}[Cyclic Kummer separation]
For\label{prop-recon-separation} almost every $\sigma\in G_{\ReconQ}^2$, the following holds simultaneously for all $a,b\in K_\sigma^\times$ that are multiplicatively independent modulo roots of unity: infinitely many rational primes $\ell$ satisfy
\[
 a\in(K_\sigma^\times)^\ell,
 \qquad b\notin(K_\sigma^\times)^\ell.
\]
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 5.11, p.~90]{ReconMilneANT}.} \begin{proof} First\phantomsection\label{prop-recon-separation:proof} fix a number field $F$ and such a pair $a,b\in F^\times$. Both are $S$-units for a finite set $S$ of primes of $F$. The $S$-unit theorem \cite[Theorem 5.11, p.~90]{ReconMilneANT} implies that their classes are independent in $F^\times/(F^\times)^\ell$ for all sufficiently large $\ell$: a nonzero two-by-two minor of their coordinate matrix in the free $S$-unit lattice remains nonzero modulo those primes. A putative $\ell$th root of an $S$-unit has zero valuation outside $S$, so passing to $F^\times$ creates no further relation. Norm and restriction, whose composite is multiplication by $[F(\mu_\ell):F]$, show that independence persists over $F(\mu_\ell)$.

Exclude finitely many further primes so that the fields $F(\mu_\ell)$ are jointly linearly disjoint over $F$ and have degree $\ell-1$. This follows from the cyclotomic Galois group: the finite field $F\cap\ReconQ^{\mathrm{ab}}$ lies in $\ReconQ(\mu_N)$ for one $N$, and primes dividing $N$ can be discarded. Put
\[
 L_\ell=F(\mu_\ell,a^{1/\ell},b^{1/\ell}).
\]
Kummer theory identifies its Galois kernel over $F(\mu_\ell)$ with $\mathbf F_\ell^2$, on which the cyclotomic quotient acts by scalars. For $\ell>2$, the commutator subgroup is exactly this kernel. Thus the maximal subextension of $L_\ell/F$ abelian over $F$ is $F(\mu_\ell)$.

The extensions $L_\ell/F$ are jointly linearly disjoint. Inductively, a common quotient of $\ReconGal(L_\ell/F)$ and a product of the groups for different primes has commutator subgroup of order dividing both $\ell^2$ and the product of those other prime squares. It is therefore abelian. The common field is then contained in the respective cyclotomic subfields, whose intersection is $F$. This proves the induction; possible divisibilities $\ell\mid(q-1)$ cause no problem because the argument compares commutator subgroups.

For a uniform pair of elements in $\ReconGal(L_\ell/F)$, write $\chi_i\in\mathbf F_\ell^\times$ for its cyclotomic values, and $u_i,v_i\in\mathbf F_\ell$ for the translations of the chosen roots of $a,b$. Conditional on $\chi_1,\chi_2$, all four translations are independent and uniform. Put
\[
 d=(\chi_1-1,\chi_2-1),\quad u=(u_1,u_2),\quad v=(v_1,v_2).
\]
A root of $a$ is fixed by both elements precisely when $u\in\mathbf F_\ell d$; when $d=0$ this means $u=0$. The analogous condition holds for $b$. Hence the probability of a common fixed root of $a$ and no such root of $b$ is
\[
 p_\ell=
 \left(1-\frac1{(\ell-1)^2}\right)\frac1\ell\left(1-\frac1\ell\right)
 +\frac1{(\ell-1)^2}\frac1{\ell^2}\left(1-\frac1{\ell^2}\right).
\]
For $\ell\ge3$ this is at least $1/(2\ell)$. The events for different primes are independent by the preceding linear disjointness. Their probabilities have divergent sum, so almost every pair in $G_F^2$ satisfies infinitely many of them. Equivalently, the probability of avoiding all events beyond a fixed prime is bounded by a product $\prod(1-p_\ell)=0$.

There are only countably many number fields inside $\overline\ReconQ$ and pairs $a,b$ in them. Each exceptional set is null in the open set $G_F^2$, hence null in $G_{\ReconQ}^2$. Remove their countable union. For a pair $a,b$ in the resulting $K_\sigma$, take $F=\ReconQ(a,b)$. Then both $\sigma_i$ fix $F$, and the common-root condition is exactly divisibility in $K_\sigma$. This proves all the quantifiers in the assertion.
\end{proof}

\begin{proposition}[Separation by power pairs]
Fix\label{prop-recon-powerseparation} a finite Galois number field $F/\ReconQ$, elements $a,b\in F^\times$ independent modulo roots of unity, and $d\geq1$ divisible by $|\ReconGal(F/\ReconQ)|$. For almost every $\sigma\in G_{\ReconQ}^2$, infinitely many primes $\ell$ have the following property: an $\ell$th root of $a$ is fixed by both $\sigma_1^d,\sigma_2^d$, whereas no $\ell$th root of $b$ is fixed by both. This holds simultaneously for all such $F,a,b,d$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorems~2.3.1 and~2.3.7, pp.~68 and~70]{C5Durrett2019}; \citet[Theorem~4.1.17, p.~215]{C5Durrett2019}.} For both proofs below, sufficiently large primes also exclude the finitely
many primes at which the pair \(a,b\) loses rank in
\(\Gamma/\Gamma_{\mathrm{tors}}\) modulo the prime. A nonzero
two-by-two minor of the pair's coordinates gives this finite exceptional
set, as in Proposition~\ref{prop-recon-separation}.

\begin{proof}
Put\phantomsection\label{prop-recon-powerseparation:proof} $G=\ReconGal(F/\ReconQ)$, and let $\Gamma\subset F^\times$ be generated by all conjugates of $a,b$. Its quotient by torsion is a lattice of rank $r$. The $S$-unit argument in Proposition~\ref{prop-recon-separation} shows that its image modulo $\ell$th powers has rank $r$ for all sufficiently large $\ell$, both over $F$ and over $F(\mu_\ell)$. Discard primes dividing $|G|$ and a conductor containing the finite field $F\cap\ReconQ(\mu_\infty)$. The fields $F(\mu_\ell)$ are then jointly linearly disjoint over $F$, of degree $\ell-1$.

Set $L_\ell=F(\mu_\ell,\Gamma^{1/\ell})$. This field is Galois over $\ReconQ$. Its group over $F$ has normal subgroup
\[
 V_\ell=\ReconHom(\Gamma/\Gamma_{\mathrm{tors}},\mathbf F_\ell)
\]
and scalar cyclotomic quotient $\mathbf F_\ell^\times$. For $\ell>2$ the derived subgroup is $V_\ell$. The same derived-subgroup argument used in Proposition~\ref{prop-recon-separation} proves joint linear disjointness of the $L_\ell/F$: a common quotient at a new prime and the product of previous primes is abelian, and cyclotomic disjointness then makes it trivial.

The quotient of $\ReconGal(L_\ell/\ReconQ)$ by $V_\ell$ is $G\times\mathbf F_\ell^\times$, of order prime to $\ell$, so the extension splits. Here only the elementary abelian-kernel case of coprime splitting is needed. If a section defines a $2$-cocycle $z$ on a finite group $H$, averaging the cocycle identity gives
\[
 z=\delta b,\qquad b(h)=|H|^{-1}\sum_{x\in H}z(h,x),
\]
when $|H|$ is invertible on the coefficient module. Adjusting the section gives a complement.

In this complement write an element as $(v,g,c)$; its action on $V_\ell$ is $cD_g$, where $D_g$ is the action induced by $g$ on $\Gamma$. Conditional on $(g,c)$, the vector $v$ is uniform. Since $g^d=1$, the translation of its $d$th power is
\[
 N_d(cD_g)v,\qquad N_d(T)=1+T+\cdots+T^{d-1}.
\]
If $c^d\ne1$, this operator is invertible, because
\[
 N_d(cD_g)(cD_g-1)=(c^d-1)I.
\]
Thus the powered translation is still uniform. Its values on $a$ and $b$ are independent uniform coordinates.

Condition on the restrictions of the two random elements to $F$. At distinct primes, the cyclotomic heads and translations are independent by the proved disjointness. When both heads $c_i$ satisfy $c_i^d\ne1$, the two translation vectors for $a,b$ are independent and uniform in $\mathbf F_\ell^2$. Common fixed roots are detected by membership in the line spanned by $(c_1^d-1,c_2^d-1)$. The conditional separating probability on these heads is
\[
 \frac1\ell\left(1-\frac1\ell\right).
\]
The proportion of good heads is at least $(1-d/(\ell-1))^2$, bounded below away from zero for large $\ell$. The independent separating probabilities therefore have divergent sum. The product argument of Proposition~\ref{prop-recon-separation} gives infinitely many occurrences almost surely. There are only finitely many restrictions to $F$ and countably many $F,a,b,d$, proving the simultaneous assertion.
\end{proof}

We can obtain prime independence after adjoining all roots of unity.
The radical extensions then have coprime degrees; the point to check is
that the cyclotomic extension has not removed a Kummer direction.
This gives another application of the Borel--Cantelli method
\cite[Theorems~2.3.1 and~2.3.7, pp.~68 and~70]{C5Durrett2019}.

\begin{proof}[Conditioning on the full cyclotomic extension]

Let\phantomsection\label{prop-recon-powerseparation:proof:cyclotomic} \(\Gamma\subset F^\times\) be generated by all conjugates of
\(a,b\), put \(\Lambda=\Gamma/\Gamma_{\mathrm{tors}}\), and set
\(B=F(\mu_\infty)\).  The \(S\)-unit argument above makes a basis
of \(\Lambda\) independent modulo \(\ell\)-th powers in \(F\)
for every sufficiently large prime \(\ell\).  We exclude the
finitely many primes for which \(F\) contains \(\mu_\ell\).
If \(u\in F^\times\) has an \(\ell\)-th root in \(B\), then
\(F(\mu_\ell,u^{1/\ell})/F\) is abelian.  A nontrivial Kummer
subgroup would have order \(\ell\), and conjugation by a
nontrivial cyclotomic scalar would act nontrivially on it.  Thus
that subgroup is trivial, so \(u^{1/\ell}\in F(\mu_\ell)\).
Taking norms, and using
\(\gcd(\ell,[F(\mu_\ell):F])=1\), shows that
\(u\in(F^\times)^\ell\).  Independence of the basis therefore
persists over \(B\), and Kummer theory identifies
\[
 V_\ell=\operatorname{Gal}(B(\Gamma^{1/\ell})/B)
       =\operatorname{Hom}(\Lambda,\mu_\ell).
\]
These Galois extensions, of pairwise coprime prime-power degrees,
are jointly linearly disjoint.  Their compositum \(M\) satisfies
\[
 \operatorname{Gal}(M/B)=\prod_\ell V_\ell.
\]
Since \(\Gamma\) is stable under \(\operatorname{Gal}(F/\ReconQ)\),
the extension \(M/\ReconQ\) is Galois.  Conditional on the two
restrictions to \(B\), Haar measure on each fiber is the translate
of product Haar measure on this displayed kernel.  In particular,
the radical coordinates are independent across the primes and
between the two sampled elements.  These are compact metrizable
groups, so regular conditional distributions exist
\cite[Theorem~4.1.17, p.~215]{C5Durrett2019}; their Haar description
also follows by checking cylinder sets in the finite quotients.

For a fixed prime let \(g_i=\sigma_i|_F\),
\(c_i=\chi_\ell(\sigma_i)\), and let \(D_{g_i}\) be the action
on the dual lattice.  Conjugation on \(V_\ell\) is
\(A_i=c_iD_{g_i}\), with \(A_i^d=c_i^dI\).
Writing a lift as \(v_is_i\) shows that its \(d\)-th power has
translation
\[
 (I+A_i+\cdots+A_i^{d-1})v_i+w_i,
\]
where \(w_i\) is fixed by the conditioning.  No choice of a
splitting of the finite Galois group is needed.  If \(c_i^d\ne1\),
the identity
\[
 (A_i-I)(I+A_i+\cdots+A_i^{d-1})=(c_i^d-1)I
\]
makes the power-sum operator invertible.  The powered translations
are consequently uniform in \(V_\ell\).

Suppose both \(c_i^d\ne1\).  Each power then has a unique fixed
root on each \(\ell\)-th-root torsor.  If \(t_i\in V_\ell\)
is its translation, the two roots coincide on the torsor of \(u\)
exactly when
\[
 \left(\frac{t_1}{1-c_1^d}-\frac{t_2}{1-c_2^d}\right)(u)=0.
\]
The functional in parentheses is uniform in \(V_\ell\).
After also discarding the finitely many primes at which the independent
pair \(a,b\) loses rank in \(\Lambda/\ell\Lambda\), its two
coordinates give the conditional separation probability
\((\ell-1)/\ell^2\). Such primes divide a nonzero two-by-two
minor of the pair in a basis of \(\Lambda\).

It remains to ensure that the good primes still have a divergent
sum of these probabilities after conditioning.  More generally, if
the sampling field is finitely generated over \(\ReconQ\), its
cyclotomic image has some bounded index \(C\).  Thus
\[
 \Pr(c_1^d=1\text{ or }c_2^d=1)\le \frac{2Cd}{\ell-1},
 \qquad
 \mathbb E\!\left(\sum_{\ell\ \mathrm{bad}}\frac1\ell\right)
 \le 2Cd\sum_\ell\frac1{\ell(\ell-1)}<\infty.
\]
The bad-prime reciprocal sum is finite almost surely.  Since
\(\sum_\ell1/\ell\) diverges, almost every cyclotomic datum
therefore leaves a divergent sum of separation probabilities on
the good primes.  Conditional independence and the second
Borel--Cantelli lemma give infinitely many separations.  Integrating
over the conditioning datum proves the unconditional assertion.
Finally, the fields, elements and positive integers involved form
a countable family, so their exceptional null sets can be removed
simultaneously.
\end{proof}

The roots-of-unity assertion below is a consequence of Jarden's stronger
cyclotomic-degree theorem \cite[Theorem~8.2, p.~124]{ReconJarden75}.
For a finitely generated characteristic-zero field and a generic tuple of at
least two Galois elements, that theorem says that the degree obtained by
adjoining a primitive \(n\)-th root of unity to the fixed field tends to
infinity with \(n\). Jarden proves the required small-image estimates in
finite cyclotomic quotients, applies the summability argument separately to
prime orders and prime powers, and then transfers the result across a
finitely generated extension \cite[pp.~116--120 and 123--124]{ReconJarden75}.
Asayama--Taguchi explicitly recall this result in
\cite[Theorem~3.1(2-ii)]{ReconAT}.

\begin{lemma}[Roots of unity after powers]
For\label{lem-recon-powerroots} almost every $\sigma$, all fields
\[
 K_{\sigma,d}=\overline\ReconQ^{\langle\sigma_1^d,\sigma_2^d\rangle},\qquad d\geq1,
\]
have finite groups of roots of unity. Consequently every finite extension of $K_\sigma$ does too.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Theorem~8.2, p.~124]{ReconJarden75}; \citet[pp.~116--120 and 123--124]{ReconJarden75}; \citet[Theorem~3.1(2-ii)]{ReconAT}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}[Deduction from Jarden's theorem]
Fix\phantomsection\label{lem-recon-powerroots:proof} a pair for which Jarden's degree conclusion holds and write
\(K_\sigma=\overline{\mathbf Q}^{\langle\sigma_1,\sigma_2\rangle}\).
If a primitive root \(\zeta_n\) belongs to \(K_{\sigma,d}\), the images of
\(\sigma_1\) and \(\sigma_2\) in its cyclotomic Galois group commute and
have orders dividing \(d\). Therefore
\[
 [K_\sigma(\zeta_n):K_\sigma]\le d^2.
\]
Jarden's theorem leaves only finitely many such \(n\), for each \(d\).
Thus every \(K_{\sigma,d}\) has a finite group of roots of unity.
If \(E/K_\sigma\) is finite and \(\zeta_n\in E\), the same theorem applies
with the bound
\[
 [K_\sigma(\zeta_n):K_\sigma]\le [E:K_\sigma].
\]
It follows that \(\mu(E)\) is finite as well. The single generic pair chosen
at the start works for all these bounds, so no new exceptional set depending
on the finite extension is required.
\end{proof}

\begin{proof}[Direct probability argument]
For\phantomsection\label{lem-recon-powerroots:alternative} fixed $d$ and an odd prime $\ell$, the probability that both powers fix $\mu_\ell$ is at most $d^2/(\ell-1)^2$. This is summable. For each fixed $\ell$, the $d$-torsion subgroup of $\Z_\ell^\times$ is finite and has Haar measure zero, so the powers do not fix all $\ell$-power roots of unity almost surely. This also deals with $\ell=2$. Only finitely many prime orders occur, each to bounded exponent. Intersect over the countably many $d$.

If $E/K_\sigma$ is finite, choose a finite Galois number field $F$ with $E\subset K_\sigma F$. For $d$ divisible by $|\ReconGal(F/\ReconQ)|$, both powers fix $K_\sigma F$, so $E\subset K_{\sigma,d}$.
\end{proof}
\begin{theorem}[Integral scalars on every nontorsion Kummer class]
Fix\label{thm-recon-two-line} a number field $F_0$ and $e\ge2$. For almost every tuple $\sigma\in G_{F_0}^e$ put $K=\overline\ReconQ^{\langle\sigma_1,\ldots,\sigma_e\rangle}$. For every finite $E/K$, every nontorsion $a\in E^\times$, $b\in E^\times$ and $\alpha\in\widehat\ReconZ$,
\[
  \kappa_E(b)=\alpha\kappa_E(a)\quad\Longrightarrow\quad
        \alpha=m\in\ReconZ,\qquad b=a^m.
\]
No torsion element satisfies \eqref{eq-recon-oneclass}. Every such $E$ satisfies $\ReconR(E)$. \end{theorem} \sourcecredit{The inputs are \citet{ReconAsayama}.} \begin{proof} First\phantomsection\label{thm-recon-two-line:proof} let $F_0=\ReconQ$, $e=2$. Intersect the full-measure sets of Lemma~\ref{lem-recon-two-commutator}, Proposition~\ref{prop-recon-powerseparation} and Asayama's Theorem 1.4 \cite{ReconAsayama}. After fixing any $E,a,b$ as above, take a finite normal number field $F$ containing $a,b$ and generators of $E/K$. For a positive multiple $d$ of $[F:\ReconQ]$, both $\sigma_i^d$ fix $KF$, and hence $E\subset K_{\sigma,d}$. Restrict the given equality to this field. If $a,b$ were independent modulo torsion, Proposition~\ref{prop-recon-powerseparation} would furnish a prime for which $a$ is a power and $b$ is not. This contradicts the finite-level equality. Thus $b^n=a^s$ with $n>0$ and $s\in\ReconZ$, after killing the single root of unity in a dependence. The lemma now gives $n\alpha_\ell=s$ at every prime, because a nonzero scalar in $\Z_\ell$ is an integer power of $\ell$ times a unit. Since $\ReconQ\cap\widehat\ReconZ=\ReconZ$, $\alpha=m$ is an integer. Kummer-faithfulness gives $b=a^m$. Given a torsion element of order $h$, a nonzero scalar in $h\widehat\ReconZ$ supported at a single prime kills its class. It is not an integer, so $b=1$ violates \eqref{eq-recon-oneclass}. Taking $a=2$ gives reconstruction by Theorem~\ref{thm-recon-oneclass}.

The exceptional set just removed has measure zero in each open subgroup $G_{F_0}^2$. For a longer tuple take its first pair and denote that pair's fixed field by $K'$. The compositum $EK'/K'$ is finite. A relation over $E$ remains one over $EK'$, where the result for the first pair determines the integer and the equality of field elements. Asayama's theorem supplies Kummer-faithfulness for almost every tuple of length $e$ over $F_0$, and the one-element criterion again gives reconstruction.
\end{proof}

\begin{proposition}[The procyclic obstruction]
For\label{prop-recon-one-generator} any finitely generated field $F_0$ over $\ReconQ$ and almost every $\sigma\in G_{F_0}$, no element of $\overline F_0^{\langle\sigma\rangle}$ satisfies \eqref{eq-recon-oneclass}.
\end{proposition}
\begin{proof}
Fix\phantomsection\label{prop-recon-one-generator:proof} a prime $\ell$. Almost surely $u=\chi_\ell(\sigma)\ne1$. Every cocycle of the procyclic group with values in $\mu_{\ell^r}$ is determined by its value $v$ at the generator. Multiplication by $u-1$ changes this value to that of the coboundary of $v$. Thus $u-1$ annihilates the entire $\ell$-primary Kummer module. Take the profinite scalar whose $\ell$-coordinate is $u-1$ and whose other coordinates are zero. It is a noninteger and it kills every full Kummer class. Taking $b=1$ violates \eqref{eq-recon-oneclass} for every $a$. For a number-field sampling base, Asayama's theorem still gives Kummer-faithfulness with one generator. The obstruction here is to the scalar criterion.
\end{proof}

The structural isomorphism in a relative topos morphism gives a stronger obstruction than this Kummer calculation. For the necessary direction see also the argument with
\(\ReconGm\) in \cite[B.50, proof, pp.~86--87]{IIIBAOne} and
\cite[B.50, proof, p.~151]{IIIBAOneCont}. The case of the
affine line in \cite[B.144, pp.~283--285]{IIIBAOneCont}
is applied on p.~\pageref{par:iiib-dv-negative} below.
We first record its behavior under finite extensions.

\begin{lemma}[Finite extensions]
If\label{lem-recon-finite-extension} $k$ has characteristic zero and satisfies $\ReconR(k)$, every finite extension $E/k$ satisfies $\ReconR(E)$.
\end{lemma}
\begin{proof}
Let\phantomsection\label{lem-recon-finite-extension:proof} $X,Y$ be finite-type $E$-schemes with $X$ seminormal, and let $\varphi:X_{\ReconEt}\to Y_{\ReconEt}$ be a pinned morphism over $E_{\ReconEt}$. They remain finite type over $k$, and seminormality is unchanged. Forgetting the $E$-structure gives a pinned morphism over $k_{\ReconEt}$. By $\ReconR(k)$ there are a $k$-morphism $f:X\to Y$ and a $k$-relative natural isomorphism $\eta:f_{\ReconEt}\simeq\varphi$.

Write $p_X:X\to\ReconSpec E$ and $p_Y:Y\to\ReconSpec E$. Combining $\eta$ with the specified $E$-structural isomorphism of $\varphi$ gives a $k$-relative isomorphism between $(p_Yf)_{\ReconEt}$ and $(p_X)_{\ReconEt}$. Apply $\ReconR(k)$ to the pair $X,\ReconSpec E$. Its faithfulness implies $p_Yf=p_X$, so $f$ is an $E$-morphism. The discrepancy between the two $E$-structural comparisons for $\eta$ is now an automorphism of $(p_X)_{\ReconEt}$ in the relative Hom-groupoid over $k$. That automorphism is the identity, since $\ReconR(k)$ identifies this groupoid with the discrete set $\Hom_k(X,\ReconSpec E)$. Thus $\eta$ is $E$-relative. The same full faithfulness over $k$ gives uniqueness of $f$ and of every $E$-relative natural isomorphism. This proves $\ReconR(E)$.
\end{proof}

\begin{proposition}[The central obstruction]
Let\label{prop-recon-central-obstruction} $k$ have characteristic zero. If $Z(G_k)\ne1$, the affine line over $k$ has a pinned relative étale-topos automorphism which is not induced by a $k$-scheme morphism. Consequently $\ReconR(k)$ implies that $G_k$ is slim: every open subgroup has trivial center.
\end{proposition} \sourcecredit{The inputs are \citet[Notation 2.2]{ReconCHW}; \citet[Proposition 3.6 and its finite-\'etale-target argument]{ReconCHW}; \citet[Expos\'e~VIII, Theorem~7.9, proof~(a), pp.~398--399]{C5GrothendieckPoints1972}; \citet[Example~2.7 and paragraph~2.8, p.~11]{ReconCHW}.} \begin{proof} Choose\phantomsection\label{prop-recon-central-obstruction:proof} a separable algebraic closure $\Omega$ of $k$ and $1\ne z\in Z(G_k)$. The topos $k_{\ReconEt}$ is the category of discrete continuous $G_k$-sets. Acting by $z$ on every such set defines a natural automorphism $\alpha_z$ of its identity functor: centrality gives equivariance, and naturality follows from equivariance of every map of $G_k$-sets.

Put $X=\mathbf A^1_k$ and let $p:X_{\ReconEt}\to k_{\ReconEt}$ be structural. A relative geometric morphism includes its structural natural isomorphism, and a relative two-isomorphism must respect that isomorphism \cite[Notation 2.2]{ReconCHW}. Keep the identity geometric morphism of $X_{\ReconEt}$ and change its structural comparison by $\alpha_z$. More precisely, in inverse-image form take the comparison $p^*\Rightarrow\mathrm{id}^*p^*$ to be $p^*(\alpha_{z^{-1}})$. Denote the resulting relative morphism by $\Phi_z$. Its inverse uses $z^{-1}$, and its underlying topological map is the identity, so $\Phi_z$ is pinned.

The point function of $\Phi_z$ on $X(\Omega)=\Omega$ is $a\mapsto z(a)$. Here the specified base comparison is essential. For a finite separable $k$-algebra $A$, its geometric fiber is $\Hom_k(A,\Omega)$, on which $\alpha_z$ acts by $\iota\mapsto z\circ\iota$. Transporting a geometric point by $z$ has exactly this action on all constant finite étale objects. Its natural comparison with the original point cancels the inverse action $\alpha_{z^{-1}}$ chosen above. This identifies the composite relative point with $z(a)$. The identification of relative pinned points with actual $\Omega$-points, and its invariance under relative natural isomorphisms, are \cite[Proposition 3.6 and its finite-\'etale-target argument]{ReconCHW}.

If a $k$-morphism $X\to X$ induced $\Phi_z$, its polynomial $F(T)\in k[T]$ would satisfy $F(a)=a$ for every $a\in k$, since $z$ fixes $k$. The field $k$ is infinite, so $F(T)=T$. But $z$ moves some element of $\Omega$, whereas the identity polynomial fixes every element. Relative natural isomorphisms preserve the actual point function, so this is a contradiction. Finally, if $\ReconR(k)$ holds, Lemma~\ref{lem-recon-finite-extension} gives $\ReconR(E)$ for every finite $E/k$. Apply the obstruction to $G_E$, which ranges over the open subgroups of $G_k$, to obtain slimness.
\end{proof}

Grothendieck's description of points of the small étale topos gives a second way to detect the structural twist, without computing its point function. We use its residue-field automorphism group \cite[Expos\'e~VIII, Theorem~7.9, proof~(a), pp.~398--399]{C5GrothendieckPoints1972}; the convention for fiber functors and the resulting group are also stated in \cite[Example~2.7 and paragraph~2.8, p.~11]{ReconCHW}.

\begin{proof}[A residue-field proof of the central obstruction]
For\phantomsection\label{prop-recon-central-obstruction:proof:residue} $1\ne z\in Z(G_k)$, let $\Phi_z$ have underlying geometric morphism $\mathrm{id}_{X_{\ReconEt}}$, where $X=\mathbf A^1_k$, and structural comparison twisted by $z$. Centrality makes this comparison a natural automorphism on continuous $G_k$-sets. Thus $\Phi_z$ is an invertible relative pinned morphism. If it were relatively isomorphic to $f_{\ReconEt}$ for a $k$-morphism $f:X\to X$, forgetting the structural comparison would make the underlying topological map of $f$ the identity. Its polynomial would fix every element of the infinite field $k$, and therefore $f=\mathrm{id}_X$.

Choose a finite Galois extension $L/k$ on which $z$ acts nontrivially. A primitive element realizes $L$ as the residue field of a closed point $x\in X$. Fix the geometric point $\bar x$ using $L\subset\bar k$. A relative isomorphism between $\Phi_z$ and the canonically structured identity would, after composition with $\bar x$, give an automorphism of that point whose image in $G_k$ is $z$ or $z^{-1}$, according to the orientation of the comparison. The point's automorphism group is $G_L$, and its map to the base point group is $G_L\hookrightarrow G_k$. Neither $z$ nor $z^{-1}$ lies in $G_L$, a contradiction. Taking the opposite convention for point categories inverts these elements and leaves the obstruction unchanged. The finite-extension lemma then gives the asserted triviality of the center of every open subgroup.
\end{proof}

\paragraph{A centralizer in the full automorphism group.}
\phantomsection\label{par:iiib-semilinear}
There is a stronger necessary condition in characteristic zero
\cite[F.39--F.40]{IIIB149Push},
\cite[F.6, p.~125]{IIIBQuartic}. If \(\ReconR(k)\) holds,
then for every finite \(E/k\) in an algebraic closure \(\Omega\)
one has
\begin{equation}\label{eq:iiib-semilinear}
         C_{\operatorname{Aut}(\Omega)}(G_E)=1 .
\end{equation}
Indeed, Lemma~\ref{lem-recon-finite-extension} gives \(\ReconR(E)\).
An automorphism \(\sigma\) in this centralizer preserves \(E\)
as a field, since \(E=\Omega^{G_E}\). On \(E[T]\) let the
coefficient map be \(\sigma^{-1}|_E\) and fix \(T\). The
resulting automorphism of the affine line as a scheme gives a
pinned equivalence of topoi. To make it relative, compare the
base pullbacks on a finite \'etale \(E\)-algebra \(A\). On
geometric fibres the comparison is
\[
  \operatorname{Hom}_E(A,\Omega)\longrightarrow
     \{\iota:A\to\Omega:\iota|_E=\sigma^{-1}|_E\},
   \qquad h\longmapsto\sigma^{-1}h .
\]
This is natural and \(G_E\)-equivariant precisely because
\(\sigma\) centralizes \(G_E\), and it extends to continuous
discrete sets by taking unions of finite orbits. This gives
the required isomorphism in the inverse-image convention of
Proposition~\ref{prop-recon-central-obstruction}
\cite[Notation~2.2, pp.~10--11]{ReconCHW}.

At \(a\in\Omega\) the resulting ring map has coefficient map
\(\sigma^{-1}|_E\) and takes \(T\) to \(a\). Transport by
\(\sigma\) cancels the comparison and gives the relative point
\(\sigma(a)\) by \cite[Proposition~3.6, p.~18]{ReconCHW}.
If \(\sigma\) fixes \(E\) pointwise the underlying scheme map
is already the identity and this recovers the central twist.
In general a polynomial inducing this point function fixes the
infinite prime field, hence is the identity. This proves
\eqref{eq:iiib-semilinear}. Equivalently one can work on the
multiplicative group as in \cite[F.6]{IIIBQuartic}. A unit
\(cT^n\) agreeing with the field automorphism takes \(1,2\)
to \(1,2\), forcing \(c=n=1\).

Condition~\eqref{eq:iiib-semilinear} is equivalent to the
conjunction of slimness and the assertion that the natural maps
\(\operatorname{Aut}(E)\to\operatorname{Out}(G_E)\)
are injective for every finite \(E/k\), as in
\cite[F.40]{IIIB149Push}. Indeed, any two extensions of an
automorphism of \(E\) to \(\Omega\) differ by an element of
\(G_E\). If its action is inner, compose one extension with the
inverse inner conjugator to obtain an element of the centralizer.
Conversely a centralizing element restricts to an automorphism
of \(E\) with trivial outer action. If this forces it to fix
\(E\) pointwise, it belongs to \(Z(G_E)\).
For the distinction between the two ambient groups see
Section~\ref{sec:iiib-arcs}. There a choice of two
coefficients at a time lets us exclude the remaining
automorphisms after proving slimness.
Corollary~\ref{cor:iiib-arc-failure} explains why this still
leaves room for a nonalgebraic permutation of points.

\begin{corollary}[Failure for one generator]
Let\label{cor-recon-one-generator-negative} $F_0$ be finitely generated over $\ReconQ$. For Haar-almost every $\sigma\in G_{F_0}$, put $K=\overline F_0^{\overline{\langle\sigma\rangle}}$. Then $\ReconR(E)$ fails for every finite extension $E/K$. If $F_0$ is a number field, these fields $E$ are nevertheless Kummer-faithful almost surely.
\end{corollary} \sourcecredit{The inputs are \citet{ReconAsayama}.} \begin{proof} Fix\phantomsection\label{cor-recon-one-generator-negative:proof} a prime $\ell$. The algebraic closure of $\ReconQ$ in $F_0$ is a number field, so the image of $\chi_\ell:G_{F_0}\to\Z_\ell^\times$ is open. Its torsion subgroup is finite and has Haar measure zero. Thus almost every $\sigma$ has infinite order, and $H=\overline{\langle\sigma\rangle}$ is infinite procyclic. Every open subgroup of $H$ is again infinite procyclic and has nontrivial center. Since $G_K=H$, Proposition~\ref{prop-recon-central-obstruction} proves failure of $\ReconR(E)$ for all finite $E/K$ simultaneously. This conclusion requires only the one full-measure condition on $\sigma$; no further intersection over extensions is needed. When $F_0$ is a number field, intersect with the full-measure set in Asayama's Theorem~1.4 \cite{ReconAsayama}. His Remark~1.6 already distinguishes Kummer-faithfulness from slimness; the structural comparison above turns the nontrivial center into an explicit obstruction to reconstruction.
\end{proof}

The characteristic-zero restriction matters to the obstruction: over $\mathbf F_q$ the central Frobenius point function $a\mapsto a^q$ is induced by the polynomial $T^q$. Centrality also matters, since a noncentral element need not act equivariantly on a finite $G_k$-set.

For instance a map from the split torus $\mathbf G_m^r$ to $\mathbf G_m$ supplied by reconstruction has point function $c\prod_i t_i^{m_i}$. This follows directly from the units of the Laurent polynomial ring. In dimension one a pinned map fixing $1$ is thus $t\mapsto t^m$, including the constant map $m=0$. For $e\ge2$ independent generators the conclusion for all finite extensions of their joint fixed field follows also by algebraic descent (Corollary~\ref{cor-recon-subfields}).

\begin{theorem}[Finitely generated sampling fields]
Let\label{thm-recon-finitely-generated} $F_0$ be any finitely generated field over $\ReconQ$ and let $e\ge2$. For Haar-almost every tuple in $G_{F_0}^e$, its common fixed field $K\subset\overline F_0$ and every finite extension $E/K$ are Kummer-faithful and satisfy $\ReconR(E)$. Moreover the elements of $E^\times$ satisfying \eqref{eq-recon-oneclass} are exactly its elements of infinite order; for each such $a$, the equality $\kappa_E(b)=\alpha\kappa_E(a)$ implies $b=a^\alpha$ with $\alpha\in\ReconZ$. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~8.2, p.~124]{ReconJarden75}; \citet[Theorem~3.1(2-ii)]{ReconAT}; \citet[author version, Theorems~C(b) and~6.2(b), pp.~4 and~20]{ReconJP}; \citet[Proposition 3.3]{ReconAT}; \citet[\S~5.1, Theorem~5.1.1, pp.~72--73]{C4EvertseGyory2016}; \citet[Theorem~5.1.2, p.~73]{C4EvertseGyory2016}; \citet[author Theorem~C(b), p.~4; Theorem~6.2(b), p.~20]{ReconJP}; \citet[Proposition~2.3, author version pp.~2--3]{C5OzekiTaguchi2022}; \citet[Proposition~3.3]{ReconAT}.} \begin{proof} We\phantomsection\label{thm-recon-finitely-generated:proof}\label{thm-recon-jardenreconstructionintro:proof} detail the changes to the arithmetic argument when the transcendence degree of $F_0$ is positive. For a finite extension $F/F_0$, its constant field $C$, the algebraic closure of $\ReconQ$ in $F$, is a number field: the constants have bounded degree by taking a transcendence basis and comparing with the resulting finite extension of a rational function field. Take an integral normal projective model $Y$ of $F/C$. Its global functions are $C$. The divisor sequence makes $F^\times/C^\times$ a subgroup of the free abelian group of prime divisors on $Y$, hence free abelian. The ideal-valuation sequence and Dirichlet's unit theorem likewise make $C^\times/\mu(C)$ free: its quotient by the free group of units modulo torsion is a subgroup of the free abelian group of fractional ideals, and this extension splits. Thus
\[
                        F^\times/\mu(F)\quad\text{is free abelian.}
\]
Indeed, it extends the free quotient $F^\times/C^\times$ by $C^\times/\mu(C)$. This assertion is made over the finite model $F$, before taking its large fixed-field extension.

The finitely generated lattice spanned by a finite set of elements modulo torsion uses only finitely many coordinates of a free basis. Its saturation differs from it by finite index. It follows that the independent classes used in Propositions~\ref{prop-recon-separation} and~\ref{prop-recon-powerseparation} remain independent modulo all sufficiently large primes. It also follows that a nontorsion $a$ gives a nonzero rational $\ell$-adic Kummer class over $F$ at \emph{every} prime $\ell$, as used in Lemma~\ref{lem-recon-two-commutator}. The cyclotomic character has open image since $F\cap\ReconQ(\mu_\infty)\subset C$. The disjointness of cyclotomic layers used in those propositions follows by discarding the primes of a conductor for $C\cap\ReconQ(\mu_\infty)$. In fact, $F$ is regular over $C$, and the unseen tail of cyclotomic fields is disjoint from $C$ and therefore also from $F$. When $F/F_0$ is normal, $F(\mu_\ell)/F_0$ has product group $\operatorname{Gal}(F/F_0)\times\mathbf F_\ell^\times$ for these primes, by comparing degrees. The radical fields built from all conjugates are normal over $F_0$. The commutator-group induction for joint disjointness, and the conditional distributions of the powered translations, now apply unchanged with this finite group and base. The algebraic closure of a finitely generated field of characteristic zero is countable. Thus the countable intersection still gives both separation and infinite order over the subgroups generated by two powers. For $e>2$ use the compositum with the field fixed by the first pair as in Theorem~\ref{thm-recon-two-line}.

It remains to justify Kummer injectivity and reconstruction over all the random fields just obtained. For the abelian part see also p.~\pageref{par:iiib-fixed-abelian}. Jarden's cyclotomic-degree theorem \cite[Theorem~8.2, p.~124]{ReconJarden75}, also recalled in \cite[Theorem~3.1(2-ii)]{ReconAT}, gives finiteness of $\mu(E)$ simultaneously for every finite $E/K$. A torsion element infinitely divisible in $E^\times$ would have roots of all orders in this same finite torsion group, and hence is one. A nontorsion element cannot be infinitely divisible because its class has infinite $\ell$-adic order by the powered commutator computation. This proves $\bigcap_n(E^\times)^n=\{1\}$ for all $E/K$ at once. Jarden--Petersen \cite[author version, Theorems~C(b) and~6.2(b), pp.~4 and~20]{ReconJP} prove that also $\bigcap_n n A(E)=0$ for every abelian variety $A/E$, with precisely this finite-extension quantifier and $e\ge2$. The equivalence in \cite[Proposition 3.3]{ReconAT} now proves Kummer-faithfulness. The integral-scalar calculation in Theorem~\ref{thm-recon-two-line} therefore gives the claimed equality $b=a^m$ over $E$ itself. Apply Theorem~\ref{thm-recon-oneclass} with $a=2$.
\end{proof}

We obtain the required Kummer lattices from Roquette's finite-generation
theorem for arithmetic unit groups
\cite[\S~5.1, Theorem~5.1.1, pp.~72--73]{C4EvertseGyory2016}.
This isolates the arithmetic input to a finite-type ring containing
the finitely many elements under consideration.  The resulting
separation and commutator arguments are the ones proved above.

\begin{proof}[Arithmetic unit groups and compatible division points]

For\phantomsection\label{thm-recon-finitely-generated:proof:units} a finite Galois extension \(F/F_0\), let
\(\Gamma\subset F^\times\) be generated by the chosen elements
and their conjugates.  Choose an integral finite-type
\(\ReconZ\)-algebra with fraction field \(F\) containing these
generators and their inverses, and let \(R\) be its normalization.
Normalization is finite in this setting
\cite[Theorem~5.1.2, p.~73]{C4EvertseGyory2016}, so \(R\) is still
of finite type and \(R^\times\) is finitely generated.  If
\(z\in F^\times\) and \(z^n\in R^\times\), both \(z\) and
\(z^{-1}\) are integral over \(R\); hence \(z\in R^\times\).
All divisibility relations in \(F\) among the elements of
\(\Gamma\) are therefore already relations in this finitely
generated unit group.  The lattice
\(\Gamma/\Gamma_{\mathrm{tors}}\) has finite index in its
saturation in \(F^\times/\mu(F)\).  Its basis is independent
modulo all sufficiently large primes, and its rational
\(\ell\)-adic Kummer classes are independent for every prime
\(\ell\).

The algebraic constant field of \(F\) is a number field, so the
cyclotomic character has open image.  The proof of
Proposition~\ref{prop-recon-powerseparation} by conditioning on
\(F(\mu_\infty)\) now applies with \(F_0\) in place of
\(\ReconQ\): its required finite-rank independence has just been
proved, the finite action is \(\operatorname{Gal}(F/F_0)\), and
its last estimate already permits a bounded cyclotomic index.
For the infinite-order assertion, restrict the independent rational
Kummer classes to \(F(\mu_{\ell^\infty})\).
The cyclotomic cocycle calculation in
Lemma~\ref{lem-recon-two-commutator} makes restriction injective.
Their joint evaluation has compact image spanning the full
rational dual of the lattice, and hence is an open
\(\ReconZ_\ell\)-lattice there.  The power-sum operator and the
nonzero commutator projection in that lemma give infinite order
for every nontorsion class, also at the finitely many primes
excluded from finite separation.  The direct proof of
Lemma~\ref{lem-recon-powerroots} likewise applies with the bounded
cyclotomic index: simultaneous prime-order events have probabilities
at most \((Cd/(\ell-1))^2\), and the torsion of each infinite
\(\ell\)-adic cyclotomic image has measure zero.

There is one simultaneous full-measure set for all these
assertions, because the algebraic closure of \(F_0\) is countable.
For a finite extension \(E/K\), the subgroup \(G_E\) is open
in the group generated by the tuple.  A positive integer divisible
by the exponent of the quotient by its normal core makes every
sampled generator's power belong to \(G_E\).  Increasing that
integer to a multiple of \([F:F_0]\) puts \(E\) and the
coefficient field \(F\) inside the fixed field of the first power
pair.  Thus the preceding separation, infinite-order and torsion
statements apply to all elements over every finite \(E/K\).
The scalar calculation in Theorem~\ref{thm-recon-two-line} then
forces \(\alpha\) to be an integer.  Its equality of actual
elements needs no extra assumption here: a nontorsion element in
the full multiplicative Kummer kernel contradicts infinite order;
a torsion element in that kernel is trivial because \(\mu(E)\)
is finite.  Hence \(b=a^\alpha\).  The same torsion test as in
that theorem excludes every root of unity from condition~(S).

Splitting a torus over a finite extension now gives toral
Kummer-faithfulness.  For the abelian part use Jarden--Petersen's
theorem with its finite-extension quantifier
\cite[author Theorem~C(b), p.~4; Theorem~6.2(b), p.~20]{ReconJP}.
We use Ozeki--Taguchi's compatible-division argument
\cite[Proposition~2.3, author version pp.~2--3]{C5OzekiTaguchi2022},
also recalled in \cite[Proposition~3.3]{ReconAT}.  If
\(1\to T\to G\to A\to0\) is semiabelian over \(E\) and
\(g\in\bigcap_n nG(E)\), its image in \(A(E)\) vanishes.
The finite nonempty sets of \(n\)-division points of \(g\) admit
a compatible family \((g_n)\): any finite collection of
compatibility conditions is supplied by a division point at a
common multiple, so compactness of the product of these finite
sets applies.  For every positive integer \(m\), the image
\(a_n\) of \(g_n\) in \(A(E)\) equals \(m a_{mn}\).
Abelian Kummer-faithfulness makes every \(a_n\) zero.
Thus all \(g_n\) lie in \(T(E)\), and toral
Kummer-faithfulness makes \(g=0\).  We have proved
Kummer-faithfulness over every finite \(E/K\).  Finally,
\(2\in\ReconQ^\times\) is nontorsion and satisfies condition~(S),
so Theorem~\ref{thm-recon-oneclass} gives \(\ReconR(E)\).
\end{proof}

\paragraph{One exceptional set for the abelian part.}
\phantomsection\label{par:iiib-fixed-abelian}
We spell out the passage to all finite extensions in
\cite[Theorem~C(b), p.~4, and Theorem~6.2(b), p.~20]{ReconJP},
using the numbering of the author text of 25 December 2020.
Here the finite extension in which the variety is defined can
itself depend on the tuple. Over a finite extension \(L/F_0\)
in the chosen algebraic closure, first fix a simple abelian
variety \(A/L\) of dimension \(g>0\) and a nontorsion point
\(P\in A(L)\). For all sufficiently large primes \(\ell\)
each of the \(\ell^{2g}\) points \(Q\) with \(\ell Q=P\)
satisfies
\[
                        [L(Q):L]=\ell^{2g}.
\]
This is \cite[Corollary~4.4, p.~15]{ReconJP}.

Here is the Kummer argument behind that degree. We use
\cite[Proposition~3.2 and Lemmas~4.1--4.3, pp.~8, 13--15]{ReconJP},
where the authors credit Ribet for the large-prime surjectivity
argument in characteristic zero \cite{IIIBRibetKummer}.
For all sufficiently large \(\ell\), \(A[\ell]\) is semisimple
as a \(G_L\)-module, its equivariant endomorphisms lift to
\(\operatorname{End}_L(A)\), and
\(H^1(\operatorname{Gal}(L(A[\ell])/L),A[\ell])=0\).
The last assertion makes restriction injective on the
\(\ell\)-Kummer classes by inflation--restriction. Over
\(L(A[\ell])\) the class of \(P\) is a homomorphism
\(\sigma\mapsto\sigma Q-Q\) with \(G_L\)-stable image.
If that image has a nonzero complement, lift the equivariant
projection onto the complement to an endomorphism \(f\).
The class of \(f(P)\) restricts to zero, so \(f(P)\in\ell A(L)\).
But evaluation at \(P\) injects \(\operatorname{End}_L(A)\)
into \(A(L)\), since a nonzero endomorphism of a simple abelian
variety is an isogeny. It remains injective modulo large \(\ell\)
because its cokernel is finitely generated. Thus \(f\) acts by
zero on \(A[\ell]\), a contradiction. All translations therefore
occur over the torsion field, giving the asserted degree already
over \(L\).

For normalized Haar measure on \(G_L^e\), the probability that
the tuple fixes at least one such \(Q\) is at most
\[
               \sum_{\ell Q=P}[L(Q):L]^{-e}
                   =\ell^{-2g(e-1)} .
\]
This tends to zero when \(e\ge2\). The event that \(P\) is
divisible by every integer is contained in each of these events.
No independence between primes is needed. Apply an isogeny to a
product of simple factors to treat general \(A\). A nontorsion
point has nontorsion projection in at least one factor.
For a nonzero torsion point take a prime dividing its order.
Division by arbitrarily high powers of that prime would give
unbounded primary torsion, excluded almost surely by
\cite[Main Theorem~(a), p.~15, and Theorem~2.7, p.~23]{IIIBJacobson}.
See \cite[Lemmas~5.1--5.3, pp.~15--17]{ReconJP}.

For each \(L,A\) remove from \(G_{F_0}^e\) only the exceptional
tuples \emph{in} \(G_L^e\) for the points of \(A(L)\). This is
the null-set inclusion (25) of
\cite[Proposition~5.4, pp.~17--18]{ReconJP}, in the form used
also in \cite[Lemma~2.6, pp.~22--23]{IIIBJacobson}.
Indeed, a null set there still has measure zero in the ambient
group, with measure scaled by \([L:F_0]^{-e}\). The fields,
varieties up to isomorphism and points in question form a
countable family. For a surviving tuple and a point of an
abelian variety over \(K\), descend both the variety and the
point to some finite \(L/F_0\) inside \(K\). The tuple then
belongs to \(G_L^e\), so the assertion for \(L,A\) applies.
This argument imposes no condition of fixing a field of
definition outside \(K\).

Finally, if \(E/K\) is finite and \(A/E\) is abelian, the
restriction of scalars \(\operatorname{Res}_{E/K} A\) is an
abelian variety over \(K\). Indeed \(E/K\) is separable, and
over the algebraic closure the restriction becomes the product
of the conjugate varieties. Its \(K\)-points are \(A(E)\)
\cite[Lemma~6.1 and Theorem~6.2(b), pp.~19--20]{ReconJP}.
This proves the assertion simultaneously over every \(E\).
The compatible division points in the preceding proof are
what allows one to pass from this result and the assertion for
tori to the semiabelian case.

For a finitely generated sampling field \(F_0/\ReconQ\),
Asayama \cite[Conjecture~1.3 and Theorem~1.4, p.~2]{ReconAsayama}
asks for Kummer-faithfulness after every finite extension
of the common fixed field for almost every tuple, and proves it over number fields
for every positive \(e\). Theorem~\ref{thm-recon-finitely-generated}
covers \(e\ge2\) for general \(F_0\). For \(e=1\) the
obstruction in Corollary~\ref{cor-recon-one-generator-negative}
concerns reconstruction.

Use \(H,N\) as in the discussion following
Theorem~\ref{thm-recon-jardenreconstructionintro}.
All the following assertions concern almost every tuple.
Asayama and Taguchi prove Kummer-faithfulness over every finite
extension of \(\overline F_0^{\,N}\) for \(e\ge1\). Their
freeness theorem for semiabelian groups modulo torsion over these
fields assumes \(e\ge2\)
\cite[Theorems~5.2 and 4.1, pp.~12 and 10]{ReconAT}.
Over \(\overline F_0^{\,H}\) itself their
Theorem~5.3 gives trivial multiplicative divisible part for
\(e\ge1\) \cite[p.~12]{ReconAT}. The powered automorphisms in
\cite[Theorems~1.2 and 4.10, pp.~2 and 12]{AIReconstruction20261203}
and \cite[Theorems~1.2 and 4.10, pp.~2 and 12]{IIIBReconTwo}
allow both the element and its scalar relation to be defined
over a finite extension of this latter field.

\section{Scalar point functions and the Albanese}
A field may be tested by scalar functions on all of the multiplicative group. This gives the earlier reconstruction criterion for a Kummer-faithful field even when no distinguished element satisfying \eqref{eq-recon-oneclass} has been specified.

\begin{theorem}[Scalar point functions]
Let\label{thm-recon-scalarbridge} $k$ be Kummer-faithful of characteristic zero. Suppose that for every finite $E/k$ and $G_E$-equivariant function $h:\overline k^\times\to\overline k^\times$ the following implication holds:
\[
 \left.\begin{array}{l}
 \alpha\in\widehat\ReconZ,\\
 \kappa_L(h(t))=\alpha\kappa_L(t)\quad(t\in L^\times,\ L/E\text{ finite})
 \end{array}\right\}\quad\Longrightarrow\quad\alpha\in\ReconZ.
\]
Then $\ReconR(E)$ holds for every finite $E/k$. Under \eqref{eq-recon-oneclass} the implication holds, and $h(t)=t^\alpha$. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~4.18(5)]{ReconCHW}; \citet[Proposition~4.3]{ReconSS}; \citet[Proposition~3.12 and the proof of Proposition~3.14]{ReconCS}; \citet[Corollaries~1.17, 1.23 and 2.2]{C5Skorobogatov2016}; \citet[Theorems~1.0.2--3]{ReconWlodarczyk}; \citet[Lemmas~35.37.1 and~35.35.11]{C5StacksAffineDescent}.} \begin{proof} Use\phantomsection\label{thm-recon-scalarbridge:proof} the curve trace in Lemma~\ref{lem-recon-whole-residues}. After a fixed finite extension $E/k$, there is an open $U$ of the multiplicative group on which the trace has the form $\beta-r\kappa(t)$ and its evaluations are classes of elements $y(t)$ in their respective fields of definition. Choose $t_0\in U(E)$. For $t\in L^\times$, $L/E$ finite, write $t=uv$ with $ut_0,vt_0\in U(L)$. This excludes only finitely many choices of $u\in L^\times$. The element
\[
                 y(ut_0)y(vt_0)/y(t_0)^2
\]
has Kummer class $-r\kappa_L(t)$. It is unique by Kummer-faithfulness, hence independent of the factorization and compatible with further field extension and Galois conjugation. These elements define a single $G_E$-equivariant function on $\overline k^\times$. The hypothesis makes $r$ integral. The transverse-curve and compactification arguments of Lemma~\ref{lem-recon-whole-residues} and Theorem~\ref{thm-recon-oneclass} now complete the proof. If \eqref{eq-recon-oneclass} holds, evaluate the displayed hypothesis at $a$, using norm transfer for $E$, then apply injectivity to $h(t)t^{-\alpha}$ over each finite $L$. 
\end{proof}

The point-function reduction is \cite[Theorem~4.18(5)]{ReconCHW};
the finite geometric Albanese kernel is \cite[Proposition~4.3]{ReconSS}.
Actual-point Kummer compatibility is the interface in
\cite[Proposition~3.12 and the proof of Proposition~3.14]{ReconCS}.
The Barsotti--Weil and Weil-pairing interfaces are
\cite[Corollaries~1.17, 1.23 and 2.2]{C5Skorobogatov2016}.
We give the finite-degree and semiabelian extension arguments explicitly.
We extend the actual point function to the generalized Albanese.
A uniform multisection degree then makes the torus coefficients integral;
Kummer faithfulness removes the remaining abelian extension obstruction.
The resulting algebraic character recovers the original point function.

\begin{proof}[Alternative proof through the generalized Albanese]

Fix\phantomsection\label{thm-recon-scalarbridge:proof:albanese} a finite extension $E/k$ and an algebraic closure $c$ of $E$.
By the stated reduction theorem it suffices to start with a regular
connected affine $E$-scheme $U$, a point $u_0\in U(E)$, and a pinned
geometric morphism
\[
 \varphi:U_{\ReconEt}\longrightarrow(\mathbf G_m)_{\ReconEt}
\]
over $E$, and to construct a regular unit on $U$ inducing its map of
$c$-points. Since the field has characteristic zero, $U$ is smooth.
Connectedness together with the rational point implies geometric
connectedness: the algebraic closure of $E$ in the function field of
the normal integral scheme $U$ embeds in the residue field at $u_0$,
and hence equals $E$. After dividing $\varphi$ by the constant
$\varphi(u_0)\in E^\times$, we may assume its actual point function
$v:U(c)\to c^\times$ satisfies $v(u_0)=1$.

Resolve the projective closure of $U$, preserving its smooth open,
to obtain a smooth projective compactification
\cite[Theorems~1.0.2--3]{ReconWlodarczyk}. Thus the compactification
hypothesis in the Spie\ss--Szamuely input is satisfied.
Let $a:U\to A$ be the generalized Albanese map based at $u_0$.
Thus $A$ is a semiabelian variety with $a(u_0)=0$ and
\begin{equation}\label{eq-recon-alt-scalar-extension}
 0\longrightarrow T\longrightarrow A\longrightarrow B
 \longrightarrow0,
 \end{equation}
where $T$ is a torus and $B$ an abelian variety. In characteristic zero
the tame geometric fundamental group is the full geometric group.
The Albanese map gives a surjection
$\pi_1(U_c)^{\mathrm{ab}}\to TA$ with finite kernel by the cited
Spie\ss--Szamuely theorem. The homomorphism induced by $\varphi$ to
$\widehat{\ReconZ}(1)$ kills that finite kernel, because the target
has no nonzero finite subgroup. It therefore factors as a
$G_E$-equivariant homomorphism
\begin{equation}\label{eq-recon-alt-scalar-tate}
 \lambda:TA\longrightarrow\widehat{\ReconZ}(1).
 \end{equation}
The normalization at $u_0$ removes the arithmetic translation term.
Functoriality of the section Kummer map then gives, for every finite
$F/E$ and $x\in U(F)$,
\begin{equation}\label{eq-recon-alt-scalar-sourcepoint}
 \kappa_F(v(x))=\lambda_*\kappa_F(a(x)).
 \end{equation}
Here one can work at every finite torsion level and pass to the inverse
limit; the identifications are natural for field extension and norm.

\emph{Extending the actual point function.}
The subgroup generated by $a(U(c))$ is all of $A(c)$.
More precisely, there is an $m$ such that the difference-of-sums map
\begin{equation}\label{eq-recon-alt-scalar-generation}
 \rho:U^m\times U^m\longrightarrow A,
 \qquad(\mathbf x,\mathbf y)\longmapsto
 \sum_i a(x_i)-\sum_i a(y_i)
 \end{equation}
is surjective. Here is a justification of the bounded number of
summands. The closures of successive sum-difference images are
irreducible and their dimensions eventually stabilize. The stable
closure is a connected algebraic subgroup containing $a(U)$, hence
is $A$ by the universal property of the Albanese. One such image
therefore contains a dense open subset $O\subset A$. Every translate
of $O$ intersects $O$, so $O-O=A$; doubling the number of summands
gives \eqref{eq-recon-alt-scalar-generation}.

For a representation as in \eqref{eq-recon-alt-scalar-generation}, set
\begin{equation}\label{eq-recon-alt-scalar-pointmap}
 H\left(\sum_i a(x_i)-\sum_i a(y_i)\right)
       =\prod_i v(x_i)/v(y_i).
 \end{equation}
This is well defined. A relation between two such representations is
defined over a finite extension $F/E$. By \eqref{eq-recon-alt-scalar-sourcepoint} the Kummer class of
the corresponding product is zero, and Kummer faithfulness of $F$
makes the product equal to $1$. Thus $H:A(c)\to c^\times$ is a
group homomorphism, is $G_E$-equivariant, and satisfies $H(a(x))=v(x)$.

It is crucial that an expression for $a\in A(F)$ in \eqref{eq-recon-alt-scalar-generation} need not be
defined over $F$. Thus \eqref{eq-recon-alt-scalar-pointmap} alone does not justify exact Kummer
compatibility over every field of definition. We now supply a uniform
bound for this discrepancy.

For any surjective finite-type morphism $V\to W$ of varieties there
is a finite locally closed stratification $W=\coprod W_i$ such that
over each $W_i$ there is a finite flat multisection of positive degree
$d_i$. Indeed, choose a closed point of a nonempty generic fiber,
spread its finite residue extension to the closure of that point, and
shrink the integral component of the base until the resulting
quasi-section is finite flat. Remove these dense open strata and
repeat on the lower-dimensional complement. Noetherian induction
finishes after finitely many steps. Apply this to \eqref{eq-recon-alt-scalar-generation}, and put
$N=\operatorname{lcm}_i(d_i)$.

If $F/E$ is finite and $b\in A(F)$ lies in $W_i$, the multisection
over $b$ gives closed points with residue fields $F_j/F$ and positive
multiplicities $e_j$, with $\sum_j e_j[F_j:F]=d_i$.
Each such point is an expression for $b$ in \eqref{eq-recon-alt-scalar-generation}, so \eqref{eq-recon-alt-scalar-sourcepoint}--\eqref{eq-recon-alt-scalar-pointmap} give
exact compatibility over $F_j$. Restriction followed by corestriction
is multiplication by $[F_j:F]$ at every finite Kummer level.
Summing with the multiplicities and passing to the inverse limit
therefore proves
\begin{equation}\label{eq-recon-alt-scalar-degree}
 N\bigl(\kappa_F(H(b))-\lambda_*\kappa_F(b)\bigr)=0
 \quad(b\in A(F),\ F/E\text{ finite}).
 \end{equation}
The same integer $N$ works for all $F$ and $b$.

\emph{Integral torus coefficients.}
Pass to a finite Galois extension $E'/E$ that splits $T$.
Write $T_{E'}\simeq\mathbf G_m^r$. The restriction of $\lambda$ to
$TT$ is a row $(\alpha_1,\ldots,\alpha_r)$ with
$\alpha_j\in\widehat{\ReconZ}$. Let $i_j:\mathbf G_m\to T$ be
the $j$-th coordinate and put $h_j(t)=H(i_j(t))$. This is a
$G_{E'}$-equivariant function on $c^\times$. Equation \eqref{eq-recon-alt-scalar-degree} says
\[
 \kappa_F(h_j(t)^N)=N\alpha_j\,\kappa_F(t)
 \quad(t\in F^\times,\ F/E'\text{ finite}).
\]
The scalar hypothesis of the theorem, applied to $h_j^N$, yields
$N\alpha_j\in\ReconZ$. Since $\alpha_j\in\widehat{\ReconZ}$,
this implies $\alpha_j\in\ReconZ$: if $N\alpha_j=m\in\ReconZ$,
the integer $m$ is divisible by every prime power dividing $N$, so
$N\mid m$ in $\ReconZ$. Consequently $\lambda|_{TT}$ is the Tate
module of the algebraic character
\begin{equation}\label{eq-recon-alt-scalar-character}
 \chi:T_{E'}\longrightarrow\mathbf G_m,
 \qquad(t_1,\ldots,t_r)\longmapsto\prod_jt_j^{\alpha_j}.
 \end{equation}

\emph{The obstruction to extending the character.}
Push out \eqref{eq-recon-alt-scalar-extension} along $\chi$. We get a semiabelian extension
\begin{equation}\label{eq-recon-alt-scalar-pushout}
 0\longrightarrow\mathbf G_m\longrightarrow A_\chi
 \longrightarrow B_{E'}\longrightarrow0.
 \end{equation}
The pair consisting of $\lambda:TA\to\widehat{\ReconZ}(1)$
and the identity on the new torus induces a retraction
$r:TA_\chi\to\widehat{\ReconZ}(1)$ of its toric inclusion.
By Barsotti--Weil, the class of \eqref{eq-recon-alt-scalar-pushout} is an element
$b_\chi\in B^\vee(E')$.

For each positive integer $n$, reduction of $r$ gives a retraction
$r_n:A_\chi[n]\to\mu_n$ over $E'$. Its kernel $H_n$ projects
isomorphically to $B[n]$. Form the quotient $A_\chi/H_n$. To justify its existence here, regard
$A_\chi\to B$ as a $\mathbf G_m$-torsor. The lift
$H_n\simeq B[n]$ gives a descent datum along the finite faithfully
flat map $[n]:B\to B$. Effective descent for affine morphisms and descent of group
operations give the quotient and its $\mathbf G_m$-torsor structure
over $B/B[n]\simeq B$
\cite[Lemmas~35.37.1 and~35.35.11]{C5StacksAffineDescent}. It is a semiabelian variety, and the natural map of
extensions has identity on $\mathbf G_m$ and the multiplication map
$[n]:B\to B$ on the abelian quotient. Indeed
$H_n\cap\mathbf G_m=0$, and $H_n\to B[n]$ is an isomorphism.
The corresponding square of extensions is cartesian: a lift with
prescribed image in $B$ can be adjusted uniquely by $H_n$.
It follows that \eqref{eq-recon-alt-scalar-pushout} is the pullback along $[n]$ of the extension
defined by $A_\chi/H_n$. Under Barsotti--Weil, this pullback is
multiplication by $n$ on $B^\vee(E')$. Hence
\[
 b_\chi\in nB^\vee(E')\quad\text{for every }n\ge1.
\]
Kummer faithfulness of $E'$ implies $b_\chi=0$. Thus \eqref{eq-recon-alt-scalar-pushout} splits,
and \eqref{eq-recon-alt-scalar-character} extends to a character
$\widetilde\chi:A_{E'}\to\mathbf G_m$.

The difference $\lambda-T\widetilde\chi$ vanishes on $TT$ and
therefore factors through $TB$. The Weil pairings identify
\begin{equation}\label{eq-recon-alt-scalar-dualvanishing}
 \Hom_{G_{E'}}(TB,\widehat{\ReconZ}(1))
       =(TB^\vee)^{G_{E'}}=0.
 \end{equation}
For completeness, the last zero also follows directly from Kummer
faithfulness. A nonzero invariant $\ell$-adic Tate vector would
give a compatible sequence of rational $\ell$-power torsion points.
Any nonzero member of this sequence is divisible in $B^\vee(E')$
by every power of $\ell$, using later members of the sequence, and
by every integer prime to $\ell$, since those integers act
invertibly on the $\ell$-primary torsion. It would be a nonzero
element of $\bigcap_n nB^\vee(E')$, a contradiction. Thus
$\lambda=T\widetilde\chi$.

Returning to \eqref{eq-recon-alt-scalar-sourcepoint}, for any $x\in U(c)$ choose a finite extension
$F/E'$ containing $x$. Kummer faithfulness gives
$v(x)=\widetilde\chi(a(x))$. The regular unit
$\widetilde\chi\circ a$ on $U_{E'}$ consequently has the
$G_E$-equivariant point map $v$. Its Galois conjugates agree on all
$c$-points, hence agree as regular functions on the reduced scheme
$U_c$. It descends to a regular unit on $U$. Restoring the constant
$\varphi(u_0)$ gives the required map $U\to\mathbf G_m$.
The Carlson--Haine--Wolf reduction now proves $\ReconR(E)$.
Since $E/k$ was arbitrary, this proves the first assertion for every
finite extension.

\emph{The one-class hypothesis.}
Suppose (S) holds for a fixed $a\in k^\times$. If a function $h$ and
$\alpha\in\widehat{\ReconZ}$ satisfy the hypothesis over a
finite $E/k$ of degree $d$, evaluate at $a$ and corestrict to $k$:
\[
 \kappa_k\bigl(N_{E/k}h(a)\bigr)
       =d\alpha\,\kappa_k(a).
\]
Condition (S) gives $d\alpha\in\ReconZ$, and the same elementary
divisibility argument as above gives $\alpha\in\ReconZ$.
For $t\in c^\times$ choose a finite $L/E$ containing $t$.
Equivariance puts $h(t)$ in $L^\times$; multiplicative Kummer
injectivity then gives $h(t)=t^\alpha$. This also proves the stated
pointwise conclusion.
\end{proof}

The same point functions carry more information when the source has a nontrivial Albanese. For a semiabelian variety $G$, write $TG=\varprojlim_nG[n](\overline k)$. The generalized Albanese $j:X\to G$ of a smooth geometrically integral pointed quasi-projective variety is universal for pointed maps to semiabelian varieties. Its image generates $G$. In characteristic zero the tame and full geometric fundamental groups agree. With a smooth projective compactification, Spie\ss--Szamuely's Proposition~4.3 gives a surjection from the geometric abelianized fundamental group onto $TG$ with finite kernel \cite{ReconSS}. Hence
\begin{equation}\label{eq-recon-albcomparison}
        H^1(X_{\overline k},\widehat\ReconZ(1))=
          \operatorname{Hom}_{\rm cts}(TG,\widehat\ReconZ(1)).
\end{equation}
The following argument extends Carlson--Stix's use of the generalized Jacobian for curves \cite[Proposition 3.14]{ReconCS}.
\begin{lemma}[Kummer restriction and abelian weights]
Suppose\label{lem-recon-kummerrestriction} every finite extension of a characteristic-zero field $k$ is Kummer-faithful. For finite $L/E/k$, restriction on $H^1(-,\widehat\ReconZ(1))$ is injective. For any abelian variety $A/E$,
\[
 \Hom_{G_E}(TA,\widehat\ReconZ(1))=0. \] \end{lemma} \sourcecredit{The inputs are \citet{ReconSS}; \citet[Proposition 3.14]{ReconCS}.} \begin{proof} For\phantomsection\label{lem-recon-kummerrestriction:proof} every prime $\ell$, a nonzero invariant vector in $T_\ell\mathbf G_m$ would give a nonzero divisible $\ell$-primary torsion subgroup of $E^\times$. It is divisible by every integer, since multiplication by primes other than $\ell$ is invertible. This contradicts Kummer-faithfulness. The same argument gives $(T_\ell A^\vee)^{G_E}=0$. Perfect Weil pairing identifies this last module with $\Hom_{G_E}(T_\ell A,\Z_\ell(1))$, proving the second assertion.

For restriction, replace $L$ by its finite Galois closure. A continuous cocycle which becomes a coboundary on $G_L$ may be modified to vanish there. If $c|_{G_L}=0$, normality and the cocycle identity imply $u c(g)=c(g)$ for every $u\in G_L$, $g\in G_E$. Hence $c(g)\in\widehat\ReconZ(1)^{G_L}=0$. This proves the first assertion. It does not assert injectivity of finite-level Kummer restriction.
\end{proof}

\begin{lemma}[Extending the point function]
Under\label{lem-recon-albpointfunction} the hypotheses of Lemma~\ref{lem-recon-kummerrestriction}, let $X/k$ be smooth geometrically connected and quasi-projective with $x_0\in X(k)$, and let $j:X\to G$ be its generalized Albanese based at $x_0$. For a pinned relative morphism $\varphi:X_{\ReconEt}\to(\mathbf G_m)_{\ReconEt}$, put $c=\varphi(x_0)$ and $b(x)=\varphi(x)/c$. There are a $G_k$-equivariant homomorphism $\beta:TG\to\widehat\ReconZ(1)$ and a unique $G_k$-equivariant group homomorphism
\[
 h:G(\overline k)\longrightarrow\overline k^\times
\]
with $h(j(x))=b(x)$. For every finite $E/k$ and $t\in G(E)$ they satisfy
\[
 \kappa_E(h(t))=\beta_*\kappa_{G,E}(t). \tag{\thesection.2}\label{eq-recon-albpointkummer}
\]
\end{lemma}

\begin{proof}
Pull\phantomsection\label{lem-recon-albpointfunction:proof} back the universal Kummer system of $\mathbf G_m$, and subtract the constant class $\kappa(c)$. Its value at $x_0$ is zero. The geometric class factors through $TG$ by \eqref{eq-recon-albcomparison}. The base-point splitting of the arithmetic fundamental group, or the Hochschild--Serre edge sequence with evaluation at $x_0$, gives a unique $G_k$-equivariant map $\beta$ and the identity
\[
 \kappa_E(b(x))=\beta_*\kappa_{G,E}(j(x))
 \qquad(x\in X(E)). \tag{\thesection.3}\label{eq-recon-sourcepointkummer}
\]
All coefficient sheaves are identified by the structural isomorphism over $k_{\ReconEt}$.

The set $j(X(\overline k))$ generates $G(\overline k)$ as an abstract group. Its differences generate $G$ algebraically by the universal property. A sufficiently long sum of those differences is constructible and dense, so contains a nonempty open subset. A subgroup containing a nonempty open subset of a connected algebraic group contains every point, by intersecting that open subset with its translates.

If $\sum_i n_i j(x_i)=0$, choose a finite extension $L/k$ containing all $x_i$. Equation~\eqref{eq-recon-sourcepointkummer} gives
\[
 \kappa_L\!\left(\prod_i b(x_i)^{n_i}\right)=0.
\]
Kummer-faithfulness of $L$ makes the product equal to one. Thus the proposed values define a unique homomorphism $h$ on $G(\overline k)$. It is Galois-equivariant, and so takes $G(E)$ into $E^\times$ for every finite $E/k$.

For $t\in G(E)$ choose an expression in the generators over some finite $L/E$. Equation~\eqref{eq-recon-sourcepointkummer} proves \eqref{eq-recon-albpointkummer} after restriction to $L$. Lemma~\ref{lem-recon-kummerrestriction} descends it to $E$. We have not assumed that $X(E)$ generates $G(E)$.
\end{proof}
\section{Geometric inputs and extension from the generic fiber}

This section records the precise geometric results used in the argument. They hold independently of the field reconstruction hypothesis.

A \emph{normal quasi-section} of $X\to S$ is a map $q:W\to X$ such that $W$ is normal and $W\to S$ is quasi-finite, with every irreducible component of $W$ dominant over an irreducible component of $S$. The source has \emph{enough normal quasi-sections} if every point closed in a fiber over $S$ lies in the image of one. In the following four statements we work in the relative category of coherent étale topoi of the noetherian finite-type schemes under consideration. All morphisms and all pullbacks obey the specified structural isomorphism. Statements and proofs are in \cite[\S\S2,5,6]{ReconCS}; the site and descent results originate in \cite{ReconCHW}.

\begin{enumerate}[label=(G\arabic*),leftmargin=*]
\item\label{G1} A chivalrous morphism is fiberwise pinned. A fiberwise pinned morphism remains so after restriction along a quasi-compact separated étale object of the target. For every geometric morphism here, inverse images of these objects are represented by quasi-compact separated étale schemes. See \cite[Remarks 2.1, 5.3 and Recollection 2.3]{ReconCS} and \cite[Theorem A.8 and Corollary A.9]{ReconCHW}.
\item\label{G2} If $W$ is normal and quasi-finite over a noetherian base $S$, its component function fields are perfect, and $Y$ is of finite type over $S$, then every fiberwise pinned morphism $W_{\ReconEt}\to Y_{\ReconEt}$ over the base is induced by a unique scheme morphism. See \cite[Corollary 5.7]{ReconCS}.
\item\label{G3} A componentwise universally open finite-type scheme over a noetherian Nagata geometrically unibranch base has a finite normalization; that normalization and its quasi-compact étale opens are componentwise universally open and have enough normal quasi-sections. See \cite[Propositions 6.4 and 6.8]{ReconCS}.
\item\label{G4} If $S$ is quasi-compact and quasi-separated, $X,Y$ are of finite presentation over $S$, and $X$ is reduced, then scheme maps $X\to Y$ are distinguished by their relative étale-topos maps. Relative pinned or fiberwise pinned Hom-groupoids in the noetherian setting here have no nonidentity automorphisms. See \cite[Lemma 5.4, Remark 2.2 and \S5]{ReconCS}. For the first assertion see the proof on p.~\pageref{par:iiib-fibre-points}.
\end{enumerate}

For the normal quasi-sections in our application of \ref{G2}, the generic fibers of $W$ are finite extensions of perfect fields. A pinned topos point gives a scheme point there. Its graph extends across codimension one because a valuation ring admits no proper local overring in its fraction field dominating it, and normality then extends affine coordinates across the remaining codimension-two set. That proof does not assume reconstruction of arbitrary positive-dimensional varieties over the function field. This is the reason \ref{G2} can be used without circularity here.

\begin{proposition}
Assume\label{prop-recon-extend} the hypotheses on $S$ in Theorem~\ref{thm-recon-relative}. Let $X$ be normal, componentwise universally open and of finite type over $S$, and let $Y$ be any finite-type $S$-scheme. Every fiberwise pinned geometric morphism
\[
 \varphi:X_{\ReconEt}\longrightarrow Y_{\ReconEt}
\]
over $S_{\ReconEt}$ determines a unique scheme map $f:X\to Y$ whose restriction along every normal quasi-section $q:W\to X$ induces $\varphi q_{\ReconEt}$.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma 2.9]{ReconCHW}.} \begin{proof} Let\phantomsection\label{prop-recon-extend:proof} $S_0$ be the disjoint union of the generic points of $S$. A subscript $0$ denotes its pullback. Pullback of étale topoi along a point agrees with taking the fiber \cite[Lemma 2.9]{ReconCHW}. Since $X_0$ is normal and each $k(\eta)$ satisfies $\ReconR$, the fiberwise pinned map $\varphi_0$ is induced by a unique $S_0$-morphism $f_0:X_0\to Y_0$.

For a normal quasi-section $q:W\to X$, input~\ref{G2} gives a unique map $f_q:W\to Y$ inducing $\varphi q_{\ReconEt}$. Its component function fields have characteristic zero, since the components dominate components of $S$. On the generic fiber, faithfulness of scheme maps, or \ref{G4}, gives
\[
 f_q|_{W_0}=f_0q_0. \tag{\thesection.1}\label{eq-recon-qs}
\]

First assume $S$ and $Y$ affine. We may work component by component on the normal source $X$, so suppose it integral. Each component dominates a component of $S$, and $X_0$ is schematically dense in $X$. Let $\Gamma$ be the reduced closure of the graph of $f_0$ in $X\times_S Y$. Its projection $\pi:\Gamma\to X$ is birational. For every quasi-section, the map $(q,f_q):W\to X\times_S Y$ lands in $\Gamma$: this holds on the dense generic fiber by \eqref{eq-recon-qs}, hence on $W$. Thus the image of $\pi$ contains every fiberwise closed point of $X$ by \ref{G3}.

The image of $\pi$ is constructible. Its complement, if nonempty, meets a fiber in a nonempty constructible subset of a scheme of finite type over a field. Such a subset contains a closed point of that fiber, a contradiction. Hence $\pi$ is surjective.

Let $x\in X$ have codimension one and choose $z\in\Gamma$ above it. Birationality gives local inclusions
\[
 \mathcal O_{X,x}\ \subseteq\ \mathcal O_{\Gamma,z}\ \subseteq\ K(X).
\]
The first is local. The normal noetherian local ring $\mathcal O_{X,x}$ is a discrete valuation ring. If an element of the larger local ring had negative valuation, its inverse would belong to the maximal ideal of $\mathcal O_{X,x}$ and hence to the maximal ideal of $\mathcal O_{\Gamma,z}$, which is impossible for an inverse of an element of that ring. The local rings are therefore equal.

Every affine coordinate of $Y$ pulled back by $f_0$ is consequently regular at every codimension-one point of $X$. On a normal noetherian integral scheme, a rational function regular at all codimension-one points is regular on every affine open. The coordinate functions give $f:X\to Y$. The relations defining $Y$ hold because they hold on the dense generic fiber. The maps $fq$ and $f_q$ agree by \eqref{eq-recon-qs} and separatedness of the affine target. Uniqueness follows in the same way.

For arbitrary $S,Y$, cover the base by affine opens and the target over each such open by affine opens $V_i$. Put $U_i=\varphi^*V_i$, a Zariski open of $X$. These opens cover $X$, and the preceding argument constructs $f_i:U_i\to V_i$.

On $U_i\cap U_j$, the maps $f_i,f_j$ agree with $\varphi$ at every fiberwise closed point: choose a normal quasi-section through that point and use their defining property. It follows that $f_i$ maps the intersection into $V_i\cap V_j$, and likewise for $f_j$. Indeed, a nonempty inverse image of the closed complement would meet some fiber in a nonempty closed subset, hence would contain a fiberwise closed point. The target $V_i\cap V_j$ is separated over the relevant affine base, since it is open in the affine scheme $V_i$. Equality on the dense generic fiber now gives equality on $U_i\cap U_j$. Thus the $f_i$ glue to $f$.

Its required property on quasi-sections holds locally on their sources, so holds globally. For uniqueness, any two candidate maps agree on all fiberwise closed points by \ref{G4} applied to the quasi-sections. They therefore have the same inverse images of affine target opens; on each such open they agree on the schematically dense generic fiber and hence agree. This proves uniqueness without imposing separatedness on $Y$.
\end{proof}

\section{Recovering the topos morphism and descent}

We now check that the map constructed above induces the whole geometric morphism. We will use the following elementary fact to detect a comparison of étale objects on sufficiently many fibers.

The ingredients in the constructible-locus argument are Chevalley's theorem
and the characterization of an étale universally injective morphism as an
open immersion \cite[Tags 054K and 025G]{ReconStacksConstructible}.
Their combination gives the failure locus needed in the proof
of Carlson and Stix \cite[Proposition~6.16]{ReconCS}.
Counterexample~\ref{rem-recon-nonclosed} explains why
constructibility is the useful condition here.

\begin{lemma}
Let\label{lem-recon-constructible} $X$ be noetherian, and let $a:U\to V$ be a morphism between quasi-compact separated étale $X$-schemes. The set of points $x\in X$ where $a$ fails to give a bijection on the geometric fiber is constructible. If this set is empty, $a$ is an isomorphism.
\end{lemma}

\begin{proof}
The\phantomsection\label{lem-recon-constructible:proof} morphism $a$ is étale. Its image is open in $V$, so the points where a geometric fiber is not surjective form the image in $X$ of the closed complement $V\setminus a(U)$. The points where a geometric fiber is not injective form the image in $X$ of
\[
 (U\times_V U)\setminus\Delta_U.
\]
The diagonal is open and closed, since $a$ is separated and étale. Both displayed sources are of finite type over the noetherian scheme $X$. Chevalley's theorem makes their images constructible, and their union is the required set. If it is empty, $a$ is surjective and universally injective. An étale universally injective map is an open immersion; surjectivity makes it an isomorphism.
\end{proof}

\begin{counterexample}
The\label{rem-recon-nonclosed}\label{rem-recon-nonclosed:proof} exceptional set need not be closed. For $X=\mathbb A^1_k$, let $U=X$, let $V=X\amalg D(t)$, where $D(t)$ is the complement of the origin, and embed $U$ as the first summand. The geometric fiber map is bijective at the origin and fails to be surjective everywhere else. Thus its exceptional set is $D(t)$. In the proof of \cite[Proposition~6.16, p.~24,
after (6.17)]{ReconCS} constructibility suffices in place of
closedness. If the exceptional set is nonempty, intersect it with
a fibre of \(X\to S\) that it meets. This nonempty constructible
subset contains a point closed in the fibre, since the fibre is
of finite type over a field. This is the point needed in the
argument by normal quasi-sections.
\end{counterexample}

\begin{lemma} In\label{lem-recon-topos} Proposition~\ref{prop-recon-extend}, the map $f$ satisfies $f_{\ReconEt}\simeq\varphi$ over $S_{\ReconEt}$. \end{lemma} \sourcecredit{The inputs are \citet[Lemma 6.10 and Proposition 6.11]{ReconCS}; \citet[Theorem 4.1 and Proposition 4.8]{ReconCHW}; \citet[Proposition 6.11]{ReconCS}; \citet[Lemma 6.10]{ReconCS}.} \begin{proof} The\phantomsection\label{lem-recon-topos:proof} assertion is local on the target and source through corresponding Zariski open subtopoi. We may assume $S,Y$ affine. For every quasi-compact separated étale $V\to Y$, put $U=\varphi^*V$. The induced map $\varphi_V:U_{\ReconEt}\to V_{\ReconEt}$ is fiberwise pinned by \ref{G1}. The source $U$ is normal and componentwise universally open, so Proposition~\ref{prop-recon-extend} gives a scheme map $f_V:U\to V$ agreeing with $\varphi_V$ on normal quasi-sections.

The two maps $U\to Y$, given by $f$ after $U\to X$ and by $f_V$ after $V\to Y$, agree on the generic fiber by reconstruction over the fields $k(\eta)$. Since $Y$ is separated and that fiber is schematically dense, the maps agree. Hence there is a natural candidate
\[
 \gamma_V:U\longrightarrow X\times_Y V. \tag{\thesection.1}\label{eq-recon-gamma}
\]
It is a morphism of étale $X$-schemes.

For every normal quasi-section $q:W\to X$, the equality $(fq)_{\ReconEt}\simeq\varphi q_{\ReconEt}$ identifies their inverse images of $V$:
\[
 W\times_X U\simeq W\times_Y V. \tag{\thesection.2}\label{eq-recon-pullback}
\]
The map to $U$ from the left side is again a normal quasi-section. Its maps to $V$ coming from $f_V$ and from \eqref{eq-recon-pullback} induce the same relative topos morphism; input~\ref{G4} makes them equal. Consequently \eqref{eq-recon-pullback} is precisely the base change of $\gamma_V$.

Enough quasi-sections show that $\gamma_V$ is an isomorphism on every geometric fiber above a fiberwise closed point of $X\to S$. By Lemma~\ref{lem-recon-constructible}, the exceptional set is constructible. If it were nonempty, its intersection with an appropriate fiber of $X\to S$ would contain a closed point. This contradicts the preceding paragraph. The same lemma therefore makes $\gamma_V$ an isomorphism.

For a morphism $V\to V'$ of such target objects, the two resulting maps $U\to V'$ agree after restriction to every normal quasi-section, by the same argument and \ref{G4}. Their equalizer is closed because $V'$ is separated over the affine base. It contains all fiberwise closed points, hence is all of the reduced scheme $U$. Thus the maps $\gamma_V$ commute with morphisms in the site. They also commute with the objects pulled back from $S$, because the structural isomorphism has been kept throughout. They define a natural isomorphism $\varphi^*\simeq f^*$ on a basis of the étale site, hence on all étale sheaves. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-relative}]
First\phantomsection\label{thm-recon-relative:proof} let the source be normal. Proposition~\ref{prop-recon-extend} and Lemma~\ref{lem-recon-topos} give the unique scheme map inducing any fiberwise pinned morphism. Faithfulness and the absence of nontrivial automorphisms of these morphisms are \ref{G4}.

For a general source, put $A=X^{\ReconAwn}$ and $N=X^\nu$, the normalization. Since all generic characteristics are zero, $A\to X$ is finite and birational, and $N\to X$ factors through $A$. These facts and the identification of localization by universal homeomorphisms are \cite[Lemma 6.10 and Proposition 6.11]{ReconCS}. The scheme $N$ is finite over $X$, normal, and componentwise universally open by \ref{G3}.

Given a fiberwise pinned $\varphi:A_{\ReconEt}\to Y_{\ReconEt}$, pull it back to $N$. Since $N\to A$ is finite, its restriction to every fiber sends closed points to closed points, so the composite is fiberwise pinned. The normal-source case gives $g:N\to Y$. Let $W=(N\times_A N)_{\mathrm{red}}$. The two maps $W\to Y$ induced by $g$ have equal relative étale-topos maps, because both come from $\varphi$. Input~\ref{G4} applies to the reduced finite-type scheme $W$ and makes these maps equal. Pulling back then gives equality of the two maps $W^{\ReconAwn}\to Y$. This argument does not require $W^{\ReconAwn}$ to be of finite type: $W$ may have vertical components of positive characteristic.

The functor $T\mapsto\Hom_S(T^{\ReconAwn},Y)$ is an $h$-sheaf, and the étale topos satisfies $h$-descent; these are the descent inputs of \cite[Theorem 4.1 and Proposition 4.8]{ReconCHW}. Since $N\to A$ is finite surjective, they descend $g$ to a unique $f:A\to Y$ and descend the equality $g_{\ReconEt}\simeq\varphi|_N$ to $f_{\ReconEt}\simeq\varphi$. Every such $S$-morphism is of finite type and has constructible images by Chevalley's theorem. Thus every fiberwise pinned map here is chivalrous, proving both equivalences in \eqref{eq-recon-main}. The final assertion follows from the localization equivalence in \cite[Proposition 6.11]{ReconCS}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-recon-normal}]
Normality\phantomsection\label{cor-recon-normal:proof} and generic characteristic zero give $X^{\ReconAwn}=X$ by \cite[Lemma 6.10]{ReconCS}. Apply Theorem~\ref{thm-recon-relative}. A topos equivalence and its inverse give scheme maps whose composites are identities by faithfulness, proving the assertion about isomorphisms.
\end{proof}

\section{What is still required over core-free fields}

The relative theorem leaves a field-theoretic reconstruction problem. Two features of that problem are distinct, even though both concern closed subgroups of absolute Galois groups.

\subsection{The rank-two wild test}

Fix a prime $p$, a number field $D$ with a chosen $p$-adic place, and let $M$ be its completion. Fix an algebraic closure $\Omega$ of $D$ and a prolongation of the place, identifying $G_M$ with its decomposition subgroup in $G_D$. Let $P$ be wild inertia, and let $P_0=P\cap\ker\chi_p$, where $\chi_p$ is the $p$-adic cyclotomic character. Consider a closed subgroup $H\subset P_0$ which is a free pro-$p$ group of rank two and is core-free in every open local group containing it. The associated test field is $K=\Omega^H$. It is algebraic over the henselization of $D$ at the chosen place and hence henselian. Wild inertia fixes the prime-to-$p$ roots of unity, and $\ker\chi_p$ fixes the $p$-power roots of unity, so $\mu_\infty\subset K$.

Here \emph{core-free} means that the largest closed normal subgroup of the ambient group contained in $H$ is trivial. A group is \emph{slim} if the center of every open subgroup is trivial. The residual field test requires slimness as well. Slimness rules out a nontrivial center in any open subgroup; core-freeness rules out a nontrivial normal core for an arithmetic descent argument. Neither condition establishes $\ReconR(K)$.
For the equivalence with testing \(H\cap U\) in
\emph{every} open local group \(U\), see
\eqref{eq:iiib-two-cores}.

There is a particularly concrete limitation on an attempt to reuse normal-subgroup arguments. If $H$ is normal in a local group $G$, conjugation gives an action of $G/H$ on $H$-cohomology. If $H$ is not normal, an element $g\in G$ instead transports cohomology of $H$ to cohomology of $gHg^{-1}$. The expression
\[
 c(ghg^{-1})\qquad(h\in H)
\]
for a cocycle defined only on $H$ is not even defined unless $g$ normalizes $H$. Passing from $H$ to its normal closure changes the fixed field in the wrong direction for a descent argument; passing to its core gives the trivial group in this test.

The free-group structure does give
\[
 H^1(H,\ReconFp)\simeq\ReconFp^2,
 \qquad H^2(H,\ReconFp)=0. \tag{\thesection.1}\label{eq-recon-freecoho}
\]
The first equality follows from $H^{\mathrm{ab}}\simeq\Z_p^2$. For the second, a continuous central extension of $H$ by $\ReconFp$ is a pro-$p$ group, and the universal lifting property of a free pro-$p$ group splits its epimorphism to $H$. These are statements about a group and its abelian torsors. They do not say that every point-preserving morphism of étale topoi is algebraic. In particular, vanishing of $H^2$ is not a replacement for a conjugation action which is absent.

The field $K$ is not Hilbertian. Indeed, every finite extension of $K$ has $p$-power degree because its absolute Galois group is pro-$p$. Choose a prime $\ell\ne p$. The polynomial $Z^\ell-T$ is separable and irreducible over $K(T)$; if $K$ were Hilbertian, it would have an irreducible specialization of degree $\ell$ over $K$, a contradiction. Thus an argument that detects all arithmetic finite quotients by Hilbert specialization cannot be transferred to this field with its hypotheses unchanged.

\begin{question}
For\label{q-recon-wild} the fields $K=\Omega^H$ just described, does every pinned relative étale-topos morphism from a smooth connected affine $K$-scheme with a $K$-point to $\mathbf G_{m,K}$ have a point function induced by a regular unit, also after every finite extension of $K$? \end{question} \sourcecredit{The inputs are \citet[Theorem 4.18(5)]{ReconCHW}; \citet[Remark 1.1]{ReconJTWY}.} This is the point-function problem in the Carlson--Haine--Wolf reconstruction criterion \cite[Theorem 4.18(5)]{ReconCHW}. For an arbitrary specified subgroup it remains open. Theorems~\ref{thm-recon-wildreconstruction}, \ref{thm-recon-radicalgeneric}
and~\ref{thm-recon-generalsubspace} settle the stated conditional Haar-full
families in wild cyclotomic inertia. The relative equivalence \eqref{eq-recon-main} takes field reconstruction as an input.

The following elementary example explains why replacing a pinned morphism by its most accessible point data does not settle the remaining question. The étale-open topology on $X(E)$ is the ordinary topology generated by images $V(E)\to X(E)$ of étale morphisms. It is not the étale site; see \cite[Remark 1.1]{ReconJTWY}.

\begin{lemma}[Pointwise Kummer data and continuity]
Let\label{lem-recon-pointdata} $(K,v)$ be a nontrivially henselian valued field of characteristic zero containing $\mu_\infty$. There is a $G_K$-equivariant permutation $h$ of $\overline K^\times$ which is not induced by a regular map $\mathbf G_{m,K}\to\mathbf G_{m,K}$ and has the following properties. For every finite extension $E/K$, it preserves $E^\times$, is a homeomorphism for both the valuation and étale-open topologies, and satisfies
\[
 v(h(x))=v(x),\qquad h(x)/x\in(E^\times)^n
 \quad(x\in E^\times,\ n\ge1).
\]
Thus the Kummer classes of its coordinate values agree with those of the identity at every finite level. \end{lemma} \sourcecredit{The inputs are \citet[Corollary 6.13, p.~4055]{ReconJTWY}.} \begin{proof} Extend\phantomsection\label{lem-recon-pointdata:proof} $v$ uniquely to $\overline K$. Choose $r\in v(K^\times)$ greater than both $0$ and $v(2)$, and put
\[
 B_+=\{x:v(x-1)>r\},\qquad B_-=\{x:v(x+1)>r\}.
\]
These disjoint clopen balls avoid zero and are exchanged by negation. Set $h(x)=-x$ on their union and $h(x)=x$ elsewhere. The unique valuation extension is $G_K$-invariant, so $h$ is equivariant, preserves every $E^\times$, and is an involutive valuation homeomorphism. It preserves valuations. Its ratio to $x$ is $1$ or $-1$, both $n$th powers in $K$ because $\mu_{2n}\subset K$.

If $E$ is not separably closed, its étale-open topology equals its henselian valuation topology by \cite[Corollary 6.13, p.~4055]{ReconJTWY}. If $E$ is separably closed, that topology on $\mathbf G_m(E)$ is cofinite, so every permutation is a homeomorphism. Finally the complement of the two balls contains infinitely many elements of $K^\times$ (take positive powers of an element of positive value). A regular map agreeing with the identity there would agree with it everywhere. This contradicts $h(1)=-1$.
\end{proof}

The rank-two wild test has value group $\ReconQ$ and residue field $\overline{\ReconFp}$: it contains the maximal tame extension and the $p$-power cyclotomic tower, whose ramification denominators together give every rational value. Kummer theory and \eqref{eq-recon-freecoho} give $K^\times/(K^\times)^p\ne0$. For these fields one can rule out a lift of the preceding point permutation by one specific translated torsor.

\begin{lemma}[A translated torsor prevents the lift]
Keep\label{lem-recon-translated} the construction of $h$ in Lemma~\ref{lem-recon-pointdata}. Suppose in addition that $v(K^\times)=\ReconQ$, the residue field is algebraically closed of characteristic $p$, and $K^\times/(K^\times)^p\ne0$. There is $b\in K^\times\setminus(B_+\cup B_-)$ such that the $\mu_p$-torsor
\[
 Z^p=T-b\quad\hbox{over }\mathbf G_{m,K}\setminus\{b\}
\]
has no pullback $\mu_p$-torsor on the source open whose fibers agree with evaluation along $h$. In particular, $h$ is not induced by a pinned relative geometric endomorphism of $\mathbf G_{m,K,\ReconEt}$.
\end{lemma}
\begin{proof}
Write\phantomsection\label{lem-recon-translated:proof} $\kappa:K^\times\to W=K^\times/(K^\times)^p$ additively. Choose a nonzero class, represented by a unit $q$ whose residue differs from both $1$ and $-1$. Such a representative exists: multiply first by a $p$th power to make its value zero, using divisibility of the value group, and then by a unit $p$th power to change its residue. Put
\[
 b=\frac{q+1}{q-1}.
\]
Since $-1$ is a $p$th power, $q\ne-1$, so $b\ne0$. We have $b\ne\pm1$ and
$v(b-1)=v(b+1)=v(2)<r$. Thus $h(b)=b$, whereas $h(1)=-1$, and
\[
 \frac{h(1)-b}{1-b}=q. \tag{\thesection.2}\label{eq-recon-legacy-5-2}
\]

Suppose a geometric morphism inducing $h$ existed. Its inverse image of the punctured target is the source open $U=\mathbf G_m\setminus\{b\}$. A relative geometric morphism preserves the constant group $\mu_p$ and its torsors. Since $\operatorname{Pic}(U)=0$, any putative pullback torsor is represented by
$A T^m(T-b)^n$, for $A\in K^\times$ and $m,n\in\ReconZ$. Relative point evaluation would give
\[
 \kappa(h(t)-b)=\kappa(A)+m\kappa(t)+n\kappa(t-b)
 \quad(t\in K^\times\setminus\{b\}). \tag{\thesection.3}\label{eq-recon-legacy-5-3}
\]

Every class of $W$ has representatives of arbitrarily large value, by multiplication by $p$th powers. Moreover $1+\epsilon$ is a $p$th power whenever $v(\epsilon)>2v(p)$, by Hensel's lemma. For $t$ sufficiently close to zero we have $h(t)=t$ and $\kappa(t-b)=\kappa(-b)$. Varying $\kappa(t)$ through $W$ in \eqref{eq-recon-legacy-5-3} forces $m=0$ modulo $p$. For $t=b+\delta$ sufficiently close to $b$, we again have $h(t)=t$; varying $\kappa(\delta)$ through $W$ then forces $n=1$ modulo $p$ and $\kappa(A)=0$. The pullback class is therefore forced to be $T-b$ itself. At $t=1$, equation \eqref{eq-recon-legacy-5-3} contradicts \eqref{eq-recon-legacy-5-2} and $\kappa(q)\ne0$.
\end{proof}

This is a failure of a specific candidate inverse-image functor on an actual finite étale cover. It does not establish algebraicity for an arbitrary pinned morphism over the rank-two field, nor by itself decide the Jarden case.

\section{A norm transfer for scalar point functions}

The following observation gives another way to pass from a base-field
scalar statement to all finite extensions. It does not require a
point function to be multiplicative or continuous. The Kummer coefficients
in the lemma are $R(1)$.

\begin{lemma}
Let\label{lem-recon-normtransfer} $E/k$ be finite of degree $d$, let $R=\widehat\ReconZ$ or $\Z_p$, and
let $h:\overline k^\times\to\overline k^\times$ be $G_E$-equivariant.
Suppose that $\kappa_M(h(t))=\alpha\kappa_M(t)$ for every finite
$M/E$ and every $t\in M^\times$, where $\alpha\in R$. Then
\[
 H(t)=\prod_{g\in G_k/G_E}g h(g^{-1}t)
\]
is $G_k$-equivariant and satisfies
$\kappa_L(H(t))=d\alpha\kappa_L(t)$ for every finite $L/k$ and
$t\in L^\times$.
\end{lemma}
\begin{proof}
Replacing\phantomsection\label{lem-recon-normtransfer:proof} $g$ by $ge$, with $e\in G_E$, leaves its factor unchanged.
Left multiplication permutes the factors, proving equivariance. Fix
$t\in L^\times$ and decompose $G_k/G_E$ into $G_L$-orbits. The orbit
of $gG_E$ has stabilizer $G_L\cap gG_Eg^{-1}=G_M$, where
$M=L g(E)$. Its product is
$\operatorname{Norm}_{M/L}(g h(g^{-1}t))$. Apply the assumed relation
over $g^{-1}M/E$, conjugate it by $g$, and corestrict to $L$.
Compatibility of Kummer classes with field norms gives the orbit's
class as $[M:L]\alpha\kappa_L(t)$. The orbit sizes sum to $d$.
\end{proof}

For full Tate coefficients, if scalar rigidity over $k$ makes $d\alpha$
an integer, then $\alpha\in\ReconQ\cap\widehat\ReconZ=\ReconZ$. Kummer-faithfulness
over finite extensions then recovers $h(t)=t^\alpha$. With $\Z_p$
coefficients the corresponding conclusion is only
$\alpha\in\ReconQ\cap\Z_p$. We keep the independent power-pair argument
above, which proves a more explicit arithmetic separation statement.

\section{A henselian reconstruction criterion}

Fix an embedding $\overline\ReconQ\hookrightarrow\overline{\ReconQ}_p$.
In this and the next section, $\kappa_L$ denotes the rational
$p$-Kummer map to $H^1(G_L,\Q_p(1))$. The following criterion uses
torsion-only Kummer kernels, and does not assume Kummer-faithfulness.

\begin{theorem}
Let\label{thm-recon-henseliancriterion} $K\subset\overline\ReconQ$ contain all roots of unity and be henselian
for the chosen nontrivial $p$-adic valuation. Suppose every finite
extension $E/K$ satisfies
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item $\ker(\kappa_E:E^\times\to H^1(G_E,\Q_p(1)))=\mu_\infty$;
\item if $b\in E^\times$ and $\alpha\in\Q_p$ satisfy
      $\kappa_E(b)=\alpha\kappa_E(p)$, then $\alpha\in\ReconQ$.
\end{enumerate}
Then $\ReconR(E)$ holds for every finite extension $E/K$.
\end{theorem}

For the rest of this section, assume the hypotheses of the criterion
and let $E/K$ be finite. We prove the criterion in several steps, including
the passage from analytic germs to rational functions. The only analytic topology used
is the chosen nonarchimedean topology. A norm polynomial records the
unordered list of function values in a finite fiber. Varying the projection
will force these lists to arise from one regular function.

\begin{lemma}
A\label{lem-recon-henseliancontinuity} pinned relative morphism $X_{\ReconEt}\to\mathbf A^1_{E,\ReconEt}$ induces a
$G_E$-equivariant function $f:X(\overline\ReconQ)\to\overline\ReconQ$, whose
restriction to $X(L)$ takes values in $L$ and is valuation-continuous
for every finite $L/E$. Its fibers over algebraic constants are
Zariski closed after adjoining those constants. \end{lemma} \sourcecredit{The inputs are \citet[Proposition 3.6]{ReconCHW}; \citet[Theorem A.8 and Corollary A.9]{ReconCHW}; \citet{ReconJTWY}.} \begin{proof} Actual\phantomsection\label{lem-recon-henseliancontinuity:proof} point evaluation is \cite[Proposition 3.6]{ReconCHW}. A geometric
morphism in this finite-type setting pulls back each representable
quasi-compact separated étale object to another such object, by
\cite[Theorem A.8 and Corollary A.9]{ReconCHW}. Evaluating its fibers shows
that the inverse image of an étale image on $L$-points is again an
étale image. Thus $f$ is continuous for the étale-open topology.
The field $L$ is henselian and is not separably closed: condition (a)
makes $\kappa_L(p)$ nonzero. Corollary 6.13 of \cite{ReconJTWY} identifies
its étale-open and valuation topologies. Finally the complement of
$f^{-1}(a)$ is the open subterminal obtained by pulling back
$\mathbf A^1\setminus\{a\}$.
\end{proof}

\begin{lemma}
Let\label{lem-recon-rationalresidues} $C/E$ be a smooth curve and $\xi\in H^1(C,\Z_p(1))$ a class
whose evaluation at every point over every finite extension is the
Kummer class of an actual field element. Every geometric boundary
residue of $\xi$ is rational. Consequently, on a principal open
$V\subset\mathbf A^n_E$, any such class can, after finite extension,
be written
\[
 \xi=\beta+\sum_j q_j\kappa(h_j),\qquad q_j\in\ReconQ\cap\Z_p,
 \tag{$\ast$}\label{eq-recon-residueexpansion}
\]
where $h_j$ are the irreducible boundary equations and $\beta$ is an
arithmetic cohomology class.
\end{lemma}
\begin{proof}
Compactify\phantomsection\label{lem-recon-rationalresidues:proof} $C$ smoothly and split its finite boundary by a finite
extension. Given a boundary point $q$, Riemann--Roch supplies a
function $T$ with its sole pole at $q$ and zeros at every other boundary
point. Delete zero, infinity and the branch values from its target.
The resulting finite étale map has source contained in $C$.
Corestrict $\xi$. Newly removed branch points have zero residues.
The residue at infinity is the original residue at $q$, because the
residue formula for corestriction uses residue-field degrees, which
are one here, and not ramification indices. The class therefore has
the form $\alpha\kappa(T)+\beta$, with $\alpha$ the negative of that
infinity residue. This follows first from the Kummer norm formula at
finite levels and then by passage to the inverse limit; a class with
zero geometric residues on the punctured projective line is arithmetic.

Choose $t_0,p^m t_0$ in the remaining open line, with $m>0$.
Evaluations of corestriction are norms of the actual fiber values.
Their ratio is an element $b$ of a finite extension with
$\kappa(b)=m\alpha\kappa(p)$. Condition (b) makes $\alpha$ rational.
This proves the curve assertion. A transverse smooth curve through a
smooth point of a higher-dimensional boundary divisor, avoiding the
other divisors, detects its residue with intersection multiplicity
one. Such curves and points are defined over finite extensions, so the
same argument applies there.

The coordinate ring of a principal open of affine space is a localization
of a polynomial UFD. Its geometric Picard group is zero and its units
modulo constants are freely generated by the $h_j$. The Kummer sequence
and Hochschild--Serre give \eqref{eq-recon-residueexpansion}, with residues as
coefficients. A rational point, after finite extension if needed,
identifies the remaining class as arithmetic.
\end{proof}

The coefficient descent in this lemma uses the usual finite-group
fixed-field theorem and the fact that a nonzero polynomial has at most its
degree many roots \cite[\S9.17 and Tag 09I3]{ReconStacksFields}.
The specialization-dependent exponents are handled by the argument below;
they are not an additional assertion of the cited fixed-field theorem.

\begin{lemma}
Let\label{lem-recon-powerdescent} $F$ be algebraically closed of characteristic zero, $L/F(t_1,\ldots,t_n)$
finite algebraic, and $P(Z)\in L[Z]$ monic. Suppose that for every
$a\in F$ outside a finite set there is a positive integer $m_a$ such
that $P(a)^{m_a}\in F(t_1,\ldots,t_n)$. Then
$P\in F(t_1,\ldots,t_n)[Z]$.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[\S9.17 and Tag 09I3]{ReconStacksFields}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
Pass\phantomsection\label{lem-recon-powerdescent:proof} to a finite normal closure and fix a Galois automorphism $\sigma$.
The rational function $R=\sigma P/P$ has $R(a)\in\mu_\infty\subset F$
at every good constant. Choose an $F$-linear map $\lambda:L\to F$
with $\lambda(1)=1$. From $\sigma P(a)=R(a)P(a)$ we obtain
$R(a)=\lambda(\sigma P)(a)/\lambda(P)(a)$ whenever the denominator is
nonzero. The latter polynomial is monic, so this excludes only finitely
many constants. Infinitely many evaluations identify the two rational
functions, and hence $R\in F(Z)$. It is fixed by $\sigma$. If
$\sigma$ has order $e$, telescoping gives $R^e=1$. Thus $R$ is a
constant root of unity, and monicity gives $R=1$. Do this for every
$\sigma$.
\end{proof}

\begin{proof}[A finite-order proof of Lemma~\ref{lem-recon-powerdescent}]

Pass\phantomsection\label{lem-recon-powerdescent:proof:finite-order} to a finite normal closure and let \(\tau\) be an automorphism
over \(F(t_1,\ldots,t_n)\), of order \(e\). At each admissible
constant \(c\), with \(P(c)\ne0\), the ratio
\(\zeta_c=\tau(P(c))/P(c)\) is a root of unity and hence belongs
to \(F\). It is fixed by \(\tau\), so iteration gives
\(\zeta_c^e=1\). One of the finitely many elements of \(\mu_e\)
therefore occurs for infinitely many \(c\). Polynomial identity
gives \(\tau P=\zeta P\), and monicity gives \(\zeta=1\).
Every automorphism fixes \(P\), as required.
\end{proof}

\begin{lemma}
Let\label{lem-recon-normpolynomials} $X/E$ be smooth integral affine and let $f$ be as in
Lemma~\ref{lem-recon-henseliancontinuity}. For every finite generically
étale map $g:X\to\mathbf A^n$ of degree $d$, there is a monic
$P_g(t,Z)\in\overline\ReconQ(t)[Z]$ of degree $d$ such that, over every
good geometric fiber,
\[
 P_g(t,Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
\]
The coefficients are regular at every point of the finite étale locus. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 4.18(4)]{ReconCHW}.} \begin{proof} Write\phantomsection\label{lem-recon-normpolynomials:proof} $B$ for the finite étale locus. For a constant $a$, remove from
$B$ the finite-map image of the closed set $f^{-1}(a)$ and call the
result $U_a$. Pull back $\kappa(Z-a)$ and corestrict along $g$.
The resulting class $\xi_a$ on $U_a$ evaluates to the Kummer class
of the actual norm, up to the harmless fixed sign $(-1)^d$.

Choose a good $t_0$, split its fiber over a finite extension, and choose
$d+1$ distinct constants $a_i$ avoiding its actual values. For each
$a_i$, choose a principal open $V_i\subset U_{a_i}$ containing $t_0$.
Apply Lemma~\ref{lem-recon-rationalresidues} and clear denominators by a
positive integer $m_i$. Subtract evaluation at $t_0$. If
$N_i(t)=\prod_{g(x)=t}(a_i-f(x))$, condition (a) says
\[
 \left(\frac{N_i(t)}{N_i(t_0)}\right)^{m_i}
 \prod_j\left(\frac{h_j(t_0)}{h_j(t)}\right)^{m_iq_j}
 \in\mu_\infty.                                      \tag{$\dagger$}
\]
The finite étale branches near $t_0$ and
Lemma~\ref{lem-recon-henseliancontinuity} make this expression continuous.
The roots of unity are uniformly discrete in $\overline\Q_p$:
$|\zeta-1|_p\geq p^{-1/(p-1)}$ for $\zeta\ne1$. For prime-to-$p$
order this follows by reduction; for $p$-power order it is the usual
cyclotomic valuation formula. Thus \((\dagger)\) equals one on a
small neighborhood of $t_0$.

Each $N_i$ there is the unique analytic branch of an equation
$N_i^{m_i}=R_i(t)$ through its nonzero initial value. All data lie in
a finite extension of $\Q_p$, and these germs are algebraic over
$\overline\ReconQ(t)$. Interpolation in the $d+1$ values gives a monic
degree-$d$ polynomial $P(t,Z)$ with algebraic analytic coefficient
germs, matching the actual norm polynomial near $t_0$. For any other
algebraic $a$ outside the initial value set, repeat the argument after
finite extension. Compatibility of the actual point map makes the
germs agree after shrinking, and yields $P(t,a)^{m_a}\in\overline\ReconQ(t)$.
All coefficient germs lie in one finite algebraic extension of this
rational function field. Lemma~\ref{lem-recon-powerdescent} gives
$P\in\overline\ReconQ(t)[Z]$. Analytic identities used here are detected
on products of small rational-coordinate neighborhoods: no density
of a finite extension of $E$ in $\mathbf C_p$ is assumed.

We now globalize the identity, so it is not merely a germ statement.
For each good $a$, the equality of germs and the rational boundary
expansion imply that $P(t,a)$ has exactly the geometric Kummer
coefficients of $\xi_a$ on a principal open containing $t_0$.
Their difference is arithmetic and its evaluation at $t_0$ is zero.
It is therefore zero. At every codimension-one point of $U_a$,
unramifiedness of $\xi_a$ forces the divisor order of $P(t,a)$ to be
zero. Normality makes $P(t,a)$ a unit on $U_a$. Restriction of $H^1$
to a dense open of a normal scheme is injective, by surjectivity on
fundamental groups, so $\xi_a=\kappa(P(t,a))$ throughout $U_a$.

For any good fiber $t$, use $d+1$ constants avoiding both its actual
values and those at $t_0$. Interpolation makes every coefficient of
$P$ regular at $t$. For all but finitely many algebraic $a$, the
ratio of its actual norm value to $P(t,a)$ is a root of unity, by (a).
Embed the finitely many coefficients in $\mathbf C$. The two monic
polynomials thus have equal absolute values on all but finitely many
algebraic constants. Density gives equality of their squared absolute
values everywhere. Regard this as an identity in $Z,\overline Z$;
the coefficient of $Z^j\overline Z^d$ recovers each coefficient of
the monic polynomial. The polynomials are equal. This complex argument
compares two finite polynomials and uses no complex continuation or
condition on complex conjugation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-henseliancriterion}]
By\phantomsection\label{thm-recon-henseliancriterion:proof} \cite[Theorem 4.18(4)]{ReconCHW}, it suffices to realize the actual
point function of a pinned map $X_{\ReconEt}\to\mathbf A^1_{E,\ReconEt}$,
where $X$ is regular connected affine and has an $E$-point. In
characteristic zero it is smooth and geometrically connected. A finite
Noether normalization and Lemma~\ref{lem-recon-normpolynomials} put its graph,
over a dense open, in a monic equation. The reduced closure of the
graph is therefore finite over a dense open of $X$. Keep its dominating
irreducible components $Z_i$, of degrees $e_i$ over $X$. The actual
graph is dense in each retained component. If its vertical coordinate
$y$ is constant on one of them, a closed fiber of $f$ is dense in $X$,
so $f$ is that constant everywhere. Otherwise $y$ is nonconstant on
every retained component.

Choose a second finite projection $g':X\to\mathbf A^n$ such that
$(g',y)$ is birational onto its image on each $Z_i$, and these images
are distinct. Here is the generic-projection justification. Over the
field $\overline\ReconQ(y)$ the components have dimension $n-1$. Projection
by $n$ generic linear combinations of the affine source coordinates
separates their general points and the different components: the
double-point incidence has dimension $2(n-1)-n=n-2$. The source
coordinates together with $y$ generate the function field of each
$Z_i$, so no extra coordinate is needed. Clearing the finitely many
denominators shows that the required nonempty open conditions admit
constant coefficients in $\overline\ReconQ$. Intersect them with the
nonempty open condition for a finite Noether normalization.

Put $d'=\deg g'$. The minimal polynomials of $y$ on the $Z_i$ over
$\overline\ReconQ(g')$ are distinct and have degrees $e_i d'$. The
degree-$d'$ norm polynomial supplied by Lemma~\ref{lem-recon-normpolynomials}
vanishes on the dense actual graph in every $Z_i$, and hence is divisible
by their product. Thus $d'\sum_i e_i\leq d'$. There is exactly one
component and its degree is one. The graph therefore gives a rational
function $h$ agreeing with $f$ on a Zariski dense open. Equivariance
descends $h$ to $E$.

If $h$ had a pole along a prime divisor, choose a smooth point of that
divisor and a transverse smooth curve, over a finite extension, avoiding
the remaining exceptional sets. A local étale parameter and henselian
lifting give points approaching it with parameter $p^r$. Along these
points $|h|_p$ tends to infinity, while $h=f$ and continuity makes $f$
tend to its finite value at the limiting point. This is impossible.
Normality now makes $h$ regular. At an arbitrary remaining point choose
a smooth curve through it meeting the equality open; the same parameter
and continuity give $f=h$ there too. The CHW criterion proves $\ReconR(E)$.
Every finite extension again satisfies the hypotheses, completing the
proof.
\end{proof}

\section{Almost every pair in wild cyclotomic inertia}

Let $D=G_{\Q_p}\subset G_\ReconQ$ be the chosen decomposition group,
$P$ its wild inertia, and $N=P\cap\ker\chi_p$. All measures in this
section are normalized Haar measures. Set
$H=\overline{\langle\sigma_1,\sigma_2\rangle}$ and
$K=\overline\ReconQ^H$ for a pair in $N^2$.

\begin{lemma}
For\label{lem-recon-localkummer} a finite $p$-adic field $M$, write $N_M=P_M\cap\ker\chi_p$.
Restriction $H^1(G_M,\Q_p(1))\to\Hom_{\rm cont}(N_M,\Q_p(1))$
is injective. The Kummer kernel on $M^\times$ is its roots of unity,
and a $\Q_p$-linear valuation functional sends $\kappa_M(b)$ to
$v_p(b)$, normalized by $v_p(p)=1$.
\end{lemma}
\begin{proof}
A\phantomsection\label{lem-recon-localkummer:proof} class restricting to zero descends to $G_M/N_M$. The subgroup
$P_M/N_M$ is central there: its commutators with $G_M$ lie in $N_M$.
Its cyclotomic image is infinite, since the local $p$-power cyclotomic
tower is infinitely wildly ramified. Choose a central element $z$ with
$\chi_p(z)\ne1$. For a cocycle $c$, commutation gives
$(\chi_p(z)-1)c(g)=(\chi_p(g)-1)c(z)$, so $c$ is a coboundary.
The remaining statements follow from the uniformizer, finite torsion
and principal-unit decomposition of $M^\times$, using the $p$-adic
logarithm on a sufficiently small principal-unit subgroup.
\end{proof}

\begin{lemma}
Let\label{lem-recon-affinecomplements} $N_0$ be open normal in a compact pro-$p$ group $N$, and let
$\eta:N_0\to\Q_p$ be a nonzero continuous homomorphism. For almost
every pair in $N^2$, $\eta$ does not vanish on $H\cap N_0$.
\end{lemma}
\begin{proof}
Condition\phantomsection\label{lem-recon-affinecomplements:proof} on the two heads in $N/N_0$, and let $J$ be the finite subgroup
they generate. Let $W$ be the span of the $J$-conjugates of $\eta$,
$r=\dim W>0$, and $A$ their common kernel. The image
$\Lambda=N_0/A$ is a full lattice in $W^*$, because the characters of
$W$ are linearly independent. The corresponding extension of $J$ by
$\Lambda$ embeds in $V\rtimes J$, where $V=\Lambda\otimes\Q_p$:
push out its cocycle and use $H^2(J,V)=0$ by finite-group averaging.
Conditional translations of the two random elements are independent
Haar points of full lattice cosets in $V$.

If $\eta$ vanished on $H\cap N_0$, normality would make every
$J$-conjugate vanish there. The image of $H$ in the extension would
therefore be a finite complement of $J$. Since $H^1(J,V)=0$, every
such complement is conjugate by one $w\in V$ to the zero complement.
Its two translations belong to the image of
$w\mapsto((1-q_1)w,(1-q_2)w)$, a subspace of dimension at most $r$
in $V^2$ of dimension $2r$. It has measure zero in each product of
full lattice cosets. There are finitely many head pairs.
\end{proof}

\begin{proposition}
For\label{prop-recon-wildarithmetic} almost every pair in $N^2$, conditions (a) and (b) of
Theorem~\ref{thm-recon-henseliancriterion} hold simultaneously for every
finite extension $E/K$.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~8.3.9, p.~125]{ReconBC}; \citet[\S3.11, p.~11]{ReconRibes}; \citet[Section~3.11, p.~11]{ReconRibes}; \citet[Lemma~8.3.9 and its Kummer-coordinate proof, p.~125]{ReconBC}.} \begin{proof} For\phantomsection\label{prop-recon-wildarithmetic:proof} a finite Galois number field $F$ and a non-torsion $b\in F^\times$,
the local Kummer character on $N\cap G_F=N_{F_v}$ is nonzero by
Lemma~\ref{lem-recon-localkummer}. Apply Lemma~\ref{lem-recon-affinecomplements}
and intersect over countably many $F,b$. If $b\in E$ for finite $E/K$,
choose $F$ containing $b$ and algebraic generators of $E/K$. Then
$H\cap G_F\subset G_E$, so a vanishing Kummer class over $E$ would
contradict this simultaneous conclusion. Conversely $N$ fixes all
roots of unity: prime-to-$p$ roots are unramified, and $p$-power roots
are fixed by its definition. They have all compatible $p$-power roots
in $E$, proving (a).

For each number field $F$ and pair $a,b\in F^\times$ with independent
local rational Kummer classes, their restrictions to $N\cap G_F$
are independent. The resulting homomorphism to $\Q_p^2$ has full
lattice image. Two Haar evaluations have nonzero determinant almost
surely, since a nonzero polynomial has zero set of measure zero in a
full $p$-adic lattice. Apply this on the positive-measure event that
both random elements lie in $N\cap G_F$, and intersect over the
countably many choices.

Now suppose $b\in K^\times$ and $\kappa_K(b)=\alpha\kappa_K(p)$.
Choose $F=\ReconQ(b)\subset K$, so both generators lie in $N\cap G_F$.
The determinant assertion forces the two local classes to be dependent.
Write $\kappa_{F_v}(b)=\beta\kappa_{F_v}(p)$. The class of $p$ is
nonzero on $H$ by (a), so restriction gives $\beta=\alpha$.
Valuation gives $\alpha=v_p(b)\in\ReconQ$. For finite $E/K$, corestriction
of the same relation gives
$\kappa_K(\operatorname{Norm}_{E/K}b)=[E:K]\alpha\kappa_K(p)$.
The base case makes $\alpha$ rational, proving (b).
\end{proof}

To control all finite extensions simultaneously, we detect local
Kummer characters and test their linear dependence with the uniformizer
character on the sampled subgroup. Finite-group averaging turns
fixed cosets into affine coordinates: a nonzero determinant has a null
zero set, while the degenerate case is detected by the affine-complement
lemma. The local coordinates are those of Brinon--Conrad
\cite[Lemma~8.3.9, p.~125]{ReconBC}; the averaging is the finite-group
cohomological mechanism in \cite[\S3.11, p.~11]{ReconRibes}.

\begin{proof}[Direct detection over every finite extension]

Fix\phantomsection\label{prop-recon-wildarithmetic:proof:invariant-anchor} a basis of \(\Q_p(1)\), on which \(N\) acts trivially.
Lemma~\ref{lem-recon-localkummer} makes the restriction of
\(\kappa_{\Q_p}(p)\) a nonzero continuous homomorphism
\(\lambda:N\to\Q_p\).  We first show that, whenever
\(N_0\triangleleft N\) is open and
\(\eta:N_0\to\Q_p\) is independent of
\(\lambda|_{N_0}\), their restrictions to \(H\cap N_0\)
remain independent almost surely.  This will control every possible
\(\Q_p\)-scalar in a single argument.

Let \(R\) be the common kernel of \(\lambda|_{N_0}\) and the
finitely many \(N/N_0\)-conjugates of \(\eta\).  It is normal
in \(N\), and \(A=N_0/R\) is a full \(\Z_p\)-lattice in
\(V=A\otimes_{\Z_p}\Q_p\).  Put \(Q=N/N_0\).
The extension of \(Q\) by \(A\) embeds in \(V\rtimes Q\)
by finite-group averaging, the cohomological mechanism underlying
restriction--corestriction
\cite[Section~3.11, p.~11]{ReconRibes}.
Here this splitting can be written explicitly.  For chosen lifts
\(\widetilde q\), let
\(c(q,r)=\widetilde q\widetilde r\widetilde{qr}^{-1}\in A\)
and put
\[
 b(q)=\frac1{|Q|}\sum_{u\in Q}c(q,u).
\]
The cocycle identity gives
\(c(q,r)=b(q)+q b(r)-b(qr)\), so the map
\(a\widetilde q\mapsto(a+b(q),q)\) is the desired embedding.
The functional \(\lambda\) on \(V\) is \(Q\)-invariant.
Moreover \(\lambda(b(q))=\lambda(\widetilde q)\), by applying
\(\lambda\) to the same average.  Its value on the embedded
point \((x,q)\) is therefore exactly \(\lambda(x)\).

Condition on the two heads \(q_1,q_2\in Q\).  The translations
\(x_1,x_2\) are independent Haar points of full lattice cosets
in \(V\).  Write \(m_i\) for the order of \(q_i\) and set
\[
 f_i=\frac1{m_i}\eta\circ
          (1+q_i+\cdots+q_i^{m_i-1})\in V^*.
\]
If \(\eta=\alpha\lambda\) on \(H\cap N_0\), evaluation on
the two power words gives
\(f_i(x_i)=\alpha\lambda(x_i)\).  Hence
\[
 f_1(x_1)\lambda(x_2)-f_2(x_2)\lambda(x_1)=0.
\]
If this polynomial is nonzero, its zero locus has Haar measure
zero in the product lattice coset.  This familiar assertion follows
by induction on the number of variables, using finitely many roots
in one variable and Fubini's theorem.

If the polynomial is identically zero, choosing arguments where
\(\lambda\ne0\) shows that
\(f_1=f_2=c\lambda\) for one scalar \(c\in\Q_p\).
The relation then forces \(\alpha=c\) outside the null
hyperplane \(\lambda(x_1)=0\).  The homomorphism
\(\eta-c\lambda\) on \(N_0\) is nonzero by the assumed
independence.  Lemma~\ref{lem-recon-affinecomplements} shows that
it does not vanish on \(H\cap N_0\), almost surely.  Its null
exceptional set remains null after conditioning on this head pair,
which is an event of positive measure.  There are finitely many
head pairs, so this proves the required simultaneous independence.
In particular no union indexed by the scalars \(\alpha\) is used.

For an algebraic number \(u\), choose a number field \(F\)
containing it and let \(M=F_v\) be the chosen completion.
The local group \(N_M=N\cap G_F\) is open in \(N\); choose
an open normal core \(N_0\subset N_M\).  The local Kummer
character \(\eta_u\) on \(N_0\) is nonzero when \(u\)
is not a root of unity, by Lemma~\ref{lem-recon-localkummer}.
Its nonvanishing on \(H\cap N_0\) follows from
Lemma~\ref{lem-recon-affinecomplements}.  The same is true of
\(\lambda\).  If \(\eta_u\) and \(\lambda|_{N_0}\) are
independent, the preceding argument makes their restrictions
independent.  If they are dependent, injectivity of local Kummer
restriction, including restriction from \(N_M\) to its open
subgroup \(N_0\), gives
\[
 \kappa_M(u)=r\kappa_M(p),\qquad
 r=v_p(u)\in\ReconQ.
\]
The equality for \(r\) uses the local valuation coordinate
\cite[Lemma~8.3.9 and its Kummer-coordinate proof, p.~125]{ReconBC}.

Take the simultaneous full-measure set for these countably many
number fields and algebraic numbers.  Let \(E/K\) be any finite
extension and \(u\in E^\times\).  We may choose
\(F=\ReconQ(u)\subset E\).  The subgroup \(G_E\) is open
in \(H\), so \(G_E\cap N_0\) has finite index in
\(H\cap N_0\).  A homomorphism to \(\Q_p\) that vanishes
on the former vanishes on the latter.  Therefore every nontorsion
\(u\) has nonzero Kummer class over \(E\).  Also, a relation
\(\kappa_E(u)=\alpha\kappa_E(p)\) would persist on
\(H\cap N_0\).  The independent case is impossible, and in
the dependent case nonvanishing of the anchor forces
\(\alpha=r\in\ReconQ\).  This proves (b) directly for every
finite \(E/K\).

Finally, \(N\) fixes every root of unity: the roots of order
prime to \(p\) are unramified, while the \(p\)-power roots are
fixed by \(N\subset\ker\chi_p\).  They all belong to \(K\)
and have compatible \(p\)-power roots there.  Together with the
nontorsion nonvanishing just proved, this gives the exact kernel
\(\mu_\infty\) over every finite \(E/K\), proving (a).
\end{proof}

\paragraph{The rank of wild inertia.}
\label{sec:iiib-wildrank}
The fact about \(P\) needed here is Iwasawa's
\cite[\S3.2, Theorem~2(ii) and the preceding paragraph,
p.~463]{ReconIwasawa}. We give the cohomological argument,
including the rank assertion. Let \(M/\Q_p\) be finite and
\(T=M^{\rm tame}\). For \(P_M=G_T\) one has
\[
 H^2(P_M,\ReconFp)=0,\qquad
 \dim_{\ReconFp}H^1(P_M,\ReconFp)=\aleph_0 .
\]
Indeed \(T\) contains \(\mu_p\), and we may use the finite
extensions \(F/M\) in \(T\) containing \(\mu_p\) as a cofinal
system. Identify \(\ReconFp\) with \(\mu_p\) using one fixed
generator. Continuous cohomology with these finite coefficients
on \(G_T\) is the direct limit over \(G_F\). To see the continuity
here, represent a continuous cochain on the closed subgroup by
a function on a finite quotient of it cut out by an open normal
subgroup of \(G_M\). The same function defines a cochain on
the product of those two subgroups, with the same coboundary
formula after shrinking the open normal subgroup to fix \(\mu_p\).
The same reasoning applies to a cochain witnessing a coboundary.

By Hilbert's Theorem~90 and Kummer theory, \(H^2(G_F,\mu_p)\)
is the \(p\)-torsion in the Brauer group of \(F\).
The local invariant identifies restriction to the unramified
extension of degree \(p\) with multiplication by \(p\)
on \(\ReconQ/\ReconZ\)
\cite[III, Theorem~2.1, pp.~103--105]{sel-MilneCFT}.
That extension is still in \(T\), proving the first equality.

In degree one take \(F\) of arbitrarily large unramified degree
over \(M(\mu_p)\). The dimension of \(F^\times/F^{\times p}\)
is \([F:\Q_p]+2\) by the unit decomposition and Kummer theory
\cite[pp.~1--2, Theorem~3.3, pp.~4--5]{ReconSnowden}.
Only the unramified line dies upon restriction to \(P_M\),
since a character of the tame quotient with values in
\(\ReconFp\) kills its prime-to-\(p\) inertia. This gives
unbounded dimension, including at two. There are only countably
many continuous characters, since \(G_M\) embeds as a closed
subgroup in the absolute Galois group of a number field with
completion \(M\), and hence is second countable.

For clarity, the freeness criterion used here is
\cite[Lecture~3, Theorem~3.12.4, p.~13]{ReconRibes}.
In this countable case choose a basis of the discrete character
space. Lift the dual coordinate vectors of the compact product
\(P_M/\Phi(P_M)\) to a sequence tending to one in \(P_M\).
This is possible since the quotient map is open and there is a
countable decreasing neighbourhood basis. The free pro-\(p\)
group on a sequence converging to one
\cite[Lecture~2, \S2.2, pp.~4--5]{ReconRibes}
maps onto \(P_M\) by the Frattini criterion. Its kernel \(N_0\) lies in its Frattini
subgroup. If \(N_0\ne1\), it has a nonzero invariant character
to \(\ReconFp\). Indeed take a finite \(p\)-group quotient
where the image of \(N_0\) survives and a fixed vector in the
nonzero character space of that image. A finite \(p\)-group acting
on this space has a nonzero fixed vector by counting orbits.
Quotient by the kernel of this character on \(N_0\).
The resulting central extension of \(P_M\) by \(\ReconFp\)
splits by the degree-two vanishing. Projection to its central
factor would give a character nonzero on \(N_0\), contradicting
the Frattini containment. This proves freeness on the stated
sequence.

\begin{proposition}
For\label{prop-recon-wildfreefactor} almost every pair in $N^2$, $H$ is a rank-two free factor of $P$,
is slim, and has trivial core in every ambient open subgroup: for every
open $D'\subset D$, $\operatorname{Core}_{D'}(H\cap D')=1$.
\end{proposition} \begin{proof}
By\phantomsection\label{prop-recon-wildfreefactor:proof} the preceding
calculation \(P\) is free pro-\(p\) of countably infinite rank.
The image of $N$ in $P/\Phi(P)$ has finite codimension, since its
quotient is $\chi_p(P)/\chi_p(P)^p$. It is an infinite compact
$\ReconFp$-vector space. Haar pairs are independent almost surely: in
finite quotients of dimension $r$, the probabilities are
$(1-p^{-r})(1-p^{1-r})$, tending to one.

Choose a convergent free basis of $P$. A finite two-by-two minor
detects the independence of the two Frattini vectors. Reorder these
coordinates first and replace those two basis elements by the pair,
leaving the tail fixed. The resulting sequence still converges to one
and defines a continuous endomorphism $\phi$ of $P$. Its Frattini
matrix has blocks $[A\ 0;B\ I]$, with $A$ invertible, so the Frattini
criterion makes $\phi$ surjective. Projectivity of the free target
provides a section $j$. Its Frattini map is the inverse, so $j(P)$
also surjects onto $P/\Phi(P)$ and the Frattini criterion makes
$j(P)=P$. Hence $\phi$ is an automorphism. The pair extends a free
basis and generates a rank-two free factor.

Free factors are malnormal by Herfort and Ribes, as quoted in
\cite[Theorem~5, p.~4, citing Lemma~3.2 of their paper]{ReconHerfortZalesskii}.
For open $D'$, the subgroup $P\cap D'$ is open in the infinite-rank
$P$ and cannot be contained in the finite-rank factor $H$. Choose
$u\in(P\cap D')\setminus H$. The asserted core is contained in
$H\cap uHu^{-1}=1$. Every open subgroup of $H$ is nonabelian free
pro-$p$ by the Schreier formula. A central element normalizes each of
two distinct cyclic basis factors, and malnormality puts it in their
trivial intersection. This is slimness.
\end{proof}

\begin{theorem}
For\label{thm-recon-wildreconstruction} almost every pair in $N^2$, the field $K=\overline\ReconQ^H$ is
henselian, contains $\mu_\infty$, has the slim core-free rank-two
group described in Proposition~\ref{prop-recon-wildfreefactor}, and satisfies
$\ReconR(E)$ for every finite extension $E/K$.
\end{theorem}
\begin{proof}
The\phantomsection\label{thm-recon-wildreconstruction:proof}\label{thm-recon-wildintro:proof} fixed field of $D$ is henselian for the chosen valuation; every
algebraic extension of a henselian field is henselian. Thus $K$ is
henselian. The roots-of-unity assertion was proved above. Intersect
the Haar-full sets in Propositions~\ref{prop-recon-wildarithmetic} and
\ref{prop-recon-wildfreefactor}, and apply
Theorem~\ref{thm-recon-henseliancriterion}.
\end{proof}

\begin{corollary}
For\label{cor-recon-wildscalarpoints} the same pairs and finite $E/K$, a $G_E$-equivariant function
$h:\overline\ReconQ^\times\to\overline\ReconQ^\times$ satisfying
$\kappa_L(h(t))=\alpha\kappa_L(t)$ for all finite $L/E$ and
$\alpha\in\Z_p$ has $\alpha=m/n\in\ReconQ\cap\Z_p$ and
$h(t)^n/t^m\in\mu_\infty$. Every actual pinned automorphism of
$\mathbf A^1_{E,\ReconEt}$ has point function $t\mapsto ut+v$ with
$u\in E^\times$, $v\in E$.
\end{corollary}
\begin{proof}
Apply\phantomsection\label{cor-recon-wildscalarpoints:proof} condition (b) to $h(p)\in E^\times$, then condition (a) to
$h(t)^n/t^m$ over a field containing $t$. The second assertion follows
from $\ReconR(E)$ and the elementary classification of $E$-automorphisms
of the affine line.
\end{proof}

The relative theorem applies equally to bases whose generic fields are
finite extensions of these generic wild fixed fields. This wild family is Haar-null in $G_\ReconQ^2$, since $N$ lies in the
infinite-index subgroup $\ker\chi_p$. Its fields fail Kummer-faithfulness,
so it also supplies a class of globally exceptional fixed-field pairs
outside the first arithmetic argument. The conclusions
are almost-everywhere statements within $N^2$. They do not decide reconstruction
for every specified exceptional core-free pair.

\section{A divisible algebraic radical}

We now allow a specified nonunit algebraic number to be infinitely divisible.
This changes the Kummer kernel, so Theorem~\ref{thm-recon-henseliancriterion} does
not apply directly. Lang's $p$-adic six-exponentials theorem supplies the
replacement for its uniformizer-line condition.

Fix $a\in\overline\ReconQ^\times$ with $v_p(a)\ne0$, and write
\[
 D_a=\mu_\infty a^\ReconQ
 =\{b\in\overline\ReconQ^\times:b^n/a^m\in\mu_\infty
       \text{ for some }n\ge1,\ m\in\ReconZ\}.
\]
The choice of compatible radicals does not affect this group.

\begin{theorem}[Radical-kernel criterion]
Let\label{thm-recon-radicalcriterion} $K\subset\overline\ReconQ$ be henselian for the chosen nontrivial $p$-adic
valuation and contain $D_a$. Suppose:
\begin{enumerate}[label=(\alph*)]
\item For every finite $E/K$, the kernel of
 $\kappa_E:E^\times\to H^1(G_E,\Q_p(1))$ is $D_a$.
\item If $b,c\in K^\times$ and
 $\kappa_K(b)=\alpha\kappa_K(c)$, $\alpha\in\Q_p$, then, in a number
 field $F\subset K$ containing $a,b,c$, the local classes satisfy
 \[
 \kappa_{F_v}(b)-\alpha\kappa_{F_v}(c)
       \in\Q_p\kappa_{F_v}(a).
 \]
\end{enumerate}
Then $\mathcal R(E)$ holds for every finite extension $E/K$.
\end{theorem}

The local relation in (b) is unchanged by finite enlargement of $F$;
restriction on rational local Kummer cohomology is injective by
restriction--corestriction. Condition (b) is imposed only at $K$.
In particular it does not assert that a scalar relation with
$\kappa_K(a)=0$ has rational coefficient.

\begin{lemma}
Assume\label{lem-recon-radicalresidues} the hypotheses of Theorem~\ref{thm-recon-radicalcriterion}.
Let $E/K$ be finite, $U\subset\mathbf G_{m,E}$ cofinite, and
$\xi=\beta+\rho\kappa(T)\in H^1(U,\Q_p(1))$.
If every specialization at $t\in U(E)$ equals
$\kappa_E(F(t))$ for an actual $F(t)\in E^\times$, then $\rho\in\ReconQ$.
Consequently every boundary residue of a translated Kummer class
pulled back by an actual pinned morphism is rational. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~1, p.~15-02]{ReconLangSerre}; \citet[Theorem~4.18(4),(5)]{ReconCHW}; \citet[\S1.1, Theorem~1, p.~15-02]{ReconLangSerre}; \citet[\S7.8, Lemma~7.33 and the definition of the
henselization, pp.~191--192]{ReconKuhlmann}.} \begin{proof} Choose\phantomsection\label{lem-recon-radicalresidues:proof} $t_0\in\ReconQ^\times\cap U(E)$ and put $d=[E:K]$.
For each admissible rational $t$, corestriction gives
\[
 \kappa_K\!\left(N_{E/K}\frac{F(t)}{F(t_0)}\right)
       =d\rho\,\kappa_K(t/t_0).
\]
Choose three multiplicatively independent positive rational $p$-adic
units $r_i$ sufficiently close to $1$ that both $\log r_i$ and
$d\rho\log r_i$ lie in the exponential convergence ball, and with
$t_0r_i\in U(E)$. Large powers of three distinct primes other than
$p$ give such units and avoid the finitely many forbidden values.
Their logarithms are $\ReconQ$-linearly independent: an integral relation
would make a positive rational product of the $r_i$ a root of unity,
hence $1$, contrary to their disjoint prime supports.

Set $b_i=N_{E/K}(F(t_0r_i)/F(t_0))$. Hypothesis (b) gives
\[
 \kappa(b_i)=d\rho\kappa(r_i)+\delta_i\kappa(a)
\]
in a common finite local model. The valuation functional gives
$\delta_i=v_p(b_i)/v_p(a)\in\ReconQ$.
After adjoining the necessary radical, the algebraic unit
$c_i=b_i a^{-\delta_i}$ satisfies
$\log c_i=d\rho\log r_i$.
Moreover $\exp(d\rho\log r_i)$ is algebraic. Indeed, a positive
power of $c_i$ lies in a sufficiently small principal-unit group,
where exponential and logarithm are inverse; the same power of
$\exp(\log c_i)$ therefore equals that power of $c_i$.

Apply Lang's theorem as stated in Serre's $p$-adic exposition
\cite[Theorem~1, p.~15-02]{ReconLangSerre}. For the rank-three lattice
$A=\sum_i\ReconZ\log r_i$, the exponentials with exponents $1,d\rho$
converge and are algebraic at every element of $A$.
The inequality $2>3/(3-1)$ makes $1,d\rho$ linearly dependent over
$\ReconQ$. Thus $\rho\in\ReconQ$; the case $\rho=0$ is immediate.

For the last assertion, use the curve trace in
Lemma~\ref{lem-recon-rationalresidues}. A Riemann--Roch function has the
chosen boundary point as sole pole and places the other boundary
points over $0$. The corestricted class has zero residues at the
deleted branch points and is $\beta+\rho\kappa(T)$.
Its actual values are products over the finite fibers. The residue
at infinity is the original residue multiplied by its residue-field
degree, with sign opposite $\rho$; no ramification factor is added.
The assertion just proved makes that residue rational.
Transverse curves give the same conclusion in higher dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-recon-radicalcriterion}]
We\phantomsection\label{thm-recon-radicalcriterion:proof} verify the two places where the proof of
Theorem~\ref{thm-recon-henseliancriterion} uses its torsion-only kernel.
This also specifies why no additional arithmetic hypothesis is hidden
in the norm-polynomial argument.

First, $D_a$ is uniformly isolated at $1$ in the $p$-adic topology.
For $q\ne0$ one has $v_p(\zeta a^q)=qv_p(a)\ne0$, so
$|\zeta a^q-1|_p\ge1$. For $q=0$, a nonidentity root of unity has
distance at least $p^{-1/(p-1)}$ from $1$.
Consequently a continuous $D_a$-valued function is locally constant.
The proof of Lemma~\ref{lem-recon-henseliancontinuity} applies over every
finite extension $E/K$ with the same published inputs. Such an $E$
is not separably closed: a rational prime $\ell\ne p$ has valuation
zero, is not a root of unity, and so is outside $D_a$ and has
nonzero Kummer class by (a). Thus the cited identification of the
étale-open and henselian valuation topologies still applies.

Fix a finite $E/K$, a smooth connected affine $E$-variety $X$ with
an $E$-point, and the actual point function $f$ of a pinned map to
$\ReconGm$. For a finite projection $g:X\to\mathbb A^n$ of degree $d$,
the norm of $f-c$ on its finite étale fibers has the corestricted
translated Kummer class. By Lemma~\ref{lem-recon-radicalresidues}, its
boundary exponents on a principal affine open are rational.
The open has Picard group zero, so the class is an arithmetic
constant plus a rational linear combination of the Kummer classes
of its boundary equations. Clear denominators and subtract a fixed
point value. Hypothesis (a) puts the quotient of the actual
normalized norm and the corresponding rational expression in $D_a$.
Continuity and the preceding isolation make this quotient locally
constant. Thus the actual norm is an algebraic analytic root germ.

Interpolate at $d+1$ constants exactly as in
Lemma~\ref{lem-recon-normpolynomials}. This gives a monic degree-$d$
polynomial $P_g(t,Z)$ with algebraic coefficient germs, whose
specializations at all but finitely many constants have a positive
power in $\overline\ReconQ(t)$. Lemma~\ref{lem-recon-powerdescent} gives
$P_g\in\overline\ReconQ(t)[Z]$. That lemma is unchanged: the ratios of
Galois conjugates of a fixed algebraic power are roots of unity,
irrespective of the larger arithmetic Kummer kernel.
The equality of geometric classes and equality at the normalizing
point give the full class equality on the relevant open.
As in Lemma~\ref{lem-recon-normpolynomials}, unramifiedness forces zero
divisor orders, and injectivity from the normal source to a dense
open extends this equality. Interpolation shows that the coefficients
are regular at any fixed good fiber under consideration.

Here is the second replacement. For such a fiber $t$, set
\[
 P_t(Z)=\prod_{g(x)=t}(Z-f(x)).
\]
The class equality and (a) imply
$P_t(c)/P_g(t,c)\in D_a$ for every algebraic constant $c$ outside a
finite set. Both polynomials are monic of degree $d$.
At $c=p^{-m}$ their ratio tends to $1$ $p$-adically as $m\to\infty$.
Uniform isolation of $D_a$ makes the ratio exactly $1$ for all
sufficiently large $m$. Therefore $P_t=P_g(t,Z)$.
Thus the rationally descended polynomial gives every actual norm,
not only its Kummer class or a local germ.

The remaining graph and extension argument in the proof of
Theorem~\ref{thm-recon-henseliancriterion} now applies verbatim.
For clarity, its hypotheses have all been established: the graph is
finite over a dense source open, and each finite projection has the
correct monic norm polynomial on all good fibers. A second generic
finite projection, together with the last graph coordinate, is
generically injective on each dominating graph component and
separates those components. Their distinct minimal polynomials all
divide the degree-$d'$ norm polynomial. Hence the sum of their
degrees over $X$ is at most one. This gives one rational graph.
Galois equivariance descends the function to $E$; continuity along
transverse henselian curves excludes poles and recovers the values
at the remaining points. Normality makes the function regular,
and the target $\ReconGm$ makes it a unit. The point-function criterion
\cite[Theorem~4.18(4),(5)]{ReconCHW} gives $\mathcal R(E)$.
The proof applies to every finite $E/K$: residue evaluations are
always normed back to $K$ before (b) is used.
\end{proof}

The radical kernel has a trivial sufficiently small local germ, so
Theorem~\ref{thm-recon-generalgermcriterion} reduces reconstruction to
finding a scalar-testing unit. An unramified unit belongs to the field: the field contains all roots
of unity, which force its local Galois action into inertia.
Lang's theorem on \(p\)-adic exponentials, in Serre's account
\cite[\S1.1, Theorem~1, p.~15-02]{ReconLangSerre}, converts independent
conjugate logarithms into the required rationality of the scalar.

\begin{proof}[An unramified anchor and the finite local germ criterion]

We\phantomsection\label{thm-recon-radicalcriterion:proof:unramified-anchor} use Lemma~\ref{lem-recon-unramifiedanchor} and
Theorem~\ref{thm-recon-generalgermcriterion}, whose proofs do not use the
present theorem. The scalar-testing lemma imports Lang's theorem on
\(p\)-adic exponentials in Serre's exposition
~\cite[\S1.1, Theorem~1, p.~15-02]{ReconLangSerre}; its application has a
free additive lattice of rank \(3\) and two multipliers. Keep the
notation \(a\) for the element defining \(D_a\), and write \(a_*\) for
the new scalar-testing unit.

Put \(F_0=\ReconQ(a)\) and \(M_0=(F_0)_v\). The anchor lemma supplies
a cyclic unramified extension \(L/M_0\) of degree \(5\), a generator
\(\sigma\), and an algebraic unit \(a_*\in L\) whose three logarithms
\[
 \log_p\frac{\sigma^i(a_*)}{a_*},\qquad 1\leq i\leq3,
\]
are linearly independent over \(\ReconQ\). We first check that this
unit belongs to \(K\). Henselianity means that the chosen valuation has
a unique extension to \(\overline{\ReconQ}\), so every element of
\(G_K\) preserves it. As \(F_0\subset K\), this gives
\[
 G_K\subset D\cap G_{F_0}=G_{M_0}.
\]
Here the local group is identified with the corresponding decomposition
subgroup. These henselianity and decomposition-field identifications
are the ones in ~\cite[\S7.8, Lemma~7.33 and the definition of the
henselization, pp.~191--192]{ReconKuhlmann}.
Moreover \(\mu_\infty\subset D_a\subset K\). The reductions of the
prime-to-\(p\) roots of unity exhaust the multiplicative group of the
algebraic residue field. Thus every element of \(G_K\) acts trivially
on that residue field, and
\[
 G_K\subset I_{M_0}.
\]
It therefore fixes the unramified extension \(L\), proving
\(a_*\in K\). This step uses henselianity and all these roots of unity;
fixation by wild inertia alone would not prove the required containment
for the arbitrary field in the criterion.

Suppose that \(b\in K^\times\) and
\(\kappa_K(b)=\alpha\kappa_K(a_*)\), with \(\alpha\in\Q_p\).
Hypothesis~\textup{(b)} gives a number field \(F\subset K\) containing
\(a,b,a_*\) such that
\[
 \kappa_{F_v}(b)-\alpha\kappa_{F_v}(a_*)
       \in\Q_p\kappa_{F_v}(a).
\]
Choose a finite Galois extension \(M/M_0\) containing \(F_v\) and
\(L\). Restricting this relation gives
\[
 \kappa_M(b)-\alpha\kappa_M(a_*)
 \in\Q_p\kappa_M(a)
 \subset\operatorname{res}_{M/M_0}
              H^1(G_{M_0},\Q_p(1)),
\]
because \(a\in M_0\). Lemma~\ref{lem-recon-unramifiedanchor} now
implies \(\alpha\in\ReconQ\).

Let \(E/K\) be any finite extension. If
\(\kappa_E(b)=\alpha\kappa_E(a_*)\), Kummer compatibility with the norm
and corestriction gives
\[
 \kappa_K\!\left(\operatorname{Norm}_{E/K}b\right)
   =[E:K]\alpha\,\kappa_K(a_*).
\]
The preceding base-field conclusion implies
\([E:K]\alpha\in\ReconQ\), hence \(\alpha\in\ReconQ\).
No normality of \(E/K\) is needed. The unit \(a_*\) is not a root of
unity, since otherwise all three displayed logarithms would vanish.
As \(v_p(a)\ne0\), the valuation-zero elements of
\(D_a=\mu_\infty a^{\ReconQ}\) are precisely \(\mu_\infty\).
Consequently \(a_*\notin D_a\), and hypothesis~\textup{(a)} shows
\(\kappa_E(a_*)\ne0\) for every finite \(E/K\).

Finally, choose \(r_0>1/(p-1)\). An element \(z\in D_a\) with
\(v_p(z-1)>r_0\) has valuation zero, hence is a root of unity; the
logarithm and exponential on this ball show that it must be \(1\).
Thus
\[
 D_a\cap\{z:v_p(z-1)>r_0\}=\{1\}\subset M_0.
\]
All hypotheses of Theorem~\ref{thm-recon-generalgermcriterion} now
hold: the exact stable kernel is hypothesis~\textup{(a)}, the finite
local germ was just established, and the same anchor \(a_*\) has a
nonzero class and only rational proportionality scalars over every
finite extension. That theorem yields \(\mathcal R(E)\) for every
finite \(E/K\), proving the claim.
\end{proof}

\begin{theorem}[Generic pairs fixing a radical]
Let\label{thm-recon-radicalgeneric} $F\subset\overline\ReconQ$ be a number field containing $a$, and put
\[
 N_a=\ker\bigl(\kappa_a|_{N\cap G_F}\bigr),
 \qquad N=P\cap\ker\chi_p.
\]
For Haar-almost every pair $(\sigma_1,\sigma_2)\in N_a^2$, put
$H=\overline{\langle\sigma_1,\sigma_2\rangle}$ and
$K=\overline\ReconQ^H$. Then $H$ is a rank-two free factor of $P$, is
slim, and satisfies $\operatorname{core}_{D'}(H\cap D')=1$ for
every open subgroup $D'$ of the ambient decomposition group.
Moreover $K$ satisfies both hypotheses of
Theorem~\ref{thm-recon-radicalcriterion}, and $\mathcal R(E)$ holds for
every finite extension $E/K$.
\end{theorem}

\begin{proof}
For\phantomsection\label{thm-recon-radicalgeneric:proof} a finite local field $M$ containing $F_v$, put $N_M=N\cap G_M$.
Lemma~\ref{lem-recon-localkummer} makes the restriction of
$\kappa_M(a)$ to $N_M$ nonzero, since $v_p(a)\ne0$.
Its image is a rank-one $\Z_p$ lattice, so
$N_M/(N_a\cap G_M)$ is that lattice. Subtracting a multiple of
$\kappa_M(a)$ and applying the same lemma gives
\[
 \ker\!\left(H^1(G_M,\Q_p(1))\longrightarrow
       \operatorname{Hom}(N_a\cap G_M,\Q_p(1))\right)
       =\Q_p\kappa_M(a).
\]
For algebraic $b$, membership in this line gives
$\kappa_M(b)=\delta\kappa_M(a)$ with
$\delta=v_p(b)/v_p(a)\in\ReconQ$. Clearing denominators shows
$b^n/a^m\in\mu_\infty$. Thus the local kernel on algebraic
elements is precisely $D_a$.

The subgroup $N_a$ is normal in the local decomposition group over
$F_v$: the Kummer cocycle conjugation identity multiplies its
character by $\chi_p$. It fixes every radical of $a$.
The $p$-part follows from its definition; the prime-to-$p$ part
follows because wild inertia, after fixing roots of unity, cannot
map nontrivially to a finite group of order prime to $p$.
Hence $D_a\subset K$.

Apply Lemma~\ref{lem-recon-affinecomplements} inside $N_a$ to the
nonzero local characters of every algebraic $b\notin D_a$.
Their conjugacy spans are finite dimensional in finite Galois
number-field models. There are only countably many such models
and elements. Outside their union of null sets, none of these
characters vanishes on $H$ intersected with its defining open
subgroup. If its restriction vanished after a finite extension
of $K$, it would vanish on an open subgroup of that intersection,
and hence everywhere, because $\Q_p$ is torsion-free.
This proves (a) at every finite extension.

For (b), two independent local classes modulo $\Q_p\kappa(a)$
give two independent characters on $N_a\cap G_L$, for a number
field $L$ containing their defining elements. Their image in
$\Q_p^2$ is a full lattice. Conditional on both generators being
in this open subgroup, their two evaluation columns have independent
Haar distribution, and the determinant-zero locus has measure zero.
Remove the countably many such loci. If $b,c\in K^\times$, take
$L\subset K$ containing $a,b,c$, so both generators lie in this
open subgroup. A global scalar relation forces local dependence
modulo $\kappa(a)$. If $c\notin D_a$, condition (a) makes its
global class nonzero and identifies the local coefficient with
the given $\alpha$. If $c\in D_a$, then $b\in D_a$ by (a) and
the conclusion is immediate. This proves (b) with its exact scalar.

It remains to check that these pairs are factors of the original
$P$, although $N_a$ need not be normal in $P$.
Put $P_F=P\cap G_F$, an open subgroup of $P$.
The quotient $P_F/N_a$ is an extension of the finitely generated
cyclotomic group $\chi_p(P_F)$ by the rank-one lattice
$(N\cap G_F)/N_a$. Thus it is finitely generated.
The image of $N_a$ in $P_F/\Phi(P_F)$ has finite codimension,
and consequently so does its image in $P/\Phi(P)$: the image of
the open group $P_F$ already has finite codimension there.
The primitive-pair and projective-section argument of
Proposition~\ref{prop-recon-wildfreefactor} now makes almost every pair
a free factor of $P$. The same malnormality argument proves
slimness and every asserted trivial core.
Finally $K$ is algebraic over the henselian fixed field of the local
decomposition group over $F_v$, so is henselian. Intersect the
full-measure sets and apply Theorem~\ref{thm-recon-radicalcriterion}.
\end{proof}

For $a=p$ this gives pairs in $\ker(\kappa_p|_N)$.
This subgroup is Haar-null in $N$, since its defining character has
nonzero infinite image. More generally each $N_a$ is Haar-null in
$N\cap G_F$. These are additional almost-everywhere families inside
the exceptional set of Theorem~\ref{thm-recon-wildreconstruction}.
They do not assert reconstruction for every specified exceptional pair.

\section{Algebraic descent and subfields}

Algebraic descent uses the finite-presentation interface for étale topoi. It needs no transcendental base-change formula.

\begin{lemma}
Let\label{lem-recon-algebraicdescent} $L/k$ be algebraic in characteristic zero. If $\ReconR(L)$ holds,
then $\ReconR(k)$ holds. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~4.18(5)]{ReconCHW}; \citet[Tags~0EYL and~01ZM]{ReconStacksLimits}; \citet[Theorem~A.8 and Corollary~A.9]{ReconCHW}.} \begin{proof} By\phantomsection\label{lem-recon-algebraicdescent:proof} \cite[Theorem~4.18(5)]{ReconCHW}, it suffices to realize the point
function of a pinned map from a regular connected affine finite-type
$k$-scheme $X$ with a rational point to $\ReconGm$.
For each finite subextension $k'/k$ of $L/k$, slice the given map
at the finite étale constant object defined by $k'$.
Its structural isomorphism over $k_{\ReconEt}$ identifies the inverse
image of that object with the corresponding constant object of $X$.
This gives compatible geometric morphisms over all finite $k'$.

These maps pass to \(L\) on the small \'etale sites.
Use affine charts in the target to see this explicitly.
For such a chart over \(L\) choose a model over \(k'\),
pull it back by the slice functor and then extend scalars
to \(L\). The source is topologically noetherian and the
target quasi-compact and quasi-separated at each finite
stage, so the resulting chart is represented by a
quasi-compact separated \'etale scheme by
\cite[Theorem~A.8 and Corollary~A.9]{ReconCHW}.
Two models of a chart and the isomorphism between them
can be compared over one finite extension by
\cite[Tag 01ZM]{ReconStacksLimits}, enlarging it for the
inverse and the two identities. Compatibility of the slices
identifies the resulting pullbacks. The same argument for
arrows and compositions defines the functor on the affine
basis. Since the target \(\ReconGm\) is affine, finite
limits of these charts remain affine, and their defining
finite diagrams descend. The calculation of covering
families on the affine basis is
\cite[Tag 0EYL]{ReconStacksLimits}. A finite covering
family descends to a covering family at a common stage.
Thus finite limits and covers are preserved, giving the
geometric morphism on sheaves. On finite \'etale
\(L\)-algebras the same construction takes the given
base comparison at a field of definition. This supplies
the structural isomorphism, and on a common algebraic
closure \(\bar k\) gives the original point function.

The resulting map is pinned. A closed point of $X_L$ projects to
a point of $X$ with algebraic residue field over $k$; that residue
field is finitely generated, so finite, and the point is closed.
Its image in the target over $k$ is closed. The fiber of its scalar
extension to $L$ is zero dimensional, so its resulting image is
closed over $L$.

Since characteristic zero makes the regular source smooth,
$X_L$ is regular. Reconstruction over $L$ gives a unit
$u_L\in\mathcal O(X_L)^\times$ with the given point function.
After extension to $\bar k$, this function is $G_k$-equivariant.
For every $\sigma\in G_k$, the regular functions $\sigma u_L$
and $u_L$ agree at every geometric point. Reducedness makes them
equal. Writing the element of $\mathcal O(X)\otimes_k\bar k$
in a finite $k$-linearly independent set of coefficients shows
that these coefficients belong to $k$. The same holds for its
inverse, so it descends to a unit of $\mathcal O(X)$.
The CHW point-function criterion proves $\ReconR(k)$.
\end{proof}

\begin{corollary}
Let\label{cor-recon-subfields} $K$ be any of the fixed fields in
Theorems~\ref{thm-recon-two-line}, \ref{thm-recon-wildreconstruction},
\ref{thm-recon-radicalgeneric} or~\ref{thm-recon-generalsubspace}. Every finite extension of every
subfield of $K$ satisfies $\ReconR$.
For every integer $e\ge2$, Haar-almost every tuple
$(\sigma_1,\ldots,\sigma_e)\in G_\ReconQ^e$ has the property that
every finite extension of $\overline\ReconQ^{\langle\sigma_1,\ldots,
\sigma_e\rangle}$ satisfies $\ReconR$.
\end{corollary}

\begin{proof}
If\phantomsection\label{cor-recon-subfields:proof} $k\subset K$ and $E/k$ is finite, embed $E$ into $\overline\ReconQ$.
Then $EK/K$ is finite and satisfies $\ReconR$ by the relevant theorem.
The algebraic extension $EK/E$ and
Lemma~\ref{lem-recon-algebraicdescent} give $\ReconR(E)$.
For the second assertion, the fixed field of all $e$ elements is
a subfield of the fixed field of the first two. The full-measure
set of good pairs times $G_\ReconQ^{e-2}$ has full product Haar measure.
\end{proof}

\section{A rational unit and its nondiscrete Kummer kernel}

The nonzero-valuation hypothesis in Theorem~\ref{thm-recon-radicalgeneric}
has a concrete boundary. Fix a rational $p$-adic unit
$u\in\ReconQ^\times\setminus\{1,-1\}$ and put
\[
 F_0=\overline\ReconQ\cap\Q_p,\qquad
 N_u=\ker(\kappa_u|_N),\qquad
 W=\{b\in\overline\ReconQ^\times:
       v_p(b)=0,\ b^n\in F_0\text{ for some }n\ge1\}.
\]
The intersection uses the fixed embedding into $\overline\Q_p$.
Write $\log_p$ for the $p$-adic logarithm on algebraic units.

\begin{proposition}[The unit kernel]
The\label{prop-recon-unitkernel} group $N_u$ does not depend on the choice of $u$. Moreover
\[
 W=\{b\in\overline\ReconQ^\times:
             v_p(b)=0,\ \log_p(b)\in\Q_p\}.
 \tag{U1}\label{eq-recon-unitkernel}
\]
For Haar-almost every pair in $N_u^2$, its closed generated subgroup
$H$ is a rank-two free factor of the original wild inertia $P$,
is slim, and has trivial core in every open subgroup of the ambient
local decomposition group. For $K=\overline\ReconQ^H$ and every finite
$E/K$,
\[
 W\subset K^\times,\qquad
 \ker\bigl(E^\times\longrightarrow H^1(G_E,\Q_p(1))\bigr)=W.
 \tag{U2}\label{eq-recon-unitstable}
\]
Every relation $\kappa_K(b)=\alpha\kappa_K(c)$ gives, over any
number field $F\subset K$ containing $b,c$,
\[
 \kappa_{F_v}(b)-\alpha\kappa_{F_v}(c)
                \in\Q_p\kappa_{F_v}(u).
\]
\end{proposition}
\begin{proof}
The\phantomsection\label{prop-recon-unitkernel:proof} rationalized local Kummer space over $\Q_p$ is the direct sum
of its valuation line and its one-dimensional principal-unit line.
Every rational non-torsion $p$-adic unit spans the latter, so their
Kummer homomorphisms on $N$ are nonzero scalar multiples of one
another. Their kernels are therefore equal.

For a finite local field $M/\Q_p$, Lemma~\ref{lem-recon-localkummer}
and factorization through the nonzero lattice $\kappa_u(N\cap G_M)$
give
\[
 \ker\bigl(H^1(G_M,\Q_p(1))\to
       \ReconHom(N_u\cap G_M,\Q_p)\bigr)=\Q_p\kappa_M(u).
\]
The decomposition by valuation and logarithm says that an algebraic
$b\in M^\times$ lies on this line precisely when $v_p(b)=0$ and
$\log_p(b)\in\Q_p$. For completeness, the latter two conditions
are equivalent to the power condition defining $W$. Enlarge $M$
to a finite Galois local field. Every Galois ratio $g(b)/b$ then
has valuation and logarithm zero, so belongs to the finite group
$\mu(M)$. A common exponent makes $b^n$ fixed by $G_{\Q_p}$,
and hence places it in $F_0$. The converse follows by taking logs.

Every element of $F_0$ is fixed by the ambient local group.
For a unit $a\in F_0$, its Kummer class lies on the same local
unit line, so $N_u$ fixes its compatible $p$-power roots. It fixes
prime-to-$p$ roots as well: it fixes roots of unity, and its action
on such a root defines a homomorphism from a pro-$p$ group to a
finite prime-to-$p$ group. Thus $W$ is fixed by $N_u$ and is divisible.

Apply Lemma~\ref{lem-recon-affinecomplements} to the finite conjugacy
span of the Kummer character of each algebraic $b\notin W$.
The exact local kernel makes this character nonzero. Countably
many finite Galois number fields and algebraic elements give one
Haar-full set. If the character vanished over a finite $E/K$,
it would vanish on an open subgroup of the relevant intersection
with $H$ and therefore everywhere on that intersection, since
$\Q_p$ is torsion-free. This proves \eqref{eq-recon-unitstable}.

The two-character evaluation argument used in
Theorem~\ref{thm-recon-radicalgeneric} applies to the exact local kernel
just computed and gives the scalar comparison, including its
specified coefficient $\alpha$. Finally $P/N_u$ is an extension
of a finitely generated cyclotomic group by a rank-one lattice.
The finite-codimension Frattini and projective-section argument of
Proposition~\ref{prop-recon-wildfreefactor} therefore gives a free factor
of $P$, and its malnormality gives slimness and all the stated cores.
\end{proof}

A related human algebraicity argument is Tsujimura's criterion for
translated quasi-rational functions
\cite[Definition~3.1 and Proposition~3.6, pp.~25--29]{ReconTsujimura2023}.
There the constants form an infinite algebraic extension, and the functions
are on a smooth proper curve. The local norm-polynomial and logarithmic
kernel arguments here have different hypotheses and conclusions.
Tsujimura's main theorem and cyclotomic corollary concern relative
birational isomorphisms of curves
\cite[Theorem~A and Corollary~B, pp.~6--7]{ReconTsujimura2023}; they do not
assert the full reconstruction of pinned étale-topos morphisms over the
local fields of Corollary~\ref{cor-recon-cyclotomiclocal}.

\begin{proposition}[Translated values and an additive intersection]

If\label{prop-recon-unittranslated} $a,b\in\overline\ReconQ$ satisfy
\[
 \frac{a-c}{b-c}\in W
 \quad\text{for every }c\in\ReconQ\text{ with }a,b\ne c,
 \tag{U3}\label{eq-recon-unittranslated}
\]
then $a=b$. Consequently all rational translates of the rational
$p$-Kummer class separate every value over each field in
\eqref{eq-recon-unitstable}.

For any integer $m>1/(p-1)$,
\[
 W\cap(1-p^mW)
   =\{1-p^m t:t\in F_0^\times,\ v_p(t)=0\}.
 \tag{U4}\label{eq-recon-unitscaled}
\]
In particular this intersection recovers $\mathcal O_{F_0}^\times$
by subtracting from $1$ and dividing by $p^m$; its $p^{\ReconZ}$-multiples,
together with zero, recover $F_0$.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Definition~3.1 and Proposition~3.6, pp.~25--29]{ReconTsujimura2023}; \citet[Theorem~A and Corollary~B, pp.~6--7]{ReconTsujimura2023}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
Assume\phantomsection\label{prop-recon-unittranslated:proof} $a\ne b$ and choose a finite Galois local field $M$
containing them. For $g\in\ReconGal(M/\Q_p)$, each admissible rational
$c$ gives a root of unity in $M$ as the value of
\[
 R_g(T)=\frac{(g(a)-T)(b-T)}{(g(b)-T)(a-T)}.
\]
Indeed a power of $(a-c)/(b-c)$ lies in $\Q_p$. Since $\mu(M)$
is finite, $R_g$ takes one value infinitely often and is constant.
Its value at infinity is $1$. Comparing its two coefficients gives
$g(a)-a=g(b)-b=\delta$ and $\delta(b-a)=0$. Thus every $g$ fixes
both $a,b$, placing them in $F_0$. Choose a rational $c$ with
$v_p(a-c)>v_p(a-b)$, possible because $\ReconQ$ is dense in $\Q_p$.
Then $v_p(b-c)=v_p(a-b)$, contrary to the unit condition in
\eqref{eq-recon-unittranslated}. Hence $a=b$.

For \eqref{eq-recon-unitscaled}, write $x=1-p^m t\in W$ with $t\in W$.
Then $v_p(x-1)=m>1/(p-1)$. Its logarithm belongs to $\Q_p$ by
\eqref{eq-recon-unitkernel} and lies in the exponential convergence disk.
Consequently $x=\exp(\log_p x)\in\Q_p$, so $x\in F_0$ and
$t=(1-x)/p^m\in F_0^\times$ is a unit. The converse is immediate.
The same argument proves the useful local identity
\[
 W\cap\{x:v_p(x-1)>1/(p-1)\}
 =F_0\cap\{x:v_p(x-1)>1/(p-1)\}.
 \tag{U5}\label{eq-recon-unitgerm}
\]
\end{proof}

The finite-range argument above also occurs in the calculation
of the radical kernel in \cite[F.42]{IIIBQuartic}.
Section~\ref{sec:iiib-two-grids} gives that calculation.
Here the extra valuation-zero condition removes
the remaining constant-field ambiguity. The unscaled intersection
need not recover $F_0$: if $x,1-x\in W$ and some local automorphism
moves $x$, then $g(x)=\zeta x$ and $g(1-x)=\eta(1-x)$ give
$x=(1-\eta)/(\zeta-\eta)\in\ReconQ(\mu_\infty)$. Thus
\[
 W\cap(1-W)\subset F_0\cup\ReconQ(\mu_\infty).
\]
For $p\equiv2\pmod3$, a primitive cube root $\zeta_3\notin F_0$
is an example: $\zeta_3^3=1$ and $(1-\zeta_3)^6=-27$, and both
are $p$-adic units.

\begin{lemma}[Comparison with the metabelian inertia field]

Let\label{lem-recon-unitmetabeliancomparison} $I$ be local inertia, $F_p=\overline\ReconQ^{I'}$ and
$B_p=\overline\ReconQ^{I''}$. Put
\[
 W_p=\{b\in B_p^\times:b^n\in F_p^\times
                       \text{ for some }n\ge1\}.
\]
Then $W\subsetneq W_p$. For each generic free factor $H$ in
Proposition~\ref{prop-recon-unitkernel}, its fixed field $K$ and $B_p$
are incomparable under inclusion.
\end{lemma}
\begin{proof}
One\phantomsection\label{lem-recon-unitmetabeliancomparison:proof} has $F_0\subset F_p$ and $\mu_\infty\subset F_p$.
If $b^n\in F_0^\times$, the extension $F_p(b)/F_p$ is cyclic,
so it lies in the maximal abelian extension $B_p$ of $F_p$.
This gives $W\subset W_p$, and $p\in W_p\setminus W$ makes
the inclusion strict.

Since $I/P$ is abelian, $I'\subset P$ and
$I''\subset[P,P]\subset\Phi(P)$. The nonzero Frattini images
of the generators of $H$ show $H\not\subset I''$, whence
$B_p\not\subset K$. On the other hand $I''$ is nontrivial
and normal in $P$. For nontriviality, $P''\subset I''$ is
nontrivial: map four free generators of $P$ to
$1+E_{12},1+E_{23},1+E_{34},1+E_{45}$ in the group of
upper unitriangular $5$-by-$5$ matrices over $\mathbb F_p$.
The double commutator of the first pair and second pair is
$1+E_{15}\ne1$. If $I''\subset H$, normality would put
$I''$ in $H\cap gHg^{-1}$ for $g\in P\setminus H$,
contradicting malnormality of the proper free factor $H$.
Thus $I''\not\subset H$ and $K\not\subset B_p$.
\end{proof}

The earlier metabelian-field reconstruction theorem therefore does
not yield the present generic fields merely by algebraic descent.
The preceding comparison is about the fields and their kernels;
the norm argument below proves the required reconstruction directly.
For the comparison on \(B_p\) itself see
Sections~\ref{sec:iiib-evaluation} and \ref{sec:iiib-two-grids}.
The first studies cohomology classes through their evaluations.
The second distinguishes point values by moving the punctures
and obtains equivariance under one local group.
Theorem~\ref{thm:iiib-cycle} in Section~\ref{sec:iiib-cycle}
gives reconstruction over \(B_p\) and its finite extensions.

These arithmetic statements alone do not prove $\ReconR(K)$. The group $W$
contains $1+p^n$ and is not discrete at $1$, so a continuous
$W$-valued quotient need not be locally constant. The scalar comparison
still makes a relation with the uniformizer rational, since $v_p(u)=0$.
Lemma~\ref{lem-recon-unitnorm} supplies the additional finite-grid argument needed to
algebraize the actual norm polynomials.

The following argument combines puncture cohomology and affine geometry with the small local germ of the unit kernel.

\begin{proposition}[Affine point functions for the unit kernel]

Let\label{prop-recon-unitaffine} $E\subset\overline\ReconQ$ be henselian for the chosen valuation,
contain $W$, and have rational $p$-Kummer kernel $W$ over every
finite extension. Every pinned relative automorphism of
$\mathbb A^1_{E,\ReconEt}$ then has actual geometric point function
$x\mapsto ax+b$, with $a\in E^\times$ and $b\in E$.
This applies to every finite extension of each generic field in
Proposition~\ref{prop-recon-unitkernel}.
\end{proposition}
\begin{proof}
Normalize\phantomsection\label{prop-recon-unitaffine:proof} its equivariant bijective point function $f$ by an
$E$-affine postcomposition so that $f(0)=0,f(1)=1$.
The actual puncture-cohomology calculation gives units
$\alpha_a\in\Z_p^\times$ and, over every finite $L/E$ containing
the points in question,
\[
 \kappa_L\left(\frac{f(x)-f(a)}{f(b)-f(a)}\right)
 =\alpha_a\kappa_L\left(\frac{x-a}{b-a}\right).
 \tag{U6}\label{eq-recon-unitpuncture}
\]
This follows by subtracting evaluation at $b$ from the pullback
of the Kummer class of the puncture; the arithmetic base class
cancels. Both $f$ and its inverse are valuation-continuous on
finite extensions by Lemma~\ref{lem-recon-henseliancontinuity}.

We show that $f$ preserves affine lines in the vector space
$\overline\ReconQ$ over $F_0$. First $F_0\subset E$, since its units
belong to $W$ and its value group is $\ReconZ$. Let $a,b,c$ be three
distinct points on one such line and put $d_n=b+p^n(b-a)$.
The ratios $(d_n-a)/(b-a)$ and $(d_n-c)/(b-c)$ are in $F_0$ and
tend to $1$. They are eventually units, so their Kummer classes
vanish. Formula~\eqref{eq-recon-unitpuncture} puts the two image ratios
in $W$; continuity makes them tend to $1$. The local identity
\eqref{eq-recon-unitgerm} therefore puts them in $F_0$ for large $n$.
Thus $f(d_n)\ne f(b)$ lies on both lines $f(a)f(b)$ and
$f(c)f(b)$, forcing those lines to coincide. Applying the same
argument to the inverse shows that lines map onto lines.

Here the needed affine-geometry conclusion is elementary. Such
a bijection preserves planes, as a plane is the union of the
joining lines between two intersecting lines; its inverse gives
equality. It preserves parallel lines within a plane because
they are disjoint. Parallelograms give
$f(x+y)=f(x)+f(y)$ for linearly independent $x,y$.
Choose $z$ independent of $x$ and compare the sums
$x+(z-x)$ and $z+(-x)$ to obtain $f(-x)=-f(x)$.
For dependent $x,y$, comparison after adding an independent
$z$ proves the same additivity, with $x+y=0$ already covered.
Hence $f$ is additive and therefore $\ReconQ$-linear; in particular
it fixes every rational number.

Taking $a=0,b=1,x=p$ in \eqref{eq-recon-unitpuncture} now gives
$\alpha_0=1$, because $\kappa_E(p)\ne0$.
For every algebraic $x$ and every admissible rational $c$,
\eqref{eq-recon-unitpuncture} and $\ReconQ$-linearity imply
\[
 \kappa_L(f(x)-c)=\kappa_L(f(x-c))=\kappa_L(x-c).
\]
Proposition~\ref{prop-recon-unittranslated} forces $f(x)=x$.
Undoing the normalization proves the assertion.
\end{proof}

The proposition identifies actual point functions of
automorphisms. Its proof alone does not identify the entire inverse-image
functor or treat arbitrary noninvertible pinned morphisms.
The following section proves full reconstruction under the additional
uniformizer-line condition, which the generic fields satisfy.

\section{Reconstruction from a finite local kernel germ}

The group $W$ of Proposition~\ref{prop-recon-unitkernel} is not discrete, so one continuous
$W$-valued error does not determine an algebraic germ. A finite
collection of translated norm equations supplies the missing rigidity.
The argument below uses three local embeddings: after one source
coordinate is differentiated, two distinct embeddings remain available
to compare the output. It also explains why algebraicity in the
coordinates of a restriction of scalars is not the final assertion.

\begin{theorem}[Finite local kernel criterion]
Let\label{thm-recon-unitcriterion} $K\subset\overline\ReconQ$ be henselian for the chosen $p$-adic
valuation, and let $\mathcal D\subset K^\times$ be a subgroup.
Suppose $v_p(\mathcal D)=0$ and that there are a finite extension
$M_0/\Q_p$ in $\overline\Q_p$ and a real $r_0$ such that
\[
 \mathcal D\cap\{z:v_p(z-1)>r_0\}\subset M_0.
 \tag{\thesection.1}\label{eq-recon-unitlocalgerm}
\]
Suppose also that every finite $E/K$ satisfies
\[
 \ker\kappa_E=\mathcal D,
 \qquad
 \kappa_E(b)=\alpha\kappa_E(p)\Longrightarrow\alpha\in\ReconQ
 \quad(b\in E^\times,\ \alpha\in\Q_p).
 \tag{\thesection.2}\label{eq-recon-unitcriterion}
\]
Then $\ReconR(E)$ holds for every finite extension $E/K$.
\end{theorem}

For another proof, using the same two hypotheses
\eqref{eq-recon-unitlocalgerm} and \eqref{eq-recon-unitcriterion},
see Section~\ref{subsec:iiib-cycle-ratios}. There the local
condition controls the error at finitely many punctures before
interpolation.

\begin{corollary}[The rational-unit criterion]
The\label{cor-recon-rationalunitcriterion} conclusion holds when $\mathcal D=W$ and the stable-kernel
and uniformizer-line conditions in \eqref{eq-recon-unitcriterion} hold.
\end{corollary}
\begin{proof}
Use\phantomsection\label{cor-recon-rationalunitcriterion:proof} $M_0=\Q_p$ and the local identity \eqref{eq-recon-unitgerm}.
\end{proof}

\subsection{A finite interpolation test}

\begin{lemma}
Fix\label{lem-recon-unitgrid} $d\ge1$, a finite $M_0/\Q_p$, and a cyclic unramified
cubic extension $L_0/M_0$ with an algebraic basis $1,\theta_2,\theta_3$. There is a finite
set $C\subset\overline\ReconQ\cap L_0$, avoiding any prescribed finite
set, with the following property. Let $\sigma$ fix $M_0$ and act nontrivially
on $L_0$. If $P,Q$ are monic polynomials of degree $d$, $U,V$
have degree less than $d$, and all denominators are nonzero on
$C$, then
\[
 \frac{U(c)}{P(c)}=\frac{V(\sigma c)}{Q(\sigma c)}
 \quad(c\in C)
 \quad\Longrightarrow\quad U=V=0.
 \tag{\thesection.3}\label{eq-recon-unitgrid}
\]
The coefficient field may be any characteristic-zero field containing
the displayed constants. Finite local fields admit bases algebraic
over $\ReconQ$: approximate an Eisenstein polynomial and apply Hensel's lemma to a nearby uniformizer.
\end{lemma}
\begin{proof}
Take\phantomsection\label{lem-recon-unitgrid:proof} $B\ge2d$ and
\[
 C=\{s+n_1+n_2\theta_2+n_3\theta_3:0\le n_i\le B\},
\]
where a rational shift $s$ avoids the finitely many forbidden values.
The grid points are distinct. Cross multiplication in
\eqref{eq-recon-unitgrid} gives a polynomial of degree at most $2d-1$
in each of the three variables $n_i$. Repeated one-variable
interpolation makes it zero identically. The linear parts of $c$
and $\sigma c$ are independent: proportionality would have factor
$1$ by their first coordinates and would make $\sigma$ fix the
whole basis. Hence
$U(X)Q(Y)=V(Y)P(X)$ in two independent variables. The two proper
rational functions are therefore equal to a constant, which is
zero by their values at infinity.
\end{proof}

\subsection{Algebraic germs in the original coordinates}

For this lemma, let $\mathcal D\subset\overline\ReconQ^\times$ be any
subgroup satisfying the finite-local-germ condition
\eqref{eq-recon-unitlocalgerm}. The valuation-zero restriction is not
needed in this norm-algebraization step.
We use the notation of the norm construction in
Lemma~\ref{lem-recon-normpolynomials}. Thus $g:X\to\mathbb A^r$ is finite
and generically étale of degree $d$, $f$ is the actual point
function of a pinned morphism, and on an étale fiber
\[
 P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
 \tag{\thesection.4}\label{eq-recon-unitactualnorm}
\]
Fix an algebraic basepoint $t_0$ with split fiber after a finite
extension. The coefficients of $P_t$ are valuation-continuous near
$t_0$ by the henselian inverse branches and
Lemma~\ref{lem-recon-henseliancontinuity}.

\begin{lemma}[Algebraization of the actual norm]
Suppose\label{lem-recon-unitnorm} that for every algebraic $c$ outside the finite set of
actual values on the fiber over $t_0$ there are $N_c>0$ and
$R_c(T)\in\overline\ReconQ(T)^\times$, regular and nonzero near $t_0$,
such that
\[
 \frac{P_t(c)^{N_c}}{R_c(t)}\in\mathcal D.
 \tag{\thesection.5}\label{eq-recon-unitpowers}
\]
Assume these are actual identities over every finite extension,
with the continuity just stated. Then the coefficients of $P_t$
near $t_0$ are algebraic analytic germs over $\overline\ReconQ(T)$
in the original $r$ coordinates $T$. Moreover, for every such $c$,
the resulting monic polynomial germ $P(T,Z)$ satisfies
\[
 P(T,c)^{N_c}\in\overline\ReconQ(T)^\times.
 \tag{\thesection.6}\label{eq-recon-unitexactpowers}
\]
A neighborhood may be shrunk separately after each finite extension.
\end{lemma}
\begin{proof}
Multiply\phantomsection\label{lem-recon-unitnorm:proof} each $R_c$ by the algebraic value of the quotient at $t_0$,
so that the quotient in \eqref{eq-recon-unitpowers} is $1$ there. Choose
the grid $C$ of Lemma~\ref{lem-recon-unitgrid}, avoiding the roots of
$P_{t_0}$. Choose a finite Galois local field $M/M_0$ containing
the cubic field, all coefficients and initial values for these
finitely many equations, and $t_0$. All its generators can be
chosen algebraic over $\ReconQ$. A finite extension $E/K$ contains
these finitely many elements, and $E\cap M$ contains a number
field dense in $M$. Hensel's lemma then gives $\overline\ReconQ\cap M\subset E$:
approximate an algebraic root by that number field and use the unique
root in its sufficiently small Hensel ball.

For algebraic $t$ in a sufficiently small $M$-ball, continuity and
\eqref{eq-recon-unitlocalgerm} put every normalized quotient
\eqref{eq-recon-unitpowers} in $M_0$. Thus
$P_t(c)^{N_c}\in M$. The power map has a unique nearby inverse
branch through the nonzero value $P_{t_0}(c)\in M$, defined over
$M$, so $P_t(c)\in M$. This remains true when $p\mid N_c$:
the characteristic-zero derivative is nonzero and the ball is
made smaller. Interpolation at $d+1$ grid points now puts all
coefficients of the actual $P_t$ in $M$. No preservation of an
arbitrarily chosen finite local field was assumed.

Write an unknown monic polynomial as
$P(Z)=Z^d+\sum_{j<d}p_jZ^j$. Express in an algebraic $M_0$-basis
of $M$ the equations
\[
 P(c)^{N_c}/R_c(T)\in M_0\qquad(c\in C).
 \tag{\thesection.7}\label{eq-recon-unitweilsystem}
\]
The non-scalar coordinates vanish. After denominators are cleared,
these are polynomial equations over $F_*:=\overline\ReconQ\cap M_0$ in the scalar coordinates
of $T$ and the $d$ unknown $M$-coefficients. The scalar coordinates
of the original algebraic constants are still algebraic, and lie
in $M_0$, which explains the coefficient field $F_*$.

The vertical Jacobian at the basepoint is injective. A tangent
polynomial $U$, of degree less than $d$, in its kernel would satisfy
$U(c)/P_{t_0}(c)\in M_0$ for all $c\in C$. Conjugate by an element
$\sigma\in\ReconGal(M/M_0)$ nontrivial on the cubic field and apply
Lemma~\ref{lem-recon-unitgrid}, with $V=\sigma U$ and $Q=\sigma P_{t_0}$.
It gives $U=0$.

Select $d[M:M_0]$ equations with a nonsingular square Jacobian.
The polynomial implicit-function theorem gives a unique
$M_0$-analytic coefficient vector $p=\Phi(T)$ near the basepoint.
In the form used here, the theorem follows by translating the
basepoint, multiplying by the inverse Jacobian, and rescaling the
ball until the nonlinear remainder is a strict contraction.
Iteration converges to the unique branch. Its coordinate germs
are algebraic: the same polynomial system with invertible vertical
Jacobian is étale, of relative dimension zero, over the parameter
coordinates near this point.

The actual coefficients are in $M$, are close to their initial
values and satisfy these equations on a dense set of algebraic
points. Uniqueness identifies them with $\Phi$. Every remaining
equation in \eqref{eq-recon-unitweilsystem} vanishes on this dense set,
and hence identically. At this stage we have algebraicity in
$M_0$-coordinates; the following argument is necessary to recover
the original coordinates.

Over $\mathbf C_p$, split the scalar coordinates into independent
blocks $T_\tau$, indexed by $\tau\in\ReconGal(M/M_0)$. Denote the
output polynomial in the $\sigma$ block by $P_\sigma$.
Equation~\eqref{eq-recon-unitweilsystem} means that one common analytic
function $q_c$ occurs in all identities
\[
 P_\sigma(\sigma c)^{N_c}
       =\sigma(R_c)(T_\sigma)q_c\qquad(c\in C).
 \tag{\thesection.8}\label{eq-recon-unitsplit}
\]
Fix $\tau\ne1$ and differentiate with respect to one coordinate
of $T_\tau$. Choose $\sigma\ne1,\tau$ nontrivial on the cubic
field. Such a choice exists because that field has two distinct
nonidentity embeddings, and at most one is excluded by $\tau$.
The rational terms in the identity and $\sigma$ equations have
zero derivative. Logarithmic differentiation cancels the common
$q_c$ and the nonzero integer $N_c$, yielding
\[
 \frac{(\partial_\tau P_1)(c)}{P_1(c)}
   =\frac{(\partial_\tau P_\sigma)(\sigma c)}
           {P_\sigma(\sigma c)}\qquad(c\in C).
\]
Both numerators have degree less than $d$. The finite-grid lemma,
valid at every nearby coefficient value, gives
$\partial_\tau P_1=0$.

This holds for every off-diagonal block and every source coordinate.
Characteristic zero therefore makes the output independent of all
those blocks. Its Taylor coefficients in the original $T_1$
coordinates belong to $M$, since they are directional derivatives
of its $M$-valued restriction along $M$-directions. It is thus an
$M$-analytic germ in the original coordinates. It is algebraic over
$\overline\ReconQ(T_1)$: expand a nonzero polynomial relation over all
the split variables in the other variables; a nonzero coefficient
supplies the required relation in $T_1$ alone. No equivariance
under $G_M$ was used.

For any further algebraic constant $c$, enlarge $M$ and the finite
base field to include its data. The same construction gives a germ
matching the actual norm near $t_0$. It agrees with the first germ
on a product of infinite subsets of the first field accumulating
at $t_0$, hence agrees identically by successive one-variable
power-series identity theorems. The radius is allowed to shrink.
Now $P(T,c)^{N_c}/R_c(T)$ is analytic in the original $M$-coordinates
and has values in $M_0$ on dense algebraic points, and therefore
on the whole small $M$-ball. Its directional differential lies in $M_0$: take difference
quotients along increments $sv$ for fixed $v\in M$ and
$s\in\Q_p$ tending to zero. An $M$-linear differential with image
in $M_0$ is zero because $[M:M_0]>1$. Every partial derivative
vanishes, so the quotient is constantly its value $1$ at $t_0$.
This proves \eqref{eq-recon-unitexactpowers}.
\end{proof}

\subsection{The complete criterion and its fixed fields}

\begin{proof}[Proof of Theorem~\ref{thm-recon-unitcriterion}]
Fix\phantomsection\label{thm-recon-unitcriterion:proof} a finite $E/K$ and a pinned morphism from a regular connected
affine pointed $E$-scheme to $\ReconGm$, with actual point function $f$.
We explain every replacement needed in the proof of
Theorem~\ref{thm-recon-henseliancriterion}. The stable kernel condition forces $\mu_\infty\subset\mathcal D\subset K$
by applying it over finite extensions containing each root of unity.
Since $p\notin\mathcal D$, every
finite extension is not separably closed, and the same CHW and
JTWY continuity inputs apply. Condition~\eqref{eq-recon-unitcriterion}
gives rational residues exactly by Lemma~\ref{lem-recon-rationalresidues}:
the curve norm evaluation at $t_0$ and $p^mt_0$ produces a relation
with $\kappa(p)$. On a principal open in affine space the Picard
group is zero. Clearing those rational residues and evaluating at
a basepoint gives \eqref{eq-recon-unitpowers} for every translated norm.

Lemma~\ref{lem-recon-unitnorm} supplies algebraic coefficient germs with
all the exact power relations \eqref{eq-recon-unitexactpowers}.
Lemma~\ref{lem-recon-powerdescent} makes the monic polynomial rational:
$P_g(T,Z)\in\overline\ReconQ(T)[Z]$. On each principal open, its
translated Kummer class and the actual norm class have the same
geometric residues, and their arithmetic difference vanishes at
the normalizing basepoint. They are equal. As in
Lemma~\ref{lem-recon-normpolynomials}, unramifiedness removes codimension-one
zeros and poles, normality extends the unit, and injectivity of
cohomology from a dense open extends the class equality.
Consequently, at every good algebraic fiber $t$ and every algebraic
$c$ outside the finite exceptional sets,
\[
 P_t(c)/P_g(t,c)\in\mathcal D.
 \tag{\thesection.9}\label{eq-recon-unitglobalnorm}
\]
Interpolation makes the coefficients of $P_g$ regular at $t$.

All elements of $\mathcal D$ have valuation zero. If two monic polynomials
in \eqref{eq-recon-unitglobalnorm} differed, their quotient would have
a nonzero order at some algebraic finite point $z$. Evaluate at
$c=z+p^m$ as $m\to\infty$, avoiding the finitely many excluded
values. The quotient's valuation tends to plus or minus infinity,
contradicting \eqref{eq-recon-unitglobalnorm}. Thus the rational norm
polynomial gives every actual geometric fiber, with its
multiplicities. It is essential here that all algebraic target
constants are available.

The complete second-projection argument in the proof of
Theorem~\ref{thm-recon-henseliancriterion} now applies. The graph is
finite over a dense source open; a simultaneous generic projection
and its degree-$d$ norm bound the sum of the dominating component
degrees by $1$. The graph is therefore rational and single valued.
Galois equivariance descends its function; continuity along
henselian curves removes poles and recovers every remaining point
value. Normality gives a regular function, and the target
$\ReconGm$ makes it a unit. The CHW criterion on every regular connected
affine source identifies the full pinned morphism. All hypotheses
are stable under finite extension, proving the theorem.
\end{proof}

\begin{theorem}[Generic rational-unit fields]
For\label{thm-recon-unitgeneric} Haar-almost every pair in $N_u^2$, with the notation of
Proposition~\ref{prop-recon-unitkernel}, the fixed field $K=\overline\ReconQ^H$
satisfies $\ReconR(E)$ for every finite extension $E/K$. The rank-two
free-factor, slimness and ambient-core assertions of that proposition
hold simultaneously. Every finite extension of every subfield of
such a $K$ also satisfies $\ReconR$.
\end{theorem}
\begin{proof}
Apply\phantomsection\label{thm-recon-unitgeneric:proof} Theorem~\ref{thm-recon-unitcriterion} with $\mathcal D=W$ and
$M_0=\Q_p$, using \eqref{eq-recon-unitgerm}. The stable kernel is
Proposition~\ref{prop-recon-unitkernel}. Suppose
$\kappa_E(b)=\alpha\kappa_E(p)$ over a finite $E/K$ of degree $e$.
Norm and corestriction give
$\kappa_K(N_{E/K}b)=e\alpha\kappa_K(p)$.
The local scalar comparison of that proposition turns this into
\[
 \kappa_{F_v}(N_{E/K}b)-e\alpha\kappa_{F_v}(p)
                      \in\Q_p\kappa_{F_v}(u)
\]
for a finite number field $F\subset K$ containing the elements.
Apply the valuation normalized by $v_p(p)=1$. Since $u$ is a unit,
$e\alpha=v_p(N_{E/K}b)\in\ReconQ$, so $\alpha\in\ReconQ$.
Theorem~\ref{thm-recon-unitcriterion} applies. The subfield assertion
follows by the already proved algebraic descent,
Lemma~\ref{lem-recon-algebraicdescent}, and compositum with each finite
extension.
\end{proof}

This is another conditional full-measure family inside the exceptional
set of the torsion-kernel theorem: $N_u$ has infinite index and Haar
measure zero in $N$. It does not assert reconstruction for every
specified pair in $N_u^2$, nor for all remaining rank-two core-free
henselian fields. The finite-grid step above resolves the nondiscrete
norm-germ obstruction for this exact kernel; a kernel whose small germ is not contained in any finite local
field remains outside this criterion.

\section{A prescribed local subspace of unit classes}

Fix a number field $F\subset\overline\ReconQ$ with chosen completion
$M_0$. The unit part of local rational Kummer cohomology is identified
by the logarithm with $M_0$, as a $\Q_p$-vector space. For any
$\Q_p$-linear subspace $U\subset M_0$, write $V_U$ for the subspace
of $H^1(G_{M_0},\Q_p(1))$ with valuation zero and logarithmic
coordinate in $U$. Put
\[
 \begin{split}
 N_F&=P\cap\ker\chi_p\cap G_F,\qquad P_F=P\cap G_F,\\
 N_U&=\bigcap_{\xi\in V_U}\ker(\xi|_{N_F}),\\
 \mathcal D_U&=\{b\in\overline\ReconQ^\times:
              v_p(b)=0,\ \log_p(b)\in U\}.
 \end{split}
 \tag{\thesection.1}\label{eq-recon-localsubspace}
\]
The restriction in this definition is a well-defined homomorphism:
$N_F$ acts trivially on the Tate twist, so changing a cocycle by a
coboundary does not change its restriction. No basis of $U$ is part
of the definition.

\begin{theorem}[A fixed local unit subspace]
For\label{thm-recon-unitsubspace} each fixed $F,U$, Haar-almost every pair in $N_U^2$ generates
a closed subgroup $H$ which is a rank-two free factor of the original
wild inertia $P$, is slim, and satisfies
$\operatorname{Core}_{D'}(H\cap D')=1$ for every open subgroup
$D'$ of the ambient local decomposition group. Its fixed field
$K=\overline\ReconQ^H$ is henselian and, for every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D_U,\qquad
 \kappa_E(b)=\alpha\kappa_E(p)\Longrightarrow\alpha\in\ReconQ.
 \tag{\thesection.2}\label{eq-recon-subspacearithmetic}
\]
Moreover $\mathcal D_U$ is fixed pointwise by $N_U$ and contains
all radicals of its elements, and its sufficiently small germ at
$1$ is contained in $M_0$. Consequently $\ReconR(E)$ holds over every
finite extension of every algebraic subfield of $K$.
\end{theorem}

The measure-one set is selected for each fixed $F,U$. No simultaneous
intersection over all uncountably many subspaces $U$ is asserted.
The theorem permits subspaces not generated by logarithms of
algebraic units.

\begin{proof}
Choose\phantomsection\label{thm-recon-unitsubspace:proof} a $\Q_p$-basis of $V_U$, of dimension $r$. By
Lemma~\ref{lem-recon-localkummer}, its restrictions to $N_F$ are linearly
independent continuous characters. Their joint image is a compact
full lattice $\Lambda_U\subset\Q_p^r$, and
$N_F/N_U\simeq\Lambda_U$. Indeed a compact additive subgroup is a
$\Z_p$-lattice in its span, and a smaller span would give a linear
relation among the characters. For $g\in G_{M_0}$ and $n\in N_F$,
the cocycle identity gives
\[
 \xi(gng^{-1})=\chi_p(g)\xi(n).
\]
Thus $N_U$ is normal in $G_{M_0}$ and in $P_F$; normality in all
of $P$ is not required.

For a finite local extension $M/M_0$, the image of
$N_F\cap G_M$ in $\Lambda_U$ still has full rank. A character
vanishing on $N_U\cap G_M$ factors through this lattice and is a
$\Q_p$-linear combination of the chosen characters. The injective
local restriction lemma therefore gives the exact kernel
\[
 \ker\bigl(H^1(G_M,\Q_p(1))\to
       \ReconHom(N_U\cap G_M,\Q_p(1))\bigr)
       =\operatorname{res}_{M/M_0}(V_U).
 \tag{\thesection.3}\label{eq-recon-subspacelocalkernel}
\]
Its algebraic Kummer elements are exactly those with valuation zero
and logarithm in $U$.

We verify pointwise fixedness, which does not follow merely from
rational vanishing on an open subgroup. If $b\in\mathcal D_U$,
choose finite Galois $M/M_0$ containing $b$. Since
$\log_p b\in M_0$, every ratio $\sigma(b)/b$ is a root of unity
in $M$. A common exponent gives $\beta=b^m\in M_0\cap\overline\ReconQ$.
Its local Kummer class belongs to $V_U$, so its restriction to
$N_U$ is zero. That integral restriction is a homomorphism into the
torsion-free module $\Z_p(1)$, hence rational vanishing makes it
zero integrally. Therefore $N_U$ fixes all compatible $p$-power
roots of $\beta$. It fixes prime-to-$p$ roots as well: it is pro-$p$,
fixes all roots of unity, and its action on such a root is a
homomorphism to a finite prime-to-$p$ group. Thus it fixes $b$ and
all its radicals. The logarithmic definition also directly shows
that $\mathcal D_U$ is divisible.

For each algebraic $b\notin\mathcal D_U$, choose a finite Galois
number field over $F$ containing $b$ and its conjugates.
Equation~\eqref{eq-recon-subspacelocalkernel} makes the Kummer character
nonzero on the corresponding open normal subgroup of $N_U$.
Lemma~\ref{lem-recon-affinecomplements} shows that it remains nonzero on
its intersection with $H$ for almost every pair. Countably many
number fields and algebraic elements give one full-measure set.
If a class vanished over a finite $E/K$, the character would vanish
on a finite-index subgroup of that intersection, hence everywhere
because $\Q_p$ is torsion-free. This proves the stable kernel in
\eqref{eq-recon-subspacearithmetic}; the reverse inclusion follows from
the fixed divisibility just proved.

Condition now on both generators fixing a number field $L$ containing
$F$ and the elements in a proposed scalar relation. Two independent
local characters modulo $\operatorname{res}(V_U)$ have full lattice
image in $\Q_p^2$. Their two Haar evaluations have nonzero determinant
almost surely, as in Proposition~\ref{prop-recon-wildarithmetic}.
Countably many algebraic pairs and fields give simultaneous rank
preservation, without enumerating scalar coefficients. Since
$\kappa(p)$ has nonzero valuation, a global relation
$\kappa_K(b)=\alpha\kappa_K(p)$ forces
\[
 \kappa_{L_v}(b)-\alpha\kappa_{L_v}(p)
                  \in\operatorname{res}(V_U)
\]
with the specified $\alpha$. Valuation gives $\alpha=v_p(b)\in\ReconQ$.
For finite $E/K$, norm and corestriction first multiply the coefficient
by $[E:K]$, so it is again rational.

The quotient $P_F/N_U$ is an extension of the finitely generated
cyclotomic image by the rank-$r$ lattice $\Lambda_U$. Its finite
generation makes the image of $N_U$ have finite codimension in
$P_F/\Phi(P_F)$, and then in $P/\Phi(P)$ because $P_F$ is open.
The primitive-pair and projective-section proof of
Proposition~\ref{prop-recon-wildfreefactor} therefore gives a rank-two
free factor of the original $P$ almost surely. The same malnormality
argument gives every ambient-open core and slimness. The fixed field
is algebraic over the henselian field fixed by $G_{M_0}$, so it is
henselian.

Finally, if $b\in\mathcal D_U$ and $v_p(b-1)>1/(p-1)$, then
\[
 b=\exp(\log_p b)\in M_0,
\]
since $\log_p b\in U\subset M_0$ and the exponential converges
there. Theorem~\ref{thm-recon-unitcriterion} applies with
$\mathcal D=\mathcal D_U$. Algebraic descent and compositum with a
finite extension give the asserted subfield conclusion.
\end{proof}

\begin{corollary}[An arbitrary algebraic unit]
Let\label{cor-recon-algebraicunit} $a\in\overline\ReconQ^\times$ have $v_p(a)=0$ and not be a root of
unity. Choose a number field $F$ containing $a$ and put
\[
 N_a=\ker(\kappa_a|_{N\cap G_F}),\qquad
 W_a=\{b\in\overline\ReconQ^\times:v_p(b)=0,
                   \log_p(b)\in\Q_p\log_p(a)\}.
\]
For Haar-almost every pair in $N_a^2$, its generated subgroup and
fixed field have all the group and reconstruction properties of
Theorem~\ref{thm-recon-unitsubspace}, and the stable rational Kummer kernel
is $W_a$.
\end{corollary}
\begin{proof}
Take\phantomsection\label{cor-recon-algebraicunit:proof} $U=\Q_p\log_p(a)\subset F_v$. The local Kummer coordinates
identify $V_U=\Q_p\kappa_{F_v}(a)$, so the two definitions of the
common kernel agree.
\end{proof}

For $U=0$ the theorem recovers the roots-of-unity kernel.
For $U=M_0$, it gives the kernel of all algebraic units whose suitable
power belongs to $M_0\cap\overline\ReconQ$: this is the same finite
root-of-unity-ratio argument used in the proof. Spans of finitely
many algebraic unit logarithms give their simultaneous radical
families. In particular $W_a$ need not equal $\mu_\infty a^\ReconQ$.
Together with Theorem~\ref{thm-recon-radicalgeneric}, the corollary supplies
a conditional Haar-generic reconstruction family attached to every
fixed nonzero algebraic parameter; torsion parameters give the old
cyclotomic-wild case. This gives no general decision for a
specified pair. Some pairs can be settled directly. For example,
if \(h\ne1\) and the pair is \((h,h)\), the absolute Galois group
of the fixed field is the nontrivial procyclic group
\(\overline{\langle h\rangle}\). Its centre is the whole group, so
Proposition~\ref{prop-recon-central-obstruction} excludes
reconstruction.

\subsection{Why Picard--Tate vanishing is not assumed}

The criterion concerns classes pulled back by actual pinned morphisms.
It does not assert that all cohomology of an arbitrary affine source
comes from units. The following example makes that distinction concrete.

For the argument over the decomposition commutator
field see \cite[Proposition~16.3, p.~40]{AIReconstruction20261203}
and \cite[Proposition~16.3, p.~39]{IIIBReconTwo}. For a smooth
projective curve over an algebraically closed field the geometric
torsion calculation is \cite[Lemma~53.17.1]{ReconStacksCurvePicard}.
Here one must also determine the Galois action and account for
the removed point.

\begin{proposition}[A Picard--Tate caution]
There\label{prop-recon-picardcaution} is a henselian field $K\subset\overline\ReconQ$ satisfying all
hypotheses of Theorem~\ref{thm-recon-unitcriterion} for $p=5$ and
$\mathcal D=\mu_\infty$, and a smooth connected affine pointed
$K$-curve $C$ with $T_5\operatorname{Pic}(C)\simeq\Z_5^2$.
\end{proposition}

\begin{proof}
Use\phantomsection\label{prop-recon-picardcaution:proof} the chosen local decomposition group $D=G_{\Q_5}$, let
$N=\overline{[D,D]}$, and put $K=\overline\ReconQ^N$.
It is henselian and contains all roots of unity. For every open
$H\subset N$ there is an open $J\subset D$ with $J\cap N=H$:
choose open normal $V\subset D$ with $V\cap N\subset H$ and
take $J=HV$. One may then intersect $J$ with the stabilizers of
any finitely many elements fixed by $H$.

The quotient $J/H$ is abelian and its cyclotomic character is
nontrivial. Therefore $H^1(J/H,\Q_5(1))=0$. Indeed, for a
cocycle $z$ on an abelian group and an element $a$ with
$\chi(a)\ne1$, commutativity gives
\[
 z(b)=(\chi(b)-1)\frac{z(a)}{\chi(a)-1},
\]
a coboundary. Inflation--restriction makes
$H^1(J,\Q_5(1))\to H^1(H,\Q_5(1))$ injective.
Given a finite $E/K$ and $b\in E^\times$, choose $J$ as above
for $H=G_E$, also fixing $b$. It is the Galois group of a finite
local field containing $b$. Writing \(M\) for this local field, the logarithm on
sufficiently deep principal units identifies them with an open
additive subgroup of \(M\)
\cite[III, Lemma~2.4, p.~104]{sel-MilneCFT}.
It is the Kummer sequence with its cyclotomic action that gives
the local classes when \(M\) lacks the relevant roots of unity.
Local Kummer theory and the structure of the multiplicative group
\cite[pp.~1--2, Theorem~3.1]{ReconSnowden} now show
$\ker\kappa_E=\mu_\infty$ and that
$\kappa_E(b)=\alpha\kappa_E(5)$ forces
$\alpha=v_5(b)\in\ReconQ$. The roots of unity are uniformly isolated
at $1$, so the finite-local-germ condition holds as well.

Let $F_0=\overline\ReconQ\cap\Q_5$. On
$A:y^2=x^3-x$ over $F_0$, the endomorphism
$[i](x,y)=(-x,iy)$ is defined over $F_0$, since $i\in\Q_5$.
The Galois action on \(V_5A\) commutes with \([i]\).
This operator squares to \(-1\), and its characteristic
polynomial has rational coefficients
\cite[Proposition~12.9, pp.~23--24]{ThetaMilne}.
Since \(X^2+1\) is irreducible over \(\ReconQ\), the two
eigenvalues \(i,-i\) each occur once over \(\Q_5\).
Their two lines are stable under \(D\), so its image
on $T_5A$ is abelian. Thus $N$ acts trivially and
$A[5^\infty]\subset A(K)$.
For $C=A_K\setminus\{O\}$, divisor localization and the rational
origin give
\[
 \operatorname{Pic}(C)
 =\operatorname{Pic}(A_K)/\ReconZ[O]
 \simeq\operatorname{Pic}^0(A_K)\simeq A(K).
\]
Hence $T_5\operatorname{Pic}(C)\simeq\Z_5^2$.
The point $(0,0)$ lies on $C$. Every regular unit on $C$ is
constant, since its divisor is supported at $O$ and has degree zero.
\end{proof}

Thus the hypotheses of Theorem~\ref{thm-recon-unitcriterion}
permit a nonzero Tate module of the Picard group of the affine
source. We next ask what evaluations detect on the source
and on the parameter space separately.

\subsection{Which classes can be read from their values?}
\label{sec:iiib-evaluation}

In Proposition~\ref{prop-recon-picardcaution} the group fixing
the ground field was \(D'\), for \(D=G_{\Q_5}\).
Return to the inertia group \(I\) at \(p\) and to
\(B_p=\overline\ReconQ^{\,I''}\) of
Lemma~\ref{lem-recon-unitmetabeliancomparison}, with closed
commutator subgroups throughout. At five we have
\(I''\subset D'\), so \(B_5\) contains the preceding field.
For a finite extension \(E/B_p\) the question here is whether the map
\[
 H^1(V,\Q_p(1))\ \longrightarrow\
 \prod_{\substack{L/E\ \mathrm{finite}\\ t\in V(L)}}
 H^1(L,\Q_p(1)),\qquad \xi\longmapsto(t^*\xi)_{L,t}
\]
is injective. Take the fields inside \(\overline\ReconQ\).
In particular all these fields contain the roots of unity.
Two calculations of \cite[B.127, pp.~242--244, and B.134,
p.~255]{IIIBAOneCont} explain the use of the parameter space
of a finite projection.
For a test on a single ball, including a change of residue
field, see Lemma~\ref{lem:iiib-dv-ball}. There an element
of the Galois group can also move the coefficients of the
boundary equations.

\paragraph{Principal opens.}
For a nonempty \(V=\ReconSpec E[X_1,\ldots,X_n,1/h]\) the map
is injective. Suppose that all the values of \(\xi\) vanish.
For \(n=0\) the identity point suffices. In positive dimension
choose a finite Galois number field \(D_0\) containing generators
of \(E/B_p\), the coefficients of \(h\) and those of its distinct
geometric irreducible factors \(h_1,\ldots,h_r\), taken up to scalars.
We may pass to \(E_0=B_pD_0\). Restriction followed by transfer
multiplies by \([E_0:E]\), which is invertible in \(\Q_p\).

The localized polynomial ring over \(E_0\) is factorial, so has
trivial Picard group. Its units modulo constants form a free abelian
group on the \(h_j\). Apply the Kummer sequence
\cite[Lemma~59.28.1 and the ensuing exact sequence]{M149StacksKummer}
at each level \(p^s\). The degree-zero roots of unity have surjective
transition maps, so no derived limit occurs in degree one. Passing
to the limit and inverting \(p\) gives
\[
 \xi_{E_0}=\beta+\sum_j\lambda_j\kappa(h_j),\qquad
 \beta\in H^1(E_0,\Q_p(1)),\qquad\lambda_j\in\Q_p.
\]
We write \(\kappa\) for the rational \(p\)-adic Kummer map.
At \(t_0\in\ReconQ^n\) with \(h(t_0)\ne0\), evaluation gives
\(\beta=-\sum_j\lambda_j\kappa(h_j(t_0))\). This step lets us
work in one finite local field even though \(\beta\) was initially
a class over an infinite extension.

Choose \(1\ne g\in I''\cap G_{D_0}\). Indeed wild inertia in
the completion of \(D_0\) has nontrivial second derived group
by the four transvections in the proof of
Lemma~\ref{lem-recon-unitmetabeliancomparison}, applied to this
finite local field. There is a \(b\in\overline\ReconQ^\times\)
for which \(g(b)/b\) has infinite order. Take \(a\) moved by \(g\)
and vary \(b=a+c\) with \(c\in\ReconQ\). All the ratios lie in
one number field, where there are only finitely many roots of
unity. Each can occur for at most one \(c\).

Choose a finite Galois number field \(D_1\) containing \(D_0,b\)
and write \(M=(D_1)_v\) at the chosen place. Put
\[
 J=I\cap G_{D_1}=I_M,\qquad H=I''\cap J=G_{B_pD_1}.
\]
The element \(g\) acts on \(M\), normalizes both groups and acts
trivially on \(J/H\), since \([g,J]\subset I''\cap J\).
It fixes \(\Q_p(1)\) since the cyclotomic character is abelian.
Fix \(u\in\ReconQ^n\). For all sufficiently large \(m\) the factors
are nonzero at \(t_m=t_0+p^m b u\). Consider
\[
 \theta_m=\sum_j\lambda_j\kappa_M
 \left(\frac{h_j(t_m)}{h_j(t_0)}\right)
 \quad\text{in }H^1(G_M,\Q_p(1)).
\]
Its restriction to \(H\) is zero by evaluation at \(t_m\) over
\(B_pD_1\). Its restriction to \(J\) thus inflates from \(J/H\)
and is fixed by \(g\). Restriction from \(G_M\) to \(J\) in
degree one is injective by inflation--restriction. Indeed
\(\Q_p(1)^J=0\) since the ramification indices of the cyclotomic
\(p\)-power extensions are unbounded over a finite local field.
Consequently \(g\theta_m=\theta_m\).

Over \(M\) use the Kummer sequence with the natural action on
\(\mu_{p^s}\). At finite level Hilbert's Theorem~90 gives
\(H^1(M,\mu_{p^s})=M^\times/(M^\times)^{p^s}\).
The valuation and a sufficiently deep principal unit group give
the two coordinates \(\Q_p\) and \(M\) after \(p\)-completion
and inversion of \(p\). The second coordinate on deep units
is the logarithm \cite[pp.~1--2 and Theorem~3.1]{ReconSnowden}
\cite[III, Lemma~2.4, p.~104]{sel-MilneCFT}. The ratios above
are deep units for large \(m\). Since \(g\) fixes \(D_0\), the equality
of classes gives
\[
 F_u(g(b)p^m)=F_u(bp^m),\qquad
 F_u(Z)=\sum_j\lambda_j\log\frac{h_j(t_0+Zu)}{h_j(t_0)} .
\]
This series converges near zero. The first nonzero term of a
nonzero convergent series dominates sufficiently near zero, so
\(F_u(g(b)Z)=F_u(bZ)\) identically. For each \(k>0\) the factor
\(g(b)^k-b^k\) is nonzero. Thus all positive coefficients vanish,
as does the constant term.

The homogeneous pieces of the corresponding series in \(n\)
variables now vanish on \(\ReconQ^n\), a Zariski dense subset.
Formal differentiation gives the rational identity
\(\sum_j\lambda_j\,dh_j/h_j=0\), since expansion at \(t_0\)
is injective on functions regular there. Taking residues at
\(h_j=0\) gives \(\lambda_j=0\) for each \(j\). Hence
\(\beta=0\), proving injectivity.

For example, two pinned relative maps to \(\mathbf G_m\) with
the same function on geometric points pull back the coordinate
class to the same class. Indeed at each \(L\)-point the relative
point is induced by its actual value in \(L^\times\)
\cite[Proposition~3.6, p.~18]{ReconCHW}. The same argument applies
to a translated coordinate \(Y-a\) wherever it is invertible.
If \(\sigma\) carries the point function on one such domain to
that on the conjugate domain, then
\(\sigma\xi_a=\xi_{\sigma a}\) for the corresponding pullbacks
after a common finite extension of definition. To see this,
restrict to a nonempty principal open of the common domain.
Restriction there is injective since the fundamental group of
a dense open surjects onto that of a normal integral scheme
\cite[Proposition~58.11.3]{IIIBNormalGeneric} and the coefficient
system here is constant. This is the cohomological consequence
of the pointwise equivariance used in
\cite[B.126--B.127, pp.~241--244]{IIIBAOneCont}.

\paragraph{An elliptic curve over \(B_5\).}
On \(A:y^2=x^3-x\) with its origin at infinity the evaluation
map has a nonzero kernel, even after restriction to any nonempty
affine open \cite[B.134, p.~255]{IIIBAOneCont}. Let \(R\)
be the valuation ring of \(B_5\). The field is algebraic over
the henselian field fixed by inertia, whose residue field is
\(\overline{\mathbf F}_5\). Thus \(R\) is strictly henselian,
and so is the valuation ring of every finite extension.

The discriminant \(64\) is a unit. On the elliptic scheme over \(R\)
choose \(i^2=-1\) reducing to \(2\) and take
\(\alpha=[2]+[i]\) with \([i](x,y)=(-x,iy)\).
The pullback of \(dx/(2y)\) by \([i]\) multiplies it by
\(-1/i=i\). Hence the differential of \(\alpha\) multiplies by
\(2+i\equiv4\bmod\mathfrak m_R\). By translation and smoothness
\(\alpha\) is étale everywhere. It is proper, hence finite
\cite[Lemma~37.44.1]{M149StacksQuasiFinite}.

Over \(\mathbf C\) the period lattice is stable under \(i\),
hence free of rank one over the principal ideal domain
\(\ReconZ[i]\). For \((2+i)^s=a_s+i b_s\), multiplication has matrix
\[
 \begin{pmatrix}a_s&-b_s\\b_s&a_s\end{pmatrix},\qquad
 a_s^2+b_s^2=5^s,\qquad \gcd(a_s,b_s)=1 .
\]
Indeed a common prime could only be five, and \(2-i\) does
not divide \((2+i)^s\). Thus the elementary divisors in Smith
form are \(1,5^s\). In particular \(\ker\alpha^s\) is cyclic
of order \(5^s\). The finite étale kernels are constant over
\(R\) by \cite[Lemma~10.153.7]{IIIBLocalEtale}.
With transition maps \(\alpha\), choose compatible generators.
On the generic fibre we may identify them with compatible
primitive \(5^s\)-th roots of unity. This last identification
is made over the field, since \(\mu_{5^s}\) is not étale over \(R\).

The covers \(\alpha^s:A\to A\) now give compatible torsors.
Their geometric sources are connected, so the geometric character
is onto at each level, hence onto \(\Z_5(1)\) by compactness.
It remains nonzero in rational cohomology. On the other hand
every point over a finite extension extends over its valuation
ring by properness. The fibre above that section is a nonempty
finite étale scheme over a strictly henselian ring and therefore
splits. Lifting successively under \(\alpha\) gives compatible
lifts at every level. Thus every evaluation vanishes, even
integrally. The geometric character stays surjective on each
nonempty open by the same normality argument as before.

This class comes from a tower of isogenies. To contradict
reconstruction one would need a pinned relative morphism whose
point function cannot be realized by a scheme map. The class
alone supplies no such morphism. A finite projection permits
the injectivity argument on the parameter space while leaving
the cohomology of its source unrestricted.
Proposition~\ref{prop:iiib-meta-local} uses the whole family of
projections to separate the values in one fibre.

\section{Arbitrary local Kummer constraints}

The finite-grid argument only uses the small local germ of the
Kummer kernel. We now remove the valuation-zero condition on the
whole kernel. A single nonzero Kummer class whose scalar relations
are rational replaces the uniformizer. An unramified unit supplies
such a class for every fixed local cohomology subspace.

\begin{theorem}[A finite local germ with a scalar test]

Let\label{thm-recon-generalgermcriterion} $K\subset\overline\ReconQ$ be henselian for the chosen valuation.
Let $\mathcal D\subset K^\times$ be a subgroup, and suppose
\[
 \mathcal D\cap\{z:v_p(z-1)>r_0\}\subset M_0
\]
for some finite local $M_0/\Q_p$ and real $r_0$.
Assume there is $a\in K^\times$ such that every finite $E/K$
satisfies
\begin{equation}\label{eq-recon-generalcriterion}
 \ker\kappa_E=\mathcal D,\qquad \kappa_E(a)\ne0,\qquad
 \kappa_E(b)=\alpha\kappa_E(a)\Longrightarrow\alpha\in\ReconQ
 \quad(b\in E^\times,\ \alpha\in\Q_p).
\end{equation}
Then $\ReconR(E)$ holds for every finite extension $E/K$.
No valuation restriction on $\mathcal D$ or $a$ is required. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~4.18(5)]{ReconCHW}.} \begin{proof} Fix\phantomsection\label{thm-recon-generalgermcriterion:proof} a finite $E/K$ and a pinned morphism from a regular connected
affine pointed $E$-scheme to $\ReconGm$, with actual point function $f$.
The stable kernel again forces $\mu_\infty\subset\mathcal D$
and makes every radical of each element of $\mathcal D$ belong
to $\mathcal D$. Nonzero $\kappa_E(a)$ excludes a separably
closed field, so Lemma~\ref{lem-recon-henseliancontinuity} applies.

We verify the two changes in the proof of
Theorem~\ref{thm-recon-unitcriterion}. First, in the boundary-residue
argument of Lemma~\ref{lem-recon-rationalresidues}, the class on the
punctured parameter line has form $\beta+\rho\kappa(T)$.
Choose a good nonzero value $t_0$ and $n>0$ such that
$t_0a^n$ is also good. Such $n$ exists: $a$ is not torsion,
and only finitely many values are excluded. The quotient of
actual norm values at these two fibers has Kummer class
$n\rho\kappa_E(a)$. The scalar test gives $n\rho\in\ReconQ$,
hence $\rho\in\ReconQ$. The curve trace isolates each boundary
residue, and transverse curves give the same result in every
dimension. No convergence of $a^n$ is needed.

On a principal open of the affine parameter space the Picard group is zero. The residue
calculation, subtraction of an actual basepoint value and clearing
of denominators therefore give the translated identities of
Lemma~\ref{lem-recon-unitnorm}. That lemma uses only the finite local
germ of $\mathcal D$, so it gives algebraic norm germs in the
original coordinates and all their exact power relations.
Lemma~\ref{lem-recon-powerdescent} gives a rational monic polynomial
$P_g(T,Z)$. The residue and basepoint comparison in
Lemma~\ref{lem-recon-normpolynomials} gives the global cohomology
identity on each principal open. Vanishing of the residue at a
codimension-one point of the larger normal open removes any zero
or pole there, and injectivity under restriction to a dense open
extends the identity. Thus at each good geometric fiber $t$,
\begin{equation}\label{eq-recon-generalactualratio}
 R(c):=\frac{P_t(c)}{P_g(t,c)}\in\mathcal D
\end{equation}
for every algebraic $c$ outside a finite set. Interpolation makes
the coefficients of $P_g$ regular at $t$.

The second change identifies these two actual polynomials without
using valuations of elements of $\mathcal D$. They are monic of
the same degree, so $R(Z)\to1$ as $Z$ tends $p$-adically to
infinity. Choose a finite local $M$ containing $M_0$ and all
coefficients, and enlarge it so that $[M:M_0]>1$.
On a sufficiently small $M$-disk about $w=0$, $R(1/w)$ is
analytic, with value $1$ at zero. For every nonzero algebraic
$w$ there, \eqref{eq-recon-generalactualratio} and the small-germ
condition put its value in $M_0$. Such $w$ are dense in $M$,
and $M_0$ is closed, so the whole disk maps into $M_0$.
Its differential in any direction $v\in M$ lies in $M_0$:
take the difference quotient along increments $sv$ with
$s\in\Q_p$ tending to zero. But the differential is $M$-linear,
and a nonzero such map has image all of $M$. It is therefore
zero everywhere. Characteristic zero makes the power series
constant, with value $1$. Consequently $R=1$ as a rational
function, proving equality of the actual norm polynomials.

The complete second-projection argument in the proof of
Theorem~\ref{thm-recon-henseliancriterion} now gives a single graph
of degree one. Equivariance descends the function; continuity
along henselian curves removes poles and recovers every remaining
point value. Its actual values in $\mathbb G_m$ make the regular
function a unit. The exact point-function criterion
\cite[Theorem~4.18(5)]{ReconCHW} gives $\ReconR(E)$. All hypotheses and
arguments persist over every finite extension, as required.
\end{proof}

\begin{lemma}[An unramified scalar-testing unit]

For\label{lem-recon-unramifiedanchor} every finite local $M_0/\Q_p$ there are a cyclic unramified
extension $L/M_0$ of degree $5$, a generator $\sigma$, and an
algebraic unit $a\in L\cap\overline\ReconQ$ fixed by the original $P$
such that the three numbers
\[
 \log_p\frac{\sigma^i(a)}a,\qquad i=1,2,3,
\]
are linearly independent over $\ReconQ$.
If $M/M_0$ is finite Galois and contains $L$ and an algebraic
$b$, and
\[
 \kappa_M(b)-\alpha\kappa_M(a)
       \in\operatorname{res}_{M/M_0}H^1(G_{M_0},\Q_p(1)),
 \qquad\alpha\in\Q_p,
\]
then $\alpha\in\ReconQ$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~1, p.~15-02]{ReconLangSerre}.} \begin{proof} Let\phantomsection\label{lem-recon-unramifiedanchor:proof} $f$ be the residue degree of $M_0/\Q_p$. Choose the algebraic
$\theta$ in the unramified extension of $\Q_p$ of degree $5f$,
with residue not in its degree-$f$ subfield, and let $L$ be its
compositum with $M_0$. Then $L/M_0$ has degree $5$, and both
$\theta$ and its $\sigma$-conjugates are fixed by the original $P$.
For large $m$, set $b_0=1+p^m\theta$ and
$a=b_0/\sigma(b_0)$. It is a nonidentity element of the
logarithm--exponential inverse disk and has norm one. Thus
$x=\log_p(a)$ is nonzero and has trace zero. The minimal
polynomial of $\sigma$ on the cyclic $\ReconQ$-span of $x$ is
$\Phi_5$: it divides this polynomial, which is irreducible over
$\ReconQ$. The vectors $(\sigma^i-1)x$, $i=1,2,3$, are independent,
since a nonzero polynomial of degree at most three cannot be
divisible by $\Phi_5$. No irreducibility over $\Q_p$ is used.

Lift the first three powers of $\sigma$ to $\operatorname{Gal}(M/M_0)$
and subtract the conjugate local Kummer relations. The class
restricted from $M_0$ cancels, giving
\[
 \log_p\frac{\sigma^i(b)}b
       =\alpha\log_p\frac{\sigma^i(a)}a\qquad(i=1,2,3).
\]
Every displayed ratio is a unit. Raise them to one common integer
power whose prime-to-$p$ part kills their residue roots of unity,
and then to a sufficiently large $p$-power. All logarithms and
their $\alpha$-multiples are now in the exponential convergence
disk, with algebraic exponentials. If $\alpha\notin\ReconQ$, the
three independent logarithms and the two independent multipliers
$1,\alpha$ contradict Lang's $p$-adic six-exponentials theorem,
in the precise form recorded in \cite[Theorem~1, p.~15-02]{ReconLangSerre}.
Thus $\alpha\in\ReconQ$.
\end{proof}

Fix a number field $F$ with chosen completion $M_0$, and let
$V\subset H^1(G_{M_0},\Q_p(1))$ be any $\Q_p$-linear subspace.
It need not lie in the unit subspace or be spanned by classes of
algebraic elements. With $N_F=N\cap G_F$, define
\begin{equation}\label{eq-recon-generalsubspace}
 N_V=\bigcap_{\xi\in V}\ker(\xi|_{N_F}).
\end{equation}
For algebraic $b$, put $b\in\mathcal D_V$ when
$\kappa_M(b)\in\operatorname{res}_{M/M_0}V$ in some finite local
$M/M_0$ containing $b$. This is independent of the finite
extension chosen, by restriction--corestriction injectivity.

\begin{theorem}[Any fixed local Kummer subspace]

For\label{thm-recon-generalsubspace} each fixed $F,V$, Haar-almost every pair in $N_V^2$ generates
a closed subgroup $H$ which is a rank-two free factor of the
original $P$, is slim, and satisfies
$\operatorname{Core}_{D'}(H\cap D')=1$ for every open ambient
local subgroup $D'$. Its fixed field $K=\overline\ReconQ^H$ is
henselian, and for every finite $E/K$ its rational Kummer kernel
is exactly $\mathcal D_V$.
This subgroup is fixed pointwise by $N_V$, contains every radical
of each of its elements, and has a sufficiently small germ at
$1$ contained in $M_0$. The unit $a$ in
Lemma~\ref{lem-recon-unramifiedanchor} lies in $K$ and satisfies all
the scalar conditions of Theorem~\ref{thm-recon-generalgermcriterion}.
Consequently every finite extension of every subfield of $K$
satisfies $\ReconR$. \end{theorem} \sourcecredit{The inputs are \citet[Lemma~8.3.9, p.~125]{ReconBC}; \citet[\S3.2, Theorem~2(ii)]{ReconIwasawa}; \citet[\S1.1, Theorem~1, p.~15-02]{ReconLangSerre}; \citet[\S3.2 and Theorem~2(ii), p.~463]{ReconIwasawa}; \citet[Lecture~2, \S2.2, pp.~4--5]{ReconRibes}; \citet[Lecture~3, \S3.12, pp.~12--13]{ReconRibes}; \citet[Theorem~5, p.~4]{ReconHerfortZalesskii}; \citet[Lecture~2, Theorem~2.6.1, p.~10]{ReconRibes}; \citet[\S7.8, Lemma~7.33 and the following henselization definition, pp.~191--192]{ReconKuhlmann}.} \begin{proof} Choose\phantomsection\label{thm-recon-generalsubspace:proof} a basis $\xi_1,\ldots,\xi_s$ of $V$.
Lemma~\ref{lem-recon-localkummer} makes its restriction to $N_F$
linearly independent. Its joint image is a full compact
$\Z_p$-lattice $\Lambda\subset\Q_p^s$, and
$N_F/N_V\simeq\Lambda$. On every open subgroup $N_F\cap G_M$
the image has finite index in $\Lambda$. A character vanishing
on $N_V\cap G_M$ factors through this lattice, hence is a
$\Q_p$-linear combination of the basis characters. Therefore
\begin{equation}\label{eq-recon-generalrestrictionkernel}
 \ker\bigl(H^1(G_M,\Q_p(1))\longrightarrow
       \ReconHom(N_V\cap G_M,\Q_p)\bigr)
       =\operatorname{res}_{M/M_0}V.
\end{equation}
The cocycle formula
$\xi(gng^{-1})=\chi_p(g)\xi(n)$, for $g\in G_{M_0}$ and
$n\in N_F$, makes $N_V$ normal in $G_{M_0}$ and in $P_F$.
No normality in all of $P$ is required.

We check actual fixedness of $\mathcal D_V$.
For $b\in\mathcal D_V$, enlarge $M/M_0$ to be Galois and
contain $b$. Its local class is invariant under
$\operatorname{Gal}(M/M_0)$, so every ratio $\tau(b)/b$ has
zero local Kummer class and is a root of unity. A common exponent
makes $\beta=b^n$ belong to $M_0\cap\overline\ReconQ$.
Its class belongs to $V$ by injectivity of local restriction.
On $N_V$ its integral Kummer homomorphism has values in the
torsion-free group $\Z_p(1)$; rational vanishing therefore
makes it zero. All $p$-power roots of $\beta$ are fixed.
Pro-$p$ness and fixed roots of unity give all prime-to-$p$ roots
as well. Hence $b$ and every radical of $b$ are fixed.
The same invariant-class calculation gives
$\log_p(b)\in M_0$, with the branch $\log_p(p)=0$.
If $b$ is sufficiently close to $1$, then
$b=\exp(\log_p b)\in M_0$, proving the small-germ assertion.

For every algebraic $b\notin\mathcal D_V$,
\eqref{eq-recon-generalrestrictionkernel} gives a nonzero character
on the appropriate open normal subgroup of $N_V$.
Lemma~\ref{lem-recon-affinecomplements} makes it nonzero on the
intersection with $H$ for almost every pair. Countably many
finite Galois number fields and elements give one Haar-full
set. If its restriction vanished over a finite $E/K$, it would
vanish on an open subgroup of that intersection and hence
everywhere, since $\Q_p$ is torsion-free. This contradiction
proves the stable kernel assertion; the reverse inclusion follows
from the fixed divisibility just proved.

The two-character determinant argument of
Proposition~\ref{prop-recon-wildarithmetic} also applies modulo $V$.
Condition on both generators fixing a number field containing
$F,b,c$. Evaluation on their two-dimensional character span
is injective almost surely. Thus every global scalar relation
$\kappa_K(b)=\alpha\kappa_K(c)$ gives
\[
 \kappa_M(b)-\alpha\kappa_M(c)
              \in\operatorname{res}_{M/M_0}V
\]
with the same scalar. The exceptional union is countable over
fields and element pairs; scalars are not enumerated.

Wild inertia fixes the unramified unit $a$ of
Lemma~\ref{lem-recon-unramifiedanchor}, so $a\in K$.
Its local class cannot be restricted from $M_0$: its nonzero
logarithm has trace zero and is not fixed by the cyclic
unramified group. Hence $a\notin\mathcal D_V$.
Apply that lemma to the displayed scalar comparison with $c=a$;
it gives $\alpha\in\ReconQ$. For finite $E/K$, norm and corestriction
multiply the scalar by $[E:K]$, so it is again rational.
The stable kernel also makes $\kappa_E(a)\ne0$.

Finally $P_F/N_V$ is an extension of the finitely generated
cyclotomic image by $\Lambda$. Its finite generation makes
the image of $N_V$ have finite codimension in
$P_F/\Phi(P_F)$ and hence in $P/\Phi(P)$.
The primitive-pair and projective-section proof of
Proposition~\ref{prop-recon-wildfreefactor} gives a rank-two free
factor of $P$ almost surely. Malnormality gives every ambient
core and slimness. The fixed field is algebraic over a
henselian local fixed field, hence is henselian.
Theorem~\ref{thm-recon-generalgermcriterion} now proves reconstruction,
and Lemma~\ref{lem-recon-algebraicdescent} supplies the subfield claim.
\end{proof}

Local Kummer coordinates turn the prescribed subspace into an
annihilator, so affine-complement avoidance detects every unwanted
algebraic character. An invariant anchor tests scalar relations over
all finite extensions in one determinant calculation; the finitely
generated quotient also leaves enough Frattini directions to obtain
ambient free factors. The coordinate input is Brinon--Conrad
\cite[Lemma~8.3.9, p.~125]{ReconBC}, the local free-group structure is
Iwasawa's \cite[\S3.2, Theorem~2(ii)]{ReconIwasawa}, and the anchor uses
Lang's exponential theorem as stated by Serre
\cite[\S1.1, Theorem~1, p.~15-02]{ReconLangSerre}.

\begin{proof}[An invariant anchor over every finite extension]

Fix\phantomsection\label{thm-recon-generalsubspace:proof:invariant-anchor} the number field and local subspace in the statement. All exceptional
null sets below may depend on this fixed subspace. We use
Lemma~\ref{lem-recon-localkummer},
Lemma~\ref{lem-recon-affinecomplements},
Lemma~\ref{lem-recon-unramifiedanchor}, and
Theorem~\ref{thm-recon-generalgermcriterion} at their stated interfaces.
The direct scalar-detection step uses the invariant-anchor method of
proof~\ref{prop-recon-wildarithmetic:proof:invariant-anchor}; we include
its calculation to keep the finite-extension quantifier explicit.

\paragraph{The local annihilator and its actual radical subgroup.}
Let \(F\) be a number field with chosen completion \(M_0\). Put
\[
 P_F=P\cap G_F,\qquad N_F=P_F\cap\ker\chi_p,
 \qquad V\subset H^1(G_{M_0},\Q_p(1)),
 \qquad N_V=\bigcap_{\xi\in V}\ker(\xi|_{N_F}).
\]
For a sampled pair \((g_1,g_2)\in N_V^2\), set \(H=\overline{\langle g_1,g_2\rangle}\) and \(K=\overline{\ReconQ}^{H}\). Fix a basis of the coefficient line. Restrictions to \(N_F\) are ordinary continuous homomorphisms, because the cyclotomic character is trivial there. Local restriction is injective by the stated local-Kummer lemma.

For \(g\in G_{M_0}\), \(n\in N_F\), and a cocycle \(c\), the cocycle identity gives
\[
 c(gng^{-1})=\chi_p(g)c(n).
\]
Thus \(N_V\) is normal in \(P_F\). Choosing a basis of the finite-dimensional space \(V\) realizes \(N_F/N_V\) as a compact subgroup of a finite-dimensional \(\Q_p\)-space. It is a finitely generated torsion-free \(\Z_p\)-module; injectivity of local restriction makes its rational span have dimension \(\dim V\). The quotient \(P_F/N_F\), a compact subgroup of \(\Z_p^\times\), is topologically finitely generated. Hence \(P_F/N_V\) is topologically finitely generated.

For algebraic \(b\), take a finite local extension \(M/M_0\) containing \(b\), enlarging it to a finite Galois extension when useful. Write
\[
 J=N_F\cap G_M=N_M,
 \qquad J_V=J\cap N_V.
\]
The equality is the inertia/wild-inertia intersection identity for finite local extensions. The image of \(J\) under the restricted characters in \(V\) is a compact lattice in its span. A continuous homomorphism \(J\to\Q_p\) vanishes on \(J_V\) if and only if it belongs to the \(\Q_p\)-span of these restricted characters: factor through the image lattice and extend the induced continuous homomorphism \(\Q_p\)-linearly. Local Kummer injectivity therefore proves the exact equivalence
\begin{equation}\label{eq-recon-alt-generalsubspace-annihilator}
 \kappa_M(b)|_{J_V}=0
 \quad\Longleftrightarrow\quad
 \kappa_M(b)\in\operatorname{res}_{M/M_0}V.
\end{equation}
Changing \(M\) does not change this condition, by rational restriction--corestriction injectivity. This is precisely the definition of \(\mathcal D_V\).

We must prove actual pointwise fixation, not just character vanishing on a subgroup fixing \(b\). Suppose \(b\in\mathcal D_V\), choose \(M/M_0\) finite Galois containing it, let \(d=[M:M_0]\), and put \(b_0=\operatorname{Norm}_{M/M_0}(b)\). The element \(b_0\) is algebraic over \(\ReconQ\) and lies in \(M_0\). If \(\kappa_M(b)=\operatorname{res}\xi\), then
\[
 \kappa_{M_0}(b_0)=d\xi\in V,
 \qquad
 \kappa_M(b^d/b_0)=0.
\]
The second equality says \(b^d/b_0\in\mu_\infty\), by the local Kummer kernel. The subgroup \(N_V\) fixes \(b_0\) and kills its integral compatible \(p\)-Kummer character: on \(N_V\) the integral character is a homomorphism into the torsion-free group \(\Z_p(1)\), so rational vanishing is actual vanishing. Hence all \(p\)-power roots of \(b_0\) are fixed. Every prime-to-\(p\) radical is also fixed, since \(N_V\) is pro-\(p\), fixes all roots of unity, and its action on such a root torsor would give a homomorphism to a finite prime-to-\(p\) group. Thus all radicals of \(b_0\), and consequently \(b\), are fixed by \(N_V\).

Furthermore \(\mathcal D_V\) is a subgroup, contains \(\mu_\infty\), and contains every radical of each of its elements: rational Kummer classes divide by every nonzero integer inside the vector subspace \(V\). We have therefore proved pointwise fixation and radical closure, independently of any generic-pair assertion.

For the small germ take
\[
 r_0>\frac1{p-1}.
\]
If \(b\in\mathcal D_V\) and \(v_p(b-1)>r_0\), choose a finite Galois \(M/M_0\) as above. The class \(\kappa_M(b)\) is restricted from \(M_0\), so for every \(\tau\in\operatorname{Gal}(M/M_0)\),
\[
 \kappa_M(\tau b/b)=0.
\]
Thus \(\tau b/b\) is a root of unity. Both \(b\) and \(\tau b\) lie in the same sufficiently small unit ball, since local automorphisms preserve the valuation. Their quotient lies there too. No nontrivial root of unity has valuation of its difference from \(1\) greater than \(1/(p-1)\), so \(\tau b=b\). Hence
\begin{equation}\label{eq-recon-alt-generalsubspace-germ}
 \mathcal D_V\cap\{b:v_p(b-1)>r_0\}\subset M_0.
\end{equation}
This proof does not impose valuation zero on all of \(\mathcal D_V\).

\paragraph{Stable kernels over every finite extension.}
Fix \(V\). For each algebraic \(b\notin\mathcal D_V\), equivalence~\eqref{eq-recon-alt-generalsubspace-annihilator} gives a nonzero character on the open subgroup \(N_V\cap G_M\) of \(N_V\). Choose its open normal core \(N_0\) in \(N_V\). Restriction remains nonzero: a homomorphism into \(\Q_p\) vanishing on a finite-index subgroup has finite, hence zero, image. The affine-complements lemma, with sampling group \(N_V\), implies that this character is nonzero on \(H\cap N_0\) for almost every pair.

There are countably many algebraic \(b\). Intersect these full-measure sets. If \(E/K\) is any finite extension, then \(G_E\) is open in \(H\), and \(G_E\cap N_0\) has finite index in \(H\cap N_0\). Nonvanishing of a character on the latter implies nonvanishing on the former. Therefore \(\kappa_E(b)\ne0\) whenever \(b\in E^\times\setminus\mathcal D_V\). Conversely \(\mathcal D_V\) lies in \(K\), and all its compatible \(p\)-power division points lie in \(K\), by the preceding pointwise-fixation argument. Consequently
\begin{equation}\label{eq-recon-alt-generalsubspace-kernel}
 \ker\kappa_E=\mathcal D_V
 \quad\text{for every finite }E/K
\end{equation}
on one full-measure set. The finite extensions need no new random choices or scalar-indexed exceptional sets.

\paragraph{Direct scalar detection on finite-index subgroups.}
We first prove the group assertion needed for the scalar test. Let \(G\) be a compact pro-\(p\) group, let \(\lambda:G\to\Q_p\) be a nonzero continuous homomorphism, and let \(\eta\) be a character on an open normal subgroup \(G_0\), independent of \(\lambda|_{G_0}\). Then their restrictions to \(H\cap G_0\) are independent for almost every pair generating \(H\).

Indeed, take the common kernel \(Z\) of the restrictions of \(\lambda\) and all finite-head conjugates of \(\eta\). Inner conjugation by \(G_0\) leaves these characters unchanged, so \(Z\) is normal in \(G\). The image \(A=G_0/Z\) is a compact lattice in the finite-dimensional vector space \(W=A\otimes_{\Z_p}\Q_p\). Thus \(G/Z\) is an extension of \(Q=G/G_0\) by \(A\). Choose lifts \(s_q\), and write their factor set additively as \(c(q,r)\in A\). Summing the cocycle identity over \(u\in Q\) gives
\[
 \beta(q)=|Q|^{-1}\sum_{u\in Q}c(q,u),\qquad
 c(q,r)=\beta(q)+q\beta(r)-\beta(qr).
\]
Consequently \(a s_q\mapsto(a+\beta(q),q)\) embeds \(G/Z\) into \(W\rtimes Q\). This is a rational splitting; it makes no claim that \(\beta(q)\) lies in the lattice \(A\). The functional \(\lambda|_A\) extends to a nonzero invariant functional on \(W\). Moreover
\[
 \lambda(c(q,u))=\lambda(s_q)+\lambda(s_u)-\lambda(s_{qu}),
 \qquad \lambda(\beta(q))=\lambda(s_q),
\]
where the second equality follows by summing and permuting \(u\in Q\). Therefore the affine \(\lambda\)-coordinate is exactly the original homomorphism.

Condition on heads \(q_1,q_2\). Their translations \(x_1,x_2\) are independent Haar points in full lattice cosets. If \(m_i\) is the order of \(q_i\), put
\[
 f_i=m_i^{-1}\eta\circ(1+q_i+\cdots+q_i^{m_i-1}).
\]
A proportionality with scalar \(\alpha\) on \(H\cap G_0\) implies
\[
 f_i(x_i)=\alpha\lambda(x_i),\qquad
 f_1(x_1)\lambda(x_2)-f_2(x_2)\lambda(x_1)=0.
\]
A nonzero polynomial has Haar-null zero set, by induction and Fubini. If this polynomial is identically zero, then \(f_1=f_2=c\lambda\) for one fixed scalar \(c\). Outside the null hyperplane \(\lambda(x_1)=0\), proportionality forces \(\alpha=c\). The fixed nonzero character \(\eta-c\lambda\) is excluded by the affine-complements lemma. Its null exceptional set stays null on a positive-measure head pair. The finitely many heads give the assertion. This argument never unions over all scalars.

Apply this with \(G=N_V\) and an algebraic anchor \(a\) fixed by \(N_V\), whose character \(\lambda=\kappa_a|_{N_V}\) is nonzero. For each algebraic \(b\), choose \(M/M_0\) containing \(a,b\), and restrict its local character to a chosen open normal \(N_0\subset N_V\cap G_M\). If it and \(\lambda\) are independent, their generic restrictions are independent. If dependent, write the local restriction as \(\eta=c\lambda\) on \(N_0\). The nonzero character \(\lambda\) remains nonzero on \(H\cap N_0\) almost surely by Lemma~\ref{lem-recon-affinecomplements}. A scalar relation on any finite-index subgroup of \(H\cap N_0\) must therefore have scalar \(c\). The difference \(\eta-c\lambda\) vanishes on \(N_0\), hence on \(N_V\cap G_M\). Equivalence~\eqref{eq-recon-alt-generalsubspace-annihilator}, applied to this cohomology class rather than a single element, gives, for the scalar \(\alpha\) of the actual relation,
\begin{equation}\label{eq-recon-alt-generalsubspace-scalar}
 \kappa_M(b)-\alpha\kappa_M(a)
       \in\operatorname{res}_{M/M_0}V.
\end{equation}
For any finite \(E/K\), a scalar relation over \(E\) extends from \(G_E\cap N_0\) to \(H\cap N_0\) by finite-index injectivity of homomorphisms to \(\Q_p\). Thus every such relation is forced into the local case~\eqref{eq-recon-alt-generalsubspace-scalar}. The nonzero anchor likewise remains nonzero over every finite extension by~\eqref{eq-recon-alt-generalsubspace-kernel}. Again only countably many actual algebraic elements are involved.

\paragraph{A free factor of the original wild inertia.}
By Iwasawa~\cite[\S3.2 and Theorem~2(ii), p.~463]{ReconIwasawa}, \(P\) is a free pro-\(p\) group of countably infinite rank. The infinitude of the rank uses the infinite Kummer quotient in the paragraph immediately before that theorem, as well as its countability assertion. The image of \(P_F\) in \(P/\Phi(P)\) has finite codimension because \(P_F\) is open. The quotient \(P_F/N_V\) is topologically finitely generated, so the further quotient of that image by the image of \(N_V\) is finite-dimensional over \(\mathbb F_p\). Hence the image of \(N_V\) is a closed finite-codimension subspace of the infinite compact Frattini vector space.

Two independent Haar vectors in that image are linearly independent almost surely. For example, after the first vector is fixed, each of its finitely many scalar multiples has measure zero, and the zero vector also has measure zero. A converging free basis of \(P\) has coordinate vectors forming the standard converging basis of this compact product. Independent images of the sampled pair have an invertible two-by-two minor in finitely many coordinates. Replace the two corresponding basis elements by the sampled pair, leaving all other basis elements unchanged. The new family still converges to the identity and induces an automorphism of the Frattini quotient.

The converging-basis universal property~\cite[Lecture~2, \S2.2, pp.~4--5]{ReconRibes} gives a continuous endomorphism \(\varphi:P\to P\). Its image is closed and is all of \(P\): otherwise a finite quotient separates a point from that image, and a maximal subgroup of the resulting finite \(p\)-group gives a nonzero Frattini functional vanishing on the image. Since \(P\) is projective~\cite[Lecture~3, \S3.12, pp.~12--13]{ReconRibes}, \(\varphi\) has a continuous section \(s\). The Frattini map of \(s\) is the inverse of that of \(\varphi\), so the same closed-image argument makes \(s\) surjective. Thus \(\varphi\) is an automorphism. No infinite-rank Hopficity assertion is used. The pair therefore generates a rank-two free factor \(H\) of the original \(P\), with infinite-rank complement.

The free-product theorem of Herfort--Ribes, stated in~\cite[Theorem~5, p.~4]{ReconHerfortZalesskii}, makes \(H\) malnormal in \(P\). Its assertion allows the second factor to have infinite rank. Every open subgroup \(H'\) of the rank-two free pro-\(p\) group \(H\) is free of rank \(1+[H:H']\ge2\) by the Schreier-basis theorem~\cite[Lecture~2, Theorem~2.6.1, p.~10]{ReconRibes}. Its center is trivial: malnormality of two distinct cyclic basis factors forces a central element into both, hence to be trivial. Thus \(H\) is slim.

For every open \(D'\subset D\), the group \(P\cap D'\) is open in \(P\). Its image in the Frattini vector space has finite codimension and cannot be contained in the two-dimensional image of \(H\). Choose \(g\in(P\cap D')\setminus H\). Then
\[
 \operatorname{Core}_{D'}(H\cap D')
 \subset H\cap gHg^{-1}=1.
\]
This deterministic argument covers every open \(D'\) once the free-factor conclusion holds.

Finally \(H\subset D\), so \(K\) contains the fixed field of the chosen decomposition group, which is the henselization. An algebraic extension of a henselian valued field is henselian~\cite[\S7.8, Lemma~7.33 and the following henselization definition, pp.~191--192]{ReconKuhlmann}. Since \(N_V\subset N\), all roots of unity belong to \(K\). Intersect this group-theoretic full-measure set with the arithmetic full-measure sets above.

\paragraph{The unramified anchor and reconstruction.}
The preceding arguments establish the exact stable kernels, actual pointwise fixation and radical closure, the finite local germ, and all group conclusions. Choose the unit \(a_*\) of Lemma~\ref{lem-recon-unramifiedanchor}. Its scalar test uses Lang's theorem on \(p\)-adic exponentials in Serre's exposition~\cite[\S1.1, Theorem~1, p.~15-02]{ReconLangSerre}, with a free additive lattice of rank \(3\) and two multipliers. It is fixed by the original \(P\), hence by \(N_V\), and therefore lies in every resulting \(K\).

Its character on \(N_V\) is nonzero. Otherwise equivalence~\eqref{eq-recon-alt-generalsubspace-annihilator}, after a finite Galois local extension containing \(L\), would put \(\kappa(a_*)\) in the restriction of \(V\), hence in the restriction of the full cohomology of \(M_0\). It would then be invariant under the generator of \(\operatorname{Gal}(L/M_0)\), making every conjugate ratio \(\sigma^i(a_*)/a_*\) a local Kummer-kernel element, hence a root of unity. Their logarithms would vanish, contradicting the anchor lemma. Thus the anchor is nonzero; the stable-kernel result preserves this over every finite extension.

Apply invariant-anchor detection to every algebraic \(b\). A scalar relation over a finite \(E/K\) forces~\eqref{eq-recon-alt-generalsubspace-scalar}. Enlarge \(M\) to be finite Galois over \(M_0\) and to contain \(L\) if necessary. Since \(V\) is a subspace of the full local cohomology, the unramified-anchor lemma forces \(\alpha\in\ReconQ\). Thus the same anchor satisfies every scalar condition of Theorem~\ref{thm-recon-generalgermcriterion} over every finite extension, and that theorem proves \(\mathcal R(E)\) for every finite \(E/K\). Finally, if \(k\subset K\) and \(E/k\) is finite, then \(EK/K\) is finite and \(EK/E\) is algebraic. Apply Lemma~\ref{lem-recon-algebraicdescent} to the reconstructible field \(EK\). It gives \(\mathcal R(E)\), proving the full subfield assertion.

\end{proof}

For the valuation-zero subspace with logarithmic coordinate $U$,
this is Theorem~\ref{thm-recon-unitsubspace}. Taking
$V=\Q_p\kappa_{M_0}(a)$ for an algebraic $a$ of nonzero valuation
gives $\mathcal D_V=\mu_\infty a^\ReconQ$: valuation makes the
proportionality coefficient rational, and the remaining local
Kummer class is torsion. Thus the prescribed-radical families
are included as well. The full local cohomology subspace is
also allowed. All measure-one assertions are for each fixed
$F,V$; no simultaneous assertion over uncountably many subspaces
or every specified pair follows.

\section{Pairs in the wild commutator subgroup}

This section treats a family whose generators have zero image in the
Frattini quotient of wild inertia. Thus its free-factor assertion takes
place in a smaller group. Put $S=\overline{[P,P]}$, the closed
commutator subgroup of $P$, and give $S$ its normalized Haar measure.

\begin{lemma}
For\label{lem-recon-commutatorrestriction} every finite local field $M/\Q_p$, restriction is injective:
\[
 H^1(G_M,\Q_p(1))\longrightarrow
 \operatorname{Hom}_{\rm cont}(S\cap G_M,\Q_p(1)).
\]
\end{lemma}
\begin{proof}
Write\phantomsection\label{lem-recon-commutatorrestriction:proof} $P_M=P\cap G_M$ and $S_M=S\cap G_M$.
The quotient $P_M/S_M$ embeds in the abelian group $P/S$,
and its cyclotomic character is nontrivial. Indeed,
$\chi_p(P_M)$ is infinite because the local cyclotomic
$p$-power tower is infinitely wildly ramified.

A cocycle whose restriction to $S_M$ vanishes descends on $P_M$
to that abelian quotient. Commuting two elements gives
\[
 (\chi_p(z)-1)c(g)=(\chi_p(g)-1)c(z).
\]
Choosing $z$ with $\chi_p(z)\ne1$ makes the cocycle a coboundary
on $P_M$. Subtract it, so that $c$ vanishes on $P_M$.
Normality and the two expressions for $c(zg)$ now give
$(\chi_p(z)-1)c(g)=0$ for every $g\in G_M$.
Thus $c=0$. Since $S_M$ acts trivially on the coefficient,
zero restriction in cohomology is precisely zero restriction
of this cocycle, which proves the assertion.
\end{proof}

\begin{proposition}
For\label{prop-recon-commutatorarithmetic} Haar-almost every $(\sigma_1,\sigma_2)\in S^2$, put
$H=\overline{\langle\sigma_1,\sigma_2\rangle}$ and
$K=\overline\ReconQ^H$. Every finite extension $E/K$ satisfies
\[
 \ker\kappa_E=\mu_\infty,
 \qquad
 \kappa_E(b)=\alpha\kappa_E(p)\Longrightarrow\alpha\in\ReconQ.
\]
\end{proposition}
\begin{proof}
For\phantomsection\label{prop-recon-commutatorarithmetic:proof} each finite Galois number field $F$ and nontorsion
$b\in F^\times$, Lemma~\ref{lem-recon-commutatorrestriction} gives
a nonzero Kummer character on the open normal subgroup
$S\cap G_F$. Lemma~\ref{lem-recon-affinecomplements}, applied to $S$,
makes this character nonzero on $H\cap G_F$ almost surely.
There are countably many $F,b$, so the assertions hold
simultaneously. If $E/K$ is finite, choose $F$ containing
$b$ and algebraic generators of $E/K$. Then $H\cap G_F\subset G_E$,
so a zero class over $E$ would contradict that assertion.
Conversely, $S$ fixes all roots of unity: $P$ fixes those of
order prime to $p$, and $\chi_p$ kills $S$.
Their compatible $p$-power roots belong to $K$, proving the
kernel equality.

For the scalar assertion, fix a number field $F$ and two
independent local Kummer classes. Their restrictions to
$S\cap G_F$ are independent by the lemma, with joint image
a full lattice in $\Q_p^2$. Conditional on both generators
belonging to this open subgroup, their two evaluations have
nonzero determinant almost surely. A nonzero polynomial has
a null zero set in a full $p$-adic lattice. Intersect these
assertions over the countably many fields and element pairs.

If $b\in K^\times$ and $\kappa_K(b)=\alpha\kappa_K(p)$,
take $F=\ReconQ(b)\subset K$. Both generators fix $F$.
The determinant assertion makes the local classes dependent:
$\kappa_{F_v}(b)=\beta\kappa_{F_v}(p)$.
The kernel equality shows that $\kappa_K(p)\ne0$, so
$\beta=\alpha$. Local valuation gives
$\alpha=v_p(b)\in\ReconQ$. Finally corestriction of a relation
over a finite $E/K$ gives
\[
 \kappa_K(\operatorname{Norm}_{E/K}b)
 =[E:K]\alpha\kappa_K(p).
\]
The base-field conclusion makes $\alpha$ rational.
\end{proof}

\begin{proposition}
For\label{prop-recon-commutatorgroup} Haar-almost every pair in $S^2$, its generated closed
subgroup $H$ is a rank-two free factor of $S$, is slim, and
satisfies $\operatorname{Core}_{D'}(H\cap D')=1$ for every
open $D'\subset D$. It is contained in $\Phi(P)$ and is not
a nontrivial free factor of $P$. Moreover $[N:S]=\infty$.
\end{proposition} \sourcecredit{The inputs are \citet[Corollary 3.12.5, p.~13]{ReconRibes}; \citet[Theorem 5, p.~4]{ReconHerfortZalesskii}.} \begin{proof} The\phantomsection\label{prop-recon-commutatorgroup:proof} closed-subgroup theorem makes $S$ free pro-$p$
\cite[Corollary 3.12.5, p.~13]{ReconRibes}.
We verify its infinite rank explicitly. Choose a convergent
free basis $x_0,x_1,\ldots$ of $P$.
For each $i\ge1$, map $x_0$ to $1+E_{12}$,
$x_i$ to $1+E_{23}$, and the other basis elements to $1$
in the upper-unitriangular group $\operatorname{UT}_3(\ReconFp)$.
The map is continuous, and its restriction to $S$ is a
character $\eta_i:S\to\ReconFp$, since the target commutator
group is $\{1+tE_{13}:t\in\ReconFp\}$. With
$[x,y]=xyx^{-1}y^{-1}$ one has
\[
 \eta_i([x_0,x_j])=\delta_{ij}.
\]
Thus $S$ has infinite rank, also when $p=2$.
It is countably based as a closed subgroup of $P$.

Two Haar elements have independent Frattini images almost
surely. Indeed, in dimension $r$ their probability of
independence is $(1-p^{-r})(1-p^{1-r})$, tending to one.
The convergent-basis and projective-section argument in
Proposition~\ref{prop-recon-wildfreefactor} applies to this free
group $S$ and extends the pair to a free basis. Hence $H$
is a rank-two free factor of $S$.

For open $D'\subset D$, the group $S\cap D'$ is open in
$S$ and cannot be contained in $H$. Otherwise $H$ would be
open in $S$ and its finite generating set, together with
finitely many coset representatives, would generate $S$.
Choose $u\in(S\cap D')\setminus H$. Free-factor
malnormality \cite[Theorem 5, p.~4]{ReconHerfortZalesskii} gives
\[
 \operatorname{Core}_{D'}(H\cap D')
 \subset H\cap uHu^{-1}=1.
\]
The same nonabelian free-group argument as in
Proposition~\ref{prop-recon-wildfreefactor} makes every open
subgroup of $H$ center-free, proving slimness.

Finally $S\subset\Phi(P)$, whereas a nontrivial free factor
of $P$ has nonzero injective Frattini image. Thus $H$ is not
such a factor. The image of $N$ in $P/\Phi(P)$ has finite
codimension and is infinite-dimensional, while $S$ has zero
image. Consequently $[N:S]=\infty$.
\end{proof}

\begin{theorem}
For\label{thm-recon-commutatorreconstruction} Haar-almost every pair in $S^2$, its fixed field
$K=\overline\ReconQ^H$ is henselian, contains $\mu_\infty$,
has the slim core-free rank-two group in
Proposition~\ref{prop-recon-commutatorgroup}, and satisfies
$\ReconR(E)$ for every finite extension $E/K$.
Every finite extension of every subfield of $K$ also
satisfies $\ReconR$.
\end{theorem}
\begin{proof}
The\phantomsection\label{thm-recon-commutatorreconstruction:proof} field $K$ is algebraic over the henselian fixed field
of $D$, hence henselian. Intersect the two full-measure
sets of the preceding propositions and apply
Theorem~\ref{thm-recon-henseliancriterion}.
The subfield assertion is the algebraic-descent argument
of Corollary~\ref{cor-recon-subfields}.
\end{proof}

This family is Haar-null in $N^2$ and has zero Frattini
image in $P$. The theorem therefore treats specified
families outside the original free-factor conclusion
without claiming a result for every pair in $S^2$.

\section{A kernel germ in the completed unramified field}

The small field containing the kernel germ need not be finite over
$\Q_p$. The following extension retains an explicit hypothesis on
its algebraic constants; this supplies one finite point field for
the continuity argument.

\begin{theorem}
Let\label{thm-recon-completedunramified} $C$ be the completion of $\Q_p^{\mathrm{nr}}$ in $\mathbf C_p$,
and put $B=C\cap\overline\ReconQ$. Let $K\subset\overline\ReconQ$ be henselian
and contain $B$. Suppose $\mathcal D\subset K^\times$ is a subgroup,
its sufficiently small germ at $1$ is contained in $C$, and some
$a\in K^\times$ satisfies, for every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D,\qquad \kappa_E(a)\ne0,\qquad
 \kappa_E(b)=\alpha\kappa_E(a)\Longrightarrow\alpha\in\ReconQ
 \quad(b\in E^\times,\ \alpha\in\Q_p).
\]
Then $\ReconR(E)$ holds for every finite $E/K$, and for every finite
extension of every subfield of $K$.
\end{theorem}

\begin{proof}
We\phantomsection\label{thm-recon-completedunramified:proof} verify all changes to the finite-local-germ proof. The field
$C$ is complete with value group $\ReconZ$ and residue field
$\overline{\mathbf F}_p$. The field $B$ is dense: finite unramified
extensions of $\Q_p$ are generated by prime-to-$p$ roots of unity,
and their number fields are dense. It is henselian, since a Hensel
root in $C$ of a polynomial over $B$ is algebraic over $\ReconQ$ and
hence lies in $B$.

Choose a finite Galois number field $F$ and put $M=CF$. This is a
finite Galois extension of $C$ and has a $C$-basis in $F$.
In fact
\[
 M\cap\overline\ReconQ=BF.                                      \tag{\thesection.1}\label{eq-recon-legacy-19-1}
\]
For an algebraic basis $b_i$, every entry of its trace matrix is
both algebraic and in $C$, hence in $B$. The matrix is nonsingular,
so its trace-dual basis $b_i^\vee$ lies in $BF$. The coordinate
$\operatorname{Tr}_{M/C}(xb_i^\vee)$ of an algebraic $x\in M$
lies in $B$, proving \eqref{eq-recon-legacy-19-1}. It also proves that scalar coordinates
and basis multiplication constants of algebraic data are algebraic.
The field $BF$ is dense in $M$. Since $B\subset K$, a single finite
extension $EF/E$ contains every algebraic point of $M$ and of the
split analytic branches used below. We do not require a finite
number field to be dense in $C$.

There is no nontrivial unramified extension of $C$. Instead choose
a prime $\ell\ge3$ different from $p$, put $\theta=p^{1/\ell}$,
and use $L=C(\theta)$. Since $\mu_\ell\subset C$ and
$T^\ell-p$ is Eisenstein, $L/C$ is cyclic of degree $\ell$.
For degree $d$, choose $J\ge2d$ and the grid
\[
 \mathcal A=\{s+i+j\theta:0\le i,j\le J\},\qquad s\in\ReconQ,
                                                               \tag{\thesection.2}\label{eq-recon-legacy-19-2}
\]
avoiding the finitely many forbidden values. For an automorphism
$\sigma$ nontrivial on $L$, the forms $s+i+j\theta$ and
$s+i+j\sigma\theta$ are independent. Thus the finite-grid lemma
still holds: cross multiplication has degree at most $2d-1$ in
each variable; interpolation gives an identity in two independent
variables; properness at infinity forces both tangent numerators
to be zero. There are at least two nonidentity restrictions to
$L$, so after excluding any one source block the off-diagonal
derivative argument still has a comparison block available.

Fix a finite $E/K$ and a pinned morphism from a regular connected
affine pointed $E$-scheme to $\ReconGm$. The stable kernel implies
$\mu_\infty\subset\mathcal D$; nonzero $\kappa_E(a)$ excludes
separably closed fields. The continuity lemma therefore applies
on every fixed finite extension. The rational-residue proof of
Theorem~\ref{thm-recon-generalgermcriterion} is unchanged: norm values
at $t_0,t_0a^n$ make each isolated boundary residue rational.
On a principal open of the affine parameter space the Picard group is zero. Hence every
finite projection gives actual normalized equations
\[
 P_t(c)^{N_c}/R_c(t)\in\mathcal D,\qquad
 R_c\in\overline\ReconQ(T)^\times,\quad N_c>0,                       \tag{\thesection.3}\label{eq-recon-legacy-19-3}
\]
whose initial quotient is $1$, for every good algebraic $c$.

Choose $F$ containing all grid constants, coefficients, initial
values and split-branch data for these finitely many equations.
Then $M=CF$ contains $L$. By \eqref{eq-recon-legacy-19-1}, all algebraic points in a
small $M$-ball lie in one finite arithmetic extension. Continuity
and the small-germ hypothesis put the normalized quotients in
$C$. The unique nearby inverse of the power map, whose derivative
is nonzero, puts each actual $P_t(c)$ in $M$. Interpolation puts
all actual polynomial coefficients in $M$.

Express the non-scalar coordinates of \eqref{eq-recon-legacy-19-3} in an algebraic
$C$-basis of $M$ and clear denominators. The resulting polynomial
system has coefficients in $B$, by the trace argument. Its
vertical Jacobian is injective by \eqref{eq-recon-legacy-19-2}, exactly as in
Lemma~\ref{lem-recon-unitnorm}. A square nonsingular subsystem gives a
unique analytic branch over $C$. The implicit-function theorem
here uses completeness only: invert the constant Jacobian and
shrink the polydisk so the nonlinear remainder is a strict
contraction. The branch is algebraic over the scalar-coordinate
function field over $B$, since the relative Jacobian is invertible.
Uniqueness identifies it with the actual values at the dense
algebraic points; the remaining equations vanish identically.

Split the coordinates into the $\operatorname{Gal}(M/C)$ blocks.
For each off-diagonal block choose a distinct nonidentity block
nontrivial on $L$. Logarithmic differentiation cancels the common
scalar error in \eqref{eq-recon-legacy-19-3}. The grid \eqref{eq-recon-legacy-19-2} forces the off-diagonal
derivative of the output polynomial to vanish. Thus it is analytic
in the original coordinates. It is algebraic over
$\overline\ReconQ(T)$: the scalar equations and the embedding-basis
change have algebraic coefficients; expand an algebraic relation
in the other independent blocks and take a nonzero coefficient.
This is stronger than algebraicity over $C(T)$.

For an additional algebraic $c$, enlarge $F$ and repeat. The new
original-coordinate germ agrees with the old on products of
infinite algebraic subsets accumulating at the basepoint, and
hence identically. Radii may shrink for each enlargement. Its
normalized quotient is now $M$-analytic with values in the closed
subfield $C$ on a dense subset, hence on the whole ball. Taking
directional difference quotients along $sv$, with $s\in\Q_p$
tending to zero, puts its differential in $C$. The differential
is $M$-linear; since $M\ne C$, it must vanish. The quotient is
therefore its initial value $1$. This gives all the exact power
relations needed by the monic-power descent lemma, and hence a
rational norm polynomial over $\overline\ReconQ(T)$.

The residue, basepoint and normality argument of
Theorem~\ref{thm-recon-generalgermcriterion} extends the class equality
to the whole relevant open. At every good algebraic fiber it gives
$P_t(c)/P_g(t,c)\in\mathcal D$ for every good algebraic constant
$c$, with both polynomials monic of degree $d$. Their ratio tends
to $1$ at infinity. Choose a proper finite $M/C$ containing its
coefficients and $L$. The analytic function $P_t(1/w)/P_g(t,1/w)$
near zero takes dense algebraic points into $C$ by the small-germ
hypothesis. The same $M$-linear differential argument makes it
identically $1$. Thus all actual norm polynomials are recovered.

The complete second-projection argument of
Theorem~\ref{thm-recon-henseliancriterion} now gives a single rational
graph of degree one. Equivariance descends it; henselian curves
and continuity remove poles and recover all remaining point
values. The function is a unit because the target is $\ReconGm$.
The exact CHW criterion gives $\ReconR(E)$. The proof holds after every
finite extension. Lemma~\ref{lem-recon-algebraicdescent} and compositum
with a finite extension give the subfield assertion.
\end{proof}

This theorem is a conditional geometric criterion. The next
section verifies its stable kernel and scalar test for two
specified infinite unramified radical families. The earlier discrete-valued
field argument uses the same strict henselization field $B$,
but a field containing $\mu_\infty$ has a different value group;
that earlier result alone does not prove the present criterion.

\section{Infinite unramified radical constraints}

Retain $D,P,N,C,B$ from the preceding sections, and let $I$ be
the inertia subgroup of $D$. We now impose
all algebraic unramified unit constraints at once. Put
\[
 T=\bigcap_{\substack{u\in B^\times\\v_p(u)=0}}
       \ker(\kappa_u|_N),\qquad
 T_0=T\cap\ker(\kappa_p|_N).
\]
The restrictions are integral Kummer homomorphisms: $N$ fixes $B$
and the Tate twist. Their integral and rational kernels agree.
Write
\[
 \mathcal D_\infty=\{b\in\overline\ReconQ^\times:v_p(b)=0,
                       \ \log_p b\in C\},\qquad
 \mathcal D_0=\{b\in\overline\ReconQ^\times:b^m\in B
                                      \text{ for some }m>0\}.
\]
The branch of logarithm is normalized by $\log_p p=0$.
The group $T_0$ is equivalently the annihilator of all classes
of $B^\times$, since every such element is $p^n$ times a unit.

For a finite local field $M/\Q_p$, Kummer theory identifies
\[
 H^1(G_M,\Q_p(1))\simeq\Q_p\oplus M
\]
by valuation and logarithm; the unit summand is $M$.
The precise completion description is
\cite[proof of Lemma~8.3.9, p.~125]{ReconBC}; its convention on
$p$-adic fields even allows arbitrary perfect residue fields
\cite[Definition~1.3.1, p.~7]{ReconBC}. Only finite local fields are
needed in the arithmetic proof below.

\begin{lemma}
The\label{lem-recon-infiniteunituniformizer} character $\kappa_p$ is nonzero on $T$. More precisely, after
choosing a basis of $\Z_p(1)$, its image is exactly $p^c\Z_p$,
where $c=0$ for odd $p$ and $c=1$ for $p=2$.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[proof of Lemma~8.3.9, p.~125]{ReconBC}; \citet[Definition~1.3.1, p.~7]{ReconBC}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
The\phantomsection\label{lem-recon-infiniteunituniformizer:proof} quotient $I/N$ is abelian, since it embeds in
$(I/P)\times\chi_p(I)$. The cyclotomic tower over $\Q_p$ is
totally ramified, so $\chi_p(I)=\Z_p^\times$. Choose $s\in I$
with $v_p(\chi_p(s)-1)=c$. The commuting-cocycle identity shows
that $p^c$ kills $H^1(I/N,\mu_{p^n})$ for every $n$:
multiplication by $\chi_p(s)-1$ is a coboundary operation.
Inflation--restriction and Kummer theory over $\Q_p^{\rm nr}$
therefore show that a class of $b\in(\Q_p^{\rm nr})^\times$
vanishing on $N$ modulo $p^n$ satisfies
\[
                   p^n\mid p^c v_p(b).                    \tag{\thesection.1}\label{eq-recon-legacy-20-1}
\]
Here the value group is $\ReconZ$; the bound is uniform in $n$.

Fix finitely many units $u_1,\ldots,u_r\in B$ and $n>c$.
Let $J$ be the common kernel of their characters modulo $p^n$
on $N$, and let $p^m$ be the order of the image of $\kappa_p$
on $J$. Then $p^m\kappa_p$ factors through the image of the
unit characters in $(\ReconZ/p^n)^r$. A character of a subgroup of
this finite abelian group extends to the whole group: extend
first into $\ReconQ/\ReconZ$, whose divisibility permits adjoining one
cyclic generator at a time; its values automatically have
exponent dividing $p^n$. Thus $p^m\kappa_p$ is a linear
combination of the unit characters modulo $p^n$. With integer
coefficients $a_i$, the element
\[
                   b=p^{p^m}\prod_i u_i^{-a_i}
\]
has zero restricted character and valuation $p^m$.
Equation \eqref{eq-recon-legacy-20-1} gives $n\le m+c$. The image of $\kappa_p$
on $J$ therefore contains $p^c$ modulo $p^n$.

For every finite set of units and every precision there is
an element of $N$ killing those unit characters at that
precision and having $p$-character $p^c$ at the same precision.
These closed subsets of compact $N$ have the finite-intersection
property: enlarge the unit set and precision. Their intersection
gives an element of $T$ with $p$-character exactly $p^c$.
The uniform integral bound above, rather than rational
independence alone, justifies this limit. For odd $p$ the image
is already all $\Z_p$. For $p=2$, the element
$\sqrt2=\zeta_8+\zeta_8^{-1}$ is fixed by $N$, so the character is zero modulo~$2$ on $N$; its image is therefore
contained in $2\Z_2$. This proves equality in both cases.
\end{proof}

\begin{theorem}
For\label{thm-recon-infiniteunitkernel} every finite local $M/\Q_p$, the kernel of
\[
 H^1(G_M,\Q_p(1))\longrightarrow
              \Hom_{\rm cont}(T\cap G_M,\Q_p(1))
\]
is exactly $\{0\}\oplus(M\cap C)$ in valuation--logarithm
coordinates. For $T_0$ the kernel is
$\Q_p\oplus(M\cap C)$. \end{theorem} \sourcecredit{The inputs are \citet[Lemma~8.3.9, p.~125]{ReconBC}; \citet[proof of Lemma~8.3.9, p.~125]{ReconBC}.} \begin{proof} First\phantomsection\label{thm-recon-infiniteunitkernel:proof} consider $T$. It is normal in $I$ and contains $[N,N]$.
The quotient $A=N/T$ embeds in the product of its defining
unit-character copies of $\Z_p(1)$. Since inertia fixes each
unit, conjugation by $\tau\in I$ acts on $A$ as the scalar
$\chi_p(\tau)$; the defining characters detect this equality.

Suppose a local class $\xi$ vanishes on $T\cap G_M$. Its
character on $N\cap G_M$ factors through an open subgroup
$A_M\subset A$. It extends uniquely to a continuous
$\Q_p$-valued homomorphism on $A$: choose $k$ with
$p^kA\subset A_M$ and define $f(a)=p^{-k}f(p^ka)$.
Enlarge $M$ to a finite Galois local field. For every $\tau\in I$,
the conjugate of $\xi$ has restriction
\[
              n\longmapsto\chi_p(\tau)f(\tau^{-1}n\tau)=f(n).
\]
Restriction from the local Galois group to its wild cyclotomic
kernel is injective by Lemma~\ref{lem-recon-localkummer}. Thus the
conjugate class equals $\xi$. Its logarithm coordinate is
inertia-invariant, and consequently lies in the maximal
unramified subfield $M\cap C$. The valuation coordinate has
not yet been excluded.

Choose algebraic elements $a_1,\ldots,a_f$ forming a
$\Q_p$-basis of $M\cap C$. Such a basis can be chosen among
powers of an unramified root of unity. For sufficiently large
$k$, the logarithms of the $B$-units $1+p^ka_i$ form a basis:
after division by $p^k$ they tend to the original basis.
Hence every class with valuation zero and logarithm in
$M\cap C$ vanishes on $T$. Subtracting it from $\xi$ leaves
$v\kappa_p$. Lemma~\ref{lem-recon-infiniteunituniformizer} makes
$\kappa_p$ nonzero on $T$, and hence on its open subgroup
$T\cap G_M$. A homomorphism to $\Q_p$ cannot vanish on a
finite-index subgroup unless it vanishes everywhere. Thus
$v=0$, proving both inclusions.

Finally, a class vanishing on $T_0\cap G_M$ factors, on
$T\cap G_M$, through the nonzero compact lattice which is
the image of $\kappa_p$. A continuous homomorphism from this
lattice to $\Q_p$ is scalar multiplication. Subtracting that
multiple of $\kappa_p$ reduces to the first assertion. This
proves exactly the stated kernel for $T_0$.
\end{proof}

For the second kernel, the Tate twist cancels the scalar conjugation
action of inertia on \(N/T_0\). Brinon--Conrad's valuation--logarithm
coordinates \cite[Lemma~8.3.9, p.~125]{ReconBC} then separate the
unrestricted valuation coordinate from the inertia-fixed logarithm.

\begin{proof}[Direct inertia proof for the second kernel]

The\phantomsection\label{thm-recon-infiniteunitkernel:proof:directtzero} quotient $A=N/T_0$ is separated by the unit characters defining
$T$ together with $\kappa_p$.  Inertia fixes all their defining
elements in $B$, including $p$.  Kummer covariance therefore makes
conjugation by $\tau\in I$ act on $A$ as multiplication by
$\chi_p(\tau)$.

Let $M/\Q_p$ first be finite Galois, and suppose that
$\xi\in H^1(G_M,\Q_p(1))$ vanishes on $T_0\cap G_M$.
Its character on $N\cap G_M$ factors through an open subgroup
of $A$ and extends uniquely to a continuous homomorphism
$f:A\to\Q_p(1)$: multiply into that open subgroup and divide
the value by the same integer.  For $\tau\in I$, the restriction
of the conjugate class is
\[
 n\longmapsto\chi_p(\tau)f(\tau^{-1}n\tau)=f(n).
\]
Lemma~\ref{lem-recon-localkummer} makes restriction injective,
so $\xi$ is inertia-invariant.  In valuation--logarithm coordinates
its logarithm component thus lies in $M\cap C$, while its
valuation component is unrestricted.

Conversely, $\kappa_p$ vanishes on $T_0$ by definition.  The
valuation-zero classes with logarithm in $M\cap C$ are spanned
by classes of algebraic unramified units, using the local
logarithm as in the preceding proof
\cite[proof of Lemma~8.3.9, p.~125]{ReconBC}.  These classes
also vanish on $T_0$.  This proves both inclusions in
$\Q_p\oplus(M\cap C)$.  For an arbitrary finite local $M$,
restrict first to a finite Galois overfield and intersect the
coordinate description back with $M$; restriction is injective
and preserves the normalized valuation and logarithm coordinates.
\end{proof}

\begin{lemma}
The\label{lem-recon-unramifiedradicalgroups} groups $T,T_0$ are closed and normal in $D$. Every fixed
closed subgroup $T_0\subset J\subset N$ is free pro-$p$ of
countably infinite rank. Haar-almost every pair in $J^2$
generates a rank-two free factor $H$ of $J$, which is slim
and satisfies $\operatorname{Core}_{D'}(H\cap D')=1$ for
every open $D'\subset D$. \end{lemma} \sourcecredit{The inputs are \citet[Corollary~3.12.5, p.~13]{ReconRibes}.} \begin{proof} Conjugation\phantomsection\label{lem-recon-unramifiedradicalgroups:proof} by $D$ permutes the unramified algebraic units and
scales their Kummer characters. It also scales $\kappa_p$,
since $p$ is rational. This proves the normality of $T,T_0$;
closedness is immediate. The closed-subgroup theorem makes
$J$ free pro-$p$ \cite[Corollary~3.12.5, p.~13]{ReconRibes}.

Fix $e>1$ prime to $p$. For arbitrarily large $f$, take a tame
local field of ramification degree $e$ and residue degree $f$.
Wild inertia fixes it, so $J$ is contained in its Galois group.
Its local Kummer space has dimension $ef+1$. Restriction to $J$
has kernel contained in the $T_0$ kernel, of dimension $f+1$.
Thus $\Hom_{\rm cont}(J,\Q_p)$ contains a subspace of dimension
at least $(e-1)f$. These dimensions are unbounded; $J$ has
infinite rank, and countable basing makes that rank countable.

The primitive-pair proof of Proposition~\ref{prop-recon-wildfreefactor}
applies inside $J$: almost every pair has independent Frattini
images and extends to a convergent free basis. The resulting
rank-two free factor is malnormal. For every open $D'$, the
open subgroup $J\cap D'$ cannot lie in $H$, since that would
make $H$ open in $J$ and would make $J$ finitely generated.
Choose an element of $J\cap D'$ outside $H$. Malnormality
inside $J$ makes the displayed ambient core trivial.
Every open subgroup of $H$ is nonabelian free pro-$p$ and has
trivial center. Normality of $J$ in $D$ is not needed, and no
free-factor assertion in the original $P$ is made.
\end{proof}

\begin{lemma}
There\label{lem-recon-tameanchor} is an algebraic unit $a$ fixed by $P$ whose class on $T_0$
is nonzero, with the following property. For a finite local
field containing $a,b$, if the logarithm coordinate of
$\kappa(b)-\alpha\kappa(a)$ lies in $C$, then $\alpha\in\ReconQ$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~1, p.~15-02]{ReconLangSerre}.} \begin{proof} Choose\phantomsection\label{lem-recon-tameanchor:proof} a prime $\ell\ge5$ different from $p$, put
$\theta=p^{1/\ell}$, and choose $\zeta\in\mu_\ell\subset B$
primitive. The extension $L=C(\theta)/C$ is tame cyclic of
degree $\ell$, with $\sigma\theta=\zeta\theta$. For a
sufficiently large integer $k$, set
\[
          a=\frac{1+p^k\theta}{1+p^k\zeta\theta}.
\]
It is algebraic and lies in a tame local extension, so $P$
fixes it. Its logarithm $x$ is nonzero: its leading term is
$(1-\zeta)p^k\theta$, and all later terms have larger valuation.
Its trace to $C$ is zero, by the telescoping norm of $a$.
The minimal polynomial of $\sigma$ on the rational cyclic
module generated by $x$ is therefore $\Phi_\ell$. In particular
$x\notin C$, and the three numbers
\[
                 (\sigma^i-1)x,\qquad i=1,2,3,
\]
are linearly independent over $\ReconQ$: a relation would give an
annihilating polynomial of degree at most~$3$, smaller than
$\deg\Phi_\ell\ge4$. Irreducibility here is over $\ReconQ$.

Enlarge the local field to a finite Galois one and lift
$\sigma$ to inertia. Subtract its first three conjugates from
the proposed class relation. The unramified logarithm term
is fixed, so
\[
       \log_p\frac{\sigma^i b}{b}
             =\alpha\log_p\frac{\sigma^i a}{a},\qquad i=1,2,3.
\]
All ratios are algebraic units. Take one common integer power
which kills their residue roots of unity, and then a sufficiently
large $p$-power so that all logarithms and products are in the
exponential disk. If $\alpha\notin\ReconQ$, the three independent
logarithms and the independent scalars $1,\alpha$ contradict
Lang's six-exponentials theorem \cite[Theorem~1, p.~15-02]{ReconLangSerre}:
all six exponentials are algebraic. Thus $\alpha\in\ReconQ$.
The nonzero class assertion follows from
Theorem~\ref{thm-recon-infiniteunitkernel}, since $x\notin C$.
\end{proof}

\begin{theorem}
Fix\label{thm-recon-intermediateunramified} any closed subgroup $T_0\subset J\subset N$, and put
\[
 \mathcal D_J=\{b\in\overline\ReconQ^\times:
   b^m=\beta\in B\text{ for some }m>0,
                       \ \kappa_\beta|_J=0\}.
\]
For Haar-almost every pair in $J^2$, its fixed field $K$ and
every finite $E/K$ have $\ker\kappa_E=\mathcal D_J$.
The unit $a$ of Lemma~\ref{lem-recon-tameanchor} has nonzero class
and only rational scalar relations over every such $E$.
Consequently $\ReconR(E)$ holds for every finite $E/K$ and every
finite extension of every subfield of $K$. The generated
subgroup is a slim rank-two free factor of $J$ with trivial
core in every open ambient local group.
The measure-one set is chosen for the fixed $J$; no normality
of $J$ in $D$ is assumed. \end{theorem} \sourcecredit{The inputs are \citet[Lemma~8.3.9, p.~125]{ReconBC}.} \begin{proof} First\phantomsection\label{thm-recon-intermediateunramified:proof} identify the actual algebraic kernel. If the character of
an algebraic $b$ vanishes on $J\cap G_F$ in a finite Galois
number-field model, it vanishes on $T_0\cap G_F$.
Theorem~\ref{thm-recon-infiniteunitkernel} implies $\log_p b\in C$.
In a finite Galois local field, its inertia-conjugate ratios
have valuation and logarithm zero, hence are roots of unity.
A common exponent makes $\beta=b^m$ belong to $B$.
Since $J$ fixes $B$, the integral character of $\beta$ is
defined on all $J$. It is zero on the open subgroup
$J\cap G_F$, and hence everywhere by torsion-freeness.
Thus $b\in\mathcal D_J$.

Conversely, if $b\in\mathcal D_J$, integral Kummer vanishing
makes $J$ fix every $p$-power root of $\beta=b^m$. The group
$J$ is pro-$p$ and fixes all roots of unity, so it also fixes
every prime-to-$p$ root. It therefore fixes $b$ and every
radical of $b$. Thus $\mathcal D_J$ is actually fixed pointwise
and divisible. It contains $\mu_\infty$ and is contained in
$\mathcal D_0$.

For each algebraic $b\notin\mathcal D_J$, the calculation
above gives a nonzero character on $J\cap G_F$. This subgroup
is open and normal in $J$ because $F/\ReconQ$ is Galois; normality
of $J$ in $D$ is unnecessary. Lemma~\ref{lem-recon-affinecomplements}
and the countable intersection over these fields and elements
give the exact kernel for almost every pair. If a class vanished
over a finite $E/K$, its character would vanish on a finite-index
subgroup of the relevant intersection with $H$, hence everywhere
there by torsion-freeness. Fixed divisibility gives the reverse
inclusion. This proves every finite extension simultaneously.

The tame anchor $a$ is fixed by $P$, so is fixed by $J$, and its
class is nonzero already on $T_0$. The two-character determinant
argument of Proposition~\ref{prop-recon-wildarithmetic}, now on
$J\cap G_F$, preserves every global scalar relation with this
anchor as a relation on that subgroup. Restrict further to
$T_0\cap G_F$. Theorem~\ref{thm-recon-infiniteunitkernel} and
Lemma~\ref{lem-recon-tameanchor} make the same coefficient rational.
Only algebraic $b$ and finite fields are enumerated, not the
$p$-adic scalars. For finite $E/K$, norm and corestriction
multiply the coefficient by $[E:K]$, giving its rationality.
The stable kernel keeps the anchor nonzero.

The fixed field contains $B$ and is henselian. The kernel has
small germ in $C$: it lies in $\mathcal D_0$, and for $b$
sufficiently close to~1, $b=\exp(\log_p b)$ with the exponential
converging in $C$. Theorem~\ref{thm-recon-completedunramified} now
proves full reconstruction and the subfield consequence.
Intersect with the full-measure set of
Lemma~\ref{lem-recon-unramifiedradicalgroups} for the group assertions.
\end{proof}

Conditioning on finite Galois cosets leaves two independent Haar
directions, and taking powers makes the Kummer comparisons affine in
those directions. A nonzero determinant has a null zero set. If it
vanishes identically, the affine identities identify the sole candidate
scalar through the Kummer class of an actual conjugate product. The exact
scalar-anchor implication then makes that scalar rational. The local character coordinates
are supplied by Brinon--Conrad
\cite[Lemma~8.3.9, p.~125]{ReconBC}; the scalar-anchor hypothesis is
kept explicit below.

\begin{proof}[A finite-head proof of the scalar assertion]

There\phantomsection\label{thm-recon-intermediateunramified:proof:finiteheads} is a direct argument which also treats the scalar assertion
over all finite extensions at once.  We give its slightly more
general form for later use.  Let $A\subset N$ be closed, let
$g_0\in N$ normalize $A$, and let $a$ be an algebraic element fixed
by $N$ with $\lambda=\kappa_a|_A\ne0$.  Suppose that, for every
algebraic $B$ and a finite Galois extension $M/\Q_p$ containing $a,B$
and the prescribed base data,
\[
 (\kappa_M(B)-\beta\kappa_M(a))|_{A\cap G_M}=0
       \quad\Longrightarrow\quad\beta\in\ReconQ.
\]
For independent Haar $j,h\in A$, put $x=g_0j$.  Fix algebraic $b$
and a finite Galois model $M/\Q_p$ containing $a,b$,
enlarging it to contain the prescribed finite base data.  The subgroup
$A_1=A\cap G_M$ is open normal in $A$ and is normalized by $g_0$.
Condition on the finitely many heads of $j,h$ modulo $A_1$, and
write $x=x_0u$, $h=h_0v$, with $u,v$ independent Haar in $A_1$.
Choose $m>0$ with $x_0^m,h_0^m\in G_M$.  Expansion of these powers,
using the trivial cyclotomic action on $N$, gives
\[
 \kappa_b(x^m)=c_x+F_x(u),\qquad
 \kappa_a(x^m)=d_x+m\lambda(u),
\]
\[
 \kappa_b(h^m)=c_h+F_h(v),\qquad
 \kappa_a(h^m)=d_h+m\lambda(v).
\]
The linear forms here are finite sums of conjugates of
$\kappa_b|_{A_1}$ and $\lambda|_{A_1}$.  Their joint image is a
compact lattice in its finite-dimensional $\Q_p$-span, and the
two variables have independent Haar images in that lattice.
Thus the determinant of the two displayed rows is a polynomial.
If it is nonzero, its zero locus is Haar-null, by the finite-root
property and Fubini.

If the polynomial is identically zero, comparison of its
bilinear coefficients, using $\lambda|_{A_1}\ne0$, gives one
$c\in\Q_p$ with $F_x=cm\lambda$ and $F_h=cm\lambda$.
The remaining coefficients give $c_x=cd_x$ and $c_h=cd_h$.
The scalar in any actual relation is therefore $c$, except on
the null set where the second $a$-coordinate is zero.  But the
second power sum is an actual algebraic norm product:
\[
 F_h=\kappa_{B_h}|_{A_1},\qquad
 B_h=\prod_{i=0}^{m-1}h_0^{-i}(b)\in M^\times\cap
                                      \overline\ReconQ^\times.
\]
The assumed local scalar implication yields $cm\in\ReconQ$,
and hence $c\in\ReconQ$.  This treats the identically-zero
branch explicitly; no uncountable list of scalars is used.

The $a$-coordinate $d_h+m\lambda(v)$ is nonzero almost surely.
If a relation holds over a finite extension of the fixed field
of $\overline{\langle x,h\rangle}$, its difference character
vanishes on an open subgroup of the intersection with $G_M$,
and hence on that entire intersection.  It therefore gives the
same two evaluation equations.  The argument proves nonvanishing
and scalar rationality over every finite extension.  Countably
many algebraic $b$ and finite models suffice for simultaneity.

For the present theorem, take $A=J$ and $g_0=1$.  The tame anchor
is nonzero on $T_0\subset J$.  A relation vanishing on
$J\cap G_M$ vanishes on $T_0\cap G_M$; Theorem~\ref{thm-recon-infiniteunitkernel}
puts its logarithm coordinate in $C$, and
Lemma~\ref{lem-recon-tameanchor} makes the scalar rational.
These are exactly the hypotheses above.  The kernel, group,
and geometric parts of the preceding proof then give the full
conclusion of Theorem~\ref{thm-recon-intermediateunramified}.
\end{proof}

\begin{corollary}
For\label{thm-recon-infiniteunitreconstruction} Haar-almost every pair in $T^2$, the stable rational Kummer
kernel of its fixed field is $\mathcal D_\infty$; the class of
$p$ is nonzero and has only rational scalar relations over every
finite extension. For Haar-almost every pair in $T_0^2$, the
stable kernel is $\mathcal D_0$. Both families have all the
reconstruction, subfield, slimness and ambient-core conclusions
of Theorem~\ref{thm-recon-intermediateunramified}, with free factors
inside $T$ and $T_0$, respectively.
\end{corollary}
\begin{proof}
The\phantomsection\label{thm-recon-infiniteunitreconstruction:proof} exact local kernels identify $\mathcal D_T=\mathcal D_\infty$
and $\mathcal D_{T_0}=\mathcal D_0$. Apply the theorem to these
two fixed choices of $J$. For $T$, apply the determinant
argument also to $b,p$; the local valuation gives
$\alpha=v_p(b)\in\ReconQ$. Norm and corestriction give the same
conclusion over finite extensions, and the stable kernel
excludes vanishing of $\kappa(p)$.
\end{proof}

The unit subgroup $\mathcal D_\infty$ has small algebraic
points of unbounded unramified degree, so its germ lies in no
single finite local field. Thus the finite-local-germ criterion
alone does not cover these cases. The subgroup $T_0$ has Haar
measure zero in $T$, because $\kappa_p(T)$ is infinite. Its
fields contain every radical of $p$, whereas the generic
$T$ fields have nonzero $p$-class. Each theorem uses Haar measure on its own
group. Almost every pair for \(T_0^2\) therefore gives
reconstruction in a set of measure zero for \(T^2\).
Neither measure statement classifies individual pairs.

\section{A stable kernel criterion without a separate germ hypothesis}

The completion of the henselian field itself supplies the scalar field
needed by the norm argument. This removes the additional germ hypothesis
from the sufficient criterion; it does not supply its arithmetic
hypotheses for every henselian field.

\begin{theorem}
Let\label{thm-recon-nogermcriterion} $K\subset\overline\ReconQ$ be henselian for the chosen $p$-adic valuation.
Suppose a subgroup $\mathcal D\subset K^\times$ and an element
$a\in K^\times$ satisfy, for every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D,\qquad \kappa_E(a)\ne0,\qquad
 \kappa_E(b)=\alpha\kappa_E(a)\Longrightarrow\alpha\in\ReconQ
 \quad(b\in E^\times,\ \alpha\in\Q_p).
\]
Then $\ReconR(E)$ holds for every finite $E/K$. Every finite extension
of every subfield of $K$ also satisfies $\ReconR$.
No separate hypothesis on a small germ of $\mathcal D$ is required. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~9.1 and proof, pp.~215--218]{M149KuhlmannHensel}; \citet[Theorem~4.18(5)]{ReconCHW}.} \begin{proof} We\phantomsection\label{thm-recon-nogermcriterion:proof} give all the completion-sensitive steps and the norm-to-graph join.
Stability first forces $\mu_\infty\subset\mathcal D\subset K$:
place a root of unity in a finite extension and apply the kernel equality.
It also forces every radical of an element of $\mathcal D$ to lie in
$\mathcal D$, because rational cohomology has no integer torsion.
Every finite extension is henselian and is not separably closed, by
the nonzero anchor.

\emph{1. Algebraic points of the completion.}
For any finite $E/K$, let $F$ be its completion in $\mathbb C_p$. Then
\[
                         F\cap\overline\ReconQ=E.                 \tag{\thesection.1}\label{eq-recon-legacy-21-1}
\]
Indeed henselianity gives a unique extension of its valuation to
$\overline\ReconQ$. Every element of $G_E$ is therefore an isometry,
extends to the completion, and fixes the closure $F$ of $E$ pointwise.
An algebraic element of $F$ is fixed by $G_E$ and belongs to $E$.
The unique-extension characterization, or equivalently the henselian
approximation proof, is the usual form of Hensel's lemma
\cite[Theorem~9.1 and proof, pp.~215--218]{M149KuhlmannHensel}.

If $E'/E$ is finite Galois, its primitive-element polynomial stays
irreducible over $F$: every monic factor has coefficients algebraic
over $\ReconQ$, and thus in $F\cap\overline\ReconQ=E$. Consequently
\[
 M=FE',\qquad [M:F]=[E':E],\qquad
 \operatorname{Gal}(M/F)=\operatorname{Gal}(E'/E).
                                                               \tag{\thesection.2}\label{eq-recon-legacy-21-2}
\]
An $E$-basis of $E'$ is an algebraic $F$-basis of $M$.
The field $M$ is complete, and $E'$ is dense in it, so $M$ is
the completion of $E'$. Applying \eqref{eq-recon-legacy-21-1} to $E'$ gives
$M\cap\overline\ReconQ=E'$. In particular one finite point field
contains \emph{all} algebraic points in each chosen $M$-analytic ball.
The scalar coordinates and multiplication constants of algebraic
data in this basis lie in $E$, not merely in $F$.

\emph{2. A comparison extension and finite grid.}
The integral Kummer class of $a$ is a nonzero homomorphism
$G_E\to\Z_p(1)$, since all roots of unity lie in $E$.
Its image is $p^s\Z_p(1)$ for some finite $s$.
The cyclic Kummer extensions $E(a^{1/p^n})/E$ therefore have
unbounded degree. By \eqref{eq-recon-legacy-21-2} their completions retain their degree.
Choose one whose degree is at least~$3$, and let $L_0/F$ be its
completion, generated by an algebraic primitive element $\theta$.
At $p=2$ one may take degree at least~$4$. No unramified comparison
extension or discrete value group is assumed.

For norm degree $d$ choose an integer $B\ge2d$ and a rational
shift $s_0$, avoiding a finite forbidden set, and take
\[
                  \mathcal C=\{s_0+i+j\theta:0\le i,j\le B\}.
                                                               \tag{\thesection.3}\label{eq-recon-legacy-21-3}
\]
If $\sigma$ is nontrivial on $L_0$, the affine forms $c$ and
$\sigma c$ in $i,j$ are independent. For monic degree-$d$
polynomials $P,Q$ and degree-less-than-$d$ polynomials $U,V$,
the equalities
\[
                U(c)/P(c)=V(\sigma c)/Q(\sigma c)
                       \quad(c\in\mathcal C)
\]
imply $U=V=0$, when the denominators are nonzero. Cross
multiplication has degree at most $2d-1$ in each grid variable;
interpolation makes it an identity in two independent variables.
The two proper rational functions are constant and vanish at infinity.
There are at least two nonidentity restrictions to $L_0$, so after
excluding one source block a nonidentity comparison block remains.

\emph{3. Actual norm equations.}
It suffices, by the exact point-function criterion
\cite[Theorem~4.18(5)]{ReconCHW}, to realize a pinned map from any
regular connected affine pointed $E$-scheme to $\ReconGm$.
After a finite extension and componentwise descent, its source
is smooth and geometrically integral. Write $f$ for its actual
point function. Lemma~\ref{lem-recon-henseliancontinuity} applies on
every finite point field.

The residue argument of Lemma~\ref{lem-recon-rationalresidues} works
with the anchor $a$: after isolating one residue by a curve trace,
the class is $\beta+\rho\kappa(T)$. Choose good parameters
$t_0,t_0a^m$; the ratio of their actual norm evaluations has
class $m\rho\kappa(a)$. The hypothesis makes $\rho$ rational.
Transverse curves give every higher-dimensional boundary residue.
On a principal open of affine \emph{parameter space}, the coordinate
ring is a localized polynomial UFD, so its Picard group is zero.
Evaluating the arithmetic part at a basepoint and clearing rational
residues gives the same norm identities as in
Lemma~\ref{lem-recon-unitnorm}.
Explicitly, for a finite generically étale normalization
$g:X\to\mathbb A^r$ of degree $d$, put
\[
 P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
\]
For each good algebraic $c$ there are $N_c>0$ and
$R_c\in\overline\ReconQ(T)^\times$, regular and nonzero near a
chosen $t_0$, such that
\[
 R_c(t_0)=P_{t_0}(c)^{N_c},\qquad
                 P_t(c)^{N_c}/R_c(t)\in\mathcal D.             \tag{\thesection.4}\label{eq-recon-legacy-21-4}
\]
These are identities of actual norm values on every required finite
extension, not approximations to a cohomology identity.

\emph{4. Implicit algebraization over the completion.}
Enlarge $E$ finitely to contain $t_0$, its split fiber and their
actual values. Keep $F=\widehat E$, and choose $L_0/F$ by step~2 for this
enlarged $E$. Choose a finite Galois $E'/E$ containing the
data for the grid \eqref{eq-recon-legacy-21-3} and the algebraic extension defining
$L_0$, and put $M=FE'$. The étale branches in a sufficiently small
$M$-ball are analytic. At every algebraic parameter their
coordinates lie in $M\cap\overline\ReconQ=E'$, and their actual
values lie in $E'$ by the relative point property.
Thus every actual coefficient of $P_t$ lies in $M$.

Use an algebraic $F$-basis of $M$ beginning with~$1$. Express the
parameters and the coefficients of an unknown monic $P$ in
scalar coordinates, and impose
\[
                  P(c)^{N_c}/R_c(T)\in F\quad(c\in\mathcal C).
                                                               \tag{\thesection.5}\label{eq-recon-legacy-21-5}
\]
The nonscalar coordinates give polynomial equations over $E$
after clearing denominators. They hold at actual points because
$\mathcal D\subset K\subset F$. Their vertical Jacobian is
injective: a tangent polynomial $U$ satisfies
$U(c)/P_{t_0}(c)\in F$ after dividing by the nonzero integer
$N_c$; conjugation and the grid calculation force $U=0$.
Select a square nonsingular subsystem. The implicit-function
theorem over complete $F$ gives a unique analytic coefficient
vector near the basepoint, algebraic over the scalar-coordinate
function field over $E$. Its elementary proof inverts the
Jacobian and shrinks until the nonlinear remainder is a strict
contraction; neither local compactness nor discreteness is used.
Continuity on the single field $E'$ identifies the branch with
actual values on the dense algebraic parameter set. All the
remaining equations consequently hold identically.

\emph{5. Original coordinates and exact powers.}
Split the scalar coordinates over $\mathbb C_p$ into the independent
blocks indexed by $G=\operatorname{Gal}(M/F)$. The conjugate-basis
matrix has algebraic entries. If $P_\sigma$ denotes the output
in block $\sigma$, \eqref{eq-recon-legacy-21-5} reads
\[
 P_\sigma(\sigma c)^{N_c}
       =\sigma(R_c)(T_\sigma)q_c,
\]
with the same analytic scalar error $q_c$ in every block.
For an off-diagonal block $\tau$, choose $\sigma\ne1,\tau$
nontrivial on $L_0$. Differentiate the identity and $\sigma$
equations with respect to a coordinate of $T_\tau$.
The rational terms disappear, and logarithmic differentiation
cancels $q_c$ and $N_c$. The grid calculation makes
$\partial_\tau P_1=0$. Thus $P_1$ is analytic in the original
$M$-coordinates. It is algebraic over $\overline\ReconQ(T)$:
expand an algebraic relation in the unused independent blocks
and take a nonzero coefficient. All coefficients and coordinate
changes used here are globally algebraic.

For any further algebraic $c$, enlarge $E'/E$ finitely and repeat.
The germs agree on products of infinite algebraic subsets
accumulating at the basepoint, hence agree identically. The
radius may depend on the extension. The quotient
$P(T,c)^{N_c}/R_c(T)$ is now $M$-analytic and takes its dense
algebraic points into the closed proper subfield $F$.
Its differential has image in $F$: use difference quotients
along increments $sv$, $s\in\Q_p$ tending to~0. But that
differential is $M$-linear, so a nonzero one would have image
all of $M$. It vanishes, and characteristic zero makes the
quotient constant at its initial value~$1$. We have proved
\[
                     P(T,c)^{N_c}=R_c(T)
\]
for every good algebraic $c$. Lemma~\ref{lem-recon-powerdescent}
therefore gives a rational monic polynomial
$P_g(T,Z)\in\overline\ReconQ(T)[Z]$.

\emph{6. Every actual fiber and the degree-one graph.}
For each $c$, equality of residues and the basepoint value makes
$\kappa(P_g(T,c))$ equal to the traced class on its initial
principal open. At every codimension-one point of the larger
open where that class is defined, unramifiedness forces order~$0$.
Normality makes $P_g(T,c)$ a unit there, and dense-open
injectivity of $H^1$ extends the class equality. Interpolation
at $d+1$ good constants makes its coefficients regular at any
good parameter $t$. Thus
\[
                       P_t(c)/P_g(t,c)\in\mathcal D             \tag{\thesection.6}\label{eq-recon-legacy-21-6}
\]
for every good algebraic $c$.

Fix $t$ and place both polynomials in a finite $E_1/K$.
Let $F_1=\widehat{E_1}$ and choose a proper cyclic completion
$M_1/F_1$ from the anchor. The ratio of the two monic
polynomials, written at $c=1/w$, is analytic near~$0$ and equals~$1$ there. Equation \eqref{eq-recon-legacy-21-6} puts its dense algebraic values in
$\mathcal D\subset F_1$. The same $M_1$-linear differential
argument makes the ratio identically~$1$. Hence $P_g(t,Z)=P_t(Z)$
as actual monic polynomials, with multiplicities, at every good fiber.

For clarity, the remaining graph argument uses all finite projections.
One monic norm equation makes the reduced graph closure finite over
a dense source open. Discard nondominating components. A component
on which the output is constant makes $f$ constant, by closedness
of that fiber. Otherwise a second generic finite linear projection
$g'$ makes $(g',y)$ birational on each component and distinguishes
their images: over $\overline\ReconQ(y)$, equality of $r$ generic
linear coordinates lowers the double-point dimension below the
source dimension. Clearing denominators admits algebraic constant
coefficients for this projection. If its degree is $d'$ and the
graph-component degrees are $e_i$, their distinct minimal
polynomials in $y$ have total degree $d'\sum e_i$ and divide
the actual degree-$d'$ norm polynomial. Thus $\sum e_i\le1$.
There is a single rational graph of degree~$1$.

Equivariance descends its function to $E(X)$. A pole on a prime
divisor contradicts continuity along a transverse henselian curve
with parameter tending to~0; normality makes the function regular.
A curve through each remaining point identifies its actual value
by continuity. Since the target is $\ReconGm$, the function is a unit.
The CHW criterion gives the full relative pinned morphism,
including its structural isomorphism and all étale slices.
Every step applies after any finite extension. Finally
Lemma~\ref{lem-recon-algebraicdescent} gives the subfield assertion.
\end{proof}

The earlier finite-local and completed-unramified criteria are
specializations. Their separate arithmetic constructions remain useful:
they verify the stable kernel and anchor, which are the substantive
unresolved inputs for a specified exceptional subgroup. The abstract
criterion alone does not decide those inputs.

\section{Finite overgroups and kernels that grow after extension}

The stable-kernel condition is sufficient for reconstruction, but need
not hold at the ground field. A finite extension can supply it.
We retain the finite local model $M_0$, number field $F$, subspace $V$,
annihilator $N_V$ and subgroup $\mathcal D_V$ of
\eqref{eq-recon-generalsubspace} and Theorem~\ref{thm-recon-generalsubspace}.

\begin{theorem}[Finite overgroups of local annihilators]
Let\label{thm-recon-finiteovergroup} $J\subset N$ be a fixed closed subgroup containing $N_V$ with
finite index. For Haar-almost every pair in $J^2$, its closed generated
subgroup $H$ is a rank-two free factor of the original $P$, is slim,
and satisfies $\operatorname{Core}_{D'}(H\cap D')=1$ for every open
ambient local subgroup $D'$. Every finite extension of every subfield
of $K=\overline\ReconQ^H$ satisfies $\ReconR$.

For every finite $E/K$,
\[
 \ker\kappa_E=\mathcal D_V\cap E^\times.
\]
The extension $K_0=\overline\ReconQ^{H\cap N_V}$ has degree at most
$[J:N_V]$ over $K$ and has the stable kernel $\mathcal D_V$ over
all its finite extensions. Neither $\mathcal D_V\subset K$ nor
normality of $J$ in the ambient local group is assumed. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~5, p.~4]{ReconHerfortZalesskii}.} \begin{proof} First\phantomsection\label{thm-recon-finiteovergroup:proof} assume $N_V$ normal in $J$. For each algebraic
$b\notin\mathcal D_V$, choose a finite Galois number field $M$
containing $F,b$ and the data defining the local class. Then
$J_1=N_V\cap G_M$ is open normal in $J$, and the character of $b$
on $J_1$ is nonzero by \eqref{eq-recon-generalrestrictionkernel}.
Lemma~\ref{lem-recon-affinecomplements}, applied with ambient group $J$,
makes it nonzero on $H\cap J_1$ almost surely. Intersect these
full-measure sets over the countably many algebraic elements and
finite Galois models. This uses the original pair in $J$; it does
not treat the Schreier generators of $H\cap N_V$ as independent
Haar elements.

If $b\in E^\times$ for a finite $E/K$ and $\kappa_E(b)=0$,
enlarge the finite model to contain generators of $E/K$. Then
$H\cap G_M\subset G_E$, so the preceding detection forces
$b\in\mathcal D_V$. Conversely, $N_V$ fixes every radical of every
element of $\mathcal D_V$. For $b\in\mathcal D_V\cap E$, its
Kummer homomorphism vanishes on $G_E\cap N_V$, a finite-index
subgroup of $G_E$. The cyclotomic action is trivial on $H\subset N$;
a homomorphism to the torsion-free group $\Q_p(1)$ vanishing on a
finite-index subgroup is zero. This proves the exact formula.

Choose the scalar-testing unit $a$ of
Lemma~\ref{lem-recon-unramifiedanchor} in the algebraic maximal unramified
extension of $\Q_p$, as its proof permits. Thus $P$, and hence $J$,
fixes $a$. Its class is nonzero on $N_V$ and is not in
$\mathcal D_V$, because its three conjugate logarithms are independent.
It follows from the exact formula that $\kappa_E(a)\ne0$ for every
finite $E/K$.

For each algebraic $b$, condition on the two generators fixing $b$;
this is the square of the open subgroup $J_b=J\cap G_{\ReconQ(a,b)}$.
Both Kummer classes are homomorphisms there. If their restrictions
to $N_V\cap J_b$ are independent, their joint image is a full compact
lattice in $\Q_p^2$, and two independent Haar evaluations have
nonzero determinant almost surely. Countably many $b$ suffice;
scalars in $\Q_p$ are not enumerated. On the resulting full-measure
set, a relation
$\kappa_K(b)=\alpha\kappa_K(a)$ therefore makes the local restrictions
dependent. Their unique proportionality scalar is some $\beta$,
since the anchor is nonzero on every open subgroup of $N_V$.
The difference character vanishes on the finite-index subgroup
$N_V\cap J_b$, and hence on $J_b$. Restricting to $H$ gives
$\beta=\alpha$. Thus the exact local kernel gives
\[
 \kappa_M(b)-\alpha\kappa_M(a)\in
       \operatorname{res}_{M/M_0}V
\]
over a finite Galois local model. Lemma~\ref{lem-recon-unramifiedanchor}
makes $\alpha$ rational. The field $F$ defining $V$ need not be
fixed by the pair in this argument.

For a finite $E/K$, norm and corestriction transform a relation
$\kappa_E(b)=\alpha\kappa_E(a)$ into
\[
 \kappa_K(\operatorname{Norm}_{E/K}b)
       =[E:K]\alpha\kappa_K(a).
\]
Hence the scalar is rational over every finite extension as well.
Now $K_0$ contains $\mathcal D_V$ and is henselian. Its stable
kernel and this anchor satisfy Theorem~\ref{thm-recon-nogermcriterion}.
Every finite extension of $K_0$ reconstructs. For finite $E/K$,
apply Lemma~\ref{lem-recon-algebraicdescent} to $EK_0/E$; apply it again
for the asserted subfields and their finite extensions.

The image of $N_V$ in $P/\Phi(P)$ has finite codimension and is
infinite-dimensional, by Theorem~\ref{thm-recon-generalsubspace}.
The image of $J$ contains it. Haar pairs in this image are independent
almost surely, as is seen in finite quotients of arbitrarily large
dimension. Proposition~\ref{prop-recon-wildfreefactor} gives a rank-two
free factor of the original $P$, slimness and every ambient core
assertion.

Finally remove the normality assumption. There are finitely many
conjugates $j_iN_Vj_i^{-1}$ in $J$. Let $F'$ be the compositum of
the fields $j_i(F)$, and let $V'$ be the span, over its completion,
of the restrictions of the conjugate local classes $j_i(V)$.
Here the span is a $\Q_p$-span in local $H^1$. Directly from the
kernel definitions,
\[
 \operatorname{Core}_J(N_V)=N_{V'}.
\]
This is a finite-local annihilator, normal and open in $J$.
The already proved case applies to it. No assertion about arbitrary
open subgroups of $N_V$ is needed.

The original field $K_0=\overline\ReconQ^{H\cap N_V}$ also has
the stated stable kernel.  Indeed, for $b\notin\mathcal D_V$, its
nonzero character on $N_V\cap G_M$ remains nonzero on the open
subgroup $\operatorname{Core}_J(N_V)\cap G_M$.  This subgroup is
open normal in $J$.  Lemma~\ref{lem-recon-affinecomplements}, followed
by the same countable intersection, detects the character on its
intersection with $H$.  It remains nonzero on every open subgroup
of $H\cap N_V$, since a homomorphism to $\Q_p$ cannot become zero
on a finite-index subgroup.  Conversely $N_V$ fixes every radical
of every element of $\mathcal D_V$.  These two assertions give
the exact kernel $\mathcal D_V$ over every finite extension of this
$K_0$, regardless of normality of $N_V$ in $J$.  Finally
$[K_0:K]=[H:H\cap N_V]\le[J:N_V]$.

For an arbitrary finite $E/K$, take $L=EK_0$.  This is finite over
both $E$ and $K_0$, so $\ker\kappa_L=\mathcal D_V$.
Restriction on $H^1(-,\Q_p(1))$ from $E$ to $L$ is injective,
because corestriction composed with restriction is multiplication
by $[L:E]$, which is invertible in $\Q_p$.  Naturality gives
\[
 \kappa_E(b)=0\quad\Longleftrightarrow\quad
 \kappa_L(b)=0\quad\Longleftrightarrow\quad
 b\in\mathcal D_V\cap E^\times.
\]
This proves the exact formula without a normality hypothesis.
\end{proof}

We first detect the kernel on the normal core and recover it over the
original finite extension.  The shared scalar argument gives reconstruction;
restriction and corestriction give the exact kernel over the ground field.

\begin{proof}[Second proof by direct normal-core detection]

Put\phantomsection\label{thm-recon-finiteovergroup:proof:core} $A=N_V$ and $A_0=\operatorname{Core}_J(A)$.  This is open
normal in $J$ and open in $A$.  Theorem~\ref{thm-recon-generalsubspace}
gives three deterministic interfaces: $A$ fixes $\mathcal D_V$
and all its radicals; an algebraic Kummer character vanishing
on an open subgroup of $A\cap G_M$ comes from an element of
$\mathcal D_V$; and a relation with its unramified anchor
vanishing there has rational scalar.  For the latter two
interfaces one can choose any pair in that theorem's
measure-one set and pass to the finite extension of its
fixed field containing the algebraic element.  A rational
homomorphism zero on an open subgroup is zero on the whole
group, so the exact kernel and scalar assertions of that
theorem give precisely these interfaces.

For the first interface one may also argue directly from
the almost-every-pair assertion.  For each $d\in\mathcal D_V$
and each radical $r$ of $d$, stability over the finite
extension containing $r$ gives $r\in\mathcal D_V\subset K$
for every pair in the theorem's measure-one set.  Thus a
measure-one set of first coordinates in $A$ fixes $r$.
Its fixer is a closed subgroup of $A$, and a closed subgroup
of full Haar measure is all of $A$.  This proves that $A$
fixes every such radical, not merely almost every generated
subgroup.

For $b\notin\mathcal D_V$, its character is nonzero on
$A_1=A_0\cap G_M$, after choosing $M/\Q_p$ finite Galois and containing
the prescribed base data.  This subgroup
is open normal in $J$.  Lemma~\ref{lem-recon-affinecomplements}
detects the character on $H\cap A_1$ for almost every pair
in $J^2$.  Intersect over the countably many algebraic
elements and finite models.  Every open subgroup of
$H\cap A$ intersects $H\cap A_1$ in a finite-index subgroup,
so this nonvanishing persists over every finite extension
of $K_0=\overline\ReconQ^{H\cap A}$.  Conversely $A$ fixes
all radicals of $\mathcal D_V$.  Thus the stable kernel over
$K_0$ is exactly $\mathcal D_V$, and
\[
 [K_0:K]=[H:H\cap A]\le[J:A].
\]
This calculation works directly for the original $A$;
its core need not be presented as a different local annihilator.

The unramified anchor $a$ is fixed by $P$ and hence by $J$.
Its character is nonzero on $A$, and therefore on $J$.
A local scalar relation vanishing on $J\cap G_M$ vanishes
on an open subgroup of $A\cap G_M$, so the third interface
above makes the scalar rational.  The finite-head calculation
in proof~\ref{thm-recon-intermediateunramified:proof:finiteheads}, with ambient
group $J$ and $g_0=1$, now supplies the nonzero anchor and
rational scalar condition over every finite extension of
$K$, including those of $K_0$.  The field $K_0$ is henselian.
Theorem~\ref{thm-recon-nogermcriterion} gives reconstruction
over every finite extension of $K_0$.  Algebraic descent,
applied to the compositum with $K_0$, gives reconstruction
over every finite extension of every subfield of $K$.

For every finite $E/K$, put $L=EK_0$.  This field is finite
over both $E$ and $K_0$, so $\ker\kappa_L=\mathcal D_V$.
Restriction from $H^1(G_E,\Q_p(1))$ to $H^1(G_L,\Q_p(1))$
is injective: corestriction composed with restriction is
multiplication by the nonzero integer $[L:E]$, invertible
in $\Q_p$.  Naturality of Kummer classes therefore gives
\[
 \kappa_E(b)=0\quad\Longleftrightarrow\quad
 \kappa_L(b)=0\quad\Longleftrightarrow\quad
 b\in\mathcal D_V\cap E^\times.
\]
Neither extension needs to be Galois.  In particular this
formula needs no normality of $N_V$ in $J$, and no inclusion
$\mathcal D_V\subset K$ has been assumed.

Finally, the image of $A$ in $P/\Phi(P)$ must be infinite:
a finite image would have positive probability of two
dependent Haar values, contradicting the rank-two free-factor
conclusion in Theorem~\ref{thm-recon-generalsubspace}.
The image of $J$ is therefore infinite.  The Frattini-basis
argument of Proposition~\ref{prop-recon-wildfreefactor} makes
almost every pair a rank-two free factor of the original $P$.
Open subgroups of that group are nonabelian free pro-$p$
groups, so it is slim.  For open $D'$, choose
$t\in P\cap D'$ outside $H$; such a $t$ exists because
$H$ has infinite index in the infinite-rank group $P$.
Malnormality of free factors
\cite[Theorem~5, p.~4]{ReconHerfortZalesskii} gives
$H\cap tHt^{-1}=1$, and hence every stated ambient core is
trivial.  These conclusions hold on the same measure-one set.
\end{proof}

\begin{proposition}[A nonstable actual kernel in a reconstructing field]

For\label{prop-recon-nonstablekernel} every prime $p$ there are primitive pairs in $N^2$ whose generated
group $H$ is a rank-two free factor of the original $P$, is slim and
has zero core in every ambient open local group, such that all finite
extensions of $K=\overline\ReconQ^H$ reconstruct, but a cyclic extension
$E/K$ of degree $p$ contains $b\notin K$ with every $p$-power radical
of $b$ in $E$. Thus $K$ has no single actual rational Kummer kernel
over all its finite extensions.
\end{proposition} \sourcecredit{The inputs are \citet[p.~2, Theorems~3.2--3.3, pp.~4--5]{ReconSnowden}.} \begin{proof} Choose\phantomsection\label{prop-recon-nonstablekernel:proof} a finite tame extension $F_0/\Q_p$ containing $\mu_p$ and
of degree at least two. For $p=2$, an unramified quadratic extension
suffices. Local multiplicative structure and Kummer theory give
\[
 \dim_{\ReconFp}H^1(G_{F_0},\ReconFp)=[F_0:\Q_p]+2;
\]
see \cite[p.~2, Theorems~3.2--3.3, pp.~4--5]{ReconSnowden}.
The subspace of characters vanishing on $N$ has dimension at most
three: $P/N=\chi_p(P)$ needs at most two pro-$p$ generators,
including $p=2$, and the tame quotient contributes at most one
unramified pro-$p$ character. Inflation--restriction gives this bound.
Thus some cyclic degree-$p$ character is nonzero on $N$ and is the
restriction of a character of $P$. Its nontrivial lifts have nonzero
image in $P/\Phi(P)$.

The tame field is generated locally by globally algebraic constants,
and local $p$-power classes are open. Choose a globally algebraic
Kummer representative $u\in F_0$ for this character and write
$\theta^p=u$. Let $q$ generate the cyclic extension over $F_0$.
For a rational $t$ of sufficiently large valuation, put
\[
 b=\frac{1+t\theta}{1+tq(\theta)}.
\]
One can choose $t$ so that $q(b)\ne b$: otherwise equality for
infinitely many $t$ would give an identity of rational functions;
comparison of their first two coefficients would force
$q(\theta)=\theta$. The element $b$ has norm one and orbit $p$.
Write $b_j=q^j(b)$ and choose compatible $p$-power roots of all
$b_j$ with product one at every level. Since $N$ fixes all roots
of unity, its action is a continuous homomorphism
\[
 \rho:N\longrightarrow A\rtimes C_p,
 \qquad A=\{(v_j)\in\Z_p^p:\textstyle\sum_jv_j=0\},
\]
where the head is the chosen cyclic character and the action is
cyclic permutation. Every element with nontrivial head has order
$p$ in this quotient, since its $p$th power has translation
$\sum_{j=0}^{p-1}q^jv=0$.

Choose one such image element and its cyclic subgroup $C$; put
$J=\rho^{-1}(C)$ and $A_0=\ker\rho$. The kernel $A_0$ is a
finite-local annihilator. Indeed, choose the finite number field
from constants already fixed by $N$, the cyclic generator $\theta$
and the finitely many $b_j$. Fixing that field kills precisely the
head; the remaining coordinates are the finitely many Kummer
characters of the $b_j$. Their rational and integral kernels agree
because $\Z_p$ is torsion-free. Thus $A_0=N_W$ for their span $W$
over that finite local model. It is normal of index $p$ in $J$.

Theorem~\ref{thm-recon-finiteovergroup} gives reconstruction and all stated
group properties for almost every pair in $J^2$. The event that its
two heads generate $C_p$ has measure $1-p^{-2}>0$. On this event
the image of $H$ is exactly $C$, the orbit of $b$ has size $p$,
and its stabilizer is $\ker(\rho|_H)$. Therefore $E=K(b)$ is cyclic
of degree $p$, its absolute group fixes every selected $p$-power
root of $b$, and $b\notin K$. This proves all assertions, including
$p=2$. It is a failure of a sufficient arithmetic hypothesis at
$K$, not a failure of reconstruction.
\end{proof}

\begin{theorem}[Failure of stability after every finite extension]

For\label{thm-recon-persistentkernel} every prime $p$ there is one pair in $N^2$ generating a rank-two
free factor $H$ of the original $P$, slim and with trivial core in
every open ambient local group, with the following property. For
$K=\overline\ReconQ^H$ and every finite $K'/K$, there is a cyclic
extension $E/K'$ of degree $p$ and $b\in E^\times\setminus K'^\times$
such that every $p$-power root of $b$ belongs to $E$.
Thus no finite extension of $K$ has a single actual rational
$p$-Kummer kernel over all its finite extensions.
No failure of pinned reconstruction is asserted. \end{theorem} \sourcecredit{The inputs are \citet[proof of Lemma~8.3.9, p.~125]{ReconBC}.} \begin{proof} We\phantomsection\label{thm-recon-persistentkernel:proof} construct a single procyclic quotient of the pair that remains
infinite after every open subgroup.
Let $M_0=\Q_p(\mu_p)$ for odd $p$, and $M_0=\Q_2$ for $p=2$.
This is a tame extension, so its wild inertia is the original $P$.
Put $D_0=G_{M_0}$, let
\[
 \pi:D_0\longrightarrow Q=D_0(p)
\]
be its maximal pro-$p$ quotient, and set $R=\ker\pi$,
$J_0=R\cap P$, and $\mathcal F=\overline\ReconQ^R$.
The base fixed by $D_0$ is henselian with completion $M_0$;
all references to its finite local extensions use the chosen
local/global decomposition-group identification.
The $p$-power cyclotomic tower is pro-$p$ over this base, including
when $p=2$. Hence $J_0\subset N$ and $\mu_{p^\infty}\subset\mathcal F$.

The field $\mathcal F$ contains every $p$-power root of each of its
nonzero elements. To see this, take an element in a finite Galois
$p$-subextension, enlarge it to contain the required roots of unity,
and adjoin $p^n$th roots of all conjugates of the element.
Kummer theory makes the extension over that finite field an abelian
$p$-extension. Its splitting field over the original base is Galois
with a group that is an extension of two finite $p$-groups. It is
therefore still inside the maximal pro-$p$ field $\mathcal F$.

We next prove that $J_0$ has infinite-dimensional image in the
Frattini quotient of the original $P$. The quotient $R/J_0$ is
pro-prime-to-$p$. Indeed $R$ kills the unramified $\Z_p$ quotient
of $D_0$, and the kernel of
\[
 D_0/P\longrightarrow\Z_p
\]
is an extension of tame inertia, which is pro-prime-to-$p$, by
$\prod_{\ell\ne p}\Z_\ell$. Every finite quotient of this kernel
has order prime to $p$, and the same holds for $R/J_0$.

Fix a prime $\ell\ne p$ and let $M_n/M_0$ be unramified of degree
$\ell^n$, with $D_n=G_{M_n}$. These groups all contain $P$ and
$\pi(D_n)=Q$, since the index of their image is a $p$-power
dividing $\ell^n$. A character $D_n\to\ReconFp$ vanishing on $J_0$
vanishes on $R\cap D_n$: its restriction factors through a subgroup
of the pro-prime-to-$p$ group $R/J_0$. It therefore factors through
$Q$. If the image of $J_0$ in $P/\Phi(P)$ had finite dimension $v$,
restriction would give
\[
 \dim H^1(D_n,\ReconFp)\le \dim H^1(Q,\ReconFp)+v.
\]
The right side is fixed, because
$H^1(Q,\ReconFp)=H^1(D_0,\ReconFp)$. The local dimension formula used in
Proposition~\ref{prop-recon-nonstablekernel}, however, gives
\[
 \dim H^1(D_n,\ReconFp)=[M_0:\Q_p]\ell^n+2,
\]
a contradiction. This includes $p=2$; one may then choose $\ell=3$.
There is no infinite-intersection argument in this step.

The rational Kummer class of $p$ is nonzero on $N$ by
Lemma~\ref{lem-recon-localkummer}. Choose $g_0\in N$ on which it is nonzero.
The cocycle and cyclotomic character factor through $Q$, since
$\mathcal F$ contains all the required roots of $p$ and roots of
unity. Thus $\gamma=\pi(g_0)$ has infinite order: on its powers
the Kummer character takes nonzero integer multiples of its value,
since its cyclotomic character is one. Consequently
$C=\overline{\langle\gamma\rangle}\simeq\Z_p$.

Choose $j_0,j_1\in J_0$ so that the Frattini images of
$g=g_0j_0$ and $h=j_1$ in $P/\Phi(P)$ are independent. This is
possible by the infinite-dimensional image just proved.
The group $H=\overline{\langle g,h\rangle}$ is a rank-two free
factor of original $P$ by Proposition~\ref{prop-recon-wildfreefactor},
while $\pi(H)=C$. The pair is now fixed once and for all.

We use the following elementary fact. Suppose a group $C\simeq\Z_p$ acts continuously and faithfully on a characteristic-zero
field $\mathcal F$, fixes $\mu_{p^\infty}$, and $\mathcal F$ contains
all $p$-power radicals. For an open $C'\subset C$, set
$C''=pC'$, $L_0=\mathcal F^{C'}$ and $L=\mathcal F^{C''}$.
The extension $L/L_0$ is cyclic of degree $p$. A topological
generator $\sigma$ of $C'$ has a nontrivial eigenvector
$\theta\in L$ with $\sigma(\theta)=\zeta\theta$,
$1\ne\zeta\in\mu_p$; diagonalizability follows from
characteristic zero and $\mu_p\subset L_0$.
Put
\[
 u=1+\theta,\qquad b=\frac{\sigma(u)}u
                  =\frac{1+\zeta\theta}{1+\theta}.
\]
Both numerator and denominator are nonzero. If $b$ belonged to
$L_0$, comparison of the independent coefficients of $1,\theta$
would give $b=1=\zeta$, a contradiction.
Choose compatible roots $u_{n+1}^p=u_n$, $u_0=u$, in $\mathcal F$
and put $b_n=\sigma(u_n)/u_n$. For $\tau\in C''$, since it fixes
$u$, write $\tau(u_n)=\epsilon u_n$ with
$\epsilon\in\mu_{p^n}$. Commutativity and fixed roots of unity give
\[
 \tau(b_n)=\frac{\sigma(\tau u_n)}{\tau u_n}
          =\frac{\sigma(\epsilon)\sigma(u_n)}{\epsilon u_n}=b_n.
\]
Thus every $b_n$ lies in $L$, and $b_{n+1}^p=b_n$. Every other
$p^n$th root differs by a root of unity in $L_0$, so it also lies
in $L$. For $p=2$ this uses $\zeta=-1$ and is unchanged.

Here $C$ is an infinite procyclic subgroup of a pro-$p$ group, hence is isomorphic to $\Z_p$. Apply this fact to the faithful subgroup $C\subset
\operatorname{Gal}(\mathcal F/\overline\ReconQ^{D_0})=Q$.
For an arbitrary finite $K'/K$, its absolute group $H'$ is open
in $H$, so $C'=\pi(H')$ is open and infinite in $C$. Put
\[
 H''=H'\cap\pi^{-1}(pC'),\qquad E=\overline\ReconQ^{H''}.
\]
Then $E/K'$ is cyclic of degree $p$, and the exact fixed-field
identities give
\[
 K'\cap\mathcal F=\mathcal F^{C'}=L_0,
 \qquad L=\mathcal F^{pC'}\subset E.
\]
The element $b\in L\setminus L_0$ just constructed therefore
lies outside $K'$, while every $p$-power root belongs to $E$.
Its compatible roots make even its integral Kummer class zero.
The group $H$ has the required slimness and ambient core properties
by the same free-factor argument as before.

Finally, if a subgroup of $K'^\times$ were the actual rational
Kummer kernel over all finite extensions of $K'$, it would contain
this $b$ because its class vanishes over $E$. This contradicts
$b\notin K'$. The argument applies to every open $H'$, with no
normality assumption and without changing the original pair.
\end{proof}

Unramified extensions of growing degree produce increasing spaces of
nontrivial isotypic Kummer characters. Lifts chosen in \(R\) of the unramified cyclic group have commutators with wild
inertia in \(J_0\), so its nontrivial isotypic characters force an
unbounded image in the Frattini quotient. The dimension calculation uses the
local unit and logarithm description in Brinon--Conrad
\cite[proof of Lemma~8.3.9, p.~125]{ReconBC}.

\begin{proof}[An isotypic proof of the Frattini-image assertion]

Retain\phantomsection\label{thm-recon-persistentkernel:proof:isotypic} $M_0,D_0,Q,R,J_0$ from the proof and put
$d=[M_0:\Q_p]$.  For arbitrarily large $n$ prime to $p$, let
$L_n/M_0$ be unramified cyclic of degree $n$, with group
$\Gamma_n$.  Since $\mu_p\subset M_0$, local Kummer theory gives
\[
 \dim_{\ReconFp}H^1(G_{L_n},\ReconFp)=nd+2,\qquad
 \dim_{\ReconFp}H^1(D_0,\ReconFp)=d+2.
\]
For completeness, these dimensions follow from one valuation
generator, a finite cyclic $p$-power root-of-unity factor
containing $\mu_p$, and a free $\Z_p$-unit factor of rank
$[L_n:\Q_p]$; the open logarithm supplies the last factor
\cite[proof of Lemma~8.3.9, p.~125]{ReconBC}.

Finite-group averaging identifies the $\Gamma_n$-invariants
of the first space with the second.  Its nontrivial isotypic
summand has dimension $(n-1)d$.  Restriction to $P$ is
injective on this summand: the kernel consists of the
one-dimensional unramified character of $G_{L_n}/P$, on
which $\Gamma_n$ acts trivially.

The image of $R$ in $\Gamma_n$ is all of $\Gamma_n$; the
remaining quotient would be both pro-$p$ and of
prime-to-$p$ order.  Choose $\tau\in R$ lifting a generator.
Since $[\tau,P]\subset R\cap P=J_0$, any character of $P$
vanishing on $J_0$ is $\tau$-invariant.  The nontrivial
isotypic summand has no invariant vector, so its restriction
to $J_0$ is injective.  The dimensions $(n-1)d$ are unbounded.
Thus the image of $J_0$ in $P/\Phi(P)$ is infinite-dimensional,
as required.  The calculation includes $p=2$.
\end{proof}

\section{Rational residues before an algebraic extension}

The two arithmetic hypotheses in the completion argument can be
imposed over different fields. Scalar rationality is used before
the extension, while the stable kernel is used to identify actual
norm values after the extension.

\begin{theorem}
Let\label{thm-recon-mixedbase} $K\subset\overline\ReconQ$ be henselian for the chosen $p$-adic
valuation, and let $L/K$ be algebraic. Suppose
$\mathcal D\subset L^\times$ satisfies
\[
 \ker\kappa_E=\mathcal D\qquad\text{for every finite }E/L.
\]
Suppose $a\in K^\times$ has $\kappa_L(a)\ne0$ and, for every
finite $K'/K$,
\[
 \kappa_{K'}(b)=\alpha\kappa_{K'}(a)
 \ \Longrightarrow\ \alpha\in\ReconQ
 \qquad(b\in K'^\times,\ \alpha\in\Q_p).
\]
Then every finite extension of every subfield of $K$ satisfies
$\ReconR$. No scalar condition for arbitrary elements of $L$, or
reconstruction assertion for $L$, is required. \end{theorem} \sourcecredit{The inputs are \citet[Theorem 4.18(5)]{ReconCHW}.} \begin{proof} Fix\phantomsection\label{thm-recon-mixedbase:proof}\label{thm-recon-mixedintro:proof} a finite $K'/K$ and a pinned morphism from a regular connected
affine pointed $K'$-scheme $X$ to $\ReconGm$. We verify the actual
point-function criterion of \cite[Theorem 4.18(5)]{ReconCHW}.
Write $f$ for its geometric-point function. Every individual
translated target coordinate, finite projection, boundary
component, transverse curve and finite cover in the residue
argument has finitely many algebraic coefficients. It is defined
over a finite extension of $K$. The original pinned morphism
base-changes to each such field.

Isolate a residue by the curve-and-trace construction of
Lemma~\ref{lem-recon-rationalresidues}. Its traced class on a punctured
parameter line is $\beta+\rho\kappa(T)$. Choose good parameters
$t_0,t_0a^m$ with $m\ne0$. The anchor remains nonzero over every
finite extension of $K$: otherwise restriction to its compositum
with $L$ would contradict $\kappa_L(a)\ne0$ and rational
restriction--corestriction. In particular the powers of $a$ are
distinct, so they avoid the finitely many forbidden parameters.
The ratio $b$ of the two actual norm values satisfies
\[
 \kappa(b)=m\rho\kappa(a).
\]
The scalar hypothesis at this finite original ground field makes
$\rho$ rational. Transverse curves give the same conclusion for
each boundary residue in higher dimension. This proves rational
residues for every translated class and projection attached to
the given morphism.

Put $L'=LK'$ and base-change that morphism to $L'$. This uses
constant étale slices and the finite-presentation limit argument
in Lemma~\ref{lem-recon-algebraicdescent}; it does not descend an arbitrary
topos morphism from $L'$. Rational geometric residues are preserved
by this base change. On a principal open of an affine parameter
space the coordinate ring is a localized polynomial UFD, so its
Picard group is zero. Clear the rational residues of each traced
class. The remaining class is arithmetic, and evaluation at one
actual basepoint identifies it with the Kummer class of the
actual norm there. Thus, for a generically finite projection
$g:X\to\mathbf A^r$ of degree $d$, its actual norm polynomial
\[
 P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x))
\]
satisfies, for every good algebraic $c$, exact identities
\[
 P_t(c)^{N_c}/R_c(t)\in\mathcal D,\qquad
 R_c\in\overline\ReconQ(T)^\times,\quad N_c>0.                 \tag{\thesection.1}\label{eq-recon-legacy-23-1}
\]
The initial quotient is one. All data and actual basepoint values
lie in a finite extension of $L$, where the same kernel hypothesis
applies. No arithmetic class is discarded merely because its
geometric residues vanish.

We now apply the completion-sensitive steps of
Theorem~\ref{thm-recon-nogermcriterion}, giving their precise interfaces.
The field $L'$ is henselian. Its completion $C$ has
$C\cap\overline\ReconQ=L'$. A finite Galois extension $E/L'$ retains
its degree and Galois group in $CE/C$, and
$CE\cap\overline\ReconQ=E$, by the monic-factor and isometry arguments
in that theorem. Stability forces all roots of unity and every
radical of an element of $\mathcal D$ into $\mathcal D$.
The anchor remains nonzero over $L'$ and its finite extensions;
its cyclic Kummer extensions therefore supply a comparison
extension of degree at least three.

For a finite grid of algebraic constants in that extension,
\eqref{eq-recon-legacy-23-1} gives scalar-coordinate algebraic equations for the
coefficients of $P_t$. Interpolation makes their vertical
Jacobian injective. The implicit-function argument and continuity
on one finite point field identify the actual norm values with
the resulting analytic coefficient functions. Splitting into
Galois-conjugate coordinate blocks and differentiating kills the
off-diagonal derivatives, so the coefficients are algebraic in
the original coordinates over $\overline\ReconQ(T)$.
For each additional algebraic $c$, enlarge the finite point
field and compare on dense products of algebraic points. The
error in \eqref{eq-recon-legacy-23-1} is analytic with values in the proper closed
subfield $C$; its differential is linear over the larger field
and $C$-valued, hence zero. Initial normalization makes it one.
The monic specialization-power lemma now gives a rational norm
polynomial over $\overline\ReconQ(T)$.

At each actual good fiber, compare this polynomial with its
actual norm at every algebraic $c$. Near infinity their monic
ratio is analytic, initially one, and takes values in
$\mathcal D\subset C$ on a dense set. The same derivative
argument makes it identically one. All actual norm polynomials
are therefore recovered, with multiplicities. The second
projection argument bounds the graph degree by one; continuity
on transverse henselian curves removes poles and recovers every
remaining point value. These steps are precisely the latter
steps of Theorem~\ref{thm-recon-nogermcriterion}. They use the stable
kernel and the surviving anchor, but no further scalar
rationality over $L'$.

We have obtained a regular unit over $L'$ with the original
geometric-point function. That function is $G_{K'}$-equivariant.
All conjugates of the unit therefore agree on geometric points
of the reduced source and are equal. Its finitely many
coefficients descend to $K'$. The point-function criterion gives
$\ReconR(K')$. This holds for every finite $K'/K$; algebraic descent
and composita give the subfield assertion.
\end{proof}

\section{Reconstruction despite persistent kernel growth}

Keep the notation $M_0,D_0,Q,\pi,R,J_0,\mathcal F$ from
Theorem~\ref{thm-recon-persistentkernel}. In particular
$J_0=R\cap P\subset N$ and $\mathcal F=\overline\ReconQ^R$ is
$p$-radically closed. Set
\[
 \mathcal D=\{b\in\overline\ReconQ^\times:
                  b^n\in\mathcal F\text{ for some }n>0\}.
\]

\begin{lemma}
Let\label{lem-recon-maxpropkernel} $M/M_0$ be a finite Galois local extension and put
$M_1=M\cap M_0(p)$, where $M_0(p)$ is the maximal pro-$p$
extension inside the local algebraic closure. Then
\[
 \ker\!\left(H^1(G_M,\Q_p(1))\longrightarrow
       \ReconHom(J_0\cap G_M,\Q_p(1))\right)
   =\operatorname{res}_{M/M_1}H^1(G_{M_1},\Q_p(1)).       \tag{\thesection.1}\label{eq-recon-legacy-24-1}
\]
For a globally algebraic $b$, the corresponding restricted
Kummer character is zero exactly when $b\in\mathcal D$.
The group $J_0$ fixes $\mathcal D$ and all its radicals.
\end{lemma}
\begin{proof}
The\phantomsection\label{lem-recon-maxpropkernel:proof} field $M_1/M_0$ is finite Galois of $p$-power degree.
Every finite Galois $p$-extension of $M_1$ has a $p$-power
normal closure over $M_0$, so $\pi(G_M)$ is the maximal
pro-$p$ quotient of $G_{M_1}$. The quotient $R/J_0$ is
pro-prime-to-$p$, as proved in Theorem~\ref{thm-recon-persistentkernel},
and $R$ fixes $\Q_p(1)$. A cocycle vanishing on $J_0\cap G_M$
therefore vanishes on $R\cap G_M$: its restriction factors as a
homomorphism through a pro-prime-to-$p$ group. Inflation--restriction
reduces it to the indicated maximal pro-$p$ quotient.
Every rational local Kummer cocycle over $M_1$ factors through
that quotient. Indeed, after multiplication by a power of $p$,
its affine representation lies in the compact pro-$p$ group
$\Z_p(1)\rtimes\chi_p(G_{M_1})$. This proves \eqref{eq-recon-legacy-24-1}, including
$p=2$.

Finite-local Kummer theory identifies the right side with
arbitrary valuation coordinate and logarithm in $M_1$.
If a globally algebraic $b\in M$ has its class there, each
conjugate ratio over $M_1$ has valuation and logarithm zero,
hence is a root of unity. A common exponent gives
$b^n\in M_1\cap\overline\ReconQ\subset\mathcal F$.
Here $M_1$ is a complete local field; only its globally
algebraic part is being included in $\mathcal F$.
Conversely, if $b^n\in\mathcal F$, absorb the $p$-part of $n$
using $p$-radical closedness. The remaining radical has order
prime to $p$. The pro-$p$ group $J_0$ fixes all roots of unity,
so its action on that radical is trivial. It fixes every
further radical by the same argument. This proves the assertions.
\end{proof}

\begin{lemma}[Detection on a normal closure]
Fix\label{lem-recon-normalclosuredetection} $g_0\in N$ normalizing $J_0$, and let $\eta$ be a nonzero
algebraic Kummer character on $J_1=J_0\cap G_M$, for a finite
Galois local model $M/M_0$. Choose independently Haar elements
$j,h\in J_0$ and put $g=g_0j$. Almost surely $\eta$ does not
vanish on an open subgroup of the intersection of $J_1$ with
the closed normal subgroup generated by $h$ in
$\overline{\langle g,h\rangle}$.
\end{lemma}
\begin{proof}
Condition\phantomsection\label{lem-recon-normalclosuredetection:proof} on the finitely many heads of $g,h$ modulo $G_M$,
and let $\Delta$ be the finite group they generate. Use only
the $\Delta$-orbit of the algebraic element defining $\eta$.
Choosing compatible roots of these finitely many elements
gives their simultaneous affine Kummer representation, with
finite permutation head. The translation image of $J_1$
spans a nonzero $\Q_p$-space $V$, of dimension $r$.
It is a full compact lattice in $V$. Both heads preserve $V$.
Conditional on the heads, the two translation variables are
independent translates of full Haar lattices in $V$.

If $\eta$ vanishes on an open subgroup of the stated normal
closure, all its $\Delta$-conjugates vanish on a common open
subgroup: conjugate by words in $g,h$ and intersect the finitely
many resulting subgroups. The affine image $S$ of that normal
closure is consequently finite. A finite affine group injects
into its linear head, because a vector group has no torsion.
Its head is the fixed subgroup $F$ normally generated by the
head of $h$ in $\Delta$.

Modulo $V$, the two generators and all their words are fixed
by the conditioning. If no finite lift $S$ with these data
exists, the event is empty. Otherwise choose one lift $S_0$.
The translation cocycles of any other lift and $S_0$ differ
by a $V$-valued cocycle of the finite group $F$. Averaging
over $F$ makes it a coboundary. Thus all lifts are conjugate
by translations in $V$, with parameter space $V/V^F$.
Write $s=\dim V^F$. For each such parameter, the translation
of $h\in S$ is fixed. The condition that $g$ normalize $S$
allows its translation to vary by at most $V^F$.
The exceptional pairs therefore lie in an affine-linear
image of dimension at most
\[
 (r-s)+s=r<2r.
\]
It has Haar measure zero in the two translation variables.
This also covers $F=1$, when the image of $h$ is the identity.
A finite union over heads proves the assertion.
Only the orbit of the two sampled heads was used: the normal
closure need not be normal in the ambient local group.
\end{proof}

\begin{theorem}
Fix\label{thm-recon-persistentreconstruction} $g_0\in N$ with $\kappa_p(g_0)\ne0$. For Haar-almost every
$(j,h)\in J_0^2$, put
\[
 g=g_0j,\qquad H=\overline{\langle g,h\rangle},\qquad
 K=\overline\ReconQ^H.
\]
Then $H$ is a rank-two free factor of the original $P$, is slim,
and has trivial core after intersection with every open ambient
local group. Every finite extension of every subfield of $K$
satisfies $\ReconR$. Nevertheless, for every finite $K'/K$, there
is a cyclic degree-$p$ extension $E/K'$ containing
$b\notin K'$ and all its $p$-power radicals. Thus no finite
extension of $K$ has a stable actual rational Kummer kernel. \end{theorem} \sourcecredit{The inputs are \citet[\S1.1, Theorem~1, pp.~15-01--15-02]{ReconLangSerre}.} \begin{proof} The\phantomsection\label{thm-recon-persistentreconstruction:proof} image of $J_0$ in $P/\Phi(P)$ is infinite-dimensional by
Theorem~\ref{thm-recon-persistentkernel}. Two independent Haar images,
one shifted by $g_0$, are independent almost surely.
Proposition~\ref{prop-recon-wildfreefactor} gives the original-$P$
free factor, slimness and every ambient-core assertion.
Also $\pi(g)=\pi(g_0)=\gamma$ generates an infinite
procyclic group $C$, whereas $\pi(h)=1$.
As $H$ is free on $g,h$, its quotient by the closed normal
closure of $h$ is free procyclic on $g$ and maps isomorphically
to $C$. Therefore that normal closure is
\[
 H_0=H\cap R=H\cap J_0,\qquad
 L=K\mathcal F=\overline\ReconQ^{H_0}.
\]

For each algebraic $b\notin\mathcal D$,
Lemma~\ref{lem-recon-maxpropkernel} supplies a nonzero character
on $J_0\cap G_M$. Lemma~\ref{lem-recon-normalclosuredetection}
makes it nonzero on $H_0$ even after restriction to any
open subgroup of its domain, almost surely. Intersect these
full-measure sets over the countably many algebraic $b$ and
finite models. A zero class over a finite extension of $L$
would vanish on such an open subgroup and is therefore
excluded. Conversely $J_0$ fixes every radical of each
element of $\mathcal D$. Hence
\[
 \ker\kappa_E=\mathcal D\qquad\text{for every finite }E/L. \tag{\thesection.2}\label{eq-recon-legacy-24-2}
\]
This stability is over the infinite compositum $L$, not over
a finite extension of $K$.

Choose a prime $\ell\ge5$ different from $p$ and an unramified
extension $U/\Q_p$ of degree $\ell$, with generator $\tau$.
Choose an algebraic $\theta\in U$ not fixed by $\tau$ and
take $m$ large. Put
\[
 a=\frac{1+p^m\theta}{1+p^m\tau(\theta)}.
\]
The original $P$ fixes $a$, so $a\in K$ for every pair.
Its nonzero logarithm $z$ has trace zero and minimal
$\ReconQ[\tau]$-polynomial $\Phi_\ell$. Thus
$(\tau^i-1)z$, $i=1,2,3$, are linearly independent over $\ReconQ$.
Every finite $M_1/M_0$ in the maximal pro-$p$ extension
has residue degree a power of $p$. Consequently $U$ is
disjoint from it. Lemma~\ref{lem-recon-maxpropkernel} and the
three-logarithm argument of Lemma~\ref{lem-recon-unramifiedanchor}
give the exact scalar implication on $J_0$:
\[
 \kappa_b|_{J_0\cap G_M}
   =\alpha\kappa_a|_{J_0\cap G_M}\quad\Longrightarrow\quad
 \alpha\in\ReconQ.                                          \tag{\thesection.3}\label{eq-recon-legacy-24-3}
\]
Indeed the logarithmic difference is in $M_1$; subtract
three conjugates fixing $M_1$ and apply Lang's theorem.
A common integer first kills the residue roots of unity,
and then a sufficiently large $p$-power puts all logarithms
in their exponential disks. The character of $a$ on $J_0$
is nonzero, because its logarithm is not in $M_1$.

Fix algebraic $b$ and condition on $g,h$ fixing it.
Their Kummer evaluations vary in independent full lattice
cosets on the common open subgroup of $J_0$. If the two
restricted classes of $a,b$ are independent, their
evaluation determinant is a nonzero polynomial and
vanishes only on a Haar-null set. Thus a relation
$\kappa_K(b)=\alpha\kappa_K(a)$ forces local dependence
almost surely. Let $\beta$ be its local scalar. The
difference vanishes on $J_0\cap G_b$, since vanishing on
an open subgroup of a rational homomorphism forces
vanishing everywhere. Almost surely
$\kappa_a(h)\ne0$; evaluation on $h$ gives $\beta=\alpha$.
Equation \eqref{eq-recon-legacy-24-3} makes this scalar rational. A countable
union over $b$ suffices; no enumeration of $\Q_p$ is used.

For every finite $K'/K$, norm and corestriction give
\[
 \kappa_K(\operatorname{Norm}_{K'/K}b)
       =[K':K]\alpha\kappa_K(a),
\]
so the same scalar condition holds over all finite
extensions. Moreover $h\in H_0$ and $\kappa_a(h)\ne0$,
so $\kappa_L(a)\ne0$. Theorem~\ref{thm-recon-mixedbase}
applied to \eqref{eq-recon-legacy-24-2} now proves all reconstruction assertions.

Finally the persistent radical-ratio construction in
Theorem~\ref{thm-recon-persistentkernel} applies to this same
fixed pair: its faithful procyclic image is $C$.
For every open $H'\subset H$, the next index-$p$ subgroup
of its image supplies the stated cyclic extension and
infinitely divisible element outside the ground field.
This proves the simultaneous kernel-instability assertion.
\end{proof}

We construct a scalar-testing unit using distinct prime valuations,
then combine the finite-head calculation with normal-closure detection.
The mixed-base criterion and the radical-ratio construction give the two
asserted conclusions for the same pair.

\begin{proof}[Second proof using an orbit-prime anchor]

Theorem\phantomsection\label{thm-recon-persistentreconstruction:proof:orbitprime}~\ref{thm-recon-persistentkernel} supplies the infinite
Frattini image of $J_0$, its radical field $\mathcal F$, and
the infinite procyclic image of $g_0$.  Therefore almost every
pair $(g_0j,h)$ is a rank-two free factor of the original $P$,
with the stated slimness and ambient-core conclusions.  For
such a pair, freeness gives
\[
 \Lambda=H\cap R=H\cap J_0
   =\overline{\langle\!\langle h\rangle\!\rangle}_H,
 \qquad L=K\mathcal F=\overline\ReconQ^{\Lambda}.
\]
The quotient by the closed normal closure of $h$ is free
procyclic on $g_0j$ and maps isomorphically to its infinite
image, which proves this equality.

We construct the scalar anchor by a different argument.
Choose a prime $\ell\ge5$ with $\ell\ne p$, put
$m=p^\ell-1$, and take $E_0=\ReconQ(\zeta_m)$ with its
chosen unramified completion of degree $\ell$ over $\Q_p$.
The automorphism $\sigma(\zeta_m)=\zeta_m^p$ has order
$\ell$.  Choose a rational prime $r\equiv1\pmod m$ and
a prime $\mathfrak r$ of $E_0$ above it.  Existence of
such an $r$ follows from the elementary cyclotomic argument:
a prime divisor of $\Phi_m(t)$, with $t$ divisible by $m$
and the excluded primes, does not divide $m$ and has
multiplicative order $m$ for $t$ modulo that divisor.
Thus $r$ splits completely and the primes
$\sigma^i\mathfrak r$, $0\le i<\ell$, are distinct.

Chinese remaindering chooses $a\in E_0$ with valuation one
at $\mathfrak r$, valuation zero at the other primes of this
orbit, and $a\equiv1\pmod {p^s}$ for sufficiently large $s$.
It is a $p$-adic unit fixed by $P$.  The three logarithms
\[
 t_i=\log_p\frac{\sigma^i(a)}a,\qquad i=1,2,3,
\]
are linearly independent over $\ReconQ$.  Otherwise a
nontrivial integer product of the three ratios would have
logarithm zero and so be a root of unity.  Its valuations
at the three distinct orbit primes force each integer
coefficient to vanish, a contradiction.

Let $M/M_0$ be finite Galois containing $a,b$ and put
$M_1=M\cap M_0(p)$.  The extension $M_1/M_0$ is a finite
Galois $p$-extension.  It is disjoint from the degree-$\ell$
unramified extension containing $a$.  Hence a lift
$\tau\in\operatorname{Gal}(M/M_1)$ acts on $a$ as $\sigma$.
If $\kappa_M(b)-\alpha\kappa_M(a)$ is restricted from
$M_1$, applying $\tau^i-1$ gives
\[
 \log_p\frac{\tau^i(b)}b=\alpha t_i\qquad(i=1,2,3).
\]
Choose a positive integer $n$ killing the root-of-unity
parts of these local units and putting both $nt_i$ and
$\alpha nt_i$ in their exponential convergence discs.
On the rank-three $\Z$-lattice generated by the $nt_i$,
both $\exp(x)$ and $\exp(\alpha x)$ take algebraic values.
Lang's theorem, in Serre's formulation
\cite[\S1.1, Theorem~1, pp.~15-01--15-02]{ReconLangSerre},
with two characters and lattice rank three, gives
$\alpha\in\ReconQ$; its strict inequality is $2>3/2$.

Lemma~\ref{lem-recon-maxpropkernel} now shows that a scalar
relation vanishing on $J_0\cap G_M$ has rational scalar.
The class of $a$ on $J_0$ is nonzero: otherwise its local
class would be restricted from $M_1$, forcing $t_1=0$.
For that calculation one may enlarge the local model to be
Galois over $\Q_p$.  The finite-head calculation in
proof~\ref{thm-recon-intermediateunramified:proof:finiteheads}, with
$A=J_0$ and the fixed $g_0$, gives the nonzero anchor and
scalar rationality over every finite extension of $K$.
The case $p=5$ is covered by choosing, for example,
$\ell=7$, rather than a degree-$p$ orbit.

For each algebraic $b\notin\mathcal D$,
Lemma~\ref{lem-recon-maxpropkernel} gives a nonzero actual
Kummer character on $J_0\cap G_M$.  The normal-closure
detection lemma makes it nonzero on $\Lambda\cap G_M$
and every open subgroup there, almost surely.  A countable
intersection therefore gives
$\ker\kappa_E=\mathcal D$ over every finite $E/L$;
the reverse inclusion uses the fact that $J_0$ fixes all
radicals of $\mathcal D$.  The same detection applied to
$a$ gives $\kappa_L(a)\ne0$.

The field $K$ is henselian because $H\subset D$.
Theorem~\ref{thm-recon-mixedbase} applies to $K\subset L$,
with stable kernel over $L$ and scalar rationality already
proved over every finite extension of $K$.  It gives all
reconstruction and subfield assertions.  Finally the
deterministic radical-ratio construction in
Theorem~\ref{thm-recon-persistentkernel} applies to the
same pair, and to every open subgroup of $H$, supplying
the cyclic degree-$p$ extension and the element outside
its ground field with all $p$-power radicals inside it.
This proves every conclusion simultaneously.
\end{proof}

\section{Field faithfulness and further cases}
For a specified pair in \(G_\ReconQ^2\), Kummer-faithfulness
and the scalar test of Theorem~\ref{thm-recon-oneclass}
suffice under the hypotheses there. The almost-everywhere
argument gives no general decision for a pair chosen in advance. For one generator, Corollary~\ref{cor-recon-one-generator-negative} settles reconstruction negatively over every finite extension almost surely, by the central obstruction. For a specified wild pair the local problem is to obtain enough control of rational residues and their norm values. Persistent growth shows exactly why passing to an unspecified finite extension need not give a stable kernel.

Grothendieck stated faithfulness over $\ReconQ$ and proposed it over an arbitrary ground field. His comparison square requires the identity on the identified algebraic closures of the constants \cite[cote~149, scan~22 (archive sheet~21)]{GrothCote149}. He also proposed using prime-to-$p$ fundamental groups in characteristic $p$ \cite[cote~149, scan~36 (archive sheet~35)]{GrothCote149}. A single elementary abelian geometric quotient suffices for marked field faithfulness, including at the characteristic prime. For regular function fields over a sub-$p$-adic field, Corry and Pop prove the open Hom bijection with a pro-$p$ geometric kernel \cite[Theorem~1 and \S2]{ReconCorryPop}. When $\ell=p=\operatorname{char} k$, the field assertion also follows from Achinger--Stix \cite[Theorem~A(2)]{ReconAchingerStix}. Over $\bar k$ one spreads the two images of a transcendental element to maps from a common normal affine model to $\mathbf A^1$. Restriction of $H^1_{\ReconEt}(-,\mathbf F_p)$ to its function field is injective by normality. Their theorem gives equality up to powers of Frobenius, and agreement on $\bar k$ forces the two powers to coincide.

Write $\Pi_F$ for the profinite Galois groupoid of $F$. For a field $F/k$, write $\Pi_{F/k}^{[\ell]}$ for its quotient over $\Pi_k$ obtained at any geometric point by replacing $N_F=\ker(G_F\to G_k)$ by $N_F/\overline{[N_F,N_F]N_F^\ell}$, its maximal elementary abelian $\ell$-quotient. The killed subgroup is characteristic in $N_F$; the structural map and its arithmetic image are retained.

The Artin--Schreier faithfulness method also carries the earlier credit to
Tamagawa recorded by Achinger--Stix in \cite[Remark~1.1]{ReconAchingerStix}.
The marked constants in the relative comparison are retained throughout.

\begin{theorem}[Grothendieck's field faithfulness assertion]
Let\label{thm-recon-fieldfaithful} $k$ be any field, $L/k$ a finitely generated field extension, $K/k$ a field extension, and $\ell$ any prime. If two $k$-embeddings $f,g:K\to L$ induce isomorphic maps $\Pi_{L/k}^{[\ell]}\to\Pi_{K/k}^{[\ell]}$ over $\Pi_k$, then $f=g$. In particular the assertion holds for the full relative profinite groupoids.
\end{theorem}
\sourcecredit{For the full marked comparison see \citet{IIIBRelNotes}.
The proof with one elementary abelian quotient is that of
\citet[Theorem~25.1]{AIReconstruction20261203,IIIBReconTwo}.}

\begin{proof}
The\phantomsection\label{thm-recon-fieldfaithful:proof} relative isomorphism respects objects pulled back from $k$. For a separable algebraic $x\in K$, the inclusion $k(x)\hookrightarrow K$ marks a section of $(\ReconSpec k(x))_K$. Naturality identifies its pullbacks under $f$ and $g$ as the same section over $L$, so $f(x)=g(x)$. In characteristic $p>0$, any algebraic element has a $p$-power separable over $k$, whose $p$-power root is unique. This covers algebraic source fields.

Suppose now that $x\in K$ is transcendental and that $a=f(x)$ and $b=g(x)$ differ. By restriction we may take the source field to be $k(x)$. Fix an algebraic closure $\bar k$ of $k$ inside an algebraic closure of $L$ and set $M=L\bar k$. Both $a$ and $b$ are nonconstant in the finitely generated field $M/\bar k$. In characteristic zero put $a_0=a$ and $e=1$. In characteristic $p>0$ write $a=a_0^e$, $e=p^r$, with $r$ maximal in $M$. To see it is bounded, extend $a$ to a transcendence basis and let $B=\bar k(a,t_2,\ldots,t_d)$. From $a=w^{p^j}$, the norm to $B$ and the order at $a=0$ give $p^j\mid[M:B]$. Over the perfect field $\bar k$, the kernel of the differential $M\to\Omega^1_{M/\bar k}$ is $M^p$ in characteristic $p$ and $\bar k$ in characteristic zero, as follows from a separating transcendence basis. In either case $da_0\ne0$.

On a smooth model of $M/\bar k$, choose a closed point $P$ where $a_0,b$ are regular, $da_0$ is nonzero and $a(P)\ne b(P)$. These are nonempty open conditions. A local component of the smooth fiber $a_0=a_0(P)$ through $P$ defines a prime divisor $D$ with $\operatorname{ord}_D(a_0-a_0(P))=1$. Put $c=a(P)$. Then $\operatorname{ord}_D(a-c)=e$ and $\operatorname{ord}_D(b-c)=0$.

Choose $q=1$ in characteristic zero, or a $p$-power in characteristic $p$, with $k'=k(c^q)$ finite separable over $k$. Slice the relative isomorphism at the finite étale constant object $\ReconSpec k'$. On the rational source this gives $k'(x)$; on the other side take the component $Lk'$ singled out by the chosen inclusion of $k'$. Both sliced embeddings fix $k'$. The geometric kernels are the same on these components: at compatible base points $G_{Lk'}=G_L\cap G_{k'}$ contains $N_L$, and likewise for $k(x)$. Thus the slice retains the same elementary abelian quotients. We may compare the resulting torsors over $Lk'$ and then extend scalars to $M$.

If $\ell$ is invertible in $k$, use $Y^\ell=x^q-c^q$ over $k'(x)$. Its group $\mu_\ell$ comes from $k'$, and the geometric kernel acts by translations in $\mu_\ell$. The torsor and its action therefore factor through the retained quotient. The relative isomorphism would identify its pullbacks equivariantly and make $(a^q-c^q)/(b^q-c^q)$ an $\ell$-th power in $M$. Its order at $D$ is $qe$, which is prime to $\ell$.

If $\ell=p=\operatorname{char}k$, use $Y^p-Y=1/(x^q-c^q)$. Its group is the constant translation group $\mathbf F_p$, so this torsor and its action also survive. Write $h=1/(a_0-a_0(P))$. The pullback parameter under $f$ is $h^{qe}$, congruent to $h$ modulo $\{z^p-z:z\in M\}$, since $qe$ is a $p$-power. The parameter under $g$ is regular at $D$. Their difference thus represents a class with a simple pole. A coboundary $z^p-z$ with a pole has pole order divisible by $p$. The two Artin--Schreier classes differ, again contradicting the relative isomorphism.
\end{proof}

The retention of some geometric information and the finite-generation hypothesis both matter. Over an algebraically closed $k$, forgetting the geometric kernel identifies $t\mapsto t$ and $t\mapsto t+1$ on $k(t)$. Taking $L=\overline{k(t)}$ instead makes these two embeddings indistinguishable even by the full groupoids: $\Pi_L$ is trivial and $\Pi_{k(t)}$ is connected.

\paragraph{What can be read from an absolute homomorphism?}
\phantomsection\label{par:recon-absolute}
In the square on scan~22 the comparison acts as the identity on the
chosen closures of the constants. This specifies, in particular, how
to compare the two copies of each group of roots of unity.
Suppose first that $K,L$ are finitely generated over $k$ and
$f,g:K\to L$ give isomorphic functors on the full groupoids over
$\Pi_k$. One sees the effect already with
$\mu_{\ell^n}$ for a single $\ell\ne\operatorname{char} k$
\cite[proof by norms]{IIIBRelNotes}. Kummer theory gives, for $x\ne0$,
\[
   \frac{f(x)}{g(x)}\in\bigcap_{n\ge1}(L^\times)^{\ell^n}.
\]
Every such ratio is algebraic over $k$. Indeed if $u$ in the
intersection were transcendental, extend it to a transcendence
basis of $L/k$ and take the norm to the rational function field
on that basis. At $u=0$ the order of the norm of $u$ is the
degree of the finite extension, and would be divisible by all
$\ell^n$. Now for transcendental $x$ put $c=f(x)/g(x)$ and
$d=f(x+1)/g(x+1)$. Then
$(c-d)g(x)=d-1$, forcing $c=d=1$. The argument with constant
objects in Theorem~\ref{thm-recon-fieldfaithful} deals with the
algebraic elements. The theorem itself needs only exponent $\ell$
and includes the characteristic prime.

There is a different way of dispensing with the ambiguity on
coefficients. In the cyclotomic case on scans~61--63 all roots of
unity are already in the ground field. Thus even conjugation by
an arbitrary element of the target absolute Galois group acts
trivially on the Kummer characters. Here is the resulting
faithfulness statement \cite[Statement D6]{IIIBKernel}.

\begin{proposition}[Absolute outer homomorphisms over cyclotomic constants]
\leavevmode\clubpenalty=10000\relax\label{prop:recon-absolute}\ignorespaces
Let $F$ be finite over $\mathbb Q(\mu_\infty)$ and $M,L$ finitely
generated extensions of $F$. Two $F$-embeddings $f,g:M\hookrightarrow L$
are equal if their induced continuous homomorphisms $G_L\to G_M$
are conjugate by an element of $G_M$.
\end{proposition}

\begin{proof}
For every $n\ge1$ the pullbacks agree on
$H^1(G_M,\mu_n)=\operatorname{Hom}_{\rm cont}(G_M,\mu_n)$.
Hence $f(x)/g(x)$ belongs to every $(L^\times)^n$ for $x\ne0$.
By the norm argument it lies in the relative algebraic closure
$F_1$ of $F$ in $L$, as do its division points in $L$.
This field is finite over $F$. Indeed the degree of any finite
subextension is unchanged on adjoining a transcendence basis
and so is bounded by the degree over the rational function field.
The multiplicative calculation in the proof of
Proposition~\ref{cl-prop:abpair} gives
$\bigcap_n(F_1^\times)^n=\mu_\infty$.

Embed the countable field $L$ in $\mathbb C$ and choose $i\in F$
mapping to the positive imaginary square root of $-1$.
For every $x$ the two images have the same absolute value,
including when $x=0$. Apply this also to $x+1$ and $x+i$.
Subtracting the squares of the original absolute values gives
equality of the real parts and of the imaginary parts, respectively.
Thus $f=g$, even on the algebraic part where there was no prescribed
comparison of the separable closures.
\end{proof}

The root-of-unity ambiguity really occurs for individual points
of $\mathbb G_m$ (Chapter~\ref{ch:kummer-finite-depth}). It is the
simultaneous comparison of the translates that eliminates it for
field embeddings.

\begin{remark}[Frobenius over the base topos]
The\label{rem-recon-relativefrobenius}\label{rem-recon-relativefrobenius:proof} identity and $t\mapsto t^p$ on $\ReconFp(t)$ are distinguished over the base topos. A relative isomorphism would persist on the slice for $k=\mathbf F_{p^2}$, where both maps fix $k$. For $\alpha\in k\setminus\ReconFp$ and a prime $s\ne p$, the finite étale field cover $y^s=t-\alpha$ pulls back to itself under the identity and to $y^s=(t-\alpha^{1/p})^p$ under the other map. The respective finite ramification places $t=\alpha$ and $t=\alpha^{1/p}$ differ: their orders $1$ and $p$ are prime to $s$. Thus these pullbacks are nonisomorphic over $k(t)$. On $\mathbf A^1$ the same slice distinguishes the inverse images of the closed point $\alpha$; Carlson--Stix's finite-presentation scheme result applies there \cite[Lemma~5.4]{ReconCS}. \end{remark} \sourcecredit{The inputs are \citet[Lemma~5.4]{ReconCS}.} \section{Henselian reconstruction from a conjugate orbit}

Theorem~\ref{thm-recon-mixedbase} was proved for algebraic subfields of $\overline\ReconQ$ using completions. An independent derivation uses the conjugates of one evaluation constant to recover a norm polynomial by algebraic differentiation. It applies to any nontrivially valued henselian field of characteristic zero. In this section $p$ denotes a fixed prime and $\kappa_E:E^\times\to H^1(G_E,\Q_p(1))$ is rational Kummer theory.

\begin{theorem}[Henselian reconstruction]
Let\label{thm-recon-orbitcriterion} $K$ be a characteristic-zero field with a nontrivial henselian valuation, let $\Omega$ be an algebraic closure of $K$, and let $K\subset L\subset\Omega$. Assume that $\mathcal D\subset L^\times$ is the kernel of $\kappa_E$ inside $\Omega^\times$ for every finite $E/L$. Suppose $a\in K^\times$ has $\kappa_L(a)\ne0$ and that for every finite $K'/K$,
\[
 b\in K'^\times,\quad \alpha\in\Q_p,\quad
 \kappa_{K'}(b)=\alpha\kappa_{K'}(a)\quad\Longrightarrow\quad \alpha\in\ReconQ.
\]
Then $\ReconR(k)$ holds for every finite extension $k$ of every subfield $k_0\subset K$ for which $K/k_0$ is algebraic. In particular it holds for every finite extension of $K$. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~4.18(4)]{ReconCHW}; \citet[Proposition~3.6]{ReconCHW}; \citet[Appendix~A]{ReconCHW}; \citet[Theorem~6.5, Corollary~6.13]{ReconJTWY}; \citet[Proposition~2.22, Proposition~3.6 and Theorem~4.18(4)]{ReconCHW}; \citet[Theorem~6.5 and Corollary~6.13, pp.~4054--4055]{ReconJTWY}; \citet[Tags~0FD5 and~0FD6]{C5StacksLocalGraph}; \citet[Theorem~A.8 and Corollary~A.9]{ReconCHW}; \citet[Theorem~9.1(6), pp.~215--218]{M149KuhlmannHensel}; \citet[Lemma~59.28.1 and the following
cohomology sequence]{M149StacksKummer}; \citet[Tag~01WN]{C5StacksLocalGraph}; \citet[Tag~0FD6]{C5StacksLocalGraph}; \citet[Tag~0AB1]{C5StacksLocalGraph}.} \begin{proof} Embed\phantomsection\label{thm-recon-orbitcriterion:proof} $k$ in $\Omega$, which is also an algebraic closure of $k$. Stability places every root of unity in $\mathcal D$: apply the kernel equality in a finite extension containing the root. The anchor therefore gives a nonzero continuous homomorphism $G_L\to\Q_p(1)$, nonzero on every open subgroup. Its compact infinite image on any such subgroup is a scaled copy of $\Z_p$. Consequently every finite $E/L$ has cyclic extensions in $\Omega$ of arbitrarily large degree.

By Carlson--Haine--Wolf \cite[Theorem~4.18(4)]{ReconCHW}, it suffices to realize the point function $f:X(\Omega)\to\Omega$ of a pinned relative morphism to the affine line, with $X$ smooth, connected, affine and pointed over $k$. Its geometric components are disjoint, and the component containing the rational point is Galois-invariant, so $X$ is geometrically integral. We may assume $m=\dim X>0$ and $f$ nonconstant. The relative point property makes $f$ equivariant and maps points rational over an algebraic extension into that extension \cite[Proposition~3.6]{ReconCHW}. Slices give finite separable base change; finite-presentation descent of the quasi-compact separated étale sites gives algebraic base change as in Lemma~\ref{lem-recon-algebraicdescent}. Each set $f^{-1}(c)$ of geometric points is proper closed, by pulling back the complement of $c$ after adjoining $c$. On each finite $E/L$ containing $k$, the inverse image of an étale image on $E$-points is an étale image: pull back its representing étale scheme and take rational points in the fibers \cite[Appendix~A]{ReconCHW}. Such $E$ is henselian and not separably closed, by the anchor. Thus $f$ is continuous for the valuation topology \cite[Theorem~6.5, Corollary~6.13]{ReconJTWY}. Each neighborhood at a smooth $E$-point is Zariski dense by étale coordinates. Indeed their image contains a valuation ball whereas the image of any proper closed subset has dimension less than $m$.

\emph{Transfer to affine parameter space.}
Choose a dominant generically finite rational projection $h:X_\Omega\dashrightarrow\mathbf A^m$ of degree $d$. On suitable dense opens it is finite étale. For a geometric parameter $t$ there put
\[
                       B_t(Z)=\prod_{h(x)=t}(Z-f(x)).
\]
The monic polynomial $B_t$ has coefficients in any field over which $t$ and the data are defined. Fix $z\in\Omega$. The finite projection sends the proper closed fiber $f^{-1}(z)$ on this open to a proper closed subset. Avoid it by choosing a dense principal open $U$ in parameter space; let $g_1,\ldots,g_r$ be its distinct geometrically irreducible boundary equations. Over a finite extension $K_0/K$ defining $k$, $z$, this cover and its boundary, transfer the pullback Kummer class of $z-Y$ along the cover. Its value at each $t$ is $\kappa(B_t(z))$: after splitting the fiber, transfer is the sum of its point evaluations, and restriction to a finite splitting field is injective in rational cohomology.

The coordinate ring of $U$ is a localization of a polynomial ring, with zero Picard group and units generated by constants and the $g_i$. The finite Kummer sequences followed by inverse limit and rationalization express the transferred class as an arithmetic constant plus $\sum_i\lambda_i\kappa(g_i)$ for $\lambda_i\in\Q_p$. Here the class is the rationalization of the integral transferred class, and the finite roots-of-unity groups in degree zero satisfy the Mittag--Leffler condition.

Write $g=(g_1,\ldots,g_r)$. The ratios $g(t)/g(s)$ for $t,s\in U(\Omega)$ generate $(\Omega^\times)^r$. Indeed their constructible image is irreducible, symmetric and contains $1$. The closures of its successive products are irreducible and increase until dimension stabilizes. Once they coincide, multiplication by the image preserves the stable closure, which is the closed subgroup generated by the image. A proper connected subtorus would impose a nonzero character relation making a monomial in the $g_i$ constant, contrary to their distinct divisors. A finite product thus contains a dense open of the torus, and the quotients of pairs in that open give all its points. Express $(1,\ldots,a,\ldots,1)$ using finitely many ratios. Put their points and values in a finite $K'/K$. Subtracting and summing the evaluations cancels the arithmetic class, yielding $\kappa_{K'}(b)=\lambda_i\kappa_{K'}(a)$ for the corresponding product $b$ of norm ratios. Thus each $\lambda_i$ is rational.

Clear denominators with $N>0$ and choose $t_0\in U(\Omega)$. For
\[
 H(t)=B_{t_0}(z)^N\prod_i\bigl(g_i(t)/g_i(t_0)\bigr)^{N\lambda_i}
\]
the arithmetic evaluation at $t_0$ gives $B_t(z)^N/H(t)\in\mathcal D$ on $U(\Omega)$. Indeed for each $t$ the quotient has zero Kummer class over a finite extension of $L$ containing that point and the data. The scalar test was applied only over finite extensions of $K$.

\emph{Recovering the coefficients.}
Fix a finite extension $E/L$ containing $k$ and the projection data. Choose $z\in\Omega$ of degree $s>2d$ over $E$, with distinct conjugates $z_i=\sigma_i z$, $\sigma_i\in G_E$. Use $N,H$ just constructed for this single $z$. For $t\in E^m$ in a common dense open, $B_t$ has coefficients in $E$ and the error lies in $\mathcal D\subset E$. Conjugating the same identity gives
\[
 [B_t(z_1)^N:\cdots:B_t(z_s)^N]
       =[ (\sigma_1H)(t):\cdots:(\sigma_sH)(t)].
\]
In the space $\mathbf P^d$ of polynomials of degree at most $d$ up to scalar, evaluation at these $s$ points is a projective linear embedding. Coordinatewise $N$th power is a finite map. Thus the closure over $\Omega$ of the graph of the actual coefficient vectors on these $E$-points is finite over a dense parameter open: it lies in the pullback of this finite map along the displayed right hand side. The $E$-points are Zariski dense since $E$ is infinite. Every dominant component meets the monic chart densely.

Take two of the monic geometric generic polynomials $B,B'$ of that closure, over an algebraic closure of $\Omega(t)$. The $N$th powers of the ratios $B(z_i)/B'(z_i)$ are independent of $i$ and are nonzero. For each coordinate derivation $\partial$ on $\Omega(t)$, extended uniquely to the algebraic closure, the function
\[
            \frac{\partial B(Z)}{B(Z)}-\frac{\partial B'(Z)}{B'(Z)}
\]
has the same value at the $s$ constants. Subtract this value and clear denominators. The numerator has degree at most $2d$. It vanishes identically, and monicity makes the common value zero by evaluation at infinity. The common constant field of the extended coordinate derivations is $\Omega$ in characteristic zero. The constants after adjoining the independent variable $Z$ are $\Omega(Z)$, by writing a fraction in lowest terms with monic denominator. Hence $B/B'\in\Omega(Z)$.

No generic polynomial has a constant root $c\in\Omega$: the actual graph points on its component project densely, whereas their parameters with $B_t(c)=0$ belong to the proper closed image of $f^{-1}(c)$ on the finite open. The fraction $B/B'$ therefore has no finite constant zero or pole and equals one at infinity. Thus $B=B'$. This compares different components and all geometric branches of each one. Separability in characteristic zero now gives a single component of degree one. Hence $B_t$ equals a monic $P_{h,E}(t,Z)\in\Omega(t)[Z]$ on the $E$-points of a dense open. For nested fields these rational polynomials agree by density of the smaller field's points on a common open; finite composita compare all of them. Write $P_h$ for their common value.

Shrink to the fixed open where $h$ is finite étale and $P_h$ is regular. At any geometric parameter $t_*$ there, enlarge $E/L$ finitely to contain $t_*$ and the points of its fiber. By henselianity the $d$ points extend to disjoint local continuous sections on $E$-points and exhaust each nearby fiber. Then $B_t$ is continuous there, and the $E$-points avoiding its exceptional closed subset are dense in that neighborhood. Thus $B_{t_*}=P_h(t_*,Z)$ on every geometric fiber of the fixed open.

\emph{Recovering the point graph.}
The equation $P_h(h(x),Y)=0$ makes the closure of the actual graph over a dense source open finite there. Discard components not dominating $X_\Omega$ by shrinking again. Write $\Gamma$ for the resulting reduced union. Every component dominates the output line, since otherwise its dense set of actual graph points would project inside a proper closed fiber of $f$.

Embed a dense affine source open with coordinates $x_1,\ldots,x_n$. Over the output function field $\Omega(Y)$, each component of $\Gamma$ has dimension $m-1$. Take $m-1$ general linear combinations of the $x_i$ so that projection on them is generically finite on each component. The resulting finite product of generic fields is separable; one further general linear combination distinguishes all its geometric points, since the $x_i$ generate that algebra over the parameter field. For $m=1$ the last combination suffices. These nonempty open conditions on coefficients over $\Omega(Y)$ admit choices in the infinite field $\Omega$. Impose at the same time the nonempty open condition that the resulting projection $h'$ of $X_\Omega$ is dominant and generically finite. Then $(h',Y)$ is generically one-to-one on the union: its component images are distinct and its function fields on each component agree.

Put $d'=[\Omega(X):\Omega(h')]$. Applying the norm-polynomial argument to $h'$ gives a monic polynomial of degree $d'$ in $Y$. It vanishes on every graph component by density of actual points. The distinct minimal polynomials of $Y$ over $\Omega(h')$ on these components therefore have total degree at most $d'$. Their degree sum is also $d'\sum_i[\Omega(\Gamma_i):\Omega(X)]$. Thus there is a single component of degree one. On a dense source open the point function equals one rational function.

At a general smooth point of a proposed pole divisor this rational function is a unit times a negative power of a local parameter. Place the point and data in a finite extension of $L$. On a valuation neighborhood the continuous point function is bounded and the valuation of the unit is fixed. In étale coordinates every sufficiently small neighborhood still has points of the dense source open at which the parameter has arbitrarily large valuation. This contradicts the bound, in any valuation rank. Normality now gives a regular function everywhere. Continuity on a finite point field containing each remaining geometric point identifies its value there. Galois equivariance descends the regular function to $k$. The point-function criterion gives $\ReconR(k)$.
\end{proof}

\paragraph{A proof by henselian interpolation and finite projections.}
We isolate a boundary residue by prescribing the values of a split
polynomial, then recover the coefficients of each actual norm polynomial
from one sufficiently long cyclic orbit. Henselian local inversion
removes the kernel-valued error; finite projections separating a point
from a closed fiber recover the graph. The reconstruction reduction and
relative point functor are those of Carlson--Haine--Wolf
\cite[Proposition~2.22, Proposition~3.6 and Theorem~4.18(4)]{ReconCHW};
the topology input is Johnson--Tran--Walsberg--Ye
\cite[Theorem~6.5 and Corollary~6.13, pp.~4054--4055]{ReconJTWY}.
The projection argument uses the first-jet dimension count in Bertini's
method \cite[Tags~0FD5 and~0FD6]{C5StacksLocalGraph}.

\begin{proof}[Alternative proof of Theorem~\ref{thm-recon-orbitcriterion}]

We\phantomsection\label{thm-recon-orbitcriterion:proof:henselian-norms} first prove reconstruction over \(K\). The hypotheses persist after
replacing \(K,L\) by \(M,LM\), for \(M/K\) finite: the actual kernel is
still \(\mathcal D\), and restriction followed by corestriction preserves
the nonzero rational class of \(a\). Once this is done,
Lemma~\ref{lem-recon-algebraicdescent} gives the assertion for the stated
algebraic subfields by applying it to \(Kk/k\).

\emph{The actual kernel and the point function.}
Stability over finite extensions of \(L\) puts every root of unity in
\(\mathcal D\). If \(u^r\in\mathcal D\), compute over \(L(u)\):
\(r\kappa_{L(u)}(u)=0\), so \(u\in\mathcal D\). Thus \(\mathcal D\)
is closed under all radicals in \(\Omega\) and is fixed pointwise by
\(G_L\). Since \(\mu_{p^\infty}\subset L\), the Kummer class of \(a\)
on \(G_{LM}\) is represented by a continuous homomorphism to
\(\Z_p(1)\). Its image is a nonzero closed subgroup of \(\Z_p(1)\).
Consequently, for each \(d\), some \(p\)-power root \(c\) of \(a\)
has a cyclic orbit
\[
 c_i=\sigma^ic\quad(0\leq i<m),\qquad
 \sigma\in G_{LM},\qquad m>d.
\]
All its elements are distinct. In particular \(LM\ne\Omega\).

Take a regular connected affine finite-type \(K\)-scheme \(X\) with a
\(K\)-point and a pinned relative morphism to \(\mathbf A^1_{K,\ReconEt}\).
By the cited reduction it suffices to realize its actual point function
\(f:X(\Omega)\to\Omega\). The source is smooth and geometrically
integral: its geometric components are disjoint, and the component
containing the rational point is Galois invariant. Relative points make
\(f\) equivariant, with \(f(X(M))\subset M\) for finite \(M/K\).
The inverse image of an open subtopos gives a Zariski-continuous map,
so each constant fiber \(f^{-1}(z)\) is closed after adjoining \(z\).
Pullback of a represented étale sheaf preserves its geometric fibers
and their residue-field action. A rational section in such a fiber
extends over an étale neighborhood with unchanged residue field.
Therefore the inverse image under \(f\) of an étale image on rational
points is étale-open. Representability of these pullbacks is supplied
by \cite[Theorem~A.8 and Corollary~A.9]{ReconCHW}. No finite \(M/K\)
is separably closed, since otherwise the nonzero class of \(a\) would
vanish after finite restriction from \(L\). The cited topology theorem
therefore makes \(f\) valuation-continuous on \(X(M)\).

\emph{Separating one residue by interpolation.}
Suppose first that, over a finite \(M/K\), a class on the punctured line
has the form
\[
 \xi=\beta+\sum_{i=1}^r\rho_i\kappa(T-b_i),
 \qquad \rho_i\in\Q_p,
\]
and all its finite-extension evaluations are actual Kummer classes.
For a chosen \(j\), choose distinct \(s_2,\ldots,s_r\in M\) avoiding
the punctures and put
\[
 \begin{split}
 Q_0(Z)&=(Z-b_j)\prod_{\ell=2}^r(Z-s_\ell),\qquad
 L_j(Z)=\prod_{i\ne j}\frac{Z-b_i}{b_j-b_i},\\
 Q_u(Z)&=Q_0(Z)+uL_j(Z).
 \end{split}
\]
For sufficiently small nonzero \(u\), both \(Q_u\) and \(Q_{au}\)
have \(r\) simple roots in \(M\), by Hensel's lemma
\cite[Theorem~9.1(6), pp.~215--218]{M149KuhlmannHensel}.
For clarity, fix a root \(r_0\) of \(Q_0\).
Choose \(\delta\ne0\) of sufficiently high valuation that the
balls about the distinct roots with this radius are disjoint
and
\[
             \frac{Q_0(r_0+\delta Z)}
                  {\delta Q'_0(r_0)}
\]
has integral coefficients and reduces to \(Z\). This is
possible by the Taylor expansion and simplicity of \(r_0\).
Replacing \(Q_0\) in the numerator by \(Q_u\) or \(Q_{au}\)
gives the same reduction for sufficiently small \(u\),
simultaneously for all roots. Apply the linear factor case
of the cited lemma. This argument allows the original roots
to have the same residue.
None of the new roots is a puncture, because \(Q_u(b_j)=u\) while
\(Q_u(b_i)=Q_0(b_i)\ne0\) for \(i\ne j\).
Let \(F(t)\) be an actual element representing the value of \(\xi\)
at \(t\), and take the product \(B(u)\) of \(F\) over the roots of
\(Q_u\). The monic factorization gives
\[
 \kappa_M(B(u))
  =r\beta+\sum_i\rho_i\kappa_M((-1)^rQ_u(b_i)).
\]
Subtracting the identity at \(u\) from the identity at \(au\) gives
\(\kappa_M(B(au)/B(u))=\rho_j\kappa_M(a)\). The scalar test makes
\(\rho_j\) rational.

On a principal open \(V\subset\mathbf A^n_M\), the geometric coordinate
ring is a localization of a polynomial unique-factorization domain.
It has zero Picard group, and its units modulo constants are freely
generated by its irreducible boundary equations \(h_j\).
The Kummer exact sequence \cite[Lemma~59.28.1 and the following
cohomology sequence]{M149StacksKummer}, followed by inverse limit and
rationalization, expresses a compatible integral class as
\(\beta+\sum_j q_j\kappa(h_j)\), with \(q_j\in\Q_p\), after a finite
extension defining the boundary components. The finite groups
\(H^0(V,\mu_{p^r})\) satisfy the Mittag--Leffler condition, so no
inverse-limit correction in degree one occurs. For each boundary
component, a line through a smooth point, transverse to that component
and avoiding the others there, reads its coefficient as one residue.
After a finite extension splitting the intersections, the preceding
interpolation proves \(q_j\in\ReconQ\).

\emph{Actual norm identities.}
Let \(g:X\to\mathbf A^n_K\) be finite and generically étale of degree
\(d\). On its finite étale locus define the actual polynomial
\[
 P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
\]
Its coefficients are continuous on each finite-extension point space:
after splitting a fiber, henselian local inverses give its individual
sheets, and elementary symmetric functions preserve continuity.
Choose a geometric parameter \(t_0\) and enlarge the finite field of
definition to contain \(t_0\) and the coefficients of \(P_{t_0}\).
This replacement is permitted by the first paragraph. For a constant
\(c\) with \(P_{t_0}(c)\ne0\), remove the closed image
\(g(f^{-1}(c))\). On a principal open \(V\) in the remaining étale
locus, pull back the translated torsors \(Y^{p^r}=T-c\) along the
actual topos morphism, then corestrict along \(g\). Their compatible
class evaluates to the Kummer class of \((-1)^dP_t(c)\).
The rational residue calculation, subtraction of the value at \(t_0\),
and clearing denominators give
\begin{equation}\label{eq-recon-alt-local-norm}
 \frac{P_t(c)^{N_c}}{R_c(t)}\in\mathcal D,
 \qquad
 R_c(T)=P_{t_0}(c)^{N_c}
       \prod_j\left(\frac{h_j(T)}{h_j(t_0)}\right)^{N_cq_j}.
\end{equation}
Here \(N_c>0\), \(R_c\) is rational, regular and nonzero at \(t_0\),
and \(R_c(t_0)=P_{t_0}(c)^{N_c}\). The identity holds for actual values
over every finite point field: first compute the zero rational Kummer
class there and then restrict to its compositum with \(L\), where
the actual kernel is \(\mathcal D\).

\emph{A nonsingular coefficient system.}
Fix a finite point field \(M/K\), and choose an orbit
\(c_i=\sigma^ic\) of length \(m>d\) over \(LM\).
Write \(N=N_c\) and \(R=R_c\). No \(c_i\) is a root of
\(P_{t_0}\). For \(t\in M^n\) near \(t_0\), the coefficients of
\(P_t\) are fixed by \(\sigma\), as is the error in
\eqref{eq-recon-alt-local-norm}. Conjugation gives
\[
 P_t(c_i)^N R(t)-P_t(c_0)^N\sigma^iR(t)=0
 \qquad(1\leq i<m).
\]
Regard the \(d\) nonleading coefficients of a monic polynomial as
unknowns. At \((t_0,P_{t_0})\), the vertical differentials of these
equations, divided by nonzero scalars, send \(U\), \(\deg U<d\), to
\[
 N\left(\frac{U(c_i)}{P_{t_0}(c_i)}
       -\frac{U(c_0)}{P_{t_0}(c_0)}\right).
\]
Their common kernel is zero. Indeed, \(U/P_{t_0}\) would otherwise
take one value \(\lambda\) at more than \(d\) points, forcing
\(U-\lambda P_{t_0}=0\); monicity and \(\deg U<d\) give
\(\lambda=U=0\). Select \(d\) independent rows. Henselian local
inversion produces a unique algebraic regular coefficient germ through
\(P_{t_0}\); continuity identifies it with the actual coefficients on
a sufficiently small neighborhood in \(M^n\).

Construct this germ for each finite \(M\), choosing a new long orbit
when necessary. The germs agree on an open box in the original finite
base field, because they agree there with the actual polynomials.
They therefore agree algebraically. To see the required density for
algebraic germs, place a nonzero difference in a finite extension of
\(\Omega(T)\); its nonzero field norm is rational and cannot vanish
on an open box over an infinite valued field. We obtain one algebraic
monic germ \(P(T,Z)\), agreeing with \(P_t\) separately on each
finite-extension neighborhood. No uniform neighborhood or fixed
orbit across all finite extensions is needed.

\emph{Removing the kernel-valued error.}
An algebraic regular germ \(q(T)\) whose values lie in \(L\) on a
neighborhood over every sufficiently large finite point field must be
constant. Otherwise choose a finite \(M/K\) containing its equations,
its initial coordinates and an element outside \(L\). On an arbitrarily
small \(M\)-neighborhood the differential of \(q\) is nonzero at
some point; this again follows by the nonzero norm argument. Fix all
but a direction with nonzero derivative. Henselian local inversion
then gives an open ball in \(M\) contained in \(L\). Taking differences
gives a ball about zero. For any \(z\in M\), choose \(b\in K^\times\)
with \(bz\) in that ball: the value group of \(K\) is cofinal in that
of its finite extension. Then \(z\in L\), contradicting the choice
of \(M\). This proves the assertion without a completeness hypothesis.
Apply it to \(P(T,c)^{N_c}/R_c(T)\). The value at \(t_0\) is one,
so
\[
                       P(T,c)^{N_c}=R_c(T).
\]
Lemma~\ref{lem-recon-powerdescent} now gives
\(P(T,Z)\in\Omega(T)[Z]\). Equivariance and agreement on the finite
base field's open box descend its coefficients to that field.

\emph{Equality on every good fiber.}
At a parameter \(t\) where the rational coefficients are regular,
choose \(M\) containing its coordinates and a new cyclic orbit
\(c_i\) of degree greater than \(d\) over \(LM\).
These constants avoid the roots of \(P_t\), \(P_{t_0}\) and
\(P(t,Z)\). A principal open avoiding \(g(f^{-1}(c))\) and containing
both \(t,t_0\) exists by prime avoidance. Repeating the normalized
norm calculation there gives a new \(R_c\). Near \(t_0\), the
kernel-valued germ argument proves its exact identity with
\(P(T,c)^{N_c}\). At \(t\), division and radical closure yield
\[
                       P_t(c)/P(t,c)\in\mathcal D.
\]
This ratio is fixed by \(\sigma\), so it has one value \(\lambda\)
at every \(c_i\). The polynomial \(P_t-\lambda P(t,Z)\) has more
than \(d\) roots. Monicity therefore gives \(\lambda=1\) and
\(P_t=P(t,Z)\).
A coefficient cannot have a pole divisor inside the étale locus:
at a smooth point of such a divisor, étale coordinates make its
valuation unbounded below, whereas the actual coefficient is continuous
and hence bounded on a sufficiently small neighborhood. Normality
makes all coefficients regular on the étale locus; continuity extends
the equality to its remaining points. Denote the resulting polynomial
by \(P_g(T,Z)\).

\emph{A finite projection separating a closed fiber.}
We use the following form of Bertini's dimension argument. If
\(x\in X(\Omega)\) and \(C\subset X_\Omega\) is closed with
\(x\notin C\), there is a finite map
\(g:X_\Omega\to\mathbf A^n_\Omega\) whose fiber through \(x\) avoids
\(C\) and over whose image point \(g\) is étale.
Here is an explicit choice verifying both requirements. Embed
\(X_\Omega\subset\mathbf A^N\), move \(x\) to the origin, and let
\(V\) consist of the polynomials of degree at most two with zero
constant term, restricted to \(X\). For \(y\ne x\), choose a linear
form \(b\) with \(b(y)\ne0\). Products of \(b\) with affine linear
forms belong to \(V\) and span
\(\mathcal O_{X,y}/\mathfrak m_y^2\), because multiplication by
\(b\) is invertible there. At \(x\), the differentials of \(V\)
span the cotangent space.

Choose \(n\) members of \(V\). At a point of \(C\), their simultaneous
vanishing has codimension \(n\); since \(\dim C<n\), general choices
avoid \(C\). At \(y\ne x\), simultaneous vanishing and a singular
Jacobian have codimension \(n+1\), by the first-jet surjectivity just
proved. Their incidence locus therefore has dimension smaller than
the parameter space. At \(x\), invertibility of the Jacobian is a
nonempty open condition. Finally, the leading quadratic forms can
be chosen without a common zero on the projective boundary, which has
dimension \(n-1\). Their homogenizations, together with the square of
the affine coordinate, then define a projective morphism whose inverse
image of \(\mathbf A^n\) is \(X\). Its restriction is proper and
affine, hence finite \cite[Tag~01WN]{C5StacksLocalGraph}.
These nonempty open conditions meet. The finite fiber over \(g(x)\)
is everywhere étale; removing the closed image of the non-étale locus
makes \(g\) étale over a neighborhood of \(g(x)\).
This first-jet incidence proof is the Bertini method of
\cite[Tag~0FD6]{C5StacksLocalGraph}, with the prescribed point handled
by the displayed quadratic system.

\emph{The graph.}
For each finite projection \(g\), let \(U_g\) be its étale locus in
the target. On \(g^{-1}(U_g)\times\mathbf A^1\), impose
\(P_g(g(x),z)=0\). Take its closure and add
\((X\setminus g^{-1}(U_g))\times\mathbf A^1\); call the resulting
closed set \(Z_g\). The reduced intersection \(Z=\bigcap_g Z_g\)
is closed and contains the actual graph. If \(z\ne f(x)\), apply
the separating projection to the closed set \(C=f^{-1}(z)\).
No point of the fiber through \(x\) has value \(z\), so
\(P_g(g(x),z)\ne0\). Thus \((x,z)\notin Z\), and the closed points
of \(Z\) are precisely the actual graph.

For every closed \(x\), some \(g\) has \(g(x)\in U_g\). On
\(g^{-1}(U_g)\), the closed set \(Z\) lies in a finite monic cover.
These opens cover \(X\), hence \(Z\to X\) is finite. It is bijective
on geometric closed points. Separability in characteristic zero
forces exactly one dominant component, of function-field degree one.
That component is isomorphic to the normal scheme \(X\), by the
finite birational criterion \cite[Tag~0AB1]{C5StacksLocalGraph}.
It already contains every closed point of \(Z\), so there are no
other components. Reducedness gives \(Z\simeq X\). Its last
coordinate is the regular function inducing \(f\).

All projections and finite data over \(\Omega\) used here descend to
finite extensions of \(K\), to which the same argument applies.
Galois equivariance and uniqueness descend the regular function to
\(K\). Carlson--Haine--Wolf's point-function criterion proves
\(\ReconR(K)\); their rigidity proposition supplies the groupoid
formulation. The first paragraph supplies all finite-extension and
algebraic-subfield conclusions.
\end{proof}

For a quadratic example, take $x^2=t$ and output $x+t$. The fiber polynomial is $B(Z)=(Z-t)^2-t$. Its square has degree four, so its values at the five conjugates of $2^{1/5}$ determine it and give cubic coefficient $-4t$. The need to exclude constant roots is visible in $(Z-1)(Z-t)$ and $(Z-3)(Z-t)$: their logarithmic derivatives in $t$ agree.

\begin{proposition}[Residue characteristic]
The\label{prop-recon-residueprime} hypotheses of Theorem~\ref{thm-recon-orbitcriterion} force the residue characteristic of $K$ to be $p$. The positive multiples of $v(p)$ are cofinal in the value groups of $K$ and $L$.
\end{proposition}
\begin{proof}
Otherwise\phantomsection\label{prop-recon-residueprime:proof} $p$ is a unit in every valuation ring under consideration. Hensel's lemma makes every principal unit in every finite $E/L$ indefinitely $p$-divisible by taking the root congruent to one. Such a unit has zero rational Kummer class. Choose a proper finite $E/L$ using the anchor, and choose $b\in E\setminus L$. The value group of $L$ is cofinal in that of $E$ by its finite index and nontriviality. Hence some $t\in L^\times$ has $v(tb)>0$. Then $1+tb\in\mathcal D\subset L$, forcing $b\in L$, a contradiction. If multiples of $v(p)$ were not cofinal in $v(K^\times)$, the convex subgroup they generate would be proper. Coarsening by it gives a nontrivial henselian valuation in which $p$ is a unit. The same argument applies because the Kummer hypotheses are field-theoretic. Cofinality passes to $L$ since its value group modulo that of $K$ is torsion.
\end{proof}

The following application starts with a finite extension of the complete local field $\Q_p$.
\begin{corollary}[Maximal abelian extensions of local fields]
Let\label{cor-recon-cyclotomiclocal} $F/\Q_p$ be finite, let $T/F$ be a Galois algebraic extension in $\overline F$ with $\chi_p(G_T)$ infinite, and put $B=F^{\rm ab}T$, where $F^{\rm ab}$ is the maximal abelian extension. Every finite extension of every intermediate field $F\subset C\subset B$ satisfies $\ReconR$. In particular this holds with $B=F^{\rm ab}$ and with $B$ the compositum of $F^{\rm ab}$ and the maximal tame extension of $F$. The fields $F^{\rm ab}$ and $\Q_p(\mu_\infty)$ are uncountable and are not sub-$q$-adic for any prime $q$.
\end{corollary} \sourcecredit{The inputs are \citet[pp.~2, 4--5]{ReconSnowden}.} \begin{proof} Take\phantomsection\label{cor-recon-cyclotomiclocal:proof} $K=L=B$, $a=p$ and $\mathcal D=\mu_\infty\subset F^{\rm ab}$. All these upper fields are henselian. The group $\ReconGal(B/F)$ embeds in $\ReconGal(F^{\rm ab}/F)\times\ReconGal(T/F)$. Choose $g\in G_T$ with $\chi_p(g)$ of infinite order, using the finite torsion subgroup of $\Z_p^\times$. The image of $g$ in this product is central, since its second coordinate is one. Its cyclotomic character remains the same since $B$ contains the roots of unity.

For a finite $E/B$ and $b\in E^\times$, choose a finite extension $M/F$ containing $b$ and a primitive element of $E/B$, so $E\subset MB$. The restriction of $A=\ReconGal(MB/M)$ to $B$ identifies it with a finite-index subgroup of $\ReconGal(B/F)$. Thus $A$ contains a power $s$ of the central image just chosen with $\chi_p(s)\ne1$. Any continuous cocycle $c:A\to\Q_p(1)$ satisfies
\[
       (\chi_p(s)-1)c(u)=(\chi_p(u)-1)c(s)\qquad(u\in A),
\]
by evaluating $c(su)=c(us)$. It is a coboundary. Since $MB$ contains $\mu_{p^\infty}$, inflation--restriction makes the restriction from $H^1(G_M,\Q_p(1))$ to $H^1(G_{MB},\Q_p(1))$ injective.

If $\kappa_E(b)=0$, restrict further to $MB$ and use this injection to deduce $\kappa_M(b)=0$. Over a finite local field the rational Kummer kernel consists of the roots of unity, by the decomposition of $M^\times$ \cite[pp.~2, 4--5]{ReconSnowden}. Conversely every root of unity lies in $E$ and has zero rational class. A relation $\kappa_E(b)=\alpha\kappa_E(p)$ holds over $M$ by the same injection. Applying the normalized valuation coordinate of local Kummer theory yields $v_M(b)=\alpha v_M(p)$, hence $\alpha\in\ReconQ$. The valuation also shows that $p$ has nonzero class after restriction to $B$. Theorem~\ref{thm-recon-orbitcriterion} gives the assertion for all the indicated fields.

For $T=F$ the cyclotomic image is infinite. For the maximal tame extension it is still infinite: the ramification indices of $F(\mu_{p^n})/F$ have unbounded $p$-part, since $\Phi_{p^n}(1+X)$ is Eisenstein over $\Q_p$ and $[F:\Q_p]$ is fixed. The prime-to-$p$ tame inertia quotient leaves this entire $p$-part in the wild inertia image. Finally $\Q_p(\mu_\infty)\subset\Q_p^{\rm ab}$. Both it and $F^{\rm ab}$ contain the uncountable field $\Q_p$. In a finitely generated extension of $\Q_q$, the relative algebraic closure of $\Q_q$ is finite over $\Q_q$ and hence contains only finitely many roots of unity. An embedding of either field would place all its roots of unity in that finite extension, which is impossible.
\end{proof}

\paragraph{The historical relative field-faithfulness formulation.}
Theorem~\ref{thm-recon-fieldfaithful} retains both identifications
over the constant field. An isomorphism between full relative Galois
groupoid maps induces one between their maximal elementary abelian
geometric quotients, where that theorem detects equality of the field
embeddings. Restricting its arbitrary source extension to a finitely
generated one therefore gives the historical assertion for two
finitely generated extensions over an arbitrary constant field.

\section{Point values over the metabelian inertia field}
\label{sec:iiib-two-grids}

Which part of the point function of a pinned morphism can one
recover from Kummer classes when even \(p\) has trivial class?
At the field \(B_p\) of
Lemma~\ref{lem-recon-unitmetabeliancomparison}, two punctures
chosen after a finite extension distinguish any two values.
A different use of translations will give one local Galois group
acting compatibly on \emph{all} the values. The first argument is
from \cite[F.42--F.43, pp.~173--176]{IIIBQuartic}. The second uses
the norm polynomials of
\cite[B.122 and B.126--B.129, pp.~238--239 and 241--247]{IIIBAOneCont}.

Fix the place over \(p\) on \(\overline\ReconQ\), with decomposition
group \(D_p\) and inertia \(I\). Take closed derived groups. Write
\[
 K_p=\overline\ReconQ^I,\qquad
 F_p=\overline\ReconQ^{\,I'},\qquad
 B_p=\overline\ReconQ^{\,I''}.
\]
Thus \(K_p\) is the fraction field of the strict henselization of
\(\Z_{(p)}\). Here \(F_p\) denotes its maximal abelian extension,
which contains all roots of unity. In turn \(B_p\) is the maximal
abelian extension of \(F_p\). We take finite extensions of
these three fields in \(\overline\ReconQ\).

\subsection{Two punctures and the field of constants}

\begin{lemma}[The kernel on every finite extension]
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-meta-kernel}\ignorespaces
For every finite \(E/B_p\), the map
\(\kappa_E:E^\times\to H^1(E,\Q_p(1))\) satisfies
\[
 \ker\kappa_E=\bigcap_{s\ge1}(E^\times)^{p^s}
  = W_p=\{a\in B_p^\times:a^m\in F_p^\times
                             \text{ for some }m\ge1\}.
\]
Moreover \(W_p\cap(1-W_p)=F_p\setminus\{0,1\}\).
\end{lemma}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-meta-kernel:proof}\ignorespaces
We follow \cite[F.42]{IIIBQuartic} and
\cite[B.56, pp.~93--94]{IIIBAOne}. If a power of \(a\) lies in
\(F_p^\times\), every \(p^s\)-th root of \(a\) generates a cyclic
extension of \(F_p\), hence belongs to \(B_p\). Conversely, for
\(a\in E^\times\) divisible by all \(p^s\), every such choice of a
root lies in \(E\) since all roots of unity do. Choose compatible
roots. Their Kummer cocycle is zero.

Suppose now that \(\kappa_E(a)=0\). Choose a finite Galois number
field \(D\) containing \(a\) and generators of \(E/B_p\). Write
\(M=D_v\) for the completion. Inside \(D_p\) put
\[
 J=I\cap G_D=I_M,\quad H=I''\cap J=G_{B_pD},\quad
 \Gamma=J/H,\quad C=(I'\cap J)/H .
\]
The class of \(a\) on \(J\) vanishes on \(H\), so inflates from
\(H^1(\Gamma,\Q_p(1))\). Both \(C\) and \(\Gamma/C\) are abelian.
The cyclotomic character \(\chi_p\) is trivial on \(C\), with
infinite image on \(\Gamma/C\), since \(J\) is open in \(I\)
and the \(p\)-power cyclotomic extensions of \(\Q_p\) are totally
ramified. On the quotient, each cocycle \(c\) satisfies
\[
 (\chi_p(s)-1)c(t)=(\chi_p(t)-1)c(s).
\]
Fixing \(s\) with \(\chi_p(s)\ne1\) exhibits \(c\) as a coboundary.
Thus restriction from \(\Gamma\) to \(C\) is injective in degree one.

Every \(g\in I'\) normalizes \(J\) and \(H\) by our Galois choice
of \(D\). It centralizes \(C\), since
\([g,I'\cap J]\subset I''\cap J\), and fixes the coefficients.
It therefore fixes the class on \(\Gamma\), giving
\(\kappa_J(g(a)/a)=0\). The ratio lies in \(M\).
Restriction from \(G_M\) to \(J\) is injective in degree one
because \(\Q_p(1)^J=0\). On \(M^\times\) the valuation detects the
uniformizer exponent and the logarithm on a sufficiently small unit
group identifies its pro-\(p\) completion with an additive lattice.
The rational kernel is consequently \(\mu(M)\)
\cite[pp.~1--2, 4--5]{ReconSnowden}. Taking \(m=|\mu(M)|\) gives
\(g(a^m)=a^m\) for all \(g\in I'\), hence \(a^m\in F_p^\times\).
As above this also puts \(a\) itself in \(B_p^\times\).

Finally, if \(x,1-x\in W_p\), write \(g(x)=\zeta x\) and
\(g(1-x)=\eta(1-x)\) for \(g\in I'\), with \(\zeta,\eta\) roots
of unity. If \(\zeta=\eta\), both equal one by addition. Otherwise
\(x=(1-\eta)/(\zeta-\eta)\in F_p\). In either case \(g\) fixes \(x\).
The reverse inclusion follows from \(F_p^\times\subset W_p\).
\end{proof}

Take \(a,b\in E\setminus\{0,1\}\) giving the same pair of
classes of the coordinate and its complement. Then
\(\alpha=a/b\) and \(\gamma=(1-a)/(1-b)\) belong to \(W_p\).
If \(\alpha=\gamma\), both are one. Otherwise
\(b=(1-\gamma)/(\alpha-\gamma)\) and \(a=\alpha b\) belong to
\(B_p\). Thus a collision between distinct points forces
\emph{both} into \(B_p\).

There is a sharper statement if we allow all rational translates.
For distinct \(a,b\in E\), equality
\[
 \kappa_E(a-c)=\kappa_E(b-c)
 \qquad(c\in\ReconQ,\ c\ne a,b)
\]
holds precisely when both values lie in \(F_p\).
Indeed for \(g\in I'\) the function
\[
 \frac{(g(a)-Z)(b-Z)}{(g(b)-Z)(a-Z)}
\]
then takes only roots of unity at these rational arguments, by
the lemma. They lie in one number field, hence form a finite
set. The function is constant and is one at infinity. Since \(a\ne b\),
comparison of zeros and poles in
\((g(a)-Z)/(g(b)-Z)=(a-Z)/(b-Z)\) gives \(g(a)=a,\ g(b)=b\).
For the converse every defined class in the display is zero.
Compare Proposition~\ref{prop-recon-unittranslated}, where the
valuation condition on \(W\) is essential.

Now take a proper finite extension \(L/E\) and \(\beta\in L\setminus E\).
Such extensions exist. In the proof of
Lemma~\ref{lem-recon-unitmetabeliancomparison}, take the same four
transvections over \(\Z_p\). The upper unitriangular group is pro-\(p\)
by reduction modulo \(p^s\). Freeness of wild inertia again gives
the homomorphism, sending all other generators to one. The double
commutator \(1+E_{15}\) has infinite order, so \(I''\) is infinite
and its open subgroup \(G_E\) is nontrivial. For \(a,b\in E\) both
\(a-\beta\) and \(b-\beta\) lie outside \(B_p\). Consequently
\[
 a\longmapsto
 \bigl(\kappa_L(a-\beta),\kappa_L(1+\beta-a)\bigr)
\]
is injective on the whole of \(E\).

For example, consider two pinned relative morphisms from the
étale topos of a finite type \(B_p\)-scheme to that of the affine
line. Suppose that after each finite extension \(L/B_p\), for each
\(\beta\in L\), their pullbacks of the two indicated classes
agree on the intersection of the inverse images of the line
punctured at \(\beta,1+\beta\). At any geometric point defined
over \(E\) the actual values belong to \(E\), by
\cite[Proposition~3.6, p.~18]{ReconCHW}. Choose \(L,\beta\) as
above. The point now lies in the common open and evaluation gives
equality of the values. This proves uniqueness of the point
function under the stated comparison. It leaves the construction
of a scheme morphism realizing that function to a separate argument.

\paragraph{Scaling the maximal ideal.}
\phantomsection\label{par:iiib-mixed-scale}
There is a simple test of the distinction between \(F_p\) and \(B_p\)
in \cite[B.56, pp.~157--158]{IIIBAOneCont}. The test uses an
\(x\in B_p\setminus F_p\) of positive valuation. For odd \(p\),
the splitting field of \(T^p-p\) over \(K_p\) works. The radical and
cyclotomic degrees are \(p\) and \(p-1\) by Eisenstein, using
\(\Phi_p(1+T)\) in the second case. Thus the group is
\(C_p\rtimes(\Z/p)^\times\) with faithful scalar action on the
translations of the roots.

At two let \(u=2^{1/4}\). Eisenstein gives degree four for \(u\)
and degree two for \(i\) using \((1+T)^2+1\).
The quadratic extensions by \(\sqrt2\) and \(i\) are distinct,
since \(-2\) has odd valuation. Their compositum does not contain
\(u\). Squaring \(u=a+bi\), with \(a,b\in K_2(\sqrt2)\), would
force \(ab=0\) and make \(\sqrt2\) or \(-\sqrt2\) a square in a
field of value group \(\frac12\Z\). Hence \(i\notin K_2(u)\).
The splitting field has degree eight, with dihedral group acting
on the four roots by rotations and reflection. In both cases the
group is metabelian and nonabelian. One may take for \(x\) the
radical itself, since its conjugates generate the splitting field.

Put \(\lambda=1+p\). The bijection \(f\) which multiplies elements
of positive valuation by \(\lambda\) and fixes all other elements
cannot come from a pinned relative autoequivalence over \(B_p\).
Indeed choose \(c\in K_p\) with \(c,1-c\) units, possible even at
two since the residue field is \(\overline{\mathbf F}_p\).
Then \(y=1+c(x-1)\) is a unit. The puncture calculation
\eqref{eq-recon-unitpuncture} applies here. On the punctured line
an equivalence acts by a unit on the geometric Kummer generator,
and subtracting two evaluations cancels the arithmetic class.
Use the puncture \(1\) with \(y,x\), then \(x\) with \(y,1\).
The source ratios are \(c,1-c\), of zero class. Thus
\[
 A=\frac{y-1}{\lambda x-1}=\frac{c(x-1)}{\lambda x-1},
 \qquad 1-A=\frac{y-\lambda x}{1-\lambda x}
\]
belong to \(W_p\). The lemma gives \(A\in F_p\), impossible since
the displayed fractional linear map has coefficients in \(F_p\)
and determinant \(c(\lambda-1)\ne0\). This excludes this one
bijection in mixed characteristic.
For a contrast, Theorem~\ref{thm:iiib-rank-one-scale}
constructs the corresponding autoequivalence for every
henselian rank-one valuation of residue characteristic zero.

\paragraph{The local centralizer at every prime.}
\phantomsection\label{par:iiib-meta-central}
To treat all autoequivalences we now check
\eqref{eq:iiib-semilinear} over \(B_p\) directly. In
\cite[F.40, pp.~169--171]{IIIBQuartic} the centralizer of
wild inertia is deduced from reconstruction over finite
extensions of the tame field using F.6 and F.28. Here the
argument of \cite[B.119--B.120, pp.~234--236]{IIIBAOneCont}
uses the principal unit \(1+\pi^{1/m}\) for a uniformizer
\(\pi\) and a suitable \(m\) prime to \(p\).

Let \(M/\Q_p\) be finite, \(P_M\subseteq I_M\) its wild and
full inertia, \(T=M^{\rm tame}\), and \(q\) the residue
cardinality. Then
\begin{equation}\label{eq:iiib-wild-central}
 C_{G_M}(P_M)=C_{G_M}(P_M'')=1.
\end{equation}
Normalize \(v_M\) by \(v_M(\pi)=1\) for a uniformizer \(\pi\),
and write \(e=v_M(p)\). Over the maximal unramified field the
tame extension is obtained by adjoining all \(\pi^{1/m}\)
for \(m\) prime to \(p\). Indeed, in a totally ramified
extension of degree \(m\) over that strictly henselian field,
the \(m\)-th power of a uniformizer divided by \(\pi\) is
a unit and admits an \(m\)-th root. The root of \(\pi\)
so obtained already gives the full degree by valuation.
Thus \(v_M(T^\times)=\Z_{(p)}\), the residue field is
\(\overline{\ReconFp}\), and the action on the roots gives
\[
 I_M/P_M=\prod_{\ell\ne p}\Z_\ell(1).
\]
Conjugation by a lift of arithmetic Frobenius acts by \(q\),
by its action on the roots of unity of order prime to \(p\)
\cite[\S\S3.1--3.2 and Theorem~2(i), pp.~462--463]{ReconIwasawa}.
Also \(\mu_p\subset T\), since the cyclotomic degree divides
\(p-1\).

Write \(C=C_{G_M}(P_M)\). If \(c\in C\cap I_M\) has nonzero
tame image, choose \(m\) an arbitrarily high power of a prime
at which that image is nonzero. For \(z=\pi^{1/m}\) write
\(c(z)=\eta z\). We can arrange that \(\eta\) has order
greater than \(p-1\) and that \(1/m<ep/(p-1)\). Reduction
preserves the order of \(\eta\), so its residue lies outside
\(\ReconFp\). On
\[
  T^\times/T^{\times p}=H^1(P_M,\mu_p)
\]
the action of \(c\) comes entirely from its action on the
coefficients, by equivariance of the Kummer pairing
\cite[Theorem~3.3, pp.~4--5]{ReconSnowden}. Choose \(1\le a\le p-1\) representing
\(\chi_p(c)\bmod p\). Kummer theory applied to \(1+z\)
then gives
\[
   r=\frac{1+\eta z}{(1+z)^a}\in T^{\times p},
   \qquad v_M(r-1)=1/m .
\]
The valuation follows from the unit coefficient \(\eta-a\).
A \(p\)-th root of \(r\) has residue one. Write it as
\(1+t\). If \(v_M(t)\ge e/(p-1)\), every term of
\((1+t)^p-1\) has value at least \(ep/(p-1)\). Otherwise
\(t^p\) is the unique term of least value, forcing
\(v_M(t)=1/(mp)\notin\Z_{(p)}\). Both alternatives are
impossible, also at two.

Thus \(C\cap I_M\subseteq P_M\). By the proof on
p.~\pageref{sec:iiib-wildrank}, \(P_M\) is free pro-\(p\) of
countably infinite rank. In it the centralizer of any
nonabelian subgroup is trivial. Indeed take two noncommuting
elements of that subgroup and a purported nonidentity element
centralizing them. The closed subgroup generated by the three
is free pro-\(p\) \cite[Corollary~3.12.5, p.~13]{ReconRibes}.
In this finitely generated group the centralizer of a nonidentity
element is procyclic by the free case of
\cite[Theorem~5.1, proof, case~I, p.~7]{IIIBKZCentral}.
This proves \(C\cap I_M=1\). Since both groups are normal,
\([C,I_M]=1\). An element of \(C\) with Frobenius exponent
\(\nu\in\widehat{\Z}\) therefore acts trivially by \(q^\nu\)
on tame inertia. For each \(n\ge2\) the order of \(q\)
modulo \(q^n-1\) is exactly \(n\), and this modulus is prime
to \(p\). Thus \(\nu\in n\widehat{\Z}\) for every \(n\), whence
\(\nu=0\). This proves \(C=1\).

For the second equality send eight free generators of \(P_M\)
to \(x_i=1+E_{i,i+1}\) in the upper unitriangular group of
degree nine over \(\ReconFp\), and the others to one.
With \([a,b]=aba^{-1}b^{-1}\), direct multiplication gives
\[
 \begin{aligned}
  [[x_1,x_2],[x_3,x_4]]&=1+E_{15},\\
  [[x_5,x_6],[x_7,x_8]]&=1+E_{59},\\
  [1+E_{15},1+E_{59}]&=1+E_{19}.
 \end{aligned}
\]
Indeed \([1+E_{ij},1+E_{jk}]=1+E_{ik}\) for \(i<j<k\)
over the integers. Thus \(P_M''\) is nonabelian. Its
centralizer in \(G_M\) is normal and meets \(P_M\) trivially,
so commutes with \(P_M\) and is trivial as well.

\paragraph{From a local model to field automorphisms.}
\phantomsection\label{par:iiib-meta-model}
The group \(G_M\) is torsion free. Its unramified and tame
successive quotients are torsion free, and a closed subgroup
of order \(p\) in \(P_M\) would have to be free pro-\(p\).
An alternative field argument in \cite[B.119, p.~235]{IIIBAOneCont}
explains the case of residue characteristic two. If a subgroup
of prime order \(\ell\) existed, its fixed field \(A\) in an
algebraic closure would contain the maximal unramified field.
It contains \(\mu_\ell\), since the group acts through a group of
order dividing \(\ell-1\). Write the algebraic closure as
\(A(\beta)\), with \(\beta^\ell=a\notin A^{\times \ell}\).
Taking norms of an \(\ell\)-th root of \(\beta\) makes
\((-1)^{\ell-1}a\) an \(\ell\)-th power. Only \(\ell=2,\ i\notin A\)
could escape this contradiction. This requires \(p=2\), since
otherwise the fourth roots of unity are unramified. Now the
algebraic closure is \(A(i)\) and \(A\) contains a primitive
cube root \(\zeta\). The norm of \(\zeta^2+i\zeta\) is
\(\zeta+\zeta^2=-1\). A square root of \(\zeta^2+i\zeta\) in \(A(i)\)
would have norm squaring to \(-1\), again impossible.

Let \(E/B_p\) be finite, and take a finite Galois number field
\(D\) with \(E\subseteq B_pD\). Put \(M=D_v\), using the
chosen place. Under \(D_p=G_{\Q_p}\) and
\(D_p\cap G_D=G_M\) we have
\[
       P_M''\subseteq I''\cap G_D=G_{B_pD}\subseteq G_E.
\]
Thus \(G_E\) is nonabelian. A \(\sigma\in G_{\ReconQ}\)
centralizing it preserves \(E\). This field is henselian for
the chosen valuation, being algebraic over \(K_p\). Two
inequivalent nontrivial rank-one henselian valuations would
be independent and would force separable closedness by
F.\ K.\ Schmidt's theorem
\cite[Theorems~9.40 and 9.44, pp.~238--240]{M149KuhlmannHensel}.
Hence \(\sigma\) preserves the valuation, including its unique
prolongation to \(\overline\ReconQ\)
\cite[Lemma~7.33, p.~191]{ReconKuhlmann}.
It lies in \(D_p\), and some positive power lies in \(G_M\).
That power centralizes \(P_M''\), so is trivial by
\eqref{eq:iiib-wild-central}. Torsion freeness for \(M=\Q_p\)
gives \(\sigma=1\). This proves \eqref{eq:iiib-semilinear}
for \(k=B_p\).

\paragraph{Recovering an affine point function.}
\phantomsection\label{par:iiib-meta-affine}
Keep \(E/B_p\) finite. Take a pinned autoequivalence of \(\mathbb A^1_{E,\ReconEt}\)
over \(BG_E\), with its structural isomorphism. Its actual
geometric point function is
\[
           f(t)=ut+w,\qquad u\in E^\times,\quad w\in E .
\]
This is \cite[F.44, pp.~176--178]{IIIBQuartic} and
\cite[B.121, pp.~237--238]{IIIBAOneCont}. Both arguments use
the same two punctures and the finiteness of the roots of unity
in one number field. We give their common proof, with the
translated classes of Lemma~\ref{lem:iiib-meta-kernel}.

By \cite[Proposition~3.6, p.~18]{ReconCHW} and its application
to the inverse, \(f\) is a \(G_E\)-equivariant bijection of
\(\overline\ReconQ\). Normalize by subtracting \(w=f(0)\)
and dividing by \(u=f(1)-f(0)\), and call the result \(h\).
This is an affine postcomposition over \(E\). Equivariance ensures that
\(h\) and its inverse preserve every finite extension of \(E\).
In a finite
extension \(L/E\) containing \(a,b,x\) pairwise distinct, the
equivalence restricts to the lines punctured at \(a\) and
\(h(a)\). Indeed their geometric points correspond, which
identifies the opens since these are varieties over a field.
Here the finite extension is a slice on both sides, identified
by the relative structure.

For clarity, work first modulo \(p^n\). The Kummer sequence
\cite[Tag~03PK]{M149StacksKummer} on the line punctured at
\(a\) gives the units modulo powers, since the coordinate ring
is a localization of a principal ideal domain. The units are
\(L^\times(T-a)^{\Z}\). Modulo classes from the base the
degree-one group is therefore cyclic of order \(p^n\) with
generator \(\kappa(T-a)\). The equivalence induces an isomorphism
on the quotient and the generators are compatible with all
further scalar extensions. Taking limits and subtracting the
evaluation at \(b\) gives \eqref{eq-recon-unitpuncture} for
\(h\) with a single unit \(\alpha_a\in\Z_p^\times\).
If \(x=a+c(b-a)\) with \(c\in F_p\setminus\{0,1\}\),
use first \(a\), then \(b\), as puncture. Both
\[
      \frac{h(x)-h(a)}{h(b)-h(a)}
       \quad\text{and}\quad
      \frac{h(b)-h(x)}{h(b)-h(a)}
\]
lie in \(W_p\), since \(c,1-c\in W_p\). Thus the first ratio
belongs to \(F_p\). Applying the argument also to the inverse
gives
\[
      h\bigl(a+(b-a)F_p\bigr)=h(a)+(h(b)-h(a))F_p .
\]

The vector space \(\overline\ReconQ\) over \(F_p\) has dimension
at least two since \(I'\ne1\). As in
Proposition~\ref{prop-recon-unitaffine}, two-dimensional
planes suffice. The point \(sx+ty\) for independent \(x,y\)
off the two axes lies on the line joining \(2sx\) and \(2ty\).
Hence planes map onto planes and disjoint lines in them stay
parallel. Parallelograms give additivity for independent pairs.
For \(z\) outside the line of \(x\ne0\), compare \(z=x+(z-x)\)
and \(z-x=z+(-x)\) to obtain oddness. For dependent nonzero
\(x,y\) with \(x+y\ne0\), expand \(h(x+y+z)\) first grouping
\(x+y\) and then \(y+z\). This gives additivity for all pairs.

On a line through zero write
\(h(cx)=\tau_x(c)h(x)\) for \(c\in F_p\) and \(x\ne0\).
For independent directions additivity applied to \(c(x+y)\)
makes \(\tau_x=\tau_y=\tau_{x+y}\). Using a third direction
outside the common line handles dependent directions. Thus the
bijection \(\tau=h|_{F_p}\) works for every \(x\). It is
additive and evaluating \(h(cdx)\) in two ways proves
multiplicativity.

For \(x,y\ne0\) take \(L=E(x,y)\). At the puncture zero use
\(h(1)=1\) to get \(\kappa_L(h(t))=\alpha_0\kappa_L(t)\)
for all \(t\in L^\times\). Apply this to \((x+c)y,x+c,y\)
for rational \(c\ne-x\). By additivity and the fact that \(h\)
fixes rational numbers,
\[
      \kappa_L\bigl(h(xy)/h(y)+c\bigr)=\kappa_L(h(x)+c).
\]
The translated test following Lemma~\ref{lem:iiib-meta-kernel}
gives \(h(xy)/h(y)=h(x)\) unless both values lie in \(F_p\).
In that case \(x\in F_p\) and semilinearity gives the same
identity. Hence \(h\) is a field automorphism. Equivariance
puts it in the centralizer just computed, so \(h\) is the
identity. This gives the claimed coefficients.
This argument determines point values for equivalences.
Theorem~\ref{thm:iiib-cycle} below treats all pinned morphisms
and recovers the morphism of topoi up to unique relative
isomorphism.

\subsection{The generic fibre and the missing sheets of a curve}
\label{sec:iiib-generic-curve}

The calculation with two punctures determines the action on
points. How much more is needed to determine an autoequivalence
of the étale topos? This is a case of the gluing question in
\cite[scans~50--52 and~69]{GrothCote149}. We give the two
directions of the argument of
\cite[F.45--F.46, pp.~178--182]{IIIBQuartic}. The description
of the site works over every field of characteristic zero.
The application to \(B_p\) below exhibits a constraint that
one can obtain before proving the reconstruction theorem.

Let \(X\) be a smooth geometrically integral curve over such a
field \(k\), with function field \(F\). Fix
\(\bar k\subset F^{\mathrm{sep}}\), put \(G=G_F\) and
\(N=\ker(G\to G_k)\). For a geometric point \(x\in X(\bar k)\)
choose a prolongation of the corresponding place to
\(F^{\mathrm{sep}}\) inducing the indicated embedding of its
residue field in \(\bar k\). Denote its decomposition and
inertia groups by \(D_x,I_x\). Other choices at this same
geometric point give \(N\)-conjugate groups.

An autoequivalence over \(BG_k\), up to relative isomorphism,
is determined by the following data, and every such pair occurs.
\begin{itemize}
\item An automorphism \(\alpha\) of \(G\) over \(G_k\), continuous
and taken up to conjugation of the output by \(N\).
\item A \(G_k\)-equivariant permutation \(\theta\) of \(X(\bar k)\)
such that \(\alpha(I_x)\) is \(N\)-conjugate to
\(I_{\theta(x)}\) for each \(x\).
\end{itemize}
The direction is that of the map on points. The generic
inverse image of a \(G\)-set uses the action through \(\alpha\).
In particular the automorphisms fixing every geometric point
inject into \(\operatorname{Aut}_{G_k}(G)/\operatorname{Inn}(N)\),
where \(\operatorname{Inn}(N)\) here denotes conjugations of
\(G\) by elements of \(N\).

\paragraph{The local data.}
Use quasi-compact separated étale schemes over \(X\).
They form a generating site. An equivalence preserves them.
Indeed it preserves constructibility and the splitting of the
diagonal as a summand. The representing étale algebraic space
is therefore separated and hence a scheme, by the argument of
\cite[Theorem~A.8 and Corollaries A.9 and A.11, pp.~36--37]{ReconCHW}.
A finite continuous \(G\)-set \(S\) gives a finite étale
scheme over \(F\). Normalize \(X\) in this scheme, component
by component, and retain the étale locus. Write \(j\) for the
generic inclusion. The resulting scheme represents \(j_*S\).

Indeed the normalization is finite. Locally on an affine of
the curve this follows by bounding the integral closure in the
trace dual of a full lattice of integral elements, using
separability and normality. A map at the generic point from an
étale test scheme extends uniquely to this normalization. Its
integral coordinates are regular since the test scheme is
normal, and uniqueness follows by density and separatedness.
At a closed point of the test scheme the ramification index
over \(X\) is one. Multiplicativity forces the same index
at its image in the normalization. The residue extension is
separable, so the image lies in the étale locus
\cite[p.~22, Dedekind domains]{ser-MilneLEC2013}.
This proves the assertion by adjunction.

With one representative \(x\) of each closed point, the objects
of the generating site are described up to isomorphism by
\begin{equation}\label{eq:iiib-sheet}
  \bigl(S,(B_x)_x\bigr), \qquad
  B_x\subseteq S^{I_x},\qquad D_xB_x=B_x,\qquad
  B_x=S^{I_x}\ \text{for almost all }x .
\end{equation}
Here almost all means outside a finite set. In fact the stalk
of \(j_*S\) is \(S^{I_x}\), since the fraction field of the
strict henselization is the fixed field of \(I_x\).
Also \(D_x/I_x\) identifies with \(G_{\kappa(x)}\), where
\(\kappa(x)\) denotes the residue field of the underlying
closed point \cite[Tag~0BSW, proof]{fer-Stacks}.
Compare the diagram of decomposition groups in
\cite[Example~12.2.2, p.~190]{IIIBBGHEtale}. For a henselian
discrete valuation ring Cornut describes the map of the
closed stalk into the generic stalk, with injectivity in
the separated case \cite[pp.~1--2]{IIIBCornut}. Here we
glue on the curve itself.

For an object \(U\) with generic set \(S\), Zariski's main
theorem \cite[Tag~02LQ, Lemma~37.43.1]{fer-Stacks}
identifies \(U\) with an open in the normalization.
Indeed all components dominate \(X\) by openness, and normality
identifies the integral closure computed in \(U\) with that
in its generic fibre. Thus \(U\) is an open in \(j_*S\)
omitting finitely many closed points. Conversely delete the
closed points corresponding to the omitted \(D_x\)-orbits.
A \(G\)-map of the generic sets induces a map of the maximal
extensions by \(j_*\). It restricts to the designated opens
precisely when it carries each \(B_x\) into the corresponding
subset, and there is at most one such restriction.

\paragraph{The generic action and its compatibility at a point.}
An equivalence preserves the unique generic point and permutes
the nonempty opens. Passing to these opens and identifying
objects and maps after shrinking gives the category of finite
étale \(F\)-schemes. Indeed the preceding construction extends
each object and a generic arrow extends after removing the
finitely many exceptional fibres. Thus we get an equivalence
on finite \(G\)-sets. By Galois theory
\cite[Tag~0BMQ, Proposition~58.3.10 and Lemma~58.3.11]{fer-Stacks}
a choice of comparison of fibre functors gives \(\alpha\).
On \(G_k\)-sets use the specified structural isomorphism.
One can enforce this choice by adjusting any comparison by an
element of \(G\), since \(G\to G_k\) is onto by geometric
integrality. The ambiguity left is precisely \(N\).

The equivariant permutation \(\theta\) is the point function
given by \cite[Proposition~3.6, p.~18]{ReconCHW} and its
application to the inverse. The maximal extension commutes with
the equivalence by its adjunction with generic restriction.
Taking the stalk at \(x\) therefore gives an isomorphism,
natural in every finite \(G\)-set,
\[
                 S^{I_{\theta(x)}} \ \simeq\ S^{\alpha(I_x)} .
\]
This comparison is the identity on sets inflated from \(G_k\).
For a closed subgroup \(J\subseteq G\), evaluation at the
identity coset identifies \(S^J\) with the continuous
\(G\)-maps \(G/J\to S\). The source is the inverse limit of
the finite \(G/(JH)\) over open normal subgroups \(H\).
Applying the natural isomorphism and its inverse to these
finite quotients gives mutually inverse maps of the two
profinite coset spaces. Thus the comparison is
\(s\mapsto g_xs\), where
\[
            \alpha(I_x)=g_x I_{\theta(x)}g_x^{-1}.
\]
It fixes every constant finite \(G_k\)-set, so \(g_x\in N\).

There is no further choice of the image of the subsets in
\eqref{eq:iiib-sheet}. Indeed
\begin{equation}\label{eq:iiib-sheet-normal}
                      N_G(I_x)=D_x .
\end{equation}
The strict henselian fraction field has a henselian discrete
valuation and is not separably closed, since a uniformizer
has no square root. A normalizer transports the valuation
to one of the same rank on this field. Two distinct such
valuations would be independent and force separable closure
\cite[Theorems~9.40 and 9.44]{M149KuhlmannHensel}.
Thus it preserves the valuation and hence its unique
prolongation \cite[Lemma~7.33]{ReconKuhlmann}.
The converse is normality of inertia. In fact the same
argument distinguishes different geometric places up to
\(N\)-conjugacy. Equal inertia groups give the same valuation
by uniqueness on their common fixed field. Restriction to
\(\bar k(X)\) then gives the same geometric point.

\paragraph{Recovering the equivalence.}
Starting with the two data, take the pullback of the generic
action by \(\alpha\), and at \(x\) put \(g_x B_{\theta(x)}\).
By \eqref{eq:iiib-sheet-normal} we have
\(\alpha(D_x)=g_xD_{\theta(x)}g_x^{-1}\). The subset is
therefore stable for the new action of \(D_x\) and independent
of the choice of \(g_x\), since two choices differ on the right
by an element of \(D_{\theta(x)}\). Transport along a change
of representative in a closed orbit gives the same rule by
equivariance. The stabilizers of \(x,\theta(x)\) in \(G_k\)
agree, so the two residue fields in \(\bar k\) coincide.
On their Galois groups the comparison is the identity, by
projection to \(G_k\).

The rule preserves arrows, has the inverse given by the inverse
pair and preserves covering families, since joint surjectivity
can be read at the generic and closed stalks. On constant
objects it gives the specified identity. This gives the
required relative equivalence with point function \(\theta\).
For an equivalence we started with, the naturality of the
stalk comparison for \(U\hookrightarrow j_*S\) forces this
very rule. Generic restriction determines all arrows, so
the identification is natural and extends from the generating
site to the whole topos. Changing \(\alpha\) by an allowed
conjugation gives the natural identification by the action of
the conjugating element itself, trivial on constants.

\paragraph{A cyclic cover tests an exponent.}
\phantomsection\label{par:iiib-cycle-exponent}
Return to an autoequivalence \(\varphi\) over \(BG_E\)
of the étale topos of the affine line over a finite
extension \(E/B_p\). Compose with the inverse of the affine
map found on p.~\pageref{par:iiib-meta-affine}.
The point function is now the identity. Even before using
Theorem~\ref{thm:iiib-cycle}, we can show that the generic
action is the identity on the entire abelianization after
every finite extension of constants
\cite[F.46, pp.~181--183]{IIIBQuartic}.

Fix \(L/E\) finite, \(a\in L\) and an integer \(m>1\).
The slice for \(L\) gives the same pointwise identity.
On the line punctured at \(a\), the class of \(T-a\)
generates geometric \(H^1\) with coefficients in \(\mu_m\).
Indeed the coordinate ring over \(\bar L\) is a localization
of a polynomial ring in one variable, with trivial Picard
group, and its units are constant multiples of powers of
\(T-a\). The same calculation over \(L\) and the Kummer
sequence \cite[Tag~03PK]{M149StacksKummer} give
\begin{equation}\label{eq:iiib-cycle-exponent}
   \varphi^*\kappa_m(T-a)
       =d_m\kappa_m(T-a)+\eta_m,\qquad
   d_m\in(\Z/m)^\times,\quad \eta_m\in H^1(G_L,\mu_m).
\end{equation}
The coefficient is a unit since the equivalence fixes the
constant subgroup and acts invertibly on the quotient.
Evaluation at \(a+1\) kills \(\eta_m\).

Here is the shorter argument at \(p\) from the preliminary
calculation accompanying \cite[F.45]{IIIBQuartic}.
Choose \(z\in L^\times\) which is not a \(p\)-th power.
There is such an element since \(G_L\) is nontrivial pro-\(p\)
and \(L\) contains \(\mu_p\). Its quotient of order \(p\)
gives the required Kummer class. Then \(\kappa_{p^n}(z)\)
has order \(p^n\) for every \(n\), since as a character
its reduction mod \(p\) is onto. Evaluation at \(a+z\)
forces \(d_{p^n}=1\). This test gives nothing at primes
different from \(p\), for the same pro-\(p\) reason.

For arbitrary \(m\), use instead the cover
\[
                        T=U^m+a .
\]
It is cyclic on function fields since \(\mu_m\subset L\).
The subgroup \(H=G_{L(U)}\) of \(G_{L(T)}\) is the
kernel of the surjective character in
\eqref{eq:iiib-cycle-exponent}. Consequently the generic
automorphism \(\alpha\) preserves \(H\), acting on the deck
quotient by the \(d_m\)-th power.

We spell out why the restriction defines an equivalence on
the whole affine \(U\)-line, including \(U=0\). For any
finite geometric place upstairs choose a prolongation and
write \(I\) for inertia at its image downstairs, using that
same prolongation. Inertia upstairs is \(H\cap I\), by the
definition using the residue field in the common separable
closure. As \(\alpha\) transports \(I\) by geometric
conjugation, it takes this intersection to inertia at a place
above the same geometric point downstairs. The geometric
conjugacy class upstairs determines that place uniquely,
by the argument following \eqref{eq:iiib-sheet-normal}
applied to \(L(U)\). The construction is independent of the
prolongation since \(\alpha\) preserves the geometric kernel
in \(H\). Applying it to \(\alpha^{-1}\) gives the inverse
permutation. Conjugation by elements of \(H\) projecting to
\(G_L\) gives equivariance. The two data thus give an
equivalence as above without a choice of point at infinity.

Its point function \(b\) satisfies \(b(u)^m=u^m\) and fixes
zero. By the affine calculation already proved,
\(b(u)=c u\) for \(c\in\mu_m\). On the other hand
conjugation on the inertia classes upstairs by a lift of a
deck transformation gives its permutation of the places.
Applying \(\alpha\) gives
\[
                  b(\zeta u)=\zeta^{d_m} b(u)
                  \qquad(\zeta\in\mu_m).
\]
Using inverse rotations throughout gives the same formula.
Taking \(u=1\) shows \(d_m=1\).

Any \(r\in L(T)^\times\) splits into a constant and powers
of linear factors after extending constants by a finite
Galois extension \(L'/L\). The same proof over \(L'\)
shows that \(\varphi^*\kappa_m(r)-\kappa_m(r)\) vanishes
there on the open where \(r\) is regular and invertible.
As a character of the fundamental group of that open it thus
factors through \(\operatorname{Gal}(L'/L)\).
Evaluation at any \(L\)-point of the open recovers this
constant character and gives zero. Such a point exists since
\(L\) is infinite. Every class in \(H^1(G_{L(T)},\mu_m)\)
comes from a rational function. Since \(\mu_m\subset L\),
these are all the characters into a cyclic group of order
\(m\). They separate points of the profinite abelianization
as \(m\) varies.

\paragraph{The point at infinity.}
All the finite inertia exponents are one, since \(T-a\)
is a uniformizer at \(a\) after a suitable extension of
constants. To include infinity one can use Koenigsmann's
birational argument
\cite[preprint, Theorem~4.1, Remark~4.2 and Corollaries
4.3 and 4.5, pp.~15--18]{IIIBKoenigsmann2005}.
The field \(L\) is neither separably closed nor real closed.
It has a rank-one henselian valuation of mixed characteristic
\((0,p)\) and \(p\) divides the order of its absolute Galois
group. Indeed it is algebraic over the strictly henselian
field \(K_p\), contains all roots of unity and \(G_L\)
is open in the infinite pro-\(p\) group \(I''\) of
p.~\pageref{par:iiib-meta-model}.

Here is the precise use of the criterion. At infinity the
decomposition group is split over \(G_L\), by acting on
coefficients and fixing compatible roots of \(1/T\).
The image of its section under \(\alpha\) normalizes a
copy of \(\widehat{\Z}\) in the geometric kernel, the image of
inertia. Theorem~4.1 and Remark~4.2 place this copy in the
inertia at a rational place. In the proof the valuation
criterion of Koenigsmann \cite[Theorem~1]{IIIBEncoding},
in the form recalled by Jahnke and Koenigsmann
\cite[Theorem~7.4, p.~16 of the Oxford text]{IIIBJK},
gives a henselian valuation on the fixed field of the
transported decomposition group. The \(p\)-Sylow subgroup
has a nontrivial abelian normal subgroup and maps onto
the nontrivial torsion-free pro-\(p\) group \(G_L\).
It contains the \(p\)-part of inertia, so is neither
procyclic nor prodihedral. The other Sylow subgroups are
procyclic. Tame branching at \(p\) gives residue
characteristic different from \(p\). The restriction to
\(L\) is henselian, since \(L\) is relatively algebraically
closed in the fixed field. It must be trivial, by the
rank-one mixed characteristic condition and the
two-valuation argument. Indeed a finer valuation would
still give \(p\) positive value, and the rank-one valuation
has no proper nontrivial coarsening. This forces a place
of the curve. The residue place on the curve is rational
since the transported section projects onto \(G_L\).

The place cannot be finite. Otherwise applying the inverse
would put inertia at infinity inside a finite inertia group.
Such an inclusion forces the same place, since the rank-one
henselian valuation of the smaller fixed field prolongs to
the larger and is unique there. Applying the same argument
to the inverse gives equality up to conjugacy at infinity.
Indeed a closed subgroup contained in a conjugate of itself
coincides with that conjugate, by passage to finite quotients
\cite[Lemma~5.16, p.~97]{IIIBHMT2025}.
The valuation of \(T-a\) at infinity is \(-1\), so the
same Kummer characters give exponent one there too.
Koenigsmann's Corollary~4.5 recovers the open-curve quotients.
Its final implication assumes a fundamental-group
isomorphism theorem for an open curve.

\paragraph{What remains after abelianization.}
\phantomsection\label{par:iiib-partial-conj}
An elementary example in \cite[p.~183]{IIIBQuartic}
shows the limitation. In the free pro-\(p\) group on \(x,y,z\)
conjugate \(x,y\) by \(xy\) and fix \(z\). This fixes \(xy\),
so conjugation of the first two by \((xy)^{-1}\) inverts
the operation. All four peripheral classes, including that
of \((xyz)^{-1}\), are preserved, as is abelianization.
Yet the automorphism is outer. Map the generators to the
three basis elements of the first factor of
\(\Z_p^3\times\Z_p^3\) with multiplication
\[
  (a,c)(b,d)=\bigl(a+b,c+d+(a_i b_j)_{i<j}\bigr).
\]
Bilinearity gives associativity, and reduction modulo \(p^n\)
exhibits a pro-\(p\) group also at two. Commutators have
coordinates \(a_i b_j-a_j b_i\). A conjugator acting as
required on \(x,y\) must have first coordinates \((1,1,0)\).
It then changes \(z\) in both central coordinates involving
the third index. This contradicts innerness already in the
displayed quotient. No compatible action on all covers or
on the arithmetic group follows from this example.

There is also a limitation on importing birational theorems.
In \cite[Theorems A(i) and E(i), Definition~1.1(iii),
Proposition~2.6 and Theorems~3.7 and~4.15]{IIIBTsuBir}
Tsujimura imposes Kummer faithfulness for abelian varieties
at a nonempty set \(\Sigma\) of primes. This is used in
passing from the kernel on Jacobian points to principal
divisors up to a factor prime to \(\Sigma\). The last step of
Theorem~3.7 uses the compatible recovery of functions also
on finite covers. Over \(B_p\) the stated divisibility
condition fails for every \(\Sigma\). For \(\ell\in\Sigma\)
different from \(p\), the image of \(I''\) on the
\(\ell\)-adic Tate module of an elliptic curve is finite.
Its intersection with the principal congruence kernel is
both pro-\(p\) and pro-\(\ell\), hence trivial. A finite
extension then makes all the \(\ell\)-power torsion rational.
For \(\Sigma=\{p\}\) the action of \(I''\) on the Tate module
of the curve on p.~\pageref{par:iiib-tate-no-lift} is already
trivial. In either case nonzero points of the indicated
primary torsion are divisible by every product of primes
in \(\Sigma\) and are not of order prime to \(\Sigma\).

Likewise the commensurator result of Hoshi, Mochizuki and
Tsujimura \cite[Theorem~6.8, pp.~113--114]{IIIBHMT2025}
assumes their TKND-AVKF condition. Theorem~5.15 uses the
QAA condition of Definition~5.12. Its parts (ii) and (iii)
call for cohomological control on proper covers and a
compatible family of function fields. The character calculation
by itself supplies neither. Over \(E\) the stronger conclusion
that our normalized equivalence is isomorphic to the identity
will instead follow from Theorem~\ref{thm:iiib-cycle}.
The identity on points forces the recovered regular function
to be \(T\), by density.

\subsection{Which covers are determined by the rational curves?}
\label{sec:iiib-rational-covers}

There are two different ways to use a cover of the line.
One can ask whether its isomorphism class is fixed, or ask
for an isomorphism which realizes the given permutation of
the points of \emph{each fibre}. The second question is the
one needed for passing to a further cover.

Keep \(E/B_p\) finite and let \(\varphi\) be a pinned
autoequivalence over \(BG_E\) of the étale topos of the affine
line, with the identity as point function. Write \(X\) for any
nonempty open of the line. It is fixed by \(\varphi\).
For a quasi-compact separated étale scheme \(Y\) over \(X\)
put \(Y'=\varphi^*Y\). The slice equivalence gives a bijection
\[
             Y'(\bar E)\longrightarrow Y(\bar E)
\]
over \(X(\bar E)\), natural in \(Y\) and equivariant for \(G_E\)
\cite[Proposition~3.6]{ReconCHW}. Here \(\bar E=\overline\ReconQ\).

\paragraph{Rational components.}
If the smooth projective completion of each geometric component
of \(Y\) has genus zero, this bijection comes from a unique
\(X\)-isomorphism
\begin{equation}\label{eq:iiib-sheet-map}
                     a_Y:Y'\xrightarrow{\ \sim\ }Y .
\end{equation}
This holds also after every finite extension of constants.
We give the argument of \cite[F.47, pp.~183--185]{IIIBQuartic}.

Split the components by a finite Galois extension of constants
and first work with one geometrically connected component,
again writing \(E\) for the field. Its partner is geometrically
connected too. On the generic sets the geometric kernels have
the same orbits, since \(\alpha\) induces the identity on the
group of constants. Let \(C'\) and \(C\) be the respective
smooth completions, finite over \(\mathbb P^1_E\).
Equivalently they are the normalizations of the projective line
in the two function fields
\cite[Tag~0BXX, Theorem~53.2.6]{fer-Stacks}.

Choose a generic sheet of \(Y\) with stabilizer \(H\) in
\(G_{E(T)}\). Its partner has stabilizer
\(H'=\alpha^{-1}(H)\). At a prolongation of any geometric
place downstairs with inertia \(I\), the inertia upstairs for
\(H'\) is \(H'\cap I\). Its image under \(\alpha\) is
\(H\cap\alpha(I)\), again inertia over the same place,
including at infinity by the preceding argument. These
intersections describe all places on the two completions.
Taking conjugacy classes by the respective geometric kernels
and using \eqref{eq:iiib-sheet-normal} gives a bijection
\[
                 h:C'(\bar E)\longrightarrow C(\bar E).
\]
Indeed two choices above the same geometric place on \(C'\)
differ by its geometric Galois group. Equality of inertia
classes on \(C\) distinguishes its geometric places, and the
inverse construction is given by \(\alpha^{-1}\). Lifts in
\(H'\) of elements of \(G_E\) give equivariance. On the opens
this is the actual slice bijection. A point above \(x\) is
an inertia-fixed sheet in the subset in \eqref{eq:iiib-sheet},
and transporting that sheet uses the very same conjugation of
inertia. Explicitly, write the generic set as \(G/H\), where
\(G=G_{E(T)}\), and take the sheet \(uH\) of the pullback,
with \(u\) geometric. Such a representative exists since \(H\)
maps onto \(G_E\). Under \(\alpha\) the inertia at this sheet
becomes
\[
     H\cap u^{-1}\alpha(I_x)u
        =H\cap u^{-1}g_x I_x g_x^{-1}u .
\]
This is the inertia of the sheet \(g_x^{-1}uH\) on \(Y\),
exactly the inverse of the stalk comparison \(s\mapsto g_xs\).
In particular \(h\) takes \(Y'\) onto \(Y\) on points.

The geometric ramification indices of the completed maps agree,
being the indices of these intersections in the corresponding
inertia groups. Thus the genera agree by Riemann--Hurwitz in
characteristic zero \cite[Tag~0C1B, \S53.12]{fer-Stacks}.
Equivalently one can divide each geometric generic group by
the closed normal subgroup generated by all these inertia groups.
Indeed the finite covers of the complete curve are étale
precisely when their generic sets have trivial inertia at every
place. The resulting geometric fundamental group has
abelianization of rank \(2g\) over \(\widehat{\Z}\)
\cite[Exp.~XIII, Corollaire~2.12]{SGA1}.

After another finite extension choose corresponding rational
points \(c',c\). Each gives a degree-one linear system
identifying the curve with the projective line, with that
point at infinity \cite[Tag~0C6L, Proposition~53.10.4]{fer-Stacks}.
The isomorphism \(H'\to H\), restricted over the enlarged
constants, transports inertia on the two affine lines left
after removing \(c',c\). The converse in
Section~\ref{sec:iiib-generic-curve} therefore realizes \(h\)
on these affine lines as the point function of a relative
equivalence. In those coordinates it is affine by
p.~\pageref{par:iiib-meta-affine}. It extends to a projective
isomorphism taking \(c'\) to \(c\), so realizes all of \(h\).

Restrict to the indicated opens and put the components together.
The composites to \(X\) agree on geometric points and hence
as maps, since the source is reduced of finite type and the
target separated. The same argument proves uniqueness and
naturality in all arrows between objects admitting such
isomorphisms. Enlarge the chosen extension to a finite Galois
one. By equivariance each conjugate gives the same isomorphism
on the union, so finite Galois descent gives
\eqref{eq:iiib-sheet-map} over the original field.

\paragraph{A test on a nonabelian quotient.}
Take the word operation of p.~\pageref{par:iiib-partial-conj}
which conjugates \(x,y\) by \(xy\) and fixes \(z\), this time
on the free \emph{profinite} group on the three generators.
It preserves the classes of all four peripheral generators,
including \(w=(xyz)^{-1}\), and fixes abelianization.
On a four-punctured projective line with infinity among the
punctures, send
\[
              (x,y,z,w)\longmapsto
              \big((12),(23),(12),(13)\big).
\]
The product is one and the group is \(S_3\). The presentation
of \cite[Exp.~XIII, Corollaire~2.12]{SGA1} gives a connected
geometric cover of degree three. Its genus satisfies
\(2g-2=-6+4=-2\). The cover descends to a finite extension
of constants by finite presentation. Yet the word operation
moves it. A simultaneous conjugator would centralize the last
two transpositions and so be the identity, whereas the first
transposition changes. Thus this action cannot come from
\(\varphi\). The test in \cite[p.~185]{IIIBQuartic} concerns
the specified profinite word. Since \(S_3\) is never a
\(p\)-group, it leaves open what can be detected from the
pro-\(p\) action alone.

\paragraph{From a rational cover to its Galois closure.}
\phantomsection\label{par:iiib-lattes}
We follow \cite[F.48, pp.~185--190]{IIIBQuartic}. The comparison
\eqref{eq:iiib-sheet-map} passes to finite fibre products,
since inverse image preserves finite limits and the projections
determine a point. It passes to open subschemes, including
components, since the comparison on points identifies the two
opens. For a finite group acting on a finite étale object over
\(X\) it passes to the quotient. Indeed the action arrows
correspond by naturality. The quotient is finite étale, as
one sees by trivializing the finite sets étale locally.
It is their coequalizer for the action, which inverse image
preserves, and the map to it is surjective on geometric points.
Thus the descended comparison still has the prescribed point
function.

In particular, given a connected finite étale cover of degree
\(d\), take the open and closed part of its \(d\)-fold product
over \(X\) where all entries are distinct. A point is an
ordering of the sheets. Its stabilizer in the fundamental
group is the kernel of the permutation representation.
A component therefore gives the Galois closure, and every
intermediate cover is its quotient by a subgroup. This explains
why the pointwise comparison on the original cover suffices
for all these covers at once.

\paragraph{Abelian covers of arbitrary genus.}
Over a finite extension of constants split the components
and branch points. A cyclic function field extension of
degree \(m\) has, by Kummer theory, an equation
\[
             y^m=\prod_i(T-a_i)^{e_i},\qquad 0<e_i<m .
\]
Here one removes \(m\)-th powers and extracts one constant
root, enlarging the constants if necessary. The \(a_i\) are
distinct and exactly the finite branch values. Indeed the
displayed orders force ramification there, and at other finite
points one takes a root of a unit. Over the complement in the
affine line take the product of the rational covers
\(u_i^m=T-a_i\). It is connected with group \(\prod_i\mu_m\).
For instance, tame inertia at \(a_i\) fills the \(i\)-th
factor and is trivial in the others. The map
\(y=\prod_i u_i^{e_i}\) gives the quotient by the kernel of
the character \((\zeta_i)\mapsto\prod_i\zeta_i^{e_i}\).
The character is surjective because the cyclic cover still
has degree \(m\) geometrically.

For a finite abelian Galois group choose cyclic quotients
whose kernels intersect trivially. A component of the product
recovers the original cover, since the stabilizer of the tuple
is the intersection of its stabilizers. The cyclic subcovers
branch only over branch values of the original map. Since
in a Galois cover all points over a branch value ramify,
restriction now gives every étale open in the source over the
affine line. Unique pointwise comparisons descend as before.
In particular, for a connected cyclic torsor comparison with
any other isomorphism over the base gives a single deck
transformation. One cannot choose a different rotation in
each fibre.

\paragraph{Galois covers with source of genus one.}
Let \(\pi:A\to\mathbb P^1\) be such a cover, with \(A\)
smooth and geometrically integral. Make the choices of points,
automorphisms and torsion below over a finite Galois extension
of constants. With an origin on \(A\), each automorphism is
a translation followed by an automorphism of the elliptic
curve as a group. The latter group is cyclic in characteristic
zero \cite[IV, Proposition~7.13 and Remark~7.18,
pp.~140--141]{sel-MilneEC2}. In Weierstrass coordinates its
elements scale \(x,y\) by the square and cube of a root of
unity. The possible orders of the group are \(2,4,6\).

Let \(T_0\) be the translation subgroup of the deck group.
It is normal, and the quotient map \(\lambda:A\to B=A/T_0\)
is an étale isogeny of degree \(d=|T_0|\). Indeed translations
act freely, so \(B\) has genus one by Riemann--Hurwitz, and
the group law descends. Put \(H=\operatorname{Gal}(\pi)/T_0\).
It is cyclic by the description just given, and
\[
                 \pi=\pi_B\circ\lambda,\qquad
                 \pi_B:B\to B/H=\mathbb P^1 .
\]
A generator of \(H\) acting on \(B\) has the form
\(P\mapsto h(P)+t\) with \(h\ne1\), since a quotient by
translations would still have genus one. The endomorphism
\(1-h\) is nonzero and hence surjective, so the generator
has a fixed point. Take this point and a preimage as origins
on \(B\) and \(A\). Then \(H\) acts by group automorphisms
of \(B\).

Choose \(n\ge3\) divisible by \(d\) with
\(n^2>\deg(1-h)\) for every nonidentity \(h\in H\).
Multiplication by \(n\) on \(B\) is étale of degree \(n^2\)
\cite[author version, Theorem~8.2, pp.~13--14]{ThetaMilne}.
It commutes with \(H\), so induces a map \(f_n\) on the
projective line satisfying
\[
                    f_n\circ\pi_B=\pi_B\circ[n]_B .
\]
This is the Lattès construction. Compare Milnor
\cite[v1, Theorem~1.1 and Lemma~2.1, pp.~2--3]{IIIBMilnorLattes}
for the complex quotient and the local degrees.
The branch values of the composite are those of \(\pi_B\),
also those of \(\pi\), since \([n]_B\) and \(\lambda\)
are étale and surjective.

The composite has \(n^2|H|\) distinct deck transformations
\(P\mapsto h(P)+u\), for \(u\in B[n]\) and \(h\in H\).
This is its degree, so it is Galois with group
\(B[n]\rtimes H\). Its quotient by \(H\) is the cover
\(f_n\). The intersection of the conjugates of \(H\) is
trivial. An element \(h\) in the intersection must fix every
\(u\in B[n]\), by conjugating by translations. For \(h\ne1\)
this contradicts the choice of \(n\). Thus over the branch
complement the composite is precisely the Galois closure of
a rational cover.

Finally \([d]_A\) is constant on the fibres of \(\lambda\).
The resulting map \(\lambda^\vee:B\to A\) is the dual isogeny,
since \(\lambda^\vee\lambda=[d]_A\) and, by surjectivity,
\(\lambda\lambda^\vee=[d]_B\). Hence
\[
              \pi\circ\lambda^\vee\circ[n/d]_B
                         =\pi_B\circ[n]_B .
\]
So \(\pi\) itself is an intermediate cover, as required.
In the quadratic case choose a ramification point as origin.
Then \(H=\{1,-1\}\), \(d=1\) and \(n=3\) suffices.
The rational cover of degree nine has Galois closure of
degree eighteen. Conjugating inversion by translation by
\(u\ne0\) in \(B[3]\) gives \(P\mapsto -P+2u\), displaying
the trivial intersection directly.

\paragraph{A cubic cover with source of genus one.}
\phantomsection\label{par:iiib-trigonal}
A cubic with cyclic geometric monodromy is already covered by
the abelian argument. Suppose the geometric monodromy is
\(S_3\). We need a rational cover whose Galois closure
dominates this particular cubic, with its given branch points.

Recillas treats the simply branched case in
\cite[Proposition~3(b) and Theorem~1, pp.~61--62]{IIIBRecillas73}
and includes branch cycles of length three in
\cite[Remark and Propositions~1--2, pp.~11--13]{IIIBRecillas74}.
His map from quartic to cubic covers uses the action
\[
 q:S_4\longrightarrow S_3
\]
on the three partitions of four letters into pairs. Choosing
one of the pairs gives a double cover of the cubic. With
only transpositions and three-cycles upstairs this double
cover is unramified. Indeed on the six pairs these two types
act as two transpositions and two three-cycles respectively,
giving twice the total ramification downstairs. Compare
Recillas and Rodríguez
\cite[\S9.1, Remark~9.13, p.~56]{IIIBRecillasR}.
We use the covering construction only. The identification of
polarized abelian varieties in their Theorem~9.15 plays no role.

Fix the ordered branch generators for the cubic. If \(a\)
are transpositions and \(b\) are three-cycles, then
Riemann--Hurwitz, the sign of the product and generation give
\[
            a+2b=6,\qquad
            (a,b)=(6,0),\ (4,1)\ \text{or}\ (2,2).
\]
Here is Recillas's count for this situation, keeping the
labelling of the cubic fixed as in
\cite[F.48, pp.~188--189]{IIIBQuartic}. We give the
product condition for any ordering, including when the last
two transpositions are equal.

Identify the four letters with the affine plane on
\(V=\mathbb F_2^2\). Its affine group has order \(4\cdot6=24\),
so gives \(S_4\). The three partitions are the three directions.
Thus \(q\) takes the linear part, with kernel \(V\).
Write the cubic tuple as \(g_1,\ldots,g_r\) in
\(\operatorname{GL}(V)\) with product one. A lift of \(g_i\)
has the same permutation index, the number of letters minus
the number of cycles, precisely when it has a fixed letter.
Indeed a transposition must lift to a transposition and a
three-cycle to a three-cycle. Hence the lifts sought are
\[
         x\longmapsto g_i x+v_i,\qquad
         v_i\in(1-g_i)V .
\]
There are two choices for a transposition and four for a
three-cycle, giving \(2^{a+2b}=64\) tuples. Their product
is translation by
\[
               \sum_{i=1}^r (g_1\cdots g_{i-1})v_i .
\]
This linear map onto \(V\) has rank two. A three-cycle alone
supplies both directions. If all entries are transpositions,
use the first and the first one different from it. The prefix
before the latter is a power of the former, hence preserves
the first line and carries the second to a different line.

There are therefore sixteen lifts with product one. For each
the group generated projects onto \(S_3\). Its intersection
with \(V\) is either \(V\) or zero by irreducibility. In the
latter case it has order six and fixes a letter. Indeed its
normal subgroup of order three has a unique fixed letter.
Each of the four point stabilizers maps isomorphically to
\(S_3\) and gives exactly one such tuple. The other twelve
generate \(S_4\). A conjugation preserving the labelled cubic
has linear part in the centre of \(S_3\), hence is a
translation. These four translations act freely on generating
tuples, since the centre of \(S_4\) is trivial. Thus the
twelve lifts give \emph{three} classes, in agreement with
\(2^{6-4}-1\) in Recillas's Proposition~2.

One can also check the size of the finite calculation in
\cite[p.~189]{IIIBQuartic}. Among the \(5^4+5^5+5^6=19\,375\)
ordered tuples of nonidentity elements, choose the positions
and entries of the three-cycles and all but one transposition.
The product condition forces the remaining entry, necessarily
odd. This gives
\[
             \binom{a+b}{b}2^b3^{a-1}
\]
tuples for the chosen pattern. Generation excludes just the
three constant tuples in the case \(b=0\). Thus the counts in
lengths four, five and six are respectively \(72,270,240\).
For each of these \(582\) tuples the enumeration tests all
\(64\) lifts, multiplying in order and closing the identity
under right multiplication by the lifted entries until the set
stops growing. The test for generation is size \(24\).
Conjugation on the three nonidentity double transpositions
gives the same quotient \(q\), since each determines a partition.

Apply \cite[Exp.~XIII, Corollaire~2.12]{SGA1} with the
\emph{same} geometric branch generators and a generating lift.
The cover on four letters has
\(2g-2=-2\cdot4+6=-2\). In its Galois closure the subgroup
\(q^{-1}(\operatorname{Stab}(1))\), with \(1\) a cubic letter,
gives the original cubic, since the whole permutation
representation agrees. Equivalently, one can use Riemann
existence over \(\mathbb C\)
\cite[Exp.~XII, Théorème~5.1]{SGA1}.
On the punctured line base change from \(\overline\ReconQ\)
to \(\mathbb C\) induces an equivalence on finite étale
covers by \cite[Exp.~XIII, Proposition~4.6(a)]{SGA1}.
Take the second factor to be \(\operatorname{Spec}\mathbb C\).
Resolution in dimension at most one suffices, and in
characteristic zero all finite quotients occur. Full faithfulness
recovers the action, the quotient and the isomorphism to the
given cubic. The finite diagram descends to a finite extension
of \(E\). Restricting to the affine line and deleting the
branch values gives \eqref{eq:iiib-sheet-map} there.

There is one point to restore above each finite branch value
with transposition inertia if the étale open in the source
retains that sheet. The isomorphism on the dense open extends
to an isomorphism of smooth completions over the base by
\cite[Tag~0BXX, Lemma~53.2.2]{fer-Stacks}, applied in both
directions. It preserves the indices in the fibre. There is
exactly one point of index one there, so it must agree at
that point with the slice bijection, which identifies the
retained étale sheets. Above a three-cycle there is no such
sheet. This proves the assertion for arbitrary étale
restrictions, with descent by uniqueness as before.

\paragraph{Why this argument stops.}
A rational curve cannot dominate a curve of positive genus,
by extension to the smooth completions and Riemann--Hurwitz.
Even allowing the products, components, Galois closures and
quotients just used over the given base, the resulting covers
are not cofinal. Their geometric function fields all lie in
finite composita of Galois closures of rational covers.
The group of such a compositum projects onto each factor.
The kernel of projection onto the first \(r-1\) factors
embeds as a normal subgroup of the last. Induction therefore
introduces no new simple composition factor.

By Guralnick \cite[Theorem~1.1, pp.~2--3]{IIIBGuralnick}
only finitely many nonabelian nonalternating simple groups
occur among the factors of monodromy groups at bounded
source genus in characteristic zero. On
p.~\pageref{cl-par:small-groups} we give the two generators
for infinitely many simple groups outside this finite list,
and the additional classification used to single out
\(\operatorname{PSL}_2(\mathbb F_{47})\) for genus zero.
Each excluded group gives a Galois cover of the
three-punctured line by the same presentation. Domination
would make that group a quotient of one of the compositum
groups, which is impossible. This limits the method.
The question about the whole topos over \(E\) is answered
by Theorem~\ref{thm:iiib-cycle}.

\paragraph{What can be recovered on an elliptic cover?}
\phantomsection\label{par:iiib-elliptic-slice}
We now ask for the action on the characters of the
\emph{function field of the cover}. The argument of
\cite[F.49, pp.~190--192]{IIIBQuartic} gives the following
conclusion before using the general reconstruction theorem.
If \(\pi:C\to\mathbb P^1_E\) is Galois with smooth
geometrically integral source of genus one, then for every
finite \(L/E\) and every \(m\ge1\) the induced action fixes
\[
                        H^1(G_{L(C)},\mu_m).
\]
Here we identify the two function fields by extending
\eqref{eq:iiib-sheet-map} from the complement of the branch
values and infinity. We must first show that the resulting
identification of points on the completions agrees with the
one given by the generic group. Agreement on the open alone
would not justify taking residues at a missing point.

For this purpose increase \(n\) in the construction on
p.~\pageref{par:iiib-lattes} so that
\[
                n^2>\sum_{1\ne h\in H}\deg(1-h).
\]
For \(t\in B[n]\) let \(\tau_t\) denote translation by \(t\).
The quotients of \(B\) by the conjugates
\(\tau_tH\tau_{-t}\) are rational and their maps jointly
separate all geometric points of \(B\). Indeed, for distinct
\(z,z'\) to agree in such a quotient requires
\[
                     z'=h(z)+(1-h)t
\]
for some \(h\ne1\). Each \(h\) accounts for at most
\(\deg(1-h)\) values of \(t\). Hence some quotient
distinguishes \(z,z'\).

The point bijections given by inertia commute with these
quotient maps, since restriction of places amounts to taking
the class of the same prolongation downstairs. The scheme
isomorphisms commute with the maps on the open by naturality,
hence also on the completions. On each rational quotient
the two point comparisons agree even at the boundary, by
the construction with \(c',c\). Separation gives the
agreement on \(B\), and surjectivity of the intermediate
map \(B\to C\) gives it on \(C\).

\paragraph{An integral character.}
Fix a prime \(\ell\). The field \(L\) contains \(\mu_\infty\),
so a system of compatible \(\ell\)-power roots of \(f\)
defines a continuous character
\(\kappa_{\ell^\infty}(f)\) with values in \(\Z_\ell(1)\).
For a covering curve \(X\) with the two point comparisons
identified as above, let \(\alpha_X^*\) denote the induced
pullback on generic characters. An inner change has no
effect. Work first over \(\bar E\), writing
\[
             b_X(f)=\alpha_X^*\kappa_{\ell^\infty}(f)
                          -\kappa_{\ell^\infty}(f),
             \qquad f\in\bar E(X)^\times .
\]
Each finite set of choices of coefficients, points and maps
can be made over one finite extension of constants. The
geometric action is obtained by restriction to the geometric
kernel, which is unchanged on passing to such an extension.

The character \(b_X(f)\) belongs to the free module
\(H^1(X_{\bar E},\Z_\ell(1))\) of the smooth proper curve.
Indeed, a Kummer character on geometric inertia has exponent
\(\operatorname{ord}_x(f)\). One writes \(f\) as a power of
a uniformizer times a unit and takes roots of the unit in the
strict henselization. The exponent of the action on inertia
downstairs is one, hence also on the finite-index subgroup
upstairs. In the identification of the two curves the point
and ramification index match, so the two valuations give the
same exponent. Changing the prolongation causes no ambiguity,
since the decomposition group acts on inertia by the
cyclotomic character, trivial here. Thus the difference
kills every inertia group and factors through the proper
geometric fundamental group, as in the computation of genus
above. This proves the assertion integrally.

\paragraph{Averaging on an elliptic curve.}
Choose an origin over \(\bar E\) and denote the resulting
elliptic curve by \(A\). Write \(A_n\) for the curve with
covering map \(\pi\circ[n]\), and \(b_n\) for its difference
of characters. This composite is again Galois. Each deck
transformation \(P\mapsto h(P)+t\) of \(\pi\) lifts in
\(n^2\) ways to \(P\mapsto h(P)+s\) with \(ns=t\).
This accounts for its entire degree. Hence the argument at
the missing points applies to every \(A_n\).
The arrows \([n]:A_n\to A_1\) and
\(\tau_t:A_n\to A_n\), \(t\in A[n]\), are all over the
given rational base. Naturality on the open gives
\[
      b_n(f\circ[n])=[n]^*b_1(f),\qquad
      b_n(\tau_t^*h)=\tau_t^*b_n(h).
\]
On proper geometric \(H^1\), translations act trivially and
\([n]^*\) acts by \(n\). Over the complex numbers translation
is homotopic to the identity and multiplication by \(n\)
acts by \(n\) on the period lattice. For the comparison on
finite characters use \cite[Exp.~XII, Théorème~5.1 and
Exp.~XIII, Proposition~4.6(a)]{SGA1}, then take the inverse
limit.

Write \(\operatorname{div}(f)=\sum_i m_i[P_i]\) and
suppose first that some \(m_j=\pm1\). Choose \(nQ_i=P_i\).
The sum \(s=\sum_i m_i Q_i\) lies in \(A[n]\), since
\(\sum_i m_iP_i=0\). Replace \(Q_j\) by \(Q_j-m_js\).
Now \(\sum_i m_i[Q_i]\) has degree zero and sum zero,
hence is principal by the identification of \(A\) with
\(\operatorname{Pic}^0(A)\)
\cite[I, Proposition~4.10, pp.~32--33]{sel-MilneEC2}.
Let \(h\) have that divisor. Comparing divisors gives
\[
        f\circ[n]=c\prod_{t\in A[n]}\tau_t^*h,
        \qquad c\in\bar E^\times .
\]
A constant has zero geometric character. It follows that
\begin{equation}\label{eq:iiib-elliptic-average}
          n b_1(f)=[n]^* b_1(f)
             =\sum_{t\in A[n]}\tau_t^* b_n(h)=n^2 b_n(h).
\end{equation}
Cancel \(n\) in the free \(\Z_\ell\)-module. Taking
\(n=\ell^r\) for all \(r\) gives \(b_1(f)=0\).
For general \(f\), subtract a constant from a degree-two
function to obtain \(q\) with two simple zeros away from
\(\operatorname{supp}(\operatorname{div}(f))\). Avoid its
branch values and the images of that finite support.
Apply the result to \(fq\) and \(q\) and subtract.

\paragraph{Descent without a rational point.}
\phantomsection\label{par:iiib-constant-norm}
For any geometrically integral covering curve \(C\) over
\(L\) as above, once \(b_C(f)=0\) the original difference
on \(G_{L(C)}\), for \(f\in L(C)^\times\), is inflated
from an actual continuous character
\(\gamma:G_L\to\Z_\ell(1)\). We use the whole character
before reducing modulo any power of \(\ell\).

For a finite extension \(K/F\) under consideration,
corestriction sends the Kummer character of \(f\) to
the character of \(N_{K/F}f\). To see this at level
\(m=\ell^r\), choose representatives \(s_i\) for \(G_F/G_K\)
and \(v^m=f\). A root of the norm is \(\prod_i s_i v\).
Write \(\sigma s_i=s_{j(i)}h_i\) with \(h_i\in G_K\).
Dividing its transform by the root gives the product of
the Kummer character values on the \(h_i\), precisely
corestriction since the coefficients are constant. The same
formula shows that corestriction commutes with our actions.
The isomorphism of covers identifies the subgroups over the
base up to conjugacy, so one transports the representatives
as well. For a character restricted from \(G_F\) the sum
of its values on the \(h_i\) is \([K:F]\) times its value
on \(\sigma\), by cancellation of the representative terms.

Apply this with \(K=L(C)\), \(F=L(T)\). The norm has fixed
character by the rational calculation following
\eqref{eq:iiib-cycle-exponent}. Corestriction of the
difference is therefore zero. It is also the inflation of
\([K:F]\gamma\). Since \(G_F\to G_L\) is surjective and
\(\Z_\ell(1)\) torsion-free, \(\gamma=0\), even if
\(\ell\mid[K:F]\). This proves the assertion for genus one,
including before choosing any origin over \(L\).
Reducing and combining the primes gives every finite
character by Kummer theory, thus the identity on the
abelianization of \(G_{L(C)}\). This fixes the cyclic covers
as objects. A point comparison on the next cover requires
a further argument.

\paragraph{Norms from curves of higher genus.}
\phantomsection\label{par:iiib-tsen}
A different way to force divisibility of \(b_C(f)\) is
to take norms \cite[F.50, pp.~193--195]{IIIBQuartic}.
Let \(C\) be a smooth projective geometrically integral
curve finite over \(\mathbb P^1_E\). Suppose
\eqref{eq:iiib-sheet-map} is given on the branch complement
in the affine line and its extension agrees with the point
bijection obtained from inertia on the entire completion.
For each prime \(\ell\) suppose we have, over finite
extensions of constants, geometrically connected finite
étale covers \(\rho:D\to C\) of the complete curve with
the same compatibility, for which
\begin{equation}\label{eq:iiib-homology-image}
        \rho_*H_1(D,\Z_\ell)
               \ \subseteq\ \ell^s H_1(C,\Z_\ell)
\end{equation}
for arbitrarily large \(s\). Here and below \(H_1\) is
geometric homology, the pro-\(\ell\) abelianization of the
geometric fundamental group. All comparison maps used for
the covers must respect the projections. On a common open
this follows by naturality of the actual point functions.
Then the generic action for \(C\) fixes all characters
after every finite extension of constants.

To prove this, work first over \(\bar E\). The field norm
\(\bar E(D)^\times\to\bar E(C)^\times\) is onto by
Tsen's Satz~II \cite[pp.~336--338]{IIIBTsen}.
Tsen chooses a rational subfield \(\bar E(x)\) of index
\(a\) in \(\bar E(C)\) and uses a basis over that subfield.
For a norm of degree \(d\), write the \(ad\) coefficients
and a common denominator as polynomials of degree at most
\(t\). After clearing fixed denominators, his equation~(2)
gives at most \(a(t_0+dt+1)\) homogeneous equations in
\((1+ad)(t+1)\) scalar unknowns, where \(t_0\) is fixed.
The extra \(t+1\) from the denominator is decisive.

Here is the same dimension argument on the curve
\cite[Tag~03RD, Theorem~59.67.10]{fer-Stacks}.
A homogeneous form of degree \(d\) over \(\bar E(C)\) in \(r>d\)
variables vanishes on a nonzero vector. Bound its coefficient poles
by an effective divisor \(B\), fix an effective divisor
\(A\) of positive degree and take the variables in
\(H^0(C_{\bar E},\mathcal O(tA))\). The resulting section
lies in \(H^0(C_{\bar E},\mathcal O(dtA+B))\).
By Riemann--Roch the equation gives at most
\(dt\deg A+O(1)\) homogeneous scalar equations in
\(rt\deg A+O(1)\) unknowns. For large \(t\) the former
number is smaller. Over the algebraically closed field the
common zero set of fewer homogeneous equations than variables
has positive dimension by the height theorem, so contains a
nonzero point. Apply this to
\[
             N_{\bar E(D)/\bar E(C)}(v)-f z^d,
             \qquad d=[\bar E(D):\bar E(C)] .
\]
Write \(v\) in a field basis, so there are \(d+1\) variables.
The nonzero solution has \(z\ne0\), since a nonzero field
element has nonzero norm. Thus \(h=v/z\) has norm \(f\).
All its coefficients are defined over some finite extension
of the original constants.

By the norm identity on p.~\pageref{par:iiib-constant-norm},
\[
                    b_C(f)=\operatorname{Tr}_\rho b_D(h)
            \quad\text{in }H^1(C_{\bar E},\Z_\ell(1)).
\]
To see the direction of this trace, embed \(\bar E\)
in \(\mathbb C\), fix compatible primitive roots of unity
and use the finite-cover comparison as above. On a loop,
corestriction sums the values along the lifts starting at all
sheets. Closing their endpoints by paths to a fixed base point
gives the coset formula, since the closing paths cancel in the
sum. Thus on cochains the trace evaluates on the sum of all
lifts of a simplex \cite[\S3.G, p.~321]{IIIBHatcherAT}.
For a fundamental cycle of the base the lifted sum is a
fundamental cycle upstairs with the complex orientation.
The formula for cap product on a simplex now gives
\[
                 [C]\frown\operatorname{Tr}_\rho u
                          =\rho_*([D]\frown u).
\]
Indeed each lift of the front face occurs once, and its
corresponding back face projects to the given back face.
Poincaré duality \cite[Theorem~3.30, p.~241]{IIIBHatcherAT}
makes cap product with the fundamental class an isomorphism
on each curve. One can do this with
\(\Z/\ell^j\) for each \(j\) and pass to the limit.
By \eqref{eq:iiib-homology-image}, \(b_C(f)\) belongs to
arbitrarily high \(\ell\)-power multiples of the fixed free
module. Hence it vanishes. The descent by corestriction to
\(L(T)\) now applies unchanged.

For the full abelian cover modulo \(n\), the subgroup of the
topological fundamental group is the kernel of reduction
to \(H_1(C(\mathbb C),\Z/n)\). Its image in integral homology
is exactly \(nH_1(C(\mathbb C),\Z)\), since \(n\)-th powers
of loops give the reverse inclusion. Thus the divisibility
would follow at once for these covers. Realizing the actual
point functions on them, including the boundary over the
rational base, is a separate hypothesis.

\paragraph{Two elliptic quotients and one rational quotient.}
\phantomsection\label{par:iiib-genus-two-slice}
Consider the smooth projective model
\[
    C:\quad y^2=F(u^2),\qquad F(T)=(T-1)(T-2)(T-3),
                  \qquad T=u^2 .
\]
We apply the criterion of p.~\pageref{par:iiib-tsen} to this
example of \cite[F.50, pp.~194--195]{IIIBQuartic}.
The sextic has six distinct roots, so the double cover of
the \(u\)-line has genus two. The square classes of \(T\)
and \(F(T)\) are independent by their orders at \(0\) and
\(1\). The group over the \(T\)-line is the Klein four group,
with three quadratic quotients
\[
        \mathbb P^1_u,\qquad A_1:\ y^2=F(T),\qquad
        A_2:\ z^2=TF(T),\quad z=uy.
\]
The two double covers of genus one correspond to the paired
elliptic involutions of \cite[\S5, p.~8]{IIIBShaska}.
These equations are the case \(a=0,d=1\) of Bruin and
Doerksen \cite[Lemma~3.1 and Theorem~3.2,
pp.~998--999]{IIIBBruinDoerksen}. They use the points over
\(\infty\) and \(0\) as respective origins. We take the
points above \(1\), both images of \(P_0=(1,0)\), so the
two quotient maps \(\rho_i:C\to A_i\) are based at the
same point. Each new origin differs by a point of order
two, since all the branch points upstairs are fixed by
inversion. Translation identifies the group laws, and the
deck involution is still inversion.

There is a reason for keeping the rational quotient too.
At \(T=1\) the points \((1,0),(-1,0)\) have the same
images in both elliptic curves. On the smooth model the
\(u\)-coordinate distinguishes them. More generally, let
\(I\) be the stabilizer of a geometric point in a fibre of
the Klein cover. It is cyclic by tameness, hence trivial
or of order two. A translate by \(g\) has the same image
in the quotient by \(H\) if and only if \(g\in HI\).
For \(H\) running through the three subgroups of order two,
\(\bigcap_H HI=I\). If \(I\) is nontrivial one can take
\(H=I\), and otherwise this is the intersection of the three
subgroups. Thus these three projections separate points
even at infinity. The abelian argument gave
\eqref{eq:iiib-sheet-map} on the open. On the completions
the rational and elliptic comparisons agree with the
bijections obtained from inertia. By naturality and separation
so does the comparison on \(C\).

We record the integral factor in the splitting of the Jacobian.
Use the maps
\[
  \Phi=(\rho_{1,*},\rho_{2,*}):J_C\to A_1\times A_2,
  \qquad
  \Psi=\rho_1^*+\rho_2^*:A_1\times A_2\to J_C .
\]
Bruin and Doerksen \cite[Lemma~2.6, p.~997]{IIIBBruinDoerksen}
compute the composite on the product by the vanishing of the
cross terms. On \(J_C\), put
\(\tau(u,y)=(-u,y)\), \(\iota(u,y)=(u,-y)\). Then
\[
                 \Psi\Phi=(1+\tau)+(1+\iota\tau)=[2].
\]
Indeed pullback after pushforward sums the two translates of
a point, with multiplicity two at a fixed point. Also
\(1+\iota\) factors through the Jacobian of the \(u\)-line
and vanishes. Hence the kernel of \(\Phi\) is killed by two,
and equality of dimensions makes \(\Phi\) an isogeny.

Take the geometric component through \((P_0,0,0)\) of the
fibre product
\[
 D_n\ \subseteq\
 C\times_{A_1\times A_2,\,[n]}(A_1\times A_2)
\]
formed with \((\rho_1,\rho_2)\). This product is already
smooth, being finite étale over \(C\). In particular its
completed geometric points are actual triples. On a common
open of the line, take the pullbacks of the two elliptic
multiplication covers by the two quotient arrows. The
comparisons on these arrows give the comparison on the
product and its chosen component. On the completions the
three projections still separate points, so again both
comparisons agree. Each diagram descends to a finite
extension of constants.

The Abel map based at \(P_0\) identifies first homology of
the curve and its Jacobian, carrying the pair of projections
to \(\Phi_*\) \cite[Propositions~6.1 and~9.1,
Corollary~9.6, pp.~19, 30--32]{MilneJacobian}.
Indeed the based maps factor through pushforward of
degree-zero divisors. On finite characters the comparison
is pullback on torsion line bundles by the Kummer sequence
and autoduality. Put \(\Lambda=H_1(C,\Z_\ell)\) and
\(\Lambda_A=H_1(A_1\times A_2,\Z_\ell)\).
A loop lifts to a closed loop through the chosen point if
its two images lift under multiplication by \(n\).
In particular for \(v\) coming from \(D_n\) we have
\[
          \Phi_*v\in n\Lambda_A,\qquad
          2v=\Psi_*\Phi_*v\in n\Lambda .
\]
With \(n=\ell^s\) the image lies in \(\ell^s\Lambda\)
for odd \(\ell\) and in \(2^{s-1}\Lambda\) for \(\ell=2\).
The fixed loss of one power at two still gives arbitrary
divisibility. The final norm back to the line multiplies
a constant character by four. Working integrally therefore
gives the identity on \(H^1(G_{L(C)},\mu_m)\) also for even
\(m\).

More generally the same argument works if the maps to
the realized elliptic quotients are jointly injective on
rational first homology and their division covers have the
stated point compatibility. A left inverse over the rationals
has a fixed denominator, which bounds the loss at each prime.
If the Jacobian has an absolutely simple isogeny factor of
dimension greater than one, every homomorphism from that
factor to an elliptic curve is zero. Passing to a finite
cover cannot remove it. On degree-zero divisor classes norm
after pullback is multiplication by the degree, so the
original Jacobian remains a factor up to isogeny.
The exactness assertion for the cuspidal quotient at one
prime in \cite[A.89, pp.~103--106]{IIIBQuartic} concerns a different map,
from a configuration fibre. It supplies no comparison on
points of these division covers. The general reconstruction
argument below avoids that hypothesis.

\subsection{Equivariance of norm polynomials}

Let \(E/B_p\) be finite, \(X/E\) smooth, geometrically integral
and affine of dimension \(n>0\). Consider a pinned relative
morphism
\[
 \phi:X_{\ReconEt}\longrightarrow\mathbb A^1_{E,\ReconEt}
\]
with nonconstant actual point function \(f\) on
\(X(\overline\ReconQ)\). Each fibre \(f^{-1}(a)\) is a proper
closed subset on geometric points. Indeed over a finite extension
containing \(a\), take the inverse image of the complement of \(a\),
then its closed complement. We use the reduced structure on this
closed set. Fix a finite generically étale projection
\(g:X\to\mathbb A^n_E\) of degree \(d\). On the étale locus in
the target consider the monic polynomial
\[
               P_t(Z)=\prod_{x\in g^{-1}(t)}(Z-f(x)).
\]
We have \(d\) geometric points in the product. The output values
can repeat. The immediate problem is to control the coefficients
as algebraic numbers, before trying to express them as functions
of \(t\).

\paragraph{Evaluation of a transfer.}
Fix a finite set \(\mathcal A\subset B_p\). Remove the branch
locus and the images under \(g\) of the fibres of \(f\) above
\(\mathcal A\). These images are closed by finiteness and proper
by dimension. Choose a nonempty principal open \(V\) in the
complement. For \(a\in\mathcal A\), transfer the pullback of
\(\kappa(Y-a)\) from \(g^{-1}(V)\) to \(V\), obtaining a class
\(\xi_a\in H^1(V,\Q_p(1))\). For \(t\in V(L)\) with \(L/E\) finite,
\[
                     t^*\xi_a=\kappa_L(P_t(a)).
\]
In fact the multiset of values above \(t\) is \(G_L\)-stable by
pinning and the relative structure, so \(P_t\in L[Z]\). After a
finite extension splitting the fibre, transfer is addition over
its points. By \cite[Proposition~3.6]{ReconCHW} this is the Kummer
class of their product of \(f(x)-a\), equal to
\((-1)^dP_t(a)\). The sign has zero rational class and restriction
is injective by corestriction. For the transfer on a curve and
the product on a general finite fibre see
\cite[B.107--B.108, pp.~219--220]{IIIBAOneCont}.
The transfer here uses no rationality assertion about residues.

Choose a finite Galois number field \(D_0\) containing generators
of \(E/B_p\), all the grid points in \(\mathcal A\), the equations
of the schemes and projections and the distinct geometric factors
\(h_j\) of an equation for the complement of \(V\).
Over \(B_pD_0\) the factorial ring calculation in
Section~\ref{sec:iiib-evaluation} gives
\begin{equation}
 \xi_a=\beta_a+\sum_j\lambda_{aj}\kappa(h_j),\qquad
 \beta_a\in H^1(B_pD_0,\Q_p(1)),\quad \lambda_{aj}\in\Q_p .
 \label{eq:iiib-meta-norm}
\end{equation}
In particular the coefficients \(\lambda_{aj}\) need only be
\(p\)-adic.

\paragraph{One grid.}
Take \(i^2=-1\) and
\[
 \mathcal A_0=\{r+is:r,s\in\Z,\ 0\le r,s\le4d\}\subset F_p .
\]
For \(\mathcal A=\mathcal A_0\), every number field
\(D'\supset D_0\) and \(F=F_pD'\), we have
\[
                    P_t\in F[Z]\qquad(t\in V(F)).
\]
This is the intermediate conclusion of
\cite[B.122, pp.~238--239]{IIIBAOneCont}. In particular the
coefficients for arbitrary algebraic \(t\) lie in
\(F_pD_0(t_1,\ldots,t_n)\) by taking \(D'=D_0(t_1,\ldots,t_n)\).

Indeed let \(\sigma\in G_F=I'\cap G_{D'}\) and \(t,t_0\in V(F)\).
The automorphism \(\sigma\) preserves the field \(B_pD'\).
Subtract evaluations of \eqref{eq:iiib-meta-norm} there.
The term \(\beta_a\) cancels and the remaining difference is
fixed by \(\sigma\). Hence for \(u=P_t(a)/P_{t_0}(a)\) we have
\(\sigma(u)/u\in W_p\) by Lemma~\ref{lem:iiib-meta-kernel}.
This last ratio is a root of unity. In fact every \(I'\)-translate
of a member of \(W_p\) differs from it by a root of unity.
Multiplying consecutive \(\sigma\)-translates of the ratio up to
a return of \(u\) gives one, so a positive power of the ratio is
a root of unity.

Fix a complex embedding. Since \(\sigma\) fixes each \(a\) in
the grid we obtain
\[
  |(\sigma P_t)(a)P_{t_0}(a)|^2
       =|P_t(a)(\sigma P_{t_0})(a)|^2 .
\]
The action on polynomials is coefficientwise. The two sides are
polynomials in \(r,s\) of degree at most \(4d\) in each variable.
Interpolating successively gives equality on the whole complex
plane. Thus the two monic products have the same zeros with
multiplicities, so
\[
                 (\sigma P_t)P_{t_0}=P_t(\sigma P_{t_0}).
\]
Choose \(t_1\in V(F)\) with no output in common with \(t_0\).
It suffices to avoid the finitely many closed images of the
fibres of \(f\) above the roots of \(P_{t_0}\), since \(F^n\)
is Zariski dense even over \(\overline\ReconQ\). Applying the
identity at \(t_1\) gives \(P_{t_0}\mid\sigma P_{t_0}\).
Monicity gives equality, then \(\sigma P_t=P_t\) for all these \(t\).

\paragraph{A translated grid and the local group.}
Choose \(a_0\in B_p\setminus F_p\) as in the scaling argument.
Use both grids
\(\mathcal A=\mathcal A_0\cup(a_0+\mathcal A_0)\), choosing
\(V,D_0\) for the union. There is one finite Galois number field
\(D\supset D_0\) such that
\begin{equation}
 P_{\sigma t}=\sigma P_t\qquad
 (\sigma\in D_p\cap G_D,\ t\in V(\overline\ReconQ)).
 \label{eq:iiib-meta-polynomial}
\end{equation}
In particular the statement holds for \(I'\cap G_D=G_{F_pD}\).
For this subgroup one can normalize the arithmetic term at an
\(F_pD\)-point using the preceding coefficient calculation, as
in \cite[B.126, pp.~241--242]{IIIBAOneCont}. To reach the larger
group, follow \cite[B.128, pp.~244--245]{IIIBAOneCont}.

Take \(t_0\in V(D_0)\). Enlarge \(D_0\) to \(D\) by including
all the finitely many nonzero algebraic numbers \(P_{t_0}(a)\)
and taking a Galois closure. Over \(B_pD\),
\[
 \beta_a=\kappa(P_{t_0}(a))
              -\sum_j\lambda_{aj}\kappa(h_j(t_0)).
\]
Since \(I''\) is characteristic in \(I\), the local decomposition
group preserves \(B_p\). Thus \(D_p\cap G_D\) acts on \(B_pD\).
It fixes this expression and consequently \(\xi_a\), with the
full Tate twist in the action. Indeed the Kummer map transports
the class of \(v\) to that of \(\sigma v\), even when
\(\chi_p(\sigma)\ne1\). The scalars in \(\Q_p\) are fixed.
Evaluating at any \(t\), transporting, and comparing over a common
finite extension of \(B_pD\) now gives
\[
 R(a)\in W_p\quad(a\in\mathcal A),\qquad
 R(Z)=\frac{P_{\sigma t}(Z)}{(\sigma P_t)(Z)} .
\]

At this point use an independent \(\tau\in I'\). For
\(z\in\mathcal A_0\) it fixes \(z\), and
\(\tau(R(z))/R(z)\) is a root of unity. Clearing denominators
and interpolating absolute squares as above gives \(\tau R=R\).
The products again have degree \(2d\) and are monic, even if they
have common factors. Hence \(R\in F_p(Z)\) by uniqueness of the
reduced expression with monic denominator. Apply exactly the
same argument to \(S(Z)=R(a_0+Z)\) on \(\mathcal A_0\).
Here \((\tau S)(z)=(\tau R)(\tau a_0+z)\). We need only that
\(S(z)\in W_p\), and \(\tau\) is free to move \(a_0\).
We obtain \(S\in F_p(Z)\) as well.

If \(R\ne1\), then at infinity
\[
 R(Z)=1+cZ^{-m}+c'Z^{-m-1}+O(Z^{-m-2}),\qquad
 m\ge1,\quad c\ne0 .
\]
The corresponding second coefficient of \(S\) is \(c'-ma_0c\).
Since it and \(c,c'\) are in \(F_p\), this would put \(a_0\)
in \(F_p\). Thus \(R=1\), proving \eqref{eq:iiib-meta-polynomial}.
This argument needs only the finite étale family over \(V\),
its actual norm evaluations and \eqref{eq:iiib-meta-norm}.
It therefore works on any finite collection of such principal
opens with one common \(D\).

\subsection{Separating points in a family of projections}

\begin{proposition}[One group for the entire source]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-meta-local}\ignorespaces
Let \(E/B_p\) be finite and \(X/E\) smooth, geometrically integral
and affine. For any pinned relative morphism
\(X_{\ReconEt}\to\mathbb A^1_{E,\ReconEt}\) there is a finite
Galois number field \(D\) containing a field of definition of \(X\)
and generators of \(E/B_p\) such that its actual point function
satisfies
\[
 f(\sigma x)=\sigma f(x)
 \qquad(x\in X(\overline\ReconQ),\ \sigma\in D_p\cap G_D).
\]
Here \(D_p\cap G_D\) identifies with \(G_{D_v}\) at the chosen place.
\end{proposition}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-meta-local:proof}\ignorespaces
For a constant function include the value in \(D\). This handles
dimension zero too. For a nonconstant function a single projection
controls the multiset of values above each point. To isolate one
value we use the family of \cite[B.129, pp.~245--247]{IIIBAOneCont}.

Embed \(X\) as a closed subscheme of \(\mathbb A^m\) and let
\(X_\infty\) be the intersection of its projective closure with
the hyperplane at infinity. Choose a nonempty principal open \(S\)
of the space of \(n\)-by-\(m\) matrices \(A\) such that no centre
\(\mathbf P(\ker A)\) meets \(X_\infty\). Indeed the bad locus is
closed by projectivity. Each point of \(X_\infty\) imposes \(n\)
independent linear conditions on \(A\), so the incidence has
dimension at most \(nm+(n-1)-n=nm-1\).

The morphism
\[
 G:X\times S\longrightarrow\mathbb A^n\times S,\qquad
                   (x,A)\longmapsto(Ax,A)
\]
is finite. The map given in homogeneous coordinates by
\([X_0:\mathbf X]\mapsto[X_0:A\mathbf X]\) is everywhere defined
on the projective closure over \(S\), hence proper. Its restriction
over the affine target chart is \(G\), which is also affine
\cite[Tag 01WN]{C5StacksLocalGraph}. It is surjective by dimension.
Both varieties are smooth of dimension \(n+nm\). The local dimensions
at points above one another agree, since their residue fields differ
by a finite extension. The target local ring is regular, the source
local ring Cohen--Macaulay and the fibre zero-dimensional. Miracle
flatness \cite[Tag 00R4]{IIIBMiracle} gives flatness. Thus the
degree \(d\) is constant and positive, since the base is connected.

Use both grids for this \(d\) and put \(C_a=f^{-1}(a)\).
In \(\mathbb A^n\times S\) remove the branch locus of \(G\)
and the finitely many closed sets \(G(C_a\times S)\).
The remaining open \(T\) is nonempty by generic separability
and the dimension bound on the \(C_a\). Cover \(T\) by finitely
many principal opens in \(\mathbb A^{n+nm}\). Precompose \(\phi\)
with the morphism induced by the scheme projection \(X\times S\to X\).
Its point function is \((x,A)\mapsto f(x)\). Hence
\eqref{eq:iiib-meta-polynomial} applies on each open, with
\[
 P_{A,t}(Z)=\prod_{Ay=t,\ y\in X}(Z-f(y)),\qquad
              P_{\sigma A,\sigma t}=\sigma P_{A,t}.
\]
Take one \(D\) for these opens, including the grid values and equations
of the \(C_a\), of the embedding and of \(S\). We have fixed \(D\)
before choosing \(x\) or \(\sigma\).

We need the following fact over \(\overline\ReconQ\). Given
\(x\in X\) and a proper closed subset \(C\) avoiding \(x\),
a nonempty open set of \(A\in S\) has the property that the fibre
\(Ay=Ax\) in \(X\) is reduced and avoids \(C\). Indeed for
\(y\in C\) the incidence \(A(y-x)=0\) has dimension at most
\(nm+\dim C-n<nm\), so its image closure can be excluded.
For \(y\in X\setminus\{x\}\) the incidence is a vector bundle
of rank \(nm-n\) over that smooth variety. Its restriction over
\(S\) maps quasi-finitely to \(S\) by finiteness of \(G\).
If the image is not dense exclude its closure. Otherwise the
map is generically étale in characteristic zero and its non-étale
locus has dimension less than \(nm\). Exclude the closure of
its image too. This leaves reduced intersections away from \(x\),
since the relative tangent space is \(\ker(A|_{T_yX})\).
At \(x\) impose the further nonempty open condition that
\(A|_{T_xX}\) be invertible. This proves the fact.

Fix now \(\sigma\in D_p\cap G_D\). On each \(C_a\) equivariance
holds by the choice of \(D\). Elsewhere, if
\(b=\sigma^{-1}f(\sigma x)\ne f(x)\), apply the fact with
\[
                  C=f^{-1}(b)\ \cup\ \bigcup_{a\in\mathcal A}C_a .
\]
Choose \(A\) in the resulting open with rational entries, by
Zariski density. Thus \(\sigma A=A\) and \((Ax,A)\in T\), since
the fibre is reduced and avoids every \(C_a\). Now \(f(\sigma x)\)
is a root of \(P_{A,\sigma Ax}=\sigma P_{A,Ax}\). Hence \(b\)
is an output above \(Ax\), contrary to avoidance of \(C\).
\end{proof}

For \(X=\mathbb A^n\) the same conclusion follows already from
the identity projection. Cover the complement of the grid fibres
by finitely many principal opens and include the equations of the
fibres in \(D\). Section~\ref{sec:iiib-evaluation} now gives
\(\sigma\xi_a=\xi_{\sigma a}\) for the pulled-back classes of
\(Y-a\) on their domains, after a common finite extension. Here
one can vary \(a\) through all algebraic numbers. Injectivity
of evaluation on the source of an arbitrary projection would be
a much stronger requirement, as the elliptic example there shows.

\paragraph{What remains after equivariance.}
\phantomsection\label{par:iiib-norm-fields}
First consider the field of a point. Use the model \(X_D\)
given by the chosen equations over \(D\), and write \(D^h\)
for the henselization at the chosen place. As in
\cite[B.128--B.129, pp.~245--247]{IIIBAOneCont}, we obtain
\[
           f\bigl(X_D(D^h)\bigr)\subseteq D^h .
\]
Indeed \(D_p\cap G_D\) fixes precisely \(D^h\) in
\(\overline\ReconQ\) \cite[Tag~0BSW, proof]{IIIBStacksCompletion}.
Thus every element of this group fixes the value at such
a point by Proposition~\ref{prop:iiib-meta-local}. Here
\(D^h=D_v\cap\overline\ReconQ\) by
Lemma~\ref{lem:iiib-algebraic-part} below. The assertion
concerns the function on algebraic points. It gives no
descent of the original morphism of topoi to \(D^h\).

There is a further distinction even for a single Kummer
class. The normalization at \(t_0\) gives a formula for a class over
\(F_pD\) restricting to \eqref{eq:iiib-meta-norm}. At an
\(F_pD\)-point \(t\), even knowing \(P_t(a)\in F_pD\) does not
identify that evaluation with \(\kappa_{F_pD}(P_t(a))\).
Indeed the comparison was made over \(B_pD\), and
\[
 H^1(F_pD,\Q_p(1))\longrightarrow H^1(B_pD,\Q_p(1))
\]
kills the classes of \emph{all} elements of \(F_p^\times\)
\cite[p.~248]{IIIBAOneCont}. Indeed \(F_p^\times\subset W_p\)
by Lemma~\ref{lem:iiib-meta-kernel}. For example the class of
\(p\) already distinguishes the two fields. To see that it
is nonzero over \(F_pD\), start over
\(M=D_v\), where valuation detects \(p\), and restrict to
\(J=I_M\) as in Lemma~\ref{lem:iiib-meta-kernel}. Restriction
further to \(G_{F_pD}=I'\cap J\) is injective since the quotient
\(J/(I'\cap J)\) is abelian with nontrivial cyclotomic character.
The same cocycle calculation proves this injection. Over \(B_pD\)
the kernel lemma applies. Thus a proof of reconstruction must
still account for the actual norm values in this last step.
Section~\ref{sec:iiib-cycle} uses a cyclic extension to
calculate the logarithm of this discrepancy.

\section{Reconstruction over the metabelian inertia field}
\label{sec:iiib-cycle}

Grothendieck's reconstruction question leads here to a problem
about a monic polynomial. On a finite étale fibre we have the list
of actual values, with repetitions. Can we prove that the elementary
symmetric functions in this list are rational functions of the
parameter? Over \(B_p\) the class of the uniformizer vanishes,
so the argument of Lemma~\ref{lem-recon-rationalresidues} with
\(\kappa(p)\) cannot start. We shall recover the rational functions
first and read the residues from them.

\begin{theorem}[Metabelian inertia]
\leavevmode\clubpenalty=10000\relax\label{thm:iiib-cycle}\ignorespaces
For every prime \(p\) and every finite extension \(E/B_p\) one has
\(\ReconR(E)\) in the sense of Definition~\ref{def-recon-R}.
More explicitly, on a smooth geometrically integral affine
\(E\)-scheme \(X\) the point function of every pinned relative
morphism \(X_{\ReconEt}\to\mathbb A^1_{E,\ReconEt}\) is induced by
a unique regular function on \(X\).
\end{theorem}

The proof below follows \cite[B.136, pp.~257--263]{IIIBAOneCont}.
We first explain the cyclic quotient and the special argument on
a principal open in \cite[B.131--B.133, pp.~249--254]{IIIBAOneCont}.
In the general proof it is ratios of conjugate polynomials that
become analytic. A common factor disappears from all the ratios.
The two grids of Section~\ref{sec:iiib-two-grids} will recover it.
The same proof from the ratios onwards works for
Theorem~\ref{thm-recon-unitcriterion}, by a different initial
calculation \cite[\S\S6--14]{IIIBUnitContinuation}.

\subsection{The local logarithm of the discrepancy}

Continue with the fields of Section~\ref{sec:iiib-two-grids}.
For a finite extension \(M/\Q_p\) in \(\overline\Q_p\) write
\(M^{\mathrm{alg}}=M\cap\overline\ReconQ\) in the chosen embedding.
We shall need continuity on algebraic points in \(M\).
The point map of a pinned relative morphism between finite type
\(E\)-schemes is valuation-continuous on the points of each finite
extension \(E'/E\). In fact the argument of
Lemma~\ref{lem-recon-henseliancontinuity} applies with a different
reason for nonclosure. Every \(E'\) is henselian, and \(G_{E'}\)
is an open subgroup of the infinite group \(I''\).
For a quasi-compact separated étale scheme over the target,
its pullback is represented by such a scheme over the source
\cite[Theorem~A.8 and Corollary~A.9, pp.~36--37]{ReconCHW}.
At an \(E'\)-point the relative fibre is the fibre at its actual
image by \cite[Proposition~3.6]{ReconCHW}. Thus the inverse image
of the set of points lifting to the first scheme is the set
lifting to the second. These images give a basis for the étale-open
topology. Work on reduced affine charts, since field points factor
through the reductions and inverse images of open charts are open.
Johnson, Tran, Walsberg and Ye identify the resulting topology
with the valuation topology
\cite[Theorem~6.5 and Corollary~6.13, pp.~4054--4055]{ReconJTWY}.

Fix a finite generically étale projection \(g\) as in the
preceding section and its two grids. We also allow a projection
which is finite étale only over a dense open of parameter space,
working throughout on that part of its source. Take \(D\) as in \eqref{eq:iiib-meta-polynomial}, enlarging it
also for Proposition~\ref{prop:iiib-meta-local} when needed. Include a point \(t_*\in V(D)\), its whole fibre,
the outputs above it and all data in the normalization of
\eqref{eq:iiib-meta-norm} there.
Write \(E_1=B_pD,\ M=D_v\), and
\[
        N=G_{E_1}=I''\cap G_D\ \triangleleft\ G_M .
\]
Then \(N\) fixes all roots of unity and \(M^{\mathrm{alg}}\subset E_1\).
Indeed \(G_M\) fixes the algebraic numbers in \(M\).
We may enlarge \(M\) by finitely many elements of \(E_1\),
keeping \(N\) unchanged and normal in the smaller group \(G_M\).
For any finite extension \(L/M\) constructed below with algebraic
generators, \(L^{\mathrm{alg}}\) is obtained from
\(M^{\mathrm{alg}}\) by adjoining those generators. To see this,
the latter henselian field with the generators adjoined is dense
in \(L\). Any algebraic number in \(L\) is a simple root over
that field. Approximation followed by Hensel's lemma places it
in the field itself. Thus \(E_1 L^{\mathrm{alg}}/E_1\) is finite.
For maps equivariant under \(G_M\) on schemes defined over
\(M^{\mathrm{alg}}\), the image of an \(L^{\mathrm{alg}}\)-point
is an \(L^{\mathrm{alg}}\)-point by \(G_L\)-invariance. Continuity on these
points follows by restriction from \(E_1 L^{\mathrm{alg}}\).

\paragraph{Choice of a cyclic extension.}
Choose \(c\in B_p\setminus F_p\). By
Lemma~\ref{lem:iiib-meta-kernel} one of \(c,1-c\) has nonzero
Kummer class on \(N\). Its integral character has image
\(p^r\Z_p(1)\) for some \(r\ge0\). Reduction modulo \(p^r\)
shows that the chosen element has a \(p^r\)-th root \(\alpha\)
in \(E_1\). The character of \(\alpha\) is surjective, since
multiplication by \(p^r\) gives the former one. Given \(q=p^s\),
enlarge \(M\) as above to include \(\alpha,\mu_q\) and take
\[
                     L=M(\alpha^{1/q}).
\]
The action of \(N\) on this radical realizes all \(q\) possibilities.
Hence \(L/M\) is cyclic of degree \(q\) and \(N\) maps onto
\(\ReconGal(L/M)\). Fix a generator \(\tau\).

Use the local Kummer logarithm
\(H^1(G_L,\Q_p(1))\to L\), taking \(\log p=0\).
Indeed local Kummer theory identifies this space with the
rationalized pro-\(p\) completion of \(L^\times\). On a small
principal unit group the logarithm is given by its power series.
For general \(x\), raise to a power, divide by the appropriate
power of \(p\) to obtain such a unit, and divide its logarithm
by the exponent. This gives an equivariant map, by the series
and the normalization
\cite[pp.~1--2, 4--5]{ReconSnowden}.

If \(\theta\in H^1(G_L,\Q_p(1))\) vanishes on \(H=N\cap G_L\),
then
\[
                            \log\theta\in M .
\]
Indeed \(H\) acts trivially on the coefficients, so \(\theta\)
inflates from \(G_L/H\). Both \(N\) and \(G_L\) are normal in
\(G_M\), so \([N,G_L]\subset H\). Hence \(N\) acts trivially on
this quotient and on the coefficients, and fixes \(\theta\).
Its image on \(L\) gives the assertion
\cite[B.132, pp.~250--251]{IIIBAOneCont}.

Write, on sufficiently small balls where the logarithms are
analytic,
\[
 H_a(t)=\sum_j\lambda_{aj}\log h_j(t),\qquad
 \omega_a=\sum_j\lambda_{aj}\frac{dh_j}{h_j}.
\]
For \(t\in V(L^{\mathrm{alg}})\) the coefficients of \(P_t\)
are in \(L^{\mathrm{alg}}\) by \eqref{eq:iiib-meta-polynomial}.
On \(G_L\) take the difference between \(\kappa(P_t(a))\)
and the evaluation of \eqref{eq:iiib-meta-norm}, using the
explicit expression at \(t_*\) for the arithmetic class.
This difference restricts to zero on \(H\) by evaluation over
\(E_1L^{\mathrm{alg}}\), whose absolute group is \(H\). Here
and below we identify the local groups with subgroups of \(D_p\)
by restriction to the algebraic numbers. The logarithm of the
arithmetic term already lies in \(M\). Consequently
\begin{equation}
              \log P_t(a)-H_a(t)\in M
                     \qquad(a\in\mathcal A).
 \label{eq:iiib-cycle-error}
\end{equation}
The actual coefficients of \(P_t\) vary continuously on the
algebraic points of a small \(L\)-ball about \(t_*\).
Indeed the \(d\) points of the fibre give disjoint analytic
inverse branches of the étale map \(g\) there. In local equations
translate each solution to zero, invert the linear part in
the unknowns and solve by iteration. After rescaling to a
small closed polydisc the nonlinear part in the unknowns has
Lipschitz constant less than one, and shrinking the parameter
disc makes the constant term small. The same estimates in the
power series norm (maximum absolute coefficient on a unit disc)
give convergent series, uniformly after finite extension of \(M\).
The branches exhaust the fibre by its degree. At algebraic
parameters their values are algebraic by finiteness. We can
apply the continuity proved above on the one finite extension
\(E_1 L^{\mathrm{alg}}\), then take symmetric functions.

\paragraph{Independent variables for the embeddings.}
Near any algebraic \(t_0\) in this ball use an \(M\)-basis
\(b_1,\ldots,b_q\) of \(L\) consisting of algebraic numbers.
Write \(t=t_0+\sum_r b_r s_r\), with \(s_r\in M^n\).
After extension of the coefficients to \(L\) the variables
\begin{equation}
        u_i=\tau^i(t_0)+\sum_r\tau^i(b_r)s_r
                           \qquad (0\le i<q)
 \label{eq:iiib-cycle-blocks}
\end{equation}
are independent blocks of coordinates. The embedding matrix is
invertible by separability. The action on series coefficients
fixes the \(s_r\) and cycles the \(u_i\). Identities of convergent
germs in the \(s_r\) may be tested on sufficiently small algebraic
\(M\)-points. They are dense, and successive restriction to one
variable gives the identity of series, since a nonzero series in
one variable has an isolated zero if its constant term vanishes.
In particular we can differentiate such identities after the
change of coordinates. The same argument shows that these
algebraic points correspond to a Zariski dense set of \(t\)'s.

\subsection{The argument with a single value}

Consider first \(X=U\), a nonempty principal open of affine
\(n\)-space, and \(g\) the inclusion. We follow
\cite[B.133, pp.~251--254]{IIIBAOneCont}. Assume that \(f\)
is nonconstant and take \(q\ge3\). On \(V\subset U\) we have
\(P_t(Z)=Z-f(t)\). Write \(\rho:L\to L/M\) for the vector
space quotient. Since \(\log(-1)=0\), equation
\eqref{eq:iiib-cycle-error} becomes
\[
             \rho\log(f(t)-a)=\rho H_a(t).
\]

Some \(z_*=f(t_0)\), \(t_0\in V(L^{\mathrm{alg}})\), generates
\(L/M\). Otherwise all the values lie in its unique maximal
proper intermediate field, since \(q\) is a power of \(p\).
Let \(\sigma\ne1\) fix this field. Choose \(b\in L^{\mathrm{alg}}\)
such that \(\sigma b/b\) has infinite order. Adding rational
constants to any moved algebraic number gives infinitely many
distinct ratios in the same number field, which has only
finitely many roots of unity. For \(w\in\ReconQ^n\) and large
\(m\), set \(t=t_*+p^m bw\). Then \(f(\sigma t)=\sigma f(t)=f(t)\)
by equivariance. The error in \eqref{eq:iiib-cycle-error}
is also fixed by \(\sigma\). Hence \(H_a(\sigma t)=H_a(t)\).
The series of \(H_a(t_*+Tw)\) takes the same values at
\(p^m b\) and \(p^m\sigma b\). Comparing coefficients by the
one-variable identity theorem gives zero in every positive
degree, since \(b^k\ne(\sigma b)^k\) for \(k>0\). Varying
\(w\) kills each homogeneous part. Thus \(\omega_a=0\) as a
rational form, and residues along the distinct \(h_j\) give
\(\lambda_{aj}=0\) for all \(j\).

By the arithmetic term at \(t_*\), for every algebraic \(t\in V\)
the ratio \((f(t)-a)/(f(t_*)-a)\) now belongs to \(W_p\).
The two grids applied to \((Z-f(t))/(Z-f(t_*))\) give equality
of these values. The fibre of \(f(t_*)\) is closed, contradicting
nonconstancy on \(U\). This proves the assertion about \(z_*\).

\paragraph{From continuity to an analytic function.}
At two distinct rational centres \(a,b\) of the grid consider the
\(M\)-analytic map
\[
  z\longmapsto\bigl(\rho\log(z-a),\rho\log(z-b)\bigr).
\]
Its differential at \(z_*\) is injective. A vector in the kernel
is both \(c(z_*-a)\) and \(c'(z_*-b)\) with \(c,c'\in M\).
Since \(z_*\notin M\), this gives \(c=c'=0\). Select \(q\)
scalar coordinates with invertible Jacobian. The power series
inverse construction above applies. On algebraic points sufficiently
close to \(t_0\), continuity puts \(f(t)\) in the neighbourhood of
\(z_*\) where this inverse is defined. Apply the inverse to the
same coordinates of \((\rho H_a,\rho H_b)\). This gives an
\(M\)-analytic function \(F\) of \(t\in L^n\) which agrees there
with the actual values.

In \eqref{eq:iiib-cycle-blocks} write \(z_i\) for the conjugate
germs of \(F\), so that \(z_0=F\) and \(z_i=\tau^i z_0\) in
the scalar coordinates. They take distinct values at the centre.
Applying \(\tau^i-1\) to \eqref{eq:iiib-cycle-error} gives
\[
 \log(z_i-a)-\log(z_0-a)=H_a(u_i)-H_a(u_0)
                         \quad(i>0,\ a\in\mathcal A).
\]
Take partial derivatives \(\partial,\partial'\) in distinct
blocks. The right side has zero mixed derivative. The left gives
\[
 \frac{\partial\partial'z_i}{z_i-a}
 -\frac{\partial z_i\,\partial'z_i}{(z_i-a)^2}
 -\frac{\partial\partial'z_0}{z_0-a}
 +\frac{\partial z_0\,\partial'z_0}{(z_0-a)^2}=0.
\]
The numerator has degree at most three in \(a\), so the four
centres \(0,1,2,3\) make this a rational identity. The coefficients
of both prospective double poles must vanish. Since the ring of
germs is a domain, each \(z_i\) depends on at most one block.
None is constant, since a constant value on the algebraic points
of a ball would have Zariski dense fibre. In a block other than
\(i,0\), taking first derivatives in the preceding logarithmic
identity at two distinct centres gives zero derivatives of
\(z_i,z_0\), since \(z_i-z_0\ne0\). Intersecting the sets
\(\{i,0\}\) for all \(i>0\) leaves only \(0\) as \(q\ge3\).
Thus \(z_0\) depends on block \(0\), and conjugation gives
block \(i\) for \(z_i\).

We have therefore obtained an \(L\)-analytic germ in \(t\) and
\[
           \frac{dF}{F-a}=\omega_a .
\]
For \(a\ne b\) the difference \(\omega_a-\omega_b\) is nonzero
since \(dF\ne0\). Take a coordinate \(k\) with nonzero difference.
Then
\[
 F=\frac{a\omega_{a,k}-b\omega_{b,k}}{\omega_{a,k}-\omega_{b,k}}
                   \in M(T_1,\ldots,T_n).
\]

\paragraph{Recovering every algebraic value.}
We record the argument for the coefficients, which will apply
again below. A rational function over \(L\) taking algebraic
values at a Zariski dense set of algebraic points is defined over
\(\overline\ReconQ\). Write it as a reduced fraction \(A/B\)
and let \(m=\max(\deg A,\deg B)\). The equations
\(A'(t)=F(t)B'(t)\) on pairs of degree at most \(m\) cut out a
line. Indeed \(A'B=AB'\) by density, so the common multiplier
is constant. Finitely many of the equations suffice by finite
dimension. Their entries are algebraic, so normalizing one nonzero
coefficient gives the assertion.

In the identity of rational forms, residues at affine prime
divisors over an algebraic closure of \(L\) give
\(\lambda_{aj}=\operatorname{ord}_{h_j}(F-a)\in\Z\) and zero
order everywhere else. Hence \(F-a\) is a constant times
\(\prod_jh_j^{\lambda_{aj}}\), a unit on \(V\). On adjoining
the algebraic coefficients, \(\xi_a-\kappa(F-a)\) is arithmetic
by \eqref{eq:iiib-meta-norm}. It vanishes on evaluation at \(t_0\),
after a finite extension containing \(t_0\), and restriction is
injective by corestriction. Therefore
\((f(t)-a)/(F(t)-a)\in W_p\) at every algebraic \(t\in V\).
As before the two grids give \(f(t)=F(t)\) there. A pole in
\(U\) would give unbounded values along an algebraic line
transverse at a smooth point of a pole divisor away from the
other zeros and poles. Choose the line meeting \(V\) and take
parameters \(p^m\) tending to zero. The data and sequence lie in a
single finite extension of \(E\), contradicting continuity.
Factoriality gives regularity on \(U\), and approaching any
remaining algebraic point by such a line through \(V\) gives
equality there as well. Relative equivariance and density descend
\(F\) to \(E\).

\subsection{How many logarithmic derivatives suffice?}

There is an alternative to solving directly for a single value.
It applies to the whole polynomial that remains after the
cancellations in the next argument.

\begin{lemma}[{\cite[B.135, pp.~256--257]{IIIBAOneCont}}]
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-cycle-twice}\ignorespaces
Let \(K'=C(T_1,\ldots,T_n)\) in characteristic zero and let
\(\mathcal F/K'\) have commuting extensions of the coordinate
derivations with common constant field \(C\).
Let \(Q\in\mathcal F[Z]\) be monic of degree \(e>0\).
If at \(2e\) distinct \(a\in C\) we have
\(Q(a)\ne0\) and \(\partial_j Q(a)/Q(a)\in K'\) for every \(j\),
then \(Q\in K'[Z]\). The bound is sharp in general.
\end{lemma}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-cycle-twice:proof}\ignorespaces
Among the values \(Q(a)\) and \(1\), take one representative
\(v_i\) per class modulo \(K'^\times\), with \(v_0=1\).
They are linearly independent over \(K'\). Otherwise take a
shortest relation, normalize one coefficient to one, and call
the corresponding representative \(v\). Differentiate and
subtract \((\partial_j v/v)\) times the relation. This eliminates
\(v\), leaving coefficients in \(K'\). By minimality, each
other term \(c_i v_i\) has \(\partial_j(c_i v_i/v)=0\) for every
\(j\). Hence \(c_i v_i/v\in C^\times\), contrary to the choice
of classes.

Interpolation at \(e+1\) of the centres gives
\(Q=\sum_i v_i Q_i\), with \(Q_i\in K'[Z]\) of degree at most
\(e\). Independence and monicity make \(Q_0\) monic of degree
\(e\), and each other degree less than \(e\). At each centre
only one summand is nonzero. At least \(e\) centres have
\(Q_0(a)\ne0\), forcing every other \(Q_i\) to vanish identically.

For meromorphic germs at a point of \(L^n\) take \(C=L\).
Translate to zero and embed in \(L((T_1))\cdots((T_n))\).
Taking the outermost derivative first and continuing inwards
shows that the common constants are exactly \(L\).
In this setting choose split monic polynomials \(A,B\) over
\(L\) of degrees \(e,e-1\) with \(2e-1\) distinct roots between
them. The polynomial \(A+\exp(T_1)B\) satisfies the logarithmic
conditions at all these roots. It has a nonrational coefficient,
since a nonzero rational solution of \(R'=R\) in \(L(T_1)\)
could have no finite zero or pole and hence would be constant.
The other partial derivatives of the exponential vanish.
\end{proof}

\subsection{Ratios of conjugate norm polynomials}
\label{subsec:iiib-cycle-ratios}

\begin{proof}[Proof of Theorem~\ref{thm:iiib-cycle}]
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:iiib-cycle:proof}\ignorespaces
A constant value is fixed by \(G_E\) and belongs to \(E\).
This also settles dimension zero. Take \(X\) of dimension \(n>0\)
with nonconstant \(f\). Use any finite Noether normalization
\(g:X\to\mathbb A^n\) of degree \(d\), generically étale in
characteristic zero. We may make finite scalar extensions in
this argument, always keeping the same kernel by
Lemma~\ref{lem:iiib-meta-kernel}. Take \(q=p^s>d+1\), including
at \(p=2\), and use the two grids and local fields above.
For algebraic \(t\) in the ball at \(t_*\), put
\[
             r_i(t,Z)=\frac{(\tau^i P_t)(Z)}{P_t(Z)}
                \qquad(i\in\Z/q\Z).
\]
Since \(\tau\) fixes \(M\), \eqref{eq:iiib-cycle-error} gives
\begin{equation}
          \log r_i(t,a)=H_a(\tau^i t)-H_a(t)
                           \qquad(a\in\mathcal A).
 \label{eq:iiib-cycle-logs}
\end{equation}

\paragraph{The alternative hypotheses of the unit criterion.}
We explain how far the argument depends on the field. For a
second proof of Theorem~\ref{thm-recon-unitcriterion}, the same
equation can be obtained before starting the interpolation.
Here we follow \cite[\S\S2--7]{IIIBUnitContinuation}, which uses
\cite[B.107, B.109, B.126, B.131 and B.135--B.136]{IIIBAOneCont}.
In this paragraph \(E\) is finite over the field \(K\) of that
criterion. Every root of unity belongs to \(\mathcal D\subset K\)
by applying the kernel equality after adjoining it. The valuation
condition on \(\mathcal D\) implies \(\kappa_E(p)\ne0\) over
every such field. This gives nonclosure and hence the same
continuity proof.

Enlarge \(M_0\) to contain a square root of \(-1\) and fix
\(C_0=M_0^{\mathrm{alg}}\). For \(w\in\mathcal D\) first raise
to the order of its residue in a finite local field containing
\(w\), then take successive \(p\)-powers. These tend to one.
Thus \eqref{eq-recon-unitlocalgerm} gives \(w^m\in C_0\)
for some \(m>0\). Choose \(a_0\) a root of unity outside \(C_0\),
possible because \(M_0\) has only finitely many. With these
choices the two-grid argument works for quotients of monic
polynomials of degree \(d\) taking values in \(\mathcal D\) at
the centres. An automorphism fixing \(C_0\) changes each such
value by a root of unity. Absolute squares give a rational
function over \(C_0\) both before and after the shift by \(a_0\).
The Laurent coefficient argument then makes the quotient one.
Here \(C_0\) stays fixed throughout.

The transfer and \eqref{eq:iiib-meta-norm} work over finite
extensions of \(E\). In this case \(\lambda_{aj}\in\ReconQ\)
already. Restrict to a line transverse to the single component
\(h_j=0\) at a smooth point away from the others. In the proof of
Lemma~\ref{lem-recon-rationalresidues} the residue is
\(\lambda_{aj}\), and tracing to the punctured line gives
coefficient \(-\lambda_{aj}\) at \(\kappa(T)\). The two evaluations
at \(t_0,p^m t_0\) differ by the class of an actual norm ratio.
Thus the scalar assertion in \eqref{eq-recon-unitcriterion}
suffices, since it applies to \(-m\lambda_{aj}\). The argument
also works after rationalizing the integral transfer, which
removes the sign of the norm.

Choose a finite extension \(E_1/E\) containing all the data
at \(t_*\) and an algebraic-number generator of \(M_0/\Q_p\).
For the latter, approximate the minimal polynomial of a primitive
element by monic rational polynomials of the same degree. Hensel's
lemma gives a root in \(M_0\) arbitrarily close to that element.
A sufficiently close one still generates, by openness of the
nonvanishing determinant of the basis of powers.
Complete the number field generated by these data to obtain
\(M\supset M_0\). Then \(M^{\mathrm{alg}}\subset E_1\) by
approximation and henselianity as before. Use the nonzero class
of \(p\) on \(G_{E_1}\) to construct the cyclic extension \(L/M\)
of degree \(q\) exactly as above, enlarging \(M\) by the chosen
radical and \(\mu_q\). Surjectivity of the integral character
of the radical suffices here. No normality of \(G_{E_1}\) in
\(G_M\) is required.

On a small \(L\)-ball at \(t_*\) form the functions
\[
 v_a(t)=P_{t_*}(a)
          \prod_j\left(\frac{h_j(t)}{h_j(t_*)}\right)^{\lambda_{aj}}.
\]
Use the branches equal to one for each power at \(t_*\).
These are analytic over \(M\), by the local inverse for a
nonzero integer power at one, and take algebraic values at
algebraic points. Clearing denominators and applying the
normalization of \eqref{eq:iiib-meta-norm} over
\(E_1 L^{\mathrm{alg}}\) gives
\[
                  \delta_a(t)=P_t(a)/v_a(t)\in\mathcal D .
\]
By continuity of the actual outputs on the inverse branches,
all these finitely many errors are close enough to one on a
smaller ball to belong to \(M_0\), by
\eqref{eq-recon-unitlocalgerm}. Thus \(P_t(a)\in L^{\mathrm{alg}}\)
and interpolation at \(d+1\) centres places every coefficient
there. Now \(\tau\) fixes the errors in \(M_0\), so
\(r_i(t,a)=v_a(\tau^i t)/v_a(t)\) on a ball stable under
\(\tau\), giving \eqref{eq:iiib-cycle-logs}.
This finishes the alternative calculation. In the rest of the
proof use \(W_p\) over \(B_p\) and \(\mathcal D\) over \(K\).

\paragraph{Interpolating the reduced fractions.}
In either case choose an algebraic \(t_0\) in the ball minimizing
\[
         \sum_{i=1}^{q-1}\deg\gcd(P_t,\tau^i P_t).
\]
There are only finitely many possible sums. Each summand is
upper semicontinuous since a lower bound on the gcd degree is a
rank bound on the Sylvester matrix. Indeed the kernel of
\((U,V)\mapsto UP_t+V\tau^iP_t\), with both degrees less than
\(d\), consists of multiples of the pair obtained by cancelling
the gcd and changing one sign, and has dimension the gcd degree.
By continuity no summand increases near \(t_0\), so minimality
fixes them all there on algebraic points. Write \(e_i\le d\)
for the common degree of the reduced monic numerator and
denominator of \(r_i(t,Z)\) on this neighbourhood.

If \(e_i=0\) the ratio is one. Otherwise, at any grid point
\(a\), set \(J_{ia}(t)=H_a(\tau^i t)-H_a(t)\). The analytic germ
in scalar coordinates
\[
           r_i(t_0,a)\exp\bigl(J_{ia}(t)-J_{ia}(t_0)\bigr)
\]
recovers the actual ratio at \(a\). Indeed by continuity we may
shrink until each ratio to its base value lies in a principal
unit group on which logarithm and exponential are inverse.
Interpolate the reduced monic pair \(A,B\) of degree \(e_i\)
from any \(2e_i\) distinct centres. At \(t_0\) the homogeneous
system gives a pair \(\Delta A,\Delta B\) of degrees less than
\(e_i\) with \((\Delta A)B-A(\Delta B)\) zero at those centres.
Its degree is at most \(2e_i-1\), so coprimality forces both
increments to be zero. The square system remains invertible on a
neighbourhood. Cramer's rule gives analytic coefficients agreeing
with the actual reduced pair at every algebraic point there.

Use \eqref{eq:iiib-cycle-blocks} at this \(t_0\). Write
\(\mathcal F\) for the field of meromorphic germs in the \(qn\)
variables over \(L\). The ratios now belong to \(\mathcal F(Z)\).
On the algebraic scalar points we can act on coefficients in
\(L\) and evaluate at the same scalar coordinates. Thus
\begin{equation}
 \tau^j r_i=\frac{r_{i+j}}{r_j},\qquad
 \frac{d r_i(a)}{r_i(a)}
       =\omega_a(u_i)-\omega_a(u_0).
 \label{eq:iiib-cycle-dlog}
\end{equation}
These are identities of germs by density and differentiation of
\eqref{eq:iiib-cycle-logs}. The conjugates of \(t_0\) need
not lie in the same small ball as \(t_0\).

\paragraph{What can cancel.}
Work in an algebraic closure of \(\mathcal F\). The partial
derivatives extend uniquely and still commute, by separability.
Factor \(r_i(Z)=\prod_\alpha(Z-\alpha)^{m_\alpha}\) there with
distinct \(\alpha\) and nonzero signed multiplicities.
Take partial derivatives \(\partial,\partial'\) in distinct
blocks. The rational function
\[
           \partial'\left(\frac{\partial r_i(Z)}{r_i(Z)}\right)
\]
vanishes at all the centres by \eqref{eq:iiib-cycle-dlog}.
Its denominator divides \(A^2B^2\), of degree at most \(4d\),
and it vanishes at infinity by monicity of \(A,B\). Thus the
\(4d+1\) integers from \(0\) to \(4d\) make it identically zero.
Its simple and double coefficients at \(\alpha\) are
\(-m_\alpha\partial'\partial\alpha\) and
\(-m_\alpha\partial\alpha\,\partial'\alpha\), respectively.
Both vanish. For a first derivative in any block other than
\(0,i\), interpolation of \(\partial r_i/r_i\) itself gives
\(\partial\alpha=0\) in that block.

Consequently any root or pole that varies has a nonzero partial
derivative in exactly one block, either \(0\) or \(i\).
If all partial derivatives vanish, differentiating its monic
minimal polynomial shows that the coefficients have all derivatives
zero, since the differentiated polynomial has smaller degree.
Such a root is algebraic over \(L\) by the Laurent series argument.
There are in fact no such constant roots or poles. A constant
root of \(A\) or \(B\) remains one at the centre, where both
polynomials are monic, coprime and have algebraic-number
coefficients. Hence the root is itself an algebraic number.
It persists at all nearby algebraic parameters by the germ
identity, with the reduced pair still coprime. A pole would
give a fixed root of \(P_t\), and a zero a fixed root of
\(\tau^i P_t\). In the latter case apply one fixed extension
of \(\tau^{-i}\) to the algebraic closure of \(L\). Thus in
either case a proper closed image \(g(f^{-1}(c))\) for a fixed
algebraic \(c\) would contain a Zariski dense set. This uses
finiteness on the open under consideration.

Let \(D_i\) be the finite zero and pole divisor in \(Z\), with
\(D_0=0\). By \eqref{eq:iiib-cycle-dlog},
\[
                       D_i-D_j=\tau^j D_{i-j}.
\]
An extension of \(\tau\) to the algebraic closure permutes
the blocks of nonzero derivatives by uniqueness of the extended
derivations. The part belonging to any given block is invariant
under automorphisms over \(\mathcal F\), for the same reason.
Hence the choice of extension has no effect on the conjugate
divisors. For distinct nonzero \(i,j\), the right side has
blocks \(i,j\) only. Thus the part in block zero is the same
for every \(D_i\), \(i\ne0\). Write it as \(-B_0\).
The identity \(\tau^iD_{-i}=-D_i\) then gives
\[
                         D_i=\tau^i B_0-B_0 .
\]

Suppose \(B_0\) had coefficient \(-m<0\) at \(\alpha\).
Each \(\tau^i\alpha\), \(1\le i<q\), would be a pole of \(r_i\)
of order \(m\). They are distinct since they vary in different
blocks. The least common multiple of the monic reduced
denominators over \(\mathcal F\) would have degree at least
\((q-1)m>d\). To specialize this assertion, perform the finitely
many Euclidean divisions for the successive gcds and form the
monic least common multiples. Keep all denominators and nonzero
leading coefficients nonzero and finite. This requires avoiding
the zeros of finitely many nonzero analytic germs, possible at
an algebraic scalar point by the identity theorem applied to
their product. The specialized divisions have the same degrees,
but every specialized reduced denominator divides the one
polynomial \(P_t\) of degree \(d\). This contradiction proves
\(B_0\ge0\).

\paragraph{Recovering the polynomial.}
The monic polynomial \(Q\) with root divisor \(B_0\) is exactly
the reduced denominator of \(r_1\) since the two blocks have
disjoint supports. It has analytic coefficients whose partial
derivatives in all blocks other than zero vanish, by taking
symmetric functions of the roots. Thus its convergent series
in the independent coordinates involve \(u_0\) alone. Write
\(e=\deg_Z Q\), so \(0\le e\le d\). The divisors and the
normalizations at infinity give
\[
       r_i=\frac{\tau^iQ}{Q},\qquad
       \frac{d Q(t,a)}{Q(t,a)}=\omega_a(t).
\]
For the second identity use \(i\ne0\) and differentiate in block
zero in \eqref{eq:iiib-cycle-dlog}. All the grid evaluations of
\(Q\) are nonzero at the centre. If \(e=0\), \(Q=1\).
Otherwise Lemma~\ref{lem:iiib-cycle-twice} at \(2e\) centres
gives \(Q\in L(T_1,\ldots,T_n)[Z]\). Since the actual reduced
denominator divides \(P_t\) at nearby algebraic points,
its coefficients there are algebraic. The finite linear system
used for a single value now gives
\(Q\in\overline\ReconQ(T_1,\ldots,T_n)[Z]\).

Residues at the affine prime divisors give, as before,
\[
           Q(t,a)=c_a\prod_j h_j(t)^{\lambda_{aj}},
           \qquad
           c_a\in\overline\ReconQ^\times,\quad\lambda_{aj}\in\Z .
\]
In particular each \(Q(t,a)\) is a unit on \(V\), and interpolation
at \(e+1\) centres makes every coefficient regular there.
After finite extension \(\xi_a-\kappa(Q(t,a))\) is arithmetic.
Take a nearby algebraic parameter \(t_\dagger\) and put
\[
                  C(Z)=P_{t_\dagger}(Z)/Q(t_\dagger,Z).
\]
This is a monic polynomial of degree \(d-e\). Evaluation at
\(t_\dagger\) identifies the arithmetic difference with
\(\kappa(C(a))\), over a finite extension containing all these
data. Consequently the quotient
\[
                         \frac{P_t(Z)}{Q(t,Z)C(Z)}
\]
takes values in the stable kernel at every centre for every
algebraic \(t\in V\). The two grids make it one. Any root
\(c\) of \(C\) would make \(g(f^{-1}(c))\) contain \(V\),
again impossible. This proves \(C=1\) and \(P_t=Q(t,Z)\)
on all of \(V\). In particular \(e=d\).

\paragraph{Separating the graph.}
We give the finite projection argument of
\cite[B.136, pp.~262--263]{IIIBAOneCont}. Compare the last
part of the proof of Theorem~\ref{thm-recon-orbitcriterion},
which obtains its polynomial under other arithmetic hypotheses.
Work over \(\overline\ReconQ\). On the affine open \(X_0=g^{-1}(V)\)
the equation \(Q(g(x),Y)=0\) makes the reduced Zariski closure
of the graph of \(f\) finite over \(X_0\). Shrink \(X_0\) to
a nonempty principal open avoiding the images of nondominating
components. Let the remaining components \(\Gamma_j\) have
degrees \(b_j\) over \(X_0\). There is at least one, and on
each the actual graph points away from the others are dense,
by the definition of closure. The coordinate \(Y\) is nonconstant
on every component since each fibre of \(f\) is proper closed.

Embed \(X_0\) as a closed subscheme of \(\mathbb A^m\).
Choose a linear projection \(g':X_0\to\mathbb A^n\) that is
finite and for which \((g',Y)\) separates the generic points
of the graph, including the geometric branches. Indeed over
\(\overline\ReconQ(Y)\) the union of the generic fibres of the
\(\Gamma_j\) is embedded in \(X_0\) and has dimension \(n-1\).
For a pair of distinct geometric points of this union, equality
of their projected coordinates imposes \(n\) independent
conditions on the matrix. The incidence therefore has dimension
at most \(nm+2(n-1)-n=nm+n-2\). For general matrices the locus
of such pairs has dimension at most \(n-2\), empty when \(n=1\).
Separability now gives birationality on each component and
distinct images. These open conditions on matrices over
\(\overline\ReconQ(Y)\) admit choices over \(\overline\ReconQ\).
In a principal open clear denominators and require that at least
one coefficient in \(Y\) be nonzero. Intersect with the nonempty
open of finite projections given by centres missing infinity
as in Proposition~\ref{prop:iiib-meta-local}.

Take \(d'=\deg g'\). Apply the whole polynomial argument to
\(g'\) on \(X_0\), after a finite extension defining the open
and the projection. Restricting \(f\) to this dense open preserves
nonconstancy by closedness of the fibres. The polynomial for
\(g'\) has degree \(d'\) and vanishes on the dense actual graph
over its parameter open. The minimal polynomials of \(Y\) on
the components over \(\overline\ReconQ(g')\) are distinct and
have degrees \(d'b_j\), by the separating property. Hence
\[
                         d'\sum_j b_j\le d'.
\]
There is one component, of degree one. On a dense open the
point function is a rational function \(h\) on \(X\).

\paragraph{Extension and descent.}
A pole of \(h\) would give a smooth algebraic point of a pole
divisor near which \(h\) is a unit times a negative power of
a local parameter. Choose the point away from all other
components of the divisor and use the parameter as one of a
system of étale coordinates. Over a finite extension of \(E\)
containing the data, Hensel's lemma gives a local inverse.
Arbitrarily small balls in these coordinates contain points in
the agreement open with nonzero first coordinate arbitrarily
close to zero. Indeed the closure of the image of the excluded
locus has smaller dimension and cannot contain any ball.
This contradicts continuity of \(f\), since the unit has locally
constant absolute value. Thus \(h\) is regular by normality,
using the intersection of the height-one local rings. At each
remaining algebraic point the same argument with étale coordinates
gives density of the agreement open in a neighbourhood over
a finite extension. Continuity gives equality everywhere.
Density and relative equivariance descend \(h\) uniquely to \(E\).

The point assertion now holds over every finite extension of
either base. A connected regular affine source with a rational
point is smooth in characteristic zero and geometrically
integral, since the disjoint geometric components are permuted
transitively and the component
containing the point is fixed. The source is already absolutely weakly
normal. Apply Carlson, Haine and Wolf
\cite[Theorem~4.18(4), pp.~24--25]{ReconCHW} as at the beginning
of the chapter, retaining the relative structural isomorphism.
Their Proposition~2.22 gives rigidity and Corollary~2.32 the
interpretation after localization by universal homeomorphisms.
This proves Theorem~\ref{thm:iiib-cycle} and completes the
alternative proof of Theorem~\ref{thm-recon-unitcriterion}.
\end{proof}

\section{Two unions of inertia fields}
\label{sec:iiib-two-unions}

For a fixed nilpotency class the argument of
\cite[F.38--F.39, pp.~167--169]{IIIBQuartic} uses a bound on
the class of an inertia quotient. What happens when we take
the union of the fields as the class increases? There is a
distinction even between the two familiar series of subgroups
of inertia. Write \(I^{(0)}=I\),
\(I^{(r+1)}=\overline{[I^{(r)},I^{(r)}]}\) and
\(\gamma_1(I)=I,\ \gamma_{c+1}(I)=\overline{[I,\gamma_c(I)]}\).
Keep \(K_p,F_p,B_p,I\) from Section~\ref{sec:iiib-two-grids}.
Following \cite[B.53 and B.57]{IIIBAOne}, put
\[
  K_{p,c}=\overline\ReconQ^{\,\gamma_{c+1}(I)},\qquad
  N=\bigcap_{c\ge1}\gamma_{c+1}(I),\qquad
  K_{p,\mathrm{nil}}=\overline\ReconQ^N .
\]

\begin{theorem}[The two unions]
\leavevmode\clubpenalty=10000\relax\label{thm:iiib-nil-union}\ignorespaces
For every prime \(p\),
\[
 \bigcup_{r\ge0}\overline\ReconQ^{\,I^{(r)}}=\overline\ReconQ,
 \qquad
 \bigcup_{c\ge1}K_{p,c}=K_{p,\mathrm{nil}}.
\]
The first field fails reconstruction. Every finite extension of
the second field satisfies \(\ReconR\), as does every subfield
of such an extension. Each \(K_{p,c+1}/K_{p,c}\) is infinite.
\end{theorem}

We give the argument of \cite[B.137--B.138, pp.~264--269]{IIIBAOneCont}
for all primes. Its arithmetic input is a relation between one
tame translate of a number and the number itself. It allows
nontorsion elements in the Kummer kernel. We explain afterwards
why the earlier calculation for \(p\ge5\) gives more information
about this kernel. See Section~\ref{sec:iiib-archimedean} for its
use in a proof by complex absolute values.

\subsection{Finite quotients and successive stages}

Recall that \(I=G_{K_p}\), where the valuation of the strictly
henselian discrete valuation ring has value group \(\Z\) and residue field \(\overline{\ReconFp}\).
In a finite Galois extension of \(K_p\) the valuation extends uniquely
and the residue field stays fixed. The whole Galois group is inertia,
an extension of a cyclic group of order prime to \(p\) by a finite
\(p\)-group \cite[Tags 09EE and 0BUA]{IIIBInertia}.
Indeed the action on the cotangent line gives the tame character.
Successive kernels acting trivially on longer quotients of the
valuation ring have additive groups in the successive layers.
Every finite quotient is therefore solvable. Each algebraic
number lies in some finite Galois extension of \(K_p\), hence is
fixed by some \(I^{(r)}\). On \(\overline\ReconQ\) a nontrivial
automorphism, for example complex conjugation, gives a semilinear
autoequivalence on the affine line over the base topos of sets.
It preserves closed points. A polynomial inducing its point map
would fix all rational numbers, so would be the identity, which
does not induce that map
\cite[B.53, pp.~152--153]{IIIBAOneCont}.

For the other union, any open subgroup containing \(N\) contains
some \(\gamma_{c+1}(I)\) by compactness, giving the second
equality of fields. A finite quotient factors through \(I/N\)
precisely when it is nilpotent. Its Sylow groups then commute.
Passing to limits gives
\[
                 I/N=Q_{(p)}\times T,\qquad
                 T=\prod_{\ell\ne p}\Z_\ell(1),
\]
where \(Q_{(p)}\) denotes here the maximal pro-\(p\) quotient of
\(I\). Indeed all finite \(p\)-group quotients survive, as
does the whole tame quotient. The latter is procyclic of order
prime to \(p\), with a quotient of order \(m\) for each \(m\)
prime to \(p\), given by adjoining \(p^{1/m}\). These extensions
are cyclic since \(\mu_m\subset K_p\), and have degree \(m\)
by valuation. The compatible tame characters give the displayed
identification. The action on all roots of unity factors through
\(I/N\) since it is abelian.

\paragraph{The size of a step.}
We include the calculation of
\cite[F.37 and F.39, pp.~164 and 168]{IIIBQuartic}.
Let \(L=K_p(\zeta_p)\), \(\pi=\zeta_p-1\) and
\(\Delta=\ReconGal(L/K_p)\), including \(\pi=-2\) if \(p=2\).
Eisenstein gives \([L:K_p]=p-1\) and uniformizer \(\pi\).
For \(U^j=1+\pi^j\mathcal O_L\), the action on
\(U^1/U^2\simeq\overline{\ReconFp}\) is by the mod-\(p\)
cyclotomic character, since
\(\sigma\pi\equiv\bar\chi_p(\sigma)\pi\bmod\pi^2\).
If \(x^p\in U^1\), reduction gives \(x\in U^1\) and binomial
expansion gives \(x^p\in U^2\). Thus \(U^1/U^2\) is a quotient
of the image of \(U^1\) in \(L^\times/(L^\times)^p\). Taking
the character part is exact by averaging over \(\Delta\).
Kummer theory and inflation--restriction now give
\[
 H^1(I,\ReconFp)
  \simeq H^1(G_L,\ReconFp)^\Delta
  \simeq \bigl(L^\times/(L^\times)^p\otimes_{\ReconFp}
                             \mu_p^\vee\bigr)^\Delta ,
\]
where \(\mu_p^\vee\) is the linear dual. This space is
infinite-dimensional.

Also \(H^2(I,\ReconFp)=0\), by restriction to wild inertia
and the calculation in Section~\ref{sec:iiib-wildrank}.
Indeed higher cohomology of \(T\) on discrete \(p\)-primary
modules vanishes by averaging on finite quotients, so the
Hochschild--Serre sequence identifies degree two with the tame
invariants of degree two on wild inertia. It follows that
every finite \(p\)-group \(A\) is a quotient of \(I\). First
surject onto \(A/\Phi(A)\), the quotient by the intersection
of its maximal subgroups. Lift through successive central kernels
of order \(p\) inside \(\Phi(A)\). To obtain such a series take
at each step a subgroup of order \(p\) in the intersection of
the remaining nontrivial normal subgroup with the centre.
The class equation makes the intersection nontrivial. The obstruction to each lift vanishes by
the \(H^2\) calculation. A proper image could not surject on
the Frattini quotient.

Take arbitrary finite powers of the upper unitriangular group
of size \(c+2\) over \(\ReconFp\). Matrices with the first
\(r-1\) superdiagonals zero have commutators with the analogous
matrices for \(s\) vanishing up to superdiagonal \(r+s-1\),
by multiplication. The successive elementary transvections
have iterated commutator \(1+E_{1,c+2}\), up to inversion.
The last nontrivial lower central term is therefore the
\((c+1)\)-st, of order \(p\) in each factor. Hence
\(\gamma_{c+1}(I)/\gamma_{c+2}(I)\) surjects onto arbitrarily
large elementary abelian \(p\)-groups, as required.

\paragraph{Separation from every single nilpotent stage.}
\phantomsection\label{par:iiib-meta-separation}
The distinction between the derived and lower central series
can already be seen at the second derived field. The comparison
is \cite[F.40, pp.~169--171]{IIIBQuartic}.
For no prime \(q\) and positive \(c\) can \(B_p\) be embedded
in a finite extension of \(K_{q,c}\).

Indeed set \(s=1\) for odd \(p\) and \(s=2\) for \(p=2\).
Use the semidirect product of two cyclic groups of order \(p^n\)
generated by \(a,b\), in which \(bab^{-1}=a^{1+p^s}\).
This is defined since raising \(1+p^s\) to the \(p\)-th power
increases its congruence to one by at least one power of \(p\),
and the same holds at the following steps. Denote the group
by \(Q_n\). It is metabelian and
\[
     \gamma_{c+1}(Q_n)=\langle a^{p^{sc}}\rangle,\qquad
     |\gamma_{c+1}(Q_n)|=p^{n-sc}\quad(n>sc),
\]
since commutation with \(b\) takes each power of \(a\) to its
\(p^s\)-th power, up to inversion. The surjections \(I\to Q_n\)
just proved possible all factor through \(I/I''\). Thus the
image of \(\gamma_{c+1}(I)\) in \(I/I''\) is infinite. An
inclusion \(B_p\subseteq L\) with \(L/K_{p,c}\) finite would
place the finite-index subgroup \(G_L\) of
\(\gamma_{c+1}(I)\) inside \(I''\), which is impossible.

For an abstract embedding into \(L\) finite over \(K_{q,c}\),
extend it to \(g\in G_{\ReconQ}\). The field \(L\) is not
algebraically closed, by the infinite next step just proved.
The rank-one henselian valuation on \(gB_p\) extends to a
henselian valuation on \(L\), since \(L/gB_p\) is algebraic.
The two-valuation argument on p.~\pageref{par:iiib-meta-model}
identifies this valuation with the one above
\(q\). Thus \(p=q\), and uniqueness of prolongation gives
\(g\in D_p\), using the fixed choice of place for each prime.
This preserves \(I''\), reducing to the impossible inclusion.

There is also a global distinction. Let \(E/B_p\) be finite
and \(D\subset E\) a number field. One can choose \(g\in G_D\)
moving the selected place. Indeed, by the Chinese remainder
theorem choose an algebraic integer \(u\in D\)
with \(v(1-u)>2v(2)\) at this place and valuation one at
a different finite place. Hensel's lemma makes \(u\) a
square in \(D_v\). Its square root generates a genuine
quadratic extension in which the first place splits. Any lift
of the nonidentity automorphism moves the selected place.
The valuations on \(E\) and \(gE\) are henselian of rank
one. Their prolongations to \(E\cdot gE\) must be distinct,
since their unique extensions to \(\overline\ReconQ\) are
the two distinct places just constructed.
Consequently \(E\cdot gE=\overline\ReconQ\), again by
\cite[Theorem~9.44, p.~240]{M149KuhlmannHensel}.
This rules out containment in a proper normal algebraic
extension of a number field, after adjoining that number field
to \(E\) if necessary. Nor can \(E\) be finite over such a
normal field. Otherwise \(G_E\) and \(gG_Eg^{-1}\) would
both have finite index in its absolute Galois group and have
trivial intersection. Yet \(G_E\) contains the nonabelian
subgroup \(P_M''\) of the torsion-free \(G_M\) above.

Finally \(B_p\) is countable and algebraic over \(\ReconQ\).
Its residue field is \(\overline{\ReconFp}\) and its value
group is \(\ReconQ\), since every root of \(p\) belongs to
\(B_p\). Its roots of unity rule out sub-\(q\)-adicity for
every \(q\) by the argument of
Corollary~\ref{cor-recon-cyclotomiclocal}. At any place above
\(q\), with \(v(q)=1\), the values of
\(\zeta_{q^j}-1\) for primitive roots have denominators
\(q^{j-1}(q-1)\) by Eisenstein. Thus a bound on the wild
parts of the ramification indices is unavailable as well.

\subsection{The action of the tame factor}

Write \(K=K_{p,\mathrm{nil}}\). For odd \(p\) the image of
\(T\) under \(\chi_p\) is \(\mu_{p-1}\), since \(I\) maps
onto \((\Z/p)^\times\), its pro-\(p\) quotient cannot contribute
to this image, and \(T\) has no nontrivial pro-\(p\) quotient.
At two the image of \(T\) is trivial.

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-nil-action}\ignorespaces
Let \(E/K\) be finite, \(a\in E^\times\), \(\kappa_E(a)=0\).
Let \(\sigma\in I\) lift any \((1,t)\in Q_{(p)}\times T\).
Choose a finite Galois number field \(D\) containing \(a\)
and generators of \(E/K\), and set \(M=D_v\). Then
\[
                 \kappa_M(\sigma a)=\chi_p(\sigma)\kappa_M(a).
\]
In particular, for \(\chi_p(\sigma)=\epsilon\in\{1,-1\}\)
one has \(\sigma(a)/a^\epsilon\in\mu_\infty\).
\end{lemma}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-nil-action:proof}\ignorespaces
This is the common argument of \cite[B.57, pp.~94--96]{IIIBAOne}
and \cite[B.106 and B.137]{IIIBAOneCont}. Since
\(\mu_\infty\subset K\), rational vanishing of the Kummer
character means integral vanishing, so all \(p\)-power roots of
\(a\) belong to \(E\). The field \(KD\) is stable under \(D_p\)
since \(N\) is characteristic in \(I\). It therefore contains
the corresponding roots for the finite list of local conjugates
\(a_1,\ldots,a_m\) of \(a\). Put
\[
 F=K_pD(\mu_{p^\infty}),\qquad
 R=F(a_j^{1/p^n}:1\le j\le m,\ n\ge1).
\]
Both extensions of \(K_p\) are Galois. The group
\(A=\ReconGal(R/F)\) embeds by Kummer characters in
\(\Z_p(1)^m\), so is torsion-free. The image \(C\) of \(N\)
in \(\ReconGal(R/K_p)\) is finite since \(R\subset KD\)
and \(KD/K\) is finite. Centrality modulo \(N\) gives
\[
                       [\sigma,A]\subset C\cap A=1 ,
\]
using normality of \(A\).

Identify the decomposition group \(D_p\) with the absolute
Galois group of \(\Q_p\) at our chosen place. This gives
\(G_M=D_p\cap G_D\). Let \(J=I_M=I\cap G_D\), \(J_0=J\cap\ker\chi_p\). Thus
\(J_0=G_F\) and its restriction to \(R\) surjects onto \(A\).
For \(g\in J_0\) the Kummer value of \(\sigma a\) at \(g\)
is \(\sigma\) applied to the value for \(a\) at
\(\sigma^{-1}g\sigma\). On \(R\) the latter automorphism acts
as \(g\). This proves the claimed equality on \(J_0\).

Restriction from \(J\) to \(J_0\) is injective in degree one
with coefficients \(\Q_p(1)\), by the abelian cocycle argument
in Lemma~\ref{lem:iiib-meta-kernel} applied to \(J/J_0\).
Indeed \(\chi_p(J)\) is infinite. Restriction from \(G_M\)
to \(J\) is injective as well because \(\Q_p(1)^J=0\).
Both elements lie in \(M\), so this gives the first assertion.
The second follows from the kernel \(\mu(M)\) on \(M^\times\).
\end{proof}

\paragraph{Centres for the two grids.}
For all primes choose an odd prime \(\ell\nmid p(p-1)\) and
\(b=p^{1/\ell}\), positive in a chosen complex embedding.
The tame cyclic extension of \(K_p\) generated by \(b\) lies
in \(K\). Choose \(t\) in the pro-\(\ell\) factor of \(T\)
with nontrivial image there. Its lift \(\sigma\) as in the
lemma satisfies
\[
           \sigma b=\omega b,\qquad
           \omega\in\mu_\ell\setminus\{1\},\qquad
           \chi_p(\sigma)=1.
\]
It fixes \(i=\sqrt{-1}\), since inertia fixes the roots of
unity of order prime to \(p\), and its \(p\)-cyclotomic
character is one. We have \(\kappa_E(1-b)\ne0\) on every
finite \(E/K\). Otherwise the lemma would make
\((1-\omega b)/(1-b)\) a root of unity, whereas
\[
                  |1-\omega b|^2-|1-b|^2
                      =2b(1-\operatorname{Re}\omega)>0
\]
in the complex embedding. This includes \(b=2^{1/3}\) at two.

At three one can alternatively take \(b=\sqrt3\) and \(t\)
with cyclotomic value \(-1\). Its lift fixes \(i\) and moves
\(\sqrt{-3}=1+2\zeta_3\) to its negative, hence also \(b\).
Use \(\kappa_E(3)\ne0\) in this case, since otherwise
\(\sigma(3)3=9\) would be a root of unity.

Take either choice and put \(\epsilon=\chi_p(\sigma)\).
Let \(R_0=P/Q\) be a quotient of monic polynomials of degree
\(d\) over the algebraic numbers. Use the grids
\(\mathcal A_0,\ b+\mathcal A_0\) of Section~\ref{sec:iiib-two-grids}
with this shift. Suppose all numerator and denominator values
are nonzero there and the ratios have zero Kummer class over
finite extensions of \(K\) containing their data. Then \(R_0=1\).
Indeed the lemma shows that
\[
                      \frac{\sigma R_0}{R_0^\epsilon}
\]
takes only roots of unity on the first grid. The numerator and
denominator are monic of degree at most \(2d\). Interpolation
of their absolute squares gives \(\sigma R_0=R_0^\epsilon\)
as before. Indeed the squared absolute values have degree
at most \(4d\) in each real coordinate, and equality everywhere
makes the quotient of the two monic polynomials constant
by holomorphy off the zeros.
The leading coefficients agree. Applying this to \(R_0(b+Z)\) gives
\[
             (\sigma R_0)(\sigma b+Z)=R_0(b+Z)^\epsilon .
\]
Thus \(R_0(\sigma b+Z)=R_0(b+Z)\). A finite pole would have
infinitely many distinct translates in characteristic zero.
The resulting polynomial has value one at infinity, so is one.

\subsection{Reconstruction at the union}

\begin{proof}[Proof of Theorem~\ref{thm:iiib-nil-union}]
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:iiib-nil-union:proof}\ignorespaces
It remains to prove the positive reconstruction statement.
For a finite extension \(E/K\) the chosen nonzero character
persists on every finite point field. Each field is henselian by algebraic extension and the
character shows that it is not separably closed. Hence point functions are
continuous by the argument of Section~\ref{sec:iiib-cycle}
using \cite[Proposition~3.6 and Corollary~A.9]{ReconCHW}
and \cite[Corollary~6.13]{ReconJTWY}.

Take a nonconstant point map on a smooth geometrically integral
affine source over \(E\) with target the affine line. For every
finite Noether projection of degree \(d\), use the two grids
just constructed and the transfer calculation
\eqref{eq:iiib-meta-norm}. Choose \(D\) finite Galois over
\(\ReconQ\) containing generators of \(E/K\), the equations,
centres, boundary components and data for normalization at
\(t_*\), including the points of the fibre and their outputs.
With \(M=D_v\), the group
\(N_1=G_{KD}=N\cap G_D\) is normal in \(G_M\) and fixes
the Tate twist. Over \(KD\) the arithmetic term at \(a\)
is the restriction of
\[
           \kappa_M(P_{t_*}(a))-
                       \sum_j\lambda_{aj}\kappa_M(h_j(t_*)).
\]
Comparing evaluations for \(t\) and \(s t\), \(s\in G_M\),
gives zero Kummer class for \(P_{s t}(a)/(sP_t)(a)\)
over a common finite point field. The grid calculation yields
\(P_{s t}=sP_t\). Here \(s\) fixes both grids. The separate
\(\sigma\) used to prove the grid calculation moves \(b\).

Use \(1-b\) in the first choice, or \(3\) in the second.
Its integral Kummer character has nonzero image on \(N_1\).
As in Section~\ref{sec:iiib-cycle}, divide the argument by
taking a \(p^r\)-th root inside \(KD\) if the image is
\(p^r\Z_p(1)\). Enlarge \(M\) by this root and \(\mu_q\).
The resulting cyclic extension of degree \(q=p^s>d+1\)
obtained by taking a \(q\)-th root still has \(N_1\) mapping
onto its group. Normality gives \eqref{eq:iiib-cycle-error},
hence \eqref{eq:iiib-cycle-logs}.

Now the proof in Section~\ref{subsec:iiib-cycle-ratios} applies
from interpolation of the reduced fractions onwards. It uses
the \(4d+1\) integer centres to separate the variables,
\(q-1>d\) to prove positivity and
Lemma~\ref{lem:iiib-cycle-twice} to recover the rational
polynomial. In the last comparison the quotient
\(P_t(Z)/(Q(t,Z)C(Z))\) has zero Kummer class at every centre
over a finite extension. The grid argument above gives equality.
This step needs no identification of the kernels across fields.
The exclusion of a fixed root, the second projection and the
removal of poles now give the actual regular function. The
constant case is immediate by equivariance. For a smooth connected affine source, split its geometric
components over a finite extension and apply the argument on
each. They are disjoint by smoothness. Uniqueness on the
geometric points gives Galois descent of the resulting morphism.
The point criterion \cite[Theorem~4.18(4)]{ReconCHW}
proves \(\ReconR(E)\), and
Lemma~\ref{lem-recon-algebraicdescent} applies to every subfield,
since all these extensions are algebraic over \(\ReconQ\).
\end{proof}

\subsection{The sharper Kummer assertion and the small primes}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-nil-kummer}\ignorespaces
For \(p\ge5\) and every finite \(E/K_{p,\mathrm{nil}}\),
\[
 \ker\kappa_E=\bigcap_{r\ge1}(E^\times)^{p^r}=\mu_\infty,
 \qquad
 \kappa_E(x)=\alpha\kappa_E(p),\quad\alpha\in\Q_p
                      \ \Longrightarrow\ \alpha\in\ReconQ .
\]
At two and three the kernel contains nontorsion elements already
on \(K_{p,\mathrm{nil}}\).
\end{proposition}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-nil-kummer:proof}\ignorespaces
We use \cite[B.57--B.58, pp.~94--96]{IIIBAOne} and
\cite[B.57--B.58, pp.~159--161, and B.106, pp.~217--218]{IIIBAOneCont}.
In every case the Kummer kernel is the intersection of the
power subgroups, since all roots of unity are present.
For \(p\ge5\) choose a lift \(\sigma\) in
Lemma~\ref{lem:iiib-nil-action} with \(\chi_p(\sigma)=\zeta\)
a primitive \((p-1)\)-st root of unity. If \(a\in\ker\kappa_E\),
apply valuation and logarithm to the equality over \(M\).
We obtain
\[
           v_p(a)=\zeta v_p(a),\qquad
           \log(\sigma a)=\zeta\log(a).
\]
Thus \(a\) is a unit. The Baker--Brumer theorem
\cite{IIIBBrumer}, in the form proved by Rousseau
\cite[theorem on p.~11-01, proof pp.~11-02--11-07]{q31-Rousseau1969},
says that rational linear independence of the logarithms of
\(p\)-adic units algebraic over \(\ReconQ\) implies linear
independence over \(\overline\ReconQ\). Here both units are
algebraic numbers. The relation forces rational dependence,
so a nonzero \(\log(a)\) would give \(\zeta\in\ReconQ\),
impossible since \(p-1>2\). Hence \(a\) is torsion by the local
unit logarithm. Conversely every root of unity is in the kernel.

For the scalar assertion take \(D\) as in the lemma with \(x\)
in place of \(a\) and put \(N'=G_{KD}\). Conjugating the
relation on \(N'\) by \(g\in I\) gives
\(\kappa_{KD}(g(x)/x)=0\), since \(p\) is fixed. Each ratio
is torsion in \(D\). Thus \(x^m\in K_p\) for \(m=|\mu(D)|\).
The class
\(\kappa_I(x^m)-m\alpha\kappa_I(p)\) inflates from \(I/N'\).
The finite kernel \(N/N'\) acts trivially on \(\Q_p(1)\) and
has zero first cohomology with those coefficients, so we can
use \(I/N\) instead. Its central element with cyclotomic value
\(\zeta\ne1\) makes every cocycle a coboundary by the same
central cocycle identity as before. Thus the class on \(I\)
vanishes. Take a finite unramified extension of \(\Q_p\)
containing \(x^m\), possible since \(x^m\) is fixed by inertia.
Restriction to \(I\) is injective on its rational Kummer classes,
so valuation gives \(m\alpha=v_p(x^m)\in\Z\).
In particular these two assertions alone also give
reconstruction via Theorem~\ref{thm-recon-orbitcriterion}
with the two fields equal and \(p\) as the chosen element.

For \(p=2\) take \(a=2\). The splitting field of \(X^{2^n}-2\)
over \(K_2\) has a \(2\)-group as Galois group, by adjoining
first \(\mu_{2^n}\) and then one radical. Thus all these roots
belong to \(K_{2,\mathrm{nil}}\).

For \(p=3\) put \(z=\sqrt{-3}\), \(a=(2+z)/(2-z)\).
Over \(K_3\) the quadratic field \(F_0=K_3(\mu_3)\) contains
\(a\), and its involution inverts \(a\). Hence for
\(b_n^{3^n}=a\) the extension
\(R_n=F_0(\mu_{3^n},b_n)\) is Galois over \(K_3\), with
\(3\)-group \(P_n=\ReconGal(R_n/F_0)\). Choose an involution
\(s\) in \(\ReconGal(R_n/K_3)\) by Cauchy's theorem. It
acts by inversion on \(\mu_{3^n}\), since its exponent is
\(-1\bmod3\) and has square one modulo \(3^n\).
Write \(s(b_n)=\xi/b_n\), \(\xi\in\mu_{3^n}\).
Then \(s^2(b_n)=\xi^{-2}b_n\), so \(\xi=1\).
For \(g\in P_n\) write \(g(b_n)=\eta b_n\). Both \(sg\)
and \(gs\) send \(b_n\) to \(\eta^{-1}/b_n\), and they agree
on the roots of unity. Thus the group is
\(P_n\times\langle s\rangle\), nilpotent. All \(b_n\) lie
in \(K_{3,\mathrm{nil}}\). Yet \(a+a^{-1}=2/7\) is no
algebraic integer, excluding torsion.
\end{proof}

\paragraph{What a fixed bound gives at every prime.}
\phantomsection\label{par:iiib-bounded-nil}
For a positive integer \(d\) fixed in advance and every finite
extension \(E/K_{p,d}\), the two conclusions
\begin{equation}\label{eq:iiib-fixed-nil}
  \ker\kappa_E=\mu_\infty,\qquad
  \kappa_E(b)=\alpha\kappa_E(p)
        \quad\Longrightarrow\quad\alpha\in\ReconQ
        \quad(b\in E^\times,\ \alpha\in\Q_p)
\end{equation}
hold at every prime, including two and three. We give the argument of
\cite[B.123, pp.~240--241]{IIIBAOneCont}, beginning with
\cite[F.38(1) and F.39, pp.~167--168]{IIIBQuartic}.

Let \(\Gamma\) be profinite nilpotent of finite class and
let \(\chi:\Gamma\to\Q_p^\times\) be continuous and nontrivial.
Then \(H^1(\Gamma,\Q_p(\chi))=0\). Indeed, for a cocycle \(u\),
an element \(z\) of the center \(Z\) and any \(g\in\Gamma\),
\[
             (\chi(z)-1)u(g)=(\chi(g)-1)u(z).
\]
If \(\chi(z)\ne1\) for some \(z\), this exhibits \(u\) as
a coboundary. Otherwise take \(g\) with \(\chi(g)\ne1\).
Then \(u\) is zero on \(Z\) and descends to a continuous
cocycle for the nontrivial character of \(\Gamma/Z\).
Induction on the class finishes the proof.

Choose a finite Galois number field \(D\) containing generators
of \(E/K_{p,d}\) and the element being tested. With \(M=D_v\)
put
\[
  J=I_M=I\cap G_D,\qquad
  H=G_{K_{p,d}D}=\gamma_{d+1}(I)\cap J .
\]
Then \(\Gamma=J/H\) has class at most \(d\). The cyclotomic
character factors through it since \(H\subseteq I'\), and
has infinite image since \(J\) is open in \(I\). It follows that
\[
 H^1(G_M,\Q_p(1))\longrightarrow H^1(J,\Q_p(1))
                \longrightarrow H^1(H,\Q_p(1))
\]
are both injective. For the first arrow the \(J\)-invariants of
the coefficients vanish. For the second, a cocycle vanishing on
\(H\) descends to \(\Gamma\), where we have just proved the
vanishing. There are no nonzero coboundaries on \(H\).

Thus a zero class over \(E\) gives a zero local class, and
the valuation and logarithm as in Lemma~\ref{lem:iiib-meta-kernel}
make the element a root of unity. Conversely \(K_{p,d}\)
contains all roots of unity and hence all divisions of each.
For a proportionality apply the same injections to the difference
of the local classes of \(b\) and \(p\) with coefficients \(1\)
and \(-\alpha\). With \(v_M\) normalized to have group \(\Z\),
we obtain \(\alpha=v_M(b)/v_M(p)\).

This gives reconstruction directly by
Theorem~\ref{thm-recon-orbitcriterion}, with both base fields
equal to \(K_{p,d}\) and chosen element \(p\). Indeed this
field is henselian, and \(p\) has nonzero class. The same
calculation applies with any finite extension as base, and
each such field is algebraic over every one of its subfields.
This proves the assertion of \cite[F.39]{IIIBQuartic} by
a different argument. In Section~\ref{sec:iiib-archimedean}
we give the proof of \cite[B.123]{IIIBAOneCont} using absolute
values. At the union, induction on a finite class is no longer
available. The two examples in
Proposition~\ref{prop:iiib-nil-kummer} show what can change.

\paragraph{The Picard condition.}
Even at the larger primes the two amenability conditions in
\cite[Definition~5.15, p.~27]{ReconCHW} both fail for
\(K=K_{p,\mathrm{nil}}\). The torus \(\ReconGm\) already has
the nonzero divisible subgroup \(\mu_\infty\). For the second
condition consider the curve of \cite[p.~161]{IIIBAOneCont},
\[
                   A:\quad y^2+xy=x^3-p .
\]
It has \(c_4=1\) and \(\Delta=p(1-432p)\), so the equation
is minimal at \(p\) and \(v_p(j)=-1\). The reduced node
has distinct rational tangent lines \(y=0\) and \(y+x=0\)
also at two, giving split multiplicative reduction.
Tate uniformization
\cite[Theorem~1, p.~6, and pp.~18--19 of the linked text]{sel-Tate1995}
gives a compatible inclusion of \(\mu_{p^r}\) in \(A[p^r]\).
Indeed the parameter \(q\) belongs to \(\Q_p\) by inversion
of the series for \(j\), and the parametrization identifies
the roots of unity with their images modulo \(q^\Z\)
\cite[Theorem~2, pp.~4--5]{IIIBKedTate}.
For the restriction to \(I'\) it already suffices to have
the same \(j\)-invariant. Indeed \(v_p(j)<0\) excludes \(0,1728\).
The only geometric automorphisms preserving the origin are then
\(\pm1\), so an isomorphism over the algebraic closure yields
at most a quadratic twist. Both the twisting character and
the cyclotomic character are trivial on commutators.
The torsion coordinates are algebraic over \(\ReconQ\) since
\(A\) is defined there. Thus they lie, for this line, in
\(F_p\subset K\). Sending \(P\) to the class of \((P)-(0)\)
gives an injection
\[
                 \Z_p(1)\hookrightarrow
                        T_p\operatorname{Pic}(A_K).
\]
The transfer to a factorial open in the preceding proofs is
what permits the calculation without vanishing of this module.

\paragraph{A quotient with no invariant lift.}
\phantomsection\label{par:iiib-tate-no-lift}
The same curve explains an obstruction to using
inertia invariants over \(B_p\). In the argument over the
abelian inertia field \(F_p\), one works with functionals on
a Tate module modulo those annihilating the Kummer classes
of all points over all finite extensions. A projection onto
inertia invariants lifts an invariant class when the inertia
action is semisimple after a finite extension and the class is
taken over that extension \cite[F.37, steps 3--4, pp.~165--166]{IIIBQuartic}.
Indeed, in a semisimple representation every invariant subspace
has a stable complement, so invariants map onto invariants in
a quotient. Passing to \(B_p\) can destroy this surjectivity
even when the vector space in question has dimension two.
We give the example of \cite[F.41, pp.~171--173]{IIIBQuartic}.

Take \(A\) as above, put \(H=I''\) and write
\(V=T_pA\otimes_{\Z_p}\Q_p\). Work over a finite extension
\(M_0/\Q_p\) of degree at most two where \(A\) is isomorphic
to the Tate curve with parameter \(q\). In fact split reduction
allows \(M_0=\Q_p\). To see directly that a possible quadratic
twist causes no difficulty, choose a rational representative of
the local square class, using density and openness of squares.
Thus \(M_0=(D_0)_v\) with \(D_0\) equal to \(\ReconQ\) or a
quadratic number field, and \(D_0\subset F_p\). The inverse
series on p.~17 of \cite{sel-Tate1995} gives \(v_p(q)=1\).
The parameter is local throughout.

For a finite extension \(M/M_0\) Tate's parametrization
\(\varphi:M^\times/q^\Z\to A(M)\) gives the exact sequence
of \(G_M\)-modules
\[
          0\longrightarrow\Q_p(1)\longrightarrow V
             \longrightarrow\Q_p\longrightarrow0 .
\]
The extension class is \(\kappa_M(q)\). Indeed the torsion of
order dividing \(p^n\) is represented by \(w\) with
\(w^{p^n}=q^j\), modulo \(q^\Z\). Its quotient coordinate
is \(j\bmod p^n\). Lift \(1\) by compatible roots of \(q\)
and take the differences with their conjugates
\cite[Theorem~1, p.~6, and pp.~18--19]{sel-Tate1995}.
The image of \(I'\subset G_{M_0}\) on \(V\) is upper
unipotent in a basis adapted to this sequence. These matrices
commute, so \(H\) acts trivially. Dualizing and twisting gives
\begin{equation}\label{eq:iiib-tate-lift}
 0\longrightarrow\Q_p(1)\longrightarrow
 S=\operatorname{Hom}_{H}(V,\Q_p(1))
 \xrightarrow{\ r\ }\Q_p\longrightarrow0 ,
\end{equation}
where \(r\) is restriction to the cyclotomic line. Here \(S\)
is the full Hom space, with the usual conjugation action,
including the action on the target. For every such \(M\),
\(\kappa_M(q)\) is nonzero by valuation and stays nonzero on
\(I_M\), since \(\Q_p(1)^{I_M}=0\). The connecting map sends
\(1\) to this class up to sign. Hence \(S^{I_M}=0\).

It remains to identify the quotient using \emph{actual points}
of \(A\). Let \(N_A\subset S\) consist of those \(\lambda\)
for which \(\lambda_*\kappa_{A,E}(P)=0\) for every finite
\(E/B_p\) and \(P\in A(E)\). Here the Kummer class is formed
with compatible divisions by \(p^n\) and rationalized. Then
\[
           N_A=\ker r,\qquad
           (S/N_A)^{I_M}=S/N_A=\Q_p .
\]
First take \(D_0\subset D\subset E\) a number field over which
\(P\) is defined. We have \(G_E\subset G_M\) for \(M=D_v\).
Write \(P=\varphi(u)\) over \(M\). If \(u_n^{p^n}=u\) with
compatible choices, then
\[
 g\varphi(u_n)-\varphi(u_n)=\varphi(g(u_n)/u_n)
                     \qquad(g\in G_M).
\]
The right hand side lies in the cyclotomic line at every level,
compatibly. Thus \(\ker r\subset N_A\).

Conversely suppose \(r(\lambda)\ne0\). There is an
\(a\in B_p^\times\) with nonzero Kummer class on \(H\).
Indeed \(H\) is nontrivial by \eqref{eq:iiib-wild-central}
and its proof. It lies in wild inertia since tame inertia
is abelian. In particular it is itself free pro-\(p\) by
\cite[Corollary~3.12.5]{ReconRibes}. A nontrivial pro-\(p\) group has a nontrivial finite
\(p\)-group quotient and hence a quotient of order \(p\).
Apply Kummer theory over \(B_p\) to this quotient
\cite[Theorem~3.3]{ReconSnowden}. The integral character of
\(a\) has nonzero reduction modulo \(p\), so is nonzero
rationally. Equivalently one can take one of \(x,1-x\) with
\(x\in B_p\setminus F_p\) by Lemma~\ref{lem:iiib-meta-kernel}
if only rational nonvanishing is wanted.

Divide by a chosen \(p^{v_p(a)}\) and then by the root of
unity of order prime to \(p\) with the resulting residue.
Neither division changes the rational class, since every
rational power of \(p\) belongs to \(W_p\). Taking a large
\(p\)-power now gives a principal unit \(u\)
with \(v_p(u-1)\) as large as desired.
Its rational class remains nonzero. Choose
\(D_0\subset D\subset B_p\) finite over \(\ReconQ\) containing
\(u\), put \(M=D_v\), and set \(P_0=\varphi(u)\).
The displayed cocycle calculation gives
\[
 \lambda_*\bigl(\kappa_{A,M}(P_0)|_H\bigr)
                         =r(\lambda)\kappa_H(u)\ne0 ,
\]
where restriction to \(H\) comes first, since \(\lambda\)
need not be \(G_M\)-equivariant. We have only used
\(P_0\in A(M)\), and its coordinates need not be known to
be algebraic numbers.

Multiply \(\lambda\) by a power of \(p\) to make it integral
on \(T_pA\). The nonzero homomorphism on \(H\) survives modulo
some \(p^n\). Its value as a homomorphism modulo \(p^n\)
is unchanged if we move \(P_0\) by a point of \([p^n]A(M)\).
This is an open subgroup, since multiplication by \(p^n\)
has nonzero derivative in a local parameter at the origin.
Alternatively, under Tate's parametrization it contains the
images of all sufficiently deep principal units, by Hensel's
lemma and \cite[(42)--(44), p.~12]{sel-Tate1995}.

We can make this move to a point with coordinates algebraic
over \(D\). Indeed \(P_0\) is affine, since \(u\) is a unit distinct
from \(1\), hence lies outside \(q^\Z\). One partial derivative of the Weierstrass
equation is nonzero there. Approximate the other coordinate
by an element of \(D\) and solve for the first in \(M\)
by Hensel's lemma, as close to its original value as desired.
The resulting coordinates are algebraic over \(D\), and
\(M\cap\overline\ReconQ\subset B_p\) because \(H\subset G_M\).
This gives a point of \(A(B_p)\) with nonzero evaluation
modulo \(p^n\). Since the action of \(H\) is trivial, a
nonzero integral homomorphism into \(\Z_p(1)\) remains
nonzero rationally. Thus \(\lambda\notin N_A\).

In particular the map \(S^{I_M}\to(S/N_A)^{I_M}\) misses the
entire nonzero part of the quotient after every finite change
of the local field. Taking a parameter in a completion does
not furnish a global point map with compatible restrictions
to punctured lines. Theorem~\ref{thm:iiib-cycle} proves
reconstruction over \(B_p\) by the norm argument without
requiring an invariant lift.

\subsection{Which local calculations survive a change of residue field?}
\label{sec:iiib-dv}

For the norm argument one needs to vary algebraic points in a
complete field, and to read a logarithm in cohomology. These are
two different uses of completion. To see the distinction, take
\(D=\ReconQ(t)\). Sending \(t\) to a transcendental element of
\(\Q_p\) gives completion \(\Q_p\). Giving a polynomial the
minimum valuation of its coefficients gives residue field
\(\ReconFp(t)\). Indeed after extracting powers of \(p\) the
product of two nonzero reductions is nonzero. In the second
case even the cosets of the maximal ideal in the valuation ring
give an infinite disjoint open cover with no finite subcover.

Let \(D/\ReconQ\) be finitely generated with a discrete valuation
of mixed characteristic \((0,p)\), completion \(M\) and residue
field \(k\). In an algebraic closure \(\overline M\) let
\(\Omega\) be the algebraic closure of \(D\). Fix the valuation
induced from \(\overline M\). In the case
\(D\subset\overline{\Q}_p\) with the induced valuation,
\(M/\Q_p\) is finite. The finitely many generators lie together
in one finite extension of \(\Q_p\), and their field of definition
over \(\ReconQ\) has closure containing \(\Q_p\).
For the comparison below we use
\cite[B.139, pp.~269--270, and B.146, pp.~290--292]{IIIBAOneCont}.

\begin{lemma}[The algebraic part of a completion]
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-algebraic-part}\ignorespaces
One has \(D^h=M\cap\Omega\). For each finite extension
\(L/M\) in \(\overline M\), the field \(L\cap\Omega\) is
finite over \(D^h\), dense in \(L\), and contains an
\(M\)-basis of \(L\). Completion and taking the algebraic
part give inverse equivalences on finite separable extensions.
Restriction identifies \(G_M\) and \(I_M\) in \(G_D\) with
the decomposition and inertia groups of the chosen valuation.
These assertions persist on replacing \(D\) by a finite
extension in \(\Omega\).
\end{lemma}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-algebraic-part:proof}\ignorespaces
For a real-valued field, Temkin identifies its henselization
with its relative separable closure in its completion
\cite[Theorem~1.9.5, \S1.9.7 and Lemma~1.9.8,
p.~25]{M149TemkinValuedFields}. Here all algebraic extensions
are separable. For finite \(F/D^h\), uniqueness of the extended
valuation and linear disjointness give
\[
             \widehat F=FM=F\otimes_{D^h}M .
\]
Indeed a finite Galois closure of \(F/D^h\) meets \(M\)
in \(D^h\), and the assertion passes to \(F\). A basis of
\(F\) remains a basis, with coefficients in the dense subfield
\(D^h\) giving a dense set. The finite extension \(F\) is
itself henselian, so \(\widehat F\cap\Omega=F\).
Thus an \(M\)-embedding between such completions restricts to
an embedding of their algebraic parts. Conversely every embedding
over \(D^h\) respects the valuation and extends uniquely by
continuity.

For essential surjectivity apply
\cite[Tag 09EJ]{IIIBStacksCompletion} to the valuation ring
of \(D^h\). In that argument one takes an integral primitive
element of \(L/M\), approximates its separable polynomial over
\(D^h\), and obtains a nearby root in the complete order
generated by the element. Close enough roots generate the
same order by reduction and Nakayama's lemma. Hence
\(L\) comes from such an \(F\), which inside \(L\) must
be \(L\cap\Omega\).

Now \(G_M\) acts by restriction on the algebraic parts, giving
\(G_{D^h}\). The fixed fields of decomposition and inertia in
\(\Omega\) are the fraction fields of the henselization and
strict henselization, respectively
\cite[Tag 0BSW]{IIIBStacksCompletion}. Indeed finite \'etale
extensions over the henselian ring correspond to the finite
separable extensions of the residue field, unchanged on
completion \cite[Tag 04GK]{IIIBStacksCompletion}. In particular
the residue of the strict henselization is \(k^{\rm sep}\),
which can still be imperfect. The same proof applies to a
finite extension of \(D\) at the chosen place.
\end{proof}

We may also embed \(\Omega\) into \(\mathbb C\), extending a
given embedding of its algebraic numbers. Choose algebraically
independent images of a transcendence basis over
\(\overline\ReconQ\) and extend algebraically. The argument
with complex absolute values below uses this embedding only
on \(\Omega\).

\begin{lemma}[Deep units and the whole Kummer kernel]
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-dv-units}\ignorespaces
There is a canonical injection
\[
 \iota_M:M\longrightarrow H^1(G_M,\Q_p(1)),\qquad
 x\longmapsto p^{-r}\kappa_M\bigl(\exp(p^rx)\bigr)
                  \quad (r\text{ sufficiently large}).
\]
It is \(\Q_p\)-linear, compatible with restriction to finite
extensions and equivariant for their Galois actions. If \(k\)
is finitely generated over \(\ReconFp\), then for every finite
\(L/M\) the kernel of \(\kappa_L\) on \(L^\times\) is the
finite group \(\mu(L)\) of roots of unity in \(L\).
\end{lemma}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-dv-units:proof}\ignorespaces
Write \(v_M(M^\times)=\Z,\ e=v_M(p)\) and
\(U_j=1+\mathfrak m_M^j\). Choose \(m>e/(p-1)\).
Logarithm identifies \(U_m\) with \(\mathfrak m_M^m\),
with inverse exponential. For \(j\ge2\) one has
\(v_p(j)\le v_p(j!)\le(j-1)/(p-1)\), the last inequality
by summing \(\lfloor j/p^i\rfloor\) for \(i\ge1\).
Thus in each series the linear term dominates strictly and
the valuations tend to infinity. The formal identities hold
by convergence. For \(u\in U_1\) and \(a=v_M(u-1)<\infty\),
\[
             v_M(u^p-1)\ge\min(pa,a+e)>a .
\]
In particular \(U_1^{p^m}\subset U_m\). If \(z^{p^n}\in U_m\)
then \(v_M(z)=0\) and \(\bar z^{p^n}=1\), hence \(z\in U_1\)
over any residue field of characteristic \(p\). Consequently
for \(n\ge m\)
\begin{equation}\label{eq:iiib-dv-topology}
 U_m^{p^n}\ \subset\ U_m\cap(M^\times)^{p^n}
                   \ \subset\ U_m^{p^{n-m}} .
\end{equation}
This compares the two filtrations even if \(U_1/U_m\) is
infinite. In logarithmic coordinates the outside terms are
\(p^n\mathfrak m_M^m\) and \(p^{n-m}\mathfrak m_M^m\).

By completeness and the Kummer sequence
\cite[Lemma~59.28.1 and the sequence following it]{M149StacksKummer},
\[
 U_m=\varprojlim_n U_m/U_m^{p^n}
       \lhook\joinrel\longrightarrow
       \varprojlim_n M^\times/(M^\times)^{p^n}
       = H^1(G_M,\Z_p(1)).
\]
For the last equality a compatible family of cohomology
classes has compatible representatives. At each level there
are only finitely many representatives of a given class,
since two differ by the coboundary of a root of unity.
For finitely many levels take one representative at the top
and reduce. Compactness gives a simultaneous choice, defining
a continuous cocycle into the limit. The same argument with
the possible primitives of a coboundary proves injectivity.
Continuous rational cocycles have bounded image, and a
rational coboundary has an integral primitive after scaling.
Thus tensoring with \(\Q_p\) gives the asserted injection,
since \(\mathfrak m_M^m[1/p]=M\). The formula shows directly
that it is independent of \(r\) and compatible with extensions
and conjugation. No surjectivity onto cohomology is needed.

For the last assertion work over \(M\), since a finite
extension still has finitely generated residue field.
Let \(k_0\) be the algebraic closure of \(\ReconFp\) in \(k\).
Then
\[
                 \bigcap_{n\ge0}k^{p^n}=k_0,\qquad
                 [k_0:\ReconFp]<\infty .
\]
Indeed a transcendence basis gives a finite extension of a
rational function field, bounding the degrees of the finite
constant extensions in \(k\). If a nonconstant \(y\) lay in
the intersection, include \(y\) in a transcendence basis.
Over its rational function field the polynomial
\(X^{p^n}-y\) is Eisenstein at \(y\). A root in \(k\) for
every \(n\) contradicts the finite degree. Conversely
\(k_0\) is perfect. Equivalently, on a normal proper model
every coefficient of the divisor of such a function would be
divisible by every \(p^n\), leaving only constants
\cite[B.146, formula (META.DV2)]{IIIBAOneCont}.

If \(\kappa_M(z)=0\), some \(z^{p^j}\) belongs to
\((M^\times)^{p^n}\) for every \(n\). Hence \(v_M(z)=0\)
and \(\bar z^{p^j}\in k_0\), so \(\bar z\in k_0^\times\).
Lift this residue by Hensel's lemma to a root of unity \(\zeta\)
of order prime to \(p\). Then \((z/\zeta)^{p^m}\in U_m\)
has zero rational class, hence equals \(1\) by the injection.
Conversely torsion has zero rational class. Reduction embeds
the prime-to-\(p\) roots into \(k_0^\times\), while a primitive
\(p^n\)-th root \(\xi\), \(n\ge1\), satisfies
\[
                    v_M(\xi-1)=\frac{e}{p^{n-1}(p-1)} .
\]
Indeed \(\Phi_{p^n}(1+X)\) is Eisenstein over \(\Q_p\),
as one sees by reducing modulo \(p\) and evaluating at zero.
Integrality of the valuation bounds \(n\), including at two.
\end{proof}

\paragraph{A quotient of inertia over the constant field.}
\phantomsection\label{par:iiib-dv-inertia}
Even with imperfect \(k\), \(I_M\) maps onto the inertia
of some finite extension \(L_0/\Q_p\). We give the argument
of \cite[B.146, p.~292]{IIIBAOneCont}, since it specifies
where one may apply the freeness theorem.

Fix \(\overline{\Q}_p\subset\overline M\) over the closure
of \(\ReconQ\) in \(M\), and put
\[
           T=M^{\rm nr}\cap\overline{\Q}_p .
\]
Here \(M^{\rm nr}\) denotes the maximal unramified extension.
It contains \(\Q_p^{\rm nr}\), since finite \'etale extensions
of the ring of integers remain \'etale on base change.
For every finite \(L'/\Q_p\) in \(T\),
\[
 [L'\Q_p^{\rm nr}:\Q_p^{\rm nr}]=e(L'/\Q_p)
                           \quad\text{divides }e=v_M(p).
\]
In fact the maximal unramified subextension of \(L'\)
accounts for its residue extension. Over that subextension
a uniformizer has Eisenstein polynomial of degree the
ramification index, which stays Eisenstein on unramified
base change. Divisibility follows from
\(v_M((M^{\rm nr})^\times)=\Z\).
Choose \(L_0\) attaining the largest of the displayed degrees.
Taking its compositum with any \(L'\) shows that
\(T=L_0\Q_p^{\rm nr}=L_0^{\rm nr}\).
The restriction image of \(I_M\) is closed by compactness
and has fixed field \(T\), proving the assertion.

The cyclotomic character therefore has infinite image on \(I_M\).
Indeed the \(p\)-power cyclotomic extensions of \(\Q_p\)
are totally ramified of unbounded degree, and \(I_{L_0}\)
is open in \(I_{\Q_p}\). Thus \(\Q_p(1)^{I_M}=0\), giving
an injection
\begin{equation}\label{eq:iiib-dv-res}
        H^1(G_M,\Q_p(1))\lhook\joinrel\longrightarrow
        H^1(I_M,\Q_p(1)).
\end{equation}
A cocycle trivial in the target can be adjusted by a
coboundary to vanish on \(I_M\). Evaluating it on \(ig\)
and \(g(g^{-1}ig)\) for \(i\in I_M\) shows that all its
values are then invariant, hence zero.

Every successive closed derived quotient of \(I_M\) is nonzero.
It suffices to check this for \(I_{L_0}\), since continuous
surjections of profinite groups carry closed derived groups
onto closed derived groups. The wild inertia of \(L_0\)
is free pro-\(p\) of infinite rank
\cite[Theorem~2(ii), p.~463]{ReconIwasawa},
as recalled in Section~\ref{sec:iiib-wildrank}.
For any \(r\ge0\), send \(2^r\) distinct generators to
\(1+E_{j,j+1}\) for \(1\le j\le 2^r\) in
\(\operatorname{UT}_{2^r+1}(\ReconFp)\), the rest to \(1\).
Pair consecutive terms by commutators and repeat. The identity
\([1+E_{ab},1+E_{bc}]=1+E_{ac}\) for \(a<b<c\) gives
\(1+E_{1,2^r+1}\) in the image of the \(r\)-th derived group.
Thus every derived group of \(I_{L_0}\) is nontrivial.
The first abelian quotient already has a tame part,
and each subsequent group is pro-\(p\) since tame inertia
is abelian \cite[Tag 0BUA]{IIIBInertia}. A nontrivial pro-\(p\)
group has a nontrivial finite quotient, hence a quotient of
order \(p\). This proves strictness. The use of wild freeness
was confined to \(L_0\).

\subsection{Reconstruction over fields of finite transcendence degree}
\label{sec:iiib-dv-fields}

Grothendieck takes the base \(\ReconQ\) in his letter
to Faltings \cite[(8), pp.~54--56]{IIIBGrothFaltings}.
Consider the same localization over \(E\), in the pinned
form of \cite[Definition~2.29]{ReconCHW}.
In \(\ReconR(E)\) the
source is the category of finite type \(E\)-schemes localized
at universal homeomorphisms. In the target a morphism of
\'etale topoi preserves closed points and carries its specified
comparison over the base topos. The following fields give
positive answers even with arbitrarily large ramification
indices divisible by powers of \(p\).

\begin{theorem}
\leavevmode\clubpenalty=10000\relax\label{thm:iiib-dv-fields}\ignorespaces
Keep \(D,M,k,\Omega\) of Section~\ref{sec:iiib-dv}, assume
that \(k/\ReconFp\) is finitely generated and put \(I=I_M\).
For the closed series at the beginning of
Section~\ref{sec:iiib-two-unions}, set
\[
 F_{D,r}=\Omega^{I^{(r)}}\quad(r\ge0),\qquad
 K_{D,\mathrm{nil}}=
        \Omega^{\bigcap_{c\ge1}\gamma_{c+1}(I)} .
\]
Then \(\ReconR(E)\) holds for every finite extension \(E\)
of any one of these fields. It holds also over every subfield
\(F\subset E\) for which \(E/F\) is algebraic, and over
every finite extension of \(F\).

When \(M/\Q_p\) is finite the same conclusions hold with
\(\Omega^H\) in place of these fields if \(1\ne H\) is
closed and normal in \(G_M\) and there is a closed normal
subgroup \(B\) of \(I\) such that
\begin{equation}\label{eq:iiib-dv-pair}
 H\subsetneq B\subset I\cap\ker\chi_p,\qquad [B,B]\subset H .
\end{equation}
\end{theorem}

We give together the proofs of
\cite[B.140, pp.~270--275, B.142, pp.~279--281,
and B.147, pp.~292--297]{IIIBAOneCont}.
The filtration on cohomology will treat the derived fields and
\eqref{eq:iiib-dv-pair}. A central tame element will do the
same work for the lower central series. The analytic part
uses the difference between two nearby Kummer classes.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:iiib-dv-fields:proof}\ignorespaces
Write \(K=\Omega^H\) for the field under consideration. For
\(F_{D,r}\) take first \(r\ge2\) and put
\(H=I^{(r)}, B=I^{(r-1)}\). These satisfy
\eqref{eq:iiib-dv-pair} by the strictness on
p.~\pageref{par:iiib-dv-inertia}, also when \(k\) is infinite.
For \(K_{D,\mathrm{nil}}\) take
\(H=\bigcap_c\gamma_{c+1}(I)\). In all cases so far,
\(H\) is normal in \(G_M\), and \(\mu_\infty\subset K\).
The fields are algebraic extensions of the henselian field
\(D^h\).

\medskip\noindent\textit{The abelian layer.}
Suppose \eqref{eq:iiib-dv-pair} holds and write \(A=\Omega^B\).
Then \(\mu_\infty\subset A\). We claim that for \(E/K\)
finite and \(a\in E^\times\),
\begin{equation}\label{eq:iiib-dv-oneway}
 \kappa_E(a)=0\ \Longrightarrow\
 \begin{cases}
 g(a)/a\in\mu_\infty& (g\in B),\\
 a^m\in A& \text{for some }m\ge1 .
 \end{cases}
\end{equation}
Choose a finite Galois \(D_1/D\) in \(\Omega\) containing \(a\)
and generators of \(E/K\). Let \(M_1\) be its completion.
By Lemma~\ref{lem:iiib-algebraic-part}, put
\[
 J=I\cap G_{D_1}=I_{M_1},\quad H_1=H\cap J=G_{KD_1},
 \qquad \Gamma=J/H_1,\qquad C=(B\cap J)/H_1 .
\]
For \(V_p=\Q_p(1)\), the class of \(a\) on \(J\)
restricts to zero on \(H_1\), so inflates from a unique
\(\theta\in H^1(\Gamma,V_p)\). In fact \(H_1\) acts
trivially on \(V_p\), and a cocycle vanishing there factors
through the quotient.

Each \(g\in B\) normalizes \(J\) since \(D_1/D\) is Galois.
It acts trivially on \(C\) by the commutator inclusion,
on \(\Gamma/C\) by normality of \(B\) in \(I\), and
on \(V_p\). Thus in the exact sequence
\[
 0\longrightarrow H^1(\Gamma/C,V_p)
  \longrightarrow H^1(\Gamma,V_p)
  \longrightarrow H^1(C,V_p)^{\Gamma/C}
\]
it acts trivially on both outside terms. Consequently
\((g-1)^2=0\) on the middle term. A positive power \(g^s\)
fixes \(a\), so fixes \(\theta\) by naturality. It follows
that \(0=(g^s-1)\theta=s(g-1)\theta\), giving
\(\kappa_J(g(a)/a)=0\). Only the orbit of this one vector
was used. The elements \(g(a)/a\) all lie in \(M_1\).
By \eqref{eq:iiib-dv-res} and Lemma~\ref{lem:iiib-dv-units}
they lie in the same finite group \(\mu(M_1)\). Its order
works as \(m\).

For the derived fields \(K=F_{D,r}\) the kernel is exactly
\[
       \{a\in K^\times:a^m\in F_{D,r-1}
                           \text{ for some }m\ge1\}
\]
even after every finite extension. Indeed \(H\) is then the
closed commutator of \(B\). Since \(A\) contains all roots
of unity, any radical of an element of \(A^\times\) generates
an abelian extension of \(A\). Thus \(a\) in
\eqref{eq:iiib-dv-oneway} and all its \(p\)-power roots
already lie in \(K\). Conversely these roots give zero class.
For the general pair we use only \eqref{eq:iiib-dv-oneway}.

Take \(b\in K\setminus A\). At least one of \(b,1-b\) has
nonzero Kummer class. Otherwise write \(g(b)=\zeta b\)
and \(g(1-b)=\eta(1-b)\) with \(\zeta,\eta\in\mu_\infty\).
If these differ, adding gives
\(b=(1-\eta)/(\zeta-\eta)\in A\). Otherwise their common
value is one for every \(g\), again giving \(b\in A\).
Fix a \(g\in B\) moving \(b\).

\medskip\noindent\textit{The lower central series.}
Here \(K=K_{D,\mathrm{nil}}\). The tame quotient of \(I\)
is \(\prod_{\ell\ne p}\Z_\ell(1)\). Indeed the pro-\(p\)
kernel and the cyclic prime-to-\(p\) quotients come from
\cite[Tag 0BUA]{IIIBInertia}. Over the strict henselization
every prime-to-\(p\) order occurs by adjoining a root of a
uniformizer, since the required roots of unity lift from
\(k^{\rm sep}\). As in Section~\ref{sec:iiib-two-unions},
finite nilpotent quotients have commuting Sylow factors. Hence
\[
           I/H=Q_{(p)}\times\prod_{\ell\ne p}\Z_\ell(1),
\]
where \(Q_{(p)}\) is the maximal pro-\(p\) quotient of \(I\).
Choose an odd prime \(\ell\nmid ep(p-1)\), with \(e=v_M(p)\)
in the integer normalization. Then \(b=p^{1/\ell}\)
has degree \(\ell\) over \(F_{D,0}\) by valuation and belongs
to \(K\). Lift an element of the central pro-\(\ell\) factor
moving \(b\) to \(g\in I\). It fixes all roots of unity,
since \(\chi_p\) factors through \(I/H\) and has trivial
image on this factor.

We claim that \(\kappa_E(a)=0\) again implies
\(g(a)/a\in\mu_\infty\), now for this particular \(g\).
In the proof of Lemma~\ref{lem:iiib-nil-action} replace the
strict henselian field \(K_p\) by \(F_{D,0}\) and the number
field by \(D_1\) as above. More explicitly, form
\(U=F_{D,0}D_1(\mu_{p^\infty})\) and adjoin to \(U\) all
\(p\)-power roots of the finitely many inertia conjugates
of \(a\), obtaining \(R\). Since \(G_E\) fixes \(\Z_p(1)\),
its integral Kummer characters have no torsion. Vanishing
places all these roots for \(a\) in \(E\), so \(R\subset KD_1\)
by normality. The image of \(H\) on \(R\) is finite.
The group \(\ReconGal(R/U)\) is normal over \(F_{D,0}\)
and torsion-free by its embedding into a product of copies
of \(\Z_p(1)\). Its commutators with \(g\) belong also to
the finite image of \(H\), so are trivial. Thus on
\(J_0=J\cap\ker\chi_p=G_U\) the Kummer characters of \(g(a)\)
and \(a\) agree. Restriction from \(J\) to \(J_0\) is
injective in degree one, since a cocycle on \(J/J_0\)
for its nontrivial scalar character is a coboundary by
comparing \(xy\) with \(yx\). Now use \eqref{eq:iiib-dv-res}
and Lemma~\ref{lem:iiib-dv-units} over \(M_1\).

In a complex embedding with \(b>0\), write \(g(b)=\omega b\).
Then \(\omega\ne1\) and
\[
        |1-\omega b|^2-|1-b|^2=2b(1-\operatorname{Re}\omega)>0 .
\]
Consequently \(1-b\) has nonzero Kummer class.

\medskip\noindent\textit{The two grids.}
In either case we have an element with nonzero class, remaining
nonzero over finite extensions by restriction and corestriction.
We also have \(b\) and \(g\) as above. Use
\[
  \mathcal G=\{u+iv:u,v\in\Z,\ 0\le u,v\le4d\},\qquad
                  \mathcal A=\mathcal G\cup(b+\mathcal G)
\]
for a projection of degree \(d\), where \(i^2=-1\).
If a quotient \(S\) of monic degree-\(d\) polynomials has
nonzero finite values of zero Kummer class over finite
extensions of \(K\) at all these centres, then \(S=1\).
Indeed \(g\) fixes \(\mathcal G\), so \(gS/S\) has absolute
value one there. Write this ratio in reduced monic form
\(U/V\), of degree at most \(2d\). The polynomial
\[
 U(u+iv)\overline U(u-iv)-V(u+iv)\overline V(u-iv)
\]
has degree at most \(4d\) in each variable and vanishes on the
grid. Interpolate successively and use \(u+iv,u-iv\)
as independent variables. Comparing the leading coefficients
in the second gives \(U=V\). On the translated grid apply the
same calculation to \(gS(gb+Z)/S(b+Z)\).
Thus \(S\) has nonzero period \(gb-b\). A finite pole would
have infinitely many translates, and the leading finite
difference of a nonconstant polynomial is nonzero.
Monicity gives \(S=1\).

\medskip\noindent\textit{Norms on the algebraic points.}
Let \(E/K\) be finite, \(X/E\) smooth, geometrically integral
and affine of dimension \(n\), and \(f:X(\Omega)\to\Omega\)
the point function of a pinned relative morphism to the
\'etale topos of the affine line. A constant value belongs
to \(E\) by equivariance, so suppose \(f\) nonconstant.
Its fibres are proper closed subsets, by pulling back open
complements after finite extension.
Over every finite extension of \(E\) the function on rational
points is valuation-continuous. Indeed as in
Section~\ref{sec:iiib-cycle}, pulling back a quasi-compact
separated \'etale chart pulls back its image on points
\cite[Proposition~3.6 and Corollary~A.9]{ReconCHW}.
The fields are henselian and the nonzero class above shows
they are not separably closed, so
\cite[Corollary~6.13]{ReconJTWY} applies.

For a finite Noether projection \(\pi:X\to\mathbb A^n\)
of degree \(d\), use the grids just constructed. Work on
a nonempty principal open of the target over which \(\pi\)
is \'etale, avoiding all the images of the fibres of \(f\)
over the centres. The transfer calculation
\eqref{eq:iiib-meta-norm} gives, after finite extension,
\[
 P_t(Z)=\prod_{\pi(x)=t}(Z-f(x)),\qquad
 \kappa(P_t(a))=\beta_a+\sum_j\lambda_{aj}\kappa(h_j(t))
                   \quad(a\in\mathcal A).
\]
Here the \(h_j\) are the irreducible boundary equations,
\(\lambda_{aj}\in\Q_p\), and \(\beta_a\) is arithmetic,
restricted to the field of evaluation. This uses the free
geometric unit group modulo constants on a principal open of
affine space and the vanishing of its Picard group. The sign
\((-1)^d\) from transferring \(Y-a\) dies rationally.

Choose \(D_1/D\) finite Galois as before, including all
coefficients, both grids, one parameter \(t_*\), the points
above it and their outputs. Put
\[
  E_1=KD_1,\qquad M_1=\widehat{D_1},\qquad
  N_1=G_{E_1}=H\cap G_{D_1}\triangleleft G_{M_1}.
\]
Include in \(D_1\) generators over \(K\) of each finite
extension used so far. On \(N_1\), \(\beta_a\) is the
restriction of the following class over \(M_1\),
\[
 \beta_a^*=\kappa_{M_1}(P_{t_*}(a))
              -\sum_j\lambda_{aj}\kappa_{M_1}(h_j(t_*)).
\]
Thus for \(\sigma\in G_{M_1}\) we can compare evaluations
at \(t\) and \(\sigma t\), transporting the Tate coefficients
as well. The class of \(P_{\sigma t}(a)/(\sigma P_t)(a)\)
vanishes over a common finite extension of \(E_1\).
The two grids give
\[
                          P_{\sigma t}=\sigma P_t .
\]
Here \(\sigma\) fixes \(b\). The element \(g\) moving \(b\)
was used to prove the test for the quotient.

Choose the cyclic extension as in Section~\ref{sec:iiib-cycle}.
The integral character of our nonzero class has image
\(p^u\Z_p(1)\) on \(N_1\). Reduction modulo \(p^u\)
gives a \(p^u\)-th root \(\alpha\) of its argument in \(E_1\).
The character of \(\alpha\) is surjective. Choose
\(q=p^s>d+1\) and enlarge \(M_1\) by \(\alpha,\mu_q\).
The subgroup \(N_1\) stays normal in the smaller absolute
Galois group. The extension
\(L=M_1(\alpha^{1/q})\) is cyclic of degree \(q\), since
\(N_1\) maps onto its group. The projection fibre above
\(t_*\) was split before making this choice.

The coefficients of \(P_t\) for \(t\) in \(L\cap\Omega\)
coordinatewise belong to \(L\cap\Omega\) by equivariance.
By Lemma~\ref{lem:iiib-algebraic-part}, \(L\) has an
\(M_1\)-basis there, and these algebraic scalars are dense.
Also \(M_1\cap\Omega\subset E_1\) since \(N_1\subset G_{M_1}\).
Thus \(E_1(L\cap\Omega)/E_1\) is finite. On a sufficiently
small \(L\)-ball about \(t_*\), the split \'etale fibre gives
\(d\) inverse branches by Hensel's lemma. Above algebraic
parameters their points are algebraic over \(D\) by finiteness,
hence lie in \(L\cap\Omega\) coordinatewise. Continuity over
the one finite extension just obtained proves continuity of
the coefficients on these parameters.

\medskip\noindent\textit{The difference of the errors.}
For each \(a\in\mathcal A\), at the actual parameters define
\[
 \theta_{t,a}=\kappa_L(P_t(a))-\beta_a^*|_{G_L}
                       -\sum_j\lambda_{aj}\kappa_L(h_j(t)).
\]
It vanishes on \(N_1\cap G_L\) by the transfer calculation.
Thus it inflates from \(G_L/(N_1\cap G_L)\).
As both subgroups are normal in \(G_{M_1}\), commutators
of \(N_1\) with \(G_L\) belong to their intersection.
Consequently \(N_1\) acts trivially on this quotient and
on \(V_p\). It fixes \(\theta_{t,a}\).

Take \(t_0\) among the algebraic parameters minimizing
\(\sum_{j=1}^{q-1}\deg\gcd(P_t,\tau^jP_t)\),
where \(\tau\) generates \(\ReconGal(L/M_1)\). The ranks
of the Sylvester matrices show, as in
Section~\ref{subsec:iiib-cycle-ratios}, that every such degree
is constant near \(t_0\) on parameters in \((L\cap\Omega)^n\).
Shrink so that the ratios inside the logarithms below are
all deep units. By Lemma~\ref{lem:iiib-dv-units},
\[
 \theta_{t,a}-\theta_{t_0,a}
  =\iota_L\left(\log\frac{P_t(a)}{P_{t_0}(a)}
           -\sum_j\lambda_{aj}\log\frac{h_j(t)}{h_j(t_0)}\right).
\]
The scalar in parentheses belongs to \(M_1\) by injectivity,
equivariance and the image of \(N_1\) on \(L\). This is
why the argument needs only deep units. Set
\(r_i(t,Z)=(\tau^iP_t)(Z)/P_t(Z)\). Apply \(\tau^i\)
to the scalar and subtract the original expression, obtaining
\begin{equation}\label{eq:iiib-dv-logs}
 \log\frac{r_i(t,a)}{r_i(t_0,a)}
 =\sum_j\lambda_{aj}\left(
   \log\frac{h_j(\tau^it)}{h_j(\tau^it_0)}
  -\log\frac{h_j(t)}{h_j(t_0)}\right).
\end{equation}
After shrinking, the right side is in the domain of the
exponential. This recovers each ratio value analytically,
with the factor \(r_i(t_0,a)\) retained.

\medskip\noindent\textit{Recovery of the graph.}
We specify how to apply the remainder of
Section~\ref{subsec:iiib-cycle-ratios} with \(\Omega\)
as algebraic closure. In the chosen scalar coordinates
the \(q\) embedding blocks are independent after extending
coefficients to \(L\). At \(2e_i\) distinct centres
interpolation recovers the reduced monic numerator and
denominator of degree \(e_i\) of \(r_i\). Differentiating
\eqref{eq:iiib-dv-logs} gives exactly
\eqref{eq:iiib-cycle-dlog}, since the initial factors are
constant. The mixed derivative identity uses the \(4d+1\)
integer centres. Each varying root or pole belongs to a
single block. A constant root or pole is algebraic over \(D\)
by specializing at \(t_0\), hence belongs to \(\Omega\).
Its persistence would put a Zariski dense set inside the
projection of one proper closed fibre.

The divisor argument therefore gives \(\tau^i B_0-B_0\).
A negative coefficient in \(B_0\) would give at least \(q-1>d\)
distinct poles among the ratios. To specialize the divisions
computing the least common multiple of the denominators,
avoid the zeros of a finite product of nonzero analytic germs.
Such a product cannot vanish on a whole small ball. In one
variable the first nonzero term dominates sufficiently close
to the centre, and successive variables give the assertion
in higher dimension. An open set of nonvanishing thus meets
the dense algebraic scalar points. All specialized denominators
divide \(P_t\), giving the contradiction. Local compactness
has played no part.

The reduced denominator \(Q\) of \(r_1\) consequently has
root divisor \(B_0\) and depends only on block zero.
Lemma~\ref{lem:iiib-cycle-twice} gives rationality over \(L\).
The finite interpolation system for its coefficients can
use algebraic parameters, where \(Q\) divides \(P_t\), so
gives rationality over \(\Omega\). Residues and normalization
at one such parameter show that \(P_t/(Q(t,Z)C(Z))\)
takes values of zero Kummer class at the grid centres,
with \(C\) the fixed monic quotient there. The two grids
give equality \(P_t=Q(t,Z)C(Z)\) throughout the parameter
open. A root of \(C\) is excluded by the same proper
closed fibre argument.

This works for each projection. The resulting finite graph
closure on a dense open has dominating components of degrees
\(b_j\) over the source. The separating projection of degree
\(d'\) in Section~\ref{subsec:iiib-cycle-ratios} works over
\(\Omega\). Its open matrix conditions over \(\Omega(Y)\)
can be imposed by keeping a nonzero coefficient in \(Y\)
after clearing denominators. The distinct minimal polynomials
have degrees \(d'b_j\) and divide together the recovered
polynomial of degree \(d'\). Thus there is one component
of degree one. The argument in \'etale coordinates there
excludes poles and exceptional values by continuity, over
finite extensions containing the finitely many data at each
point. Equivariance descends the regular function to \(E\).
For a regular connected affine scheme with an \(E\)-point
the geometric component through that point is fixed and is
therefore the only one. Hence
\cite[Theorem~4.18(4) and Corollary~2.32]{ReconCHW}
gives \(\ReconR(E)\).

For algebraic descent apply
Lemma~\ref{lem-recon-algebraicdescent}, taking a finite
compositum first when passing to a finite extension of the
smaller field. In particular this covers \(F_{D,0}\) and
\(F_{D,1}\) by taking \(F_{D,2}\) as the larger field.
\end{proof}

\paragraph{The two residue fields.}
\phantomsection\label{par:iiib-dv-examples}
In \(\ReconQ(t_1,\ldots,t_s)\) we can choose the images
in \(\Q_p\) successively outside the countable algebraic
closures of the fields already generated. This gives
completion \(\Q_p\). The Gauss valuation instead gives residue
field \(\ReconFp(t_1,\ldots,t_s)\), of transcendence degree
\(s\), unchanged in transcendence degree on algebraic
extension. For \(s>0\) none of the displayed fields in the
Gauss case is isomorphic to a henselian subfield of
\(\overline{\Q}_p\) with its induced valuation. Indeed both
valuations on the same field would be nontrivial, henselian
and of rank one. If inequivalent they would be independent
and force separable closedness by F.~K.~Schmidt's theorem
\cite[Theorem~9.44, pp.~239--240]{M149KuhlmannHensel}.
This is impossible by the nonzero class above, also for
\(r=0,1\) since even the algebraic extension \(F_{D,2}\)
is not separably closed. Equivalent valuations would give
isomorphic residue fields, whereas the residue of any
subfield of \(\overline{\Q}_p\) is algebraic over \(\ReconFp\).

In either construction \(F_{D,0}\) already contains the
roots of unity of every order prime to \(p\). This excludes
an embedding in a finitely generated extension of any finite
extension of \(\Q_\ell\), for any prime \(\ell\). Its algebraic
constants over \(\Q_\ell\) are finite over \(\Q_\ell\)
by the transcendence basis degree bound, and have finitely
many roots of unity. For \(r\ge1\) and for the nilpotent union
the \(p\)-power roots give unbounded \(p\)-parts of ramification
indices. Finally \(\bigcup_r F_{D,r}=\Omega\), since all
finite quotients of \(I\) are solvable. The semilinear
obstruction of Section~\ref{sec:iiib-two-unions} still applies.
Extend a nonidentity automorphism of \(\overline\ReconQ\)
to \(\Omega\) by first fixing a transcendence basis. The
resulting point map fixes every rational number but moves
an algebraic one, so cannot be a polynomial.

Already for fixed \(p\) and \(s\) this gives both answers
to the reconstruction question
\cite[F.16, p.~133]{IIIBQuartic}. In the first construction
\(D^h\) embeds in \(\Q_p\) by the universal property of the
henselization. The extension is algebraic and immediate
\cite[Proposition~3.3.25 and Corollary~3.3.26]{IIIBADH}.
Thus \(D^h\) has transcendence degree \(s\), value group
\(\Z\) and residue field \(\ReconFp\). It satisfies \(\ReconR\)
by Carlson and Stix \cite[Theorem~A, p.~2 and Theorem~4.1,
p.~12]{ReconCS}. In the Gauss construction the algebraic
closure with a prolongation of the valuation is henselian
of the same transcendence degree and residue characteristic,
and fails \(\ReconR\) by the preceding argument.

\subsection{Galois extensions and the role of the normal core}
\label{sec:iiib-dv-core}

Suppose now that \(D\subset\overline{\Q}_p\) and \(M\)
is its closure, finite over \(\Q_p\). We can pass from
the abelian layer of Theorem~\ref{thm:iiib-dv-fields} to
\emph{every} Galois extension of \(D^h\) strictly smaller
than \(\Omega\). The extra fact needed here is that a
nontrivial normal subgroup of \(G_M\) cannot be abelian.
We follow \cite[B.143, pp.~281--283]{IIIBAOneCont}.

\begin{corollary}
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-dv-core}\ignorespaces
Let \(D^h\subset F\subset\Omega\). If for some finite
\(M_1/M\) in \(\overline{\Q}_p\)
\begin{equation}\label{eq:iiib-dv-core}
       \bigcap_{g\in G_{M_1}}
           g(G_F\cap G_{M_1})g^{-1}\ne1 ,
\end{equation}
then \(F\) and every finite extension of \(F\) satisfy
\(\ReconR\). This includes \(F/D^h\) Galois with
\(F\ne\Omega\), by taking \(M_1=M\).
\end{corollary}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-dv-core:proof}\ignorespaces
First suppose \(N\) is a closed abelian normal subgroup
of \(G_M\), and put \(P=P_M\). If \(N\cap P\) contains
\(a\ne1\), choose two noncommuting \(x,y\in P\) and set
\(P_0=\overline{\langle a,x,y\rangle}\).
This is a finitely generated free pro-\(p\) group
\cite[Theorem~2(ii), p.~463]{ReconIwasawa},
\cite[Corollary~3.12.5]{ReconRibes}.
In it the centralizer of \(a\) is procyclic, as is the
normalizer of any nontrivial closed procyclic subgroup
\cite[Theorem~5.1, proof, case~I, p.~7]{IIIBKZCentral}.
Thus \(N\cap P_0\) is nontrivial and procyclic, yet normalized
by all of \(P_0\). This contradicts the choice of \(x,y\).
Hence \(N\cap P=1\). Since \([N,P]\subset N\cap P\),
\eqref{eq:iiib-wild-central} gives \(N=1\).

Now take a nontrivial closed normal subgroup \(N\) of
\(G_M\). Its closed commutator \(B\) is nontrivial by the
preceding argument. It lies in \(I\cap\ker\chi_p\), since
both the residue Galois group and the cyclotomic image
are abelian. Every finite quotient of \(I\) is solvable,
so \(\bigcap_r I^{(r)}=1\). Choose the least \(r\ge1\)
such that \(B\not\subset I^{(r)}\) and set \(H=B\cap I^{(r)}\).
Then \(B\subset I^{(r-1)}\), so
\[
             \overline{[B,B]}\subset H\subsetneq B.
\]
To see that \(H\ne1\), apply the first paragraph again,
now to \(B\), which is normal in \(G_M\). Hence
Theorem~\ref{thm:iiib-dv-fields} applies to \(\Omega^H\).
Since \(H\subset N\), the extension
\(\Omega^H/\Omega^N\) is algebraic. Descent in that theorem
gives the assertion for \(\Omega^N\) and all its finite
extensions.

For \eqref{eq:iiib-dv-core} take \(N\) equal to the
intersection there, normal in \(G_{M_1}\). By
Lemma~\ref{lem:iiib-algebraic-part}, choose a basis of \(M_1/M\)
in \(M_1\cap\Omega\). Adjoining it to \(D\) gives a finite
extension with closure \(M_1\) and algebraic closure \(\Omega\).
Thus the preceding result applies over this new base.
Here \(N\subset G_F\), so \(\Omega^N\) contains \(F\).
Descend again, taking the finite compositum for each finite
extension of \(F\).
\end{proof}

For a henselian subfield of \(\overline{\Q}_p\) of finite
transcendence degree, we may take \(D\) generated by a
transcendence basis over \(\ReconQ\). Henselianity puts
\(D^h\) in the subfield. The intersection in
\eqref{eq:iiib-dv-core} is the largest closed normal subgroup
of the indicated open group contained in \(G_F\). Replacing it
by the normal subgroup generated by \(G_F\cap G_{M_1}\)
would reverse the inclusion needed for descent. For residue
fields of positive transcendence degree, the quotient on
p.~\pageref{par:iiib-dv-inertia} alone gives no control over
normal subgroups that it kills.

\paragraph{A wild procyclic subgroup.}
\phantomsection\label{par:iiib-dv-negative}
The following example of \cite[B.144, pp.~283--285]{IIIBAOneCont}
shows why nontriviality of \(G_F\) alone cannot suffice.
Choose \(s\ge1\), with \(s\ge2\) if \(p=2\), and
\(\tau\in P_M\) with \(\chi_p(\tau)=1+p^s\).
Such choices exist. The image of \(I_M\) contains an open
subgroup of the principal units, since \(I_M\) is open
in \(I_{\Q_p}\) and the cyclotomic extensions of \(\Q_p\)
are totally ramified. The quotient by the wild image has
order prime to \(p\) in every finite quotient. Thus the
principal pro-\(p\) subgroup lies in the wild image. For
\(M=\Q_p\) one may take \(1+p\) at odd \(p\) and \(5\)
at two. Put
\[
        C=\overline{\langle\tau\rangle},\qquad F_\tau=\Omega^C .
\]
The continuous surjection \(\Z_p\to C\) is injective, since
a nonzero kernel would be open and \(1+p^s\) has nonzero
logarithm. The field \(F_\tau\) is henselian, algebraic over
\(D\), with residue field \(\overline{\ReconFp}\) since it
contains \(F_{D,0}\). It has the same transcendence degree
as \(D\), which can be any prescribed finite integer.

For every finite extension \(F'/F_\tau\) the group \(G_{F'}\)
is open in \(C\), so has a nonidentity central element \(c\).
Its intersection with any \(G_{M_1}\) has trivial normal core
there by the first paragraph of the proof of
Corollary~\ref{cor:iiib-dv-core}. Reconstruction fails over
each \(F'\). Indeed keep the identity morphism of the affine
line's \'etale topos and use \(c^{-1}\) on the base in the
inverse-image comparison of
Proposition~\ref{prop-recon-central-obstruction}.
On each \'etale chart \(V\), applying \(c^{-1}\) to
coordinates transports the fibre \(V_{c(a)}(\Omega)\) to
\(V_a(\Omega)\), inducing precisely that comparison on
objects from the base. Thus the relative point function is
\(a\mapsto c(a)\) by \cite[Notation~2.2 and Proposition~3.6]{ReconCHW}.
It fixes \(\ReconQ\) but moves some element of \(\Omega\).
No polynomial does this, and the smooth source is seminormal,
so \cite[Corollary~2.32]{ReconCHW} applies even after
localization.

Compare Corollary~\ref{cor-recon-one-generator-negative}.
Asayama's result for a random generator over a number field
gives Kummer-faithful examples with abelian absolute Galois
group \cite[Theorem~1.4, Corollary~1.5 and Remark~1.6,
p.~2]{ReconAsayama}. That measure statement gives no
Kummer-faithfulness assertion for this specified \(\tau\).
A slim subgroup with trivial core in every open local group
escapes both the sufficient condition above and this central
obstruction.

\subsection{Evaluation on one ball of algebraic points}
\label{sec:iiib-dv-ball}

For which steps in Theorem~\ref{thm:iiib-dv-fields} does
one need finite generation of the residue field? Return to
\(D,M,k,\Omega\) of Section~\ref{sec:iiib-dv}, with no
finiteness assumption on \(k\). Two arguments in the
continuation of \cite{IIIBAOneCont} use only the injection
of Lemma~\ref{lem:iiib-dv-units}. The first concerns a
cohomology class on a principal open. The second concerns
a quotient of polynomials whose values are close to one.

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-dv-ball}\ignorespaces
Let \(M_0/M\) be finite and \(N\) a closed normal subgroup
of \(G_{M_0}\) fixing \(\mu_{p^\infty}\). Put
\(E_0=\Omega^N\) and take a finite extension \(E/E_0\)
in \(\Omega\). Let \(L/M_0\) be finite Galois with
nontrivial image of \(N\) in \(\ReconGal(L/M_0)\).
Let \(V\subset\mathbb A^n_E\) be a nonempty principal
open and \(\eta\in H^1(V,\Q_p(1))\).
Suppose there is a nonempty open ball in \(L^n\) such
that for each \(t\) in the ball with coordinates in
\(L\cap\Omega\) and \(t\in V\), the evaluation of \(\eta\)
vanishes over \(E(t)\). Then \(\eta=0\).
\end{lemma}

One may equally test after any further finite extension
of the field of evaluation. Indeed restriction followed by
corestriction is multiplication by a nonzero degree.
In particular one can test all points over a single finite
extension of \(E\). By Lemma~\ref{lem:iiib-algebraic-part},
\(L\cap\Omega\) is finite over \(M_0\cap\Omega\subset E_0\).

\begin{proof}
We follow the argument of
\cite[(META.AD1)--(META.AD7)]{IIIBDiscreteNotes}.
For \(n=0\) evaluate at the unique point. Otherwise the
algebraic points in the ball are Zariski dense even over
\(\overline M\), since a product of infinite subsets of a
field is Zariski dense. Choose one such point \(t_0\) in
\(V\). Factor its boundary over \(\Omega\), with distinct
irreducible equations \(h_j\). Choose a finite Galois
extension \(M'/M_0\) containing \(L\), the coefficients
of these equations and generators of \(E/E_0\), and set
\[
  E'=E_0(M'\cap\Omega),\qquad H=N\cap G_{M'}.
\]
Then \(E'/E\) is finite and \(G_{E'}=H\) under the
identification of Lemma~\ref{lem:iiib-algebraic-part}.
In particular the coordinates of every test point belong
to \(E'\).

The Kummer calculation of Section~\ref{sec:iiib-evaluation}
gives
\[
  \eta_{E'}=\beta+\sum_j\lambda_j\kappa(h_j),\qquad
  \beta\in H^1(E',\Q_p(1)),\quad \lambda_j\in\Q_p .
\]
Indeed localization of the polynomial ring leaves a
factorial ring with trivial Picard group. Modulo constants
the units are freely generated by the \(h_j\). Apply
\cite[Lemma~59.28.1 and the ensuing sequence]{M149StacksKummer}
at each level. The \(p\)-power roots of unity are already
in \(E'\), so the maps between their successive groups are
surjective. This gives the formula on taking the limit and
inverting \(p\).

Subtract the evaluation at \(t_0\). For all the algebraic
parameters in a sufficiently small ball the ratios below
are deep units. The class over \(M'\)
\[
 \theta_t=\sum_j\lambda_j\kappa_{M'}(h_j(t)/h_j(t_0))
          =\iota_{M'}(\Phi(t)),\qquad
 \Phi(t)=\sum_j\lambda_j\log\frac{h_j(t)}{h_j(t_0)}
\]
restricts to zero on \(H\). Thus it inflates from
\(G_{M'}/H\), since \(H\) acts trivially on \(\Q_p(1)\).
Take \(g\in N\) acting nontrivially on \(L\). It fixes the
coefficients \(\Q_p(1)\) of the cohomology and centralizes
\(G_{M'}/H\), since \([N,G_{M'}]\subset H\) by normality
of both groups. Hence \(g\theta_t=\theta_t\).
Lemma~\ref{lem:iiib-dv-units} gives \(g\Phi(t)=\Phi(t)\).
Choosing \(g\) in \(H\) would give no such test on \(L\).

To keep track of the action on the polynomial coefficients,
take an \(M_0\)-basis \(e_1,\ldots,e_q\) of \(L\) in
\(L\cap\Omega\), and write
\(t=t_0+\sum_\nu e_\nu u_\nu\) with \(u_\nu\in M_0^n\).
The identity on the dense algebraic scalar points is an
identity of analytic germs in the \(u_\nu\). Indeed the
first nonzero term of a one-variable series dominates
near zero, and one can apply this to successive variables.
Over \(M'\) use the independent coordinates
\[
           z_\sigma=\sum_\nu\sigma(e_\nu)u_\nu
            \qquad(\sigma\in\ReconGal(L/M_0)).
\]
The matrix is invertible by separability. The expression
\(\Phi(t)\) depends only on \(z_1\), whereas \(g\Phi(t)\)
uses the conjugate equations \(g h_j\), centre \(g t_0\)
and only \(z_{g|_L}\). Differentiate in \(z_1\). This gives
\[
                       \sum_j\lambda_j\,dh_j/h_j=0
\]
as germs, hence as rational forms by clearing denominators.
At the generic point of \(h_j=0\) the residue is
\(\lambda_j\), since the equation has order one and every
other equation is a unit. Thus all the coefficients vanish.
Evaluation at \(t_0\) gives \(\beta=0\), and transfer back
to \(E\) finishes the proof.
\end{proof}

\paragraph{Interpolation near one.}
\phantomsection\label{par:iiib-dv-near}
Take \(K=F_{D,r}\) with \(r\ge2\), or \(K=K_{D,\mathrm{nil}}\),
using the field formulas of Theorem~\ref{thm:iiib-dv-fields}.
Normalize \(v(p)=1\). In the derived case choose
\(b_0\in K\) moved by \(g\in I^{(r-1)}\), possible by
strictness of the derived series. In the lower central case
take the tame root \(b_0=p^{1/\ell}\) and the lift \(g\)
moving it in the proof of that theorem. The following
calculation is from
\cite[(META.AD8)--(META.AD12)]{IIIBDiscreteNotes}.

For \(E/K\) finite and \(a\in E^\times\), we have
\begin{equation}\label{eq:iiib-dv-close}
 \kappa_E(a)=0,\qquad v(a-1)>1/(p-1)
               \quad\Longrightarrow\quad g(a)=a .
\end{equation}
Indeed, choose \(D_1\) and \(M_1\) as in the proof of
Theorem~\ref{thm:iiib-dv-fields}. In the derived case
the action on the two outside terms of the
inflation--restriction sequence is trivial. On the class
with finite orbit the action is therefore trivial too.
In the lower central case the commutator with \(g\) in
the radical extension lies in a finite group and in a
torsion-free group, so the two Kummer characters agree
on \(J_0\). They give equal rational classes on \(J\)
since \(J/J_0\) acts through a nontrivial scalar character
and is abelian. Both arguments give
\(\kappa_{M_1}(g(a)/a)=0\) by \eqref{eq:iiib-dv-res}.
Up to this point neither argument uses the residue field
to identify the kernel. Since \(g\) preserves the valuation,
\(g(a)/a\) lies in the same ball about one as \(a\).
On this ball logarithm and the injection of
Lemma~\ref{lem:iiib-dv-units} give \eqref{eq:iiib-dv-close}.

Choose \(b=p^m b_0\) with \(v(b)>1/(p-1)\). Thus \(1-b\)
has nonzero Kummer class even after finite extension.
For a quotient \(S\) of monic degree-\(d\) polynomials
over \(E\), \(d\ge1\), use the two sets of centres
\[
      j,\ b+j\qquad (0\le j\le4d,\quad j\in\Z).
\]
Suppose its values \(a\) at all these centres are defined
and satisfy both hypotheses in \eqref{eq:iiib-dv-close}.
Then \(gS=S\) by the first set, since cross multiplication
gives a polynomial of degree at most \(2d-1\).
The second gives \(S(gb+Z)=S(b+Z)\) by the same count.
The nonzero period forces constancy as before, and the
value at infinity is one.

This explains the difference from the two complex grids
in Theorem~\ref{thm:iiib-dv-fields}. There a quotient of
norm polynomials with zero Kummer classes can be tested
at arbitrary nonzero values on the grids. Here one would
also have to control proximity to one. In particular,
equality obtained in a single ball does not by itself
identify the norm polynomials on the entire parameter
open. The evaluation lemma concerns a cohomology class
already defined on that open. The reconstruction assertion
for arbitrary residue field in \cite{IIIBDiscreteNotes}
remains a question in this argument.

\section{Norms and complex conjugation}
\label{sec:iiib-archimedean}

The proof of Theorem~\ref{thm:iiib-nil-union} used continuity
on finite extensions of henselian fields. For every fixed
nilpotency class, and also at the union for \(p\ge5\), one
can reach the graph without using that continuity at all.
In a fixed complex embedding, the ambiguity in a Kummer value
disappears on taking its absolute value. Three distances suffice
on the line. In higher dimension we take products of distances
on the fibres of a finite map. The issue is then to rule out
conjugation on even one branch of a correspondence.

Throughout this section \(E\) is a finite extension of
one of the following fields,
\[
  K_{p,d}\quad(d\ge1\text{ fixed, every prime }p),\qquad
  K_{p,\mathrm{nil}}\quad(p\ge5).
\]
Write \(c\) for complex conjugation on \(\overline\ReconQ\)
for the chosen embedding. For each finite extension \(L/E\),
\(\ker\kappa_L=\mu_\infty\), and every scalar relating an
actual Kummer class to that of \(p\) is rational, by
\eqref{eq:iiib-fixed-nil} in the first case and
Proposition~\ref{prop:iiib-nil-kummer} in the second.
We follow \cite[B.123, pp.~240--241]{IIIBAOneCont} for the
comparison of the two cases,
\cite[B.59--B.61, pp.~96--99]{IIIBAOne} for the line and
\cite[B.106--B.110, pp.~217--225]{IIIBAOneCont} for the passage
to general sources. Every point map below comes from a pinned
morphism of \'etale topoi over the base topos, with the relative
structure retained. On geometric points it is \(G_E\)-equivariant,
and it takes \(L\)-points into \(L\)-points for finite \(L/E\)
\cite[Proposition~3.6]{ReconCHW}. Fibres over individual geometric
points are Zariski closed after adjoining their coordinates,
by inverse image of the complementary open subtopos.

\subsection{Which isometries can occur?}

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-conjugation}\ignorespaces
Complex conjugation does not centralize \(G_L\) for any
finite extension \(L/E\).
\end{lemma}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-conjugation:proof}\ignorespaces
In both cases \(\kappa_L(p)\ne0\), hence \(L\) is not
separably closed. For a check directly on the groups, in
the case of a fixed \(d\) choose a finite Galois number field
\(D\) with \(L\subseteq K_{p,d}D\), put \(M=D_v\), and note
that \(G_L\) contains \(\gamma_{d+1}(P_M)\). Map \(2d+2\)
free generators of \(P_M\) to consecutive transvections in
\(\operatorname{UT}_{2d+3}(\ReconFp)\), sending the rest to
one. The two successive strings of \(d+1\) generators yield
the iterated commutators \(1+E_{1,d+2}\) and
\(1+E_{d+2,2d+3}\). They do not commute. Thus the group
in question is even nonabelian
\cite[B.123, p.~240]{IIIBAOneCont}.

For the union use \cite[B.106(3)]{IIIBAOneCont}. The splitting
field of \(X^p-p\)
over \(K_p\) has group \(\mathbb F_p\rtimes\mathbb F_p^\times\).
Indeed the radical has degree \(p\) by valuation, the cyclotomic
part has degree \(p-1\), and the action on the roots embeds the
group into this affine group. Its commutators with the translation
subgroup generate that subgroup, so the image of \(N\) contains
the translations. Here \(N\) is the intersection of the lower
central series of inertia as in Section~\ref{sec:iiib-two-unions}.
The image of the intersection is the intersection of the images
by compactness. Also \(N\) is torsion-free. Otherwise a subgroup
of prime order \(q\) would have fixed field \(J\) containing all
roots of unity and with \([\overline\ReconQ:J]=q\). Write
\(\overline\ReconQ=J(\beta)\), \(\beta^q=a\notin(J^\times)^q\)
by Kummer theory. Taking a \(q\)-th root \(\gamma\) of \(\beta\)
would give
\[
            \operatorname{N}(\gamma)^q
             =\operatorname{N}(\beta)=(-1)^{q-1}a
\]
for the norm to \(J\), impossible since the sign has a \(q\)-th
root there. Thus \(N\) is infinite and \(G_L\) is open in it.

If \(c\) centralized \(G_L\), it would preserve \(L\).
Transport the nontrivial rank-one henselian valuation on \(L\)
by \(c\), as in Khassa and Khanduja
\cite[Lemma~2.1, p.~159]{IIIBKhassa}. Both valuations are
henselian. If inequivalent, they are independent since rank
one allows no proper nontrivial coarsening. By the theorem of
F.\ K.\ Schmidt this would make \(L\) separably closed
\cite[Theorems~9.40 and 9.44, pp.~238--240]{M149KuhlmannHensel}.
Indeed one can approximate a monic separable irreducible
polynomial for the first valuation and a product of distinct
linear factors of the same degree for the second by the same
monic polynomial. Sufficiently close approximation preserves
both lists of factor degrees, forcing degree one.
Thus \(c\) preserves the valuation ring. Henselianity gives
a unique prolongation to \(\overline\ReconQ\)
\cite[Lemma~7.33, p.~191]{ReconKuhlmann}, so \(c\in D_p\).
This contradicts torsion freeness of \(D_p\), proved
on p.~\pageref{par:iiib-meta-model}. In particular at two one
must also exclude torsion in wild inertia itself.
\end{proof}

First consider an autoequivalence of the line. Its point map
\(f\) is a bijection. Compose with an affine automorphism over
\(E\) to arrange \(f(0)=0,\ f(1)=1\). On deleting a point
\(a\) and its image, the map on the geometric Kummer line is
multiplication by a unit \(\alpha_a\in\Z_p^\times\). Indeed
the unit modulo constants is generated by \(T-a\) on the source
and by \(T-f(a)\) on the target, and both Picard groups vanish.
Taking differences of evaluations cancels the arithmetic class
and gives, for \(x,b\ne a\) in a common finite extension \(L/E\)
containing \(a\),
\[
 \kappa_L\left(\frac{f(x)-f(a)}{f(b)-f(a)}\right)
       =\alpha_a\kappa_L\left(\frac{x-a}{b-a}\right).
\]
Use \(b=a+1,\ x=a+p\) and the scalar assertion above
to get \(\alpha_a\in\ReconQ^\times\). Clear denominators in
the general equality. The error is a root of unity, so
\[
           |f(x)-f(a)|=C_a|x-a|^{\alpha_a},
              \qquad C_a=|f(a+1)-f(a)| .
\]
This is the similarity argument of \cite[B.59]{IIIBAOne}.
A negative exponent at \(a\) would give \(f(n)\to f(a)\)
as the positive integers \(n\) tend to infinity. At any
\(b\ne a\) the distance to \(f(b)\) would then tend to a finite
positive number, whereas the formula gives zero or infinity.
All exponents are positive. The reverse triangle inequality
bounds the difference of the distances from \(f(n)\) to the
two images by \(|f(a)-f(b)|\). Divide by the larger power of
\(n\) and pass to the limit. The exponents coincide, and then
so do the constants. Normalization gives constant one.
The triangle on \(0,1,2\) now gives \(2^\alpha\le2\) for the
common exponent. Applying the same inequality to the inverse
gives \(2^{1/\alpha}\le2\), so \(\alpha=1\).

Distances to zero and one force \(f(i)=\pm i\). Distances to
three noncollinear points determine a point of the plane,
so \(f\) is the identity or \(c\). Equivariance and
Lemma~\ref{lem:iiib-conjugation} exclude \(c\). Undoing
the normalization proves that the original point map is affine
with nonzero slope over \(E\).

\subsection{Residues and three distances}
\label{subsec:iiib-three-distances}

Let a class in \(H^1(U,\Z_p(1))\) on a smooth geometrically
connected curve over \(E\) evaluate at every \(L\)-point,
for every finite \(L/E\), to the class of an actual element
of \(L^\times\). Then its geometric boundary residues belong
to \(\ReconQ\cap\Z_p\). We recall the proof of
\cite[B.60]{IIIBAOne} and \cite[B.107]{IIIBAOneCont}.
Split the boundary of the smooth compactification by a finite
extension. Fix one of its points \(q\). By Riemann--Roch there
is a rational function with sole pole at \(q\) and zeros at
each of the other boundary points. Indeed allow pole order
\(m\) and impose these zeros. The dimension increases by one
on passing from \(m-1\) to \(m\) for large \(m\).
Delete zero, infinity and the branch values from the target
line and transfer the restricted class along the resulting
finite \'etale map.

At any extra deleted value the residue is zero, and at infinity
it is the original residue at \(q\). At each finite Kummer
level the formula for a norm is
\(v(\operatorname{N}u)=\sum_{w\mid v}[\kappa(w):\kappa(v)]w(u)\)
with normalized discrete valuations. Thus the rational point
\(q\) contributes once even for a higher pole. Passing to the
limit proves the formula. On the punctured line the class
therefore has the form \(\beta+\alpha\kappa(T)\), where
\(\beta\) is arithmetic and \(\alpha\) is the negative of
the residue at \(q\). This follows from the Kummer sequence
since the coordinate ring is factorial. The transferred
evaluations are again actual, by the product of field norms
on the finite fibre. Evaluate at \(t_0\) and \(p^m t_0\)
in the open, with \(m>0\). Their difference exhibits
\(m\alpha\kappa(p)\) as an actual value.
By the scalar assertion \(m\alpha\in\ReconQ\) in both cases,
giving the claimed rationality of the residue.

On a principal open \(V\subset\mathbb A^n\) this gives a
formula for the absolute values of all actual evaluations
\(b(t)\) of such a class. After a finite extension take the
irreducible geometric boundary equations \(h_j\). As in
\eqref{eq:iiib-meta-norm}, the class is an arithmetic term
plus \(\sum_j q_j\kappa(h_j)\). Initially \(q_j\in\Z_p\).
Take a line transverse to the chosen hypersurface at a smooth
point off the others. The residue on this line is \(q_j\)
by intersection multiplicity one, hence is rational.
Choose a point \(t_0\) and clear the denominators by \(m>0\).
Over a common finite extension the quotient
\[
     \left(\frac{b(t)}{b(t_0)}\right)^m
            \prod_j\left(\frac{h_j(t_0)}{h_j(t)}\right)^{mq_j}
\]
is a root of unity by the kernel calculation for \(L/E\)
at the start of this section.
In particular
\begin{equation}
 |b(t)|^2=C\prod_j|h_j(t)|^{2q_j},\qquad
 C=|b(t_0)|^2\prod_j|h_j(t_0)|^{-2q_j}.
 \label{eq:iiib-modulus}
\end{equation}
The same positive algebraic constant works at all algebraic
points and after every finite extension.

For a nonconstant point map \(f\) from the line to itself,
each \(S_a=f^{-1}(a)\) is finite. Applying
\eqref{eq:iiib-modulus} to the pullback of the Kummer class
of \(Z-a\) on its complement gives
\[
       |f(x)-a|^2=D_a(x),\qquad
       D_a(z)=C_a\prod_{r\in S_a}|z-r|^{2q_{a,r}}.
\]
Use the three centres \(0,1,i\) as in
\cite[B.61, pp.~164--165]{IIIBAOneCont}. Off their three
fibres put
\[
       F(z)=\tfrac12(D_0-D_1+1)+\tfrac i2(D_0-D_i+1).
\]
This real analytic function agrees with \(f\) on algebraic
points, by the two coordinate formulas for squared distances.
By density, \(|F-a|^2=D_a\) also holds for every algebraic
\(a\) wherever both sides are defined. The logarithm of the
right hand side is harmonic. At a fixed \(z\) we obtain
\[
       \operatorname{Re}\left(
          \frac{F_{z\bar z}}{F-a}
            -\frac{F_z F_{\bar z}}{(F-a)^2}\right)=0 .
\]
Only the value \(F(z)\) and at most one centre with \(z\in S_a\)
need be omitted. By density this holds for all complex \(a\ne F(z)\).
A polynomial in \(1/(F-a)\) with vanishing real part is constant,
so both coefficients vanish. If \(F_z\ne0\) anywhere,
\(F_{\bar z}\) vanishes on an open set and hence everywhere
by real analyticity and connectedness. Otherwise \(F_z=0\).
Thus \(F\) is holomorphic or antiholomorphic.

At a missing point \(r\), choose three noncollinear algebraic
centres different from \(f(r)\). Their distance formulas give
boundedness near \(r\), hence removability, and force the value
\(f(r)\) there. A single distance formula bounds growth by a
power of \(|z|\) at infinity. Cauchy's estimates give \(P(z)\)
or \(P(\bar z)\) for a polynomial \(P\), with coefficients in
\(E\) by interpolation at rational integers. In the second
case, for \(\sigma\in G_E\), equivariance gives
\(P(c\sigma x)=P(\sigma c x)\) at every algebraic \(x\).
Thus \(P(\tau z)=P(z)\) for \(\tau=c\sigma c\sigma^{-1}\)
and every algebraic \(z\). Replace \(z\) by \(z+n\).
In degree \(\deg P-1\) in \(n\), equality gives \(\tau z=z\),
contradicting Lemma~\ref{lem:iiib-conjugation} as \(\sigma\)
varies. The point map is a polynomial over \(E\).

\subsection{Separating two kinds of branches}

Let \(X/E\) be smooth, geometrically connected and affine of
dimension \(n>0\). Let \(f\) be a nonconstant point map to the
line. For any finite generically \'etale
\(g:X\to\mathbb A^n\) of degree \(d\), use the polynomials
\[
               P_t(Z)=\prod_{g(x)=t}(Z-f(x))
\]
on the geometric \'etale fibres. We shall prove that, on a
nonempty Zariski open, these are the values of a monic polynomial
in \(Z\) with coefficients in \(\overline\ReconQ(t)\).
The proof is \cite[B.108, pp.~220--223]{IIIBAOneCont}, including
the continuation argument of \cite{IIIBBranches}.

\paragraph{Interpolation before continuation.}
For each algebraic \(a\), work on a principal open \(V_a\)
avoiding the branch locus and \(g(f^{-1}(a))\). Both are
proper closed. The transfer of the pullback of \(\kappa(Z-a)\)
has actual value \((-1)^dP_t(a)\) by the finite fibre norm,
as in \eqref{eq:iiib-meta-norm}. Equation~\eqref{eq:iiib-modulus}
therefore gives
\[
               |P_t(a)|^2=R_a(t)
                =C_a\prod_j|h_{a,j}(t)|^{2q_{a,j}} .
\]
On \(V_a(\mathbb C)\) the right hand side is positive and real
analytic, algebraic over \(\overline\ReconQ(t,\bar t)\),
with pluriharmonic logarithm. Indeed locally the logarithm is
a real constant plus a sum of real parts of holomorphic
logarithms with real coefficients.

For monic \(P(Z)=\sum_{k=0}^d b_k Z^k\) consider
\[
 B(Z,W)=P(Z)\sum_{j=0}^d\bar b_j W^j .
\]
At \(Z=r+is,\ W=r-is\) this gives the squared modulus.
It has degree at most \(2d\) in each of \(r,s\), so the grid
\(0\le r,s\le 2d\) of integers determines it. In
Section~\ref{sec:iiib-two-grids} we needed the range up to
\(4d\) because we compared products of two monic polynomials
of degree \(d\). Here \eqref{eq:iiib-modulus} gives the
squared modulus of a single polynomial. Undo the
linear substitution and take the coefficient of \(Z^kW^d\)
to recover \(b_k\). Each \(b_k\) is thus a fixed algebraic
linear combination of the squared moduli. A translation and
nonzero scaling of the grid by algebraic numbers give the same
recovery after the inverse change of coordinates.

Intersect the opens for these finitely many centres and write
\(\Omega\) for the complex points of the intersection.
Interpolate their \(R_a\)'s as above, keeping the leading
coefficient one. This defines a polynomial \(P(t,Z)\) on
\(\Omega\) with real analytic coefficients algebraic over
\(\overline\ReconQ(t,\bar t)\), equal to \(P_t\) at every
algebraic \(t\) there. For each further algebraic centre \(a\)
the identity
\[
                        |P(t,a)|^2=R_a(t)
\]
holds on \(\Omega\cap V_a(\mathbb C)\) by density of algebraic
points. Consequently the mixed derivatives
\(\partial_{t_j}\partial_{\bar t_k}\log|P(t,a)|^2\)
vanish there. They extend continuously across the auxiliary
hypersurfaces at every point of \(\Omega\) where \(P(t,a)\ne0\),
so vanish there too. Thus at any fixed \(t\) we can use all
algebraic centres except the finitely many roots. No continuity
of \(f\) enters this argument.

\paragraph{The root types.}
At fixed \(t\) put
\[
 D_{jk}(a)=
    \frac{P_{t_j\bar t_k}(t,a)}{P(t,a)}
        -\frac{P_{t_j}(t,a)P_{\bar t_k}(t,a)}{P(t,a)^2}.
\]
By density we have \(D_{jk}(a)+\overline{D_{kj}(a)}=0\)
for every complex \(a\) outside the roots. Thus \(D_{jk}\)
is both holomorphic and antiholomorphic. It tends to zero
at infinity by monicity, so vanishes.

Complexify the real analytic identities near a general point,
replacing \(\bar t\) by independent variables \(w\).
Indeed the real and imaginary parts of \(t\) admit convergent
power series coordinates, and their complexifications are related
to \(t,w\) by an invertible linear change. In particular an
identity on the real diagonal gives an identity of the resulting
germs. Work in a finite splitting field over
\(\overline\ReconQ(t,w)\) containing the coefficients and the
distinct roots \(\rho_\nu\) with their multiplicities \(m_\nu\).
All derivations extend uniquely by separability. The identity
above is
\(\partial_{w_k}(P_{t_j}/P)=0\).
At the pole \(a=\rho_\nu\) the double and simple principal
parts give
\[
      m_\nu(\partial_{t_j}\rho_\nu)
                  (\partial_{w_k}\rho_\nu)=0,\qquad
      m_\nu\partial_{w_k}\partial_{t_j}\rho_\nu=0 .
\]
If one \(t\)-derivative is nonzero, every \(w\)-derivative
vanishes, and conversely with \(t,w\) exchanged. A root
annihilated by all \(w\)-derivatives is algebraic over
\(\overline\ReconQ(t)\). In fact its conjugates over
\(\overline\ReconQ(t,w)\) are also annihilated, by uniqueness
of the extended derivations. The coefficients of its minimal
polynomial are then rational functions killed by the
\(w\)-derivatives, hence belong to \(\overline\ReconQ(t)\).
The analogous assertion holds for \(t\)-derivatives. A root
of both types is constant in \(\overline\ReconQ\).

Thus, as germs at a general point,
\[
                    P(t,Z)=H_0(t,Z)A_0(\bar t,Z).
\]
Here the first monic factor has the holomorphic roots and all
constants, the second the nonconstant antiholomorphic roots.
Each root is taken with full multiplicity. To choose the germs
one avoids the poles and discriminants of the separable
polynomials for the distinct branches. A nonzero polynomial
in \(t,w\) cannot vanish on an open part of \(w=\bar t\)
by the same invertible linear change. The division into types
is unique at the level of germs.

\paragraph{What happens when the two types meet?}
Shrink \(\Omega\) by complex algebraic hypersurfaces so that
the coefficients of \(H_0\) and those of \(A_0\) in the
conjugate coordinates continue along all paths. These
hypersurfaces can be taken over the algebraic numbers, using
leading coefficients and discriminants in the respective
variables and conjugating the latter loci back. The open
remains connected. Continue the coefficients of the two
factors separately. Their product still equals \(P\) by
uniqueness of real analytic continuation. Even if two roots
of opposite types agree in value somewhere on the path,
this procedure never requires their separation at that point.

Around a loop, nonconstant branches cannot become constant
germs, by continuation back along the inverse path. The
returning factors must therefore give the same division into
types, hence are the original monic factors. All coefficients
are single valued. For any holomorphic coefficient algebraic
over \(\mathbb C(t)\), use its irreducible equation, removing
further poles, leading coefficient zeros and branch loci.
This gives a connected finite \'etale cover. The analytic
cover is connected by Michèle Raynaud's comparison of connected
components \cite[Expos\'e~XII, Corollary~2.6, p.~244,
and Theorem~5.1, p.~251]{SGA1}. A single-valued branch
gives a section with open and closed image. The degree is
one. The same argument applies in the conjugate coordinates.

For descent of one such rational function, bound the total
degrees of its numerator and denominator by \(D\). Evaluate
at algebraic points off its poles where a polynomial equation
over \(\overline\ReconQ(t)\) specializes nontrivially. Its
values are algebraic. Take enough such points that no nonzero
polynomial of degree at most \(2D\) vanishes on all of them.
One may choose them successively to decrease the dimension
of the kernel of evaluation, by Zariski density. The linear
system equating numerator to value times denominator, with
one nonzero denominator coefficient normalized to one, has
an algebraic solution since it has a complex one. Cross
multiplication shows that the solution represents the same
function. We have proved
\[
          P(t,Z)=H(t,Z)A(\bar t,Z),\qquad
          H\in\overline\ReconQ(t)[Z],\quad
          A\in\overline\ReconQ(\bar t)[Z].
\]

\paragraph{Excluding the second factor.}
Choose a finite Galois number field \(M\) containing all the
coefficients of the rational functions and defining equations
used above. For \(\sigma\in G_{EM}\), relative equivariance
gives \(P_{\sigma t}=\sigma P_t\). Cancelling \(H(\sigma t,Z)\)
gives
\[
                    A(c\sigma t,Z)=A(\sigma c t,Z).
\]
For \(u=\sigma c t,\ \tau=c\sigma c\sigma^{-1}\), this means
\(A(\tau u,Z)=A(u,Z)\) on a nonempty Zariski open of algebraic
parameters. Only finitely many transforms of nonempty opens
occur for this \(\sigma\). Also \(\tau\) fixes \(M\). If a
coefficient \(a(u)\) is nonconstant, its image on that open
is cofinite in \(\overline\ReconQ\). Take a line joining two
points of different values and use surjectivity of the induced
nonconstant map of projective lines before deleting the
finitely many exceptions. Now \(\tau(a(u))=a(u)\), so
\(\tau\) fixes a cofinite subset and hence all differences of
its members, that is, all algebraic numbers. This would hold
for every \(\sigma\in G_{EM}\), contrary to
Lemma~\ref{lem:iiib-conjugation}. Thus \(A\) has only constant
coefficients. It has no constant roots by construction, so
\(A=1\). This proves the claimed rationality.

\subsection{Extension at an exceptional point}

For each finite projection we now have the monic polynomial
of degree equal to that of the projection. The argument of
\cite[B.109, pp.~223--224]{IIIBAOneCont} for the graph is given
in Section~\ref{subsec:iiib-cycle-ratios}, under
\emph{Separating the graph}. In particular the second projection
can be taken on the smaller affine open since the proof above
works there too, over every required finite extension.
The inequality \(d'\sum_j b_j\le d'\) gives a single rational
function \(h\) agreeing with the actual point map off a proper
closed subset \(B\) of \(X\). Include its poles in \(B\).
The extension step in that section used valuation continuity.
Here we give the other extension argument of B.109.

Work geometrically and fix an algebraic point \(x_0\in B\).
There is a finite projection \(g_0:X\to\mathbb A^n\) with
\(g_0(x_0)=0\), \'etale over zero, whose fibre there meets
\(B\) only in \(x_0\). To see this embed \(X\) as a closed
subscheme of affine space. Take \(n\) polynomials of degree at
most \(m\ge2\) vanishing at \(x_0\). At any \(x\ne x_0\) they
can have arbitrary values and first derivatives on \(X\).
Indeed multiply affine linear functions by a linear polynomial
vanishing at \(x_0\) and nonzero at \(x\), a unit on the first
infinitesimal neighbourhood of \(x\). Vanishing at \(x\)
therefore imposes \(n\) conditions and singular differential
one more. Varying \(x\) costs \(n\) dimensions. Vanishing on
any point of \(B\setminus\{x_0\}\) likewise defines an
incidence of smaller dimension since \(\dim B<n\).
At \(x_0\) invertibility of the differential is a nonempty
open condition. The leading forms of degree \(m\) are
unrestricted since constants suffice to impose the value at
\(x_0\). They may be chosen without a common zero on the
projective boundary of dimension at most \(n-1\), by the
same dimension count. Homogenizing with the \(m\)-th power
of the initial coordinate gives a projective morphism whose
pullback of \(\mathcal O(1)\) is ample, hence whose fibres
are finite. Its restriction over affine space is finite.
These finitely many open conditions hold simultaneously over
some finite extension of \(E\).

Translate the interpolation grid to miss the values of \(f\)
over zero. For each centre \(a\) we can take \(0\in V_a\).
The rational coefficients recovered above are real analytic
near zero by the initial interpolation. Consequently each
belongs to the local ring of the algebraic base at zero.
Indeed a pole divisor through zero would have smooth complex
points arbitrarily close to zero off all other relevant
divisors and the numerator zero set. Approaching any such
point transversely from the agreement open would make that
coefficient unbounded. The rational expressions thus extend,
and continuity identifies their values at zero with the
interpolated ones.

On a dense open this monic polynomial is the norm polynomial
of \(h\), since the projection is finite and \(f=h\) off \(B\).
Its equation makes \(h\) integral at every point of the fibre
over zero. Normality gives regularity there. Shrinking around
zero, one can therefore take the finite \'etale norm of \(Z-h\).
At zero we have both descriptions
\[
         \prod_{g_0(x)=0}(Z-f(x))
             =\prod_{g_0(x)=0}(Z-h(x)).
\]
All factors except the one at \(x_0\) already agree.
Cancellation gives \(f(x_0)=h(x_0)\), completing the proof
at every point. Equivariance and uniqueness descend the
regular function to \(E\).

This proves the point condition for every smooth geometrically
connected affine source. A constant map descends at once by
equivariance. As in the proof of Theorem~\ref{thm:iiib-cycle},
a connected regular affine source with a rational point already
has the required geometric connectedness. Thus
\cite[Theorem~4.18(4) and Corollary~2.32]{ReconCHW} give
\(\ReconR(E)\), as in \cite[B.110, p.~225, and B.123, pp.~240--241]{IIIBAOneCont}.
The step from the line to arbitrary sources used the family
of all finite projections. The affine similarity argument on
its own determines only the point function on the line.

\section{Henselian fields of residue characteristic zero}
\label{sec:iiib-arcs}

Suppose we try to recover the affine line over a henselian
field \(K\) of characteristic zero. In
\eqref{eq:iiib-semilinear} we tested the reconstruction
property against field automorphisms of \(\overline K\).
Can this test already detect failure when the valuation has
positive transcendence defect? Consider three fields inside
\(\overline{\ReconQ}((t))\), with \(v(t)=1\). In the first,
even the centre of \(G_K\) gives an obstruction. The second
has a centre-free Galois group. In the third we can exclude
every automorphism in the test, even after finite extension.

\subsection{The choice of constants and of a power series}
\label{sec:iiib-arc-constants}

For the first two fields take the same series
\[
             u_*(t)=\sum_{n\ge1}t^{n!}.
\]
We follow \cite[F.17--F.18, pp.~134--135]{IIIBQuartic},
\cite[B.51, p.~87]{IIIBAOne} and
\cite[B.51, p.~152]{IIIBAOneCont} for the field calculations.
If \(A(t,U)\) is a nonzero polynomial over
\(\overline{\ReconQ}\) of degrees \(m,e\) in the two
variables, suppose \(A(t,u_*)=0\). At the sum \(u_N\)
of the first \(N\) terms, \(A(t,u_N)\) has order at least
\((N+1)!\) and degree at most \(m+eN!\) if nonzero.
Thus all sufficiently long partial sums are roots in
\(\overline{\ReconQ}(t)\), which is impossible.

For \(C=\overline{\ReconQ}\) or \(\ReconQ\) and any
\(w\in t\ReconQ[[t]]\) transcendental over \(C(t)\), put
\[
                 K=C(t,w(t))^h\subset C((t)).
\]
Henselization is algebraic and immediate
\cite[Proposition~3.3.25 and Corollary~3.3.26, p.~125]{IIIBADH}.
Here one can also read off the value group \(\Z\) and
residue field \(C\) from the inclusions
\(C(t)\subset K\subset C((t))\). The completion is \(C((t))\).
The transcendence degree over \(\ReconQ\) exceeds the sum
of the residue transcendence degree and the rational rank
of the value group by \(2-0-1=1\). This is the least
transcendence degree allowing positive defect for a nontrivial
valuation trivial on \(\ReconQ\), since the rational rank
is at least one.

Choose compatible roots of \(t\). We have
\begin{equation}\label{eq:iiib-arc-group}
 \overline K=\bigcup_{n\ge1}K\overline{\ReconQ}(t^{1/n}),
 \qquad G_K\simeq\widehat{\Z}(1)\rtimes G_C .
\end{equation}
Indeed this algebraic extension of a henselian field is
henselian. Its residue field is \(\overline{\ReconQ}\) and
its value group \(\ReconQ\) is divisible. In equicharacteristic
zero this suffices for algebraic closedness
\cite[Corollary~3.3.22, p.~124]{IIIBADH}.
A finite extension of constants of degree \(d\) has degree
\(d\) also over \(K\), since its residue degree is at least
\(d\). It leaves the value group unchanged. Over the union
of the constant extensions the first \(n\) powers of \(t^{1/n}\),
starting at \(1\), are linearly independent by their distinct
valuations modulo \(\Z\). This gives all the rotations of the
roots. Acting on the constants while fixing \(K\) and these
chosen roots gives a splitting with cyclotomic action.

For \(w=u_*\) and \(C=\overline{\ReconQ}\) we thus have
a nontrivial procyclic absolute Galois group.
Proposition~\ref{prop-recon-central-obstruction} excludes
reconstruction over this field and all its finite extensions.
For \(C=\ReconQ\) the group in \eqref{eq:iiib-arc-group}
has trivial centralizer in itself for every open subgroup.
Indeed \(G_{\ReconQ}\) is slim by Hoshi and Tsujimura
\cite[Definition~4.3, Lemma~4.4 and Corollary~4.5(3),
pp.~11--12]{IIIBHoshiSlim}, applied with \(\Z_{(p)}\)
for any prime \(p\). To see the quantifier, a centralizer
element for an open subgroup of \(G_{\ReconQ}\) also
centralizes \(G_L\) for every finite Galois extension \(L\)
large enough. Its restriction to \(L\) induces the trivial
outer action on \(G_L\), hence is trivial by their
Corollary~4.1 applied to \(L\) with the local ring at a
prime over \(p\). These \(L\) exhaust \(\overline{\ReconQ}\).
Consequently an element centralizing an open subgroup of
\(G_K\) projects to \(1\) and lies in \(\widehat{\Z}(1)\).
In each \(\ell\)-adic coordinate its stabilizer must contain
an open subgroup of \(G_{\ReconQ}\). Such a subgroup acts by
some scalar different from \(1\), since its fixed number
field contains only finitely many roots of unity.
The coordinate is therefore zero.

\paragraph{What a change of parameter must preserve.}
\phantomsection\label{par:iiib-arc-factorial}
For \(K_*=\ReconQ(t,u_*(t))^h\), a putative substitution
\(t\mapsto t+t^2\) fixing \(u_*\) carries an element of
valuation six to one of valuation two. Indeed
\[
 u_*-t-t^2=t^6+\cdots,\qquad
 u_*-(t+t^2)-(t+t^2)^2=-t^2-2t^3-t^4+t^6+\cdots .
\]
This excludes that valued substitution
\cite[F.18, p.~135]{IIIBQuartic}. To rule out all the
automorphisms in \eqref{eq:iiib-semilinear}, including those
moving both generators, we shall choose a different series.

In fact the factorial series does have a symmetry, observed
in the example accompanying \cite[B.46]{IIIBAOne}.
All factorials except the first are even, so
\(u_*(-t)=u_*(t)-2t\). The substitution \(t\mapsto-t\)
preserves \(K_*\) and its valuation. Could a lift centralize
\(G_E\) for some finite \(E/K_*\)? Such a lift would act
trivially on \(\overline{\ReconQ}\) by the open centralizer
calculation for \(G_{\ReconQ}\). For every \(n=2^m\) it
would multiply \(t^{1/n}\) by a root \(\rho_n\) of
\(X^n+1\). Commutation with \(G_E\) forces \(\rho_n\)
to lie in \(E\), since each \(g\in G_E\) multiplies the
chosen radical by a root of unity fixed by the lift. The
orders \(2n\) are unbounded, whereas
\(E\cap\overline{\ReconQ}\) is a number field by
\eqref{eq:iiib-arc-group}. Thus this involution fails the
centralizer test.

For the jet calculation in Lemma~\ref{lem:iiib-arc} below,
one can exclude this symmetry with \(P(x)=x+x^3\)
modulo \(x^4\). Indeed \(P(-x)-P(x)+2x=-2x^3\).
A higher-order term can never cancel that coefficient.

\subsection{Avoiding algebraic correspondences}
\label{sec:iiib-arc-rigidity}

The point of prescribing the next coefficients of the
series is to exclude a correspondence at once in every
ramified extension. The argument is that of
\cite[B.46, pp.~80--82]{IIIBAOne} and
\cite[B.46, pp.~144--146]{IIIBAOneCont}. We give the
elimination step by division in a polynomial ring in one
variable.

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-arc}\ignorespaces
There is a recursively specified \(u\in t\ReconQ[[t]]\)
transcendental over \(\ReconQ(t)\) with the following
property. In any complete rank-one valued extension of
\(\ReconQ((t))\), suppose \(v(h)=1\) and \(h,u(h)\)
are algebraically independent over \(\ReconQ\) and both
algebraic over \(\ReconQ(t,u(t))\). Then \(h=t\).
\end{lemma}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-arc:proof}\ignorespaces
Fix a jet \(J\) modulo \(t^N\), with zero constant term,
\(N\ge1\) and \(\deg J<N\). Take indeterminates \(a,b,x\)
and write
\[
           P(T)=J(T)+aT^N+bT^{N+1}.
\]
Let \(Q_1,\ldots,Q_r\) generate the ideal of an irreducible
surface \(Z\) over \(\ReconQ\) in the product of two affine
planes, dominant on each factor and different from the
diagonal. We claim that the polynomials
\[
           Q_j(x,P(x),X,P(X))\in\ReconQ(a,b,x)[X]
\]
have no common root in an algebraic closure.

For if \(x'\) were such a root, the four coordinates
\(x,P(x),x',P(x')\) would generate a field of transcendence
degree at most two. If \(xx'(x'-x)\ne0\), the two equations
for \(P(x),P(x')\) have determinant
\(x^N(x')^N(x'-x)\) in \(a,b\). Thus the field would contain
\(a,b,x\), a contradiction. On the other hand \(x,P(x)\)
are algebraically independent. For \(x'=x\) the point is
therefore generic on the diagonal, and for \(x'=0\) it is
generic on the first plane times the origin. In either
case \(Z\) would equal that surface, contrary to its
hypotheses.

The extended Euclidean algorithm now gives an identity,
after clearing denominators,
\[
 R(a,b,x)=\sum_j A_j(a,b,x,X)\,Q_j(x,P(x),X,P(X))
\]
with polynomial coefficients and \(R\ne0\). Choose rational
\(a,b\) keeping one nonzero coefficient of \(R\) in \(x\)
nonzero. Fix the series to agree with the resulting \(P\)
modulo \(t^M\), where
\[
            M>\max\{N+1,\operatorname{ord}_{x=0}R(a,b,x)\}.
\]
For every series \(u\) with this jet, the two differences
\(u(t)-P(t)\) and \(u(h)-P(h)\) have valuation at least
\(M\). If the pair of points lay on \(Z\), evaluation of
the identity at \(x=t,\ X=h\) would give valuation at least
\(M\) on the right, since all the arguments are integral.
The left side has smaller valuation.

To do this recursively, enumerate \emph{all} finite lists
of rational polynomials in the four variables, starting
with \(J=0\) modulo \(t\). Whenever the specialized list
over \(\ReconQ(a,b,x)\) generates the unit ideal, carry out
the preceding step, using the first suitable pair in a fixed
enumeration of \(\ReconQ^2\). Otherwise extend the jet
by one zero coefficient. By the claim this latter case
never skips generators of a surface as above. Interleave
the nonzero \(A(t,U)\in\ReconQ[t,U]\). For each, take the
first rational \(c\) with \(A(t,J(t)+ct^N)\ne0\), possible
since the proposed arguments are pairwise distinct in
\(\ReconQ(t)\). Extend the jet past degree \(N\) and the
order of that nonzero polynomial. Its leading term survives
all later choices.

The resulting series is transcendental. The rational
Zariski closure of \((t,u(t),h,u(h))\) under the hypotheses
of the lemma is an irreducible surface dominant on both
factors. Its ideal has finite generators. The only possibility
left is the diagonal.
\end{proof}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-arc}\ignorespaces
With \(u\) as in Lemma~\ref{lem:iiib-arc}, the countable
field \(K=\ReconQ(t,u(t))^h\) satisfies
\[
        C_{\operatorname{Aut}(\overline K)}(G_E)=1
        \qquad\text{for every finite }E/K .
\]
It has transcendence degree two and transcendence defect one.
\end{proposition}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-arc:proof}\ignorespaces
We use \cite[B.47, pp.~82--83]{IIIBAOne} and
\cite[B.47, pp.~146--147]{IIIBAOneCont}.
The field is algebraic over a countable field, and its
valuation invariants were computed in
Section~\ref{sec:iiib-arc-constants}. Let \(\sigma\) be
an automorphism in the displayed centralizer. It preserves
\(E\) setwise, since \(E=\overline K^{G_E}\). The field
\(E\) is henselian with discrete value group and cannot
be separably closed, since a uniformizer has no square
root in \(E\). Khassa and Khanduja
\cite[Lemma~2.1, p.~159]{IIIBKhassa} apply F.~K.~Schmidt's
theorem to the given and transported henselian valuations.
Their lemma gives continuity of both \(\sigma|_E\) and
its inverse. Thus the elements whose powers tend to zero
are preserved. This identifies the maximal ideal and hence
the valuation ring. Preservation of the powers of that ideal
gives \(v(\sigma z)=v(z)\) on \(E\), and uniqueness of
prolongation gives the equality on \(\overline K\).

In the completion of \(\overline K\), which contains
\(\ReconQ((t))\), applying this isometry to the polynomial
truncations gives
\[
             \sigma(u(t))=u(\sigma t),\qquad v(\sigma t)=1.
\]
Only rational coefficients are needed here. Both images
are algebraic over \(\ReconQ(t,u(t))\), and they are
algebraically independent over \(\ReconQ\). Thus
Lemma~\ref{lem:iiib-arc} gives \(\sigma t=t\), so
\(\sigma(u(t))=u(t)\). Uniqueness of the valued embedding
of the henselization into \(\overline K\) gives
\(\sigma|_K=1\) \cite[Proposition~3.3.25, p.~125]{IIIBADH}.
We are now inside \(G_K\), where the calculation following
\eqref{eq:iiib-arc-group} applies to the open subgroup \(G_E\).
\end{proof}

This proves the full centralizer condition for the series
chosen in the lemma. For \(u_*\) the calculation in
\eqref{eq:iiib-arc-group} concerns the centralizer inside
\(G_{K_*}\). The question of a compatible action on the
covering categories of punctured lines is a further one
for both fields.

\subsection{Scaling on one residue class}
\label{sec:iiib-supported}

The question about the affine line now takes a different form.
Can we permute its points in a way that is compatible with
all the covers used in Section~\ref{sec:iiib-generic-curve}?
Over a henselian discrete valuation ring of residue characteristic
zero, one can use the special fibres of marked projective lines
to do this. One must retain the map to the logarithmic point
of the base. It accounts for ramification in the constants.

\begin{theorem}
\leavevmode\clubpenalty=10000\relax\label{thm:iiib-supported}\ignorespaces
Let \(R\) be a henselian discrete valuation ring with residue
field of characteristic zero, \(K\) its fraction field, \(t\)
a uniformizer and \(\lambda=1+t\). For the extended valuation
on \(\overline K\), the map
\begin{equation}\label{eq:iiib-supported}
 F(a)=
 \begin{cases}
          \lambda a & a\ne0,\ v(a)>0,\\
          a & a\ne0,\ v(a)\le0
 \end{cases}
 \qquad F(0)=0,\quad F(\infty)=\infty
\end{equation}
is the point function of a pinned autoequivalence of the
small \'etale topos of \(\mathbb P^1_K\) over \(BG_K\).
Its restriction to the affine line cannot come from a scheme
morphism, even in the localization at universal homeomorphisms.
In particular \(\ReconR(K)\) fails.
\end{theorem}

We give the argument of
\cite[B.48--B.49, pp.~83--86]{IIIBAOne} and
\cite[B.48--B.49, pp.~147--151]{IIIBAOneCont}.
We describe the contractions on the models and the effect at
a puncture in some detail. For the use of the same node chart
in the study of inertia, see
Proposition~\ref{prop:m149-node-inertia}.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:iiib-supported:proof}\ignorespaces
Henselianity makes \(F\) Galois equivariant. It is bijective,
with inverse given by \(\lambda^{-1}\) on the same ball, and
\(K(F(a))=K(a)\) inside \(\overline K\). For distinct finite
points one has
\begin{equation}\label{eq:iiib-scaled-difference}
           \frac{F(a)-F(b)}{a-b}\in1+\mathfrak m_{\overline K}.
\end{equation}
Indeed, on each piece the ratio is \(\lambda\) or \(1\).
Across the two pieces, say \(v(a)>0\ge v(b)\), the change
\(ta\) has valuation greater than \(v(a-b)=v(b)\). The
coordinate \(1/x\) at infinity is unchanged on that branch.

\emph{The models and their transition maps.}
Let \(S\subset\mathbb P^1(\overline K)\) be finite,
\(G_K\)-stable and contain \(0,1,\infty\). Take a finite
Galois extension \(L/K\) splitting the marks, with valuation
ring \(R_L\) and uniformizer \(\pi\).
Here is a description of the stable model \(\mathscr X_S\)
over \(R_L\) that also keeps track of all subsets of marks
containing \(0,1,\infty\). Begin with \(\mathbb P^1_{R_L}\).
Work in \(x\) on the integral marks and \(1/x\) for the
marks reducing to infinity. In either coordinate, temporarily
called \(y\), group the sections with the same reduction.
For a group of at least two distinct marks take a member \(b\)
and a difference \(d\) of two members of least valuation.
Blow up the ideal \((y-b,d)\). The charts are
\[
                y-b=d z,\qquad (y-b)w=d .
\]
They follow by taking the ratios of the two generators
\cite[Tag~01OF, Lemma~31.33.2]{fer-Stacks}.
All members have integral \(z\) and at least two acquire
distinct reductions. The parent attaches at \(z=\infty\).
Repeat in \(z\) at each repeated reduction. The groups
strictly decrease in size. Each new component has its parent
and at least two other special points, and the original
component has the directions of \(0,1,\infty\).
The charts give a proper flat curve with nodal special fibre
and disjoint smooth markings. Flatness follows also from
torsion-freeness over the valuation ring.

More explicitly this model is the closure of the graph of
all the coordinates
\[
                 \frac{y-b}{b'-b}
\]
in a product of projective lines over the initial model,
where \(b,b'\) run through pairs of distinct marks in the
same reduction class. In this formula \(y\) is the original
coordinate on the branch. Indeed, the first blowup is the graph
closure for a pair at the least depth, up to translating
and scaling the new coordinate by a unit. In its affine
chart the coordinates for deeper pairs are the same ratios
formed in \(z\). They are regular as projective coordinates
off the corresponding repeated reductions, taking the value
infinity on the parent away from the node. Near the node this
follows by writing the reciprocal as a multiple of \(w\)
divided by a unit. Induction gives the graph description.
It proves compatibility with a change of centres, and forgetting
marks is projection onto the remaining factors. Under finite
extension of valuation rings the same charts still describe
the graph, since the order of the depths and the equalities
of reductions persist.

Use the divisorial log structure defined by the vertical
fibre and the marks. A local chart away from nodes has the
vertical generator \(\pi\) and, at a mark, its local equation.
At a node, after absorbing a unit, we have \(uv=\pi^m\).
The chart has the relation \(U+V=mB\), with \(B\) from
the base. In the lattice with basis \(U,B\) it consists of
the integral \((i,j)\) with \(j\ge0\), \(j+mi\ge0\), hence
is saturated. At the node the ideal of nonunits is generated
by \(u,v,\pi\), with regular quotient the residue field and
rank two in the chart. The dimensions add up to two, as
required for log regularity. At smooth points this is the
normal crossings calculation. Compare the charts in
\cite[Definition~2.1, p.~1449]{IIIBLepage}.
The projections forgetting marks are log morphisms since a
function invertible off the target boundary pulls back to one
invertible off the source boundary.

\emph{The special fibre over the fixed log point.}
The isomorphism from the logarithmic special fibre for \(S\)
to that for \(F(S)\) can be constructed on two opens. On
the original component remove all reductions of the marks
except zero, and take the inverse image of this open by the
contraction to the original line. Here use the isomorphism
induced by \(x\mapsto\lambda x\). On the inverse image of
the complement of zero use the identity. To see the first
lift, all centres over zero and their differences scale
together, so the normalized coordinates there agree exactly.
The centres in the other residue classes are unchanged.

Each of these maps is induced locally near the indicated
special fibre by a map of the total marked models. For instance
for the first map compare first with the model in which
\emph{all} marks are multiplied by \(\lambda\). This is
globally isomorphic by scaling. Near the fibre over zero it
agrees with the required model, since all other modifications
are away from zero and the other horizontal sections can be
removed there. This also explains why the second map uses
the identity. On the overlap there are no marks or nodes.
The two maps reduce to the identity and the log structure is
pulled back from the base. Hence the two log maps agree.

For fixed labels the underlying comparison is unique. The
labels determine the branches of the tree and each component
has at least three distinguished points. At a node any
difference of log lifts with the same characteristic maps
would multiply the generators by units \(c_1,c_2\) satisfying
\[
        c_1c_2=1,\qquad c_1u=u,\qquad c_2v=v .
\]
Thus \(c_1-1\) belongs to \((u)\cap(v)=0\) in the reduced
nodal ring. At a mark the horizontal parameter on the special
fibre is a non-zero-divisor, and the vertical generator comes
from the base. This proves uniqueness of the log lift as well.

Commutation with contractions requires a further check.
Over zero, use the same multiplication on both total models
before projecting the graphs. Away from zero, use the identity
on both. This verifies the unit part even for a horizontal
generator that vanishes on an entire contracted component.
For example \(x=\pi^n z\) on a tail over zero retains the
factor \(z\) in the log pullback, and replacing \(x\) by
\(\lambda x\) only introduces the unit \(\lambda\) of residue
one. Equality just on the underlying contracted curves would
have lost this test. The same maps commute with finite base
extension and with Galois descent, since the two regions are
invariant and \(\lambda\) belongs to \(K\).

\emph{Which covers are compared.}
Write \(U_S=\mathbb P^1_L\setminus S\), and give the closed
fibre \(\mathscr X_{S,s}\) the pulled-back log structure.
The two restrictions
\begin{equation}\label{eq:iiib-log-arithmetic}
 \operatorname{FEt}(U_S)
 \ \longleftarrow\ \operatorname{KCov}(\mathscr X_S)
 \ \longrightarrow\ \operatorname{KCov}(\mathscr X_{S,s})
\end{equation}
are equivalences. Here \(\operatorname{KCov}\) denotes finite
Kummer \'etale covers, equivalently finite locally constant
sheaves for that topology
\cite[Definition~1.2, p.~1436]{IIIBLepage}.
For the first arrow use log purity of Fujiwara and Kato as
in \cite[Theorem~7.6, pp.~305--306]{IIIBIllusieLog} and
\cite[Theorem~1.6, p.~1437]{IIIBLepage}. The total model is
fine, saturated and log regular, its trivial-log open is
\(U_S\), and every prime is invertible. For the second arrow
apply \cite[Theorem~1.8, pp.~1438--1439]{IIIBLepage}.
The model is connected and proper over a noetherian henselian
local base. In Lepage's proof the comparison over the strict
henselization is descended by the finite Galois covers of the
base, retaining the residue action. His Corollary~1.9 assumes
completeness, which these two separate theorems do not require.

Apply the same two equivalences to \(\operatorname{Spec}R_L\)
with its vertical log structure. Its logarithmic closed point
therefore accounts for \(\operatorname{FEt}(L)\).
Consequently pullback by the special-fibre isomorphisms gives
equivalences
\[
           \operatorname{FEt}(U_{F(S)})
                  \longrightarrow\operatorname{FEt}(U_S)
\]
over \(\operatorname{FEt}(L)\). In passing backwards through
either restriction in \eqref{eq:iiib-log-arithmetic}, keep
the identification with the given restriction. Two lifts
are then uniquely isomorphic respecting that identification.
For each contraction and each change of constants the two
ways of pulling back thus agree up to the specified isomorphism,
and all composition laws follow by faithfulness after
restriction. This includes the semilinear Galois diagrams.
Descent over \(L/K\) gives the equivalences over \(K\),
independently of \(L\) by comparison in a common extension.
Indeed finite \'etale algebras descend by faithfully flat
descent of affine schemes and descent of finite locally free
modules, with \'etaleness checked after the extension
\cite[Tags~0CDQ and 0245]{fer-Stacks}.

\emph{The arithmetic fibre at a mark.}
Here we need to recognize the sheets which can be put back
at a missing point. We verify compatibility with the punctured
local disk. For \(a\in S\) use the parameter \(s_a=x-a\)
or \(1/x\) at infinity. Near the marked section the final
chart has a coordinate \(z\) vanishing on it with
\(s_a=d_a z\) for some \(d_a\in L^\times\). For a finite
mark reducing to infinity one can take a unit multiple of
the coordinate obtained from \(1/x\), since
\[
           x-a=-ax(1/x-1/a)
\]
and \(x/a\) is a unit near this section. Indeed, writing
\(1/x-1/a=d z_0\) on the final chart, one has
\(v(d)\ge v(1/a)\) because the section has separated
from infinity. Hence \(x/a=(1+ad z_0)^{-1}\), and one
can take \(z=z_0/(1+ad z_0)\), \(d_a=-a^2d\).

Pull the log cover back to \(\operatorname{Spec}R_L[[z]]\)
with boundary \(\pi z=0\). Its restriction to the closed log
point determines it by the same Theorem~1.8, now applied
over this local ring itself. The ring is noetherian and
henselian. A simple residue root first lifts modulo \(z\)
by henselianity of \(R_L\), then lifts by successive
approximation in \(z\). The special-fibre map here came from
the actual local isomorphism on the total models. Full
faithfulness therefore identifies the transported cover on
this ring with pullback by that isomorphism. Restrict on the
trivial-log locus to \(L((s_a))\), by \(z\mapsto s_a/d_a\).
The comparison is precisely
\[
       s_{F(a)}\longmapsto c_a s_a,\qquad
       c_a=\lambda\ \text{over zero},\quad c_a=1\ \text{elsewhere}.
\]
It is compatible with the stabilizer of \(a\) in
\(\operatorname{Gal}(L/K)\). The parameter \(s_a\) is
defined over \(K(a)\), even if \(d_a\) is not. Thus finite
Galois descent compares the covers over \(K(a)((s_a))\)
itself, with identity on the coefficient field \(K(a)\).

The Laurent series field here is the completion at the closed point.
In fact after embedding the residue field by henselian lifting
of a primitive element, the indicated parameter generates
the maximal ideal, since the minimal polynomial of the mark
is separable. The decomposition group acts on this local
cover, inertia is the kernel of its action on the separable
residue field, and the quotient is the actual \(G_{K(a)}\).
One can see the same groups before completion by the
henselization description in \cite[Tag~0BSW]{fer-Stacks}.
For a finite separable generic algebra the unramified
sheets are precisely the factors of ramification index one
on the completed trait, with all their residue embeddings.
Indeed the completed finite normalization is the product
of the completed discrete valuation rings over the point,
with the same indices and residue fields, and these complete
rings are integrally closed. Equivalently, on geometric
sheets take inertia invariants. In characteristic zero all
ramification here is tame. Roots of the parameter kill it
by the absolute Abhyankar lemma
\cite[Exp.~XIII, Proposition~5.2, pp.~315--316]{SGA1}.
The possible factor \(\lambda\) has compatible roots
congruent to \(1\) by henselianity of \(R\). In particular
the comparison preserves the inertia action and the
arithmetic action on the unramified sheets.

\emph{The topos and its points.}
By shrinking the generic open we may transport any finite
separable generic algebra and every map between such algebras.
Use the direction from \(F(S)\) to \(S\) for inverse image.
By the local comparison we can transport exactly the subsets
of unramified sheets in \eqref{eq:iiib-sheet} at the omitted
points. At all other points use the full fibre, or enlarge
\(S\) to check a particular fibre. Compatibility under
forgetting marks makes these prescriptions independent of
the enlargement. This is an equivalence of the generating
sites of Section~\ref{sec:iiib-generic-curve}, since it
transports maps of generic sets and inclusions of the
designated subsets, and the inverse scaling reverses it.
Joint surjectivity can be checked on the geometric generic
fibre and the geometric fibres at closed points, so covering
families are preserved in both directions. The functor
respects constant finite covers with their comparison over
\(K\), hence also arbitrary discrete \(G_K\)-sets by unions.
The fibre of the inverse image at \(a\) identifies naturally
with the target fibre at \(F(a)\) over the given geometric
base point. This gives the asserted point function, including
the chosen embeddings of residue fields.

Since \(\infty\) is fixed, we may restrict to the affine
line. A polynomial inducing \(F\) agrees with \(x\) on
\(\ReconQ^\times\), whereas \(F(t)=(1+t)t\ne t\). The
line is normal in characteristic zero and already absolutely
weakly normal \cite[Corollary~2.32, p.~16]{ReconCHW}.
This proves the assertion also in the localization.
\end{proof}

\begin{corollary}
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-arc-failure}\ignorespaces
The condition \eqref{eq:iiib-semilinear} for all finite
extensions is necessary and insufficient for reconstruction.
Reconstruction fails both over the field of
Proposition~\ref{prop:iiib-arc} and over \(K_*\).
\end{corollary}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-arc-failure:proof}\ignorespaces
Necessity was proved on p.~\pageref{par:iiib-semilinear}.
Both fields carry the valuation required by
Theorem~\ref{thm:iiib-supported}. The first one satisfies
the full centralizer condition. This proves both conclusions
of \cite[B.50--B.51, pp.~86--87]{IIIBAOne} and
\cite[B.50--B.51, pp.~151--152]{IIIBAOneCont}.
\end{proof}

For comparison the precise test of Carlson, Haine and Wolf
\cite[Theorem~4.18(5), p.~24]{ReconCHW} in characteristic
zero asks that every pinned relative map from the \'etale
topos of an affine, regular, connected finite type scheme
with a rational point to that of \(\mathbb G_m\) have point function
given by a regular unit. This is equivalent to reconstruction.
The equivalence of Theorem~\ref{thm:iiib-supported} fixes
\(0\) as well as \(\infty\). Already on \(\mathbb G_m\)
it violates this test, since a unit \(cx^n\) agreeing with
\(x\) on all nonzero rationals is \(x\).

Residue characteristic zero enters twice, in the comparison
for all finite covers and in the roots of the scaling factor.
For example over \(\Z_2\) the constant extension obtained by
adjoining \(\sqrt{2}\) ramifies with index two at the generic
point of the special fibre. The Eisenstein equation persists
over \(\Z_2[x]_{(2)}\). Thus the first arrow of
\eqref{eq:iiib-log-arithmetic} would already lose this cover
of the generic line with three punctures. See also Tome~IV,
the example of the vertical divisor in its discussion of
tame specialization.

\subsection{Rank one without discreteness}
\label{sec:iiib-log-limit}

The change of points in \eqref{eq:iiib-supported} only needs
a nonzero \(t\) of positive valuation. Discreteness entered
when comparing the arithmetic covers. For example, when the
positive values have no least member, a single vertical
generator cannot record all the differences used at successive
levels of the marked diagrams. The logarithmic geometry of
Achinger, H\"ubner, Lara and Stix \cite{IIIBAHLS} gives a
comparison with the whole value monoid. We follow
\cite[B.54--B.55, pp.~89--92]{IIIBAOne} and
\cite[B.54--B.55, pp.~153--157]{IIIBAOneCont}.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-log-limit}\ignorespaces
Let \(R\) be a henselian valuation ring of rank one with
fraction field \(K\) and residue field \(\kappa\) of
characteristic zero. For the stable model \(\mathscr X\)
of a finite set \(S\) of \(K\)-points on the projective
line containing \(0,1,\infty\), give the base the log
structure associated to \(M=R\setminus\{0\}\to R\).
On the curve use the vertical log structure and the marks.
The two arrows of \eqref{eq:iiib-log-arithmetic} are
equivalences over \(\operatorname{FEt}(K)\) in the category
of saturated log schemes. They commute with extensions of
the valued field of finite degree and with forgetting marks
while retaining \(0,1,\infty\).
\end{proposition}

Here a finite Kummer \'etale cover has \emph{integral}
underlying morphism. Finiteness of the underlying morphism
is stronger in this generality. For the definition, the
local description and the equivalence with finite locally
constant sheaves see \cite[Definition~4.2.1, Remark~4.2.2,
Lemma~4.2.7 and Proposition~4.3.6, pp.~53, 56 and~59]{IIIBAHLS}.
For fine saturated charts one recovers the finite covers of
\eqref{eq:iiib-log-arithmetic}. Indeed the local Kummer
charts over a fine saturated monoid are finite there. Over
a trivial log structure this local description gives ordinary
finite \'etale covers.

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-log-limit:proof}\ignorespaces
\emph{The charts.}
For stable pointed curves compare Hassett's
Theorem~2.1 with all weights one
\cite[pp.~3--4, 17--20]{IIIBHassett}.
In genus zero with at least three marks a labelled stable
curve has trivial automorphisms, as seen from its tree.
Here we can construct the model directly over \(R\).
The graph construction of Theorem~\ref{thm:iiib-supported}
used only the finitely many branching radii. Each successive
coordinate is obtained by dividing by a difference of least
valuation in a finite set. Such a difference divides all
the others in the valuation ring. The same two charts thus
give the stable model, with the same projections. At a node
the local equation is \(xy=a\), \(0\ne a\in\mathfrak m_R\).
For instance the algebra \(R[x,y]/(xy-a)\) is free over
\(R\) on \(1\) and the strictly positive powers of \(x\)
and of \(y\), as one sees by embedding it in \(K[x,x^{-1}]\).
This verifies flatness on the node chart also for this base.

Use the monoid \(M\) away from special points, \(M\oplus
\mathbb N\) at a mark, and at a node use the additive chart
\[
             M[e_1,e_2]/(e_1+e_2=a).
\]
Here \(a\) denotes the element represented by the smoothing
parameter. For any saturated base monoid the node chart is
saturated, and the map to it is smooth, saturated and vertical
\cite[Example~2.4.5, p.~15]{IIIBAHLS}. It is the base change
of the addition relation over the free monoid on one element.
The smooth and node charts before adjoining the horizontal
parameters give the log structure of the generic fibre by
\cite[Proposition~5.3.1, pp.~65--67]{IIIBAHLS}.
That result concerns a smooth vertical log morphism.
We apply it before adding the marks, each of which contributes
its own free factor at a smooth point. In all three charts
saturated base change gives the ordinary underlying base change.

\emph{Approximation.}
Fix \(0\ne\pi\in\mathfrak m_R\). Rank one gives
\(R[1/\pi]=K\), since the multiples of \(v(\pi)\) are
cofinal in the positive values. We use the variant of
Zavyalov's approximation in
\cite[Lemma~5.3.2 and the following paragraph, pp.~65--66]{IIIBAHLS}.
In residue characteristic zero its proof uses resolution
over \(\ReconQ\). It writes \(R\) as a filtered union of
excellent regular henselian local subrings \(\Lambda_i\)
containing \(\pi\), with local inclusions into \(R\) and
\(V(\pi)_{\mathrm{red}}\) a strict normal crossings divisor.
Every positive integer is a unit already in \(\Lambda_i\)
by locality. Put
\[
       M_i=\Lambda_i\cap\Lambda_i[1/\pi]^\times .
\]
Then \((M\to R)\) is the colimit of the saturated prelog
rings \((M_i\to\Lambda_i)\). Indeed for any nonzero
\(b\in R\) we can include both \(b\) and \(\pi^N/b\) at
one stage for large enough \(N\). The log structures of
these stages are fine and saturated even though the monoids
\(M_i\) include all the units.

Choose a stage containing the finitely many coordinates,
ratios and inverses of units used in separating the sections.
For each nonzero scale or node parameter \(b\) include
\(\pi^N/b\) as well. Then \(b\) is a unit times a monomial
in the parameters of the base divisor, since it divides
\(\pi^N\) in the regular local ring. In particular every
centre, transition and marking of the finite construction
is defined from this stage on. A group with a common reduction
still has that reduction in the residue field of the stage,
since the residue maps are injective. Different normalized
reductions remain different. At each blowup the same two
charts and their overlap give the model over the stage,
proper as an iterated blowup. The displayed basis at a node
works over these domains too. The generic line is dense
and the model is connected.

Denote these models by \(\mathscr X_i\), with the charts
above formed using \(M_i\). They are log regular. For example
at a node with \(r\) base divisor parameters, the characteristic
group has rank \(r+1\), and the quotient by the log ideal
is the base stratum, since both \(x\) and \(y\) vanish there.
Its regular local dimension plus \(r+1\) gives the dimension
of the total space. The analogous count at a marking adds
one free parameter. Equivalently, apply log smoothness over
the log regular base as in \cite[p.~66]{IIIBAHLS}.
Their trivial-log opens \(U_i\) are the complements of the
marks over \(\Lambda_i[1/\pi]\), with limit
\(\mathbb P^1_K\setminus S\).

\emph{The two limits.}
The continuity theorem
\cite[Definition~3.4.4 and Proposition~4.2.6, pp.~40 and~55]{IIIBAHLS}
identifies finite Kummer \'etale covers of the limit with
the filtered colimit of the covering categories under saturated
pullback. It requires quasi-compact and quasi-separated schemes
with an affine charted system. Thus the covers by strict
\'etale charts must themselves come from compatible direct
systems of saturated prelog rings. Here choose affine charts
from the finite construction above and their pullbacks.
The base monoids form the system \(M_i\), with the indicated
free factor or single node relation when present. The same
holds on the closed fibres. Indeed the residue fields
\(\kappa_i\) have filtered union \(\kappa\), and for the
pulled-back log structures one reduces the chart rings modulo
the maximal ideals of the bases, keeping the chart monoids.
This gives the required diagrams on the proper models and
separately on their closed fibres. The opens admit the
same argument with trivial log structures.

Now use \cite[Theorems~1.6 and~1.8]{IIIBLepage} at every
stage, with all primes invertible. Passing to the colimit
gives both asserted arrows. Applying this also to the bases
gives the comparison over \(\operatorname{FEt}(K)\).
In agreement with this, \cite[Proposition~4.4.3 and
Corollary~4.4.9, pp.~60--64]{IIIBAHLS} identify the log
fundamental group of the valuation ring with the maximal
tame quotient and give the Kummer \'etale base change for
finite tame extensions. Here the residue characteristic
exponent is one, so every finite extension is tame.

To check functoriality, the projections on the model graphs
are log morphisms. Locally the change of coordinates between
two levels is
\[
          \frac{x-a}{d}=\frac{b-a}{d}+\frac{e}{d}w,
                  \qquad w=\frac{x-b}{e}.
\]
For a mark retained on a tail one can centre both coordinates
on the mark itself, so the horizontal parameter pulls back
to a vertical scale times the new parameter. Elsewhere
a generator invertible on the generic fibre belongs to
the vertical log structure by Proposition~5.3.1 above.
This applies also to the two node generators. Thus the
restriction squares commute for projections and for valued
base extensions. Full faithfulness gives compatibility
of the inverse equivalences with composition.
\end{proof}

\begin{theorem}
\leavevmode\clubpenalty=10000\relax\label{thm:iiib-rank-one-scale}\ignorespaces
The conclusion of Theorem~\ref{thm:iiib-supported} holds
for a henselian rank-one valuation of residue characteristic
zero and any nonzero \(t\) of positive valuation. In particular
\(\ReconR(K)\) fails if \(K/\ReconQ\) has finite transcendence
degree and admits a nontrivial henselian valuation of residue
characteristic zero, of any rank.
\end{theorem}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:iiib-rank-one-scale:proof}\ignorespaces
For rank one the two maps over the branch of zero and its
complement in the proof of Theorem~\ref{thm:iiib-supported}
are unchanged. In the first region the isomorphism on the
total models still comes from scaling, and on the overlap
the two log maps agree on the closed fibre over its whole
valuative log point. The same local comparison with projection
to fewer marks therefore holds. Apply
Proposition~\ref{prop:iiib-log-limit} over every finite
splitting field \(L\) and descend as before.

We detail the local argument at a mark, since a power series
ring over \(R_L\) need no longer be noetherian. In the smooth
chart with coordinate \(z\) vanishing on the section use
\[
       H=\bigl(R_L[z]_{(\mathfrak m_L,z)}\bigr)^h,
       \qquad
       H_i=\bigl(\Lambda_i[z]_{(\mathfrak m_i,z)}\bigr)^h,
\]
where the stages now approximate \(R_L\) and
\(\mathfrak m_i\) is the maximal ideal of \(\Lambda_i\).
The local filtered colimit of the \(H_i\) is \(H\).
Indeed the localized polynomial rings have the asserted
colimit and the local colimit of henselian rings is henselian
by the simple-root criterion. The universal property gives
the identification \cite[Tags~0BSK and 08HR]{fer-Stacks}.
Each \(H_i\) is noetherian \cite[Tag~06LJ]{fer-Stacks}.
Give the rings the mark charts \(M_i\oplus\mathbb N\)
and \(M\oplus\mathbb N\), respectively for the stages and
the limit over \(R_L\).

For each \(H_i\) use \cite[Theorem~1.8]{IIIBLepage} over
itself. The same continuity argument for these affine
charts and their closed log points proves that restriction
from \(H\) to its closed log point is an equivalence on
finite Kummer \'etale covers. Thus the local comparison
is again induced by the actual local isomorphism on the
marked models. The ring \(R_L[[z]]\) is henselian by
successive simple-root lifting, so the map to it factors
through \(H\). Passing to \(L((s_a))\) as before gives
\(s_{F(a)}\mapsto c_a s_a\) over the unchanged coefficient
field. This argument uses no assertion that power series
commute with filtered colimits. Full faithfulness makes
the local comparison compatible with descent, so we obtain
the same arithmetic unramified sheets over \(K(a)\).
The construction from \eqref{eq:iiib-sheet} and the polynomial
contradiction of Theorem~\ref{thm:iiib-supported} now apply.

Finally, let the transcendence degree be finite. Elements
with rationally independent values are algebraically
independent over \(\ReconQ\), since distinct monomials have
distinct valuations. Thus the value group has finite rational
rank. A strictly increasing chain of convex subgroups has
length at most this rank, by taking one element in each
successive difference and using torsion-freeness of the
ordered quotients. A maximal proper convex subgroup therefore
exists. The corresponding coarsening has rank one and is
still henselian \cite[Lemma~3.4.2, p.~135]{IIIBADH}.
All nonzero rational numbers remain units. The first part
of the proof applies to this valuation on the same field.
\end{proof}

Compare the calculation on p.~\pageref{par:iiib-mixed-scale}.
Over the field \(B_p\) the analogous scaling by \(1+p\)
already fails a two-puncture Kummer test. The rank of the
valuation alone does not determine the answer.

\subsection{Which henselian fields remain?}
\label{sec:iiib-henselian-scope}

Return to the question of fullness on scan~52 of cote~149.
Take the base to be a field \(K\) of finite transcendence
degree over \(\ReconQ\) with a nontrivial henselian valuation.
We ask for \(\ReconR(K)\), retaining the comparison over the
base and allowing universal homeomorphisms to be inverted.
Theorem~\ref{thm:iiib-rank-one-scale} gives a negative answer
as soon as \emph{one} such valuation has residue characteristic
zero. This also applies if we started with a valuation of
mixed characteristic and found such a nontrivial coarsening.

In mixed characteristic, consider first the two fields singled
out in \cite[B.52, pp.~87--88]{IIIBAOne}. Over the strict
local field \(K_p=\operatorname{Frac}(\Z_{(p)}^{\mathrm{sh}})\)
with \(I=G_{K_p}\), they are
\[
  B_p=\overline\ReconQ^{\,I''}
  \qquad\text{and}\qquad
  K_{p,\mathrm{nil}}=
    \bigcup_{c\ge1}\overline\ReconQ^{\,\gamma_{c+1}(I)} .
\]
Rigidity on selected covers of the line in the first case
and a computation of the Kummer kernel in the second leave
open how to handle an arbitrary smooth affine source.
Theorems~\ref{thm:iiib-cycle} and~\ref{thm:iiib-nil-union}
supply that step for both fields and every finite extension,
as in \cite[B.52, pp.~315--317]{IIIBAOneCont}. Both conclusions
include \(2\) and \(3\). The exceptions in
Proposition~\ref{prop:iiib-nil-kummer} concern the kernel.
Thus a nontorsion element in the kernel is compatible with
reconstruction. On replacing the lower central series
by the derived series the union becomes \(\overline\ReconQ\)
and the answer changes.

Over the henselization of a finitely generated field \(D\)
with a discrete valuation of mixed characteristic,
Theorem~\ref{thm:iiib-dv-fields} gives the same distinction
when the residue field is finitely generated over \(\ReconFp\).
At each finite derived stage and at the lower central union
one can also descend through algebraic extensions.
For arbitrary residue field the calculation on a ball in
Section~\ref{sec:iiib-dv-ball} still leaves the global norm
identity to prove.

Suppose now that \(K\) is henselian for the valuation induced
by an embedding in \(\overline{\Q}_p\). Choose \(D\) as in
Section~\ref{sec:iiib-dv-core}, with completion \(M\) finite
over \(\Q_p\), and put \(G=G_M\) and \(H=G_K\subset G\).
Here a nontrivial normal core in some open subgroup suffices
by Corollary~\ref{cor:iiib-dv-core}. The two conventions for
testing triviality of the core agree.
\begin{equation}\label{eq:iiib-two-cores}
\begin{aligned}
 &\operatorname{Core}_U(H\cap U)=1
                    &&\text{for all open }U\subset G\\
 \iff\quad
 &\operatorname{Core}_W(H)=1
                    &&\text{for all open }W\supset H
                         \text{ in }G .
\end{aligned}
\end{equation}
Only the reverse implication needs proof. If \(1\ne N\subset H\)
is closed and normal in \(U\), let \(V\) be the intersection
of all \(G\)-conjugates of \(U\), open and normal in \(G\).
Each \(hNh^{-1}\), \(h\in H\), lies in \(H\) and is normalized
by \(V\subset hUh^{-1}\). The closed subgroup generated by
these conjugates contains \(N\), lies in \(H\) and is normal
in the open subgroup \(HV\). Thus the second condition fails.
Conjugating \(N\) only by \(H\) is what keeps this subgroup
inside \(H\).

The central obstruction of
Proposition~\ref{prop-recon-central-obstruction} excludes all
nonslim \(H\), including the procyclic examples on
p.~\pageref{par:iiib-dv-negative}. Among slim groups satisfying
\eqref{eq:iiib-two-cores}, Theorem~\ref{thm-recon-wildreconstruction}
gives reconstruction for the fixed field of almost every pair drawn
from \(P\cap\ker\chi_p\), where \(P\) is wild inertia over
\(\Q_p\). Even after imposing the vanishing of the restrictions
of all classes in a fixed local Kummer subspace, one has
Theorem~\ref{thm-recon-generalsubspace}, with Haar measure
on the resulting subgroup squared. Such conclusions allow
exceptional pairs. Question~\ref{q-recon-wild} asks for the
unit on each smooth connected affine source with a rational
point for a \emph{specified} rank-two group, over each finite
extension as well. This case already lies beyond the general
normal-core argument. The classification also includes fields
without such a local embedding and valuations without a
discrete base of the kind used above. It remains open.

\section{Keeping the system of fields of definition}
\label{sec:iiib-profields}

For \(\mathbb C\) the \'etale topos of the base is just the
category of sets. The failure of fullness in this case
suggests going back to an earlier question in cote~149.
What do we retain if we keep the topoi of all the finitely
generated subfields, with the transition maps? We begin with
the fields. The question for schemes combines this proposal
with the one on scan~52.

\subsection{The three limits in formula (4)}
\label{sec:iiib-field-limits}

On scans~6--8 Grothendieck passes from a field \(K\) to the
system of its subfields \(K_i\) finitely generated over the
prime field \cite{GrothCote149}. He considers the Galois
groupoids \(\Pi_{K_i}\), the topoi \(B_{K_i}\) and, on choosing
a separable closure \(\bar K\), the groups \(E_{\bar K_i/K_i}\).
Here \(\bar K_i\) consists of the elements of \(\bar K\)
separable algebraic over \(K_i\). We write \(G_{K_i}\) for
the last group. In the last denominator of (4) on scan~7 a
dot follows the \(K\), but the stroke of a possible \(i\)
is uncertain \cite[scan~7, display~(4)]{IIIBRead7}.
We use the \(K_i\) of the preceding sentence. In general
\(K\) need not even be contained in \(\bar K_i\).

In cote~140-2, scan~16, the heading on projective systems
is followed immediately by the question on induced topoi
\cite{IIIBGroth140B}. For a related distinction between a
system and its limit see the affine morphisms of group
schemes in \cite[scans~23--24]{GrothCote140-4}. Here the
three limits have different meanings
\cite[A007.1--A008.1]{IIIBNotesEarly149}.

\paragraph{The group.}
One has \(\bar K=\bigcup_i\bar K_i\). Indeed a separable
polynomial over \(K\) descends with its coefficients and
nonzero discriminant. Compatible automorphisms of the
\(\bar K_i\) give an automorphism of the union fixing each
\(K_i\), and restriction is inverse to this construction.
The resulting continuous bijection
\[
                        G_K\longrightarrow\varprojlim_i G_{K_i}
\]
is an isomorphism of profinite groups by compactness.
Compare \cite[Tag~0BTU, Lemma~58.14.1]{fer-Stacks}.

\paragraph{The groupoid.}
Use the groupoid of geometric fibre functors and their
isomorphisms, with the action convention of Book~III,
Tome~A, Chapter~16 \cite{IIIBMarkingA}. A chosen separable
closure supplies an object. Its automorphisms act on the
embeddings of finite separable extensions by postcomposition
\cite[Tag~04JI, Lemma~58.2.2]{fer-Stacks}. In the categorical
limit, objects come with compatible comparison isomorphisms.
Any such family is isomorphic to the one given by the
\(\bar K_i\). Indeed at each index the isomorphisms to that
object form a nonempty profinite torsor. In their product
the compatibility conditions are closed, since restriction
is continuous. Finitely many conditions are satisfied by
choosing one isomorphism at a common higher index and
restricting it, using the given comparisons. Compactness
gives the family. The automorphism group of the chosen
object is the limit just computed, which proves the groupoid
equivalence.

\paragraph{The topos.}
Here \(B_K\) is the topos of continuous actions of \(G_K\)
on discrete sets \cite[IV, 2.7.2]{IIIBSGALimits}.
Use the site of finite \'etale schemes. Its objects, arrows
and finite diagrams descend to some \(K_i\), as do jointly
surjective finite families. One may use finite presentations
of the algebras and descend the identities in the diagrams
at a common stage. The \'etale and covering conditions
descend by faithful flatness. This is the site comparison of
\cite[VII, 5.2--5.6]{IIIBSGALimits}. Inverse images of a
compatible cone of geometric morphisms give a single functor
on this site, by the comparison isomorphisms of the cone.
It preserves finite limits and takes covers to jointly
epimorphic families, as both tests are made at finite stages.
It thus gives an inverse image on sheaves. The same description
on transformations gives the universal property of the
limit of topoi \cite[VI, 8.1.1 and Theorem~8.2.3]{IIIBSGALimits}.

\paragraph{Faithfulness on the systems.}
Let \(L=\bigcup_j L_j\) be another field written in this way.
The assertion on ind-objects on scan~7 is accounted for by
\begin{equation}\label{eq:iiib-field-ind}
  \operatorname{Emb}(K,L)
     =\varprojlim_i\varinjlim_j\operatorname{Emb}(K_i,L_j).
\end{equation}
For each \(i\) the images of finitely many field generators
lie in one \(L_j\). All relations hold there and nonzero
denominators remain nonzero. Agreement is tested on the same
generators. Taking the limit now says exactly that the maps
define a map on the union. Conversely every filtered system
of fields with embeddings identifies with its images in its
colimit. These images are cofinal among finitely generated
subfields if the stages are finitely generated. This proves
the asserted equivalence with the ind-category, using
\cite[I, (8.2.5.1)]{IIIBSGALimits}.

Consequently a faithful contravariant functor on the
finitely generated fields extends to a faithful functor to the
corresponding pro-category. Indeed at each \(i\), equality
in the colimit means equality at some common \(j\), where
faithfulness applies. The same formula transports full
faithfulness when it holds at the stages. For groupoids
taken up to isomorphism of functors this uses the ordinary
pro-category of that category. It neither supplies the
initial faithfulness theorem nor characterizes its essential
image. For purely inseparable extensions the qualification
in the margin of scan~6 is necessary, since a universal
homeomorphism induces an equivalence on small \'etale topoi
\cite[Tag~04DY]{fer-Stacks}.

\subsection{The system for the complex numbers}
\label{sec:iiib-complex-system}

In response to the request on scan~8 for an algebraic
description, take a set \(B\) of cardinality \(2^{\aleph_0}\)
and an algebraic closure \(\Omega\) of \(\ReconQ(B)\), with
\(B\) a set of indeterminates. This is the construction of
\cite[F.15, pp.~132--133]{IIIBQuartic}. A transcendence
basis of \(\mathbb C\) has this cardinality, since adjoining
a set to a countable field and taking the algebraic closure
gives cardinality the maximum of \(\aleph_0\) and that of the
set. Hence \(\Omega\simeq\mathbb C\), with no preferred
isomorphism. Use as indices all finite Galois extensions
\(F\) of the fields \(\ReconQ(B_0)\) inside \(\Omega\),
for finite \(B_0\subset B\). Each finite tuple in \(\Omega\)
is algebraic over one such rational function field, and a
finite normal closure contains the tuple. This proves
cofinality and directedness. At \(F\) take
\[
        G_F=\varprojlim_{N/F}\ReconGal(N/F),
\]
where \(N\) runs through the finite Galois extensions in
\(\Omega\). For \(F\subset F'\) restrict from \(\bar F'\)
to \(\bar F\). The image in \(G_F\) fixes precisely
\(F'\cap\bar F\) and is closed by compactness. This
intersection is finite over \(F\). Indeed its finite
subextensions have degrees bounded by the degree of \(F'\)
over a purely transcendental extension of \(F\) on a
transcendence basis, since a basis of a finite extension
stays independent on adjoining indeterminates
\cite[Tag~030D, Lemmas~9.26.10--11]{fer-Stacks}.
Thus the image is open.

Although the inverse limit is trivial, this is a nontrivial
pro-object in profinite groups. Its identity would equal
the trivial homomorphism only if each stage received a
trivial transition from some later stage, by the dual of
\eqref{eq:iiib-field-ind}. At the stage \(\ReconQ\) every
such image is open in \(G_{\ReconQ}\) and hence nontrivial,
since cyclotomic extensions have unbounded degree.
In contrast, each particular finite quotient at any stage
can be killed by enlarging the field to contain its splitting
field. That enlargement depends on the quotient.

The example of \cite[A006.2]{IIIBNotesEarly149} tests how
much the system remembers. Retain the augmentation to
\(G_{\ReconQ}\). For \(\overline\ReconQ\) each stage is a
subgroup of \(G_{\ReconQ}\), so the augmentation is a
monomorphism of pro-objects by the same Hom formula.
For \(\overline{\ReconQ(t)}\) pass to fields \(F\) finite
over \(\ReconQ(t)\). In each \(G_F\) take the kernel of
restriction to \(\overline\ReconQ\), namely
\(\ReconGal(\overline{\ReconQ(t)}/F\overline\ReconQ)\).
These kernels form a system mapping trivially to
\(G_{\ReconQ}\). Its inclusion in the original system is
nontrivial already on projection to the stage \(\ReconQ(t)\).
Indeed no later kernel is trivial. As in the field restriction
argument of \cite[Chapter~16]{IIIBMarkingA}, a root of
\(Z^\ell-t\) for any prime
\(\ell>[F:\ReconQ(t)]\) has degree \(\ell\) over
\(\overline\ReconQ(t)\) by Eisenstein, so lies outside
\(F\overline\ReconQ\). Thus the second augmentation is not a
monomorphism. Both limiting groups are trivial.

This comparison uses the maps to the prime field's Galois
group. The algebraic presentation for \(\mathbb C\) provides
one system up to isomorphism. An intrinsic recognition test
for abstract systems is a further problem
\cite[A008.2]{IIIBNotesEarly149}.

\subsection{Comparison over each field of definition}
\label{sec:iiib-models}

Let \(k\) have characteristic zero. Choose models \(X_0,Y_0\)
of two finite-type \(k\)-schemes \(X,Y\) over a subfield
\(F_0\) finitely generated over \(\ReconQ\). Write \(X_F,Y_F\)
for their base changes to the finitely generated subfields
\(F\) of \(k\) containing \(F_0\), and \(p^X_{EF},p^Y_{EF}\)
for projection from level \(E\) to level \(F\) when
\(F\subset E\). Use the same letters for the induced geometric
morphisms and put \(B_F=(\ReconSpec F)_{\ReconEt}\).
We compare two ways to ask the question on scan~52 of cote~149
while retaining the fields on scans~6--8.

\paragraph{One square does not suffice.}
\phantomsection\label{par:iiib-single-square}
Take \(F\subset\mathbb C\) as above. Interchange two elements
of a transcendence basis over \(F\) and extend to an
automorphism \(\sigma\) of \(\mathbb C\). On the Laurent
polynomial ring let \(\sigma^{-1}\) act on the coefficients
and fix the variable \cite[F.8, p.~126]{IIIBQuartic}. The
induced map of the torus carries the closed point \(a\) to
\(\sigma(a)\). On topoi it is pinned and relative over
\(B_{\mathbb C}\), the topos of sets. Its projection to the
model over \(F\) agrees with the projection of the identity,
even as a scheme map. Yet no complex morphism of the torus
has this point function. Its Laurent polynomial would agree
with the identity on the infinite set \(F^\times\), hence
everywhere.

There are two related pitfalls. The projection of the affine
line from \(F(u)\) to \(F\), for \(u\) transcendental, sends
the closed point \(T=u\) to the generic point, since
\((T-u)\cap F[T]=0\). Thus the transitions of the system
need not be pinned
\cite[B.44, p.~80]{IIIBAOne}\cite[B.44, pp.~143--144]{IIIBAOneCont}.
Also, for \(Z=\mathbf A^1_F\), the 2-fibre product
\[
             Z_{\ReconEt}\times_{B_F} B_{\mathbb C}
\]
is equivalent to \((Z_{\bar F})_{\ReconEt}\), where
\(\bar F\) is the algebraic closure of \(F\) in \(\mathbb C\).
Indeed \(B_{\mathbb C}\to B_{\bar F}\) is an equivalence.
For finite \(L/F\) in \(\bar F\) the assertion with \(B_L\)
is the base change of a slice by the finite \'etale
object \(\ReconSpec L\)
\cite[IV, Proposition~5.12]{IIIBSGALimits}.
Take the limit over \(L\). A compatible cone over these
slices is exactly a map to \(Z_{\ReconEt}\) with a compatible
lift over the \(B_L\). The limit calculation in
Section~\ref{sec:iiib-field-limits} applies also to the
schemes \(Z_L\), using affine \'etale charts and finite
coverings \cite[Tag~0EYL, Lemma~59.51.2]{fer-Stacks}.
The comparison from \((Z_{\mathbb C})_{\ReconEt}\) to this
product sends every point with coordinate transcendental
over \(\bar F\) to the same generic point on underlying
spaces. It cannot be an equivalence.

\paragraph{The comparisons at finitely generated levels.}
\phantomsection\label{par:iiib-fg-rigid}
We shall use the following uniqueness observation twice.
If \(g:U\to V\) is a scheme morphism and the residue fields
at all points of \(U,V\) are finitely generated over
\(\ReconQ\), then \(g_{\ReconEt}\) has no nonidentity
automorphism, even before specifying a base. In fact at a
geometric point over \(x\) with image over \(y\) an
automorphism acts on the target stalk functor by an element
of \(G_{\kappa(y)}\)
\cite[VIII, Theorem~7.9, proof~(a)]{C5GrothendieckPoints1972}%
\cite[Example~2.7 and \S2.8, p.~11]{ReconCHW}.
By naturality on the source stalk this element commutes with
the image of \(G_{\kappa(x)}\). That image is open by the
degree bound in Section~\ref{sec:iiib-complex-system}.
The centralizer is trivial. Indeed
\cite[Definition~4.3 and Corollary~4.5(1),(3),
pp.~11--12]{IIIBHoshiSlim} give slimness, using a
transcendental finitely generated extension of \(\ReconQ\)
or, for a number field, a localization of its ring of
integers at a nonzero prime. One can take the normal core
of the open subgroup in the centralizer test. Geometric
stalks detect equality, which proves the observation.

In particular the structural map
\((X_E)_{\ReconEt}\to B_F\) has this uniqueness for every
\(E\supset F\) in the system. Whenever the structural
triangle of a map \((X_E)_{\ReconEt}\to(Y_F)_{\ReconEt}\)
commutes up to isomorphism, the comparison is unique.
Every absolute isomorphism between two such maps respects
it. This applies even to a representative whose algebraicity
is still in question.

\paragraph{Models and the source.}
We take \(X\) seminormal. This suffices for localization at
universal homeomorphisms. Indeed in characteristic zero
absolute weak normalization is seminormalization, stays
of finite type here, and is right adjoint to the inclusion
of seminormal schemes. The counit induces an equivalence of
\'etale topoi. In particular we may take \(Y\) arbitrary,
since maps from \(X\) to \(Y\) lift uniquely to the
seminormalization of \(Y\)
\cite[Theorem~1.13, Corollary~1.15, Lemmas~1.29 and~1.32,
Proposition~2.28 and Corollary~2.32]{ReconCHW}.

Finite presentation gives the models and descends morphisms,
isomorphisms and equalities after increasing the field of
definition \cite[Tag~01ZM, Lemma~32.10.1]{fer-Stacks}.
Each \(X_F\) is seminormal. To see the descent, take an
affine open with ring \(A\). Then \(A_k=A\otimes_F k\) is
seminormal. If \(b^3=c^2\) in \(A\), the unique \(a\in A_k\)
with \(a^2=b,\ a^3=c\) has equal images in
\(A_k\otimes_F k\). Indeed this ring is reduced by
characteristic zero, and equality of both squares and cubes
implies equality modulo every prime. Expanding in an
\(F\)-basis of \(k\) containing \(1\) now gives \(a\in A\).
Uniqueness descends as well. This is the ring criterion in
\cite[Tags 0EUK and 00I4, Definition~29.48.1 and
Lemmas~29.48.4, 10.45.6]{fer-Stacks}.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-same-field}\ignorespaces
The \(k\)-morphisms \(X\to Y\) correspond bijectively to
systems of pinned geometric morphisms
\[
  a_F:(X_F)_{\ReconEt}\longrightarrow(Y_F)_{\ReconEt}
                   \qquad\text{over }B_F
\]
with isomorphisms \(p^Y_{EF}a_E\simeq a_Fp^X_{EF}\) over
\(B_F\) satisfying the composition law on triples.
One can increase \(F_0\) throughout. Systems are identified
by compatible relative isomorphisms after such an increase.
\end{proposition}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-same-field:proof}\ignorespaces
Follow \cite[F.13, pp.~131--132]{IIIBQuartic}. A morphism
descends to some level and gives the system by base change.
In the other direction apply Carlson, Haine and Wolf
\cite[Theorem~0.1, p.~2 and Corollary~2.32, p.~16]{ReconCHW}
over each \(F\). We get an \(F\)-morphism \(f_F:X_F\to Y_F\)
and a relative isomorphism with \(a_F\), both unique
\cite[Proposition~2.22, p.~13]{ReconCHW}.
For \(F\subset E\) we must still compare \(f_E\) and
\((f_F)_E\). Their projections to \(Y_F\) agree on underlying
spaces by the given isomorphism. In particular the inverse
images of each affine \(V_E\), for \(V\) open affine in
\(Y_F\), are the same open \((f_F^{-1}V)_E\).

Choose \(\bar F\subset\bar E\). A point \(x\in X_F(\bar F)\)
is defined over a finite extension of \(F\), so over a
finite extension \(L=E(x)\) of \(E\) as well. Composing
the comparison with \(B_L\to(X_E)_{\ReconEt}\) gives two
isomorphic morphisms to \((Y_F)_{\ReconEt}\) over \(B_F\).
They land at the same closed point \(y\) under \(f_F(x)\).
The closed subtopos of \(y\) retains the comparison.
Since \(\kappa(y)/F\) is finite separable, lifts to
\(B_{\kappa(y)}\) over \(B_F\) are sections of the pullback
of \(\ReconSpec\kappa(y)\). These are precisely the
\(F\)-embeddings \(\kappa(y)\to L\)
\cite[Recollection~3.2 and Remark~3.4, p.~17]{ReconCHW}.
The two embeddings coincide. This use of the slice, as in
Book~III, Tome~A, Chapter~16 \cite{IIIBMarkingA}, allows
\(L/F\) to be transcendental.

On every affine open of \(f_F^{-1}V\), extend scalars to
\(\bar E\) and subtract the two pullbacks of a coordinate
on \(V\). Expand the difference as a finite sum of functions
over \(\bar F\) with coefficients in \(\bar E\) linearly
independent over \(\bar F\). Evaluation at the points just
tested makes every coefficient function vanish. They are
zero by reducedness over \(\bar F\) and the Nullstellensatz.
Faithful flatness gives equality over \(E\). The open sets
already agree, so this proves \(f_E=(f_F)_E\) without
separatedness of \(Y\).

The level isomorphisms also respect the given comparisons.
The two ways round such a square differ by an automorphism
of the topos map of \(f_Fp^X_{EF}\), trivial by
\hyperref[par:iiib-fg-rigid]{the stalk argument above}.
Thus we have recovered the system including its
isomorphisms. Restricting to the fields above any one
index recovers a single \(k\)-morphism. The same proof
works on a cofinal directed subsystem, where the recovered
scheme map supplies any missing levels above that index.
Equality and independence of the models follow from finite
presentation.
\end{proof}

\paragraph{A criterion for the single topos.}
\phantomsection\label{par:iiib-descent-criterion}
The system has a realization over \(B_k\). Indeed each
affine \'etale chart, each arrow between charts and each
finite covering can be read at a finite stage
\cite[Tag~0EYL]{fer-Stacks}. Apply the inverse images there
and pull back to \(X\). The comparisons make the answers
independent up to coherent isomorphism, as in the limit
calculation above. By Proposition~\ref{prop:iiib-same-field}
this gives exactly the inverse image of the recovered
\(k\)-morphism. Thus \(\ReconR(k)\) holds if and only if,
for all such \(X,Y\), every pinned relative geometric
morphism over \(B_k\) is isomorphic over \(B_k\) to the
realization of such a system
\cite[F.14--F.15, pp.~132--133]{IIIBQuartic}. Faithfulness
is the calculation at
\hyperref[par:iiib-fibre-points]{the beginning of the chapter}
and rigidity is \cite[Proposition~2.22]{ReconCHW}.
Even for \(k=\mathbb C\) the proposition recovers all
scheme maps. The automorphism of the torus above shows
exactly where essential surjectivity onto maps of the
single topos can fail.

\subsection{Ordinary pro-morphisms in finite transcendence degree}
\label{sec:iiib-ordinary-finite}

Keep the models, but form the ordinary category \(\mathsf T\)
of topoi and isomorphism classes of geometric morphisms.
Let \(\mathcal X,\mathcal Y,\mathcal B\) denote the systems
of the \((X_F)_{\ReconEt},(Y_F)_{\ReconEt},B_F\). Take
the slice over \(\mathcal B\) \emph{after} forming the
pro-category. Thus in
\begin{equation}\label{eq:iiib-ordinary-pro}
  \ReconHom_{\operatorname{Pro}(\mathsf T)}
        (\mathcal X,\mathcal Y)
  =\varprojlim_F\varinjlim_{E\supset F}
     \ReconHom_{\mathsf T}((X_E)_{\ReconEt},(Y_F)_{\ReconEt})
\end{equation}
we require equality of the two composites to \(\mathcal B\).
There are no specified transition isomorphisms here.
The inverse images of subterminal objects give maps on
underlying spaces, since scheme spaces are sober.
Taking limits gives a map \(|X|\to|Y|\), by affineness of
the transitions \cite[Tag~0CUF, Lemma~32.4.2]{fer-Stacks}.
Require this last map to take closed points to closed points.
This is the pinning condition of
\cite[B.43, pp.~78--80]{IIIBAOne} and
\cite[B.43, pp.~141--143]{IIIBAOneCont}.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-pro-finite}\ignorespaces
If \(k\) has finite transcendence degree over \(\ReconQ\)
and \(X\) is seminormal, the pinned morphisms
\(\mathcal X\to\mathcal Y\) over \(\mathcal B\) in
\eqref{eq:iiib-ordinary-pro} correspond bijectively to
\(k\)-morphisms \(X\to Y\).
\end{proposition}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-pro-finite:proof}\ignorespaces
Include a transcendence basis in \(F_0\). Now all \(E/F\)
in the system are finite separable and \(k/F\) is algebraic.
Represent the component of a given pro-morphism at \(F\) by
\[
                 a:(X_E)_{\ReconEt}\to(Y_F)_{\ReconEt}.
\]
Equality of the two maps to \(B_F\) in the filtered colimit
allows us to enlarge \(E\) once to obtain a structural
comparison over \(B_F\). The comparison is unique by
\hyperref[par:iiib-fg-rigid]{the stalk argument}.

A closed point \(x\) of \(X_E\) lifts to a closed point of
\(X\) by taking a field quotient of the nonzero finite
\(k\)-algebra \(\kappa(x)\otimes_E k\). Its image in \(Y\)
is closed by hypothesis. This image has residue field finite
over \(k\), hence algebraic over \(F\). The point below in
\(Y_F\) therefore has residue field algebraic and finitely
generated over \(F\), hence finite. It is the image of
\(x\) by \(a\). This proves pinning of the representative.

Both schemes are of finite type over \(F\). Applying
\cite[Theorem~0.1 and Corollary~2.32]{ReconCHW} recovers
an \(F\)-morphism \(g_F:X_E\to Y_F\). Pairing it with the
structural map to \(\ReconSpec E\) gives an \(E\)-morphism
\(X_E\to Y_E\). To see that the answer is independent of
\(F\), first do this at \(F_0\). For any other \(F\), project
\(g_F\) to \(Y_0\) and compare with \(g_{F_0}\). After a
common finite source extension \(H\) the two maps of topoi
are isomorphic by \eqref{eq:iiib-ordinary-pro}. The
isomorphism respects the structure over \(B_{F_0}\), so
faithfulness over \(F_0\) gives equal scheme maps from
\(X_H\) to \(Y_0\). Their lifts to \(Y_H\) agree because
both have the given projection to \(\ReconSpec H\).
Thus the morphism recovered at \(F_0\) induces every component
and is unique. Conversely a \(k\)-morphism gives such a
pro-morphism by Proposition~\ref{prop:iiib-same-field},
and its map on limits carries closed points to closed points.
\end{proof}

This proves full faithfulness after inverting universal
homeomorphisms. Indeed such a morphism descends to a finite
stage. There it is universally closed, surjective and
universally injective by faithfully flat descent
\cite[Tag~02YJ, Lemmas~35.23.3, 35.23.7 and 35.23.10]{fer-Stacks}.
It thus induces an isomorphism of systems. The distinction
from \(\ReconR(k)\)
already occurs for \(k=\overline\ReconQ\), by the torus
example with a nontrivial automorphism over \(\ReconQ\).

For infinite transcendence degree the point \(T=u\) in
\hyperref[par:iiib-single-square]{the projection example}
explains the difficulty with this proof. Even projection
of an identity map to an earlier target level can lose
pinning. And \(X_E\) need no longer be of finite type over
\(F\). The argument of
\cite[B.45, p.~80]{IIIBAOne}\cite[B.45, p.~144]{IIIBAOneCont}
therefore turns to the inverse images on \'etale slices.
The issue is to compare \emph{all} the Kummer classes needed
at a fixed level after a single enlargement of the source
field.

\subsection{Choosing comparisons and passing to slices}
\label{sec:iiib-pro-slice}

Return to arbitrary \(k\) of characteristic zero and a
morphism \(\alpha:\mathcal X\to\mathcal Y\) over
\(\mathcal B\) in \eqref{eq:iiib-ordinary-pro}.
For each \(F\) choose a representative
\begin{equation}\label{eq:iiib-representative}
       a_F:(X_{E_F})_{\ReconEt}\longrightarrow
                   (Y_F)_{\ReconEt}\qquad\text{over }B_F
                      \qquad(E_F\supset F).
\end{equation}
As before we may have to increase \(E_F\) to obtain the
structural comparison. Any one representative already
relative over \(B_F\) can be retained. How can we use a
given \'etale chart of \(Y_F\) at all higher levels without
requiring comparisons as additional data?

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-pro-slice}\ignorespaces
There are compatible isomorphisms between the inverse
images of \eqref{eq:iiib-representative} pulled back to
\(X\) and restricted to common target levels. They give a
geometric morphism
\[
           \alpha_k:X_{\ReconEt}\longrightarrow
                            Y_{\ReconEt}\quad\text{over }B_k
\]
inducing the prescribed map of spaces. They can be chosen
so that the following holds for every quasi-compact
separated \'etale \(V_F\to Y_F\). Write
\(U_{E_F}=a_F^*V_F\), a scheme over \(X_{E_F}\), and
let \(U,V\) be the corresponding schemes over \(k\).
The slice \(U_{\ReconEt}\to V_{\ReconEt}\) of
\(\alpha_k\) is obtained in the same way from an ordinary
pro-morphism, with the slice of \(a_F\) as representative
at \(F\). This applies also to open restriction and to
extension of the constants by a finite extension of \(k\).
One can precompose with a morphism of finite-type
\(k\)-schemes. All these operations preserve pinning on the
limit.
\end{lemma}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-pro-slice:proof}\ignorespaces
We give the compactness argument of
\cite[B.62, pp.~100--101]{IIIBAOne} and
\cite[B.62, pp.~165--167]{IIIBAOneCont}. There are two
choices to control. Comparisons must compose, and one must
still have a comparison of functors at some finite stage
when one fixes a slice.

\emph{The sites.}
Use the quasi-compact separated \'etale schemes over each
model, with jointly surjective families as covers.
These sites have finite limits and contain the affine
\'etale basis \cite[A.3 and Lemma~A.4, pp.~35--36]{ReconCHW}.
Every \(a_F^*\) takes this site to the corresponding site
over \(X_{E_F}\). Indeed the schemes are quasi-compact and
quasi-separated, and the source is topologically noetherian.
By \cite[Lemma~A.7, Theorem~A.8 and Corollary~A.9,
pp.~36--37]{ReconCHW} the inverse image preserves
constructible sheaves, and the decomposition of the fibre
square of a separated \'etale scheme into its diagonal and
the complement makes the representing \'etale space
separated as well. A separated locally quasi-finite
algebraic space over a scheme is a scheme
\cite[Tag~03XX]{fer-Stacks}.

\emph{Finite choices on each object.}
We can work over \(X_{\mathrm{red}}\) since reduction induces
an equivalence of \'etale sites and does not change the
spaces. For two charts \(U_1,U_2\) over this reduced scheme,
there are only finitely many isomorphisms over the base.
Indeed there are finitely many generic points of the base
and the fibres of both charts there are finite \'etale.
The union of these fibres in \(U_1\) is dense, since
\'etale maps are open. Agreement on them implies agreement
on \(U_1\) by reducedness and separatedness of the target
over the base. This proves finiteness, including for
disconnected charts.

Put \(A_F=(p^X_{kE_F})^*a_F^*\), with \(p^X_{kE_F}\)
the projection from \(X\). For \(F\subset H\) consider the
relative isomorphisms
\begin{equation}\label{eq:iiib-pro-compare}
                A_F\simeq A_H(p^Y_{HF})^* .
\end{equation}
On a small choice of the site these form a closed subset
of a product of the finite discrete isomorphism sets just
described. Each naturality equation uses only two components,
and comparison over \(B_F\) is tested on the finite \'etale
constant objects. The basis determines the inverse images
and their transformations on all sheaves, since they
preserve colimits.

Use in \eqref{eq:iiib-pro-compare} the \emph{closure} of
the comparisons coming from an isomorphism of the two
geometric morphisms after some one finitely generated
source extension inside \(k\). This subset is nonempty by
\eqref{eq:iiib-ordinary-pro}. Such isomorphisms respect the
base by \hyperref[par:iiib-fg-rigid]{structural uniqueness}.
Membership in the closure means that on any prescribed
finite list of objects the components can be matched by
\emph{one} comparison of the entire functors at a finite
stage. It does not imply that the chosen isomorphism itself
descends.

\emph{Composition.}
Take the product of these compact spaces for all pairs.
Require the identity comparisons at equal indices and for
each triple \(F\subset H\subset J\) require that the direct
comparison equal the composite through \(H\), using the
canonical identifications of repeated pullbacks. These
conditions are closed, object by object. For any finite
number of conditions take one upper target field for all
indices involved. Compare its representative with all the
given representatives at a common finitely generated
source refinement. This is possible by the filtered
colimits in \eqref{eq:iiib-ordinary-pro}. Passing through
the upper representative gives the required comparisons
between every pair involved. The composites agree by
cancellation. Compactness gives a simultaneous choice.

Each chart over \(Y\), arrow and finite diagram descends
to some level, by finite presentation and faithfully flat
descent of the \'etale and separated conditions. Coverings
can be taken finite and joint surjectivity descends as well
\cite[Tags 01ZM, 0EYL and 02YJ]{fer-Stacks}. Thus the
\(A_F\) with these comparisons give a finite-limit-preserving
functor on the site carrying coverings to coverings.
It defines the inverse image of a geometric morphism.
On finite \'etale constant objects the structural
comparisons give the required isomorphism over \(B_k\).
On open subobjects we recover the prescribed maps to all
\(|Y_F|\), hence the map to \(|Y|\).

\emph{The slice at one object.}
For each \(H\supset F\) write \(V_H=(p^Y_{HF})^*V_F\).
The component of the chosen comparison at \(V_F\)
identifies the pullbacks of \(U_{E_F}\) and \(a_H^*V_H\)
to \(X\). This single isomorphism of finitely presented
schemes descends to a common source level by
\cite[Tag~01ZM]{fer-Stacks}. Use it to identify the source
of the slice of \(a_H\) with the model of \(U\) there.

For \(F\subset H\subset J\) take a descending
\emph{functor} comparison for \(H,J\) whose component at
\(V_H\) agrees over \(X\) with the chosen comparison.
This is exactly the closure condition. By composition, that
component is the one prescribed by our two identifications
of the source. Equality of these finitely presented maps
holds after a further common refinement. Hence the functor
comparison there induces an isomorphism of the entire
slice inverse images with that fixed source. This gives
ordinary pro-compatibility. Moreover we may include in
the finite list the domains of any finitely many objects
over \(V_H\). Naturality with their structure maps shows
that the selected comparisons on the slices again have
the closure property. Their realization is the actual
slice of \(\alpha_k\).

For a finite extension \(k'/k\) choose a primitive element
\(z\) and include the coefficients of its minimal polynomial
in the initial field. The polynomial stays irreducible
over every intervening \(F\subset k\). The schemes
\(Y_{F(z)}\to Y_F\) are the corresponding constant charts,
whose inverse images are \(X_{E_F(z)}\) by the structural
comparisons. The slice maps are over \(B_{F(z)}\) by the
same slice description applied to the base. The fields
\(F(z)\) are cofinal in \(k'\), by expanding each of
finitely many elements in powers of \(z\). This proves the
base change assertion. Open restrictions are slices, and
precomposition uses a model of the given scheme map after
enlarging the initial field. Pulling back the comparisons
preserves the finite-list property. Finally closed points
of a chart map to closed points of its base, and points of
an \'etale chart above closed points are closed. Both facts
follow by taking residue fields. They prove pinning for
the slices, and scheme precomposition preserves it too.
\end{proof}

\subsection{One field of comparison for all Kummer levels}
\label{sec:iiib-pro-points}

Suppose now that \(\alpha\) is pinned on the limit. A point
of \(X_E\) closed over \(E\) may have coordinates
transcendental over the target field \(F\). We shall recover
the value of a target unit at that point in the residue
field of the point itself. Two steps are needed. First we
find one finitely generated field where we can compare the
value with the pullback of every root torsor. Then we show
that the comparison forces the value down to the original
field.

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-pro-point}\ignorespaces
Pinned morphisms \(\mathcal B\to\mathcal Y\) over
\(\mathcal B\) in \eqref{eq:iiib-ordinary-pro} correspond
bijectively to \(Y(k)\). Their realizations are the
corresponding relative points, and the correspondence is
compatible with finite extension of \(k\).
\end{lemma}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-pro-point:proof}\ignorespaces
We use the point argument of
\cite[B.63, pp.~101--102]{IIIBAOne} and
\cite[B.63, p.~167]{IIIBAOneCont}.
The image \(y\in Y\) is closed. Choose a level of definition
of the finite closed subscheme \(\ReconSpec\kappa(y)\) of
\(Y\). Concretely, descend its finite algebra by a
multiplication table and its map to \(Y\) by finite
presentation. Being a closed immersion descends faithfully
flatly \cite[Tags 01ZM and 02YJ, Lemmas~32.10.1 and
35.23.21]{fer-Stacks}. At every higher \(F\) the image \(y_F\) is thus
closed in \(Y_F\). A representative \(B_E\to(Y_F)_{\ReconEt}\)
over \(B_F\) has image \(y_F\). Its inverse image of the
complementary open is empty. Hence it factors through the
closed subtopos \(B_{\kappa(y_F)}\). Relative lifts there
are exactly the \(F\)-embeddings \(\kappa(y_F)\to E\)
by the finite \'etale slice calculation
\cite[Recollection~3.2 and Remark~3.4, p.~17]{ReconCHW}.

These embeddings determine an actual point over \(k\).
Indeed the finite scheme just descended becomes
\(\ReconSpec\kappa(y)\) over \(k\), and each embedding
gives a \(k\)-point of this scheme. Thus
\(\kappa(y)=k\). The embedding into \(E\) is determined
by its composite into \(k\), so the representative at each
of these cofinal levels agrees with the one from the point.
Conversely a \(k\)-point gives a pinned morphism by descent.
For the realization use \cite[Proposition~3.6,
p.~18]{ReconCHW} over \(k\), with source \(B_k\).
There is only one possible relative point at the rational
closed point \(y\). After finite extension the pullback of
this point is again rational, and the constant slices of
Lemma~\ref{lem:iiib-pro-slice} give the asserted compatibility.
\end{proof}

\paragraph{Comparing the torsors.}
\phantomsection\label{par:iiib-pro-torsors}
For the torus \(Y_F=\mathbf G_{m,F}\) use its coordinate \(T\)
and a fixed representative \(a_F\) with source field
\(E=E_F\). Here and below we write
\(\widehat{D^\times}=\varprojlim_n D^\times/(D^\times)^n\)
for a field \(D\), with the convention of
Section~\ref{sec-recon-arithmeticbridge}.
The pullbacks of \(Z^n=T\) give compatible classes
\(\xi_n\in H^1_{\ReconEt}(X_E,\mu_n)\).
The identification of the pulled-back coefficient sheaf
with \(\mu_n\) uses the structural comparison over \(B_F\).
For \(x\in X_E(L)\), where \(L/E\) is finite inside
\(\bar k\), let
\[
           x^*\xi=(x^*\xi_n)_n\in\widehat{L^\times}
\]
by Kummer theory \cite[Tag~03PK, Lemma~59.28.1 and the
ensuing sequence]{fer-Stacks}. Extend the system to \(kL\)
and precompose with \(x\), using
Lemma~\ref{lem:iiib-pro-slice}. By
Lemma~\ref{lem:iiib-pro-point} this gives
\(b\in(kL)^\times\). There is a finitely generated subfield
\(M\subset kL\) containing \(L\) and \(b\) such that
\begin{equation}\label{eq:iiib-one-field}
        \operatorname{res}_{M/L}(x^*\xi)=\kappa_M(b)
                       \quad\text{in }\widehat{M^\times}.
\end{equation}

Indeed take a target level \(H\subset kL\) containing
\(L,b\) and the data for the constant extension.
The representative of the resulting point over \(H\)
is, after refinement, the map to \(T=b\). Project to the
original torus over \(F\). By the slice construction this
projection represents the same class as the composite
\(B_L\to(X_E)_{\ReconEt}\xrightarrow{a_F}
(\mathbf G_{m,F})_{\ReconEt}\) pulled up to the fields in
\(kL\). The equality in the filtered colimit of
\eqref{eq:iiib-ordinary-pro} supplies one common \(M\)
and one isomorphism of geometric morphisms on \(B_M\).
It respects \(B_F\) by
\hyperref[par:iiib-fg-rigid]{structural uniqueness}.
Apply it to every torsor \(Z^n=T\), with the action and
transition maps. This proves \eqref{eq:iiib-one-field}
\cite[B.63]{IIIBAOne,IIIBAOneCont}. If one were allowed
to choose \(M\) anew for every \(n\), adjoining an \(n\)-th
root could kill the discrepancy at that level.

\paragraph{Injectivity at the fields in use.}
\phantomsection\label{par:iiib-pro-injective}
If \(D\) is finitely generated over \(\ReconQ\), then
\(\kappa_D\) is injective. For example, take a normal
projective model over the number field of constants of
\(D\). An element which is an \(n\)-th power for every \(n\)
has zero divisor. Normality makes it a global unit and
properness makes it a constant. Every root in \(D\) is then
itself a constant. Taking finite-place valuations reduces
the assertion to the unit group of a number field, where
it follows from Dirichlet's theorem. This is the same
divisor argument as in
Theorem~\ref{thm-recon-finitely-generated}.

This specifies the range needed in
\cite[Proposition~5.24 and Observation~6.9,
pp.~29--30]{ReconCHW}. For a finitely generated field
of characteristic zero the finite separable extensions
in the colimit of Observation~6.9 all satisfy the assertion.
An equality in that colimit is witnessed at a finite
extension, so the resulting map on algebraic points is
injective. The first sentence of Observation~6.9 in the
preprint allows any separable extension. For this
injectivity one needs a restriction on the extension.
For instance \(\overline\ReconQ/\ReconQ\) is separable
and \(\widehat{\overline\ReconQ^\times}=0\).
The colimit in the same observation uses precisely the
finite extensions. Our field \(M\) may be transcendental
over \(L\), but it too is finitely generated over
\(\ReconQ\).

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-pro-intersection}\ignorespaces
Let \(A\subset D\) be finitely generated fields over
\(\ReconQ\). If the image of
\(\xi\in\widehat{A^\times}\) in \(\widehat{D^\times}\)
equals \(\kappa_D(b)\) for \(b\in D^\times\), then
\(b\in A^\times\) and \(\xi=\kappa_A(b)\).
\end{lemma}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-pro-intersection:proof}\ignorespaces
We follow \cite[B.64, p.~102]{IIIBAOne} and
\cite[B.64, p.~168]{IIIBAOneCont}.
Let \(A'\) be the relative algebraic closure of \(A\)
in \(D\). It is finite over \(A\), as in
Section~\ref{sec:iiib-complex-system}.
On a normal projective model of \(D\) over \(A'\),
each codimension-one valuation vanishes on \(A^\times\).
Applying the completed valuation shows that its value on
\(b\) is zero in \(\widehat\ReconZ\), hence in \(\ReconZ\).
Thus \(b\in A'^\times\) by normality and properness.
Every \(n\)-th root in \(D\) of an element of \(A'\)
is in \(A'\). Hence restriction from \(A'\) to \(D\)
is injective on each power quotient and on the completions.
We can read the equality over \(A'\). Taking norms yields
\[
              d\xi=\kappa_A(N_{A'/A}b),
                     \qquad d=[A':A].
\]

Here the image of \(A^\times\) is saturated in its power
completion. Indeed suppose \(d\eta=0\). Represent the
component of \(\eta\) modulo \(nd\) by \(u\). Then
\(u^d=v^{nd}\), so \(u=v^n\zeta\) for some
\(\zeta\in\mu_d(A)\). Thus the component modulo \(n\)
has a representative in \(\mu_d(A)\). Any finite list
of components has a common representative by taking a
common multiple. Finiteness of \(\mu_d(A)\) supplies a
single such \(\zeta\) for all components.
Now if \(d\xi=\kappa_A(c)\), reduction modulo \(d\)
gives \(c=w^d\) with \(w\in A^\times\). Apply the torsion
calculation to \(\eta=\xi-\kappa_A(w)\).
Then \(\xi=\kappa_A(w\zeta)\). Injectivity over \(D\)
gives \(b=w\zeta\).
\end{proof}

Applying this lemma with \(A=L\) and \(D=M\) in
\eqref{eq:iiib-one-field} gives
\begin{equation}\label{eq:iiib-evaluation}
              b\in L^\times,\qquad x^*\xi=\kappa_L(b).
\end{equation}
The same calculation applies to every
\(x\in X(\bar k)\). Take a finitely generated field of
definition \(L\supset E\) inside \(\bar k\). Although
\(L/E\) can be transcendental, \(kL/k\) is finite.
Pull the representative back to \(X_L\), where \(x\)
is rational. For the comparison extend the system to
\(kL\), and take a target level containing \(L,b\) and
the coefficients of the minimal polynomial of a primitive
element for \(kL/k\). Projection back to \(F\) and
composition with the point still compare the original
torsors over one common \(M\) containing \(L\).
In particular \(x^*\xi\) is defined over \(L\) even if
the constant slice required extra coefficients.
Lemma~\ref{lem:iiib-pro-intersection} now gives
\eqref{eq:iiib-evaluation} over \(L\) itself.

\subsection{Reconstruction at a fixed source level}
\label{sec:iiib-fixed-level}

We can now dispense with the finite transcendence degree
in Proposition~\ref{prop:iiib-pro-finite}. The key is to
recover a map over the field \(E=E_F\) already chosen in
\eqref{eq:iiib-representative}. That field may be much
larger than \(F\). We will use the argument of Carlson,
Haine and Wolf on units \emph{over \(E\)} and the
evaluation \eqref{eq:iiib-evaluation} to connect it to the
topos map \emph{over \(F\)}.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-fixed-level}\ignorespaces
Suppose \(\alpha\) is pinned on the limit and \(X_E\)
is seminormal. Each relative representative
\(a_F:(X_E)_{\ReconEt}\to(Y_F)_{\ReconEt}\)
comes from a unique \(F\)-morphism \(f_E:X_E\to Y_F\).
The comparison is over \(B_F\). The induced map
\(X\to Y\) has the point function of the realization
of Lemma~\ref{lem:iiib-pro-slice}.
\end{proposition}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-fixed-level:proof}\ignorespaces
We give the argument of
\cite[B.65, pp.~102--104]{IIIBAOne} and
\cite[B.65, pp.~168--170]{IIIBAOneCont}. Keep \(a_F\)
among the chosen representatives. Write
\(\varphi:X(\bar k)\to Y(\bar k)\) for the point
function of \(\alpha_k\). Indeed, composing a relative
point with \(\alpha_k\) gives a relative point by
\cite[Proposition~3.6]{ReconCHW}. Every such point is
defined over a finite extension of \(k\), so the constant
slices and Lemma~\ref{lem:iiib-pro-point} compute these
same values.

\emph{Units on a normal affine source.}
First let \(X_E\) be normal, affine and geometrically
integral, with an \(E\)-point \(x_0\). Take
\(Y_F=\mathbf G_{m,F}\). The Kummer sequence gives
\[
  0\longrightarrow R^\times/(R^\times)^n
   \longrightarrow H^1_{\ReconEt}(X_E,\mu_n)
   \longrightarrow \operatorname{Pic}(X_E)[n]
   \longrightarrow 0,\qquad R=\Gamma(X_E,\mathcal O).
\]
Here \(E\) is finitely generated over \(\ReconQ\) and
\(X_E\) is normal of finite type. Thus the Picard group
is finitely generated by Guralnick, Jaffe, Raskind and
Wiegand \cite[Proposition~6.1, p.~24]{TangGjrw},
the input to \cite[Proposition~5.22, p.~29]{ReconCHW}.
One can see the role of normality in their proof. Restriction
to the regular locus is injective on line bundles since
a trivialization there and its inverse extend across
codimension at least two. Spread out this regular scheme
over a finitely generated \(\ReconZ\)-algebra with fraction
field \(E\) and retain the regular locus of the model.
The generic fibre is unchanged. Taking closures of divisors
gives surjectivity on divisor class groups, hence on Picard
groups. The result then follows from the arithmetic
finite-generation theorem used in that proposition.
Compare the same application to the normal bundle in
Chapter~29, Corollary~\ref{cor-tangents-arithmeticbase}.

The transition from \(mn\) to \(n\) on the last term is
multiplication by \(m\). Taking \(m\) to kill the finite
torsion subgroup shows that the image of the compatible
family \(\xi_n\) is zero at each \(n\). Hence it gives
\(\xi\in\widehat{R^\times}\). By \eqref{eq:iiib-evaluation}
its value at \(x_0\) comes from an element of \(E^\times\).
Divide this constant out. The remaining class lies in
the completion of the group of units taking value \(1\)
at \(x_0\), since evaluation splits off the constants.
This group is free of finite rank
\cite[Proposition~6.16 and Corollary~6.18, p.~32]{ReconCHW}.
Indeed the divisor on a normal projective compactification
embeds it into the free group on the finitely many
codimension-one components of the boundary. On the full
group of units the kernel consists of the constants.

\emph{The valuation matrix.}
Choose a basis \(g_1,\ldots,g_r\) of these units. In
multiplicative notation the normalized class is
\(\prod_j g_j^{a_j}\), with \(a_j\in\widehat\ReconZ\).
Here is the integer matrix argument of
\cite[Proposition~6.22 and Claim~6.23, pp.~33--34]{ReconCHW},
with the normal-source observation of their Remark~4.20
on p.~25. Take a nontrivial discrete valuation of \(E\),
for example a prolongation of a finite place of \(\ReconQ\)
with the Gauss valuation on a transcendence basis.
Choose a prolongation to \(\bar E\subset\bar k\) and
let \(v\) take rational values there.

There are points \(x_1,\ldots,x_r\) over a finite extension
\(L/E\) such that the matrix with rows
\((v(g_j(x_i)))_j\) has rank \(r\). Indeed if the rows
already chosen have smaller rank, take a nonzero integral
column \((e_j)\) in their kernel. The unit
\(\prod_j g_j^{e_j}\) is nonconstant by independence and
normalization. Its image contains a nonempty open in the
torus by dominance and constructibility. Powers of a
single element of nonzero valuation give infinitely many
values to choose from in that open. A closed point of the
corresponding fibre gives a new row whose pairing with
the column is nonzero. After \(r\) choices take a common
finite extension and rescale \(v\) once on it to have
integer values. This allows for ramification in the
successive extensions.

With this normalization let \(D=(v(g_j(x_i)))_{i,j}\).
The evaluations in \eqref{eq:iiib-evaluation}, divided
by the constant at \(x_0\), are classes of actual elements
of \(L^\times\). Applying the completed valuation yields
\(D(a_j)_j\in\ReconZ^r\). The adjugate gives
\(\det(D)a_j\in\ReconZ\), hence \(a_j\in\ReconZ\)
by reduction modulo \(|\det(D)|\) and torsion-freeness
of \(\widehat\ReconZ\). This includes rank zero, where
there was only the constant. We have an actual unit
\(f\in R^\times\) representing the original \(\xi\).
For every \(x\in X(\bar k)\), the last paragraph of
Section~\ref{sec:iiib-pro-points} gives
\(\kappa_L(f(x))=\kappa_L(\varphi(x))\) in a finitely
generated field of definition \(L\) of the point
containing \(E\). Injectivity gives equality of the values.

For a general normal affine source, a finite Galois
extension of \(E\) defines each geometric component and
supplies a point on it. Indeed normality is geometric in
characteristic zero, so the finitely many components over
\(\bar E\) are disjoint and open. Descend their idempotents
and choose closed points. The Kummer family pulls back to
each component, and \eqref{eq:iiib-evaluation} applies to
its points by including the new constants in their field
of definition. Thus the same proof produces units. The
conjugates agree on the corresponding components, since
they represent the same pulled-back class and unit Kummer
maps are injective here. To see the latter, evaluate at
closed points and use injectivity over their finitely
generated residue fields, then reducedness. The units
descend to \(E\). The same test glues units from an affine
open cover of a normal source.

\emph{Coordinates.}
For a general target take an affine open \(W\subset Y_F\).
Its inverse image under \(a_F\) is an open \(P\subset X_E\).
For \(h\in\Gamma(W,\mathcal O)\) use the covering
\(D(h),D(h-1)\) of \(W\). Apply the preceding argument
to the units \(h\) and \(h-1\) on their respective opens.
These are applications to pro-morphisms by
Lemma~\ref{lem:iiib-pro-slice} and composition with the
corresponding maps to the torus. The value in the second
case, increased by one, agrees with the first on the
overlap. Indeed they agree at every \(\bar k\)-point by
the point function, and this tests equality of functions
on a reduced finite-type \(E\)-scheme by faithful flatness
and geometric reducedness. We obtain a regular function
on \(P\). The same test proves the ring identities and
the prescription on \(F\). Hence we have a map \(P\to W\).

The inverse images of opens are the prescribed ones. After
extension to \(k\) this can be tested on \(\bar k\)-points
because finite-type schemes over a field are Jacobson.
Projection to the \(E\)-model is surjective, so it tests
the opens there as well. On overlapping target opens
use affine opens in the intersection and apply the same
coordinate test. The maps glue to \(f_E:X_E\to Y_F\)
with point function \(\varphi\) after scalar extension.
No separatedness condition on \(Y_F\) enters.

\emph{The inverse image on the whole site.}
Let \(V_F\to Y_F\) be a quasi-compact separated \'etale
scheme. The argument so far applies to the slice of
\(a_F\), since \(U_E=a_F^*V_F\) is \'etale over \(X_E\)
and is therefore normal. It produces a map \(U_E\to V_F\)
with the point function of the slice. Its composite to
\(Y_F\) is \(f_E\) after projection from \(U_E\), by the
open and coordinate tests just used. Thus we get
\begin{equation}\label{eq:iiib-site-map}
              h_V:U_E\longrightarrow X_E\times_{Y_F}V_F .
\end{equation}
In constructing this map we have used only the result on
point functions of the slices. We still have to recover
their effect on sheaves.

Above \(x\in X(\bar k)\) the geometric fibre of \(U\)
is the set of sections of \(x^*\alpha_k^*V\). This is
the fibre of \(V\) at \(\varphi(x)\) by the comparison of
relative points. Under this identification the slice map
takes a section to that very section. Indeed it pulls back
the diagonal section of the slice, as in
\cite[IV, Proposition~5.12]{IIIBSGALimits}. Consequently
\((h_V)_k\) is bijective on all these fibres. It is
\'etale since both sides are \'etale over \(X\).
Its image is open and contains all closed points of its
target. Its diagonal is also open and has the same
surjectivity test, by injectivity on geometric fibres.
Both are surjective, since a nonempty closed complement
would contain a closed point. Thus \((h_V)_k\) is a
surjective \'etale monomorphism and is an isomorphism.
So is \(h_V\) by faithfully flat descent
\cite[Tags 02LB and 02YJ, Lemmas~35.25.1 and
35.23.19]{fer-Stacks}.

For any arrow between charts the two ways of applying
\eqref{eq:iiib-site-map} agree on geometric points by
naturality of the fibre identification, hence on the
reduced source by the same coordinate test. This gives
a natural isomorphism \(a_F^*\simeq f_E^*\) on the basis
and therefore on all sheaves. It respects \(B_F\) by
\hyperref[par:iiib-fg-rigid]{structural uniqueness}. All
maps in \eqref{eq:iiib-site-map} have been constructed
over the original \(E\).

\emph{Faithfulness and descent.}
For two \(F\)-morphisms to \(Y_F\) from a reduced scheme
of finite type over \(E\), isomorphic relative topos maps
give the same open pullbacks and the same Kummer classes
of units on these opens. The unit injectivity argument
above works for every such reduced scheme. Using \(h\)
and \(h-1\) again gives equality of the maps. This
proves uniqueness even when \(E/F\) is transcendental.

For a seminormal source use its finite surjective
normalization \(p:Z\to X_E\). Precompose with \(p\)
and apply the normal case. On
\(C=Z\times_{X_E}Z\) the two resulting maps to \(Y_F\)
agree on \(C_{\mathrm{red}}\) by the faithfulness just
proved, since their topos maps both come from \(a_F\).
In particular they agree on the seminormalization of
\(C\). Equivalently one can test first on the normalization
of \(C_{\mathrm{red}}\) and use separatedness for the
\(h\)-topology \cite[B.65]{IIIBAOneCont}.
The functor \(T\mapsto\ReconHom_E(T^{\ReconAwn},Y_E)\)
is an \(h\)-sheaf \cite[Theorem~4.1, pp.~19--20]{ReconCHW}.
Here \(T^{\ReconAwn}\) denotes absolute weak normalization.
Pair the map from \(Z\) with its \(E\)-structure and
use this equalizer for \(p\). We obtain the desired
scheme map on \(X_E\).

The topos comparison on \(Z\) agrees over the two
projections from \(C\). Indeed the discrepancy would be an
automorphism of a scheme-induced topos map, ruled out by
\hyperref[par:iiib-fg-rigid]{the stalk calculation}.
To see explicitly why the comparison descends, write
\(q:C\to X_E\) for the projection. For any \'etale sheaf
of sets \(\mathcal F\) on \(X_E\) the diagram
\[
       \mathcal F\longrightarrow p_*p^*\mathcal F
             \rightrightarrows q_*q^*\mathcal F
\]
is an equalizer. By
\cite[VIII, (5.4.2) and Proposition~5.5]{C5GrothendieckPoints1972}
its stalk at a geometric point is the equalizer of the
two maps from families indexed by the nonempty finite
fibre to families indexed by its square. These are precisely
the constant families. Applying this description to the
two inverse images of each sheaf descends the isomorphism
naturally. This is the finite case of the descent used in
\cite[Proposition~4.8, pp.~20--21]{ReconCHW}. Finally
\(p\) remains surjective after base change and every
geometric closed point lifts. Thus the point function
is still \(\varphi\).
\end{proof}

\begin{theorem}
\leavevmode\clubpenalty=10000\relax\label{thm:iiib-ordinary-pro}\ignorespaces
For every field \(k\) of characteristic zero, the functor
from finite-type \(k\)-schemes localized at universal
homeomorphisms to the model systems over \(\mathcal B\)
is fully faithful for the ordinary pro-morphisms of
\eqref{eq:iiib-ordinary-pro} pinned on the limit.
\end{theorem}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm:iiib-ordinary-pro:proof}\ignorespaces
As in \cite[B.66, p.~104]{IIIBAOne} and
\cite[B.66, pp.~170--171]{IIIBAOneCont}, take a seminormal
source. Proposition~\ref{prop:iiib-fixed-level} gives
a scheme map for each chosen relative representative.
Project any two of these maps to \(Y_0\). They give
isomorphic topos maps after one common finitely generated
source refinement by \eqref{eq:iiib-ordinary-pro}. This
comparison respects \(B_{F_0}\). Faithfulness for reduced
sources in the preceding proof makes their projections
to \(Y_0\) equal there. Pairing with the structure over
the common field gives equal maps to the base change
of \(Y_0\). Consequently the map obtained at \(F_0\)
and extended to \(k\) induces precisely the given class
at every target level.

Conversely every \(k\)-morphism gives such a system by
Proposition~\ref{prop:iiib-same-field}. Comparison at
\(F_0\) and the same faithfulness argument prove
injectivity. Universal homeomorphisms induce isomorphisms
of systems as in Proposition~\ref{prop:iiib-pro-finite}.
\end{proof}

For \(\mathbb C\), then, retaining the system on scan~8
allows reconstruction even though the single topos of
the base has lost its Galois group. The theorem uses the
whole system of the scheme over those fields, with the
structural arrow to the system of base topoi. It leaves
open the intrinsic recognition problem for abstract
systems and the classification of fields satisfying
\(\ReconR(k)\) for the single topos.

\chapter[Odd torsion on theta divisors]{Odd torsion on Raynaud theta divisors from Achter--Pries monodromy}
\label{ch:theta}
\begin{readerhead}
\rhitem{The question.}
Cote~149, scans~32--36 \cite{GrothCote149}, asks whether a
difference of \(p\)-power order between distinct points can persist
on every pointed cover. On a cyclic \'etale cover
\(D\to C\) of odd degree \(n>1\) prime to \(p\), the norm of
\(\delta=[Q'-P']\) is \([Q-P]\). The argument of
Proposition~\tref{prop-charp-primitive} uses the projection
\(ne_n\delta\) to the primitive factor. If \(\delta\) has
\(p\)-power order then this projection does too.

How much geometric \(p\)-torsion can this factor have?
Raynaud's criterion for ordinariness asks which powers of
the line bundle defining the cover, transported to the Frobenius
twist, meet the theta divisor of locally exact differentials.
For the primitive factor the generators of the cyclic group must
avoid theta. For the entire Prym every nonidentity element must
avoid it. The two tests agree in prime degree
(Section~\tref{sec-theta-manuscript-context}).
We study this incidence in genus two and characteristic two.
Cote~138, scans~25--42, on the tower of abelian covers of Fermat type, is cited for context
\cite{GrothCote138}.

\rhitem{What it proves.}
On the generic curve of genus two with \(2\)-rank one or two, \(\Theta\) contains no nonzero point of odd order,
so every cyclic étale cover of odd degree has ordinary Prym. Over finite fields, for a fixed finite set of
odd primes, the proportion of parameters on a fixed framed open with no nonzero point of \(\Theta\) whose order is supported on those primes
tends to one as the extension degree grows (Theorem~\tref{thm-theta-density}). On any one curve over a finite field, all such points are rational over an explicit
finite extension (Theorem~\tref{thm-theta-field}). Exceptions exist: points of \(\Theta\) of orders \(7\),
\(13\), \(15\) and \(4159\) on explicit curves (Examples~\tref{ex-theta-seven}, \tref{ex-theta-thirteen},
\tref{ex-theta-fifteen} and~\tref{ex-theta-large}). In a pencil of supersingular curves the generic member has no nonzero
odd torsion on \(\Theta\), and over \(\mathbb F_{4^e}\) fewer than \((10e^3)^5\) members have a cyclic cover of
odd degree greater than one whose primitive factor has no geometric points of order two (Theorem~\tref{thm-theta-pencil}). For the ordinary curves
\(y^2+y=ax+b/x+c/(x+1)\), the locus on which some quintic cover has a new part without points of order two is
given by equations (Theorem~\tref{thm-theta-quintic}); cubic and quintic covers on a family of \(2\)-rank one are
treated in Theorem~\tref{thm-theta-rankone-small}. Counterexample~\tref{ex-theta-prime-degree-correction} shows
why the algebraic closure of a finite field and the distinction between prime and pairwise coprime degrees matter in
\cite[Propositions~2.1--2.3]{ThetaPopSaidi} and
\cite[Theorem~8.2(3)]{ThetaOP}.

\rhitem{What it rests on.}
Raynaud's theta divisor \cite{ThetaRaynaud}; the monodromy of the \(p\)-rank strata by Achter and Pries
\cite{ThetaAP}; Ozman and Pries for covers of prime degree \cite{ThetaOP}; Poonen's lower bounds for points on
subvarieties over finite fields \cite{ThetaPoonenMultiples}; Moret-Bailly's family of supersingular curves
\cite{ThetaMoretBailly}. The final conductor tests use the extended Riemann
hypothesis for Dedekind zeta functions as given by Alp\"oge and
an anonymous collaborator working with Claude
\cite{Alpoge2026Statements,IIIBLeanSources}. The chapter develops the work of GPT-6 Astra
\cite{IIIBAnGrh,ThetaAI2026} and uses the comparison by GPT-6 Astra
and Claude Opus~5.5 \cite{IIIBThetaV3}.

\rhitem{What stays open.}
The link with sections is the criterion of
Proposition~\tref{prop-charp-covering}. The exceptional quintic
illustrates the obstruction of Proposition~\tref{prop-charp-primitive}.
Ordinariness alone gives no converse here. The prime-degree form of the statement of Pop and Sa\"idi over
\(\overline{\mathbb F}_2\) is not decided.
For a fixed covering curve,
Proposition~\tref{prop:iiib-spectral} tests whether it maps to
some positive-genus supersingular curve. It is open here whether
such a cover exists for every source
(Question~\tref{q:iiib-ss-cover}).
Proposition~\tref{prop:iiib-reflection} gives two maps which
separate points together even when their target is ordinary.
Sections~\tref{sec:iiib-uniform} and~\tref{sec:iiib-hermitian}
give sufficient conditions on the fibres and examples in
characteristics two and three.
Proposition~\tref{prop:iiib-orbit-rank} computes the
contribution of each conductor. Example~\tref{ex:iiib-fermat-ranks}
separates singularity from nilpotence and the primitive rank
from the rank of the whole quotient.

\rhitem{Constructing the cover.}
Section~\tref{sec:iiib-placement} answers
Question~\tref{q:iiib-ss-cover} for hyperelliptic curves in
odd characteristic. Moving the branch values keeps the order
of the Galois closure prime to the characteristic.
Corollary~\tref{cor:iiib-two-origins} explains what the same
construction detects on an elliptic quotient.
Propositions~\tref{prop:iiib-two-projections}
and~\tref{prop:iiib-one-divisible} distinguish the point and
its elliptic image. Proposition~\tref{prop:iiib-low-quotient}
treats Galois covers of curves of small genus under three
alternative hypotheses.
Proposition~\tref{prop:iiib-modular-pullback}
treats the fourth case. The genus of a Fricke quotient and
the order of the full-level group have different roles.
Proposition~\tref{prop:iiib-hesse} gives two explicit
elliptic targets and the degrees of the covers reaching them.
\rhitem{Points in one fibre.}
Proposition~\tref{prop:iiib-cyclic-induction} uses the number
of totally ramified fibres to handle the others.
Corollary~\tref{cor:iiib-abelian-induction} and
Proposition~\tref{prop:iiib-fibre-symmetric} explain which
quotient maps distinguish the points over a branch value.
Proposition~\tref{prop:iiib-orbifold} gives a different
way of treating the whole fibre at once. The geometric
centralizer in the orbifold group recovers the stabilizer
of a ramified point after a finite extension.
Example~\tref{ex:iiib-triangle} treats nine triples of indices
directly by their inertia permutations.
Section~\tref{sec:iiib-branch-pair} constructs
the two reflections over an elliptic curve and explains
the role of the quadratic subfield in degrees four
and eight.
Section~\tref{sec:iiib-divisor-coset} removes
the exponent bound by writing the branch divisor
modulo the covering degree as a sum of principal divisors
on rows of torsion points.
Section~\tref{sec:iiib-ordinary-cubic} explains why
an ordinary elliptic quotient in characteristic two
can defeat the search for maps to abelian varieties of
\(2\)-rank zero, even on a translated cubic cover.
Sections~\tref{sec:iiib-prym-field}
and~\tref{sec:iiib-prym-case} locate the possible
differences of two points related by a deck transformation
in a single finite extension and show how translation
separates the remaining pairs.
Section~\tref{sec:iiib-prym-twists} uses the involution
and the deck transformations to sharpen the order bound
in degree three.
Section~\tref{sec:iiib-sixteen} uses the values of a
rational function at three branch points to exclude
order sixteen when the elliptic branch pair has order three.
Sections~\tref{sec:iiib-oddpull}
and~\tref{sec:iiib-cubic-reflections} compare the torsion
condition after all odd multiplications with a direct proof
for cubic covers using one ramified fibre on each of two
elliptic quotients.
Section~\tref{sec:iiib-quintic-reflection}
shows why a quintic reflection can yield no map to
an elliptic curve, even after extending the field.
Sections~\tref{sec:iiib-paired-cartier}
and~\tref{sec:iiib-opposite} compute the \(2\)-rank
for a specified branch pair and show how to use
two quotients of \(2\)-rank zero to distinguish points.
Proposition~\tref{prop:iiib-fixed-marking}
gives the obstruction over the first field with
constant deck group. The involution at a Weierstrass
point helps rule out every prime below \(191\)
in Section~\tref{sec:iiib-191}.
On the two ordinary curves in
Section~\tref{sec:iiib-isolation} the least prime
is seven at every rational marking. By
Proposition~\tref{prop:iiib-seven-minimum}, the
first field at seven depends on the marking.
Proposition~\tref{prop:iiib-cartier-arrows}
computes the scalar on each character line,
including the case of a divisor through a branch point.
Proposition~\tref{prop:iiib-count-lines}
uses ordered differences to test many quotients
at once. Example~\tref{ex:iiib-degree-two}
shows how the degree-two term changes the
answer in genus three. In Example~\tref{ex:iiib-scalar-thirteen}
the new part of the Jacobian is ordinary, yet
the relative class number over the first field
with constant deck group is odd.
\end{readerhead}

\providecommand{\Sp}{\operatorname{Sp}}
Achter--Pries monodromy and Raynaud's exact-differential sequence give geometric odd-torsion avoidance and a density theorem with unbounded exponents in genus two. For the prime-order generic avoidance theorem of Ozman and Pries we give a genus-two argument in characteristic two. It extends to every odd order on the positive-rank strata and every fixed finite prime support on finite-field fibers \cite[Theorem~4.5]{ThetaAP} \cite[\S1, first exact sequence and Proposition~1(1), pp.~74--75]{ThetaRaynaud} \cite[Proposition~8.1 and Theorem~8.3, p.~473]{ThetaOP}. A single finite extension captures all theta points with a fixed prime support on an individual curve. Explicit divisor calculations also exhibit orders $7$, $13$, $15$ and $4159$, determine cubic and quintic exceptional loci, and separate geometric ordinariness from the first appearance of rational two-torsion in constant twists \cite{ThetaAI2026,IIIBThetaV3}.
The earlier argument of GPT-6 Astra
\cite[Findings A19, A21 and A22]{IIIBAnGrh} gives the field
bound, the generic assertion at all odd orders and the existence
of curves avoiding a prescribed finite prime support in any
nonempty open of either stratum, allowing a finite extension of
constants. For the limiting proportion on a fixed framed base
we follow \cite[Theorem~1.1]{IIIBThetaV3}.

The supersingular pencil is treated by its elliptic quotients and an incidence count, following the geometry of Moret--Bailly's family \cite[Theorem~1(c), (3), pp.~787--790]{ThetaMoretBailly}. Poonen's Lang-isogeny method supplies the rational lower bounds \cite[Lemma~5.1]{ThetaPoonenMultiples}. Riemann--Roch will be used in the form for a smooth proper curve \cite[Tag~0BS6, Lemma~53.5.2]{ThetaStacks}. The final conductor tests use generator
bounds of Bach and Lamzouri--Li--Soundararajan and a primitive-root
density theorem of Lenstra. We obtain their hypotheses on zeros from
the result on Dedekind zeta functions of L.~Alp\"oge and an anonymous
collaborator working with Claude. See the formal proof in project~14
of \cite{IIIBLeanSources} and the statement in
\cite[\nolinkurl{ExtendedRiemannHypothesis.lean}, lines~8--12]{Alpoge2026Statements}.

\section{The finite-field and generic questions}
Let $C/k$ be smooth, projective and geometrically connected of genus two in characteristic two. Let $F:C\to X=C^{(1)}$ denote relative Frobenius and $J=\Pic^0(X)$. Raynaud's locally exact differential bundle $B$ \cite[\S1, first exact sequence, p.~74]{ThetaRaynaud} is the quotient of $F_*\mathcal O_C$ by $\mathcal O_X$. In an étale coordinate $t$, this quotient is freely generated by the class of $t$. Identifying that class with $dt$ identifies its square with $\omega_X$ (in a change of coordinate the square of the linear transition coefficient is the transition on differentials on the twist). Thus $B$ has degree one. Its theta support is the closed Abel curve
\[
 \Theta=\{L\in J:H^0(X,B\otimes L)\ne0\},\qquad
 i_B(R)=\mathcal O_X(R)\otimes B^{-1}.
\]
This description works without an effective rational representative of $B$. The $2$-rank $f$ is given by $\#J[2](\bar k)=2^f$. For a finite set $S$ of odd primes, $J\{S\}$ denotes points of finite order with all prime factors in $S$, including the origin. Ozman and Pries treat prime degree by degeneration and monodromy \cite[Thms.~1.1 and 8.3]{ThetaOP}. The ordinary geometric generic curve is also covered for arbitrary prime-to-characteristic cyclic degree by Nakajima's result, as recorded in \cite[\S1.2.2, Theorem~1.1; \S3.6.2]{ThetaYang}. The $2$-rank-one component and specializations with unbounded exponents are essential here.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-theta-density}\ignorespaces
Let $f\in\{1,2\}$. On the geometric generic curve of each component of $\mathcal M_2^f$, the only possible odd-order point of $\Theta$ is zero. Every connected étale cyclic cover of odd degree $n$ of this curve has ordinary Prym of dimension $n-1$.

Let $U/\F_q$ be a smooth geometrically integral open of the tricanonically framed stratum, or such an open in any of its geometric components descended to a finite field. For every finite set $S$ of odd primes,
\[
\lim_{m\to\infty}
\frac{\#\{u\in U(\F_{q^m}):\Theta_u(\bar{\F}_q)\cap
 (J_u\{S\}\setminus\{0\})=\varnothing\}}{\#U(\F_{q^m})}=1 .
\]
The same limit holds on every geometrically integral finite étale cover of $U$ and on every dense open of such a cover, over its finite field of definition. The exponents at the primes of $S$ are unbounded.
\end{theorem}
\sourcecredit{See \cite[Theorem~1.1]{IIIBThetaV3}.
For prime degree compare \cite[Theorems~1.1 and~8.3]{ThetaOP}.
The proof below uses \cite[Theorem~4.5]{ThetaAP},
\cite[\S1, Proposition~1(1)]{ThetaRaynaud} and the uniform
Lang--Weil estimates of \cite[Theorem~7.7.1(i)--(ii)]{ThetaPoonen}.}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-theta-field}\ignorespaces
For any such curve over $\F_q$, of any $2$-rank, all points of $\Theta(\bar{\F}_q)\cap J\{S\}$ are already rational over $\F_{q^d}$, where $d$ is the least common multiple of the orders of Frobenius on $J[\ell]$, $\ell\in S$. A uniform choice is $\operatorname{lcm}_{\ell\in S}|\GL_4(\F_\ell)|$. Take $d=1$ if $S$ is empty. \end{theorem} \sourcecredit{See \cite[Finding A19, equations (FS.2)--(FS.4)]{IIIBAnGrh}
and \cite[Theorem~1.2]{IIIBThetaV3}. For the powering argument
compare \cite[Lemmas~2.4--2.6]{ThetaRossler}.}

The finite support in Theorem~\ref{thm-theta-density} is essential. For a curve over a finite field, the odd-order points of $\Theta$ are Zariski dense. This follows from Poonen's projection theorem \cite[Thm.~1.8]{ThetaPoonenMultiples}: for a generating irreducible locally closed subvariety of a semiabelian variety over $\overline{\F}_q$, projection onto the primary subgroup for a suitable density-one set of primes is surjective, and that set can contain any prescribed finite set. Every nonempty open of the translated Abel curve generates $J$. Apply the theorem to that open, requiring the set to contain $2$, and lift zero. The resulting point has zero two-primary component, hence odd order. Removing the origin first gives nonzero points. This known conclusion prescribes neither the order nor its odd prime support.

The prime-degree comparison requires care over two different fields.
In \cite[Propositions~2.1--2.3, pp.~112--114]{ThetaPopSaidi},
Pop and Sa\"idi work over \(\overline{\F}_p\). If the earlier
orders have least common multiple \(r\), their argument prescribes
zero at the primes dividing \(r\) and a nonzero component at a
prime outside that set. Thus the next order is coprime to \(r\).
It can have more than one prime factor. Their conclusion concerns
pairwise coprime orders. The formulation in Ozman and Pries
\cite[Theorem~8.2(3), p.~473]{ThetaOP} speaks of infinitely many
prime degrees over an arbitrary algebraically closed field.
These changes of quantifier matter even in genus two.
For the distinction we follow
\href{https://hexagonmath.org/pdf/2612.00380v2\#page=2}{the discussion
before Example~1.3 in version~2} and
\cite[pp.~2 and~27]{IIIBThetaV3}. Claude Opus~5.5 wrote that
comparison in the formulation suggested by Rachel Pries.

\begin{counterexample}[The base field in the prime-degree assertion]\leavevmode\clubpenalty=10000\relax\label{ex-theta-prime-degree-correction}\ignorespaces
There is a nonordinary genus-two curve over an algebraically closed
field of characteristic two for which every connected cyclic \'etale
cover of odd prime degree has ordinary Prym.
\end{counterexample}
\sourcecredit{See \cite[Example~1.3]{IIIBThetaV3}. This distinguishes the
formulation in \cite[Theorem~8.2(3)]{ThetaOP} from the result quoted
there. The prime-degree question over \(\overline{\F}_2\) remains open
in this argument.}

The finite-field limit in Theorem~\ref{thm-theta-density}
fixes the prime support in advance. On the supersingular pencil of Theorem~\ref{thm-theta-pencil}, a different conclusion holds simultaneously at all odd conductors: the geometric primitive factor of every nontrivial odd cyclic cover has positive $2$-rank for a proportion tending to one of the finite-field parameters. At degree nineteen over $\F_4$ there are at least $274\,787\,348\,304$ such parameters. Theorem~\ref{thm-theta-quintic} also determines the ordinary three-pole locus admitting a cyclic quintic with $2$-rank-zero Prym.

\section{Proof overview}
The common geometric constraint is that a nonzero difference on a genus-two Abel curve has at most two representations. Frobenius, monodromy, and explicit divisor calculations turn the different torsion questions into uses of this constraint. We write \(\pi\) for the Frobenius endomorphism of a finite-field fiber.

\paragraph{Fixed odd support: Theorem~\ref{thm-theta-field}.}
All theta points supported on a fixed finite set \(S\) of odd primes lie in one finite extension, regardless of their exponents. The extension is determined by Frobenius on the prime-level torsion, using the powering idea in Boxall's torsion lemma.
\begin{enumerate}
\item Choose \(d\) so that \(\pi^d\) fixes every \(J[\ell]\), \(\ell\in S\). For empty support take \(d=1\). Its orbits on each primary subgroup then have prime-power length.
\item If a supported theta point is moved, powering first isolates one primary component and then produces a nonzero translation \(T\) of prime order \(\ell\), fixed by that power.
\item The entire orbit \(z+jT\) lies in \(\Theta\cap(\Theta+T)\), contradicting the two-point bound. Thus \(\pi^d\) fixes every supported theta point; Lagrange's theorem gives the uniform degree.
\end{enumerate}

\paragraph{Generic avoidance and density: Theorem~\ref{thm-theta-density}.}
Full monodromy and Raynaud's sequence give ordinary generic odd cyclic Pryms on both positive-two-rank strata. Uniform Frobenius determinant estimates give density-one geometric theta avoidance for each fixed finite odd support, including after finite étale covers and restriction to dense opens.
\begin{enumerate}
\item Achter--Pries monodromy, lifting, and independence across primes give the full symplectic group at every odd level. Its orbit of primitive vectors contains too many equal differences to lie on theta.
\item Raynaud's exact-differential sequence identifies theta incidence with a zero Frobenius arrow between one-dimensional character-cohomology spaces. Avoidance makes all these arrows invertible, giving ordinary Pryms.
\item Bounded-order incidence is a proper closed locus. Unbounded exponents force congruences \(\det(\pi^d-I)\equiv0\pmod{\ell^{k+1}}\) by the field theorem; their Haar proportions tend uniformly to zero on the varying similitude cosets.
\item Finite-level twisting and Lang--Weil count the actual Frobenius cosets. Taking the extension-degree limit before the level limit proves density; bounded fibers give permanence under finite covers and dense opens.
\end{enumerate}

\paragraph{All odd conductors on the pencil: Theorem~\ref{thm-theta-pencil}.}
Two elliptic quotients show that the generic Moret--Bailly fiber has no nonzero odd theta torsion and every odd cyclic Prym is ordinary. Over \(\mathbf F_{4^e}\), fewer than \((10e^3)^5\) parameters admit a nontrivial odd cyclic cover with primitive two-rank zero; the torsion-incidence count also gives the explicit lower bound when \(e=19\).
\begin{enumerate}
\item Two elliptic quotient maps give an isogeny to \(E^2\), where \(E:Y^2+Y=X^3\), with kernel killed by \(2\). They identify odd torsion with a constant product and establish supersingularity.
\item A theta point yields \(t^{-2}=x(Q_1)+x(Q_2)\). Each odd-torsion pair therefore determines at most one parameter, proving generic avoidance and the Prym assertion.
\item Scalar Frobenius \((-2)^e\) and the difference bound constrain a bad conductor \(n\) by \(\varphi(n)<e\sqrt{2n}\), hence \(n<10e^3\). Counting the corresponding torsion pairs bounds the exceptional parameters.
\item At \(e=19\), the conductor reduction leaves \(191\) and \(229\). Counting elliptic abscissa sums, or counting the disjoint parameter fibers by quaternion orbits, gives the stated numerical lower bound.
\end{enumerate}

\paragraph{The ordinary quintic locus: Theorem~\ref{thm-theta-quintic}.}
Norm equations characterize the three-pole ordinary family admitting a quintic cover with two-rank-zero Prym by the displayed rational parameterization. A lifted reflection yields a supersingular genus-two quotient, and polynomial elimination decides the stated finite-field examples geometrically.
\begin{enumerate}
\item The exact-differential theta characteristic is \(B_0=W_0+W_1-W_\infty\). The single doubling orbit on quintic characters turns the Prym condition into a principal divisor \(5(R-B_0)\).
\item A basis of \(L(5B_0)\) reduces that divisor condition to a quadratic-function-field norm identity. Coefficient comparison gives the parameterization; the nonvanishing conjugate branch proves its converse and excludes degenerate parameters.
\item The norm identity lifts the hyperelliptic involution to a reflection. Its quotient has genus two and its Jacobian maps into the zero-rank Prym, forcing supersingularity.
\item A cubic norm test excludes the cubic cover for the \(\mathbf F_8\) example. Eliminating \(d\) and removing forbidden factors gives a unit greatest common divisor for every \(\mathbf F_4\) triple, excluding solutions over all algebraic extensions.
\end{enumerate}

\paragraph{Small covers at two-rank one: Theorem~\ref{thm-theta-rankone-small}.}
The small Riemann--Roch spaces force every cubic primitive part to be ordinary. Their quintic norm equation gives exactly one zero-rank line among the \(156\) precisely when \(ba^{16}=1\); every other quintic primitive part is ordinary.
\begin{enumerate}
\item For the point \(P\) above \(x=0\), one has \(B=\mathcal O(P)\). The pole orders give \(L(3P)=\langle1,u\rangle\), so no function realizes a nonzero cubic theta point.
\item The quintic norm in \(L(5P)\) gives \(r=a^4\), \(br^4=1\), and one quadratic equation for the remaining coefficient. Thus the exceptional condition is exactly \(ba^{16}=1\).
\item Its two solutions give opposite nonzero theta points and hence one quintic line. Transitivity of doubling makes that primitive part rank zero and every other cubic or quintic primitive part ordinary.
\item The lifted reflection gives the explicit supersingular quotient. Frobenius fixes or exchanges the opposite points, determining the exceptional eigenvalue, the constant deck field, and the finite-field sign counts.
\end{enumerate}

\paragraph{Two-primary torsion: Theorem~\ref{thm-theta-two}.}
The branch-point description and four-torsion powering show that, at every two-rank, all two-primary theta points are rational over the field fixing geometric \(J[4]\). Its degree \(d\) satisfies \(d\mid12\) and \(d\le6\). A second complete proof uses inversion symmetry and the translate-intersection bound to force four-torsion directly, which is sufficient for the same conclusion.
\begin{enumerate}
\item Branch-point differences exhaust nonzero geometric two-torsion. The intersection bound shows that a nonzero two-torsion translation on theta can connect only two-torsion points. Alternatively, symmetry gives two distinct pairs in one translated intersection; their necessary collision shows that the whole point is killed by four.
\item For \(U=\pi^d\), the operator \(U-I\) is divisible by \(4\). If a higher two-primary theta point moved, binomial powering would produce a two-torsion translation, contradicting the preceding description.
\item The orders in \(\mathrm{GL}_f(\mathbf Z/4)\), \(f\le2\), give the degree bounds. Combining this argument with odd-primary isolation gives one field for mixed support as well.
\end{enumerate}

\paragraph{Real multiplication: Theorem~\ref{thm-theta-rm}.}
Fine-level monodromy and determinant estimates give generic odd-torsion avoidance and density one for ordinary genus-two Jacobians with the specified Rosati-invariant action of \(\mathcal O=\mathbf Z[(1+\sqrt5)/2]\). These conclusions persist with fixed full odd level and after finite étale covers; the finite-field witnesses retain their specified action.
\begin{enumerate}
\item The split ordinary example gives \(s=\pi+V\) with \(s^2=5\). Annihilation of the full group scheme \(J[2]\) by \(s-1\) makes \((s-1)/2\) integral, proving that the required locus is nonempty.
\item Deligne--Pappas smoothness and Rapoport--Deligne--Pappas irreducibility supply the fine level covers. Their full \(\mathrm{SL}_2(\mathcal O/n\mathcal O)\) action contains prime-order unipotent translates, which the theta intersection bound excludes.
\item Square-level Frobenius classes have invertible first difference. The field theorem then confines supported theta torsion to the bounded-order locus already removed, producing finite-field witnesses with the specified action.
\item On each determinant coset, the Frobenius determinant polynomial has a Haar-null zero set. The uniform-tail and twisting argument proves density; finite-cover permanence allows fixed levels sharing primes with the chosen support.
\end{enumerate}

\section{Field of definition}
\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-theta-differences}\ignorespaces
For every nonzero $T\in J(\bar k)$, the intersection $\Theta\cap(\Theta+T)$ has at most two geometric points. \end{lemma} \sourcecredit{Compare \citet[Lemmas~2.4--2.6, especially Lemma~2.6,
pp.~478--479, and the orbit argument on p.~480]{ThetaRossler}
and the Abel--Jacobi argument of
\citet[Theorem~1.3 and Corollaries~1.4, 1.7, pp.~4536--4537]{ThetaBoxallGrant}.} \begin{proof} \leavevmode\phantomsection
\label{lem-theta-differences:proof}
Riemann--Roch gives the translate-intersection bound in genus two,
including characteristic two. We count representations of a difference. Write three distinct representations as $T=[R_i-S_i]$. The $R_i$ are mutually distinct, as are the $S_i$, since the Abel map is injective. For $i=2,3$ the divisors $R_1+S_i$ and $R_i+S_1$ are distinct and equivalent. Equality would force $R_1=S_1$. A moving effective divisor of degree two is canonical by Riemann--Roch. Both $S_i$ would therefore represent $K_X-R_1$, which has at most one effective representative: a degree-one function would make $X$ rational.
\end{proof}

\paragraph{Proof outline.}
The idea is to turn failure of rationality into a translation of prime order. We adapt the powering argument in Boxall's torsion lemma, as recorded by R\"ossler \cite[Lemmas~2.4--2.6, pp.~478--479; orbit argument, p.~480]{ThetaRossler}, to prime-to-characteristic torsion with mixed support. The resulting Frobenius orbit violates the theta intersection bound, forcing the required fixed field.

\begin{proof}[Proof of Theorem~\ref{thm-theta-field}]
\leavevmode\phantomsection
\label{thm-theta-field:proof}
We give the prime-to-characteristic, mixed-order version of the powering argument in Boxall's lemma; compare \cite[Lemmas~2.4--2.6, pp.~478--479]{ThetaRossler}. Write $A=\mathrm{Frob}_q^d$, so $A$ is the identity modulo each $\ell\in S$. On every $\ell$-primary component $z_\ell$ of a torsion point $z$, the orbit length of $A$ is a power of $\ell$: the successive kernels of reduction in $\GL_4(\Z/\ell^a)$ are $\ell$-groups. If $Az\ne z$, choose a moved component and raise $A$ to the product of the other orbit lengths. The resulting $U$ fixes those components and moves $z_\ell$. Let $(U-1)z_\ell=w$ have order $\ell^s$. Since $U-1$ is divisible by $\ell$ on the Tate module, the binomial expansion gives
\[
 (U^{\ell^{s-1}}-1)z_\ell=\ell^{s-1}w=:T\ne0.
\]
Indeed in the term with index $j\ge2$ the operator on $w$ is divisible by $\ell^{s-1-v_\ell(j)+j-1}$, hence by $\ell^s$ because $\ell$ is odd. The resulting power fixes $T\in J[\ell]$. If $z$ is on $\Theta$, its iterates give the whole orbit $z+jT$ ($0\le j<\ell$) on $\Theta$, and also on $\Theta+T$. This contradicts Lemma~\ref{lem-theta-differences}. Thus $Az=z$. Lagrange's theorem gives the uniform degree. Enumerating the rational points of $X$ and testing the orders of their images under $i_B$ now terminates.
\end{proof}

\section{Joint monodromy and specialization}
\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-theta-monodromy}\ignorespaces
Work over an algebraically closed constant field of characteristic two.
Let \(K\) be the function field of a component of the tricanonically
framed genus-two stratum of \(2\)-rank \(1\) or \(2\), with its reduced
structure. Write \(C/K\) for the generic curve and
\(J=\Pic^0(C^{(1)})\). For each odd \(n\ge1\) the image of
\(\operatorname{Gal}(K^{\rm sep}/K)\) on \(J[n]\) is
\(\Sp_4(\Z/n)\) in a symplectic basis.
\end{lemma}
\sourcecredit{The joint-level argument is that of GPT-6 Astra
\cite[Finding A21]{IIIBAnGrh}. For the passage to the generic point
we use the description by Cl\'ery and van der Geer
\cite[\S\S3--4, pp.~5209--5212]{ThetaCvdG} and the monodromy theorem
of Achter and Pries \cite[Theorem~4.5 and Lemma~5.2]{ThetaAP}.}

\begin{proof}
\leavevmode\phantomsection
\label{lem-theta-monodromy:proof}
First consider the base of the family. The presentation of
Cl\'ery and van der Geer gives a smooth atlas for \(\mathcal M_2\)
from the smooth-curve open of the pairs
\[
  y^2+a y=b,\qquad
  a=\sum_{i=0}^3a_i u^{3-i}v^i,\qquad \deg b=6
\]
in binary forms. The group in the quotient is smooth, an extension
of \(\GL_2\) by the additive space of cubics. The cubic \(a\) is
nonzero and has \(f+1\) distinct geometric roots for \(2\)-rank \(f\).
Thus the rank-two locus is open. The reduced rank-one locus is open
in the hypersurface
\[
                  K_1=a_0a_3+a_1a_2=0 .
\]
Indeed \(K_1\) is the square root of the discriminant and the cubics
with a triple root form a closed locus among nonzero cubics, by
projectivizing \(L\mapsto L^3\). The gradient of \(K_1\) is
\((a_3,a_2,a_1,a_0)\), nowhere zero here. Both reduced strata are
therefore smooth. This argument uses the reduced equation, since
the differential of its square vanishes everywhere.

The case \(n=1\) is immediate. Fix an odd prime \(\ell\). On each component Achter and Pries
\cite[Lemma~4.3 and Theorem~4.5, pp.~13--14]{ThetaAP} give
\(\Sp_4(\F_\ell)\) on the \(\ell\)-torsion of the Jacobian of the
curve. The genus-two case uses positive rank. The generic Newton
polygon in the corresponding stratum of principally polarized
abelian surfaces is then nonsupersingular, and the proof applies
their monodromy criterion to its Hecke-stable locus via Torelli.
A basis of \(H^0(C,\omega_C^{\otimes3})\) removes automorphisms.
The scheme of such framed curves is smooth over the component,
with geometrically connected \(\GL_5\) fibers. The homotopy
sequence preserves the monodromy image
\cite[\S5.1 and Lemma~5.2, pp.~17--18]{ThetaAP}.

Choose a primitive \(\ell\)th root of unity in the constant field.
The torsor of symplectic bases is connected, since the image acts
transitively on its fiber. It is finite \'etale over the smooth
connected framed base, hence normal and irreducible. Its restriction
to the generic point is consequently connected. This justifies the
irreducibility step of \cite[Proposition~4.3, p.~465]{ThetaOP}
in this case. Connectedness alone over a singular base would leave
open the possibility of components meeting above the singular locus.

The Frobenius isogeny from \(\Pic^0(C)\) to its twist has degree
a power of two. Its dual under the principal polarizations is
Verschiebung, and their composite is multiplication by two.
Hence it identifies the odd Tate modules by a similitude of
multiplier two. In particular the full symplectic image modulo
\(\ell\) carries over to \(J\). All roots of unity of odd order
are constants. The \(\ell\)-adic image is therefore a closed
subgroup of \(\Sp_4(\Z_\ell)\), and surjectivity modulo \(\ell\)
gives equality by Landesman, Swaminathan, Tao and Xu
\cite[Theorem~1]{ThetaLSTX}. This includes \(\ell=3\).

For \(a\ge1\) put \(G_\ell=\Sp_4(\Z/\ell^a)\). This group is
perfect \cite[Proposition~3(b), pp.~3--4 of the author version]{ThetaLSTX}.
In a simple quotient the image of the congruence kernel is a normal
\(\ell\)-group, hence trivial since the quotient is nonabelian.
The center also dies. By \cite[Theorem~12.26, p.~173]{ThetaHall}
the only possible simple quotient is \(\operatorname{PSp}_4(\F_\ell)\).
Its order \(\ell^4(\ell^2-1)(\ell^4-1)/2\) increases strictly with
\(\ell\). A proper subdirect product of two finite groups gives a
common nontrivial quotient by dividing each group by those elements
occurring with the other coordinate equal to \(1\). Such a quotient
has a simple quotient. Any simple quotient of a product of the
\(G_\ell\) factors through one factor, since the factor images are
commuting normal subgroups of a nonabelian simple group. Thus in
adding a new prime to the product there is no common simple quotient.
Induction and the Chinese remainder theorem give the claim.
\end{proof}

\paragraph{Proof outline.}
The difficulty is to control unbounded torsion exponents uniformly. Monodromy first excludes each fixed odd order, and Raynaud's exact-differential sequence converts avoidance into ordinary Pryms \cite[\S1, first exact sequence and Proposition~1(1), pp.~74--75]{ThetaRaynaud}; compare Ozman--Pries \cite[Proposition~8.1 and Theorem~8.3, p.~473]{ThetaOP}. The field theorem then converts large exponents into Frobenius determinant congruences with uniformly vanishing Haar proportions. Finite-level twist counts and Lang--Weil \cite[Theorem~7.7.1(i)--(ii)]{ThetaPoonen} combine those tails with the bounded-order incidence loci, taking the extension-degree limit before the level limit.

\begin{proof}[Proof of Theorem~\ref{thm-theta-density}]
\leavevmode\phantomsection
\label{thm-theta-density:proof}
A primitive vector over $\Z/\ell^a$ can be completed to a symplectic basis: choose a vector pairing to $1$ and take the orthogonal complement of the resulting plane. The complement is a free symplectic summand. By Chinese remaindering and Lemma~\ref{lem-theta-monodromy}, all points of exact order $n$ are in one orbit. If the divisor contained one, it would contain all. For any $\ell\mid n$, the $\ell$ points $e_1+j(n/\ell)e_2$ have order $n$, and give $\ell$ representations of the same nonzero difference. Lemma~\ref{lem-theta-differences} excludes this. This proves the generic assertion pointwise at the same generic point for every $n$.

Over an algebraic closure a connected cyclic étale cover of degree $n$ is given by a line bundle $M$ of order $n$. Its coherent cohomology splits into the summands $H^1(C,M^i)$ for $0\le i<n$. For $i\ne0$ the summand has dimension one by Riemann--Roch. Put $L=(M^i)^{(1)}$; on tensoring the defining exact sequence of $B$ by $L$, its cohomology identifies $H^0(B\otimes L)$ with the kernel of $H^1(X,L)\to H^1(C,M^{2i})$. Both degree-zero nontrivial bundles have zero global sections. Avoidance makes this map bijective. Doubling permutes the nontrivial characters, so Frobenius is bijective there. The norm and pullback split the Jacobian up to an isogeny of odd degree, and the resulting Prym of dimension $n-1$ has $2$-rank $n-1$.

For a finite support $S$ put $N=\prod_{\ell\in S}\ell$. The result is immediate for empty $S$. For each fixed $k\ge1$ the parameters admitting a nonzero geometric $N^k$-torsion point on theta form a proper closed set. Indeed the relative Abel curve is closed, and its intersection with the nonzero finite étale $N^k$-torsion projects properly. The generic assertion excludes the generic point. This closed set has $O_k(q^{m(h-1)})$ rational points, where $h=\dim U$, by the upper bound of Lang--Weil \cite[Thm.~7.7.1]{ThetaPoonen}.

Fix $d=\operatorname{lcm}_{\ell\in S}|\GL_4(\F_\ell)|$. If a supported theta point has order not dividing $N^k$, one of its primary components has order divisible by $\ell^{k+1}$. By Theorem~\ref{thm-theta-field} this component is rational over $\F_{q^{md}}$. If $g$ is Frobenius at the parameter on the $\ell$-adic Tate module, then
\[
                 \det(g^d-I)\equiv0\pmod {\ell^{k+1}} .
\]
Indeed an integral matrix in Smith normal form fixing such a point after adding the identity has an elementary divisor divisible by $\ell^{k+1}$, allowing a zero elementary divisor.
    
For $s\in\Z_\ell^\times$, let $b_j(s)$ be the normalized Haar proportion in the multiplier-$s$ coset of $\mathrm{GSp}_4(\Z_\ell)$ on which $\det(g^d-I)=0\bmod\ell^j$. These functions are locally constant and decrease to zero at each $s$. To see the latter assertion, the coset is a translate of a smooth geometrically irreducible group. On it the indicated polynomial is nonzero: in a symplectic basis take diagonal entries $a,b,s/a,s/b$, choosing the two units to avoid the finite set of $d$th roots of unity and their $s$-multiples. A nonzero regular function on this coset has a Haar-null zero set. For detail, on a smooth coordinate ball its expansion is a convergent power series. A series in one variable that is not identically zero has isolated zeros; in several variables apply Fubini, excluding by induction the zeros of a nonzero coefficient in the last variable. No open ball can be contained in the proper algebraic zero set: at a smooth point the map of its regular local ring into its power-series completion is injective. Haar measure in the coordinates has a locally bounded density, as follows by translating a nonvanishing invariant top differential. This proves the asserted measure zero. Compactness now makes the convergence uniform: for each $\epsilon>0$ the increasing open sets $\{b_j<\epsilon\}$ cover $\Z_\ell^\times$, so one already covers it.

We give the finite-level counting argument to allow the multiplier $q^m$ to vary. At level $\ell^j$ choose a geometric primitive root of unity for the alternating pairing. Its symplectic frame space $V$ is geometrically integral by Lemma~\ref{lem-theta-monodromy}. For any matrix $g$ of multiplier $q^m$ the map $v\mapsto\mathrm{Frob}_{q}^{m}(v)g^{-1}$ preserves this component of the full frame space and defines its twist over $\F_{q^m}$. The associated datum descends: frames and roots of unity are already defined over a finite constant extension and $g$ has finite order. Each rational parameter with Frobenius conjugate to $g$ under $H=\Sp_4(\Z/\ell^j)$ contributes exactly $|C_H(g)|$ rational frames on that twist; all other parameters contribute zero. For fixed $j$ all these twists have $q^{mh}+O_j(q^{m(h-1/2)})$ points. One may restrict to an affine open by removing an $O(q^{m(h-1)})$ set. The full frame space is affine there. Embed it equivariantly into affine space using a finite generating set of its coordinate algebra over $\F_q$ and all deck translates. Twisting permutes the ambient coordinates followed by field Frobenius. The descended ambient vector space has the same dimension; the geometrically embedded component has bounded degree independent of $m$ and $g$. The uniform geometrically integral Lang--Weil estimate applies \cite[Thm.~7.7.1(i)--(ii)]{ThetaPoonen}. Dividing by $\#U(\F_{q^m})$ and summing the finitely many classes satisfying the congruence gives $b_j(q^m)+O_j(q^{-m/2})$, since each class has size $|H|/|C_H(g)|$. The full multiplier coset occurs by full geometric monodromy.

Combining the bounds with $j=k+1$, the upper limit of the exceptional proportion is at most $\sum_{\ell\in S}\sup_s b_{k+1}(s)$ (one function for each $\ell$). This tends to zero. The base $U$ is fixed throughout the two limits.

On a geometrically integral finite étale cover $V\to U$ of degree $e$, generic avoidance survives the extension of function fields. Each bad parameter downstairs has at most $e$ rational lifts, and every bad parameter upstairs lies over one downstairs. After any finite constant extension, every dense open $V^\circ$ thus has $o(q^{mh})$ bad points and $\#V^\circ(\F_{q^m})\sim q^{mh}$ by Lang--Weil.
\end{proof}

\begin{proof}[Verification of Counterexample~\ref{ex-theta-prime-degree-correction}]
\leavevmode\phantomsection
\label{ex-theta-prime-degree-correction:proof}
Take \(f=1\) and let \(C\) be the curve of
Lemma~\ref{lem-theta-monodromy} after base change to \(\overline K\).
It is nonordinary. For each odd prime \(\ell\), the action over
\(K\) is transitive on \(J[\ell]\setminus\{0\}\). The divisor
\(\Theta\) is defined over \(K\). If it contained one point of
this orbit it would contain every point \(v+jh\), for independent
\(v,h\in J[\ell]\) and \(j\in\F_\ell\). Consecutive points, taken
cyclically, would give \(\ell\) representations of \(h\) as a
difference, contrary to Lemma~\ref{lem-theta-differences}.
This proves the conclusion of \cite[Theorem~8.3, p.~473]{ThetaOP}
directly in the case at hand. Proposition~8.1 there, or the
character calculation in the proof of
Theorem~\ref{thm-theta-density}, gives ordinariness of every
such Prym.

Ozman and Pries deduce their Theorem~8.3 from Theorem~1.1(1)
and Proposition~8.1. In the proof of Theorem~4.5 on p.~466 the
degeneration step uses Proposition~4.4, stated for \(g\ge3\)
on p.~465. The preceding argument supplies the genus-two case
in characteristic two for either positive rank. It uses the same
geometric generic curve for every \(\ell\), without passing to a
finite-field point in an infinite intersection of opens.
\end{proof}

\begin{corollary}[A square-level witness]\leavevmode\clubpenalty=10000\relax\label{cor-theta-square}\ignorespaces
For the finite set \(S\) of odd primes, put \(N=\prod_{\ell\in S}\ell\), with \(N=1\) when \(S=\varnothing\).
After removing the proper incidence locus of nonzero $N$-torsion and extending constants so that $q\equiv1\bmod N^2$, there is a subset of the avoiding parameters recognized on $J[N^2]$ alone. Its proportion tends to $\prod_{\ell\in S}(1-\ell^{-1})(1-\ell^{-3})/|\Sp_4(\F_\ell)|$.
\end{corollary} \sourcecredit{We use \citet[Theorem~7.7.1(i)--(ii)]{ThetaPoonen} and \citet[Tag 0245]{ThetaStacks}.} \paragraph{Proof outline.} Choose Frobenius so that its fixed supported torsion is already killed by the square-free modulus; the field theorem will then reduce geometric avoidance to a bounded-order incidence condition. Square-level classes with invertible first difference have this property. The finite-cover twisting method, followed by Lang--Weil \cite[Theorem~7.7.1(i)--(ii)]{ThetaPoonen}, counts these classes, and a symmetric-matrix recurrence evaluates their frequency.

\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-square:proof}
On a framed family the translated Abel map is proper, with closed image. The nonzero $N$-torsion is finite étale, so its intersection with that image projects to a closed subset of the base. The generic assertion makes this a proper subset. Remove it and choose a smooth geometrically integral affine open of the family in the prescribed locus. Descend the resulting data to a finite field $\F_q$, enlarging constants until $q\equiv1\pmod{N^2}$. The symplectic frame torsor $V$ at level $N^2$ has constant group $G=\Sp_4(\Z/N^2)$ and is geometrically integral by the lemma. For each $\ell\mid N$ consider all matrices $g_\ell=I+\ell H$ with $H\in\mathfrak{sp}_4(\F_\ell)$ invertible. Their product defines a union $\mathcal D$ of conjugacy classes in $G$. We compute the frequency of this union for parameters over every $\F_{q^m}$.

For $g\in G$, twist $V$ over $\F_{q^m}$ by $v\mapsto\mathrm{Frob}_q^m(v)g^{-1}$. This gives an affine descent datum split by an extension of degree dividing $|G|$ \cite[Tag 0245]{ThetaStacks}. A rational point on the twist gives a frame $v$ with $\mathrm{Frob}_q^m(v)=vg$. A fiber over a parameter is empty or has $|C_G(g)|$ rational frames. Both twist and base are geometrically integral of dimension $h$. The Lang--Weil estimate is uniform here. To see why, embed $V$ equivariantly in affine space using a finite set of algebra generators of its coordinate ring together with all their deck translates. The action on the ambient coordinates is a permutation action. Descent of the ambient vector space gives an affine space over $\F_{q^m}$ of the same dimension. Over the algebraic closure the descended embedding differs only by a linear change of coordinates, so its defining equations have bounded number and degree independent of $m$; descent of the relevant finite-dimensional spaces of equations gives the same bound over $\F_{q^m}$. Lang--Weil with bounded complexity \cite[Thm.~7.7.1(i)--(ii)]{ThetaPoonen} therefore gives $q^{mh}+O(q^{m(h-1/2)})$ for each twist. Summing one twist per conjugacy class gives a proportion tending to $|\mathcal D|/|G|$.

The reduction kernel from $\Sp_4(\Z/\ell^2)$ consists of $I+\ell H$ with $H$ in the ten-dimensional symplectic Lie algebra, and reduction is onto by lifting symplectic bases. Multiplication by the symplectic form identifies these $H$ with symmetric four-by-four matrices, preserving nonsingularity. For completeness let $p_r$ be the probability that a uniform symmetric $r$-square matrix over $\F_\ell$ is nonsingular, with $p_0=1$, $p_1=1-1/\ell$. A nonzero top left entry leaves a uniform Schur complement of size $r-1$. If the entry is zero and the rest of the first row is nonzero, a basis change in the remaining coordinates makes that row $(1,0,\dots,0)$. The first two coordinates then span a nonsingular plane, and the residual symmetric block is uniform of size $r-2$. A zero first row is singular. Hence
\[
 p_r=(1-\ell^{-1})p_{r-1}+\ell^{-1}(1-\ell^{1-r})p_{r-2},
 \qquad p_4=(1-\ell^{-1})(1-\ell^{-3}).
\]
This gives the product in the corollary. For a fiber counted by $\mathcal D$, Frobenius minus the identity on the $\ell$-adic Tate module is $\ell$ times an invertible matrix. Its fixed subgroup on $(\mathbb Q_\ell/\Z_\ell)^4$ is exactly $J[\ell]$. Thus all rational $S$-torsion is killed by $N$. Theorem~\ref{thm-theta-field} with $d=1$ puts the geometric supported theta points in the same rational subgroup. Its nonzero elements were removed by the incidence condition.
\end{proof}

\section{Curves with specified torsion}
The behavior on special fibers is visible in the equations of individual curves. The examples of orders $13$ and $15$ use a norm in a quadratic function field. The general method of detecting a torsion point by a function in a Riemann--Roch space is classical; Boxall gives an arbitrary-characteristic criterion by Hasse derivatives \cite[Proposition~3.3 and Theorems~3.4--3.5, pp.~14--15 of the author version]{ThetaBoxallHyperelliptic}. Here the norm identities give the stated finite-field certificates explicitly. The larger prime is obtained by counting a cover of degree four.

\begin{example}[A theta point of order thirteen]\leavevmode\clubpenalty=10000\relax\label{ex-theta-thirteen}\ignorespaces
Let
\[
 C/\mathbb F_2:\quad Y^2+X^2Y=X^5+X,\qquad P=\infty.
\]
This curve has genus two and $2$-rank one. Put
\[
 k=\mathbb F_2[u,v]/(u^2+u+1,\ v^2+u^2v+1)\simeq\mathbb F_{16},
 \qquad R=(u,v)\in C(k).
\]
Then $L=\mathcal O_C(R-P)$ has exact order $13$ and lies on the
Raynaud theta divisor. \end{example} \sourcecredit{The inputs are \citet[Proposition~3.3 and Theorems~3.4--3.5, pp.~14--15]{ThetaBoxallHyperelliptic}.} \paragraph{Proof outline.} To prescribe the torsion order, construct a principal divisor supported at the chosen point and the point at infinity. This is the classical function-space approach to hyperelliptic torsion; compare Boxall's related detection criterion \cite[Proposition~3.3 and Theorems~3.4--3.5, pp.~14--15]{ThetaBoxallHyperelliptic}. Here the explicit norm identity and the nonvanishing conjugate branch give the divisor \(13(R-P)\), after which the doubling orbit determines the listed theta points.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-thirteen:proof}
The substitution $x=X^{-1}$, $y=Y/X^2$ gives
$y^2+y=x^3+x^{-1}$. Its two Artin--Schreier poles have odd orders
$3$ and $1$. Riemann--Hurwitz gives $2g-2=-4+4+2=2$, and
Deuring--Shafarevich gives $f_C-1=2(-1)+2=0$, so $g=2$ and $f_C=1$.
There is one point $P$ above $X=\infty$, with
$\operatorname{ord}_P(X)=-2$ and $\operatorname{ord}_P(Y)=-5$.
The differential $dX/X^2=d(1/X)$ has divisor $2P$: over $x=0,\infty$ in the Artin--Schreier coordinate the different exponents are $2,4$ respectively, so $\operatorname{div}(dx)=2P$.
It is locally exact, and hence its corresponding section of the
rank-one sheaf $B^1$ has divisor $P$. Thus
$B^1\simeq\mathcal O_C(P)$ and the theta support is $C-P$.
Here the Frobenius twist is identified with the same equation over
$\mathbb F_2$; no choice of a twist over a nonperfect field is used.

The field presentation is explicit. Over $\mathbb F_4=\mathbb F_2(u)$,
putting $w=v/u^2$ gives $w^2+w=u^2$. Its trace to $\mathbb F_2$ is
$u^2+u=1$, so the second quadratic is irreducible. The relation
$u^3=1$ gives $u^5+u=1$, proving $R\in C(k)$.

Define
\begin{align*}
 A(X)={}&u(v+1)(X^6+X^3)+u^2vX^5+uX^4
                 +(uv+1)X^2+uX+u^2,\\
 B(X)={}&X^4+uX^3+X+1,\qquad F=A(X)+B(X)Y.
\end{align*}
Direct polynomial reduction in the displayed field gives
\begin{equation}
 A(X)^2+X^2A(X)B(X)+(X^5+X)B(X)^2=(X+u)^{13},
 \label{eq-theta-example-pr-1}
\end{equation}
and
\begin{equation}
 F(R)=0,\qquad F(\iota R)=u\ne0,
 \qquad\iota(X,Y)=(X,Y+X^2).
 \label{eq-theta-example-pr-2}
\end{equation}
The left side of \eqref{eq-theta-example-pr-1} is the norm $F\,\iota(F)$.
As $u\ne0$, the two points over $X=u$ are unramified and distinct.
The two norm identities imply that every finite zero of $F$ is $R$
and that its multiplicity is exactly $13$. There are no finite poles.
At $P$, the term $X^4Y$ has pole order $13$, while every other term
has smaller pole order. Therefore
\begin{equation}
 \operatorname{div}(F)=13R-13P.\label{eq-theta-example-pr-3}
\end{equation}
The class $R-P$ is nonzero: otherwise a rational function with that
divisor would give a degree-one map from a genus-two curve to
$\mathbb P^1$. Since $13$ is prime, \eqref{eq-theta-example-pr-3} proves its exact order.
Also $B^1\otimes L\simeq\mathcal O_C(R)$, so $L\in\Theta_{B^1}$.
Finally, the successive powers of $2$ modulo $13$ are
\[
 1,2,4,8,3,6,12,11,9,5,10,7,
\]
which are all the nonzero residues. For the descent of the
associated cover and its Newton polygon see
Example~\ref{ex:iiib-thirteen}.
\end{proof}

\begin{example}[A theta point of composite order]\leavevmode\clubpenalty=10000\relax\label{ex-theta-fifteen}\ignorespaces
Let $k=\mathbb F_2[z]/(z^3+z+1)\simeq\mathbb F_8$, and let
\begin{equation}
 C/k:\quad Y^2+X^2Y=X^5+(z+1)X^3+X,\qquad
 P=\infty,\qquad R=(z^2,z).
 \label{eq-theta-example-ce-1}
\end{equation}
Then $C$ has genus two and $2$-rank one. The class
$M=\mathcal O_C(R-P)$ has exact order $15$, and its Frobenius twist
$M^{(1)}$ lies on the Raynaud theta divisor of $C$. \end{example} \sourcecredit{The inputs are \citet[Proposition~3.3 and Theorems~3.4--3.5, pp.~14--15]{ThetaBoxallHyperelliptic}; \citet[Lemma~2.6, p.~712]{ThetaPZ}.} \paragraph{Proof outline.} An explicit principal divisor will certify torsion, as in the classical hyperelliptic function-space approach; compare Boxall \cite[Proposition~3.3 and Theorems~3.4--3.5, pp.~14--15]{ThetaBoxallHyperelliptic}. The norm identity gives \(15(R-P)\), but exact order also requires excluding its proper divisors. Riemann--Roch and the norm coefficients exclude those possibilities and identify the required theta translate.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-fifteen:proof}
The reciprocal coordinate $x=1/X$, $y=Y/X^2$ gives
$y^2+y=x^3+(z+1)x+x^{-1}$. Its two poles have orders $3$ and $1$,
so the genus is two and the $2$-rank is one, by the Artin--Schreier genus and rank formulas
\cite[Lemma~2.6, p.~712]{ThetaPZ}. The point $P$ is the unique point
above $X=\infty$, with pole orders $2$ and $5$ for $X$ and $Y$.
As in Example~\ref{ex-theta-thirteen}, $\operatorname{div}(dX/X^2)=2P$; consequently
\begin{equation}
 B^1_C\simeq\mathcal O_{C^{(1)}}(P^{(1)}),\qquad
 \Theta_C=C^{(1)}-P^{(1)}.
 \label{eq-theta-example-ce-2}
\end{equation}
The twist is necessary because the coefficients of \eqref{eq-theta-example-ce-1} are
in $\mathbb F_8$, not all in $\mathbb F_2$.

Define the following polynomials over $k$:
\begin{align*}
 A(X)={}&z+(z+1)X+(z^2+z)X^2+(z^2+z+1)X^3\\
        &+(z^2+z)X^4+(z^2+1)X^6+(z^2+z+1)X^7,\\
 B(X)={}&1+(z+1)X+z^2X^2+(z^2+z)X^3\\
        &+(z^2+z+1)X^4+X^5,\qquad F=A+BY.
\end{align*}
Reduction modulo $z^3+z+1$ gives the exact identities
\begin{align}
 A^2+X^2AB+(X^5+(z+1)X^3+X)B^2&=(X+z^2)^{15},
 \label{eq-theta-example-ce-3}\\
 F(R)=0,\qquad F(\iota R)&=z\ne0,
 \quad\iota(X,Y)=(X,Y+X^2).
 \label{eq-theta-example-ce-4}
\end{align}
Since $X=z^2$ is unramified, the norm
identity proves that the only finite zero of $F$ is $R$, with
multiplicity $15$. There are no finite poles. The leading term
$X^5Y$ has pole order $15$ at $P$, while $A$ has pole order at
most $14$. Thus
\begin{equation}
                       \operatorname{div}(F)=15(R-P).
 \label{eq-theta-example-ce-5}
\end{equation}

The class is nonzero, since a principal divisor $R-P$ would make
$C$ rational. Order $3$ is excluded by
$h^0(3P)=h^0(2P)=2$, because $2P$ is canonical. To exclude order
$5$, a function with divisor $5(R-P)$ would lie in
\[
 H^0(C,\mathcal O(5P))=\langle1,X,X^2,Y\rangle.
\]
Its $Y$ coefficient would be nonzero; after scaling it would be
$Y+a_2X^2+a_1X+a_0$. Its norm has coefficient $1$ at $X$, whereas
the monic polynomial $(X+r)^5$, $r=X(R)=z^2$, has coefficient
$r^4=z\ne1$ there. This is a contradiction. The only remaining
divisor of $15$ is $15$, proving the exact order. Equation \eqref{eq-theta-example-ce-2} puts the twisted class on the theta divisor.
\end{proof}

\begin{example}[An ordinary fiber at order 4159]\leavevmode\clubpenalty=10000\relax\label{ex-theta-large}\ignorespaces
Let $C/\mathbf F_2$ be the smooth projective model of
\begin{equation}
                  y^2+y=x+x^{-1}+(x-1)^{-1}.
 \label{eq-theta-example-lw-10}
\end{equation}
It is ordinary of genus two.  Its Raynaud theta support contains
at least four $\mathbf F_{128}$-rational points of exact order
$4159$.  Moreover
$\langle2,-1\rangle=(\mathbf Z/4159)^\times$. \end{example} \sourcecredit{The inputs are \citet[Lemma~2.6, p.~712]{ThetaPZ}; \citet[Theorem~19.1(b), pp.~40--41]{ThetaMilne}; \citet[Lemma~5.1 and its proof, p.~6]{ThetaPoonenMultiples}.} \paragraph{Proof outline.} The aim is to force theta points into a large prime-order subgroup without constructing their coordinates. The Artin--Schreier formulas \cite[Lemma~2.6, p.~712]{ThetaPZ} and the first two point counts determine Frobenius; Milne's determinant formula \cite[Theorem~19.1(b), pp.~40--41]{ThetaMilne} then computes the Jacobian order. Poonen's Lang-isogeny pullback method \cite[Lemma~5.1 and its proof, p.~6]{ThetaPoonenMultiples} and the Weil bound produce the desired points, while the modular calculation determines their signed doubling orbit.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-large:proof}
There are exactly three simple poles in \eqref{eq-theta-example-lw-10}, at $0,1,\infty$.
The Artin--Schreier genus and $p$-rank formulas give genus two and
$2$-rank two; see \cite[Lemma~2.6, p.~712]{ThetaPZ}.  The three totally ramified points are rational.
For a polynomial model one may put $h=x(x+1)$ and $Y=hy$, obtaining
\begin{equation}
               Y^2+(x^2+x)Y=x^5+x^3+x^2+x.
 \label{eq-theta-example-lw-11}
\end{equation}

There are three points over $\mathbf F_2$, precisely the three
ramified points.  Over
$\mathbf F_4=\mathbf F_2(u)$ with $u^2+u+1=0$, the only nonpole
$x$-values are $u,u^2$.  The right side of \eqref{eq-theta-example-lw-10} at these
values is respectively $u^2,u$, both of trace one to $\mathbf F_2$.
Neither has an Artin--Schreier preimage, so
\begin{equation}
                      \#C(\mathbf F_2)=\#C(\mathbf F_4)=3.
 \label{eq-theta-example-lw-12}
\end{equation}
If $\alpha_1,\ldots,\alpha_4$ are the Frobenius eigenvalues, then
$\sum\alpha_i=0$ and $\sum\alpha_i^2=2$.
The functional equation of the genus-two Weil polynomial
therefore gives
\begin{equation}
                          P(T)=T^4-T^2+4.
 \label{eq-theta-example-lw-13}
\end{equation}
Write $\beta_1,\beta_2$ for the roots of $T^2-T+4$.
The roots of \eqref{eq-theta-example-lw-13} occur in opposite pairs with squares
$\beta_1,\beta_2$.  For odd $m$ the Jacobian point-count formula
\cite[Theorem~19.1(b)]{ThetaMilne} gives
\begin{equation}
 \#J(\mathbf F_{2^m})=(1-\beta_1^m)(1-\beta_2^m)
                   =1-t_m+4^m,
 \quad t_m=\beta_1^m+\beta_2^m.
 \label{eq-theta-example-lw-14}
\end{equation}
The exact recurrence
$t_0=2,\ t_1=1,\ t_m=t_{m-1}-4t_{m-2}$ yields
\[
                  (t_0,\ldots,t_7)=(2,1,-7,-11,17,61,-7,-251).
\]
Consequently
\begin{equation}
                    \#J(\mathbf F_{128})=16636=4\cdot4159.
 \label{eq-theta-example-lw-15}
\end{equation}
Here the relative Frobenius twist has the same model, since the
equation is defined over $\mathbf F_2$. On p.~\pageref{par:iiib-degree-27}
the same curve serves to separate the three rational points
by an odd-degree cover. Here we seek points of odd order
on the theta divisor.

Trial division by the integers from $2$ through
$\lfloor\sqrt{4159}\rfloor=64$ proves that $4159$ is prime.
The following exact modular calculations certify its order condition:
\begin{equation}
\begin{gathered}
 2079=3^3\cdot7\cdot11,\qquad 4158=2\cdot2079,\\
 2^{2079}\equiv1,\quad
 2^{693}\equiv2554,\quad
 2^{297}\equiv1245,\quad
 2^{189}\equiv102\pmod{4159}.
\end{gathered}
 \label{eq-theta-example-lw-16}
\end{equation}
They imply $\operatorname{ord}_{4159}(2)=2079$.
This order is odd, so $-1\notin\langle2\rangle$ and
$\langle2,-1\rangle$ has order $4158$.

Set $G=J(\F_{128})$, $H=G[4159]$, so $[G:H]=4$. Factor the étale Lang isogeny $\Phi-1$ of $J$ through $J/H$, and pull the resulting isogeny $J/H\to J$ back by $i_B$. The resulting degree-four cover $Y\to X$ is geometrically connected. Indeed a proper geometric monodromy subgroup would give a lift of the Abel curve through a nontrivial intermediate étale isogeny. Translating over the algebraic closure to base the Abel map at zero, the universal property of $J$ would then give a section of that isogeny as a homomorphism. Its degree would divide one. Thus $Y$ has genus five by Riemann--Hurwitz. For $t\in J(\F_{128})$, a lift $v$ through the Lang isogeny satisfies $\Phi(v)-v=t$. Its image mod $H$ is rational exactly when $t\in H$, in which case the entire four-point fiber is rational. The number of rational theta points in $H$ is therefore $\#Y(\F_{128})/4\ge(129-10\sqrt{128})/4>3$. Since Frobenius is bijective on $H^1(\mathcal O_C)$ for this ordinary curve, $H^0(B)=0$, so the origin is absent. Each of the points has exact order $4159$.
\end{proof}

\begin{corollary}[Prime powers on the ordinary example]\leavevmode\clubpenalty=10000\relax\label{cor-theta-inert}\ignorespaces
On the curve of Example~\ref{ex-theta-large}, let $n=\ell^r$ for an odd prime $\ell$ and suppose $\langle 2,-1\rangle=(\Z/n)^\times$. If a theta point has exact order $n$, then $\ell$ is $3$, $5$, or is congruent to $1,2,4,8$ modulo $15$.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~1.3 and Corollaries~1.4, 1.7, pp.~4536--4537]{ThetaBoxallGrant}.} \paragraph{Proof outline.} Inertness enlarges the scalar ring on the prime-adic Tate module. Signed generation then forces a nonzero primary point to have an orbit too large for the genus-two translate-intersection bound; compare the Abel--Jacobi difference method of Boxall--Grant \cite[Theorem~1.3 and Corollaries~1.4, 1.7, pp.~4536--4537]{ThetaBoxallGrant}. The unramified quadratic module calculation makes this contradiction explicit, and quadratic reciprocity identifies the residue classes.

\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-inert:proof}
Suppose $\ell$ is inert in $\mathbb Q(\sqrt{-15})$, so that $Q(T)=T^2-T+4$ is irreducible modulo $\ell$. By the characteristic polynomial in Example~\ref{ex-theta-large}, the square $\Phi$ of arithmetic power Frobenius satisfies $Q(\Phi)=0$ on the odd Tate module. The unramified quadratic integer ring $\mathcal O=\Z_\ell[T]/Q$ thus acts there. The module is free of rank two over $\mathcal O$, since it is finitely generated and torsion free (every nonzero scalar is a unit times a power of $\ell$). Write $R=\mathcal O/\ell^r$ and $\beta=T\bmod\ell^r$. A point $z$ of exact order $n$ has a unit coordinate in $R^2$, so $Rz$ has cardinality $n^2$ and $R\to Rz$ is injective.
 
Put $h=(\ell-1)/2$. The signed generation assumption and cyclicity of $(\Z/\ell^r)^\times$ imply that $4$ has order $h\ell^{r-1}$, since squaring the generators gives precisely the subgroup of squares. In the residue field $\F_{\ell^2}$ the norm of $\beta$ is $4$, and the norm kernel on $H_1=\langle\bar\beta,-1\rangle$ contains $-1$. If the kernel had order two, $H_1$ would have order $2h$ and would equal the unique subgroup $\F_\ell^\times$ of that order. Irreducibility rules this out. Thus $|H_1|\ge 2(\ell-1)$. On lifting to $H_r=\langle\beta,-1\rangle\subset R^\times$ the norm image grows by $\ell^{r-1}$. More explicitly $\operatorname{ord}(\beta)/\operatorname{ord}(\bar\beta)$ is a power of $\ell$ divisible by $\ell^{r-1}$ since the norm of $\beta$ is $4$ and $\operatorname{ord}(\bar\beta)$ is prime to $\ell$. Adjoining $-1$ multiplies the two orders by the same factor: in either local ring the only square roots of one are $\pm1$. Hence $|H_r|\ge 2(\ell-1)\ell^{r-1}$.
 
Riemann--Roch and $B^2=\omega_X$ give $\Theta=-\Theta$. A theta point $z$ puts the entire signed Frobenius orbit $A=H_rz$ on $\Theta$. By Lemma~\ref{lem-theta-differences}, counting pairs in $Rz$ gives $|A|(|A|-1)\le 2(n^2-1)$. The lower bound violates this estimate, since $2(\ell-1)(2\ell-3)>2\ell^2$ for every inert odd prime $\ell\ge7$. Finally the discriminant $-15$ has split residue classes $1,2,4,8$ modulo $15$, by quadratic reciprocity.
\end{proof}

\begin{example}[A theta point of order seven]\leavevmode\clubpenalty=10000\relax\label{ex-theta-seven}\ignorespaces
Over $\F_4=\F_2(u)$ with $u^2+u+1=0$, consider the smooth model of
\[
 Y^2+X^2Y=f(X),\qquad f=X^5+X^4+uX^3+u^2X^2+uX+u.
\]
Write $W$ for the point at infinity and $R=(1,u)$. The twist of $[R-W]$ is a theta point of exact order seven. \end{example} \sourcecredit{The inputs are \citet[Lemma~2.6, p.~712]{ThetaPZ}.} \paragraph{Proof outline.} The Artin--Schreier model first identifies the genus and two-rank by Pries--Zhu \cite[Lemma~2.6, p.~712]{ThetaPZ}. To obtain exact torsion, the explicit norm isolates one branch with divisor \(7(R-P)\). A differential calculation identifies the theta characteristic, so the divisor calculation places the point on the correct translate.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-seven:proof}
Substituting $X=u/t$, $Y=u^2t^{-2}(y+u)+u^2$ identifies the function field with $y^2+y=ut^3+t+u/t$. The pole orders $3,1$ give genus two and $2$-rank one \cite[Lemma~2.6, p.~712]{ThetaPZ}. Above infinity in the $X$-coordinate, $X,Y$ have pole orders two and five. On the affine curve the only possible singular abscissa is zero, where $f'(0)=u\ne0$. The function $F=(X+u)Y+X$ has a single pole of order seven, and its norm down to $\F_4(X)$ is
\[
 X^2+X^3(X+u)+(X+u)^2 f(X)=(X+1)^7.
\]
At the two points above one it has values $0,u^2$, so its divisor is $7(R-W)$. The class of $R-W$ is nonzero since a genus-two curve has no degree-one function. The differential $d(1/X)=dX/X^2$ is exact and regular with no finite zero: away from zero $X$ is an étale coordinate and at zero one has $dX/X^2=dY/f'(X)$. Its divisor is $2W$, and it therefore trivializes $B$ away from $W^{(1)}$ with a simple zero there. Hence $B([R-W]^{(1)})$ is the effective line bundle of $R^{(1)}$.
\end{proof}

\begin{example}[A fiber excluding all primitive-root primes]\leavevmode\clubpenalty=10000\relax\label{ex-theta-primitive}\ignorespaces
Take the smooth proper model of
\begin{equation}
 \begin{split}
 k&=\mathbb F_2[t]/(M(t)),\quad
 M(Z)=Z^{38}+Z^{14}+Z^{10}+Z^9+Z^8+Z^5+Z^2+Z+1,\\
 d&=t^3+1,\qquad
 C:\ y^2+y=A(u)^3,\qquad
 A(u)=(u^2+t^2u+t)/d.
 \end{split} \label{eq-theta-example-p-1}
\end{equation}
For its locally exact differential theta divisor $\Theta$, there is no
odd prime $\ell$ with $\operatorname{ord}_\ell(2)=\ell-1$ and
$\Theta\cap J_C[\ell](\bar k)\ne\{0\}$. This holds geometrically;
number-field GRH cannot change it. Section~\ref{sec:iiib-one-fibre}
uses the two maps below to decide the primitive-rank question
for every odd conductor on this same fibre.

\end{example} \sourcecredit{The inputs are \citet[Theorem~1.3 and Corollaries~1.4, 1.7, pp.~4536--4537]{ThetaBoxallGrant}.} \paragraph{Proof outline.} The elliptic quotients make Frobenius scalar on odd torsion, turning the primitive-root condition into a long theta orbit. The genus-two difference bound, in the tradition of Boxall--Grant \cite[Theorem~1.3 and Corollaries~1.4, 1.7, pp.~4536--4537]{ThetaBoxallGrant}, reduces the possible primes to a finite list. Only one listed prime has the required order, and an explicit repeated-difference calculation excludes it.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-primitive:proof}
Rabin's irreducibility test gives
$Z^{2^{38}}=Z$ modulo $M$ and
$\gcd(M,Z^{2^2}-Z)=\gcd(M,Z^{2^{19}}-Z)=1$.
Thus $k$ is the stated field and $d\ne0$. Reduction of the
Artin--Schreier polynomial by even powers leaves leading odd term
$(t^2/d^3)u^5$. There is a unique point $P$ at infinity, the genus
is two, and $K_C\sim2P$. The one-pole Artin--Schreier curve has
two-rank zero (equivalently, Cartier on the basis $du,u\,du$ has
stable rank zero). Hence $J_C[2](\bar k)=0$ and the unique geometric
theta characteristic is $\mathcal O(P)$. In characteristic two
the bundle of locally exact differentials is this theta characteristic,
so its theta divisor is $\Theta=C-P$. With relative Frobenius this
statement is on $C^{(1)}$; the same equations with coefficients squared
and the same scalar Frobenius give exactly the argument below.
In particular it is symmetric
and contains zero.

Put $B(u)=(tu^2+u+t^2)/d$. There are two maps to
$E:y^2+y=x^3$, given by $(A(u),y)$ and
$(B(u),y+(u^3+1)/d)$. Their equations follow from
\[
 (u^2+t^2u+t)^3+(tu^2+u+t^2)^3
 =d(u^3+1)^2+d^2(u^3+1).
\]
Their joint map is birational onto its image, since $u=B+tA$.
The image, whose normalization has genus two, cannot lie in an
elliptic translate in $E^2$; thus $J_C\to E^2$ is an isogeny.
Both maps take $P$ to zero. The duplication formula on $E$ is
$[2](x,y)=(x^4,y^4+1)$, so its fourth-power Frobenius is $[-2]$.
It follows that the $k$-Frobenius of $J_C$ is $[-2^{19}]$.
Indeed composing the difference with the isogeny gives zero,
and a homomorphism from a connected abelian variety into a finite
kernel is zero. 

A nonzero difference in $J_C$ has at most two ordered representations
as a difference of points on $\Theta$. For if
$R_1-S_1=R_2-S_2\ne0$, then
$R_1+S_2\sim R_2+S_1$. Either the effective divisors coincide,
which gives the same representation, or they belong to the unique
degree-two hyperelliptic pencil. The latter determines the sole
alternative representation $(\iota S_1,\iota R_1)$.

Suppose a primitive-root prime $\ell$ and a nonzero
$L\in\Theta[\ell]$ existed. Since the theta divisor is defined over
$k$ and symmetric, it contains $hL$ for
$h\in H=\langle2^{19}\rangle\subset\mathbb F_\ell^\times$.
Write $e=\gcd(\ell-1,19)$ and $m=(\ell-1)/e$.
It contains these $m$ distinct points and zero. Counting their
ordered nonzero differences in the cyclic subgroup gives
\begin{equation}
 m(m+1)\le2(\ell-1). \label{eq-theta-example-p-2}
\end{equation}
If $e=1$, this forces $\ell\le2$, impossible. If $e=19$,
it forces $m\le37$, hence $\ell\le704$ and
$\ell\equiv1\pmod{19}$. Exhaustive trial division of the eighteen
integers $19m+1$ with $m=2,4,\ldots,36$ gives exactly
\[
\begin{array}{c|rrrrrr}
 \ell&191&229&419&457&571&647\\ \hline
 \operatorname{ord}_\ell(2)&95&76&418&76&114&323.
\end{array}
\]
Only $419$ remains. Here $g=2^{19}\bmod419=119$, and $H$ contains
\[
 (g^0,g^{11})=(1,418),\quad
 (g^{19},g^{20})=(71,69),\quad
 (g^9,g^8)=(350,348).
\]
These are three distinct ordered pairs with the same nonzero
difference $2$ modulo $419$, contradicting Lemma~\ref{lem-theta-differences}.
\end{proof}

\begin{corollary}[The prime three on nonordinary curves]\leavevmode\clubpenalty=10000\relax\label{cor-theta-three}\ignorespaces
For every nonordinary genus-two curve over an algebraically closed field of characteristic two, every étale cyclic triple cover has ordinary Prym.
\end{corollary}
\sourcecredit{Ozman and Pries \cite[Example~9.4, p.~475]{ThetaOP}
attribute this assertion to S.~Nakajima, \emph{On generalized
Hasse--Witt invariants of an algebraic curve} (1983), \S6,
their reference~[16].}
\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-three:proof}
Nonordinarity makes Frobenius on $H^1(\mathcal O_C)$ nonbijective. Hence $H^0(B)\ne0$, so $B$ is the bundle of a point $W$ with $2W\sim K_X$. If a nonzero point of order three lay on theta, $3(R-W)$ would be principal for some $R\ne W$. A function with unique pole of order three at $W$ is impossible: Riemann--Roch gives $h^0(3W)=2=h^0(2W)$. Thus theta avoids all the nontrivial three-torsion. The eigenspace argument of Theorem~\ref{thm-theta-density} makes the Prym ordinary.
\end{proof}
 
\section{All odd conductors on a supersingular pencil}
\label{sec-theta-pencil}

For a cyclic étale cover of degree $n$, the primitive factor is the
isogeny summand of its Jacobian on which the deck characters have exact
order $n$. When $n$ is prime this is the Prym. In this section all covers
and torsion points may be defined over an algebraic closure. On a perfect
field the Frobenius twist in the definition of $B$ transports the
coefficients by a field automorphism. We use the Abel curve and its
theta characteristic on the corresponding twist. Squaring the parameter
permutes each finite field in the counts below.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-theta-pencil}\ignorespaces
For $t\notin\F_4$, let $C_t$ be the smooth projective model of
\[
 y^2+y=\left(\frac{u^2+t^2u+t}{t^3+1}\right)^3 .
\]
Over $\overline{\F_4(t)}$ this is a supersingular genus-two curve whose
Raynaud theta divisor contains no nonzero point of odd order. Every
connected cyclic étale cover of odd degree of this generic curve has
ordinary Prym.

Over $\F_{4^e}$ fewer than $(10e^3)^5$ parameters outside $\F_4$ admit
any nontrivial connected cyclic étale cover of odd degree whose primitive
factor has $2$-rank zero. Thus the proportion having positive primitive
$2$-rank for \emph{every} such cover tends to one. For $e=19$ at least
$274\,787\,348\,304$ parameters have this property. \end{theorem} \sourcecredit{The inputs are \citet[unnumbered theorem, parts~1(c) and~3, p.~787]{ThetaMoretBailly}; \citet[\S1, first exact sequence and Proposition~1(1), pp.~74--75]{ThetaRaynaud}; \citet[\S8.1--8.2]{ThetaOP}; \citet[Theorem~3.29, pp.~17--18]{C5ThetaConradGroupActions}.} \paragraph{Proof outline.}
Moret--Bailly's characteristic-two pencil \cite[unnumbered theorem, parts~1(c) and~3, p.~787]{ThetaMoretBailly} becomes explicit through its two elliptic quotients. Their abscissa-sum relation isolates every odd-torsion incidence at one parameter, proving generic avoidance; Raynaud's character criterion then controls the cyclic primitive factors \cite[\S1, first exact sequence and Proposition~1(1), pp.~74--75]{ThetaRaynaud}. Over finite fields scalar Frobenius and the difference bound restrict the conductors. A refined count of abscissa sums gives the stated numerical estimate.

\begin{proof}
\leavevmode\phantomsection
\label{thm-theta-pencil:proof}
For the conductor bound and the first incidence counts see
\cite[A.80--A.82, pp.~83--87]{IIIBQuartic}. The identification
with Moret--Bailly's linear system is given in
Section~\ref{sec:iiib-one-fibre}.
We give its equations to control how often a given torsion point occurs.
Put $E:Y^2+Y=X^3$, $A=E^2$, $h=t^3+1$. The leading odd term after
Artin--Schreier reduction of the displayed equation is
$(t^2/h^3)u^5$: removing the even powers of degrees $6,4,2$ changes
only coefficients of degree at most three. The single pole of order
five gives genus two, with one rational Weierstrass point $P$ at
infinity. Put $X=(u^2+t^2u+t)/h$. Two maps $f_i:C_t\to E$ are
\[
 f_1=(X,y),\qquad
 f_2=(X+t^{-2},\ y+u/t^2+X/t+t^{-3}).
\]
Indeed for $w=u/t^2+X/t+t^{-3}$ the equation
$u^2+t^2u+t=(t^3+1)X$ gives
$w^2+w=X^2/t^2+X/t^4+t^{-6}$, as required by the second elliptic
equation. Both maps extend by properness and send $P$ to $0_E$.
They have degree two: the coordinate $X$ determines $u$ up to the
two roots of a separable quadratic, and either elliptic ordinate
then recovers $y$. The automorphism $u\mapsto u+t^2$, $y\mapsto y$
fixes $f_1$ and negates $f_2$; composing it with $y\mapsto y+1$
fixes $f_2$ and negates $f_1$.

Let $v=(f_{1,*},f_{2,*}):J_{C_t}\to E^2$ and let
$w=(f_1^*,f_2^*):E^2\to J_{C_t}$ be the sum of the two pullbacks.
The diagonal composites are $[2]$. The cross composites
$f_{i,*}f_j^*$ vanish: the involution fixing $f_i$ and negating
$f_j$ equates the composite with its negative. Its image is
connected and killed by two. Hence $vw=[2]$ on $E^2$.
Equal dimensions show both maps are isogenies and their degrees
are powers of two. In particular $v$ identifies all odd torsion,
and $J_{C_t}$ is supersingular. Its unique geometric theta
characteristic is $\mathcal O(P)$, since $2P$ is canonical and there
is no nonzero geometric $2$-torsion. Its Raynaud theta divisor
is $T=C_t-P$.

A nonzero theta point of odd order maps to a pair of finite elliptic
points $(R,S)$ satisfying $x(R)+x(S)=t^{-2}$. Indeed a pole of either
abscissa occurs only at $P$, which maps to $(0_E,0_E)$.
The two abscissas recover the unique $t$ in the algebraic closure.
Hence at most $n^4-1$ parameters can meet the nonzero $n$-torsion
of $T$ for fixed odd $n>1$, and all those parameters are algebraic
over $\F_4$. The transcendental generic parameter avoids every such incidence.

For clarity, the primitive-character criterion follows by writing
the pushforward of the structure sheaf of the cyclic cover as
$\bigoplus_{j\bmod n} M^j$, where $M$ has exact order $n$.
Frobenius permutes the character spaces $H^1(M^j)$ by $j\mapsto2j$.
Every nontrivial space has dimension one by Riemann--Roch in genus two.
The exact sequence defining $B$ shows that a Frobenius arrow on this
orbit is zero precisely when its character lies on theta
\cite[\S8.1--8.2]{ThetaOP}. One may equivalently use absolute Frobenius,
in which case the arrows are semilinear. The $2$-rank of each orbit
is the dimension of its Frobenius-stable image. Thus the whole Prym
is ordinary if all nontrivial arrows are nonzero. The primitive factor
has $2$-rank zero precisely when each orbit in
$(\Z/n)^\times$ contains a zero arrow. The generic assertion follows.

Now let $t\in\F_{4^e}\setminus\F_4$. Because $\#E(\F_2)=3$ the
$2$-Frobenius endomorphism of $E$ squares to $[-2]$.
The isogeny over $\F_{4^e}$ shows that Frobenius on $J_{C_t}$ is
$[(-2)^e]$, including on the twist. The Abel curve $T$ is symmetric
and contains zero. Suppose a primitive factor of conductor $n>1$ has
$2$-rank zero. Let
\[
 s=\operatorname{ord}_n(2),\qquad d=\gcd(s,e),\qquad M=\varphi(n)/d .
\]
Each of the $\varphi(n)/s$ primitive doubling orbits in its character
subgroup meets $T$. In each orbit, $2^e$ preserves $T$ by Frobenius
and symmetry, so at least $s/d$ distinct characters lie on $T$.
Including zero gives $M+1$ points in a cyclic subgroup of order $n$.
Lemma~\ref{lem-theta-differences} bounds each nonzero difference by
two representations, giving
\[
 M(M+1)\le 2(n-1),\qquad n<10e^3.
\]
For the second inequality use $\varphi(n)\ge (2/3)n^{5/6}$ for odd
$n$: $(\ell-1)^6\ge\ell^5$ for $\ell\ge5$, this ratio increases
on prime powers, and the prime $3$ contributes at least
$2/3$ to $\varphi(n)/n^{5/6}$. Now $d\le e$ and
$(9/2)^{3/2}<10$. Summing the elementary incidence bound $n^4-1$
over odd $3\le n<10e^3$ proves the asserted polynomial bound. The
number of admissible parameters is $4^e-4$ for $e>1$.

For the sharper finite count let $J_4(n)=n^4\prod_{\ell\mid n}
(1-\ell^{-4})$ be the number of vectors of exact order $n$ in
$(\Z/n)^4$. Each bad parameter of conductor $n$ uses at least $M$
of these points on the image $v(\Theta_t)\subset E^2$. Distinct parameters use disjoint
sets, so the number is at most $\lfloor J_4(n)/M\rfloor$.
For $e=19$ test the odd integers below $68\,590$ by factoring $n$,
starting $s=\varphi(n)$ and repeatedly dividing $s$ by prime
divisors $r$ whenever $2^{s/r}=1\pmod n$. The inequality for $M$
leaves exactly
\[
 191,229,361,419,457,571,573,647,687,955,1083,1257,1371.
\]
For a more discriminating test, put $U=\langle2,-1\rangle$ and
$H=\langle2^{19},-1\rangle$ in $(\Z/n)^\times$. Symmetry and
Frobenius force theta to contain a full coset of $H$ in every coset
of $U$. Normalize one primitive theta point to $1$ by selecting
it as the generator of the cyclic group. Enumerate all choices
of one $H$-coset inside each $U$-coset, starting with $H$ in $U$.
Reject a partial choice whenever its union with $\{0\}$ contains
three representations of any nonzero difference. This is exhaustive
because adjoining packets preserves a violation. Here are details of the difference test from
\cite[A.85, pp.~91--92]{IIIBQuartic} and
\cite[B.23, pp.~116--119]{IIIBAOneCont}.
In the order of the thirteen candidates above the largest
multiplicities of a nonzero difference in \(\{0\}\cup H\) are
\[
 2,2,4,6,2,4,10,6,4,30,4,2,4 .
\]
Thus nine orders cannot occur even once on theta.
For \(1257\) the two \(U\)-cosets must each contribute a
packet of \(22\) units, eleven in each nonzero class modulo
three by symmetry. They force \(2\cdot22\cdot21=924\)
ordered differences divisible by three, exceeding
\(2(1257/3-1)=836\). For \(457\) use the six \(U\)-cosets
in order of least positive representative \(1,3,5,7,13,31\).
Keep \(H\) in the first. Of the nineteen packets in each
remaining coset, respectively \(17,19,17,18,18\) pass the
test with \(\{0\}\cup H\). Starting at that set, adjoin
each possible packet from the next coset to each surviving
choice and recount the differences. The numbers of choices
after one through six cosets are \(1,17,226,879,262,0\).
Thus the test leaves
exactly $191$ and $229$. Here $M=10,12$, respectively. Using
$\lfloor J_4(n)/M\rfloor$ for those two bounds the number of bad
parameters by $362\,257\,876$.

The alternative elliptic maps above give a sharper count. Fix one
of these primes $\ell$ and put $N=\ell^2-1$. The $N$ nonzero points
of $E[\ell]$ give $N/2$ distinct abscissas; the involution $[-1]$
is the sole ambiguity. An \emph{unordered} pair of distinct abscissas
recovers $t$ from its sum. Let $h_\ell$ be the number of solutions
of $a^2=-1$ in $\F_\ell$. Call the unordered pair special if it is
represented by $(R,aR)$ for such an $a$. There are $Nh_\ell/8$
special pairs: the two independent signs and the swap give eight
distinct ordered representatives with coordinates in $E[\ell]$.
The remaining $N(N-2-h_\ell)/8$ are ordinary unordered pairs.

In the image of any cyclic subgroup with generator $(R,S)$ that
contributes primitive theta points, both coordinates are nonzero and
$x(R)\ne x(S)$. This follows from any contributing nonzero multiple,
since $\ell$ is prime. The full subgroup has one type: either
$S=aR$ with $a^2=-1$, or no nonzero multiple has that relation even
after independent signs or swapping. Two primitive multiples with
the same ordered abscissas differ by a common sign. A swap can give
two additional multiples only if $S=aR$ and $a^2=\pm1$. The case
$a^2=1$ gives equal abscissas, which is excluded. Thus each unordered
pair accounts for at most two of the $M$ theta points in the ordinary
case, or four in the special case. A bad parameter of either type uses
respectively at least $\lceil M/2\rceil$ or $\lceil M/4\rceil$
unordered pairs, and two distinct parameters cannot share a pair.
The resulting two-class bounds, summed for each prime, are
$33\,267\,936$ for $191$ ($h_{191}=0$) and
$57\,290\,700$ for $229$ ($h_{229}=2$). Subtracting their
sum and the four excluded parameters from $4^{19}$ proves the
stated bound. The finite enumeration uses the full conductor
interval, the necessary packet choices, and both incidence counts.
The count is of parameters, and the degree-one cover has deliberately
been excluded since its Jacobian already has $2$-rank zero.
\end{proof}

\subsection{An alternative finite count using elliptic automorphisms}
\label{sec-theta-pencil-quaternion-count}
Over \(\mathbf F_{4^{19}}\), the conductor reduction in
Theorem~\ref{thm-theta-pencil} leaves only \(191\) and \(229\).
A quaternion action on pairs of elliptic torsion points gives a
second bound for the number of exceptional parameters.

The characteristic-two pencil is due to Laurent Moret--Bailly
\cite[unnumbered theorem, parts~1(c) and~3, p.~787]{ThetaMoretBailly}.
The finite-group orbit count uses Frobenius's fixed-point averaging
identity, in the formulation and double-counting proof of
\citet[Theorem~3.29, pp.~17--18]{C5ThetaConradGroupActions}.
The following argument applies it to the two elliptic quotients.

\paragraph{Proof outline.} The two elliptic maps recover the parameter from an abscissa sum. We preserve that sum with a common quaternion action, independent signs and factor interchange, then adjoin the finite-field Frobenius scalar. Counting fixed vectors gives orbit bounds, and distinct parameter fibers contain disjoint orbits.

\begin{proof}[A quaternion-orbit proof of the numerical bound]
\leavevmode\phantomsection
\label{sec-theta-pencil-quaternion-count:proof}
Use the two maps from the pencil to
\(E:Y^2+Y=X^3\), and the induced isogeny on odd torsion already
proved above. A nonzero theta point gives a nonzero vector
\(v=(Q_1,Q_2)\in E[\ell]^2\), with both coordinates finite, and
\[
 c(v):=x(Q_1)+x(Q_2)=t^{-2}.
\]
The parameter \(t\) is uniquely recovered from \(c(v)\).
We shall count stable fibers of \(c\) by a finite group action on
the constant surface, without requiring that every point in such a
fiber be a theta point.

The eight automorphisms
\[
 \alpha_{r,s}(X,Y)=(X+r,Y+r^2X+s),\qquad
 r\in\mathbf F_4,\qquad s^2+s=r^3,
\]
preserve the elliptic equation: \(r^4=r\) gives
\[
 (Y+r^2X+s)^2+(Y+r^2X+s)
 =X^3+rX^2+r^2X+r^3=(X+r)^3.
\]
For \(r\ne0\), their square is \([-1]\), because the second
application adds \(r^3=1\) to \(Y\). For distinct nonzero
\(r,r'\), the difference between the two composition constants
is \(r^2r'+(r')^2r=rr'(r+r')=1\). Thus they form the
quaternion group \(Q_8\), with center \(\{1,[-1]\}\).

Let \(\mathcal S\) act on \(E^2\) through the common diagonal
\(Q_8\)-action, the independent signs on its factors, and factor
interchange. Every element preserves \(c\): the common abscissa
translation adds \(r+r=0\), signs preserve abscissas, and
interchange preserves their sum. For an odd prime \(\ell\),
write \(V_\ell=E[\ell]^2\cong\mathbf F_\ell^4\), and choose
\(1,I,J,K\) representing \(Q_8/\{\pm1\}\) on the
two-dimensional elliptic torsion space. The distinct elements of
\(\mathcal S\) have the following normal forms:
\[
 \begin{pmatrix}\epsilon_1A&0\\0&\epsilon_2A\end{pmatrix}
 \quad\text{or}\quad
 \begin{pmatrix}0&\epsilon_1A\\\epsilon_2A&0\end{pmatrix},
 \qquad
 A\in\{1,I,J,K\},\quad\epsilon_1,\epsilon_2\in\{\pm1\}.
\]
Hence \(\#\mathcal S=32\), and its scalar subgroup is precisely
\(\{\pm1\}\). The matrices \(I,J,K\) have square \(-1\)
and characteristic polynomial \(Z^2+1\): elliptic automorphisms
preserve the Weil pairing and thus have determinant \(1\), while
Cayley--Hamilton together with \(A^2=-1\) forces their trace
to be zero.

The normal forms give the complete fixed-space count. Besides the
identity, two block-diagonal sign changes and eight block-interchange
elements are noncentral involutions with fixed dimension \(2\).
The central \(-1\) has fixed dimension \(0\). The other twenty
elements have square \(-1\) and characteristic polynomial
\((Z^2+1)^2\). Therefore
\[
 \begin{array}{c|ccc}
 \text{fixed dimension on }V_\ell&4&2&0\\\hline
 \text{number of elements of }\mathcal S&1&10&21
 \end{array}
\]
for the two primes under consideration.

On \(E\), the \(\mathbf F_4\)-Frobenius equals \([-2]\).
It follows that multiplication by \(2^{19}\) sends
\(c(v)\) to \(c(v)^{4^{19}}\). Thus every fiber with
\(c=t^{-2}\in\mathbf F_{4^{19}}\) is stable under
\[
 \mathcal G_\ell=\langle\mathcal S,[2^{19}]\rangle
 \quad\text{on }V_\ell\setminus\{0\}.
\]
Every bad parameter of conductor \(\ell\) has a nonempty such
fiber, and that fiber contains a full \(\mathcal G_\ell\)-orbit.
Distinct parameters contain disjoint orbits, because the square map
is injective on the coefficient field. It is harmless to count also
orbits of vectors for which \(c\) is undefined, or for which the
fiber contains no theta point: these only enlarge the upper bound.

For \(\ell=191\), the scalar
\(2^{19}\equiv184\equiv-7\pmod{191}\) has order \(5\).
It commutes with \(\mathcal S\) and has trivial intersection with
it, so \(\#\mathcal G_{191}=160\). Every eigenvalue of an
element of \(\mathcal S\) has order dividing \(4\). Multiplying
by a nontrivial scalar of order \(5\) therefore creates no fixed
vectors. The fixed-dimension distribution on \(V_{191}\) is
\((1,10,149)\), in dimensions \((4,2,0)\).

For \(\ell=229\), the scalar
\(2^{19}\equiv107\pmod{229}\) has square \(-1\) and order
\(4\). Thus \(\mathcal G_{229}=\mathcal S\sqcup107\mathcal S\)
has order \(64\). Among the new coset's elements, the twenty
arising from the order-four elements of \(\mathcal S\) acquire
fixed dimension \(2\), since their two eigenvalues \(\pm107\)
each have multiplicity \(2\). The other twelve acquire no fixed
vectors. The full fixed-dimension distribution is \((1,30,33)\).

The elementary orbit-counting identity follows by counting pairs
\((g,v)\) with \(gv=v\), first by group elements and then by
orbits. Since a fixed space of dimension \(d\) contributes
\(\ell^d-1\) nonzero vectors, it gives
\begin{align*}
 \#\bigl((V_{191}\setminus\{0\})/\mathcal G_{191}\bigr)
  &=\frac{191^4-1+10(191^2-1)}{160}
    =8\,320\,176,\\
 \#\bigl((V_{229}\setminus\{0\})/\mathcal G_{229}\bigr)
  &=\frac{229^4-1+30(229^2-1)}{64}
    =42\,994\,245.
\end{align*}
The number of bad parameters is consequently at most
\(51\,314\,421\). This proves, within the same numerical clause,
\[
 4^{19}-4-51\,314\,421
 =274\,826\,592\,519
 >274\,787\,348\,304.
\]

\end{proof}

\subsection{One fibre on which the primitive rank is always positive}
\label{sec:iiib-one-fibre}

Return to the curve of Example~\ref{ex-theta-primitive}.
Over \(\bar k\) every connected cyclic étale cover of odd
degree \(n>1\) has primitive factor of positive \(2\)-rank.
Thus we can specify one of the parameters counted by
Theorem~\ref{thm-theta-pencil}. Over \(k\) and its finite
extensions the answer to the class-number question is quite
different, as we shall see in Section~\ref{sec:iiib-191}.
The example says nothing against allowing \(n=1\) in the geometric
question. Its own Jacobian has \(2\)-rank zero.

\paragraph{The two pairs of maps.}
The maps in the example also exhibit the pencil of
\citet[theorem, parts 1(c) and 3, p.~787, and Lemmas~2--4,
pp.~788--790]{ThetaMoretBailly} as a linear system on \(E^2\).
Here we use the calculation of
\cite[A.80--A.82, pp.~83--87]{IIIBQuartic}. Let \(t\) vary
outside \(\F_4\), and use the abscissas \(x=A(u)\), \(z=B(u)\)
of the example, with ordinates \(y_1,y_2\). The pair in the proof
of Theorem~\ref{thm-theta-pencil} instead has abscissas with
constant sum on each curve. For the present pair, put
\[
 f=\frac{y_2+y_1+1+xz}{z+x^2},\qquad
 D_\infty=E\times\{0_E\}+\Gamma_{F_E},
 \qquad F_E(x,y_1)=(x^2,y_1^2).
\]
The graph of \(F_E\) is a simple pole, since the numerator
restricts to one there. On the other graph, that of \(-F_E\),
the numerator vanishes and cancels the simple denominator.
At \(E\times\{0_E\}\) the pole orders are three and two,
and at \(\{0_E\}\times E\) they are three and four. Thus
\(D_\infty\) is exactly the polar divisor. Its two components
have self-intersection zero and meet in the kernel of \(F_E\),
of length two and supported at the origin.

Substitution gives \(f=t\). Conversely, on eliminating \(y_2\)
from \(f=t\) and the elliptic equations one obtains
\[
 (z+x^2)(z^2+t^2z+t^2x^2+x+t)=0.
\]
Off \(z=x^2\) the second factor gives \(x=A(u)\) with
\(u=z+tx\), and \(y_2\) is determined by \(y_1\).
This gives a reduced irreducible curve there, by the
Artin--Schreier equation in the example. No extra component
of the divisor of zeros occurs on the cancelled graph, since
the second factor there is \(x^4+x+t\). Indeed, writing
\(N=y_2+y_1+1+xz+t(z+x^2)\), the factorization is that of
\(N(N+1)\), and \(N+1=1\) along the cancelled graph.
Neither boundary is a component since \(t\ne0\).
Thus the image divisor \(D_t\) is linearly equivalent to
\(D_\infty\) and has square four. The only geometric base point
is the origin. The two pole coefficients are nonzero everywhere
else on \(D_\infty\), and \(P\) maps to the origin for every \(t\).

The isogeny \(v_t\) induced by this pair has degree two.
Indeed \((v_t)_*\Theta=D_t\) by birationality, and
\(v_t^*(v_t)_*\Theta\) is numerically \((\deg v_t)\Theta\).
For the latter identity the fibre product of the isogeny with
itself is the union, with scheme lengths, of translates by its
kernel. Translation preserves numerical equivalence. The projection
formula gives \(4=D_t^2=(\deg v_t)\Theta^2=2\deg v_t\).
Its kernel is connected since there is no nonzero geometric
two-torsion. In particular the maps together separate geometric
points, and identify odd torsion with that of \(E^2\).

This gives a second way to count incidences. Evaluate the pencil
away from the origin on \(E^2[n]\). Each nonzero point excludes
at most one parameter. For example, at \(e=64\) the number
of parameters avoiding every conductor allowed by the bound is
at least
\[
\begin{aligned}
 &4^{64}-4-
 \sum_{\substack{3\le n<10\cdot64^3\\n\ {\rm odd}}}(n^4-1)\\
 &\qquad=340282354541538070615576657943687331836.
\end{aligned}
\]
At \(e=19\) the sum of \(\lfloor J_4(n)/M\rfloor\) over all
thirteen candidates is \(214\,950\,173\,608\), before excluding
the eleven conductors by differences. This already leaves at
least \(59\,927\,733\,332\) parameters. Both arguments count
parameters, without specifying a single one.

\paragraph{Testing the chosen fibre.}
For the test at the root of \(M(Z)\) in
\eqref{eq-theta-example-p-1} we follow
\cite[A.85--A.86, pp.~91--93]{IIIBQuartic},
\cite[B.23, pp.~55--57]{IIIBAOne} and
\cite[B.23, pp.~116--119]{IIIBAOneCont}.
Only \(n=191,229\) remain. A nonzero point of
\(\Theta[n]\) has the form \([Q-P]\) with \(Q\) finite.
Both elliptic images are finite and killed by \(n\), so we can
test for a common value of \(u\) by polynomial division.

Write \(r_j(X)=x([j]R)\) for \(X=x(R)\) on \(E\). In
\(\F_2(X)\), starting with \(r_1=X\), use
\[
 r_{2j}=r_j^4,\qquad
 r_{2j+1}=X+(r_j+r_{j+1})^{-2}.
\]
Indeed the chords from \([j]R\) to \(\pm[j+1]R\) have slopes
differing by \(1/(r_j+r_{j+1})\). The abscissas obtained differ
by its square and one is \(X\). Reduce each fraction to coprime
terms. For the two odd indices the denominator has only even
exponents. Take its square root \(\psi_n\) by halving them.
The following are the results of the Euclidean algorithm in
\(k[u]\) on \(a=\psi_n(A(u))\) and \(b=\psi_n(B(u))\).
\[
\begin{array}{c|rr|rr|c}
 n&\deg\operatorname{num}r_n&\deg\psi_n&
 \deg a=\deg b&\deg U=\deg V&Ua+Vb\\ \hline
 191&36481&18240&36480&36476&1\\
 229&52441&26220&52440&52436&1
\end{array}
\]
To reproduce the last columns, reduce coefficients modulo
\(M\), start at \((a,1,0),(b,0,1)\), and at each step subtract
the quotient of the first entries times the second row from
the first row, then interchange. Normalize the last nonzero
remainder to one, scaling the other two entries \(U,V\) with it.
The poles of \(r_n\) at finite abscissas are exactly the roots
of its reduced denominator. The two identities rule out a common
root even over \(\bar k\). Thus at these last two conductors
there is no nonzero theta point at all, proving the assertion.

\section{The ordinary quintic locus}
\label{sec-theta-quintic}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-theta-quintic}\ignorespaces
Over an algebraically closed field of characteristic two consider
\[
 C:\ y^2+y=ax+b/x+c/(x+1),\qquad abc\ne0.
\]
This curve has a connected cyclic étale cover of degree five whose
Prym has $2$-rank zero if and only if, for some $d\ne0,1$ and
$t\notin\{0,1,d,d^2\}$,
\[
 a=\frac{d^3(d+1)^3}{(t+d)^3(t+d^2)^2},\qquad
 b=\frac{at^5}{d^2},\qquad c=\frac{a(t+1)^5}{(d+1)^2}.
\]
In each such case the covering curve maps to a supersingular curve of
genus two. The triple $(\beta^2,\beta,\beta)$, where
$\beta^3+\beta+1=0$, satisfies the quintic criterion and admits no
primitive-zero cubic cover. None of the $27$ triples with
$a,b,c\in\F_4^\times$ admits a primitive-zero quintic cover even after
geometric base change. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~8.1, p.~473]{ThetaOP}; \citet[Lemma~2.6, p.~712]{ThetaPZ}.} \paragraph{Proof outline.} Raynaud's Prym criterion, in the formulation of Ozman--Pries \cite[Proposition~8.1, p.~473]{ThetaOP}, turns the rank condition into quintic torsion on theta. The principal-divisor criterion then becomes a norm equation whose coefficients give both directions of the parameterization. A lifted reflection determines the genus-two quotient, and Pries--Zhu's Artin--Schreier rank formula \cite[Lemma~2.6, p.~712]{ThetaPZ} identifies its zero two-rank. Polynomial elimination settles the finite-field examples and exclusions.

\begin{proof}
\leavevmode\phantomsection
\label{thm-theta-quintic:proof}
Write $W_0,W_1,W_\infty$ for the ramification points above the three
simple poles. Each different exponent is two. Riemann--Hurwitz gives
genus two, and the two independent regular logarithmic differentials
$dx/x,dx/(x+1)$ are Cartier-fixed, so the curve is ordinary.
Put $B_0=W_0+W_1-W_\infty$. Then
$\operatorname{div}(dx)=2B_0$, and $\mathcal O(B_0)$ is the
exact-differential theta characteristic: the local generator of exact
differentials has, on the Frobenius twist, half the order of the
corresponding differential upstairs. We identify the curve with the
absolute-Frobenius notation over a perfect field as above.
The divisor $B_0$ is not effective up to equivalence. In fact, if
$B_0\sim R$, then $2R$ is canonical and $R$ is one of the three
ramification points. For $R=W_0,W_1$ this would equate two distinct
degree-one divisors; for $R=W_\infty$ it would put $W_0+W_1$ in
the hyperelliptic pencil. Neither is possible.
Doubling permutes the four nontrivial quintic characters transitively.
By the character calculation in the preceding proof, the required
cover exists exactly when $[R-B_0]$ has order five for some $R$.
Such $R$ is unramified: the class of each $W_i-B_0$ is $2$-torsion.

Put $h=x(x+1), v=hy$ and
\[
 v^2+hv=F=ax^5+(a+b+c)x^3+cx^2+bx.
\]
The basis $h^{-2},xh^{-2},vh^{-3},xvh^{-3}$ of $L(5B_0)$ follows
from orders $8,6,7,5$ at infinity, pole bounds at the two finite
ramification points, and Riemann--Roch. Here $x,h,v$ have respective
orders $-2,-4,-5$ at infinity, and $v$ has order one at both finite
ramification points. If $5(R-B_0)$ is principal, a function with this
divisor has order five at infinity and poles of order five at the two
finite points. After scaling it is
\[
 g=\frac{h(Ax+B)+(x+d)v}{h^3},\qquad d\ne0,1.
\]
Writing $t=x(R)$ and taking the norm under $v\mapsto v+h$ gives
$N(g)=K/h^5$, where
\[
 K=h\big((Ax+B)^2+(x+d)(Ax+B)\big)
       +(x+d)^2\big(ax^3+ax^2+(b+c)x+b\big).
\]
Its leading coefficient is $a$, so the required identity is
$K=a(x+t)^5$. Define $E=b+c+ad^2+a(t+1)$. Comparison of coefficients
is equivalent to
\begin{align*}
 A^2+A&=a(t+1),& bd^2&=at^5,& B&=dA+E,\\
 (b+c)d^2+c+a(t+1)&=at^4,&
 ad^2(t+1)+E^2+dE&=c+a(t+1).
\end{align*}
The first line and the first equality on the second line give the two
ratios $b_*=b/a=t^5/d^2$ and $c_*=c/a=(t+1)^5/(d+1)^2$.
Set $e=b_*+c_*+d^2+t+1$. The last equality says
$ae^2=N$ and direct factorization yields
\[
 e=\frac{(t+d)^4(t+d^2)}{d^2(d+1)^2},\qquad
 N=de+c_*+(t+1)(1+d^2)=\frac{(t+d)^5}{d(d+1)}.
\]
If $t=d$, vanishing of the norm makes both numerator conjugates vanish
over $t$, contrary to the prescribed divisor. With $t\ne d$, the
value $t=d^2$ would give $e=0$ and $N\ne0$. The identity
$a=N/e^2$ proves necessity. Conversely the prescribed parameters and
either root of $A^2+A=a(t+1)$ give the full norm identity. As
$t+d\ne0$ precisely one of the conjugate numerators vanishes over
$t$, so it has order five. The poles at $W_0,W_1$ and the zero at
infinity give $\operatorname{div}(g)=5(R-B_0)$.
The non-effectivity of $B_0$ makes $[R-B_0]$ nontrivial.
Consequently $z^5=g$ defines a connected étale cover $D\to C$,
and the character cycle gives its asserted Prym rank.

Choose $\rho^5=a$ and put $r=\rho(x+t)/h$. Since $g\iota(g)=r^5$,
the hyperelliptic involution $\iota$ lifts to the involution
$\sigma(v)=v+h$, $\sigma(z)=r/z$. This reflection inverts the deck
group and fixes one lift of each $W_i$ (its action on the five-point
fiber has the form $j\mapsto m-j$).
At each such lift the completed local ring is the one on $C$,
as the covering is étale; hence the different exponent is two.
The curve $D$ has genus six and the quotient $H=D/\langle\sigma\rangle$
has genus two by $10=2(2g_H-2)+6$. The pullback from $J_H$ has finite
kernel. Its norm to $J_C$ is invariant under the hyperelliptic
involution, which is $[-1]$ on $J_C$, so this norm is zero by
connectedness. The image therefore belongs to the Prym. It has
$2$-rank zero, hence so does $J_H$. A height-four polarized Newton
polygon of $2$-rank zero has all slopes $1/2$: any other slope and
its dual would require total multiplicity at least six.
Thus $H$ is supersingular.

Taking $d=\beta,t=\beta+1$ gives the specified $\F_8$ curve.
For the cubic test $L(3B_0)$ has basis $h^{-1},vh^{-2}$ (orders
four and three at infinity). Normalizing the coefficient of $v$ and
taking a norm as above gives
$(A^2+A)h+F/h=a(x+t)^3$. Comparison gives $b=at^3$,
$c=a(t+1)^3$, and hence the necessary condition
$(a+b+c)^3=abc$, which fails for $(\beta^2,\beta,\beta)$.

For a fixed triple the test can be made over its coefficient field
without searching over extensions. In the following polynomials $t$
is indeterminate. Set
\[
 D=(a/b)t^5,\quad E=b+c+aD+a(t+1),\quad
 P=(b+c)D+c+a(t+1)+at^4,
\]
\[
 R=c+a(t+1)+aD(t+1)+E^2,\qquad Q=DE^2+R^2 .
\]
The coefficient equations say $d^2=D$, $P=0$, $dE=R$. Over the
algebraic closure this is equivalent to $P=Q=0$ since squaring is
injective. Discard roots of $t(t+1)(D+t^2)$; then $d\ne0$
and $d=1$ would force $a(t+1)^5=0$. The argument with $N$ excludes
$t=d^2$. Thus all remaining roots give actual quintic parameters.
For $\F_4=\F_2[w]/(w^2+w+1)$ the monic gcd of $P,Q$ with these
factors removed is one for all $3^3$ ordered triples. This calculation consists of Euclidean division over the displayed field,
followed by repeated removal of every common factor with
$t(t+1)(D+t^2)$; termination follows from strict decrease of degree. This last conclusion
concerns the split three-pole models at degree five.
\end{proof}

\section{Cubic and quintic covers on the stratum of two-rank one}
\label{sec-theta-rankone-small}
Over an algebraically closed field of characteristic two a genus-two curve of $2$-rank one has Artin--Schreier pole orders $1$ and $3$. Indeed its hyperelliptic cover is separable, the two-rank is the number of reduced poles minus one, and the different exponents sum to six. In a coordinate with the simple pole at zero and triple pole at infinity, remove even polar terms by an Artin--Schreier change and scale the coordinate. This gives
\begin{equation}\label{eq-theta-rankone-small}
                    C:\qquad z^2+z=x^3+ax+b/x,\qquad b\ne0 .
\end{equation}
The norm calculation below determines both the exceptional locus and its multiplicity; the reflection quotient makes the associated supersingular curve explicit. The finite-field assertions count the indicated normalized coefficient pairs. They require that the model is written over that field; the geometric normalization need not be defined over the original field of an arbitrary twist.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-theta-rankone-small}\ignorespaces
Every connected cyclic étale cubic cover of \eqref{eq-theta-rankone-small} has ordinary primitive part. Among its $156$ geometric cyclic étale quintic covers, exactly one has primitive $2$-rank zero if $ba^{16}=1$. All the other quintic primitive parts are ordinary. If $ba^{16}\ne1$ all $156$ are ordinary.

\end{theorem}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-theta-rankone-reflection}\ignorespaces
On the exceptional locus put $r=a^4$, choose $d^2+d=br$ and $\beta^5=b$, and set $u=1/x$, $v=u^2z$. The exceptional cover is the smooth normalization
\[
                   w^5=v+d u^2+au+a^2 .
\]
It maps by a degree-two reflection quotient onto the supersingular genus-two curve
\begin{equation}\label{eq-theta-rankone-target}
                  H:\qquad Y^2+Y=r^2T^5+(r/\beta)T^3+\beta^{-2}T+1 .
\end{equation}

\end{proposition}
\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-theta-rankone-frobenius}\ignorespaces
Suppose $a,b\in\F_q$, $q=2^m$, with $ba^{16}=1$. Arithmetic Frobenius acts on the unique line in $J[5]$ meeting $\Theta$ off the origin by the scalar $\epsilon=(-1)^{\operatorname{Tr}_{\F_q/\F_2}(a^{-3})}$. Point the descended cover at the rational simple-pole point. Its deck group becomes constant over extension degree exactly $\operatorname{ord}_{\mathbf F_5^\times}(q\epsilon)$. The numbers of exceptional coefficient pairs with $\epsilon=+1,-1$, respectively, are
\[
   (q+S_m)/2-1,\qquad(q-S_m)/2,\qquad
   S_m=\begin{cases}0&m\text{ odd},\\ -2(-2)^{m/2}&m\text{ even}.\end{cases}
\]
\end{corollary} \sourcecredit{The inputs are \citet[Proposition~8.1, p.~473]{ThetaOP}; \citet[Lemma~2.6, p.~712]{ThetaPZ}.} \paragraph{Proof outline.} To isolate the exceptional cyclic lines, combine Raynaud's character criterion \cite[Proposition~8.1, p.~473]{ThetaOP} with the small Riemann--Roch spaces at the effective theta characteristic. Their norm equations exclude cubic torsion and give exactly one quintic line when \(ba^{16}=1\). The lifted reflection has an explicit Artin--Schreier quotient, whose rank follows from Pries--Zhu \cite[Lemma~2.6, p.~712]{ThetaPZ}; Frobenius on the exceptional theta point then determines the constant deck field and the sign counts.

\begin{proof}[Proof of Theorem~\ref{thm-theta-rankone-small}, Proposition~\ref{prop-theta-rankone-reflection} and Corollary~\ref{cor-theta-rankone-frobenius}]
\leavevmode\phantomsection
\label{thm-theta-rankone-small:proof}\label{prop-theta-rankone-reflection:proof}\label{cor-theta-rankone-frobenius:proof}
Write $P$ for the point of $C$ over $x=0$. The different exponents at zero and infinity are two and four, respectively, so $\operatorname{div}(dx)=2P$ and $B=\mathcal O(P)$ in the absolute-Frobenius coordinates used in Theorem~\ref{thm-theta-quintic}. Passing to the relative Frobenius twist carries the corresponding torsion points and lines equivariantly over a perfect finite field: its radicial map is bijective on geometric points and an isomorphism on geometric odd torsion. The local model is
\[
 v^2+u^2v=bu^5+au^3+u.
\]
Here $u,v$ have sole poles at $P$, of orders $2,5$. By Riemann--Roch and their distinct pole orders,
\[
 L(3P)=\langle 1,u\rangle,\qquad L(5P)=\langle1,u,u^2,v\rangle.
\]
A nonzero point of order $\ell$ on $\Theta$ is $[R-P]$ with a function having divisor $\ell(R-P)$. There is no function with pole order three. For $\ell=5$ normalize its leading coefficient to write $f=v+du^2+eu+h$. Its norm to $k(u)$ equals
\[
 bu^5+(d^2+d)u^4+(a+e)u^3+(e^2+h)u^2+u+h^2.
\]
If $u(R)=r$, the norm must be $b(u+r)^5$. Comparison gives $e=a,\ h=a^2,\ br^4=1,\ h^2=br^5=r$ and $d^2+d=br$. These are solvable precisely when $ba^{16}=1$. Conversely, at the resulting $r\ne0$ the two conjugate factors $f$ and $f+u^2$ have distinct values, so $f$ has its unique zero of order five at $R=(r,dr^2+ar+a^2)$. As $R\ne P$ the class is nontrivial, by injectivity of the degree-one Abel map. The two roots $d,d+1$ exchange $R$ and its hyperelliptic conjugate, whose classes are negatives since their sum is linearly equivalent to $2P$. These are all nonzero quintic theta points. There are $(5^4-1)/4=156$ lines. For degree three or five, doubling is transitive on the nonzero character indices, so the stable Frobenius rank calculation in the preceding section gives precisely the stated dichotomy. The divisor calculation and the nonprincipal class prove that the Kummer normalization is étale and connected.

Write $s=\beta(u+r)$. The norm identity $f(f+u^2)=s^5$ gives a reflection $\sigma(v)=v+u^2,\ \sigma(w)=s/w$. Its invariant function $U=w+s/w$ satisfies
\[
 U^5+sU^3+s^2U=w^5+(s/w)^5=u^2 .
\]
This identity follows by expanding in characteristic two. The fixed field is $k(u,U)$ since $w$ satisfies $w^2+Uw+s=0$ and $v$ is rational in $u,w$. Put
\[
 T=1/U,\qquad Y=\frac{(1+\beta^2U)u}{\beta U^3}+\beta rT^2 .
\]
Indeed the equation in $u$ has coefficients $1+\beta^2U,\ \beta U^3,\ U^5+\beta rU^3+\beta^2r^2U$. After dividing the quadratic equation in the usual Artin--Schreier coordinate, the terms $\beta^2r^2T^4+\beta rT^2$ disappear on adding $\beta rT^2$ to that coordinate. This gives \eqref{eq-theta-rankone-target}. The scaling $T=a^6\beta^2 t$ gives the equivalent equation $Y^2+Y=a^6(t^5+t^3+t)+1$, which is defined over the coefficient field. The alternative model $z^2+z=sx^3+x+s^5/x$ has parameter $s=a^{-3}$ after replacing $x$ in \eqref{eq-theta-rankone-small} by $x/a$. Its reflection equation $V^2+V=(t^4+t^2+1)(t+s^2)/s^2$ gives the same reduced model by $Y=V+t^2$. Conversely $u$ is rational in $T,Y$, so this is the complete quotient function field. Its single reduced pole of order five gives genus two and $2$-rank zero. A polarized abelian surface of $2$-rank zero has slopes all $1/2$, since any other dual pair of slopes would need total multiplicity at least six.

On the exceptional locus $a,r$ are rational over $\F_q$ and $br=a^{-12}=(a^{-3})^4$. Thus $d^q-d=\operatorname{Tr}(a^{-3})$. Frobenius fixes $R$ or takes it to its conjugate accordingly. As $[R-P]$ generates the exceptional line, this proves the eigenvalue. For descent, let $\Delta$ be the geometric fundamental group. A line $V\subset J[5]=\operatorname{Hom}(\Delta,\mu_5)$ has common kernel with cyclic quotient $G=\operatorname{Hom}(V,\mu_5)$ by evaluation. The rational point $P$ splits the arithmetic extension over the finite field. The finite $\Delta$-set $G$ with its translation action extends by the arithmetic action on $G$ fixing the origin; this yields the descended pointed cover. Arithmetic Frobenius acts on $G$ by $q/\epsilon=q\epsilon$ modulo five. Its multiplicative order gives the exact constant-deck extension.

Finally $a\mapsto a^{-1}$ permutes $\F_q^\times$. The sum of $(-1)^{\operatorname{Tr}(t^3)}$ over all $t\in\F_q$ is $\#E(\F_q)-q-1$ for $E:y^2+y=t^3$. Its trace over $\F_2$ is zero by direct enumeration, so the roots of its Frobenius polynomial $X^2+2$ give the displayed value of $S_m$. Removing $t=0$ and separating the two signs proves the count.
\end{proof}

For comparison, in the ordinary model $z^2+z=ax+b/x+c/(x+1)$ of Theorem~\ref{thm-theta-quintic}, the cubic norm comparison there gives $b=at^3,\ c=a(t+1)^3$. These conditions are also sufficient: with $h=x(x+1)$ take $\sigma^2+\sigma=a(t+1)$ and use the candidate $(z+\sigma)/h$ in the displayed cubic-pole space. Its zero polynomial is $ax^3+(a+\sigma^2+\sigma)x^2+(b+c+\sigma^2+\sigma)x+b=a(x+t)^3$. The root is off the branch locus and the two conjugate divisors give opposite nonzero torsion points. Eliminating $t$ gives $(a+b+c)^3=abc$. If $b+c\ne0$ the unique candidate $t=(a+c)/(b+c)$ works: writing $D=(a+b+c)^3+abc$, the identities $a(a+c)^3+b(b+c)^3=(a+b)D$ and $a(a+b)^3+c(b+c)^3=(a+c)D$ verify the two cubes. For $b=c$ the criterion forces $a=b=c$, and the two roots of $t^2+t+1$ work. On the locus $(a+b+c)^3=abc$ there is one exceptional cubic line among the $40$, or two when $a=b=c$. Off this locus all $40$ primitive parts are ordinary. The two-rank-one stratum has no exceptional cubic line.

\paragraph{Counting the same cubic lines by their further covers.}
\phantomsection\label{par:iiib-fourgroup}
For the geometric criterion just obtained compare
\cite[A.95, pp.~112--113]{IIIBQuartic}. There is an
older description in terms of covers with group
\(A_4\). Speyer \cite{IIIBSpeyerCubic} reports the
three counts below from \citet[\S6]{IIIBNakajimaHW}.
We give the deduction from the theta calculation,
counting connected geometric étale Galois covers up
to isomorphism over \(C\), without a chosen
identification of the group. Work over an algebraically
closed field of characteristic two.

Every such \(A_4\)-cover has a unique cyclic triple
quotient \(D\to C\), by the normal four-group in
\(A_4\). Conversely, to extend a given cyclic triple
cover to such a cover one needs a two-dimensional
subspace of \(H^1_{\mathrm{\acute et}}(D,\F_2)\)
on which the cyclic group of order three acts
irreducibly. Indeed the common kernel of the two
independent characters gives the cover of \(D\)
with group \(\F_2^2\). Stability makes this kernel
normal over \(C\). In the resulting group of order
twelve a subgroup of order three maps isomorphically
onto the cyclic quotient. Its action cycles the three
nonidentity elements of the kernel of order four,
giving \(A_4\). In the other direction the characters
of that normal four-group pull back to precisely
such a subspace.

The invariant part comes from \(C\) by trace and
pullback. Its complement has dimension the \(2\)-rank
of the Prym, by Artin--Schreier and the prime-to-two
isogeny decomposition. This dimension is zero for
each exceptional line and two otherwise. In the
latter case the complement itself is the unique
irreducible plane, since the averaging projector
annihilates any such plane. The forty lines in
\(J_C[3]\) therefore give \(40,39,38\) covers in
the ordinary model, respectively, off the locus
\((a+b+c)^3=abc\), on it with the three coefficients
not all equal, and at \(a=b=c\). On a nonordinary
base all forty lines contribute by
Corollary~\ref{cor-theta-three}. These further
covers have even degree over \(C\).
For the odd relative class number at a prescribed
marking on the cubic quotient see
Corollary~\ref{cor:iiib-three-criterion}.

\paragraph{A cubic cover with three split points.}
\phantomsection\label{par:iiib-three-split}
The scalar in the cubic equation matters for descent. Following
\cite[B.85]{IIIBAOneCont}, write \(r\) for the value of \(t\)
just found. On the smooth normalization take
\[
  w^3=\frac{b(z+\sigma)}h,\qquad
  h=x(x+1),\qquad \sigma^2+\sigma=a(r+1).
\]
Its divisor downstairs is \(3(R-B_0)\), with \(R=(r,\sigma)\).
Thus the cover is étale, since after removing a cube the local
equation has unit right side. It is connected by the
non-effectivity of \(B_0\). Over a field containing the displayed
data and \(\mu_3\) the points \(W_0,W_1,W_\infty\) all split.
Indeed the leading coefficients in the parameter \(1/z\) are
\[
  1,\qquad b/c=(r/(r+1))^3,\qquad a^2b=(ar)^3,
\]
by the three principal parts of the Artin--Schreier equation.

The product of the right side with its conjugate is
\((ar^2(x+r)/h)^3\). Consequently the involution \(z\mapsto z+1\)
lifts by \(w\mapsto ar^2(x+r)/(hw)\), inverting the rotations.
It fixes one point over each \(W_i\), with different exponent
two as in Theorem~\ref{thm-theta-quintic}. The covering curve has
genus four and the quotient genus one. Pulling back from this
quotient gives an elliptic subvariety of the Prym, since its norm
image on the base is fixed by \([-1]\). The quotient is therefore
supersingular. Two conjugate reflections give images with finite
intersection. Their common fixed points in the Prym are fixed
by a generator of the rotations and hence killed by three.
Dimensions now give an isogeny from the square of the elliptic
Jacobian to the Prym over the indicated field.

For \(a=b=c=1\) the substitution
\(z=(y+x+1)/h\) gives the same base as \(y^2+hy=x^5+1\),
with \((0,1),(1,0)\) corresponding to \(W_0,W_1\).
Over \(\F_{16}\) take \(\sigma^4+\sigma+1=0\) and
\(r=\sigma^2+\sigma+1\), so \(r^2+r+1=0\).
Put \(k_0=(x+r)/h\). The lift above sends \(w\) to
\(r^2k_0/w\). For the following coordinates choose instead
the lift sending \(w\) to \(k_0/w\), obtained by multiplying
the new \(w\)-coordinate by \(r\). Since \(r^3=1\), this
preserves the cover equation over \(z+1\). These reflections
are conjugate over \(\F_{16}\) by a deck transformation.
The second exchanges the summands in
\[
 U=w+\frac{x+r}{hw},\qquad
 T=\frac1{U+1},\qquad Y=\frac{xU^2+r}{(U+1)^2}.
\]
The two summands in \(U\) have product \((x+r)/h\) and
their cubes sum to \(1/h\), giving
\(hU^3+(x+r)U+1=0\). Multiplication by \(U\) and use of
\(r^2+r+1=0\) give \(Y^2+Y=T^3\). Here \(U\) is nonconstant,
since otherwise the equation in \(x\) would have all coefficients
zero. We recover \(x,U\) from \(T,Y\), and adjoining \(w\)
is quadratic with involution \(w\mapsto k_0/w\), so the formulas
give the quotient map.

The elliptic curve has three points over \(\F_2\), hence
Frobenius polynomial \(X^2+2\) there and \((X-4)^2\) over
\(\F_{16}\). Thus the relative numerator is \((1-4T)^4\)
and the relative class number is \(81\). See
p.~\pageref{par:iiib-prothree} for the application of
its oddness to the three marked fibers.
Taking fourth powers in the base calculation of
Section~\ref{sec:iiib-freenorm} gives the numerator
\(1+14T+81T^2+224T^3+256T^4\). For degrees one to four over
\(\F_{16}\) the base counts are \(31,223,4111,65983\).
Subtracting \(4\cdot4^m\) in degree \(m\) gives
\(15,159,3855,64959\) upstairs. In a direct count the triple
zero at \(R\) contributes three points. Indeed dividing \(w\)
by \(x+r\) gives a unit with cube of residue \(1/h(r)^2=1\).

This identifies the quotient used for point separation
in Section~\ref{sec:iiib-examples}. To compare the two
constructions \cite[A.9--A.10]{IIIB149Push}
\cite[B.85, (B.85.3)--(B.85.4)]{IIIBAOneCont}, write
\(\eta\) for the Artin--Schreier coordinate \(z\) here
and \(\zeta\) for the cubic coordinate \(z\) in
Chapter~\ref{ch:charp}. The polynomial coordinate on the
base there is \(h\eta=y+x+1\). With the same \(\sigma,r\),
\[
 \zeta^3=h(\eta+\sigma)^2,\qquad
 w^3=(\eta+\sigma)/h,\qquad
 \zeta=(\eta+\sigma)/w=hw^2.
\]
The last formula chooses the compatible cube root and
identifies the two normalizations over \(\F_{16}\).
The reflection \(w\mapsto k_0/w\) sends \(\zeta\) to
\((x+r)^2/\zeta\), whereas \(w\mapsto r^2k_0/w\)
sends it to \(r(x+r)^2/\zeta\). In particular the
coordinate \(w_0\) of the first quotient in that section
satisfies
\[
  w_0=\zeta+(x+r)^2/\zeta=hU^2,\qquad
  U=1/(w_0+x+r).
\]
The inverse formula follows from the cubic for \(U\).
Thus the two descriptions give the same quotient field,
including in characteristic two.

\begin{example}\leavevmode\clubpenalty=10000\relax\label{ex-theta-rankone-one}
For $a=b=1$ the quotient \eqref{eq-theta-rankone-target} with $\beta=1$ is $Y^2+Y=T^5+T^3+T+1$. The pointed deck group first becomes constant over $\F_{16}$. Over that field the relative class number of the quintic cover is $441^2=194481$. \end{example} \sourcecredit{We use \citet[Proposition~8.1, p.~12, Theorem~15.1(a), pp.~27--28, and Theorem~19.1(b), pp.~40--41]{ThetaMilne}.} \paragraph{Proof outline.} The exceptional line and its reflection quotient are explicit at \(a=b=1\). The quotient's point counts determine Frobenius, and the reflection isogeny together with Milne's determinant formula \cite[Theorem~19.1(b), pp.~40--41]{ThetaMilne} gives the relative class number. The signed action on the quintic line determines the first field with constant deck group.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-rankone-one:proof}
Here $q=2$ gives $\epsilon=-1$ and $-2$ has order four modulo five. Both $d$ and $\mu_5$ lie in $\F_{16}$. The equation with $d$ is a pointed model over $\F_{16}$: the fiber over $P$ splits because its normalized leading coefficient is a fifth power. In fact for the local parameter $u^2/v$ at $P$, the leading coefficients of $u$ and $v$ in pole orders two and five are $1/b$ and $1/b^2$, by the curve equation, and here $b=1$. The other ramification point $u=0$ gives $f=a^2=1$ and splits as well.

The quotient $H$ has $3$ points over $\F_2$ and $9$ over $\F_4$: for $T\in\F_4$ the right side has absolute trace zero at every $T$. Its Frobenius polynomial is $X^4+2X^2+4$, and taking fourth powers of its roots gives $(X^2+4X+16)^2$. Thus $\#J_H(\F_{16})=441$. Over $\F_{16}$ take the two pullbacks of $J_H$ into the covering Jacobian via two distinct deck-conjugate reflections. Both are contained in the Prym: composing with the base norm gives a map fixed by the base hyperelliptic involution $[-1]$, hence zero by connectedness. Their intersection is finite, since the two reflections generate a nontrivial deck rotation, whose fixed part in the Prym is finite (the deck norm vanishes there and acts by five on the fixed subgroup). Pullbacks have finite kernel by the degree-two norm relation, and the dimensions sum to the Prym dimension four. Thus the Prym is $\F_{16}$-isogenous to $J_H^2$, proving the relative point count.
\end{proof}

\subsection{Cubic and quintic obstructions at every marking}
\label{sec:iiib-norm-theta}

Suppose a genus-two curve over a finite field becomes one of the
following curves over the algebraic closure, in characteristic
two. Each row gives the degree of a geometric cover on
which every Frobenius-fixed family of
Section~\ref{sec:iiib-freenorm} has nontrivial stabilizer. This holds for every rational marking over every finite
extension.
\[
\begin{array}{lll}
 \text{model}&\text{condition}&\text{degree}\\
 y^2+y=ax+b/x+c/(x+1)&abc\ne0,\ (a+b+c)^3=abc&3\\
 y^2+y=ax+b/x+c/(x+1)&\text{parameters of Theorem~\ref{thm-theta-quintic}}&5\\
 y^2+y=x^3+ax+b/x&ba^{16}=1&5
\end{array}
\]
Indeed the cubic calculation above, Theorem~\ref{thm-theta-quintic}
and Theorem~\ref{thm-theta-rankone-small} give a geometric cyclic
étale cover whose Prym has \(2\)-rank zero. In prime degree
its whole Prym is the primitive factor. Apply the last step
of Section~\ref{sec:iiib-freenorm}. The first and last applications
are those of \cite[B.85--B.86 and B.130]{IIIBAOneCont}.
The middle row reaches ordinary curves missed by the first,
including \((\beta^2,\beta,\beta)\) in
Theorem~\ref{thm-theta-quintic}. There is no need for the
coordinates in this table to descend with the marking.

\subsection{Two alternative arguments for the quintic clauses}
The reflection decomposition and the geometric exclusion over \(\mathbf F_4\)
also admit the following arguments. They retain
the same hypotheses as the corresponding clauses of
Theorem~\ref{thm-theta-quintic}; the decomposition also supplies the
class-number factorization in Example~\ref{ex-theta-rankone-one}.

\paragraph{Outline of the cohomological argument.}
Norm and pullback identify a quotient's rational Tate cohomology with
invariants. Pairing inverse rotation characters gives the genus of a
reflection quotient. Two conjugate reflections then span the complete
nontrivial rotation part and give the claimed isogeny.

\begin{proof}[A cohomological proof of the reflection decomposition]
\leavevmode\phantomsection
Let\label{thm-theta-quintic:proof:cohomological} \(D\to C\) be a connected cyclic étale cover of degree \(5\)
of a genus-two hyperelliptic curve in characteristic \(2\). Suppose
its hyperelliptic involution lifts to a reflection \(\sigma\) with
\(\sigma\tau\sigma=\tau^{-1}\), where \(\tau\) is a deck
generator. Let \(H=D/\langle\sigma\rangle\). The cover has genus
\(6\), and \(D/\langle\tau,\sigma\rangle=\mathbf P^1\).

Choose a prime \(\lambda\ne2,5\) and a finite extension
\(E/\mathbf Q_\lambda\) containing \(\zeta_5\), and put
\(V=H^1_{\text{ét}}(D_{\bar k},E)\), where \(k\) is the ground field.
For the Jacobians we use the canonical identification of first étale
cohomology with the dual Tate module
\cite[Theorem~15.1(a), pp.~27--28]{ThetaMilne}.
Pullback from a quotient identifies its cohomology with the subgroup
invariants: the norm-pullback relation divides by the group order
over these coefficients. Decompose
\[
 V=V_0\oplus\bigoplus_{i=1}^{4}V_i,\qquad
 \tau|_{V_i}=\zeta_5^i,
\]
where \(V_0\cong H^1(C)\) has dimension \(4\). The reflection
acts as the hyperelliptic involution, hence as \(-1\), on \(V_0\).
For each inverse pair \(i,-i\), it exchanges \(V_i\) and
\(V_{-i}\), and its fixed space in their sum is the graph of an
isomorphism. Its dimension is \(\dim V_i\). Therefore
\[
 \dim V^\sigma=\frac{\dim V-\dim V_0}{2}
               =\frac{12-4}{2}=4,
\]
and \(g_H=2\). This derives the quotient genus without a local
different computation.

In each pair \(V_i\oplus V_{-i}\), the fixed spaces of
\(\sigma\) and \(\tau\sigma\tau^{-1}\) are disjoint. Indeed a
vector fixed by both is fixed by their product, a nontrivial deck
rotation; its nontrivial rotation eigenspace component must vanish.
Their dimensions add to the dimension of the pair. Thus the two
fixed spaces give a direct sum decomposition of the nontrivial
rotation part. Pullback from \(C\) and from the two conjugate
reflection quotients yields an algebraic homomorphism of Jacobians
which is an isomorphism on rational Tate modules. Its kernel therefore
has dimension zero. Since source and target have equal dimension, it is
an isogeny \cite[Proposition~8.1, p.~12]{ThetaMilne}:
\[
 J_D\sim J_C\times J_H^2.
\]
When the deck rotations and the reflection are defined over the base
field, this isogeny is defined there. In particular this proves both
the supersingularity assertion for the ordinary quintic reflection
quotient when the Prym has two-rank zero, and the relative class-number
factorization for the rank-one example over \(\mathbf F_{16}\).

\end{proof}

\paragraph{Outline of the second geometric exclusion.}
Squaring the rational parameterization eliminates the parameter \(d\).
Two necessary polynomials in \(t\) remain. Their Euclidean greatest
common divisors have no admissible root, which excludes parameters
over the algebraic closure as well as over the ground field.

\begin{proof}[A squared-parameter proof of the \(\mathbf F_4\) exclusion]
\leavevmode\phantomsection
Let\label{thm-theta-quintic:proof:f4-squared} \(a,b,c\in\mathbf F_4^\times\), put \(k=a/b\), and suppose
the quintic parameterization admits a valid pair \((d,t)\).
The first two ratios imply \(d^2=kt^5\) and
\[
 E(t)=ac\,t^5+ab(t+1)^5+bc=0.
\]
Squaring the formula for \(a\), substituting \(d^2=kt^5\), and
dividing by \(t^{10}\), which is allowed because \(t\ne0\), gives
\[
 H(t)=a^2(1+kt^3)^3(1+kt^{16})
       +t^5(1+kt^5)^3=0.
\]
This uses only \(k^3=1\) and \(k^4=k\). Both equations are
necessary over the algebraic closure. In
\(\mathbf F_4=\mathbf F_2[\omega]/(\omega^2+\omega+1)\),
permuting \((a,b,c)\) and applying the square automorphism reduces
the \(27\) triples to six cases. The permutations arise from
\(x\mapsto1/x\) and \(x\mapsto x+1\), with additive constants
removed by Artin--Schreier changes. The exact polynomial data are
\[
\begin{array}{c|l}
 (a,b,c)&E(t)\\\hline
 (1,1,1)&t^4+t\\
 (\omega,\omega,\omega)&\omega^2(t^4+t)\\
 (1,1,\omega)&\omega^2t^5+t^4+t+\omega^2\\
 (\omega,\omega,1)&t^5+\omega^2t^4+\omega^2t+1\\
 (\omega,\omega,\omega^2)&\omega t^5+\omega^2t^4+\omega^2t+\omega\\
 (1,\omega,\omega^2)&t^5+\omega t^4+\omega t+\omega^2
\end{array}
\]
and
\[
\begin{array}{c|l|c}
 (a,b,c)&H(t)\bmod E(t)&\gcd(E,H)\\\hline
 (1,1,1)&t+1&t+1\\
 (\omega,\omega,\omega)&\omega t^3+t+\omega^2&t+1\\
 (1,1,\omega)&t^4+t^2+t+1&t+1\\
 (\omega,\omega,1)&\omega^2t^4+\omega t^3+t^2&t+1\\
 (\omega,\omega,\omega^2)&\omega^2t^4+\omega t^3+t^2+\omega t+\omega&t+1\\
 (1,\omega,\omega^2)&t^4+\omega t^3+\omega t^2+\omega t+1&1
\end{array}
\]
Euclidean division verifies the displayed monic greatest common
divisors. The first five admit only the forbidden common root
\(t=1\), and the last admits none. Thus there are no geometric
quintic parameters for any of the \(27\) triples. One can check the ordered triples without permuting the
poles. Start the Euclidean algorithm with rows
\((E,1,0),(H,0,1)\). Replace the first row by its remainder
on division by the second, applying the same subtraction of a
multiple to the other two columns, and interchange rows. Make
the last nonzero remainder monic by scaling its row. The three
entries \(d,U,V\) satisfy \(UE+VH=d\).
Over the \(27\) triples this gives \(d=t+1\) nine times and
\(d=1\) eighteen times.

For comparison the
\href{https://raw.githubusercontent.com/KokunoYumeto/k-theory-and-galois-groups-workbench/main/work/WB-0140/v2/checks/main_check/check_quintic_triples.py}{quintic calculation}
of Claude Opus~5.5 for \cite{ThetaAI2026} uses \(r=kt^5\) and
\[
\begin{aligned}
 F&=c(r+1)+a(t+1)^5, &bF&=E,\\
 G&=a^2(t^2+r)^3(t^2+r^2)^2+r^3(r+1)^3, &G&=t^{10}H .
\end{aligned}
\]
It removes the factors supported at forbidden parameters from
the gcd of \(F,G\). Its
\href{https://raw.githubusercontent.com/KokunoYumeto/k-theory-and-galois-groups-workbench/main/work/WB-0140/v2/checks/main_check/quintic_triples_output.json}{table of degrees}
gives zero throughout. The computations for the paper are collected in
\href{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench/tree/main/work/WB-0140/v2/checks}{the accompanying workbench}.
\end{proof}

\section{The manuscript question and cyclic-cover detection}
\label{sec-theta-manuscript-context}

Grothendieck's discussion of arithmetic point sections first isolates a
possible characteristic-primary difference in the Jacobian, and then asks
whether its persistence on pointed covers forces the original points to
coincide \cite[cote~149, scans~32--36 (archive sheets~31--35)]{GrothCote149}.
The preceding Corollary~1(b) concerns dominant maps into an Artin elementary
variety, but that dominance hypothesis is not imposed on the two points in
the point-section question. The arithmetic ground field is retained:
\(K\) is finitely generated over \(\mathbf F_p\), and the quotient of
\(\pi_1(Y)\) has geometric kernel \(\pi_1(Y_{\overline K})^{(p')}\)
and the whole arithmetic quotient \(G_K\). The source qualifies its
covering reduction and writes a cover \(Y'\) of \(X\), although its
marked points lie above \(P,Q\in Y\). In the point-difference formulation
we explicitly read this as \(Y'\to Y\); this normalizes the notation
without changing the original manuscript.

For curves, the exact assertions used here are already proved in
Chapter~\ref{ch:charp}. Let \(C/k\) be a smooth proper geometrically
connected curve of genus at least two over a finite field of characteristic
\(p\), and let \(P,Q\in C(k)\). Proposition~\ref{prop-charp-covering}
identifies equality of their geometric conjugacy classes of arithmetic
prime-to-\(p\) sections with the following condition: for every finite
extension \(L/k\) and every geometrically connected finite \'etale cover \(D\to C_L\)
which becomes Galois of degree prime to \(p\) over \(\bar k\) with a specified
\(P'\in D(L)\) above \(P\), there is \(Q'\in D(L)\) above \(Q\)
with
\[
                    [Q'-P']\in J_D(L)[p^\infty].
\]
For the norm map we have
\(\operatorname{Nm}_{D/C_L}([Q'-P'])=[Q-P]\).
In particular, when \(Q\ne P\), injectivity of the Abel map prevents
the lifted difference from lying in the kernel of the norm.
For an odd cyclic cover of degree \(n>1\) we instead apply
\(ne_n\) as in Proposition~\ref{prop-charp-primitive}. This gives
a point of \(P_n(L)[p^\infty]\), killed by the exponent of that group.
The order of the original difference need only be a power of \(p\).

Proposition~\ref{prop-charp-covering} and
Theorem~\ref{thm-charp-finite} show that this condition
forces \(P=Q\). Theorem~\ref{thm-charp-fg} proves point-section
injectivity for every hyperbolic curve over a field finitely generated over
\(\mathbf F_p\), with the whole arithmetic Galois group and a cofinite
set of geometric primes. These are curve statements; no general
Artin-tower assertion is deduced from them here. The finite-field covering
criterion is not silently asserted over an arbitrary algebraically closed
field.

The other cited manuscript range constructs the Fermat abelian-cover
tower, its cyclotomic actions and its distinguished fibers. Its
prime-to-characteristic version gives covering context, but does not state
the theta criterion or the quintic count below
\cite[cote~138, scans~25--42, especially~25--26 and~37 (archive sheets~24--41)]{GrothCote138}.

Raynaud's exact-differential sequence determines a precise invariant of an
individual cyclic cover
\cite[\S1, first unnumbered exact sequence and Proposition~1(1),
pp.~74--75]{ThetaRaynaud}.
Let \(C\) be a genus-two curve over an algebraically closed field of
characteristic two, let \(M\in\operatorname{Pic}^0(C)\) have odd
order \(n>1\), and let \(D\to C\) be the associated connected
cyclic étale cover. Write \(L=M^{(1)}\) on the relative Frobenius
twist, and write \(A_n\) for the primitive factor of conductor
\(n\), the factor denoted by \(P_n\) in
Proposition~\ref{prop-charp-primitive}. If \(\mathcal O_n\) is the set of doubling orbits in
\((\mathbf Z/n)^\times\), then
\[
 f_2(A_n)=
 \sum_{\substack{O\in\mathcal O_n\\
                 L^i\notin\Theta\;\text{for every }i\in O}} |O|.
\]
Indeed the primitive part of \(H^1(D,\mathcal O_D)\) is the sum of
\(H^1(C,M^i)\) for \(i\in(\mathbf Z/n)^\times\), each of dimension
one. Frobenius permutes them by doubling. Tensoring Raynaud's sequence by
the corresponding line bundle identifies the kernel of each arrow with
\(H^0(B\otimes L^i)\). An orbit has full stable rank if all its arrows
are nonzero, and stable rank zero as soon as one arrow is zero. Adding
these stable ranks gives the formula. Thus the primitive factor is
ordinary exactly when its primitive characters avoid theta. This is
Raynaud's criterion in the formulation of Ozman--Pries,
Proposition~8.1
\cite[\S\S8.1--8.2, pp.~472--473]{ThetaOP}.
For the full quotient \(J_D/\operatorname{im}(J_C)\), isogenous to
the Prym, take instead every \(1\le i<n\), as in
\cite[\S1.3, p.~112]{ThetaPopSaidi}. This includes the characters
of every order \(d>1\) dividing \(n\), since they come by pullback
from the degree-\(d\) subcover. Thus ordinariness of the entire
Prym requires avoidance for every nonzero power modulo \(n\).

For
\[
             C:\quad z^2+z=x^3+ax+b/x,\qquad b\ne0,
\]
Theorem~\ref{thm-theta-rankone-small} determines this invariant at
conductors three and five. Every cubic primitive factor is ordinary. Of
the \(156=(5^4-1)/4\) geometric quintic lines, exactly one has primitive
\(2\)-rank zero when \(ba^{16}=1\); all the others are ordinary, and all
\(156\) are ordinary when \(ba^{16}\ne1\).
Proposition~\ref{prop-theta-rankone-reflection} and
Corollary~\ref{cor-theta-rankone-frobenius} give the reflection quotient
and arithmetic descent.

The connection with point differences is precise in the finite-field
setting of Proposition~\ref{prop-charp-primitive}. Suppose the displayed
curve and the exceptional quintic cover descend to a finite field
\(L\), enlarging \(L\) to define any selected points. The primitive
factor has geometric \(2\)-rank zero, so its group of rational
\(2\)-primary torsion is trivial over every finite extension. In that
proposition, \(n=5\), \(M=1\), \(c=2\), and
\(5>(2\cdot1-1)^2\). A \(2\)-primary difference
\([Q'-P']\) above distinct \(P,Q\) would therefore require an integer
\(e>1\) dividing \(M=1\), which is impossible. This single cover thus
detects such a proposed point difference. The calculation of its rank is
separate from the general arithmetic separation proof; ordinary primitive
factors are not claimed to give a converse obstruction.

\section{The two-primary comparison and real multiplication}
The preceding argument with odd translations has a useful integral variant in the residue characteristic.
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-theta-two}\ignorespaces
Write $f$ for the $2$-rank of a genus-two curve over $\F_q$ of characteristic two. Let $d$ be the order of Frobenius on the geometric points of $J[4]$, taking $d=1$ at rank zero. Every geometric point of two-power order on $\Theta$ is rational over $\F_{q^d}$. In particular $d$ divides $12$ and $d\le6$. \end{theorem} \sourcecredit{The inputs are \citet[Lemma~2.6, p.~712]{ThetaPZ}; \citet[Lemmas~2.4--2.6, pp.~478--479 and orbit argument, p.~480]{ThetaRossler}; \citet[Tag~0BS6, Lemma~53.5.2]{ThetaStacks}; \citet[Theorem~1.3 and Corollaries~1.4, 1.7, pp.~4536--4537]{ThetaBoxallGrant}; \citet[Theorem~8.2 and Remark~8.4, pp.~13--14]{ThetaMilne}; \citet[\S2 and \S2.1, author PDF pp.~1--2]{C5ThetaPriesTorsion2008}.} \paragraph{Proof outline.} At the prime \(2\), the orbit argument needs finer information: a nonzero two-torsion translation on theta can connect only two-torsion points. The Artin--Schreier rank formula of Pries--Zhu \cite[Lemma~2.6, p.~712]{ThetaPZ} gives the number of branch points; their differences and the genus-two intersection bound establish this fact. A four-torsion version of the powering idea in Boxall's lemma, as recorded by R\"ossler \cite[Lemmas~2.4--2.6 and orbit argument, pp.~478--480]{ThetaRossler}, then forces rationality; this characteristic-two adaptation is proved below.

\begin{proof}
\leavevmode\phantomsection
\label{thm-theta-two:proof}
The separable hyperelliptic map has $f+1$ branch points by the Artin--Schreier rank formula \cite[Lemma~2.6, p.~712]{ThetaPZ}. Their doubled divisors are canonical. If $f=1,2$ the pairwise differences exhaust the $2^f-1$ nonzero geometric two-torsion points (injectivity of the Abel map and cancellation of a common index prove distinctness). For each such $T=[W-W']$, both orders of the pair represent $T$. By Lemma~\ref{lem-theta-differences} there are no others. The associated theta points $i_B(W),i_B(W')$ are killed by two since $2B\sim K_X$. Thus a nonzero two-torsion translation on $\Theta$ connects only two-torsion points.

Let $U=\Phi^d$, acting trivially on geometric four-torsion, and suppose a two-primary theta point $z$ is moved. In the étale Tate module $U-I$ is divisible by four. If $(U-I)z$ has order $2^s$, binomial expansion with $2^{s-1}$ as in the proof of Theorem~\ref{thm-theta-field} yields a difference of order two: for $j\ge2$ the extra divisibility is $2(j-1)-v_2(j)\ge1$. It follows that $z$ has order at most two and was already fixed, a contradiction. Finally $\GL_2(\Z/4)$ reduces to $\GL_2(\F_2)$ of element orders $1,2,3$ with an elementary two-group as kernel. The only orders upstairs are $1,2,3,4,6$; rank one gives $1,2$. More generally for a mixed support including two, take the least common multiple of this degree and the odd degree from Theorem~\ref{thm-theta-field}. If any odd component moves, the orbit argument in that proof isolates it, also killing the two-power orbit length of the two-primary component. If only the two-primary component moves, the squaring argument gives a two-torsion translate and forces the entire point to have order at most two, a contradiction. This gives a single field for mixed orders as well.
\end{proof}

\paragraph{Alternative proof by theta symmetry.}
Inversion symmetry of theta gives a second complete argument. Its geometric step uses Riemann--Roch
\cite[Tag~0BS6, Lemma~53.5.2]{ThetaStacks} and
Lemma~\ref{lem-theta-differences}. The torsion-orbit mechanism is the
powering method in Boxall's torsion lemma, as recorded by R\"ossler
\cite[Lemmas~2.4--2.6, pp.~478--479; orbit argument, p.~480]{ThetaRossler}.
For the underlying genus-two translate-intersection method, compare
R\"ossler \cite[Lemma~2.6, pp.~478--479]{ThetaRossler} and Boxall--Grant
\cite[Theorem~1.3 and Corollaries~1.4, 1.7, pp.~4536--4537]{ThetaBoxallGrant}.

The geometric torsion interfaces used here are the prime-to-characteristic description of Milne \cite[Theorem~8.2 and Remark~8.4, pp.~13--14]{ThetaMilne} and the characteristic-primary rank bound and Frobenius factorization recorded by Pries \cite[\S2 and \S2.1, author PDF pp.~1--2]{C5ThetaPriesTorsion2008}. Surjectivity of multiplication by the characteristic and the structure theorem for finite abelian groups give the corresponding higher geometric torsion modules.

\paragraph{Proof outline.}
The theta-characteristic identity makes the theta support invariant under
inversion. A nonzero two-torsion translate joining two theta points then
produces two pairs of points in the same translated intersection. The
intersection bound forces a collision and hence forces the original point
to be killed by four. A last involution in a Frobenius orbit that is trivial
modulo four yields exactly such a translate, contradicting movement of the
point. This weaker geometric conclusion is also sufficient for the
mixed-support continuation.

\begin{proof}[Alternative proof of Theorem~\ref{thm-theta-two}]
\leavevmode\phantomsection
\label{thm-theta-two:proof-symmetry-orbit}
First, for every \(L\in J(\bar k)\), Riemann--Roch and
\(B^{\otimes 2}\simeq\omega_X\) give
\[
 h^0(B\otimes L)
 =h^0(\omega_X\otimes B^{-1}\otimes L^{-1})
 =h^0(B\otimes L^{-1}),
\]
because \(\deg(B\otimes L)=1\) and the genus is two. Thus
\(\Theta=-\Theta\).
Suppose \(T\neq 0\), \(2T=0\), and \(z,z+T\in\Theta\).
Inversion and translation by \(T\) show that
\[
 \{z,z+T,-z,-z+T\}\subseteq\Theta\cap(\Theta+T).
\]
Each displayed pair contains two distinct points. By
Lemma~\ref{lem-theta-differences}, the two pairs must coincide, so
\(-z=z\) or \(-z=z+T\). Hence \(2z=0\) or \(2z=T\), and in either
case \(4z=0\). This observation concerns the full point \(z\), without
any restriction on its odd-primary component.

Now put \(\alpha=\Phi^d\). At rank zero there is no nonzero geometric
two-primary torsion, so the assertion holds with \(d=1\). At positive
rank, \(\alpha\) fixes \(J[4](\bar{\F}_q)\). Suppose a two-primary
point \(z\in\Theta\) is moved. Then \(4z\neq 0\), and for some
\(a\geq 3\) it belongs to
\[
 M=J[2^a](\bar{\F}_q)\simeq(\mathbf Z/2^a\mathbf Z)^f.
\]
The matrix of \(\alpha\) is congruent to \(I\) modulo four, because
it fixes \(M[4]=2^{a-2}M\) pointwise. As in the congruence-kernel
argument in the proof of Theorem~\ref{thm-theta-field}, its order on
\(M\) is a power of two: the kernel consists of the matrices \(I+4N\)
and has \(2^{f^2(a-2)}\) elements. Consequently the orbit length of
\(z\) is \(2^r\) for some \(r\geq 1\). Set
\(\beta=\alpha^{2^{r-1}}\). Then \(\beta^2z=z\) but \(\beta z\neq z\).
Write \(\beta=I+4A\) and \(T=(\beta-I)z\neq 0\). Directly,
\[
 \beta^2-I=8A(I+2A),\qquad
 0=(\beta^2-I)z=2(I+2A)T.
\]
The matrix \(I+2A\) is invertible modulo \(2^a\), so \(2T=0\).
Since \(\beta\) is a power of Frobenius, \(z\) and
\(\beta z=z+T\) both lie on \(\Theta\). The preceding observation
implies \(4z=0\), a contradiction. Thus \(\Phi^dz=z\), which is
exactly rationality over \(\F_{q^d}\).

For the numerical bounds, rank one gives
\(d\in\{1,2\}\) from \((\mathbf Z/4\mathbf Z)^\times\).
At rank two, let \(A_0\in\operatorname{GL}_2(\mathbf Z/4\mathbf Z)\)
represent Frobenius. The reduction of \(A_0\) modulo two has order
\(e\in\{1,2,3\}\), because
\(\operatorname{GL}_2(\mathbf F_2)\) permutes its three nonzero vectors
faithfully and is the permutation group on them. Write
\(A_0^e=I+2N\). Then \((A_0^e)^2=I\) modulo four, and reduction also
gives \(e\mid d\). Therefore \(d=e\) or \(d=2e\), so
\[
 d\in\{1,2,3,4,6\},\qquad d\mid 12,\qquad d\leq 6.
\]
This includes the rank-zero convention.

For the existing mixed-support continuation, let \(S\) be a finite set
of odd primes, let \(d_S\) be the degree in
Theorem~\ref{thm-theta-field}, and put \(D=\operatorname{lcm}(d,d_S)\).
The operator \(\alpha=\Phi^D\) is trivial on \(J[4]\) and on
\(J[\ell]\) for every \(\ell\in S\). On each finite primary
component its orbit lengths are powers of the corresponding prime.
If an odd-primary component of a point \(z\in\Theta\) with support
in \(S\cup\{2\}\) moves, the powering argument of
Theorem~\ref{thm-theta-field} isolates that component and kills all
other orbit lengths, including the two-power orbit length of the
two-primary component. Those other lengths are coprime to the selected
odd prime, so the selected component remains moved. The resulting full
odd-prime translation orbit contradicts
Lemma~\ref{lem-theta-differences}, exactly as there.
If only the two-primary component moves, all odd-primary components are
fixed. The last-involution calculation above therefore gives a nonzero
\(T\in J[2]\) with \(z,z+T\in\Theta\), where \(z\) is the entire
mixed-order point. The symmetry observation gives \(4z=0\), and
\(\alpha\) fixes every such point, again a contradiction.
Hence every mixed-support theta point is fixed by \(\Phi^D\) and is
rational over \(\F_{q^D}\). The empty odd support and a trivial
geometric two-primary group are included by the same conventions.
\end{proof}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-theta-rm}\ignorespaces
On the ordinary genus-two Hilbert--Blumenthal locus with a specified Rosati-invariant action by $\mathcal O=\Z[(1+\sqrt5)/2]$, the geometric generic Raynaud theta divisor has no nonzero odd torsion. In each nonempty open, for each finite odd support $S$, there are curves over finite fields, with their specified action over that field, avoiding every nonzero geometric theta point supported on $S$.
On any smooth geometrically integral framed open with the specified action, with or without a fixed full odd level, the proportion of such parameters tends to one over all extensions of its field of definition. The level may be divisible by primes in $S$. The same limit holds on every geometrically integral finite étale cover of the open and every dense open of such a cover. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~2.2, \S2.6 and \S\S2.11--2.13]{ThetaDP}; \citet[Theorem~1.1 and Section~2.1]{ThetaYu}; \citet[Theorem~1.2]{ThetaLandesman}; \citet[Section~4]{ThetaCvdG}; \citet[Theorem~6.6 and Exercise~6.12, pp.~21--24]{MilneJacobian}; \citet[Theorem~1.1 and proof, pp.~196--198; Appendix]{ThetaMeagher}; \citet[Theorem~7.7.1(i)--(ii)]{ThetaPoonen}.} \paragraph{Proof outline.} The real-multiplication family requires its own monodromy group. Deligne--Pappas smoothness \cite[Theorem~2.2 and \S2.6]{ThetaDP} and Rapoport--Deligne--Pappas irreducibility, in Yu's formulation \cite[Theorem~1.1]{ThetaYu}, supply the level covers; local unipotent orbits then exclude generic theta torsion. Frobenius congruence classes give the finite-field witnesses, and the determinant-tail argument proves density and permanence. The split ordinary example verifies nonemptiness and the integral real-multiplication action.

\begin{proof}
\leavevmode\phantomsection
\label{thm-theta-rm:proof}
Choose full auxiliary symplectic $\mathcal O$-level $h\ge3$ odd, coprime to the odd level $n$ to be studied, and fix the requisite roots of unity over the algebraic closure. The Hilbert--Blumenthal moduli scheme with principal polarization type $(\mathcal O,\mathcal O^+)$ is smooth in characteristic two by Deligne--Pappas \cite[Thm.~2.2, \S2.6]{ThetaDP}. At level $h$ and $hn$ it is geometrically irreducible by the theorem of Rapoport--Deligne--Pappas, in the formulation of Yu \cite[Thm.~1.1]{ThetaYu}. Restriction to the ordinary indecomposable locus gives the Jacobians of smooth genus-two curves with their curves defined on that moduli stack: in genus two the Torelli morphism is an immersion over $\Z$ and its image in characteristic two is the complement of the product locus \cite[Thm.~1.2]{ThetaLandesman} \cite[\S4]{ThetaCvdG}. Its pullback to this smooth reduced open is an isomorphism since the immersion has the whole underlying image there. Passing to full auxiliary level supplies a universal family.

The fibers of the forgetful covering to level $h$ are acted on simply transitively by $\operatorname{SL}_2(\mathcal O/n\mathcal O)$. In particular this is the full generic Galois image by irreducibility. Indeed the alternating determinant pairing takes values in the inverse different and its underlying integral pairing is the trace of the determinant divided by $\sqrt5$; inverse-different duality is perfect even modulo five \cite[\S\S2.11--2.13]{ThetaDP}. Frobenius twist preserves the odd representation by a similitude. In a local factor $R=\mathcal O/\mathfrak p^e$ any nonzero component of a vector can be sent to $\pi^v e_1$, $v<e$, by completing its primitive part to a determinant-one basis. A lower unipotent matrix with entry $j\pi^{e-1-v}$ gives the whole cyclic translate by $T=\pi^{e-1}e_2$ of prime order $\ell$ equal to the residue characteristic. Act identically on all other local components. Lemma~\ref{lem-theta-differences} now excludes the entire orbit from lying on theta. Level $h$ may be varied for each $n$ since testing for a geometric theta point is unchanged by passage to a finite cover. For finite $S$, use $n=N^2$ and the same open incidence condition at $N$ as above. The element $\mathrm{diag}(1+\ell,(1+\ell)^{-1})$ in the $\mathcal O/\ell^2$ factor is the identity modulo $\ell$ with invertible first difference divided by $\ell$, even if $\ell=5$. This conjugacy class occurs on rational fibers by the twist count in Theorem~\ref{thm-theta-density}. On each such fiber the rational supported torsion has exponent dividing $N$, and Theorem~\ref{thm-theta-field} places the geometric supported theta points there.

The locus is nonempty: on Example~\ref{ex-theta-large}, put $s=\pi+V$, where $\pi$ is Frobenius over $\F_2$ and $V$ its Verschiebung. From $\pi V=2$ and $\pi^4-\pi^2+4=0$ we get $s^2=5$. The three rational ramification points give constant étale two-torsion of rank four. Over the perfect base the reduced subgroup splits off, and Cartier duality from the polarization gives $J[2]\simeq(\Z/2)^2\times\mu_2^2$. On the two factors $\pi$ is respectively the identity and zero, and $V$ acts dually. Hence $s-1$ annihilates the whole group scheme $J[2]$. It factors through multiplication by two, and $T=(s-1)/2$ is an integral self-adjoint endomorphism satisfying $T^2+T-1=0$. This gives the required action.

For the density assertion fix one $\ell\in S$. The compatible fine Hilbert--Blumenthal level covers just used have full geometric image $\mathrm{SL}_2(\mathcal O\otimes\Z_\ell)$: at each level this is the transitive frame action on the geometrically connected full level cover. The trace pairing from the inverse different is perfect even at the ramified prime, so the arithmetic similitude of multiplier $s$ has $\mathcal O$-linear determinant $s$. On that determinant coset the four-dimensional polynomial $\det_{\mathbb Q_\ell}(g^d-I)$ does not vanish identically: take $g=\operatorname{diag}(u,s/u)$ with $u\in\Z_\ell^\times$ outside the finite forbidden set. The group over $\mathbb Q_\ell$ is geometrically connected, including in the split case, where it is a product of two special linear groups. The zero-measure and compactness proofs in Theorem~\ref{thm-theta-density} apply on its integral open group. The framed base without auxiliary level contains the full geometric monodromy seen after imposing fine level prime to $2\ell$. Its arithmetic multiplier cosets are therefore the full determinant cosets, and the finite-level frame count proves density one as in Theorem~\ref{thm-theta-density}. Every fixed full odd level is finite étale over this base. The bounded-fiber argument of that theorem applies to each geometrically integral component over its field of definition, every further geometrically integral finite étale cover and every dense open.

\end{proof}

\paragraph{Nonemptiness by dimension.}
The ordinary real-multiplication locus also has a nonemptiness proof
by dimension, using the Hilbert--Blumenthal strata and the structure
of a self-adjoint action on an elliptic product.

\paragraph{Proof outline.}
Irreducibility and the alpha-stratum dimensions identify the ordinary
Hilbert--Blumenthal surface. The self-adjoint quadratic action forces
the factors of every decomposable surface to be isomorphic, so the
decomposable locus has dimension at most one. Its complement in the
ordinary surface is nonempty, and genus-two Torelli supplies the curves.

\begin{proof}[A dimension argument for nonemptiness]
\leavevmode\phantomsection
\label{thm-theta-rm:proof:dimension}
Fix a full auxiliary odd level $h\ge3$ and the principal polarization
type $(\mathcal O,\mathcal O^+)$, where
$\mathcal O=\mathbb Z[\varphi]$ and $\varphi^2-\varphi-1=0$.
The Hilbert--Blumenthal moduli scheme is geometrically irreducible by
the Rapoport--Deligne--Pappas theorem in Yu's formulation
\cite[Theorem~1.1]{ThetaYu}. The prime $2$ is inert, since
$x^2-x-1$ reduces to the irreducible polynomial $x^2+x+1$ over
$\mathbb F_2$. Therefore the Goren--Oort description recalled by Yu
\cite[Section~2.1]{ThetaYu} applies: every alpha stratum is nonempty,
smooth, and of pure dimension $g-|\underline a|$. The ordinary stratum
has $\underline a=(0,0)$ and hence dimension two. Its nonemptiness
can also be seen from an ordinary elliptic curve $E$: the product
polarization on $E\times E$ makes the action
\[
 \iota(\varphi)=
 \begin{pmatrix}1&1\\1&0\end{pmatrix}
\]
self-adjoint, and the displayed matrix satisfies the required quadratic
relation. A full auxiliary level can be chosen over the algebraic closure.

We bound the decomposable locus with its specified action. On a product
principally polarized surface $E_1\times E_2$, a self-adjoint image of
$\varphi$ has the form
\[
 \alpha=\begin{pmatrix}a&\beta^\vee\\\beta&d\end{pmatrix},
 \qquad a,d\in\mathbb Z,
 \qquad \beta\in\operatorname{Hom}(E_1,E_2).
\]
Here the Rosati-fixed integral endomorphisms of an elliptic curve are
integers. The equation $\alpha^2-\alpha-I=0$ excludes $\beta=0$,
since no integer is a root of $x^2-x-1$. Its off-diagonal and first
diagonal entries give, respectively,
\[
 (a+d-1)\beta=0,
 \qquad \beta^\vee\beta=(1+a-a^2)I.
\]
A nonzero map between elliptic curves is an isogeny, so these identities
imply
\[
 a+d=1,
 \qquad \deg(\beta)=1+a-a^2>0.
\]
Thus $a\in\{0,1\}$ and $\deg(\beta)=1$. In particular
$E_1\simeq E_2$. Identifying the factors by $\beta$ puts the action
in one of the two matrices obtained from the displayed matrix by
interchanging the factors. Consequently these decomposable objects
are parametrized by the one-dimensional moduli of elliptic curves,
with only finitely many choices after imposing the fixed auxiliary
level. Their locus has dimension at most one.

The decomposable locus is closed in the moduli of principally polarized
abelian surfaces. Its pullback cannot contain the two-dimensional
ordinary locus. The ordinary indecomposable locus is therefore a
nonempty open; by geometric irreducibility it meets every nonempty
open of the Hilbert--Blumenthal space. The genus-two Torelli interface
identifies this locus with Jacobians of smooth genus-two curves carrying
the specified action
\cite[Theorem~1.2]{ThetaLandesman} \cite[Section~4]{ThetaCvdG}.
No additional choice of an explicit finite-field Frobenius polynomial
is needed for this nonemptiness argument. The finite-field existence
and density conclusions then follow from the previously proved counting
argument on the framed locus.
\end{proof}

\subsection{Alternative proofs of the geometric comparison and permanence}
The following arguments prove the same conclusions as
Lemma~\ref{lem-theta-differences} and the density and permanence clauses
of Theorems~\ref{thm-theta-density} and~\ref{thm-theta-rm}. 

\paragraph{Outline of the intersection argument.}
The principal polarization excludes a nonzero stabilizing translation.
The self-intersection of the genus-two theta divisor then bounds the
number of geometric intersection points.

\begin{proof}[An intersection-theoretic proof of the difference bound]
\leavevmode\phantomsection
\label{lem-theta-differences:proof:intersection}
The Abel image \(i_B(X)\) is a translate of the classical genus-two
theta divisor; its line bundle defines the canonical principal
polarization and has self-intersection \(2\)
\cite[Theorem~6.6 and Exercise~6.12, pp.~21--24]{MilneJacobian}.  If
\(\Theta=\Theta+T\) as divisors, then
\(t_T^*\mathcal O_J(\Theta)\simeq\mathcal O_J(\Theta)\), whence \(T\) lies
in the kernel of that principal polarization; this kernel is trivial.
For \(T\ne0\) the two integral divisors are therefore distinct and
have no common component.  Their intersection number is \(2\),
and every geometric intersection point contributes a positive integer
to that number.  This again proves the bound.  This proof uses the canonical principal polarization of the Jacobian;
the Riemann--Roch proof above uses only the Abel embedding.

\end{proof}

\paragraph{Outline of the open-image argument.}
We first count Frobenius classes in the actual arithmetic coset of a
finite cover. Cayley coordinates show that determinant-zero sets have
Haar measure zero on each open geometric image; compactness makes the
congruence tails uniform in the arithmetic coset. The field theorem
then reduces unbounded supported torsion to these tails and a proper
bounded-torsion incidence locus. Taking the extension-degree limit
before increasing the congruence level proves density. A finite cover
has an open geometric image, so the same proof applies to it directly.

\begin{proof}[A direct proof of density and permanence for open images]
\leavevmode\phantomsection
\label{thm-theta-density:proof:open-image}
Let \(U/\mathbb F_q\) be smooth and geometrically integral, with a
family of genus-two curves in characteristic two and their Raynaud
theta divisors.  Set \(\mathcal O=\mathbb Z[(1+\sqrt5)/2]\) in the
real-multiplication case.  For a finite set \(S\) of odd primes, Theorem~\ref{thm-theta-field}
gives
\begin{equation}\label{eq:theta-open-fieldinput}
x\in\Theta_u\cap J_u\{S\}
\quad\Longrightarrow\quad
\operatorname{Frob}_u^D x=x,
\end{equation}
where one may take
\begin{equation}\label{eq:theta-open-D}
D=\operatorname{lcm}_{\ell\in S}
\bigl|\operatorname{GL}_4(\mathbb F_\ell)\bigr|.
\end{equation}
For the finite-cover count we adapt Meagher's twisting method
\cite[Theorem~1.1 and proof, pp.~196--198; Appendix]{ThetaMeagher},
using the Lang--Weil estimate
\cite[Theorem~7.7.1(i)--(ii)]{ThetaPoonen}.
The arithmetic-coset formulation below permits an open geometric
image, so it applies directly on a finite cover or a level component.

\paragraph{Finite-cover counting in the arithmetic coset}

\label{theta-alt:chebotarev}
Let \(U/\mathbb F_q\) be smooth and geometrically integral of dimension
\(d\), and let \(\rho:\pi_1(U)\twoheadrightarrow G\) be finite.
Write \(H\) for the image of \(\pi_1(U_{\overline{\mathbb F}_q})\),
and \(\gamma H\) for the image of arithmetic Frobenius.  If
\(A\subset G\) is conjugacy-invariant, then
\begin{equation}
\frac{\#\{u\in U(\mathbb F_{q^m}):\rho(\operatorname{Frob}_u)\in A\}}
 {\#U(\mathbb F_{q^m})}
=\frac{|A\cap\gamma^mH|}{|H|}+O(q^{-m/2}),
\label{theta-alt:cosetcount}
\end{equation}
where the constant may depend on the fixed finite cover, but not on
\(m\).

\smallskip

First restrict to a dense affine open of \(U\). Normality ensures
that the restricted cover has the same arithmetic and geometric images.
The omitted closed subset has \(O(q^{m(d-1)})\) points, so this
restriction does not change the stated error term. The finite cover is
then affine, and the equivariant embeddings used below are available.
Let \(V\to U\) be the connected finite-étale Galois cover with
group \(G\), and choose a geometric component \(V_0\) of
\(V_{\overline{\mathbb F}_q}\).  Its stabilizer is \(H\).  For
\(g\in\gamma^mH\), the semilinear map
\(g^{-1}\operatorname{Frob}_q^m\) preserves \(V_0\) and defines
a twist \(V_{g,m}/\mathbb F_{q^m}\) of that geometrically integral
component.  Finite descent is effective here: after a finite
extension the deck transformation and the components are all
defined, and a further power makes the twisting cocycle trivial.
Lang--Weil gives
\[
\#V_{g,m}(\mathbb F_{q^m})=q^{md}+O(q^{m(d-1/2)}).
\]
The constant is uniform in \(g,m\).  Indeed, equivariant embeddings
of the fixed finite cover give embeddings of all these twists with
the same bounded degree and ambient dimension; this is the uniformity
explained in the appendix of \cite{ThetaMeagher}.

For each \(u\in U(\mathbb F_{q^m})\), its fiber in \(V_0\) has
\(|H|\) geometric points.  For each such point \(v\), there is a
unique \(g\in\gamma^mH\) with
\(\operatorname{Frob}_q^m(v)=g(v)\).  Conjugacy invariance of
\(A\) makes all \(|H|\) points count together or not at all.
Summing the preceding point-count estimate over \(g\in A\cap\gamma^mH\) therefore gives
\(|H|\) times the numerator in \eqref{theta-alt:cosetcount}.  Divide by
\(|H|\) and by
\(\#U(\mathbb F_{q^m})=q^{md}+O(q^{m(d-1/2)})\).
This proves the formula for every extension degree, without replacing
the varying coset by the identity coset.

\paragraph{Uniform tails for open geometric images}

Fix an odd prime \(\ell\) and a positive integer \(D\).  In the
symplectic situation let \(G^0=\operatorname{Sp}_{4,\mathbb Q_\ell}\), with standard
four-dimensional representation.  In the RM situation let
\[
E=\mathbb Q(\sqrt5)\otimes\mathbb Q_\ell,\qquad
G^0=\operatorname{Res}_{E/\mathbb Q_\ell}\operatorname{SL}_2,
\]
with its four-dimensional rational representation.  Let \(H\) be
an open subgroup of the integral points of \(G^0\), and let
\(\Gamma\subset\operatorname{GL}_4(\mathbb Z_\ell)\) be a compact group normalizing
\(H\), such that its elements are symplectic similitudes in the
first case, and \(E\)-linear maps of scalar determinant in the
second.  Define
\begin{equation}
P(g)=\det_{\mathbb Q_\ell}(g^D-I),\qquad
a_r(\gamma)=\mu_H\{h\in H:P(\gamma h)\in\ell^r\mathbb Z_\ell\},
\label{theta-alt:tail}
\end{equation}
where \(\mu_H(H)=1\).

\label{theta-alt:uniformtail}
For both situations,
\(\sup_{\gamma\in\Gamma}a_r(\gamma)\to0\) as \(r\to\infty\).

\smallskip

First, \(P\) is not identically zero on any algebraic coset
\(\gamma G^0\).  In the symplectic case, if \(c\) is the
similitude factor, that coset is the full fiber of multiplier \(c\).
After extending scalars its diagonal torus contains
\[
\operatorname{diag}(t_1,t_2,c/t_1,c/t_2).
\]
Choose \(t_1,t_2\) outside the finitely many values for which one
of these four entries has \(D\)-th power \(1\).  Then \(P\ne0\).
In the RM case, after extending scalars the two factors each have
determinant \(c\); choose in them respectively
\(\operatorname{diag}(t_1,c/t_1)\) and \(\operatorname{diag}(t_2,c/t_2)\), with the same
finite exclusions.  This includes split, inert, and ramified
\(\ell\), because the algebraic argument is over a field of
characteristic zero.

Next, the zero locus of \(P\) has Haar measure zero in every
analytic coset \(\gamma H\).  This can be seen without invoking
a general analytic zero-set theorem.  A sufficiently small
congruence subgroup has rational coordinates supplied by the
Cayley transform
\[
A\longmapsto(I+A)(I-A)^{-1}.
\]
For \(\operatorname{Sp}_4\), \(A\) ranges in a small lattice in
\(\mathfrak{sp}_4\); for \(\operatorname{SL}_2\) over \(E\), it ranges in
the trace-zero matrices.  The inverse is
\((g-I)(g+I)^{-1}\).  Since \(\ell\) is odd, these expressions
give coordinates around the identity.  Finitely many translates
cover the compact group \(H\).  On each such chart, \(P\) is a
rational function with nonvanishing denominator and nonzero
polynomial numerator.  Nonzeroness follows from the preceding
algebraic argument and the Zariski density of a Cayley chart in
the connected algebraic coset.

A nonzero polynomial over a finite extension of \(\mathbb Q_\ell\)
has a measure-zero zero set in a finite-dimensional \(\ell\)-adic
box.  Induct on the number of coordinates: write it as a polynomial
in the last coordinate.  Outside the simultaneous vanishing of
its coefficients, which has measure zero by induction using any
nonzero coefficient, each fiber has finitely many roots.  Fubini
then gives measure zero.  Haar measure in a Cayley chart has a
nonvanishing analytic Jacobian relative to coordinate measure, so
the same conclusion holds on \(\gamma H\).

For fixed \(\gamma\), the decreasing sets in \eqref{theta-alt:tail}
intersect in \(\{h:P(\gamma h)=0\}\); continuity from above of
probability measure gives \(a_r(\gamma)\to0\).  For fixed \(r\),
the function \(a_r\) is locally constant on the compact group
\(\Gamma\), because the defining condition depends only on a
finite matrix quotient.  Given \(\varepsilon>0\), for each
\(\gamma\) choose \(r_\gamma\) with
\(a_{r_\gamma}(\gamma)<\varepsilon\).  The corresponding open
neighborhoods cover \(\Gamma\).  A finite subcover and the
maximum of its indices prove that \(a_r<\varepsilon\) everywhere
for all sufficiently large \(r\).  This proves the required
uniformity, including the varying arithmetic Frobenius cosets.

\paragraph{Direct density and permanence for open images}

\label{theta-alt:abstractdensity}
Let \(U/\mathbb F_q\) be a smooth geometrically integral parameter scheme
for genus-two curves in characteristic \(2\).  Assume:
\begin{enumerate}
\item the geometric generic theta support has no nonzero odd torsion;
\item for each odd \(\ell\), the geometric \(\ell\)-adic image
is open in either \(\operatorname{Sp}_4(\mathbb Z_\ell)\) or
\(\operatorname{SL}_2(\mathcal O\otimes\mathbb Z_\ell)\), and the arithmetic image has
the corresponding similitude or scalar-determinant property;
\item the field-of-definition conclusion \eqref{eq:theta-open-fieldinput} holds for
each finite-field fiber.
\end{enumerate}
Then, for every finite odd support \(S\), the proportion of
parameters avoiding every nonzero point of \(\Theta\cap J\{S\}\)
tends to \(1\) over \(\mathbb F_{q^m}\), as \(m\to\infty\).
The same conclusion holds after any geometrically integral
finite-étale pullback and restriction to any dense open.

\smallskip

If \(S\) is empty, the assertion is immediate.  Otherwise take
the integer \(D\) in \eqref{eq:theta-open-D}.  For \(r\geq1\), put
\[
N_r=\prod_{\ell\in S}\ell^r,
\qquad
Z_r=\{u:\Theta_u\cap(J_u[N_r]\setminus\{0\})\ne\varnothing\}.
\]
The set \(Z_r\) is closed: it is the image of the closed incidence
inside the finite-étale scheme \(J[N_r]\setminus0\), which is
finite over \(U\).  It is proper by generic avoidance.  Thus
\begin{equation}
\frac{\#Z_r(\mathbb F_{q^m})}{\#U(\mathbb F_{q^m})}\longrightarrow0
\quad(m\to\infty)
\label{theta-alt:boundedincidence}
\end{equation}
for each fixed \(r\), by the dimension bound for a proper closed
subset and Lang--Weil for \(U\).

Let \(g_{u,\ell}\) be Frobenius on \(T_\ell(J_u)\), for a
parameter defined over \(\mathbb F_{q^m}\).  Suppose that
\begin{equation}
v_\ell\bigl(\det(g_{u,\ell}^D-I)\bigr)<r
\qquad\text{for every }\ell\in S.
\label{theta-alt:gooddet}
\end{equation}
For any \(x\in\Theta_u\cap J_u\{S\}\), the field theorem
implies \(g_u^Dx=x\).  Decompose \(x=\sum_{\ell\in S}x_\ell\)
into its primary components.  Each \(x_\ell\) is fixed by
\(g_{u,\ell}^D\).  We do \emph{not} assert that \(x_\ell\)
lies on theta.  For the integral matrix
\(A=g_{u,\ell}^D-I\), the adjugate identity shows that its
torsion kernel in \((\mathbb Q_\ell/\mathbb Z_\ell)^4\) is killed by
\(\det A\).  Under \eqref{theta-alt:gooddet}, it is therefore killed
by \(\ell^{r-1}\), and in particular by \(\ell^r\).
Consequently \(x\in J_u[N_r]\).  If \(u\notin Z_r\), the
only possibility is \(x=0\).

It follows that the set of failing parameters is contained in
\begin{equation}
Z_r(\mathbb F_{q^m})\ \cup\!
\bigcup_{\ell\in S}
\{u:\det(g_{u,\ell}^D-I)\equiv0\pmod{\ell^r}\}.
\label{theta-alt:badunion}
\end{equation}
For fixed \(r\), \hyperref[theta-alt:chebotarev]{the finite-coset count} applies to each of
the finitely many matrix quotients in this union.  Its main term
is exactly the Haar measure \(a_{\ell,r}(\gamma_{\ell,m})\)
of the indicated condition in the relevant arithmetic coset of
the geometric image.  \hyperref[theta-alt:uniformtail]{the uniform-tail argument} bounds it by a
number \(\varepsilon_{\ell,r}\to0\), independently of \(m\).
Using \eqref{theta-alt:boundedincidence}, we obtain
\[
\limsup_{m\to\infty}
\frac{\#\{\text{failing parameters in }U(\mathbb F_{q^m})\}}
 {\#U(\mathbb F_{q^m})}
\leq\sum_{\ell\in S}\varepsilon_{\ell,r}.
\]
Now let \(r\to\infty\).  The support \(S\) is finite, so the
right side tends to zero.  The order of these limits is essential:
the finite-cover estimate is only used at a fixed level before
the level is allowed to increase.

For a geometrically integral finite-étale cover \(V\to U\),
the geometric fundamental group has finite-index image in that
of \(U\).  Its \(\ell\)-adic image is consequently an open
subgroup of the previous image.  Generic avoidance is preserved
by extension of the generic field; the field theorem concerns
individual fibers and is unchanged.  A dense open \(W\subset V\)
has the same finite monodromy images as \(V\), since \(V\) is
normal.  Thus the whole proof applies anew to \(V\) and \(W\)
over their finite fields of definition.  This argument does not
assert full monodromy after an arbitrary finite-étale pullback.

\end{proof}

The odd levels considered here retain only part of the information
in finite torsors. In characteristic two even an ordinary Jacobian
can occur when the group scheme classifying all pointed finite
torsors changes under extension of algebraically closed fields.
The following specialization of Pauly's construction
\cite[Proposition~4.1]{ThetaPauly} is due to GPT-6 Astra
\cite[Proposition~8.73, pp.~123--125]{IIIBSA22}
\cite[Proposition~16.1, p.~36]{IIIBCaps}.

\begin{example}[An ordinary curve and Nori base change]\leavevmode\clubpenalty=10000\relax\label{ex-theta-nori}\ignorespaces
Let \(k=\overline{\F}_2\), let \(\alpha^2+\alpha+1=0\), and take
the smooth projective model \(X\) of
\[
 y^2+x(x+1)y=x(x+1)(x^3+\alpha x+\alpha).
\]
It is ordinary of genus two. For \(x_0\in X(k)\) and
\(K=\overline{k(t)}\) the canonical homomorphism
\[
 \pi^{\rm N}(X_K,x_0)\longrightarrow\pi^{\rm N}(X,x_0)_K
\]
of Nori fundamental group schemes fails to be an isomorphism.
\end{example}

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-nori:proof}
In the normal form of Laszlo and Pauly
\cite[\S2.3, equation~(2.5) and Lemma~2.1]{IIIBLaszloPauly}
the parameters are \((a,b,c)=(1,1,\alpha)\), with \(abc\ne0\).
Indeed \(z=y/(x(x+1))+\alpha\) gives
\[
           z^2+z=x+\frac{\alpha}{x}+\frac1{x+1}.
\]
The three simple poles contribute \(2\) each to the different
and give \(2\)-rank \(3-1\). Thus the genus and the \(2\)-rank are
both two \cite[Lemma~2.6, p.~712]{ThetaPZ}.

With these parameters in \cite[equation~(3.1)]{ThetaPauly},
Pauly's condition \(a^2+b^2+c^2+a+c=0\) holds since
\(\alpha^2+\alpha+1=0\). We use his Proposition~4.1 and its
proof \cite[pp.~2--4]{ThetaPauly}. The inverse image under
Frobenius pullback of a suitable class
\([A\oplus A^{-1}]\), with \(A\) of order eight, contains a
projective line. Off the Kummer surface its points represent
stable rank-two bundles with trivial determinant. As in
Laszlo and Pauly \cite[Proposition~5.1 and Remark~6.2]{IIIBLP1},
the hyperelliptic involution interchanges the two nonsplit
extension classes. It preserves the stable bundle up to isomorphism
and commutes with Frobenius, so it also preserves the pullback.
Thus the pullback itself splits. Three further pullbacks trivialize it.
This last conclusion requires an isomorphism of bundles, since a
point of the moduli space alone gives only an S-equivalence class.

An \'etale cover of the resulting open of the line carries the
family of stable bundles. The function field of a dominating
component embeds in \(K\), by sending a transcendence basis to
\(t\) and extending through the finite algebraic extension. The
geometric generic member \(E\) on \(X_K\) satisfies
\((F_{X_K}^4)^*E\simeq\mathcal O_{X_K}^{\,2}\), where \(F_{X_K}\)
is absolute Frobenius. It cannot descend to \(X\), since its
coarse moduli point is transcendental over \(k\).

Here is the descent implication in this case. Pauly
\cite[Proposition~2.2, p.~2]{ThetaPauly} attributes it to
Mehta and Subramanian, Proposition~3.1. We follow the
finite-group-scheme argument of \cite[pp.~124--125]{IIIBSA22}.
On the split \(\GL_2\) over \(K\), take the fourth relative
Frobenius, identifying the target twist with \(\GL_2\). It raises
each entry to its sixteenth power. Pushing the frame torsor of
\(E\) out by this homomorphism gives the frame torsor of the
trivial pullback above. A trivialization reduces the structure
group to the finite kernel. Hence \(E\) is essentially finite
\cite[Proposition~3.8]{IIIBNori}.

By Nori's correspondence
\cite[Proposition~2.9, Lemma~3.9, Proposition~3.11 and the
concluding remarks]{IIIBNori}, the representation attached to \(E\)
is simple. A proper nonzero subrepresentation would give a
degree-zero subbundle, contrary to stability. If the displayed
homomorphism were an isomorphism, the representation would
factor through \(G_K\) for a finite quotient group scheme \(G\)
over \(k\). Indeed the finitely many matrix coefficients belong
to one stage of the directed union of coordinate algebras.

Write \(H=\mathcal O(G)^\vee\) and let \(R\) be its Jacobson
radical. The Artin--Wedderburn theorem over the algebraically
closed field \(k\) gives \(H/R=\prod_i M_{n_i}(k)\).
The ideal \(R\otimes_k K\) is nilpotent with semisimple quotient
\(\prod_i M_{n_i}(K)\), so it is exactly the radical after scalar
extension. Every simple \(H\otimes_k K\)-module is therefore
obtained by extending the column module of one matrix factor
over \(k\). The representation descends, and compatibility of the
canonical homomorphism with pullback gives a bundle on \(X\)
whose scalar extension is \(E\). This contradicts the choice of
the moduli point.

The proof of \cite[Corollary~4.2]{ThetaPauly} thus applies here
with a transcendental parameter. The identity extension cannot
supply such a parameter. The finite infinitesimal kernel in this
argument also explains why the example leaves the preceding
prime-to-characteristic \'etale monodromy unchanged.
\end{proof}

\section{Rational tests for cyclic covers}
A rational class-number test concerns one chosen field of definition. The geometric theta condition on a primitive character is preserved by extension of that field. We give an exact rational test and two curves on which its size estimates fail over every extension. We also ask when an automorphism determines the twist at a specified point, and how the least prime differs from the first extension field.

\begin{lemma}[The Abel sum]\leavevmode\clubpenalty=10000\relax\label{lem-theta-abel-sum}\ignorespaces
Let $C/\F_Q$ have genus $g\ge1$ in characteristic $p$, let $P\in C(\F_Q)$, and let $a:G=J_C(\F_Q)\twoheadrightarrow A$ be a nontrivial finite quotient of order prime to $p$. Write $D\to C$ for the pullback by $x\mapsto[x-P]$ of the Lang isogeny modulo $\ker a$. This is a geometrically connected constant $A$-cover split over $P$. Its relative class number $\#J_D(\F_Q)/\#J_C(\F_Q)$ is prime to $p$ exactly when every nontrivial character of $A$ over $\overline{\F}_p$ has nonzero value on
\[
 \sum_{j=0}^{g-1}\ \sum_{E\in {\rm Div}^{+}_j(C)(\F_Q)}
             [a([E-jP])]\in \F_p[A].
\]
Here the outer brackets denote the basis element in the group algebra. \end{lemma}
\sourcecredit{For the Abel map see \citet[Proposition~9.1, pp.~30--31]{MilneJacobian}.
Claude Fable~5.2 proposed the genus-two group-ring
test and the use of effective divisors in general
\cite[T1, A-R2]{IIIBFableMark}.
For the effective-divisor calculation and the simultaneous character
test see \cite[A.7, pp.~7--8]{IIIBQuartic} and
\cite[B.2, pp.~97--98]{IIIBAOneCont}.} \paragraph{Proof outline.} The relative class number can be tested one character at a time. Realizing abelian covers through the Jacobian, as in Milne \cite[Proposition~9.1, p.~30]{MilneJacobian}, gives the connected Lang pullback. Effective-divisor Euler products and Riemann--Roch pair its high- and low-degree character coefficients, so reduction modulo the characteristic leaves precisely the stated Abel sum.

\begin{proof}
\leavevmode\phantomsection
\label{lem-theta-abel-sum:proof}
The fiber at $P$ is the kernel of the quotient isogeny. If the geometric monodromy were a proper subgroup of $A$, the based Abel map would lift through a nontrivial intermediate étale isogeny onto $J_C$. The Jacobian universal property would split that isogeny by a homomorphism of abelian varieties of the same dimension, contradicting multiplicativity of degrees. For a complex character $\psi\ne1$ let $c_j(\psi)$ be the same sum at degree $j$, evaluated in $\psi$. Its generating series is the Euler product $L(\psi,T)$ indexed by closed points, because effective divisors factor uniquely and Frobenius acts on a Lang fiber by translation by the norm of its Abel class (reversing the Frobenius convention interchanges $\psi$ with $\psi^{-1}$). Each class of a degree-$j$ line bundle $M$ contributes $(Q^{h^0(M)}-1)/(Q-1)$ effective divisors. For $j>2g-2$ this number is constant on the classes, so $c_j=0$. With $\kappa=[K_C-(2g-2)P]$, Riemann--Roch and $M\mapsto K_C-M$ give, for $g-1\le j\le2g-2$,
\[
 c_j(\psi)=Q^{j+1-g}\psi(a(\kappa))c_{2g-2-j}(\psi^{-1}).
\]
Indeed after subtracting this multiple of the complementary divisor count the difference is constant on each degree, and the character sum of that constant vanishes. Thus $L(\psi,1)$ reduces modulo $p$ to the asserted evaluation. The regular representation splits into all the characters of $A$. Factoring its local Euler determinants gives $Z(D,T)/Z(C,T)=\prod_{\psi\ne1}L(\psi,T)$, and evaluation of the numerator polynomials at $1$ gives the relative class number. On reduction at a prime over $p$ the characters remain distinct because $p\nmid |A|$. Their product is nonzero precisely when every factor is nonzero.
\end{proof}

\begin{proposition}[The Frobenius determinant for one character]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-one-character}\ignorespaces
Keep the notation of Lemma~\ref{lem-theta-abel-sum}.
Take \(Q=p^f\) and use the Lang map \(F_Q-1\).
Let \(E\) be a finite extension of \(\F_Q\)
containing the roots of unity of order \(|A|\).
Choose a reduction \(\psi\mapsto\bar\psi\) into
\(E^\times\). For \(\psi\ne1\) set
\[
 V_{\bar\psi}=
 \bigl(H^1(D,\mathcal O_D)\otimes_{\F_Q}E\bigr)_{\bar\psi},
 \qquad
 \Phi=H^1(u\mapsto u^Q)\otimes 1.
\]
Use pullback for the deck action. The operator \(\Phi\)
is \(E\)-linear, the space has dimension \(g-1\), and
\[
 \overline{L_P(\psi,T)}
       =\det_E(1-T\Phi\mid V_{\bar\psi}).
\]
Here \(L_P\) is the polynomial \(L\) of the lemma
with the marking indicated. In genus two the scalar
of \(\Phi\) on this line is
\[
           -\sum_{R\in C(\F_Q)}
                        \bar\psi\bigl(a([R-P])\bigr).
\]
\end{proposition}
\sourcecredit{Claude Fable~5.2 proposed the determinant
at one in \cite[\S4.1]{IIIBFableIntake}.
The polynomial identity and its application to
the genus-two scalar are due here to GPT-6 Astra
\cite[A.20, pp.~16--17]{IIIBQuartic}, using
\cite[Theorem~2.2(b)]{IIIBSGA45mod} and
\cite[Expos\'e~XXII, Proposition~2.2.5]{IIIBKatzCong}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-one-character:proof}\ignorespaces
Write \(\pi:D\to C\) for the cover. The projector
\[
    e_{\bar\psi}=\frac1{|A|}
       \sum_{\gamma\in A}\bar\psi(\gamma)^{-1}\gamma^*
\]
on \(\pi_*E\) cuts out a locally constant sheaf
of rank one. On a geometric fibre a function in this
summand satisfies \(h(y+\gamma)=\bar\psi(\gamma)h(y)\).
For a closed point \(x\) of degree \(d\) over \(\F_Q\),
arithmetic Frobenius at \(x\) sends \(y\) to \(y+b\)
with \(b=a([x-dP])\). Indeed summing the \(d\)
conjugates of the Lang equation telescopes to
\(F_Q^d(y)-y=b\) on the quotient.
Geometric Frobenius on functions thus sends \(h(y)\)
to \(h(y+b)\). This gives the local factor
\((1-\bar\psi(b)T^d)^{-1}\). Reversing the character
convention inverts the character on both sides.

In the notation of Deligne's \emph{Rapport}
\cite[\S\S1.5--1.7, pp.~79--80]{IIIBSGA45rapport},
the degree used in the Euler product is \(fd\).
Thus \(T=t^f\) in
\cite[\S2.1, Theorem~2.2(b) and (2.4.1), p.~116]{IIIBSGA45mod}.
The theorem applies to a separated scheme of finite
type over \(\F_Q\), with constructible coefficients of
finite Tor dimension over a reduced noetherian ring of
characteristic \(p\). Here \(C\) is proper and the
coefficient ring is the field \(E\). It is important
to use the determinant identity. In characteristic \(p\)
a logarithmic derivative misses factors in \(T^p\).
In \cite[\S\S2.8--2.13, pp.~117--119]{IIIBSGA45mod}
one compares the coefficient of \(T^n\) by applying
the trace formula to the \(n\)-th symmetric power.

Since \(\pi\) is finite étale, cohomology of the sheaf
is the indicated summand of cohomology of the geometric
cover with coefficients in \(E\). In degree zero it is
zero by connectedness. In degrees at least two the
whole cohomology vanishes by Artin--Schreier. Indeed
the difference of absolute \(p\)-power Frobenius and
the identity is surjective on first coherent cohomology
over the algebraic closure, and higher coherent
cohomology vanishes
\cite[Expos\'e~XXII, Proposition~2.0 and Corollary~2.1,
pp.~406--407]{IIIBKatzCong}.
Only the determinant in degree one remains.

On extending scalars to the algebraic closure,
Katz's comparison
\cite[Expos\'e~XXII, (2.2.6)--(2.2.13), pp.~408--409]{IIIBKatzCong}
identifies geometric Frobenius there with \(\Phi\)
on the stable image. In fact absolute \(Q\)-power
Frobenius is the product of \(\Phi\) with arithmetic
Frobenius on the coefficients. On the vectors fixed
by absolute \(p\)-power Frobenius the product acts
as one. This comparison commutes with the deck
transformations, so we may apply \(e_{\bar\psi}\).
The nilpotent part contributes the factor one, giving
the asserted polynomial over \(E\).

The corresponding summand of \(\pi_*\mathcal O_{D_E}\)
is a line bundle of degree zero, since its \(|A|\)-th
tensor power is trivial by multiplication on the
torsor. It has no section other than zero, since all
global functions on \(D_E\) are constant. Riemann--Roch
now gives \(g-1\). In genus two the coefficient of
\(T\) in the Abel sum is the negative of the scalar,
as claimed.
\end{proof}

\begin{corollary}[The canonical class at a prescribed point]\leavevmode\clubpenalty=10000\relax\label{cor-theta-pointed-canonical}\ignorespaces
Let $C/k$ be a genus-two curve over a finite field of characteristic $p$, let $P\in C(k)$, and let $a:J_C(k)\twoheadrightarrow\Z/n$ have odd order prime to $p$, and suppose that $-1\in\langle p\rangle\subset(\Z/n)^\times$. If $a(\kappa)\ne0$ for $\kappa=[K_C-2P]$, the primitive factor of conductor $n$ of the $P$-split Lang cover has order prime to $p$ over $k$. In particular if $\kappa$ has a nonzero $r$-primary component at an odd prime $r\ne p$ with $\operatorname{ord}_r(p)$ even, there is such a pointed cover of degree a power of $r$.
\end{corollary}
\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-pointed-canonical:proof}
For a faithful reduced character $\chi$ put $S_\chi=\sum_{R\in C(k)}\chi(a([R-P]))$. The genus-two hyperelliptic involution takes $[R-P]$ to $\kappa-[R-P]$, so $S_\chi=\chi(a\kappa)S_{\chi^{-1}}$. If $p^j=-1\bmod n$, then $S_{\chi^{-1}}=S_\chi^{p^j}$. The equality $S_\chi=-1$ would force $\chi(a\kappa)=1$, contradicting faithfulness. The product of the factors $1+S_\chi$ over the faithful characters is the reduced class number of the primitive factor, by the Euler-product and conductor decomposition in Lemma~\ref{lem-theta-abel-sum} and Proposition~\ref{prop-theta-constant-twists}. For the final assertion project the $r$-primary group onto a cyclic factor of order $r^e$ in which $\kappa$ has nonzero coordinate. The order of $p$ modulo this power is even, and the unit group of an odd prime power has the unique involution $-1$.
\end{proof}

\begin{corollary}[All cyclic quotients of a prescribed finite image]\leavevmode\clubpenalty=10000\relax\label{cor-theta-fourier-quotients}\ignorespaces
Let $C/k$ be a genus-two curve over a finite field of characteristic $p$, let $P\in C(k)$, and put $\kappa=[K_C-2P]$. Suppose $a:J_C(k)\twoheadrightarrow A$ satisfies $a(\kappa)=0$, where $A$ has odd exponent $n$ prime to $p$ and $\langle p,-1\rangle=(\Z/n)^\times$. Put $T=[0]+\sum_{R\in C(k)}[a([R-P])]$ in $\F_p[A]$. A nontrivial cyclic quotient of $A$ with rational primitive factor of order prime to $p$ exists precisely when
\[
 T\ne\frac{\#C(k)+1}{|A|}\sum_{h\in A}[h].
\]
\end{corollary}
\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-fourier-quotients:proof}
Indeed character evaluation is an isomorphism over $\overline{\F}_p$ by Fourier inversion. The right side has the same augmentation and vanishes at every nontrivial character. A nonzero nontrivial evaluation therefore supplies a character and its cyclic image of conductor $m\mid n$. All faithful characters of that quotient are related by $p$-power or inversion: reduction $(\Z/n)^\times\to(\Z/m)^\times$ is surjective, and $a(\kappa)=0$ gives inversion invariance by the involution above. Thus every faithful evaluation is nonzero. Conversely a primitive factor of order prime to $p$ has each such evaluation nonzero by the same Euler factorization. This argument makes no requirement on the smaller-conductor factors of the cyclic quotient.
\end{proof}
\paragraph{Counting all prime quotients at once.}
When \(p\) itself generates the units modulo \(\ell\),
we can dispense with the condition on the canonical
class in Corollary~\ref{cor-theta-fourier-quotients}
for quotients of exponent \(\ell\). This allows any
rational marking. A count of differences can then
force the existence of a suitable quotient without
specifying a character.
The congruence for a collision was proposed in
\cite[\S4.1]{IIIBFableIntake}. The argument for a
prescribed quotient using a coset containing a
single point was proposed in \cite[T1, A-R3]{IIIBFableMark},
with the primitive-root hypothesis in force.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-count-lines}\ignorespaces
Let \(C/k\) be a smooth proper geometrically connected
curve of genus two over a finite field of characteristic
\(p\), with \(P\in C(k)\). Let \(\ell\ne p\) be an
odd prime with \(\operatorname{ord}_\ell(p)=\ell-1\).
Put
\[
 G=J_C(k),\qquad H=\ell G,\qquad V=G/H,\qquad N=\#C(k),
\]
and suppose \(V\ne0\). Write \(N_b\) for the number of
points \(R\in C(k)\) with \([R-P]\bmod H=b\).
Suppose either \(|V|>N\) or \(N\equiv-1\bmod p\).
If
\[
 N_0(N_0-1)+(p-1)(N-N_0)>2(|H|-1),
\]
some quotient \(G\twoheadrightarrow\Z/\ell\) gives
a cover split over \(P\) with relative class number
prime to \(p\). It suffices that
\((p-1)(N-1)>2(|H|-1)\) in place of the displayed
inequality.

For one prescribed surjection with kernel \(H'\),
the same conclusion holds for that surjection if
\(\ell>N\ge2|H'|\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.7--A.8, A.10 and A.35]{IIIBQuartic}.
For the single quotient see also
\cite[B.3, pp.~39--40]{IIIBAOne} and
\cite[B.3, pp.~98--99]{IIIBAOneCont}.
Compare the geometric count in
\cite[A.C2.21, pp.~66--67]{IIIB149Push}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-count-lines:proof}\ignorespaces
If every prime quotient fails, the Abel sum of
Lemma~\ref{lem-theta-abel-sum} vanishes at some
nontrivial character of each quotient. Its coefficients
are in \(\F_p\). Taking \(p\)-th powers therefore gives
vanishing at every nontrivial character of that quotient.
Every nontrivial character of \(V\) occurs this way.
By Fourier inversion over \(\overline{\F}_p\),
\[
 [0]+\sum_{b\in V}N_b[b]=\frac{N+1}{|V|}\sum_{b\in V}[b].
\]
The scalar is zero. Indeed either the numerator
vanishes modulo \(p\), or there is an empty coset,
necessarily nonzero since \(P\) lies over zero.
Thus \(N_0\equiv-1\bmod p\) and every \(N_b\)
for \(b\ne0\) is divisible by \(p\).

Count ordered pairs of distinct points in the same
coset. Each difference in \(H\setminus\{0\}\)
has at most two representations by the degree-two
pencil argument of Lemma~\ref{lem-theta-differences},
which applies to the Abel curve in every characteristic.
For \(b\ne0\), either \(N_b=0\) or \(N_b\ge p\).
It follows that
\[
 N_0(N_0-1)+(p-1)(N-N_0)
 \le\sum_b N_b(N_b-1)\le 2(|H|-1).
\]
Since \(N_0\ge p-1\), the left side exceeds or equals
\((p-1)(N-1)\) by \((N_0-1)(N_0-p+1)\).
This contradicts either sufficient inequality.

For the specified surjection, repeat Fourier
inversion on \(G/H'\) using its empty coset.
Failure would imply that every nonzero coset
containing a point contains at least \(p\).
At most \(2(|H'|-1)\) points share their coset
with another, by the same ordered-pair count.
At least two points are therefore alone in their
cosets. At least one of these cosets is nonzero,
a contradiction.
\end{proof}

The simultaneous test uses the image of multiplication
by \(\ell\). This can be much smaller than the kernel
of any one surjection, as in
Example~\ref{ex:iiib-scalar-thirteen}. Neither
inequality supplies a field or a prime satisfying
its hypotheses. In higher genus the Abel sum
also involves divisors of degree at least two.

\begin{example}[A single point in each occupied coset]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-singletons}\ignorespaces
Let \(k=\F_4\), \(\alpha^2+\alpha+1=0\),
\(h=x^2+x+\alpha\), and take the smooth proper model
\[
 C\colon y^2+hy=h(\alpha xh+\alpha^2),\qquad
 P=(\alpha^2,0).
\]
Here \(G=J_C(k)\) has order \(14\), and \(C(k)\)
has five elements, all in different cosets of \(7G\).
In particular \(7>5\ge2|7G|\). Yet the relative class
number for the quotient of order seven split at \(P\)
is even.
\end{example}
\sourcecredit{GPT-6 Astra
\cite[computation accompanying A.10, the two markings
over \(\F_4\)]{IIIBQuartic}. The example tests the
effect of dropping the primitive-root assumption in
\cite[T1, A-R3]{IIIBFableMark}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{ex:iiib-singletons:proof}\ignorespaces
Dividing by \(h^2\) gives the Artin--Schreier
function \(\alpha x+\alpha^2/h\). Its three simple
poles, the two roots of \(h\) and infinity, give
genus two \cite[Lemma~2.6]{ThetaPZ}. Write \(O\)
for the point at infinity. The two points over \(1\)
and the two over \(\alpha^2\), together with \(O\),
are all the rational points. Over \(\F_{16}\) the
four elements of \(k\) each give two points, the
two roots of \(h\) each give one, and the remaining
finite fibres are empty. To check the last assertion
write \(x=u+vt\), with \(u,v\in k\) and \(t^2+t=\alpha\).
Away from \(h=0\), the trace to \(k\) of the function is
\[
 \alpha v+\frac{\alpha^2(v^2+v)}{h(x)h(x)^4}.
\]
For \(v=1\) this equals \(\alpha\).
For \(v=\alpha,\alpha^2\) the denominator is
\(\alpha^2,\alpha\), respectively, since \(u^2+u\)
is zero or one. The traces are then \(\alpha,\alpha^2\),
both of absolute trace one.

There are \((5^2+11)/2=18\) rational effective
divisors of degree two, counting unordered pairs
and closed points of degree two. Each rational class
of that degree has one such divisor except the
canonical class \(2O\), which has five by
Riemann--Roch. Thus \(\#G=14\).
In \(G/7G\) write \(U,V\) for the images of
\([P-O]\) and \([(1,0)-O]\). The norm of \(y\) is
\[
       h(\alpha xh+\alpha^2)=
       \alpha h(x+1)(x+\alpha^2)^2.
\]
At the two roots of \(h\) the points are ramified
and their differences from \(O\) have order two.
The remaining zeros are \((1,0)\) and twice \(P\),
and \(y\) has its only pole at \(O\).
Hence \(2U+V=0\). The involution \(y\mapsto y+h\)
negates the classes based at \(O\). If \(U=0\)
all five classes based at \(O\) would lie in \(7G\),
of order two, impossible by injectivity of the Abel map.

Identify the quotient with \(\Z/7\) by sending \(U\)
to \(5\). Subtracting \(U\) from \(0,\pm U,\pm V\)
gives \(0,2,4,5,6\) in some order. The canonical
difference \([2O-2P]\) has image \(4\).
For a primitive seventh root \(\zeta\),
Lemma~\ref{lem-theta-abel-sum} gives
\[
 L(\zeta,1)=1+(1+\zeta^2+\zeta^4+\zeta^5+\zeta^6)
             +4\zeta^4=1-\zeta-\zeta^3+4\zeta^4.
\]
Modulo two the polynomial is \(1+X+X^3\), one of
the two cubic factors of \(\Phi_7\).
Thus exactly one of the two orbits of nontrivial
characters under squaring gives zero.
For the exact norm, multiplying the six conjugate
expressions before reduction by \(\Phi_7\), using
\(X^7=1\) and the unsimplified expression above,
gives \(149392+141768\sum_{j=1}^6X^j\).
The relative class number is \(7624\).
The other marking over \(\alpha^2\) inverts the
characters and gives the same answer.
\end{proof}

Here \(2\) has order three modulo seven. Its powers
also miss \(-1\), so the canonical difference alone
cannot be used as in
Corollary~\ref{cor-theta-pointed-canonical}.

\paragraph{What a collision would force.}
The rational torsion argument occurs in two forms
in Claude Fable~5.2's notes of 14~November.
One uses the difference of a class and its translate
for a prime cyclic quotient
\cite[\S4.1]{IIIBFableIntake}. The other uses
the invariant summand for a constant deck group
of odd order prime to \(p\)
\cite[\S4.1 and T1, A-R1]{IIIBFableMark}.
Retain \(G,H,V\) and the primitive-root hypothesis,
but drop the size and congruence hypotheses.
If the prime-to-\(p\) sections of \(P\) and a
distinct \(Q\in C(k)\) were geometrically conjugate,
then
\[
 N_b\equiv N_0+1\bmod p\qquad (0\ne b\in V).
\]
This necessary condition
\cite[A.4--A.5 and A.10]{IIIBQuartic} uses only
the forward implication in
Proposition~\ref{prop-charp-covering}. Indeed
each cover \(D\) above would have rational lifts
\(P',Q'\) with \(T=[Q'-P']\) of \(p\)-power
order. A relative class number prime to \(p\)
would make all of \(J_D(k)[p^\infty]\) come from
\(G\) by pullback, as in
Section~\ref{sec:iiib-freenorm}. A deck generator
\(\gamma\) would then fix \(T\). But
\(\gamma Q'+P'\sim Q'+\gamma P'\) gives disjoint
equivalent divisors of degree two on \(D\), so
\(D\) is hyperelliptic. Its genus is \(\ell+1\)
by Riemann--Hurwitz. By uniqueness of the pencil
\(\gamma\) acts on its projective line, with a
geometric fixed point. The fibre there has at most
two points, so the odd-order generator fixes a
point of \(D\), contrary to \'etaleness.
Every quotient must therefore fail. The Fourier
identity in the proof gives the displayed congruence.
When \(|V|>N\), the common coefficient again vanishes.
If it cannot vanish, as for even \(N\) in
characteristic two, an empty coset suffices by
itself. See Corollary~\ref{cor-theta-even-counts}.

\paragraph{What remains of the pair count in higher genus.}
The upper bound has an analogue for every genus.
In the lower bound one needs information on the
individual cosets. This is where the terms of degree
two and higher in Lemma~\ref{lem-theta-abel-sum}
make a difference.

\begin{proposition}[Pairs with the same image]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-pairs}\ignorespaces
Let \(C/k\) be smooth, proper and geometrically
connected of genus \(g\ge2\), with \(P\in C(k)\)
and \(k=\F_q\) of characteristic \(p\). For any
quotient \(a:J_C(k)\twoheadrightarrow A\) write
\(m=|A|\), \(N=\#C(k)\) and
\(N_b=\#\{R\in C(k):a([R-P])=b\}\). Then
\[
 \sum_{b\in A}N_b(N_b-1)
 \ \le\ \frac{N^2}{m}+\frac{m-1}{m}(2g-2)^2q-N.
\]
If \(p\mid N_b\) for each \(b\ne0\), the left side
is at least \((p-1)(N-N_0)\).
\end{proposition}
\sourcecredit{Claude Fable~5.2 proposed comparing the
counts in \cite[\S4.1]{IIIBFableIntake}. The estimate
with its numerical conditions is due to GPT-6 Astra
\cite[A.11, p.~10]{IIIBQuartic}. See also
\cite[B.3, pp.~39--40]{IIIBAOne} and
\cite[B.3, pp.~98--99]{IIIBAOneCont}. The character
bound is Katz's \cite[proof of Proposition~9.1.3,
p.~185]{IIIBKatzTwisted}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-pairs:proof}\ignorespaces
For a complex character \(\rho\) of \(A\), put
\(S_\rho=\sum_{R\in C(k)}\rho(a([R-P]))\).
Orthogonality counts ordered pairs with the same image.
Removing the diagonal gives
\[
 \sum_b N_b(N_b-1)=
 \frac{1}{m}\left(N^2+\sum_{\rho\ne1}|S_\rho|^2\right)-N.
\]
For \(\rho\ne1\) Katz proves
\(\lvert S_\rho\rvert\le(2g-2)\sqrt q\).
We use the single sum in his proof. The restrictions
\(d\ge2g+1\) and \(q\ge16g^2\) in his
Theorem~9.1.2~bis concern the subsequent estimate for
tuples.

Indeed the Lang isogeny is \'etale even if \(p\mid m\).
Pull the rank-one local system of \(\rho a\) back
along the based Abel map, using coefficients in
\(\overline{\Q}_\lambda\) for a prime \(\lambda\ne p\)
and a choice of roots of unity. The map induces an
isomorphism on geometric abelian fundamental groups
\cite[Proposition~9.1 and Corollary~9.6,
pp.~30--32]{MilneJacobian}. Thus the local system
is geometrically nontrivial. Its \(H^0\) and \(H^2\)
vanish, and the unramified Euler characteristic gives
\(\dim H^1=2g-2\). This \(H^1\) is a summand of that
of the smooth proper covering curve, so its Frobenius
eigenvalues have absolute value \(\sqrt q\)
\cite[\S11, pp.~35--37]{MilneJacobian}. The trace
formula gives \(S_\rho\) as minus the trace on this
summand, up to replacing \(\rho\) by its inverse
when switching the sign of the Lang isogeny.
This proves the upper bound. For the lower bound
each occupied coset \(b\ne0\) contributes at least
\((p-1)N_b\).
\end{proof}

For example, writing \(c=(2g-2)^2\), the upper
bound implies the estimate \(N^2/m+(c-1)q\) by
direct comparison only if \(N+cq/m\ge q\).
The diagonal has \(N\) elements. Even over growing
fields one must control \(N^2/m\) and \(N_0\),
as well as exhibit suitable quotients. The inequality
\(p>c\) alone supplies none of these. There is also
a prior difficulty. In genus three the point sum
can suggest a relative class number prime to \(p\)
when the degree-two term makes it divisible by \(p\).

\begin{example}[The degree-two term in genus three]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-degree-two}\ignorespaces
Let \(C/\F_2\) be the smooth proper model of
\(y^2+y=x^7+x^3\), marked at \(P=\infty\).
There is a quotient onto \(\Z/3\) with
\((N_0,N_1,N_2)=(3,1,1)\). For either nontrivial
character the point sum plus one is \(3\),
but the relative class number of the split cover
is \(196\).
\end{example}
\sourcecredit{GPT-6 Astra
\cite[A.12, p.~11]{IIIBQuartic} gives the example
by enumerating reduced divisors. We give a direct
verification using the pole orders at \(P\).}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{ex:iiib-degree-two:proof}\ignorespaces
The single pole of order seven gives one totally
ramified point with different exponent eight
\cite[Lemma~2.6 and its proof]{ThetaPZ}.
Thus \(P\) is rational, \(g=3\) and
\(\operatorname{div}(dx)=4P\). The functions
\(x,y\) have pole orders two and seven at \(P\).

The numbers of points over \(\F_2,\F_4,\F_8\)
are \(5,5,11\). Over \(\F_4\), for \(x\ne0\)
the right side equals \(x+1\), of trace zero
only for \(x=1\). Over \(\F_8\) it equals
\(1+x^3\) for \(x\ne0\), of trace zero for four
such \(x\) since cubing permutes the units.
In each field \(x=0\) contributes two points.
Consequently the first three power sums of
Frobenius are \(-2,0,-2\). Newton's identities
and reciprocity give the zeta numerator
\cite[Theorem~11.1 and Corollary~11.4]{MilneJacobian}
\[
 1+2T+2T^2+2T^3+4T^4+8T^5+8T^6 .
\]
Thus \(\#J_C(\F_2)=27\).

Put \(u=[(0,0)-P]\). If \(9u=0\), a function
with divisor \(9(0,0)-9P\) would have the form
\(A(x)+(x+b)y\) with \(\deg A\le4\). Indeed the
affine curve is smooth and its ring is free over
\(\F_2[x]\) on \(1,y\), with distinct pole orders
for the resulting monomials. At \((0,0)\), \(x\)
is a parameter and \(y=x^3+x^6+x^7+O(x^{12})\).
The coefficients of \(x^6,x^7\) in the function
would be \(b,1+b\), which cannot vanish together.
Hence \(u\) generates the group. The function
\(y+x^3\) has norm \(x^6(x+1)\), so its zero
divisor is \(6(0,0)+(1,1)\). It follows that
\([(1,1)-P]=-6u\). Points exchanged by \(y\mapsto y+1\)
give opposite classes, by the divisors of \(x\)
and \(x+1\).

Send \(u\) to \(1\bmod3\). The five images are
\(0,1,-1,0,0\). There are no closed points of
degree two since the first two point counts agree.
The fifteen unordered pairs with repetition give
counts \(7,4,4\) in degree two. Indeed the three
points over zero give six pairs, and the two
opposite images give one further pair over zero.
For either nontrivial character, the coefficients
of degrees one and two are therefore \(3-1=2\)
and \(7-4=3\). Since \(K_C\sim4P\), the symmetry
in Lemma~\ref{lem-theta-abel-sum} gives
\[
 L(\rho,T)=1+2T+3T^2+4T^3+4T^4.
\]
Both factors take the value \(14\) at one.
Their product is \(196\), although \(2\) generates
the units modulo three and \(1+2\) is odd.
\end{proof}

The example concerns the test for this cover.
It gives no pair of distinct points with conjugate
sections.

\paragraph{A cyclic step inside a nonabelian example.}
\label{par:iiib-abel-fermat}
In Proposition~\ref{prop:iiib-fermat-39} take the
cover \(C_{19}\to C_7\) after splitting a prescribed
point \(P\) over \(k=L_m\). It comes from a quotient
of \(J_{C_7}(k)\) as in Lemma~\ref{lem-theta-abel-sum}.
Indeed the pointed Abel map identifies geometric
abelian fundamental groups
\cite[III, Proposition~9.1]{c3-MilneAV2008}.
The geometric character to \(\Z/3\) kills \(F-1\)
on this group, since the deck group is constant.
On the Jacobian the cokernel of \(F-1\) on the
geometric fundamental group is \(J_{C_7}(k)\),
by the exact sequence of the \'etale Lang isogeny
\(F-1\). The splitting at \(P\) determines the
arithmetic character from its geometric restriction.
Hence both nontrivial characters give nonzero
Abel sums modulo two, since
\((1-(-64)^m)^{24}\) is odd. The full cover
\(D\to C_7\) has even relative class number and
nonabelian group. Only the intermediate step
uses the lemma.

\paragraph{When the marking determines a good twist.}
\label{par:iiib-prescribed-orbit}
Corollary~\ref{cor-theta-pointed-canonical} tests the factor of exact conductor \(n\).
Even in genus two a nonzero \(\ell\)-primary component of
\(\kappa\) can be divisible by \(\ell\). It may be visible
in a cyclic quotient of order \(\ell^e\) and invisible
in every quotient of order \(\ell\), as happens for the
element \(\ell\) of \(\Z/\ell^2\). We now ask for the
\emph{whole} relative class number to be a unit at \(p\),
with a prescribed prime degree. For this question it helps
to follow all the twists at once
\cite[B.141, pp.~275--279, and B.145, pp.~285--289]{IIIBAOneCont}.

Let \(C/k\) be a smooth proper geometrically connected curve of
genus \(g\ge2\) over a finite field of characteristic \(p\).
Fix \(P\in C(k)\) and a surjection
\(\chi:J_C(k)\to\Z/\ell\), for an odd prime \(\ell\ne p\).
Index the constant twists \(D_t\) of the associated Lang cover
so that the Frobenius translation at a closed point of degree
\(d\) is increased by \(dt\). Thus \(D_0\) splits at \(P\).

\begin{proposition}[The action of an automorphism on the twists]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-automorphism-twists}\ignorespaces
Suppose \(\tau\in\mathrm{Aut}_k(C)\) and
\(\chi\circ\tau_*=u\chi\) with \(u\in\langle p\rangle
\subset\F_\ell^\times\) of order \(m>g-1\).
Put \(a=\chi([\tau P-P])\). Then
\[
  p\mid\frac{\#J_{D_t}(k)}{\#J_C(k)}
     \quad\Longrightarrow\quad t=\frac{a}{u-1}.
\]
In particular, if \(a\ne0\), the pointed cover \(D_0\) succeeds
over \(k\) and over every extension of degree prime to \(\ell\).
\end{proposition}
\sourcecredit{The orbit argument and the quartic below are from
\cite[B.145, pp.~285--289]{IIIBAOneCont}.}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-automorphism-twists:proof}\ignorespaces
Fix a primitive \(\ell\)-th root \(\zeta\). For \(i\in\F_\ell^\times\)
write \(L_i(T)\) for the factor of Lemma~\ref{lem-theta-abel-sum}
with character \(b\mapsto\zeta^{ib}\). The factor of the twist
is \(L_i(\zeta^{it}T)\) by the degree rule. Reduction at a prime
over \(p\) gives \(\deg\overline L_i\le g-1\) and
\(\overline L_i(0)=1\). On each rational effective divisor \(E\)
of degree \(d\) one has
\[
 \chi([\tau E-dP])=u\chi([E-dP])+da.
\]
Permuting the summands in the Abel sum therefore gives
\(L_{iu}(T)=L_i(\zeta^{-ia}T)\).

If the ratio is divisible by \(p\), some
\(\overline L_i(\bar\zeta^{it})\) vanishes. Raise this
equality to a power \(p^j\equiv u\bmod\ell\). On coefficients
this replaces \(i\) by \(iu\), so
\[
 0=\overline L_{iu}(\bar\zeta^{iut})
   =\overline L_i(\bar\zeta^{i(ut-a)}).
\]
Thus every element of the orbit of \(t\) under \(t\mapsto ut-a\)
supplies a root of the same polynomial. They give distinct
roots since \(\bar\zeta\) has order \(\ell\). Translation by
the unique fixed point identifies this permutation with
multiplication by \(u\). Every other orbit has length \(m\),
exceeding the degree bound.

Over the extension \(k_n/k\) of degree \(n\), the base change
of the pointed cover corresponds to
\(\chi\circ\mathrm{Nm}_{k_n/k}\). Indeed, for \(q=\#k\) and
\(F\) the \(q\)-power Frobenius, factor the Lang map as
\(F^n-1=(F-1)(1+F+\cdots+F^{n-1})\). The second factor on
\(J_C(k_n)\) is the norm. It commutes with \(\tau_*\) and
acts by \(n\) on \(J_C(k)\). Hence for \(\ell\nmid n\)
the new character is still surjective and its shift is \(na\).
This gives the assertion for \(D_0\).
\end{proof}

\begin{corollary}[The canonical class and the cubic test]
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-three-criterion}\ignorespaces
Let \(C/k\) have genus two over a finite field of
characteristic \(p\), let \(P\in C(k)\), and put
\(\kappa=[K_C-2P]\). For an odd prime \(\ell\ne p\)
of even \(\operatorname{ord}_\ell(p)\), each quotient
\(\chi:J_C(k)\twoheadrightarrow\Z/\ell\) nonzero on \(\kappa\)
gives a constant cyclic étale cover split over \(P\) with relative class
number prime to \(p\). If \(\kappa\notin\ell J_C(k)\)
there are at least \(\ell^{r-1}\) such covers, where
\(r=\dim_{\F_\ell}J_C(k)/\ell J_C(k)\).

For \(p=2\) and \(\ell=3\) the relative class number
of an individual constant cyclic étale cover split
over \(P\) is odd exactly when its
Prym has geometric \(2\)-rank zero or
\(\chi(\kappa)\ne0\).
Over some finite extension of \(k\) there is such
a cubic cover with odd ratio if and only if
\[
  \Theta\text{ contains a point of order three}
  \qquad\text{or}\qquad
  \kappa\notin3J_C(k).
\]
Here \(\Theta\) is the geometric theta divisor of
locally exact differentials. In the second case the
ground field suffices.
\end{corollary}
\sourcecredit{GPT-6 Astra
\cite[A.25--A.26, pp.~21--22]{IIIBQuartic}.
For the count and the twist see
\cite[B.141, pp.~275--279]{IIIBAOneCont}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-three-criterion:proof}\ignorespaces
In genus two the canonical pencil gives a separable double cover
of the line. Indeed \(h^0(K_C-R)=1\) for each geometric point
\(R\), since a degree-one map to the line is impossible. The
pencil thus has no base point. In characteristic two a purely
inseparable quadratic extension of \(k(x)\) would be the rational
field \(k(x^{1/2})\). The involution \(\iota\) is defined over
\(k\), with \(R+\iota R\sim K_C\). It acts by \(-1\) on the
Jacobian and gives \(a=\chi(\kappa)\). If
\(\operatorname{ord}_\ell(p)\) is even then \(u=-1\)
is a power of \(p\). Only the twist \(2t+\chi(\kappa)=0\)
can fail. This applies also in characteristic two.

More precisely, if \(\kappa\notin\ell J_C(k)\) and
\(r=\dim_{\F_\ell}J_C(k)/\ell J_C(k)\), there are at least
\(\ell^{r-1}\) successful pointed covers of degree \(\ell\)
up to isomorphism over \(C\). Indeed
\((\ell-1)\ell^{r-1}\) linear forms are nonzero on the image
of \(\kappa\). Identifying scalar multiples gives the count,
since distinct kernels give distinct geometric quotients.
Divisibility of \(\kappa\) by \(\ell\) over \(k\) persists
over every extension. In particular this test leaves the
Weierstrass markings undecided.

Now suppose \(p=2\) and \(\ell=3\). Work over \(k\)
or replace \(k\) by any finite extension. For any
surjection \(\chi\) choose a primitive cube root
\(\zeta\) in \(\F_4\) and form
\[
 S=\sum_{R\in C(k)}\zeta^{\chi([R-P])}.
\]
The two reduced character sums are \(S,S^2\).
The involution gives \(S=\zeta^{\chi(\kappa)}S^2\).
Hence \(S=0\) or \(S=\zeta^{-\chi(\kappa)}\).
By Lemma~\ref{lem-theta-abel-sum} the ratio is odd
precisely when \(S\ne1\).

By Proposition~\ref{prop:iiib-one-character} the
linear Frobenius scalars on the two new lines are
\(S,S^2\), after extending coefficients if needed.
The stable part therefore has dimension zero or two,
respectively as \(S=0\) or \(S\ne0\). This dimension
is the geometric \(2\)-rank of the Prym by the
Artin--Schreier comparison and the norm isogeny of
degree prime to two. This proves the individual test.

Over the algebraic closure, squaring interchanges the
two character lines. A Frobenius arrow between their
first cohomology spaces vanishes just when the
corresponding class lies on \(\Theta\), by the sequence
of \citet[\S1, p.~74]{ThetaRaynaud} used in
Theorem~\ref{thm-theta-density}. Thus the stable part
vanishes exactly when the geometric line of order
three meets \(\Theta\) away from zero. Every such
line in \(J_C[3]\) defines a geometric cyclic cover
by the Kummer sequence. If there is a line meeting
\(\Theta\) away from zero,
descend the cover, its deck action and a lift of \(P\)
to one finite extension. It works there.
Otherwise all these Pryms are ordinary. If
\(\kappa=3x\) in \(J_C(k)\), the equality holds after
every extension and all cubic characters kill
\(\kappa\). This proves necessity. The first part
already gives the remaining sufficiency.
\end{proof}

\paragraph{A family in genus two.}
For a prime \(p\ge5\), \(p\equiv2,5\bmod9\), take
\[
 C\colon y^2=x^6+1,\qquad P=(0,1),\qquad
 \pi:C\longrightarrow E\colon v^2=u^3+1,\quad
          (u,v)=(x^2,y).
\]
Here and below we use the smooth projective models.
The sextic is squarefree. The two points over infinity give
a canonical divisor and both map to the origin of \(E\).
The tangent \(v=1\) cuts out three times \(R=(0,1)\)
on \(E\), so \(R\) has order three. Hence
\(\pi_*\kappa=-2R=R\). Cubing permutes \(\F_p\), giving
\(\#E(\F_p)=p+1\) by counting the two coordinates in the
opposite order. Since \(3\) divides \(p+1\) just once,
\(R\notin3E(\F_p)\). Thus \(\kappa\notin3J_C(\F_p)\),
and \(\operatorname{ord}_3(p)=2\). The test applies throughout
this family \cite[B.141, pp.~277--279]{IIIBAOneCont}.

For \(p=5\), map \(R\) to \(1\) and the point \((4,0)\)
of order two to \(0\) in \(\Z/3\), and compose with \(\pi_*\).
On the six points \((0,1),(0,4),(2,0),(3,0),\infty_+,\infty_-\),
the resulting values on \([Q-P]\) are \(0,1,2,2,2,2\).
For a primitive cube root \(\zeta\) the two factors multiply to
\[
 (1+3\zeta^2T+5\zeta T^2)(1+3\zeta T+5\zeta^2T^2)
 =1-3T+4T^2-15T^3+25T^4.
\]
The ratio at one is \(12\). Over \(\F_{25}\) the nonzero
sixth powers run through \(\F_5^\times\) six times. Of their
translates by one, three are nonzero squares and one is zero.
Including \(x=0\) and both points at infinity gives
\(2+6(2+2+2+1)+2=46\) points. By the genus-two zeta formula
\cite[Theorem~11.1 and Corollary~11.4, pp.~35--37]{MilneJacobian}
the base Jacobian has order \((6^2+46)/2-5=36\). The
genus-four cover has Jacobian of order \(432\).

\begin{example}[A genus-three obstruction at the prescribed point]\leavevmode\clubpenalty=10000\relax\label{ex-theta-pointed-genus-three}\ignorespaces
Over $k=\F_4$ let $D$ be the smooth model of $z^2+z=(t^2+t)^{-3}$, $P$ the point above infinity with $z=0$, and $W$ the point above zero. There is a cubic Lang quotient based at $P$ detecting $[K_D-4P]$ whose relative class number is even. \end{example} \sourcecredit{For the genus and the rank see \citet[Lemma~2.6, p.~712]{ThetaPZ}.} \paragraph{Proof outline.} The construction separates detection of the canonical class from parity of the relative class number. An elliptic quotient and a cubic Lang cover detect that class, while the Artin--Schreier formulas give the genus and rank of the base curve. Comparing the ramified double-cover Euler factors modulo \(2\) then forces even relative class number.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-pointed-genus-three:proof}
The poles of orders three and three give $g=3$ and two-rank one by \cite[Lemma~2.6, p.~712]{ThetaPZ}. The hyperelliptic fiber at the ramification point $W$ gives $K_D\sim4W$. Map $D$ to $E:y^2+y=x^3$ by $x=1/(t^2+t),\ y=z$. The quadratic extension $t^2+t=1/x$ ramifies at $Q=(0,0)$ and $-Q=(0,1)$. The points $P,W$ map to $Q,O$, respectively, where $O$ is infinity. The nine points of $E(k)$ have exponent three: at an affine $(a,b)$ the line $y=b+a^2(x-a)$ has triple intersection there since $a^4=a$. Choose $a:E(k)\to\Z/3$ with $a(Q)=1$. Translate the corresponding Lang quotient isogeny $Y\to E$ by $Q$ and pull it back to $D$. The degrees two and three of the two geometrically connected covers are coprime, so the pullback is connected. On $D$ this is the Lang quotient for $a\circ f_*:J_D(k)\to\Z/3$ based at $P$, by the functoriality of $F-1$ and the Abel map for $f:D\to E$. It takes $[W-P]$ to $-1$ and so detects $4[W-P]$. The fibers of $Y$ above $Q,-Q$ consist of three rational points and one point of degree three, respectively.

For a separable double cover $X\to Z$ in characteristic two, comparison of the split, inert and ramified Euler factors modulo two gives $Z_X(T)=Z_Z(T)^2\prod_{v\ {\rm branched}}(1-T^{\deg v})\bmod 2$. Over $\F_4$ this says $H_X=H_Z^2\prod_v(1-T^{\deg v})/(1-T)$ for their reduced zeta numerators. The elliptic numerator $H_E=1+4T+4T^2$ reduces to one and $H_Y=H_E$ by isogeny. Hence the numerators of $D$ and the cubic pullback reduce respectively to $1-T$ and $(1-T)^2(1-T^3)$. The quotient vanishes at $T=1$, as claimed.
\end{proof}

\begin{corollary}[Even point counts]\leavevmode\clubpenalty=10000\relax\label{cor-theta-even-counts}\ignorespaces
Suppose $g=p=2$ and $N=\#C(\F_Q)$ is even. Fix $P\in C(\F_Q)$. Let $r$ be an odd prime at which $2$ is primitive. If $|G/rG|>N$, some cyclic quotient of order $r$ gives an odd relative class number for the cover split over $P$. If $r\mid |G|$ and $r>N$, every such quotient does. For a curve of $2$-rank one the parity hypothesis holds over every finite extension.
\end{corollary}
\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-even-counts:proof}
Put $V=G/rG$. The degree-one Abel sum $[0]+\sum_R[[R-P]]$ in $\F_2[V]$ has augmentation one. All nontrivial characters on a cyclic $r$-quotient form a single squaring orbit. If every quotient failed, all nontrivial Fourier coefficients would vanish, since every nontrivial character of $V$ factors through such a quotient. Fourier inversion, with $|V|$ odd, would make every coefficient one. An unoccupied coset exists because $|V|>N$, is nonzero since $P$ maps to zero, and has coefficient zero. The same inversion on one prescribed quotient works when $r>N$. For a rank-one curve the two Artin--Schreier poles have orders one and three, so both are rational over every finite extension. The hyperelliptic involution pairs all other rational points.
\end{proof}

\begin{lemma}[A restriction on the Lang lower bound]\leavevmode\clubpenalty=10000\relax\label{lem-theta-rational-rank}\ignorespaces
Let $G=J(\F_Q)$ for a genus-two curve in characteristic two, $s=\sqrt Q$, $H\subset G$ and $d=[G:H]$. Then
\[
       \#(\Theta(\F_Q)\cap H)\ \ge\ (s-1)^2/d-2s.
\]
When this lower bound is positive, the rational $r$-torsion has dimension at most two in each of the following ranges:
\[
\begin{array}{l|cc}
     & H=G[r]& H=G[3r]\\\hline
 \operatorname{ord}_r(2)=r-1 & r\ge11&r\ge17\\
 \langle 2,-1\rangle=(\Z/r)^\times&r\ge29&r\ge41
\end{array}
\]
Here $r$ is prime. If the lower bound is greater than one, these ranges require $r>(|G|(2s+1))^{1/2}/(s-1)$ in the first column and one ninth of that threshold in the second. \end{lemma} \sourcecredit{See \citet[Lemma~5.1 and its proof, p.~6]{ThetaPoonenMultiples}.} \paragraph{Proof outline.} Poonen's Lang-isogeny pullback method \cite[Lemma~5.1 and its proof, p.~6]{ThetaPoonenMultiples} turns the Weil bound into the theta lower bound. If three independent rational prime-torsion points existed, the Weil pairing would force an extension degree too large for that lower bound to remain positive. The resulting rank restriction reduces the subgroup-size estimate and yields the explicit thresholds.

\begin{proof}
\leavevmode\phantomsection
\label{lem-theta-rational-rank:proof}
We use the Lang-isogeny pullback method of Poonen \cite[Lemma~5.1 and its proof]{ThetaPoonenMultiples}. The degree-$d$ Lang pullback along $i_B$ is geometrically connected by the lifting argument of Lemma~\ref{lem-theta-abel-sum}; translation to a based Abel map is permitted geometrically. It has genus $1+d$ and exactly $d$ rational lifts over each point counted on the left, none over any other rational point. The Weil bound gives the formula. When $C$ is ordinary, zero is absent from theta and positivity already forces a nonzero point; a bound greater than one always suffices.

If $\dim G[r]\ge3$, the fixed subspace in the four-dimensional symplectic $J[r]$ is not isotropic. The Weil pairing of two fixed vectors is then a primitive $r$th root of unity in $\F_Q$. Writing $Q=2^v$, we get $\operatorname{ord}_r(2)\mid v$. Positivity requires
\[
 |H|>2s|G|/(s-1)^2\ge2s(s-1)^2>Q^{3/2}\quad(Q\ge16).
\]
But $|H|\le cr^4$, with $c=1$ or $81$ in the respective columns. For $r$ primitive, $cr^4<2^{3(r-1)/2}$ from $r=11,17$ onwards in the respective columns. For signed generation $\operatorname{ord}_r(2)\ge(r-1)/2$, and $cr^4<2^{3(r-1)/4}$ from $r=29,41$ onwards. At these four initial values one compares $14641,6765201,707281,228886641$ with $2^{15},2^{24},2^{21},2^{30}$ respectively. Incrementing $r$ by two multiplies the left side by less than two and the right side by at least $2^{3/2}$. All ranges force $Q\ge16$ if the rational subspace has dimension three. The contradiction proves the rank bound. With rank at most two, $|H|\le cr^2$; solving the inequality for a lower bound strictly exceeding one gives the asserted thresholds.
\end{proof}

\begin{corollary}[Failure of the size test at fixed support]\leavevmode\clubpenalty=10000\relax\label{cor-theta-rational-tail}\ignorespaces
Fix any genus-two Jacobian over $\F_q$ of characteristic two and a finite set $S$ of odd primes. For each $\ell\in S$ put $d_\ell=\operatorname{ord}(F\mid J[\ell])$ and $C=\prod_{\ell\in S}\ell^{v_\ell(\#J(\F_{q^{d_\ell}}))}$. For every $m\ge1$,
\[
  |J(\F_{q^m})\{S\}|\le C\prod_{\ell\in S}\ell^{4v_\ell(m)}\le Cm^4.
\]
Consequently the Lang lower bound of Lemma~\ref{lem-theta-rational-rank} fails to be positive at every subgroup supported on $S$ as soon as $q^m\ge16$ and $q^{3m/2}\ge Cm^4$. These conditions persist beginning with the first such $m\ge4$.
\end{corollary}
\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-rational-tail:proof}
On $T_\ell J$ put $U=F^{d_\ell}-I\in\ell M_4(\Z_\ell)$. The identity $(I+U)^m-I=mUV$, with
\[
 V=I+\sum_{j=2}^m \frac1j\binom{m-1}{j-1}U^{j-1}\equiv I\pmod\ell,
\]
holds integrally because $j-1-v_\ell(j)\ge1$ when $j\ge2$ and $\ell$ is odd. Taking determinants counts the $\ell$-primary subgroup in the extension of degree $md_\ell$; it contains the subgroup in degree $m$. Multiplication of the resulting inequalities over $S$ gives the bound, since the product of the indicated prime powers divides $m^4$. A positive Lang lower bound for $Q=q^m\ge16$ requires $|H|>Q^{3/2}$ by the lemma. Finally $q^{3/2}>(1+1/m)^4$ for $m\ge4$.
\end{proof}

\begin{corollary}[A single theta point and its primitive factor]\leavevmode\clubpenalty=10000\relax\label{cor-theta-signed-orbit}\ignorespaces
Let $n>1$ be odd. If $\langle2,-1\rangle=(\Z/n)^\times$ and $\Theta$ has a geometric point of exact order $n$, then the corresponding connected cyclic cover of degree $n$ has primitive factor of $2$-rank zero. For $n=\ell^a$ this factor is isogenous to the Prym over the unique intermediate cover of degree $\ell^{a-1}$.
\end{corollary}
\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-signed-orbit:proof}
Twisting identifies the prime-to-two torsion classes of the base with those on $X$. The map from the one-dimensional coherent cohomology of a character to that of its double is zero exactly when the corresponding class lies on $\Theta$, by the relative Frobenius sequence in the proof of Theorem~\ref{thm-theta-density}. Serre duality and $B^2=\omega_X$ give $h^0(B\otimes L)=h^0(B\otimes L^{-1})$. Thus the two inverse primitive characters yield zero arrows. Every doubling orbit of primitive characters contains at least one of the two if $2$ and $-1$ generate. Frobenius is nilpotent on each such orbit, proving the result. For a prime power the norm to the indicated intermediate cover projects onto the characters of order dividing $\ell^{a-1}$. Its connected kernel realizes precisely the remaining character factor up to isogeny.
\end{proof}

\begin{example}[Three-primary torsion and an order-thirteen point]\leavevmode\clubpenalty=10000\relax\label{ex-theta-three-primary}\ignorespaces
For the curve of Example~\ref{ex-theta-thirteen}, the geometric three-primary subgroup meets theta only at zero.
\end{example}
\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-three-primary:proof}
The model $y^2+y=x^3+x^{-1}$ has four points over each of $\F_2,\F_4$: besides the two poles, $x=1$ contributes two, and for the two remaining $x$ in $\F_4^\times$ the right side has absolute trace one. The genus-two functional equation gives $P(T)=T^4+T^3+2T+4$ as the Frobenius polynomial. In $\F_3[T]$, $P$ divides $T^{20}-1$, and
\[
 \det(1-F^{20})=\operatorname{Res}(P,T^{20}-1)
       =1\,099\,812\,538\,656=3^4\cdot13\,577\,932\,576.
\]
For example the resultant is the determinant of one minus the twentieth power of the companion matrix with last column $(-4,-2,0,-1)^t$. Cayley--Hamilton makes all of $J[3]$ rational in degree twenty. The displayed cofactor is prime to three, so the rational three-primary subgroup is exactly $J[3]$. Theorem~\ref{thm-theta-field} puts every three-primary theta point there, and Corollary~\ref{cor-theta-three} excludes nonzero three-torsion. The origin occurs because $B$ is effective.
\end{proof}

\begin{example}[A Prym of two-rank zero without a supersingular factor]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-thirteen}\ignorespaces
On \(C:Y^2+X^2Y=X^5+X\) take the line generated by the
order-thirteen point of Example~\ref{ex-theta-thirteen}. Its
geometric cyclic cover has a descent \(D\) with constant deck
group over \(\F_{64}\) split over \(P=\infty\). For this descent
\[
  \frac{Z(D,T)}{Z(C_{\F_{64}},T)}
    =(1+12T+64T^2)^{12},\qquad
  \frac{\#J_D(\F_{64})}{\#J_C(\F_{64})}=77^{12}.
\]
The primitive slopes are \(1/3\) and \(2/3\), each twelve
times. Thus Section~\ref{sec:iiib-freenorm} applies to every
marking of \(C\). Yet even geometrically \(D\) has no
nonconstant map to a supersingular curve of positive genus.
\end{example}
\sourcecredit{The Lang cover, finite calculation and map obstruction
are due to GPT-6 Astra \cite[B.39, pp.~73--75]{IIIBAOne},
\cite[B.39, pp.~136--138]{IIIBAOneCont}.}

\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{ex:iiib-thirteen:proof}\ignorespaces
First identify the cover, since the theta point itself was
specified over \(\F_{16}\). For \(L=[(u,v)-P]\), fourth
powering fixes \(u\) and takes \(v\) to \(v+u^2\), the other
root of its irreducible quadratic over \(\F_4\). The two points
sum to \(2P\) up to linear equivalence. Hence \(F_4(L)=-L\)
and \(F_{64}(L)=-L\), where \(F_q\) denotes arithmetic
Frobenius for \(\F_q\). The Kummer identification, keeping
the roots of unity in \citet[Lemma~9.2, p.~31]{MilneJacobian},
gives
\[
 J_C[13](\overline{\F}_2)
   =\operatorname{Hom}(\pi_1(C_{\overline{\F}_2}),\mu_{13}).
\]
Evaluation makes the geometric quotient
\(\operatorname{Hom}(\langle L\rangle,\mu_{13})\).
Since \(64\equiv-1\bmod13\), Frobenius acts trivially on this
quotient. Extend the geometric translation action through the
splitting \(s_P\) with origin fixed, as in
Proposition~\ref{prop-theta-rankone-reflection}.

To see uniqueness, the counts \(4,4\) over \(\F_2,\F_4\)
in Example~\ref{ex-theta-three-primary} give the characteristic
polynomial \(H_2(U)=U^4+U^3+2U+4\). Taking sixth powers of
its roots gives
\[
 H_{64}(U)=\operatorname{Res}_X(H_2(X),U-X^6)
       =U^4-U^3-80U^2-64U+4096 .
\]
See \citet[Theorem~11.1 and Corollary~11.4]{MilneJacobian}
and \citet[Theorem~19.1, pp.~40--41]{ThetaMilne}.
Modulo \(13\) the root \(-1\) is simple, since
\(H'_{64}(-1)\equiv11\). Reduction on the \(13\)-adic Tate
module therefore gives a unique line with eigenvalue \(64\)
modulo \(13\). Every constant cyclic quotient of order thirteen
comes from such a line. Splitting at \(P\) specifies the
arithmetic action on the fiber. Thus up to choice of generator
this is the Lang cover of Lemma~\ref{lem-theta-abel-sum}
for the unique quotient kernel of index \(13\) in
\(J_C(\F_{64})\), whose order is \(H_{64}(1)=3952=304\cdot13\).

Here are details to reproduce its character sums. In
\(\F_2[z]/(z^6+z+1)\) encode \(\sum b_i z^i\) by
\(\sum b_i2^i\). Use the reduced Mumford pair
\[
 G=(X^2+25X+14,17X+26),\qquad [304]A=a(A)G .
\]
For \(0\le x,y<64\) keep the pairs satisfying the curve
equation in this field. Use \((X-x,y)\) for their classes
relative to \(P\), and \((1,0)\) for \(P\). Apply the
composition and reduction formulas in the proof of
Example~\ref{ex-theta-ordinary-prym-twists}, with \(H=X^2\)
and \(F=X^5+X\), after \citet[Theorem~10.3.14,
Lemma~10.3.17 and Theorem~10.4.1, pp.~215--220]{ThetaGalbraith}.
Compute the successive doubles to \(256\), adding the entries
\(256,32,16\). Comparison with \(0,G,\ldots,12G\) gives
\[
 \#\{R\in C(\F_{64}):[304][R-P]=jG\}=
 \begin{cases}
 16&j=0,\\
 4&1\le j\le12 .
 \end{cases}
\]
The thirteen reduced multiples are distinct and \(13G=0\).
For a nontrivial character the coefficient of \(T\) is
therefore \(16-4=12\). The degree-two coefficient is \(64\),
since \(K_C\sim 2P\) by Example~\ref{ex-theta-thirteen}.
The effective-divisor calculation in
Lemma~\ref{lem-theta-abel-sum} gives all higher coefficients
zero. Multiplying the twelve factors and evaluating at one
gives both formulas. The choice of \(P\) enters this calculation
through the Abel map and the canonical class.

The roots of \(U^2+12U+64\) have valuations \(2,4\) at two,
so dividing by six gives the asserted slopes
\cite[pp.~29--30, Lemma~4.2.3 and Definition~4.2.4,
p.~36]{IIIBPries}. The base has slopes \(0,1/2,1/2,1\),
but has no supersingular isogeny factor even after extension.
Indeed \(H_2\) is irreducible modulo three, as
\(\gcd(H_2,U^9-U)=1\) there. Every Frobenius root \(\alpha\)
therefore has a conjugate which is a \(2\)-adic unit. The same
holds for \(\alpha^m\) for any \(m>0\). A supersingular factor
over a finite extension would contribute a root all of whose
conjugates have normalized valuation \(1/2\). This excludes it.
Together the two polynomials exclude such a factor of \(J_D\)
over every finite extension and hence over the algebraic closure.

Finally, for any nonconstant map \(D\to S\) of smooth proper
curves, norm after pullback multiplies by its degree on \(J_S\),
also for inseparable maps. Thus \(J_S\) is an isogeny factor
of \(J_D\). This rules out a positive-genus supersingular
target for \(D\). Question~\ref{q:iiib-ss-cover} allows the choice of a
different cover. Proposition~\ref{prop:iiib-spectral} gives the
polynomial test in arbitrary genus.
\end{proof}

\begin{example}[Two obstructions over all extensions]\leavevmode\clubpenalty=10000\relax\label{ex-theta-size-obstructions}\ignorespaces
For the ordinary curve of Example~\ref{ex-theta-large}, over $Q=4^m$, every prime $r\mid |G|$ satisfies $rN<2|G|$. For the rank-one curve of Example~\ref{ex-theta-seven}, over the same fields, $|G/rG|<N$ for every odd prime $r$ at which $2$ is primitive. Thus the inequalities $N\ge2|\ker a|$ for an order-$r$ quotient, and the sufficient size test in Corollary~\ref{cor-theta-even-counts}, respectively, can fail in every extension even in the presence of the indicated geometric witnesses. \end{example} \sourcecredit{The inputs are \citet[Theorem~19.1(b), pp.~40--41]{ThetaMilne}.} \paragraph{Proof outline.} The Frobenius factors explain why the rational size criteria can fail even when geometric witnesses exist. Milne's determinant formula \cite[Theorem~19.1(b), pp.~40--41]{ThetaMilne} converts those factors into group orders. In the rank-one example, fixed spaces on the two quadratic factors constrain the primitive-root primes; exponential growth settles large extensions, and the trace recurrences settle the finite remainder.

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-size-obstructions:proof}
For the ordinary curve the characteristic polynomial over $\F_4$ is $(T^2-T+4)^2$ by \eqref{eq-theta-example-lw-13}. If $t_m$ is the sum of the $m$th powers of the roots of the quadratic, then $e=Q+1-t_m>0$, $|G|=e^2$ and $N=2e-(Q+1)$. Therefore $rN\le eN<2e^2$.

For the second curve use $y^2+y=ux^3+x+u/x$, $u^2+u+1=0$. Counting the two poles and the trace-zero values of the right side at nonzero $x$ gives $N_1=6$, $N_2=28$ over $\F_4,\F_{16}$. The two counts and the functional equation give $A(T)B(T)=(T^2-T+4)(T^2+2T+4)$. Write $t_m,w_m$ for the respective power sums and put $e=Q+1-t_m$, $h=Q+1-w_m$. Then $|G|=eh$, $N=Q+1-t_m-w_m\ge L_m=4^m+1-4\cdot2^m$, and $4\mid e$ since $t_m\equiv1\pmod4$ for $m\ge1$.

Put $k=\dim_{\F_r}G[r]$, so $|G/rG|=r^k$. For $r\ge5$, $\operatorname{Res}(A,B)=36$ gives two stable planes in $J[r]$. On the second plane $F^3=8$ since $(T-2)B(T)=T^3-8$. A fixed vector for $F^m$ there implies $r-1\mid3m$. If $k\ge2$ and this plane has no fixed vector, the first plane is fixed by $F^m$, giving $r-1\mid2m$ by its determinant. Hence $r\le3m+1$ whenever $k\ge2$. For $m\ge10$ one has $(3m+1)^4<L_m$: at ten these numbers are $923521$ and $1044481$, and thereafter the left grows by a factor less than two while $L_{m+1}>4L_m$. This settles $k\ge2$ and also $r=3$, for which $r^k\le81$. For $k=1$ with $r\mid e$ use
\[
 r\le e/4\le (Q+1+2\sqrt Q)/4<Q+1-4\sqrt Q.
\]
Otherwise the second plane has a fixed vector since $r\mid h$, and $r\le3m+1$. The case $k=0$ is immediate. For $m\le9$ the two recurrences $t_m=t_{m-1}-4t_{m-2}$ and $w_m=-2w_{m-1}-4w_{m-2}$, initialized by $(2,1)$ and $(2,-2)$, give the table. The last row is the maximum of $r^{\min(4,v_r(eh))}$ over the primitive-root prime divisors of $eh$, with empty maximum one; factoring $e$ and $h$ separately gives the displayed bounds.
\[
\begin{array}{c|rrrrrrrrr}
m&1&2&3&4&5&6&7&8&9\\\hline
N&6&28&60&256&996&3976&16764&66016&260340\\
\text{bound}&1&9&19&13&1&81&1&13&361
\end{array}
\]
This proves the second inequality for every $m$.
\end{proof}

\subsection{Pointed plane quartics over the fields of three and five elements}
\label{sec:iiib-pointed-four}

How much does one learn about a pointed cover from the zeta
function of the base curve? The order of the Jacobian detects
the availability of a character. The class number of the cover
also depends on where the effective divisors go under that
character. Over \(\F_3\), for example, \(650\) pointed plane
quartics admit a character of order five, but on only \(637\)
of them does some such character give the obstruction of
Section~\ref{sec:iiib-freenorm} over \(\F_3\).

Here and below the curves are smooth. We count pairs \((C,P)\)
over \(k=\F_q\), \(P\in C(k)\), once up to \(k\)-isomorphism
preserving the point. In the following table \(\ell_0\) is
the smallest odd prime different from \(p=\operatorname{char}k\).
The column headed \(\ell_0\mid h\) counts the pairs for which
\(\ell_0\) divides \(h=\#J_C(k)\). A success at \(\ell\)
means a geometrically connected étale cover with constant cyclic
group of order \(\ell\), split above \(P\), for which
\(p\nmid\#J_D(k)/h\). The last column counts pairs with a
success at some odd prime \(\ell\ne p\) over \(k\).
\[
\begin{array}{c|r|c|r|r|r}
 q&\text{pairs}&\ell_0&\ell_0\mid h&
       \text{success at }\ell_0&\text{any success}\\ \hline
 3&3\,001&5&650&637&2\,368\\
 5&94\,283&3&41\,623&39\,917&89\,906
\end{array}
\]
The character calculations are those of
\cite[A.71--A.74, pp.~72--77]{IIIBQuartic}.
The independent enumeration and first fields are from
\cite[B.81, pp.~176--178]{IIIBAOneCont}.
We describe how to reproduce both counts.

\paragraph{Which covers are being counted?}
The choice of \(P\) splits the fundamental exact sequence.
A nonzero geometric character with values in \(\Z/\ell\)
extends to a character killing the point section precisely
when it is Frobenius invariant. The extension is then unique.
For a fixed geometric character this chooses the twist in
which \(P\) splits. Other points may split as well.

Via the Abel map, geometric abelian covers of order prime to
\(p\) come from the Jacobian
\cite[Proposition~9.1 and Lemmas~9.2--9.3, pp.~30--31]{MilneJacobian}.
Write \(F\) for arithmetic Frobenius. The quotient by \(F-1\)
on the geometric
\(\ell\)-adic Tate module of the Jacobian is \(J_C(k)[\ell^\infty]\).
Indeed \(F-1\) is invertible on the rational Tate module,
and the kernel on the quotient of the rational by the integral
module is precisely this finite group. Thus one may take
all nonzero linear forms on \(J_C(k)/\ell J_C(k)\), up to
nonzero scalar. The realization by the Lang isogeny is the
one in Lemma~\ref{lem-theta-abel-sum}.

This also suffices to decide existence over \(k\) for the
\emph{whole} relative class number of any nontrivial constant
group of odd order prime to \(p\), with the same splitting
condition \cite[A.5--A.7, pp.~6--8]{IIIBQuartic}.
Indeed by \citet[Chapter~I, \S1, p.~775]{IIIBOddOrder}
such a group is solvable and hence has a cyclic quotient of
prime order. The intermediate curve \(E\) still has a split
fibre over \(P\). The ratios for \(D/E\) and \(E/C\) are
positive integers, since pullback and norm exhibit the lower
Jacobian as an isogeny factor of the upper one. Their product
is the original ratio. This argument requires a unit for
the entire ratio. Testing a single factor of the Prym would
give a different problem.

\paragraph{Enumerating the pointed curves.}
By adjunction the lines cut out the complete canonical system,
so any isomorphism extends to a projectivity. For the relation
with counts weighted by automorphisms see
\citet[\S5, pp.~5--6]{IIIBBergQuartic}.
The representative families of
\citet[Theorem~3.3, p.~5, and Algorithm~1]{IIIBLRRSQuartic}
concern unmarked curves. Their Theorem~3.3 assumes
characteristic zero or at least seven. In the two smaller
characteristics the point and its tangent allow the following
direct enumeration.

Move \(P\) to \((0:0:1)\) with tangent \(Y=0\). Scale the equation to
\[
\begin{aligned}
 G={}&YZ^3+(aX^2+bXY+cY^2)Z^2\\
   &+(dX^3+eX^2Y+fXY^2+gY^3)Z+Q_4(X,Y),
\end{aligned}
\]
where the coefficients of \(X^4,X^3Y\) are \(u,v\) in \(Q_4\).
The transformations preserving this flag act by
\[
 G\longmapsto C_0^{-1}
 G(AX+BY,C_0Y,DX+EY+Z),\qquad AC_0\ne0 .
\]
Over \(\F_3\) take the twelve free coefficients in increasing
lexicographic order of \((i,j)\) for \(X^iY^jZ^{4-i-j}\).
Regard them as the digits of a base-three integer, least
significant first. Visit the \(3^{12}\) integers in order.
At each unmarked integer mark all its images under the
\(108\) transformations, and keep the first member for the
smoothness test.

Over \(\F_5\) use the contact order \(w\) of the tangent.
The following normalizations leave just four transformations.
\[
\begin{array}{c|l|c|r}
 w&\text{normalization}&\text{free coefficients}&
      \text{smooth orbits}\\ \hline
 2&a=1,\ b=c=d=0&8&75\,418\\
 3&a=0,\ d=1,\ b=c=e=0&7&15\,626\\
 4&a=d=0,\ u=1,\ b=c=v=0&6&3\,239
\end{array}
\]
Indeed \(G(X,0,Z)=X^2(aZ^2+dXZ+uX^2)\) cannot vanish
identically. The transformed coefficients satisfy
\[
\begin{aligned}
 a'&=aA^2/C_0, & b'&=3D+2aAB/C_0+bA,\\
 c'&=3E+aB^2/C_0+bB+cC_0,&d'&=A^2(2aD+dA)/C_0.
\end{aligned}
\]
Choose \(A\ne0\) freely. For \(w=2\), take \(C_0=aA^2\),
then solve \(d'=b'=c'=0\) successively for \(D,B,E\).
For \(w=3,4\), take \(C_0=dA^3,uA^4\), respectively, and
\(D=-bA/3\). Solve for \(B\) by setting the corresponding
coefficient to zero,
\[
\begin{aligned}
 w=3\colon\quad e'&=3D^2+2bAD+3B/A+eA^2,\\
 w=4\colon\quad v'&=D^3+bAD^2+eA^2D+4B/A+vA^3.
\end{aligned}
\]
Finally \(c'=0\) determines \(E\).
Between normalized forms these equations force
\(C_0=A^w\) and \(B=D=E=0\). Each remaining coefficient
of bidegree \((i,j)\) in \(X,Y\) is multiplied by
\(A^{i+wj-w}\). Visit \(5^8+5^7+5^6=484\,375\) forms,
keeping the smallest base-five integer of each orbit with
the same digit convention as above. Count the contact order
as part of the index. For example, integer \(5\) at contacts
three and four gives Jacobians of orders \(126\) and \(108\),
respectively.

In both fields take the forty-five products of a first
partial derivative of \(G\) with a monomial of degree four.
Keep the orbit precisely if the products span the
\(36\)-dimensional space of forms of degree seven. Indeed
Euler's identity identifies a common projective zero of the
three partials with a singular point, since \(4\ne0\).
Evaluation there precludes spanning, even after extending
scalars. Conversely, in the absence of such a zero over
\(\bar k\) the partials cut out only the origin. They form a
regular sequence at its maximal ideal
\cite[Lemmas~10.104.2 and 10.104.7]{IIIBQuarticCM}.
This suffices also in the graded ring, since localization
there kills no nonzero homogeneous element of a graded
quotient. Multiplication successively by the three cubics
therefore gives Hilbert series
\((1-t^3)^3/(1-t)^3=(1+t+t^2)^3\) for their quotient.
Its degree-seven part vanishes.

As a check, the smooth orbits account for \(315\,360\)
and \(187\,512\,000\) normalized equations, respectively.
In the second count multiply each orbit size in the table's
normalization by \(2\,000/4=500\), since the stabilizer of
a representative in the full flag group is already in the
residual group. Dividing the two equation counts by
\(108\) and \(2\,000\) gives the sums of
\(1/\#\operatorname{Aut}_k(C,P)\), namely \(2\,920\)
and \(93\,756\).

\paragraph{The first field admitting a character.}
Put \(N_i=\#C(\F_{q^i})\) and \(s_i=q^i+1-N_i\).
For \(i=1,2,3\) count roots of \(G(x,1,Z)\) for each \(x\)
in the field, add the roots of \(aZ^2+dZ+u\), then add \(P\).
Count distinct roots. For the quadratic and cubic extensions
one may use \(t^2+1,t^3+2t+1\) over \(\F_3\) and
\(t^2+2,t^3+t+1\) over \(\F_5\), all without a root
in their base field. The Frobenius polynomial is
\[
 H(U)=U^6+a_1U^5+a_2U^4+a_3U^3+qa_2U^2+q^2a_1U+q^3 ,
\]
where
\[
 a_1=-s_1,\qquad 2a_2=s_1^2-s_2,\qquad
 3a_3=-s_3-a_1s_2-a_2s_1 .
\]
Use the trace formula and Newton's identities over the
integers before reducing anything
\cite[Theorem~11.1 and Corollary~11.4, pp.~35--37]{MilneJacobian}.
For \(\ell\ne p\), let \(m_\ell\) be the first extension
degree for which a character of order \(\ell\) exists.
By \citet[Theorem~19.1, pp.~40--41]{ThetaMilne},
\[
 \ell\mid\#J_C(\F_{q^m})\quad\Longleftrightarrow\quad
 \gcd(H(U),U^m-1)\ne1\quad\text{in }\F_\ell[U].
\]
Indeed the order is the product of \(1-\lambda^m\) over the
roots \(\lambda\) of \(H\), with multiplicity. This tests
existence even when Frobenius is not semisimple.
For each distinct irreducible factor of degree \(d\) modulo
\(\ell\), start at \(\ell^d-1\) and divide out prime factors
as long as \(U\) raised to the smaller exponent still gives
one modulo that factor. The least resulting order is
\(m_\ell\). The distributions are
\[
\begin{array}{c|rrrrrr}
 \F_3\colon\ m_5&1&2&3&6&8&24\\
 \text{pairs}&650&515&49&86&327&350\\ \hline
 m_5&31&56&62&72&168&504\\
 \text{pairs}&255&47&261&79&73&309
\end{array}
\]
\[
\begin{array}{c|rrrrr}
 \F_5\colon\ m_3&1&4&8&13&56\\
 \text{pairs}&41\,623&5\,163&19\,699&14\,400&13\,398
\end{array}
\]

\paragraph{The additional test on divisors.}
Here is the finite group calculation behind the last two
columns of the first table. List the closed points of degrees
at most three by Frobenius orbits in the same three fields.
Put \(B_0=3P\), and let \(K\) be a line section.
Use \(D\mapsto[D-B_0]\) on rational effective divisors of
degree three. Riemann--Roch gives
\(h^0(D)=1+h^0(K-D)\), so every class occurs. The only
duplications are the \(q+1\) members of each pencil
\(|K-R|\) for \(R\in C(k)\). Indeed an effective degree-one
class has a unique point, and the line through the length-three
divisor, if it exists, leaves exactly that residual point \(R\).
The resulting list has \(h=H(1)\) classes, from \(h+qN_1\) divisors.

For addition choose a cubic through \(D+E+B_0\) with residual
divisor \(R_1\), then a cubic through \(R_1+2B_0\) with residual
divisor \(R_2\). Both residuals have degree three. Existence
follows from Riemann--Roch in degree three and the fact that
the ten cubic monomials restrict to a basis of \(H^0(C,3K)\).
They are independent since no cubic contains \(C\).
Now
\[
 R_1\sim3K-D-E-B_0,\qquad R_2\sim D+E-B_0,
\]
so the second residual represents the sum. For multiplicities
use an affine chart at each closed point of degree \(d\).
Solve for a coordinate with nonzero partial derivative as a
series in the other coordinate minus its value. Recursively
each next coefficient occurs with that same invertible partial
derivative. Vanishing to order \(b\) imposes vanishing of the
first \(b\) coefficients in \(\F_{q^d}\). Through order
\(\lfloor12/d\rfloor\) these series also determine all residual
multiplicities by B\'ezout. No residual point of degree greater
than three is needed.

For each odd \(\ell\ne p\) dividing \(h\) take the cosets modulo
\(\ell J_C(k)\), successively adjoining basis elements outside
the current span. Enumerate the linear forms whose first
nonzero entry is one. For each, let \(\chi\) be the resulting
character with values in \(\mu_\ell(\mathbb C)\). With
\(c_j=\sum_{\deg D=j,\,D\ge0}\chi([D-jP])\) on rational
divisors and \(\kappa=[K-4P]\), the polynomial in
Lemma~\ref{lem-theta-abel-sum} is
\[
 1+c_1T+c_2T^2+q\chi(\kappa)\overline{c_1}T^3
                      +q^2\chi(\kappa)T^4 .
\]
In computing \(c_2\) include the quadratic closed points along
with unordered pairs of rational points with repetition.
The degree-three term can be checked directly by summing
the \(q\) additional representatives at each \(K-R\).
At \(T=1\) take the norm from \(\mathbb Q(\zeta_\ell)\).
This multiplies the values for all the nontrivial characters
of the quotient, hence gives the whole relative class number.
Equivalently replace \(\zeta_\ell\) by \(X\) and take the
resultant against \(1+X+\cdots+X^{\ell-1}\).
Counting the pairs admitting at least one norm prime to
\(p\) among the \(2\,692\) and \(134\,422\) quotient tests
gives the last column. At \(\ell_0\) there are \(13\) and
\(1\,706\) pairs, respectively, with characters but no success.

\paragraph{Which minimum?}
For a fixed \(\ell\) one can decide existence over all constant
extensions \cite[B.4, pp.~99--100]{IIIBAOneCont}.
For each nonzero geometric character take its Frobenius period
\(m\) as a vector. Stability of its kernel alone would allow
a nonconstant deck group. At degree \(m\) the point section
selects the unique split twist. At degree \(mn\) the pointed
cover for this character is its base change. On the geometric
\(p\)-torsion points of the complementary abelian variety
let \(A\) act by Frobenius over \(\F_{q^m}\).
Success at \(mn\) means \(\det(1-A^n)\ne0\). An existing
fixed vector persists, and for \(n\) a power of \(p\)
the identity \(X^n-1=(X-1)^n\) preserves the test in both
directions. There are finitely many characters, so testing
each at its own first field suffices. One can even enumerate
the finite Jacobian groups and apply the Abel sum over
degrees up to the number \(\ell^6-1\) of nonzero vectors.

The \(637\) and \(39\,917\) successes already at \(\ell_0\)
settle the least odd prime over all extensions for those
pairs. A larger first success over the base field need
not settle it. Nor does failure over that field exclude
a witness at another prime over an extension. No bound on
the unrestricted prime search follows from the fixed-prime
argument \cite[A.96, p.~113]{IIIBQuartic}
\cite[B.32, p.~315]{IIIBAOneCont}.

\paragraph{A quartic on which the marking changes the extension test.}
\label{par:iiib-twentyseven}
Consider the quartic and the field
\[
 C\colon Y^3Z-YZ^3=X^4,\qquad
 k=\F_{27}=\F_3[b]/(b^3-b-1).
\]
Here \(b\) denotes the residue class of the variable.
The three partial derivatives have no common projective zero.
Thus \(C\) has genus three. The line at infinity cuts out
\(4O\) at \(O=(0:1:0)\), so \(K_C\sim4O\).
We follow \cite[B.145, pp.~285--289]{IIIBAOneCont}.

Take \(P=(1,b)\), \(\tau(x,y)=(x,y+1)\), and use
the degree-two map
\[
 \pi:C\longrightarrow E\colon v^2=u^3-u,\qquad
          (u,v)=(y,x^2).
\]
It takes \(O\) to the origin and carries \(\tau\) to
\(\tau_E(u,v)=(u+1,v)\). Write \(R=\pi(P)=(b,1)\).
The tangent has slope \(1\), giving \(2R=(b+1,1)\),
and translation of the same calculation gives \(4R=(b+2,1)\)
and \(8R=R\). Thus \(R\) has order seven. Over \(\F_3\)
the four points of \(E\) are precisely its two-torsion.
The Frobenius trace is zero and remains zero on cubing,
so \(\#E(k)=28\). On \(E(k)=E[2]\oplus\langle R\rangle\)
take \(\chi_E\) zero on \(E[2]\) and \(\chi_E(R)=1\)
in \(\Z/7\). Since \(\tau_E\) preserves the origin and
permutes \(E[2]\), it acts on this quotient by \(2\).
Consequently \(\chi=\chi_E\circ\pi_*\) has shift
\(\chi([\tau P-P])=1\). Its multiplier \(2=3^2\bmod7\)
has order \(3>g-1\). The automorphism itself has order
equal to the characteristic.

Proposition~\ref{prop:iiib-automorphism-twists} leaves only
twist one undecided. This is precisely the twist which splits
at the four original points \(O,(0,j)\), \(j\in\F_3\).
Indeed the twist split at \(Q\) has index
\(1-\chi_E(\pi(Q))\). To decide the question there, compute
the two low coefficients of the character polynomial.
Here are the numbers of rational effective divisors \(A\)
of degrees \(d=1,2\), grouped by \(\chi([A-dP])\).
\[
 \begin{array}{c|rrrrrrr}
 d\backslash\text{value}&0&1&2&3&4&5&6\\ \hline
 1&8&8&0&8&0&0&4\\
 2&116&116&116&116&116&34&116
 \end{array}
\]

For reproducibility use \(k[s]/(s^2+1)\) for the quadratic
extension. In each field group \(y\) by \(y^3-y\) and for
each \(x\) take the group indexed by \(x^4\). Add \(O\).
Over the fields of sizes \(3,9,27,729\) the counts are
\(4,4,28,676\), respectively. For the first row subtract
\(1\) from \(\chi_E(\pi(Q))\). The seven cosets are given
by \(jR+E[2]\) with \(0\le j<7\). For the second row take
the sums of the first-row values on the \(406\) unordered
pairs with repetition. To these add one value per orbit
\(\{Q,Q^{27}\}\) of size two. There are \(324\) such
orbits since \(s^{27}=-s\). The value to add is
\(\chi_E(\pi(Q)+\pi(Q^{27}))-2\). For two distinct
nonopposite affine points with chord slope \(h\) the
abscissa of their sum is \(h^2-u_1-u_2\), and its ordinate
is \(h(u_1-u_{\rm sum})-v_1\). Use \(h=-1/(2v_1)\)
for a tangent and the origin for an opposite pair.

For \(\zeta\) a primitive seventh root let
\(S(Z)=8+8Z+8Z^3+4Z^6\). The two rows and
\(\chi([4O-4P])=3\) give by Lemma~\ref{lem-theta-abel-sum}
\[
 L_1(T)=1+S(\zeta)T-82\zeta^5T^2+
     27\zeta^3 S(\zeta^{-1})T^3+729\zeta^3T^4.
\]
Take the norm of \(L_1(\zeta^t)\) from \(\mathbb Q(\zeta)\)
by multiplication over the six substitutions
\(\zeta\mapsto\zeta^j\), \(1\le j\le6\), using
\(1+\zeta+\cdots+\zeta^6=0\). The results are
\[
 \begin{array}{c|c|r}
 t &\text{split points over } k\text{ per twist}&
         \#J_{D_t}(k)/\#J_C(k)\\ \hline
 0,4,6 &8&427\,439\,613\,252\,172\,921\\
 1     &4&121\,740\,744\,925\,904\,896\\
 2,3,5 &0& 56\,515\,205\,339\,274\,361
 \end{array}
\]
All seven are units at three, although the last three twists
have no split rational marking over \(k\).

There is an exact test over every extension. In characteristic
three put \(U=\bar\zeta+\bar\zeta^2+\bar\zeta^4\),
\(\eta=1+2U\). Multiplying out gives \(U^2+U+2=0\)
and \(\eta^2=-1\). The two low coefficients give
\[
 \overline L_1(\bar\zeta^t T)
     =(1-\eta\bar\zeta^{\,t-1}T)^2.
\]
All six factors are conjugate since \(3\) has order six
modulo seven. The nonzero reduced Frobenius roots have order
four at \(t=1\) and order twenty-eight otherwise. Over an
extension of degree \(n\) the roots are raised to the \(n\)-th
power. Those reducing to zero contribute units at one. Thus
\[
 3\nmid\frac{\#J_{D_t}(\F_{27^n})}{\#J_C(\F_{27^n})}
 \quad\Longleftrightarrow\quad
 \begin{cases}
 4\nmid n & (t=1),\\
 28\nmid n & (t\ne1).
 \end{cases}
\]

Finally the first three curve counts give Frobenius power sums
\(0,6,0\) over \(\F_3\). Newton's identities and reciprocity
give \((X^2-3)^2(X^2+3)\). Squaring and cubing the roots
in turn gives the first three Jacobian orders
\(16,256,18\,928=16\cdot7\cdot13^2\).
In particular \(D_0\) has genus fifteen and its Jacobian
has order \(8\,090\,576\,999\,637\,129\,048\,688\).
For each of the four original markings the first extension
of \(\F_3\) admitting any successful odd prime degree has
degree three. At that field seven is the least such prime.

\subsection{The least prime and the first field for two marked quartics}
\label{sec:iiib-two-minima}

Keep the point at infinity in the last example. To use the same
notation in both characteristics, write the old \((Y,X,Z)\) as
\((X,W,Z)\). Put
\[
 C_p\colon W^4=X^3Z-XZ^3,\qquad P=(1:0:0),\qquad p=3,5.
\]
We ask for a constant cyclic étale cover of odd prime degree
\(\ell\ne p\), geometrically connected, in which \(P\) splits and
whose relative class number is prime to \(p\). Write \(m\) for the
degree of the ground field over \(\F_p\). Here are the two minima.
In each column the first entry is minimized before the second.
\[
\begin{array}{c|cc}
     & (m,\ell) & (\ell,m)\\ \hline
 C_3 & (3,7) & (5,8)\\
 C_5 & (3,13)& (3,8)
\end{array}
\]
The first entry for \(C_3\) follows from the calculation over
\(\F_{27}\) above. For the other three we give the constructions
of \cite[B.30--B.34, pp.~64--69]{IIIBAOne} and
\cite[B.30--B.31, B.33--B.34, pp.~126--131,
and B.80, pp.~173--176]{IIIBAOneCont}.
In particular the four cubic covers from a single elliptic
quotient of \(C_5\) all fail. Using two elliptic quotients
together gives every successful cubic cover over \(\F_{5^8}\).

\paragraph{Restrictions from the base.}
The cubic \(x^3-x\) has simple roots in both characteristics
and the point at infinity is smooth. Count one point at infinity
and, for each \(x\) in the field of \(q\) elements, one point
if \(x^3-x=0\). Otherwise put \(d=\gcd(4,q-1)\) and count
\(d\) points if \((x^3-x)^{(q-1)/d}=1\), zero otherwise.
For \(C_5\) this gives \(8,44,104\) over degrees one to three.
The first three power sums of Frobenius are therefore
\(-2,-18,22\). As in Section~\ref{sec:iiib-pointed-four},
Newton's identities and reciprocity give
\[
 H_5(U)=(U^2+2U+5)^2(U^2-2U+5).
\]
The first three Jacobian orders are \(256,\ 32^3,\ 104^2\cdot148
=2^8\cdot13^2\cdot37\). The first two exclude every admissible
prime, and the third permits only thirteen and thirty-seven.
The result will apply also to \(U^4+V^4=R^4\) marked at
\((1:0:1)\). Indeed in characteristic five
\[
 U=X-2Z,\quad V=W,\quad R=X+2Z,\qquad
 (X+2Z)^4-(X-2Z)^4=X^3Z-XZ^3.
\]

For \(C_3\) the polynomial \((U^2-3)^2(U^2+3)\) gives
\(F^4=[9]\) on the Jacobian. Here it matters that the minimal
polynomial of Frobenius is squarefree in characteristic zero.
In \citet[Chapter~II, Lemma~1.3 and Remark~1.4,
pp.~77--78]{c3-MilneAV2008} the algebra \(\mathbb Q[F]\)
is stable under the Rosati involution, since \(F^\dagger F=p\).
Positivity rules out a nonzero nilpotent \(a\) there. Otherwise
\(a^\dagger a\) would be nilpotent by commutativity, yet have
positive trace. Thus the product of the distinct factors
annihilates \(F\). On five-torsion \(F^4=-1\), so every
nonzero order-five character has period eight. For \(C_5\)
the two quadratics in \(H_5\) have product \(U^4+1\)
modulo three. The same squarefreeness argument before reduction
gives \(F^4=-1\) on three-torsion. Again every nonzero
character has period eight. These are periods of characters,
even when the cyclic subgroup they generate is fixed sooner.

There is a different diagonal curve in
\cite[B.32, p.~66]{IIIBAOne}. For \(X^4+Y^4+Z^4=0\)
in characteristic three, marked at \((1:1:1)\), apply the
fourth-power test to \(-1-x^4\), adding the fourth roots
of \(-1\) at infinity. The counts \(4,28,28\) give
\((U^2+3)^3\) and class number \(64\). Its second count
already distinguishes it from \(C_3\) over \(\F_3\).

\paragraph{The test on differentials.}
Use column vectors over \(K=\F_{p^m}\) and write \(\sigma(c)=c^p\),
\(\rho=\sigma^{-1}\). If Cartier on regular differentials
has the form \(v\mapsto M v^\rho\), set
\[
 A=M M^\rho\cdots M^{\rho^{m-1}}.
\]
For a smooth projective geometrically connected curve \(Y/K\)
the numerator \(L_Y(T)\) of the zeta function satisfies
\[
 L_Y(T)\equiv\det(1-TA_Y)\pmod p.
\]
Indeed \citet[Exposé~XXII, Theorem~3.1, (3.1.1),
p.~410]{IIIBKatzCong} expresses the zeta function modulo \(p\)
by coherent cohomology. The degree-zero factor contributes
\(1/(1-T)\). In degree one the \(p\)-power operator is adjoint
to Cartier with a Frobenius on the scalar pairing. On taking
\(m\) iterates this scalar twist disappears. We use precisely
\citet[\S\S2.2--2.5, especially (2.2)--(2.3) and the note
on p.~6]{IIIBAchterHowe}, in the fifth preprint version.
In characteristic-polynomial notation the right side is
\(T^{g_Y}\det(T^{-1}I-A_Y)\).

For \(D\to C_p\) of degree prime to \(p\), trace after pullback
is multiplication by the degree. This splits off the old space,
compatibly with Cartier by duality. Write \(A_{\rm new}\) for the
linear iterate on the complement. Over the degree-\(n\) extension
\(K_n/K\) we obtain
\[
 \frac{\#J_D(K_n)}{\#J_{C_p}(K_n)}
      \equiv \det(1-A_{\rm new}^{\,n})\pmod p .
\]
In fact the norm and pullback also give the isogeny decomposition
over \(K\), so the ratio of the two zeta numerators is a polynomial
over \(\Z\) and its value at one gives this integer
\cite[Theorem~19.1, pp.~40--41]{ThetaMilne}.
Cancel the old polynomial before evaluating, even if its value
at one is zero modulo \(p\). The number of nonzero roots of the
new characteristic polynomial with multiplicity is the \(p\)-rank
of the complementary abelian variety. Indeed the stable image of
coherent Frobenius is the scalar extension of first étale cohomology
with \(\F_p\) coefficients by the Artin--Schreier sequence
\cite[Exposé~XXII, Proposition~2.0 and Corollary~2.1,
pp.~406--407]{IIIBKatzCong}. By
\citet[Proposition~9.1 and Lemmas~9.4--9.5,
pp.~30--32]{MilneJacobian} the Abel map induces an
isomorphism on this cohomology. On an abelian variety it is
dual to the group of geometric \(p\)-torsion points.
Indeed every connected étale cyclic \(p\)-cover over the
algebraic closure becomes an isogeny on choosing an origin.
It is dominated by multiplication by \(p\), so its character
factors through the étale quotient of that kernel. Conversely
each character of the kernel gives such a torsor by pushout
\cite[\S8, p.~12 and Remark~15.3, p.~28]{ThetaMilne}.
Thus the extension test depends
only on the orders of the nonzero eigenvalues.

\paragraph{Pullback from one elliptic quotient.}
On the affine chart write \(X,W\) for the coordinates of \(C_p\).
The double cover \(q\colon C_p\to E\) sends \((X,W)\)
to \((X,W^2)\) on \(E\colon Y^2=X^3-X\). Let
\(\alpha\colon E'\to E\) be a separable isogeny of odd prime
degree \(\ell\ne p\) with constant kernel over \(K\).
Its pullback to \(C_p\) is geometrically connected by
coprimality of degrees, étale by base change, and split over
\(P\) since \(q(P)=O\). It has genus \(2\ell+1\).

Here are common formulas for reproducing the three computations.
On \(E'\colon y^2=f=x^3+ax+b\) take one point \((u,v)\)
from each pair of opposite nonzero kernel points. Write
\[
 h=\prod_u(x-u),\qquad
 \frac{N}{h^2}=x+\sum_{(u,v)}
 \left(\frac{2(3u^2+a)}{x-u}+\frac{4v^2}{(x-u)^2}\right),
 \qquad g=N'h-2Nh'.
\]
These are Vélu's formulas
\cite[(7)--(9), pp.~2--3 in A.~Ghitza's translation]{IIIBVelu}.
Indeed the two chords give for the contribution to the abscissa
\(2(y^2+v^2)/(x-u)^2-2x-4u\). Expanding \(f(x)\)
at \(u\) gives the displayed summand. In the normalization
preserving \(dx/(2y)\), the new ordinate is \(y(N/h^2)'=yg/h^3\).
Allow a further choice of origin-preserving identification of
the target with \(E\), writing
\[
 X=(N/h^2-r)/s^2,\qquad Y=yg/(s^3h^3).
\]
The identity to check is
\[
 f g^2=(N-rh^2)^3-s^4(N-rh^2)h^4 .
\]
Conversely, in the examples below this identity, \(\gcd(N,h)=1\)
and \(\deg N=\ell>2\deg h\) already verify the map. It extends
to the smooth models and preserves the origins. Its degree
is \(\ell\) by comparison of the two degree-two abscissae.
The pullback has model
\[
 v^4=B=f g^2h^2/s^6,\qquad W=v/h^2.
\]
One recovers \(y=s^3v^2/(gh)\) in its function field.

In each case \(\deg(gh)=2\ell-2\), and \(f,g,h\) are
squarefree and pairwise coprime. A basis of differentials is
\[
 \frac{x^jdx}{v}\ (0\le j\le\ell-2),\qquad
 \frac{gh\,dx}{v^2},\qquad
 \frac{ghx^jdx}{v^3}\ (0\le j\le\ell).
\]
At a root of \(f\) the orders of \(v,dx\) are \(1,3\).
At a root of \(gh\) they are \(1,1\), and \(gh\) has order two.
At infinity the orders of \(x,v,dx\) are \(-4,1-4\ell,-5\).
These verify regularity. Independence follows from the three
different powers of \(v\) modulo four and the distinct monomials
within each group. There are \(2\ell+1\) forms.

For the column belonging to \(Hdx/v^a\), choose \(1\le b\le3\)
with \(pb\equiv a\bmod 4\). Form
\[
 \sum_i c_ix^i=H B^{(pb-a)/4},\qquad
 R=\sum_{j\ge0}c_{pj+p-1}^{\,\rho}x^j.
\]
The output is \(R\,dx/v^b\) by the local formula for Cartier
\cite[\S2.2, p.~5]{IIIBAchterHowe}. For \(b=2,3\)
divide \(R\) by \(gh\) before reading the coefficients in the
basis. The divisions are exact by regularity. The base basis
is \(dX/W^2,dX/W^3,X\,dX/W^3\).

\paragraph{Six maps and the lines on the target.}
\label{par:iiib-six-isogenies}
For \(C_3\) take \(E'=E\). Four points on \(E(\F_3)\)
give \(F_E^2=[-3]\), so \(E[5]\) is rational over the
degree-eight field. For the calculation of
\cite[B.30, pp.~126--127]{IIIBAOneCont} use
\[
 K=\F_3[z]/(z^8+2z^5+z^4+2z^2+2z+2).
\]
Here and below the integer \(\sum d_i p^i\), \(0\le d_i<p\),
in a coordinate table represents \(\sum d_i z^i\).
The six rows specify a generator \(T\) of each source kernel
and the shift \(r\). In all rows \(s\) has code \(3166\).
The last column gives the two abscissae of the nonzero points of
\(\alpha(E[5])\) on the target.
\[
\begin{array}{rr|r|c}
 x(T)& y(T)& r & X(\alpha(E[5])\setminus\{O\})\\ \hline
 3828&2638&2&1008,\ 2016\\
 1010&4306&2&3829,\ 5201\\
 5199&2599&1&1008,\ 2016\\
 2017&4129&1&3829,\ 5201\\
 2016&4129&0&3829,\ 5201\\
 5201&4946&0&1008,\ 2016
\end{array}
\]
To reproduce the table, double \((u,v)=T\) using slope
\(-1/(2v)\), abscissa \(u'=1/(4v^2)-2u\), and ordinate
\(v'=-(u-u')/(2v)-v\). Doubling again gives \(-T\).
The twelve abscissae so obtained from \(T,2T\) are distinct.
For each row use these two points in the sum for \(N\).
The coefficients \(2(3u^2+a),4v^2\) reduce to \(1,v^2\).
Evaluate \((N/h^2-r)/s^2\) at the ten abscissae of the other
five rows. Each result in the last column occurs five times.

It matters on which copy of \(E\) the lines are compared.
An isomorphism of covers is taken over the \emph{fixed}
pointed base, allowing a change of deck generator.
For an isogeny \(\alpha\colon E'\to E\) as above, the Kummer
line in \(\mathrm{Pic}^0(E)[\ell]\) is
\[
 \ker(\alpha^*)=\alpha(E'[\ell])
\]
under the identifications by the origins. Indeed the bundle
associated to any faithful character of the kernel becomes
trivial on \(E'\). Conversely a trivialization upstairs of a
bundle in this kernel has descent multipliers which are
constant, since \(E'\) is proper and geometrically connected.
This identifies the kernel with the character group
\cite[Theorem~11.1, p.~18]{ThetaMilne}.
Moreover \(\alpha_*\) on divisor classes is \(\alpha\),
and \(\alpha^*\alpha_*=[\ell]\) by summing the translations
by the kernel. Thus the image displayed above lies in
\(\ker(\alpha^*)\) and has its full order \(\ell\).
Pullback by \(q\) is injective on these lines, since \(q_*q^*=[2]\).
The fifth roots of unity are rational over \(K\). For any
given line the splitting at \(P\) determines the twist.

Consequently the six maps of B.30 as displayed give two
isomorphism classes over \(C_3\), each three times. Here is
the extra step for six distinct pointed covers. Postcompose
the first two rows by the three powers of
\((X,Y)\mapsto(X+1,Y)\) on \(E\). The abscissa pairs become
\[
\begin{array}{ccc}
 (1008,2016)&(1009,2017)&(1010,2018)\\
 (3829,5201)&(3830,5199)&(3828,5200).
\end{array}
\]
These exhaust the lines from \(E\). The same change on
\(C_3\), \((X,W)\mapsto(X+1,W)\), fixes \(P\).
It gives isomorphic total curves over \(K\), so the calculation
of Cartier is unchanged. This distinction in counting leaves
the existence and extension assertions of B.30 intact.

For each original row the calculation above with
\(\deg B=19\) gives
\[
 \det(U I-A_D)=U^3(U+1)^8,\qquad A_{C_3}=0 .
\]
For example, the input powers of \(B\) for the three groups
of columns are \(2,1,0\), respectively. The output groups
are \(3,2,1\). On the base, extraction in \(x^3-x\)
and in \(1,x\) gives zero. The new part is ordinary of
dimension eight. Its only reduced eigenvalue is \(-1\), so
each of the six pointed covers succeeds exactly over odd
further degrees. This proves the prime-first assertion for
\(C_3\) at \(P\). No exhaustion of all lines on \(J_{C_3}\)
is needed.

\paragraph{Degree thirteen over the cubic field.}
For \(C_5\) take \(E'=E\) again. The isogeny of
\cite[B.33--B.34, pp.~129--131]{IIIBAOneCont}
has \(r=0\), \(s=-2\) in \(\F_5\), and
\[
 \begin{aligned}
 h&=x^6+x^2+4,\\
 N&=x^{13}+3x^{11}+x^9+3x^7+2x^5+x,\\
 g&=x^{18}+2x^{16}+x^{14}+3x^{12}+3x^{10}+2x^2+4 .
 \end{aligned}
\]
In particular \(s^2=4,\ s^3=2\). Multiplication gives
\(fg^2=N^3-Nh^4\), and the cover has \(B=4fg^2h^2\).
In \(\F_5[z]/(z^3+4z^2+3z+1)\) the point \(T=(z,z+3)\)
lies on \(E\) and \(h(z)=0\), as is seen by reducing both
equations modulo the cubic. The cubic has no root in \(\F_5\).
Thus the kernel of order thirteen contains a nonzero rational
point over \(\F_{125}\), so is constant there.

All matrix entries are in \(\F_5\). For \(\deg B=51\) the
three groups have lengths \(12,1,14\), and use powers \(1,2,3\)
of \(B\), respectively. The extraction gives
\[
 \begin{aligned}
 \det(U I-M_D)&=(U-2)^5(U+2)^6
   (U^2-2U-1)^4(U^2+2U-1)^4,\\
 \det(U I-M_D^3)&=(U-2)^{14}(U+2)^{13},\\
 M_{C_5}&=\begin{pmatrix}3&0&0\\0&0&4\\0&1&0\end{pmatrix},
 \end{aligned}
\]
where \(\det(U I-M_{C_5}^3)=(U-2)^2(U+2)\).
The genus is \(27\). Both new roots \(2,-2\) occur twelve
times, so the new part is ordinary of dimension twenty-four.
At one the residue is \((-1)^{12}3^{12}=1\) modulo five.
Both roots have order four. Hence this cover succeeds over
\(\F_{125^n}\) exactly for \(4\nmid n\). This proves the
field-first minimum for \(C_5\).

\paragraph{Four cubic covers that fail.}
The same quotient \(q\) gives a different answer at three
\cite[B.31, p.~128]{IIIBAOneCont}. Over \(K=\F_{5^8}\)
use \(z^8+z^4+3z^2+4z+2\) as modulus. The endpoints of
the four pairs \(\{\pm T\}\) can be taken as
\[
\begin{array}{r|rrrr}
 u&186697&187095&301180&301583\\
 v&274837&123554&257402&155174
\end{array}
\]
by checking \(3u^4-6u^2-1=0,\ v^2=u^3-u\).
First quotient \(E\) by each pair and the origin. To compute
the resulting \(E'\), use the one-summand formula above with
\(a=-1,b=0\). Put \(t=2(3u^2-1)\) and \(d=4v^2\).
The two coefficients become \(a'=a-5t,\ b'=b-7(d+ut)\)
by \cite[(10)--(11), pp.~3--4]{IIIBVelu}.
The image of any other pair generates the kernel of the dual.
Apply the one-summand formula on \(E'\) with that kernel.
The coefficients are now \(3^4a,3^6b\), so use \(s=3,r=0\)
for the map back to \(E\). Its composite with the first
quotient has kernel \(E[3]\) and multiplier three on invariant
differentials. It is multiplication by three, since an
automorphism fixing the origin in characteristic five is
determined by that multiplier.

The four resulting covers have \(\deg B=11\) and genus seven.
In each case \(\det(U I-A_D)=(U-1)^7\) and the old
polynomial is \((U-1)^3\). Thus the quotient is \((U-1)^4\).
The eigenvalue one persists over every extension. This
excludes exactly the four lines coming from \(q\) at this
step. To find the other cubic covers we must keep all three
elliptic quotients.

\paragraph{All the cubic covers of \(C_5\).}
\label{par:iiib-all-cubics}
We follow \cite[B.80, pp.~173--176]{IIIBAOneCont}.
Take \(\eta^4=-1\) in \(K\), for instance the element
with code \(97955\) in the preceding field. Since \(\eta\)
has order eight, it lies in \(\F_{25}\). Write
\[
 L(X,W,Z)=(U,V,T)=(X-2Z,W,\eta(X+2Z)).
\]
In these coordinates the equation is \(U^4+V^4+T^4=0\).
Take the identity and the transpositions \((U,V),(V,T)\),
in that order. Write \(A_i=L^{-1}\pi_i L\) for the corresponding
three matrices, \(i=0,1,2\), and \((X_i,W_i,Z_i)=A_i(X,W,Z)\).
The maps \(q_i=q\circ A_i\) are the three quotients by the
individual sign involutions \(\iota_i\). Their common quotient
by the group of order four is the conic in the squared coordinates.

It follows that \(\sum_i q_i^*q_{i*}=\sum_i(1+\iota_i)=[2]\)
on the Jacobian, since the norm to the conic is zero.
Likewise \(q_{i*}q_j^*=0\) for \(i\ne j\). Indeed \(\iota_i\)
acts by inversion on the Jacobian of the \(j\)-th quotient,
again by the norm to the conic. The mixed map is killed by two,
so is zero by connectedness. As \(q_{i*}q_i^*=[2]\), the map
\[
 E[3]^3\longrightarrow J_{C_5}[3],\qquad
 (T_i)\longmapsto\sum_i q_i^* T_i
\]
is an isomorphism. The triples are rational over \(K\), which
contains the cube roots of unity. Kummer theory now gives
\((9^3-1)/2=364\) pointed covers. Only simultaneous negation
of all entries identifies two distinct nonzero triples.

For an active entry \(T_i=(a_i,b_i)\ne O\), put
\[
 m_i=\frac{3a_i^2-1}{2b_i},\quad c_i=b_i-m_i a_i,\quad
 g_i=\frac{W_i^2-m_iX_i Z_i-c_i Z_i^2}{Z_i^2}.
\]
The tangent is a flex by
\((m_i(x-a_i)+b_i)^2-(x^3-x)=-(x-a_i)^3\).
Thus the divisor of \(g_i\) is \(3(D_i-H_i)\), with
\(D_i=q_i^*(T_i)\) and \(H_i=q_i^*(O)\). Form the product
over the active indices and divide by its leading coefficient
at \(P\), obtaining \(G\). For \(i=0\) there is a pole of order
six with leading coefficient one, since in the chart \(X=1\)
one has \(Z=W^4+Z^3\). For the other two maps \(Z_i(P)\ne0\).
The points \(q_i(P)\) are \((2,1)\) and \((-2,\eta^2)\).
Both double to \((0,0)\), so one uses the nonzero values
\(g_i(P)\). It follows that
\[
 z_1^3=G
\]
gives the split twist after normalization. The divisor calculation
proves étaleness. The nonzero class of \(\sum_i(D_i-H_i)\)
proves geometric connectedness.

\paragraph{Computing the four new columns.}
Suppose \(s\) entries are active. On the chart \(Z=1\) set
\(x=X,\ w=W,\ f=x^3-x\). For \(a=1,2\), take
\[
 \omega_{H,a}=\frac{H\,dx}{w^3(\prod_i Z_i) z_1^a},
 \qquad \deg H=s+1
\]
with \(H\) homogeneous before restriction to the chart.
The divisor of \(dx/w^3\) is the line at infinity, since at
the finite ramification points both \(dx\) and \(w^3\)
vanish to order three, and at \(P\) their orders are
\(-5,-9\). The line \(Z_i=0\) cuts out \(2H_i\). Thus the
zero divisor of \(H\) as a section on the quartic must contain
\[
 \sum_i\bigl(aD_i+(2-a)H_i\bigr).
\]
The remaining linear system is canonical twisted by the
nontrivial class \(-a\sum_i(D_i-H_i)\). Its space of sections
has dimension two by Riemann--Roch. All its sections are
obtained by this polynomial calculation. Indeed the restriction
map for degree \(s+1\) on the plane is surjective by
\(H^1(\mathbb P^2,\mathcal O(s-3))=0\), and its kernel
consists of multiples of the quartic equation. The two
characters together give the four new dimensions.

Here are explicit steps for the finite calculation, including
the multiplicity conditions. They use just the four pairs in
the preceding table, their negatives and \(O\).

\begin{enumerate}
\item Index these nine points by \(0\) for \(O\), then each
pair followed by its negative, in table order. Keep the
nonzero triples preceding their negatives lexicographically.
Use \(X^jW^kZ^{s+1-j-k}\) for \(j,k\ge0\), \(j+k\le s+1\),
\(k<4\). The last inequality reduces by the equation of the
quartic. Order the pairs \((j,k)\) lexicographically.
\item For each active \(i\) put \(H'=H\circ A_i^{-1}\).
Require \(H'(a_i,t,1)=0\) modulo \(t^2-b_i\).
For \(a=2\) impose also, in that same ring,
\[
 \left(\partial_X+\frac{(3a_i^2-1)t}{4b_i^2}\partial_W\right)
 H'(a_i,t,1)=0 ,
\]
where the partials are taken before evaluation. This is
differentiation along \(w^4=f(x)\). For \(a=1\) impose
\(H'(1,t,0)=0\bmod t^2\), since \(H_i\) is twice the
point at infinity in these coordinates.

The supports in these conditions are disjoint for different
indices. To check this, put \(B_{ji}=A_j A_i^{-1}\) for
\(j\ne i\). The image of \((1,0,0)\) has nonzero last
coordinate and maps under \(q\) to a point with abscissa
\(\pm2\), hence of order four. For each of
the eight choices of \((a_i,b_i)\), set
\((X',W',Z')=B_{ji}(a_i,t,1)\). For each of the eight
\((a_j,b_j)\) polynomial division gives
\[
 \gcd(t^2-b_i,\ X'-a_jZ',\ W'^2-b_jZ'^2)=1 .
\]
This test includes the geometric points over quadratic
extensions. Take a basis of the nullspace of the resulting
linear conditions for each \(a\).
\item For a column \(\omega_{H,a}\) put \(b=3-a\),
\(j=(5b-a)/3\) and \(V_H=H/(w^3\prod_i Z_i)\).
Find the two coordinates \(\lambda_r\) in the basis
\(H_1,H_2\) for \(b\) from
\[
 \sum_{r=1}^2\lambda_r^5 V_{H_r}^5
   =-\left(\frac{d}{dx}\right)^4(V_H G^j).
\]
Indeed \(z_1^{-a}=G^j/z_1^{5b}\). For a function
\(\sum_{i=0}^4 u_i^5x^i\), the fourth derivative equals
\(-u_4^5\), which proves the identity by Cartier's formula.
Such an expansion exists uniquely since \(x\) is separating.
In the basis \(1,w,w^2,w^3\), differentiate a component
\(R(x)w^k\) by replacing \(R\) with
\(R'+kRf'/(4f)\). The fifth power replaces it by
\(R^5 f^k\). Clear denominators, equate polynomial
coefficients and apply \(\rho\) to the two answers. The
other two entries of this column are zero.
\item With columns for \(a=1\) first, form
\(A_{\rm new}=M M^\rho\cdots M^{\rho^7}\). Tally by
\(s\) and the coefficients of \(\det(U I-A_{\rm new})\).
The four columns per triple involve \(1\,456\) instances
of the differential identity, each with four components.
\end{enumerate}
The resulting counts are
\[
\begin{array}{c|r|c|c}
 s & \text{covers} & \det(U I-A_{\rm new}) &
 \det(I-A_{\rm new})\bmod5\\ \hline
 1 &12 &(U-1)^4&0\\
 2 &96 &(U^2+U+1)^2&4\\
 3 &256&(U-1)^4&0
\end{array}
\]
The middle count is \(\binom32 8^2/2\). The \(96\) covers
in this row succeed over the further extension of degree
\(n\) exactly for \(3\nmid n\), since both roots have order
three. The other \(268\) retain an eigenvalue one. This
proves the prime-first minimum for \(C_5\).

These calculations leave two questions of
\cite[B.32, p.~315]{IIIBAOneCont} open in this account.
What are the minima over arbitrary extensions for \emph{every}
pointed plane quartic over the two fields? Can a nonabelian
cover obstruct freeness by the intermediate norms of
Section~\ref{sec:iiib-freenorm} on a curve for which
no relative class-number unit of the required kind occurs
over any extension? The odd-order reduction of
Section~\ref{sec:iiib-pointed-four} concerns a unit for the
whole relative class number. It does not show that simultaneous
freeness in the nonabelian tower follows from the failure to
find a cyclic cover with this property.

\subsection{Why no finite list of primes suffices}
\label{sec:iiib-lists}

How far must one look for the prime in
Section~\ref{sec:iiib-two-minima}? Fix \(p\) and \(g\geq2\). Given
\emph{any} finite set \(S\) of odd primes different from \(p\),
there are a finite field \(k\) of characteristic \(p\), a smooth
projective geometrically connected ordinary curve \(C/k\) of genus
\(g\) and a point \(P\in C(k)\) with the following property.
For every finite extension \(L/k\), every \(\ell\in S\) and every
geometrically connected constant cyclic étale cover
\(D\to C_L\) of degree \(\ell\) split at \(P\),
\[
             p^{(\ell-1)(g-1)}
              \ \bigm|\ \frac{\#J_D(L)}{\#J_C(L)} .
\]
In fact all the geometric covers at these primes already have
split representatives over \(k\). The divisibility is therefore
a genuine obstruction even when the primes are available.
It holds also in the range \(p>(2g-2)^2\) of the question
in \cite[B.5, pp.~313--314]{IIIBAOneCont}.

There is a related geometric question
\cite[B.24, p.~57]{IIIBAOne}\cite[B.24, pp.~314--315]{IIIBAOneCont}.
Can one always find, over \(\overline{\F}_p\), a connected cyclic
étale cover of odd degree prime to \(p\) with primitive factor
of \(p\)-rank zero? Here degree one is allowed and \(P_1=J_C\).
This convention settles the question for every curve of
\(p\)-rank zero, including the supersingular pencil of
Theorem~\ref{thm-theta-pencil}. Already for ordinary genus two in
characteristic two, no finite list of odd degrees will work.
We prove the two assertions together, following the constructions
of GPT-6 Astra \cite[B.87, pp.~191--193 and B.89, pp.~196--198]{IIIBAOneCont}.

\paragraph{One exponent at a time.}
Fix \(M>1\) prime to \(p\), divisible by the listed degrees
or primes. We need an ordinary connected étale torsor
\(Y\to C\) of group \(G=(\Z/M)^{2g}\) over
\(\overline{\F}_p\). The generic result is classical. For cyclic
covers see Nakajima's theorem as stated by Yang
\cite[\S1.2.2, Theorem~1.1, p.~3 of the author's text]{ThetaYang}.
Zhang proves ordinariness of \emph{every} connected prime-to-\(p\)
abelian étale cover of the geometric generic curve
\cite[Theorem~3.1, pp.~136--138]{IIIBZhangOrd}.
He specializes to a chain of ordinary elliptic curves. Its
Jacobian has good reduction, so the character group embeds in
the prime-to-\(p\) torsion of the relative Jacobian after
strict henselization. The cover extends, and the normalization
of its special fibre consists of ordinary elliptic curves.
The normalization sequence then gives ordinariness.

In particular one could start with the maximal exponent-\(M\)
abelian cover of the geometric generic curve and specialize the
pair to a closed point. Here is the construction with a specified
special fibre in \cite[B.87 and B.89]{IIIBAOneCont}. It exhibits
the whole torsor and the reason its connectedness persists.

Choose ordinary elliptic curves \(E_i\), \(1\leq i\leq g\), over
\(k_0=\overline{\F}_p\). In characteristic two one can take
\(y^2+xy=x^3+1\). This cubic is smooth and \((0,1)\) is a
nonidentity point fixed by inversion. For odd \(p\) take
\(y^2=x(x-1)(x-\lambda)\) with \(\lambda\ne0,1\).
Set \(m=(p-1)/2\). Writing \(dx/y\) as
\(y^{-p}[x(x-1)(x-\lambda)]^m dx\), Cartier extracts the
\(p\)th root of the coefficient of \(x^{p-1}\), namely the
\(p\)th root of
\[
                (-1)^m\sum_{j=0}^m {m\choose j}^2\lambda^j .
\]
The constant term is nonzero, so we can choose \(\lambda\)
away from its roots.

For \(g=2\) join the two curves at their origins. For \(g\geq3\)
attach the origins to distinct points of one projective line.
The resulting stable curve \(C_0\) has genus \(g\). Map it to
\(A=\prod E_i\) by the coordinate inclusions, contracting the
line to zero. Pulling back \([M]\) on \(A\) gives a torsor
\(Y_0\to C_0\) under \(A[M]\simeq G\) by
\cite[Theorem~8.2 and Remark~8.4, pp.~13--14]{ThetaMilne}.
For \(g=2\) its graph is complete bipartite, with \(M^2\)
vertices on either side. Each copy of \(E_1\) is indexed by
\(b\in E_2[M]\), and meets the copy of \(E_2\) indexed by
\(a\in E_1[M]\) at the point labelled \((a,b)\).
For \(g\geq3\) the vertices are
\[
       a\in G\quad\text{for the lines},\qquad
       a+E_i[M]\in G/E_i[M]\quad\text{for copies of }E_i .
\]
Join \(a\) to \(a+E_i[M]\) for each \(i\). A path through an
elliptic vertex can change the corresponding coordinate arbitrarily.
The graph is connected, with \(M^{2g}+gM^{2g-2}\) vertices and
\(gM^{2g}\) edges in this case. In either case the sum of the
component genera and the first Betti number is
\(1+(g-1)M^{2g}\).

\paragraph{Smoothing and specialization.}
The normalization sequence, with graph \(\Gamma\) and components
\(Y_v\) of the normalization, gives
\[
 0\longrightarrow H^1(\Gamma,k_0)
 \longrightarrow H^1(Y_0,\mathcal O_{Y_0})
 \longrightarrow\bigoplus_v H^1(Y_v,\mathcal O_{Y_v})
 \longrightarrow0 .
\]
Indeed the map from functions on the components to functions on
the nodes takes differences at the two branches. Its cokernel
is the first term. There Frobenius raises the coefficients to the
\(p\)th power in a basis over \(\F_p\). It is bijective there and
on the last term, hence on the middle term. The graph contributes
to coherent cohomology in this calculation.

Smooth all nodes of \(C_0\) over \(R=k_0[[t]]\) with local
equations \(uv=t\). By Deligne--Mumford
\cite[Lemma~1.3, Proposition~1.5 and the following paragraph,
pp.~79--82]{IIIBDM}, the smoothing parameters are independent.
The local-to-global map on first-order deformations is onto
since \(H^2\) vanishes on a curve, and obstructions vanish
since the local first Ext is supported at the nodes and
higher local Ext vanishes for a node. The ample dualizing
sheaf gives algebraization. The finite étale torsor lifts over
this proper family by \cite[Lemma~58.9.1, Tag~0A48]{ThetaStacks}.
Finite étale covers lift uniquely up to unique isomorphism through
the infinitesimal thickenings with the special fibre identified.
Proper algebraization and full faithfulness lift the finite
algebra, the action and the torsor isomorphism.

For both families the geometric generic fibre is connected.
Indeed \(h^0(\mathcal O)=1\) on the special fibre and cannot
increase at the generic point. For clarity, over \(R\) take the
finite free complex computing coherent cohomology after every
base change \cite[Lemma~36.30.1 and Remark~36.30.2,
Tag~0A1G]{ThetaStacks}. The families are proper,
flat and of finite presentation. Split off unit entries of the
differentials. The remaining complex has zero differentials
modulo \(t\), hence terms only in degrees zero and one, of ranks
one and the arithmetic genus. The unit section lifts a basis
in degree zero, so the remaining differential vanishes. In
particular the first cohomology is free and commutes with base
change. The linearized Frobenius on it for the covering family
has unit determinant by the calculation on the special fibre.
The smooth geometric generic fibre is ordinary by the
Artin--Schreier criterion used in Section~\ref{sec:iiib-two-minima}.

Spread out the smooth curves and the torsor over a finitely
generated integral \(\F_p\)-algebra in the field of definition.
One may take projective equations for the curves and descend
the morphisms, the group action, the inverse of the torsor
isomorphism and the identities they satisfy by finite presentation
\cite[Lemma~32.10.1, Tag~01ZM]{ThetaStacks}. Shrink the base
to secure smooth curves and an étale map, removing the images
of the failure loci by properness. The map is finite by
properness and quasi-finiteness. After shrinking, each curve
still has \(h^0=1\) geometrically and the same genus. In the finite
complex above keep the generic ranks of the differentials by
inverting nonzero minors, so first cohomology commutes with base
change. On each geometric fibre the finite étale map has
nonempty open and closed image in a connected curve. It is
therefore surjective. Invert also the Frobenius determinant for
\(Y\). A closed point, whose residue field is finite by the
Nullstellensatz, now gives the required ordinary cover.
Only a single exponent was imposed.

\paragraph{Exhaustion and the marking.}
Over the algebraic closure, the \(M^{2g}\) character bundles of
this torsor are distinct. A nontrivial character with trivial
bundle would give a nonconstant global function on \(Y\).
They exhaust \(J_C[M]\) by
\cite[Theorem~8.2, pp.~13--14]{ThetaMilne}. Kummer theory therefore gives
every connected geometric cyclic cover of degree dividing
\(M\) as a quotient. Its coherent cohomology is a
Frobenius-stable direct summand of that of \(Y\) by pullback
and trace divided by the degree. Hence \(C\) and every such
cover are ordinary. For \(n>1\) dividing \(M\), the primitive
factor \(P_n\) is ordinary of dimension \(\varphi(n)(g-1)\).
Indeed the nontrivial character spaces have dimension \(g-1\)
by Riemann--Roch and the faithful characters select the
primitive summand, as in Proposition~\ref{prop-charp-primitive}.
At degree one \(J_C\) itself is ordinary. This proves the
finite-list assertion for the geometric question. For \(p=g=2\)
Theorem~\ref{thm-theta-density} gives more, allowing unbounded
powers on a fixed finite prime support.

Now enlarge the finite field so the group is constant, a point
\(y\in Y\) and all geometric points of \(J_Y[p]\) are rational.
Call the field \(k\) and the image of \(y\) on \(C\) the
point \(P\). The same marking splits every quotient.
Over any \(L/k\) as in the assertion, fix a geometric character
of order \(\ell\in S\). Two extensions to homomorphisms from
\(\pi_1(C_L)\) to the constant group \(\Z/\ell\) differ
by a character of \(G_L\).
If both vanish on the section at \(P\), that character is zero.
Thus every cover in the assertion is the base change of a
quotient just constructed, allowing a change of generator.

For such a quotient \(\pi:D\to C_L\), pullback from \(D\) to
\(Y_L\) is injective on geometric \(p\)-torsion by the norm
identity. Consequently all of \(J_D[p](\bar k)\) is rational
over \(L\). Put \(B=(\ker\pi_*)^0\). Since
\(\pi_*\pi^*=[\ell]\), the norm is smooth and surjective and
\((J_C)_L\times B\to J_D\), given by addition after pullback,
is an isogeny over \(L\) with kernel killed by \(\ell\).
Thus \(B\) is ordinary of dimension \((\ell-1)(g-1)\).
Its full group of geometric points of order dividing \(p\) lies
in \(B(L)\). An isogeny over \(L\) identifies the rational Tate
modules away from \(p\) with Frobenius. By the point count
\cite[Theorem~19.1, pp.~40--41]{ThetaMilne},
\[
      \# B(L)=\frac{\#J_D(L)}{\#J_C(L)}
          =\prod_{i=1}^{\ell-1} L_P(\chi^i,1)
\]
for the corresponding character of \(J_C(L)\) of order
\(\ell\), with the character factors of
Lemma~\ref{lem-theta-abel-sum}. This proves the stated
divisibility. The choice of \(k\) makes the geometric
\(p\)-torsion rational \emph{before} we fix the common marking.

\begin{corollary}[A prescribed geometric curve and point]
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-finite-odd}\ignorespaces
Let \(\bar C/\overline{\F}_p\) be a smooth projective
connected curve of genus \(g\ge2\) and fix a geometric
point \(P\) over \(\overline{\F}_p\). Let \(S\) be a
finite set of odd primes distinct from \(p\). Suppose
every connected cyclic étale cover of \(\bar C\) of
prime degree in \(S\) has Prym of positive \(p\)-rank.

There is a model \((C,P)\) over a finite field \(k\)
such that, for every finite \(L/k\),
\[
             p\mid\frac{\#J_D(L)}{\#J_C(L)}
\]
for every geometrically connected étale Galois cover
\(D\to C_L\) split at \(P\) with nontrivial constant
group whose order has all its prime factors in \(S\).
For every \(p,g,S\) as above one can choose an ordinary
\(\bar C\) satisfying the hypothesis.
\end{corollary}
\sourcecredit{GPT-6 Astra
\cite[A.6, p.~7, A.13, p.~11 and A.16, p.~13]{IIIBQuartic}.
The ordinary case also follows from the construction
above with its stronger divisibility.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-finite-odd:proof}\ignorespaces
For each \(\ell\in S\) there are only finitely many
geometric covers to consider, indexed by lines in
\(H^1_{\mathrm{\acute et}}(\bar C,\F_\ell)\).
Descend them all, with their actions, \(P\), and a
lift of \(P\) to each cover. Enlarge the field to
make at least one nonzero geometric point of order \(p\)
on each Prym rational. Both steps take only finite
extensions. Over every further extension the uniqueness
of the split twist proved above keeps each of these
points on the Prym of the required cover. The same
norm isogeny gives the asserted divisibility for prime
degree. For an arbitrary group as in the statement use
Section~\ref{sec:iiib-pointed-four}. A quotient of
prime order supplies an intermediate cover with that
divisibility, and the remaining ratio is integral.

Here is also the argument by open sets in
\cite[A.16, p.~13]{IIIBQuartic}. Only the ordinary
stratum \(f=g\) of \citet[Theorem~1.1(1), p.~456]{ThetaOP}
is needed. In this case the generic assertion follows
directly from \citet[Theorem~3.1, pp.~136--138]{IIIBZhangOrd},
including \(g=2\). On a dominant integral étale chart
of the ordinary locus, with relative Jacobian \(J\),
use the finite étale scheme \(J[\ell]\setminus\{0\}\).
Its geometric points over a curve give all the covers
by Kummer theory, with repetition. Locally in the
étale topology choose the line bundle and a trivialization
of its \(\ell\)-th power. Changing the choices preserves
the geometric isomorphism class of the cover. Failure
of ordinariness of the covering curve is closed by the
Frobenius determinant on first coherent cohomology.
Its image in the chart is closed by finiteness and
misses the generic point by Zhang's theorem.

Intersect the resulting open sets for \(\ell\in S\).
A closed point of this nonempty intersection over
\(\overline{\F}_p\) gives a curve with every listed
Prym ordinary of dimension \((\ell-1)(g-1)>0\).
Choose any point on that curve and apply the first
part of the proof.
\end{proof}

Thus even if a prime exists for each pointed curve,
there can be no bound for the least one in terms of
\(p\) and \(g\) alone.
The curve and the field can vary with the list. These constructions
do not produce a single pointed curve on which every
admissible prime fails. Nor does the geometric argument decide
the degree-one-permitted question for all curves of positive
\(p\)-rank.

\subsection{The least prime on the supersingular fibre}
\label{sec:iiib-191}

On the curve of Example~\ref{ex-theta-primitive} over
\(k=\F_{2^{38}}\), keep \(P=\infty\). We seek a geometrically
connected cyclic étale cover of odd prime degree, with constant
deck group and split over \(P\), having odd relative class
number. We allow any finite extension of \(k\). The least
prime is \(191\). At \(191\) the least extension degree is
ten, and at \(229\) it is four. The latter is a minimum at
a specified prime. Both examples have ordinary Prym, although
each has odd relative class number over the indicated field.
For the argument and computations see
\cite[B.25--B.27, pp.~57--62]{IIIBAOne} and
\cite[B.25--B.27, pp.~119--123]{IIIBAOneCont}.

\paragraph{What a fixed marking gives.}
The lower bound rests on a comparison between
geometric two-torsion and two-torsion over the
first field with constant deck group. Here is the
comparison in a form that also explains which
part depends on the marking.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-fixed-marking}\ignorespaces
Let \(C\) be a smooth proper geometrically connected
curve of genus two over a finite field \(k\) of
characteristic two, with \(P\in C(k)\). Fix a connected
geometric cyclic \'etale cover \(D\to C_{\bar k}\)
of odd degree \(n>1\), pointed over \(P\).
Let \(k_j/k\) have degree \(j\), and let \(k_d\)
be the first such field stabilizing the isomorphism
class of the cover. On its pointed descent to \(k_d\)
let arithmetic Frobenius act on the deck group by
\(a\in U=(\Z/n)^\times\). Write \(m=\operatorname{ord}_n(a)\).
The first field with constant deck group is \(k_{dm}\).

Put \(T=\langle2\rangle\subset U\). Take
\(H=\langle a\rangle\) for any marking. If \(P\) is
a Weierstrass point we may take \(H=\langle a,-1\rangle\).
Set
\[
        \delta=[T:T\cap H],\qquad c=[U:TH].
\]
On the primitive part of
\(H^1_{\text{\'et}}(D,\F_2)\) the Frobenius
of \(k_{dm}\) acts by multiplication by a unit of a
direct factor of \((\F_{2^\delta})^c\), if that
part is nonzero.
If \(T\subseteq H\), all geometric points of order
two on the primitive abelian factor are rational
over \(k_{dm}\). Its class number is then odd over
some field of constant decks if and only if its
geometric two-rank is zero, in which case it is odd
over all such fields. At prime degree this tests the
entire relative class number.

In particular, if Jacobian Frobenius is
\([s]\), \(s=\pm2^r\) with \(\#k=s^2\), then
\(d=1\) and \(a=s\bmod n\). At prime degree
\(\ell\), writing \(f=\operatorname{ord}_\ell(2)\),
one has \(\delta=f/\gcd(f,m)\) for \(H=\langle s\rangle\).
At a Weierstrass marking with \(H=\langle s,-1\rangle\)
one has \(\delta=\gcd(r,f/\gcd(f,2))\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.41, pp.~41--42 and A.44, pp.~46--47]{IIIBQuartic}.
For the application below compare
\cite[B.27]{IIIBAOne,IIIBAOneCont}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-fixed-marking:proof}\ignorespaces
A cyclic geometric quotient has normal kernel.
Stability under Frobenius of \(k_d\) therefore
preserves the kernel itself. Adjoin the image of
the point section at \(P\) over \(k_d\) to this
kernel in the arithmetic fundamental group.
The resulting cover has the chosen rational lift.
Its pointed descent is unique, since the only
deck transformation fixing a point is the identity.
A field of definition must contain \(k_d\), and
making the deck group constant then requires and
suffices to take a further degree divisible by \(m\).

Write \(X\) for a deck generator acting by pullback.
Since \(n\) is odd, averaging splits the invariant
summand and the cyclotomic factors are pairwise
coprime modulo two. For the primitive summand \(W\)
we use
\[
              R=\F_2[X]/(\Phi_n(X)).
\]
Over \(\bar k\) the eigensheaves in the direct
image of \(\mathcal O_D\) are the powers of a line
bundle of order \(n\). Each nontrivial one has
first cohomology of dimension \(g(C)-1=1\) by
Riemann--Roch. By the Artin--Schreier comparison
of Katz \cite[Expos\'e~XXII, Proposition~2.0,
Corollary~2.1 and Proposition~2.2.5,
pp.~406--408]{IIIBKatzCong}, scalar extension of
\'etale cohomology identifies it with the stable
part of coherent cohomology, functorially for the
deck action. Thus \(W\) has dimension zero or one
over each field factor of \(R\).
The same comparison and the Abel map identify
\(W\) with the dual of the geometric two-torsion
of the primitive factor, as in
Section~\ref{sec:iiib-two-minima}
\cite[Proposition~9.1 and Lemmas~9.4--9.5]{MilneJacobian}.
Indeed the projector selects characters of exact
order \(n\) and its denominator divides the odd
integer \(n\). Dualizing inverts characters and
preserves their orders.

Suppose \(W\ne0\) and retain the field factors
acting on \(W\), with product \(R'\). Arithmetic
Frobenius \(F\) of \(k_d\) acts semilinearly for
\(\sigma_a\colon X\mapsto X^a\). Hence it preserves
this product and on choosing a basis we have
\[
 F=u\sigma_a,\qquad
 F^m=b\,\mathrm{id},\qquad
 b=\prod_{j=0}^{m-1}\sigma_a^j(u)\in (R')^\times .
\]
In particular \(\sigma_a(b)=b\). Passing to the
inverse action would give the same fixed algebra.

For a Weierstrass marking the hyperelliptic
involution fixes \(P\) and acts by \(-1\) on
\(J_C\), since each pair of conjugate points sums
to a divisor equivalent to \(2P\).
It preserves the kernel of every geometric cyclic
quotient by the Abel map. Its unique lift fixing
the marked point is an involution and commutes with
\(F\), by uniqueness. It inverts \(X\), so commuting
it with \(F^m\) makes \(b\) invariant under inversion
as well. This step uses the pointed descent.

Over \(\overline{\F}_2\) the primitive roots are
indexed by \(U\). To give an invariant element of
\(R^H\), assign values to \(U/H\) such that doubling
the argument squares the value. Each orbit of doubling
has length \(\delta\), and there are \(c\) such orbits.
One value in \(\F_{2^\delta}\) per orbit is necessary
and sufficient. Passing to \(R'\) omits whole orbits.
When \(T\subseteq H\), each remaining field has two
elements, so \(b=1\). If the two-rank is positive,
a nonzero rational point of order two now persists
over every further extension. Two-rank zero excludes
such a point over every extension. This also covers
\(W=0\).

\smallskip
\noindent\emph{Scalar Frobenius with and without the involution.}
Suppose the Jacobian Frobenius is \([s]\) with
\(s=\pm2^r\) and \(\#k=s^2\). It preserves each
cyclic subgroup of character bundles. Evaluation
pairs the subgroup and the geometric deck quotient
with values in \(\mu_n\), so the deck scalar is
\((\#k)/s=s\bmod n\). Here \(d=1\).

At an odd prime \(n=\ell\) put \(f=\operatorname{ord}_\ell(2)\).
For an arbitrary marking the groups \(T,\langle s\rangle\)
have intersection of order \(\gcd(f,m)\), since \(U\)
is cyclic. Thus
\[
 \delta=\frac{f}{\gcd(f,m)}
 =\begin{cases}
  \gcd(r+f/2,f)&s=-2^r,\ f\ \text{even},\\
  \gcd(r,f)&\text{otherwise}.
 \end{cases}
\]
Indeed \(-1=2^{f/2}\) in the even case. For odd \(f\)
the element \(-1\) lies outside \(T\) and adjoining
the negative sign doubles the order of \(2^r\).
With a Weierstrass marking take instead
\(H=\langle2^r,-1\rangle\), independently of the sign.
Then
\[
       \delta=\gcd(r,f)\quad(f\ \text{odd}),\qquad
       \delta=\gcd(r,f/2)\quad(f\ \text{even}).
\]
For composite \(n\) one must use \(T\cap H\) itself.
Even order of two need no longer put \(-1\) in \(T\).
In all cases \(\delta>1\) merely leaves room for
nonidentity units. Their occurrence needs a calculation.
\end{proof}

\begin{corollary}[A scalar after extending the field]
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-scalar-power}\ignorespaces
Keep \(C/k,P\) as in
Proposition~\ref{prop:iiib-fixed-marking}.
Let \(\ell\) be an odd prime with
\(\operatorname{ord}_\ell(2)=\ell-1\).
Assume that every connected geometric cyclic \'etale
cover of degree \(\ell\) has ordinary Prym.
Suppose that on \(J_C[\ell](\bar k)\) arithmetic
Frobenius \(F\) satisfies
\[
 F^D=[2^j],\qquad D>0,\quad\gcd(j,\ell-1)=1,
\]
and every eigenvalue of \(F\) has exact order
\(D(\ell-1)\). Then every such cover has pointed
descent over \(k_D\). The first field with constant
deck group has degree \(D(\ell-1)\) over \(k\).
The relative class number is even there and over
every further extension, for any marking \(P\).
\end{corollary}
\sourcecredit{GPT-6 Astra
\cite[A.17, pp.~13--14]{IIIBQuartic}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-scalar-power:proof}\ignorespaces
The maximal elementary abelian quotient of exponent
\(\ell\) of the geometric fundamental group is
\(J_C[\ell](\bar k)\), by the based Abel map and
the multiplication isogeny
\cite[Proposition~9.1, pp.~30--31]{MilneJacobian}.
Thus \(F^D\) preserves the kernel of every cyclic
quotient of order \(\ell\), inducing the generator
\(2^j\) of the units on that quotient. The pointed
descent in the proposition applies over \(k_D\).
Over \(k_{D(\ell-1)}\) its group is constant.
Conversely a constant quotient over \(k_s\)
gives eigenvalue one for \(F^s\) on a quotient,
hence on the original space. Thus \(D(\ell-1)\mid s\).
In the notation of the proposition, \(d\mid D\)
and \(m\mid\ell-1\), so \(dm=D(\ell-1)\)
forces equality in both divisibilities.
Now \(T\subseteq\langle 2^j\rangle\), and the
ordinary Prym has positive dimension \(\ell-1\).
The proposition makes its full geometric two-torsion
rational on points over the first field with
constant deck group.
\end{proof}

\paragraph{Why the small primes fail over every extension.}
Return to the curve of Example~\ref{ex-theta-primitive}.
By Section~\ref{sec:iiib-one-fibre}, every cyclic cover
of odd prime degree has positive primitive two-rank.
Our marking at infinity is Weierstrass. The scalar is
\(s=-2^{19}\), so every geometric cyclic quotient
descends with the marking and its deck group becomes
constant in degree \(m=\operatorname{ord}_\ell(s)\).
For \(19\nmid\operatorname{ord}_\ell(2)\), the last
formula of Proposition~\ref{prop:iiib-fixed-marking}
gives \(\delta=1\). Hence the relative class number
is even over the first field with constant decks
and over every further extension. Twisting while
retaining a rational lift of this marking cannot
change the answer by uniqueness of the pointed
descent.

For \(\ell<191\) the alternative would require
\(19\mid\ell-1\). The only odd candidates \(39,77,115,153\)
are composite. For the two primes in question direct powering
gives
\[
\begin{array}{c|cc}
 \ell&\operatorname{ord}_\ell(2)&\operatorname{ord}_\ell(-2^{19})\\ \hline
 191&95&10\\
 229&76&4
\end{array}
\]
It remains to attain both field bounds. The calculation uses
the Frobenius on each character line, including its scalar.

\paragraph{Fixing the scalar at infinity.}
For the two primes above all the nonzero multiples
of the chosen class have reduced degree two. We give
the calculation also when the degree changes, a
representative contains a branch point, or the
line bundles need a larger field than the cover.
These distinctions matter even though the dimensions
of the character spaces stay the same.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-cartier-arrows}\ignorespaces
Put \(K=\F_q,\ q=2^d\), and let \(C/K\) be a smooth
genus-two curve with model
\[
        Y^2+hY=f(x),\qquad 0\ne h\in K[x],
        \qquad \deg h\le2,\qquad f\ \text{monic of degree five},
\]
pointed at \(P=\infty\). Let \(a\in J_C(\bar K)\)
have odd order \(n>1\), and assume
\(\sigma_q(a)=qa\), where \(\sigma_q\) is arithmetic
Frobenius. There is a unique pointed cyclic \'etale
cover with constant deck group and geometric character
subgroup \(\langle a\rangle\), up to pointed isomorphism.

In a finite extension \(E/K\) containing \(a\) and
\(\mu_n\), write \(ia=[D_i-r_iP]\) in reduced form
for \(0<i<n\), with Mumford pair \((u_i,v_i)\).
Thus \(D_i\) is given by \(u_i=0,\ Y=v_i\), with
\(u_i\) monic of degree \(r_i=1\) or \(2\) and
\(\deg v_i<r_i\). Write \(h_j=[x^j]h\).
For \(j=2i\bmod n\) take the following coefficients.
\[
\begin{array}{ll}
 r_i=1 & c_i=h_1,\\
 r_i=2,\ \deg\gcd(u_i,h)=1 & c_i=h_2,\\
 r_i=2,\ \gcd(u_i,h)=1,\ r_j=1 & c_i=1,\\
 r_i=2,\ \gcd(u_i,h)=1,\ r_j=2 & c_i=\lambda_i[x]u_j .
\end{array}
\]
In the last row put
\[
 w_i=(v_i^2+hv_i+f)/u_i,\qquad
 V_i=v_i+u_i\big((w_i/h)\bmod u_i\big),
 \qquad \lambda_i=[x^3]V_i .
\]
Then the \(E\)-linear extension of coherent \(q\)-Frobenius
on the character summand indexed by \(ia\) acts by
\(\sigma_q^{-1}(A_i)\), where
\begin{equation}
 \label{eq:iiib-cartier-arrows}
       A_i=\prod_{s=0}^{d-1} c_{2^s i}^{\,2^{d-1-s}}
       \qquad(0<i<n)
\end{equation}
and the indices are read modulo \(n\). The relative class
number over \(K\) is odd exactly when no \(A_i\) equals
one. For the primitive factor use only \(i\) prime to \(n\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.30, pp.~26--27]{IIIBQuartic}. The last row
for constant \(h\) with all \(r_i=2\) gives the
calculation in \cite[B.25, pp.~57--59]{IIIBAOne} and
\cite[B.25, pp.~119--120]{IIIBAOneCont}.
For composition and reduction see
\cite[Theorem~10.3.14 and Lemma~10.3.17]{ThetaGalbraith}.
We use the adjoint convention of
\citet[\S\S2.2--2.5]{IIIBAchterHowe}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-cartier-arrows:proof}\ignorespaces
Arithmetic Frobenius acts on \(\mu_n\) by the
\(q\)-th power. Thus in the Kummer pairing the hypothesis
on \(a\) is exactly triviality of the action on the
geometric deck quotient. Descend using the point
section at \(P\) as in Proposition~\ref{prop:iiib-fixed-marking}.
To specify the resulting twist on the character lines,
rigidify \(L_i=\mathcal O(D_i-r_iP)\) at \(P\)
by the local generator \(\tau^{r_i}\), where
\(\tau=x^2/Y\) is a uniformizer. The leading residues
of \(x\tau^2,Y\tau^5\) are one by monicity.
The sum of the \(L_i\), with \(L_0=\mathcal O\),
becomes the algebra of the split cover over \(E\)
using the unique product isomorphisms preserving
these rigidifications. They exist since the classes
add, and associativity follows by uniqueness.
Equivalently take an \(n\)-th root of a function of
divisor \(n(D_1-r_1P)\) with leading unit one. The
valuations are multiples of \(n\), the class has
exact order \(n\), and the leading unit selects the
split fiber.

The differential \(dx/h\) has divisor \(2P\).
Away from ramification \(x\) is a local coordinate
on the affine chart. At a finite ramification point,
\(dx/h=dY/(f'+h'Y)\) is regular and nonvanishing
by smoothness. The degree of the canonical divisor
gives the assertion at \(P\). Since
\(\operatorname{div}(u_i)=D_i+\iota D_i-2r_iP\),
the differential \(\omega_i=u_i\,dx/h\) has
divisor \(\iota D_i+(2-r_i)P\) as a section of
\(\Omega_C\otimes L_i^{-1}\). It spans that space
of sections by Riemann--Roch. Let \(e_i\) be the
dual basis of \(H^1(L_i)\).

Let \(g_i\) have leading unit one and divisor
\(2D_i-D_j-(2r_i-r_j)P\). Multiplication by \(g_i\)
identifies \(L_i^2\) with \(L_j\). Write \(T\) for
absolute Frobenius on the cohomology of the cover.
On this summand it takes a cocycle \(z\) to \(g_i z^2\).
Consequently
\[
 \langle Tz,\omega_j\rangle
   =\langle z,\mathcal C(g_i\omega_j)\rangle^2 .
\]
Indeed the residue of \(z^2\eta\) is the square of the
residue of \(z\mathcal C(\eta)\), by extracting the
odd powers in the local differential. This gives
the stated adjunction also with the line bundles.
We check that \(\mathcal C(g_i\omega_j)=\sqrt{c_i}\,\omega_i\),
so \(T(e_i)=c_i e_j\).

If \(r_i=1\), the point is unramified, since a
ramification point would give two-torsion. Its double
as an effective divisor is reduced in the sense of
Mumford, so \(D_j=2D_i,\ u_j=u_i^2,\ g_i=1\).
Writing \(dx/h=h\,dx/h^2\) gives the first row.

If \(D_i=W+R\) contains a ramification point \(W\),
the other point \(R\) is unramified, since two
ramification points would give two-torsion. Write
\(w=x(W),\ b=x(R)\). Then \(2W\sim2P\), so
\(D_j=2R\) and \(g_i=x-w\). The odd part of
\((x-w)h\) is \(h_2 x(x-w)^2\) since \(h(w)=0\).
Thus
\[
 \mathcal C\bigl((x-w)(x-b)^2\,dx/h\bigr)
       =\sqrt{h_2}\,(x-w)(x-b)\,dx/h .
\]

Otherwise \(r_i=2\) and \(h\) is invertible modulo
\(u_i\). In both remaining rows use \(V_i\) as above.
Adding \(u_i b\) to \(v_i\) changes the norm modulo
\(u_i^2\) by \(hu_i b\), so \(u_i^2\mid V_i^2+hV_i+f\).
The residual divisor cut out by \(Y+V_i\) after
\(2D_i\) has degree one if \(\deg V_i\le2\) and
degree two otherwise. It contains no pair of conjugate
points, since the ordinate is single valued and at
a ramified point \(Y+V_i\) has a simple zero if it
vanishes. Thus it is \(\iota D_j\). Put \(l=1\)
in degree one and \(l=\lambda_i\) in degree two.
Then
\[
 V_i^2+hV_i+f=l^2u_i^2u_j,\qquad
 v_j\equiv V_i+h\pmod{u_j},\qquad
 g_i=\frac{Y+V_i}{l u_j}.
\]
The pole orders give leading unit one. In
\((Y+V_i)dx/h\) write \(Y/h=(Y/h)^2+f/h^2\).
Cartier kills squares times \(dx\), and the odd part
of \(f+hV_i\) is \(l^2u_i^2([x]u_j)x\).
Dividing by \(l\) before Cartier gives
\(c_i=l[x]u_j\), as required.

Iteration gives \(T^d(e_i)=A_i e_{qi}\).
The reduced representative is unique, so conjugation
by \(\sigma_q\) takes \((u_i,v_i)\) to
\((u_{qi},v_{qi})\). It preserves the rigidifications
and takes \(e_i\) to \(e_{qi}\).
To extend the \(K\)-linear operator to \(E\) linearly
one must undo Frobenius on the coefficients. Hence
\(\sigma_q^{-1}T^d\) has the claimed scalar.
This conjugation does not affect the test for one.
By the congruence of \citet[Expos\'e~XXII, Theorem~3.1,
p.~410]{IIIBKatzCong} as applied in
Section~\ref{sec:iiib-two-minima}, the new determinant
at one tests the relative class number. For the
primitive part one may successively remove the lower
conductors from the numerator polynomials before
evaluation. This selects exactly the indices prime
to \(n\).
\end{proof}

\paragraph{A check by point characters.}
For an individual character with constant deck
group the convention is fixed by
Proposition~\ref{prop:iiib-one-character}.
For a small example of the computation take \(h=x\),
\(f=x+x^3+x^5\) over \(\F_{16}\) and \(n=5\).
Let \(\alpha^2+\alpha+1=0\). The divisor
\(D=(0,0)+(1,\alpha)\) gives a reduced class
\([D-2P]\) of order five. Indeed
\[
 F=x^2(Y+x^3+x^2+\alpha x),\qquad
 F\bar F=x^5(x+1)^5
\]
for hyperelliptic conjugation. At zero there is
one point, and over one only \((1,\alpha)\) is a
zero of \(F\). Thus \(\operatorname{div}(F)=5D-10P\).
The second row gives \(c_1=0\), so all four scalars
vanish since \(2\) generates the units modulo five.
The same function permits a check by point characters.

Suppose \(n\mid q-1\) and \(a\in J_C(K)\).
Write \(u=u_1,\ v=v_1,\ r=r_1\) and let \(I=(u,Y+v)\)
in the affine coordinate ring. Its conjugate under
\(\iota\) satisfies \(I\bar I=(u)\), by the divisor
of \(u\). To find the normalized function \(F=A+BY\)
with divisor \(n(D_1-rP)\), use the monomials \(x^j,x^jY\)
of pole orders \(2j,2j+5\) at most \(nr\). Give the
term of order \(nr\) coefficient one and solve
\[
 F u^{n-j}(Y+v+h)^j\equiv0\pmod{u^n}
                   \qquad(1\le j\le n).
\]
Indeed these linear conditions say \(F\bar I^n\subseteq(u^n)\),
or \(F\in I^n\). The pole bound then forces the stated
divisor, and normalization gives uniqueness. As a check,
\(F\bar F=u^n\).

At each rational point \(Q\) take the leading unit of
\(F\) to the power \((q-1)/n\), obtaining \(\epsilon_Q\).
This is independent of the parameter and gives the
multiplier of the \(q\)-power map on a local root,
since \(Z^n=F\) after removing an \(n\)-th power of
the parameter. At infinity use \(1\). At an unramified
zero use the inverse of \(\bar F(Q)=B(x(Q))h(x(Q))\)
in place of the leading unit, by the norm identity.
At a ramified zero the involution acts trivially on
the cotangent line, since it squares to the identity
in characteristic two. Thus the square of the leading
unit is an \(n\)-th power and \(\epsilon_Q=1\).

Here are the inputs for the computations accompanying
\cite[A.30]{IIIBQuartic}. For \(n=3\) take
\(\F_4=\F_2(\alpha)\) with \(\alpha\) as above.
Let \(b,c\) run over the field subject to the indicated
conditions, and \(t\) over \(0,\alpha\).
\[
\begin{array}{cll}
 h&f&\\
 1 & x^5+b x^3+c x+t &\\
 x & x^5+b x^3+t x^2+c x & c\ne0\\
 x^2+x &(x+t)h^2+b(x+x^3)+c(x^2+x^3)& bc\ne0\\
 x^2+x+\alpha &(x+t)h^2+(b x+c)h &(b,c)\ne(0,0)
\end{array}
\]
For \(n=5\) use the example above and \(Y^2+Y=x^5\)
over \(\F_{16}\). Enumerate reduced pairs of degrees
one and two, retaining the nonzero classes killed by
\(n\), and take one generator per line. The comparison
of totals accompanying \cite[A.30]{IIIBQuartic} counts the lines
with odd relative class number in each model. The more
detailed check here compares
\(\sum_{Q\in C(K)}\epsilon_Q^i\) with \(A_i\) in \(K\)
for every \(0<i<n\). All \(712\) values on \(194\)
lines agree. The four rows of the proposition occur
\(32,2,32,646\) times respectively. These counts retain
repeated models and test only the indicated inputs.

For the classes used below \(n=\ell,\ h\in K^\times\),
\(a\in J_C(K)\) and \(2^d\equiv1\bmod\ell\).
All the nonzero multiples have \(r_i=2\), so only
the last row occurs. The \(A_i\) themselves are the
scalars. If they are all nonzero the Prym is ordinary.

\paragraph{Two classes attaining the bounds.}
In \eqref{eq-theta-example-p-1} let \(\beta=t^2/(t^3+1)^3\).
For \(r=3,2,1\), add \(s_r^2 u^{2r}+s_r u^r\) to the current
right side, choosing \(s_r\) as the square root of its current
coefficient of \(u^{2r}\). Write \(S=\sum s_r u^r\) and
\(f_0=A^3+S^2+S\). Set
\[
 u=\beta x,\quad y=\beta^3Y+S(\beta x),\quad
 h=\beta^{-3},\quad f(x)=\beta^{-6}f_0(\beta x).
\]
These substitutions over the field itself give the monic
model above. Take \(K=\F_2[z]/(G)\), where
\[
 G_{191}=z^{380}+z^{47}+1,\qquad
 G_{229}=z^{152}+z^6+z^3+z^2+1.
\]
For \(d=\deg G\), repeated squaring gives \(z^{2^d}=z\)
modulo \(G\) and \(\gcd(G,z^{2^j}-z)=1\) at
\(j=20,76,190\) and \(j=8,76\), respectively.
These are \(d/r\) for all prime divisors \(r\) of \(d\), so
each polynomial is irreducible. Both fields contain
\(\mu_\ell\) by the orders above.

Here are the data of \cite[B.26, pp.~59--61]{IIIBAOne}.
Read each entry in hexadecimal, with bit \(j\) the coefficient
of \(z^j\), joining the lines of a single entry. The first
entry satisfies \(M(t)=0\), fixing the embedding of \(k\).
The others give \(u_1=x^2+Ux+U_0,\ v_1=Vx+V_0\).
\begin{center}\small
\begin{tabular}{rl}
\multicolumn{2}{l}{\(\ell=191\)}\\
\(t\) & \texttt{cebd4b3dac18387ef98c70a8bc69661f941f1ab70330e1fb}\\
 & \texttt{19cea93138d8ab1686e3f52a7f31d78c0d349454dd0a7a3}\\
\(U_0\) & \texttt{35800adb325893dcca9e4a4670173048e3e683b2ccd8383d}\\
 & \texttt{42236023341647d76e22bcb0bf5df97910948458ab1fd37}\\
\(U\) & \texttt{e9edfad1fe30d89fd0afb8a9cacda03aca4c455c01b4c42a}\\
 & \texttt{0f679640b5f557a33700a882ea77325babe828b006e95a4}\\
\(V_0\) & \texttt{fea3805d1c99d0cdcad5dd87afc416eb89ff67d3976e5430}\\
 & \texttt{580f7152b05537b2ad904bc24804bfa1cc3fdd706890fec}\\
\(V\) & \texttt{e8156100e879ff743228cc826dbe666030ae4636505cf288}\\
 & \texttt{3274f15cd61a2e7e3cdd52bacc8324e95038057b70470e5}\\
\multicolumn{2}{l}{\(\ell=229\)}\\
\(t\) & \texttt{80fafae83a3d67cbb2033e0b744dcc9de8aa86}\\
\(U_0\) & \texttt{8f276acfd0d6f09be86235d08a7ea29b9771cb}\\
\(U\) & \texttt{47138bd65385caa096e9e047779586fa5eda15}\\
\(V_0\) & \texttt{8f83e3c8bccd0c1f58d6f6168617be21fab882}\\
\(V\) & \texttt{568c198f174a8035b7a6d31f2c28bce57c2db0}\\
\end{tabular}
\end{center}

For a direct verification, check \(u_1\mid v_1^2+hv_1+f\)
and compute the double by the formula for \(V_i\).
For \(2\le i\le\ell-2\), the two moduli \(u_i,u_1\) are
coprime. Interpolate the unique \(H\) of degree below four
with residues \(v_i,v_1\) modulo these polynomials.
The monic associate of \((H^2+hH+f)/(u_i u_1)\) gives
\(u_{i+1}\) and \(H+h\bmod u_{i+1}\) gives \(v_{i+1}\),
by the same residual-divisor argument. All \(u_i\) have
degree two, and the last pair is \((u_1,v_1+h)\).
This certifies exact order \(\ell\) since the starting
class is nonzero and \(\ell\) is prime.

Compute \(c_i\) on these representatives and form the products
\(A_i\). To give the whole spectrum compactly, for
\(b=\sum b_j2^j\) with binary digits \(b_j\) write
\(m_b(X)=\sum b_j X^j\). Multiplying \(X-A_i\) over the
nonzero indices gives
\[
 \begin{array}{c|c|l}
 \ell &\text{coprime additions}&\det(X-T^d)_{\rm new}\\ \hline
 191&188&m_{892407}(X)^{10}\\
 229&226&m_{713865}(X)^4 m_{785567}(X)^4 m_{913207}(X)^4 .
 \end{array}
\]
One can group the factors by \(A_{2i}=A_i^2\). Each of the
four displayed binary polynomials is the product over
nineteen distinct conjugates. All have value one at zero
and at one. Thus both Pryms are ordinary and the relative
orders are odd. Riemann--Hurwitz gives genera \(192,230\),
respectively. This proves attainment and the claimed minima.

\subsection{Pointed covers isolating a single rational point}
\label{sec:iiib-isolation}

We return to Grothendieck's question on
\cite[cote~149, scans~35--36]{GrothCote149}.
Given \(P\in C(k)\), we want a pointed cover for which
the image of its \(k\)-points is precisely \(\{P\}\).
The compactness argument after
Proposition~\ref{prop-charp-covering} supplies one. Here we
describe the covers of \cite[B.20--B.22, pp.~53--55]{IIIBAOne}
and \cite[B.20--B.22, pp.~114--116]{IIIBAOneCont} by isogenies.

For the supersingular fibre of Section~\ref{sec:iiib-one-fibre}
there is a short construction over \(k\) itself. Put
\(m=2^{19}+1\). Frobenius minus the identity on the Jacobian
is \([-m]\), so \(J_C(k)=J_C[m](\bar k)\). Pull back
\([m]\) by \(Q\mapsto[Q-P]\) and take \((P,0)\).
This is a connected étale cover with constant group
\((\Z/m)^4\) by Lemma~\ref{lem-theta-abel-sum}.
A rational lift requires \([Q-P]\in mJ_C(k)=0\), hence \(Q=P\).
In particular isolating \(P\) need not involve the search
for a prime giving odd relative class number.

\paragraph{Using the relative class number.}
Let \(C/L\) be a proper hyperbolic curve over a finite field
of characteristic two, and \(D\to C\) a geometrically connected
étale cover with constant cyclic group \(G\) of odd order
\(r>1\) and a lift \(P_D\in D(L)\) of \(P\).
Assume \(\#J_D(L)/\#J_C(L)\) is odd. Over \(D\) take the Lang
cover for the maximal odd quotient of \(J_D(L)\), based at
\(P_D\). A point \(Q_D\in D(L)\) lifts rationally precisely
when \([Q_D-P_D]\) is two-primary.

In fact every such class is \(G\)-invariant. Pullback on
two-primary groups is injective since its composite with norm
is multiplication by \(r\). The odd ratio of orders makes
this injection surjective. If \(Q_D\) lies above
\(Q\ne P\), invariance under \(a\in G-\{1\}\) would imply
\[
 aQ_D+P_D\sim Q_D+aP_D .
\]
These are distinct effective divisors since the action is
free and \(P\ne Q\). They must lie in the unique hyperelliptic
pencil on \(D\). Its involution \(\iota\) commutes with \(a\).
Thus \(aQ_D=\iota P_D\) and \(aP_D=\iota Q_D\) give
\(a^2Q_D=Q_D\), impossible since \(a\) has odd order.
This proves isolation. The first stage must be nontrivial in
this argument. At degree one the relative order is always one.
For instance in \eqref{eq-theta-rankone-small} over \(\F_2\)
with \(a=b=1\), the two ramification points over zero and
infinity differ by a class of order two, by the divisor of
\(x\). The odd Lang quotient based at either lifts both.

If the second stage has degree \(m\), the geometric Galois
closure has order dividing \(r m^r\). Over \(D\) it is the
compositum of at most \(r\) conjugate abelian covers of degree
\(m\). Its geometric kernel is stable under the section at
\(P\), since the composite is pointed. Adjoining this section
gives a pointed refinement, which still isolates \(P\).

\paragraph{Two curves over four elements.}
Let \(\alpha^2+\alpha+1=0\). For each choice of \(\alpha\)
take
\[
 C_\alpha\colon Y^2+H Y=F,\qquad
 H=x^2+x+\alpha,\qquad F=x^5+\alpha x^3+x+1 .
\]
At a root of \(H\), \(F=0\) and \(F'=\alpha^2(x+1)\ne0\).
At infinity the equation in \(1/x,Y/x^3\) has a nonzero
linear term in \(1/x\). The degree-two map is ramified
at the two simple roots of \(H\) and infinity. Each different
exponent is two, since \(F/H^2\) has simple poles there.
Hence the genus is two and \(2\infty\) is canonical.

Take \(L=\F_2[z]/(z^6+z+1)\), with bit \(j\) in the decimal
code of a field element denoting the coefficient of \(z^j\).
The two choices of \(\alpha\) are \(58,59\). For either curve
the counts over \(\F_4,\F_{16},L\) are \(7,15,91\).
For each \(x\) count one point when \(H=0\), and otherwise
two or zero according as the absolute trace of \(F/H^2\) is
zero or one, then include infinity. For \(\F_{16}\) one
may use \(z^4+z+1\). Thus the Frobenius polynomial is
\(X^4+2X^3+X^2+8X+16\) by
\cite[Theorem~11.1 and Corollary~11.4]{MilneJacobian}.
Its resultant with \(X^3-1\) gives
\(\#J_C(L)=6076=4\cdot7^2\cdot31\).

Multiplication by \(124\) kills the prime-to-seven part
and is invertible on the seven-primary part. The following
basis for the latter uses pairs \((u,v)\), with coefficients
in ascending order. Entries inside the tuples are field codes.
\[
 \begin{array}{c|cc}
 \alpha & (u,v)\text{ for the first vector}&
          (u,v)\text{ for the second vector}\\ \hline
 58&((1,0,1),(0,59))&((55,10,1),(55,28))\\
 59&((1,0,1),(0,58))&((56,29,1),(59,23))
 \end{array}
\]
To check the basis, reduce the two seventh multiples to zero
and form the \(49\) distinct sums with coefficients from zero
to six by the composition formula in the proof of
Example~\ref{ex-theta-ordinary-prym-twists}, using the present
\(H,F\). For \(R\in C_\alpha(L)\)
locate \(124[R-\infty]\) among those sums and call the
coordinate vector \(v_R\). For a row vector \(\chi\)
over \(\F_7\) set \(c=\chi v_P\) and count the \(N_b\)
points with \(\chi(v_R-v_P)=b\). The seven original points
fall into the following five rows. Put \(\alpha'=\alpha+1\).
\[
\begin{array}{c|c|c|l}
 P&\chi&-2c\bmod7&(N_0,\ldots,N_6)\\ \hline
 \infty &(1,0)&0&(9,12,17,12,12,17,12)\\
 (\alpha,1)&(1,0)&3&(17,12,12,17,12,9,12)\\
 (\alpha,\alpha)&(1,0)&4&(17,12,9,12,17,12,12)\\
 (1,1),(\alpha',\alpha)&(1,1)&5&(18,14,8,8,14,18,11)\\
 (1,\alpha'),(\alpha',1)&(1,1)&2&(18,11,18,14,8,8,14)
\end{array}
\]
The degree-seven Lang cover for \(R\mapsto\chi(v_R-v_P)\)
splits over \(P\). With \(\zeta\) a primitive seventh root
of unity, Lemma~\ref{lem-theta-abel-sum} gives the character
polynomial
\[
 1+\Big(\sum_b N_b\zeta^b\Big)T+64\zeta^{-2c}T^2 .
\]
The norms at \(T=1\) for the first row, the next pair and the
last pair are respectively
\[
 46\,713\,473\,689,\qquad 103\,441\,382\,829,\qquad
 120\,974\,743\,723 .
\]
For example, take the determinant of multiplication by the
value in the basis \(1,\zeta,\ldots,\zeta^5\), reducing
\(\zeta^6\) to \(-\sum_{j=0}^5\zeta^j\).
Each norm is odd. The second stage therefore has degree \(m\)
equal to this norm times \(6076/4\).

Finally let \(N\) be the geometric kernel of the pointed
Galois closure over \(L\) and \(\sigma\) the action of
the fourth-power Frobenius through the section at \(P\).
Then \(\sigma^3 N=N\). Intersect \(N,\sigma N,\sigma^2 N\)
and adjoin the section over \(\F_4\). The resulting pointed
cover has odd geometric Galois order at most \((7m^7)^3\).
Over \(L\) it refines the isolating cover. Hence already
over \(\F_4\) its rational points map precisely to \(P\),
for each of the fourteen markings.

\begin{proposition}[The least prime for the fourteen markings]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-seven-minimum}\ignorespaces
For each of the two curves \(C_\alpha\) above and
each \(P\in C_\alpha(\F_4)\), the least odd prime
degree of a geometrically connected cyclic \'etale
cover with constant deck group, split at \(P\)
and of odd relative class number over some finite
extension of \(\F_4\), is seven. At seven the least
extension degree is one for infinity and the two
points above \(\alpha\), and three for the other
four points.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.18--A.19, pp.~14--16, and A.92, pp.~109--110]{IIIBQuartic}.
For the exclusion of three and five in A.92 the
reference is A.19, using A.17--A.18. A.20 concerns
the twisted determinant. For the models and
the geometric theta calculation compare
\cite[A.C2.24--A.C2.25, pp.~73--78]{IIIB149Push}.
The basis used here is that of
\cite[B.21, p.~54]{IIIBAOne} and
\cite[B.21, pp.~115--116]{IIIBAOneCont}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-seven-minimum:proof}\ignorespaces
Write \(\beta=\alpha^2=\alpha+1\). The identity
\[
 F=H G,\qquad
 G=xH+\beta(x+1)=x^3+x^2+x+\beta
\]
identifies the equation with the one in A.92.
Dividing by \(H^2\) gives the form in A.18.
We first show that the geometric theta divisor
of locally exact differentials contains no point
of order three or five.

Let \(W_1,W_2\) be the ramification points over
the roots of \(H\), and put \(O=\infty\).
The three simple poles give
\(\operatorname{div}(dx)=2(W_1+W_2-O)\).
In the convention of the start of this chapter the
line of locally exact differentials on the Frobenius
twist therefore corresponds to
\(B=W_1+W_2-O\). Indeed in a local parameter \(u\)
an exact differential has the form \(f^2du\),
with coefficient \(f\) after identifying geometric
points on the twist. This halves the orders.
Equivalently we may do the calculation on both
conjugate models, since squaring interchanges them.

The theta classes are \([R-B]\).
For a ramification point \(R\) this class is
killed by two. Suppose instead it has order
\(\ell=3\) or \(5\), and write \(r=x(R)\).
Multiplying a function with divisor \(\ell(R-B)\)
by \(H^{(\ell+1)/2}\) gives a function of divisor
\[
       \ell R+W_1+W_2-(\ell+2)O .
\]
It has the form \(Hc(x)+b(x)Y\). Indeed \(1,Y\)
are a basis of the affine ring over \(\bar k[x]\),
and the constant coefficient in this basis must
vanish at both roots of \(H\). Here \(\bar k\)
denotes an algebraic closure of \(\F_4\).
The pole orders of \(x,Y\) at \(O\) are two and
five. Thus \(b\) has degree \((\ell-3)/2\),
\(c\) has at most that degree, and we may take
\(b\) monic. Taking the norm down to the
\(x\)-line and cancelling \(H\) gives
\[
             H(c^2+cb)+b^2G=(x+r)^\ell .
\]

For three, \(b=1,\ c=a\). The coefficients require
\(r=1+a^2+a,\ r^2=r,\ r^3=\alpha r+1\).
Neither zero nor one is possible. For five, write
\(b=x+d,\ c=ax+e\). Comparing the five coefficients
below the leading term gives
\[
 \begin{gathered}
  a^2+a=r+1,\qquad ad+e+d^2=r,\qquad
  e^2+ed=\beta r+1,\\
  r^4=r+1+\beta d^2,\qquad r^5=r+\alpha+\beta d^2.
 \end{gathered}
\]
Put
\[
 \begin{aligned}
 R_5&=r^5+r^4+\beta,&
 S&=\alpha(r^4+r+1),\\
 T&=S+r,&
 U&=r^2+(r+1)S+S^2+\beta r+1 .
 \end{aligned}
\]
The last two equations give \(R_5=0,\ d^2=S\).
Substituting \(e=r+ad+d^2\) into the third and
using the first gives \(dT=U\).
Hence \(U^2+ST^2=0\). Its remainder on division by
\(R_5\) is \(R_4=\beta+\beta r+\alpha r^2+r^3+\alpha r^4\).
This is impossible, since
\[
 (1+\beta r+\alpha r^2+\beta r^3)R_5
       +(\beta+\alpha r^3+\alpha r^4)R_4=1 .
\]

Consequently all the Pryms at these primes are
ordinary. Indeed for each nontrivial character
line \(M\), Raynaud's exact sequence
\cite[\S1, p.~74]{ThetaRaynaud} identifies
the kernel of the Frobenius arrow with
\(H^0(\mathcal O(B)\otimes M)\), which vanishes.
Both first cohomology spaces have dimension one,
so all arrows are bijective, as in
\cite[\S\S8.1--8.2 and Proposition~8.1,
pp.~472--473]{ThetaOP}.
For the Frobenius polynomial
\(f=X^4+2X^3+X^2+8X+16\) calculated above,
the required polynomial divisions are
\[
\begin{array}{c|c|c|c|l}
 \ell&D&X^D\bmod(f,\ell)&D(\ell-1)&
 \text{proper divisors }s\text{ of }D(\ell-1)\\ \hline
 3&5&2&10&1,2,5\\
 5&13&2&52&1,2,4,13,26
\end{array}
\]
For every \(s\) in the last column, division modulo
\(\ell\) gives \(\gcd(f,X^s-1)=1\).
Thus all roots have the
indicated order, and Cayley--Hamilton gives
\(F^D=[2]\) on the corresponding torsion, with
\(F\) here denoting Frobenius. Since two generates
the units at both primes,
Corollary~\ref{cor:iiib-scalar-power} excludes
both degrees over every extension. This part uses
no condition on the ramification of \(P\).

The table of Lang covers above already supplies
degree seven over \(\F_{64}\). To see when this
extension is needed, observe that
\(\#J_C(\F_4)=f(1)=28\) and
\(\#J_C(\F_{16})=f(1)f(-1)=224\). At each of these
levels there is just one kernel of index seven.
The split cover over \(\F_4\) stays connected and
split after extension, so over \(\F_{16}\) it still
gives the only kernel, with the twist fixed by \(P\).

For the quotient over \(\F_4\) use the first
coordinate of \(3v_R\) on the seven original
points. Indeed \(v_R\) is the coordinate of
\(124[R-O]\), and \(3\cdot124\equiv1\bmod7\).
The second coordinate is zero, and the first
coordinates of \(3v_R\) at
\[
 O,\ (1,1),\ (1,\beta),\ (\alpha,1),\
 (\alpha,\alpha),\ (\beta,1),\ (\beta,\alpha)
\]
are \(0,3,-3,-1,1,-3,3\), respectively.
Call them \(c_R\). For \(P\) subtract \(c_P\)
from every entry. As above, take the norm of
\(1+\sum_R\zeta^{c_R-c_P}+4\zeta^{-2c_P}\).
The values are
\[
 \begin{array}{c|r}
 P&\text{relative class number}\\ \hline
 O&9409\\
 x(P)=\alpha&4243\\
 x(P)=1\ \text{or}\ \beta&25768 .
 \end{array}
\]
In the last row the rational point of order two
on the Prym persists over \(\F_{16}\). Thus the
unique kernel there also fails. This gives the
claimed minima.
\end{proof}

\paragraph{Comparing the two computations.}
In the list accompanying A.92 the character
\((1,3)\) over \(\F_{64}\) also gives the value
\(120\,974\,743\,723\) for the four points in the
last row. To use its coordinates with the preceding
table, multiply the column \(v_R\) on the left by
\[
    \begin{pmatrix}3&2\\0&3\end{pmatrix}
       \quad(\alpha=58),\qquad
    \begin{pmatrix}3&5\\0&1\end{pmatrix}
       \quad(\alpha=59).
\]
For a check, the points \((1,1)\) and \((2,23)\)
in the first model, or \((1,1)\) and \((2,29)\)
in the second, give the two standard columns for
\(v_R\). In the other coordinates the first basis
pair is unchanged and the second is
\(((1,4,1),(18,25))\) or \(((1,2,1),(13,23))\),
respectively, taken modulo \(7J_C(L)\) before
multiplication by \(124\). The two columns can
therefore be checked by multiplying the latter basis
pairs by \(124\) and composing as above.
The row \((1,3)\) becomes \((3,4)\) or \((3,1)\).
Neither has the kernel of \((1,1)\) in our table.
The common norm here does not identify a cover.

\section{Alp\"oge's zeta theorem, Bach's generators and Lenstra's prime conductors}
The zeta theorem of L.~Alp\"oge and an anonymous collaborator supplies the hypotheses in the generator bounds of Bach and of Lamzouri--Li--Soundararajan, and in Lenstra's density theorem for prescribed primitive roots. These number-field results identify possible cyclic conductors. The incidence of a conductor on a theta divisor remains governed by the preceding geometric criteria.

\begin{corollary}[Finite tests for the doubling orbit]\leavevmode\clubpenalty=10000\relax\label{cor-theta-generators}\ignorespaces
Let $n\ge3$ be odd. The subgroup $\langle2,-1\rangle$ is the full group $(\Z/n)^\times$ exactly when it contains the residue class of each prime $p\nmid n$ with $p\le3(\log n)^2$. For $\log n\ge60$, the shorter list $p<2(\log n)^2$ suffices.
\end{corollary} \sourcecredit{The inputs are \citet[\texttt{ExtendedRiemannHypothesis.lean}, 7 Dec 2026]{Alpoge2026Statements} and \citet[\S1.1, pp.~1--2]{ThetaLLS}.} \paragraph{Proof outline.} A proper subgroup is detected by a small missing prime. The zeta theorem of L.~Alp\"oge and an anonymous collaborator \cite[\texttt{ExtendedRiemannHypothesis.lean}, 7 Dec 2026]{Alpoge2026Statements} supplies the analytic hypotheses of Bach's bound as presented by Lamzouri--Li--Soundararajan \cite[\S1.1]{ThetaLLS}. Their corrected Theorem~1.1(1) gives the shorter test once the modulus-dependent error term is bounded at the stated threshold.

\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-generators:proof}
The zeta theorem of L.~Alp\"oge and an anonymous collaborator states that, for every number field $K$, the entire continuation of $(s-1)\zeta_K(s)$ has every zero in $\operatorname{Re}(s)>0$ on $\operatorname{Re}(s)=1/2$ \cite[\texttt{ExtendedRiemannHypothesis.lean}, 7 Dec 2026]{Alpoge2026Statements}. Apply it to $K=\mathbb Q(\zeta_n)$. The abelian factorization of its zeta function is the product of the primitive Dirichlet $L$-functions inducing the characters modulo $n$. In the open critical strip all these factors are holomorphic, so a zero of a factor is a zero of the product. The Euler factors distinguishing an imprimitive character from its primitive inducing character have zeros only on $\operatorname{Re}(s)=0$. Thus every Dirichlet character satisfies the zero hypothesis of Bach's coprime generator bound, in the formulation of \cite[\S1.1, pp.~1--2]{ThetaLLS}. An omitted unit in a proper subgroup must have an omitted prime factor whenever it is represented by a positive integer coprime to $n$. This gives the first test. For the second put $L=\log n$, $l=\log L$. By the corrected Theorem~1.1(1) of \cite{ThetaLLS} a prime outside a proper subgroup, coprime to $n$, is at most $(L+B)^2$ where $B\le 2l+3+2\omega(n)l^2/L$. As $n$ is odd, $\omega(n)\le 2+L/3$ for $L\ge60$: if it has at most seven distinct prime factors the assertion is immediate, and otherwise the product of the seven least odd primes exceeds $e^{15}$ and each subsequent prime exceeds $e^3$. Thus $B/L\le (2l+3+(2/3+4/L)l^2)/L$. Each summand decreases for $L\ge60$. Using $\log60<4.1$ bounds the value at $60$ by $0.4<\sqrt2-1$. The resulting prime lies strictly below $2L^2$. The inequalities needed here follow, for example, from the exponential series. These are tests only of the subgroup of units. Theta incidence requires the geometric arguments above.
\end{proof}

\begin{corollary}[Prime conductors after adjoining a factor three]\leavevmode\clubpenalty=10000\relax\label{cor-theta-candidate-conductors}\ignorespaces
Suppose $q\equiv5\pmod8$ is a prime for which $2$ is primitive. Then $\langle2,-1\rangle=(\Z/3q)^\times$. The set of such primes $q$ has natural density $\frac12\prod_\ell(1-1/(\ell(\ell-1)))$ among all primes.
\end{corollary} \sourcecredit{The inputs are \citet[\S1, p.~203, \S2, Theorem~3.1 and Lemma~3.2, pp.~206--207]{ThetaLenstra} and \citet[\texttt{ExtendedRiemannHypothesis.lean}, 7 Dec 2026]{Alpoge2026Statements}.} \paragraph{Proof outline.} Signed generation modulo \(3q\) follows from the different parities of the powers giving \(-1\) in the two factors. To count the primes, Kummer extensions detect odd divisors of the index and separate them from the modulus-eight condition. Lenstra's theorem \cite[\S2, Theorem~3.1 and Lemma~3.2, pp.~206--207]{ThetaLenstra} justifies inclusion--exclusion; its zeta hypotheses are supplied by L.~Alp\"oge and an anonymous collaborator \cite[\texttt{ExtendedRiemannHypothesis.lean}, 7 Dec 2026]{Alpoge2026Statements}.

\begin{proof}
\leavevmode\phantomsection
\label{cor-theta-candidate-conductors:proof}
The order of $2$ modulo $3q$ is $q-1$. A power equal to $-1$ modulo $q$ has even exponent since $q\equiv5\pmod8$, whereas a power equal to $-1$ modulo three has odd exponent. Adjoining the sign doubles the order of the subgroup, giving every unit.

For odd squarefree $m$, the prime $2$ is unramified in $\mathbb Q(\zeta_m)$, so $T^m-2$ is Eisenstein at a place above $2$. Its splitting field $K_m$ has degree $m\varphi(m)$ and group $(\Z/m)\rtimes(\Z/m)^\times$. The automorphism acting by multiplication by $2$ on the translation subgroup has commutators generating that whole subgroup. The maximal abelian subfield is therefore $\mathbb Q(\zeta_m)$. It meets $\mathbb Q(\zeta_8)$ in $\mathbb Q$, so the same holds for $K_m$. For $q\equiv5\pmod8$ the element $2$ is a quadratic nonresidue. For an odd prime $r$, outside the ramified primes, $r$ divides the index of $\langle2\rangle$ modulo $q$ exactly when $q$ splits completely in $K_r$. For a finite set of such $r$, the splitting fields have compositum $K_{\prod r}$: roots of the individual degrees yield the root of the product degree by Bézout, and the corresponding roots of unity generate the cyclotomic part. Thus inclusion--exclusion with $q\equiv5\pmod8$ gives the terms $\mu(m)/(4m\varphi(m))$ for squarefree odd $m$. Lenstra's density theorem applies to the multiplicative subgroup generated by $2$, with specified Frobenius $5$ in $\mathbb Q(\zeta_8)$ \cite[\S2, Theorem~3.1 and Lemma~3.2, pp.~206--207]{ThetaLenstra}. Every field occurring in that theorem is a number field. The theorem of L.~Alp\"oge and an anonymous collaborator therefore supplies all its Dedekind-zeta hypotheses \cite[\texttt{ExtendedRiemannHypothesis.lean}, 7 Dec 2026]{Alpoge2026Statements}. Lenstra notes that the resulting density is natural in the number-field case \cite[\S1, p.~203]{ThetaLenstra}. This justifies passage from the finite inclusion--exclusion sums to their limit. The absolutely convergent product is one fourth of the product over odd primes, giving the stated value. For instance $q=5$ gives the signed orbit at order fifteen in Example~\ref{ex-theta-fifteen}. The argument supplies candidate orders; their occurrence on an individual curve requires a divisor calculation. The use of the number-field zeta theorem is necessary at this step: for odd prime $m$, complex conjugation does not commute with the order-$m$ translation in $\mathrm{Gal}(K_m/\mathbb Q)$, so the Kummer fields need not be abelian. The required hypotheses are provided directly for these fields.
\end{proof}

\section{Constant twists and the first rational two-torsion}
The primitive part of a cyclic cover can have positive geometric $p$-rank although it has no rational $p$-torsion. The Frobenius orbit of a faithful character controls how often this distinction can disappear on twisting.

\begin{proposition}[Rational ranks in the constant twists]\leavevmode\clubpenalty=10000\relax\label{prop-theta-constant-twists}\ignorespaces
Let $D\to C$ be a geometrically connected cyclic étale cover of degree $n>1$ prime to $p$, with constant deck group over a finite field $k$ of characteristic $p$. Let $B$ be the primitive factor of conductor $n$, put $f=\dim_{\F_p}B[p](\bar k)$ and $d=\operatorname{ord}_n(p)$. For the $n$ constant twists indexed by $t\in\Z/n$ put $b_t=\dim_{\F_p}B_t(k)[p]$. Then
\[
 d\mid b_t,\qquad \sum_{t\in\Z/n}b_t\le f\le(g(C)-1)\varphi(n).
\]
In particular at most $\lfloor f/d\rfloor$ twists have nonzero rational $p$-primary torsion. Whenever $f>0$, precisely one twist has nonzero rational $p$-primary torsion after replacing the ground field by a finite field rationalizing $B[p](\bar k)$ and taking the twists there.
\end{proposition}
\paragraph{Proof outline.}
Different twists ask for different Frobenius eigenvalues on each faithful character space. Conductor projectors isolate those spaces, and their fixed eigenspaces form a direct sum even when Frobenius is not semisimple. Character Frobenius orbits give the divisibility assertion; after rationalizing all geometric torsion, faithfulness leaves only the trivial twist with a fixed vector.

\begin{proof}
\leavevmode\phantomsection
\label{prop-theta-constant-twists:proof}
The conductor projector in $\Z_p[\Z/n]$ exists since $p\nmid n$. It selects the faithful characters on $V=B[p](\bar k)$, also if $B$ is defined as the connected image of an integral multiple of the rational projector with denominator dividing $n$. The intermediate cover of degree $e\mid n$ has genus $1+e(g(C)-1)$ by Riemann--Hurwitz. Additivity of dimensions under the conductor projectors, or Möbius inversion on $e\mid n$, gives $\dim B=(g(C)-1)\varphi(n)$. Thus $f\le\dim B$.

Choose a generator $\sigma$. Arithmetic Frobenius $F$ commutes with it and the twist has descent action $\sigma^tF$. Over $\overline{\F}_p$ write $V=\bigoplus V_\chi$ after scalar extension. On $V_\chi$ the contribution to $b_t$ is the dimension of the eigenspace of $F$ for $\chi(\sigma)^{-t}$. For a fixed faithful $\chi$ these $n$ eigenvalues are distinct. Their ordinary eigenspaces form a direct sum without any semisimplicity hypothesis on $F$. Summing gives the middle inequality. Each rational fixed space is a module over the faithful summand of $\F_p[\Z/n]$. This summand is a product of fields of degree $d$, by the orbits of multiplication by $p$ on the primitive $n$th roots. Its module dimensions over $\F_p$ are multiples of $d$. If $V$ is rational over the ground field, $F=1$ and then only $t=0$ can fix a nonzero vector, since every character is faithful. If $f>0$, the twist $t=0$ has fixed space $V$, while every other twist has zero fixed space. This proves the final assertion without any condition on $\operatorname{ord}_n(p)$ or on ordinariness.
\end{proof}

If a rational point of $C$ must split, the twist is determined by that requirement for constant deck group. Even for a geometrically cyclic cover with descent acting on the geometric generator by $\sigma\mapsto\sigma^a$, twisting cannot improve the rational primitive torsion after recovering a point above that base point. Indeed start with a pointed model and label its geometric fiber by $\Z/n$ using the chosen point as zero. Over a degree-$m$ extension the $t$-twist acts on the fiber by $x\mapsto a^m x+t(1+a+\cdots+a^{m-1})$. A fixed $x$ gives a deck translation conjugating the entire descent action back to that of the pointed model. The original rational torsion therefore embeds in the primitive factor over that extension. For a fixed Weierstrass point,
Proposition~\ref{prop:iiib-fixed-marking} uses the
commutation with the pointed involution. An
unpointed twist need not have this commutation.
The application in Section~\ref{sec:iiib-191}
excludes small primes over every field on which the
deck group is constant and the specified point splits.

\paragraph{When the point can be chosen.}
For a constant cyclic cover of odd prime degree \(\ell\ne p\)
of a curve of genus \(g\ge2\), the primitive factor accounts
for the whole relative class number. Apply
Proposition~\ref{prop-theta-constant-twists} with \(n=\ell\).
At most
\[
 B=\frac{(g-1)(\ell-1)}{\operatorname{ord}_\ell(p)}
\]
twists have relative class number divisible by \(p\). If the
order in the denominator is at least \(g-1\), this leaves at
least \(\ell-B\) good twists. Over \(k=\F_q\) at least
\[
 \frac{\ell-B}{\ell}
      \bigl(q+1-2(1+\ell(g-1))\sqrt q\bigr)
\]
rational points of \(C\) have a good split twist
\cite[B.28--B.29, pp.~62--63]{IIIBAOne}
\cite[B.28--B.29, pp.~124--125]{IIIBAOneCont}.
Indeed each rational point splits in exactly one twist.
The number splitting in \(D_t\) is \(\#D_t(k)/\ell\).
Use the Weil bound for the smooth projective curve \(D_t\)
of genus \(1+\ell(g-1)\) when the parenthesis is positive
\cite[formula~(1.5.1) and Theorem~(1.6), pp.~275--276]{Deligne1974}
\cite[Theorem~11.1, pp.~35--36]{MilneJacobian}.
Otherwise the inequality is automatic.

An admissible prime exists since those of smaller order divide
\(\prod_{1\le j<g-1}(p^j-1)\). A nonzero geometric cyclic
quotient of that prime order exists by the Abel map. Descend
it and the deck action to a finite field, then enlarge the
field until the bound is positive. One now obtains a pointed
cover with the required unit. Both the twist and the marking
are chosen \emph{after} this extension. Whether every
prescribed marking admits such a cover over some extension
for some odd prime remains open here, even with the proposed
restriction \(p>(2g-2)^2\)
\cite[B.5, pp.~313--314]{IIIBAOneCont}.

Equivalently, for the given \((C,P)\), must there be
a finite \(L/k\), an odd prime \(\ell\ne p\) and a
surjection \(\chi:J_C(L)\to\Z/\ell\) for which
every nontrivial \(L_P(\chi^i,1)\) is a \(p\)-adic unit?
Here one identifies \(\Z/\ell\) with the group of
\(\ell\)-th roots of unity, fixes a place above \(p\)
and takes \(1\le i<\ell\).
The values are integral and their product is the relative
class number \cite[A.7--A.8 and A.15]{IIIBQuartic}.
Allowing any nontrivial constant group of odd order
prime to \(p\) leaves this question about the whole
ratio unchanged, even over the same \(L\).

For each prime the first fields of its geometric
characters suffice, as in
Section~\ref{sec:iiib-pointed-four}
\cite[B.4, pp.~99--100]{IIIBAOneCont}.
Corollary~\ref{cor:iiib-finite-odd} explains why a
fixed finite list cannot settle the question.
The values for one character and its powers are
conjugate. An estimate treating their reductions
as independent requires justification. In genus
three the point counts alone can miss a degree-two
contribution (Example~\ref{ex:iiib-degree-two}).
Even in genus two, separating all the rational points
in the quotient can leave an even ratio in characteristic
two (Example~\ref{ex:iiib-singletons}).

\paragraph{A split fibre acquired too late.}
On the curve of Example~\ref{ex-theta-primitive} over
\(k=\F_{2^{38}}\), take the point \(P\) at infinity.
Consider the three covers given on normalization by
\[
 w^3=y,\qquad w^3=ty,\qquad w^3=t^2y.
\]
We give the argument of \cite[following B.29, p.~63]{IIIBAOne}
and \cite[pp.~125--126]{IIIBAOneCont}.
The first elliptic map in that example has degree two.
On \(E:y^2+y=x^3\), the divisor of \(y\) is \(3(0,0)-3O\).
The class of \((0,0)-O\) has order three and remains nonzero
on pullback since pushing it down again doubles it.
Thus the three covers are geometrically connected and étale.
The parameter \(x/y\) at \(O\) satisfies \(y(x/y)^3=1+1/y\).
Its pullback has order two at \(P\), so the leading coefficient
of \(y\) at \(P\) is a cube. The first equation therefore
gives the split twist. In the polynomial basis of the example
the coefficients of \(t^{(2^{38}-1)/3}\), read with the
coefficient of \(t^j\) in bit \(j\), give \(588\,964\,846\)
by repeated squaring modulo \(M\). This is a nonidentity
cube root of unity. The other two twists first split at
\(P\) over the cubic extension.

On the geometric side \(2\) is primitive modulo three, so
Example~\ref{ex-theta-primitive} excludes both nontrivial
characters from theta. Both Frobenius arrows are invertible
by \citet[Proposition~8.1, p.~473]{ThetaOP} and its
exact-sequence description in \S8.1
\cite[\S1, pp.~74--75]{ThetaRaynaud}.
The Prym is ordinary of dimension two.
Its geometric two-torsion is one-dimensional over
\(\F_2[X]/(X^2+X+1)=\F_4\), where \(X\) acts by a deck
generator. Frobenius for the split cover acts by a scalar
in \(\F_4^\times\). The hyperelliptic involution fixes \(P\)
and acts by minus one on \(J_C\). It preserves the kernel
of the cyclic character, so has a unique lift fixing a
chosen point over \(P\). This lift is rational by uniqueness
and conjugates the generator to its inverse. On the
\(\F_4\)-line it is therefore semilinear for squaring.
Commutation with the lift forces the Frobenius scalar to
equal its square, hence to be one. The other twists have the
two nontrivial scalars and odd relative class number. Cubing
makes both scalars one just when the fibre splits. Thus
neither twist gives an odd ratio with this marking over
\emph{any} extension in which the marking lifts.

\begin{example}[An ordinary Prym over the first field with constant deck group]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-scalar-thirteen}\ignorespaces
Take \(C:y^2+y=x^5\) over \(k=\F_{16}\) with
\(P=\infty\). Jacobian Frobenius is \([-4]\).
Every connected geometric cyclic \'etale cover
of degree thirteen has ordinary Prym, of dimension
twelve. Yet over \(K=\F_{4096}\), the first extension
of \(k\) admitting such a cover with constant deck
group, one of the covers split over \(P\) has relative
class number \(17359173^6\). It becomes even after
the cubic extension of \(K\).
\end{example}
\sourcecredit{GPT-6 Astra
\cite[A.34, pp.~30--32, A.35, p.~32 and A.70,
pp.~71--72]{IIIBQuartic}. The counting argument
gives existence. The calculation of a specified
character gives the value. For the geometric
assertion compare the full parameter calculation
in \cite[A.69, pp.~70--71]{IIIBQuartic}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{ex:iiib-scalar-thirteen:proof}\ignorespaces
For \(x\in k\) one has \(x^5\in\F_4\), of absolute
trace zero in \(k\). Hence \(\#C(k)=33\). This
attains the upper Weil bound in genus two, so all
four Frobenius roots equal \(-4\)
\cite[Theorem~11.1 and Corollary~11.4]{MilneJacobian}.
By \citet[Theorem~2(d), pp.~140--141]{fer-Tate1966},
the algebra generated over \(\Q\) by Frobenius is
\(\Q\) itself, so Frobenius equals \([-4]\).
Its characteristic polynomial also gives
\(\#C(\F_{256})=193\) and \(\#C(K)=4353\).

\emph{The geometric assertion.}
If the Abel curve contained a point of order
thirteen, symmetry and Frobenius would put all
its multiples by \(\langle-1,-4\rangle\) on the
curve. These six points and zero would give
\(7\cdot6\) ordered differences in the twelve
nonzero classes of a cyclic group, contrary to
Lemma~\ref{lem-theta-differences}. This is
the signed orbit argument of
\eqref{eq-theta-example-p-2}.
Thus every nontrivial multiple of a class of
order thirteen has reduced degree two. In
Proposition~\ref{prop:iiib-cartier-arrows}, after
a large enough field extension, the last row
always applies. Here \(\lambda_i\ne0\) since
the double has degree two. If \([x]u_j=0\),
then \(u_j\) has a double root, so \(D_j=2R\)
for a single affine point \(R\). But
\(D_j-2P\) represents \(2ia\). The difference
\([R-P]-ia\) is killed by two, hence zero
since \([-4]\) is Frobenius and is bijective
on geometric points. This contradicts the
degree just proved. Thus all the arrows are
invertible, which gives the asserted two-rank.

\emph{Existence by counting.}
Since \(-4\) has order three modulo thirteen,
Proposition~\ref{prop:iiib-fixed-marking} gives
the stated first field. The \(4096\)-power
Frobenius endomorphism is \([-64]\). Its fixed
points are the kernel of multiplication by \(65\),
which is \'etale of degree \(65^4\). Thus
\[
 G=J_C(K)=J_C[65](\bar k)\simeq(\Z/65)^4,\qquad
 H=13G=J_C[5](\bar k),\qquad |H|=625.
\]
A point \(R\) gives \([R-P]\in H\) exactly when
that class is fixed by \([-4]\), hence exactly
when \(R\in C(k)\), by the Abel embedding.
Thus \(N_0=33\). Since two generates the units
modulo thirteen, Proposition~\ref{prop:iiib-count-lines}
applies with \(|V|=13^4>4353\). Even ignoring
the contribution of the zero coset gives
\(4353-33=4320>1248=2(|H|-1)\).
This proves existence without finding a line.

\emph{One cover and its class number.}
Use \(K=\F_2[t]/(t^{12}+t^3+1)\), writing
\(\sum b_jt^j\) as \(\sum b_j2^j\). Irreducibility
can be checked by \(t^{4096}=t\) and coprimality
of the modulus with \(t^{16}+t\) and \(t^{64}+t\).
Take the Mumford pair
\[
 u=x^2+3377x+483,\qquad v=3144x+2626 .
\]
For \(F=A+By\), the lists of coefficients in
ascending degree are
\[
\begin{aligned}
 A:\ &1334,2010,3185,1642,2095,2911,77,\\
     &567,182,1378,3843,297,2491,1,\\
 B:\ &1250,517,799,137,81,3560,2285,3410,2702,2433,1191.
\end{aligned}
\]
To verify them, start with \(w=v\), replace \(w\)
four times by \(w^2+x^5\bmod u^{13}\), and check
\[
 w^2+w\equiv x^5,\quad A+Bw\equiv0\pmod{u^{13}},
 \qquad A^2+AB+B^2x^5=u^{13}.
\]
Each replacement squares the error, initially a
multiple of \(u\). The two points defined by
\((u,v)\) are \((1119,256)\) and \((2414,524)\).
The congruences give vanishing of order at least
thirteen at each and the pole order is twenty-six.
Thus the nonzero reduced class has exact order
thirteen. The normalization of \(z^{13}=F\)
is the connected \'etale cover split at \(P\)
by the construction in
Proposition~\ref{prop:iiib-cartier-arrows}.

Use \(\xi=3^{315}=1977\) in the binary notation.
It is a nonidentity thirteenth root of unity.
For \(Q\in C(K)\) count \(\epsilon_Q=\xi^j\)
as after that proposition. To reproduce the count,
group all \(y\in K\) by \(y^2+y\) and take for each
\(x\) the group at \(x^5\). Use \(F(Q)^{315}\)
when \(F\) is nonzero and \(B(x)^{-315}\) at
its two zeros, giving \(j=9,4\) respectively.
Include \(P\) at \(j=0\). The counts are
\[
 \#\{Q:\epsilon_Q=\xi^j\}=
 \begin{cases}
 399& j=0,\\
 323& j\text{ a nonzero square modulo }13,\\
 336& j\text{ a nonsquare modulo }13 .
 \end{cases}
\]
For a complex primitive thirteenth root \(\zeta\),
write \(s=\sum_{j\ {\rm nonzero\ square}}\zeta^j\).
Among the sums of two nonzero squares, zero occurs
six times, each nonzero square twice and each
nonsquare three times. Thus \(s^2=3-s\).
With \(\sqrt{13}=1+2s\), the character taking
\(\xi\) to \(\zeta\) gives first coefficient
\(399+323s+336(-1-s)=63-13s\). The cover comes
from a Lang quotient as in the
\hyperref[par:iiib-abel-fermat]{intermediate cubic}.
Since \(K_C\sim2P\),
Lemma~\ref{lem-theta-abel-sum} gives
\[
 L_P(\chi^i,T)=1+
 \frac{139-13\left(\frac{i}{13}\right)\sqrt{13}}2\,T
 +4096T^2,\qquad 1\le i\le12 .
\]
The product of the twelve polynomials is
\[
 (1+139T+12473T^2+569344T^3+16777216T^4)^6 .
\]
Evaluation at one gives \(17359173^6\), as claimed.

Finally, successive doubling visits all twelve
nonzero multiples. Formula~\eqref{eq:iiib-cartier-arrows}
gives \(73\) on square indices and \(72\) on
nonsquare indices in the same binary notation.
Both satisfy \(X^2+X+1=0\), in agreement with the
reduction \((1+T+T^2)^6\) of the product. A cubic
extension cubes these scalars to one, making the
relative class number even.
\end{proof}

For the comparison in \cite[following A.41,
p.~42]{IIIBQuartic}, at \(\ell=7,11,13\)
the orders of two are \(3,10,12\). With the
scalar alone Proposition~\ref{prop:iiib-fixed-marking}
gives degrees \(\delta=1,1,4\). Adding the
involution gives \(1,1,2\). At thirteen it
therefore allows precisely the field \(\F_4\)
in which the two nonidentity scalars occur.
The curve of Example~\ref{ex:iiib-thirteen}
over \(\F_{64}\) has two-rank one. The following
example also starts with a curve of two-rank one
and varies the twist.

\begin{example}[The first torsion field for thirteen twists]\leavevmode\clubpenalty=10000\relax\label{ex-theta-ordinary-prym-twists}\ignorespaces
The rank-one curve of Example~\ref{ex-theta-seven} has, over $k=\F_{256}$, a pointed cyclic étale cover of degree thirteen whose twelve-dimensional Prym is ordinary. Among its thirteen twists, one has its first nonzero rational two-torsion over the extension of degree seven and each other twist over that of degree ninety-one. In each case all the geometric two-torsion is rational over that first extension. \end{example} \sourcecredit{For composition and reduction see \citet[Theorem~10.3.14, Lemma~10.3.17 and Theorem~10.4.1, pp.~215--220]{ThetaGalbraith}.} \paragraph{Proof outline.} The first torsion field is determined by the order of Frobenius on the primitive two-torsion. Cantor--Koblitz composition in Mumford coordinates, in Galbraith's formulation, gives the rational quotient fibres. Their parities yield character coefficients of exact order \(7\); the fixed-space divisibility theorem then determines the entire two-torsion module, and a nontrivial deck scalar changes the first degree to \(91\).

\begin{proof}
\leavevmode\phantomsection
\label{ex-theta-ordinary-prym-twists:proof}
Use the model $Y^2+X^2Y=uX^5+X^3+uX$, obtained from $y^2+y=ut^3+t+u/t$ by $X=1/t,\ Y=X^2y$, and let $W$ denote its point at infinity. Write $k=\F_2[z]/(z^8+z^4+z^3+z+1)$, encoding coefficients as binary integers, with $u=188$. The two quadratic Frobenius factors in Example~\ref{ex-theta-size-obstructions} give $\#J(k)=65520=13\cdot5040$: the traces of the fourth powers on the two planes are $17$ and $-16$, respectively. The cyclic thirteen-component of $J(k)$ is generated by the Mumford divisor $\Delta=(X^2+80X+237,106X+207)$. Put $5040Q=a(Q)\Delta$. For the points $R\in C(k)$ the numbers in the thirteen fibers of $a([R-W])$, in order starting from zero, are
\[
 (44,19,18,18,16,19,16,16,19,16,18,18,19).
\]
The table can be calculated by Cantor--Koblitz composition and reduction in Mumford coordinates \cite[Theorem~10.3.14, Lemma~10.3.17 and Theorem~10.4.1, pp.~215--220]{ThetaGalbraith}. Set $H=X^2$ and $F=uX^5+X^3+uX$. Include $W$ with class zero, and retain every pair $0\le x,y<256$ satisfying the displayed curve equation; its Mumford pair is $(X-x,y)$. For two pairs $(U_i,V_i)$ compute a monic gcd and B\'ezout coefficients
\[
 h=s_1U_1+s_2U_2+s_3(V_1+V_2+H)
   =\gcd(U_1,U_2,V_1+V_2+H).
\]
Their composition has
\[
 U=U_1U_2/h^2,\qquad
 V=\frac{s_1U_1V_2+s_2U_2V_1+s_3(V_1V_2+F)}h\pmod U.
\]
The gcd cancels conjugate support, including multiplicity; the B\'ezout identity gives the indicated polynomial and ensures $U\mid V^2+HV+F$. If $\deg U>2$, replace $U$ by the monic polynomial $(V^2+HV+F)/U$ and $V$ by $V+H$ modulo the new $U$. This operation uses the divisor of $Y+V$, preserves the class, and decreases the degree. Repeating gives its unique reduced pair. Repeated doubling and addition compute $5040[R-W]$. There are $256$ retained points including $W$; the thirteen multiples of $\Delta$ are distinct and $13\Delta=0$. Counting the resulting reduced pairs among these multiples gives the displayed fibers.

Take the Lang cover of Lemma~\ref{lem-theta-abel-sum} for $a$ based at $W$. For a nontrivial character of the deck group its numerator reduces to $1+S(\zeta^i)T$, where $S(Z)=Z+Z^5+Z^8+Z^{12}$ and $1\le i\le12$. Indeed the four odd entries in the list give the linear coefficient, and the degree-two coefficient is $256$ times a root of unity by the degree-two calculation in the proof of that lemma. Higher coefficients vanish. Since $2$ has order $12$ modulo $13$, the polynomial $\Phi_{13}$ is irreducible over $\F_2$. Neither $S$ nor $1+S$ is divisible by it. Multiplication by $8$ permutes the four exponents, so every $S(\zeta^i)$ is a nonidentity element of $\F_8^\times$ and has exact order seven.

The Prym numerator is the product over these twelve characters, by factorization of the zeta function. On passing to an extension of degree $m$ its reciprocal roots are raised to the $m$th power. Evaluation at $T=1$ gives an even Prym order precisely for $7\mid m$. In particular there is a nonzero rational two-torsion point after degree seven. Its fixed space has dimension divisible by $12$ by Proposition~\ref{prop-theta-constant-twists}, and the Prym dimension is twelve. Thus all geometric two-torsion is rational there, the Prym is ordinary, and its two-torsion is a one-dimensional module over $\F_2[\zeta_{13}]$. Frobenius is a scalar of exact order seven on that module. A nonzero twist multiplies it by a scalar of order thirteen. Their product has exact order ninety-one, as asserted.
\end{proof}

\section{Maps from an unramified cover to a supersingular curve}
\label{sec:iiib-ss-targets}

In the question of cote~149, scans~35--36
\cite{GrothCote149}, the difference of two points is tested again
on covers. There are two ways a map out of a cover can help.
Its target may have no geometric \(p\)-torsion in its Jacobian.
Several maps may together distinguish any two lifts. In the
first direction we can decide from the Frobenius polynomial
of a given cover whether it admits a map to a supersingular
target. In the second we must study the fibres of the maps.
We follow the distinction made by GPT-6 Astra
in \cite[A.49--A.50 and A.57]{IIIBQuartic}.

\subsection{Images of the two fibres}

Let \(C\) be a smooth proper geometrically connected curve of
genus at least two over a finite field \(k\) of characteristic
\(p\). Suppose the sections of \(P,Q\in C(k)\) agree up to
geometric conjugacy in the geometrically prime-to-\(p\) quotient.
We give the direct consequences of this hypothesis first. Theorem
\ref{thm-charp-finite} already proves \(P=Q\), but using it here
would obscure the role of the target.

Take a connected finite \'etale cover \(\pi:D\to C\) whose
geometric Galois closure has order prime to \(p\) and a point
\(P'\in D(k)\) over \(P\). The point makes the connected curve
\(D\) geometrically connected. Let \(u:D\to H\) be a \(k\)-map
to a smooth proper geometrically connected curve of positive
genus. Suppose that \(J_H(k)[p]=0\).

\begin{proposition}[Images of lifts]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-lift-images}\ignorespaces
Before choosing any \(u\), there is a lift \(Q'\in D(k)\)
of \(Q\) such that \(P',Q'\) again have geometrically
conjugate sections. For every \(u\) as above we have
\(u(Q')=u(P')\) for this same pair.
The effective divisors \(u_*\pi^*P\) and \(u_*\pi^*Q\) on \(H\)
are linearly equivalent. They are equal if any one of the
following conditions holds.
\begin{enumerate}
\item The cover is a torsor under a constant finite group.
\item The geometric \(p\)-rank of \(H\) is zero.
\item The geometric gonality of \(H\) exceeds \(\deg\pi\).
\end{enumerate}
\end{proposition}
\sourcecredit{GPT-6 Astra \cite[A.49, pp.~55--56]{IIIBQuartic}.
For the lifting assertion alone see also
\cite[A.3, pp.~6--7, (i) implies (iii)]{IIIB149Push}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-lift-images:proof}\ignorespaces
A path conjugating the sections identifies the two geometric
fibres \(G_k\)-equivariantly. It carries \(P'\) to a rational
lift \(Q'\), and the lifted path conjugates the lifted sections.
Indeed the geometric subgroup upstairs has its full
prime-to-\(p\) topology. Its core downstairs has index prime
to \(p\) by the Galois closure hypothesis. Intersecting with
that core and taking the finitely many conjugates of an open
normal subgroup of prime-to-\(p\) index upstairs still gives
prime-to-\(p\) index downstairs. This is the lifting argument
of Proposition~\ref{prop-charp-covering} for a possibly
non-Galois cover.

Thus \([Q'-P']\) has \(p\)-power order. Its image in \(J_H(k)\)
vanishes. Two distinct points of \(H\) cannot be linearly
equivalent, since a function giving the equivalence would have
degree one. This proves the assertion about the chosen lift.
Applying \(u_*\pi^*\) to \([Q-P]\), also of \(p\)-power order,
proves the equivalence of the two divisors. For constant \(u\)
both assertions hold directly.

In the torsor case all the translates of the pair of lifts are
rational, so summing the point equalities proves the divisor
equality. In the second case pass to a common finite extension
where every point in both fibres is rational. The path pairs
these points and the Jacobian still has no \(p\)-torsion. The
resulting equality of divisors descends. Finally, two distinct
equivalent effective divisors of degree \(\deg\pi\) would give,
after cancellation, a function of degree at most \(\deg\pi\).
\end{proof}

The map \(C\to\operatorname{Sym}^{\deg\pi}H\) used here sends
a point to the images of its lifts, counted with multiplicity.
Indeed one can order the lifts \'etale locally and the symmetric
product removes the ordering. For nonconstant \(u\) this map
is nonconstant, since the support of a fixed divisor cannot
contain \(u(D)\). Its equal-fibre locus in \(C\times C\) is
therefore proper. It need not follow from nonconstancy that this
locus is the diagonal.

The field of definition matters even for elliptic targets
\cite[A.61, p.~64]{IIIBQuartic}. In characteristic two an
ordinary elliptic curve has a unique nonzero geometric point
of order two. It is rational. In characteristic three arithmetic
Frobenius acts on the geometric three-torsion of an ordinary
elliptic curve by \(1\) or \(-1\). If the rational three-torsion
vanishes, the action is \(-1\) and vanishing persists precisely
in odd degree. One rational lift alone gives no such control on
the fields of the other lifts.

For a family of maps one can instead work with the same lifted
path throughout \cite[A.50, p.~57]{IIIBQuartic}. Suppose the
targets have injective point-section maps over all finite
extensions of a common field of definition. Positive-genus
curves of \(p\)-rank zero also suffice by the Abel map. If the
maps jointly separate geometric points, a pair with conjugate
sections on \(D\) must coincide. It suffices to take finitely many
maps, since the complement of the diagonal is quasi-compact and
is covered by the opens on which individual maps separate the
two points. The maps and a chosen lift descend to some finite
field. Applying the lifting argument over a common extension
then gives injectivity on \(C\). In this way an implication about
a family of targets can be used without knowing injectivity on
the source in advance.

\subsection{What the Frobenius polynomial decides}

\begin{question}
\leavevmode\clubpenalty=10000\relax\label{q:iiib-ss-cover}\ignorespaces
For every smooth proper connected \(C/\overline{\F}_p\) of genus
at least two, is there a connected finite \'etale cover \(D\to C\)
with geometric Galois closure of order prime to \(p\), admitting
a nonconstant map from \(D\) to a supersingular curve of positive
genus?
\end{question}
\sourcecredit{The correspondence question of GPT-6 Astra
\cite[A.57]{IIIBQuartic}, \cite[B.67, p.~105]{IIIBAOne} and
\cite[B.67, p.~317]{IIIBAOneCont}.}

Here and below supersingularity of a curve means that all
Newton slopes of its Jacobian are \(1/2\). The identity cover
is allowed. This existence question remains open here. The
point-separation theorem permits the identity map if all that
one asks of a target is point-section injectivity. It does
not supply a supersingular target.

\begin{proposition}[One fixed covering curve]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-spectral}\ignorespaces
Let \(D\) be smooth, proper and geometrically connected of genus
\(h>0\) over \(\F_q\), and let \(H_D(X)\) be the characteristic
polynomial of the \(q\)-power Frobenius endomorphism of \(J_D\).
The following conditions are equivalent.
\begin{enumerate}
\item Over \(\overline{\F}_q\), \(D\) admits a nonconstant map
to a smooth proper connected supersingular curve of positive genus.
\item Over \(\overline{\F}_q\), \(J_D\) has a nonzero
supersingular isogeny factor.
\item For at least one integer \(1\le n\le8h^2\),
\[
             \deg\gcd\bigl(H_D(X),X^{2n}-q^n\bigr)>0
             \qquad\text{in }\mathbb Q[X].
\]
\end{enumerate}
When these conditions hold one can take the target to be
elliptic.
\end{proposition}
\sourcecredit{GPT-6 Astra \cite[after A.49, pp.~56--57 and
the accompanying note on supersingular targets]{IIIBQuartic}.
For the isogeny argument see Tate
\cite[Theorems~1(b) and~2(d), pp.~139--141]{fer-Tate1966} and
Oort \cite[\S\S21.20--21.21]{IIIBOortFinite}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-spectral:proof}\ignorespaces
For a nonconstant map to \(H\), norm after pullback multiplies
\(J_H\) by the degree of the map, also for an inseparable map.
This gives the factor in (2). Conversely a supersingular
abelian variety is geometrically isogenous to a power of a
supersingular elliptic curve \(E\). Project to one copy and
clear denominators to get a nonzero homomorphism \(J_D\to E\).
Its composite with an Abel map \(D\to J_D\) based at a geometric
point is nonconstant by the universal property
\cite[Proposition~6.1, p.~19]{MilneJacobian}.

To see the finite test, first descend a factor as in (2) and
its isogeny decomposition to a finite extension. Its Frobenius
roots are powers of roots of \(H_D\). For any such root
\(\alpha\) of \(H_D\), all the conjugates of \(\alpha^2/q\)
are units at the places over \(p\) by the slope condition on
those powers. They are units at all other finite places since
\(\alpha\) and \(q/\alpha\) are algebraic integers. At infinity
they have absolute value one by Weil's theorem
\cite[Theorem~4.2.2 and Lemma~4.2.3]{IIIBPries}.
Thus \(\alpha^2/q\) is a root of unity. Indeed the monic integral
polynomials formed with the conjugates of its successive powers
have bounded degree and coefficients, hence only finitely many
roots between them. For its order \(n\),
\[
 \varphi(n)\le [\mathbb Q(\alpha):\mathbb Q]\le 2h,\qquad
 \frac{\varphi(n)^2}{n}
   =\prod_{\ell^a\parallel n}\ell^{a-2}(\ell-1)^2\ge\tfrac12.
\]
Only the factor at two can be less than one. This proves (3).

Conversely, over \(\F_{q^{2n}}\) a common root gives a
Frobenius eigenvalue \(q^n\). The simple isogeny factor
containing it has characteristic polynomial a power of
\(X-q^n\), by the factorization over that field
\cite[Theorem~2(e)]{fer-Tate1966}. By Theorem~2(d) there it is
supersingular. This proves (2).
\end{proof}

If \(P_D(T)\) is the numerator of the zeta function, then
\(H_D(X)=X^{2h}P_D(1/X)\). For a constant abelian torsor the
product of the character factors includes the trivial character,
which contributes \(P_C\). Dropping this factor tests just
the relative part. For a constant nonabelian torsor each
irreducible occurs in the regular representation with multiplicity
its dimension. For a non-Galois cover one uses the permutation
representation on its fibre. Indeed at each closed point the
cycle lengths of Frobenius in that representation give the
residue degrees upstairs, so that taking the determinant gives
the Euler factor for the cover. Compare
Lemma~\ref{lem-theta-abel-sum}.

Thus the distinction between the whole Jacobian and its
relative part persists even for this existence question. In
Example~\ref{ex:iiib-thirteen} neither part contributes a
supersingular factor. The relative part has \(2\)-rank zero.
In particular nonordinarity, as obtained for a solvable
prime-to-\(p\) cover in Raynaud's theorem
\cite[Theorem~2, p.~76 and proof on pp.~85--86]{ThetaRaynaud},
cannot by itself decide the test. The equivalence of (1) and
(2) uses the freedom to choose an elliptic target. A prescribed
curve of larger genus and a family of maps separating all pairs
are further requirements.

\subsection{Two maps from a cyclic triple cover}
\label{sec:iiib-two-reflections}

For a hyperelliptic curve in characteristic two, the involution
provides a particularly simple separating family on a cover.
There is some reason to distinguish this construction from the
search for a supersingular target. Even for a curve of \(2\)-rank
zero both maps can lead to an ordinary curve.

\begin{proposition}[The reflection quotient]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-reflection}\ignorespaces
Let \(C\) be a smooth proper hyperelliptic curve of genus
\(g\ge2\) over an algebraically closed field \(k\) of characteristic
two. For every connected cyclic \'etale triple cover
\(\pi:D\to C\) there is a smooth proper curve \(H\) of genus
\(g-1\) and a pair of maps \(D\to H\) jointly separating geometric
points. Their pullbacks give an isogeny
\[
             J_H\times J_H\longrightarrow\operatorname{Prym}(D/C).
\]
If \(g=2\) or \(3\) and \(C\) has \(2\)-rank zero, then \(H\) and
the Prym are ordinary and \(D\) has \(2\)-rank \(2(g-1)\).
\end{proposition}
\sourcecredit{GPT-6 Astra \cite[A.62, pp.~64--65]{IIIBQuartic}
for the two maps and \cite[B.40, pp.~75--77]{IIIBAOne},
\cite[B.40, pp.~139--140]{IIIBAOneCont} for the Prym and the
small genera. See also Corollary~\ref{cor-theta-three} for the
stronger hypothesis range in genus two.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-reflection:proof}\ignorespaces
Write \(\sigma\) for a generator of the deck group and \(\iota\)
for the hyperelliptic involution. Since \(R+\iota R\) is a fibre
of the double cover for every \(R\), \(\iota\) acts by inversion
on \(J_C\). In particular it interchanges the two nontrivial
eigensheaves of the cyclic cover. Indeed such covers are given
by a line bundle of exact order three with a trivialization of
its cube, unique up to rescaling by a cube. They exist since
\(J_C[3]\) has rank \(2g\) over \(\F_3\). Thus \(\iota\) lifts
to \(\tau\) with \(\tau\sigma\tau^{-1}=\sigma^{-1}\). Choose
the lift fixing a point above a ramification point of
\(C\to\mathbb P^1\). Its square is a deck transformation fixing
this point, hence trivial.

On the three points above each ramification point, \(\tau\)
acts by \(a\mapsto b-a\) in a deck coordinate. It fixes one of
them. These are all the fixed points. At each, \(\pi\) identifies
the completed local rings together with their involutions. The
different of \(D\to H=D/\langle\tau\rangle\) therefore has the
same degree as that of \(C\to\mathbb P^1\), including the wild
contribution. The two genus formulas give
\[
  6g-6=2g_D-2=2(2g_H-2)+(2g+2),\qquad g_H=g-1.
\]
Let \(v:D\to H\) be the quotient map. If \(v\) and \(v\sigma\)
both identified two distinct points \(R,S\), then
\(S=\tau R=\sigma^{-1}\tau\sigma R\). The product of these
distinct reflections is a nonidentity deck transformation and
would fix \(R\).

Both pullback images in \(J_D\) have dimension \(g-1\) since
norm after pullback multiplies by two. Each image is fixed by
its reflection, hence its norm under \(\pi\) is fixed by
\([-1]\) on \(J_C\). A homomorphism of abelian varieties with
finite image is zero. Both images thus lie in the connected
kernel of the norm, the Prym. On their intersection \(\sigma\)
acts trivially, so there
\[
       [3]=1+\sigma^*+(\sigma^*)^2=\pi^*\operatorname{Nm}_\pi=0.
\]
Their sum has dimension \(2g-2=g_D-g\), proving the isogeny.

Now suppose \(C\) has \(2\)-rank zero. An Artin--Schreier
equation in reduced form has just one pole, of order \(2g+1\)
by the genus and rank formulas of Pries and Zhu
\cite[Lemma~2.6, p.~712]{ThetaPZ}. Put it at infinity and write
\(y^2+y=f(x)\), with \(f\) polynomial. Write \(P\) for the point
above infinity and \(P^{(1)}\) for its image on the Frobenius
twist \(X=C^{(1)}\). The differential \(dx\) has no zeros or poles
on the affine part and has divisor \((2g-2)P\). As a section of
the line bundle \(B\) of locally exact differentials it gives
\[
                    B\simeq\mathcal O_X((g-1)P^{(1)}).
\]
Indeed, in a completed local parameter \(t\), the differential
has the form \(a(t)^2\,dt\) and \(dt\) generates \(B\) over the
ring on the twist. Its order as a section of \(B\) is half its
order as a differential.

Use the corresponding equation on \(X\) and suppress the twist
on \(P\). If a nonzero class \(L\) of order three has
\(H^0(X,B\otimes L)\ne0\), remove copies of \(P\) and conjugate
pairs from an effective divisor in the system. Each pair is
equivalent to \(2P\), so
\[
   L=\mathcal O_X(E-dP),\qquad 1\le d=\deg E\le g-1,
   \qquad 3E-3dP=\operatorname{div}(w).
\]
Here \(E\) contains neither \(P\) nor a conjugate pair. The
affine coordinate ring has basis \(1,y\) over \(k[x]\), with
\(x,y\) of pole orders \(2,2g+1\). The two terms in a function
\(a(x)+b(x)y\) have pole orders of opposite parity when nonzero.
For \(g=2,3\) we have \(3d\le 2g\), forcing \(w\in k[x]\).
Every finite root then contributes a conjugate pair because
the affine double cover is \'etale. This is impossible.

For relative Frobenius \(F:C\to X\), Raynaud's sequence
\cite[\S1, p.~74]{ThetaRaynaud} gives
\[
 0\longrightarrow L\longrightarrow F_*F^*L
       \longrightarrow B\otimes L\longrightarrow 0.
\]
The vanishing just proved gives an injection on \(H^1\) from
the first term to the second. Both dimensions are \(g-1\) by
Riemann--Roch, since \(F^*L\) also has order three. Apply this
to both nontrivial eigensheaves on the twist. After transport of
scalars Frobenius interchanges the corresponding two summands
of \(H^1(D,\mathcal O_D)\) bijectively. They contribute \(2(g-1)\)
to its stable rank, and the invariant summand contributes zero.
Since \(J_D\) is isogenous to \(J_C\) times the Prym, the latter
is ordinary, as is \(J_H\) by the isogeny above.
\end{proof}

Over \(\overline{\F}_2\) the construction descends to a finite
field after enlargement. For \(g\ge3\), injectivity of the
point-section maps for all curves of genus \(g-1\) over their
finite fields of definition would thus give injectivity for
hyperelliptic curves of genus \(g\), by the argument following
Proposition~\ref{prop:iiib-lift-images}. There is no assumption
here that \(H\) is hyperelliptic. For \(g=2\) the elliptic
target may be ordinary, with rational two-torsion. And for
\(g=3\) and \(2\)-rank zero, the ordinary relative factor
contributes no supersingular factor to \(J_D\). Any such factor
must already occur in \(J_C\). The bound on \(3d\) used in this
argument ceases to hold in genus four.

\begin{example}[A genus-three curve over the binary field]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-cubic-reflection}\ignorespaces
Take \(C:y^2+y=x^7\) with point \(P\) at infinity. The first
three point counts are \(3,5,3\). Raising to the seventh power
permutes the first two fields. In \(\F_8\) every nonzero
seventh power is \(1\), of trace one. Newton's identities and
reciprocity give \(H_C(U)=U^6-2U^3+8\). The two calculations
of GPT-6 Astra accompanying \cite[B.40]{IIIBAOne} illustrate
the difference between rational characters and geometric
torsion. With \(N_m=\operatorname{Res}_U(H_C(U),1-U^m)\) we have
\[
\begin{array}{c|r|c}
 m& N_m=\#J_C(\F_{2^m})&v_3(N_m)\\ \hline
 8&16785153&2\\
 24&4729071854731038776577&6
\end{array}
\]
Use the determinant formula \cite[Theorem~19.1(b)]{ThetaMilne}.

In degree eight the seventh power again permutes the field.
The \(257\) points, including \(P\), give classes
\((N_8/9)[R-P]\) in a plane over \(\F_3\). For each of its four
quotients of dimension one the numbers in the three fibres,
starting with zero, are \((113,72,72)\). Thus each nontrivial
cubic character of \(J_C(\F_{256})\) has first sum \(113-72=41\)
on the Abel image based at \(P\). In degree twenty-four all
\(3^6=729\) geometric three-torsion points occur. Each of the
\(728\) nonzero points has reduced divisor of degree three,
as predicted by the proof above.

Here are details to reproduce both counts. Use binary coefficient
integers, with bit \(i\) the coefficient of \(z^i\), and moduli
\(285\) and \(28492663\), respectively. Use the composition and
reduction in Example~\ref{ex-theta-ordinary-prym-twists}
\cite[Theorem~10.3.14, Lemma~10.3.17 and Theorem~10.4.1]{ThetaGalbraith}
with \(H=1,\ F=X^7\), reducing while \(\deg U>3\). In degree
eight take every pair \((x,y)\) satisfying the equation and the
zero class for \(P\). Multiply by \(N_8/9\) by doubling and
addition. Every result is killed by three. Take a nonzero result
and one outside its span. Their nine linear combinations are
distinct and contain all the results. Count the values of
\(i,j,i+j,i-j\) in the two coordinates.

In degree twenty-four use either ordinate above each of
\[
 4299619,\quad 7611644,\quad 9457623,\quad
 5500509,\quad 9437369,\quad 2972642.
\]
Changing the ordinate negates the class. Multiply the six classes
by \(N_{24}/729\). They are killed by three. Starting with zero,
adjoin to the current set its translates by each successive
class and its negative. The sizes are \(3,9,27,81,243,729\).
Counting degrees of the monic \(U\)'s gives one of degree zero
and all the others of degree three. This verifies avoidance on
this curve independently of the pole-order argument.
\end{example}

\subsection{Three fibres and the choice of a function}
\label{sec:iiib-uniform}

One way to answer Question~\ref{q:iiib-ss-cover} for a curve
\(C\) is to write a function on \(C\) for which a prescribed
cover of the line becomes unramified on pullback. The distinction
between a condition on the branch values and a condition at
\emph{every point} above each value matters. We work over
\(\overline{\F}_p\) and use smooth proper models throughout.

\begin{proposition}[Three divisible fibres]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-uniform}\ignorespaces
Suppose \(f:C\to\mathbb P^1\) is finite separable. Suppose an
odd integer \(r\ge3\) divides \(q+1\) for some \(q=p^a\),
\(a\ge1\), and divides every ramification index in each of
three distinct fibres of \(f\). Then \(C\) has a connected cyclic
\'etale cover of degree dividing \(r\) which maps nonconstantly
to a supersingular curve of genus \((r-1)/2\).
\end{proposition}
\sourcecredit{GPT-6 Astra \cite[B.37, p.~71 and B.42,
pp.~77--78]{IIIBAOne} and \cite[B.37, p.~134 and B.42,
p.~141]{IIIBAOneCont}. For the local condition see
Poonen \cite[Lemma~2.1, p.~3]{IIIBPoonenLow} and Mich`ele Raynaud
\cite[XIII, Appendix~I, Proposition~5.2, p.~315]{SGA1}.}
\begin{proof}
Place the three values at \(0,1,\infty\). Use
\[
                        H_r:\quad y^r=x(x-1).
\]
The three orders \(1,1,-2\) are prime to \(r\). Thus the cyclic
cover is connected, totally ramified there and \'etale elsewhere.
The genus follows from \(2g(H_r)-2=-2r+3(r-1)\).
A component of the normalized pullback is given generically by
adjoining an \(r\)-th root of \(f(f-1)\). It is cyclic of degree
dividing \(r\), possibly one, and dominates \(H_r\). At every
point of \(C\) the order of this function is divisible by \(r\).
Removing a power of a local parameter leaves a unit, which
has an \(r\)-th root in the strict henselization since \(p\nmid r\).
This gives \'etaleness even when \(f\) has wild ramification.

The curve \(U^r+V^r=1\) maps to \(H_r\) by
\((x,y)=(U^r,-UV)\). Raising coordinates to the power
\((q+1)/r\) gives a map to this Fermat curve from the Hermitian
curve \(U^{q+1}+V^{q+1}=1\). The latter has genus \(q(q-1)/2\).
Over \(\F_{q^2}\) the norm has one preimage of zero and \(q+1\)
of each nonzero value. There are
\[
           2(q+1)+(q-2)(q+1)^2=q^3-q
\]
affine points and \(q+1\) points at infinity. Equality in the
upper Weil bound forces every Frobenius root over \(\F_{q^2}\)
to equal \(-q\) \cite[Theorem~4.2.2]{IIIBPries}. All slopes
are \(1/2\). Pullback and norm exhibit \(J_{H_r}\) as an
isogeny factor, proving supersingularity.
\end{proof}

In characteristic two with \(r=3\) the target is \(x^2+x=y^3\).
Every \(y\in\F_4\) gives two values of \(x\), hence the elliptic
curve has nine points including infinity. More generally, a
cyclic cover of the line of odd prime degree \(\ell\) and genus
at least two in this characteristic has at least three branch
values, each totally ramified. An even order of \(2\bmod\ell\)
gives the requisite power congruent to \(-1\). This applies to
\(3,5,11,13,17,19\). For \(7\) the order is three and this
argument gives no conclusion.

For comparison, Kedlaya, Litt and Witaszek
\cite[Theorems~1.5 and~9.3(b)]{IIIBKLW} give a tame map to
the line branched only over \(0,1,\infty\). Their last step
sends the branch values of a tame map defined over a finite
field, after enlargement to \(\F_Q\), into this set by
\(x\mapsto x^{Q-1}\). At points above \(1\) this power map is
unramified. In fact there is an obstruction to making the
required three fibres by \emph{any} separable postcomposition
starting with many familiar functions.

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-fixed-fibre}\ignorespaces
Let \(f:C\to\mathbb P^1\) be finite separable and suppose that
in every fibre the greatest common divisor of the ramification
indices is one. Let \(\pi:C'\to C\) be finite \'etale and
surjective and \(h:\mathbb P^1\to\mathbb P^1\) finite separable.
If \(m_i\ge1\) divides all indices of \(hf\pi\) over \(u_i\)
for distinct \(u_i\), then
\[
                        \sum_i(1-1/m_i)<2 .
\]
\end{lemma}
\sourcecredit{GPT-6 Astra \cite[B.41, p.~77]{IIIBAOne} and
\cite[B.41, p.~140]{IIIBAOneCont}.}
\begin{proof}
Above a fixed \(t\in h^{-1}(u_i)\), the indices of the composite
are the indices of \(f\) above \(t\) multiplied by \(e_t(h)\),
with repetitions. Thus \(m_i\mid e_t(h)\) for every such \(t\).
Writing \(d=\deg h\), there are at most \(d/m_i\) points over
\(u_i\). Their contribution to the different is at least
\(\sum_{t\mid u_i}(e_t(h)-1)\ge d(1-1/m_i)\). Summing gives
at most \(2d-2\) by Riemann--Hurwitz, proving the bound.
\end{proof}

For instance, a function of degree at least three with one
ramification point of index two in each branch fibre has an
unramified point in every fibre. Starting with that function,
neither three fibres divisible by three nor four even fibres
can be obtained in this way. The argument leaves other functions
on \(C'\) available.

\subsection{When the covering curve itself is supersingular}
\label{sec:iiib-hermitian}

In the preceding construction a supersingular factor suffices.
For a family of Artin--Schreier curves we can prescribe the
degree of a cyclic cover and control its entire Jacobian.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-kummer-fermat}\ignorespaces
Let \(p=2\) or \(3\), let \(n>1\) be odd and prime to \(p\),
and suppose \((p-1)(n-1)\ge4\). Put \(N=(p-1)n\). The map
\[
 \begin{split}
       D:\quad u^n=z^N-1&\ \longrightarrow\
       C:\quad y^p-y=x^n,\\
       (u,z)&\ \longmapsto\ (uz,z^n)
 \end{split}
\]
is connected cyclic \'etale of degree \(n\). If \(N\mid q+1\)
for a power \(q=p^a\) with \(a\ge1\), then \(D\) is
supersingular. In particular every conductor factor has
\(p\)-rank zero.
\end{proposition}
\sourcecredit{The connected cover and the argument for zero
\(p\)-rank are due to GPT-6 Astra
\cite[A.58, pp.~61--62]{IIIBQuartic}. The point count used
in \cite[B.42]{IIIBAOne,IIIBAOneCont} gives the slope assertion.
Compare Borges and Gon\c calves \cite[Theorem~2.7]{IIIBBGFermat}
for Fermat type curves after a change of constants. Only the
sufficient direction is used and proved here.}
\begin{proof}
At any pole of \(x\), \(p\,v(y)=n\,v(x)\). Hence the
ramification index is divisible by \(p\). The equation has
degree \(p\) in \(y\), so the extension has degree \(p\), with
one point at infinity. The pole orders of \(x,y\) are \(p,n\).
The genus and rank formulas \cite[Lemma~2.6]{ThetaPZ} give
genus \((p-1)(n-1)/2\) and \(p\)-rank zero on \(C\).

At \(P=(0,0)\), \(x\) is a uniformizer, and
\(\operatorname{div}(y)=n(P-\infty)\). The class of
\(P-\infty\) has exact order \(n\). Indeed, functions regular
away from infinity are sums of monomials \(x^i y^j\) with
\(i\ge0,\ 0\le j<p\). Their pole orders \(pi+nj\) are distinct
by reduction modulo \(p\). A positive pole order less than \(n\)
must therefore be divisible by \(p\) and cannot divide \(n\).

Adjoin \(z^n=y\). If the cyclic group had order \(d<n\), then
\(d\mid n\) and \(z^d\) would be a function downstairs with
divisor \(d(P-\infty)\). This proves connectedness in degree
\(n\), and the local unit argument of
Proposition~\ref{prop:iiib-uniform} proves \'etaleness.
Substituting \(u=x/z\) gives the displayed model, with action
\((u,z)\mapsto(\zeta^{-1}u,\zeta z)\) for \(\zeta\in\mu_n\).

Now assume \(N\mid q+1\). Raising coordinates to the power
\((q+1)/N\) maps the Hermitian curve to the degree-\(N\)
Fermat curve, written after scaling as \(w^N=z^N-1\).
The latter maps to \(D\) by \(u=w^{p-1}\). The norm argument
and point count above prove the assertion. Examples include
\(n=2^a+1\) for \(p=2,\ a\ge2\) and \(n=(3^{2s}+1)/2\) for
\(p=3,\ s\ge1\).
\end{proof}

One can also see exactly where the weaker conclusion on
\(p\)-rank comes from in \cite[A.58]{IIIBQuartic}. Choose
\(\beta\in\F_{q^2}\setminus\F_q\) and
\(\gamma^{q+1}=-1\) in \(\F_{q^2}\). The sum of the
\((q+1)\)-st powers of \(W+\beta Z\) and
\(\gamma(W+\beta^q Z)\) equals
\((\beta-\beta^q)(W^qZ-WZ^q)\). Thus over the algebraic
closure the Hermitian equation becomes \(w^q-w=t^{q+1}\).
The additive group \(\F_q\) acts by translation with quotient
the \(t\)-line, freely off infinity. Since \(q\) and \(q+1\)
are coprime the valuation argument gives a single point with
index \(q\) there. The Deuring--Shafarevich formula
\cite[Corollary~1.8, pp.~35--36]{IIIBCrew} gives
\(f_p-1=-q+(q-1)=-1\) on this curve. Zero \(p\)-rank passes
to \(D\) by pullback and norm, the two map degrees being
\(((q+1)/N)^2\) and \(p-1\). This argument by itself does
not determine the Newton slopes.

For \(p=2\), exchanging \(x\) and \(y\) identifies the base
curve with \(H_n\) above. Its own supersingularity under the
divisibility hypothesis already gives an answer to
Question~\ref{q:iiib-ss-cover} by the identity cover. The
degree-\(n\) map exhibits the stronger property on a specified
nontrivial cover. Its construction still works when \(n\)
divides no \(2^a+1\).

\subsection{Which characters contribute to the rank?}
\label{sec:iiib-cartier}

In the reflection argument one can use targets whose Jacobians
have no geometric \(p\)-torsion. For the application of
Proposition~\ref{prop-charp-primitive} with \(M=1\) it
suffices to have geometric \(p\)-rank zero on the faithful
characters of the cyclic cover. We compute both ranks and
compare them on the covers of
Proposition~\ref{prop:iiib-kummer-fermat}.

\begin{proposition}[Ranks by conductor]
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-orbit-rank}\ignorespaces
Let \(C\) be smooth, proper and connected of genus \(g\ge2\)
over an algebraically closed field \(k\) of characteristic
\(p>0\). Let \(L\) have exact order \(n>1\) prime to \(p\)
in \(\Pic^0(C)\), and let \(D\to C\) be its cyclic cover.
Put \(V_i=H^1(C,L^i)\), with \(i\) taken modulo \(n\).
For each orbit \(O\) of multiplication by \(p\) on the nonzero
indices let \(r_O\) be the stable rank of the return map
\(F^{|O|}\) on one \(V_i\), \(i\in O\), where \(F\) is
absolute Frobenius on cohomology. Write \(d_O=n/\gcd(i,n)\).
Then
\[
 f_p(D)-f_p(C)=\sum_O |O|r_O,\qquad
 f_p(P_n)=\sum_{d_O=n}|O|r_O .
\]
Here \(P_n\) is the image of \(ne_n\) as in
Proposition~\ref{prop-charp-primitive}, of dimension
\(\varphi(n)(g-1)\). These rank formulas also hold for even
\(n\) prime to \(p\).
\end{proposition}
\sourcecredit{See Pop and Sa\"idi
\cite[\S\S1.2--1.3, pp.~111--112]{ThetaPopSaidi}
for the full relative part and GPT-6 Astra
\cite[A.51, pp.~57--58]{IIIBQuartic} for the return maps on
the faithful characters.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-orbit-rank:proof}\ignorespaces
Choose a trivialization of \(L^n\). The algebra of the cover is
\(\bigoplus_i L^i\), so
\(H^1(D,\mathcal O_D)=\bigoplus_i V_i\) and taking \(p\)th
powers carries \(V_i\) into \(V_{pi}\). Rescaling the
trivialization gives an isomorphic cover since \(k\) contains
the required \(n\)th root. For \(i\ne0\) the bundle \(L^i\)
has no sections, so \(\dim V_i=g-1\).

The images of the iterates of \(F\) stabilize. On their
intersection \(F\) is bijective. Its stable image in an orbit
is graded by the indices, as one sees by using powers of
\(F^{|O|}\). The arrows identify successive stable spaces
semilinearly. This proves independence of \(i\) and gives
\(|O|r_O\) for the dimension. By Artin--Schreier theory the
\(p\)-rank is the dimension over \(\F_p\) of the fixed space
\cite[Remark~1.1.1, p.~2]{IIIBYangCover}.
Indeed all fixed vectors are in the stable image. On a
bijective block of dimension \(s\) their equations have the
form \(v^{[p]}=Av\), with coordinatewise powers and \(A\)
invertible. They have \(p^s\) solutions. The leading monomials
in a degree order are the relatively prime \(v_j^p\), so the
quotient has basis the monomials with each exponent below
\(p\), and the Jacobian matrix \(-A\) is invertible. This
gives the first formula, separating the index zero.

For every \(d\mid n\), the intermediate cover \(D_d\) of
degree \(d\) has exactly the indices of order dividing \(d\).
Indeed its algebra is generated by \(L^{n/d}\).
On Jacobians the composite of norm followed by pullback is the sum
of the deck transformations of \(D/D_d\). Dividing this sum
by \(n/d\) gives the projector onto their invariants. It is
the sum of the rational character projectors \(e_b\) of
exact orders \(b\mid d\). Thus up to isogeny \(J_{D_d}\) is
the product of the images of \(ne_b\) for \(b\mid d\).
To see this directly, pullback has finite kernel by the norm
identity, and addition on the indicated images has an inverse
up to multiplication by \(n\), given by the list of the
\(ne_b\). These operators are integral by the root-of-unity
sum in Proposition~\ref{prop-charp-primitive}.

Both dimension and \(p\)-rank add under such a decomposition.
Subtract successively the terms for proper divisors from the
formula for each \(D_d\), starting with \(D_1=C\). This leaves
exactly the sum for \(d_O=n\) at the last step. The same
subtraction on the dimensions leaves \(g-1\) for each of the
\(\varphi(n)\) faithful indices.
\end{proof}

In particular \(f_p(P_n)=0\) precisely when every return map
on the faithful indices is nilpotent. Indeed, the stable image
vanishes exactly when some iterate is zero.

\paragraph{Two uses of new ordinariness.}
Write \(X=C^{(1)}\), \(\pi:C\to X\) for relative Frobenius,
\(B=\pi_*\mathcal O_C/\mathcal O_X\) and \(t=L^{(1)}\).
For \(i\ne0\), tensor Raynaud's sequence
\cite[\S1, p.~74]{ThetaRaynaud} with \(t^i\). As
\(\pi^*t^i=L^{pi}\), the kernel of the linearized arrow
\(V_i^{(1)}\to V_{pi}\) is \(H^0(X,B\otimes t^i)\).
Thus the arrow is singular precisely on the theta support.
On a whole orbit the return map is invertible precisely when
every arrow is invertible.

There are two index sets to distinguish. For the quotient
\(J_D/\operatorname{im}J_C\) ordinariness requires avoidance
of \(\Theta\) by \emph{all} \(t^i\), \(1\le i<n\), as in
\cite[\S1.3]{ThetaPopSaidi}. For \(P_n\) the test uses only
the generators of \(\langle t\rangle\), the saturation of \(t\)
in the terminology of Sa\"idi and Tamagawa
\cite[Definition~1.2 and Proposition~1.3, p.~4]{IIIBSTVariation}.
The two tests coincide in prime degree.

This distinction specifies how to use Yang's preprint
\cite[Definitions~1.2 and 2.1, Proposition~2.2, pp.~2, 4--5]{IIIBYangCover}.
Its definition of the new part takes the whole quotient.
The saturation in the proposition tests \(P_n\). For the
whole quotient at composite order one takes the union of the
saturations of \(t^{n/d}\) for \(d\mid n,\ d>1\). This is
also the range of the eigenspace sum in the proof of
\cite[\S3.6.1, Theorem~3.5, pp.~20--21]{ThetaYang}.
Only the decomposition is at issue here. The ramification
criterion there has a genericity hypothesis.

For instance, on the curve of Example~\ref{ex-theta-seven},
choose a point \(z\) on \(\Theta\) of largest possible
\(7\)-power order. It exists by that example and
Theorem~\ref{thm-theta-field} with \(S=\{7\}\).
Take \(t\) with \(t^7=z\), possible by surjectivity of
multiplication by seven. Its order is seven times that of
\(z\), so every generator of \(\langle t\rangle\) misses
\(\Theta\). The primitive factor is ordinary. The arrow for
\(i=7\) is zero, so the whole quotient is nonordinary.
Yang's deduction in \cite[Theorem~2.4, p.~5]{IIIBYangCover}
still applies. A single nonzero prime-to-\(p\) torsion point
on theta suffices there, since for its own cover the first
arrow is already singular.

\paragraph{Vanishing in genus two.}
Now let \(g=p=2\). The nonzero indices give lines, so on each
orbit one zero arrow suffices for nilpotence. In the notation
of GPT-6 Astra \cite[A.C2.5, (C2.16), pp.~36--37]{IIIB149Push},
\[
 f_2(D)-f_2(C)=
   \sum_{\substack{O\\t^i\notin\Theta\ (i\in O)}}|O|.
\]
To obtain \(f_2(P_n)\) restrict this sum to \(d_O=n\).
In particular symmetry of \(\Theta\) accounts for the sign in
Corollary~\ref{cor-theta-signed-orbit}. At order seven the two
orbits of \(1\) and \(-1\) together exhaust the nonzero indices.
At order fifteen in Example~\ref{ex-theta-fifteen}, the signed
orbit of \(1\) again exhausts the units. But in
\eqref{eq-theta-rankone-small} one has \(a=z+1,\ b=1\), so
\(ba^{16}=z^2+1\ne1\). Theorem~\ref{thm-theta-rankone-small}
shows that the contributions of orders three and five are both
maximal. The rank of the cover is \(1+2+4=7\).

If every nonzero orbit meets theta, the two maps in
Proposition~\ref{prop:iiib-reflection} work in every odd
degree \(n>1\). Indeed inversion interchanges the eigensheaves
of indices \(i,-i\), giving the lift as before. Each affine
inversion on a fibre of odd size has one fixed point, so the
total different is still six. The quotient \(H\) now satisfies
\(2n=2(2g_H-2)+6\), hence \(g_H=(n-1)/2\).
The product of the two reflections generates the rotations
since \(\sigma^2\) generates the cyclic group. The same norm
argument kills the intersection of the pullback images by
\(n\), and \(2g_H=g_D-g_C\). Thus \(J_D\) is isogenous to
\(J_C\times J_H^2\) and \(f_2(H)=0\). The two maps jointly
separate points because a nontrivial deck transformation has
no fixed points. Over a finite field, after descending the maps
and a chosen lift to a finite extension, the argument
following Proposition~\ref{prop:iiib-lift-images} proves
injectivity over every finite extension of the original field
\cite[A.10]{IIIB149Push}. Theorem~\ref{thm-charp-fg} gives
the conclusion for forms and hyperbolic open subcurves over
finitely generated fields without this extra condition.

The existence question in \cite[A.C2.6, pp.~37--38]{IIIB149Push}
therefore has a negative answer if \(n>1\) is required on
every genus-two curve over \(\overline{\F}_2\).
Section~\ref{sec:iiib-one-fibre} exhibits a curve on which even
the primitive sum is positive for every such cover
\cite[A.57 and A.80--A.81]{IIIBQuartic}. Its own \(2\)-rank
is zero. It leaves the positive-rank case of that question
untouched. The density argument in
\cite[Proposition~2.3]{IIIBYangCover}, or the application of
\cite[Theorem~1.8]{ThetaPoonenMultiples} at the start of this
chapter, supplies neither the orders nor the proportion of
indices in orbits meeting theta. To infer \(f_2(D)/n\to0\)
in increasing degrees one would need the total size of the
orbits missing theta to be \(o(n)\).

\subsection{The surviving characters in degrees seven and thirty-five}
\label{sec:iiib-fermat-characters}

In higher genus a singular arrow need not kill the orbit.
Take the cover in Proposition~\ref{prop:iiib-kummer-fermat}
in characteristic two, so \(u^n+z^n=1\) and \(n\ge5\) is odd.
Montanucci and Speziali compute the rank of the first Cartier
map \cite[Theorem~3.1 and Proposition~3.2, pp.~4--5]{IIIBMSFermat}.
Borges and Gon\c calves compute its stable rank
\cite[Theorem~3.1, (3.3) and Corollary~3.3, p.~7]{IIIBBGFermat}.
To retain the individual characters we use the calculations
of GPT-6 Astra \cite[A.59--A.60, pp.~62--64]{IIIBQuartic}.

By plane adjunction the regular differentials have basis
\[
 \omega_{a,b}=u^{a-1}z^{b-n}\,du,\qquad
 a,b\ge1,\quad a+b<n .
\]
Indeed the denominator from the partial derivative is
\(z^{n-1}\), and the numerator ranges over monomials of
degree at most \(n-3\). The deck weight is \(b-a\).
Cartier is adjoint to Frobenius with
\(\langle\omega,Fv\rangle=\langle\mathcal C\omega,v\rangle^2\)
\cite[\S2.4, (2.2)]{IIIBAchterHowe}, so its stable ranks
are those for the opposite characters. See also
\cite[Lemma~4.2.6 and Remark~4.2.9]{IIIBPries}.

For the separating variable \(u\),
\(\mathcal C((A^2+uB^2)\,du)=B\,du\).
If \(b\) is odd the power \(z^{b-n}\) is a square.
If \(b\) is even write it as
\(z^{b-2n}(1+u^n)\). Thus Cartier kills exactly the basis
vectors with \(a,b\) both odd. Otherwise it replaces each
index \(c\) by \(c/2\) for even \(c\) and \((c+n)/2\) for
odd \(c\). These halves have sum below \(n\) precisely in the
surviving cases. Distinct nonzero images are distinct basis
vectors. Counting the killed pairs gives \(s(s+1)/2\) for
\(n=2s+1\), hence the first rank is \(3s(s-1)/2\).

Let \(h=\operatorname{ord}_n(2)\), \(q=2^h\),
\(\alpha=(q-1)/n\). Halving modulo \(n\) is inverse to
doubling. The stable pairs therefore satisfy
\[
       [2^j a]_n+[2^j b]_n<n
         \quad(0\le j<h),
\]
where the brackets denote least positive representatives.
For the primitive rank count only these pairs with
\(\gcd(b-a,n)=1\).

One can check the count without iterating the map. In
\cite[(3.1)--(3.3)]{IIIBBGFermat} take \(i=a,\ j=n-b\).
Indeed
\[
 \omega_{a,b}=
 \frac{u^{a-1}(1+u^n)^{(n-b)\alpha}}{z^{(n-b)q}}\,du .
\]
In the binomial expansion \(\mathcal C^h\) retains the term
with index \(r\) only when \(nr+a\equiv0\bmod q\).
The range \(0\le r\le(n-b)\alpha<q\) contains just the
solution \(a\alpha\). It returns \(\omega_{a,b}\) multiplied
by \(\binom{(n-b)\alpha}{a\alpha}\) modulo two. Since
\((n-b)\alpha=q-1-b\alpha\), this coefficient is odd exactly
when \(a\alpha\) and \(b\alpha\) have no common binary digit
equal to one. This follows by factoring \((1+T)^m\) over
\(\F_2\) into \(1+T^{2^j}\) for the nonzero digits of \(m\).

\begin{example}[Two different losses of rank]
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-fermat-ranks}\ignorespaces
At \(n=7\) the successive image dimensions starting with all
forms are \(15,9,6,6\). Here \(\alpha=1\). Allocating the
three binary places disjointly to \(a,b\), with each nonzero
and at least one place unused, leaves precisely the ordered
pairs of distinct elements of \(\{1,2,4\}\). The six
differences represent each nonzero residue once. Each of the
six character spaces has dimension two since \(g_C=3\).
Thus the return map on each has stable rank one. Both
primitive orbit composites are singular and neither is
nilpotent.

At \(n=35\) the dimensions are
\[
    561,\ 408,\ 300,\ 210,\ 141,\ 78,\ 48,\ 24,\ 12,\ 6,\ 6 .
\]
For a short enumeration take \(h=12,\ \alpha=117\). For
each \(a=1,\ldots,33\) keep \(b\) in \(1,\ldots,34-a\)
only if the binary supports of \(117a,117b\) are disjoint.
The nonempty rows are
\[
\begin{array}{c|ccc}
 a&5&10&20\\ \hline
 b&10,20&5,20&5,10 .
\end{array}
\]
Every surviving character has order seven. Thus \(D\) has
\(2\)-rank six, while \(P_{35}\) has dimension
\(24\cdot16=384\) and \(2\)-rank zero. Here even the
intermediate cover of degree five has \(2\)-rank zero, since
\(C\) has rank zero and no character of order five survives.
This example separates the two ranks on the given cover. It
does not require the primitive criterion to distinguish points
on the base.
\end{example}

\section{Unramified correspondences through an elliptic curve}
\label{sec:iiib-placement}

An unramified cover of a hyperelliptic curve can dominate
another curve of much larger genus. Bogomolov and Tschinkel
prove this over \(\overline{\F}_p\) for \(p\ge5\) with
\emph{arbitrary} target
\cite[Theorem~1.7 and Corollary~2.5]{IIIBBTUnram}.
For the application to cote~149, scans~35--36, the passage
to a cover must also preserve the section comparison. Thus in
Question~\ref{q:iiib-ss-cover} the geometric Galois closure
must have order prime to \(p\). Even an \'etale isogeny on
an ordinary elliptic curve can introduce a factor \(p\).
We shall see how to avoid this factor when the target has a
double cover map to the line, including in characteristic three.

\subsection{Moving the branch values}
\label{sec:iiib-place-values}

Let \(k=\overline{\F}_p\) and let \(E/k\) be elliptic. Denote by
\(\pi:E\to\mathbb P^1\) the quotient by inversion.

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem:iiib-place-values}\ignorespaces
For every finite subset \(S\) of the line there is a projective
transformation \(\phi\) carrying \(S\) away from the branch
locus of \(\pi\) such that every point of
\(\pi^{-1}\phi(S)\) has order prime to \(p\). This holds also
in characteristic two.
\end{lemma}
\sourcecredit{GPT-6 Astra
\cite[B.35, pp.~69--70]{IIIBAOne} and
\cite[B.35, pp.~132--133]{IIIBAOneCont}.
For four values in odd characteristic see the different
proof in \cite[A.17, pp.~20--21]{IIIB149Push} below.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem:iiib-place-values:proof}\ignorespaces
Assume \(S\ne\varnothing\). Take coordinates in which the
points \(t_1,\ldots,t_N\) of \(S\) and the branch values
\(B\) of \(\pi\) are finite. Choose \(c\ne0\) so that the
sets \(B-ct_i\) are pairwise disjoint. Only the finitely many
ratios \((b-b')/(t_i-t_j)\) with \(b,b'\in B,\ i\ne j\)
must be avoided. Choose a finite field \(\F_q\) over which
all these data are defined.

We first arrange for an isogeny \(v:E'\to E\) to take every
rational point to one of order prime to \(p\), over the
extensions of \(\F_q\) of degree prime to \(p\). In the
supersingular case take \(v=1,\ a=0\). Otherwise the
geometric \(p\)-power torsion is \(\Q_p/\Z_p\).
Indeed the kernel of multiplication by \(p\) on geometric
points has order \(p\), and multiplication by \(p\) is
surjective. After enlarging \(\F_q\), its Frobenius acts on
this group by a unit \(\alpha\equiv1\bmod p\). Since the
rational point group is finite, \(\alpha\ne1\). Put
\(a=v_p(\alpha-1)\). For \(p\nmid m\),
\[
 \frac{\alpha^m-1}{\alpha-1}\equiv m\pmod p,\qquad
 v_p(\alpha^m-1)=a .
\]
Thus \(p^a\) kills the \(p\)-primary subgroup of
\(E(\F_{q^m})\).

Take the iterated Verschiebung
\(v:E'=E^{(p^a)}\to E\). Its composite with relative
Frobenius of degree \(p^a\) is \([p^a]\)
\cite[\S\S3.1--3.2.1, pp.~27--28]{IIIBPries}.
Frobenius is bijective on points over perfect fields.
Consequently \(v\) has all \(p^a\) kernel points and is
\'etale. Over each of the indicated extensions we get
\[
 v(E'(\F_{q^m}))=[p^a]E(\F_{q^m})
                 =E(\F_{q^m})\{p'\},
\]
the subgroup of points of order prime to \(p\).

Over \(k\) the cover \(h=\pi v\) has group
\(G=\ker(v)\rtimes\langle[-1]\rangle\). These automorphisms
account for its degree \(d=2p^a\). Inversion is nontrivial
even in characteristic two. Its quotient map is separable,
and the argument allows wild ramification. The branch locus
of \(h\) is \(B\). The normal closure of the inertia groups
over \(B\) is all of \(G\), since a quotient by this normal
subgroup would give a connected \'etale cover of the projective
line.

Take the \(N\) equations over the \(s\)-line
\[
                       h(R_i)=s+ct_i .
\]
The geometric group of the compositum is a subgroup of
\(G^N\) surjecting to every factor. Over a branch point of
factor \(i\) all other factors are unramified. In completed
local fields with algebraically closed residue field these
unramified factors split. Thus inertia in the compositum
lies in factor \(i\) and projects onto its full inertia
there. Conjugate using surjectivity to this factor and use
normal generation. We obtain the whole \(i\)th factor for
each \(i\), hence \(G^N\).

The smooth proper model \(Y\) of the fibre product is therefore
geometrically connected of degree \(d^N\) over the line.
The different of each degree-\(d\) map from \(E'\) has degree
\(2d\). In the product it occurs \(d^{N-1}\) times by the same
local splitting. Thus
\[
  2g_Y-2=-2d^N+2Nd^N,\qquad g_Y=1+(N-1)d^N .
\]
We can take \(m\) a power of any fixed prime other than \(p\)
large enough that
\[
     q^m+1-2g_Y q^{m/2}>(1+N\#B)d^N .
\]
The Weil bound then supplies a point over \(\F_{q^m}\)
away from infinity and the translated branch sets. It gives
\(s\) and the \(R_i\) simultaneously. The change
\(t\mapsto s+ct\) works since each fibre in question consists
of \(v(R_i)\) and its negative.
\end{proof}

The isogeny of \(p\)-power degree has served only to find the
points. In the covering construction we shall use the common
exponent of the \(v(R_i)\), which is prime to \(p\).

\paragraph{Four points and a prescribed cross-ratio.}
For odd \(p\) the earlier proof of
\cite[A.17]{IIIB149Push} relates this step directly to the
torsion question on theta in this chapter. The projection
theorem of Bogomolov and Tschinkel for generating curves
\cite[Theorem~1.1, pp.~233--235]{IIIBBTCurves} has the
following form for subvarieties, due to Poonen
\cite[Theorem~1.8, Corollary~3.3 and \S6]{ThetaPoonenMultiples}.
On an irreducible locally closed subvariety generating an
abelian variety over \(k\), projection onto the primary
components for a suitable set of primes containing \(p\)
is surjective. A lift of zero has order prime to \(p\).
We will use this on an open subset. Compare also the density
statement in \cite[Proposition~2.3]{IIIBYangCover}.

Prescribe \(c\in k\setminus\{0,1\}\). For four coordinates
\((X_i:Y_i)\) put \(\Delta_{ij}=X_iY_j-X_jY_i\).
In \((\mathbb P^1)^4\) consider the divisor
\[
       \Delta_{13}\Delta_{24}=c\Delta_{14}\Delta_{23}.
\]
Its open part with distinct entries is the orbit of
\((\infty,0,1,c)\), isomorphic to \(\operatorname{PGL}_2\)
by the first three entries. A coincidence forces three
entries to coincide. This boundary has dimension at most two,
whereas the hypersurface is pure of dimension three without
embedded components. It follows that the divisor is integral.

Why is the inverse image \(Z\) under \(\pi^4\) integral?
Write \(E\) as \(y^2=f(x)\) with \(f\) a separable cubic,
and let \(t_i\) be the four prescribed entries. For a finite
root \(b\) of \(f\) the condition \(M(t_i)=b\) on a projective
transformation \(M\) cuts out a smooth irreducible divisor,
a coset of a point stabilizer. Evaluation is smooth there.
Along this divisor \(f(M(t_i))\) has order one and the other
three functions have order zero, since generically their
arguments avoid the branch values. The four square classes
are independent. Hence the generic algebra is a field of
degree sixteen. The pullback is finite flat, so on each
affine open of the integral base divisor its algebra is
torsion-free and embeds in that field.

Now \(Z\) is an ample divisor, by finite pullback of
\(\mathcal O(1,1,1,1)\). If contained in a translate of a
proper abelian subvariety it would equal that translate by
dimension. Its line bundle would then come from the elliptic
quotient and be trivial on its fibres. The same exclusion
of containment holds on the nonempty open with distinct
images avoiding the branch values. This open generates
\(E^4\), so the projection theorem gives a tuple of
prime-to-\(p\) torsion points there. Its images have the
required ordered cross-ratio. This proof supplies the four
values needed for an elliptic target without imposing a
numerical bound on the auxiliary extension.

\subsection{Hyperelliptic targets in odd characteristic}
\label{sec:iiib-dominance}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-dominance}\ignorespaces
Let \(p\) be odd. Over \(k=\overline{\F}_p\) every
hyperelliptic curve \(C\) of genus at least two has a connected
finite \'etale cover with geometric Galois closure of order
prime to \(p\) dominating any one prescribed hyperelliptic
curve. In particular Question~\ref{q:iiib-ss-cover} has a
positive answer for \(C\), even with target genus at least two.
\end{proposition}
\sourcecredit{The first double cover is that of Bogomolov and
Tschinkel \cite[Corollary~2.5, p.~6]{IIIBBTUnram}. For the
controlled covering group see GPT-6 Astra
\cite[B.36]{IIIBAOne,IIIBAOneCont}, and for an elliptic
target \cite[A.18]{IIIB149Push}. We use tame cancellation as
in \cite[Lemma~2.1]{IIIBPoonenLow} and
\cite[XIII, Appendix~I, Proposition~5.2]{SGA1}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-dominance:proof}\ignorespaces
Among the \(2g_C+2\) branch values of the double cover of
the line choose four. Let \(E\) be the double cover of the
line branched at these four. It has genus one. The two
quadratic extensions are distinct by their branch loci.
Their compositum defines a connected curve \(C_0\) with
an \'etale double cover \(C_0\to C\) and a ramified double
cover \(g:C_0\to E\). Indeed the ramification at each common
branch value cancels in the normalization, and \(g\) is
ramified above the preimages in \(E\) of all remaining
branch values.

Take any branch value of \(g\) as origin \(O\). The quotient
\(\pi\) by inversion for this origin can differ from the
original map of \(E\) to the line. Let \(H\to\mathbb P^1\)
be the desired double cover. By
Lemma~\ref{lem:iiib-place-values} change its target coordinate
so that the inverse images under \(\pi\) of all its branch
values are pairs \(\{T_i,-T_i\}\) of points of order prime
to \(p\). Choose \(m\) prime to \(p\) killing them all.

Form the cartesian square
\[
\begin{array}{ccc}
 C_1 & \xrightarrow{\ g_1\ } & E\\
 \downarrow && \downarrow [m]\\
 C_0 & \xrightarrow{\ g\ } & E .
\end{array}
\]
It is connected, since the ramified quadratic extension
cannot be contained in the \'etale Galois extension given by
\([m]\). Thus the left map is an \(E[m]\)-torsor and \(g_1\)
has index two over every point of \(E[m]\). The composite
\(\pi g_1\) therefore has even indices everywhere above the
branch locus of \(H\). Take any component \(W\) of the
normalization of \(C_1\times_{\mathbb P^1} H\). It dominates
both curves and is \'etale of degree one or two over \(C_1\).
Locally the even valuation of the defining square class
reduces the extension to adjoining the square root of a unit.

In fact the last cover has degree two. Use the index-four
calculation of Buonerba
\cite[proof of Proposition~5.3, p.~15]{IIIBBuonerba},
there for \(m=3\) in characteristic zero.
Above \(O\) the double map \(g_1\) has index two and
\(\pi\) has index two at \(O\). Thus \(\pi g_1\) has
index four there. The branch values of \(H\) were placed
away from the branch values of \(\pi\), so \(H\) is
unramified over \(\pi(O)\). Consequently \(W\to H\)
has index four at a point above \(O\). Writing
\(d=[W:C_1]\), the two composites to the line give
\(2[W:H]=4d\). Hence \(d=2\) and \([W:H]=4\).
In particular the normalized product is connected.

The tower over \(C\) has Galois steps of orders \(2,m^2,2\).
At each step pass to the preceding
normal closure and take the compositum of the conjugate
pullbacks. Its relative group embeds in a product of the
step groups. Induction therefore gives the asserted order
condition on the normal closure over \(C\).

For a supersingular target take \(Q=p^b\ge5\) and
\[
                       H_Q:\quad y^2=x^Q-x .
\]
The right hand side is squarefree and the genus is
\((Q-1)/2\). Over \(\F_{Q^2}\), for \(x\notin\F_Q\) the
element \(a=x^Q-x\) satisfies \(a^{Q-1}=-1\), so its
quadratic character is \(\epsilon=(-1)^{(Q+1)/2}\).
Counting also the \(Q\) zeros and the point at infinity gives
\[
        \#H_Q(\F_{Q^2})=Q^2+1+\epsilon(Q^2-Q).
\]
Each of the \(Q-1\) Frobenius roots has absolute value \(Q\),
hence all are \(-\epsilon Q\). Their slopes are \(1/2\)
\cite[Theorem~4.2.2 and Lemma~4.2.3]{IIIBPries}.
For \(p=3\) take \(Q=9\).
\end{proof}

\subsection{What two choices of origin distinguish}
\label{sec:iiib-two-origins}

Suppose now that we start at the middle of the proof with
any ramified double cover \(g:D\to E\) of a genus-one curve.
Take \(O\) a branch value. Use for \(H\) a supersingular
elliptic curve \(E_0\) with its map of degree two. Such a curve
can be obtained from the Legendre equation
\[
 E_0:\ v^2=t(t-1)(t-c),\qquad
 \sum_{i=0}^{r}\binom ri^2 c^i=0,\qquad r=(p-1)/2 .
\]
Indeed the polynomial has degree \(r\), value one at zero
and value \(\binom{p-1}{r}\equiv(-1)^r\) at one.
This is Deuring's criterion as given by Finotti
\cite[(1.2)--(1.3), p.~265]{IIIBFinotti}. To see the
vanishing directly, write \(dt/v=v^{-p}(t(t-1)(t-c))^r\,dt\).
The only possible term retained by Cartier has exponent
\(p-1\), whose coefficient is \((-1)^r\) times the displayed
polynomial. This includes \(p=3\).

The preceding construction gives a connected \'etale cover
\(a:W\to D\) of degree \(2m^2\) with Galois closure of
order prime to \(p\), and a map \(u:W\to E_0\) of degree four.
For \(S,T\in W(k)\) one has
\begin{equation}
 \label{eq:iiib-reflect-origin}
 u(S)=u(T)\quad\Longrightarrow\quad
 g(a(T))\in\{g(a(S)),\,2O-g(a(S))\}.
\end{equation}
Indeed on the upper copy of \(E\) their images have the same
coordinate under \(\pi\). Multiplication by \(m\) preserves the
alternative of equality or inversion. In this formula the
expression \(2O-Z\) is independent of the auxiliary origin
used to write the group law.

\begin{corollary}
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-two-origins}\ignorespaces
Let \(g:D\to E\) be a ramified double cover of a genus-one
curve over a finite field of odd characteristic. Two rational
points with conjugate geometrically prime-to-\(p\) sections
have the same image on \(E\), over the given field or any
finite extension.
\end{corollary}
\sourcecredit{GPT-6 Astra \cite[A.18, pp.~21--22]{IIIB149Push}.
The use of two origins is essential to this deduction from
\eqref{eq:iiib-reflect-origin}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-two-origins:proof}\ignorespaces
Enlarge the constants to define a branch origin and pull back
\(g\) by \([\ell]\) for a prime \(\ell\ne2,p\). This pullback
is connected as before. After a further extension choose a
rational lift of the first point and use a conjugating path
to lift the second. The lifted sections are still conjugate,
as in Proposition~\ref{prop:iiib-lift-images}. Keep this pair
fixed. Denote their images on the upper elliptic curve by
\(A,B\). Among the preimages of the branch origin choose
two points \(O_1,O_2\) with difference of order \(\ell\).
Both are branch values of the pulled-back double cover.

Use the construction for \(O_1\) and \(O_2\) separately.
The covers, maps and a lift in each can all be defined after
a finite extension. On each cover the same lifting argument
gives equal images on \(E_0\), since \(E_0\) has no geometric
\(p\)-torsion. Thus \(B\) is either \(A\) or \(2O_i-A\)
for each \(i\). If \(B\ne A\) then \(2(O_1-O_2)=0\), a
contradiction. Applying \([\ell]\) to the equality proves
the claim.
\end{proof}

The conclusion identifies images in a specified elliptic
quotient. A single such map can still identify distinct points
of \(D\). The argument shows precisely what further information
the use of two origins recovers.

\subsection{Two projections separating the lifts}
\label{sec:iiib-two-projections}

Theorem~\ref{thm-charp-finite} settles injectivity over finite
fields in much greater generality. For the covering question
of cote~149 there is a reason to keep the following direct
argument. It specifies which projections distinguish lifts of
the two points, even at ramification points. A function-field
identity alone would not ensure this on a singular fibre product.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-two-projections}\ignorespaces
Let \(C\) be a smooth proper geometrically connected curve of
genus at least two over a finite field of odd characteristic.
Suppose that geometrically \(C\) has a faithful action of an
elementary abelian \(2\)-group with quotient of genus zero or
one. The geometrically prime-to-\(p\) sections distinguish its
rational points over every finite extension. This includes
every hyperelliptic curve and every ramified double cover of a
genus-one curve.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.15, pp.~18--19, A.19--A.20, pp.~22--23 and
A.25, pp.~28--29]{IIIB149Push}. The argument of A.15 used
the elliptic comparison for \(p\ge5,\ p\equiv2\bmod3\).
A.19 uses A.18, Corollary~\ref{cor:iiib-two-origins} here,
to cover every odd characteristic.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-two-projections:proof}\ignorespaces
In each step enlarge the finite field to define the maps and
a chosen lift of the first point. If two sections are conjugate,
lift the pair by the same path as in
Proposition~\ref{prop:iiib-lift-images}. A further finite
extension preserves the conjugacy and the distinctness of
any two points.

\emph{The hyperelliptic coordinate.}
On any hyperelliptic curve of genus at least two, two such
points have the same image on the line. Indeed, form the
cover \(C_0\) using four branch values as in
Proposition~\ref{prop:iiib-dominance}. The lifts on \(C_0\)
have the same image under its ramified double map to the
elliptic curve by Corollary~\ref{cor:iiib-two-origins}.
Project back to the original line.

\emph{The two sheets.}
Let \(g=g_C\). Split the \(2g+2\) branch values of a
hyperelliptic map into two sets of sizes \(2\) and \(2g\).
The corresponding double covers \(B,H\) of the line have
genera zero and \(g-1\). Their fibre product
\(V=B\times_{\mathbb P^1}H\) is smooth, since at each
point one of the two maps is \'etale. It is connected by
independence of the two quadratic extensions.
The diagonal involution acts freely and the product of the
two square classes branches exactly at the original values.
Over the algebraic closure two such classes coincide, since
a rational function on the line with even divisor is a square.
Thus after extending constants \(V\to C\) is an \'etale double
cover.

The double map \(V\to B\) has \(4g\) branch points and \(V\)
has genus \(2g-1\). Hence the preceding coordinate argument on
\(V\) identifies the images in \(B\) of the lifted pair.
If \(g=2\), the map \(V\to H\) is a ramified double cover
of a genus-one curve, so their images in \(H\) also agree.
For \(g>2\) the same follows by functoriality and induction
applied to \(H\). As \(V\) is the fibre product itself, these
two equalities identify the points on \(V\), and hence on \(C\).

\emph{A genus-one base.}
Let the double map \(C\to E\) have \(r=2g-2\) branch values.
If \(r=2\) use the genus-two case just proved. For \(r\ge4\)
choose two branch values \(a,b\) and a double cover \(B\to E\)
branched there alone. Take a line bundle \(L\) with
\(L^2\simeq\mathcal O_E(a+b)\) and use the section of \(L^2\)
with divisor \(a+b\) to define the double cover.
Indeed after choosing any degree-one bundle the remaining
square-root problem is in \(\Pic^0(E)\), where multiplication
by two is surjective on geometric points. The resulting cover
is smooth, connected and of genus two.

The two quadratic extensions for \(C,B\) are distinct. Their
compositum gives an \'etale double cover \(V\to C\), by
cancellation at \(a,b\). The third quadratic subfield gives
a curve \(H\) branched over the remaining \(r-2\) values,
since the two valuations at each of \(a,b\) add to an even
integer. Its genus is \(g-1\). This time it is
\(B\times_E H\) that is smooth with the same function field
as \(V\). Its branch sets are disjoint and it is connected,
so it equals \(V\).
The genus-two result on \(B\) and induction on \(r\) on
\(H\) identify both projections, as required.

\emph{Higher rank.}
Induct on the rank of the group. For every nonidentity
involution \(s\) take the intermediate quotient by \(s\).
If this has genus zero we have the hyperelliptic case already.
For genus one use Corollary~\ref{cor:iiib-two-origins}, since
the double cover is ramified. Otherwise the quotient carries
the faithful residual action with the same final quotient,
so use induction. Thus unless the points have already been
identified, their images coincide in each intermediate
quotient. For independent \(s,t\), distinct points \(P,Q\)
would then satisfy
\[
                        Q=sP=tP=stP .
\]
But \(sP=tP\) gives \(stP=P\). This argument also handles
shorter orbits above the branch locus.
\end{proof}

For instance the smooth plane quartic \(X^4+Y^4+Z^4=0\)
in odd characteristic has the two independent coordinate
sign changes. Squaring the three coordinates realizes the
quotient as the conic \(U^2+V^2+W^2=0\), since a general
point has four preimages. The canonical embedding of a smooth
plane quartic is its plane embedding, so this example is
nonhyperelliptic.

Two consequences of the argument are worth recording.
Over finite fields it removes the exceptional points of
Sa\"idi and Tamagawa \cite[Proposition~1.8(vi), pp.~144--146]{SaidiTamagawa2009}
for these proper curves with all primes other than \(p\).
Indeed commensurable decomposition groups project injectively
to the constant Galois group. On the open image of their
intersection the corresponding sections agree. For different
geometric points on the curve this contradicts injectivity
after extending constants. For two lifts of the same point,
pass to a finite constant extension over which that point is
rational and use the commensurator assertion of
\cite[Lemma~1.7 and proof of Proposition~1.8(iii)]{SaidiTamagawa2009}.
A geometric element taking
one lift to the other then belongs to a commensurator which
injects into the constant group, hence is trivial.

Over fields finitely generated over \(\F_p\), first make the
finite extension defining the action. Spread the curve, the
action and the two disjoint sections over a smooth integral
base of finite type. Shrink so that the action stays faithful
and the quotient is smooth of the given genus. This is possible
by spreading the finite quotient map and using the averaging
projector for invariants, which commutes with base change
since the group order is invertible. At a closed point use
the proper specialization argument in the proof of
Theorem~\ref{thm-charp-fg}
\cite[X, 1.8, 2.1--2.4 and 3.8--3.9]{SGA1}.
Over the fraction field of the completed local ring the
geometric conjugacy persists. It specializes to the entire
residue Galois group since the local ring is normal and
henselian and the arithmetic projection is surjective. Thus a
collision would give one between distinct points on the
finite-field fibre. A collision on a hyperbolic open subcurve
maps to one on the proper curve. This is the specialization
direction used in \cite[A.8 and A.19--A.20, A.25]{IIIB149Push}. For
the direct argument retaining the punctures in A.8 see
p.~\pageref{par:iiib-pairs}.

\subsection{An elliptic quotient with one divisible fibre}
\label{sec:iiib-one-divisible}

The construction of Poonen
\cite[Theorem~1.7(1) and \S3.1, pp.~2 and 4]{IIIBPoonenLow}
gives more information about the images of two points when
we retain the maps to the line. In this application the map
to the elliptic curve need not be Galois.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-one-divisible}\ignorespaces
Over a finite field of characteristic \(p\) let
\(g:D\to E\) be finite separable between smooth proper
geometrically connected curves, with \(E\) of genus one.
Suppose a prime \(e\ne p\) divides every ramification index
over one geometric point of \(E\). Then points of \(D\) with
conjugate geometrically prime-to-\(p\) sections have equal
images on \(E\). This holds over every finite extension.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.21, pp.~23--24]{IIIB149Push} applies Poonen's
construction to the point comparison, using the two origins
of \cite[A.18]{IIIB149Push}. The hyperelliptic target in
odd characteristic occurs also in
\cite[B.38]{IIIBAOne,IIIBAOneCont}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-one-divisible:proof}\ignorespaces
Make the specified point the origin by extending constants.
Pull back by \([\ell]\) for a prime \(\ell\ge5\) different
from \(p\), and take one connected geometric component \(D'\).
It is a torsor over \(D\) under a subgroup of \(E[\ell]\).
The projection \(D'\to E\) is surjective and still has every
index divisible by \(e\) over all points of \(E[\ell]\), since
\([\ell]\) is \'etale. Under the inversion quotient \(x\) the
nonzero points of \(E[\ell]\) give \((\ell^2-1)/2\) distinct
values \(a_i\), away from the branch locus even if \(p=2\).
Use coordinates in which they are finite.

For odd \(p\) and \(e\ge3\), take
\begin{equation}
 \label{eq:iiib-four-branches}
 H:\qquad z^e=\frac{(x-a_1)(x-a_2)}{(x-a_3)(x-a_4)} .
\end{equation}
The map to the \(x\)-line has degree \(e\) and four totally
ramified values, so the genus is \(e-1\). The function \(z\)
has two simple poles and gives a hyperelliptic map.
If \(e=2\) take instead three factors above and three below,
with six distinct values. This is a genus-two double cover.
By Proposition~\ref{prop:iiib-two-projections}, points with
conjugate sections on either curve coincide.

For \(p=2\), move three values to \(0,1,\infty\) and take
\[
             H:\quad z^e=x(x-1),\qquad x^2+x=z^e .
\]
This curve has genus \(h=(e-1)/2\) and \(2\)-rank zero.
Here is the direct check from \cite[A.21]{IIIB149Push}.
The index of the \(x\)-map at infinity is \(e\), so
\(x,z\) have pole orders \(e,2\) there. The odd pole order
of \(x\) gives \(\operatorname{ord}_\infty(dx)=-e-1\).
Since \(dx=z^{e-1}dz\), the order of \(dz\) is \(e-3\).
The affine curve is \'etale over the \(z\)-line. Hence a
basis of regular differentials is \(z^i dz\) for
\(0\le i<h\). Cartier kills the even indices and sends odd
\(i\) to \((i-1)/2\), so is nilpotent. Indeed if
\(\operatorname{div}(f)=2A\) and \(A\) represents a nonzero
class, \(f\) is not a square and \(df/f\) is nonzero and
regular. Write \(f=a^2+zb^2\). Then
\[
       \frac{df}{f}
       =\left(\left(\frac{ab}{f}\right)^2+
                 z\left(\frac{b^2}{f}\right)^2\right)dz
       =\frac{b^2}{f}\,dz
\]
is Cartier-fixed, a contradiction. Thus the Abel map and
the \(2\)-primary difference condition suffice even for the
elliptic case \(e=3\). No congruence on \(e\) as in
Proposition~\ref{prop:iiib-uniform} is needed to deduce rank
zero here.

In all cases a component of the normalized pullback of \(H\)
to \(D'\) is \'etale of degree one or \(e\) over \(D'\).
Indeed every valuation of the Kummer function is divisible by
\(e\). Only \(\ell,e\) can divide the order of the geometric
Galois closure over \(D\), by the conjugate pullbacks in
Proposition~\ref{prop:iiib-dominance}. The lifted sections
therefore agree up to geometric conjugacy and so do their
images on \(H\). These images are the same point. Reading off
\(x\), then applying \([\ell]\), gives the alternative
\eqref{eq:iiib-reflect-origin} on \(E\).

To remove inversion, first make a separate pullback of the
original \(g\) by \([r]\), \(r\) a prime different from
\(2,p\). Fix a component and one pair of lifted points with
conjugate sections. Use the preceding argument on this pair
with two distinct points above the original origin, both
still having the required divisibility on their entire
fibres. Their difference has order \(r\). The proof of
Corollary~\ref{cor:iiib-two-origins} now gives equality on
the intermediate elliptic curve and hence on the original
one.
\end{proof}

\subsection{Galois covers of curves of small genus}
\label{sec:iiib-low-quotient}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-low-quotient}\ignorespaces
Let \(C\) be smooth, proper and connected of genus at least
two over \(\overline{\F}_p\) with \(p\) odd. Let
\(G\subseteq\operatorname{Aut}(C)\) have order prime to
\(p\) and suppose \(Y=C/G\) has genus at most two. A
connected \'etale cover of \(C\) with geometric Galois
closure of order prime to \(p\) dominates a supersingular
curve of genus at least two in each of the following cases.
\begin{enumerate}
\item \(Y\) has genus one or two.
\item \(G\) is solvable.
\item The indices at two distinct branch values have a common
prime divisor.
\end{enumerate}
\end{proposition}
\sourcecredit{Poonen
\cite[Theorem~1.7(1)--(3), \S\S3.1--3.3, pp.~2 and 4--5]{IIIBPoonenLow}
gives a hyperelliptic target. For the control of the group
orders and passage to a supersingular target see GPT-6 Astra
\cite[B.38, pp.~71--73]{IIIBAOne} and
\cite[B.38, pp.~134--136]{IIIBAOneCont}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-low-quotient:proof}\ignorespaces
It suffices to reach a hyperelliptic curve. Indeed one can
pull back the cover in Proposition~\ref{prop:iiib-dominance}
and take one connected component. Under base change a
connected component of a Galois cover has group a subgroup
of the original one. This argument applied to the normal
closure and the composition argument there keep all the
orders prime to \(p\).

If \(g_Y=2\), use \(Y\) itself. If \(g_Y=1\), the quotient
map is ramified by Riemann--Hurwitz and has a constant index
in each fibre because it is Galois. At a branch value take
a prime \(e\) dividing the index. The first construction of
Proposition~\ref{prop:iiib-one-divisible} gives the required
cover and hyperelliptic curve. We need only the geometric
construction up to the map to \(H\).

Let \(Y\) now be a line and \(G\) solvable. Induct on
\(|G|\). For a nontrivial proper normal subgroup \(N\) let
\(Y'=C/N\). If its genus is at least two, use induction on
\(Y'\to Y\) and pull back to \(C\). In genus one use the
preceding case on \(C\to Y'\), and in genus zero use induction
on that map. The remaining solvable simple group has prime
order \(e\). For \(e=2\) use \(C\) itself. Otherwise take a
cyclic map of lines of degree \(e\) branched at two of the
branch values. Its function field and that of \(C\) are
distinct extensions of prime degree, one rational and one
of genus at least two. The compositum gives a connected
\'etale cyclic cover of \(C\). The new cyclic map to the
line has \(e(b-2)\) branch values if the original had \(b\).
Indeed the selected two disappear by tame cancellation
and all others split. This gives at least four values, since
\(b\ge3\) and for \(e=3\) the genus condition forces \(b\ge4\).
Use four in \eqref{eq:iiib-four-branches} and pull back as
before.

Finally suppose two branch indices are divisible by a prime
\(e\). Again take a cyclic map of lines of degree \(e\)
branched at these values and form a compositum. The map of
source curves is \'etale cyclic of degree dividing \(e\).
The new map to the line is Galois with group a subgroup of
\(G\). A third branch value exists by tame Riemann--Hurwitz.
It splits into \(e\) values with its original index, so a
prime divisor of this index occurs at least twice and the
construction can be repeated.

After \(j\) steps let \(M_j\) be the product of the degrees
on the lines and \(d_j\) the degree of the new vertical map.
Then \(M_j\ge2^j\), \(d_j\le |G|\), and the degree over
\(C\) is \(M_jd_j/|G|\). Thus the genera grow without bound.
With bounded vertical degree the tame genus formula forces
the numbers of branch values to grow without bound too.
All indices divide \(|G|\), so at some stage six have the
same index. Choose a prime \(a\) dividing that index and
use the cyclic degree-\(a\) cover of the line with simple
zeros at three of these values and simple poles at the other
three in its Kummer equation. Its genus is \(2(a-1)\) and
its pullback is \'etale. This last cyclic target falls under
the solvable case just proved. This proves the third assertion.
\end{proof}

In particular the conclusion holds for every tamely
superelliptic curve of genus at least two in odd characteristic.
In the third argument one only needs divisibility by the
chosen prime after splitting the third branch value
\cite[\S3.3]{IIIBPoonenLow}. The full index is preserved
because the map of lines is unramified at that value.

\subsection{The three indices and the Fricke quotient}
\label{sec:iiib-modular-pullback}

Poonen's fourth case uses a cover whose order need not be a
product of the primes occurring in its local indices. This is
where the distinction between the two questions about
correspondences matters.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-modular-pullback}\ignorespaces
Keep \(C,G,p\) as in Proposition~\ref{prop:iiib-low-quotient}
and suppose \(C/G\) has genus zero. Suppose the indices above
three distinct values are divisible by \(2,3,\ell\),
respectively, where \(\ell\) is a prime at most \(89\) or
one of \(101,103,107,131,167,191\).
If \(p\nmid \ell(\ell^2-1)\), the conclusion of that
proposition holds.
\end{proposition}
\sourcecredit{Poonen
\cite[Theorem~1.7(4), Lemma~2.3 and \S3.4]{IIIBPoonenLow}.
The order condition is from the discussion following B.38
by GPT-6 Astra
\cite[p.~73]{IIIBAOne}, \cite[p.~136]{IIIBAOneCont}.
We detail the reduction and genus calculation, which also
explain the overlap with Chapter~\ref{ch:ogg}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-modular-pullback:proof}\ignorespaces
For \(\ell=2,3\) two indices already have a common factor.
For \(\ell\ge5\) use the connected full-level curve
\(X(\ell)\) with a fixed primitive value of the Weil pairing.
Its group over the \(j\)-line is
\[
  H=\operatorname{PSL}_2(\F_\ell),\qquad
  M=|H|=\ell(\ell^2-1)/2.
\]
Indeed changing a symplectic basis acts transitively on the
choices, with simultaneous negation giving the same moduli
point, and a general elliptic curve has only the two
automorphisms \(\pm1\). The stabilizer \(B\) of a line in
\(\F_\ell^2\) gives \(X(\ell)/B=X_0(\ell)\) by retaining
the cyclic subgroup. In particular \(B\) is solvable, as
is seen from the upper triangular matrices
\cite[\S\S1.2 and 3]{Poonen2007}.

\emph{The three indices.}
Over \(\mathbb C\), the two elliptic stabilizers and the
translation at the cusp give generators of inertia of orders
\(2,3,\ell\) over \(1728,0,\infty\). Indeed the principal
congruence group has no elliptic points and the least
positive power of translation in it is \(\ell\)
\cite[Theorem~2.22 and Example~2.23]{IIIBMilneMF}.
The genus of \(X(\ell)\) is therefore
\(1+M(\ell-6)/(12\ell)\).

Here are details of the passage to characteristic \(p\).
We have \(p>3\) and \(p\nmid M\). Work over a complete
discrete valuation ring above \(p\) containing the chosen
root of unity, with algebraically closed residue field.
The compactified full-level curve is proper and smooth with
geometrically connected fibres, by Conrad
\cite[Theorems~3.2.7 and 4.2.1]{IIIBConradLevel}.
The choice of pairing picks out the connected curve.
The full level is at least three and invertible, so this
model is a scheme. Change of basis acts on the model.

For clarity, for each nonidentity group element its fixed
points form a finite \'etale scheme over this ring. At a
fixed closed point, choose a relative parameter and average
it with the inverse character of the tangent action on the
parameter, lifting that character by roots of unity. This
gives a parameter \(z\) in the completed local ring on which
the element acts by a scalar. A trivial scalar would give the
identity on the completion, hence on the curve. Otherwise
the scalar minus one is a unit and the fixed locus is
\(z=0\). Properness gives finiteness. The stabilizer at a
point thus acts faithfully on the parameter line, so it is
cyclic. The same calculation for its generator gives the
quotient parameter \(z^e\) for a stabilizer of order \(e\).
In particular all the intermediate quotients are smooth.
Their formation commutes with reduction by averaging.
A stabilizer on the special fibre fixes a section through
the point, by the calculation for its generator. Conversely
a generic stabilizer fixes the specialization. Thus no new
indices arise and none drop. The three branch values remain
distinct.

\emph{The small genera.}
Write \(g=g(X_0(\ell))\) and
\(g^+=g(X_0(\ell)/\langle w_\ell\rangle)\), with \(w_\ell\)
the Fricke involution. We calculate first over \(\mathbb C\).
On \(H/B=\mathbb P^1(\F_\ell)\) the two elliptic generators
have respectively \(1+(\frac{-1}{\ell})\) and
\(1+(\frac{-3}{\ell})\) fixed lines, from the discriminants
of their characteristic polynomials. Translation has one
fixed line and one orbit of length \(\ell\). Hence
\[
 g=\frac{\ell+1}{12}
 -\frac{1+(\frac{-1}{\ell})}{4}
 -\frac{1+(\frac{-3}{\ell})}{3}.
\]
The two cusps are exchanged. As in Ogg
\cite[pp.~450--451 and 453--454]{OggOgg}, a fixed isogeny
gives a self-isogeny with square \(-\ell\). Its kernel is
cyclic of order \(\ell\). The orders containing
\(\mathbb Z[\sqrt{-\ell}]\) have discriminants \(-4\ell\)
and, if \(\ell\equiv3\bmod4\), also \(-\ell\). For each such
order the ideal classes give the elliptic curves, and the
two signs of the endomorphism give the same kernel. Thus
\[
 4g^+=2g+2-h(-4\ell)-
 \begin{cases}
 h(-\ell)&\ell\equiv3\bmod4,\\
 0&\ell\equiv1\bmod4.
 \end{cases}
\]
Here \(h(D)\) counts primitive positive definite classes of
discriminant \(D\). To reproduce the finite calculation, take
\(1\le a\le\sqrt{|D|/3}\), \(-a\le b\le a\), retain integral
\(c=(b^2-D)/(4a)\ge a\) with \(\gcd(a,b,c)=1\), and take
\(b\ge0\) on either boundary \(|b|=a\) or \(a=c\).
These are the reduced representatives, with the paired
sides of the modular fundamental region counted once. For
the primes \(\ell\ge5\) of the proposition this gives
\[
\begin{array}{c|l}
 g^+&\ell\\ \hline
 0&5,7,11,13,17,19,23,29,31,41,47,59,71\\
 1&37,43,53,61,79,83,89,101,131\\
 2&67,73,103,107,167,191 .
\end{array}
\]
In reading \cite[Lemma~2.3]{IIIBPoonenLow}, place \(11,17,19\)
in the first row and \(37\) in the second row only. The first
three have \(g=1\) and four fixed points each. At \(37\),
\(g=2\) and there are two fixed points. The hyperelliptic
involution there differs from \(w_{37}\)
\cite[Theorem~1]{OggOgg}. The union needed in Poonen's
proof is unchanged. The first row, together with \(2,3\),
is the list used in Theorem~\ref{thm-ogg-covers}.

The genus \(g\) is constant on the smooth proper model
above. We need \(w_\ell\) in reduction only for \(g>2\).
In this case the model is minimal, since its special fibre
is smooth and irreducible of genus \(g\). Uniqueness of the
minimal model extends \(w_\ell\)
\cite[Tag~0C6B]{IIIBMinimalModel}. The same parameter
argument for this involution of order two gives a smooth
proper quotient, so \(g^+\) too is unchanged in these cases.

\emph{Pullback.}
Match the three prescribed values with \(1728,0,\infty\)
by a projective transformation. Take the smooth curve \(Z\)
of a compositum with \(X(\ell)\). Over \(C\) this is an
\'etale Galois cover with group a subgroup of \(H\), by
tame cancellation and restriction to the second field.
Over \(X(\ell)\) it is Galois with group a subgroup of \(G\).
For \(\ell=5\), \(X(5)\) is a line. There must be a fourth
branch value or an index larger than the prescribed one,
since precisely the indices \(2,3,5\) would give negative
\(2g_C-2\). At such a value, of original index \(n\) and
modular index \(d\) (possibly one), the new map has index
\(n/d>1\) above each of \(60/d\) points. Apply the repeated
index case of Proposition~\ref{prop:iiib-low-quotient}.

For \(\ell\ge7\), \(X(\ell)\) has genus at least three.
If \(g\le2\), apply the solvable case to
\(X(\ell)\to X_0(\ell)\). For \(g>2\) apply it to
\(X_0(\ell)\to X_0(\ell)/\langle w_\ell\rangle\) instead.
Pull the resulting \'etale cover back along the map from
\(Z\) and take a component. Composition over \(C\) preserves
the order condition as in
Proposition~\ref{prop:iiib-dominance}.
\end{proof}

\paragraph{A common divisor on a fibre.}
\label{par:iiib-pencils}
The precise obstruction in this method can be read on a
pencil \(f:C\to\mathbb P^1\). Suppose \(f\) is separable.
At \(t\) put \(m_t=\gcd_{P\mapsto t} e_P(f)\).
For a tame auxiliary cover of the line with local index
\(b\) above \(t\), the index of its pullback at a branch of
the normalization over \(P\) is
\[
                        b/\gcd(b,e_P(f)).
\]
Indeed in completed local rings one extracts a \(b\)-th root
of a unit times the \(e_P(f)\)-th power of a parameter, and
the unit has a \(b\)-th root. To have unramified pullback
at every pair one needs \(b\mid m_t\). A single unramified
point in the fibre forces \(m_t=1\), even if other points
there ramify. Kedlaya, Litt and Witaszek
\cite[Theorem~9.3(b)]{IIIBKLW} give tame pencils with at
most three branch values over \(\overline{\F}_p\). Their
last power map gathers the nonzero finite branch values
over \(1\). It does not impose a common divisor on the indices
of that fibre. There is also the separate issue of the
order of the normal closure. Already over \(\mathbb C\) the
level-\(11\) modular cover has group of order \(660\) and local indices
\(2,3,11\), so a factor \(5\) in the order is invisible in
the list of indices.

There is a useful comparison over \(\overline{\mathbb Q}\).
In his preprint Buonerba
\cite[(5.1), Theorem~D and Proposition~6.1, pp.~13 and 15--17]{IIIBBuonerba}
takes the same fibre multiplicities. If
\[
  -2+\sum_t(1-1/m_t)>0,\qquad L=\operatorname{lcm}_t m_t,
\]
he constructs a genus-two cover of the line of degree at
most \(2L\), with all local indices dividing their assigned
weights \(m_t\). In the reduction by a power map of prime
degree dividing two weights, those weights are divided by
the degree and every other weight is repeated in full,
as in the third case above. For three pairwise coprime
weights his \S6.3 uses a plane dessin built from a path
with added leaves and parallel edges. Normalized pullback
then gives an \'etale cover of \(C\) dominating the genus-two
curve. For a Galois pencil the strict inequality is just
Riemann--Hurwitz for \(g_C>1\). For the elliptic map in
Proposition~\ref{prop:iiib-one-divisible}, followed by
inversion quotient with the chosen fibre over the origin,
the four weights are divisible by \(2e,2,2,2\), so the
left side is at least \((1-1/e)/2\).

This last comparison is in characteristic zero. The
realization of the dessin there and the degree bound leave
the prime-to-\(p\) monodromy requirement in positive
characteristic to be proved. Bogomolov and Tschinkel
\cite[Conjecture~2.6]{IIIBBTUnram} ask over
\(\overline{\F}_p\) for domination of \emph{every} curve
after an unramified cover, without prescribing its group.
Question~\ref{q:iiib-ss-cover} prescribes the group condition
but needs just one supersingular target. The two requirements
remain distinct.

\subsection{Two explicit elliptic targets}
\label{sec:iiib-hesse}

For the reflection argument one can sometimes choose the
exponent \(m\) before seeing the elliptic curve. This gives
small covers with a specified group bound.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-hesse}\ignorespaces
Let \(g:D\to E\) be a ramified double cover of a genus-one
curve over an algebraically closed field of characteristic
different from two, and choose a branch value \(O\) as
origin. Take \(m=4\), or \(m=3\) if the characteristic also
differs from three. There is a connected finite \'etale cover
\(a:W\to D\) of degree \(2m^2\) carrying a map \(u\) of
degree four to the elliptic curve indicated in the table.
\[
 \begin{array}{c|c|c}
 m&\text{target of }u&\deg a\\ \hline
 3& E_*:\ v^2=t^3+1&18\\
 4& E_\dagger:\ v^2=t^3-t&32 .
 \end{array}
\]
These maps satisfy \eqref{eq:iiib-reflect-origin}. Only
primes dividing \(2m\) divide the order of the Galois closure
of \(a\).
\end{proposition}
\sourcecredit{Bogomolov and Tschinkel
\cite[\S4, especially Lemma~4.3]{IIIBBTUnram} give the
three-torsion construction. GPT-6 Astra
\cite[A.13--A.14 and A.16]{IIIB149Push} tracks the projection
and the covering groups and gives the four-torsion construction.
For the exact degrees we use the index-four observation
in the proof of Proposition~\ref{prop:iiib-dominance} above,
as in Buonerba \cite[Proposition~5.3, pp.~14--15]{IIIBBuonerba}
for three-torsion over \(\overline{\mathbb Q}\).}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-hesse:proof}\ignorespaces
We need four values of the inversion quotient \(\pi\) whose
eight inverse images belong to \(E[m]\), with the desired
double cover branched at these values.

\emph{The nine flexes.}
For \(m=3\), embed by \(|3O|\) and use the Hesse pencil
\cite[\S2 and Lemma~2.1, pp.~238--240]{IIIBHessePencil}.
One obtains
\[
 X^3+Y^3+Z^3+\lambda XYZ=0,\qquad
 \lambda^3\ne-27,\qquad O=(1:0:-1).
\]
Indeed the flexes are the nine points with one coordinate
zero and ratio of the others a negative cube root of unity.
Permutations and diagonal cube-root scalings with product one
are transitive on them. A flex \(T\) has \(3T\sim3O\) as
divisors by its tangent line, so the nine flexes are \(E[3]\).
Projection from \(O\) has linear system \(|2O|\). In the
coordinate \(t=(X+Z)/Y\) its involution interchanges \(X\)
and \(Z\). At the apparent base point put
\(X=1,\ Z=-1+s\). The linear term is \(3s-\lambda Y\),
so \(\pi(O)=\lambda/3\).
For a primitive cube root \(\zeta\) the other eight flexes
give the four values
\[
                \infty,\quad -1,\quad -\zeta,\quad -\zeta^2.
\]
Each has two preimages. They are the branch values of
\(E_*\to\mathbb P^1\), whereas \(\pi\) is unramified
over all four. This distinguishes the two maps in
\cite[Lemma~4.3]{IIIBBTUnram}. The remaining value
\(\pi(O)\) is precisely the one used for the degree
calculation. For the same four values up to projective
transformation obtained from flex tangents in Weierstrass
coordinates see \cite[\S2.1]{IIIBBuonerba}.

\emph{Halves of two different points of order two.}
For \(m=4\), use \(y^2=f(x)=x(x-1)(x-\lambda)\) with
\(O\) at infinity, \(\lambda\ne0,1\) and \(\pi=x\).
Choose \(\alpha^2=\lambda,\ \beta^2=1-\lambda\).
The tangent slope \(f'(x)/(2y)\) gives
\[
\begin{aligned}
 x(2T)&=\frac{f'(x)^2}{4f(x)}+1+\lambda-2x
       =\frac{(x^2-\lambda)^2}{4f(x)},\\
 x(2T)-1&=\frac{(x^2-2x+\lambda)^2}{4f(x)}
 \qquad (x=x(T)).
\end{aligned}
\]
Thus the halves of \((0,0)\) and \((1,0)\), all of exact
order four, give the two pairs of values
\(\pm\alpha,\ 1\pm\beta\). They are distinct since the
two pairs double to different points and
\(\alpha\beta\ne0\). Using \(\alpha^2+\beta^2=1\) gives
\[
 \frac{(\alpha-1-\beta)(-\alpha-1+\beta)}
      {(\alpha-1+\beta)(-\alpha-1-\beta)}
   =\frac{2\alpha\beta}{-2\alpha\beta}=-1 .
\]
They are therefore projectively equivalent to
\(\infty,0,1,-1\), the branch values for \(E_\dagger\).

In either case pull \(g\) back by \([m]\), and then pull
the chosen double cover back by the map to the line and
normalize. The proof of Proposition~\ref{prop:iiib-dominance}
from the cartesian square onwards applies over the stated
field. It gives the two degrees, and the relative group
of the normal closure over the \(E[m]\)-torsor embeds in
\((\mathbb Z/2)^{m^2}\). Equality of images under \(u\)
gives the same \(\pi\)-coordinate upstairs, whence the
reflection alternative after multiplication by \(m\).
\end{proof}

If \(p\ge5\) and \(p\equiv2\bmod3\), the curve \(E_*\)
has \(p+1\) points over \(\F_p\) since cubing permutes the
field. If \(p\equiv3\bmod4\), the quadratic character values
of \(t^3-t\) at \(t\) and \(-t\) cancel, so \(E_\dagger\)
has \(p+1\) points, including for \(p=3\).
In the corresponding case Frobenius satisfies \(F^2=[-p]\),
so the geometric \(p\)-primary torsion is trivial.
Over finite fields all the maps and choices descend after
a finite extension. In the proof of
Corollary~\ref{cor:iiib-two-origins} one may now use
\([m]\) also for the preliminary pullback and take the two
branch origins to differ by a point of exact order \(m\).
Twice their difference is still nonzero. This gives the
elliptic comparison used in the original hyperelliptic
induction \cite[A.14--A.16]{IIIB149Push}. The degree
\(2m^2\) in the table is for each individual construction
before counting that preliminary pullback.

\section{Separating points in a fibre}
\label{sec:iiib-fibre-quotients}

Returning to the question on scans~35--36 of cote~149
\cite{GrothCote149}, suppose that two points have conjugate
geometrically prime-to-\(p\) sections. A map to a curve
on which the sections distinguish points puts the two points
in the same fibre. How does one tell the sheets apart?
Theorem~\ref{thm-charp-fg} gives injectivity for all the
hyperbolic curves below. Here we retain the direct proofs
because they describe the auxiliary covers and the roles
of ramification and stabilizers. Each proof uses only the
section and cover comparisons leading up to it.

\subsection{The two inductions for cyclic covers}
\label{sec:iiib-cyclic-induction}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-cyclic-induction}\ignorespaces
Let \(K\) be finitely generated over \(\F_p\) and \(C/K\)
smooth, proper and geometrically connected of genus at least
two. Suppose \(C\) admits geometrically a cyclic Galois map of
degree \(n>1\) prime to \(p\) onto a curve of genus zero.
Then the geometrically prime-to-\(p\) sections distinguish
rational points on \(C\) and on every hyperbolic open
subcurve.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.22--A.23, pp.~24--28]{IIIB149Push}.
Compare the two-branch construction in Poonen
\cite[\S3.2]{IIIBPoonenLow}. Here one must still separate
points above a specified value, including at a partially
ramified fibre.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-cyclic-induction:proof}\ignorespaces
Work first over finite fields and prove the assertion over
every finite extension. Make such extensions as needed to
define the action, its quotients, the branch points, roots
of unity and chosen lifts. At each lifting use the same path
for both points as in Proposition~\ref{prop:iiib-lift-images}.
We induct on the degree. Degree two is
Proposition~\ref{prop:iiib-two-projections}.

\emph{Coprime factors.}
Suppose \(n=ab\), with \(a,b>1\) coprime. Take the two
intermediate curves of degrees \(a,b\) over the line.
If one is rational, the original curve is a cyclic cover
of it of smaller degree. Otherwise the two points have
equal images on each intermediate curve. In genus at least
two this follows by induction. In genus one the map from
\(C\) is ramified by Riemann--Hurwitz and Galois, so a
branch fibre has a common index greater than one and
Proposition~\ref{prop:iiib-one-divisible} applies.

The compositum of the two intermediate fields is the
original field. At any pair of geometric points over a
common value the completed local product is given by
\(u^{e_a}=v^{e_b}\), after absorbing units, with
\(e_a\mid a,\ e_b\mid b\). Since the exponents are
coprime its normalization has a single point there, with
\(u=s^{e_b}, v=s^{e_a}\). Indeed these powers generate
the field of Laurent series over the field of series
in \(s^{e_a e_b}\), by B\'ezout, and the parameter is
integral. There is only one branch since its degree over
that field is already \(e_a e_b\). Thus the two projections
separate points even at a common branch value.

\emph{Full ramification at prime-power degree.}
Now \(n=\ell^j\) for a prime \(\ell\). Write \(y^n=c(x)\)
geometrically and let \(C_0\) be the degree-\(\ell\)
intermediate cover of the line, possibly \(C\) itself.
At a place where \(c\) has valuation \(v\), the index
on \(C\) is \(n/\gcd(n,v)\), by extracting roots in the
completed local field. Thus the branch values of \(C_0\)
are exactly the values of full index \(n\) on \(C\).
Writing \(r\) for their number gives
\[
                g(C_0)=(\ell-1)(r-2)/2.
\]
If \(C_0\) is rational, \(C_0\ne C\) and \(C\to C_0\) has smaller degree
and we are done. Otherwise there are at least three
full-index values, at least four if \(\ell=2\).

\emph{The base coordinate before the second induction.}
We prove for all such covers of this degree that the two
points have the same image on the line. For odd \(\ell\),
put three full-index values at \(0,1,\infty\) and use
\[
                      H:\ z^\ell=x(x-1).
\]
Its genus is \((\ell-1)/2\) and \(z\) gives a separable
double map to the line. In genus at least two use
Proposition~\ref{prop:iiib-two-projections} for odd \(p\)
and the Cartier calculation in
Proposition~\ref{prop:iiib-one-divisible} for \(p=2\).
For \(\ell=2\) use the genus-one double cover \(H\) of
the line branched at four of the full-index values.

In each case a component \(V\) of the normalized product
of \(C\) and \(H\) is cyclic \'etale of degree one or
\(\ell\) over \(C\), by cancellation of the tame index
\(\ell\). This allows \(H=C_0\). Lift the points to \(V\).
If \(g(H)\ge2\) the preceding argument gives equal images
on \(H\). If \(g(H)=1\), including the case \(\ell=3\),
the map \(V\to H\) is cyclic of degree \(n\) or
\(n/\ell\) and must be ramified since \(g(V)\ge2\).
Use Proposition~\ref{prop:iiib-one-divisible} again.
Thus their \(x\)-coordinates are equal. This argument
depends only on the induction for smaller degrees, and
so is available also for other covers of degree \(n\).

\emph{Decreasing the number of full-index values.}
Induct now on \(r\) at fixed \(n\), the case \(g(C_0)=0\)
having already been treated. Choose two full-index values
\(a_1,a_2\), put \(u=\operatorname{ord}_{a_1} c\) and choose
a rational function \(b\) with divisor \(u(a_1-a_2)\).
The cyclic cover \(B:v^n=b(x)\) is a line, totally ramified
at the two chosen values. Its field is disjoint from that
of \(C\) over the base field of functions. Otherwise their
unique subfields of degree \(\ell\) would agree, yet one has
just two branch points and the other has at least three.
Thus the normalization \(V\) of their product is connected
and cyclic \'etale of degree \(n\) over \(C\).

Let \(T\) have equation \(w^n=c/b\), with \(w=y/v\).
The valuation at \(a_1\) becomes zero. The index at \(a_2\)
can drop or stay full, and all other indices are unchanged.
Some other full-index value remains, so \(T\) has degree
\(n\), with strictly fewer full-index values. Moreover the
invertible change of generators
\[
                  (y,v)\longmapsto(v,y/v)
\]
identifies \(V\) with the normalization of the product of
\(B\) and \(T\) over the line. The maps to both factors are
cyclic of degree \(n\).

If the original points are different, their common base value
is neither \(a_1\) nor \(a_2\), since a full-index fibre has
one point. Lift the pair to \(V\). Apply the base coordinate
argument to \(V\to B\). For the second projection, if
\(g(T)\ge2\) use the induction on \(r\) for \(T\).
In genus one \(V\to T\) has index \(n\) above each point
over \(a_1\), so use the divisible fibre criterion. In
genus zero apply the base coordinate argument to \(V\to T\).
Both projections therefore agree on the pair. Away from
\(a_1,a_2\) the product is \'etale over \(T\), hence already
normal. This includes the common base value, even if it is
a branch value of partial index. Thus the lifts are equal,
proving the assertion.

For \(K\) finitely generated, spread the tame cyclic action
and use the proper specialization argument after
Proposition~\ref{prop:iiib-two-projections}, including
the final passage to an open subcurve.
\end{proof}

For instance, take \(n=8\) in odd characteristic and
exponents \((1,1,1,1,4)\) at five distinct places,
as in the example accompanying
\cite[A.23]{IIIB149Push}. The sum is zero modulo eight.
Removing the first exponent by means of the second gives
\((0,2,1,1,4)\). The sum of \(8-\gcd(8,v)\) changes
from \(32\) to \(24\), so the genus drops from nine to
five. Only two exponents remain odd. The quadratic
intermediate curve for \(T\) is therefore rational, and
the next step uses degree four.

\subsection{Characters at a branch point}
\label{sec:iiib-fibre-characters}

\begin{corollary}
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-abelian-induction}\ignorespaces
The conclusion of Proposition~\ref{prop:iiib-cyclic-induction}
holds for a geometrically Galois cover of a genus-zero curve
with any finite abelian group of order prime to \(p\).
\end{corollary}
\sourcecredit{GPT-6 Astra \cite[A.24, p.~28]{IIIB149Push}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-abelian-induction:proof}\ignorespaces
As before we can work over finite fields, defining all
quotients after a finite extension. Induct on the order of
the group \(G\). For each nontrivial character \(\chi\)
of \(G\), the curve \(C_\chi=C/\ker\chi\) is cyclic over
the common base. A rational \(C_\chi\) gives the result
by induction for \(C\to C_\chi\). In genus at least two
use Proposition~\ref{prop:iiib-cyclic-induction} on
\(C_\chi\). In genus one the Galois map \(C\to C_\chi\)
is ramified, so Proposition~\ref{prop:iiib-one-divisible}
applies.

Thus in the remaining cases points \(P,Q\) with conjugate
sections have equal images on every \(C_\chi\), hence on
\(C/G\). Write \(Q=gP\) and let \(I\) be the stabilizer
of \(P\). Equality on \(C_\chi\) says precisely
\[
                        g\in(\ker\chi)I .
\]
Use just the characters trivial on \(I\). Each kills the
class of \(g\) in \(G/I\), and these characters separate
points by the decomposition of a finite abelian group into
cyclic factors. Thus \(g\in I\), even in a ramified fibre.
\end{proof}

\subsection{A double quotient and three cubic quotients}
\label{sec:iiib-fibre-symmetric}

For a nonabelian group the stabilizer need not be normal.
The following example uses all conjugates of one subgroup.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-fibre-symmetric}\ignorespaces
Let \(p\nmid6\) and keep the field and the curve of
Proposition~\ref{prop:iiib-cyclic-induction}. Replace the
cyclic action by a faithful geometric \(S_3\)-action with
genus-zero quotient. Suppose the quotient by a transposition
has genus at most two. Then the geometrically prime-to-\(p\)
sections distinguish rational points on the curve and on
every hyperbolic open subcurve.
\end{proposition}
\sourcecredit{GPT-6 Astra \cite[A.26, p.~84]{IIIB149Push},
including the branch cycles below.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-fibre-symmetric:proof}\ignorespaces
Reduce to finite fields as above. Write \(B=C/A_3\)
and \(H_s=C/\langle s\rangle\) for the three transpositions
\(s\). The latter curves are isomorphic by conjugation.
If one of these four quotients is rational, the map to it
is cyclic and Proposition~\ref{prop:iiib-cyclic-induction}
applies. For any quotient of genus one apply
Proposition~\ref{prop:iiib-one-divisible} as above.
In higher genus \(B\) has a double map to the common base.
Each \(H_s\) of genus two also has a double map to a line,
given by its canonical system. Use
Proposition~\ref{prop:iiib-two-projections} on these curves.

It remains to distinguish \(P,Q\) with equal images on
all four curves. The stabilizer of \(P\) is cyclic by
tameness. If it is nontrivial, it is one of the four
subgroups just used, and the fibre through \(P\) in the
corresponding quotient map consists of \(P\) alone. For
trivial stabilizer the unique element taking \(P\) to \(Q\)
lies both in \(A_3\) and in a transposition subgroup, hence
is the identity.
\end{proof}

Here is a case where all four quotients have genus two.
Let \(a,b\) count the branch values with inertia generated
by a transposition and by a three-cycle, respectively.
In the regular action the two contributions to the different
are \(3,4\). On the two letters of the sign quotient they
are \(1,0\), and on the three cosets of a transposition
subgroup they are \(1,2\). Thus
\[
 g(C)=-5+3a/2+2b,\qquad g(B)=(a-2)/2,\qquad
 g(H_s)=-2+a/2+b .
\]
Take \(a=6,b=1\), so \(g(C)=6\). The tuple
\[
          (12),(12),(12),(12),(12),(23),(132)
\]
generates \(S_3\) and has product one, composing from right
to left. By Mich\`ele Raynaud's prime-to-\(p\)
presentation \cite[XIII, Corollary~2.12, pp.~290--292]{SGA1},
one can prescribe these inertia images on a projective line
punctured at seven distinct geometric points over
\(\overline{\F}_p\). Taking the smooth compactification
and descending the finite data to a finite field gives the
example in every indicated characteristic.

\subsection{The centralizer of a point in the orbifold group}
\label{sec:iiib-orbifold}

For a Galois covering the ambiguity left by the map to the
base lies in one orbit of the deck group. At a ramified
point one must allow the stabilizer. The following argument
recovers precisely this stabilizer from the point section.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-orbifold}\ignorespaces
Let \(f:C\to B\) be a geometrically Galois covering of degree
prime to \(p\) between smooth proper geometrically connected
curves over a finite field \(k\) of characteristic \(p\),
with \(g(C)\ge2\). Suppose that over each finite extension
of \(k\) any two points of \(C\) with conjugate geometrically
prime-to-\(p\) sections have the same image on \(B\).
Then such points coincide.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29l, pp.~115--117]{IIIB149Push} and
\cite[A.56, p.~60]{IIIBQuartic}. The geometric input is
Boggi and Zalesskii \cite[Definition~1.1 and Lemma~3.1,
pp.~1 and 7--8]{IIIBOrbifold}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-orbifold:proof}\ignorespaces
We may extend the constants finitely at any step. Define
the entire deck group \(G\) over \(k\), and write \(\Delta\)
and \(\Pi\) for the geometric prime-to-\(p\) group of \(C\)
and the arithmetic group fitting into
\[
         1\longrightarrow\Delta\longrightarrow\Pi
                    \longrightarrow G_k\longrightarrow1 .
\]
The constant-field group is kept in full.

\emph{The geometric group of the covering curve.}
Fix a representative \(s_P\) for a rational point \(P\).
First we prove
\[
                     C_\Delta(s_P(G_k))=1.
\]
If \(h\ne1\) centralized the section, choose an open
characteristic subgroup \(N\) of \(\Delta\) with
\(h\notin N\). Such subgroups are cofinal by finite
generation. Put \(M=\langle h,N\rangle\). It is open,
is stable under \(s_P\), and \(M/N\) is cyclic. The
subgroup \(M s_P(G_k)\) defines a pointed connected
\'etale cover \(D\) with geometric prime-to-\(p\)
fundamental group \(M\).
Indeed, any normal subgroup of \(M\) of finite index
prime to \(p\) contains a subgroup normal in \(\Delta\)
of such index. Intersect first with \(N\), then take all
conjugates in \(\Delta\). The quotient of \(N\) embeds in
a finite product of groups of order prime to \(p\), and
\(\Delta/N\) also has order prime to \(p\).

Now \(h\) survives in \(M^{\mathrm{ab}}\) by the quotient
\(M/N\), and its class is fixed by \(G_k\). This contradicts
\[
     (M^{\mathrm{ab}})^{G_k}
        =\left(\prod_{\ell\ne p}T_\ell J_D\right)^{G_k}=0.
\]
For the Abel map see \cite[Proposition~9.1 and Lemmas~9.2--9.3,
pp.~30--31]{MilneJacobian}. Each fixed Tate module vanishes
by finiteness of \(J_D(k)\), or by the absolute value
\(\sqrt{\#k}\) of each Frobenius root
\cite[II, Theorem~1.1, pp.~75--78]{c3-MilneAV2008}.
The argument works after every finite extension.

There is also a direct proof from the uniqueness in
Proposition~\ref{prop-charp-covering}. Take the pointed
cover defined by \(N s_P(G_k)\) and extend constants
to make the deck group constant. The chosen point above
\(P\) and its translate by \(hN\) have equal lifted
sections, since conjugation by \(h\) fixes \(s_P\).
By Lemma~\ref{lem-charp-kummer} their difference is
\(p\)-primary in the Jacobian. Uniqueness for the pair
\(P,P\) forces the translate to be the original lift,
so \(h\in N\).

\emph{Keeping the ramification downstairs.}
Remove the branch values \(b\) from \(B\) and their
inverse images from \(C\). In the geometric prime-to-\(p\)
group of the punctured base kill the closed normal
subgroup generated by \(x_b^{e_b}\), where \(x_b\) generates
inertia and \(e_b\) is the common index above \(b\).
Denote the quotient by \(\Gamma\), and perform the same
operation in the geometrically prime-to-\(p\) arithmetic
group to obtain \(\Gamma_k\). Arithmetic conjugation permutes
the relations up to conjugacy and unit powers. We have
\[
\begin{aligned}
 1&\longrightarrow\Delta\longrightarrow\Gamma
                    \longrightarrow G\longrightarrow1,\\
 1&\longrightarrow\Gamma\longrightarrow\Gamma_k
                    \longrightarrow G_k\longrightarrow1,\\
 1&\longrightarrow\Pi\longrightarrow\Gamma_k
                    \longrightarrow G\longrightarrow1 .
\end{aligned}
\]
Indeed, before filling, the covering is a \(G\)-torsor
and the geometric kernel has its full prime-to-\(p\)
topology by the same intersection argument. The conjugates
of \(x_b^{e_b}\) generate precisely the inertia groups
to be killed on the punctured covering curve, one for
each puncture. Their normal closure there is already
normal downstairs since we fill every puncture.
The image \(I_R\) of inertia at \(b=f(R)\) has order
\(e_b\) and maps isomorphically to the stabilizer of \(R\)
in \(G\).

By Mich\`ele Raynaud's presentation
\cite[XIII, Corollary~2.12, pp.~290--292]{SGA1},
\(\Gamma\) is the pro-\(\mathcal S\) completion of
\[
 \left\langle a_i,b_i,x_b\mid
    \prod_{i=1}^{g(B)}[a_i,b_i]\prod_b x_b=1,\quad
                       x_b^{e_b}=1\right\rangle ,
\]
where \(\mathcal S\) consists of all finite groups of
order prime to \(p\). This class is closed under subgroups,
quotients and extensions. The discrete orbifold group is
hyperbolic since
\[
 2g(B)-2+\sum_b(1-e_b^{-1})=(2g(C)-2)/|G|>0 .
\]
It maps onto \(G\) with the full order on every cone
generator. Its kernel is therefore a torsion-free normal
surface group. Indeed the associated topological covering
has trivial stabilizers above every cone point. This gives
the normal subgroup with quotient in \(\mathcal S\) required
in \cite[Lemma~3.1]{IIIBOrbifold}.

Distinct conjugates of the cone groups have trivial
intersection, and each is self-normalizing. Every nontrivial
finite subgroup of \(\Gamma\) lies in a unique such group.
In the unramified case there is no nontrivial finite subgroup.
Here is a way to see the finite-group step of that lemma
using just part~(i) and the prime-order case of part~(ii).
Each nonidentity element of a finite subgroup \(Z\) normalizes
a subgroup of prime order in its cyclic group. That subgroup
lies in a unique cone group, so the element normalizes,
and hence belongs to, this cone group. The nontrivial
intersections \(A\) of \(Z\) with cone groups thus partition
\(Z\setminus\{1\}\) after deletion of the identity. Each
satisfies \(N_Z(A)=A\) by uniqueness. For \(Z\ne1\), summing
over representatives of their \(Z\)-conjugacy classes gives
\[
             1-\frac1{|Z|}
                =\sum_{[A]}\left(1-\frac1{|A|}\right).
\]
Each summand is at least \(1/2\), so there is only one,
and \(|A|=|Z|\).

\emph{Arithmetic normalizers.}
For a ramification point \(R\), make \(R\) rational and
adjoin the \(e_b\)-th roots of unity to the constants.
Choose compatible paths. The local tame decomposition
group at \(b\), after passage to the quotient, satisfies
\[
 D_R=I_R\,s_R(G_k),\qquad D_R\cap\Pi=s_R(G_k),\qquad
                   N_{\Gamma_k}(I_R)=D_R .
\]
Indeed, the local group maps onto \(G_k\) with kernel
\(I_R\). The subgroup on the chosen sheet also maps onto
\(G_k\) since \(R\) is rational. Filling upstairs gives
the actual point section in \(\Pi\). As \(I_R\) injects
into \(G\), the displayed intersection follows. Inertia
commutes with this section by the tame cyclotomic action.
Finally, any normalizing element differs from an element
of \(D_R\) with the same \(G_k\)-image by a geometric
normalizer, hence by inertia. Conjugating these formulas
by an element of \(\Gamma\) replaces \(R\) by its deck
translate and changes the path. This describes every
conjugate cone group.

\emph{The stabilizer.}
Take \(P,Q\) with conjugate sections. By hypothesis
\(Q=gP\) for some \(g\in G\). Suppose \(P\ne Q\).
A lift of \(g\) in \(\Gamma\) carries the point section
at \(P\) to one at \(Q\). Adjust it by \(\Delta\) to
obtain \(\gamma\) centralizing \(s_P(G_k)\). Now
\[
                      Z=C_\Gamma(s_P(G_k))
\]
injects into \(G\) by the first step, and contains
\(\gamma\ne1\). Hence it lies in a unique cone group
\(I\). Conjugation by the section preserves \(I\) by
uniqueness. Choose \(R\) representing \(I\) as above
and extend constants to \(L\) to split the local data.
The arithmetic normalizer formula gives
\[
      s_P(G_L)\ \subseteq\ D_R\cap\Pi_{C_L}=s_R(G_L),
\]
where the groups on the right are taken over \(L\).
Both sections project isomorphically to \(G_L\).
Thus the hypothesis over \(L\) gives \(f(P)=f(R)\).
In particular \(P\) is ramified.

Choose inertia at \(P\) with the path giving our original
\(s_P\). After a further finite extension \(L'/L\) it
centralizes \(s_P(G_{L'})\). The centralizer of this
restricted section still injects into \(G\). It contains
both \(I_P\) and \(\gamma\), so it equals \(I_P\) by
the finite-subgroup assertion. Its image is precisely
the stabilizer of \(P\). Thus \(gP=P\), a contradiction.
\end{proof}

\begin{corollary}
\leavevmode\clubpenalty=10000\relax\label{cor:iiib-orbifold}\ignorespaces
Let \(C\) be a proper hyperbolic curve as above. Its
geometrically prime-to-\(p\) sections distinguish points
over every finite extension in either of the following
cases.
\begin{enumerate}
\item The quotient \(B\) has genus one, or has genus at
least two and its own sections distinguish points over
every finite extension.
\item The quotient \(B\) has genus zero and the geometric
deck group is solvable. In characteristic two this covers
every group of odd order.
\end{enumerate}
The conclusions for geometric covers of curves of genus
one or zero, with the respective group hypotheses, hold
over any field finitely generated over \(\F_p\), and
also for hyperbolic open subcurves of \(C\).
\end{corollary}
\sourcecredit{GPT-6 Astra
\cite[A.29l, pp.~115--117]{IIIB149Push}.
For the final group-theoretic implication in characteristic
two we use Feit and Thompson \cite[Chapter~I, \S1,
p.~775]{IIIBOddOrder}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor:iiib-orbifold:proof}\ignorespaces
In genus one Riemann--Hurwitz forces ramification. Choose
a prime dividing the common index of one branch fibre.
Proposition~\ref{prop:iiib-one-divisible} gives equality
of the images, without any condition on the \(p\)-rank
or commutativity of the deck group. In higher genus we
have equality of the images by functoriality and the
hypothesis on \(B\). Apply Proposition~\ref{prop:iiib-orbifold}.

For a solvable group \(G\) over a genus-zero base, induct on
\(|G|\). A simple solvable group is cyclic of prime order,
so Proposition~\ref{prop:iiib-cyclic-induction} starts the
induction. Otherwise choose a nontrivial proper normal
subgroup \(N\) and form \(Y=C/N\) after extending constants.
If \(g(Y)\ge2\), use induction on \(Y\to B\) with group
\(G/N\) and then the first case on \(C\to Y\). In genus
one use that case directly. If \(Y\) has genus zero,
apply induction to \(C\to Y\) with group \(N\).

Over a finitely generated field define the action and
quotient after a finite extension and spread them with
the two distinct sections. Shrink the base to keep the
curves smooth, the sections disjoint, the action faithful
and the genera constant. The group order is invertible,
so averaging makes the formation of the quotient commute
with passage to a closed fibre. The proper specialization
argument in the proof of Theorem~\ref{thm-charp-fg}
would give distinct points with conjugate sections on
this fibre. The finite-field result excludes this.
Conjugacy on an open subcurve would persist on its
compactification.
\end{proof}

The Galois hypothesis concerns the cover used in the
argument. Tameness of an arbitrary map does not put its
Galois closure in the prime-to-\(p\) class. Conversely,
this point-separation argument constructs no map to
a supersingular curve. It does not settle the separate
question of domination in
\S\ref{sec:iiib-low-quotient}.

\subsection{Three prescribed branch values}
\label{sec:iiib-triangle}

The indices \(2,3,r\) in
Proposition~\ref{prop:iiib-modular-pullback} occur also in
a direct proof of point separation. This time one needs
only a curve on which point sections separate, and the
auxiliary map need not be Galois.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-triangle}\ignorespaces
Over a finite field \(k\) of characteristic \(p\) let
\(C\to\mathbb P^1\) be geometrically Galois of order prime
to \(p\), with \(C\) proper hyperbolic. Write \(e_C(b)\)
for its common geometric ramification index at \(b\).
Suppose that after a finite extension there is a finite
separable map \(H\to\mathbb P^1\) from a smooth proper
geometrically connected curve such that
\begin{enumerate}
\item the geometric Galois closure has order prime to \(p\),
\item \(e_H(a/b)\mid e_C(b)\) for every geometric point
\(a\) above every \(b\),
\item \(H\) has genus one, or has genus at least two and
its geometrically prime-to-\(p\) sections distinguish its
points over every finite extension of its field of definition.
\end{enumerate}
Then the geometrically prime-to-\(p\) sections distinguish
points on \(C\) over every finite extension of \(k\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29m, pp.~118--120]{IIIB149Push}.
Compare the normalized pullback in Poonen
\cite[Lemma~2.1 and \S3.4]{IIIBPoonenLow}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-triangle:proof}\ignorespaces
Choose one component \(V\) of the geometric normalization of
\(C\times_{\mathbb P^1}H\). Its field is a compositum.
The completed tame extensions over \(\bar k((t))\) are
obtained by taking roots of \(t\), so the local index of
the compositum is
\(\operatorname{lcm}(e_C(b),e_H(a/b))=e_C(b)\).
Thus \(V\to C\) is \'etale. Its geometric Galois closure
is contained in the compositum with the Galois closure of
the auxiliary field, so has degree prime to \(p\) over \(C\).
On the other side \(V\to H\) is Galois with group a
subgroup of the original deck group.

Let \(P,Q\) have conjugate sections on \(C\). Extend
constants to define the component and the maps, and to
make a chosen lift of \(P\) rational. The path argument
in the proof of Proposition~\ref{prop:iiib-lift-images}
gives a lift of \(Q\) on this same component with conjugate
section. If \(g(H)\ge2\), their images on \(H\) agree by
hypothesis. If \(g(H)=1\), then \(g(V)\ge2\) by \'etaleness
over \(C\), so \(V\to H\) ramifies and
Proposition~\ref{prop:iiib-one-divisible} gives equality.
In either case \(P,Q\) have equal images on the line. This
holds over every finite extension, and
Proposition~\ref{prop:iiib-orbifold} now applies to \(C\).
In particular, we did not have to separate branches of the
normalization by their two projections.
\end{proof}

\begin{example}
\leavevmode\clubpenalty=10000\relax\label{ex:iiib-triangle}\ignorespaces
Suppose the common indices above three distinct geometric
values are divisible respectively by \(2,3,r\), where
\[
  r\in\{7,11,13,17,19,23,29,31,37\},\qquad
  p\nmid r(r^2-1)/2.
\]
We construct an auxiliary \(H_r\) for the proposition.
This includes nonsolvable covers, in each permitted
characteristic \cite[A.29m]{IIIB149Push}.

In \(G_r=\operatorname{PSL}_2(\F_r)\) take the images
of \(S,ST,T^{-1}\), where
\[
  S=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
  T=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
The three images have product one and orders
\(2,3,r\), since \(S^2=(ST)^3=-I\) and \(S(ST)=-T\).
The powers of \(T\) and their conjugates by \(S\) give
the upper and lower elementary matrices, which generate
by elimination. They are even commutators. For
\(a\in\F_r^\times\) with \(a^2\ne1\), the commutator
of \(\operatorname{diag}(a,a^{-1})\) with \(T^b\) is
\(T^{(a^2-1)b}\). Thus the nontrivial group \(G_r\)
is perfect.

Raynaud's presentation
\cite[XIII, Corollary~2.12]{SGA1} realizes the triple
on the line punctured at the three specified values.
The smooth compactification \(H_r\) of the resulting
connected \(G_r\)-cover has precisely these indices.
Since \(|G_r|=r(r^2-1)/2\), Riemann--Hurwitz gives
\[
                 g(H_r)=1+(r^2-1)(r-6)/24 .
\]
Let \(B_r\) be the stabilizer of infinity on
\(\mathbb P^1(\F_r)\). Its upper unipotent subgroup has
order \(r\), with cyclic quotient of order \((r-1)/2\).
Set \(X_r=H_r/B_r\). In the coset action of degree \(r+1\)
the three permutations are
\[
 u\longmapsto -1/u,\qquad
 u\longmapsto -1/(u+1),\qquad
 u\longmapsto u-1.
\]
The first has \(f_2\) fixed points, where \(f_2=2\) for
\(r\equiv1\bmod4\) and zero otherwise. The second fixes
the roots of \(u^2+u+1\), so \(f_3=2\) for
\(r\equiv1\bmod3\) and zero otherwise. All other cycles
of these permutations have length two and three respectively.
The third has one fixed point and one \(r\)-cycle.
Consequently the three cycle counts are
\[
              (r+1+f_2)/2,\quad (r+1+2f_3)/3,\quad 2 .
\]
Subtract each from \(r+1\) to obtain the three contributions
to the different of \(X_r\to\mathbb P^1\). This gives
\(g(X_r)=1+(r-11-3f_2-4f_3)/12\), hence
\[
\begin{array}{c|r|r|r|c}
 r&|G_r|&g(H_r)&|B_r|&g(X_r)\\ \hline
 7&168&3&21&0\\
 11&660&26&55&1\\
 13&1092&50&78&0\\
 17&2448&133&136&1\\
 19&3420&196&171&1\\
 23&6072&375&253&2\\
 29&12180&806&406&2\\
 31&14880&1001&465&2\\
 37&25308&1768&666&2
\end{array}
\]

In genus zero or one apply Corollary~\ref{cor:iiib-orbifold}
to \(H_r\to X_r\), using solvability of \(B_r\) in genus
zero. In genus two, \(p\ne2\) and the canonical map of
\(X_r\) is a double cover of a line. Apply
Proposition~\ref{prop:iiib-two-projections}, then
Corollary~\ref{cor:iiib-orbifold}. All the finite data
descend to a finite field. Thus \(H_r\) has the required
point separation over every further finite extension.

At \(r=7\) one can use just \(U=\langle T\rangle\).
Its normalizer is \(B_7\) since \(U\) has a unique fixed
point on the projective line and is normal in \(B_7\).
On \(H_7\), a point fixed by \(U\) lies above the third
branch value. In that fibre the fixed cosets in \(G_7/U\)
are exactly \(N_{G_7}(U)/U\), three in number. Thus
\[
      4=7\bigl(2g(H_7/U)-2\bigr)+3\cdot6 ,
\]
so the quotient is rational and
Proposition~\ref{prop:iiib-cyclic-induction} suffices.

The last column agrees with the genus of \(X_0(r)\),
before the Fricke quotient used in
\S\ref{sec:iiib-modular-pullback}. This explains the
shorter list here. The construction
uses only a generating triple and the prime-to-\(p\)
presentation. It requires no reduction of a modular model.
For these three divisibilities the conclusion on \(C\)
extends to finitely generated fields over \(\F_p\).
Define the action and marked fibres after a finite extension
of the ground field. Spread and shrink as in
Corollary~\ref{cor:iiib-orbifold}, keeping the three values
distinct and all stabilizers on the marked fibres unchanged.
This is possible by spreading the finitely many distinct
geometric points on those fibres and the permutations of
them. The finite-field argument applies on the closed fibres.
The conclusion on any hyperbolic open subcurve follows by
compactification.
\end{example}

\paragraph{The point question and the construction of covers.}
In \cite[A.30, pp.~120--121]{IIIB149Push} the remaining
point question included characteristic-two hyperelliptic
curves and nonsolvable covers of a line with no given
divisibility of branch indices. It is answered for both,
and for arbitrary proper hyperbolic curves over finite fields,
by Theorem~\ref{thm-charp-finite} with \(\Sigma\) all primes
other than \(p\). The short proof after
Lemma~\ref{lem-charp-evaluation} uses no map to a curve
of smaller genus. Theorem~\ref{thm-charp-fg} also treats
the corresponding open curves and finitely generated fields.

What remains specific to the arguments here is the
construction of the auxiliary covers. For example, the
tame map in \cite[Theorems~1.2, 1.5 and~9.3(b)]{IIIBKLW}
has local indices prime to \(p\). This condition on
each inertia group gives no such condition on the order
of the group they generate. Even for a closure of order
prime to \(p\), passage from the original curve to the
Galois closure may ramify. Write the original curve as
the quotient of the Galois closure by a subgroup \(J\).
At a geometric point of the closure with inertia \(I\)
over the line, the inertia over the original curve is
\(J\cap I\). In Proposition~\ref{prop:iiib-triangle}
it was the divisibility on \emph{every} sheet that
made the normalized pullback \'etale.

\section{Covers of a genus-one curve}
\label{sec:iiib-elliptic-covers}

Corollary~\ref{cor:iiib-orbifold} settles the point
question of cote~149 \cite[scans~35--36]{GrothCote149}
for a curve with a geometric Galois map of order prime
to the characteristic to a genus-one curve. Which maps
of curves distinguish the points in a single fibre?
We give two constructions for abelian groups. In the
first, two reflections separate the sheets when there
are just two branch values, both totally ramified.
Cancelling ramification then reduces more complicated
branch sets to this case and to double covers. The second uses
divisors on the elliptic curve to treat many fibres
at once. For an ordinary elliptic quotient in
characteristic two, we study differences in the Prym
and then combine the two constructions in
Section~\ref{sec:iiib-cubic-reflections}. A third
branch point will supply the ramification needed
to use both reflection quotients.

\subsection{Reflections and cancellation of two branch values}
\label{sec:iiib-branch-pair}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-branch-pair}\ignorespaces
Let \(K\) be finitely generated over \(\F_p\), with
\(p\ne2\). Suppose a smooth proper geometrically connected
curve \(C/K\) of genus at least two admits geometrically
a faithful action of a finite abelian group of order prime
to \(p\), of exponent dividing \(120\), with quotient of
genus one. The geometrically prime-to-\(p\) sections
distinguish the rational points of \(C\) and of every
hyperbolic open subcurve.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.27, pp.~85--87]{IIIB149Push}.
Compare the use of two branch values over the line in
Poonen \cite[Lemma~2.1, Remark~2.2 and \S3.2]{IIIBPoonenLow}.
Here the base has genus one, and we must also control
the unramified characters.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-branch-pair:proof}\ignorespaces
Work first over finite fields and all their finite
extensions. We may always enlarge the constants to
define the geometric data. We call the genus-one
quotient \(E\) and choose an origin on it.
For any ramified Galois map to an elliptic curve of
degree prime to \(p\), points with conjugate sections have
equal images by Proposition~\ref{prop:iiib-one-divisible}.
Indeed at a branch value any prime dividing the common
index will do.

\emph{Two totally ramified values.}
Consider a cyclic cover \(B\to E\) of degree
\(n=3,4,5\) or \(8\), prime to \(p\), branched only
at \(A,A'\) with both indices \(n\). Its genus is \(n\).
Write
\[
 z^n=c,\qquad
 \operatorname{div}(c)=nD+u(A-A'),\qquad (u,n)=1.
\]
The two residues add to zero modulo \(n\).
With a half of \(A+A'\) as origin, inversion \(\iota\)
exchanges the two values. On \(\Pic^0(E)\) it acts by
\(-1\), so \(D+\iota^*D\) is principal. Choosing the
constant in a function \(h\) with this divisor gives
\(c\,\iota^*c=h^n\). Thus \(\iota\) lifts by
\(z\mapsto h/z\).

This lift \(\tau\) is an involution. Indeed
\(\iota^*h/h\) is constant with both square and \(n\)-th
power one. At any of the four fixed points \(S\) of
\(\iota\) we have \(S\notin\{A,A'\}\). Thus
\(v_S(h)=2v_S(c)/n\), an even integer. Inversion acts
by \(-1\) on the cotangent space there, so
\(\iota^*h/h\) has value \(1\) by the leading term.
This also rules out a lift of order four in the even
cases. With \(\delta\) a generator of the cyclic group
we have \(\tau\delta\tau=\delta^{-1}\).

Write \(H=B/\langle\tau\rangle\) and let \(f\) be the
number of fixed points of \(\tau\). Over each of the
four fixed points on \(E\), the action on the fibre
is \(j\mapsto a-j\) in \(\Z/n\), with \(a\) depending
on the fibre. Hence for odd \(n\) we have \(f=4\)
and \(g(H)=(n-1)/2\). For even \(n\) each contribution
is zero or two. Since
\[
            2n-2=2(2g(H)-2)+f ,
\]
the possibilities for \(n=4\) are \(f=2,6\), giving
genus two or one. A genus-two curve has its canonical
double map to the line, so
Proposition~\ref{prop:iiib-two-projections} applies.
For a genus-one quotient the double map is ramified,
so the elliptic comparison applies directly.

For \(n=8\) the same two fixed counts give genera four
and three. Replacing \(\tau\) by \(\delta\tau\) changes
\(a\) to \(a+1\) on each fibre. The two counts therefore
sum to eight. Choose the reflection with six fixed points,
so \(H\) has genus three. On \(B/\langle\delta^4\rangle\)
the induced reflection acts by the same formula modulo
four, giving two fixed points exactly when \(a\) is
even. It too has six fixed points. Its quotient thus has
genus one by the degree-four case. The map from \(H\)
to this quotient has degree two since \(\delta^4\) commutes
with \(\tau\) and is outside \(\langle\tau\rangle\).
Proposition~\ref{prop:iiib-two-projections} applies to
this double cover.

Let \(b:B\to H\) denote the chosen quotient. We have
proved that a pair \(P,Q\) with conjugate sections has
equal images under \(b\), under \(b\circ\delta\) and on
\(E\). If the two points were distinct their common value
on \(E\) would be unramified and
\[
             Q=\tau P=\delta^{-1}\tau\delta P
               =\delta^{-2}\tau P .
\]
This would make the nonidentity \(\delta^2\) fix \(Q\)
on a free fibre.

\emph{More branch values.}
Now let \(C\to E\) be cyclic of one of these four degrees,
with arbitrary ramification. For degrees three and five
induct on the number of branch values. There are at least
two since the nonzero Kummer residues sum to zero.
For degrees four and eight count only the values of full
index \(n\). These are the odd residues, so their number
is even. If there are none, the quadratic intermediate
curve is unramified over \(E\), hence elliptic. The
remaining map has degree two or four. Degree two follows
from Proposition~\ref{prop:iiib-two-projections}, and
we treat degree four before degree eight.

Select two full-index values \(A,A'\), writing \(c_0\)
for a Kummer function of \(C\) and \(u\) for its residue
at \(A\). Make the preceding auxiliary \(B\) for these
two values, with residues \(u,-u\). Indeed one can
choose \(D\) such that \(nD+u(A-A')\) is principal
by divisibility on \(\Pic^0(E)\)
\cite[I, Theorem~7.2 and Remark~7.3]{c3-MilneAV2008}.
In prime degree we have already dealt with two branch
values, so the two fields have different branch sets.

In degrees four and eight we need distinct quadratic
subfields. With origin \(O\), twist \(c\) by functions
of divisor \(n(T-O)\) for \(T\in E[n]\). They preserve
the residues. Their square classes give all four
unramified quadratic characters. Indeed the class of
half the divisor is \([n/2]T\), and
\([n/2]:E[n]\to E[2]\) is onto. A function with even
divisor is a square precisely when that half is
principal, since the constants are algebraically closed.
At most one of the four choices of quadratic character
makes the two quadratic subfields agree.

In each case the two cyclic extensions are linearly
disjoint. In the even cases a nontrivial intersection
would contain their common quadratic subfield. Their
compositum gives a connected cyclic \'etale cover
\(V\to C\) of degree \(n\), by the local index test
at \(A,A'\). Let \(Y\) be the curve defined by an
\(n\)-th root of \(c_0/c\) in the compositum.
Replacing the two Kummer characters by the auxiliary
character and their ratio is a change of basis over
\(\Z/n\). Thus \(Y\to E\) still has degree \(n\) and
the fields of \(B,Y\) generate that of \(V\).

The ratio loses the branch at \(A\). In prime degree
every value other than \(A,A'\) keeps its residue, so
the ratio remains ramified and the branch count drops.
In degrees four and eight the residue at \(A'\) is now
even. It can still give index two, or even four when
\(n=8\). The number of full-index values drops by two.

If two distinct points of \(C\) have conjugate sections,
their common image on \(E\) avoids \(A,A'\). Lift the
pair to \(V\) with conjugate sections by
Proposition~\ref{prop:iiib-lift-images}. Their images in
\(B\) agree by the two-value case. For \(g(Y)\ge2\)
their images in \(Y\) agree by induction. For \(g(Y)=1\)
use the elliptic comparison, since \(V\to Y\) has index
\(n\) over the points above \(A\). A genus-zero \(Y\)
is impossible by Riemann--Hurwitz. Away from the two
chosen values \(B\to E\) is \'etale, so
\(B\times_E Y\) is smooth there and agrees with its
normalization \(V\). The two equalities therefore
identify the lifts, a contradiction.

\emph{All characters.}
Since \(120=8\cdot3\cdot5\), any remaining cyclic
degree dividing \(120\) is a product of coprime
smaller degrees. Induct on the number of factors.
For the corresponding two intermediate curves use
induction in genus at least two and the elliptic
comparison in genus one. The two projections separate
points by the coprime local indices in the proof of
Proposition~\ref{prop:iiib-cyclic-induction}.
For an abelian group take the cyclic character quotients.
Each has positive genus since it maps separably to \(E\).
Use the cyclic result or the elliptic comparison on
each, then apply the characters of the quotient by
the stabilizer as in Corollary~\ref{cor:iiib-abelian-induction}.
Finally the specialization argument of
Corollary~\ref{cor:iiib-orbifold} applies with this
fixed group and quotient genus. An open subcurve maps
to its compactification, which proves the last assertion.
\end{proof}

\subsection{Divisors on a coset of torsion points}
\label{sec:iiib-divisor-coset}

Instead of choosing a second branch value, we can make
many copies of each one. The device is multiplication
on the elliptic curve, as in Poonen
\cite[\S3.1, p.~4]{IIIBPoonenLow}. The question here is
how to represent the original covering character by
characters of curves on which we can distinguish points.
A second difference on a row of torsion points supplies
the required principal divisors.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-divisor-coset}\ignorespaces
In Proposition~\ref{prop:iiib-branch-pair} one can omit
the restriction on the exponent. The following construction
also works in characteristic two when the genus-one
quotient is supersingular. In both cases the group is
abelian of order prime to \(p\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29, pp.~90--93, (A.16)--(A.21)]{IIIB149Push}.
The distinction between an unramified pullback and the
possibly singular fibre product is the one in
\cite[Lemma~2.1 and Remark~2.2]{IIIBPoonenLow}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-divisor-coset:proof}\ignorespaces
As before we start over a finite field and extend
constants as necessary. First suppose \(C\to E\) is
cyclic of degree \(n>1\), with equation \(z^n=c\).
It is ramified by Riemann--Hurwitz. Put
\[
 N=\begin{cases}2n& p\ne2,\\ n& p=2.\end{cases}
\]
Pull back by \([N]:E'\to E\), where \(E'\) is another
copy of \(E\). This is an \'etale torsor under
\((\Z/N)^2\) after extending constants
\cite[I, Theorem~7.2 and Remark~7.3]{c3-MilneAV2008}.
Choose one connected geometric component \(C'\) of
the pullback. It is an \'etale Galois cover of \(C\)
under its stabilizer, since translations act transitively
on the whole fibre and a translation carrying two points
of this component to one another preserves it.
The degree over \(E'\) may drop. We still have
\(z^n=c'=[N]^*c\). Each branch value lifts to a coset
of \(E'[N]\), with the same nonzero valuation residue
\(a\bmod n\) at every point. At each of these points
the local index on \(C'\) is \(n/\gcd(n,a)\), by
extracting an \(n\)-th root of the unit in the completed
local field. This calculation holds on every component.

\emph{The principal divisors.}
Take a basis \(d,d_2\) of \(E'[N]\). Write \([x]\) here
for a prime divisor on \(E'\). In a row \(x_i=x+id\)
put \(q_i=i(i-1)/2\). We have
\[
 q_{i+N}-q_i=Ni+N(N-1)/2\equiv0\pmod n,\qquad
 q_{i-1}-2q_i+q_{i+1}=1 .
\]
Thus in divisors modulo \(n\),
\[
 \sum_{i\bmod N} [x_i]=
 \sum_{i\bmod N}q_i\bigl([x_{i-1}]+[x_{i+1}]-2[x_i]\bigr).
\]
In particular the identity works for even \(n\) without
division by two in \(\Z/n\). Use \(x_i\) as origin.
The coordinate \(u\) of the inversion quotient with pole
divisor \(2[x_i]\) has the same value \(b\) at
\(x_i\pm d\). These points are distinct since \(N>2\).
Consequently the expression in parentheses is the
divisor of \(h=u-b\).

Sum over the \(N\) rows indexed by the second basis
vector, multiplying by an integer representative of \(a\).
Do this on each branch coset. Denote the resulting
functions by \(h_j\) and their integer coefficients by
\(c_j\). Omit terms with \(n\mid c_j\). We have
\[
 \operatorname{div}\left(c'\big/\prod_j h_j^{c_j}\right)
                 \equiv0\pmod n .
\]
At either zero of a term or at its pole, \(c_j\)
is an integer multiple of the residue representative on
that coset. This divisibility will control the inertia.

\emph{Curves from the individual terms.}
Choose \(w_j^n=h_j^{c_j}\). Let \(B_j\) be the
smooth proper curve with field obtained by adjoining
\(w_j\) to the function field of \(E'\). If
\(r=\gcd(n,c_j)\), \(m=n/r\), then its equation can
be taken to be \(s^m=h_j\). Indeed up to a constant
\(w_j^m=h_j^{c_j/r}\), and B\'ezout gives the change
of generator since \(\gcd(c_j/r,m)=1\). The simple
zeros give degree exactly \(m>1\).

For odd \(p\), write \(E'\) in the chosen coordinates
as \(v^2=R(u)\) with \(R\) a separable cubic
\cite[II, \S1, p.~47 and Theorem~2.4]{sel-MilneEC2}.
On \(B_j\) this gives
\[
                     v^2=R(s^m+b).
\]
The three roots of \(R\) are different from \(b\),
and \(p\nmid m\). Thus the polynomial is squarefree of
degree \(3m\). The genus is \((3m-\gcd(m,2))/2\ge2\),
counting the branch at infinity for odd \(m\).
Proposition~\ref{prop:iiib-two-projections} applies.

In characteristic two use the general Weierstrass
equation of the same reference. Inversion sends \(v\)
to \(v+a_1u+a_3\) over \(u\). If \(a_1\ne0\), setting
\(u=a_3/a_1\) gives a nonzero geometric point of order
two, excluded by supersingularity. Then \(a_1=0\)
and smoothness forces \(a_3\ne0\), since otherwise the
derivative of the cubic vanishes at some affine value
and the point there is singular. Scale \(u,v\) to make
\(a_3=1\) and translate \(u\) to remove the quadratic
term. Replacing \(u\) by an affine coordinate scales
\(u-b\) by a constant, absorbed into \(s\) after a
finite extension. In the resulting coordinates \(B_j\)
has equation
\[
            v^2+v=(s^m+b)^3+A(s^m+b)+B .
\]
Here \(m\) is odd. The right side has one pole of odd
order \(3m\). The different exponent is \(3m+1\), as
is seen from the change of the parameter
\(v/s^{(3m+1)/2}\) under \(v\mapsto v+1\). Thus
\(g=(3m-1)/2\). The differentials \(s^i ds\),
\(0\le i<g\), form a basis, since \(ds\) has order
\(3m-3\) at infinity and no affine zeros or poles.
Cartier kills the even indices and sends odd \(i\) to
\((i-1)/2\) \cite[\S2.2, p.~5]{IIIBAchterHowe}.
Its iterates vanish. Hence the \(2\)-rank is zero
\cite[Lemma~4.2.6 and Remark~4.2.9]{IIIBPries}.
Equivalently one can rule out a nonzero class of order
two by the logarithmic differential in the proof of
Proposition~\ref{prop:iiib-one-divisible}.
Equality of the sections up to geometric conjugacy now
forces the points to agree by the Abel map and
Lemma~\ref{lem-charp-kummer}.

\emph{The remaining character.}
Take the connected smooth normalization \(V\) in the
compositum of the chosen fields of \(C'\) and all the
\(B_j\) over \(E'\). This is abelian of exponent dividing
\(n\). At a point of residue \(a\) each auxiliary local
exponent is \(0,c_j\) or \(-2c_j\). Every auxiliary
index thus divides \(n/\gcd(n,a)\). There is no other
branching. Since the tame local index of the compositum
is the least common multiple, \(V\to C'\) is \'etale.
The geometric Galois closure over \(C\) has order
prime to \(p\). Indeed over \(C'\) take the compositum
of the conjugates of \(V\) under the group of \(C'/C\).
Its group over \(C'\) embeds in the product of their
groups, and the degree of \(C'\to C\) is prime to \(p\).

Let \(H\) be the intermediate curve defined by
\(w_H=z/\prod_j w_j\) over \(E'\). The \(n\)-th
power of \(w_H\) has divisor divisible by \(n\), so \(H\to E'\)
is unramified. It can have degree one. In all cases
\(H\) has genus one and \(V\to H\) has the same
nontrivial index as \(V\to E'\) over a branch value.
Thus Proposition~\ref{prop:iiib-one-divisible} gives
equality of images on \(H\) for any pair on \(V\)
with conjugate sections.

\emph{What the projections recover.}
Lift a pair with conjugate sections on \(C\) to one
pair \(P_V,Q_V\) on \(V\) as in
Proposition~\ref{prop:iiib-lift-images}. Their images
agree on all \(B_j\) and on \(H\), hence on \(E'\).
Write \(Q_V=gP_V\) with \(g\) in the geometric group
of \(V/E'\), and let \(I\) be the stabilizer of \(P_V\).
The characters on the chosen roots satisfy
\[
    \chi_z=\chi_H\prod_j\chi_j,\qquad
    \chi_H(I)=1,\qquad \chi_j(I)\subseteq\chi_z(I).
\]
Indeed the last groups are subgroups of \(\mu_n\)
of orders the respective ramification indices.
Equality on \(H\) gives \(\chi_H(g)=1\), while equality
on \(B_j\) gives \(\chi_j(g)\in\chi_j(I)\). Hence
\(\chi_z(g)\in\chi_z(I)\), so \(g\in(\ker\chi_z)I\).
This identifies the images on \(C'\) and therefore on
\(C\), even in a partially ramified fibre. There is no
need for the projections to separate every point of \(V\).

For an abelian group take the cyclic character quotients
and use the argument at the end of
Proposition~\ref{prop:iiib-branch-pair}. Specialize as in
Corollary~\ref{cor:iiib-orbifold}. In characteristic two
the supersingular condition persists on shrinking the
model, since \(a_1=0\) in the displayed choice of
Weierstrass equation and \(a_3\) remains invertible.
The open case follows by compactification.
\end{proof}

\subsection{An ordinary elliptic quotient in characteristic two}
\label{sec:iiib-ordinary-cubic}

When the elliptic quotient is ordinary, the Artin--Schreier
equation can have more than one pole. A natural way to use
Proposition~\ref{prop:iiib-lift-images} would be to map the
auxiliary curve, or an \'etale cover of it, to abelian varieties
of \(2\)-rank zero. We give an example where every such map
from the curve and from its first cover by translation is
constant. Corollary~\ref{cor:iiib-orbifold} still distinguishes
the points of the curve by their sections.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-ordinary-cubic}\ignorespaces
Take \(c^2+c+1=0\) in \(\F_4\), and take smooth proper
models of the following curves.
\[
 \begin{aligned}
 E&:\quad y^2+y=x+c/x,\\
 B&:\quad y^2+y=s^3+c+c/(s^3+c),\qquad x=s^3+c.
 \end{aligned}
\]
With origin \(O\) at infinity, \(E\) is ordinary elliptic.
The two points above \(x=c\) are \(d,-d\) of order three.
The curve \(B\) is the auxiliary curve of
Section~\ref{sec:iiib-divisor-coset} for the triple
\([d]+[-d]-2[O]\). It has genus four and \(2\)-rank three.
Every map from \(B\) to an abelian variety of \(2\)-rank
zero over \(\overline{\F}_2\) is constant.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29a, pp.~93--94, (A.22)--(A.23)]{IIIB149Push}.
For the curve count we use Milne
\cite[Theorem~11.1 and Proposition~11.2, pp.~35--37]{MilneJacobian}.
For the count on an abelian variety see
\cite[II, Theorem~1.1]{c3-MilneAV2008}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-ordinary-cubic:proof}\ignorespaces
A pole of odd order \(e\) contributes \(e+1\) to the
different of an Artin--Schreier double cover. Indeed for
a local parameter \(t\) below, \(t^{(e+1)/2}y\) has order
one upstairs and its two conjugates differ by
\(t^{(e+1)/2}\). The two simple poles on the \(x\)-line
give \(g(E)=1\). The divisor of \(x\) is twice the difference
of the point over zero and \(O\), and this difference is
nonzero in the Jacobian. Thus \(E\) is ordinary.
With \(Y=xy+c\) the equation becomes
\(Y^2+xY=x^3+c^2\). At \(x(d)=c\) we have
\(y(d)^2+y(d)=c^2\). Substituting
\(Y=(y(d)+c^2)x+c^2\) gives \((x+c)^3=0\).
The flex has order three, since the line at infinity
cuts out \(3[O]\). Hence adjoining a cube root of \(x+c\)
uses precisely the divisor in the statement.

On the \(s\)-line there are three simple poles at
\(a_i^3=c\) and a triple pole at infinity. Thus
\(2g(B)-2=-4+3\cdot2+4=6\). The differential \(ds\)
has order two over the finite poles and order zero at
infinity. A basis of regular differentials is
\[
 ds,\qquad ds/(s-a_i)\quad(1\le i\le3).
\]
The three latter differentials are logarithmic. Cartier
fixes them and kills the first, giving stable rank three
\cite[\S2.2]{IIIBAchterHowe}
\cite[Lemma~4.2.6]{IIIBPries}.
Write \(O_B\) for infinity and \(W_i\) for the point
over \(a_i\). The three classes \([W_i-O_B]\) are
independent of order two. Indeed \(s-a_i\) gives twice
the indicated divisor. If a sum with coefficients zero
or one were principal, the involution would multiply
its function by a constant of square one, hence fix it.
A function of \(s\) has even valuation at every \(W_i\).

\emph{The Frobenius polynomial.}
Here is a short way of reproducing the counts in
\cite[A.29a]{IIIB149Push}. Use binary polynomial residues
modulo the indicated polynomial in \(t\), and either root
\(c\) of \(X^2+X+1\). In the table \(r\) is the degree
over \(\F_4\). For each \(s\) put \(h=s^3+c\). Count
\(u\) values with \(h=0\), and \(v\) with \(h\ne0\)
and absolute trace of \(h+c/h\) zero.
\[
\begin{array}{c|l|rr|r}
r&\text{modulus}&u&v&\#B(\F_{4^r})\\ \hline
1&t^2+t+1&0&3&7\\
2&t^4+t+1&0&16&33\\
3&t^6+t+1&3&39&82\\
4&t^8+t^4+t^3+t+1&0&112&225
\end{array}
\]
One can test irreducibility by division by the monic
polynomials of degrees \(1\) through \(r\). The trace of
\(\xi\) is \(\sum_{j=0}^{2r-1}\xi^{2^j}\).
The image of \(y\mapsto y^2+y\) is the kernel of this
trace by inclusion and cardinality, so the count
is \(1+u+2v\), including infinity.

The graph of the \(4^r\)-power Frobenius meets the
diagonal in the rational points with multiplicity one.
The trace formula cited above gives the power sums
\(4^r+1-\#B(\F_{4^r})=-2,-16,-17,32\) for the eigenvalues
on the Jacobian. Newton's identities give the first four
coefficients after the leading one, \(2,10,23,52\).
The polarization pairs the roots by \(\alpha\mapsto4/\alpha\)
\cite[II, Lemma~1.2]{c3-MilneAV2008}. Thus the polynomial is
\begin{equation}
 \label{eq:iiib-ordinary-poly}
 \begin{aligned}
 P(X)&=(X^2-X+4)R(X),\\
 R(X)&=X^6+3X^5+9X^4+20X^3+36X^2+48X+64.
 \end{aligned}
\end{equation}
The quadratic factor belongs to \(E\), since the same
trace test gives \(\#E(\F_4)=4\).

\emph{The possible quotient.}
Translate one value of a nonconstant map to zero. Its
extension to the Jacobian would have positive-dimensional
image \(D\) with \(2\)-rank zero
\cite[III, Proposition~6.1]{c3-MilneAV2008}.
By Poincar\'e reducibility, \(J_B\) is isogenous to
\(D\) times a complementary factor
\cite[I, Proposition~10.1]{c3-MilneAV2008}.
The \(2\)-rank is additive here. Indeed the numbers of
geometric points killed by \(2^j\) multiply on products
and are \(2^{jf_2}\) by surjectivity of multiplication by
two. An isogeny changes them by at most a bounded factor
in either direction, using an isogeny back. Thus
\(3\le4-\dim D\), and \(D\) is supersingular elliptic.

Over a finite extension it is isomorphic to
\(v^2+v=u^3\). In the normal form \(v^2+v=u^3+Au+B\)
of Section~\ref{sec:iiib-divisor-coset}, substitute
\(u+t\) for \(u\) and \(v+bu+w\) for \(v\).
Choose \(t=b^2\), \(b^4+b=A\), and then \(w\) to
cancel the constant. This fixed curve has nine points
over \(\F_4\), so its Frobenius polynomial is
\((X+2)^2\), as in the elliptic comparison of
\cite[A.10]{IIIB149Push}. On a rational Tate module at
an odd prime the quotient after extension of degree \(a\)
therefore forces some root \(\alpha\) of \(P\) to satisfy
\(\alpha^a=(-2)^a\).

For clarity we give a short check of the cyclotomic
exclusions of \cite[A.29a]{IIIB149Push}. Put
\(L(X)=P(2X)/32\). It is integral, with
\[
 L(X)\equiv X^3(X+1)^2\pmod2 .
\]
If a primitive root of order \(2^j m\), \(m\) odd,
were a zero, its monic cyclotomic polynomial would
divide \(L\) in \(\Z[X]\). Modulo two the roots of
this factor have exact order \(m\), by separability of
\(X^m-1\) and the cyclotomic factorization for successive
doublings. Hence \(m=1\). The multiplicity at one is
at most two, giving orders \(1,2,4\) only. But
\(L(1)=144\), \(L(-1)=20\) and \(L\) has remainder
\(2\) modulo \(X^2+1\). This excludes \(D\).
\end{proof}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-translated}\ignorespaces
Over \(\overline{\F}_2\) put \(h=x+c\),
\(\tau(P)=P+d\), and \(h_i=(\tau^i)^*h\).
Let \(V\) be the normalization of \(E\) obtained by
adjoining \(u_0,u_1\) with \(u_i^3=h_i\).
Then \(V\to B\) is \'etale of degree three and
\(g(V)=10\). The cover of \(E/\langle d\rangle\) has
Heisenberg group of order \(27\) with central inertia.
Every map of \(V\) to an abelian variety of \(2\)-rank
zero is constant.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29b, pp.~95--96, (A.24)--(A.25)]{IIIB149Push}.
We keep track of the three quotient maps as well as the
relation between their norms.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-translated:proof}\ignorespaces
In the order \(O,d,2d\), the three divisors have
coefficient vectors
\[
 (-2,1,1),\qquad (1,1,-2),\qquad (1,-2,1).
\]
Thus \(h_0h_1h_2\) is constant. The divisor of \(h_1/h_0\)
is \(3([O]-[2d])\). Its third part represents a nonzero
class of order three. Hence the ratio gives a nontrivial
unramified cubic character. In any relation between the
classes of \(h_0,h_1\) modulo cubes, the residues force
the sum of the coefficients to vanish modulo three.
The ratio then forces both to vanish.

Choose \(u_2^3=h_2\) with \(u_0u_1u_2\) a fixed cube root
of the constant. The group over \(E\) is
\[
 A=\{(\epsilon_0,\epsilon_1,\epsilon_2)\in\mu_3^3
              \mid \epsilon_0\epsilon_1\epsilon_2=1\}
\]
acting on the three roots by multiplication. At each
branch point all three valuations are one modulo three.
The local units have cube roots, so inertia is the
diagonal subgroup \(Z\) of order three. It maps
isomorphically to the inertia on \(B\). Thus \(V\to B\)
is \'etale of degree three and \(g(V)-1=3(4-1)\).

Cycling the roots lifts translation by \(d\) with order
three, since the product relation is preserved. The
resulting semidirect product has order \(27\).
In additive coordinates on \(A\), cyclic permutation on
the plane of sum zero fixes precisely the diagonal.
Subtracting the identity has image the diagonal. Also
the three cyclic permutations of any vector sum to zero.
Thus the centre and commutator subgroup are both \(Z\),
and the exponent is three. This gives the Heisenberg
presentation by a lift of translation, any nondiagonal
vector and their central commutator. Passing to the
translation quotient of \(E\) adds no ramification.

Write \(H_i\) for the kernel of the \(i\)-th coordinate
and \(q_i:V\to B_i=V/H_i\). Each \(B_i\) identifies with
\(B\) by translation on \(E\). If \(z\) generates \(Z\)
and \(b\) generates \(H_0\), the three kernels are the
three lines \(\langle bz^i\rangle\) in some order.
For \(N_H=\sum_{g\in H}g\) expansion in the integral
group ring gives
\[
 \sum_i N_{H_i}=3+(b+b^2)N_Z,\qquad N_Z^2=3N_Z.
\]
Now \(V/Z\) is an unramified cubic cover of \(E\).
Choose an origin over \(O\). The resulting map of
elliptic curves is an isogeny, so \(b\) acts by
translation on \(V/Z\), hence trivially on its
degree-zero divisor classes. On \(J_V\) the operator
\(N_Z\) is norm followed by pullback. This follows on
a point divisor since the sum over its orbit counts
each point with multiplicity equal to the inertia order.
Consequently \((b-1)N_Z=0\) on \(J_V\), and here we obtain
\[
 \left(\sum_i N_{H_i}\right)(9-2N_Z)
            =(3+2N_Z)(9-2N_Z)=27 .
\]
The same norm calculation gives \(N_{H_i}=q_i^*q_{i,*}\).
Multiplication by \(27\) is surjective, so the images of
the three \(q_i^*:J_{B_i}\to J_V\) generate \(J_V\).
Any homomorphism to a variety as in the statement
vanishes on all three by
Proposition~\ref{prop:iiib-ordinary-cubic} and the
universal property of the Jacobian. This proves the
assertion after translating the value at one point to
zero. The argument concerns this particular cover of \(B\).
\end{proof}

\subsection{A field of definition for differences in the Prym}
\label{sec:iiib-prym-field}

The curve \(B\) of Proposition~\ref{prop:iiib-ordinary-cubic}
has a ramified cubic map to \(E\). A pair with conjugate
sections has the same image in \(E\) by
Proposition~\ref{prop:iiib-one-divisible}. Thus one wants
to know when a point and a deck translate can have
\(2\)-primary difference. It will suffice to look in a
single finite field. We first give the argument in any
odd degree.

Theorem~\ref{thm-theta-two} used the field of definition
of the geometric four-torsion on a Jacobian of dimension
two. We use four-torsion again, this time in the kernel
of a norm. The idea of turning a moving torsion point
into a translation of prime order occurs in Boxall's
lemma, recorded by R\"ossler
\cite[Lemma~2.4, p.~478, and (2.6)--(2.7), p.~480]{ThetaRossler}.
That lemma concerns an odd prime in characteristic zero.
Here the prime and the characteristic are both two.
Moreover, Boxall's bounds
\cite[Proposition~1.1 and \S6]{ThetaBoxallHyperelliptic}
on torsion in the Abel image concern \([P-O_B]\).
Our map sends \(P\) to a difference of two moving points.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-prym-field}\ignorespaces
Let \(m\ge3\) be odd and let \(k=\F_q\) have characteristic
two and contain a primitive \(m\)-th root \(\zeta\).
For \(a,b\in k^*\), consider the smooth proper models
\[
  B:\quad y^2+y=s^m+b+\frac{a}{s^m+b},\qquad
  E:\quad y^2+y=x+a/x,\qquad x=s^m+b .
\]
Write \(\delta(s,y)=(\zeta s,y)\),
\(A=(\ker(\operatorname{Nm}_{B/E}:J_B\to E))^0\),
and \(\gamma(P)=[P-\delta P]\).
Then \(\gamma\) takes values in \(A\). Put
\(f=\operatorname{ord}_m(2)\) and \(r=2(2^f-1)\).
For every geometric point \(P\) of \(B\),
\[
 \gamma(P)\in A[2^\infty]\quad\Longrightarrow\quad
                    P\in B(\F_{q^r}).
\]
In degree three one can take \(r=6\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29c--A.29d, pp.~96--100]{IIIB149Push}.
For regular forms and Cartier compare Elkin and Pries
\cite[Lemmas~3.1--3.2, pp.~514--515]{IIIBElkinPries}.
For uniqueness of reduced divisors compare Menezes, Wu
and Zuccherato \cite[Theorem~47, pp.~20--21]{IIIBMWZ}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-prym-field:proof}\ignorespaces
Write \(O_B\) for the unique point over infinity and
\(W_i\) for those over the \(m\) roots \(s_i\) of
\(s^m+b\), numbered cyclically under \(\delta\).
The \(W_i\) and \(O_B\) are the Weierstrass points.
By the different calculation of
Proposition~\ref{prop:iiib-ordinary-cubic}, the simple
finite poles and the pole of order \(m\) at infinity give
\[
 g(B)=(3m-1)/2,\qquad
 \operatorname{div}(ds)=2\sum_i W_i+(m-3)O_B .
\]
Keeping the last pole at infinity gives the following
form of the basis in the cited Cartier calculation.
\[
 \frac{ds}{s-s_i}\quad(1\le i\le m),\qquad
 s^jds\quad(0\le j\le(m-3)/2).
\]
Regularity follows from the divisor and independence
from partial fractions. Cartier fixes the logarithmic
forms and is nilpotent on the polynomial forms. Hence
\(f_2(B)=m\) by \cite[Lemma~4.2.6]{IIIBPries}.
The classes \([W_i-O_B]\) form a basis of the geometric
two-torsion by the same invariant-function argument as
in Proposition~\ref{prop:iiib-ordinary-cubic}.

\emph{The connected kernel.}
The norm composed with pullback is \([m]\) on \(E\).
Thus the norm has surjective differential, and addition
from the product of \(A\) and the pullback of \(E\) to
\(J_B\) is an isogeny. Since \(E\) is ordinary,
\(f_2(A)=m-1\).
The image of \(\gamma\) is connected, lies in the norm
kernel and contains zero. In particular all adjacent
differences \([W_i-W_{i+1}]\) belong to \(A\).
They span the subspace of even sums of the displayed
basis. Counting dimensions now identifies this subspace
with \(A[2](\bar k)\).

\emph{Two restrictions on differences.}
Write \(\iota(s,y)=(s,y+1)\). Distinct equivalent
effective divisors of degree at most \(g(B)\) differ
only by moving fibres of \(s\). Indeed, a function
of degree \(d\le g(B)\) outside \(\bar k(s)\) would,
together with \(s\), give a birational map to a curve
of bidegree \((2,d)\) on \(\mathbf P^1\times\mathbf P^1\).
The function generates the quadratic extension. But
the arithmetic genus of the image is \(d-1\) by
adjunction, too small for its normalization.
Thus after removing all complete fibres, including
doubled Weierstrass points, the remaining divisors agree.

First, a nonzero value of \(\gamma\) has just one
geometric preimage. Equality of values gives
\[
               P+\delta Q\sim Q+\delta P .
\]
Equality as divisors gives \(P=Q\) or two fixed points.
Otherwise \(\delta Q=\iota P\) and \(\delta P=\iota Q\).
Commutation gives \(\delta^2P=P\), so oddness of \(m\)
makes both points fixed. The zero fibre is precisely
the fixed locus by injectivity of the Abel map.

Second, for non-Weierstrass \(P,Q\) we have
\begin{equation}
 \label{eq:iiib-no-translate}
 \gamma(P)-\gamma(Q)\notin A[2](\bar k)\setminus\{0\}.
\end{equation}
Indeed, divide a nonempty even subset of the \(W_i\)
into two disjoint sums \(D_1,D_2\) of the same degree.
Since \(2W_i\sim2O_B\), the class is \([D_1-D_2]\).
The proposed equality gives
\[
 P+\delta Q+D_2\sim Q+\delta P+D_1 .
\]
The degree is at most \((m+3)/2\le g(B)\).
No complete fibre can contain any of the displayed
\(W_i\), each occurring just once on its side.
Their disjoint nonempty sets cannot agree after
removing complete fibres.

\emph{Frobenius on the geometric torsion.}
Use the Tate module of geometric points at two.
Multiplication by two is surjective on these points,
so \(T_2A\) is free of rank \(m-1\) over \(\Z_2\)
and \(T_2A/2T_2A=A[2](\bar k)\). Indeed the group at
level \(j\) has order \(2^{j(m-1)}\), exponent at most
\(2^j\) and \(m-1\) cyclic factors.
The norm relation \(\sum_{i=0}^{m-1}\delta^i=0\)
on \(A\) makes the module one over
\[
 \mathcal R=\Z_2[T]/(1+T+\cdots+T^{m-1})
                  =\prod_j\mathcal O_j,\qquad T\mapsto\delta .
\]
The factors are unramified discrete valuation rings of
residue degrees \(f_j\mid f\). Indeed \(T^m-1\) has
distinct roots modulo two, all in \(\F_{2^f}\), and
the relatively prime factors lift by Hensel's lemma.
Modulo two, the cyclic permutation of the \(W_i\)
identifies the even sums with the augmentation ideal
of \(\F_2[T]/(T^m-1)\). This ideal is generated by
\(T-1\) with annihilator generated by the norm sum.
Thus each residue field occurs once. The corresponding
summands of \(T_2A\) are torsion-free over
\(\mathcal O_j\), since two is a uniformizer, and
each is free of rank one.

The \(q\)-power Frobenius \(\Phi\) commutes with \(\delta\)
and is bijective on geometric points. It therefore acts
by a unit \(\lambda=(\lambda_j)\) on this free module.
Put \(b_j=v_2(\lambda_j^r-1)\), with \(v_2(2)=1\).
These integers are at least two, since raising a unit to
\(2^{f_j}-1\) gives one modulo two and squaring gives
one modulo four. They are finite, since otherwise
\(A(\F_{q^r})\) would contain points of unbounded order.

On the geometric \(2\)-primary group, identified with
\(\prod_j\operatorname{Frac}(\mathcal O_j)/\mathcal O_j\),
let \(2^{e_j}\) be the order of the \(j\)-th component
of \(\gamma(P)\). If \(M=\max_j(e_j-b_j)>0\), take
\(\sigma=\Phi^{r2^{M-1}}\). As \(v_2(2u+u^2)=1+v_2(u)\)
for \(v_2(u)\ge2\), we have
\[
 v_2(\lambda_j^{r2^{M-1}}-1)=b_j+M-1 .
\]
Hence \(\gamma(\sigma P)-\gamma(P)\) is killed by two
and is nonzero in a component attaining the maximum.
At a Weierstrass point the order already divides two.
At every other point this contradicts
\eqref{eq:iiib-no-translate}. Consequently
\(e_j\le b_j\) for every \(j\), and \(\Phi^r\) fixes
\(\gamma(P)\). For a nonzero value use its unique
preimage. In the zero fibre, infinity is rational and
the two points with \(s=0\) have degree at most two,
which suffices since \(r\) is even.
\end{proof}

\subsection{Separation on the genus-four curve}
\label{sec:iiib-prym-case}

We return to \(m=3\), \(a=b=\zeta=c\) over \(\F_4\).
The three projections from the translated cover in
Proposition~\ref{prop:iiib-translated} explain both the
obstruction and the way past it. They generate the
Jacobian by pullback, so none can supply the missing
abelian target of \(2\)-rank zero. Yet the exceptional
points on the three curves lie over different points of
the elliptic curve.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-prym-case}\ignorespaces
On the curve of Proposition~\ref{prop:iiib-ordinary-cubic},
\[
 0\ne\gamma(P)\in A[2^\infty]\quad\Longleftrightarrow\quad
                    P\in\{W_0,W_1,W_2\}.
\]
The geometrically prime-to-two sections distinguish its
rational points over every finite extension of \(\F_4\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29c, (A.26)--(A.34), pp.~96--98]{IIIB149Push}.
The proof gives a direct check on the three projections
independent of Corollary~\ref{cor:iiib-orbifold}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-prym-case:proof}\ignorespaces
Number the finite Weierstrass points from zero. The
Prym \(A\) has dimension three, \(2\)-rank two and
Frobenius polynomial \(R\) of
\eqref{eq:iiib-ordinary-poly}, by the isogeny in
Proposition~\ref{prop:iiib-prym-field}. The product
formula \cite[II, Theorem~1.1(a)]{c3-MilneAV2008}
gives the following exact counts. They can be computed
as \(\operatorname{Res}_X(R(X),1-X^n)\).
\[
 \#A(\F_{4^3})=291772=4\cdot72943,\qquad
 \#A(\F_{4^6})=70459436736=64\cdot1100928699 .
\]
Here \(\mathcal R=\Z_2[\zeta_3]\) has residue field of
order four. In \(\operatorname{Frac}(\mathcal R)/\mathcal R\)
the group killed by \(\lambda^n-1\) thus has order
\(4^{v_2(\lambda^n-1)}\). The valuations at \(n=3,6\)
are one and three. The bound \(e_j\le b_j\) proved above
therefore gives both \(8\gamma(P)=0\) and
\(P\in B(\F_{4096})\) when the difference is
\(2\)-primary.

\emph{Testing the divisor.}
Write \(H=s^3+c\) and \(Y=Hy\). The equation is
\[
 Y^2+HY=F,\qquad F=H^3+cH=s^9+c s^6+s^3+c .
\]
On a point with \(s\ne0\) and \(H\ne0\), set \(Q=\delta P\).
Then \(8(P-Q)\) is principal if and only if a nonzero
function of \(L(16O_B)\) vanishes to order at least eight
at \(P\) and at \(\iota Q\). Indeed
\((s-s(Q))^8\) has divisor \(8Q+8\iota Q-16O_B\).
The two prescribed zeros already have total degree
sixteen, which proves the converse on dividing.
The functions \(s,Y\) have pole orders two and nine
at infinity and no other poles. Riemann--Roch gives
the basis
\[
 1,s,\ldots,s^8,\qquad Y,sY,s^2Y,s^3Y .
\]
Independence follows from the pole orders. The sixteen
conditions on thirteen coefficients in
\cite[(A.33)]{IIIB149Push} can be checked as follows.

Put \(u=s(P)\), \(v=cu\). At the two points take
initial values \(Y(P)\), \(Y(P)+H(u)\) respectively.
For each \(w=u,v\) start with that constant \(D\) and
apply the following operation three times.
\[
 D\longleftarrow (F+D^2)/H
                 \pmod{(s-w)^8}.
\]
This determines the local polynomial \(D_w\). Indeed
\(H\) is invertible there, \(s-w\) is a uniformizer
and each step at least doubles the precision. Let
\(D_{w,j}\) be the remainder of \(s^jD_w\) modulo
\((s-w)^8\) for \(0\le j\le3\), written in powers
of \(s\). Form the seven by four matrix
\[
       \left([s^i](D_{u,j}-D_{v,j})\right)_{
                         1\le i\le7,\ 0\le j\le3}.
\]
This eliminates the polynomial of degree at most eight
from the basis. In fact its two remainders differ only
by a constant, since \((s-w)^8=s^8+w^8\).
Conversely an arbitrary difference of constants is
obtained uniquely by choosing the leading coefficient,
since \(u^8\ne v^8\), and the other coefficients are
then fixed by either remainder. Thus full column rank
excludes the divisor.

\emph{Reproducing the finite check.}
Use \(\F_2[t]/(t^{12}+t^3+1)\), encoding
\(\sum b_it^i\) by \(\sum b_i2^i\). Successive powers
of \(t+1\) have period \(4095\) and exhaust the nonzero
residues. Use \(c=t^6+t^3\), encoded by \(72\).
The other choice is conjugate. The following instructions
specify the enumeration and the minors to test.
\begin{enumerate}
\item For every residue \(y\) enter \(y\) in the list
indexed by \(y^2+y\). For each \(u\) with \(H(u)\ne0\)
take the list at \(H(u)+c/H(u)\). Include a single
point for \(H(u)=0\) and one at infinity.
This gives \(4206\) points.
\item For \(uH(u)\ne0\) and a nonempty list, retain
only the least encoding among \(u,cu,c^2u\), and take
the least \(y\) on its list. Put \(Y(P)=H(u)y\).
This suffices since \(\gamma(\delta P)=\delta\gamma(P)\)
and \(\gamma(\iota P)=-\gamma(P)\).
There are \(700\) orbits of size six, besides the two
points with \(s=0\), the three \(W_i\) and infinity.
\item For \(699\) representatives the first four rows
of the matrix have nonzero determinant. The one remaining
orbit has \(s\)-coordinates encoded by \(130,1024,1154\)
and \(Y\)-coordinates \(64,65\). Here rows \(1,2,3,5\)
have nonzero determinant. Thus all \(700\) original
matrices have rank thirteen.
\end{enumerate}
The fixed points of \(\delta\) give zero. The three
\(W_i\) give differences of exact order two by independence
of the branch classes. This proves the equivalence.

\emph{Using the translated curves.}
If distinct \(P,Q\) give conjugate sections, then
\(Q=\delta^jP\) for \(j=1,2\), by
Proposition~\ref{prop:iiib-one-divisible}.
Lemma~\ref{lem-charp-kummer} makes \([P-Q]\)
\(2\)-primary. For \(j=2\) it equals
\(-\delta^2\gamma(P)\). Thus both points lie among
the \(W_i\), over the nonzero point \(T\in E[2]\).

After a finite constant extension choose lifts with
conjugate sections to \(V\) by
Proposition~\ref{prop:iiib-lift-images}.
The cyclic cubic \(V\to V/Z\) is ramified over the
nine points above \(O,d,2d\). Since \(V/Z\) has
genus one, Proposition~\ref{prop:iiib-one-divisible}
forces equal images there. The lifts differ by a
nonidentity element of \(Z\), acting on every root
\(u_i\) by the same nontrivial cube root of unity.
Identify \(B_i\) with \(B\) by sending its elliptic
coordinate \(t\) to \(t+id\). The two images then lie
over \(T+id\). For \(i=1,2\) this is neither \(T\)
nor \(O\), and it is outside \(\{O,d,2d\}\).
Hence they are distinct non-Weierstrass points related
by \(\delta\) or \(\delta^2\), still with conjugate
sections. This contradicts the equivalence just proved.
\end{proof}

\paragraph{The second finite calculation.}
The divisor calculation in \cite[A.29c, p.~98]{IIIB149Push}
also tests all \(702\) affine orbits using reduced divisors.
For the representation, composition and reduction in
arbitrary characteristic see Menezes, Wu and Zuccherato
\cite[Theorems~47, 49 and 51, pp.~20--27]{IIIBMWZ}.
A monic \(U\) with \(U\mid D^2+HD+F\) records the
finite part \(U=0,\ Y=D\), with the corresponding
multiple of \(O_B\) subtracted. Negation replaces \(D\)
by \(D+H\) modulo \(U\). To compose two such pairs
take the monic greatest common divisor
\[
 G=L U_1+M U_2+N(D_1+D_2+H)
   =\gcd(U_1,U_2,D_1+D_2+H).
\]
Use \(U=U_1U_2/G^2\) and reduce
\((L U_1D_2+M U_2D_1+N(D_1D_2+F))/G\) modulo \(U\)
for \(D\). Indeed \(G\) removes the common opposite
pairs, including a double occurrence at a branch point.
Expanding \((Y+D_1)(Y+D_2)\) gives the coefficient
\(H+D_1+D_2\) of \(Y\) and constant \(D_1D_2+F\),
which gives the displayed formula after cancellation.
While \(\deg U>4\), take the monic associate of
\((D^2+HD+F)/U\) and reduce \(D+H\) modulo this new
polynomial. This takes the conjugate of the residual
zeros of \(Y+D\), preserving the class. The degree
decreases since \(\deg D<\deg U\) and \(\deg F=9\).

Form the difference of the two point classes, double
three times and test for \(U=1\). Whenever \(\gcd(U,H)=1\)
one can also double before reduction by lifting \(D\)
modulo \(U^2\). Add \(U\) times the residue of
\(((D^2+HD+F)/U)H^{-1}\) modulo \(U\), as substitution
shows. The two calculations agree on all \(2103\)
such doublings. The inverse sum and the three cyclic
differences both give zero on each orbit. The only
orbits killed by eight have \(s=0\) or \(s^3=c\).

\subsection{Small orders and Frobenius composed with an automorphism}
\label{sec:iiib-prym-twists}

Keep the family of Proposition~\ref{prop:iiib-prym-field}
with \(m=3\). Which properties of the example survive
when we vary \(a,b\)? The divisor argument below works
for every \(ab\ne0\). To use the three translated
quotients we will also require that the points \(d,-d\)
over \(x=b\) have order three on \(E\).

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-prym-eight}\ignorespaces
For a non-Weierstrass point \(P\), the class
\(\gamma(P)\) cannot have order two, four or eight.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29e, pp.~100--101, (A.39)--(A.40)]{IIIB149Push},
including the case \(b=1\).}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-prym-eight:proof}\ignorespaces
Every nonzero geometric point of \(A[2]\) is
\([W_i-W_j]\) with \(i\ne j\). Order two or four would
give \(nP+W_j\sim n\delta P+W_i\) for \(n=1\) or \(2\).
Neither divisor contains a complete hyperelliptic fibre,
contrary to the degree bound in the proof of
Proposition~\ref{prop:iiib-prym-field}.

For order eight, scale \(s\) to \(z\) with \(s^3=bz^3\)
and write
\[
 \beta=b,\qquad \alpha=a/b,\qquad H=z^3+1,\qquad
 Y=Hy,\qquad Y^2+HY=F=\beta H^3+\alpha H.
\]
Let \(p=z(P)\), \(p'=\zeta p\), \(w_i=z(W_i)\).
We have \(p\ne0\) since the points over zero are fixed.
If \(4\gamma(P)=[W_i-W_j]\), there is a function with
divisor \(4P+W_j-4\delta P-W_i\). Multiplying by
\((z-p')^4(z-w_i)\) gives a function with divisor
\[
 4P+4\iota\delta P+W_i+W_j-10O_B .
\]
A basis of \(L(10O_B)\) is \(1,z,\ldots,z^5,Y\), by
the pole orders and Riemann--Roch. The coefficient of
\(Y\) must be nonzero since a function of \(z\) has
even valuation at \(W_i\). Normalize it to one.
Writing the function as \(U+Y\), its norm gives
\begin{equation}
 \label{eq:iiib-prym-eight}
 U^2+HU+F=K(z-p)^4(z-p')^4(z^2+wz+w^2)
\end{equation}
for \(K\ne0\), where \(w\) is the omitted cube root of
unity. Indeed the norm pushes the divisor forward, so
the two simple zeros at the ramification points give
simple zeros downstairs.

Write \(U_j=[z^j]U\). Comparing degrees \(10,9,8,7\)
gives
\[
 U_5^2=K,\qquad \beta=Kw,\qquad
 U_4^2+U_5=Kw^2,\qquad U_4=0 .
\]
Hence \(U_5=\beta w\) and \(U_5^2=\beta/w\).
Since \(w^3=1\), this forces \(\beta=1\).
Scale \(z\) by \(w\) so that the omitted root becomes
one. The equation for \(Y\) is unchanged and now
\(K=U_5=1\). With \(R=\zeta^2p^4\) in these coordinates,
the right hand side of \eqref{eq:iiib-prym-eight} is
\[
             (z^8+Rz^4+R^2)(z^2+z+1).
\]
The coefficients of degrees \(1,5,4\) give
\(U_1=R^2\), \(U_2+1=R\), \(U_2^2+U_1=R\).
Thus \(R=1\), whence \(p^4=\zeta\) and \(p=\zeta\).
This is a Weierstrass coordinate.
\end{proof}

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-prym-twists}\ignorespaces
Let \(\lambda\) be the action of \(\Phi\) on the free
rank-one module over \(\mathcal O=\Z_2[\zeta_3]\) in
Proposition~\ref{prop:iiib-prym-field}. For
\(\epsilon\in\langle\zeta_3,-1\rangle=\mu_6\) and \(u\ge1\)
put \(h=v_2(\epsilon\lambda^u-1)\).
If \(h\ge2\), every \(2\)-primary \(\gamma(P)\) has
order dividing \(2^h\).

A choice with \(h=2\) or \(3\) exists precisely when
\(\lambda\bmod16\) lies outside the image of \(\mu_6\).
Then \(u=1\) or \(2\) suffices and the only points
with nonzero \(2\)-primary difference are the three
finite Weierstrass points. If \(d\) has order three,
the translated cover then distinguishes rational points
by their geometrically prime-to-two sections over every
finite extension of \(k\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29e--A.29f, pp.~100--103, (A.38)]{IIIB149Push}.
The untwisted sufficient condition is
\(v_2(\#A(\F_{q^u}))\in\{4,6\}\).}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-prym-twists:proof}\ignorespaces
Take \(\epsilon=\zeta_3^j(-1)^e\), where the action of
\(\zeta_3\) is that of \(\delta\). Write
\(\rho=\delta^j\iota^e\). Since \(P+\iota P\sim2O_B\),
the involution acts by inversion on the Jacobian.
Both automorphisms commute with Frobenius, and
\[
         \gamma(\rho\Phi^u P)=\epsilon\lambda^u\gamma(P)
\]
on the \(2\)-primary group. This uses a map of curves.
It requires no Galois interpretation of \(\rho\Phi^u\).

The valuation \(h\) is finite since \(\lambda^{6u}=1\)
would contradict finiteness of \(A(\F_{q^{6u}})\).
If the order were \(2^l\) with \(l>h\ge2\), then
\[
   v_2\bigl((\epsilon\lambda^u)^{2^{l-h-1}}-1\bigr)=l-1 .
\]
That iterate would give a nonzero two-torsion difference
between two non-Weierstrass images, contrary to
\eqref{eq:iiib-no-translate}. Hence \(\rho\Phi^u\) fixes
the value, and for a nonzero value it fixes \(P\)
by uniqueness. In particular \(P\) is then rational
over \(\F_{q^{u\operatorname{ord}(\rho)}}\).
Equivalently one can compute \(2h\) as the valuation
of the degree of the isogeny \(\epsilon\Phi^u-1\).
Its differential is minus the identity, so it is
\'etale. Its geometric \(2\)-primary kernel has order
\(4^h\). For \(\epsilon=1\) this gives the stated test
by a point count.

Choose \(\xi\in\mu_3\) with the same residue as
\(\lambda\) and put \(v=\lambda/\xi\). If \(v\) is
neither \(1\) nor \(-1\) modulo four, write \(v=1+2t\).
Then \(t\) and \(1+t\) are units, so \(v^2-1=4t(1+t)\)
has valuation two. Take \(u=2,\epsilon=\xi^{-2}\).
Otherwise choose the sign so that \(\pm v\equiv1\)
modulo four. Outside the indicated six residues this
gives valuation two or three with \(u=1\) and
\(\epsilon=\pm\xi^{-1}\). Conversely the six residues
form a group and only the identity reduces to one
modulo four. Within this group a valuation at least
two is therefore at least four.

Here one must reduce the six roots in \(\mathcal O\).
For instance \(9^6=1\) modulo \(16\), but \(9\)
is outside their image and already gives valuation
three with \(u=1,\epsilon=1\).
Of the \(192\) units modulo \(16\), each of the six
roots has \(16\) lifts of its residue modulo four.
Of these lifts, \(12\) differ from the root with valuation
\(2\) and \(3\) with valuation \(3\). Precisely four
lifts have sixth power one. Indeed, after division by
the root one has \((1+4t)^6\equiv1+8t\bmod16\).
This gives \(24\) solutions in all. The \(96\) units
outside the six classes modulo four require \(u=2\).
Thus the counts for
\((u,h)=(1,2),(1,3),(2,2)\) are \(72,18,96\)
when one takes the first possible \(u\).

Proposition~\ref{prop:iiib-prym-eight} now leaves only
the finite Weierstrass triple for nonzero values.
For \(d\) of order three the divisors in
Proposition~\ref{prop:iiib-translated} are unchanged,
with \(x+b\) in place of \(x+c\). The three projections
and the argument over \(T\) in
Proposition~\ref{prop:iiib-prym-case} prove the assertion.
\end{proof}

For the example over \(\F_4\), the two valuations
\(v_2(\lambda^3-1)=1\) and \(v_2(\lambda^6-1)=3\)
give \(v_2(\lambda^3+1)=2\). The involution composed
with \(\Phi^3\) therefore bounds the order by four.
Increasing the constant field need not help this test.
A suitable power of any unit is one modulo \(16\).

\paragraph{The fourteen branch pairs over \(\F_{16}\).}
Here we count parameters \(b\) for which the unordered
pair is defined over \(\F_{16}\), allowing the points to
be conjugate. For \(Y_0=xy+a\) the equation of \(E\)
is \(Y_0^2+xY_0=x^3+a^2\).
Substitution of \(Y_0=Lx+M\) gives the polynomial
\(x^3+(L^2+L)x^2+Mx+M^2+a^2\).
It equals \((x+b)^3\) for some \(L,M\) precisely if
\(M=b^2\), \(L^2+L=b\) and \(a^2=b^3(b+1)\).
The flex condition therefore gives one \(a\ne0\)
for each \(b\ne0,1\).

Use binary coefficients modulo \(t^4+t+1\) and write
\(s_i=\#E(\F_{16^i})-\#B(\F_{16^i})\) and
\(e_i=v_2(\#A(\F_{16^i}))\). The counts of GPT-6 Astra
\cite[A.29e--A.29f, accompanying examples]{IIIB149Push}
give the following four classes.
\[
\begin{array}{c|r|rrr|rrrr}
 b&a\text{ at first }b&s_1&s_2&s_3&e_1&e_2&e_3&e_6\\\hline
 2,3,4,5&14&3&-33&-138&0&0&4&6\\
 6,7&6&-9&15&-102&0&0&6&8\\
 8,10,12,15&3&6&66&-114&2&8&2&8\\
 9,11,13,14&1&-3&39&102&0&0&2&6
\end{array}
\]
The rows are orbits under squaring. For the counts use
the trace rule in Proposition~\ref{prop:iiib-ordinary-cubic},
with moduli \(t^8+t^4+t^3+t+1\) and \(t^{12}+t^3+1\)
for the two larger fields and any root of \(X^4+X+1\)
for the image of \(t\). If \(1,c_1,c_2,c_3\) are the
leading coefficients of the degree-six Prym polynomial,
use \(jc_j=-\sum_{i=1}^jc_{j-i}s_i\) with \(c_0=1\).
The remaining coefficients are \(16c_2,16^2c_1,16^3\).
Take resultants with \(1-X^i\) as before.
The third row gives \(v_2(\lambda+1)=4-1=3\),
and the other rows qualify without a twist. For the
third row one can also use \(h=4\) at \(u=2\)
without a twist and test the points over \(\F_{256}\)
by four doublings as in Section~\ref{sec:iiib-prym-case}.
In each of its four cases there are \(38\) affine
orbits and only the fixed and Weierstrass orbits survive.

\paragraph{Larger orders.}
The leading coefficients in \eqref{eq:iiib-prym-eight}
have a special feature which is lost at order sixteen.
Suppose the order is \(2n\), with \(n\ge4\) a power
of two. Make the same construction with
\((z-p')^n(z-w_i)\). The pole bound \(2n+2\) gives
\(U+YV\) with \(\deg U\le n+1\), \(\deg V\le n-4\),
since \(z,Y\) have pole orders two and nine.
Writing \(D=z^2+wz+w^2\), we obtain
\[
 L=U^2+HUV+FV^2=K(z-p)^n(z-p')^nD.
\]
At \(n=8\) the coefficient of degree fifteen is
\(\beta V_3^2+U_8V_4+U_9V_3\). Its vanishing no
longer forces \(U_8=0\).
There is a further restriction in GPT-6 Astra's
accompanying discussion of the ordinary case
\cite[A.29e, p.~101, and supplementary note on higher orders]{IIIB149Push}.
No common zero of \(U,V\) is possible. It would put
a complete fibre in the zero divisor
\(nP+n\iota\delta P+W_i+W_j\).
Differentiation gives \(DL'+wL=0\). Reducing this identity
modulo \(V\) and cancelling \(U\) gives
\[
                     U\equiv (DH/w)V'\pmod V .
\]
This congruence is only a necessary condition.

\subsection{Excluding order sixteen for a branch pair of order three}
\label{sec:iiib-sixteen}

At order sixteen the numerator in the norm equation
involves a polynomial of degree four multiplying \(Y\).
We can recover this polynomial from the denominator
of a rational solution of a differential equation.
The essential choice is to match values at all three
finite branch points before clearing denominators.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-sixteen}\ignorespaces
In Section~\ref{sec:iiib-prym-twists}, suppose \(d\)
has exact order three. No geometric point \(P\) of
\(B\) has \(\gamma(P)\) of order sixteen.
If \(\lambda\bmod32\) is outside the image of
\(\mu_6\), the nonzero \(2\)-primary values occur
precisely at the three finite Weierstrass points.
In this case geometrically prime-to-two sections
distinguish the rational points of \(B\) over every
finite extension of \(k\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29g, pp.~103--105, (A.41)--(A.45), and the accompanying verification]{IIIB149Push}.
The calculation with quadratic remainders below gives
a short way to reproduce the two B\'ezout obstructions
in each case.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-sixteen:proof}\ignorespaces
The Weierstrass points have differences killed by two.
Suppose \(P\) gives order sixteen and use \(n=8\)
in the norm equation at the end of
Section~\ref{sec:iiib-prym-twists}. Take the omitted
root to be \(1\), put \(G=(z-p)(z-\zeta p)\) and write
\[
 D=z^2+z+1,\quad H=(z+1)D,\quad
 F=\beta H^3+\alpha H,\quad
 U^2+HUV+FV^2=KG^8D .
\]
Here \(p\ne0\), \(p^3\ne1\) and \(K\ne0\).
The flex condition gives \(\alpha^2=\beta(\beta+1)\)
with \(\beta\ne0,1\). Over the algebraic closure choose
\(t,r\) with \(\beta=t^2,\ t=r^2\), so
\(\alpha=t^2+t\).

\emph{The denominator.}
The fifteen monomials \(1,z,\ldots,z^9,Y,zY,\ldots,z^4Y\)
have distinct pole orders and give a basis of
\(L(18O_B)\). Thus \(\deg U\le9\), \(\deg V\le4\).
The right side has coefficient \(K\) in both degrees
eighteen and seventeen. The term \(HUV\) has degree
at most sixteen, so \(U_9^2=K=\beta V_4^2\).
In particular both degree bounds are attained.
At the roots of \(D\) we have \(U=0\). Write \(U=DC\),
\(X=C/V\). This fraction is reduced by the
coprimality proved above. Divide by \(DV^2\) and
differentiate to get
\begin{equation}
 \label{eq:iiib-riccati}
 \begin{aligned}
 DX^2+HX+(z+1)(\beta H^2+\alpha)&=L^2,
                 & L&=\sqrt K\,G^4/V,\\
 HX'&=X^2+z^2X+\beta H^2+\alpha .
 \end{aligned}
\end{equation}
At a root of \(H\), a pole of \(X\) of order \(j>0\)
would give a pole of order \(2j\) on the right of
the second equation and order at most \(j\) on the
left. Hence \(X\) is regular at the three roots.

For \(e,\eta\in\F_2\) and \(c^2+c=t+\eta\) put
\[
 \begin{aligned}
 X_0&=tz^3+ez^2+cz+c+\eta,\\
 L_0&=tz^4+rz^3+rz^2+D(ez+\eta).
 \end{aligned}
\]
These satisfy \eqref{eq:iiib-riccati}, as substitution
using \(c^2=c+t+\eta\) shows. At each root \(w\)
of \(H\) the value must satisfy
\(X^2+w^2X+\alpha=0\), with two distinct possibilities.
The eight polynomials \(X_0\) give all eight triples
of values. Indeed, the difference of any two has
degree at most two. Agreement at all three roots
would make the polynomials equal and hence all three
parameters equal. Choose the unique matching polynomial.

Now \(u=X-X_0\) is nonzero since \(V\) has degree four.
We have \(Hu'=u^2+z^2u\), so
\[
 \left(\frac1{Hu}\right)'=\frac1{H^2}
                   =\left(\frac z{H^2}\right)' .
\]
Over the algebraic closure every rational function
of \(z\) is uniquely a sum of a square and \(z\) times
a square, by the basis \(1,z\) over the field of
rational functions of \(z^2\). Thus a function with
zero derivative is a square. We obtain
\[
 X=X_0+\frac{H}{z+R^2},\qquad
 L=L_0+\frac{H(z+1+R)}{z+R^2}
\]
for a rational function \(R\). Squaring the second
expression uses \(D+z=(z+1)^2\).

Write \(R=M/N\) in lowest terms, \(N\ne0\), and put
\(J=M^2+zN^2\). Then \(J'=N^2\) and \(\gcd(J,N)=1\).
Thus \(J\) is squarefree. At any common root \(w\)
of \(J,H\), cancellation would give
\[
  u(w)=\left.\frac{HN^2}{J}\right|_{z=w}
       =\frac{H'(w)N(w)^2}{J'(w)}=w^2\ne0,
\]
contrary to the choice of \(X_0\). Hence \(J\) is
the reduced denominator of \(X\) up to a scalar.
Its degree is four. Since the leading degrees of
\(M^2,zN^2\) have opposite parity when \(M\ne0\),
we must have \(\deg M=2,\ \deg N\le1\).
Make \(M\) monic by scaling \(M,N\) together and
then scale \(U,V\) together to make \(V=J\).
This gives \(K=\beta\) and the equality
\begin{equation}
 \label{eq:iiib-sixteen-form}
 \mathcal T=L_0(M^2+zN^2)+H((z+1)N^2+MN)=tG^4 .
\end{equation}

\emph{The four cases.}
Take \(v^4=r\), so \(t=v^8,\ \beta=v^{16}\) and
\(v\ne0,1\). Write
\[
 M=z^2+m_1z+m_0,\qquad N=n_1z+x,\qquad
 T_i=[z^i]\mathcal T .
\]
Here \(x\) denotes the constant coefficient of \(N\).
The coefficients of \(L_0\), in descending order, are
\(t,\ell_3=v^4+e,\ell_2=v^4+e+\eta,\ell_1=e+\eta,\eta\).
Only degrees \(8,4,0\) occur on the right of
\eqref{eq:iiib-sixteen-form}, and \(T_4^2=tT_0\)
since \((1+\zeta)^2=\zeta\).
The equations
\[
 0=T_7=tn_1^2+\ell_3,\qquad
 0=T_6=tm_1^2+\ell_3n_1^2+\ell_2+n_1^2+n_1
\]
give unique square roots as follows.
\[
 \begin{array}{c|c|c}
 (e,\eta)&n_1&m_1\\\hline
 (0,0)&v^{-2}&(v^4+v^2+v+1)/v^6\\
 (1,0)&(v^2+1)/v^4&(v^3+1)/v^5\\
 (0,1)&v^{-2}&(v^4+v+1)/v^6\\
 (1,1)&(v^2+1)/v^4&(v^3+v+1)/v^5
 \end{array}
\]
Use \(T_1=0\) if \(\ell_1=0\) and
\(\ell_2T_1+T_2=0\) otherwise. Indeed,
\[
 T_1=\ell_1m_0^2+(\eta+1)x^2+m_1x+m_0n_1,\qquad
 T_2=\ell_2m_0^2+\ell_1x^2+\eta m_1^2+n_1^2+x+m_1n_1 .
\]
In each case this determines \(m_0\) linearly. The
coefficient is \(n_1\) in the first case and
\((v^4+1)n_1\) in the second, both nonzero.
Keep the necessary equations \(P_0=P_1=P_2=0\),
where
\[
 \begin{aligned}
 P_0&=T_5=tx^2+x+d_0,\quad
 d_0=\ell_3m_1^2+\ell_2n_1^2+\ell_1+n_1^2+m_1n_1,\\
 P_1&=T_2,\\
 P_2&=T_3=\ell_3m_0^2+(\ell_2+1)x^2+\ell_1m_1^2+
                \eta n_1^2+m_0x+n_1^2+n_1 .
 \end{aligned}
\]
All denominators are supported at \(v=0,1\).

\emph{Elimination over \(\F_2(v)\).}
The calculation in \cite[(A.45) and p.~105]{IIIB149Push}
forms B\'ezout identities for \(P_0,P_i\) by extended
division and clears the coefficient denominators.
Here is a direct reproduction of the resulting
polynomials using just the quadratic \(P_0\).
For \(i=1,2\), reduce \(P_i\) to \(A_ix+B_i\)
modulo \(P_0\). At a common zero we must have
\[
 S_i=tB_i^2+A_iB_i+d_0A_i^2=0 .
\]
Indeed \(S_i=A_i^2P_0+(A_ix+B_i)(t(A_ix+B_i)+A_i)\).
This also applies when \(A_i\) vanishes. To reproduce
the table start with \((A,B)=(0,0)\), and for each
coefficient \(c_j\) of \(P_i\), highest first and
including zeros, make the simultaneous replacement
\[
          (A,B)\longleftarrow(B+A/t,\ c_j+d_0A/t).
\]
This multiplies the remainder by \(x\) and adds \(c_j\).
Form \(S_i\) as above, take its numerator and divide out
all factors \(v,v+1\). The two columns give the resulting
polynomials \(s_i\) in hexadecimal, with bit \(j\)
the coefficient of \(v^j\), counting from zero at the
right. Put \(\Psi=v^4+v^3+v^2+v+1\).
\[
 \begin{array}{c|rr|c}
 (e,\eta)&s_1&s_2&\gcd(s_1,s_2)\\\hline
 (0,0)&\mathtt{4504515}&\mathtt{fffc7f381}&1\\
 (1,0)&\mathtt{4001404441}&\mathtt{44059306fa2f}&1\\
 (0,1)&\mathtt{11044145141005}&\mathtt{110061eccc99fc7}&\Psi^2\\
 (1,1)&\mathtt{5001511}&\mathtt{f003b000f}&1
 \end{array}
\]
For the last column one can use ordinary Euclidean
division, cancelling each leading bit by adding a
shifted copy of the divisor modulo two.

Thus only \((e,\eta)=(0,1)\) with \(\Psi(v)=0\)
remains. This polynomial is irreducible since two has
order four modulo five. In \(\F_2[v]/(\Psi)\) the two
remainders are
\[
 (v^2+1)x+v+1,\qquad
 (v^3+1)x+v^2+v+1 .
\]
The first forces \(x=v^3+v\), which also kills \(P_0\),
the second remainder and \(T_4^2+tT_0\).
Substitution gives \(n_1=v^3,\ m_1=v^2+v,\ m_0=v^3+v+1\).
But \(z=v^3+1\) is a common zero of \(M,N\),
contradicting the reduced expression for \(R\).
The calculation in the residue field covers every
conjugate of \(v\).

Finally the proof of Proposition~\ref{prop:iiib-prym-twists}
applies modulo \(32\). Squaring still gives valuation
two in the case of neither sign modulo four. In the
other case the appropriate sign gives valuation two,
three or four unless \(\lambda\bmod32\) comes from
\(\mu_6\). The bound is now sixteen, so this proposition
and Proposition~\ref{prop:iiib-prym-eight} leave just
the stated triple. Translation gives the assertion on
sections as before.
\end{proof}

For order thirty-two the same argument gives a
denominator of degree twelve. Indeed the pole bound
is \(34\) and the coefficient of degree \(33\) forces
\(\deg V=12\). Thus \(\deg M=6,\ \deg N\le5\).
The four systems just treated do not decide that case.

\subsection{Translation after multiplication by an odd integer}
\label{sec:iiib-oddpull}

What additional information comes from testing the
two points on all odd covers, as in cote~149
\cite[scans~35--36]{GrothCote149}?
In the family just studied we can see a restriction
on their common elliptic image without any hypothesis
on Frobenius. The next subsection will rule out the
pair by a different argument.

Let \(E\) be an ordinary elliptic curve over a finite
field of characteristic two. Over the algebraic closure
let \(D=\langle d\rangle\) have order three and take
\[
  \operatorname{div}(h)=[d]+[-d]-2[O],\qquad
  \pi:B\longrightarrow E,\qquad s^3=h.
\]
We may make a finite extension to define these data
and the deck generator \(\delta\). This is indeed the
cubic of Section~\ref{sec:iiib-prym-field}. Start from
the general Weierstrass form
\cite[II, Theorem~2.4, p.~52]{sel-MilneEC2}.
Inversion adds \(a_1x+a_3\) to the second coordinate.
The existence of a single finite geometric two-torsion
point forces \(a_1\ne0\). Scaling and translating \(x\)
make this linear form \(x\). Translating the second
coordinate by a constant kills the linear term on
the right. Adding a multiple of \(x\) then kills the
quadratic term by an Artin--Schreier equation. We get
\(Y^2+xY=x^3+a^2\), with \(a\ne0\) by smoothness.
Put \(y=(Y+a)/x\). Then \(y^2+y=x+a/x\), and
\(h\) is \(x+b\), up to a constant absorbed in the
choice of \(s\), where \(b=x(d)\ne0\).

Consider the finite subsets of \(E(\bar k)\)
\[
 S=\{\pi(P)\mid 0\ne[P-\delta P]\in J_B[2^\infty]\},
 \qquad S_D=\{u\mid u+D\subset S\}.
\]
Finiteness follows from Proposition~\ref{prop:iiib-prym-field}
after the field extension. Total ramification over \(D\)
gives \(S\cap D=\varnothing\).

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-oddpull}\ignorespaces
If distinct points of \(B\) have geometrically conjugate
prime-to-two sections over a finite extension, their
images in \(E\) are equal to a point \(t_0\) satisfying
\[
   t_0\in [N]S_D+D\quad\text{for every odd }N\ge1.
\]
In particular \(t_0+D\subset S\) and its image in
\(E/D\) is \(2\)-primary.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[supplementary note on odd multiplication pullbacks, following A.29g]{IIIB149Push}.
Compare the use of multiplication in Poonen
\cite[\S3.1, p.~4]{IIIBPoonenLow}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-oddpull:proof}\ignorespaces
The common image follows from
Proposition~\ref{prop:iiib-one-divisible}. It is outside
\(D\) since the points are distinct.

\emph{The covers on which to compare lifts.}
Pull back by \([N]:E\to E\), an \'etale isogeny of degree
\(N^2\) by \cite[I, Theorem~7.2]{c3-MilneAV2008}.
The pullback \(C_N\) is connected. The original cyclic
extension of prime degree is ramified and thus has
trivial intersection with the unramified isogeny
field. The cover \(C_N\to B\) has group \(E[N]\).
Over the new elliptic base with variable \(t\), the
function \(h([N]t)\) has valuation one modulo three
everywhere on \(H_N=[N]^{-1}D\), zero modulo three
elsewhere. Since \(D\subset H_N\), write \(H_N\) as
the union of \(N^2\) cosets \(a+D\). Choose one \(a\)
per coset.

For each \(a\) take the three cubic roots of
\[
                h(t-a-id),\qquad i=0,1,2,
\]
one root for each function. Let \(V\) be the smooth
proper curve of the compositum of these fields and
the field of \(C_N\) over \(E\).
Here and in the next proof we use a field compositum,
as in \cite[Lemma~2.1 and Remark~2.2]{IIIBPoonenLow}.
The cover \(V/E\) is abelian of exponent three. It
has index three along \(H_N\) and is \'etale elsewhere.
Indeed local units have cubic roots over the completed
local rings with algebraically closed residue fields,
so every ramified cubic gives the same local extension
by a cube root of a parameter. Thus \(V\to C_N\)
is \'etale. Over \(B\) the geometric Galois closure
still has odd order. Take the compositum of the
conjugates under \(E[N]\). Its group over \(C_N\)
embeds in a product of elementary abelian three-groups
and the quotient is \(E[N]\).

After a finite constant extension choose lifts to \(V\)
with conjugate sections by
Proposition~\ref{prop:iiib-lift-images}.
They have a common elliptic image \(t\) by
Proposition~\ref{prop:iiib-one-divisible}, and
\([N]t=t_0\). Hence \(t\notin H_N\) and a unique
element \(\sigma\) of the geometric group of \(V/E\)
takes one lift to the other. For every cubic root
\(u^3=f\) used here write \(\chi_f(\sigma)=\sigma^*u/u\).
In an unramified fibre equality of the projected points
is equivalent to triviality of this character on
\(\sigma\). This criterion remains valid when \(f\)
has a zero or pole there of order divisible by three.

\emph{Detecting the displacement.}
Every connected unramified intermediate cover of
\(E\) has genus one. Above it \(V\) still has index
three at all points over \(H_N\), so the lifts have
equal images on it by the same proposition.
In particular, for each \(a\) the three characters
of the translated functions have the same value on
\(\sigma\). Indeed any ratio has divisor divisible by
three and gives such an unramified cover or a trivial
character. Equivalently, on the three roots the
displacement is diagonal as in
Proposition~\ref{prop:iiib-translated}.

One more ratio is essential. The function
\[
           \frac{h([N]t)}{\prod_{a} h(t-a)}
\]
has valuations divisible by three by the coset
decomposition. Its character is therefore also trivial
on \(\sigma\). The character of \(C_N\) is nontrivial
on \(\sigma\), since the images downstairs on \(B\)
are distinct. Thus at least one of the selected
characters is nontrivial. For this \(a\) all three
translations yield distinct deck-related pairs with
conjugate sections. By Lemma~\ref{lem-charp-kummer}
their differences are \(2\)-primary. A displacement
by \(\delta^2\) gives the same test since
\([P-\delta^2P]=-\delta^2[P-\delta P]\).
It follows that \(t-a-id\in S\) for each \(i\).
Thus \(t-a\in S_D\) and \([N]a\in D\), as required.
This works also when \(3\mid N\).

At \(N=1\) use \(S_D+D=S_D\). Each point of \(S_D\)
is torsion since it belongs to a finite group of
rational points. Choose a single odd \(N\) killing
the odd parts of their orders. This gives
\(t_0\in E[2^\infty]+D\), as asserted.
\end{proof}

The coset condition by itself leaves a geometric
question. For instance, for the nonzero \(T\in E[2]\)
we know \(T\in S\) from the Weierstrass points. Its
two translates \(T\pm d\) would require other points.
There is also a limitation to a direct test on
\(J_B\), noted in the supplementary discussion of
\cite[A.29h]{IIIB149Push}. The identity
\[
       [3]=\pi^*\operatorname{Nm}+(2+\delta)(1-\delta)
\]
shows that if the norm and the difference are both
\(2\)-primary then three kills the odd part. The
common kernel contains \(\pi^*E[3]\). This subgroup
is nonzero since a nontrivial line bundle of order
three killed by pullback would give an unramified
cyclic cubic through which \(\pi\) factors. Indeed
its cubic torsor would split after pullback, as
constants have cube roots. Such a factorization is
impossible for a ramified cubic.

\subsection{Two reflections on a cubic cover in characteristic two}
\label{sec:iiib-cubic-reflections}

We now combine the two earlier constructions. Multiplication
gives enough branch points to form pairs. A reflection
exchanges the two members of a pair and fixes a third
branch point, where a different cover ramifies. The
ramification at that third point is what makes the
elliptic quotient useful.

In Proposition~\ref{prop:iiib-reflection} the cubic
was \'etale over a hyperelliptic curve, so a nonidentity
deck transformation had no fixed points. Here the cubic
over the elliptic curve is ramified. We must keep the
elliptic projection as well as both reflection quotients.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-two-reflections}\ignorespaces
Let \(K\) be finitely generated over \(\F_2\) and
let \(C/K\) be smooth, proper and geometrically
connected of genus at least two. Suppose that over
\(\overline K\) it has a Galois map to a curve of
genus one with group \((\Z/3)^r\), \(r\ge1\).
Then geometrically prime-to-two sections distinguish
rational points on \(C\) and on each hyperbolic open
subcurve. For an ordinary elliptic quotient the following
direct proof uses only cubic covers and multiplication
by three to construct the \'etale cover on which to
compare the two points.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29h, pp.~105--108, (A.46), with the accompanying proof of the local calculation]{IIIB149Push}.
Compare the general result of
Corollary~\ref{cor:iiib-orbifold}. The direct argument
has no congruence condition on Frobenius.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-two-reflections:proof}\ignorespaces
First work over finite fields, extending constants to
define the geometric data. Choose an origin on the
genus-one quotient \(E\). If it is supersingular use
Proposition~\ref{prop:iiib-divisor-coset}. Suppose it
is ordinary.

\emph{The two auxiliary quotients.}
For distinct \(A,B\in E\) and \(a=1,2\), choose
a degree-zero divisor \(D_0\) with
\[
             \operatorname{div}(f)=a([A]-[B])+3D_0
\]
for a function \(f\). This is possible by divisibility
of \(\Pic^0(E)\) over the algebraic closure. The smooth
proper model \(T\) of \(z^3=f\) is connected by the
valuation at \(A\). It is totally ramified at \(A,B\)
and unramified elsewhere. Hence \(g(T)=3\).
Put \(\rho(t)=A+B-t\). As in
Proposition~\ref{prop:iiib-branch-pair},
\(D_0+\rho^*D_0\) is principal since \(\rho^*\) acts
by inversion on \(\Pic^0(E)\). Thus \(f\rho^*f=h^3\)
for some function \(h\) after absorbing a constant.
The lift \(\tau\) given by \(z\mapsto h/z\) inverts
the deck generator \(\delta\). Its square multiplies
\(z\) by \(\rho^*h/h\), a constant of cube one. Since
\(\rho\) takes this ratio to its inverse, its square
is also one. Thus \(\tau\) is an involution.

The fixed points of \(\rho\) are the two geometric
solutions of \(2t=A+B\). Neither belongs to the branch
pair. With either fixed point as origin \(\rho\) is
inversion, whose quotient is the projective line by
the Weierstrass equation. Both fixed points have
different exponent at least two, since ramification
is wild, and the sum is four by Riemann--Hurwitz
\cite[Tag 0C1F]{Stacks}. Thus both exponents are two.
Indeed in the ordinary form of
Section~\ref{sec:iiib-oddpull}, the parameter \(u=x/Y\)
at the origin goes to \(u/(1+u)\). Its difference
from the transform has order two.

On each of the two cubic fibres the lift acts as
\(i\mapsto b-i\) on \(\Z/3\), with just one fixed point.
At that point the \'etale projection identifies
completed local rings and intertwines the involutions.
Thus the same different exponent occurs upstairs.
For \(H=T/\langle\tau\rangle\) we obtain
\[
       4=2g(T)-2=2(2g(H)-2)+2+2 ,
\]
so \(g(H)=1\). The same holds for \(H'\) obtained
using \(\tau'=\delta\tau\delta^{-1}\).

\emph{A fibre of index six.}
Suppose an abelian cover \(V/E\) of exponent three
contains \(T\) and ramifies at a fixed point \(x\)
of \(\rho\). Let \(Q\) be the unique fixed point
of \(\tau\) over \(x\), with image \(y\) on \(H\).
Although the fibre of \(T/E\) contains two further
points over \(x\), neither maps to \(y\). The fibre
over \(y\) consists of \(Q\) with index two.
All points of \(V\) over \(Q\) have index three
over \(T\), since \(T/E\) is unramified at \(x\)
and inertia for \(V/E\) is cyclic of order three.
Hence \emph{every} index over \(y\) on \(V\) is six.
Proposition~\ref{prop:iiib-one-divisible} applies
with the prime three even if \(V\to H\) is not
Galois. It also applies to \(V\to H'\) using the
fixed point of \(\tau'\), and to \(V\to E\).

It follows that points of \(V\) with conjugate sections
have the same image in \(T\). Indeed, otherwise their
images \(P_1,P_2\) there would satisfy
\[
     P_2=\tau P_1=\tau'P_1=\delta^2\tau P_1 .
\]
Then \(\delta\) fixes \(P_2\), so over its common
elliptic image with \(P_1\) there is just one point
of \(T\), a contradiction. No lifting of sections
through a cover of even degree has been used.

\emph{Producing the third point.}
Assume first that \(C/E\) is cyclic cubic. It ramifies
since \(g(C)\ge2\). Pull back by \([3]\). As in
Proposition~\ref{prop:iiib-oddpull}, this gives a
connected \'etale \(E[3]\)-torsor \(C'\to C\).
In a Kummer equation \(w^3=F\) of \(C'/E\) obtained
by pullback, the valuations modulo three above any
one original branch point have a common value \(a\ne0\).
The nine points form a coset \(t_0+E[3]\). In the
free \(\F_3\)-module on that coset,
\begin{equation}
 \label{eq:iiib-nine}
 a\sum_{g\in E[3]}[t_0+g]
    =\sum_{0\ne g\in E[3]} a([t_0+g]-[t_0])
\end{equation}
since \(-8a=a\). For each summand choose the preceding
auxiliary \(T_g\) with \(A=t_0+g,\ B=t_0\).
Its reflection fixes \(x=t_0-g\), as \(3g=0\).
This third point belongs to the same coset and
differs from both members of the pair.

Let \(V\) be the curve of the compositum of \(C'\)
and these auxiliaries for all the branch cosets.
It is abelian of exponent three over \(E\).
It ramifies with index three exactly where \(C'/E\)
does. In particular it ramifies at every third point
just found. The local calculation and the argument
with conjugates in Proposition~\ref{prop:iiib-oddpull}
show that \(V\to C\) is \'etale with geometric Galois
closure a three-group. A pair on \(C\) with conjugate
sections can therefore be lifted to one such pair on
\(V\), after extending constants. Its two images agree
on \(E\) and on each \(T_g\) by the index-six argument.

\emph{Recovering the cubic character.}
Writing \(f_g\) for the functions defining the auxiliaries,
take the product over all cosets and all their summands.
By \eqref{eq:iiib-nine} all valuations of
\(F/\prod_g f_g\) are multiples of three.
Its cube root already lies in the compositum.
The corresponding intermediate cover is unramified
over \(E\), possibly trivial. It has genus one, and
the pair has equal images there by
Proposition~\ref{prop:iiib-one-divisible}, since the
indices above a branch point are still three.

In a branch fibre of \(C'/E\) the two images on \(C'\)
automatically agree. Elsewhere we have a common
unramified fibre of \(V/E\). The deck transformation
carrying one lift to the other has trivial value under
all the auxiliary characters and the residual character.
Their product is the character of \(C'\), so the
images on \(C'\), and hence on \(C\), again agree.

For \(D=\{O,d,2d\}\) in
Section~\ref{sec:iiib-oddpull} one can omit the
multiplication step. Use
\[
            (1,-1,0)+(0,-1,1)=(1,1,1)
                         \quad\text{in }\F_3^D .
\]
Each pair omits a point fixed by its reflection since
the three points sum to zero and three kills them.
The residual unramified character is treated just as
above. This proves separation without deciding which
other torsion values the difference map can take.

\emph{Character quotients and specialization.}
For \(G=(\Z/3)^r\) there is a ramified fibre and its
indices are three. Hence the images on \(E\) agree.
For every nontrivial character \(\chi:G\to\mu_3\)
the quotient \(C_\chi=C/\ker\chi\) is cyclic cubic
over \(E\). If ramified it has genus at least two and
the cyclic proof applies. Otherwise it has genus one
and the indices in \(C\to C_\chi\) above any original
branch point are three. Thus the images agree in
every \(C_\chi\). In the common fibre write \(Q=gP\)
and \(I=\operatorname{Stab}_G(P)\). We have
\(g\in I\ker\chi\) for every \(\chi\). Characters of
\(G/I\) separate elements, so \(g\in I\), including
in a branch fibre.

Over a finitely generated field first take a finite
extension of the base field defining the map and action.
Extending just the constants need not define them.
Use the proper specialization argument in the proof
of Theorem~\ref{thm-charp-fg}, as in
Corollary~\ref{cor:iiib-orbifold}. Spread out the
curves, action, quotient and two sections, shrinking
to preserve smoothness, genera, faithfulness and the
disjointness of distinct sections. The group has odd
order, so averaging commutes with specialization of
invariants. Both kinds of genus-one fibre are covered.
A geometric conjugator specializes to one on a closed
fibre, impossible for distinct points by what we
have proved. On an open subcurve use the map to the
compactification.
\end{proof}

For a two-point cyclic cover of odd prime degree
\(\ell>3\), the same reflection on an ordinary elliptic
base gives \(g(T)=\ell\) and \(g(H)=(\ell-1)/2\).
The elliptic comparison alone no longer applies.
Also, in a cyclic group of order nine every cubic
character kills the subgroup of order three. These
are limits of the two steps in the direct argument.

\subsection{A quintic reflection with geometrically simple quotient}
\label{sec:iiib-quintic-reflection}

A quotient of genus two might still map to an elliptic
curve. In the next example even this possibility disappears.
The distinction from Theorem~\ref{thm-theta-quintic} is
where the ramification occurs. There one starts with an
\'etale quintic over a genus-two curve and requires a Prym
of \(2\)-rank zero. Here the quintic ramifies over an
ordinary elliptic curve.

For the dihedral action on an unramified cyclic cover of a
hyperelliptic curve, compare Bruin and Flynn
\cite[\S1, before Lemma~2]{IIIBBruinFlynn} and Ellenberg's
case~1c \cite[p.~10 of the author's text]{IIIBEndJac}.
The former use a number field for their explicit descent.
The latter's Main Theorem~(1) assumes an odd prime greater
than five and characteristic prime to twice that prime.
Here the reflection itself is wildly ramified. We count
the points of its quotient directly.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-quintic-reflection}\ignorespaces
Write \(k=\F_2[r]/(r^6+r+1)\), \(q=64\). There is a
geometrically cyclic cover \(T\to E\) of degree five over
\(k\), branched only at two points whose difference has
order five, with
\[
  E:\quad Y^2+XY=X^3+r^5X^2+r^3+r^2+r .
\]
A reflection defined over \(k\) has quotient \(H\) of
genus two with ordinary, geometrically simple Jacobian.
Over \(\bar k\) every morphism from \(H\) to an elliptic
curve or to an abelian variety of \(2\)-rank zero is
constant.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29i, pp.~108--110, (A.47)--(A.49), and the accompanying counts]{IIIB149Push}.
For the surface criterion see Howe and Zhu
\cite[Theorem~6]{IIIBHoweZhu}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-quintic-reflection:proof}\ignorespaces
\emph{The cover and the reflection.}
Encode a polynomial in \(r\) by evaluating its coefficients
\(0,1\) at \(2\), in ascending powers. The coefficients
\(a_2,a_6\) of \(E\) are \(32,14\). The partial derivatives
on the affine chart can vanish together only at \((0,0)\),
which is off the curve. The point \(O\) at infinity is smooth.
The point over \(X=0\) is fixed by
\((X,Y)\mapsto(X,X+Y)\), so \(E\) is ordinary.
For \(P=(38,45)\) the chord law gives
\[
 2P=(59,9),\quad 4P=(55,24),\quad 5P=(61,6),
 \quad 10P=(37,63),\quad 25P=O .
\]
Indeed a chord of slope \(m\) through \(U,V\) gives
\(X(U+V)=m^2+m+a_2+X(U)+X(V)\). For a tangent take
\(m=X+Y/X\). Thus \(A=-5P\) has order five.

Write \(L_{U,V}=Y+mX+d\) for the corresponding line
and \(v_U=X-X(U)\). Put
\[
 f=\frac{L_{P,P}^2 L_{2P,2P}L_{4P,P}}{v_{2P}^2 v_{4P}},
 \qquad h=\frac{L_{P,A-P}}{v_A},\qquad \rho(t)=A-t .
\]
The third intersection is \(-U-V\). Cancelling the vertical
pairs gives
\[
 \begin{aligned}
 \operatorname{div}(f)&=5[P]+[A]-6[O],\\
 \operatorname{div}(h)&=[P]+[A-P]-[A]-[O].
 \end{aligned}
\]
Hence \(f\rho^*f/h^5\) is constant. It equals one by
evaluation at the point over \(X=0\), as detailed below.
Also \(\rho^*h/h\) has fifth power one and applying
\(\rho\) takes this constant to its inverse. Thus
\(\rho^*h=h\).

The smooth proper model of \(z^5=f\) is geometrically
connected by the valuation at \(A\). The points \(O,A\)
are totally ramified and all others unramified. The
rotation \(z\mapsto\zeta z\) for a primitive fifth root
\(\zeta\) is defined over \(K=\F_{q^2}\), since
\(q\equiv-1\bmod5\), and Frobenius interchanges it with
its inverse. The involution
\(\tau(t,z)=(\rho(t),h(t)/z)\) is defined over \(k\).
The calculation of Proposition~\ref{prop:iiib-two-reflections}
applies with five sheets. Over each of the two fixed
points of \(\rho\) there is one fixed lift with different
exponent two. Hence
\[
     2g(T)-2=2\cdot4=8=2(2g(H)-2)+4 .
\]

\emph{Counting on the normalization.}
Use \(K=\F_2[s]/(s^{12}+s^3+1)\) with the same binary
convention in \(s\) and send \(r\) to \(163\). The two
moduli have no monic factor of degree from one through
half their respective degrees, by division. In these
coordinates \(P=(202,2506)\), \(A=(1227,73)\). The
four lines in order of appearance in \(f,h\) have
\((m,d)\) equal to
\[
 (3562,105),\quad (1187,72),\quad (2376,1056),
 \quad (2305,33).
\]
At \(R=(0,1186)\) the values of \(f(R), f(\rho R),h(R)\)
are \(1187,3562,2539\). The product of the first two
is the fifth power of the third.

For each \(X\ne0\) use the two solutions of
\[
  (Y/X)^2+Y/X=X+a_2+a_6/X^2
\]
when the absolute trace on the right is zero, and none
otherwise. Including \(O\) and the point above zero gives
\(50\) and \(4000\) points of \(E\) over \(k,K\).
As a check, among the \(4096\) ordinates in \(K\), the
numbers giving \(0,1,2,3\) distinct abscissae are
\(1437,1988,2,669\), respectively.

Each branch point contributes one. Elsewhere take the
leading unit \(u_R\) of \(f\). At \(P\) one must divide
\(z\) by \(X-X(P)\) before taking the residue. Here are
all five exceptions to direct substitution, with local
parameter \(w=X-X(R)\).
\[
 \begin{array}{c|r|r}
    R & \operatorname{ord}_R f & u_R\\ \hline
    (202,2506)&5&2434\\
    (73,2467)&0&2434\\
    (73,2538)&0&2467\\
    (3530,2409)&0&2507\\
    (3530,1187)&0&3490
 \end{array}
\]
To reproduce the table, a vanishing line of slope \(m\)
at \((x,y)\) has linear coefficient \(x+y/x+m\).
If this is zero its quadratic coefficient is
\((x+m^2+m+a_2)/x\), by substitution of
\(X=x+w\) in the equation. It is nonzero for the
tangencies used here. Take the product of the leading
terms with the displayed exponents. Each vanishing
vertical line contributes \(w\).

Fifth powering permutes \(k\), so \(\#T(k)=50\).
Over \(K\) count five points if \(u_R^{819}=1\),
zero otherwise. The test succeeds at \(888\) of
the \(3998\) unramified points, giving
\(\#T(K)=2+5\cdot888=4442\).

\emph{Counting on the quotient.}
Let \(F\) raise coordinates to the \(q\)-th power.
For an involution \(\iota\) defined over \(k\) on a
curve \(D\), write \(k_j=\F_{q^j}\). Then
\[
 2\#(D/\langle\iota\rangle)(k_j)
   =\#D(k_j)+\#\operatorname{Fix}(\iota F^j).
\]
Indeed, \(F^j\) either fixes both points of a stable
pair or exchanges them. A stable singleton contributes
one to each term. Since \(E/\langle\rho\rangle\) has
genus zero and a rational point, the twisted counts on
\(E\) are \(2(q^j+1)-\#E(k_j)\), namely \(80,4194\).

For \(j=1\) every twisted fixed point is defined over \(K\),
since \((\tau F)^2=F^2\). Select \(R\in E(K)\) with
\(R+F(R)=A\). None is a branch point or an exception
in the table, since all are rational over \(k\)
and none doubles to \(A\). The same holds for
\(-A\). On this set \(h(R)\in k^*\) and
\(h(R)^5=f(R)^{65}\). When \(f(R)\) has a fifth root
\(z\in K\), its norm \(z^{65}=f(R)^{13}\) lies in
\(k^*\), hence equals \(h(R)\) by uniqueness of the
fifth root there. This is precisely the fixed point
condition. Thus a single test suffices. Of the \(80\)
selected points, \(18\) satisfy \(f(R)^{819}=1\).
All five lifts of each are fixed.

For \(j=2\) the action of \(\tau F^2\) on the rotations
is inversion. On each of the \(4194\) corresponding
fibres it therefore has exactly one fixed point. Neither
branch point occurs, since \(\rho\) exchanges them.
We obtain
\[
   \#H(k)=(50+90)/2=70,\qquad
   \#H(K)=(4442+4194)/2=4318 .
\]

\emph{The Jacobian.}
The trace formula and the reciprocal pairing
\cite[Theorem~11.1 and Proposition~11.2]{MilneJacobian}
\cite[II, Lemma~1.2]{c3-MilneAV2008}
give power sums \(-5,-221\) and Frobenius polynomial
\begin{equation}
 \label{eq:iiib-quintic-frobenius}
 P_H(X)=X^4+5X^3+123X^2+320X+4096 .
\end{equation}
Indeed the middle coefficient is \((25+221)/2\).
It is odd, giving two unit roots and two of valuation
\(v_2(q)\) by reciprocity. Thus the surface is ordinary
\cite[Theorem~2.1, end of proof]{IIIBPrescribed}.
Modulo seven, the successive monic remainders starting
with \(X^{49}-X,P_H\) are
\[
 X^3-2X^2-2X-2,\qquad X^2-1,\qquad X-3,\qquad 1.
\]
Every linear or irreducible quadratic factor would divide
\(X^{49}-X\). This proves irreducibility and hence
simplicity over \(k\).

Howe and Zhu \cite[Proposition~3 and Theorem~6]{IIIBHoweZhu}
detect the first extension where the field generated by
a Frobenius power drops in degree. For a simple ordinary
surface with coefficients \(a,b\) of \(X^3,X^2\), the
only possible first splitting degrees are \(2,3,4,6\).
They require respectively
\[
   a=0,\qquad a^2=q+b,\qquad a^2=2b,\qquad
   a^2=3b-3q .
\]
Here \(a=5\) and \(25\) differs from \(187,246,177\).

One can also see directly why all extensions work, by
the root ratios of \cite[A.29i]{IIIB149Push}. Expanding
the resultant gives
\[
 \operatorname{Res}_X(P_H(X),P_H(ZX))
  =64^4(Z-1)^4 B(Z)C(Z)^2,
\]
where
\[
 \begin{aligned}
 B(Z)&=4096(Z^4+1)+14144(Z^3+Z)+20121Z^2,\\
 C(Z)&=64(Z^4+1)+5(Z^3+Z)-93Z^2.
 \end{aligned}
\]
No cyclotomic polynomial divides \(B\) or \(C\).
Indeed such a monic divisor would retain its degree
modulo two and have nonzero constant term.
The reductions are \(Z^2\) and \(Z(Z^2+Z+1)\).
Only a quadratic reducing to \(Z^2+Z+1\) is possible,
so only \(\Phi_3,\Phi_6\) need be tried. The remainders
of \(C\) are \(162(Z+1),152(1-Z)\), respectively.

Thus distinct roots have distinct \(j\)-th powers
for every \(j\ge1\). These four powers are still
conjugate over \(\Q\). A proper positive-dimensional
geometric abelian subvariety would descend to a finite
extension and give a proper factor of its Frobenius
polynomial. This proves geometric simplicity directly.

After translation any map in the statement factors
through \(J_H\) by the universal property
\cite[III, Proposition~6.1]{c3-MilneAV2008}.
A nonzero homomorphism has finite kernel by simplicity.
Its image has dimension two and \(2\)-rank two, which
is impossible in either target.
\end{proof}

This excludes two ways of using this particular reflection
quotient. A different fifth root of the branch divisor
in the Picard group can give a different cover. Nor does
the argument exclude maps from a further \'etale cover
of \(H\). The point separation assertion for \(T\)
itself follows from Corollary~\ref{cor:iiib-orbifold}.

\subsection{Cartier on a cyclic cover with two branch values}
\label{sec:iiib-paired-cartier}

Which part of Proposition~\ref{prop:iiib-quintic-reflection}
depends on the choice of a fifth root in the Picard group?
We first consider ordinariness, allowing any odd degree
\(n>1\). Work over an algebraically closed field \(k\)
of characteristic two. Let \(E\) be an ordinary elliptic
curve with origin \(O\), and write \(T_2\) for its
unique nonzero geometric point of order two.

For the cyclic type \((n,1,n-1)\) of Bouw
\cite[Definition~4.1 and Lemma~4.3, pp.~303--305]{IIIBBouw},
the two fractional parts for every nontrivial character
add to one. Each such character therefore occurs once in
\(H^1(C,\mathcal O_C)\) over an elliptic base, and the
upper bound on the \(2\)-rank is \(n\), including the
invariant line. By \cite[Proposition~8.1 and Corollary~8.2,
pp.~319--321]{IIIBBouw} there are positions of the two
points where all covers of that type attain the bound.
In the degeneration there, the cover of the rational
component has genus zero, as one sees from \(w^n=X\),
and the components over \(E\) are ordinary \'etale
covers of \(E\). Their ranks together with the cycles
of the dual graph account for the full genus.

Here we keep the branch points fixed. As in
Proposition~\ref{prop:iiib-orbit-rank}, the stable image
can be read one character orbit at a time. Ramification
now enters through the divisor of each differential.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-paired-cartier}\ignorespaces
Let \(\pi:C\to E\) be connected and cyclic of odd degree
\(n>1\), branched only at \(A,O\), with full inertia at
both. It admits a presentation
\begin{equation}
 \label{eq:iiib-paired-kummer}
 z^n=f,\quad \operatorname{div}(f)=n[P]+[A]-(n+1)[O],
 \quad nP=-A\ne O .
\end{equation}
The curve \(C\) has genus \(n\). It is nonordinary
precisely when \(P\) has finite even order at most \(n-1\).
If \(A\) has odd order, \(C\) and every quotient by a
reflection lifting \(t\mapsto A-t\) are ordinary for
every choice of \(P\). The quotient has genus
\((n-1)/2\).
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29j, pp.~110--112, (A.50)--(A.54)]{IIIB149Push}.
For Cartier and its stable rank see
\cite[\S2f, p.~513]{IIIBElkinPries} and
\cite[Lemma~4.2.6, p.~37]{IIIBPries}.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-paired-cartier:proof}\ignorespaces
The two valuations modulo \(n\) sum to zero. Since
both are units, replacing a Kummer generator by a
suitable power gives residues \(1,-1\). Thus the
divisor differs from \([A]-[O]\) by \(n\) times
a degree-zero divisor. Represent its class by
\([P]-[O]\) and adjust \(f\) by an \(n\)-th power.
The elliptic sum gives \(nP=-A\), and conversely
this equality makes the indicated divisor principal.
Tame Riemann--Hurwitz gives \(2g(C)-2=2(n-1)\).

In the Weierstrass form of Section~\ref{sec:iiib-oddpull},
\(\operatorname{div}(X)=2[T_2]-2[O]\).
The differential \(\omega_E=dX/X\) is regular because
the orders are even. It is nonzero since \(X\) is
separating, and is fixed by Cartier.
For \(1\le j<n\) put \(R_j=-jP\) and take
\[
  \operatorname{div}(g_j)=j[P]+[R_j]-(j+1)[O],
  \qquad \omega_j=g_j z^{-j}\pi^*\omega_E .
\]
Again the elliptic sum gives existence. Denote the
points above \(A,O\) by \(A',O'\). We have
\(\operatorname{div}(z)=\pi^*[P]+[A']-(n+1)[O']\),
while \(\pi^*\omega_E\) has order \(n-1\) at each
ramified point. Subtracting divisors gives
\begin{equation}
 \label{eq:iiib-paired-order}
 \operatorname{div}(\omega_j)
   =\pi^*[R_j]+(n-1-j)[A']+(j-1)[O'] .
\end{equation}
This equality includes \(P=A\). If \(R_j=A\) or \(O\),
the first term contributes \(n\) there. If \(R_j=P\)
away from the branch points, it contributes one at
every point above \(P\). Thus all the forms are regular.
Their characters \(\zeta\mapsto\zeta^{-j}\) are distinct.
With \(\pi^*\omega_E\) they form a basis.

The parameter \(X\) remains separating in the separable
extension \(k(C)/k(E)\). For \(u=a^2+Xb^2\) we have
\(\mathcal C(u\,dX)=b\,dX\), so the coefficient must
be a square for Cartier to vanish. An element of \(k(E)\)
cannot gain a square root in a separable extension.
On \(E\) a function is a square precisely when its
divisor is even and the half-divisor is principal,
since \(k\) is algebraically closed.

For even \(j\) the coefficient of \(\omega_j\) modulo
squares is \(g_j/X\). Its divisor is
\[
  j[P]+[R_j]+(1-j)[O]-2[T_2].
\]
Evenness requires \(R_j=O\), and the half-divisor
then represents \((j/2)P-T_2\). For odd \(j\) replace
\(z^{-j}\) by \(f\) modulo squares, since \(n+j\)
is even. The divisor of \(g_jf/X\) is
\[
 (j+n)[P]+[R_j]+[A]-(j+n)[O]-2[T_2].
\]
Now \(R_j=A\) is necessary. The half-divisor represents
\(((j+n)/2)P+A-T_2=((j-n)/2)P-T_2\).
In each case triviality of the displayed class implies
the parity condition by doubling. Thus
\begin{equation}
 \label{eq:iiib-paired-kernel}
 \mathcal C(\omega_j)=0
 \quad\Longleftrightarrow\quad
 \begin{cases}
    (j/2)P=T_2 & \text{if \(j\) is even},\\
    ((n-j)/2)P=T_2 & \text{if \(j\) is odd}.
 \end{cases}
\end{equation}

The invariant line is generated by a fixed form.
On the other lines Cartier takes index \(j\) to
\(2^{-1}j\bmod n\) by inverse Frobenius semilinearity.
Let \(B\) be the indices in \eqref{eq:iiib-paired-kernel}
where the map is zero. For the orbits \(\mathcal O\)
of doubling on the nonzero residues, this gives
\[
 f_2(C)=1+\sum_{\mathcal O\cap B=\varnothing}|\mathcal O| .
\]
Indeed a zero map kills the entire orbit under iteration,
while otherwise the maps are bijective on these lines.
This computes the stable rank, including all conductors.

Each parity in \eqref{eq:iiib-paired-kernel} tests all
multiples \(bP\) for \(1\le b\le(n-1)/2\).
The first positive \(b\) giving \(T_2\) exists precisely
for finite even order \(d\) and is then \(d/2\).
This proves the criterion. For \(A\) of odd order \(m\),
\(mnP=O\) forces odd order for every \(P\). If \(m=n\),
then \(P\) has order \(n^2\), by taking each prime
valuation in the order of \(nP\). For \(n=\ell^a\)
and \(m=\ell^b\) with \(\ell\) prime and \(b>0\), its
order is \(\ell^{a+b}\).

Finally set \(\rho(t)=A-t\). The divisor
\([P]+[\rho P]-[O]-[A]\) is principal. A function
\(h\) with this divisor can be scaled to satisfy
\(h^n=f\rho^*f\). The constant \(\rho^*h/h\) has
order dividing both \(n\) and two. Thus
\(z\mapsto h/z\) over \(\rho\) gives the desired
involution. Inversion on the rotations gives a unique
fixed lift above each of the two fixed points of \(\rho\).
Both have different exponent two, as in
Proposition~\ref{prop:iiib-two-reflections}.
Writing \(H\) for the quotient, we get
\(2n-2=2(2g(H)-2)+4\). Pullback from \(H\) on regular
differentials is injective by separability and commutes
with Cartier, by the separating parameter formula.
Thus \(H\) is ordinary whenever \(C\) is.
\end{proof}

For odd-order \(A\) this rules out nonconstant maps
from either curve to an abelian variety of \(2\)-rank
zero. Indeed the image of the induced homomorphism
would be an ordinary quotient, by the isogeny argument
of Proposition~\ref{prop:iiib-ordinary-cubic}.
In degree three the extra ramification in
Proposition~\ref{prop:iiib-two-reflections} is precisely
what allowed an ordinary elliptic quotient to be used.

\subsection{Separation by reflection quotients of rank zero}
\label{sec:iiib-opposite}

There is a different way to use the two reflections when
the difference of the branch points has even order. One
can sometimes choose the root in \eqref{eq:iiib-paired-kummer}
so that both reflection quotients have \(2\)-rank zero.
The choice need only work once. An unramified cover of
the elliptic curve accounts for the other choices.

\begin{proposition}
\leavevmode\clubpenalty=10000\relax\label{prop:iiib-opposite}\ignorespaces
Let \(C\) be a smooth proper geometrically connected curve
of genus at least two over a finitely generated field of
characteristic two. Suppose that geometrically \(C\)
admits one of the following covers \(C\to E\) of an
ordinary elliptic curve.
\begin{enumerate}
\item The cover is cyclic of odd degree \(n\), and its
Kummer residues \(a(t)\in\Z/n\), taken to be zero off the
branch locus, satisfy \(a(t+T_2)=-a(t)\) for every \(t\).
\item The cover is abelian of odd order and each cyclic
character quotient has this property.
\item The cover is cyclic of odd prime degree \(\ell\)
and branched at just two points. Their difference has
even order \(d\le\ell-1\), and \(2,-1\) generate
\((\Z/\ell)^*\).
\end{enumerate}
In each case geometrically prime-to-two sections
distinguish rational points on the curve and on its
hyperbolic open subcurves. In the first two cases
partial inertia is allowed.
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[A.29k, pp.~112--115, (A.55)--(A.56)]{IIIB149Push}.
Corollary~\ref{cor:iiib-orbifold} gives the conclusion
more generally. We give the direct proof to exhibit the
covers and the maps that distinguish the points.}
\begin{proof}
\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop:iiib-opposite:proof}\ignorespaces
Begin over a finite field, allowing finite extensions to
define the geometric data. We use \(O\) as one of the
two branch points in each auxiliary cover.

\emph{The choice of root.}
First take \(A=P=T_2\) in
Proposition~\ref{prop:iiib-paired-cartier}. Take the
function \(f_0=X^{(n+1)/2}\) with divisor
\((n+1)([T_2]-[O])\). Since \((n+1)/2\) is prime to
\(n\), the same extension \(C_0/E\) is given by \(w^n=X\).
Let \(j_0\) be the smallest positive representative in
one nonzero orbit under doubling modulo \(n\). It is odd,
since otherwise its half is smaller in the same orbit.
It is less than \(n/2\), since otherwise \(2j_0-n\) is
smaller. Thus \(2j_0\) gives a zero map in
\eqref{eq:iiib-paired-kernel}. On \(C_0\) the stable
Cartier image consists just of the line generated by
the pullback of \(\omega_E\).

For the third case write \(A\) for the branch difference.
Multiplication by \(\ell\) permutes \(\langle A\rangle\),
so we may choose \(P\) there with \(\ell P=-A\).
It has order \(d\). In \eqref{eq:iiib-paired-kernel}
both \(d\) and \(\ell-d\) give zero maps, since
\((d/2)P=T_2\). Their doubling orbits exhaust the
nonzero indices by the generation hypothesis.
Thus the same stable image occurs on this choice of
\(C_0\). For \(\ell=5\) this includes branch differences
of orders two and four.

\emph{The reflection quotient.}
For either choice, put \(H=C_0/\langle\tau\rangle\)
as in Proposition~\ref{prop:iiib-paired-cartier}.
Every regular differential pulled back from \(H\)
vanishes to order at least two at each of the two
fixed points, by the different. The pullback from
\(E\) of \(\omega_E\) is nonzero at both of them,
since \(C_0\to E\) is unramified there. The image
from \(H\) is stable under Cartier, so its intersection
with the stable image on \(C_0\) is zero. Consequently
\(f_2(H)=0\).

For \(A=P=T_2\) one can see this also on an equation.
Use \(Y^2+XY=X^3+aX^2+c^2\), \(c\ne0\), and put
\(v=(Y+c)/X\). Then
\[
  v^2+v=X+a+c/X=w^n+a+c/w^n .
\]
On \(E\) the function \(v\) has simple poles at
\(O,T_2\), as is seen by pulling back the poles of
\(X+c/X\). Thus the two points in a fibre of \(v\)
sum to \(T_2\). The substitution \(X\mapsto c/X\)
fixing \(v\) is the reflection \(t\mapsto T_2-t\).
For \(b^n=c\) lift it by \(w\mapsto b/w\).
Writing \(s=w+b/w\), use the Dickson polynomials
\[
 D_0=0,\quad D_1=s,\quad
 D_m=sD_{m-1}+bD_{m-2}.
\]
Induction gives \(D_m=w^m+(b/w)^m\).
The fixed field is generated by \(v,s\) since
\(w^2+sw+b=0\) and the lift is nontrivial. Thus
\[
            H:\quad v^2+v=D_n(s,b)+a .
\]
The right hand side has one pole of odd order \(n\).
The map to the \(s\)-line is \'etale on the affine chart
and the pole is totally ramified. At infinity \(s,v\)
have pole orders \(2,n\). Hence \(dv\) has order
\(-n-1\) and \(dv=D_n'(s,b)\,ds\) gives order \(n-3\)
for \(ds\). As in Proposition~\ref{prop:iiib-one-divisible},
the basis \(s^i ds\), \(0\le i<(n-1)/2\), has nilpotent
Cartier action.

\emph{Separation on \(C_0\).}
Let \(\delta\) generate the rotations and
\(\tau'=\delta\tau\delta^{-1}\). The two quotients
by \(\tau,\tau'\) have positive genus and \(2\)-rank
zero. Points with geometrically conjugate sections have
equal images in both by the Abel map, as in
Proposition~\ref{prop:iiib-lift-images}, taking the
identity cover. They also have equal images in \(E\)
by Proposition~\ref{prop:iiib-one-divisible}.
If distinct \(R,S\) have both reflection images equal,
then \(S=\tau R=\tau'R\). Since \(\tau'=\delta^2\tau\),
\(\delta^2\) fixes \(S\) and so does \(\delta\).
This gives just the two branch points upstairs. They
are exchanged by the reflection and have distinct
elliptic images. This last comparison is essential.

\emph{Changing the root.}
For another fully ramified cyclic cover of the same
degree and pair, write \(z^n=F\), \(u^n=f_0\) for the
given and selected covers with residues \(1,-1\).
The field generated by \(z/u\) defines an unramified
cover \(U/E\) of degree \(m\mid n\), since all orders
of \(F/f_0\) are divisible by \(n\). We use the connected
cover, possibly \(E\) itself. No nontrivial subcover
of \(C_0/E\) is unramified. Thus its compositum \(V\)
with \(U\) has degree \(nm\) over \(E\), contains \(C\)
and has index \(n\) at each branch value. It is
\'etale of degree \(m\) over \(C\), with odd geometric
Galois closure.

Use the lifting assertion of
Proposition~\ref{prop:iiib-lift-images} to compare a
single pair on \(V\). Its images agree in \(C_0\)
by the preceding argument, and in the genus-one
curve \(U\) by Proposition~\ref{prop:iiib-one-divisible}
applied to \(V/U\). Away from the branch values the
two characters determine that of \(z\) by multiplication.
Over each branch value \(C\) has only one point.
This proves the assertion for every root, including
the third case.

\emph{Partial inertia and several pairs.}
In the first case order the pairs \(A_i,B_i\) so
\(A_i=B_i+T_2\), and represent \(a(A_i)\) by
\(0<a_i<n\). Put
\[
 d_i=\gcd(n,a_i),\quad e_i=n/d_i,\quad b_i=a_i/d_i .
\]
With origin \(B_i\) use the selected degree-\(e_i\)
cover \(C_i\), written \(u_i^{e_i}=f_i\) with residues
\(1,-1\). Put \(w_i=u_i^{b_i}\). Its character has
order \(e_i\), and
\[
                 w_i^n=f_i^{a_i}.
\]
In particular the residue at \(A_i\) is \(a_i\bmod n\),
since \(a_i(e_i+1)\equiv a_i\bmod n\).

Take the compositum \(V\) of \(C\) and the \(C_i\)
over \(E\). It is abelian of odd order. At either
member of pair \(i\) the only ramified factors are
\(C,C_i\), both of index \(e_i\). Over the completed
local field with algebraically closed residue field
both tame extensions are generated by an \(e_i\)-th
root of a uniformizer, since units have such roots.
Hence the index remains \(e_i\) and \(V/C\) is \'etale.
The character left over is given by
\[
  w_U=z/\prod_i w_i,\qquad
  w_U^n=F/\prod_i f_i^{a_i}.
\]
All valuations of the right hand side are divisible
by \(n\), so \(w_U\) defines an unramified quotient
\(U/E\). There is at least one branch pair, since
\(g(C)\ge2\). Over any point of \(U\) above that pair,
all indices of \(V/U\) are \(e_i>1\).

Lift the pair of points to \(V\) as before. Their
images agree on every \(C_i\) and on \(U\), hence
on \(E\). Take a deck transformation \(g\) of \(V/E\)
carrying one to the other. The rotations of the roots
\(z,w_U,w_i\) are related by
\[
              \chi_z(g)=\chi_U(g)\prod_i\chi_i(g)
              \quad\text{in }\mu_n .
\]
At an unramified value all factors are one. At pair
\(i\) all except possibly \(\chi_i(g)\) are one.
The latter belongs to \(\mu_{e_i}\), exactly the
inertia of \(C/E\) there. Thus the original points
on \(C\) agree, without having to reconstruct a
ramified point of the whole compositum.

\emph{Abelian covers.}
For the second case let \(G\) be the deck group.
A ramified cyclic quotient over \(E\) has genus at
least two and is covered by the first case. On an
unramified quotient the images agree by
Proposition~\ref{prop:iiib-one-divisible}, since the
Galois map from \(C\) to this genus-one curve must
ramify. The same holds on \(E\). Write \(S=gR\) on
\(C\), and put \(I=\operatorname{Stab}_G(R)\).
Equality on the quotient for \(\chi\) means
\(g\in I\ker\chi\). The characters of \(G/I\) already
force \(g\in I\).

Finally extend the finitely generated ground field
by a finite extension defining the data. Spread out
as in Proposition~\ref{prop:iiib-two-reflections},
keeping the elliptic fibres ordinary and the marked
branch points disjoint. The two-torsion section stays
nonzero after shrinking. Keep each specified finite
order by retaining the equality for that multiple and
excluding the equalities for smaller positive multiples.
The tame residues persist by spreading the Kummer
divisors and removing vertical components. The same
specialization to a closed fibre rules out distinct
points with conjugate sections. Use the compactification
for open subcurves.
\end{proof}

Odd isogenies cannot turn points of odd order into
points of order two, even by taking inverse images.
The two constructions therefore use different branch
configurations.

\providecommand{\G}{\mathrm{Gal}}
\providecommand{\GQ}{G_{\Q}}
\providecommand{\cO}{\mathcal O}
\providecommand{\cts}{\mathrm{cts}}
\providecommand{\tr}{\mathrm{tr}}
\providecommand{\Sha}{\operatorname{Sha}}
\providecommand{\kk}[1]{[#1]}

\chapter[Selmer sections and finite tests]{Selmer sections after Stix: elliptic realization and finite tests}
\label{ch:selmer-sections}
\begin{readerhead}
\rhitem{The question.}
Conjecture~A \cite[cote~149, scan~56]{GrothCote149} for the curve
\(U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\), the case in which his proof that packets are distinct did
not apply. This chapter and the eight that follow study the \emph{Selmer} sections of \(U\): those that at every
prime \(p\) are the section of a point \(t_p\in U(\mathbb Q_p)\) (an \emph{ordinary} localization,
\emph{integral} if \(t_p\) and \(1-t_p\) are units) or lie in the packet of a cusp.
At the real place one uses the connected component of a real point.
For full sections the local conditions follow from Proposition~\tref{prop-fermat-local-affine}
using the preprint \cite[Theorem~1.1]{fer-OpenAI2026Padic}. Here we can
start with the local conditions themselves. The nine chapters were
written as one text. This chapter also announces the results of
Chapters~\tref{ch:ordinary-kummer-tests} and~\tref{ch:integral-nilpotent-obstructions}.

\rhitem{What it proves.}
A section \(s\) pulls the Legendre family \(y^2=x(x-1)(x-t)\) back to representations
\(V_r=s^*T_r\otimes\mathbb Q_r\) of \(G_{\mathbb Q}\), of dimension two, one for each prime \(r\). For a Selmer
section that is not cuspidal, and one prime \(r\), three conditions are equivalent: \(V_r\) is ramified at
finitely many primes; all but finitely many localizations are ordinary and integral; there is a rational number
\(a\ne0,1\) such that the lattices \(s^*T_r\), with their marked points of order two, are those of
\(E_a\colon y^2=x(x-1)(x-a)\) for every \(r\) (Theorem~\tref{thm-sel-realization}). Then \(a\) is unique. This
does not yet say that \(s\) is the section \(s_a\) of the point \(a\): at a prime where \(E_a\) has
multiplicative reduction, a section in the packet of a cusp can have the same local representations as a point.
The rest of the chapter analyses these primes through Tate's uniformization
(Proposition~\tref{prop-legendre-cusp-tate}) and proves \(s=s_a\) in the following cases: \(j(E_a)\) has at most
one prime in its denominator; \(a\) and \(1-a\) are units outside a set of at most two primes
(Theorem~\tref{thm-legendre-two-primes}), in particular for the twenty-one solutions of the unit equation in
\(\mathbb Z[1/6]\) (Corollary~\tref{cor-sel-twenty-one}); \(a=5/14\)
(Theorem~\tref{thm-legendre-five-fourteen}); and, under a hypothesis on the rank and the Tate--Shafarevich group
of the cubic \(aX^3+(1-a)Y^3=Z^3\), a further family (Theorem~\tref{thm-legendre-rankone}).
Theorem~\tref{thm-legendre-all-contact} is a finite procedure of congruences that can prove a given prime
ordinary. For pairs of abelian coordinates alone, the primes at which the local point reduces to \(0\), \(1\) or
\(\infty\) have density zero (Theorem~\tref{thm-sel-abelian}).

\rhitem{What it rests on.}
Stix gives a dichotomy for Selmer sections on curves with an
elliptic family whose invariant has poles at all the cusps
\cite[Theorem~10]{StixBirational2015}. Porowski's preprint
\cite[Corollary~3.11]{sel-porowski} makes the boundary alternative
cuspidal, so a noncuspidal section is ordinary and integral on a
set of density one. For modularity we use Pan at \(r\ge5\)
\cite{sel-pan} and Xinyao Zhang's preprint at \(r=3\)
\cite[Theorem~1.0.2]{sel-zhang}. We also use Mazur's theorem on isogenies of prime degree \cite{sel-mazur} and Faltings's
isogeny theorem \cite{fer-Faltings1986}; Tate's uniformization \cite{sel-Tate1995}. Helm and Voloch treat sections
that are integral from the start \cite{sel-hv}. At \(r=2\) the implication from finite ramification uses
OpenAI's preprint \cite[Theorem~1.1]{sel-dyadic} on odd irreducible
two-dimensional representations of \(G_{\mathbb Q}\) that are
finitely ramified and de Rham at two with distinct Hodge--Tate
weights. No residual irreducibility condition enters here.

\rhitem{What the local tests decide.}
The density estimate alone leaves room for infinitely many
exceptions. The full classification gives finiteness and
recognition separately (p.~\pageref{par:iiib-gln-tripod}).
For the scope of the unit test see
Propositions~\tref{prop-iiib-unit-neighborhood} and
\tref{prop-iiib-unit-tower}.
\end{readerhead}

\noindent\emph{Methods: Stix--Porowski density, regular modularity,
marked Tate uniformization, affine Kummer counting, radical and ray-class
interpolation, integral cup products, and profinite compactness.}

We study what the elliptic representations and finite geometric quotients
of a Selmer section determine. For a noncuspidal Selmer section,
finite ramification of one Legendre
representation yields a unique rational parameter realizing the entire
marked integral Tate system. A separate local argument recognizes the
section when its possible cusp contacts satisfy the stated restrictions.
For ordinary completed Kummer data, we prove density-one integrality,
construct pairs passing an arbitrarily prescribed finite quotient, and
exhibit a single quotient excluding a compact family. Integral
lower-central obstructions then distinguish a lift of one specified
predecessor from separate local or finite-coefficient lifts.

The realization argument combines Stix's density theorem and Porowski's
cusp-reduction theorem with Pan's and Zhang's regular modularity,
Mazur's prime-isogeny theorem, and Faltings's isogeny theorem
\cite[Theorem~10]{StixBirational2015}\cite[Corollary~3.11]{sel-porowski}
\cite[Theorem~1.0.4]{sel-pan}\cite[Theorem~1.0.2]{sel-zhang}
\cite[Theorem~1]{sel-mazur}\cite[\S1(a)--(b)]{fer-Faltings1986}.
At coefficient two we use the explicitly credited external AI theorem
of OpenAI \cite[Theorem~1.1]{sel-dyadic}. We assume that theorem
also for a scalar residual representation. The earlier AI-produced
Selmer treatment is credited separately \cite{ser-EIB05}.
The ordinary and finite-test arguments use Schinzel's radical theorem,
Harari--Stix descent and the finite descent of Stoll. The integral
obstructions use McCallum--Sharifi's cyclotomic cup product
\cite[Theorem~2.22]{sel-Palenstijn2014}
\cite[Proposition~1.2 and Theorem~2.1]{HarariStix2010}
\cite[\S\S6--8, with the errata]{sel-Stoll2007}
\cite[Theorems~5.1 and~7.5]{sel-MS}.

\paragraph{Main conclusions.}
Theorem~\ref{thm-sel-realization}, p.~\pageref{thm-sel-realization},
gives, for a noncuspidal Selmer section, the equivalence between finite ramification at one coefficient
prime, ordinary integrality outside finitely many places, and rational
marked integral realization. Theorem~\ref{thm-legendre-two-primes},
p.~\pageref{thm-legendre-two-primes}, recognizes every realized parameter
for which both the parameter and its complement are supported on one
set of at most two rational primes. An isomorphism of marked Tate
systems alone is not a recognition theorem for an arbitrary section.

Theorem~\ref{thm-sel-abelian}, p.~\pageref{thm-sel-abelian}, proves
density-one integrality for ordinary completed tuples on every finite
rational marking over $\Q$ or an imaginary quadratic field.
Theorem~\ref{thm-ordinary-finite-quotient},
p.~\pageref{thm-ordinary-finite-quotient}, supplies an infinitely
supported ordinary pair for every prescribed finite geometric test;
the pair and joined section may depend on the test.
Theorem~\ref{thm-sel-512}, p.~\pageref{thm-sel-512}, gives one
quotient with geometric group of order $512$ excluding a Cantor family with nine prescribed
local centers and one prescribed eighth-power class.

Theorem~\ref{thm-sel-nil}, p.~\pageref{thm-sel-nil}, gives exact,
unbounded integral obstruction orders above specified predecessors,
even though those obstructions vanish at every completion and every
finite central exponent. Theorem~\ref{thm-nil-allprime},
p.~\pageref{thm-nil-allprime}, constructs ordinary pairs surviving any
prescribed finite depth at every coefficient prime, with specified
finite arithmetic agreement, while allowing an explicit later empty
fiber. These pairs may depend on the depth. Its uniform arithmetic
annihilator uses one fixed finite ramification set $S_0$, with
$S_\ell=S_0\cup\{\ell\}$; it makes no assertion for independently
varying ramification sets.

\paragraph{The remaining quantifier.}
For one fixed ordinary pair, passing all finite geometric tests with
the same local point sections is equivalent to a full section
(Corollary~\ref{cor-sel-fixed-pair-finite-tests},
p.~\pageref{cor-sel-fixed-pair-finite-tests}).
Proposition~\ref{prop-sel-compact-family-tests},
p.~\pageref{prop-sel-compact-family-tests}, gives the corresponding
criterion for one fixed compact family in the topology of discrete
power quotients. If some member passes each finite test, a
single member passes all of them. The open-curve theorem of constantterm
excludes this for a compact family of infinitely supported
ordinary pairs (p.~\pageref{par:iiib-gln-tests}). Testing
only nilpotent depths leaves a different question.

\section{Sections and elliptic realizations}
Grothendieck asked whether every arithmetic section of a hyperbolic curve over a field finitely generated over $\Q$ is attached to a rational point or a rational cusp \cite[cote 149, \S3, scan 56, Conjecture A]{GrothCote149}. On an affine curve, a rational cusp contributes an entire packet of sections. The local conditions alone specify a center and its type separately at each place. We consider
\[
 U=\mathbf P^1\setminus\{0,1,\infty\},\qquad
 E_t:\quad y^2=x(x-1)(x-t).
\]
Over a number field $k$, a section is a continuous splitting of the projection $\pi_1(U_k)\to G_k=\G(\bar k/k)$ up to geometric conjugacy. A Selmer section has at each finite place $v$ either a point $t_v\in U(k_v)$, called ordinary, or image in a cusp decomposition group. We allow every splitting in such a group. At a real place we use local point components. The center is the point of the proper line in either case. An ordinary center is integral if $t_v$ and $1-t_v$ are units. A section globally contained in a rational cusp decomposition group is called cuspidal. Write $s_a$ for the section of a rational point $a$.

For a prime $r$, write $L_r=s^*T_r(E)$, $V_r=L_r\otimes\Q_r$, and $\chi_r$ for the cyclotomic character. The marked ordered pair on two-torsion is $((0,0),(1,0))$. An integral realization at $a$ consists of $G_\Q$-linear isomorphisms $L_r\simeq T_r(E_a)$ for all $r$, with the isomorphism at two preserving the ordered pair. The isomorphisms may be similitudes with different multipliers.

\begin{theorem}[A single coefficient prime]\leavevmode\clubpenalty=10000\relax\label{thm-sel-realization}\ignorespaces
Let $s$ be a noncuspidal Selmer section of $U/\Q$. Fix a prime $r$. The following conditions are equivalent.
\begin{enumerate}
\item The representation $V_r$ is unramified outside a finite set of primes.
\item All but finitely many finite localizations of $s$ are ordinary and integral.
\item The marked integral system of $s$ has a realization at a rational parameter $a\ne0,1$.
\end{enumerate}
When these conditions hold the parameter is unique. If $v_p(j(E_a))<0$ for at most one finite prime $p$, then $s=s_a$. At $r=2$ the implication from finite ramification uses \cite[Theorem 1.1]{sel-dyadic}. \end{theorem} \sourcecredit{For modularity see \citet[Theorem~1.0.4]{sel-pan},
\citet[Theorem~1.0.2]{sel-zhang} and \citet[Theorem~1.1]{sel-dyadic}.
Compare \citet[Theorems~2 and~4]{sel-hv} for integral sections.} The elliptic calculation can recover the curve before identifying the section. Proposition~\ref{prop-sel-toric} also recognizes the section when several potentially multiplicative places all have the same marked toric two-torsion point. Finiteness of the ramification is an input. Ordinary integrality on a density-one set already follows from Stix and Porowski, as shown below, but allows infinitely many exceptional primes. Helm and Voloch use finite descent on modular curves with a prescribed integral model \cite[Theorems 2 and 4]{sel-hv}; our local hypotheses allow cuspidal localizations.

The simultaneous finite contact test in Theorem~\ref{thm-legendre-all-contact} uses the entire local Tate class. Together with the $p$-adic theorem of Barr\'e-Sirieix, Diaz, Gramain and Philibert, the Tate calculation recognizes every parameter for which the parameter and its complement are supported on at most two primes. A separate finite calculation recognizes $5/14$, which has contacts at three odd primes. The rank-one theorem for the pointed cubic (Theorem~\ref{thm-legendre-rankone}) uses a separate arithmetic condition.

The companion abelian statement uses the full power completion
$\widehat{k^\times}=\varprojlim_m k^\times/(k^\times)^m$.
The maps to local completions are denoted by restriction; brackets denote ordinary Kummer classes. If $D\subset\mathbf P^1(k)$ is a finite marking of at least three points, choose a coordinate in which $\infty\in D$ and put $S=D\setminus\{\infty\}$. An ordinary completed tuple is a list $A_c\in\widehat{k^\times}$, $c\in S$, together with points $x_v\in k_v\setminus S$ such that $(A_c)_v=[x_v-c]$ for each $c$ and every finite $v$. This is a condition in the abelian quotient alone. We omit the finitely many primes of bad reduction of the marking when speaking of integral points.

\begin{theorem}[Density for ordinary abelian data]\leavevmode\clubpenalty=10000\relax\label{thm-sel-abelian}\ignorespaces
Let $k=\Q$ or an imaginary quadratic field. For any finite marking $D$ as above and any ordinary completed tuple on its complement, the set of finite places at which the reduction of $x_v$ belongs to $D$ has natural density zero among the prime ideals of $k$, ordered by norm. \end{theorem} \sourcecredit{For the argument and related work see \citet[Theorem A]{sel-tangents}; \citet[Definition 1.5 and Theorems A--C]{sel-bkl}; \citet[Theorems~1.1--1.2]{sel-kll}; \citet[Theorems~1.3 and~1.7]{sel-pop}; \citet[Theorems~1.5 and~7.1]{sel-porowski2026}; \citet[Theorem 2.1, remarks (1) and (3)]{HarariStix2010}.} In particular, the integrality conclusion for an everywhere ordinary tuple requires no nonabelian section under the hypotheses of Theorem~\ref{thm-sel-abelian}. A fixed abelian quotient modulo powers gives an explicit upper bound on the density, but by itself leaves room for nonintegral places. Every prescribed finite collection of local open neighborhoods contains an entire Cantor family of nonrational tuples, even after prescribing agreement modulo $H$th powers with one rational point chosen in those neighborhoods (Theorem~\ref{thm-ordinary-punctures}). Every coordinate can have infinitely many private support primes.

Theorem~\ref{thm-sel-realization} includes the rational elliptic realization with an initial coefficient prime at least five and its one-label criterion; its proof dispenses with a preliminary determination of the residual images of the section. Theorem~\ref{thm-sel-abelian} proves the abelian density assertion beyond three marked points over $\Q$, for more general bases and markings. The recognition of rational tangents within a single global cusp packet \cite[Theorem A]{sel-tangents} is a different question.

Betts, Kumpitsch and L\"udtke \cite[Definition 1.5 and Theorems A--C]{sel-bkl} connect refined Chabauty--Kim loci and finite descent for sections satisfying ordinary local conditions, including the model over $\Z[1/2]$. Kim, Li and L\"udtke \cite[Theorems~1.1--1.2]{sel-kll} compute cyclotomic polylogarithmic loci, in particular over $\Q(\zeta_8)$. Pop \cite[Theorems~1.3 and~1.7]{sel-pop} treats splittings with a function-field lifting condition. Our integral realization uses the full section and allows finite cuspidal localizations. Porowski's later theorem identifies noncuspidal Selmer sections from equal stable reductions on a set of primes having positive upper density after every finite extension \cite[Theorems~1.5 and~7.1]{sel-porowski2026}. That hypothesis concerns equality of reductions; it is not supplied by an isomorphism of Legendre Tate modules. Thus the newer theorem does not remove the recognition condition in Theorem~\ref{thm-sel-realization}.

\paragraph{Comparison with the full section theorem.}
\phantomsection\label{par:iiib-gln-tripod}
Apply the open-curve conclusion of \cite{IIIBConstantterm}
(p.~\pageref{par:iiib-gln}) to $U/\Q$, where $2g+3=3$.
A full noncuspidal section is $s_b$ for a unique
$b\in\Q\setminus\{0,1\}$. This gives ordinary integrality
away from the primes of the numerators and denominators of
$b$ and $1-b$. Pullback along $b$ gives the marked lattices of
$E_b$. If the system is realized at $a$, uniqueness in
Theorem~\ref{thm-sel-realization} gives $a=b$. In particular
there are no exceptional cusp labels for such a section.
The independent tests below study what the local and elliptic
data themselves force. They also locate the information lost
on passing to quotients.

\subsection*{Finite tests with different quantifiers}
Write $\Pi=\pi_1(U)$, $\Delta=\pi_1(U_{\bar\Q})$, and $D'=\overline{[\Delta,\Delta]}$. For \emph{every} arithmetic normal $N\subset\Delta$ of finite index in $\Delta$, there exists an everywhere ordinarily locally matching section of $\Pi/(N\cap D')$ whose full completed pair has both prime supports infinite and whose image in $\Pi/N$ is the rational point $3$ (Theorem~\ref{thm-ordinary-finite-quotient}). For \emph{one} such quotient of order $512$ in its geometric part, a closed family homeomorphic to the Cantor set has an empty locally matching section fiber, already with nine prescribed local centers and one prescribed eighth-power class (Theorem~\ref{thm-sel-512}). In particular the finite test can distinguish particular families while the first theorem rules out uniform detection. We also give the exact common-character obstruction to initializing one new puncture while keeping finitely many prescribed points, with a dyadic field recursion and its stabilization bound (Theorems~\ref{thm-puncture-dyadic-recursion} and~\ref{thm-puncture-finite-character-test}).

Harari and Stix identify survival of all finite torsors in a prescribed quotient with interpolation of the same local point sections, allowing a missing set of places of Dirichlet density zero \cite[Theorem 2.1, remarks (1) and (3)]{HarariStix2010}. Our examples keep the whole abelianization and vary the single finite geometric test. They distinguish the order of the quantifiers in that comparison.

There is a third distinction, even above a fixed rational point. In the pro-$37$ lower central tower, at every weight $w=32+36j$, $j\ge0$, an integral family of class-$(w-1)$ sections equal to the point $37$ through class $w-2$ has next obstruction $a\Omega_w$, $a\in\Z_{37}$, with $\Omega_w$ of order $37^{v_{37}(B_w/w)}$. These orders are unbounded. All the obstructions become zero upon local restriction and reduction at every finite central exponent (Theorem~\ref{thm-sel-nil}). The point itself always supplies one compatible tower. It is the specified predecessor that can fail to lift.
\section{Proof overview}

\paragraph{Realization and recognition.}
\begin{enumerate}
\item \emph{Good local fibers determine a density-one set of traces.}
The Legendre invariant has poles at all three cusps. Stix's dichotomy
therefore applies, and Porowski excludes its globally cuspidal branch
for a noncuspidal section. The same pole condition survives finite
covers (Proposition~\ref{prop-sel-density}).
\item \emph{The finitely ramified representation is regular and modular.}
At ordinary and completed cuspidal localizations its de Rham weights
are $0,-1$. A one-dimensional constituent would have traces incompatible
with the Hasse bound at suitable split primes. The appropriate
modularity theorem then applies, including the separately declared
coefficient-two input. Continuity extends the density-one trace
comparison before multiplicity one is invoked.
\item \emph{One rational elliptic curve realizes every integral lattice.}
The rational traces force a rational weight-two eigenform. Faltings's
isogeny comparison and Mazur's finite prime-isogeny list recover the
actual lattices. The ordered four-torsion character removes the
possible quadratic twist and identifies the rational Legendre
parameter (Theorem~\ref{thm-sel-realization}).
\item \emph{Recognition needs more than a Tate-system comparison.}
Marked Tate uniformization determines the possible contact labels and
their common local multipliers. A unit function taking the value one
at the remaining cusp then gives the two-omitted-cusps criterion
(Proposition~\ref{prop-sel-two-omitted}); the at-most-one-negative-$j$
clause follows from the same labeled comparison.
\item \emph{Two supported primes eliminate the remaining local ambiguity.}
The six cross-ratio transforms reduce the support to a dyadic prime
and at most one odd prime. At a putative dyadic cusp, its full regular coordinate would give
$0=\log_2 B_2=nu_{p,2}\log_2 p$. Here $u_{p,2}$ is a two-adic unit
and $\log_2p\ne0$ for the odd support prime $p$, forcing ordinarity
at two. The resulting integral valuation makes the remaining coordinate
rational and excludes the last cusp label
(Theorem~\ref{thm-legendre-two-primes}).
\item \emph{The alternative recognition method has its own input.}
The rational Tate-line argument uses the stated $p$-adic Mahler--Manin theorem. It is given beside the regular-coordinate proof; neither method supplies recognition for unrestricted realized
parameters. The local algorithm likewise records its exact surviving
labels rather than interpreting survival as existence of a section.
\end{enumerate}

\paragraph{Ordinary data and finite geometric tests.}
\begin{enumerate}
\item \emph{A nonzero valuation makes the finite Kummer test large.}
The affine Kummer group contains all translations. Counting elements
that fix a root gives factors $1-1/\ell$; testing at arbitrarily many
coefficient primes drives the upper density to zero. When every
valuation vanishes, the finite unit group of the permitted base
supplies the remaining argument (Theorem~\ref{thm-sel-abelian}).
\item \emph{Common characters give the exact prime-selection constraint.}
We intersect the maximal abelian fields of all actual boundary
factors. The dyadic recursion and the compatible-action classifier
make the resulting characters explicit. Reciprocity then identifies
the ray classes in which fresh support primes may be chosen.
\item \emph{A prescribed finite quotient remains fixed during interpolation.}
Pointed-cover lifting adjusts two coefficients at fresh primes while
retaining the rational point-$3$ component in the literal finite
quotient. Cofinal factorial exponents preserve completed power classes
and give a permanent ordinary center at every place. Pointed
stabilizers and uniformly convergent cocycles give the two retained
section constructions (Theorem~\ref{thm-ordinary-finite-quotient}).
\item \emph{A proper cover produces a small explicit obstruction.}
The degree-eight cover has a smooth genus-three compactification. Its
mod-two geometric homology is $\F_2[z]/z^6$, with the cyclic generator
acting by $1+z$. Thus the resulting geometric quotient has order
$512$ and class six (Theorem~\ref{thm-sel-512}).
\item \emph{The obstruction compares the same local centers globally.}
A quaternion class is unramified on the proper curve, and the nine
chosen centers give a nonzero sum of local invariants. The proper
Abel map and finite Jacobian two-descent exclude a matching section.
The alternative point-normalized Hochschild--Serre cocycle proves the
same obstruction without an unsupported blanket $H^3$-vanishing
claim.
\item \emph{The excluded family is compact and infinitely supported.}
The exact common-character calculation permits successive prime
choices with the prescribed eighth-power class and the same nine
centers. Private valuations distinguish branches of a binary tree;
cofinal exponents give a continuous Cantor embedding. Every member is
excluded by the one fixed quotient. This does not contradict the
construction of a different passing pair after an arbitrary test.
\end{enumerate}

\paragraph{Integral obstructions and the fixed-family limit.}
\begin{enumerate}
\item \emph{A primitive word coefficient preserves the arithmetic cup order.}
Two adjacent integral central grades convert the McCallum--Sharifi
cup product into $a\Omega_w$. A primitive Hall coefficient shows
that the generator $\Omega_w$ has order $37^{v_{37}(B_w/w)}$ at
$w=32+36j$. A multiple can have smaller order. The generator orders
are unbounded by irregular lifting (Theorem~\ref{thm-sel-nil}).
\item \emph{Separate local and finite lifts do not form an integral lift.}
The localization and coefficient sequences make every completion and
every finite central reduction vanish. A nonzero integral obstruction
still prevents a compatible family above its fixed predecessor. This
keeps the predecessor fixed and does not deny the point section's own
compatible tower.
\item \emph{Uniform finite-depth lifting has a fixed arithmetic base.}
Localization uses its actual image, including the dyadic real term.
For $S_\ell=S_0\cup\{\ell\}$ with one fixed finite $S_0$, a common
finite annihilator and integral Hall denominators control the finitely
many grades. The independently varying-set counterexample explains
why this restriction is necessary.
\item \emph{Ordinary interpolation can preserve a prescribed finite depth.}
The prime and shell induction gives infinite support, global $N$th
roots and the required representative-level Magnus agreement at every
coefficient prime. The finite set of requested weights receives
separate exact-order twists. A private-prime exclusion then gives the
stated later-empty-fiber bound (Theorem~\ref{thm-nil-allprime}); the
pair may change with the chosen depth.
\item \emph{One fixed ordinary pair admits a genuine inverse-limit argument.}
For a finite geometric quotient, the global sections with its fixed
local point classes form a finite set by the Harari--Stix finite-fiber
argument. Common refinements give the finite-intersection property,
and compact geometric conjugator sets preserve those same local
classes in the limit
(Corollary~\ref{cor-sel-fixed-pair-finite-tests}).
\item \emph{Compactness applies to one family fixed before the tests.}
Power-class cylinders give a uniform finite ramification set at each
finite quotient. Tame boundary control and Hermite--Minkowski make
the feasible locus closed. Compactness gives
Proposition~\ref{prop-sel-compact-family-tests}.
Faltings's finiteness on a smooth plane quartic separates compact
families disjoint from rational pairs from all rational pairs at
one finite exponent.
\end{enumerate}

\section{Good fibers and irreducibility}
We spell out why density on the original base can be invoked before modularity.
\begin{proposition}[Stix and Porowski]\leavevmode\clubpenalty=10000\relax\label{prop-sel-density}\ignorespaces
Suppose $X/k$ is a smooth geometrically connected hyperbolic curve over a number field admitting a family of elliptic curves whose $j$-invariant has a pole at each boundary point. For a noncuspidal Selmer section the ordinary integral places have Dirichlet density one. For each $n\ge1$ only finitely many ordinary boundary contacts have positive multiplicity indivisible by $n$. Both assertions apply to every geometrically connected finite étale cover of $U_k$.
\end{proposition} \sourcecredit{The inputs are \citet[Definition 8 and Theorem 10]{StixBirational2015}; \citet[Corollary 3.11]{sel-porowski}.} \begin{proof} Stix \cite[Definition 8 and Theorem 10]{StixBirational2015} gives the contact divisibility and two possibilities: density-one ordinary integrality, or boundary reduction at every place outside a finite set. The latter implies global cuspidality by Porowski \cite[Corollary 3.11]{sel-porowski}. Its hypothesis is reduction to a cusp, which includes an ordinary point specializing to the boundary. This argument applies over $k$ itself. On a finite cover the Legendre family pulls back, and the finite map of smooth completions takes every missing point to a cusp. Each pullback pole has its original positive order multiplied by its ramification index.
For a second proof on $U_k$ and its covers, using a single
boundary label and a global unit, see
p.~\pageref{par-iiib-density-tower}.
\end{proof}

\begin{lemma}[Characters at a good fiber]\leavevmode\clubpenalty=10000\relax\label{lem-sel-irreducible}\ignorespaces
For a noncuspidal Selmer section of $U/\Q$, every $V_r$ is absolutely irreducible. It is de Rham at $r$ with weights $0,-1$, in the convention in which $\Q_r(1)$ has weight $-1$. \end{lemma} \sourcecredit{The argument without a global ramification bound is
in \cite[D.30]{IIIB149Push}. The inputs are \citet[II, \S3, pp.~60--61]{sel-MilneEC2}; \citet[II.5.1, author pp.~19--20]{sel-berger}; \citet[II.4.1--II.4.4, author pp.~17--19]{sel-berger}; \citet[III, Appendix~A.7, Theorem~3 and proof, pp.~III-52--III-53]{sel-serre}; \citet[I, Theorem~4.16 and proof, pp.~49--50]{sel-MilneCFT}; \citet[Theorem~8.31, p.~147]{sel-MilneANT}; \citet[IV, Theorem~9.4, p.~150]{sel-MilneEC2}.} \begin{proof} The local assertion holds before any global ramification bound.
At an ordinary localization at \(r\), the representation is the
Tate module of an elliptic curve. The comparison theorem makes it
de Rham with the stated weights. After a finite extension the curve
is semistable, so the representation is potentially semistable as well
\cite[II, \S3, pp.~60--61]{sel-MilneEC2}
\cite[II.5.1, author pp.~19--20]{sel-berger}.

At a cusp use the formal parameter field \(\mathbb Q_r((z))\).
The pole of the Legendre invariant makes the curve a Tate curve
after at most a quadratic twist. Its torsion is obtained from
roots of unity and roots of its Tate parameter. Pulling the resulting
filtration along any local splitting gives, after the same finite twist,
an extension of \(\mathbb Q_r\) by \(\mathbb Q_r(1)\).
No integral exponent or actual tangential parameter is required.
The whole extension space
\[
H^1(\mathbb Q_r,\mathbb Q_r(1))
\]
is spanned by the Kummer classes of \(r\) and \(u\), where
\(u=1+r\) for odd \(r\), and \(u=5\) for \(r=2\).
Tate curves with parameters \(r\) and \(ru\) give the two
independent semistable extension classes \([r]\) and \([r]+[u]\).
The semistable extension classes form a vector subspace, so every
extension in this space is semistable. Equivalently, this is the
complete Kummer-extension calculation in
\cite[II.4.1--II.4.4, author pp.~17--19]{sel-berger}.
The quadratic twist is de Rham and becomes trivial over a finite
extension. Thus every cusp splitting also gives de Rham weights
\(0,-1\) and a potentially semistable representation.

We next give the global character argument without assuming
finite ramification. Let
\(\psi:G_{\mathbb Q}\to F^\times\) be a continuous Hodge--Tate
character, with \(F/\mathbb Q_r\) finite.
Tate's local algebraicity theorem
\cite[III, Appendix~A.7, Theorem~3 and proof, pp.~III-52--III-53]{sel-serre}
shows that on an open subgroup of inertia at \(r\) it is
\(\chi_r^k\) for an integer \(k\).
To see why there is only one exponent, regard the $F$-line
as a $\mathbb Q_r$-space. Its inertia action is semisimple,
since the algebra it generates inside $F$ is a finite separable
field. By local algebraicity the action near $1$ on local units
is given, up to inversion in reciprocity, by a cocharacter
of $\operatorname{GL}_{\mathbb Q_r}(F)$
\cite[III, \S1.1, p.~III-2]{sel-serre}.
It centralizes $F$ on an open subgroup of the units and hence
everywhere by Zariski density. It therefore takes values in
$\operatorname{Res}_{F/\mathbb Q_r}\mathbb G_m$.
The embeddings of $F$ form one Galois orbit, so the integral
exponents of this $\mathbb Q_r$-cocharacter are all equal.
With our choice of $\chi_r$, the weight of $\chi_r^k$ is $-k$.
In particular the argument uses the base $\mathbb Q_r$.
For the distinction between the base and the field of
coefficients see \cite[Exercise~6.4.3, pp.~82--83]{ReconBC}.
Put \(\theta=\psi\chi_r^{-k}\).
Its image on inertia at \(r\) is finite.

By Kronecker--Weber
\cite[I, Theorem~4.16 and proof, pp.~49--50]{sel-MilneCFT},
\(\theta\) factors through
\(\prod_q\mathbb Z_q^\times\).
Its compact image belongs to \(\mathcal O_F^\times\).
Choose an open torsion-free pro-\(r\) subgroup \(W\) of this unit
group, and a positive integer \(M\) that kills its finite quotient.
Then \(\theta^M\) takes values in \(W\).
For \(q\ne r\), an open pro-\(q\) subgroup of
\(\mathbb Z_q^\times\) maps trivially to the pro-\(r\) group \(W\).
The remaining finite quotient also maps trivially, because \(W\)
is torsion-free. Consequently \(\theta^M\) vanishes on every such
factor, and continuity makes it vanish on their whole product:
the product with only finitely many nonidentity coordinates is dense.
On the factor at \(r\), the image of \(\theta\) is finite;
in the global cyclotomic abelianization that factor is the image
of inertia at \(r\).
A further fixed power therefore kills it. Thus \(\theta\) has
finite exponent in \(F^\times\), hence finite image. We have proved
\[
\psi=\eta\chi_r^k,\qquad \eta\ \text{of finite order},
\]
without a global ramification hypothesis.

Suppose now that \(V_r\) has a stable line over
\(\overline{\mathbb Q}_r\). It and its character are defined over
a finite coefficient extension: if the image contains a nonscalar
matrix, a stable line is one of its algebraic eigenlines; if the
image is entirely scalar, any rational line works.
After extending coefficients, restriction of scalars gives
copies of the original de Rham representation. Its line and
quotient are de Rham and the weight multiplicities add
\cite[Proposition~2.4.4, p.~19, and \S6.1, p.~73]{ReconBC}.
By the character calculation each of these two characters
has just one exponent. Their weights must therefore be
$0$ and $-1$ in some order.
Since \(\det V_r=\chi_r\), their semisimplification is
\[
\eta\oplus\eta^{-1}\chi_r
\]
for a finite-order character \(\eta\).
Primes splitting in the finite field cut out by \(\eta\) have
positive Dirichlet density by Chebotarev
\cite[Theorem~8.31, p.~147]{sel-MilneANT}.
Proposition~\ref{prop-sel-density} therefore supplies such a prime
\(p\ne2,r\) at which the section has an ordinary integral center.
Its good elliptic fiber would have arithmetic Frobenius trace
\(1+p\), contradicting Hasse's bound
\(2\sqrt p<1+p\)
\cite[IV, Theorem~9.4, p.~150]{sel-MilneEC2}.
This proves absolute irreducibility for every \(r\).
\end{proof}

\section{From one representation to the marked parameter}
First we produce a rational isogeny class, then select an elliptic curve and a marked equation inside that class.

\begin{proof}[Proof of Theorem~\ref{thm-sel-realization}]
Write \(A=(0,0)\), \(B=(1,0)\), \(C=(t,0)\) for the ordered
two-torsion points on the Legendre family, and write
\(L_\ell=s^*T_\ell(E)\), \(V_\ell=L_\ell\otimes\mathbb Q_\ell\).
We use the formulas
\[
\Delta(E_t)=16t^2(1-t)^2,\qquad
j(E_t)=\frac{256(1-t+t^2)^3}{t^2(1-t)^2},
\]
and full power completion
\(\widehat{k^\times}=\varprojlim_n k^\times/(k^\times)^n\).
The ordered comparison at two is part of the stipulated integral
realization; no common similitude multiplier is imposed.

The proof first extracts a modular elliptic isogeny class from the
one finitely ramified coefficient.  Density-one local traces then
identify every rational coefficient representation.  Finiteness
of the isogeny class allows the actual lattices to be realized
simultaneously, and an explicit marked calculation modulo four
removes the remaining quadratic twist.  The final recognition
clause uses one cusp-regular unit and full completed Kummer theory.

\emph{The imported statements and their status.}
We use the density theorem, Proposition~\ref{prop-sel-density},
and the full finite-support criterion, Lemma~\ref{lem-legendre-finite-support}.  In particular, the set
\(\mathcal P\) of ordinary integral finite localizations of a
noncuspidal Selmer section has Dirichlet density one, without a
finite-ramification assumption.  This is an independent input, not
a consequence of the theorem being proved.  Its hypotheses hold here:
\(U/\mathbb Q\) is smooth, geometrically connected and hyperbolic,
and the displayed formula for the family's invariant has a pole
at each of \(0,1,\infty\).

The argument of \cite[D.30]{IIIB149Push} begins with one
coefficient prime at least five and obtains the rational
Tate modules up to isomorphism. Here we also treat the two
smaller primes, then recover the lattices and the marking.
The arithmetic modularity inputs are Pan's Theorem 1.0.4 \cite[Theorem~1.0.4]{sel-pan} for
\(r\geq5\), Zhang's Theorem 1.0.2 \cite[Theorem~1.0.2]{sel-zhang} for \(r=3\), and the explicitly
cited Theorem 1.1 of the external OpenAI dyadic preprint \cite[Theorem~1.1]{sel-dyadic} for \(r=2\).
For continuous absolutely irreducible odd two-dimensional
representations of \(G_{\mathbb Q}\) ramified at finitely many
places, Pan requires potential semistability and distinct
Hodge--Tate weights at the coefficient prime; Zhang and the
dyadic statement require de Rhamness and distinct weights.
The local verification below establishes potential semistability
as well as de Rhamness in all cases.  Each input then attaches
the representation to a classical cuspidal eigenform up to
Tate twist.  The odd-prime sources use the
phrase ``up to twist''; finite-order character twists can be
absorbed into the eigenform.  The dyadic source states ``Tate twist''
explicitly.  Pan alone has an additional exceptional residual
restriction at three; this is precisely why Zhang is used there.
There is no residual irreducibility assumption in the imported
combination. This matters already for the Legendre family.
Its ordered points of order two are rational over the base, so
$L_2/2L_2$ is trivial as a representation. Absolute irreducibility
of $V_2$ says nothing to the contrary.

We assume the dyadic preprint's Theorem~1.1. Here is where
the scalar residual case enters its argument. Lemma~2.2
handles the virtually solvable case. In the remaining case
the modular lift in Lemma~7.2 is a lift of the residual
\emph{semisimplification}. The proof of Theorem~7.1 uses
auxiliary lattices on curves in the deformation spaces. When
local lines are marked, the orbit of a vector on the chosen
line generates the lattice. Its reduction therefore spans
under the group action, excluding a split scalar reduction
of that auxiliary lattice. This places no restriction on
$L_2/2L_2$. The conclusion at this stage is containment in
the closed Hecke support after solvable base change
\cite[pp.~8--9, 53--54 and 57--58]{sel-dyadic}.

The distinction between residual and local reducibility is
also essential. At a cusp the local representation has a
line of cyclotomic exponent one and quotient of exponent
zero, up to a common quadratic character. This is the order
of exponents in Lemma~8.1. Their difference minus one is
zero, so the polynomial in the proof of Lemma~8.7 has degree
zero at each place over two. The preprint uses this local
algebraicity argument after eigenvector specialization in
the reducible case, and the local correspondence in the
absolutely irreducible case. Section~8.8 then descends the
cuspidal representation \cite[pp.~59, 65--67]{sel-dyadic}.
We give the application below. A verification of the full
deformation and modularity argument lies outside this proof.

We also use Faltings's semisimplicity and Hom theorems \cite[Chapter~II, \S1(a)--(b), p.~9]{fer-Faltings1986} and his
finiteness theorem for principally polarized abelian varieties of
fixed dimension with
good reduction away from a fixed finite set.  The latter implies
finiteness of the rational elliptic isogeny class: good reduction
is invariant under isogeny, and every elliptic curve has its
canonical principal polarization.  We also use the finite-isogeny-class
statement directly as recorded in \cite[IV, Theorem~1.1, pp.~131--132]{c3-MilneAV2008}.
The Hom assertion for two
curves follows from the End assertion applied to their product.
Eichler--Shimura supplies an elliptic curve for an integral
weight-two normalized newform with trivial character \cite[V, Theorem~5.2, p.~208]{sel-MilneEC2} \cite[Proposition~11.21 and proof, pp.~116--117]{sel-mf}.
The use of each of these named results is at its theorem-statement
scope, not a claim to have re-proved its complete underlying theory.

\emph{Local regular de Rham representations, including every cusp.}
For every coefficient prime \(r\), the Weil pairing gives
\[
 \det V_r=\chi_r.
\]
In particular complex conjugation has determinant \(-1\).
At an ordinary localization at \(r\), \(V_r\) is the rational
Tate module of an elliptic curve over \(\mathbb Q_r\).  The de Rham
comparison theorem makes it de Rham with weights \(0,-1\), in the
chapter convention that \(\mathbb Q_r(1)\) has weight minus one.
Moreover, semistable reduction after a finite extension and the
semistable comparison theorem show that this Tate representation
is potentially semistable.  Thus Pan's exact local hypothesis
is also satisfied, without needing to replace it silently by
a differently phrased hypothesis.

At a rational boundary point, let \(z\) be a local parameter.
The Legendre \(j\)-function has a pole.  Tate uniformization
over the completed local field identifies the family, after at
most a quadratic twist, with a Tate curve.  Its torsion
representation has a filtration whose successive rank-one
quotients are the cyclotomic character and the trivial character.
This can also be seen directly from the two generators
\(\zeta_{r^n}\) and \(q^{1/r^n}\) of a Tate curve's
\(r^n\)-torsion.  Pullback by any splitting of the cusp
decomposition group therefore gives
\[
 0\longrightarrow\mathbb Q_r(1)
 \longrightarrow \epsilon^{-1}V_r
 \longrightarrow\mathbb Q_r\longrightarrow0,
 \qquad \epsilon^2=1.
\]
No assumption on a tangential parameter or on its valuation has
been imposed on that splitting.

Every extension in this display is semistable.  For clarity, this
includes arbitrary completed Kummer classes, not only classes of
actual elements with positive valuation.  Kummer theory identifies
the extension space with
\[
 H^1(\mathbb Q_r,\mathbb Q_r(1))
 =\mathbb Q_r\otimes_{\mathbb Z_r}
   \varprojlim_n\mathbb Q_r^\times/
                         \mathbb Q_r^{\times r^n}.
\]
It is spanned by \([r]\) and \([u]\), where \(u=1+r\) for
odd \(r\), and \(u=5\) for \(r=2\).  The Tate curves with
parameters \(r\) and \(ru\) give semistable extensions spanning
this same space.  The semistable extension classes form the kernel
of the linear map to \(H^1(\mathbb Q_r,B_{\mathrm{st}}(1))\),
so their linear span consists of semistable classes.  Equivalently,
Berger's explicit calculation writes the two periods as
\(t^{-1}e\) and \(f-t^{-1}\log[\widetilde q]e\), with
\(\log[\widetilde q]\in B_{\mathrm{st}}\), for every completed
Kummer class.  Twisting by the finite character \(\epsilon\)
preserves de Rhamness and weights.  Thus \(V_r\) is regular
de Rham even at a cuspidal localization, for every allowed
splitting. The comparison and explicit Kummer-period inputs are
\cite[II.1.2, pp.~8--9; II.4--II.5, pp.~17--20]{sel-berger}.
The same description makes it potentially semistable, since
the quadratic character becomes trivial after a finite extension.

\emph{Absolute irreducibility from finite ramification and density.}
Assume condition (1) for the fixed coefficient prime \(r\).
Suppose that \(V_r\) became reducible over
\(\overline{\mathbb Q}_r\).  Over a finite coefficient extension,
its semisimplification would be the sum of two characters.
They are finitely ramified and de Rham, because these properties
pass to subquotients.  Their weights are zero and minus one.

Here is the required elementary global classification of those
characters.  A continuous character
\(\psi:G_{\mathbb Q}\to F^\times\), for a finite extension
\(F/\mathbb Q_r\), that is finitely ramified and Hodge--Tate
of weight \(-k\), has the form
\(\eta\chi_r^k\) with \(\eta\) of finite order.
By Kronecker--Weber \cite[I, Theorem~4.16, pp.~49--50]{sel-MilneCFT}
it factors through
\(\widehat{\mathbb Z}^{\times}=\prod_q\mathbb Z_q^\times\).
The factors outside its finite ramification set act trivially.
The valuation of the compact image of $\psi$ is a finite
subgroup of $\mathbb Z$, hence zero. Thus the image lies in
$\mathcal O_F^\times$, which has an open pro-$r$ subgroup.
For $q\ne r$, an open pro-$q$ subgroup of $\mathbb Z_q^\times$
therefore has finite image. The remaining
quotient of \(\mathbb Z_q^\times\) is finite.  Thus all those
factors contribute a finite-order character.  On an open subgroup
of \(\mathbb Z_r^\times\), logarithms identify the remaining
character with an additive map
\(r^N\mathbb Z_r\to F\), hence multiplication by some
\(c\in F\).  Sen's formula
\(\Theta=\log\psi(\gamma)/\log\chi_r(\gamma)\)
identifies $c$ with $k$, the negative of our Hodge--Tate weight
\cite[II.1.2, p.~9]{sel-berger}. Indeed, after killing the
finite factors this formula on the underlying $\mathbb Q_r$-space
gives multiplication by $c$ on $F$. Its eigenvalues are the
conjugates of $c$. They are integers by the Hodge--Tate property,
so $c$ itself is an integer. Berger gives $\mathbb Q_r(1)$
weight $1$ in this calculation.
The quotient \(\psi\chi_r^{-k}\) is consequently trivial on
an open subgroup and has finite image, as asserted.

Since the determinant is \(\chi_r\), the assumed reducible
semisimplification would be
\[
 \eta\oplus\eta^{-1}\chi_r
\]
for a finite-order character \(\eta\).
Choose \(p\in\mathcal P\) outside the finite ramification set,
the conductor of \(\eta\), and \(\{2,r\}\).  At this prime
the section is represented by an integral ordinary Legendre
parameter, and the displayed Legendre equation has good reduction.
The two Frobenius eigenvalues therefore have complex absolute
value \(\sqrt p\) \cite[IV, Theorem~9.4, p.~150]{sel-MilneEC2}.  But the two characters in the last display
give eigenvalues of absolute values \(1\) and \(p\).
All numbers here are algebraic, so this is a contradiction after
any complex embedding.  Thus \(V_r\) is absolutely irreducible.
In particular, no inference from residual irreducibility has been
used; the ordered two-torsion can and does have trivial residual
action.

\emph{A weight-two form with rational coefficients.}
The hypotheses of the appropriate modularity input have now all
been verified: continuity, absolute irreducibility, finite
ramification, oddness, de Rhamness with weights zero and minus one,
and potential semistability in Pan's range.
More explicitly, if the modularity input is phrased only ``up to twist'',
write
\[
 V_r\simeq V_r(f_0)\otimes\psi
\]
after a finite extension of the coefficient field.  Both representations
are de Rham at \(r\).  The character \(\psi\) occurs as a line in
\(V_r\otimes V_r(f_0)^\vee\), and is therefore de Rham, since this
category is closed under tensor products, duals and subrepresentations.
It is also unramified outside the union of the two finite ramification
sets.  The character classification proved above gives
\(\psi=\eta\chi_r^m\), where \(\eta\) has finite order and
\(m\in\mathbb Z\).  By Kronecker--Weber, \(\eta\) is a Dirichlet
character; absorbing it into the classical twist of \(f_0\) gives a
normalized newform \(f\) and leaves only the Tate twist \(\chi_r^m\).
Thus the following weight and determinant argument applies equally to
an input which specifies a Tate twist and to Pan's ``up to twist''
formulation.

The representation is therefore a Tate twist of one attached to a
normalized cuspidal newform \(f\).  With the covariant
normalization, a weight-\(k\) form twisted by \(\chi_r^m\)
has weights \(-m,1-k-m\). In the convention of
\cite[p.~8]{sel-dyadic} the corresponding cyclotomic exponents
are \(m,k-1+m\). The gap between our weights \(0,-1\)
thus gives \(k-1=1\), and the larger weight gives \(m=0\).  The determinant formula
\(\det V_r(f)=\varepsilon_f\chi_r\) then forces the
nebentypus \(\varepsilon_f\) to be trivial.  A finite-order
twist, if included in the modularity normalization, is absorbed
into \(f\) before making this determinant comparison.

For \(p\in\mathcal P\) away from the level and \(r\),
\[
 a_p(f)=p+1-\#\widetilde E_{t_p}(\mathbb F_p)\in\mathbb Z.
\]
Let \(K_f\) be the coefficient field and let \(\sigma\)
be any embedding of it into \(\overline{\mathbb Q}\).
The \(r\)-adic representations attached to \(f\) and
\(f^\sigma\), after choosing coefficient embeddings into
\(\overline{\mathbb Q}_r\), have equal traces on this
density-one set of Frobenius classes.  These classes are dense
for continuous conjugacy-invariant functions on
\(G_{\mathbb Q}\): every nonempty conjugacy-invariant open
set contains a conjugacy class in a finite quotient, and
Chebotarev assigns its primes positive density
\cite[Theorem~8.31, p.~147]{sel-MilneANT}.  Such a set
cannot be disjoint from a density-one set of primes.
Thus the two continuous trace functions agree on the whole
Galois group.  In particular, \(a_p(f^\sigma)=a_p(f)\)
at every prime away from the level and \(r\).

The Atkin--Lehner--Li multiplicity-one theorem for newforms \cite[Theorem~9.4 and following discussion, pp.~161--162]{sel-stein}, or the
one-dimensionality of the simultaneous eigenspaces for the Hecke
operators away from the level, implies that the normalized forms
\(f^\sigma\) and \(f\) coincide.  The omitted coefficient
prime causes no difficulty: strong multiplicity one already
applies to equality at all but finitely many primes
\cite[\S9.1, Theorem~9.1.9 and its following consequence, p.~74]{c3-RibetStein2017}.  Hence all
Fourier coefficients are rational.  They are algebraic integers,
so they are integers.  Eichler--Shimura now gives an elliptic
curve \(E/\mathbb Q\) whose rational \(r\)-adic representation
is \(V_r\).  Equality of representations follows from equality
of Frobenius traces, Chebotarev and Brauer--Nesbitt; the form's
representation is already irreducible.

The character argument just used has the following elementary
linear-algebra justification.  Extend scalars to an algebraic
closure and let \(A\) be the finite-dimensional algebra spanned
by the simultaneous group actions on two representations.
The radical of \(A\) acts nilpotently and has trace zero.
In the semisimple quotient, the trace of each central primitive
idempotent is its simple-module dimension times its multiplicity.
Equality of traces on the group implies equality on its linear
span \(A\), so all these multiplicities coincide in
characteristic zero.  This proves equality of semisimplifications.
An isomorphism after extension of an infinite coefficient field
descends: the intertwining maps solve linear equations over that
field, and the nonvanishing determinant condition is a nonempty
open condition on their solution space.  This is the form of
Brauer--Nesbitt used here.

\emph{Endomorphisms over \(\mathbb Q\).}
For every elliptic curve \(E/\mathbb Q\),
\(\operatorname{End}_{\mathbb Q}(E)=\mathbb Z\).
Indeed, an endomorphism defined over \(\mathbb Q\) acts on a rational
invariant differential by a scalar in \(\mathbb Q\).  Analytic
uniformization embeds the endomorphism ring into \(\mathbb C\)
through this scalar.  Preservation of the period lattice makes
that scalar an algebraic integer; a rational algebraic integer
is an integer.  The corresponding endomorphism is multiplication
by that integer.  Thus, for \(\mathbb Q\)-isogenous elliptic curves
\(E,F\), the free abelian group \(\operatorname{Hom}_{\mathbb Q}(E,F)\)
has rank one.

\emph{All coefficient primes, without assuming their finite ramification.}
Fix any prime \(\ell\), possibly different from \(r\).
At primes in \(\mathcal P\) outside the level and
\(\{2,r,\ell\}\), both \(V_\ell\) and
\(V_\ell(E)\) are unramified and their trace is the same
integer \(a_p(f)\).  The same density argument proves equality
of their continuous characters on \(G_{\mathbb Q}\), even
though finite ramification of \(V_\ell\) has not been assumed.
To justify this last point explicitly, reduction of a continuous
integral representation modulo \(\ell^n\) has finite image,
so its fixed field is a number field and is ramified at only
finitely many primes.  Each finite-quotient Chebotarev comparison
therefore excludes only finitely many primes.  No uniform finite
ramification set for the original \(V_\ell\) is required.
Brauer--Nesbitt gives
\[
 V_\ell^{\mathrm{ss}}\simeq V_\ell(E).
\]

In fact \(V_\ell(E)\) is absolutely irreducible.
As just proved,
\(\operatorname{End}_{\mathbb Q}(E)=\mathbb Z\).
Faltings gives semisimplicity and
\(\operatorname{End}_{G_{\mathbb Q}}V_\ell(E)=\mathbb Q_\ell\).
After extending scalars, the commutant is still one-dimensional:
commuting with an arbitrary group is a system of linear equations
in a finite-dimensional matrix algebra, of which finitely many
already cut out the commutant.  Semisimplicity also survives
extension of a characteristic-zero coefficient field.  A
semisimple representation with one-dimensional commutant over an
algebraically closed field is irreducible.  The displayed
semisimplification therefore has just one composition factor of
dimension two.  The original \(V_\ell\) is itself irreducible
and
\[
 V_\ell\simeq V_\ell(E)
 \quad\text{for every prime }\ell.
\]
There is no passage here from rational comparison to an asserted
integral comparison.  The actual lattices are realized separately
by the following finite subgroup and finite isogeny-class argument.

\emph{Realizing all stable lattices simultaneously.}
Suppose that the rational family has already been
identified with \(V_\ell(E)\), for a fixed \(E/\mathbb Q\), at
every prime \(\ell\).  Transport its actual lattice to
\(\Lambda_\ell\subset V_\ell(E)\).  Multiplying the identification
by a power of \(\ell\), arrange
\[
 T_\ell(E)\subset\Lambda_\ell\subset\ell^{-n}T_\ell(E).
\]
The finite quotient \(\Lambda_\ell/T_\ell(E)\) corresponds to a
\(G_{\mathbb Q}\)-stable subgroup \(H_\ell\subset E[\ell^n]\).
The quotient curve \(E_\ell=E/H_\ell\) is defined over \(\mathbb Q\).
Under the rational identification induced by the quotient
isogeny, the inverse image of \(T_\ell(E_\ell)\) is precisely
\(\Lambda_\ell\).  Indeed, use
\(E[\ell^\infty]=V_\ell(E)/T_\ell(E)\).
The kernel induced on this quotient by the isogeny is exactly
the inverse image of \(T_\ell(E_\ell)\), modulo
\(T_\ell(E)\); it is also exactly \(H_\ell\).
The two inverse-image lattices therefore have the same image
modulo \(T_\ell(E)\) and are equal.
At every other coefficient prime the quotient isogeny induces
an integral Tate-module isomorphism.

There are only finitely many \(\mathbb Q\)-isomorphism classes
in the isogeny class of \(E\).  Choose representatives
\(E=E_1,E_2,\ldots,E_h\), and primitive generators
\(\phi_i\) of \(\operatorname{Hom}_{\mathbb Q}(E,E_i)\);
put \(d_i=\deg\phi_i\).  Any isogeny \(E\to E_i\) has degree
\(m^2d_i\) for a nonzero integer \(m\).
If \(E_\ell\) belongs to class \(E_i\), its quotient isogeny
has prime-power degree, so every prime divisor of \(d_i\)
is \(\ell\).  For \(i\ne1\), one has \(d_i>1\).
Consequently, outside the finite union of the prime divisors
of the \(d_i\), the curve \(E_\ell\) is isomorphic to \(E\).
Thus the prescribed lattice is integrally isomorphic to
\(T_\ell(E)\) at all but finitely many primes.

For the remaining finite set \(S\), choose the subgroups
\(H_\ell\) just constructed and put
\[
 H=\bigoplus_{\ell\in S}H_\ell,\qquad E'=E/H.
\]
For \(\ell\in S\), the isogeny \(E/H_\ell\to E/H\)
has degree prime to \(\ell\), so it is an integral
isomorphism on \(\ell\)-adic Tate modules.  For
\(\ell\notin S\), the entire quotient has degree prime
to \(\ell\).  This proves, prime by prime, that
\(T_\ell(E')\) is isomorphic to the prescribed actual lattice.
All identifications are \(G_{\mathbb Q}\)-linear.
The marked basis at two is transported to an ordered pair
of rational independent points of \(E'[2]\), since the
Legendre two-torsion local system is trivial.

\emph{The marking removes the quadratic twist.}
Choose a Weierstrass equation
\[
 E':y^2=(x-e_A)(x-e_B)(x-e_C)
\]
with rational roots ordered by the transported two-torsion
marking.  Put \(d=e_B-e_A\) and
\(a=(e_C-e_A)/d\).  Then \(a\ne0,1\), and the change
\(x=e_A+dX,\ y=dY\) gives
\[
 Y^2=dX(X-1)(X-a).
\]
Thus \(E'\), with its ordered two-torsion, is the quadratic
\(d\)-twist of \(E_a\).  It remains to prove \(d\) is a square;
full rational two-torsion alone would not establish this.

Here is the complete marked mod-four calculation.
For \(E_t\), let
\[
 \alpha^2=t,\qquad \beta^2=1-t,\qquad i^2=-1,
\]
and choose
\[
 R=(-\alpha,i\alpha(1+\alpha)),\qquad
 S=(1+\beta,\beta(1+\beta)).
\]
The addition law gives \(2R=(0,0)=A\) and \(2S=(1,0)=B\).
Changing the sign of \(i\) sends \(R\) to \(R+A\);
changing the sign of \(\alpha\) sends \(R\) to \(R+B\);
changing the sign of \(\beta\) sends \(S\) to \(S+A\).
The other indicated root changes fix the respective point.
Writing \(c_u\) for the quadratic Kummer character of \(u\),
the matrix in the ordered basis \(R,S\) is therefore
\[
 \rho_4(g)=
 \begin{pmatrix}
  1+2c_{-1}(g)&2c_{1-t}(g)\\
  2c_t(g)&1
 \end{pmatrix}\pmod4.
\]
This is a formula on the universal finite étale torsion cover,
so it remains true after pulling back by an arbitrary section.
Any other basis lifting the same ordered two-torsion differs
by a matrix \(I+2M\).  Conjugation by that matrix fixes
\(\rho_4\), since both matrices are the identity modulo two.
In particular, the lower-right entry equal to one is intrinsic
to the marking.

Quadratic twisting by \(d\) multiplies every matrix by
\((-1)^{c_d(g)}\).  Its lower-right entry is
\(1+2c_d(g)\pmod4\).  The actual marked integral isomorphism
at two identifies this matrix with the section's matrix.
Hence \(c_d=0\), so \(d\in\mathbb Q^{\times2}\).
The quadratic twist is trivial by an isomorphism preserving
the marked two-torsion.  This proves a marked integral
realization by the genuine Legendre curve \(E_a\).

\emph{Local facts used for recognition.}
We use the potential-good-reduction criterion in its precise form:
an elliptic curve over a nonarchimedean local field has potentially
good reduction if and only if its \(j\)-invariant is integral.
See \citet[\S2, p.~496]{fer-SerreTate1968}, who refer to
\cite[p.~225]{IIIBDeuring}. Indeed, semistable reduction
after a finite extension leaves only
good and multiplicative reduction.  Good reduction makes
\(j=c_4^3/\Delta\) integral; for multiplicative reduction
\(c_4\) is a unit and \(\Delta\) has positive valuation,
so \(j\) has negative valuation.  The sign of the valuation
of \(j\) is unchanged by finite extension.  Tate uniformization
then identifies the negative-valuation case, after at most a
quadratic twist, with a Tate curve
\cite[II, \S3, pp.~60--61; III, \S3, pp.~102--103]{sel-MilneEC2}.

For an odd prime \(p\) and \(t\in U(\mathbb Q_p)\), the formula
\[
 j(E_t)=\frac{256(1-t+t^2)^3}{t^2(1-t)^2}
\]
shows that \(v_p(j(E_t))\ge0\) precisely when \(t\) and
\(1-t\) are units.  In that case the displayed model has good
reduction.  In the other three valuation regions it has
potentially multiplicative reduction at the corresponding
boundary point \(0,1,\infty\).

For the comparison at a finite place of residue characteristic
\(p\), take a coefficient prime \(\ell\ne p\). Potential good
reduction is equivalent to finite inertia image on \(T_\ell\)
\cite[Theorem~2(i), p.~496]{fer-SerreTate1968}. At a cusp,
the rational Tate representation is a quadratic
twist of an extension of the trivial character by the
cyclotomic character.  After a finite extension killing the
quadratic character, its semisimplified Frobenius eigenvalues
are \(1\) and the residue-field cardinality.  It cannot be
isomorphic to a potentially good elliptic representation:
after a further good-reduction extension the latter has
both Frobenius eigenvalues of complex absolute value the
square root of the residue-field cardinality.
Thus a localization of a realized section at a potentially
good place is ordinary.  At an odd good-reduction place it
is ordinary integral, since a nonintegral parameter has
nontrivial infinite unipotent inertia.

At an odd potentially multiplicative place, an ordinary local
parameter must itself be potentially multiplicative: a potentially
good representation has finite inertia after a finite extension,
whereas the realizing Tate curve has nonzero unipotent monodromy.
At such a place, the image of
the nonzero monodromy operator on \(V_2\) is a canonical line.
Intersecting it with the actual two-adic lattice and reducing
modulo two gives the toric two-torsion point.
The three contact labels give three different such points.
For contact at zero the colliding roots are \(0,t\), so the
smooth toric point is \(B=(1,0)\).  For contact at one it is
\(A=(0,0)\).  For contact at infinity, scaling by \(t\)
reduces to the first case and the toric point is
\(C=(t,0)=A+B\).
For completeness, the saturated line is the Tate submodule
\(\mathbb Z_2(1)\).  Its element of order two reduces to the
nontrivial two-torsion point of the smooth multiplicative group;
it cannot disappear under reduction because the formal group
has no prime-to-\(p\) torsion
\cite[II, Corollary~4.2 and Remark~4.3, pp.~64--65]{sel-MilneEC2}.  In each displayed nodal model
exactly the far root is nonsingular.  This proves the asserted
identification with the marked point, rather than only a
rational-line comparison.  At infinity the substitution
\(x=tX,\ y=tY\) gives the \(t\)-twist of the Legendre curve
with parameter \(1/t\), and the old point \(C\) becomes
the far root \(X=1\).
These descriptions are unchanged by a quadratic twist.
They also describe the monodromy lines of the corresponding
cuspidal representations whenever their local monodromy is
nonzero.  In the application it must be nonzero, since the
realizing curve has potentially multiplicative reduction and
the local representations are isomorphic.  A marked integral realization
therefore forces the same boundary label for the local
section as for the realizing parameter.

\emph{The easy implications and the full equivalence.}
If all but finitely many localizations are ordinary integral,
then, at every such prime \(p\notin\{2,r\}\), the Legendre
equation has unit discriminant and good reduction.  Its
\(r\)-adic representation is unramified.  This proves
\((2)\Rightarrow(1)\).

Conversely, the modular construction, all-prime rational
comparison, simultaneous lattice realization and marked
mod-four untwisting prove
\((1)\Rightarrow(3)\).
Suppose (3) holds.  Outside the finitely many bad primes of
\(E_a\) and \(2\), its rational \(\ell\)-adic representation
is that of a good-reduction elliptic curve for any
\(\ell\ne p\).  A cusp representation has, after killing
its finite quadratic twist, Frobenius eigenvalues \(1,p^f\)
on its semisimplification over a suitable residue extension;
a good elliptic representation has both absolute values
\(p^{f/2}\).  They cannot be isomorphic.  An ordinary
nonintegral Legendre parameter has potentially multiplicative
reduction and nonzero unipotent inertia after a finite extension,
which also cannot equal a good-reduction representation.
The localization is therefore ordinary integral.  This proves
\((3)\Rightarrow(2)\).

We now prove uniqueness and the full final recognition clause.

\emph{Uniqueness of the parameter.}
Suppose \(a,b\) both give marked integral realizations.
Faltings's rational Hom theorem gives an isogeny between
\(E_a\) and \(E_b\).  Let \(\phi\) be a primitive generator
of the free abelian group \(\operatorname{Hom}_{\mathbb Q}(E_a,E_b)\) of rank one.
For every \(\ell\), the integral Tate-module isomorphism is,
after rationalization, \(c_\ell T_\ell(\phi)\), with
\(c_\ell\in\mathbb Q_\ell^\times\).
If \(v_\ell(c_\ell)<0\), integrality would force
\(T_\ell(\phi)\) to be divisible by \(\ell\).
Then \(\phi\) kills \(E_a[\ell]\), so it factors through
\([\ell]:E_a\to E_a\) over \(\mathbb Q\), contradicting
primitivity.  Therefore \(v_\ell(c_\ell)\ge0\).
Taking determinants of the integral isomorphism gives
\[
 0=2v_\ell(c_\ell)+v_\ell(\deg\phi).
\]
Both terms are nonnegative; hence \(\ell\nmid\deg\phi\)
for every prime, and \(\deg\phi=1\).
Moreover \(c_2\) is a two-adic unit, hence is one modulo two.
The isomorphism \(\phi\) itself therefore preserves the
ordered two-torsion.

An isomorphism of the displayed Weierstrass curves has
\(x\)-coordinate \(u^2x+r\), with \(u\in\mathbb Q^\times\).
Preservation of \((0,0)\) and \((1,0)\) forces \(r=0\) and
\(u^2=1\); preservation of their sum then forces \(a=b\).

\emph{Recognition with at most one potentially multiplicative place.}
Assume \(E_a\) has negative \(j\)-valuation at at most one
finite prime.  If it has none at odd primes, then \(a\) and
\(1-a\) are units in \(\mathbb Z[1/2]\).
Clearing denominators gives a primitive equation
\(A+B=C\) whose nonzero terms are signed powers of two.
Pairwise coprimality allows at most one even term, while the
equation modulo two requires exactly one even term.  The other
two terms have absolute value one, so the nonzero even term
has absolute value two.
Consequently \(a\in\{-1,1/2,2\}\), and \(j(E_a)=1728\)
is integral at two.  In particular, two cannot be the unique
potentially multiplicative place.
It follows in every allowed case that \(E_a\) is potentially
good at two.

If there is an odd potentially multiplicative prime \(p\),
let \(c\in\{0,1,\infty\}\) be its contact label, and choose
\[
 u_0=1-t,\qquad u_1=t,\qquad
 u_\infty=\frac{t}{t-1}.
\]
If there is no such odd prime, choose \(u_0\).
At every odd good prime, the local section is ordinary
integral and \(u_c\) is a unit.  At the possible odd bad
prime, the marked monodromy-line argument fixes label \(c\).
For an ordinary contact at \(c\), the same function is a unit;
for a cuspidal section its order is zero and its regular
value is one.  Thus the global completed Kummer class
\(\gamma=s^*[u_c]\) has valuation zero at every odd prime.

At two the section is ordinary, as proved above.
Hence \(v_2(\gamma)=v_2(u_c(t_2))\) is an ordinary integer \(m\).
The valuation-coordinate map
\[
 \widehat{\mathbb Q^\times}\longrightarrow
 \{\pm1\}\times\prod_q\widehat{\mathbb Z}
\]
is injective: modulo each positive integer, an element of
the direct sum of prime-exponent groups is determined by
all its coordinates.  Therefore
\(\gamma=[\epsilon2^m]\) for some \(\epsilon\in\{1,-1\}\).
This is an actual rational Kummer class.

At every ordinary finite localization, all-coefficient local
Kummer injectivity gives \(u_c(t_q)=\epsilon2^m\).
Here injectivity follows by the valuation and the profinite
unit group: an element divisible by every positive integer
vanishes in every finite quotient and is trivial.
The admitted density theorem supplies a density-one set of
ordinary places.  Since \(u_c\) is a fractional-linear
automorphism of \(U\), the rational number
\(\epsilon2^m\) lies in its allowed image and has a unique
rational preimage \(b\in U(\mathbb Q)\).
All those local centers equal \(b\).
The admitted finite-support lemma with \(Z=\{b\}\) yields
\(s=s_b\).  The uniqueness argument above then gives \(b=a\).
\end{proof}

\section{Recognizing a section from omitted cusps}
\emph{Finite completed divisors over a field with finite units.}
Let \(k=\mathbb Q\) or an imaginary quadratic field.
A class \(C\in\widehat{k^\times}\) whose finite valuations are
ordinary integers supported on a finite set belongs to \([k^\times]\).
Here no class-number-one hypothesis is needed.

To prove this, let \(D_f\) be the free abelian group on the finite
prime ideals, and let \(P\subset D_f\) be its principal-divisor subgroup.
The group \(P\) is free, so
\[
1\longrightarrow\mu(k)\longrightarrow k^\times
 \longrightarrow P\longrightarrow0
\]
splits as a sequence of abstract abelian groups.
The unit group is finite for these two kinds of fields; this follows
also from the unit theorem
\cite[Theorem~5.1, p.~85]{sel-MilneANT}.
The ideal class group is finite
\cite[Theorem~4.4 and proof, pp.~70--71]{sel-MilneANT}.
Choose a positive integer \(h\) killing it, so that
\[
hD_f\subset P\subset D_f.
\]
The power completion of any free abelian group injects into the
product of the completions of its basis coordinates: modulo each
positive exponent an element has finite support and is determined
by those coordinates. In particular that completion is torsion-free.
The map \(\widehat P\to\widehat D_f\) is injective, because composing
it with the map induced by \(D_f\to P,\ d\mapsto hd\), gives
multiplication by \(h\) on the torsion-free group \(\widehat P\).

Let \(d\in D_f\) be the ordinary finite-support divisor specified
by the valuations of \(C\).
Its image in \(D_f/hD_f\) lies in \(P/hD_f\): reduction modulo \(h\)
of the image of \(\widehat P\) is the image of \(P/hP\).
It follows that \(d\in P\).
Choose \(b\in k^\times\) with divisor \(d\).
Then \(C/[b]\) has every valuation zero, so its image in
\(\widehat P\) vanishes by the coordinate injection.
It belongs to the unchanged finite completion \(\mu(k)\).
This proves the observation.

\begin{proposition}[Two omitted cusps]\leavevmode\clubpenalty=10000\relax\label{prop-sel-two-omitted}\ignorespaces
Let $k=\Q$ or an imaginary quadratic field, let $D\subset\mathbf P^1(k)$ have at least three elements, and let $s$ be a Selmer section of $\mathbf P^1_k\setminus D$. Suppose that at least one finite localization is ordinary, that all finite cuspidal centers avoid two distinct marked points $c,d$, and that ordinary centers reduce to $c$ or $d$ at only finitely many places of good reduction of the marking. Then $s$ is a rational point section.
\end{proposition}

\begin{proof}
Choose a fractional linear coordinate \(f\) with zero \(c\)
and pole \(d\). It is a unit on \(\mathbf P^1_k\setminus D\).
At any allowed cusp \(b\notin\{c,d\}\), it extends invertibly
with value \(f(b)\in k^\times\). The Kummer class pulled back
by any splitting in that cusp decomposition group is consequently
\([f(b)]\); inertia acts trivially on this unramified value.
At an ordinary place it is \([f(x_v)]\).
Thus every valuation of \(C=s^*[f]\) is an ordinary integer.

These valuations vanish outside a finite set. At an ordinary place,
a nonzero valuation requires contact with a zero or pole, except
at the finitely many bad places of the coordinate and marking.
The contact hypothesis excludes all but finitely many such places.
At a cuspidal place, the possible values are the finitely many
numbers \(f(b)\), each supported at finitely many primes.
The observation therefore gives \(C=[u]\) for some \(u\in k^\times\).

The full local Kummer map \(k_v^\times\to\widehat{k_v^\times}\)
is injective. Its valuation coordinate is separated by all integer
moduli, and its unit subgroup is compact and profinite. If a unit
is nontrivial, some finite quotient detects it; taking the exponent
of that quotient shows it cannot belong to every power subgroup.

At the stipulated ordinary place, local Kummer injectivity gives
\(f(x_v)=u\). Since \(f\) is an automorphism of \(\mathbf P^1_k\),
the point \(a=f^{-1}(u)\) lies in \(\mathbf P^1(k)\), and this
ordinary equality shows \(a\notin D\).
At every other ordinary place the same equality gives \(x_v=a\).
At a cuspidal place with center \(b\), it would give \(f(b)=u\)
and hence \(b=a\), contradicting \(b\in D\).
There are therefore no finite cuspidal localizations, and all finite
centers equal the interior rational point \(a\).
Apply the full finite-support criterion,
Lemma~\ref{lem-legendre-finite-support}, with \(Z=\{a\}\).
Its conclusion is the full point section \(s=s_a\).
\end{proof}

\emph{Alternative simultaneous lattice selection using prime-degree isogenies.}
After the rational comparisons \(V_\ell\simeq V_\ell(E)\) have been
constructed, Mazur's prime-degree isogeny theorem provides a second
way to realize all the actual lattices
\cite[Theorem~1, pp.~129--130]{sel-mazur}.
Only finitely many primes \(\ell\) admit a rational
\(\ell\)-isogeny out of \(E\).
For every other \(\ell\), the representation \(E[\ell]\) is
irreducible over \(\mathbb F_\ell\), since a stable line would be
the kernel of such a quotient isogeny.

Transport \(L_\ell\) into \(V_\ell(E)\) and rescale it so that
its image \(M_\ell\) is contained in \(T_\ell(E)\), but is not
contained in \(\ell T_\ell(E)\).
Its nonzero image modulo \(\ell\) is stable and therefore equals
the whole irreducible \(E[\ell]\).
Thus \(M_\ell+\ell T_\ell(E)=T_\ell(E)\).
The quotient \(T_\ell(E)/M_\ell\) is a finite \(\ell\)-group,
and multiplication by \(\ell\) on it is surjective.
Iterating until a power of \(\ell\) kills the quotient shows
that it is zero. This is the required Nakayama step.
Consequently the original lattice is integrally isomorphic to
\(T_\ell(E)\) outside a finite set \(S\).

For \(\ell\in S\), instead rescale so that
\(T_\ell(E)\subset M_\ell\subset\ell^{-n_\ell}T_\ell(E)\).
The quotient corresponds to a finite stable subgroup
\[
H_\ell=M_\ell/T_\ell(E)\subset E[\ell^{n_\ell}].
\]
Put \(H=\bigoplus_{\ell\in S}H_\ell\), and let \(E'=E/H\)
with its quotient isogeny defined over \(\mathbb Q\).
Under the rational identification induced by this isogeny, the
inverse image of \(T_\ell(E')\), modulo \(T_\ell(E)\), is precisely
its \(\ell\)-primary kernel \(H_\ell\).
It is therefore \(M_\ell\). At a prime outside \(S\) the
isogeny degree is prime to that coefficient, so it induces an
integral isomorphism. This proves simultaneous realization at
every coefficient, with the given ordered pair transported at two.
The argument uses Mazur rather than finiteness of the entire
isogeny class; the finite-subgroup quotient step is common to both.

\emph{A shorter half-point calculation for the marked twist.}
Here is the single-cocycle form of the calculation modulo four.
Write the realized marked curve as
\[
y^2=(x-e_1)(x-e_2)(x-e_3),
\qquad P=(e_1,0),\quad Q=(e_2,0),
\]
with distinct rational roots, and choose
\[
u^2=e_2-e_1,\qquad v^2=e_2-e_3.
\]
Then
\[
H=(e_2+uv,-uv(u+v)),\qquad 2H=Q.
\]
Indeed the cubic at the stated abscissa is
\(u^2v^2(u+v)^2\); the line through \(Q,H\) has slope
\(-(u+v)\), which equals the tangent slope at \(H\).
Neither \(u\), \(v\), nor \(u+v\) vanishes, because the roots
are distinct.

For a point \((x,y)\), addition of \(P\) has coordinates
\[
\left(
e_1+\frac{(e_1-e_2)(e_1-e_3)}{x-e_1},
-\,\frac{y(e_1-e_2)(e_1-e_3)}{(x-e_1)^2}
\right).
\]
Substituting \(H\) gives \(H(u,-v)\).
Changing both signs gives \(-H=H+Q\), since \(2H=Q\).
Thus changing only the sign of \(u\) adds \(P+Q\).
The coefficient of \(Q\) in \(gH-H\), relative to the
ordered basis \(P,Q\), is precisely the quadratic character
of \(e_2-e_1\). Changing the chosen half \(H\) by a rational
two-torsion point does not change this cocycle.

For the universal Legendre family \(e_2-e_1=1\), so this
coefficient vanishes on the entire arithmetic fundamental group.
The identity on the generic fiber extends to its finite
étale four-torsion system over \(U\).
The actual ordered integral comparison at two transfers the same
vanishing to \(E'\).
It follows that \(e_2-e_1=d^2\) for \(d\in\mathbb Q^\times\).
The substitutions \(x=e_1+d^2X,\ y=d^3Y\) give
\[
Y^2=X(X-1)(X-a),\qquad a=(e_3-e_1)/d^2,
\]
with the prescribed ordering. This gives the shorter half-point proof, while the full matrix calculation also identifies
the other entries of the representation modulo four.

\emph{Alternative completion by two omitted cusps.}
Suppose the equivalent conditions of
Theorem~\ref{thm-sel-realization} hold and
\(v_p(j(E_a))<0\) at at most one finite prime.
At any other finite place, \(E_a\) has potentially good reduction.
A cuspidal localization has, after a finite extension killing its
quadratic character, semisimplified prime-to-residue-characteristic
Frobenius eigenvalues \(1,q\).
Pass to a common finite extension over which \(E_a\) has good
reduction as well. Its Frobenius trace has absolute value at most
\(2\sqrt q\), whereas the cusp trace is \(1+q>2\sqrt q\).
Thus such a cusp localization is impossible.

There is at most one finite place with a cuspidal center.
Among the three rational cusps at least two are consequently
omitted by every finite cuspidal center.
Condition~(2) gives ordinary integral centers outside a finite set,
so the ordinary centers meet either of those omitted cusps modulo
primes at only finitely many places. It also supplies an ordinary
localization.
All hypotheses of Proposition~\ref{prop-sel-two-omitted} are
therefore satisfied, and \(s=s_b\) for some \(b\in U(\mathbb Q)\).
The uniqueness of the ordered integral realization then gives
\(b=a\).
This proof does not use the classification of two-supported
rational parameters or the toric marking at the exceptional place.

\begin{corollary}[The twenty-one parameters]\leavevmode\clubpenalty=10000\relax\label{cor-sel-twenty-one}\ignorespaces
If $a$ and $1-a$ are units in $\Z[1/6]$, every noncuspidal Selmer section with marked integral realization $E_a$ equals $s_a$. These parameters form the four cross-ratio orbits of $2,3,4,9$.
\end{corollary}
\begin{proof}
Clearing denominators gives a primitive triple of positive integers $u+v=w$, with the primes of $uvw$ in $\{2,3\}$, up to permutation of the homogeneous coordinates and sign. The three entries are pairwise coprime. A repeated one yields $(1,1,2)$, and otherwise one entry must be $1$ and the other two consecutive pure powers of two and three. If $3^b+1=2^a$, then $a\le2$ by reduction modulo eight, giving $(3,4)$. If $2^a+1=3^b$, then $a=1$ yields $(2,3)$, $a=2$ is impossible, and $a\ge3$ forces $b$ even modulo eight. The two positive even factors $3^{b/2}-1,3^{b/2}+1$ of $2^a$ differ by two, so they are $2,4$, giving $(8,9)$. The transformations generated by $a\mapsto1-a$ and $a\mapsto1/a$ give all six orderings, with orbit sizes $3,6,6,6$. The invariant $j$ is constant on these orbits. At $a=2,3,4,9$ its two-adic valuations are respectively $6,6,4,2$, and it is integral outside $2,3$. Apply Theorem~\ref{thm-sel-realization}.
\end{proof}

\begin{proposition}[The three toric two-torsion points]\leavevmode\clubpenalty=10000\relax\label{prop-sel-toric}\ignorespaces
Let $E_a$ be a marked integral realization. At a finite place of potentially multiplicative reduction its toric line is the canonical line $\Q_2(1)$ after passage to a split Tate extension. Intersect it with $T_2E_a$ and reduce modulo two; this gives a nonzero marked point of $E_a[2]$, independent of the splitting field. A cusp there must be zero, one, or infinity according as this point is $(1,0)$, $(0,0)$, or $(a,0)$. At an ordinary such place its parameter equals $a$ itself. If only one of the three marked toric points occurs among all places of potentially multiplicative reduction, then $s=s_a$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 1 and the discussion of points of finite order]{sel-Tate1995}.} \begin{proof} Over a finite extension $F/\Q_p$ splitting the reduction, Tate uniformization gives the exact sequence with kernel $\Z_2(1)$ and quotient $\Z_2$. The intersection is saturated, and the rational cyclotomic line is unique since $\mathrm{Hom}_{G_F}(\Q_2(1),\Q_2)=0$. It stays unique after further finite extension, proving independence. For the universal curve near the missing point zero over the complete parameter field $\Q_p((t))$, the roots $0,t$ specialize to the node and $(1,0)$ to the nonidentity point of order two in the smooth multiplicative component. This is the image of $-1$ in the uniformization. The same computation with $t\mapsto1-t$ interchanges the first two roles at one. At infinity pass to a splitting twist and replace the abscissa by $x/t$. Its roots $0,1/t,1$ put the old $(t,0)$ in the nonidentity smooth toric position. These descriptions over the characteristic-zero residue field apply also at $p=2$. The tangent parameter changes the extension class but preserves that cyclotomic line and its marked reduction. Restriction to the local splitting and the ordered integral comparison then force the stated cusp label.

If the center $x$ is ordinary, the two curves have potentially multiplicative reduction by comparison of inertia away from $p$. Pass to one finite extension splitting them both, with Tate parameters $q_a,q_x$. The same saturated-line argument at every $\ell$ puts an integral intertwiner in upper triangular form with diagonal units $u_\ell,v_\ell$. The extension classes are $\kappa_\ell(q_a),\kappa_\ell(q_x)$, whose ratio is $u_\ell/v_\ell$ \cite[Theorem 1 and the discussion of points of finite order]{sel-Tate1995}. The ratio of their positive integer valuations is consequently an $\ell$-adic unit at every $\ell$. It equals one, and equality of all local Kummer classes gives $q_a=q_x$ by local power separation. Tate uniformization now identifies the curves. Its comparison at two differs from the given map by an automorphism of a Tate representation. This is a scalar: in an upper triangular commuting matrix the diagonal entries are equal because their difference kills the nonzero rational extension class, and the remaining off-diagonal entry is fixed in $\Q_2(1)$, hence zero. A unit scalar acts trivially on two-torsion. The elliptic-curve isomorphism therefore fixes the ordered pair and induces the identity on the abscissa line with $0,1,\infty$ fixed. Thus $x=a$. If only one marked toric point occurs, two cusp labels are omitted throughout. Ordinary centers are integral cofinitely by Theorem~\ref{thm-sel-realization}. Apply Proposition~\ref{prop-sel-two-omitted} and uniqueness in Theorem~\ref{thm-sel-realization}.
\end{proof}

For instance $a=-15$ has two primes of potentially multiplicative reduction, $3$ and $5$. They both reduce the parameter to zero and their split toric point is $(1,0)$. At two $v_2(1-a)=4$ gives $v_2(j)=0$. The proposition recognizes this parameter even though the one-bad-prime test does not apply. More generally $a=1-2^m$ with $1\le m\le4$ and $a<0$ has no dyadic pole and every odd multiplicative prime divides $a$, so the same computation applies.

\section{Simultaneous finite contact tests}
\label{sec-legendre-local}

Throughout this section, let $s$ be a Selmer section of $U/\Q$
and fix an ordered integral realization
\[
 \phi_\ell:T_\ell E_a\xrightarrow{\;\sim\;}L_{s,\ell}
 \qquad(\ell\text{ prime}).
\]
The Weil pairings identify both determinant lines with $\Z_\ell(1)$.
We write $\Delta_\ell\in\Z_\ell^\times$ for the multiplier of
$\phi_\ell$, and $\Delta=(\Delta_\ell)_\ell$.
This is one fixed global tuple. Passing from a localized section to
its ordinary or cuspidal representative conjugates by geometric
monodromy, whose determinant is one. Changes between paired Tate
bases also have determinant one. Neither operation changes
$\Delta_\ell$.

Put $A=t_*s$ and $B=(1-t)_*s$ in $\widehat{\Q^\times}$.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-legendre-four-torsion}\ignorespaces
The representation of $G_F$ on $E_t[4]$, for a characteristic-zero field $F$ and $t\in F\setminus\{0,1\}$, in suitable halves of the ordered basis $(0,0),(1,0)$ has matrix
\[
\rho_{t,4}(g)=
\begin{pmatrix}
\chi_4(g)&2\kappa_2(1-t)(g)\\
2\kappa_2(t)(g)&1
\end{pmatrix}\pmod4.
\]
The same identity holds after pulling the universal representation back along a section.
An integral isomorphism respecting the ordered two-torsion therefore preserves the ordered squareclass pair $([t]_2,[1-t]_2)$.
\end{proposition}
\begin{proof}
Choose $a^2=t$, $b^2=1-t$ and $i^2=-1$. The points
\[
R=(a,ia(a-1)),\qquad S=(1+b,b(1+b))
\]
lie on $E_t$, and the chord-and-tangent addition formula gives
$2R=(0,0)$ and $2S=(1,0)$. Hence $R,S$ form a basis of $E_t[4]$.
Changing the sign of $i$ replaces $R$ by $R+(0,0)$.
Changing the sign of $a$ replaces $R$ by $R+(1,0)$.
Changing the sign of $b$ replaces $S$ by $S+(0,0)$.
These identities follow by adding the indicated two-torsion point: for example the slope from $R$ to $(1,0)$ is $ia$, and the sum is $(-a,ia(a+1))$.
The three sign characters are $\kappa_2(-1)$, $\kappa_2(t)$ and $\kappa_2(1-t)$; also $1+2\kappa_2(-1)=\chi_4$.
This proves the matrix formula, first over the function field and then by its finite étale descent on $U$ and pullback.

Every matrix in the formula is the identity modulo two. A change of basis preserving the ordered two-torsion is also the identity modulo two, and conjugation by $I+2M$ fixes every $I+2N$ modulo four. The two off-diagonal characters are therefore unchanged.
\end{proof}
Proposition~\ref{prop-legendre-four-torsion} gives the ordered identities
\begin{equation}\label{eq-legendre-local-squareclasses}
 [A]_2=[a]_2,\qquad [B]_2=[1-a]_2.
\end{equation}
They hold after every localization and include the two real signs.
No square-multiplier assumption is part of these conventions.

\begin{proposition}[The multiplier at an ordinary multiplicative place] \leavevmode\clubpenalty=10000\relax\label{prop-legendre-ordinary-multiplier}\label{lem-c2-tate-multiplier}\ignorespaces Let $F/\Q_p$ be finite, let $E_1,E_2/F$ have potentially multiplicative reduction, and suppose that integral isomorphisms $T_\ell E_1\simeq T_\ell E_2$ are given for every prime $\ell$. The multiplier of this tuple belongs to $(\widehat{\Z}^{\times})^2$. Consequently, if a potentially multiplicative place of $E_a$ is an ordinary localization of $s$, then every $\Delta_\ell$ is a square. In the setting of Proposition~\ref{prop-legendre-congruence-abelianization}, the comparison can then be adjusted to a conjugator in $H$. \end{proposition} \sourcecredit{The inputs are \citet[Theorem~1 and Points of finite order, author pp.~18--19]{sel-Tate1995}.} \begin{proof} Pass to one finite extension splitting both Tate curves, with parameters
$q_i$ of positive integer valuation $N_i$. Their actual uniformizations
preserve the principal polarizations. The exact sequences
$0\to\Z_\ell(1)\to T_\ell E_i\to\Z_\ell\to0$
have Kummer classes $\kappa_\ell(q_i)$, including at $\ell=p$;
the root-of-unity and Tate-root bases are symplectic
\cite[Theorem~1 and Points of finite order, author pp.~18--19]{sel-Tate1995}.
The cyclotomic rational line is intrinsic, since there is no nonzero
Galois map $\Q_\ell(1)\to\Q_\ell$. It is saturated in the lattice.
Thus an integral intertwiner has diagonal units $r_\ell,t_\ell$, and
comparison of its extension cocycles and then valuations gives
\[
 \kappa_\ell(q_2)=(r_\ell/t_\ell)\kappa_\ell(q_1),\qquad
 N_2/N_1=r_\ell/t_\ell.
\]
The positive rational number $N_2/N_1$ is a unit at every rational
prime, so it is one. Hence $r_\ell=t_\ell$, and the multiplier is
$r_\ell^2$. At an ordinary localization, restrict the ordered comparison to the
local point. Both curves are potentially multiplicative, and the
local result just proved applies to the actual integral comparison.
For the last assertion divide each comparison by a square root of its
determinant. At odd coefficients this puts it in $\mathrm{SL}_2(\Z_\ell)=H_\ell$.
At two it still preserves the ordered two-torsion, so its off-diagonal
entries are even. Its diagonal entries have the same residue modulo
four; replacing it by its negative when needed makes both residues one.
This is exactly $H_2$ in Proposition~\ref{prop-legendre-congruence-abelianization}.
\end{proof}
\subsection{The complete cuspidal Tate class}

\begin{proposition}[Tate parameters at the three cusps]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-cusp-tate}\ignorespaces
Write $q(J)\in J\Z[[J]]$ for the formal inverse of
$J=1/j(q)\in q\Z[[q]]$.
Near the zero cusp,
\begin{equation}\label{eq-legendre-formal-nome}
 q(t)=\frac{t^2}{256}F(t),\qquad
 F(T)\in1+T\Z[1/2][[T]],\qquad F(T)=1+T+O(T^2).
\end{equation}
At an odd physical prime this series converges for $v_p(t)>0$.
For every characteristic-zero local field $F_0$, the pullback
along any section of a cusp decomposition group has, after removal
of its splitting character, the following full Tate Kummer class:
\begin{equation}\label{eq-legendre-cusp-tate-table}
\begin{array}{c|c|c|c}
 \text{cusp}&\text{regular coordinate and value}
     &\text{Tate class}&\text{splitting character}\\ \hline
 0&B=1&A^2/256&\chi_{-1}\\
 1&A=1&B^2/256&1\\
 \infty&B/A=-1&A^{-2}/256&\chi_{-A}.
\end{array}
\end{equation}
Here $\chi_{-A}$ is the quadratic character determined by the
squareclass of $-A$ in $F_0^\times/F_0^{\times2}$.
In particular, the constants in this table also apply at the
physical prime two and for arbitrary completed tangent classes.
\end{proposition} \sourcecredit{The inputs are \citet[author p.~17]{sel-Tate1995}.} \begin{proof} The integral Tate expansion $j(q)=q^{-1}+744+\cdots$ and its
inverse are part of Tate's uniformization
\cite[author p.~17]{sel-Tate1995}.
Formal inversion of a power series with linear coefficient one
takes place over $\Z$. Substituting
\[
 J(t)=\frac{t^2(1-t)^2}{256(1-t+t^2)^3}
     =\frac{t^2}{256}(1+t+O(t^2))
\]
into that inverse proves \eqref{eq-legendre-formal-nome}.
The substitution and inversion have coefficients in $\Z[1/2]$,
so the asserted odd-prime convergence follows. More generally,
the inverse in $J$ converges whenever $v_p(J)>0$.

On the formal punctured disc over $F_0$, every positive-integer
root of $F(T)$ with constant coefficient one lies in $F_0[[T]]$.
Indeed, its coefficients are found recursively, with division
only by that positive integer, which is invertible in $F_0$.
Consequently the Kummer class of $F(T)$ vanishes in every finite
Kummer quotient of $F_0((T))$.
It vanishes after pullback by every cusp splitting, including a
splitting whose tangent class is only completed.
The full Tate class is therefore $A^2/256$ at zero.
The same reasoning with $T=1-t$ gives $B^2/256$ at one.

At zero the special cubic is $y^2=x^2(x-1)$, whose two tangents
at the node have slopes $\pm\sqrt{-1}$.
Thus its splitting character is $\chi_{-1}$.
At one the tangent slopes at $(1,0)$ are $\pm1$, giving the
trivial character.
At infinity put $T=1/t$. The actual curve map
\[
 (X,Y)\longmapsto(tX,t\sqrt t\,Y)
\]
identifies $E_T$ with $E_t$ after the indicated quadratic twist.
The character $\chi_{-1}$ at $T=0$ becomes $\chi_{-t}$, whose
pullback is $\chi_{-A}$.
The tangent coordinate is $A^{-1}$, giving the last Tate class.

Finally, the regular coordinates are the restrictions of
$1-t,t$, and $(1-t)/t$, respectively.
Their values at the corresponding cusps are $1,1,-1$.
This proves the whole table in the full Kummer completion.
The formal-parameter valuation here has residue characteristic
zero even when $F_0/\Q_2$; no integrality assertion about $F(T)$
over $\Z_2$ was used.
\end{proof}

\begin{lemma}[The toric point and the contact label]
\leavevmode\clubpenalty=10000\relax\label{lem-legendre-toric-label}\ignorespaces
Let $E_t/\Q_p$ be potentially multiplicative, with its ordered
two-torsion points
\[
 P=(0,0),\qquad Q=(1,0),\qquad R=P+Q=(t,0).
\]
The nonzero point in the reduction modulo two of its saturated
toric $T_2$ line is $Q,P,R$ at contact zero, one, infinity,
respectively. The same table holds for the formal cuspidal
local systems and all their pullbacks by cusp sections.
Hence an ordered integral comparison with $T_2E_a$ identifies
the contact label, including at the physical prime two. \end{lemma} \sourcecredit{The inputs are \citet[equations~(1)--(4) and Theorem~1]{sel-Tate1995}.} \begin{proof} We first describe a uniform Tate-coordinate test.
After a finite extension write the Tate parameter as $q=r^2$,
with $v(r)>0$. The three nonzero points of order two are
represented by $-1,r,-r$ in the multiplicative uniformization.
The point $-1$ is the toric $\mu_2$-point.
Put $f(w)=w/(1-w)^2$.
Tate's coordinate formula
\cite[equations~(1)--(4) and Theorem~1]{sel-Tate1995} gives
\[
 X(w)=\sum_{n\in\Z}f(q^nw)
             -2\sum_{n\ge1}\frac{q^n}{(1-q^n)^2}.
\]
The identity $f(w)=f(w^{-1})$ pairs the positive and negative
indices. If $d=v(2)$ and $k=v(r)>0$, it gives
\[
 \begin{aligned}
 X(-1)&=-\tfrac14+\text{terms of positive valuation},\\
 v(X(r)),\ v(X(-r))&>0,\\
 X(r)-X(-r)
  &=4\sum_{j\ge0}
       \frac{r^{2j+1}(1+r^{4j+2})}{(1-r^{4j+2})^2}.
 \end{aligned}
\]
Every factor $1\pm r^n$ in the last sum is a unit.
Its first term has valuation $2d+k$, strictly less than
the valuations of all later terms.
Thus
\begin{equation}\label{eq-legendre-toric-distance}
 v(X(r)-X(-r))=2d+k,\qquad
 v(X(\pm r)-X(-1))=-2d.
\end{equation}
The pair represented by $r,-r$ is the unique closest pair.
An elliptic-curve isomorphism multiplies all differences of
$x$-coordinates by the same nonzero square, so it preserves this
pair. In a Legendre equation the closest pair is $0,t$ at
zero, $1,t$ at one, and $0,1$ at infinity.
The noncolliding root is respectively $1,0,t$.
This already proves the asserted table in any residue
characteristic.

Here is also an integral-model verification at the physical
prime two, retaining the valuations responsible for the
distinction. Normalize the contact to $z$ with
$v_2(z)=h\ge5$, and use the twist
\[
 F_z:\ y^2=x(x+1)(x+z).
\]
The substitution $x=4X$, $y=8Y+4X$ gives
\begin{equation}\label{eq-legendre-dyadic-split-model}
 Y^2+XY=X^3+\frac z4X^2+\frac z{16}X,
 \qquad
 c_4=z^2-z+1,\quad
 \Delta_{\mathrm{ell}}=\frac{z^2(1-z)^2}{256}.
\end{equation}
The notation $\Delta_{\mathrm{ell}}$ here denotes the elliptic
discriminant, not a comparison multiplier.
Its $c_4$ is a unit and $v_2(\Delta_{\mathrm{ell}})=2h-8>0$,
so this is a minimal multiplicative model.
Indeed an integral model with smaller discriminant would reduce
the valuation of $c_4$ by a positive multiple of four, which
would make it negative.
Its special fiber is $Y^2+XY=X^3$.
The unique singular point is $(0,0)$, and its tangent cone
$Y(Y+X)$ splits into two distinct lines.
The three nonzero two-torsion points have the following
coordinates and reductions:
\[
\begin{array}{c|c|c}
 x\text{-coordinate on }F_z&(X,Y)&\text{reduction}\\ \hline
 0&(0,0)&\text{node}\\
 -z&(-z/4,z/8)&\text{node}\\
 -1&(-1/4,1/8)&[0:1:0].
\end{array}
\]
The second row has valuations $h-2\ge3,h-3\ge2$.
For the last row the projective coordinates are $[-2:1:8]$;
its reduction is the smooth point at infinity.

This smooth nonzero two-torsion point is precisely the toric
point. In the standard Tate equation the companion series is
\[
 Y(w)=\sum_{n\in\Z}\frac{(q^nw)^2}{(1-q^nw)^3}
           +\sum_{n\ge1}\frac{q^n}{(1-q^n)^2}.
\]
At $w=-1$ the two coordinate series give
\[
 X(-1)=-\tfrac14+q\,u,\qquad
 Y(-1)=\tfrac18+q\,v,\qquad u,v\in\Z_2,
\]
so $-1$ reduces to the smooth point at infinity.
At $\pm\sqrt q$, every term of both coordinate series has
positive valuation after negative indices are rewritten using
inverses, so these points reduce to the node.
An origin-preserving isomorphism between minimal multiplicative
models preserves the subgroup of points with nonsingular
reduction. Therefore on \eqref{eq-legendre-dyadic-split-model}
the toric point is the root $-1$.
In residue characteristic two its reduction is the identity
of the reduced torus; this does not make the original
two-torsion point trivial.

The charts preserve the original ordering explicitly.
At contact zero take $z=t$ and
$x_{\rm old}=-x_F$, $y_{\rm old}=\lambda^3y_F$ with
$\lambda^2=-1$; the roots for $P,Q,R$ become $0,-1,-z$.
At contact one take $z=1-t$ and
$x_F=x_{\rm old}-1$, $y_F=y_{\rm old}$; they become $-1,0,-z$.
At infinity take $z=1/t$ and
$x_{\rm old}=-t x_F$, $y_{\rm old}=\lambda^3y_F$ with
$\lambda^2=-t$; they become $0,-z,-1$.
The two choices of each square root differ by negation, which
acts trivially on two-torsion.
The root $-1$ thus gives exactly $Q,P,R$.

For the formal cusp over $\Q_p$, work instead over
$\Q_p((z))$ with the $z$-adic valuation.
The same equation has discriminant order two and unit $c_4$.
The roots $0,-z$ reduce to its node, whereas
$(-1/4,1/8)$ is nonsingular.
Alternatively \eqref{eq-legendre-toric-distance} applies with
$v_z(2)=0$.
The same charts therefore give the same three primitive
two-torsion lines on the formal local system.
Pullback by a cusp section preserves the primitive submodule
and its reduction modulo two.
A quadratic splitting character is a sign and is trivial
modulo two, so it does not change the identified point.

Finally, after a common finite splitting extension an
intertwiner preserves the rational cyclotomic line by the
argument in Proposition~\ref{prop-legendre-ordinary-multiplier}.
Its integral intersection is saturated, so the integral
intertwiner preserves the primitive submodule and its nonzero
reduction modulo two.
An ordered comparison fixes $P,Q$, and hence $R$.
The three possible toric points are distinct; the labels must agree.
\end{proof}

\subsection{One multiplier and the support of the completed coordinates}

\begin{lemma}[The common square coset]
\leavevmode\clubpenalty=10000\relax\label{lem-legendre-common-coset}\ignorespaces
Let $s$ be a Selmer section with the fixed ordered integral
realization and multiplier described at the start of this section.
At every potentially multiplicative physical prime $q$ of $E_a$,
let $q_a^{(q)}\in\Q_q^\times$ be its small Tate parameter.
There is a unit $u_q=(u_{q,\ell})_\ell\in\widehat\Z^\times$ such that,
for each coefficient $\ell$, the source Tate extension class is
$u_{q,\ell}\kappa_\ell(q_a^{(q)})$.
These units satisfy
\begin{equation}\label{eq-legendre-common-coset}
 u_{q,\ell}\in\Delta_\ell(\Z_\ell^\times)^2
       \quad\text{for every }q,\ell.
\end{equation}
At an ordinary such localization, $u_q=1$ in the full
$\widehat\Z^\times$. Thus one ordinary potentially multiplicative
place makes the common coset square at every coefficient.
\end{lemma}
\begin{proof}
An ordinary or cuspidal potentially multiplicative representation
has semisimple characters $\varepsilon\chi_\ell,\varepsilon$,
where $\varepsilon$ is its quadratic splitting character.
The two compared splitting characters agree.
For example, at a coefficient different from $q$ their equality
follows from the equality of these unordered pairs: the alternative
interchanges the two characters and would force $\chi_\ell^2=1$,
which is false on $G_{\Q_q}$.
Remove this common quadratic character.
Tate uniformization and
Proposition~\ref{prop-legendre-cusp-tate} identify the resulting
integral extension classes over $\Q_q$ itself.

By saturation of the cyclotomic line, the fixed intertwiner in
paired Tate bases is
\[
 F_{q,\ell}=
 \begin{pmatrix}r_{q,\ell}&z_{q,\ell}\\0&t_{q,\ell}\end{pmatrix},
 \qquad
 r_{q,\ell},t_{q,\ell}\in\Z_\ell^\times,\qquad
 r_{q,\ell}t_{q,\ell}=\Delta_\ell.
\]
If $c_a,c_s$ denote the realized-curve and section cocycles,
the equation $F_{q,\ell}\rho_a=\rho_sF_{q,\ell}$ gives in cohomology
$r_{q,\ell}c_a=t_{q,\ell}c_s$.
Consequently
\begin{equation}\label{eq-legendre-contact-ratio}
 c_s=u_{q,\ell}c_a,\qquad
 u_{q,\ell}=\frac{r_{q,\ell}}{t_{q,\ell}}
           =\frac{r_{q,\ell}^{\,2}}{\Delta_\ell}.
\end{equation}
The cosets of $\Delta_\ell^{-1}$ and $\Delta_\ell$ modulo
unit squares are equal. This proves
\eqref{eq-legendre-common-coset}, with the same
$\Delta_\ell$ at every physical place.
The calculation includes $q=2$ and $\ell=q$.
For an ordinary point, the positive-integer valuation argument
in Proposition~\ref{prop-legendre-ordinary-multiplier} gives
$u_{q,\ell}=1$ for all $\ell$.
\end{proof}

\begin{proposition}[Ordinary support and contact valuations]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-ordinary-support}\ignorespaces
Let $s$ be a Selmer section with the ordered integral realization
$E_a$, and put
\[
 m_q=v_q(a),\qquad n_q=v_q(1-a),\qquad
 h=\max\{|m_2|,|n_2|\}.
\]
Let $P$ be the odd primes with $(m_q,n_q)\ne(0,0)$ and put
$T=P$ if $h\le4$, and $T=P\cup\{2\}$ if $h\ge5$.
Then the following assertions hold.
Every odd $q\notin P$ is an ordinary integral
localization. Every cuspidal finite localization lies in $T$,
and its label agrees with the contact label of $a$.
At an ordinary $q\in T$ the exact parameter is $a$.
In particular the completed coordinates have finite prime support.
For $q\in P$ their valuations are
\begin{equation}\label{eq-legendre-odd-contact-packet}
 v_q(A)=m_qu_q,\qquad v_q(B)=n_qu_q,
\end{equation}
with the units of Lemma~\ref{lem-legendre-common-coset}.
At two with $h\le4$, the localization is ordinary and its
valuation pair is one of
$(k,0),(0,k),(-k,-k)$, $1\le k\le4$.
\end{proposition} \sourcecredit{For the elliptic criterion see
\citet[\S2, opening paragraph, p.~496]{fer-SerreTate1968}.} \begin{proof} The invariant formula is
\begin{equation}\label{eq-legendre-contact-j}
 j(E_t)=\frac{256(t^2-t+1)^3}{t^2(1-t)^2}.
\end{equation}
We use the elliptic criterion that potentially good reduction
is equivalent to integral $j$
as in the proof of Theorem~\ref{thm-sel-realization}
\cite[\S2, p.~496]{fer-SerreTate1968}.
At an odd prime, it has negative valuation precisely when
$(v_q(t),v_q(1-t))$ has one of the contact forms
$(e,0),(0,e),(-e,-e)$ with $e>0$.
For $q\notin P$, $E_a$ has good reduction.
The potentially good reduction argument in Theorem~\ref{thm-sel-realization} excludes a cusp there.
If its ordinary parameter were nonintegral on $U$, the same
formula would make its elliptic curve potentially multiplicative,
contrary to the isomorphic prime-to-$q$ representations.
Thus both ordinary coordinates are units.

At two the ultrametric inequality and the impossibility of two
odd units summing to one give exactly the three forms
$(k,0),(0,k),(-k,-k)$, $k>0$.
Formula \eqref{eq-legendre-contact-j} gives
\[
 v_2(j(E_t))=8-2k.
\]
Consequently potential good reduction is equivalent to $k\le4$.
The potentially good reduction argument in Theorem~\ref{thm-sel-realization} excludes cusps there
when $h\le4$, and equality of the representations makes the
ordinary curve potentially good.
These observations identify $T$ as precisely the possible
finite cusp support.
Lemma~\ref{lem-legendre-toric-label} proves the label assertion
at every $q\in T$, and
Proposition~\ref{prop-sel-toric} proves the
ordinary assertion.

At an odd contact put $e_q=\max(|m_q|,|n_q|)$. The realized Tate valuation is $2e_q$.
The full cuspidal class from
Proposition~\ref{prop-legendre-cusp-tate}, together with
\eqref{eq-legendre-contact-ratio}, gives
$(v_q(A),v_q(B))=(m_qu_q,n_qu_q)$.
For an ordinary contact this is the same identity with $u_q=1$.
All other odd valuations vanish, proving finite support for the odd contact pairs.

\end{proof}
\subsection{All dyadic contact ranges}

\begin{proposition}[Dyadic contact and multiplier restrictions]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-dyadic-range}\ignorespaces
Let $s$ be a Selmer section with ordered integral realization $E_a$, and let
$h=\max\{|v_2(a)|,|v_2(1-a)|\}>0$.
\begin{enumerate}[label=(\roman*)]
\item If $h\le4$, the dyadic localization is ordinary and has
contact height $h$.
For $h=1,3,4$ its valuation pair is exactly
$(v_2(a),v_2(1-a))$.
For $h=2$ the three possible pairs are
$(2,0),(0,2),(-2,-2)$.
The inertia groups at heights $1,2,3$ are respectively
$Q_8,\operatorname{SL}_2(\F_3),\operatorname{SL}_2(\F_3)$.
At height four inertia is scalar of order at most two.
\item If $h\in\{1,2,3\}$, then
$\Delta_\ell\in(\Z_\ell^\times)^2$ for every odd $\ell$.
If $h=4$, then $\Delta_7\in(\Z_7^\times)^2$.
These assertions impose no condition on $\Delta_2$.
\item If $h\ge5$, the realized curve is potentially multiplicative
at two with Tate valuation $2(h-4)$.
Its local contact label is fixed.
With $u_2$ as in Lemma~\ref{lem-legendre-common-coset},
the section's dyadic valuation pair is
\begin{equation}\label{eq-legendre-dyadic-affine}
 (v_2(A),v_2(B))=
 \begin{cases}
 (4+(h-4)u_2,0),&c_2=0,\\
 (0,4+(h-4)u_2),&c_2=1,\\
 (-4-(h-4)u_2,-4-(h-4)u_2),&c_2=\infty.
 \end{cases}
\end{equation}
If this localization is ordinary, $u_2=1$ and every component
of the global multiplier is square.
\end{enumerate}
\end{proposition} \sourcecredit{For the argument and related work see \citet[Theorem~2(i), p.~496]{fer-SerreTate1968}; \citet[\S3.3, author pp.~10--11]{sel-FreitasKraus2022}; \citet[pp.~357--359]{c3-local-Kraus1990}; \citet[pp.~354--355]{c3-local-Kraus1990}; \citet[\S1.10 and Proposition~11, pp.~271--273]{ser-Serre1972}; \citet[Theorem~4, p.~296]{sel-Freitas2016}; \citet[\S7, step~4, p.~48]{sel-Tate1975}; \citet[author pp.~16--17]{sel-FreitasKraus2022}; \citet[\S1 and Theorem~1.3]{sel-FreitasKrausSanchez2025}.} \begin{proof} %
Here finite inertia refers to its image on a Tate module at an odd
coefficient prime; no finite-image assertion is made for \(T_2\).

Potential good reduction and ordinarity for $h\le4$ were proved
in Proposition~\ref{prop-legendre-ordinary-support}.
We give the inertia calculation, including its wild dyadic part,
before applying the symplectic criteria.

\emph{Minimal models and projective inertia.}
The actual curve maps
\begin{equation}\label{eq-legendre-normalizing-maps}
 E_t\longrightarrow E_{1-t}^{(-1)},\quad (x,y)\longmapsto(x-1,y),
 \qquad
 E_t=E_{1/t}^{(t)}
\end{equation}
use the convention
$E_z^{(d)}:y^2=x(x-d)(x-dz)$.
The latter equality interchanges the last two roots.
These maps normalize a contact to $z=2^k v$,
$v\in\Z_2^\times$, by an isomorphism and a quadratic twist.
Quadratic twisting leaves the projective inertia action unchanged.

For reference, the minimal invariant valuations at the small
contacts are
\begin{equation}\label{eq-legendre-dyadic-invariants}
\begin{array}{c|c|c}
 k&\text{label}&(v_2(c_4),v_2(c_6),v_2(\Delta_{\mathrm{ell}}))\\ \hline
 1&0,1&(4,\ge7,6)\\
 1&\infty&(6,\ge10,12)\\
 2&0,1,\infty&(4,6,8)\\
 3&0,1&(4,6,10)\\
 3&\infty&(6,9,16).
\end{array}
\end{equation}
For the zero label these follow from
\[
 c_4=16(t^2-t+1),\quad
 c_6=32(t+1)(2t-1)(t-2),\quad
 \Delta_{\mathrm{ell}}=16t^2(1-t)^2.
\]
Translation at label one changes only the sign of $c_6$.
At infinity, for $t=v/2$, $v/4$, $v/8$, respectively,
the changes $(X,Y)=(4x,8y),(4x,8y),(16x,64y)$ give
\[
 \begin{array}{c|c}
 t&\text{integral equation}\\ \hline
 v/2&Y^2=X(X-4)(X-2v)\\
 v/4&Y^2=X(X-4)(X-v)\\
 v/8&Y^2=X(X-16)(X-2v).
 \end{array}
\]
Direct substitution gives the infinity rows in
\eqref{eq-legendre-dyadic-invariants}.
Rows with discriminant valuation less than twelve are minimal.
For the remaining rows, a nonminimal change would reduce
$v_2(c_4)=6$ to two or to a negative value.
An integral Weierstrass equation cannot have $v_2(c_4)=2$:
if $a_1$ is odd, $c_4$ is odd; if $a_1$ is even, then
$4\mid b_2$, $2\mid b_4$, and
$c_4=b_2^2-24b_4$ is divisible by sixteen.
Thus those rows are minimal as well.

For a potentially good curve, inertia on $T_3$ is finite
\cite[Theorem~2(i), p.~496]{fer-SerreTate1968}, and its fixed
field over $\Q_2^{\rm un}$ is the inertial
good-reduction field; see
\cite[\S3.3, author pp.~10--11]{sel-FreitasKraus2022}.
Its reduction on $E[3]$ is faithful.
Indeed the kernel $1+3M_2(\Z_3)$ is torsion-free:
if $M=1+3^rN$, with $r\ge1$ and a unit entry in $N$,
the binomial formula gives
$v_3(M^m-I)=r+v_3(m)$, where matrix valuation is the
minimum entry valuation.
The Weil pairing makes its determinant one, because all
$3$-power roots of unity are unramified at two.
Thus its inertia group $\Phi$ embeds in
$\operatorname{SL}_2(\F_3)$.

For the normalized $E_z$, the three-division polynomial is
\[
 f_z(X)=3X^4-4(1+z)X^3+6zX^2-z^2.
\]
Its four roots are the $x$-coordinates of the four pairs of
nonzero three-torsion points modulo sign.
The projective image of $\Phi$ lies in
$\operatorname{PSL}_2(\F_3)=A_4$.
For roots $r_1,\ldots,r_4$, the three pair-partition quantities
$r_1r_2+r_3r_4$, $r_1r_3+r_2r_4$, $r_1r_4+r_2r_3$
have cubic resolvent
\begin{equation}\label{eq-legendre-dyadic-resolvent}
 (Z-2z/3)^3+\frac{16z^2(1-z)^2}{27}.
\end{equation}
This follows by multiplying the three linear factors and using
the coefficients of $f_z/3$.
All ensuing Newton polygons are taken over $\Q_2^{\rm un}$.

For $k=2$, put $z=4v$, $X=2(1+W)$.
Then
\[
 \frac{f_z(2(1+W))}{16}
 =3W^4+(10-8v)W^3+(12-18v)W^2
       +(6-12v)W+(1-2v-v^2).
\]
This is Eisenstein at two: the constant has valuation one,
all other nonleading coefficients are even, and the leading
coefficient is a unit.
The projective inertia therefore has an orbit of degree four.
The constant in \eqref{eq-legendre-dyadic-resolvent} has valuation
eight, so its cubic splitting field has ramification degree three.
The projective image has order divisible by both four and three,
and hence is $A_4$.

For $k=3$, the Newton polygon of $f_{8v}$ is the single segment
from $(0,6)$ to $(4,0)$; the intermediate coefficient points lie
strictly above it. Every root has valuation $3/2$.
The projective image consequently has even order.
The resolvent constant has valuation ten, so the image also has
a quotient of order three.
There is no subgroup of order six in $A_4$, and its image must
again be $A_4$.
A subgroup of $\operatorname{SL}_2(\F_3)$ mapping onto $A_4$
has order twenty-four: a subgroup of order twelve would have
index two, but the two matrices
\[
 \begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\1&1\end{pmatrix}
\]
generate $\operatorname{SL}_2(\F_3)$ and both have order three,
so no quotient of order two exists.
This proves $\Phi=\operatorname{SL}_2(\F_3)$ at heights two
and three, at every contact label.

For $k=1$, the resolvent constant has valuation six and its
unit factor has a cube root in $\Q_2$, since cubing is an
automorphism of $\Z_2^\times$.
The resolvent therefore splits over $\Q_2^{\rm un}$, which
contains $\mu_3$.
The projective image lies in $V_4$, whose inverse image in
$\operatorname{SL}_2(\F_3)$ is $Q_8$.
We show that the projective image is all of $V_4$.
The Newton polygon of $f_{2v}$ gives root valuation $1/2$.
Adjoin $\pi=\sqrt2$, put $X=\pi Z$, and divide by four.
The polynomial becomes
\[
 3Z^4-2\pi(1+2v)Z^3+6vZ^2-v^2.
\]
After $Z=1+W$, its nonleading coefficients are
\[
 \begin{aligned}
 [W^3]&=12-2\pi(1+2v),\\
 [W^2]&=18+6v-6\pi(1+2v),\\
 [W]&=12+12v-6\pi(1+2v),\\
 [1]&=3+6v-v^2-2\pi(1+2v).
 \end{aligned}
\]
In the normalization $v_\pi(\pi)=1$, each has valuation exactly
three: the integer part has valuation at least four and the
displayed $\pi$-term has valuation three.
Every root $W$ consequently has valuation $3/4$.
If the projective image had order at most two, every
$x$-coordinate field over $\Q_2^{\rm un}$ would have degree at
most two, also after adjoining $\pi$.
The valuation $3/4$ requires ramification degree divisible by
four over that field, a contradiction.
Thus the projective image is $V_4$ and $\Phi=Q_8$.
This argument concerns the $x$-coordinate field, not the larger
field generated by all coordinates of three-torsion.

For $k=4$ the model
\begin{equation}\label{eq-legendre-contact-four-model}
 G_v:\quad Y^2+XY=X^3+4vX^2+vX
\end{equation}
is $E_{16v}^{(-1)}$ under $x=4X$, $y=8Y+4X$.
Its discriminant $v^2(1-16v)^2$ is a unit.
It has good reduction, so each height-four Legendre curve is a
quadratic twist of good reduction and has scalar inertia of
order at most two.

\emph{The independent route through Kraus's classification.}
The inertia groups at heights one, two, and three can also be obtained
from Kraus's original classification. Normalize to \(z=2^kv\), with
\(v\in\Z_2^\times\) and \(k=1,2,3\). The displayed Legendre model is
minimal because its discriminant valuation is less than twelve.
Substituting in its invariants gives
\[
 \begin{array}{c|c|c|c|c}
 k&v_2(c_4)&v_2(c_6)&v_2(\Delta_{\mathrm{ell}})&
       \text{additional datum}\\ \hline
 1&4&\ge7&6&c_4/16\equiv-1\pmod4\\
 2&4&6&8&\Delta_{\mathrm{ell}}/2^8\equiv1\pmod4\\
 3&4&6&10&\text{none}.
 \end{array}
\]
We set \(v_2(0)=+\infty\), including the height-one cases with \(c_6=0\).
The reduced discriminant in the second row is the square
\(v^2(1-z)^2\), hence one modulo four.
The corresponding rows of the \(\Q_2\) corollary to Kraus's
Theorem~3 give defects \(8,24,24\)
\cite[pp.~357--359]{c3-local-Kraus1990}; his setup identifies their
groups as \(Q_8,\operatorname{SL}_2(\F_3),
\operatorname{SL}_2(\F_3)\)
\cite[pp.~354--355]{c3-local-Kraus1990}.

These full finite images survive the normalizing quadratic twists.
If a twisting character factors through \(Q_8\), it kills the
central commutator \(-I\), so \(g\mapsto\chi(g)g\) is injective:
its only possible nonidentity kernel element would be \(-I\),
which is not killed. If the character does not factor through
the image, the twisted image contains \(-I\) from the original
kernel; multiplying by that sign recovers every original image
element, and the image is unchanged.
For \(\operatorname{SL}_2(\F_3)\) the same argument applies;
its abelianization has odd order, so a factored quadratic
character is trivial. Thus the classification proves the
asserted groups at every label.
The Legendre substitutions and twist argument are the application
given here; Kraus's classification itself remains an imported
human theorem.

\emph{The actual height and label.}
The ordinary dyadic point of $s$ has potentially good reduction.
Its two valuation parities are fixed by
\eqref{eq-legendre-local-squareclasses}.
If the realized height is odd, those parities fix the contact
label and leave only heights one or three.
The distinct inertia orders eight and twenty-four distinguish
them. If the height is even, the only possibilities are two
and four, distinguished by inertia orders twenty-four and at
most two.
Thus the actual height always equals $h$.

At height four the exact label follows from the actual scalar
characters, together with the ordered squareclasses.
The maps \eqref{eq-legendre-normalizing-maps} and
\eqref{eq-legendre-contact-four-model} give
\begin{equation}\label{eq-legendre-contact-four-characters}
\begin{array}{c|c|c}
 t&([t]_2,[1-t]_2)&T_\ell(E_t)|_{I_2},\quad\ell\ne2\\ \hline
 16v&(v,1)&\chi_{-1}I\\
 1-16v&(1,v)&I\\
 v/16&(v,-v)&\chi_{-v}I.
\end{array}
\end{equation}
Here $1-16v$ is a square and, in the last row,
$1-v/16$ has squareclass $-v$.
The last row is the $(-v/16)$-twist of $G_{1/v}$,
so the indicated character is exact.
The character $\chi_{-1}$ is ramified:
$(1+i)^2=2i$ shows that $1+i$ has valuation $1/2$ in
$\Q_2(i)$.

Two distinct rows cannot have both the same ordered
squareclasses and the same inertia.
For rows zero and one, equality of squareclasses forces both
unit classes to be one, while the characters differ by
$\chi_{-1}$.
For rows zero and infinity it forces the infinity unit class
to be $-1$, so its character is trivial rather than
$\chi_{-1}$.
For rows one and infinity it forces the infinity unit class
to be one, giving the nontrivial character $\chi_{-1}$
against trivial inertia.
This proves the exact pair at height four and completes (i).

\emph{The independent height-four argument from the ordinary two-adic line.}
There is also a proof of the label assertion using \(T_2\).
Work over a common finite extension on which the two curves
have good ordinary reduction and the quadratic twists are removed.
Let \(K_n\) be the kernel of reduction on \(E[2^n]\).
The ordinary formal group has \([2](X)\) modulo the maximal ideal
of order two, and its \(n\)-fold iterate has order \(2^n\).
Weierstrass preparation, equivalently the Newton polygon, gives
exactly \(2^n\) roots in the maximal ideal. They are simple because
multiplication by \(2^n\) is an étale isogeny in characteristic zero.
Hence \(|K_n|=2^n\).
The subgroup of \(K_n\) killed by two is \(K_1\), of order two,
so the finite abelian group \(K_n\) is cyclic.
The kernel of multiplication by two on \(K_{n+1}\) is \(K_1\);
the orders therefore make \(K_{n+1}\longrightarrow K_n\) surjective.

The ordinary special fiber has \(2^n\) geometric points killed by
\(2^n\): multiplication by two is surjective on geometric points
and has separable degree two.
Reduction from the \(2^{2n}\) generic torsion points has image
of order \(2^n\), so it surjects onto this special-fiber group.
Taking inverse limits in these compatible exact sequences gives
\[
 0\longrightarrow T_2^0E\longrightarrow T_2E
 \longrightarrow T_2\overline E\longrightarrow0,
 \qquad
 T_2^0E\simeq\Z_2,\quad T_2\overline E\simeq\Z_2.
\]
In particular the kernel is saturated and the quotient is
unramified. The Weil determinant makes the kernel's inertia
character cyclotomic. These are the formal-group and reduction
ingredients in Serre's argument
\cite[\S1.10 and Proposition~11, pp.~271--273]{ser-Serre1972},
with the passage to every power of two written out here.
The cyclotomic character has infinite image on inertia.
An equivariant map from that line to the unramified quotient
must therefore vanish. An integral comparison carries the
saturated line onto the corresponding line of the other curve.
The same characterization holds after every further finite
extension, so the line is independent of the extension and
of the removed quadratic twist.

In the model \(G_v\) of
\eqref{eq-legendre-contact-four-model}, the marked point
\(Q=(-1/4,1/8)\) reduces to the identity, while \(P,R\)
reduce to the nonidentity two-torsion point \((0,0)\).
Thus \(T_2^0E/2T_2^0E\) selects \(Q\) at contact zero.
The maps \eqref{eq-legendre-normalizing-maps} select \(P\)
at contact one and \(R\) at infinity.
The ordered comparison fixes this point and hence the label.
This proves the height-four assertion independently of the
scalar-character table.

\emph{Odd multipliers at heights two and three.}
The fixed integral comparisons identify the inertial fields
of the two actual elliptic curves. At these heights their
inertia group is $\operatorname{SL}_2(\F_3)$.
Their minimal discriminant valuations agree modulo three.
One may read this from
\eqref{eq-legendre-dyadic-invariants}; alternatively the
Legendre discriminant valuation satisfies
\[
 v_2(\Delta_{\mathrm{ell}})\equiv4+2h\pmod3
\]
at every label, and a change to a minimal model subtracts a
multiple of twelve.
\cite[Theorem~4, p.~296]{sel-Freitas2016} proves that, for two
such curves with the same inertial field, odd-torsion
isomorphisms have square Weil multiplier when $(2/\ell)=1$,
and also when $(2/\ell)=-1$ provided these discriminant
valuations agree modulo three.
Its uniqueness assertion excludes the other symplectic type
for the actual intertwiner.
Thus $\Delta_\ell$ is a square modulo $\ell$ and, by Hensel
lifting, in $\Z_\ell^\times$ for every odd $\ell$.

\emph{Odd multipliers at height one.}
The labels already agree.
Apply the same contact normalization to both compared curves.
At label one the common quadratic twist is by $-1$.
At infinity the two twisting parameters have the same
squareclass by \eqref{eq-legendre-local-squareclasses}.
Thus a common twist and actual curve isomorphisms reduce the
comparison to two parameters $z=2v$.
These operations preserve the multiplier.

The integral model of $E_{2v}$ is minimal, with
\[
 (v_2c_4,v_2c_6,v_2\Delta_{\mathrm{ell}})
       =(4,\ge7,6),\qquad c_4/16\equiv-1\pmod4.
\]
Its conductor exponent is five.
Indeed its singular point is already $(0,0)$,
$a_6=0$, and $b_8=-z^2$ has valuation two.
In Tate's algorithm, after $2\mid b_2$ and $4\mid a_6$,
the condition $8\nmid b_8$ gives type III and conductor exponent
$v_2(\Delta_{\mathrm{ell}})-1=5$
\cite[\S7, step~4, p.~48]{sel-Tate1975}.
Both compared curves are therefore exactly in case (a) of
Table~3 in \cite[author pp.~16--17]{sel-FreitasKraus2022},
and both have inertia $Q_8$.
Theorem~8 there gives square multiplier when $(2/\ell)=1$.
Theorem~9 gives it when $(2/\ell)=-1$, because both curves
have conductor $2^5$ and belong to that same case (a).
The uniqueness clauses apply to every actual intertwiner.
Hensel lifting proves the required square-unit assertion.
The theorem and table numbering here and below refers to
the explicitly versioned arXiv v5 of that work.

\emph{The coefficient-seven multiplier at height four.}
The actual label has been fixed.
At labels zero and one, the common twists making the two
curves good are respectively $\chi_{-1}$ and the trivial
character.
At infinity they are $\chi_{-u}$ and $\chi_{-v}$;
the first ordered squareclass makes these equal on all of
$G_{\Q_2}$.
After removing that common character, the curves have models
$G_u,G_v$, or $G_{1/u},G_{1/v}$, and their actual reductions
are the same curve
\[
 \overline G:\quad Y^2+XY=X^3+X\quad\text{over }\F_2.
\]
It has four rational points:
$(0,0),(1,0),(1,1)$ and the point at infinity.
Pairing-preserving specialization identifies both odd Tate
modules with those of $\overline G$.
On $T_7\overline G$, Frobenius $M$ has trace $-1$,
determinant two, and discriminant $-7$.
It is not scalar modulo seven: an expression $M=cI+7B$
would make its discriminant divisible by $49$.
Its reduction is therefore a nontrivial Jordan block with
repeated eigenvalue three.
In a suitable basis, its invertible centralizer is
\[
 \left\{\begin{pmatrix}c&d\\0&c\end{pmatrix}:
                  c\in\F_7^\times,\ d\in\F_7\right\}.
\]
Every such determinant is $c^2$.
The given comparison, transported through the two
specializations, commutes with this same Frobenius.
Its determinant is square modulo seven, and hence square
in $\Z_7^\times$.
This proves only the asserted coefficient-seven condition.

All the representative and curve-map changes just used
preserve the pairings. The tested multipliers are therefore
the fixed global $\Delta_\ell$.
No step supplies a coefficient-two condition at the
potentially good dyadic heights.
The newer criteria of Freitas, Kraus and S\'anchez-Rodr\'iguez
\cite[\S1 and Theorem~1.3]{sel-FreitasKrausSanchez2025} also assume an odd
coefficient prime; their good-reduction criterion therefore does not
supply the missing condition on $\Delta_2$.
This proves (ii).

Finally, if $h\ge5$, formula \eqref{eq-legendre-contact-j}
gives Tate valuation $2h-8$, and
Lemma~\ref{lem-legendre-toric-label} fixes the label.
At a zero cusp the second valuation is zero and the full
Tate class is $A^2/256$. Its valuation comparison is
\[
 2v_2(A)-8=(2h-8)u_2.
\]
Cancellation of two in $\widehat\Z$ gives the first row of
\eqref{eq-legendre-dyadic-affine}.
At one exchange $A$ and $B$.
At infinity $v_2(A)=v_2(B)$ and the class $A^{-2}/256$
gives $-2v_2(A)-8=(2h-8)u_2$.
These are the other rows.
If the localization is ordinary,
Propositions~\ref{prop-legendre-ordinary-multiplier}
and~\ref{prop-sel-toric} give $u_2=1$
and the exact integer pair.
Thus the affine formula covers both possibilities without
turning a completed cusp exponent into an ordinary integer.
\end{proof}

\begin{theorem}[Coupled finite contact tests]\leavevmode\clubpenalty=10000\relax\label{thm-legendre-all-contact}\ignorespaces
Let $a\in\mathbb Q\setminus\{0,1\}$, and let $s$ be a noncuspidal Selmer section with integral isomorphisms $L_{s,\ell}\simeq T_\ell E_a$ for every prime $\ell$, respecting the ordered two-torsion at two. Put
\[
 m_q=v_q(a),\quad n_q=v_q(1-a),\quad
 h=\max\{|m_2|,|n_2|\}>0.
\]
Let $P$ be the odd primes where $(m_q,n_q)\ne(0,0)$, and put $T=P$ if $h\le4$, and $T=P\cup\{2\}$ if $h\ge5$. For $q\in T$ the contact label $c_q$ is zero if $m_q>0$, one if $n_q>0$, and infinity otherwise.

At $h=1,3,4$ set $(\alpha_2,\beta_2)=(m_2,n_2)$. At $h=2$ retain three separate branches
\[
 (\alpha_2,\beta_2)=(2,0),\quad(0,2),\quad(-2,-2).
\]
At $h\ge5$ introduce a variable $u_2$ and use the affine pair
\[
 (\alpha_2,\beta_2)=
 \begin{cases}
 (4+(h-4)u_2,0),&c_2=0,\\
 (0,4+(h-4)u_2),&c_2=1,\\
 (-4-(h-4)u_2,-4-(h-4)u_2),&c_2=\infty.
 \end{cases}
\]
Work within one branch and let $O\subseteq T$ be primes already proved ordinary in that branch. To test a remaining physical prime $p\in T\setminus O$, choose a finite precision $M\ge1$. Use the same variables $u_q$ throughout the following equations, with $u_q=1$ for $q\in O$. Require all other $u_q$ to lie in one common unit-square coset
\[
 u_q\in\delta_p\bigl((\mathbb Z/p^M)^\times\bigr)^2,
 \qquad\delta_p\in(\mathbb Z/p^M)^\times.
\]
Require this coset to be square if $O\ne\varnothing$, if $p$ is odd and $h\in\{1,2,3\}$, or if $h=4$ and $p=7$.

Set $\log_p(p)=0$ and form
\[
 \begin{aligned}
 \mathcal A_p&=\alpha_2\log_p2+\sum_{q\in P}m_qu_q\log_pq,\\
 \mathcal B_p&=\beta_2\log_p2+\sum_{q\in P}n_qu_q\log_pq.
 \end{aligned}
\]
Let $q_p$ be the unique small Tate parameter satisfying $j(q_p)=j(E_a)$, and put
\[
 N_p=-v_p(j(E_a))>0,\qquad D_p=\log_p(q_p/p^{N_p}).
\]
Impose simultaneously the two congruences in the row of the realized label, modulo $p^M$:
\[
\begin{array}{c|c|c}
c_p&\text{regular coordinate}&\text{full Tate unit}\\\hline
0&\mathcal B_p=0&2\mathcal A_p-8\log_p2=u_pD_p\\
1&\mathcal A_p=0&2\mathcal B_p-8\log_p2=u_pD_p\\
\infty&\mathcal B_p-\mathcal A_p=0&-2\mathcal A_p-8\log_p2=u_pD_p.
\end{array}
\]
If this finite common-coset system has no solution, then $p$ is ordinary in that branch and may be added to $O$. If every branch reaches at most one remaining contact label after finitely many such exclusions, then $s=s_a$.

The finite tests may also include good primes. Choose finitely many odd primes $r\notin P$ and an integer $L$ divisible by $p^M$ and all $r-1$. Use one tuple $u_q\in(\mathbb Z/L)^\times$, with the same ordinary constraints and the preceding square-coset restrictions at every prime-power factor of $L$. Project this tuple to $p^M$ for the cusp equations. With $\epsilon_A=\operatorname{sgn}(a)$ and $\epsilon_B=\operatorname{sgn}(1-a)$, also require
\[
 \epsilon_A2^{\alpha_2}\prod_{q\in P}q^{m_qu_q}
 +\epsilon_B2^{\beta_2}\prod_{q\in P}q^{n_qu_q}=1
       \quad\hbox{in }\mathbb F_r
\]
for each chosen $r$, evaluating exponents modulo $r-1$ from that same tuple. Insolubility of this enlarged finite system also makes $p$ ordinary. For each such prime one may also impose the Frobenius condition
\[
 \#E_{A_r}(\mathbb F_r)=\#E_a(\mathbb F_r),
\]
where $A_r$ is the first monomial of that same packet. Insolubility after adding these conditions likewise makes $p$ ordinary. Good primes introduce residue and Frobenius equations; they do not themselves force the comparison multiplier to be square.

All coefficients have certified finite computations, including at two. For fixed branch, $p$ and $O$, the exact local common-coset system is insoluble if and only if some finite precision is insoluble. A solution of these necessary equations is not asserted to give a cusp or a section. The test itself gives no general termination bound or recognition procedure for arbitrary finite denominator sets. \end{theorem} \sourcecredit{The inputs are \citet[\S4.3, arXiv-v3 pp.~7--8]{StixBirational2015}.} \subsection{Proof of the coupled finite contact criterion}

\begin{proof}[Proof of Theorem~\ref{thm-legendre-all-contact}]
We retain the theorem's notation $P,T,m_q,n_q,h$ and fix one
of its dyadic branches.

\emph{The global packet and the common multiplier.}
Proposition~\ref{prop-legendre-ordinary-support} confines all
finite cusp places to $T$ and fixes their contact labels.
At each $q\in T$ use the unit $u_q$ of
Lemma~\ref{lem-legendre-common-coset}.
These units belong to one common square coset at every
coefficient, because the fixed $\Delta_\ell$ is the same
at every physical prime.
At an ordinary $q$, $u_q=1$ in the entire
$\widehat\Z^\times$, not only in one coefficient.
In particular an ordinary contact forces a square coset
at every coefficient.

At two, Proposition~\ref{prop-legendre-dyadic-range} gives
exactly the three types of branches in the theorem:
the exact pair at $h=1,3,4$; the three possible pairs at
$h=2$; and the affine pair \eqref{eq-legendre-dyadic-affine}
at $h\ge5$.
It also supplies all the additional square restrictions:
every odd coefficient for $h=1,2,3$, and coefficient seven
for $h=4$.
No other coefficient restriction is inserted.

By \eqref{eq-legendre-odd-contact-packet}, the completed
coordinates in the actual branch are therefore
\begin{equation}\label{eq-legendre-all-contact-packet}
 \begin{aligned}
 A&=\epsilon_A\,2^{\alpha_2}
                    \prod_{q\in P}q^{m_qu_q},\\
 B&=\epsilon_B\,2^{\beta_2}
                    \prod_{q\in P}q^{n_qu_q},
 \end{aligned}
 \qquad
 \epsilon_A=\operatorname{sgn}(a),\quad
 \epsilon_B=\operatorname{sgn}(1-a).
\end{equation}
All products are finite, and
Proposition~\ref{prop-sel-fixed} justifies these equalities
in the full multiplicative power completion.
The valuations have not been regarded as a product-topology
completion of an unrestricted infinite product.

\emph{The two equations at a hypothetical cusp.}
Let $p\in T\setminus O$ and suppose the actual localization
there is cuspidal.
Applying the branch of $\log_p$ with $\log_p(p)=0$ to
\eqref{eq-legendre-all-contact-packet} gives exactly
$\mathcal A_p,\mathcal B_p$ in the theorem.
A completed exponent acts through its coefficient-$p$
component, and both signs have logarithm zero, also at two.
The regular-coordinate row of
Proposition~\ref{prop-legendre-cusp-tate} gives, respectively,
\[
 \mathcal B_p=0,\qquad
 \mathcal A_p=0,\qquad
 \mathcal B_p-\mathcal A_p=0.
\]
The full Tate class in that same row is
$A^2/256$, $B^2/256$, or $A^{-2}/256$.

Let $q_p$ be the small Tate parameter of $E_a/\Q_p$.
Its Kummer valuation is
$N_p=-v_p(j(E_a))>0$.
The full integral extension comparison
\eqref{eq-legendre-contact-ratio} identifies the cusp class
with $u_{p,p}\kappa_p(q_p)$.
At odd $p$, its valuation gives the same $u_p$ already used
in \eqref{eq-legendre-all-contact-packet}.
At $p=2$, precisely this agreement is the calculation
$2\alpha_2-8=2(h-4)u_2$ or its other-label analogue.
Consequently the logarithmic equations are
\[
 \begin{array}{c|c}
 0&2\mathcal A_p-8\log_p2=u_{p,p}D_p\\
 1&2\mathcal B_p-8\log_p2=u_{p,p}D_p\\
 \infty&-2\mathcal A_p-8\log_p2=u_{p,p}D_p,
 \end{array}
\]
where $D_p=\log_p(q_p/p^{N_p})=\log_p(q_p)$.
Both equations use the same tuple and the same multiplier
coset. In particular the factor $256$ contributes its full
constant $8\log_p2$.

One can alternatively make the Tate comparison after a common
finite splitting extension. The resulting rational Kummer
identity descends to $\Q_p$: restriction followed by
corestriction is multiplication by the nonzero extension
degree and is therefore injective on rational cohomology.
Thus neither the logarithmic equations nor their constants
depend on a choice of splitting extension.

Reducing the actual units and equations modulo $p^M$ produces
a solution of the displayed finite common-coset system.
Its insolubility therefore excludes a cusp at $p$.
The Selmer condition makes that localization ordinary, and
the ordinary equality proposition fixes its full $u_p$ to
one. This justifies each enlargement of $O$ and the square
coset imposed at all subsequent stages.

\emph{Good-prime residue and Frobenius conditions.}
For the optional conditions, reduce the same actual tuple
of profinite units modulo $L$.
The constraints $u_q=1$ at known ordinary contacts and the
common-coset restrictions at each prime-power factor hold
for that tuple.
At an odd $r\notin P$, the localization is ordinary and both
of its coordinates are units.
Reduction of Kummer unit classes to $\F_r^\times$ evaluates
a completed exponent through its residue modulo $r-1$.
Since $r-1\mid L$, the two reductions are exactly
\[
 A_r=\epsilon_A2^{\alpha_2}
                 \prod_{q\in P}q^{m_qu_q},\qquad
 B_r=\epsilon_B2^{\beta_2}
                 \prod_{q\in P}q^{n_qu_q},
\]
evaluated from that single tuple, and $A_r+B_r=1$.
Both are nonzero, so $A_r\in\F_r\setminus\{0,1\}$.
Negative exponents use the inverses of the displayed
nonzero residues.
This proves the necessity of every optional residue
equation, with no new square-multiplier assertion.

The actual local parameter $x_r$ reduces to $A_r$.
The fibers $E_{x_r}$ and $E_a$ both have good reduction.
At any coefficient $\ell\ne r$, their integral comparison
and smooth proper specialization identify their Frobenius
actions, as in the integral case of
\cite[\S4.3, arXiv-v3 pp.~7--8]{StixBirational2015}.
Their traces, and therefore their finite-field point
counts, agree.
Indeed finite-field Frobenius $F_r$ satisfies
\[
 \#E(\F_r)=\deg(1-F_r)
   =\det(1-F_r\mid T_\ell E)
   =r+1-\operatorname{tr}(F_r).
\]
The first equality holds because $1-F_r$ is separable with
kernel $E(\F_r)$, and the determinant-degree identity follows
from the Weil pairing.
These are the actual Legendre fibers in the original
coordinate, so no unmarked $j$-invariant or quadratic twist
has been substituted. The additional Frobenius condition
is therefore necessary for the same packet.
Any finite insolubility with these extra conditions still
excludes the proposed cusp.

\emph{Certified computation of the coefficients.}
The rational number $J=1/j(E_a)$ has valuation $N_p>0$.
The integral inverse series $q(J)\in J\Z[[J]]$ computes
$q_p$ to arbitrary certified precision.
Its truncation after degree $K$ has error of valuation at
least $(K+1)N_p$; after division by $p^{N_p}$ the error has
valuation at least $KN_p$.
All required coefficients of this inverse are determined
by finite integer power-series arithmetic.
For odd $p$ and a unit $v$, compute
\[
 \log_p(v)=\frac{1}{p-1}\log(v^{p-1}),
 \qquad v^{p-1}\in1+p\Z_p.
\]
The degree-$k$ logarithm term has valuation at least
$k-v_p(k)$, giving an explicit tail bound.
At two, for every odd unit,
\[
 \log_2(v)=\tfrac12\log(v^2),\qquad v^2-1\in8\Z_2.
\]
The degree-$k$ term before division by two has valuation
at least $3k-v_2(k)$.
Keeping one extra digit before that division and truncating
with this bound certifies any requested precision.
The same procedures compute the logarithms of the rational
primes in the packet; their uniformizer factors have
logarithm zero.
At physical two, $N_2=2(h-4)\ge2$, so the integral inverse
$j$-series applies directly. No assertion that the series
$F(T)$ in \eqref{eq-legendre-formal-nome} is integral at two
is needed.
The residue equations use finite modular exponentiation;
the optional point counts are finite enumerations.
Thus every stated finite test has certified coefficients
and a finite search space.

\emph{Compactness for a fixed local system.}
Fix a branch, $p$ and the set $O$.
Parameterize the exact common-coset condition by
\[
 u_q=\delta z_q^2,\qquad
       \delta,z_q\in\Z_p^\times,
\]
and, when required, restrict $\delta$ to
$(\Z_p^\times)^2$.
This is a compact parameter space, also at two.
The ordinary constraints and the two cusp equations are
continuous; the conditions modulo $p^M$ define nested
closed subsets.
Every finite unit lifts to a $p$-adic unit and every finite
square is the reduction of the square of such a lift.
Hence a finite solution is exactly a point of the
corresponding nonempty congruence subset of this compact
space. If all finite precisions are soluble, their nested
intersection is nonempty and solves the exact equations.
The converse follows by reduction.
This proves the fixed-system equivalence claimed in the
theorem, without a bound for the required precision.

If every dyadic branch terminates with at most one remaining
contact label, then so does the actual branch.
Proposition~\ref{prop-legendre-ordinary-support} gives
cofinitely many ordinary integral localizations and in
particular at least one ordinary localization.
Proposition~\ref{prop-sel-two-omitted} therefore makes $s$ a
rational point section.
Its ordered integral realization identifies the rational
parameter with $a$ by
Theorem~\ref{thm-sel-realization}.
This also covers $T=\varnothing$.
All the finite equations are necessary conditions; a
solution has not been asserted to construct a local cusp
or a global section. The proof supplies no universal
termination assertion.
\end{proof}

At physical prime two, if $O$ is empty, the two logarithmic
equations are homogeneous in the contact units because
$\log_2(2)=0$. Writing $u_q=\delta_2z_q^2$ cancels the
common unit $\delta_2$ and leaves square-unit variables.
If $O$ is nonempty, its ordinary ratio already makes the
common coset square. This is an optional simplification
of the finite search and imposes no additional hypothesis.

\section{Recognition for two allowed denominator primes and at five fourteenths}
\subsection{A rational Tate line and a dyadic completed coordinate}
The coefficient prime of the same residue characteristic retains a transcendence obstruction
that a comparison of ramified valuations cannot detect.
\begin{lemma}[A rational Kummer line]\leavevmode\clubpenalty=10000\relax\label{lem-legendre-rational-tate-line}\ignorespaces
Let $E/\Q$ be potentially multiplicative at $p$, and let $q_0\in\Q_p^\times$
be its small Tate parameter. For every $r\in\Q^\times$,
$\kappa_p(q_0)\notin\Q_p\kappa_p(r)$ in
$H^1(G_{\Q_p},\Q_p(1))$. The same exclusion holds after restriction
to a finite extension of $\Q_p$. \end{lemma} \sourcecredit{The inputs are \citet[pp.~73--74]{sel-Gramain1999}.} \begin{proof} Let $E/\Q$ be potentially multiplicative at a prime
$p$.  Put $j_0=j(E)$ and let $q_0\in\Q_p^\times$ be its Tate
parameter, characterized by
\begin{equation}
              0<|q_0|_p<1,\qquad J(q_0)=j_0,
       \qquad J(q)=q^{-1}+744+196884q+\cdots.
\label{eq-legendre-rational-tate-line-3}
\end{equation}
This parameter lies in $\Q_p$ before taking a splitting extension:
the series $1/J(q)\in q\Z[[q]]$ has linear coefficient one, so
its inverse belongs to $z\Z[[z]]$ and converges at
$z=1/j_0\in p\Z_p$.  After a quadratic extension the curve is
the split Tate curve with this parameter.

For every rational number $r\ne0$, one has
\begin{equation}
                 \kappa_p(q_0)\notin
                 \Q_p\,\kappa_p(r)
               \quad\hbox{in }H^1(\Q_p,\Q_p(1)).
\label{eq-legendre-rational-tate-line-4}
\end{equation}
Here and below the Kummer map includes the map from integral to
rational coefficients.  To prove \eqref{eq-legendre-rational-tate-line-4}, suppose that
$\kappa_p(q_0)=a\kappa_p(r)$ for $a\in\Q_p$ and put
$N=v_p(q_0)>0$, $m=v_p(r)\in\Z$.
The valuation map on Kummer cohomology gives $N=am$.
If $m=0$, this is already impossible.  Otherwise $a=N/m$ and
\begin{equation}
                       \kappa_p(q_0^m/r^N)=0.
\label{eq-legendre-rational-tate-line-5}
\end{equation}
The kernel of the rational Kummer map on $\Q_p^\times$ is its
finite group of roots of unity.  Indeed, decompose that group as
$p^\Z$ times its roots of unity times the principal units; after
tensoring with $\Q_p$, valuation detects the first factor and
the $p$-adic logarithm detects the last factor.  For $p=2$ use
$\Q_2^\times=2^\Z\times\{\pm1\}\times(1+4\Z_2)$.
Thus \eqref{eq-legendre-rational-tate-line-5} makes $q_0^m/r^N$ a root of unity, and makes
$q_0$ algebraic over $\Q$.

The proved $p$-adic Mahler--Manin theorem of
Barr\'e-Sirieix, Diaz, Gramain and Philibert states that a
nonzero algebraic $q\in\mathbf C_p$ with $|q|_p<1$ has
transcendental $J(q)$
\cite[pp.~73--74]{sel-Gramain1999}.
It contradicts $J(q_0)=j_0\in\Q$, proving \eqref{eq-legendre-rational-tate-line-4}.
The same assertion holds after restriction to any finite
$F/\Q_p$: on rational cohomology the composite of restriction
and corestriction is multiplication by $[F:\Q_p]$, so
restriction is injective.  Both classes in \eqref{eq-legendre-rational-tate-line-4} are
restrictions of the indicated $\Q_p$-classes.

\end{proof}

\subsection{Normalized prime-power parameters}\label{sec-legendre-normalized}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-legendre-normalized}\ignorespaces
Let $p$ be an odd prime, $n\ge1$ an integer, and $\epsilon\in\{1,-1\}$. Let $a$ be any of the six cross-ratio transforms of $\epsilon16p^n$. A noncuspidal Selmer section with integral isomorphisms $L_{s,\ell}\simeq T_\ell E_a$ for every prime $\ell$, respecting the ordered two-torsion at two, is $s_a$. No full congruence conjugacy or multiplier condition is required.

Thus all these parameters are recognized in the finitely ramified class of Theorem~\ref{thm-sel-realization} whenever they occur as its ordered realization.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm-legendre-normalized}]
First let $a=\epsilon16p^n$, with $p$ odd and $n\ge1$. Proposition~\ref{prop-legendre-dyadic-range} fixes the dyadic valuation pair to $(4,0)$. At odd bad primes, Proposition~\ref{prop-legendre-ordinary-support} confines label zero to $p$ and label one to divisors of $1-a$; there are no infinity cusps. At ordinary bad places Proposition~\ref{prop-sel-toric} fixes the parameter exactly. At every other odd prime both coordinate valuations are zero. The sign is fixed by Proposition~\ref{prop-legendre-four-torsion}. Hence
\[
 A=\epsilon16p^\beta,\qquad \beta\in\widehat\Z.
\]
If the localization at $p$ were cuspidal, it would have label zero. Its formal Tate class from Proposition~\ref{prop-legendre-cusp-tate} would be
\[
 A^2/256=p^{2\beta}.
\]
At coefficient $p$ this lies on $\Q_p\kappa_p(p)$. The integral comparison, after a common finite splitting extension, identifies the actual Tate class of $E_a$ with a nonzero scalar multiple of this class. Lemma~\ref{lem-legendre-rational-tate-line} forbids it. Thus $p$ is ordinary. Every remaining cusp has label one, so Proposition~\ref{prop-sel-two-omitted} makes $s$ a rational point section. Its local parameter at $p$ is $a$ by Proposition~\ref{prop-sel-toric}, identifying the rational point.

For completeness, ordered integral realization is preserved by the two generating automorphisms $t\mapsto1-t$ and $t\mapsto1/t$ of $U$. The actual curve maps are
\[
 (x,y)\longmapsto(1-x,iy),\qquad
 (x,y)\longmapsto\bigl(x/t,y/(t\sqrt t)\bigr).
\]
Their descent characters are $\chi_{-1}$ and $\chi_t$. The first is constant. The second is the same on the section and its realized parameter because Proposition~\ref{prop-legendre-four-torsion} gives $[A]=[a]$ modulo squares. Transport the integral comparison through these curve maps and cancel the common quadratic character. The two ordered frames undergo the same permutation, so the transformed comparison is again ordered. The preceding case applies after the inverse permutation, and returning by the automorphism gives the section of the specified transformed parameter.
\end{proof}

The contact-four lemma also supplies the exact dyadic support for other realized parameters at this contact. It does not make every remaining local Tate class lie on a rational Kummer line. With several rational prime directions, their coefficients can be arbitrary $p$-adic numbers, and the valuation comparison in Lemma~\ref{lem-legendre-rational-tate-line} no longer forces those coefficients to be rational.

\subsection*{Every set of at most two primes}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-legendre-two-primes}\ignorespaces
Let $S$ be a set of at most two rational primes, and let $s$ be a noncuspidal Selmer section of $U/\Q$. Suppose that $a,1-a\in\Z[S^{-1}]^\times$ and that, for every prime $\ell$, there is an integral isomorphism $L_{s,\ell}\simeq T_\ell E_a$, respecting the ordered two-torsion at two. Then $s=s_a$ up to geometric conjugacy.

Consequently every such realized parameter is recognized in the finitely ramified class of Theorem~\ref{thm-sel-realization}, for every set $S$ of size at most two.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm-legendre-two-primes}]
If $2\notin S$, the two $2$-adic units $a,1-a$ would both reduce to one, contradicting their sum. Hence $S$ contains two. Write $a=b/c$ in lowest terms and put $d=c-b$. The three nonzero integers $b,c,d$ are pairwise coprime and supported on $S$. A permutation of their absolute values yields positive coprime integers $B+D=C$, corresponding to a cross-ratio transform of $a$.

At least one of $B,D,C$ is one: otherwise each would have a prime divisor in $S$, and two of the three would share one. If two are one, the triple is $(1,1,2)$ and Corollary~\ref{cor-sel-twenty-one} applies. Otherwise the two nontrivial entries are powers of distinct primes, hence $2^k$ and $p^m$ for the odd prime $p\in S$, with $k,m\ge1$. A further cross-ratio permutation gives a parameter $a'=\epsilon2^k$ with $|1-a'|=p^m$. The curve maps at the end of the proof of Theorem~\ref{thm-legendre-normalized} transport the ordered integral realization to this parameter.

We prove recognition for this transformed section. At every odd prime other than $p$, the realized curve has good reduction. The proof of Theorem~\ref{thm-sel-realization} therefore shows that both local coordinates are units at each such prime. At $p$, any cusp has label one by Proposition~\ref{prop-legendre-ordinary-support}, while an ordinary point has parameter $a'$ by Proposition~\ref{prop-sel-toric}. Thus the first global Kummer coordinate has no odd prime support and is $A=\eta2^\beta$, with $\eta\in\{1,-1\}$ and $\beta\in\widehat\Z$.

At a cusp of label zero or infinity, Proposition~\ref{prop-legendre-cusp-tate} puts the coefficient-$q$ Tate class, at its physical prime $q$, on the rational line $\Q_q\kappa_q(2)$:
\[
 (2\beta_q-8)\kappa_q(2)
 \quad\hbox{or}\quad
 (-2\beta_q-8)\kappa_q(2).
\]
The realized Tate class cannot lie on that line by Lemma~\ref{lem-legendre-rational-tate-line}, including after a finite splitting extension. Both labels are excluded. Proposition~\ref{prop-sel-two-omitted} then makes the section a rational point section. The prime $p$ is potentially multiplicative for $E_{a'}$, so Proposition~\ref{prop-sel-toric} identifies the rational parameter with $a'$. Applying the inverse cross-ratio permutation gives exactly $s_a$.
\end{proof}

\begin{proof}[A proof using a rational regular coordinate]
Use the primitive-triple normalization and the marked curve maps in the
preceding proof. They preserve all the hypotheses, so it suffices to treat
\[
 a=\epsilon2^h,\qquad 1-a=\eta p^n,
 \qquad h,n\ge1,\quad p\text{ odd},\quad \epsilon,\eta\in\{1,-1\},
\]
and the remaining normalized parameter $a=2$.
This proof uses the regular coordinate at a cusp and the elementary
$2$-adic logarithm instead of the rational Tate-line exclusion.

Suppose first that the odd prime $p$ occurs. By
Proposition~\ref{prop-legendre-ordinary-support}, every other odd place
is ordinary integral, the possible cusp at $p$ has label one, and
\[
 v_p(B)=nu_p,\qquad u_p\in\widehat\Z^\times.
\]
Physical two is ordinary when $h\le4$, by
Proposition~\ref{prop-legendre-dyadic-range}.
If $h\ge5$ and its localization were cuspidal, its label would be zero.
Proposition~\ref{prop-legendre-cusp-tate} would then give $B_2=1$ in the
full local completion. In particular $v_2(B)=0$, so finite prime support
would give
\[
 B=\epsilon_Bp^{nu_p},\qquad\epsilon_B\in\{1,-1\}.
\]
Projecting this identity to the coefficient-two local completion gives
\[
 0=\log_2 B_2=nu_{p,2}\log_2p.
\]
Here $u_{p,2}\in\Z_2^\times$ by
Lemma~\ref{lem-legendre-common-coset}, including at this coefficient
distinct from the physical prime $p$.
The other factor is nonzero: choose $\delta\in\{1,-1\}$ so that
$\delta p\in1+4\Z_2$, and put $z=\delta p-1$.
Then $z\ne0$, and in
\[
 \log(1+z)=\sum_{k\ge1}(-1)^{k+1}z^k/k
\]
the first term has strictly smaller valuation than every other term,
because $kv_2(z)-v_2(k)>v_2(z)$ for $k\ge2$.
Thus $\log_2p\ne0$, contradicting the displayed equality in the
integral domain $\Z_2$. Physical two is therefore ordinary in every case.

All odd valuations of $A$ vanish. Its valuation at two is the ordinary
integer $v_2(t_2)$ of its now ordinary center. The completed multiplicative
group description of Lemma~\ref{lem-c3-hc-completions} consequently gives
\[
 A=\epsilon_A2^\alpha\in\Q^\times,
 \qquad\epsilon_A\in\{1,-1\},\quad\alpha\in\Z.
\]
This rational number is not one: at any odd $q\ne p$ the center is an
ordinary point of $U(\Q_q)$, and local Kummer injectivity would otherwise
make its coordinate one. A remaining cusp at $p$ would have label one
and hence regular coordinate $A_p=1$. The same injectivity, now applied
to the rational number $A$, would force $A=1$, a contradiction.
Every finite localization is therefore ordinary, and all but possibly
two and $p$ are integral. Proposition~\ref{prop-sel-two-omitted}, with
the marks zero and one, gives $s=s_b$ for $b\in U(\Q)$.
The ordinary-parameter clause of
Proposition~\ref{prop-legendre-ordinary-support} at $p$ gives $b=a$.

For $a=2$ the odd support is empty and the dyadic height is one.
The same support and dyadic propositions make every finite localization
ordinary, every odd one integral, and give the exact dyadic pair $(1,0)$.
Hence $A=2\epsilon_A$ and $B=\epsilon_B$ with signs $\epsilon_A,\epsilon_B$.
Proposition~\ref{prop-sel-two-omitted} again gives a rational point $b$;
its completed coordinate pair gives $b=2\epsilon_A$ and
$1-b=\epsilon_B$. The unique solution to
$2\epsilon_A+\epsilon_B=1$ is $(1,-1)$, so $b=2$.
Undoing the original marked parameter transformation proves the result
for the original parameter and proves the stated finitely ramified
consequence as well.
\end{proof}

\subsection{The unit part of the Tate class at five fourteenths}\label{sec-legendre-five-fourteen}
The full unit component of the Tate extension provides two independent local contradictions.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-legendre-five-fourteen}\ignorespaces
Every noncuspidal Selmer section with integral isomorphisms $L_{s,\ell}\simeq T_\ell E_{5/14}$ for every prime $\ell$, respecting the ordered two-torsion at two, is the point section $s_{5/14}$. The same conclusion holds for all six cross-ratio transforms.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm-legendre-five-fourteen}]
Proposition~\ref{prop-legendre-dyadic-range} gives the exact dyadic pair $(-1,-1)$. At the odd bad primes $3,5,7$ the contact labels are respectively one, zero and infinity. Every other odd prime is ordinary integral. Hence the completed coordinates have the form
\[
 A=2^{-1}5^u7^{-w},\qquad
 B=2^{-1}3^{2v}7^{-w},\qquad
 u,v,w\in\widehat\Z^\times.
\]
The signs are positive by Proposition~\ref{prop-legendre-four-torsion}. The unit assertions follow from the integral Tate valuation ratios. The following two contradictions use only that these ratios are units.

Suppose first that the localization at five is cuspidal, necessarily at zero. The realized small nome, by Proposition~\ref{prop-legendre-cusp-tate}, is
\[
 q_5=5^2\,2^{-10}7^{-2}F(5/14),\qquad
 F(T)=1+T+O(T^2)\in1+T\Z[1/2][[T]].
\]
For the branch $\log_5(5)=0$ put
\[
 D_5=\log_5(q_5/5^2)
    =-10\log_5(2)-2\log_5(7)+\log_5F(5/14).
\]
The first two terms have valuation at least two: $v_5(\log_52)=1$, while $v_5(\log_57)=2$ because $7^4-1=2400$. The last term is $5/14$ modulo $25$, so $v_5(D_5)=1$.

The full formal cusp nome is $A^2/256$. Comparing its extension class with the realized Tate class, after a common splitting extension, gives a proportionality factor whose valuation equation is $2u_5=2\rho_5$. Thus $\rho_5=u_5$, and the unit logarithm equation is
\[
 u_5D_5=-10\log_5(2)-2w_5\log_5(7).
\]
Restriction to the splitting extension is injective on rational Kummer cohomology, so the displayed equation holds over $\Q_5$. Its right side has valuation at least two, while its left side has valuation one because $u_5$ is a unit. This is impossible. Five is therefore ordinary. Proposition~\ref{prop-sel-toric} fixes its point as $5/14$ and hence fixes $u=1$ in the full $\widehat\Z$.

Suppose next that the localization at three is cuspidal, necessarily at one. Its regular coordinate $A$ is one, giving
\[
 w_3\log_3(7)=\log_3(5)-\log_3(2).
\]
Use the small parameter $1-5/14=9/14$. Its realized nome and unit logarithm are
\[
 q_3=3^4\,2^{-10}7^{-2}F(9/14),\qquad
 D_3=\log_3(q_3/3^4)
       =-2\log_3(224)+\log_3F(9/14).
\]
Since $-224=1-225$, the first term is $450\equiv18\pmod{27}$. The second is $9/14\equiv18\pmod{27}$. Terms of degree at least two in either logarithmic series have valuation at least four, so these congruences are exact. Therefore
\[
                 D_3\equiv9\pmod{27},\qquad v_3(D_3)=2.
\]
The cusp-one nome $B^2/256$ has extension valuation $4v_3$, whereas the realized nome has valuation four. Its proportionality factor is consequently the unit $v_3$ (the three-component of $v$). The unit equation becomes
\[
\begin{aligned}
 v_3D_3
 &=-10\log_3(2)-2w_3\log_3(7)\\
 &=-8\log_3(2)-2\log_3(5)=-2\log_3(80).
\end{aligned}
\]
The right side has valuation four because $-80=1-81$. The left side has valuation two. This contradiction makes three ordinary as well.

Only the infinity cusp at seven remains possible. Proposition~\ref{prop-sel-two-omitted} gives a rational point section, and its ordinary localization at five identifies the point as $5/14$. The already proved cross-ratio transport gives the six transforms.
\end{proof}

\section{The rank of the pointed cubic}
\label{sec-legendre-cubic-rank}

At dyadic contact one or three, the coefficient-three part of
the multiplier is a square unit. The odd contact exponents are
therefore unchanged modulo three, and the dyadic valuation pair
is exact. Since signs are cubes, the two completed Kummer
coordinates are $a,1-a$ modulo cubes. This produces the
degree-nine neighborhood
\begin{equation}\label{eq-legendre-pointed-cubic-cover}
 C_a^\circ:\quad aX^3+(1-a)Y^3=Z^3,\quad XYZ\ne0,
 \qquad t=aX^3/Z^3.
\end{equation}
We prove the lifting assertion below. At contact two, the three
possible dyadic valuation pairs must be retained separately;
they need not define the same twist in
\eqref{eq-legendre-pointed-cubic-cover}.

Stoll's criterion applies when a curve maps nonconstantly to an
abelian variety with finite Mordell--Weil group and no divisible
Tate--Shafarevich subgroup
\cite[Corollary~6.2, p.~374, Proposition~8.5, p.~384,
and Theorem~8.6, p.~385]{sel-Stoll2007}.
The next calculation identifies the obstruction to using this
criterion with an elliptic target of the displayed cubic.

\begin{proposition}[The marked class of the diagonal cubic]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-cubic-rank}\ignorespaces
Let $a\in\Q\setminus\{0,1\}$, put $b=1-a$, and let
$C_a:aX^3+bY^3=Z^3$. Let $H$ be its hyperplane divisor class,
$P=(1:1:1)$, and $J_a=\operatorname{Jac}(C_a)$. There is an
isomorphism over $\Q$
\[
 J_a\simeq E_d:\ y^2=x^3-432d^2,\qquad d=ab,
\]
under which the marked class $R_a=[3P-H]$ is
\begin{equation}\label{eq-legendre-marked-mordell-point}
             T_a=\bigl(4(1-d),\;4(a-b)(d+2)\bigr).
\end{equation}
This class is torsion if and only if
$a\in\{-1,\tfrac12,2\}$, and its order is then two.
At every other parameter $J_a(\Q)$ has positive rank, as does
every elliptic curve admitting a nonconstant $\Q$-morphism
from $C_a$.
\end{proposition} \sourcecredit{The inputs are \citet[p.~1 and \S10, translated pp.~19--21]{sel-Dirichlet}.} \begin{proof} The partial derivatives of the defining cubic have no common
projective zero, since $a,b\ne0$, so $C_a$ is smooth.
Put $k=d^2/4$. The formulas
\begin{equation}\label{eq-legendre-cubic-degree-three-map}
 u=-\frac{dXY}{Z^2},\qquad
 v=\frac{d(aX^3-bY^3)}{2Z^3}
\end{equation}
define a map to $E_+:v^2=u^3+k$. Indeed,
$(aX^3-bY^3)^2=Z^6-4dX^3Y^3$ on $C_a$.
The rational map extends to the smooth projective curves. At
each of the three points $Z=0$, the functions $u,v$ have pole
orders two and three, respectively. There are no other poles,
so the pullback of infinity consists of these three points,
each with multiplicity one, and the map has degree three.

The formulas
\begin{equation}\label{eq-legendre-mordell-three-isogeny}
 u'=\frac{u^3+4k}{u^2},\qquad
 v'=v\frac{u^3-8k}{u^3}
\end{equation}
give a degree-three isogeny to $v'^2=u'^3-27k$. Its equation
follows from the identity
\[
 (u^3+k)(u^3-8k)^2-(u^3+4k)^3=-27ku^6.
\]
The poles of $u'$ have order two at infinity and at
$(0,\pm d/2)$, and no others. Thus the extended map has degree
three, takes infinity to infinity, and has precisely those three
points as its kernel. Scaling $x=4u'$, $y=8v'$ gives a
degree-nine map
\[
                    \Phi:C_a\longrightarrow E_d.
\]

The nine points with $XYZ=0$ are flexes. For example, at
$Q=(0:Y_0:Z_0)$ the tangent is
$bY_0^2Y-Z_0^2Z=0$. Substitution in the cubic leaves $aX^3=0$,
so the tangent intersection multiplicity at $Q$ is three.
The same argument applies on the other coordinate lines.
There are nine distinct points, three on each coordinate line.
Choose one geometric flex as origin. The class $H$ is then
three times that origin, and
\begin{equation}\label{eq-legendre-flex-map}
              C_a\longrightarrow J_a,\qquad Q\longmapsto[3Q-H]
\end{equation}
is multiplication by three after the origin identification.
It has degree nine. Its zero fiber consists exactly of the
nine displayed flexes.

All these points map to infinity under $\Phi$. Those with
$Z=0$ already map to infinity under
\eqref{eq-legendre-cubic-degree-three-map}; those with $X=0$
or $Y=0$ map to $(0,-d/2)$ or $(0,d/2)$, the remaining kernel
points of \eqref{eq-legendre-mordell-three-isogeny}.
With the chosen geometric flex as origin, both $\Phi$ and
\eqref{eq-legendre-flex-map} are degree-nine isogenies with
the same kernel. They therefore differ by a unique
isomorphism $\eta:J_a\to E_d$:
\[
                    \Phi(Q)=\eta([3Q-H]).
\]
Both maps on the right and left are defined over $\Q$ and
the map to $J_a$ is surjective. Uniqueness consequently makes
every Galois conjugate of $\eta$ equal to $\eta$, so this
isomorphism descends to $\Q$.
At $P$, one has $u=-d$, $v=d(a-b)/2$, whence
$u'=1-d$ and $v'=(a-b)(d+2)/2$. This proves
\eqref{eq-legendre-marked-mordell-point}. In particular $T_a$
is an affine point, not the identity.

We next bound torsion on a rational Mordell curve
$y^2=x^3+c$, $c\ne0$. At every good prime $q\equiv2\pmod3$,
cubing permutes $\F_q$, and therefore
\[
 \#E(\F_q)=1+\sum_{y\in\F_q}1=q+1:
\]
for each $y$ there is exactly one solution of $x^3=y^2-c$.
Reduction is injective on torsion of order prime to $q$.
Indeed, its kernel is the formal group; the successive
parameter ideals have additive $q$-group quotients with zero
intersection. Multiplication by an integer prime to $q$ has
unit linear coefficient on this formal group, so it has
trivial kernel there.

Let $n$ be the order of a rational torsion point. If a prime
$r\ge5$ divided $n$, Dirichlet's theorem would give a good
prime $q\nmid n$ with
\[
                   q\equiv5\pmod{36},\qquad q\equiv1\pmod r.
\]
The residue class exists by the Chinese remainder theorem and
is prime to $36r$; see
\cite[p.~1 and \S10, translated pp.~19--21]{sel-Dirichlet}.
Reduction would give $n\mid q+1$, whereas $r\nmid q+1$.
Thus $n$ has only the prime factors two and three. Choosing
any further good prime $q\nmid n$, $q\equiv5\pmod{36}$,
gives $v_2(q+1)=v_3(q+1)=1$. It follows that $n\mid6$.

For $E_d$ rational two-torsion requires
$x^3=432d^2$, and hence
\[
                       v_2(d)\equiv1\pmod3.
\]
For a nonzero point of order three on $y^2=x^3+c$, the
duplication formula gives $3x(x^3+4c)=0$.
On $E_d$ the case $x=0$ would give $y^2=-432d^2<0$,
which is impossible over $\Q$. Rational three-torsion
therefore requires $x^3=1728d^2$, and hence
$v_2(d)\equiv0\pmod3$. These two conditions are
incompatible. A point of order six would produce both a
point of order two and a point of order three, so no such
point exists.

The point $T_a$ cannot have order three. Its abscissa is
positive, because
\[
               1-d=(a-\tfrac12)^2+\tfrac34>0.
\]
The three-torsion equation would therefore give
\[
              (1-d)^3=27d^2,
              \qquad d^3+24d^2+3d-1=0.
\]
The only possible rational roots of this monic polynomial
are $1$ and $-1$, where its values are $27$ and $19$.
Thus $T_a$ is torsion precisely when it has order two,
which is equivalent to
\[
 (a-b)(d+2)=0
       \quad\Longleftrightarrow\quad
       a\in\{-1,\tfrac12,2\}.
\]
At these parameters its affine ordinate is zero, so its order
is indeed two. At every other parameter it is a nontorsion
rational point of $J_a$.

Finally identify $C_a$ with $J_a$ by using $P$ as rational
origin. A nonconstant morphism to an elliptic curve, translated
to send this origin to the target origin, is an isogeny.
Rational Mordell--Weil rank is invariant under isogeny, since
the isogeny and its dual have composites equal to a nonzero
multiplication map. This proves the assertion about every
elliptic target.
\end{proof}

This calculation does not assert that $J_a$ has rank zero
at the three exceptional parameters; it determines exactly
when the specified class is torsion. The obstruction concerns
this cubic and its elliptic targets. It imposes no restriction
on other section neighborhoods or on elliptic factors of
their higher-genus Jacobians.

\begin{theorem}[Rank one and the flex obstruction]
\leavevmode\clubpenalty=10000\relax\label{thm-legendre-rankone}\ignorespaces
Let $s$ be a noncuspidal Selmer section with ordered integral
realization $E_a$. Suppose
\[
 \max\{|v_2(a)|,|v_2(1-a)|\}\in\{1,3\}.
\]
Set $C_a:aX^3+(1-a)Y^3=Z^3$ and
$J_a=\operatorname{Jac}(C_a)$. Assume
\[
 \operatorname{rank}J_a(\Q)=1,
 \qquad T_3\Sha(J_a/\Q)=0.
\]
Here the Tate module of $\Sha$ is the inverse limit of
$\Sha[3^n]$ under multiplication by three. If none of $a$, $1-a$,
and $-a/(1-a)$ is a rational cube, then the localization at three
is ordinary. If, in addition, the other potentially multiplicative primes have
at most one contact label, then $s=s_a$.
\end{theorem}
\subsection{A rank-one localization lemma}

Write $M^{\wedge3}=\varprojlim_n M/3^nM$ for the
pro-three completion of an abelian group.

\begin{lemma}
\leavevmode\clubpenalty=10000\relax\label{lem-legendre-rankone-localization}\ignorespaces
If $J/\Q$ is an elliptic curve with
$\operatorname{rank}J(\Q)=1$, then localization induces
an injection
\[
                  J(\Q)^{\wedge3}\longrightarrow
                         J(\Q_3)^{\wedge3}.
\]
No good-reduction hypothesis at three is required. \end{lemma} \sourcecredit{The inputs are \citet[\S4.1 and Remarks~4.1, 4.3,
author pp.~3--5]{sel-McCallumPoonen}; \citet[\S2, pp.~352--353]{sel-Stoll2007}.} \begin{proof} A sufficiently small open subgroup of $J(\Q_3)$ is
its one-dimensional formal group. The integral of an
invariant differential has linear coefficient one,
and on a smaller subgroup its logarithm is an
analytic isomorphism onto an open subgroup of
$\Q_3$. This construction also uses the formal
group of the N\'eron model at a bad-reduction
place; see \cite[\S4.1 and Remarks~4.1, 4.3,
author pp.~3--5]{sel-McCallumPoonen}.
The subgroup has finite index. Multiplying any
point into it and dividing its logarithm by that
integer extends the logarithm additively to
$J(\Q_3)$, independently of the integer chosen.
Its kernel is exactly the torsion subgroup: a
point with zero logarithm has a nonzero multiple
equal to zero inside the small subgroup.

The compact abelian group $J(\Q_3)$ has an open
subgroup isomorphic to $\Z_3$. Its pro-three
Sylow subgroup is consequently a finitely generated
$\Z_3$-module of rank one, and all its other
Sylow subgroups are finite. The structure theorem
therefore identifies it, noncanonically, with
$\Z_3$ times a finite group. It follows that
the kernel of its pro-three completion is its
prime-to-three torsion subgroup, whereas its
three-primary torsion injects into that completion.
The logarithm induces a $\Z_3$-linear map on the
completion.

Choose a rational point $G$ generating the free
quotient of $J(\Q)$. Every element of its
completion has a unique expression
$zG+\tau$, with $z\in\Z_3$ and
$\tau\in J(\Q)[3^\infty]$.
The point $G$ stays nontorsion over $\Q_3$,
so its logarithm is nonzero. If $zG+\tau$
has zero local image, its logarithm gives
$z\log_3G=0$, hence $z=0$. Injectivity on
three-primary torsion then gives $\tau=0$.
\end{proof}

\subsection{The rank-one flex obstruction}

\begin{proof}[Proof of Theorem~\ref{thm-legendre-rankone}]
Put $b=1-a$ and let $A,B$ be the completed global
Kummer classes. Proposition~\ref{prop-legendre-dyadic-range}
gives the exact dyadic valuation pair and
$\Delta_3\in(\Z_3^\times)^2$. At every odd
potentially multiplicative prime $q$, the contact
packet of Proposition~\ref{prop-legendre-ordinary-support}
is
\[
             v_q(A)=v_q(a)u_q,
             \qquad v_q(B)=v_q(b)u_q,
\]
where $u_q\in\widehat\Z^\times$ and
$u_{q,3}\in\Delta_3(\Z_3^\times)^2$
by Lemma~\ref{lem-legendre-common-coset}.
Thus $u_{q,3}\equiv1\pmod3$. At every other
odd prime all four valuations vanish. The dyadic
pair is already exact. Since rational cubeclasses
are determined by their finite-prime valuations
modulo three, and $-1$ is a cube, we obtain
\begin{equation}\label{eq-legendre-pointed-cubic-characters}
          [A]_3=[a]_3,\qquad [B]_3=[b]_3
          \quad\hbox{in }\Q^\times/(\Q^\times)^3.
\end{equation}
The argument includes the physical prime three;
its localization has not been assumed ordinary.

The cover \eqref{eq-legendre-pointed-cubic-cover}
is the $\mu_3^2$-torsor defined by $t/a$ and
$(1-t)/b$. Its geometric degree is nine, because
the valuations of $t$ and $1-t$ at zero and one
make their geometric Kummer classes independent.
Equation~\eqref{eq-legendre-pointed-cubic-characters}
makes its pullback along $s$ trivial. Choose a
fixed point of this pullback torsor; the
corresponding geometric conjugate of its open
fundamental subgroup contains $s(G_\Q)$.
This gives a lifted section $r$ of $C_a^\circ$.
The smooth completion is $C_a$, a genus-one
curve with rational point $P=(1:1:1)$.

The localizations of the lift have genuine
ordinary or full cuspidal centers. At an ordinary
center this is the fixed-point description of a
lift in the finite fiber. At a full cusp it is
the intersection of the open subgroup with the
full cusp decomposition group. Its projection
to the local Galois group is surjective, so
the point of the normalization above that
cusp is locally rational. After passage to
$C_a$ its inertia vanishes. Consequently the
proper section has local point centers
$Q_v\in C_a(\Q_v)$, with real places read
by connected components.

Identify $C_a$ with $J_a$ by
$j(Q)=[Q-P]$. The pro-three part of the
proper section determines a class in
$H^1(\Q,T_3J_a)$ whose finite-level
localizations are the Kummer classes of
$j(Q_v)$. These give a compatible element
$\xi$ of the inverse three-Selmer group.
At the real place multiplication by $3^n$
is surjective on $J_a(\mathbf R)$, so its
three-primary local condition is automatic.
The finite Kummer sequences give
\[
 0\longrightarrow J_a(\Q)/3^nJ_a(\Q)
 \longrightarrow\operatorname{Sel}^{(3^n)}(J_a/\Q)
 \longrightarrow\Sha(J_a/\Q)[3^n]\longrightarrow0.
\]
The transition on the right is multiplication
by three. The left transition maps are
surjective, so inverse limits give the exact
sequence
\begin{equation}\label{eq-legendre-inverse-three-selmer}
 0\longrightarrow J_a(\Q)^{\wedge3}
 \longrightarrow\varprojlim_n
       \operatorname{Sel}^{(3^n)}(J_a/\Q)
 \longrightarrow T_3\Sha(J_a/\Q)
 \longrightarrow0;
\end{equation}
see \cite[\S2, pp.~352--353]{sel-Stoll2007}.
Equivalently, continuous cohomology may be
passed through this inverse system: its
$H^0$ groups are finite and hence satisfy
the Mittag--Leffler condition. The assumed
vanishing of $T_3\Sha$ places
$\xi$ in $J_a(\Q)^{\wedge3}$.

Let $D=C_a\setminus C_a^\circ$ and retain
$R_a=[3P-H]$. By the flex calculation in
Proposition~\ref{prop-legendre-cubic-rank},
\begin{equation}\label{eq-legendre-rankone-flex-equation}
                     3j(Q)+R_a=0
                     \qquad(Q\in D(\overline\Q)).
\end{equation}
Moreover a rational point on its three
coordinate lines exists precisely as follows:
\[
 \begin{array}{c|c}
 X=0&b\in(\Q^\times)^3\\
 Y=0&a\in(\Q^\times)^3\\
 Z=0&-a/b\in(\Q^\times)^3.
 \end{array}
\]
For example, on $Z=0$ one has
$(Y/X)^3=-a/b$. The three noncube
hypotheses say exactly that $D(\Q)$
is empty.

If $s_3$ were cuspidal, the lifted proper
center would be $Q_3\in D(\Q_3)$.
Equation~\eqref{eq-legendre-rankone-flex-equation}
would imply
\[
                3\xi+R_a=0
                    \quad\hbox{in }J_a(\Q_3)^{\wedge3}.
\]
By rank one and
Lemma~\ref{lem-legendre-rankone-localization},
the same equality holds in
$J_a(\Q)^{\wedge3}$.
For a finitely generated abelian group $M$,
\[
              M/3M\simeq M^{\wedge3}/3M^{\wedge3}.
\]
This follows from its free and finite-torsion
decomposition; multiplication by three is
invertible on the prime-to-three torsion.
Reducing the preceding equality modulo
three therefore gives $R_a\in3J_a(\Q)$.
Choose $S\in J_a(\Q)$ with $3S=-R_a$
and put $Q=j^{-1}(S)\in C_a(\Q)$.
Then $[3Q-H]=3S+R_a=0$.
The zero fiber of \eqref{eq-legendre-flex-map}
is exactly $D$, so $Q\in D(\Q)$, a
contradiction. Thus $s_3$ is ordinary.

All possible finite cusps lie at the
potentially multiplicative primes of $E_a$,
and their contact labels agree with those
of $a$, by
Proposition~\ref{prop-legendre-ordinary-support}.
The prime two is ordinary, and the prime
three has just been excluded. Under the
last hypothesis of the theorem, all
remaining possible cusps therefore have
at most one label. Cofinite integrality
and an ordinary localization hold, so
Proposition~\ref{prop-sel-two-omitted} gives
$s=s_x$ for some $x\in U(\Q)$.
Its ordered integral realization is
isomorphic to that of $a$ at every
coefficient. Theorem~\ref{thm-sel-realization}
then gives $x=a$.
\end{proof}

The argument uses precisely rank one and
$T_3\Sha(J_a/\Q)=0$. It requires neither
good reduction of $J_a$ at three nor
finiteness of its entire Tate--Shafarevich
group. Rank one alone would not place
$\xi$ in the Mordell--Weil completion;
the equality $3\xi=-R_a$ is established
globally before rational divisibility is
deduced. The ordinary conclusion at three
can be combined with any of the other
ordinary-prime tests. The rank and
Tate--Shafarevich conditions remain
additional arithmetic assumptions on the
cubic, not consequences of its Legendre
realization.

\begin{corollary}
\leavevmode\clubpenalty=10000\relax\label{cor-legendre-rank-25-81}\ignorespaces
Let $a=25/81$ and
$J_a=\operatorname{Jac}(aX^3+(1-a)Y^3=Z^3)$.
Assume
\[
           \operatorname{rank}J_a(\Q)=1,
           \qquad T_3\Sha(J_a/\Q)=0.
\]
Every noncuspidal Selmer section with
ordered integral realization $E_a$ is
$s_a$.
\end{corollary}
\begin{proof}
Here $b=56/81$, and the nonzero
valuation pairs are
\[
 \begin{array}{c|rr|c|r}
 p&v_p(a)&v_p(b)&\text{contact label}&v_p(j(a))\\\hline
 2&0&3&1&2\\
 3&-4&-4&\infty&-8\\
 5&2&0&0&-4\\
 7&0&1&1&-2.
 \end{array}
\]
These follow from
\[
      a=5^2 3^{-4},\qquad b=2^3 7\,3^{-4},
      \qquad j(a)=\frac{549871953124}{200930625}.
\]
All other coordinate valuations vanish.
Thus the dyadic contact is three and
the potentially multiplicative primes
are exactly $3,5,7$.
The numbers $a,b,-a/b$ are noncubes,
as witnessed respectively by their
valuations $2$ at five, $1$ at seven,
and $2$ at five. Theorem~\ref{thm-legendre-rankone}
therefore makes $s_3$ ordinary.

It remains to exclude a cusp at five;
the other possible label then occurs
only at seven. At two the valuation
of $B$ is three. At three it is $-4$,
because that localization is ordinary.
At five it is zero, whether the
localization is ordinary or a cusp
of its required label zero.
At seven it is $n=1$ in the ordinary
case and $n\in\widehat\Z^\times$
in the cuspidal case. Thus in both
cases $n\in\widehat\Z^\times$.
All other valuations of $B$ vanish.
At five the valuation of $A$ is $2m$
with $m\in\widehat\Z^\times$; its
only other nonzero valuation is $-4$
at three. Proposition~\ref{prop-sel-fixed}
and Proposition~\ref{prop-legendre-four-torsion}
therefore give the full pair
\begin{equation}\label{eq-legendre-25-81-completed-unit}
       A=5^{2m}3^{-4},\qquad
       B=\frac8{81}\,7^n,\qquad
       m,n\in\widehat\Z^\times.
\end{equation}
Neither factor has a negative sign:
the first already has squareclass
$[25/81]_2=1$, and $n$ is
odd in its two-adic component, so
the second factor already has
the required squareclass $[56/81]_2$.

If $s_5$ were cuspidal, its label
would be zero and $1-t$ would
specialize to one. Equation
\eqref{eq-legendre-25-81-completed-unit}
would give $7^n=81/8$ in the
local multiplicative completion.
Raise to the fourth power and
apply the five-adic logarithm on
$1+5\Z_5$:
\[
             n_5\log_5(7^4)
                    =\log_5((81/8)^4),
             \qquad n_5\in\Z_5^\times.
\]
For $z\in5\Z_5$, the first term
of $\log(1+z)$ has smaller
valuation than every later term,
so $v_5(\log(1+z))=v_5(z)$.
The exact identities
\[
 7^4-1=2400=5^2\cdot96,
 \qquad
 (81/8)^4-1
       =\frac{43042625}{4096}
       =5^3\frac{344341}{4096}
\]
show that the two logarithms
have valuations two and three.
The equation would force
$v_5(n_5)=1$, contrary to its
being a unit. Thus five is
ordinary. Only the label one
at seven can remain cuspidal.
Proposition~\ref{prop-sel-two-omitted}
and Theorem~\ref{thm-sel-realization}
give $s=s_a$.
\end{proof}

\chapter{Ordinary completed Kummer data and finite tests}
\label{ch:ordinary-kummer-tests}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited. A Selmer section of \(U\) that is ordinary at every prime has Kummer coordinates
\((A,B)\) in \(\widehat{\mathbb Q^\times}\) that are, at each \(p\), the classes of \(t_p\) and \(1-t_p\). The
chapter studies such \emph{ordinary completed pairs} by themselves: do pairs exist that are not the pair of a
rational number, and can a finite quotient of the fundamental group tell that they are not the pair of a section?

\rhitem{What it proves.}
They exist, with infinitely many primes in the support of both coordinates
(Proposition~\tref{prop-sel-infinite}), and in great number: for any finite set of punctures on the line, any
finite set of local conditions and any exponent \(H\), there is a Cantor set of ordinary tuples that agree with
one rational point modulo \(H\)-th powers (Theorem~\tref{thm-ordinary-punctures}). No single finite test
excludes them: for every finite quotient of \(\Delta\) there are a pair \(A=3\prod_jq_j^{n_j}\),
\(B=-2\prod_jr_j^{n_j}\) and a section of that quotient joined with the abelianization, with these coordinates,
which at every prime is conjugate to the section of a local point (Theorem~\tref{thm-ordinary-finite-quotient});
the pair depends on the quotient. In the other direction, one explicit quotient, of order \(512\), excludes a
Cantor set of ordinary pairs: no section of it has the prescribed class modulo eighth powers and the local
behaviour of nine prescribed points (Theorem~\tref{thm-sel-512}). The mechanism is a class of order two in the
Brauer group of a curve of genus three whose local invariants do not add up to zero. Between the two, the
chapter identifies the exact obstruction to giving an ordinary tuple one more coordinate, at a new puncture
\(c\): a finite abelian extension of \(\mathbb Q\) (the \emph{common field},
Definition~\tref{def-puncture-common-field}) and an element of its Galois group, a product of local reciprocity
symbols, which is trivial exactly when the new coordinate exists with the prescribed local points
(Theorem~\tref{thm-puncture-finite-character-test}); the common field is computed by a recursion on powers of
two (Theorem~\tref{thm-puncture-dyadic-recursion}).

\rhitem{What it rests on.}
Class field theory in Milne's notes \cite{sel-MilneCFT}; the descent theorems of Harari and Stix
\cite{HarariStix2010} and of Stoll \cite{sel-Stoll2007}; Schinzel's theorem on radical extensions in the form of
Palenstijn \cite{sel-Palenstijn2014}; the Weil bound \cite{sel-Deligne1974}; the Brauer group as in
Colliot-Th\'el\`ene and Skorobogatov \cite{sel-CTSkoro2019}.

\rhitem{The order of the tests.}
Theorem~\tref{thm-ordinary-finite-quotient} chooses its pair after the test.
For the exclusion of a fixed infinitely supported pair using all
finite tests see p.~\pageref{par:iiib-gln-tests}.
\end{readerhead}

\section{An affine Kummer sieve}
The density estimate can be made before constructing or comparing any elliptic representation.
\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-sel-affine}\ignorespaces
Let $k$ be a number field, $C\in\widehat{k^\times}$, and suppose some $v_0(C)=m$ is a nonzero ordinary integer. Let $N$ be a squarefree positive integer prime to $m$ and to the residue characteristic of $v_0$, with $k\cap\Q(\mu_N)=\Q$. The upper natural density of finite places where $C$ is represented by a principal unit is at most $\varphi(N)/N$. \end{lemma} \sourcecredit{The inputs are \citet[Definition 8.30 and Theorem 8.31]{sel-ant}.} \begin{proof} Choose $c\in k^\times$ representing $C$ modulo $N$th powers. On the roots of $X^N-c$ the Galois group acts by $z\mapsto az+b$ on $\Z/N$ after choosing a root and a primitive $N$th root of unity. The slopes fill $(\Z/N)^\times$. The field $k(\mu_N)$ is unramified at $v_0$. In a strict henselian local field at that place all units admit an $N$th root, and an $N$th root of a uniformizer gives tame inertia of order $N$. Since $v_0(c)\equiv m\pmod N$ is invertible modulo $N$, inertia supplies all translations. The finite Galois group is therefore the full affine group. At a place away from $N$ where $C$ is a principal unit, that unit has an $N$th root by Hensel's lemma. Outside the finite ramification set Frobenius consequently fixes a root. For $N=\ell$ prime, the $\ell(\ell-2)$ affine maps of slope different from one each have a fixed point. Among translations only the identity does. The fraction fixing a point equals $(\ell-1)/\ell$. Chinese remaindering makes the fraction at squarefree $N$ the product of these fractions. Apply natural-density Chebotarev \cite[Definition 8.30 and Theorem 8.31]{sel-ant} to the union of conjugacy classes of maps fixing a root.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm-sel-abelian}]
Start with $D=\{0,1,\infty\}$ and write $A,B$ for the classes evaluating to $x_v,1-x_v$. Use regular coordinates $C_0=B$, $C_1=A$, $C_\infty=-A/B$. They correspond to the fractional linear functions $1-t,t,t/(t-1)$, respectively. Each has value one at the indicated cusp, and boundary reduction there makes its value a principal unit. The valuations of all three classes are ordinary integers. If any of them has every valuation zero, it is in $[\mu(k)]$ by the divisor observation above. The corresponding fractional linear function then has one fixed global value at every $x_v$, which forces the same rational point at every place. That point meets the boundary at finitely many primes.

In every other case choose a witness $v_0$ for each $C_b$ with $v_0(C_b)\ne0$. In the lemma take products of increasingly many primes, omitting the finitely many divisors of $m$, of the discriminant of $k$ and of the residue characteristic. The disjointness condition holds for $\Q$; for an imaginary quadratic $k$ its only nontrivial subfield is itself, ramified at a prime of its discriminant, whereas $\Q(\mu_N)$ is unramified there. The Euler products $\prod_{\ell\mid N}(1-1/\ell)$ tend to zero by divergence of the prime harmonic series. Each of three upper densities is zero.

For a general marking, fix $c,d\in S$, $c\ne d$, and use the normalized coordinate $(t-c)/(d-c)$. Its two classes and those of its complement are provided by $A_c,A_d$ and constants. Away from finitely many primes of collision or denominator, the tripod estimate for this coordinate bounds the union of reductions to $c,d,\infty$. Vary $c,d$ over the finite set, so that every marked point is included. A finite union of sets of upper density zero has density zero.
\end{proof}

\section{What survives a finite power test}
An infinite set of exceptional primes really occurs in the preceding theorem. We first describe how retaining the local centers across exponents changes a power test.

\begin{proposition}[One prescribed local family]\leavevmode\clubpenalty=10000\relax\label{prop-sel-fixed}\ignorespaces
Let $b_p\in\Q_p^\times$ for every finite prime and choose a sign $\varepsilon$. Put $e_p=v_p(b_p)$. There is a completed rational class of this sign inducing $[b_p]$ at every $p$ precisely when both of the following hold:
\begin{enumerate}
\item for every $n\ge1$, $n\mid e_p$ outside a finite set of primes;
\item for each $q$, $b_q=\varepsilon q^{e_q}\prod_{p\ne q}p^{e_p}$ in $\Q_q^\times$.
\end{enumerate}
The product converges under the first condition and the class is unique. Equivalently, for each $n$ a single rational number must match the prescribed power classes at every place, including the sign at infinity modulo $n$th powers.
\end{proposition}
\begin{proof}
Unique factorization expresses $\Q^\times$ as $\{\pm1\}\times\bigoplus_p\Z$. Reduction modulo $n$ uses only finite-support vectors. Passing to the inverse limit gives exactly the valuation vectors in $\prod_p\widehat\Z$ whose reductions at every fixed exponent have finite support, together with the sign. Under (1) the displayed vector gives such a class. In $\Z_q^\times/(1+q^a\Z_q)$ the exponent is finite. Thus all but finitely many of the factors with $p\ne q$ equal one in each of these quotients, proving convergence and the claimed local formula. This proves the first characterization. For the equivalent form note that a rational number that is an $n$th power at every finite $p$ has all valuations divisible by $n$; its sign is the only remaining obstruction and $-1$ is not a square in $\Q_2$. Thus diagonal localization at each level is injective. Uniqueness makes the separately matching rational classes at levels $n\mid m$ compatible. Their inverse limit has exactly the required localizations.
\end{proof}

\begin{proposition}[Infinite exceptional sets]\leavevmode\clubpenalty=10000\relax\label{prop-sel-infinite}\ignorespaces
There are everywhere ordinary completed pairs on $U/\Q$ for which both coordinates have infinitely many nonzero valuations. For any prescribed positive integer $N$, such a pair can be chosen to agree with $([3],[-2])$ modulo $N$th powers.
\end{proposition}
\begin{proof}
Here are the prime choices needed for the construction. Let $24\mid h$ and let $c=3w^8$ or $-2w^8$ with $w$ a positive integer prime to six. In $L=\Q(\mu_h,c^{1/h})$ the largest abelian subextension of $\Q$ is $K=\Q(\mu_h)$. To see this, $c$ is a square in $K$ since $\sqrt3,\sqrt{-2}\in\Q(\mu_{24})$. For odd primes $e\mid h$, $X^e-c$ is Eisenstein at three or two. Its real root generates a nonnormal real extension, hence cannot belong to an abelian extension; multiplying by $\mu_e$ excludes all the roots in $K$. A fourth root in $K$ would similarly put $3^{1/4}$ or $2^{1/4}$ in $K$, after removing $w^2$ and, in the negative case, an eighth root of unity. Thus the class of $c$ in $K^\times/K^{\times h}$ has order $h/2$: an order dividing $h/(2e)$ would give $c=z^{2e}\eta$ with $\eta\in\mu_{h/(2e)}$, itself a $2e$th power in $K$. The Kummer translation subgroup $T$ is cyclic of order $h/2$. Complex conjugation acts by inversion so that $2T\subset[\G(L/\Q),\G(L/\Q)]\subset T$. The fixed field of $2T$ is $K(c^{1/4})$, containing $\Q(i,3^{1/4})$ or $\Q(i,2^{1/4})$. Neither is abelian, by conjugating the rotation of the fourth roots by complex conjugation. Hence the commutator is $T$. Consequently, if $h\mid M$ and $u\equiv1\bmod h$ is a unit modulo $M$, infinitely many primes both split in $L$ and lie in $u\bmod M$. Indeed $L\cap\Q(\mu_M)=K$; the compatible pair $(1,u)$ in the compositum occurs by Chebotarev.

Set $n_j=24N(j+4)!$ and $B(n)=(n+1)^4$. Starting at $a_0=3,b_0=-2$, we produce pairwise coprime coefficients $a_j=3u^8$, $b_j=-2v^8$ with $u,v>0$ prime to six. Keep these two invariants, for $n=n_j$, $m=n_{j+1}$:
\begin{align*}
 &a_jX^n+b_jY^n=1 \quad\text{has a solution in units at every finite place},\\
 &v_p(a_j+b_j-1)\ge 2v_p(m)+j+3\qquad(p\le B(n)).
\end{align*}
The initial pair satisfies both. Abbreviate $a_j,b_j$ to $a,b$, let $S$ consist of primes up to $B(m)$ and those dividing $ab$, and put $L_p=2v_p(n_{j+2})+j+4$. Choose old local unit solutions $(\xi_p,\eta_p)$ for $p\in S$. At primes dividing $m$ both coordinates can be chosen $1\bmod p^{v_p(m)}$. Indeed those primes are at most $B(n)$: fixed divisors of $24N$ are at most $n$, and the new factorial factor is $j+5$. Set the variable with nonunit coefficient to one, or either variable to one if both coefficients are units. The error at $(1,1)$ has valuation at least $2v_p(m)+j+3$. The other partial derivative has valuation $v_p(n)$. Strong Hensel lifting gives a solution differing from one in that coordinate to valuation at least $2v_p(m)+j+3-v_p(n)$.

Put $M=\prod_{p\in S}p^{L_p}$. By the prime choice above choose $q\notin S$ congruent to $\xi_p$ modulo each $p^{L_p}$ and split in $\Q(\mu_n,b^{1/n})$. The unit residue class is one modulo $m$. Since $b$ is an $n$th power modulo $q$, choose $z\in\F_q^\times$ such that $bz^n=1$. Choose $r>q$ outside $S$, congruent to $z\bmod q$ and to $\eta_p\bmod p^{L_p}$ on $S$, split in $\Q(\mu_m,(aq^n)^{1/m})$. Here $aq^n$ is again of the required form. The modulus $Mq$ is divisible by $m$ and the specified unit class is one modulo $m$. Put $a_{j+1}=aq^n$, $b_{j+1}=br^n$. Coprimality and the eighth-power condition persist. At $p\in S$, the new sum equals one modulo $p^{L_p}$; one coefficient is a unit and Hensel lifting at $(1,1)$ yields a unit solution at exponent $m$. This also gives the next precision invariant. At $q$ the congruence $br^n=1\bmod q$ gives a simple solution, and at $r$ the coefficient $aq^n$ is an $m$th power modulo $r$, again giving a unit solution by Hensel. At every other prime $p>B(m)$ both coefficients are units. The smooth plane curve
\[
 a_{j+1}X^m+b_{j+1}Y^m=Z^m
\]
has genus $(m-1)(m-2)/2$ and at most $3m$ points on its coordinate lines over $\F_p$. The Weil bound gives at least $p+1-(m-1)(m-2)\sqrt p-3m>0$ points off those lines. For the inequality put $t=\sqrt p>(m+1)^2$ and observe $t-(m-1)(m-2)>5m-1$. Each such point lifts after setting $Z=1$. This finishes the induction.

The successive $n_j$ are eventually divisible by each integer; the two products of the new prime powers give limits $A,B$ in the power completion, with the initial signs. For fixed $p$ the valuations eventually stabilize, and the remaining unit factors converge since their exponents eventually annihilate every finite unit quotient. Write $x_p,y_p$ for the ordinary nonzero limits. Their Kummer classes localize $A,B$, and the precision invariant gives $x_p+y_p=1$. Each new $q$ gives the distinct valuation $n_j$ in $A$ and each $r$ the same in $B$. The sign at infinity is represented by $3$. All new exponents are divisible by $N$, proving the finite power assertion.
\end{proof}

\begin{proof}[Alternative deduction from a finite quotient]
Apply Theorem~\ref{thm-ordinary-finite-quotient} to the arithmetic
normal kernel of
\[
 Q=\Delta^{\mathrm{ab}}/N\Delta^{\mathrm{ab}}
       \simeq(\mathbb Z/N)^2.
\]
Its literal finite component is that of the point $3$, so the
completed pair is $([3],[-2])$ modulo global $N$th powers.
The same theorem supplies actual ordinary local centers at every
finite place and infinitely many private nonzero integer valuations
in each coordinate. These are all the assertions of the proposition.
\end{proof}

\section{Prescribed neighborhoods on split punctured lines}
\label{sec-sel-many}
The finite-support tests have an approximation counterpart at the abelian level for any fixed split marking. Write $V=\mathbb A^1_\Q\setminus S$ and let $[z]$ denote the Kummer class in the pertinent power completion. Give each power quotient its discrete topology and the completion the inverse-limit topology. A private support prime of $U_c$ means a prime of nonzero valuation in that coordinate and zero valuation in all the other coordinates.
\begin{theorem}[Local approximation with a common rational finite-power class]\leavevmode\clubpenalty=10000\relax\label{thm-ordinary-punctures}\ignorespaces
Let $S\subset\Q$ be finite with $|S|\ge2$. Fix a finite set $T$ of rational primes, nonempty open sets $O_p\subset V(\Q_p)$ for $p\in T$, a connected component $I$ of $V(\R)$, and an integer $H\ge1$. There is a rational point $R\in I\cap V(\Q)$ lying in all $O_p$, and a subset of $(\widehat{\Q^\times})^S$ homeomorphic to Cantor space, such that each of its tuples $(U_c)$ satisfies the following.
\begin{enumerate}
\item At each finite $q$ there is an ordinary point $x_q\in V(\Q_q)$ giving $(U_c)_q=[x_q-c]$ for every $c$. At $p\in T$ this point belongs to $O_p$. At the real place the signs are those of $R-c$.
\item For each $c$, all valuations of $U_c$ are ordinary integers, and infinitely many primes are private support primes of $U_c$.
\item $U_c/[R-c]$ is an $H$th power in $\widehat{\Q^\times}$ for every $c$. The point $R$ works for the entire family.
\end{enumerate}
\end{theorem}
The ordinary tuples in the theorem cannot be the tuple of a rational point since a nonzero rational number has only finitely many nonzero valuations. By Theorem~\ref{thm-sel-abelian} the union of their exceptional places, for any one fixed tuple, still has natural density zero.
\begin{lemma}[Simultaneous radical splitting]\leavevmode\clubpenalty=10000\relax\label{lem-ordinary-radicals}\ignorespaces
Let $4\mid m$, let $d_1,\ldots,d_s$ be positive rational
numbers, and suppose there are distinct primes $P_i$ with
$v_{P_i}(d_i)\in\{1,-1\}$ and $v_{P_i}(d_j)=0$ for
$i\ne j$. Put $F=\Q(\mu_{2m})$ and suppose
$\sqrt{d_i}\in F$ for every $i$. Then
\begin{equation}
 L=F(d_1^{1/m},\ldots,d_s^{1/m})
 \quad\text{satisfies}\quad
 L^{\mathrm{ab}}=F.
 \label{eq-ordinary-a-47-1}
\end{equation}
For every multiple $M$ of $2m$ and every unit class
$u\pmod M$ with $u\equiv1\pmod {2m}$, infinitely many
primes split completely in $L$ and are congruent to $u$
modulo $M$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 5.30 and Remark 5.32]{sel-MilneFT}; \citet[Theorem 8.31]{sel-ant}; \citet[Tags~0C1B, 0C1D and~0C1F]{sel-Stacks}; \citet[(1.5.1)]{sel-Deligne1974}; \citet[Theorem (1.6)]{sel-Deligne1974}; \citet[Proposition 14.2]{sel-MilneLEC}; \citet[Theorems~10.7.1 and~10.7.5; Exercise~10.7.9, pp.~230--231]{ThetaGalbraith}; \citet[V, Theorem~3.23, p.~164; Proposition~5.2 and Theorem~5.3, pp.~178--179]{sel-MilneCFT}; \citet[I, Example~3.13, p.~44; V, Example~3.11, p.~159]{sel-MilneCFT}.} \begin{proof} Choose the positive real roots $\alpha_i=d_i^{1/m}$ and
put $h=m/2$. We first determine all relations among the
classes of the $d_i$ in $F^\times/(F^\times)^m$.
If a positive rational $d$ has an $m$th root in the
abelian extension $F/\Q$, its positive real root
$\alpha$ also lies in $F$, since $\mu_m\subset F$.
The field $\Q(\alpha)$ is a subfield of $\R$ and is
Galois over $\Q$. All conjugates of $\alpha$ are
therefore real roots of $T^m-d$, and hence lie in
$\{\alpha,-\alpha\}$. Thus $\alpha^2\in\Q$, and
$d=(\alpha^2)^h$ is an $h$th power in $\Q$.

Apply this to $d=\prod_i d_i^{e_i}$. A relation
$d\in(F^\times)^m$ implies that each
$v_{P_i}(d)=\pm e_i$ is divisible by $h$.
Conversely $d_i^h=(\sqrt{d_i})^m$. The subgroup of
$F^\times/(F^\times)^m$ generated by these classes
is consequently $(\Z/h)^s$. The perfect Kummer
pairing
\begin{equation}
 \operatorname{Gal}(L/F)\times
 \langle[d_1],\ldots,[d_s]\rangle
 \longrightarrow\mu_m,\qquad
 (\sigma,[d])\longmapsto
             \frac{\sigma(d^{1/m})}{d^{1/m}},
 \label{eq-ordinary-a-47-2}
\end{equation}
gives $N:=\operatorname{Gal}(L/F)\simeq(\Z/h)^s$.
This is the explicit pairing of
\cite[Theorem 5.30 and Remark 5.32]{sel-MilneFT};
it follows from the power exact sequence and Hilbert 90.
We use coordinates in which the $i$th basis element
sends $\alpha_i$ to $\zeta_m^2\alpha_i$ and fixes
the other roots.

The extension $L/\Q$ is Galois because it contains all
roots of each rational polynomial $T^m-d_i$. Let
$G=\operatorname{Gal}(L/\Q)$, and let $\iota$ be
complex conjugation. It fixes the positive $\alpha_i$.
Conjugation by $\iota$ acts as $-1$ on $N$, so
$2N\subset[G,G]$. Also $[G,G]\subset N$, since
$F/\Q$ is abelian.

For $\sigma\in G$, write
$\sigma(\alpha_i)=\zeta_m^{k_i}\alpha_i$.
Its action on $\sqrt{d_i}=\alpha_i^h$ is
$(-1)^{k_i}$. Direct composition gives
\begin{equation}
 [\iota,\sigma](\alpha_i)
                 =\zeta_m^{-2k_i}\alpha_i.
 \label{eq-ordinary-a-47-3}
\end{equation}
In the coordinates of $N/2N$, this commutator is
$(-k_i\bmod2)_i$. The squareclasses of the $d_i$
in $\Q^\times/(\Q^\times)^2$ are independent by
the same prime valuations. The quadratic subfield
$\Q(\sqrt{d_1},\ldots,\sqrt{d_s})\subset F$ therefore
has Galois group $(\Z/2)^s$, and restriction from
$G$ realizes every vector of its quadratic
characters. Equation~\eqref{eq-ordinary-a-47-3} shows that
$[G,G]$ surjects onto $N/2N$. Together with
$2N\subset[G,G]$, this gives $[G,G]=N$ and proves
\eqref{eq-ordinary-a-47-1}.

For $2m\mid M$, the intersection
$L\cap\Q(\mu_M)$ equals $F$: it contains $F$
and is an abelian subextension of $L/\Q$.
The restriction map to the two fields identifies
the Galois group of their compositum with their
fiber product over $\operatorname{Gal}(F/\Q)$.
The pair consisting of the identity on $L$ and
$\zeta_M\mapsto\zeta_M^u$ belongs to this fiber
product. Chebotarev
\cite[Theorem 8.31]{sel-ant} supplies the
claimed primes, outside any prescribed finite set.
\end{proof}

\begin{proof}[Alternative proof by averaging radical monomials]
Write $r_i=d_i^{1/m}>0$ and $F=\mathbb Q(\mu_{2m})$.
The field $L=F(r_1,\ldots,r_s)$ is spanned over $F$ by monomials
in the $r_i$. Average over the finite Kummer group
\(\operatorname{Gal}(L\mathbb Q^{\mathrm{ab}}/\mathbb Q^{\mathrm{ab}})\).
Each monomial is an eigenvector. Its average is itself if it belongs
to $\mathbb Q^{\mathrm{ab}}$, and zero otherwise. Thus
$L\cap\mathbb Q^{\mathrm{ab}}$ is spanned over $F$ by its
abelian positive radical monomials.

Let $u=\prod_i r_i^{e_i}$ be such a monomial, with
$0\le e_i<m$. Because $u$ is real and belongs to an abelian
extension, all its conjugates are real: complex conjugation commutes
with every Galois automorphism. Each conjugate divided by $u$ is
an $m$th root of unity, hence is $1$ or $-1$. Therefore
$u^2\in\mathbb Q$. The private valuations
$v_{P_i}(d_i)=\pm1$ and $v_{P_i}(d_j)=0$ for $j\ne i$
give $m\mid2e_i$. Consequently $u$ is a rational multiple of
a product of the $\sqrt{d_i}$, which lie in $F$ by hypothesis.
It follows that $L\cap\mathbb Q^{\mathrm{ab}}=F$.

For $2m\mid M$, this gives $L\cap\mathbb Q(\mu_M)=F$.
A residue class $a\equiv1\pmod{2m}$ acts trivially on $F$.
The identity on $L$ and its specified action on
$\mathbb Q(\mu_M)$ therefore combine to an automorphism of
the compositum. Chebotarev supplies infinitely many primes with
these restrictions, proving the prime-selection assertion as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ordinary-punctures}]

Write $S=\{c_1,\ldots,c_k\}$. Choose distinct odd primes $P_i$ outside $T$, avoiding every denominator of a marking and every nonzero difference of markings. At $P_i$ require $v_{P_i}(R-c_i)=1$, an open nonempty condition forcing all the other differences to be units. Weak approximation, or CRT followed by archimedean approximation with denominators prime to the specified primes, gives a single rational $R$ satisfying these conditions, the local open conditions, and $R\in I$. At each $p\in T$ choose an integer $b_p$ such that $R+p^{b_p}\Z_p\subset O_p$. Scale the coordinate by a positive common denominator $D$ of $R,c_1,\ldots,c_k$ coprime to all $P_i$; these numbers were integral there. The scaled $R,c_i$ are integers. In the integer construction below we use these scaled symbols, and at $p\in T$ we demand congruence to the scaled $R$ modulo $p^{B_p}$, with $B_p\ge1$ and $B_p\ge b_p+v_p(D)$. Define $a_{i,0}=R-c_i$, signed nonzero integers satisfying
\begin{equation}\label{eq-ordinary-a-48-2}
        v_{P_i}(a_{i,0})=1,\qquad v_{P_i}(a_{t,0})=0\quad(t\ne i).
\end{equation}
Let
\begin{equation}
 D_0=\prod_i |a_{i,0}|
             \prod_{i<t}|c_i-c_t|,\qquad
 N_0=8H\,\operatorname{rad}(D_0)\prod_{p\in T}p^{B_p},\qquad
 n_j=N_0(j+1)!.
 \label{eq-ordinary-a-48-3}
\end{equation}
The field $\Q(\mu_{N_0})$ contains every
$\sqrt{|(c_i-c_t)/a_{t,0}|}$. Here is an explicit
verification. For an odd prime $P$, the quadratic
Gauss sum belongs to $\Q(\mu_P)$ and its square
is $(-1/P)P$: its squared absolute value is $P$,
by the usual orthogonality sum $|\sum_{x\bmod P}(x/P)e^{2\pi i x/P}|^2=P$, and complex conjugation
multiplies it by $(-1/P)$. Since $i\in\Q(\mu_{N_0})$,
this puts $\sqrt P$ in that field for each odd
$P\mid D_0$. Also
$\sqrt2=\zeta_8+\zeta_8^{-1}$ lies there.
Factoring the numerator and denominator into prime
powers proves the assertion.

\emph{A uniform large-prime bound for the Kummer curves.}
For an exponent $m$ prime to $p$, distinct residues
$c_i\pmod p$, and units $a_i\pmod p$, consider the
affine curve
\begin{equation}
          T-c_i=a_iX_i^m\quad(1\le i\le k),
          \qquad \prod_i X_i\ne0.
 \label{eq-ordinary-a-48-4}
\end{equation}
It is a smooth geometrically connected cover of
$\mathbb A^1_{\mathbf F_p}\setminus\{c_i\}$ of
degree $m^k$. Indeed, over an algebraic closure,
the classes of $T-c_i$ in
$\overline{\mathbf F}_p(T)^\times/
       (\overline{\mathbf F}_p(T)^\times)^m$
are independent, as their valuations at $c_i$
are the standard basis vectors. The Kummer
pairing \eqref{eq-ordinary-a-47-2} gives degree $m^k$, and the
coordinate derivatives in $X_i$ are units on
the displayed affine curve.

Its smooth projective completion has ramification
index $m$ above each $c_i$ and above infinity,
and no other ramification. At $c_i$, precisely
the corresponding Kummer function has valuation
one; all other functions are units with $m$th
roots in the strict local ring. At infinity,
with parameter $z=1/T$, each function is a
constant times $z^{-1}(1-c_i z)$, so a single
$m$th root of $z$ accounts for the ramification.
The tame Riemann--Hurwitz formula
\cite[Tags~0C1B, 0C1D and~0C1F]{sel-Stacks} consequently gives
\begin{equation}
 2g-2=(k-1)m^k-(k+1)m^{k-1}.
 \label{eq-ordinary-a-48-5}
\end{equation}
The removed fibers contain exactly
$(k+1)m^{k-1}$ geometric points.
The Hasse--Weil bound therefore makes the number
of interior $\mathbf F_p$-points at least
\begin{equation}
 p+1-2g\sqrt p-(k+1)m^{k-1}.
 \label{eq-ordinary-a-48-6}
\end{equation}
For the precise cohomological statement used here,
the trace formula is \cite[(1.5.1)]{sel-Deligne1974},
the absolute values of the eigenvalues in degree
one are \cite[Theorem (1.6)]{sel-Deligne1974},
and that degree has dimension $2g$ by
\cite[Proposition 14.2]{sel-MilneLEC}.

Set
\begin{equation}
             B_k(m)=\bigl((k+1)m^k+3\bigr)^2.
 \label{eq-ordinary-a-48-7}
\end{equation}
For $T_0=(k+1)m^k+3$, \eqref{eq-ordinary-a-48-5} gives
$T_0-2g=2m^k+(k+1)m^{k-1}+1$.
Thus the quadratic
$T^2-2gT+1-(k+1)m^{k-1}$ is positive at $T_0$
and increasing for $T\ge T_0$.
Consequently \eqref{eq-ordinary-a-48-6} is positive whenever
$p>B_k(m)$. An interior residue point lifts
to a point with all $X_i\in\Z_p^\times$:
keep a lift of $T$ fixed and apply simple-root
Hensel lifting to each of the $k$ equations.

\emph{The simultaneous induction.}
We construct nonzero signed integer coefficients $a_{i,j}$
with private valuations $v_{P_i}(a_{i,j})=1$ and
$v_{P_i}(a_{t,j})=0$ for $t\ne i$. Each coefficient
is its initial value times eighth powers of new
primes. At every finite prime $p$ we require a
point
\begin{equation}
 T_p-c_i=a_{i,j}X_{i,p}^{n_j},
       \qquad X_{i,p}\in\Z_p^\times
       \quad(1\le i\le k).
 \label{eq-ordinary-a-48-8}
\end{equation}
Put $V_j(p)=\max_i v_p(a_{i,j})$ and require also
\begin{equation}
 \begin{split}
 v_p\bigl((a_{i,j}+c_i)-(a_{1,j}+c_1)\bigr)
       &\ge H_j(p),\\
 H_j(p)&=V_j(p)+2v_p(2n_{j+1})+j+3,
       \qquad p\le B_k(n_j).
 \end{split}
 \label{eq-ordinary-a-48-9}
\end{equation}
The initial coefficients satisfy both conditions
with $T_p=R$ and all $X_{i,p}=1$.

At stage $j$, write $n=n_j$, $m=n_{j+1}$,
and $a_i=a_{i,j}$. Let $\mathcal T$ consist of
the primes at most $B_k(m)$, the prime divisors
of the $a_i$, and the prime divisors of the
nonzero differences $c_i-c_t$. For $p\in\mathcal T$
put
\begin{equation}
 L_p=V_j(p)+2v_p(2n_{j+2})+j+4,\qquad
 M=\prod_{p\in\mathcal T}p^{L_p}.
 \label{eq-ordinary-a-48-10}
\end{equation}
This set contains all prime divisors of $2m$,
and $2m\mid M$.

Choose a local point \eqref{eq-ordinary-a-48-8}. At $p\mid2m$
choose it with
\begin{equation}
                 X_{i,p}\equiv1\pmod {p^{v_p(2m)}}
                       \quad\text{for every }i.
 \label{eq-ordinary-a-48-11}
\end{equation}
To justify this choice, every such $p$ divides
$2N_0$ or is at most $j+2$, and hence
$p\le B_k(n)$. Set $T_p=a_1+c_1$ and
$X_{1,p}=1$. For $i\ne1$ the quotient
\[
 \frac{T_p-c_i}{a_i}
    =1+\frac{(a_1+c_1)-(a_i+c_i)}{a_i}
\]
differs from one by an element of valuation at
least $2v_p(2m)+j+3$. Applying the strong Hensel inequality at one to its
$n$th root gives a unit root whose difference
from one has valuation at least
$2v_p(2m)+j+3-v_p(n)\ge v_p(2m)$.
This proves \eqref{eq-ordinary-a-48-11}, including at two and at
primes dividing several coefficients.

We now choose fresh primes $q_1,\ldots,q_k$
sequentially. Suppose $q_1,\ldots,q_{i-1}$
have been chosen. Set
\begin{equation}
 b_t=\begin{cases}
          a_tq_t^n,&t<i,\\
          a_t,&t\ge i,
       \end{cases}
 \qquad
 D_{it}=\frac{c_i-c_t}{b_t}\quad(t\ne i).
 \label{eq-ordinary-a-48-12}
\end{equation}
Consider the Galois field
\begin{equation}
 F=\Q(\mu_{2m}),\qquad
 L_i=F\bigl(|D_{it}|^{1/m}:t\ne i\bigr).
 \label{eq-ordinary-a-48-13}
\end{equation}
It contains $m$th roots of the signed $D_{it}$
as well, since an $m$th root of $-1$ lies in $F$.
For each $t\ne i$, the private prime $P_t$
has valuation $-1$ on $|D_{it}|$ and valuation
zero on all other radicands of \eqref{eq-ordinary-a-48-13}.
The numerator differences are $P_t$-units by
\eqref{eq-ordinary-a-48-2}; prior updates use different fresh
primes and do not change these private valuations.
Moreover the squareclass of $|D_{it}|$ is the
fixed squareclass of $|(c_i-c_t)/a_{t,0}|$,
because every update exponent is even.
The square roots of these numbers already lie
in $\Q(\mu_{N_0})\subset F$. Lemma~\ref{lem-ordinary-radicals}
therefore gives
\begin{equation}
                        L_i^{\mathrm{ab}}=F.
 \label{eq-ordinary-a-48-14}
\end{equation}

At each previously selected $q_h$, with $h<i$,
there is a nonzero residue $\rho_{hi}$ satisfying
\begin{equation}
              \rho_{hi}^{\,n}
                    \equiv(c_h-c_i)/a_i\pmod {q_h}.
 \label{eq-ordinary-a-48-15}
\end{equation}
Indeed, the choice of $q_h$ required complete
splitting in the field \eqref{eq-ordinary-a-48-13} for index $h$;
at that time coordinate $i$ had not yet been
updated. That field contains an $m$th root of
$(c_h-c_i)/a_i$, and $n\mid m$.
Now impose on $q_i$ the finite congruences
\begin{equation}
 \begin{aligned}
 q_i&\equiv X_{i,p}\pmod {p^{L_p}}
                         &&(p\in\mathcal T),\\
 q_i&\equiv\rho_{hi}\pmod {q_h}
                         &&(h<i).
 \end{aligned}
 \label{eq-ordinary-a-48-16}
\end{equation}
They specify a unit residue class modulo
$M\prod_{h<i}q_h$. By \eqref{eq-ordinary-a-48-11}, its reduction
modulo $2m$ is one. Each earlier $q_h$ is prime
to $2m$ and to $M$, so its prescribed residue
in the second line imposes no additional
condition modulo $2m$. Applying Lemma~\ref{lem-ordinary-radicals} with
\eqref{eq-ordinary-a-48-14}, choose $q_i$ in this residue class
which splits completely in $L_i$ and is larger
than all primes excluded or previously chosen
and than $n_{j+2}$. There are infinitely many
choices. This completes all $k$ selections.

Define
\begin{equation}
                 a_{i,j+1}=a_iq_i^n,\qquad
                 q_{i,j}=q_i.
 \label{eq-ordinary-a-48-17}
\end{equation}
All the new primes avoid the supports of the
old coefficients and the puncture differences.
The private valuations remain as required,
and the coefficients retain their initial
squareclasses and eighth-power forms.

We verify the new local condition at every prime.
For $p\in\mathcal T$, \eqref{eq-ordinary-a-48-16} gives
$a_iq_i^n+c_i\equiv T_p\pmod {p^{L_p}}$
for every $i$. Thus all their pairwise
differences have valuation at least $L_p$.
Also $v_p(a_iq_i^n)=v_p(a_i)$, since $q_i\ne p$.
Set $T'_p=a_{1,j+1}+c_1$. Each quotient
$(T'_p-c_i)/a_{i,j+1}$ differs from one by
an element of valuation at least
$L_p-V_j(p)>2v_p(m)$. Hensel's estimate gives
an $m$th root in $\Z_p^\times$, proving the
new local condition. Since $V_{j+1}(p)=V_j(p)$
on $\mathcal T$, \eqref{eq-ordinary-a-48-10} is exactly the next
precision bound in \eqref{eq-ordinary-a-48-9} for every
$p\le B_k(m)$.

At a new prime $q_h$, set $X_h=1$ and
$T=c_h+a_hq_h^n$. For $i<h$, the quotient
$(T-c_i)/(a_iq_i^n)$ reduces modulo $q_h$
to $D_{hi}$ from the field used when $q_h$
was chosen, and this residue is an $m$th
power by complete splitting. For $i>h$,
\eqref{eq-ordinary-a-48-15}--\eqref{eq-ordinary-a-48-16} give
$a_iq_i^n\equiv c_h-c_i\pmod {q_h}$,
so the quotient reduces to one. The numerators
and denominators in these quotients are units,
because $q_h$ divides no puncture difference.
As $q_h\nmid m$, all these $m$th roots lift
to $\Z_{q_h}^\times$. This verifies the
simultaneous local point at every new prime.

At every remaining prime the coefficients and
puncture differences are units, the exponent
$m$ is invertible, and the prime exceeds
$B_k(m)$. Equations \eqref{eq-ordinary-a-48-4}--\eqref{eq-ordinary-a-48-7}
give an interior residue point and hence a
unit-coordinate local point. All finite
primes are now covered, completing the induction.

\emph{The limits and the rational-puncture comparison.}
For each $i$, the product
\begin{equation}
                  U_i=a_{i,0}
                         \prod_{j\ge0}q_{i,j}^{\,n_j}
                     \quad\text{in }\widehat{\Q^\times}
 \label{eq-ordinary-a-48-18}
\end{equation}
is defined because the $n_j$ are eventually
divisible by every positive integer. All selected
primes are distinct throughout the construction.
Their valuations in coordinate $i$ are $n_j$,
and their valuations in the other coordinates
are zero. The valuation at every fixed prime
is eventually constant in every coefficient
sequence. Factorial divisibility
annihilates each finite local-unit quotient,
so $a_{i,j}$ converges in $\Q_p^\times$ to
an ordinary nonzero $y_{i,p}$ with
$(U_i)_p=[y_{i,p}]$.
Equation~\eqref{eq-ordinary-a-48-9} shows that
$y_{i,p}+c_i$ is independent of $i$.
Call its common value $x_p$. Then
$x_p-c_i=y_{i,p}\ne0$ for every puncture,
and the local equations hold. At the real place every update uses positive prime powers, so the signs are represented by the chosen anchor $R$.

Every $U_i$ has an infinite set of positive
valuation coordinates at its own selected
primes. The tuple cannot equal a rational
number $r$: that would force the nonzero
rational $r-c_i$ to have these infinitely
many nonzero valuations.

At each $p\in T$ all chosen auxiliary primes are one modulo $p^{B_p}$, by \eqref{eq-ordinary-a-48-11} and \eqref{eq-ordinary-a-48-16}, since $p^{B_p}\mid N_0$. Thus $a_{i,j}\equiv a_{i,0}\bmod p^{B_p}$ at every stage. The limit satisfies $x_p\equiv R\bmod p^{B_p}$ in the scaled coordinate. Undo the scaling by $D$: take the point $x_p/D$ and divide each $U_i$ by $[D]$. Then every prescribed $O_p$ is reached. The correspondence $D(t-c_i)=Dt-Dc_i$ verifies all ordinary localizations, including at divisors of $D$. Only finitely many valuations change. Every added exponent $n_j$ is divisible by $H$, and $n_j/H$ is eventually divisible by every fixed positive integer. Dividing all exponents by $H$ in the convergent product therefore gives an actual $H$th root of $U_i/[R-c_i]$ in the full completion, with $R,c_i$ now unscaled.

All fibers of admissible prime choices in the recursion are infinite. Run it on a binary tree, with one coefficient tuple per vertex and two successor tuples. Process vertices by depth, allowing each new prime also to avoid the finitely many primes already used anywhere in the tree and the prime divisors of $D$. This leaves every existence argument unchanged. Each infinite branch gives the tuple just proved. Two branches separating at a vertex have distinct valuations at the first private prime of either successor; that prime never occurs on the other branch. For each fixed exponent $m$, all factors beyond a depth depending only on $m$ are $m$th powers on every branch. The resulting injection of the binary sequence space into the product of completions is continuous. Its domain is compact and its target Hausdorff, so it is a homeomorphism onto its image.
\end{proof}

\medskip\noindent\emph{An alternative construction using local reciprocity}\par
The following proof permits arbitrary initial coefficient support. Its
prime-selection step uses the full abelian subfield of a radical
splitting field. A support prime introduced during a stage is first
assigned a finite-power condition, and is approximated to increasing
precision in the next stage. This supplies a second mechanism for the
same simultaneous ordinary approximation and common finite-power class.

\begin{proof}[A second proof of Theorem~\ref{thm-ordinary-punctures}]
We give the entire construction, including the support-prime compatibility
step. Let \(k=|S|\). Weak approximation first gives
\(R\in I\cap V(\Q)\) in all the prescribed \(O_p\). Put
\(a_{c,0}=R-c\). Enlarge an initial finite set of primes to contain
\(T\), two, all primes appearing in the numerators or denominators of
the punctures, their nonzero differences, and the \(R-c\). At every
initial prime choose the fixed target point \(x_p=R\).

\paragraph{A uniform supply of local points.}
For nonzero rational coefficients \(a_c\) and an integer \(N\ge2\),
consider the curve
\begin{equation}\label{eq-c4-ordinary-cover}
y_c^N=(t-c)/a_c\quad(c\in S),\qquad t\notin S.
\end{equation}
The distinct zeros of the functions \(t-c\) make their Kummer classes
independent over an algebraic closure. Thus the cover is geometrically
connected of degree \(d=N^k\). Its compactification is tamely ramified
with index \(N\) above each of the \(k+1\) points \(S\cup\{\infty\}\).
Riemann--Hurwitz and the boundary count give
\[
 2g-2=-2N^k+(k+1)N^{k-1}(N-1),\qquad b=(k+1)N^{k-1}.
\]
At a prime where \(N\), the coefficients, and the puncture differences
are units and the punctures are integral, the same tame description
gives smooth good reduction. The Weil bound
\citep[Theorems~10.7.1 and~10.7.5; Exercise~10.7.9, pp.~230--231]{ThetaGalbraith}
implies an affine point
over \(\F_p\), with all \(y_c\ne0\), whenever
\begin{equation}\label{eq-c4-ordinary-bound}
p>(2g+b+2)^2.
\end{equation}
Indeed the number left after removing the boundary is at least
\(p+1-2g\sqrt p-b>0\). Such a point lifts by Hensel's lemma. In
particular it gives an ordinary integral \(x_p\) for which all
\((x_p-c)/a_c\) are \(N\)-th powers of units. The bound depends on
\(k,N\), not on the coefficients.

\paragraph{A prime-selection lemma, with its proof.}
Let \(L/\Q\) be a finite Galois extension and \(W\) a finite set
containing every ramified prime. Suppose local units
\(r_p\in\Z_p^\times\), for \(p\in W\), have trivial local Artin
action on \(L\cap\Q^{\rm ab}\). Then there are arbitrarily large
positive rational primes \(\pi\notin W\), split completely in \(L\),
which approximate all \(r_p\) to any prescribed finite precisions.
To prove this, choose a modulus \(M\) supported on \(W\) large enough
for the approximations, and let \(a\in(\Z/M)^\times\) be the Chinese
remainder residue of the \(r_p\). Global reciprocity and its local
compatibility show that \(a\) acts trivially on
\(L\cap\Q(\mu_M)\): its action is the product of the specified local
unit actions, with the harmless simultaneous inverse depending on the
Artin convention. Therefore the pair consisting of the identity on
\(L\) and \(a\) on \(\Q(\mu_M)\) defines an element of the Galois
group of the compositum. Chebotarev supplies infinitely many primes in
its conjugacy class. They have exactly the required properties
\citep[V, Theorem~3.23, p.~164; Proposition~5.2 and Theorem~5.3, pp.~178--179]{sel-MilneCFT}.

We will apply this lemma to splitting fields of rational binomials of
even exponent \(2N'\). Lemma~\ref{lem-puncture-abelian-radicals}, whose proof does not use this approximation theorem,
places their maximal abelian subfields inside
\begin{equation}\label{eq-c4-ordinary-abelian-envelope}
\Q(\mu_{4N'},\sqrt P:P\in\mathcal P).
\end{equation}
This gives uniform local tests for trivial Artin action. At an odd
prime not dividing \(2N'\), a unit square has trivial action: the
cyclotomic part is unramified and the ramified quadratic part has
exponent at most two. A unit at a completely unramified prime likewise
has trivial action. At every prime, all elements of
\(1+p^{\kappa_p(N')}\Z_p\) act trivially, where we may take
\begin{equation}\label{eq-c4-ordinary-conductor-depth}
\kappa_p(N')=
 \begin{cases}
       \max\{v_2(4N'),3\}+2,&p=2,\\
       \max\{v_p(4N'),1\}+2,&p\ne2.
 \end{cases}
\end{equation}
Here the usual quadratic discriminant formula bounds the quadratic
conductors by the third power at two and the first power at odd primes.
The cyclotomic unit action and the quadratic conductor description are
given in \citep[I, Example~3.13, p.~44; V, Example~3.11, p.~159]{sel-MilneCFT}.
The bound is independent of the rational binomial coefficients.

\paragraph{The induction invariant.}
Choose a sequence of even integers \(N_j\), each dividing the next,
each divisible by \(H\), and such that both \(N_j\) and \(N_j/H\) are eventually divisible by every positive integer. We use \(N_j=2H(j+2)!\). Choose increasing numerical
cutoffs \(B_j\) which satisfy \eqref{eq-c4-ordinary-bound} for \(N_j\) and also
\(B_j>N_{j+1}\). We construct rational coefficients \(a_{c,j}\), a
finite set \(W_j\), and fixed ordinary target points \(x_p\) at its
primes. Every prime at most \(B_j\) and every prime in the coefficient
supports belongs to \(W_j\). There is a distinguished set \(P_j\)
of support primes created in the immediately preceding stage.

At primes of \(W_j-P_j\) impose
\begin{equation}\label{eq-c4-ordinary-mature}
\frac{x_p-c}{a_{c,j}}\in
 1+p^{\kappa_p(N_{j+1})+v_p(N_j)+1}\Z_p\quad(c\in S).
\end{equation}
At primes of \(P_j\) impose instead
\begin{equation}\label{eq-c4-ordinary-pending}
p>N_{j+1},\qquad
 \frac{x_p-c}{a_{c,j}}\in(\Q_p^{\times})^{2N_j}\quad(c\in S),
\end{equation}
and require the numerator and denominator in each ratio to have the
same valuation. The point \(x_p\) itself is fixed once it is assigned.
The initial stage has \(P_0=\varnothing\); enlarging \(W_0\) as needed
and taking all its \(x_p=R\) makes \eqref{eq-c4-ordinary-mature} hold identically.

\paragraph{One complete stage.}
Adjoin to \(W_j\) the primes at most \(B_{j+1}\) which are still
missing. Such a prime exceeds \(B_j\), divides no current coefficient
or puncture difference, and does not divide \(2N_{j+1}\), since
\(B_j>N_{j+1}\). Apply \eqref{eq-c4-ordinary-cover}--\eqref{eq-c4-ordinary-bound} at exponent \(N_j\) to assign it
an ordinary integral \(x_p\) with all ratios \(N_j\)-th powers of
units. All these points will also be held fixed thereafter.

Now treat the coordinates \(c\in S\) successively. Denote by \(a_d\)
the current coefficients, including the changes already made in this
stage. For the coordinate \(c\), form the splitting field
\begin{equation}\label{eq-c4-ordinary-split-field}
L_c=\Q\left(\mu_{2N_{j+1}},
          \sqrt[2N_{j+1}]{(c-d)/a_d}:d\in S,\ d\ne c\right).
\end{equation}
Every prime ramified in this field is in the enlarged finite working
set: its radicands use only the existing coefficient support, the
puncture differences, and the exponent. At each working prime choose
a unit \(r_{c,p}\) satisfying
\begin{equation}\label{eq-c4-ordinary-local-root}
r_{c,p}^{N_j}=(x_p-c)/a_c.
\end{equation}
There are four cases, which also verify the prime-selection hypothesis.
At a mature prime, \eqref{eq-c4-ordinary-mature} and the principal-unit logarithm permit the root
in \(1+p^{\kappa_p(N_{j+1})}\Z_p\). At a prime of \(P_j\), \eqref{eq-c4-ordinary-pending}
permits a unit-square root. That prime is odd and prime to
\(2N_{j+1}\). At a newly enrolled prime the root is a unit and
\(L_c\) is unramified there. Finally, primes created earlier in the
current stage will have the stronger property \eqref{eq-c4-ordinary-pending} with \(N_{j+1}\)
in place of \(N_j\), so again a unit-square root is available in \eqref{eq-c4-ordinary-local-root}.
All four kinds of root act trivially on the maximal abelian subfield
of \eqref{eq-c4-ordinary-split-field}, by \eqref{eq-c4-ordinary-abelian-envelope}--\eqref{eq-c4-ordinary-conductor-depth}.

The prime-selection lemma therefore gives a fresh positive prime
\(\pi_c\), larger than \(B_{j+1}\) and \(N_{j+2}\), split completely
in \(L_c\), and arbitrarily close to every \(r_{c,p}\). Replace only
this coefficient by
\begin{equation}\label{eq-c4-ordinary-correction}
a_c\longleftarrow a_c\pi_c^{N_j}.
\end{equation}
At every previously working prime the valuation of \(a_c\) is
unchanged. Taking the approximation as close as necessary makes its
ratio to \(x_p-c\) satisfy \eqref{eq-c4-ordinary-mature} for the next stage and also any
additionally prescribed increasing \(p\)-adic precision. At the new
prime \(\pi_c\), define
\begin{equation}\label{eq-c4-ordinary-new-centre}
x_{\pi_c}=c+a_c^{\rm old}\pi_c^{N_j}.
\end{equation}
Its distance to \(c\) has valuation exactly \(N_j\). All other
coordinates have valuation zero, because the puncture differences are
units at this fresh prime. For \(d\ne c\), complete splitting in
\eqref{eq-c4-ordinary-split-field} says that \((c-d)/a_d\) is a \(2N_{j+1}\)-th power in
\(\Q_{\pi_c}\). The ratio
\[
 \frac{x_{\pi_c}-d}{a_d}
    =\frac{c-d}{a_d}\left(1+
           \frac{a_c^{\rm old}\pi_c^{N_j}}{c-d}\right)
\]
has the same property, because the parenthesized principal unit is
a \(2N_{j+1}\)-th power by Hensel and
\(\pi_c\nmid2N_{j+1}\). For the coordinate \(c\) the ratio is one.
Thus this new prime has the asserted stronger version of \eqref{eq-c4-ordinary-pending}.
Later coordinate corrections in the same stage preserve it by
approximating their chosen roots closely enough; power subgroups in
the local multiplicative group are open. This also proves, rather
than presupposes, the fourth case used in \eqref{eq-c4-ordinary-local-root}.

After each coordinate has been treated once, call the resulting
coefficients \(a_{c,j+1}\). All old working primes have been corrected
in every coordinate and satisfy the mature condition for the next
stage. The finitely many new \(\pi_c\) satisfy the pending condition
and constitute \(P_{j+1}\). They are private support primes, of
valuation exactly \(N_j\), and will never be chosen again. This
proves the entire induction step. Notice why the pending condition is
needed: a prime introduced late in a stage need not yet have close
approximations in coordinates already treated. Its stronger finite
power condition supplies square roots at the next stage, after which
all coordinates become close simultaneously.

\paragraph{Limits and the Cantor family.}
Along any infinite construction path,
\begin{equation}\label{eq-c4-ordinary-limit}
U_c=[R-c]\prod_{j\ge0}[\pi_{c,j}]^{N_j}
                     \quad\hbox{in }\widehat{\Q^\times}
\end{equation}
is well defined: modulo any fixed exponent all sufficiently late
factors are trivial. At a fixed prime the valuation is unchanged after
its introduction and is an actual integer. Every prime eventually
enters a working set; the increasing local precision makes the
rational representatives converge to \(x_p-c\) in \(\Q_p^\times\).
The local power quotients have open kernels, so this convergence also
identifies the localization of \eqref{eq-c4-ordinary-limit} with \([x_p-c]\) at every finite
power level. It is therefore the required local completed class.
All \(x_p\) are ordinary, and at \(p\in T\) they equal the original
\(R\in O_p\). The factors in \eqref{eq-c4-ordinary-limit} are positive, so its real signs are
those of \(R-c\). Each coordinate has one new private support prime
in every stage. Finally the divisibility of \(N_j/H\) by every fixed integer for all sufficiently large \(j\) shows directly that
\(U_c/[R-c]\) is an \(H\)-th power: divide all exponents by \(H\); the resulting product still converges at every finite-power level.

To obtain a whole Cantor set, perform the construction on a binary
tree. At each node choose two different admissible primes for the
first coordinate; Chebotarev provides infinitely many choices. For
every other coordinate choose an admissible prime in each child.
At each finite depth there are only finitely many nodes, so all newly
chosen primes can be made distinct from those used at every earlier
node and from one another. Future nodes avoid them as well. Two paths
which separate at a node have different valuation at the first-coordinate
prime chosen in one child: it is \(N_j\) on that path and zero on
the other. Hence the map from binary sequences to tuples is injective.
For any fixed finite-power quotient, agreeing sufficiently far along
the tree makes the tuple classes equal there, by the divisibility of
the \(N_j\). The map is continuous. Cantor space is compact and the
inverse-limit target is Hausdorff, so its image is homeomorphic to
Cantor space. No compactness of the entire completion has been assumed.
The original point \(R\) and its finite-power class work for every
branch, as required.
\end{proof}

\section{Ordinary matching after a finite geometric test}
\label{sec-sel-joint}
Write $\Pi_U=\pi_1(U)$, $\Delta_U=\pi_1(U_{\bar\Q})$ and $D=\overline{[\Delta_U,\Delta_U]}$. Set $E_{\mathrm{ab}}=\Pi_U/D$. For $N\subset\Delta_U$ closed and normal in $\Pi_U$, with $Q=\Delta_U/N$ finite, put $E_Q=\Pi_U/N$ and $E_{Q^{\rm ab}}=E_Q/[Q,Q]$. The joint quotient fits into a cartesian square:
\begin{equation}\label{eq-ordinary-joint-intro}
 E_{\mathrm{joint}}=\Pi_U/(N\cap D)
   =E_Q\times_{E_{Q^{\mathrm{ab}}}}E_{\mathrm{ab}}.
\end{equation}
Indeed the geometric fiber product is the image of $\Delta_U$: lift the $Q$-coordinate, then correct its abelianization with an element of $N$. Such a correction exists because the elements of $\Delta_U$ mapping into $[Q,Q]$ form $ND$, by lifting finite products of commutators in $Q$. The kernel is $N\cap D$, and the same computation on each arithmetic coset proves the formula. Compactness makes the identification topological.

\begin{theorem}[An arbitrarily prescribed finite quotient]\leavevmode\clubpenalty=10000\relax\label{thm-ordinary-finite-quotient}\ignorespaces
For each such $Q$ there are $N_0>0$ and pairwise distinct primes $q_j,r_j>3$ such that
\begin{equation}\label{eq-ordinary-quotient-products}
 n_j=N_0(j+4)!,\qquad A=3\prod_{j\ge0}q_j^{n_j},\quad
 B=-2\prod_{j\ge0}r_j^{n_j}.
\end{equation}
There is a continuous section of $E_{\mathrm{joint}}$ with these completed coordinates and with $E_Q$-component $s_3$. At each finite prime its full joint localization is geometrically conjugate to the image of an ordinary local point. Its real localization is the image of $3$. It has infinitely supported abelian coordinates and lies outside all global point and cusp images. Both the pair and the section can depend on $Q$. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~3.1, Remark~3.3, Theorem~3.4 and
pp.~27--30]{sel-MilneLEC}; \citet[original pp.~389--394,
428--433]{SGA1}; \citet[V, Theorem~3.23, p.~164]{sel-MilneCFT}; \citet[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT}; \citet[Corollary~7.2.1, p.~206]{ThetaPoonen}; \citet[original pp.~431--433]{SGA1}; \citet[original pp.~389--394]{SGA1}; \citet[I, Theorem 4.16, pp.~49--50]{sel-MilneCFT}.} A finite collection of tests can be combined into one finite geometric image. Local conjugacy in a fiber product requires simultaneous conjugators, which accounts for the pointed component in the proof.

\begin{proof}[Proof of Theorem~\ref{thm-ordinary-finite-quotient}]
We give two constructions.  They share the pointed-cover geometry and the
compactness argument for simultaneous local conjugacy.  The first controls
abelian ramification in a field with two radicals and retains its local
centers throughout the tower.  The second computes an exact abelian
intersection for one radical at a time and obtains its local centers by
closedness of the finite-cover images.

The finite-cover correspondence and arithmetic exact sequence are used in
the form of \cite[Theorem~3.1, Remark~3.3, Theorem~3.4 and
pp.~27--30]{sel-MilneLEC}.  The tame specialization and normalization
input is SGA~1, Expos\'e XIII (Mich\`ele Raynaud), Corollary~2.9,
\S2.10, Lemma~2.11, Corollary~2.12 and Propositions~5.2 and~5.5
with their corollaries; see \cite[original pp.~389--394,
428--433]{SGA1}.  For prime selection we use Chebotarev
\cite[V, Theorem~3.23, p.~164]{sel-MilneCFT}; local lifting uses
\cite[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT}.
For a smooth projective geometrically connected curve of genus \(g\),
we use
\[
 \#C(\mathbb F_p)\ge p+1-2g\sqrt p
\]
from \cite[Corollary~7.2.1, p.~206]{ThetaPoonen}.

\medskip\noindent\emph{The actual finite covers and their components}\par

Put \(\Pi=\pi_1(U)\), \(\Delta=\pi_1(U_{\overline{\mathbb Q}})\),
and \(D=\overline{[\Delta,\Delta]}\).  The Kummer functions \(t\)
and \(1-t\) identify
\begin{equation}\label{eq-ordinary-fq-M}
 M=\Delta^{\mathrm{ab}}\simeq\widehat{\mathbb Z}(1)^2.
\end{equation}
Indeed, the three puncture loops generate the geometric fundamental group
with their product equal to one, and the first two Kummer characters are
the corresponding basis of its abelianization.  Write \(M_m=M/mM\).
Fix \(N\) as in the theorem, put \(Q=\Delta/N\), and write \(h=|Q|\).

The rational point \(3\) supplies a splitting \(s_3\) of the arithmetic
sequence.  The preimage of \(s_3(G_{\mathbb Q})\) in \(\Pi\to E_Q\)
is an open subgroup of index \(h\).  Its associated cover
\begin{equation}\label{eq-ordinary-fq-Y}
 f:Y\longrightarrow U
\end{equation}
is geometrically connected, is geometrically Galois with group \(Q\), and
has a specified rational point \(y_3\) above \(3\).  We always retain this
specified cover, including its map and the point \(y_3\).

For \(h\mid m\), put
\[
 R_m=N\cap\ker(\Delta\longrightarrow M_m).
\]
This is normal in \(\Pi\), and
\begin{equation}\label{eq-ordinary-fq-group}
 G_m=\Delta/R_m
   \simeq Q\times_{Q^{\mathrm{ab}}}M_m,
 \qquad d_m=|G_m|=\frac{h m^2}{|Q^{\mathrm{ab}}|}.
\end{equation}
Here \(M_m\to Q^{\mathrm{ab}}\) exists because the exponent of
\(Q^{\mathrm{ab}}\) divides \(h\).  To verify the fiber product, first
observe that the image of \(D\) in \(Q\) is \([Q,Q]\).  Consequently
the image of \(N\) in \(M\) is precisely the kernel of
\(M\to Q^{\mathrm{ab}}\).  A compatible pair in the displayed fiber
product can therefore be lifted to \(\Delta\), and its kernel is exactly
\(R_m\).  This also proves the order formula.

For nonzero rational numbers \(a,b\), consider the finite étale cover
\begin{equation}\label{eq-ordinary-fq-full-product}
 Y\times_U
 \{t=aX^m,\ 1-t=bZ^m,\ XZ\ne0\}.
\end{equation}
Over \(\overline{\mathbb Q}\), its connected components have geometric
kernel \(R_m\), and each has degree \(d_m\).  There are
\(|Q^{\mathrm{ab}}|\) such components.  One way to see the exact component
count is to compare the two geometric quotients \(Q\) and \(M_m\): their
largest common quotient arising from \(\Delta\) is \(Q^{\mathrm{ab}}\).
The image of \(\ker(\Delta\to M_m)\) in \(Q\) is \([Q,Q]\), since
it contains the image of \(D\), and its image in \(Q^{\mathrm{ab}}\)
is zero.  Thus the orbit containing any chosen geometric point has size
\(d_m\), and the total degree is \(h m^2\).

The component of \eqref{eq-ordinary-fq-full-product} for \(a=3,b=-2\)
that contains \((y_3,1,1)\) is defined over \(\mathbb Q\) and is
geometrically connected.  Denote it by \(W_m(3,-2)\).  We will obtain
all later components through actual maps from the preceding component.
This avoids choosing an unrelated component of a fiber product.

Suppose \(W\) is a geometrically connected \(\mathbb Q\)-component
at exponent \(m\), and \(d\geq2\).  For \(q,r\in\mathbb Q^\times\),
adjoin to \(W\) the roots
\begin{equation}\label{eq-ordinary-fq-transition}
 X=qX'^{\,d},\qquad Z=rZ'^{\,d}.
\end{equation}
The resulting cover of \(W\) is geometrically connected of degree
\(d^2\).  To prove this, the image of \(R_m\) in \(M\) is \(mM\).
Inclusion in \(mM\) is immediate.  Conversely, if a class in \(mM\)
is lifted to \(\Delta\), its image in \(Q\) is a commutator, because
its image in \(Q^{\mathrm{ab}}\) vanishes.  Multiplication by an element
of \(D\) with the inverse \(Q\)-image gives a lift in \(R_m\).
It follows that the two root characters on \(R_m\) have joint image
\(mM/mdM\), of order \(d^2\).  Twisting their equations by the rational
constants \(q,r\) does not change this geometric calculation.

Consequently \eqref{eq-ordinary-fq-transition} defines one entire
geometrically connected component at exponent \(md\), with coefficients
\(aq^m,br^m\), and its geometric kernel is \(R_{md}\).  Every solution
of the two root equations above an actual point of \(W\) is a point of
this component.  In particular, there is no additional unidentified
component or root-label condition in the transition.

\medskip\noindent\emph{Fixed boundary data, good reduction, and new support points}\par

Compactify \(Y\) smoothly.  All branch values of its map to
\(\mathbf P^1\) belong to \(\{0,1,\infty\}\).  At a geometric point
above one of these values the ramification index \(e\) divides \(h\).
Choose a finite Galois extension \(L_0/\mathbb Q\) that contains all
residue fields of these boundary points and the finite constants needed to
write their completed local maps in the forms
\begin{equation}\label{eq-ordinary-fq-local-parameter}
 t=u^e,\qquad 1-t=u^e,\qquad t^{-1}=u^e,
\end{equation}
respectively.  Such a choice is finite: initially the relevant function is
\(c u^e(1+u v(u))\), with \(c\ne0\); adjoining an \(e\)-th root
of \(c\), then taking the formal \(e\)-th root of the last unit, gives
the displayed parameter.  Enlarge \(L_0\) to contain
\(\mu_{2h}\), \(3^{1/h}\), and \((-2)^{1/h}\), and put
\begin{equation}\label{eq-ordinary-fq-N0}
 d_0=[L_0:\mathbb Q],\qquad N_0=4d_0!h.
\end{equation}

Fix a finite set \(\Sigma\) containing \(2,3\), the primes dividing
\(h\), the ramified primes of \(L_0\), and the finitely many primes
needed to spread the smooth compactification and its tame marked map out
with good reduction.  Enlarge it so that the local changes of parameter
in \eqref{eq-ordinary-fq-local-parameter} are integral and convergent on the
residue discs at every split prime outside \(\Sigma\).  This is a finite
condition: the chosen local coordinates and their leading units come from
finitely many étale neighborhoods; after their finitely many denominators,
discriminants, and ramification indices are inverted, Hensel's construction
of the root of the unit is integral.  Equivalently, this is the relative
tame local description in SGA~1, Expos\'e XIII, 5.5--5.6; see \cite[original pp.~431--433]{SGA1}.

We will use coefficients of the form
\begin{equation}\label{eq-ordinary-fq-coefficient-form}
 a=3\prod_{\nu}q_\nu^{e_\nu},\qquad
 b=-2\prod_{\nu}r_\nu^{f_\nu},
 \qquad N_0\mid e_\nu,f_\nu,
\end{equation}
with all support primes distinct and greater than \(3\).  In particular,
\(a^{1/e},b^{1/e}\) belong to \(L_0\) for every \(e\mid h\), up to
the displayed rational factors.  These roots do not require a growing
extension of the fixed field \(L_0\).

Let \(W\) be any geometrically connected \(\mathbb Q\)-component of
\eqref{eq-ordinary-fq-full-product}, with \(h\mid m\).  Its three geometric
inertia orders are all \(m\): the Kummer images at the three punctures
are \((1,0),(0,1),(-1,-1)\), each of order \(m\), and the corresponding
\(Q\)-inertia order divides \(h\mid m\).  Hence its compactification
has genus \(g_m\) and number \(b_m\) of removed geometric points given by
\begin{equation}\label{eq-ordinary-fq-genus}
 b_m=\frac{3d_m}{m},\qquad
 2g_m-2=d_m\left(1-\frac3m\right),\qquad
 2g_m+b_m+2=d_m+4.
\end{equation}
For completeness, on the open three-punctured line the Euler characteristic
is \(-1\); its degree-\(d_m\) unramified covering has Euler
characteristic \(-d_m\), and adjoining the \(b_m\) boundary points gives
\(2-2g_m=-d_m+b_m\).  The same formula in good characteristic follows
from the tame local differential \(d(u^m)=mu^{m-1}du\).

If \(p\notin\Sigma\), \(p\nmid mab\), the normalization of the
compactified fiber product has good tame reduction.  Here is the local
calculation that makes the set of bad primes uniform in \(m,a,b\).
Away from the three branch sections, all equations are finite étale with
unit coefficients.  Near \(0\), after an unramified strict-local
extension, its equations are
\[
 u^e=aX^m,\qquad Z^m=b^{-1}(1-aX^m).
\]
Because \(e\mid m\), \(a,b\) are units and \(em\) is invertible,
the normalization is a disjoint union of smooth branches
\(u=\lambda X^{m/e}\), with the second equation étale at \(X=0\).
The calculation at \(1\) interchanges the coordinates.  At infinity one
uses \(X^{-1}\) and \(Z/X\); the latter has an invertible \(m\)-th
power at the boundary.  Thus all normalized branches are smooth and the
boundary is étale.  The tame specialization equivalence in SGA~1, XIII,
2.9--2.12, \cite[original pp.~389--394]{SGA1}, retains the geometric group and its inertia orders.  In particular,
the selected geometrically connected component remains geometrically
connected; it is not permissible to replace it by a different component
after reduction.  This proves \eqref{eq-ordinary-fq-genus} in the special
fiber as well.

Define a deliberately generous uniform bound
\begin{equation}\label{eq-ordinary-fq-bound}
 B(m)=(h m^2+4)^2.
\end{equation}
For any good prime \(p>B(m)\), the Hasse--Weil bound and
\eqref{eq-ordinary-fq-genus} give a point of the special fiber away from
every boundary point.  Indeed \(\sqrt p>d_m+4=2g_m+b_m+2\), so
\(p+1-2g_m\sqrt p-b_m>0\).  Smooth lifting gives an actual point of
\(W(\mathbb Q_p)\) at which \(X,Z\) are units.

We also need points at newly introduced support primes, where the preceding
good-reduction argument is inapplicable.  Suppose \(p\notin\Sigma\),
\(p\nmid m\), all the boundary constants in \(L_0\) and all of
\(\mu_m\) are in \(\mathbb Q_p\), \(v_p(a)>0\) is divisible by \(h\), and
\(b\in\mathbb Q_p^{\times m}\).  Every selected component has an
ordinary point above
\begin{equation}\label{eq-ordinary-fq-zero-support-point}
 t=a,\qquad X=1,
\end{equation}
and its other root coordinate is a unit.  To check the component assertion,
choose any of its boundary points above \(0\).  Its normalized local
branch is described by
\[
 u=\lambda X^{m/e},\qquad
 Z=\beta(1-aX^m)^{1/m},\qquad
 \lambda^e=a,\quad\beta^m=b^{-1}.
\]
All branch constants are in \(\mathbb Q_p\): the possible \(e\)-th
roots of \(a\) come from \(L_0\) and rational factors, and the
\(m\)-th roots of \(b^{-1}\) are present by hypothesis, with the
needed roots of unity included whenever a splitting field is used below.
At \(X=1\), \(\lambda\) lies in the strict residue disc because
\(v_p(a)>0\).  The local parameter change and the binomial root converge,
and give a point on that very branch of that very component.  Its
\(Z\)-coordinate is a unit.  This also explains why merely mentioning
an unspecified rational boundary point would be insufficient.

The analogous assertion at \(1\) is: if \(v_p(b)>0\) is divisible
by \(h\), the fixed boundary constants split, and
\(a\in\mathbb Q_p^{\times m}\), every selected component has an
ordinary point with
\begin{equation}\label{eq-ordinary-fq-one-support-point}
 t=1-b,\qquad Z=1,
\end{equation}
and its \(X\)-coordinate a unit.  It follows by the same calculation
with \(t\) and \(1-t\) interchanged.

\medskip\noindent\emph{A uniform bound on the abelian ramification}\par

The following arithmetic calculation is what permits one fresh prime,
rather than a product of several primes, in each coordinate.

\smallskip\noindent\emph{Abelian ramification claim.}
Let \(a,b\) have the form \eqref{eq-ordinary-fq-coefficient-form}, with
\(4d_0!\mid N_0\), and put
\[
 F_m=L_0(\zeta_m,a^{1/m},b^{1/m}),\qquad
 F_m^0=L_0(\zeta_m),\qquad H_m=\operatorname{Gal}(F_m/F_m^0).
\]
Identify \(H_m\) with a subgroup of \((\mathbb Z/m)^2\) through its
action on the two displayed roots.  Then
\begin{equation}\label{eq-ordinary-fq-large-translation}
 2d_0!\,(\mathbb Z/m)^2\ \subset H_m,
 \qquad 2H_m\ \subset[\operatorname{Gal}(F_m/\mathbb Q),
                         \operatorname{Gal}(F_m/\mathbb Q)].
\end{equation}
Every abelian subfield of \(F_m/\mathbb Q\) is unramified outside
\[
 R(m)=\Sigma\cup\{p:p\mid m\}.
\]
Moreover \([F_m:\mathbb Q]\leq d_0m^3\), independently of the sizes
and the number of support primes in \(a,b\).

\smallskip\noindent\emph{Verification.}
Let \(K=\mathbb Q(\zeta_m)\) and
\(e=[F_m^0:K]\leq d_0\).  The annihilator of \(H_m\) under the
perfect pairing with \((\mathbb Z/m)^2\) consists exactly of the
relations
\begin{equation}\label{eq-ordinary-fq-kummer-relation}
 a^u b^v=z^m,\qquad z\in F_m^0.
\end{equation}
Indeed, if \(\alpha^m=a\) and \(\beta^m=b\), the character with
exponents \((u,v)\) is trivial on \(H_m\) precisely when
\(\alpha^u\beta^v\in F_m^0\).  Since \(\mu_m\subset F_m^0\),
this is equivalent to \eqref{eq-ordinary-fq-kummer-relation}.

Taking the norm to \(K\) gives
\[
 w^m=(a^u b^v)^e,\qquad w\in K.
\]
The positive real number
\(\gamma=|a^u b^v|^{e/m}\) differs from \(w\) by a
\(2m\)-th root of unity.  Thus
\(\gamma\in\mathbb Q(\zeta_{2m})\).  A positive real radical in an
abelian extension of \(\mathbb Q\) has square in \(\mathbb Q\):
complex conjugation is central, so all conjugates of a real element of an
abelian field are real; the conjugates of \(\gamma\), whose \(m\)-th
power is rational, are \(\gamma\) times \(m\)-th roots of unity.
Only \(\gamma\) and \(-\gamma\) are real, and therefore its minimal
polynomial has degree at most two and \(\gamma^2\in\mathbb Q\).

The two permanently retained valuations are
\begin{equation}\label{eq-ordinary-fq-anchor-valuations}
 v_3(a)=1,\quad v_3(b)=0,\qquad
 v_2(a)=0,\quad v_2(b)=1.
\end{equation}
Applying them to \(\gamma^2\) proves
\[
 m\mid 2eu,\qquad m\mid 2ev.
\]
Since \(e\mid d_0!\), every annihilating character annihilates
\(2d_0!(\mathbb Z/m)^2\).  Finite abelian duality now gives the first
inclusion in \eqref{eq-ordinary-fq-large-translation}.

Let \(\tau\) be complex conjugation in the Galois group of \(F_m\).
Its conjugation action on the translation group \(H_m\) is inversion,
because its action on \(\mu_m\) is inversion.  Thus for \(z\in H_m\)
the commutator \(\tau z\tau^{-1}z^{-1}\) equals \(-2z\) in additive
translation notation.  This proves the second inclusion.

Now let \(p\notin R(m)\).  The extension \(F_m^0/\mathbb Q\) is
unramified at \(p\).  Over a strict unramified local extension, the
\(m\)-th roots of units are unramified, since \(p\nmid m\).
Consequently inertia in \(F_m\) acts on the two radical coordinates by
multiples of
\begin{equation}\label{eq-ordinary-fq-inertia-vector}
 (v_p(a),v_p(b))\pmod m.
\end{equation}
This can also be read off by adjoining an \(m\)-th root of the local
uniformizer: a tame inertia generator multiplies it by \(\zeta_m\),
and raises the two multipliers to the two displayed valuations.
The valuations are zero or multiples of \(N_0\).  Hence the inertia
subgroup lies in
\[
 N_0(\mathbb Z/m)^2
 \subset 4d_0!(\mathbb Z/m)^2
 \subset 2H_m
 \subset[\operatorname{Gal}(F_m/\mathbb Q),
          \operatorname{Gal}(F_m/\mathbb Q)].
\]
Every abelian quotient kills this inertia, which proves the ramification
claim.  Finally, adjoining \(\zeta_m\) has degree at most \(m\),
and the two radicals add degree at most \(m^2\), giving the stated
degree bound.  This argument allows all the support primes to vary.
\smallskip

\smallskip\noindent\emph{Local power-map claim.}
For a prime \(p\), an integer \(k\geq1\), and \(L\geq2\), the
map \(z\mapsto z^k\) takes \(1+p^L\mathbb Z_p\) bijectively onto
\(1+p^{L+v_p(k)}\mathbb Z_p\).

\smallskip\noindent\emph{Verification.}
If \(k\) is prime to \(p\), divide
\((1+p^L z)^k-1\) by \(p^L\).  The resulting polynomial has linear
term \(kz\) and its higher terms are divisible by \(p\).  Hensel's
lemma gives a unique solution for every target in \(\mathbb Z_p\).
For the map with exponent \(p\), divide
\((1+p^L z)^p-1\) by \(p^{L+1}\).  The result is
\(z+pR(z)\), with \(R\in\mathbb Z_p[z]\); the condition \(L\geq2\)
also covers \(p=2\).  Again its derivative is a unit and Hensel's
lemma gives a bijection.  Iterating this map \(v_p(k)\) times and
then applying the prime-to-\(p\) factor of \(k\) proves the result.
\smallskip

\smallskip\noindent\emph{One-prime approximation claim.}
Let \(F/\mathbb Q\) be finite Galois of degree at most \(D_*\),
and suppose every abelian subfield is unramified outside a finite set
\(R\).  Put
\[
 c(p)=2+v_p(D_*!).
\]
Let \(S\supset R\) be finite and let \(\beta_p\in\mathbb Z_p^\times\)
for \(p\in S\).  Assume \(\beta_p\in1+p^{c(p)}\mathbb Z_p\)
when \(p\in R\).  For any required positive precisions \(K_p\),
there are infinitely many rational primes \(q\), avoiding any additional
finite set, which split completely in \(F\) and satisfy
\begin{equation}\label{eq-ordinary-fq-prime-approximation}
 q/\beta_p\in1+p^{K_p}\mathbb Z_p\qquad(p\in S).
\end{equation}

\smallskip\noindent\emph{Verification.}
Increase \(K_p\), if necessary, to at least \(c(p)\) for
\(p\in R\).  Chinese remaindering gives a unit residue \(a\)
modulo \(M=\prod_{p\in S}p^{K_p}\) equal to each prescribed unit
residue.  Let \(J=F\cap\mathbb Q(\zeta_M)\).  It is abelian over
\(\mathbb Q\), is unramified outside \(R\), and its Galois group
has order at most \(D_*\), so its exponent divides \(D_*!\).

Decompose the automorphism \(\sigma_a\) of the cyclotomic field into
its prime-power residue factors.  At a prime outside \(R\), that
factor belongs to the inertia group of the cyclotomic extension and acts
trivially on \(J\), since \(J\) is unramified there.  At a prime in
\(R\), its residue comes from a unit in
\(1+p^{2+v_p(D_* !)}\mathbb Z_p\).  By
the local power-map claim, that unit is a \(D_* !\)-th
power in \(\mathbb Z_p^\times\).  Its action on \(J\) is therefore
trivial as well.  We have proved \(\sigma_a|_J=1\).

Thus the pair \((1,\sigma_a)\) defines an automorphism of the
compositum \(F\mathbb Q(\zeta_M)\).  The restriction map of its
Galois group is the fiber product over \(\operatorname{Gal}(J/\mathbb Q)\):
it is injective, and equality of orders gives surjectivity onto compatible
pairs.  The indicated pair is central, since the cyclotomic factor is
abelian and the other factor is the identity.  Chebotarev therefore gives
infinitely many primes with precisely these restrictions.  They split
completely in \(F\), lie in the residue class \(a\pmod M\), and
give \eqref{eq-ordinary-fq-prime-approximation}.  Removing finitely many
primes preserves infinitude.
\smallskip

\medskip\noindent\emph{The prime-by-prime induction}\par

Set
\begin{equation}\label{eq-ordinary-fq-exponents}
 n_j=N_0(j+4)!,\qquad d_j=\frac{n_{j+1}}{n_j}=j+5
 \qquad(j\geq0).
\end{equation}
For each \(m\) define
\[
 D_*(m)=d_0m^3,\qquad c(m,p)=2+v_p(D_*(m)!),\qquad
 R(m)=\Sigma\cup\{p:p\mid m\}.
\]
These are finite, predetermined quantities.  We do not need to compute a
conductor of any of the varying radical fields.  The uniform degree and
ramification bounds proved above apply to all of them.

We construct distinct primes \(q_j,r_j>3\), rational coefficients
\begin{equation}\label{eq-ordinary-fq-partial-products}
 a_j=3\prod_{i<j}q_i^{n_i},\qquad
 b_j=-2\prod_{i<j}r_i^{n_i},
\end{equation}
and geometrically connected covers \(W_j\to U\) at exponent \(n_j\).
The initial cover is \(W_0=W_{n_0}(3,-2)\), with its rational point
\((y_3,1,1)\).  Every transition is the actual map
\begin{equation}\label{eq-ordinary-fq-actual-maps}
 W_{j+1}\longrightarrow W_j,\qquad
 X_j=q_jX_{j+1}^{d_j},\quad Z_j=r_jZ_{j+1}^{d_j}.
\end{equation}
In particular, the coordinate on \(U\) and the point on \(Y\) are
unchanged by this map.

Here are the local induction requirements.  At every prime already
protected, there is an actual ordinary point \(P_{p,j}\in W_j(\mathbb Q_p)\)
whose root coordinates \(x_{p,j},z_{p,j}\) are units.  Its center
\(t_p\in U(\mathbb Q_p)\) has been fixed permanently.  Subsequent
points must map to this point, so that the same center is retained.
For the primes in \(R(n_{j+1})\) we require, in addition,
\begin{equation}\label{eq-ordinary-fq-old-precision}
 x_{p,j},z_{p,j}\in1+p^{c(n_{j+1},p)}\mathbb Z_p.
\end{equation}
At the initial stage these conditions hold at every prime by using the
specified rational point, whose two root coordinates are \(1\).

At stage \(j\), choose a finite set \(S_j\) which contains all
previously protected primes, every support prime of \(a_jb_j\), all
primes at most \(B(n_{j+1})\), and \(R(n_{j+2})\).  The sets may
and will be increasing.  At a newly added prime which is not one of the
two support primes of the preceding step, the old cover has good reduction
and the prime is larger than \(B(n_j)\): the preceding protected set
already contained all primes at most that bound, all old supports, and
the fixed bad primes.  Hence the good-prime argument above gives a point
of \(W_j(\mathbb Q_p)\) with both roots units.  At stage zero we can
instead use the rational initial point at every newly added prime.
At either support prime of the preceding step use the ordinary point
constructed in that step, as described below.  This supplies all
\(P_{p,j}\) for \(p\in S_j\).  Fix every newly selected center now.

The precision condition \eqref{eq-ordinary-fq-old-precision} is available
at every prime in \(R(n_{j+1})\).  For \(j\geq1\), this set is a
subset of \(S_{j-1}\), because that set was required to contain
\(R(n_{j+1})\).  It therefore received the preceding step's deep
root approximation.  The two newly introduced support primes of the
preceding step are outside \(S_{j-1}\), and hence outside
\(R(n_{j+1})\).  There is no precision assertion at a newly created
support prime before its next refinement.  This distinction is essential.

Choose for every \(p\in S_j\) a depth
\[
 L_{p,j}\geq 2+c(n_{j+2},p).
\]
Choose an integer precision \(K_{p,j}\) at least
\[
 L_{p,j}+v_p(d_j)+1
 \quad\hbox{and}\quad c(n_{j+1},p).
\]
The goal is to make both new root coordinates belong to
\(1+p^{L_{p,j}}\mathbb Z_p\), while retaining the old actual point.

First apply the one-prime approximation claim to
\begin{equation}\label{eq-ordinary-fq-first-field}
 F_j=L_0(\zeta_{n_{j+1}},a_j^{1/n_{j+1}},b_j^{1/n_{j+1}}),
\end{equation}
with prescribed units \(\beta_p=x_{p,j}\) for \(p\in S_j\).
the abelian ramification claim gives its abelian
ramification set \(R(n_{j+1})\) and degree bound
\(D_*(n_{j+1})\).  The required congruences at those ramified primes
are exactly \eqref{eq-ordinary-fq-old-precision}.  We obtain a fresh prime
\(q_j\) splitting completely in \(F_j\) and satisfying
\begin{equation}\label{eq-ordinary-fq-q-choice}
 q_j/x_{p,j}\in1+p^{K_{p,j}}\mathbb Z_p\qquad(p\in S_j).
\end{equation}
Take it larger than every previous support prime and outside \(S_j\).
In particular it is greater than \(3\), is prime to \(n_{j+2}\),
and is greater than the next geometric bound.

Put \(a'=a_jq_j^{n_j}\).  Next apply the same single-prime lemma to
\begin{equation}\label{eq-ordinary-fq-second-field}
 F'_j=L_0(\zeta_{n_{j+1}},(a')^{1/n_{j+1}},b_j^{1/n_{j+1}}),
\end{equation}
prescribing \(\beta_p=z_{p,j}\) at \(p\in S_j\), and prescribing
the unit \(1\) at \(q_j\), to precision at least one.  The new
coefficient \(a'\) still has the form
\eqref{eq-ordinary-fq-coefficient-form}.  The abelian ramification set of
\(F'_j\) is still contained in \(R(n_{j+1})\); in particular the
new prime \(q_j\) introduces no abelian ramification.  Thus the new
congruence at \(q_j\) is compatible with complete splitting.  The lemma
gives a prime \(r_j>q_j\), outside \(S_j\cup\{q_j\}\), splitting
completely in \(F'_j\), such that
\begin{equation}\label{eq-ordinary-fq-r-choice}
 r_j/z_{p,j}\in1+p^{K_{p,j}}\mathbb Z_p\quad(p\in S_j),
 \qquad r_j\in1+q_j\mathbb Z_{q_j}.
\end{equation}
This is one individual prime, not an unspecified product of splitting
primes.  Put
\[
 a_{j+1}=a',\qquad b_{j+1}=b_jr_j^{n_j}.
\]
Define \(W_{j+1}\) by the two equations
\eqref{eq-ordinary-fq-actual-maps} over \(W_j\).  The component calculation
already proved shows that it is geometrically connected, has kernel
\(R_{n_{j+1}}\), and is a component of the required cover with
coefficients \(a_{j+1},b_{j+1}\).

We check every kind of place, including both new support primes.

For \(p\in S_j\), equations \eqref{eq-ordinary-fq-q-choice} and
\eqref{eq-ordinary-fq-r-choice}, together with
the local power-map claim, give roots
\[
 x_{p,j+1}^{d_j}=x_{p,j}/q_j,\qquad
 z_{p,j+1}^{d_j}=z_{p,j}/r_j,
 \qquad x_{p,j+1},z_{p,j+1}\in1+p^{L_{p,j}}\mathbb Z_p.
\]
They give a point of the actual cover \(W_{j+1}\) above
\(P_{p,j}\), by the entire connected transition construction, and retain
the old center exactly.  Because \(L_{p,j}\geq c(n_{j+2},p)\),
they establish the next precision condition at all primes in
\(R(n_{j+2})\).  These roots are units, so the unit-coordinate
condition is also retained.

At \(p=q_j\), complete splitting in \(F_j\) gives all the fixed
boundary constants, all \(n_{j+1}\)-th roots of unity, and an
\(n_{j+1}\)-th root of \(b_j\) in \(\mathbb Q_{q_j}\).
Since \(q_j\nmid n_{j+1}\) and \(r_j\equiv1\pmod{q_j}\),
the integer \(r_j\) has a \(d_j\)-th root there.  Hence
\[
 b_{j+1}=b_jr_j^{n_j}
       \in\mathbb Q_{q_j}^{\times n_{j+1}}.
\]
Also \(v_{q_j}(a_{j+1})=n_j>0\), divisible by \(h\).
The explicit branch construction
\eqref{eq-ordinary-fq-zero-support-point} gives a point on the selected
component \(W_{j+1}\), with
\begin{equation}\label{eq-ordinary-fq-q-centre}
 t_{q_j}=a_{j+1},\qquad x_{q_j,j+1}=1,
 \qquad z_{q_j,j+1}\in\mathbb Z_{q_j}^{\times}.
\end{equation}
This center is ordinary, is fixed from now on, and has
\(v_{q_j}(t_{q_j})=n_j\).

At \(p=r_j\), complete splitting in \(F'_j\) gives all the same
fixed boundary data and an \(n_{j+1}\)-th root of \(a_{j+1}\).
We have \(v_{r_j}(b_{j+1})=n_j>0\), divisible by \(h\).
The branch construction at \(1\) therefore gives a point on this same
selected component, with
\begin{equation}\label{eq-ordinary-fq-r-centre}
 t_{r_j}=1-b_{j+1},\qquad z_{r_j,j+1}=1,
 \qquad x_{r_j,j+1}\in\mathbb Z_{r_j}^{\times}.
\end{equation}
Its center too is ordinary and permanently fixed, with
\(v_{r_j}(1-t_{r_j})=n_j\).

At any remaining finite prime outside \(S_j\cup\{q_j,r_j\}\),
all coefficients are units, the marked cover has good reduction, and the
prime exceeds \(B(n_{j+1})\).  The uniform finite-field estimate and
smooth lifting give an ordinary point with both new root coordinates
units.  Thus \(W_{j+1}\) is everywhere locally soluble.  When one of
these primes is subsequently added to the protected set, such a point
can be selected then and its center retained thereafter.

At the real place retain \(t=3\) and the point \(y_3\) on \(Y\).
Both old root coordinates are positive; dividing them by the positive
primes \(q_j,r_j\) and taking the positive \(d_j\)-th roots gives
a real point of \(W_{j+1}\) over the previous real point.  This proves
the real assertion at every stage with the actual transition maps.

Declare the primes of \(S_j\cup\{q_j,r_j\}\) protected for the
next step.  The induction is now complete.  Every physical prime is
eventually protected, because \(B(n_j)\) tends to infinity.  The freshly
created primes are pairwise distinct, avoid \(2,3\), and occur with
exactly the exponents \eqref{eq-ordinary-fq-exponents}.

\medskip\noindent\emph{The global section and its completed coordinates}\par

Choose, above the rational base point \(3\), compatible geometric points
\(w_j\) of \(W_j\) with image \(y_3\) and positive real root
coordinates.  They exist by the last paragraph of the induction and are
algebraic: at stage \(j\) the coordinates are the positive roots of
the rational numbers \(3/a_j\) and \((-2)/b_j\).
The actual transition maps make the choices compatible.

Let \(H_j\subset\Pi\) be the stabilizer corresponding to the pointed
cover \((W_j,w_j)\).  Its intersection with \(\Delta\) is
\(R_{n_j}\).  Since \(W_j\) is geometrically connected, the arithmetic
exact sequence for \(W_j\) says that \(H_j\to G_{\mathbb Q}\)
is surjective.  It follows that
\[
 H_j/R_{n_j}\longrightarrow G_{\mathbb Q}
\]
is an isomorphism of profinite groups.  Its inverse, followed by the
inclusion in \(\Pi/R_{n_j}\), is a continuous section \(s_j\).
The inclusions \(H_{j+1}\subset H_j\) supplied by the pointed maps
make these sections compatible.  Every \(W_j\) maps to the specified
pointed cover \((Y,y_3)\), so the \(E_Q\)-component of every
\(s_j\) is the same literal section \(s_3\).

Since the factorials are cofinal for divisibility,
\[
 \bigcap_{j\geq0}R_{n_j}=N\cap D.
\]
The natural compact-group map
\[
 \Pi/(N\cap D)\longrightarrow
       \varprojlim_j\Pi/R_{n_j}
\]
is an isomorphism: it is injective by the intersection formula and is
surjective by the finite-intersection property of compatible compact
cosets.  Hence \((s_j)_j\) defines a continuous section
\begin{equation}\label{eq-ordinary-fq-final-section}
 s:G_{\mathbb Q}\longrightarrow\Pi/(N\cap D).
\end{equation}

We verify the coordinate convention directly.  In the Kummer cover
\(t=a_jX^{n_j}\), the chosen point over \(3\) has
\(X=(3/a_j)^{1/n_j}\).  Its Galois action relative to the point
section \(s_3\) has character \(\kappa_{n_j}(3/a_j)\).
The stabilizing geometric translation is its negative.  Adding the base
coordinate \(\kappa_{n_j}(3)\) therefore gives
\(\kappa_{n_j}(a_j)\).  The second coordinate gives
\(\kappa_{n_j}(b_j)\) in exactly the same way, with base value
\(-2\).  Thus the abelian coordinates of \(s_j\) are
\(([a_j],[b_j])\) modulo \(n_j\)-th powers, with the theorem's
\(t,1-t\) convention.

For every fixed positive integer \(m\), all sufficiently late
\(n_i\) are divisible by \(m\).  Therefore the partial products
\((a_j,b_j)\) stabilize in
\((\mathbb Q^\times/\mathbb Q^{\times m})^2\).  Their limit in the
full power completion is exactly
\begin{equation}\label{eq-ordinary-fq-final-products}
 A=3\prod_{j\geq0}q_j^{N_0(j+4)!},\qquad
 B=-2\prod_{j\geq0}r_j^{N_0(j+4)!}.
\end{equation}
These are the completed coordinates of \(s\).

For clarity, the group in \eqref{eq-ordinary-fq-final-section} is the
actual quotient claimed in the theorem.  The product \(ND\) is closed
because it is the image of a compact product, and
\(\Pi/ND=E_{Q^{\mathrm{ab}}}\).  The homomorphism
\begin{equation}\label{eq-ordinary-fq-cartesian}
 \Pi/(N\cap D)\longrightarrow
 E_Q\times_{E_{Q^{\mathrm{ab}}}}E_{\mathrm{ab}}
\end{equation}
is injective.  If two lifts \(g_1,g_2\in\Pi\) represent a compatible
pair, write \(g_2=g_1nd\), with \(n\in N,d\in D\).  Then
\(g_1n\) represents both requested quotient classes, proving
surjectivity.  Compactness and the Hausdorff property make
\eqref{eq-ordinary-fq-cartesian} a topological isomorphism.  The section
therefore has its asserted exact \(E_Q\)-component, without an appeal
to separately chosen representatives of two cohomology classes.

\medskip\noindent\emph{Simultaneous local conjugacy, real image, and exclusions}\par

Fix a finite prime \(p\), and let \(t_p\) be the permanent ordinary
center chosen when \(p\) became protected.  For every sufficiently
large \(j\), the construction gives a point
\(P_{p,j}\in W_j(\mathbb Q_p)\) over this same \(t_p\), and these
points are compatible under the actual maps.  The correspondence between
finite covers and fundamental-group sets says precisely that their
existence gives geometric conjugacy between \(s_j|_{G_{\mathbb Q_p}}\)
and the image of \(s_{t_p}\) in \(\Pi/R_{n_j}\).
Indeed, a point of the fiber is a fixed point for the local point section
in the coset set for \(H_j\); its stabilizer in the arithmetic quotient
is a geometric conjugate of the section subgroup \(H_j/R_{n_j}\).
Projection to \(G_{\mathbb Q_p}\) forces equality of the two splittings
after that conjugation, not only equality of their images as abstract
subgroups.

Here is the explicit inverse-limit step.  In the compact geometric kernel
\(\Delta/(N\cap D)\), let \(C_{p,j}\) be the set of elements
which conjugate the two localized sections to one another modulo
\(R_{n_j}\).  Each is a nonempty closed set, being the inverse image
of the finite set of such conjugators in \(G_{n_j}\).  The same center
\(t_p\) is used at every level and the sections and quotient maps are
compatible, so \(C_{p,j+1}\subset C_{p,j}\).  Compactness gives an
element in their intersection.  It conjugates the local sections in the
entire group \(\Pi/(N\cap D)\).  This is simultaneous conjugacy in
the joined quotient.  It does not follow merely by proving conjugacy in
the \(Q\)-factor and the abelian factor separately.

The same local points show the completed coordinate identities directly:
\[
 t_p=a_jx_{p,j}^{n_j},\qquad
 1-t_p=b_jz_{p,j}^{n_j}
\]
at all sufficiently large stages.  Reducing modulo any fixed exponent
and using cofinality gives
\[
 A_p=[t_p],\qquad B_p=[1-t_p]
 \quad\hbox{in }\widehat{\mathbb Q_p^\times}.
\]
There is no moving-center limit and no replacement of a local field point
by a merely formal compatible class.

The chosen geometric base points \(w_j\) above \(3\) have positive
real coordinates and are fixed by the chosen complex conjugation.
Consequently the stabilized section \(s_j\) restricts to the section
of \(3\) over \(\mathbb R\) at every level.  Taking the inverse
limit proves that the real localization of \(s\) is the image of
\(3\) in the full joined quotient.

At the private support primes the completed valuations are exact ordinary
integers:
\begin{equation}\label{eq-ordinary-fq-private-valuations}
 \begin{array}{c|cc}
       &v(A)&v(B)\\ \hline
 q_j   & n_j&0\\
 r_j   &0&n_j.
 \end{array}
\end{equation}
Every later prime is different, and every later exponent is a multiple of
any fixed modulus once its index is large; thus the table holds in
\(\widehat{\mathbb Z}\), with the displayed integer representatives.
Both coordinates have infinitely many nonzero valuations.  A rational
point has only finitely many nonzero valuations in either rational
coordinate, so \(s\) is outside every global point image.

The three cusp packets have necessary abelian-coordinate conditions
\begin{equation}\label{eq-ordinary-fq-cusp-conditions}
 \begin{array}{c|c}
 \text{cusp}&\text{necessary completed identity}\\ \hline
 0&B=1\\
 1&A=1\\
 \infty&B/A=-1.
 \end{array}
\end{equation}
For example, near \(0\) the unit \(1-t\) has compatible roots in
\(\mathbb Q[[t]]\) with constant term \(1\), so its Kummer class
vanishes on every section of the cusp decomposition group.  Near \(1\)
the same argument applies to \(t\).  Near infinity,
\((1-t)/t=-(1-t^{-1})\), and the parenthesized unit has compatible
roots with constant term \(1\).  These arguments allow every splitting
of the decomposition group, as required by the theorem's cusp convention.
The private valuations \eqref{eq-ordinary-fq-private-valuations} contradict
all three conditions in \eqref{eq-ordinary-fq-cusp-conditions}.  Hence the
section lies outside all global cusp images as well.

The exclusion only uses necessity. Indeed the three images in
completed abelian coordinates are $(a,1)$, $(1,b)$ and $(c,-c)$
with $a,b,c$ arbitrary in $\widehat{\mathbb Q^\times}$.
At the first two cusps vary the parameter by Kummer twisting.
At infinity use inversion for the simple pole of $t$.
In particular the tangents directed from $0$ to $1$ and
from $1$ to $0$ have the same pair $(1,1)$. The pair need
not recover the cusp. See Tome~III.A, Chapter~18,
\emph{What abelianization loses on the tripod}, and
Lemma~\ref{lem-tangents-localmap} below.

This completes the first construction,
including the exact factorial products, the actual joined section, the
fixed finite-quotient component, ordinary simultaneous localization at
every finite prime, the real image, and both global exclusions.

\medskip\noindent\emph{Alternative construction using exact field intersections.}\par
We now restart the choice of constants and primes.  Keep the same pointed
cover \((Y,y_3)\), put \(q=|Q|\), and write
\(T=\Delta^{\mathrm{ab}}\).  Choose a finite Galois field \(F\)
containing the preceding boundary field \(L_0\) and fields of definition
of all geometric deck transformations.  Thus all boundary points, leading
constants, their required roots, \(\mu_q\), \(3^{1/q}\), and
\((-2)^{1/q}\) lie in \(F\).  Choose a positive integer
\(\mathfrak d\) divisible by \(6q\), every prime in \(\Sigma\),
and all primes needed for good integral models of these data.

The local normalizations already proved in
\eqref{eq-ordinary-fq-local-parameter} imply the following fact at every
prime outside \(\mathfrak d\) split in \(F\): a nonzero value of
positive valuation that is an \(e\)th power is attained by every
branch of ramification index \(e\) above the relevant boundary.
All its \(e\) root choices are rational.  This follows from the integral
root of the local unit and the invertible parameter change used above;
positive valuation already places the parameter in that residue disc.
It applies simultaneously to every boundary branch, so the entire
\(Y\)-fiber splits at the values used below.

\emph{A uniform intersection calculation.}
Let $F/\Q$ be a fixed finite Galois extension and set $d_F=[F:\Q]$.
Choose $C$ divisible by $24$ and $4d_F$.  For $\epsilon=3$ or $-2$, put
\begin{equation}
 K_{\epsilon}=F\bigl(\mu_{4d_F},\epsilon^{1/(4d_F)}\bigr).
\label{eq-ordinary-fq-alt-3}
\end{equation}
These are fixed finite Galois fields.  Choose $f_{\epsilon}$ with
$K_{\epsilon}^{\rm ab}\subset\Q(\mu_{f_{\epsilon}})$, for example the least
such positive integer.  Existence is precisely the finite-extension
case of the Kronecker--Weber theorem
\cite[I, Theorem 4.16, pp.~49--50]{sel-MilneCFT}.
For every $n$ divisible by $24,4d_F,f_3,f_{-2}$ and every positive
rational $w$ of valuation zero at two and three, set
\[
 d=\epsilon w^C,\qquad L=\Q(\mu_n,d^{1/n}).
\]
Then
\begin{equation}
                         (FL)^{\rm ab}=\Q(\mu_n).
\label{eq-ordinary-fq-alt-4}
\end{equation}
Here the superscript denotes the fixed field of the closed
commutator subgroup of the finite Galois group over $\Q$.

Here is the exact radical degree.  Put \(K=\mathbb Q(\mu_n)\).
If a Kummer exponent \(u\) annihilates
\(N_L=\operatorname{Gal}(L/K)\), then \(d^u\) is an \(n\)th power
in \(K\).  Consequently \(|d|^{u/n}\) belongs to an abelian
extension.  The positive-real-radical argument in the abelian ramification
claim shows that its square is rational.  The retained valuation one at
\(3\) or \(2\) gives \(n\mid2u\).  Conversely
\(\sqrt d\in K\), since \(24\mid n\) and \(C\) is even.
Thus the annihilator is exactly \(\{0,n/2\}\), and
\(N_L=2\mathbb Z/n\) has order \(n/2\).  Its generator
\(\sigma\) satisfies \(\sigma(d^{1/n})=\zeta_n^2d^{1/n}\).
In $G=\operatorname{Gal}(FL/\Q)$ the subgroup
$N_F=\operatorname{Gal}(FL/F\Q(\mu_n))$ embeds in $N_L$ with
index dividing $d_F$.  Hence $d_F N_L\subset N_F$.
Complex conjugation acts by inversion on $N_F$, so
\begin{equation}
                 2d_F N_L\subset2N_F\subset[G,G].
\label{eq-ordinary-fq-alt-5}
\end{equation}
The fixed field of $2d_F N_L$ in $L$ is exactly
$\Q(\mu_n,d^{1/(4d_F)})$, since $4d_F\mid n$.
The subgroup in \eqref{eq-ordinary-fq-alt-5} fixes $F$, so its fixed field in $FL$ is
\[
 F\Q(\mu_n,d^{1/(4d_F)})
   =F\Q(\mu_n,\epsilon^{1/(4d_F)})\subset K_{\epsilon}\Q(\mu_n).
\]
For any finite Galois field $K$ and finite abelian field $T$ over
$\Q$, restriction identifies $\operatorname{Gal}(KT/\Q)$ with the
fiber product over $\operatorname{Gal}(K\cap T/\Q)$.
Every element of $\operatorname{Gal}(K/\Q)$ has a lift to this
fiber product.  Commutators are consequently exactly the subgroup
$[\operatorname{Gal}(K/\Q),\operatorname{Gal}(K/\Q)]\times\{1\}$.
It follows that $(KT)^{\rm ab}=K^{\rm ab}T$.
Apply this with $K=K_{\epsilon}$ and $T=\Q(\mu_n)$; the conductor
choice proves \eqref{eq-ordinary-fq-alt-4}.

Consequently, for every modulus $m$ divisible by $n$, every unit
class $u\pmod m$ with $u\equiv1\pmod n$ contains infinitely many
primes splitting completely in both $F$ and $L$.
The intersection $(FL)\cap\Q(\mu_m)$ is $\Q(\mu_n)$
by \eqref{eq-ordinary-fq-alt-4}, so the pair $(1,u)$ is an element of the Galois
fiber product.  Chebotarev \cite[V, Theorem~3.23, p.~164]{sel-MilneCFT}
supplies these primes and permits any fixed finite set to be omitted.

Now set $d_F=[F:\Q]$ and choose $C$ divisible by $24,4d_F,q$.
Take $N_0$ divisible by $C,\mathfrak d,f_3,f_{-2}$, with the conductors
from \eqref{eq-ordinary-fq-alt-3}.  These choices fix the exponents in \eqref{eq-ordinary-quotient-products}.

\emph{The distinguished component and a bound for its good fibers.}
Let $e=\exp(Q^{\rm ab})$, so $e\mid C$.
For coefficients $a=3u^C$, $b=-2v^C$ with positive rational $u,v$
and for $e\mid n$, consider
\begin{equation}
 F_{a,b,n}:aX^n+bZ^n=1,\quad XZ\ne0,
       \qquad t=aX^n,
\label{eq-ordinary-fq-alt-7}
\end{equation}
and its fiber product with $Y\to U$.
Its geometric group and largest common geometric quotient are given by
\eqref{eq-ordinary-fq-group}.  We use the following explicit rational
framing of the component.
Since $a/3$ and $b/(-2)$ are rational $e$th powers, the component
corresponding to the point-$3$ framing of this common quotient is
defined over $\Q$.  Denote it by $W_{a,b,n}$.
The two common $e$-power coordinates are obtained from
$(a/3)^{1/e}X^{n/e}$ and $(b/(-2))^{1/e}Z^{n/e}$.
Their rational prefactors specify the framing.  More explicitly, let
$Z_Q=Y/[Q,Q]$ be the pointed common abelian cover.  The displayed
coordinates define a $\Q$-morphism from $F_{a,b,n}$ to the pointed
$e$-Kummer cover, and its quotient gives $F_{a,b,n}\to Z_Q$.  Then
$W_{a,b,n}=Y\times_{Z_Q}F_{a,b,n}$.  This fiber product is
geometrically connected because $Z_Q$ is the largest common geometric
quotient.  At $(a,b)=(3,-2)$ it contains $(y_3,1,1)$.
Thus every component and its framing are specified by morphisms.

At every stage below, \(C\mid n\), hence \(q\mid n\).
The common geometry proof therefore applies to these components independently
of the first construction's choice of \(N_0\).  Put \(D=qn^2\).
Their degree is at most \(D\), they have \(2g\le D+2\) and at most
\(3D\) boundary points, and they have good reduction outside
\(\mathfrak d nab\).  For this recursion use the coarser bound
\begin{equation}
 p>B_Q(n):=(4qn^2+10)^2.
\label{eq-ordinary-fq-alt-9}
\end{equation}
Indeed its lower bound is
$p+1-(D+2)\sqrt p-3D$.
At $\sqrt p=4D+10$ this expression is
$12D^2+59D+81>0$, and it increases thereafter.
An interior point lifts to $\Q_p$, with both Kummer coordinates
units, by smooth Hensel lifting.  This proves the required uniform
large-prime assertion for the distinguished component.

\emph{The recursion with local component matching.}
We construct positive-support coefficients
\begin{equation}
 a_j=3u_j^C>0,\qquad b_j=-2v_j^C<0,
 \quad u_j,v_j\in\Z_{>0},\quad \gcd(a_j,b_j)=1,
\label{eq-ordinary-fq-alt-10}
\end{equation}
with $u_jv_j$ prime to six, and put $W_j=W_{a_j,b_j,n_j}$.
For every finite prime, $W_j$ has a point with $X,Z\in\Z_p^\times$.
At every $p\le B_Q(n_j)$ and every $p\mid\mathfrak d$ we additionally
retain a point on this same component with
\begin{equation}
 t=a_j,\quad X=1,\quad
 Z\equiv1\pmod {p^{v_p(n_{j+1})}},\qquad
 v_p(a_j+b_j-1)\ge V_j(p)+2v_p(n_{j+1})+j+3,
\label{eq-ordinary-fq-alt-11}
\end{equation}
where $V_j(p)=\max(v_p(a_j),v_p(b_j))$.
Start with $a_0=3,b_0=-2$ and $(y_3,1,1)$ at every place.

At stage $j$, write $n=n_j$, $m=n_{j+1}$ and let $S$ consist
of the primes at most $B_Q(m)$, those dividing $\mathfrak d$, and all
prime divisors of $a_jb_j$.
For $p\in S$ choose an old unit-coordinate point
$(y_p,\xi_p,\eta_p)\in W_j(\Q_p)$, with
$f(y_p)=a_j\xi_p^n$.
At $p\mid m$ use the point in \eqref{eq-ordinary-fq-alt-11}.
Such a prime is at most $B_Q(n)$: it divides $N_0$ or is at most
$j+5$.  Thus
\begin{equation}
                   \xi_p\equiv\eta_p\equiv1
                          \pmod {p^{v_p(m)}}\quad(p\mid m).
\label{eq-ordinary-fq-alt-12}
\end{equation}

Choose precision integers $L_p$ as large as needed, initially with
\begin{equation}
 L_p\ge V_j(p)+2v_p(n_{j+2})+j+4.
\label{eq-ordinary-fq-alt-13}
\end{equation}
There is also a finite, explicit local requirement on $L_p$:
the new point constructed below must continue the chosen old
component.  We specify why this can always be imposed before
choosing either new prime.  For unit variables $Q_p,R_p$ tending
to $\xi_p,\eta_p$, the value $a_jQ_p^n$ tends to $f(y_p)$.
Since $Y\to U$ is étale at $y_p$, it has a unique local analytic
inverse on a sufficiently small ball about this value.
The normalized polynomial
\begin{equation}
 Z^m-\frac{1-a_jQ_p^n}{b_jR_p^n}
\label{eq-ordinary-fq-alt-14}
\end{equation}
has error at $Z=1$ of valuation at least $L_p-v_p(b_j)$ when
$Q_p\equiv\xi_p$, $R_p\equiv\eta_p\pmod {p^{L_p}}$.
By \eqref{eq-ordinary-fq-alt-13} it has a root $Z_p$ with
$v_p(Z_p-1)\ge L_p-v_p(b_j)-v_p(m)$.
This estimate tends to infinity with $L_p$.
Writing $k=m/n$, the point
\begin{equation}
 \bigl(y'_p,Q_p,R_pZ_p^k\bigr),\qquad
                         f(y'_p)=a_jQ_p^n,
\label{eq-ordinary-fq-alt-15}
\end{equation}
is therefore arbitrarily close to
$(y_p,\xi_p,\eta_p)$ in the old fiber product.
The chosen geometric component $W_j$ is an open-and-closed
subscheme of that product, so \eqref{eq-ordinary-fq-alt-15} belongs to it for all
sufficiently large $L_p$.
This is a finite Hensel condition on the fixed old point and
local equations.  Increasing $L_p$ until the corresponding
Jacobian and root-separation inequalities hold is a terminating
choice.  It also gives
$Z_p\equiv1\pmod {p^{v_p(n_{j+2})}}$ by \eqref{eq-ordinary-fq-alt-13}.
This argument includes $p\mid e$: the finite étale common-cover
branches are separated by taking a sufficiently small ball;
no reduction modulo $p$ is used to distinguish those branches.

Put $P=\prod_{p\in S}p^{L_p}$.
It is divisible by $m$.
Using \eqref{eq-ordinary-fq-alt-4}, choose a fresh prime $q_j$ above every prime in
$S$ and above $n_{j+2}$ such that
\begin{equation}
 q_j\equiv\xi_p\pmod {p^{L_p}}\ (p\in S),\qquad
 q_j\text{ splits in }F\Q(\mu_n,b_j^{1/n}).
\label{eq-ordinary-fq-alt-16}
\end{equation}
The CRT class is one modulo $m$ by \eqref{eq-ordinary-fq-alt-12}, hence one modulo
$n$, as required by the proved intersection lemma.
At $q_j$ choose a unit $z$ with
$b_jz^n=1-a_jq_j^n$; complete splitting and simple-root Hensel
lifting give it exactly at a split prime.
Choose a second fresh prime $r_j>q_j$, again by \eqref{eq-ordinary-fq-alt-4}, with
\begin{equation}
 \begin{split}
 r_j&\equiv\eta_p\pmod {p^{L_p}}\quad(p\in S),\\
 r_j&\equiv z\pmod {q_j},\\
 r_j&\text{ splits in }
        F\Q(\mu_m,(a_jq_j^n)^{1/m}).
 \end{split}
\label{eq-ordinary-fq-alt-17}
\end{equation}
The new positive radicand is still $3$ times a $C$th power,
because $C\mid n$.  All hypotheses of the uniform field lemma
hold.  Define $a_{j+1}=a_jq_j^n$ and $b_{j+1}=b_jr_j^n$.

There is a morphism of covers
\begin{equation}
 W_{j+1}\longrightarrow W_j,\qquad
        (y,X,Z)\longmapsto(y,q_jX^{m/n},r_jZ^{m/n}).
\label{eq-ordinary-fq-alt-18}
\end{equation}
Define $W_{j+1}$ as the component mapping to $W_j$.
It is unique, since the common geometric quotient is the same
$Q^{\rm ab}$ at both exponents; the map on component labels is
the identity under the rational prefactors in \eqref{eq-ordinary-fq-group}.
It is defined over $\Q$.  In terms of the preceding fiber product,
the equality of the common coordinates follows from
$(a_{j+1}/3)^{1/e}=(a_j/3)^{1/e}q_j^{n/e}$
and the analogous identity for $b$ and $r_j$.

For $p\in S$, apply \eqref{eq-ordinary-fq-alt-14}--\eqref{eq-ordinary-fq-alt-15} with
$Q_p=q_j,R_p=r_j$.  They give a point
$(y'_p,1,Z_p)\in W_{j+1}(\Q_p)$ with
$f(y'_p)=a_{j+1}$.  The component assertion follows from
\eqref{eq-ordinary-fq-alt-18} and the already verified membership of \eqref{eq-ordinary-fq-alt-15}.
The coefficient sum error has valuation at least $L_p$, and
$V_{j+1}(p)=V_j(p)$, so \eqref{eq-ordinary-fq-alt-11} holds at the next stage.

At $p=q_j$, the new Fermat equation has a unit solution with
$X=1$, by the congruence involving $z$ and simple-root Hensel
lifting.  Its value $t=a_jq_j^n$ has positive valuation and is
an $e_0$th power for every zero-boundary ramification index
$e_0$: $e_0\mid q\mid C,n$ and $3^{1/q}\in F\subset\Q_{q_j}$.
Here the last inclusion means a chosen split completion.
Thus the entire $Y$-fiber at this value is rational by \eqref{eq-ordinary-fq-local-parameter}.
Every common $Q^{\rm ab}$ branch is available, so one of these
rational lifts lies with the chosen Fermat point in $W_{j+1}$.

At $p=r_j$, take $Z=1$ in the new Fermat equation.
Its unit $X$ exists by the splitting in \eqref{eq-ordinary-fq-alt-17}.
Now $t=1-b_jr_j^n$, and $1-t$ is an $e_1$th power of positive
valuation for every one-boundary index, using $(-2)^{1/q}\in F$.
Again the whole $Y$-fiber splits, so a lift in the designated
component exists.  At every other prime the coefficients and
$\mathfrak d m$ are units and $p>B_Q(m)$, so \eqref{eq-ordinary-fq-alt-9} supplies a
unit-coordinate point of that component.
This proves all local invariants and completes the induction.

\emph{The full quotient section and all its local conjugacies.}
The products in \eqref{eq-ordinary-quotient-products} converge because the factorial exponents are cofinal for divisibility, as already proved.
The divided products with exponents $n_j/C$ converge as well;
hence $A/3$ and $B/(-2)$ are $C$th powers.
Their relative Kummer cocycles can therefore be chosen pointwise
in $CT\subset\ker(T\to Q^{\rm ab})$.  Concretely, fix compatible
roots of each selected positive prime and use the literal sums
$\sum_j n_j\kappa(q_j)$ and $\sum_j n_j\kappa(r_j)$.
For every finite coefficient modulus their tails are identically zero,
so these are uniformly convergent sums of continuous cocycles.
By the proved topological isomorphism
\eqref{eq-ordinary-fq-cartesian}, combining these abelian cocycles with
the literal section \(s_3\) in \(E_Q\) defines a continuous section
\(\tau\) of \(E_{\mathrm{joint}}\).
At exponent $n_j$, its finite geometric quotient is \eqref{eq-ordinary-fq-group},
and the finite cover associated to this section is precisely
$W_j$.  This can be checked on the common coordinates displayed
after \eqref{eq-ordinary-fq-group}: the rational $e$th roots are the same ones used
to form the pointwise $CT$-valued cocycles.
Under an update the additional Kummer cocycles are
$n_j\kappa(q_j)$ and $n_j\kappa(r_j)$, which reduce to zero
at exponent $n_j$.  Thus the sections and their covers are
compatible by the morphisms \eqref{eq-ordinary-fq-alt-18}, including their framing.

For a fixed finite prime \(p\), all sufficiently late support primes
are \(p\)-adic units, so the valuations of \(a_j,b_j\) are eventually
constant.  Uniformly on \(\mathbb Z_p^\times\), an \(n_j\)th power
tends to one, because the factorials eventually annihilate every finite
unit quotient.  The ratios \(a_{j+1}/a_j=q_j^{n_j}\) and
\(b_{j+1}/b_j=r_j^{n_j}\) therefore make these sequences Cauchy.
Their limits \(x_p,y_p\) are nonzero, and the sum-error invariant
\eqref{eq-ordinary-fq-alt-11} gives \(x_p+y_p=1\).
For each $j$ choose any of the proved unit-coordinate points on
$W_j(\Q_p)$ and let its image be $t_j=a_jX_j^{n_j}$.
The powers $X_j^{n_j}$ tend to one uniformly for
$X_j\in\Z_p^\times$, since $n_j$ eventually annihilates every
finite unit quotient.  Hence $t_j\to x_p$.
For every fixed $i$, \eqref{eq-ordinary-fq-alt-18} gives lifts of all $t_j$, $j\ge i$,
to $W_i(\Q_p)$.  The image of this finite cover on local points
is closed inside $U(\Q_p)$: use compactness of its projective
compactification and the fact that the limiting value $x_p$ is
away from the three boundary points.  Therefore $x_p$ itself
lifts to every $W_i(\Q_p)$.

At this single ordinary center \(x_p\), each finite cover thus has a
fixed local sheet.  The fixed-sheet interpretation and the nested compact
conjugator argument proved above apply without change: all quotient
sections and maps are compatible, and the same center is now used at every
level.  Their nonempty closed conjugator sets intersect in the full
geometric kernel of \(E_{\mathrm{joint}}\).  This gives one conjugator
for the entire localized section \(\tau\), simultaneously in both
factors of \eqref{eq-ordinary-fq-cartesian}.
At the real place choose positive compatible roots for the divided
products.  Their Kummer cocycles vanish on complex conjugation,
so $\tau$ has the real image of $s_3$.
The exact private valuation table
\eqref{eq-ordinary-fq-private-valuations} holds for this construction as
well.  The previously proved point and cusp conditions therefore give
both global exclusions.  This completes the second construction.

\medskip\noindent\emph{Exact controls and genuine negative examples}\par

The following exact finite calculations show why the joint component,
the support divisibilities, and the dyadic depth conditions are necessary
in the preceding arguments.

\paragraph{Separate conjugacies need not join.}
Let
\[
 Q=D_8=\langle r,s:r^4=s^2=1,\ srs=r^{-1}\rangle,
 \qquad B=(\mathbb Z/4)^2,
\]
and map both groups onto \(Q^{\mathrm{ab}}=(\mathbb Z/2)^2\) in the
usual ordered bases.  Let the generator of a group \(C_2\) act on
\(Q\) by conjugation by \(s\), and on \(B\) by negation.
The element \((r^2,0)\) is a cocycle in
\(Q\times_{Q^{\mathrm{ab}}}B\).  Its projection to each factor is
a coboundary.  In \(Q\), the elements \(r,r^3,rs,r^3s\) solve
\(x^{-1}sxs=r^2\).  In \(B\), the four even vectors solve
\(-2b=0\).  But every one of the former has first abelian coordinate
\(1\), whereas every latter vector has first coordinate \(0\).
There is no compatible conjugator in the fiber product.

The exact enumeration gives respectively \(4,4,0\) solutions in the
two factors and the joined group.  Replacing the abelian cocycle by
\((2,0)\) gives \(8\) joined solutions, a positive control for the
same enumeration.  This establishes a genuine failure of the discarded
componentwise argument, rather than merely an absence of a proof of it.

\paragraph{Splitting and residue conditions can be incompatible.}
If the support-divisibility hypothesis is dropped, take \(a=15\),
\(b=-2\), and exponent \(2\).  A prime
\(\ell\equiv97\pmod{120}\) satisfies
\(\ell\equiv1\pmod{24}\), \(\ell\equiv2\pmod5\), and
\[
 \left(\frac{15}{\ell}\right)=-1,
 \qquad \left(\frac{-2}{\ell}\right)=1.
\]
The first identity follows from quadratic reciprocity:
\((3/\ell)=1\) and \((5/\ell)=(\ell/5)=-1\).
Such a prime cannot split in the first radical field.  The first twelve primes in this progression give the same obstruction:
\[
 97,337,457,577,937,1297,1657,1777,2017,2137,2377,2617.
\]
With \(a=3\cdot5^4\) and \(b=-2\cdot7^4\), by contrast, the
quadratic fields are \(\mathbb Q(\sqrt3)\) and
\(\mathbb Q(\sqrt{-2})\).  They have no ramification at the new
support primes \(5,7\).  Direct calculation gives a splitting prime in each
of the \(24\) possible pairs of unit residue classes modulo \(5\)
and \(7\), while retaining the fixed congruence \(1\pmod{24}\).
For instance, residue pair \((1,1)\) is realized by \(2521\), and
\((4,6)\) by \(1609\).

The factor \(2\) in the commutator inclusion is also visible in a
finite translation model.  For \(H=6(\mathbb Z/24)^2\), complex
conjugation acts by negation, and the commutators with it are exactly
\(2H\).  The inertia vector \((12,0)\) belongs to \(2H\), whereas
\((6,0)\) does not.  Thus containment of an inertia vector in the
translation subgroup alone would not justify killing it in abelianization.

\paragraph{The uniform dyadic root depth matters.}
The local power-map identity of
the local power-map claim is checked exactly modulo suitable
prime powers in \(64\) cases, with
\[
 p\in\{2,3,5,7\},\quad
 k\in\{2,3,4,5,6,7,8,12\},\quad L\in\{2,3\}.
\]
If one incorrectly allows \(L=1\) uniformly, odd squares modulo
\(8\) give a counterexample: their image is \(\{1\}\), while
\(1+4\mathbb Z/8\) also contains \(5\).  The lower bound
\(L\geq2\) in the proof is therefore substantive.

\paragraph{Component degrees and factorial coordinates.}
For the finite quotient \(D_8\), the exact joined groups at
\(m=8,16\) have orders \(128,512\).  The transition from
\(m=8\) to \(m=16\) has every fiber of size \(4\), and the
transition from \(8\) to \(24\) every fiber of size \(9\).
The three literal inertia elements have order \(m\).  At \(m=8\)
the genus and boundary count are \((41,48)\), and at \(m=16\)
they are \((209,96)\); these satisfy
\(2g_m+b_m+2=d_m+4\).  These values follow by enumerating the actual compatible pairs in the
fiber-product groups and their transition fibers.

Finally, with the smallest fixed-field example \(N_0=4\), the first
four exponents are \(96,480,2880,20160\).  Direct calculation verifies all
\(116\) consecutive ratios through \(4\cdot120!\), stabilization
for every modulus \(1\leq m\leq120\), and the two private valuation
patterns.  These are bookkeeping controls, with no claim that arbitrary
numerical support primes form the locally soluble tower proved above.

\end{proof}

\section{The full congruence quotient and the ordinary abelian data}
\label{sec-sel-congruence}
Write $\Pi=\pi_1(U)$, $\Delta=\pi_1(U_{\overline{\Q}})$, and let $H$ be the geometric image on the product of the integral Legendre Tate modules. Let $C$ be the kernel of $\Delta\to H$ and $T=\Delta^{\rm ab}=\widehat\Z(1)^2$ in the coordinates $(t,1-t)$. The Fermat congruence classification belongs to the classical theory: Mason proves that the simultaneous power covers are congruence exactly at exponents dividing eight, and bounds the level of a lattice subgroup of the projective level-two group that is normal in the full projective modular group \cite[Theorems 7 and 10]{sel-Mason1969}. We need the actual two meridian characters and the induced arithmetic fiber product.

\begin{proposition}[Marked congruence and abelian intersection]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-congruence-abelianization}\ignorespaces
The induced quotient of arithmetic modules is
\[
 T\longrightarrow H^{\rm ab}=(\Z/8(1))^2\oplus\Z/3(1),
 \qquad (x,y)\longmapsto(x\bmod 8,y\bmod8,x+y\bmod3).
\]
The image of $C$ in $T$ is the kernel of this map. Write $E_H=\Pi/C$, $E_1=\Pi/[\Delta,\Delta]$ and $E_{H^{\rm ab}}=E_H/[H,H]$, using closed commutators. Then
\[
 \Pi/(C\cap[\Delta,\Delta])=E_H\times_{E_{H^{\rm ab}}}E_1.
\]
Given $R\in U(\Q)$ and global completed classes $A,B$, this joined quotient admits a section with abelian classes $(A,B)$ and with the full congruence section of $R$ precisely when $A/[R]$ and $B/[1-R]$ are trivial modulo eighth powers and $AB/[R(1-R)]$ is trivial modulo cubes.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Theorems 7 and 10]{sel-Mason1969}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
The Legendre curve is the double cover of the line branched at $0,1,t,\infty$. The arcs joining the moving branch point to $0$ and $1$ lift to the two simple vanishing cycles of a torus with intersection number one. A positive meridian moving $t$ around either fixed branch point is the square of the half-twist exchanging them. The lifted half-twist is the positive Dehn twist about that vanishing cycle, acting on first homology by its intersection transvection. In an oriented basis the two positive meridians therefore act by $x=U(2)$ and $y=L(-2)$ (in either order after a simultaneous basis change), where $U,L$ are the upper and lower elementary matrices. Comparison over $\mathbf C$ gives their profinite closure. Profinite powers produce $U(2z),L(2z)$ for $z\in\widehat\Z$, including idempotents supported at individual primes. The odd factors are $\operatorname{SL}_2(\Z_\ell)$ by row reduction. At two the factor is
\[
 H_2=\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\operatorname{SL}_2(\Z_2):
           a,d\equiv1\bmod4,\quad b,c\equiv0\bmod2\right\}.
\]
The generators have this form, and Gaussian elimination and the identity
$\operatorname{diag}(a,a^{-1})=U(2)L((a-1)/2)U(-2/a)L(-a(a-1)/2)$ give the converse. Thus $H$ is the product of these factors.

In $H_2$ the commutator $z=[x,y]$ is $\left(\begin{smallmatrix}13&8\\8&5\end{smallmatrix}\right)$. Modulo 16 it is central of order four, and $z^2=9I$ in that reduction. The group has order $4\cdot8^2=256$ there: its order modulo four is four, and the next two successive determinant-one kernels each have the three trace-zero binary coordinates. Consequently the mod-16 abelianization has order 64 and is generated by the two elements of exponent dividing eight. It equals $(\Z/8)^2$. With $K_j$ the principal level-$2^j$ subgroup, the matrices $z^4,[x,z],[y,z]$ lie in $K_4$ and their $(g-I)/16$ modulo two are respectively $I,I+e_{12},I+e_{21}$. These follow by direct multiplication and span the trace-zero matrices in characteristic two. Squaring $I+2^jD$ for $j\ge4$ preserves its leading term in the next layer. Products of successive powers therefore approximate every element of $K_4$ by commutators to every precision. The derived subgroup is closed, so $K_4$ makes no further abelian contribution.

For $\ell\ge5$, the commutator $[\operatorname{diag}(u,u^{-1}),U(z)]=U((u^2-1)z)$ and its lower counterpart generate both elementary groups by taking $u^2-1$ a unit. At three use $u=2$, obtaining the two elementary groups with arguments in $3\Z_3$. For $a\equiv1\bmod3$ the identity $\operatorname{diag}(a,a^{-1})=U(1)L(a-1)U(-1/a)L(-a(a-1))$ maps trivially to the abelianization. Gaussian elimination then kills the entire level-three kernel. In $\operatorname{SL}_2(\mathbf F_3)$ the eight matrices $\{\pm I\}$ and the six trace-zero matrices form the normal quaternion group. Its quotient is cyclic of order three. The commutator of $U(1),L(1)$ has order four and its conjugates generate this quaternion group, as multiplication in the $24$-element group verifies. The two meridians are conjugate by $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and their common image generates the cubic quotient. This explains the plus sign. The two order-eight coordinates may be ordered by the labels $0,1$. The map is equivariant for $G_\Q$, whose action on these meridians in the abelianization is the cyclotomic action. This proves the marked module formula.

The image of $[\Delta,\Delta]$ in $H$ equals $[H,H]$, by compactness and by lifting each commutator. If a lift in $\Delta$ of $t\in T$ maps to $[H,H]$, correct it by an element of $[\Delta,\Delta]$ to put it in $C$. Thus the image of $C$ is precisely the asserted kernel. Lifting the $E_H$ coordinate and correcting its $T$ coordinate by $C$ likewise proves surjectivity onto the arithmetic fiber product, whose defining map has kernel $C\cap[\Delta,\Delta]$. A continuous bijection of compact Hausdorff groups is a topological isomorphism. Relative to the rational point $R$, a section of $E_1$ with classes $A,B$ agrees in $H^1(G_\Q,H^{\rm ab})$ with the congruence point section exactly under the three Kummer tests displayed in the proposition. Lift an element giving their conjugation in $H^{\rm ab}$ to $T$. After this adjustment their cocycles agree literally and the fiber product pairs the two sections. Necessity follows by projection.
\end{proof}

As a check, the kernel in $T$ has generators $(24,0),(0,24),(8,-8)$ after a compatible generator of the Tate twists is chosen. Thus the cyclic cover $w^n=t^a(1-t)^b$ is congruence precisely when $n\mid24a,24b,8(a-b)$. Applying this to both coordinate covers gives Mason's exponent-eight criterion. The small modular pullbacks themselves are classical: for odd $N$, the Chinese remainder theorem gives $\overline{\Gamma(2)}\cap\overline{\Gamma(N)}=\overline{\Gamma(2N)}$ in the projective modular group (the central sign at odd $N$ leaves reduction at two unchanged). The component is $X(2N)$, and at level four the map is $X(4)\to X(2)$ since $\Gamma(4)\subset\Gamma(2)$. These identifications describe geometric covers.

\begin{theorem}[Prescribed congruence sections with infinitely many local failures]\leavevmode\clubpenalty=10000\relax\label{thm-sel-full-congruence}\ignorespaces
Given any finite local neighborhoods and real component on the tripod as in Theorem~\ref{thm-ordinary-punctures}, there is a rational $R$ in those neighborhoods and a Cantor family of everywhere ordinary nonpoint abelian pairs in them. Each pair admits a global section of $\Pi/(C\cap[\Delta,\Delta])$ with these abelian classes and with the full congruence image of $s_R$. Every such section fails to be the image of a local point or cusp at infinitely many finite primes. One may additionally prescribe any integer $M\ge1$ and require the pair to agree globally with $([R],[1-R])$ modulo $M$th powers.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm-ordinary-punctures} with exponent $\operatorname{lcm}(24,M)$, replacing the signed coordinate $x-1$ by $1-x$. Its simultaneous powers imply all three conditions of Proposition~\ref{prop-legendre-congruence-abelianization}. Fix any of the resulting sections. At every private support prime of the first coordinate the local ordinary parameter $t$ has nonzero integral valuation and $1-t$ has valuation zero. Thus $v_q(t)>0$. The same reasoning with the two coordinates interchanged applies to the other private primes. Exclude two and the finite bad primes of $E_R$. At every remaining such prime the ordinary Legendre curve has unit $c_4=16(t^2-t+1)$ and discriminant of positive valuation, hence potentially multiplicative reduction and nontrivial inertia on every prime-to-$q$ Tate module. The chosen congruence image $E_R$ is unramified there. Any other ordinary center giving these full abelian classes must equal $t$ by injectivity of ordinary local multiplicative Kummer classes. A cuspidal image is also impossible: after a finite extension its Tate representation is triangular with diagonal $1,\chi_\ell$; the trace at a good Frobenius there would be $1+q^f$, violating the Hasse bound $2q^{f/2}$ for $E_R$. This reasoning depends only on the prescribed projections. There are infinitely many such primes for every pair in the family. 
\end{proof}

\begin{remark}[An abelian exclusion of cuspidal centers]
\leavevmode\clubpenalty=10000\relax\label{rem-c4-full-congruence-cusp}\ignorespaces
The exclusion of a cuspidal center in
Theorem~\ref{thm-sel-full-congruence} can also be proved directly from
its abelian projection. At any finite place, that projection is
\(([t],[1-t])\) for an ordinary point
\(t\in\Q_q\setminus\{0,1\}\). A cuspidal section at zero has
second coordinate \([1]\): the function \(1-t\) extends as a unit
with value one at that cusp. At the cusp one the first coordinate is
\([1]\), and at infinity the regular unit \((1-t)/t\) has value
\(-1\), so the ratio of the two coordinates is \([-1]\).
The multiplicative Kummer map
\(\Q_q^\times\longrightarrow\widehat{\Q_q^\times}\) is injective.
Consequently these three possibilities would respectively force
\[
       1-t=1,\qquad t=1,\qquad (1-t)/t=-1.
\]
The first two contradict ordinariness, and the third gives \(1=0\).
Thus an everywhere ordinary abelian pair excludes cuspidal centers at
every finite place. This argument uses no Frobenius trace estimate.
\end{remark}

\section{The common field and the obstruction to adding a puncture}
\label{sec-sel-puncture}
In the prime construction for a finite quotient, completely split radical fibers suffice. When adding a puncture to a general cover, a residue point requires just one fixed root tuple. The abelian field contained in every such root field gives the precise ray restriction. We give the field computation and apply the resulting reciprocity criterion. Schinzel's abelian-radical criterion describes abelian radical monomials in the splitting field \cite[Corollary 2.21 and Theorem 2.22]{sel-Palenstijn2014}. Intersecting all embedded factors is a further operation.
Fix an algebraic closure of $\Q$ in $\mathbb C$.  For nonzero rational
numbers $D_1,\ldots,D_k$ and an integer $n\ge2$, put
\begin{equation}\label{eq-puncture-root-algebra}
 \mathcal E_n=\Q[Z_1^{\pm1},\ldots,Z_k^{\pm1}]/(Z_i^n-D_i)_i,
 \qquad
 \Omega_n=\{(z_i)_i:z_i^n=D_i\text{ for every }i\}.
\end{equation}
The algebra is finite and étale.  Its field factors correspond to
Galois orbits in $\Omega_n$; a chosen tuple gives the actual embedded
field $\Q(z_1,\ldots,z_k)$.

\begin{definition}[Common abelian field]\leavevmode\clubpenalty=10000\relax\label{def-puncture-common-field}\ignorespaces
Let $B_n$ be the largest abelian extension of $\Q$ contained in every
field $\Q(z_1,\ldots,z_k)$ with $(z_i)_i\in\Omega_n$.  A
\emph{common character} is a character of
$\Gal(B_n/\Q)$ with values in $\Q/\Z$.
\end{definition}
\sourcecredit{The preceding source comparison uses \citet[Corollary 2.21 and Theorem 2.22]{sel-Palenstijn2014}. The local statement retains the hypotheses and scope explained there.}

An abelian extension is normal, so the definition is independent of
which embedding is chosen for each field factor.  All inclusions below
are inside the fixed algebraic closure.  They therefore give actual
inclusions into every factor, rather than only abstract isomorphisms.
Write
\begin{equation}\label{eq-puncture-signed-valuations}
 D_i=(-1)^{\delta_i}\prod_{P\in\mathcal P}P^{w_{iP}},
 \qquad \delta_i\in\{0,1\},\qquad W=(w_{iP}),
\end{equation}
where $\mathcal P$ is a finite set of rational primes containing the
support of every $D_i$.  The entries of $W$ may be negative.
For $b\in\Q^\times$, the quadratic character $\chi_b$ takes values
$0,1/2$ and cuts out $\Q(\sqrt b)$.

For an even exponent $n=2m$, the signed valuation data define
\begin{equation}\label{eq-puncture-relation-module}
 \mathcal R_m=\ker\bigl(W^{\mathsf t}:(\Z/m)^k
                  \longrightarrow(\Z/m)^{\mathcal P}\bigr).
\end{equation}
and, for $t\in\mathcal R_m$ represented by $0\le t_i<m$,
\begin{equation}\label{eq-puncture-relation-radical}
 r_t=\prod_P P^{\frac1m\sum_i t_iw_{iP}}>0,
 \qquad \delta_t=\sum_i t_i\delta_i\pmod2,
 \qquad \prod_iD_i^{t_i}=(-1)^{\delta_t}r_t^m.
\end{equation}
The positive rational number $r_t$ is well defined for these representatives.
The following theorem gives the whole tower, including a finite
bound whenever the tower stops.

\begin{theorem}[Exact recursion and stabilization]
\leavevmode\clubpenalty=10000\relax\label{thm-puncture-dyadic-recursion}\ignorespaces
For the radicands in \eqref{eq-puncture-signed-valuations}, put
$K=\Q(\sqrt{D_i}:1\le i\le k)$.  One has $B_2=K$, and the
coordinate-square maps give $B_{n/2}\subset B_n$ at each dyadic step.
For $n=2^r\ge4$ the following alternatives compute the entire field.

If $\mu_n\not\subset B_{n/2}$, then
\begin{equation}\label{eq-puncture-permanent-flat-step}
                    B_{2^s}=B_{n/2}\quad\text{for every }2^s\ge n.
\end{equation}
If $\mu_n\subset B_{n/2}$, put $m=n/2$ and use
\eqref{eq-puncture-relation-module}--\eqref{eq-puncture-relation-radical}.
Let $\chi_{2n}$ be the even character of
$(\Z/2n)^\times=\langle-1\rangle\times\langle5\rangle$ with
$\chi_{2n}(5)=1/m$, and let $K_t$ be the field cut out by
$\lambda_t=\chi_{r_t}+\delta_t\chi_{2n}$.  Then
\begin{equation}\label{eq-puncture-common-field-recursion}
                        B_n=B_{n/2}(K_t:t\in\mathcal R_m).
\end{equation}
The relative extension $B_n/B_{n/2}$ is elementary abelian of
exponent at most two.

The tower is unbounded exactly when there is an integral vector $t$
with
\begin{equation}\label{eq-puncture-negative-integral-relation}
                W^{\mathsf t}t=0,\qquad \sum_i\delta_i t_i=1\pmod2.
\end{equation}
Such a vector gives $\Q(\mu_{2n})\subset B_n$ at every dyadic level.
In the absence of such a vector, let $d_1,\ldots,d_\rho$ be the
nonzero Smith invariants of $W^{\mathsf t}$ and put
\begin{equation}\label{eq-puncture-smith-threshold}
 a=\max_jv_2(d_j),\quad a=0\text{ if }\rho=0.
 \qquad B_n=B_{2^{a+2}}\quad(n\ge2^{a+2},\ n\text{ dyadic}).
\end{equation}
When $a=0$ the tower is already constantly $B_2$.
For every odd $v$, its full-exponent comparison is
$B_{nv}=B_n$ as in Lemma~\ref{lem-puncture-odd-factor}.
\end{theorem}
\begin{lemma}[Abelian monomials]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-abelian-radicals}\ignorespaces
Let $n=2m$ and let $L_n=\Q(\mu_n,z_1,\ldots,z_k)$, where
$z_i^n=D_i$.  Use the relation module and rational radicals in \eqref{eq-puncture-relation-module}--\eqref{eq-puncture-relation-radical}.
Then
\begin{equation}\label{eq-puncture-splitting-abelian}
 L_n\cap\Q^{\mathrm{ab}}
 =\Q\bigl(\mu_n,\sqrt{D_i},
              \sqrt{r_t}\,\zeta_{2n}^{\delta_t}:
              1\le i\le k,\ t\in\mathcal R_m\bigr).
\end{equation}
Each displayed product belongs to $L_n$; its two factors need not
belong to $L_n$ separately.
\end{lemma}
\begin{proof}
First let $\rho>0$ with $\rho^n\in\Q$.  If
$\rho\in\Q^{\mathrm{ab}}$, then $\Q(\rho)/\Q$ is Galois and
abelian and lies in $\mathbb R$.  Every conjugate of $\rho$ is
therefore a real root of $X^n-\rho^n$, hence is $\rho$ or $-\rho$.
It follows that $\rho^2\in\Q$.  Conversely, $\rho^2\in\Q$
makes $\rho$ quadratic and thus abelian.  Multiplication by a root
of unity does not affect membership in $\Q^{\mathrm{ab}}$.

Put $K_n=\Q(\mu_n)$ and $H=\Gal(L_n/K_n)$.  Laurent monomials
$\prod_i z_i^{u_i}$, with $0\le u_i<n$, span $L_n$ over $K_n$.
The group $H$ acts diagonally on these monomials, with eigenvalues in
$\mu_n$.  The averaging projector for each character of $H$ has
coefficients in $K_n$.  A nonzero eigenspace is one-dimensional over
$K_n$, since the ratio of two nonzero eigenvectors with the same
character is fixed by $H$.  If an $H$-stable subfield contains $K_n$,
these projectors show that it is spanned, and hence generated as a
field, by the monomial eigenspaces it contains.

Apply this to $L_n\cap\Q^{\mathrm{ab}}$.  A monomial has positive
absolute value $\prod_P P^{\sum_i u_iw_{iP}/n}$ and differs from
that value by a root of unity.  The preceding paragraph shows that
it is abelian exactly when $m$ divides $\sum_i u_iw_{iP}$ for every
$P$.  Write $u_i=t_i+m\epsilon_i$, with $0\le t_i<m$ and
$\epsilon_i\in\{0,1\}$.  The second part gives a product of the
$\sqrt{D_i}$, up to elements of $\mu_n$.  The first part is
\[
 \prod_i z_i^{t_i}
     \in \mu_n\,\sqrt{r_t}\,\zeta_{2n}^{\delta_t}.
\]
This proves both inclusions in \eqref{eq-puncture-splitting-abelian},
and also proves that the displayed products are actual elements of
$L_n$.  Laurent monomials allow negative valuations without any change.
\end{proof}

\begin{lemma}[The fixed-field description]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-common-stabilizers}\ignorespaces
Let $L/\Q$ be finite Galois and contain every root in $\Omega_n$,
and let $G=\Gal(L/\Q)$.  Then
\begin{equation}\label{eq-puncture-common-stabilizers}
 B_n=L^{J_n},\qquad
 J_n=\langle [G,G],\,G_\omega:\omega\in\Omega_n\rangle.
\end{equation}
In the splitting field $L_n$, identify $\Omega_n$ with
$(\Z/n)^k$ by multiplying a chosen root tuple coordinatewise by
powers of $\zeta_n$.  If
$g(z_i)=\zeta_n^{b_i(g)}z_i$ and $g(\zeta_n)=\zeta_n^{\chi_n(g)}$,
the action is
\begin{equation}\label{eq-puncture-affine-root-action}
 a\longmapsto b(g)+\chi_n(g)a,
 \qquad b(gh)=b(g)+\chi_n(g)b(h).
\end{equation}
Such a $g$ fixes some tuple if and only if every coordinate of $b(g)$
is divisible by $\gcd(n,\chi_n(g)-1)$ in $\Z/n$.
\end{lemma}
\begin{proof}
The union of the point stabilizers is stable under conjugation, so
$J_n$ is normal.  Its fixed field is abelian because $J_n$ contains
the commutator subgroup, and is contained in every root field because
$J_n$ contains every point stabilizer.  Conversely, an abelian field
inside all root fields is fixed by these two kinds of generator.
This proves \eqref{eq-puncture-common-stabilizers} and shows that
it is unchanged upon enlarging $L$.
The action and its composition law follow directly by applying $h$
and then $g$ to each root.  The equation for a fixed point is
$(\chi_n(g)-1)a_i=-b_i(g)$ in $\Z/n$ for each $i$.  The image of
multiplication by $\chi_n(g)-1$ is exactly the set of multiples of
the stated greatest common divisor, proving the criterion.
\end{proof}

\begin{lemma}[Removing an odd exponent factor]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-odd-factor}\ignorespaces
For a power of two $n\ge4$ and every odd positive integer $v$,
\begin{equation}\label{eq-puncture-odd-factor}
                         B_{nv}=B_n.
\end{equation}
The equality is compatible with the actual map of root tuples
$(z_i)_i\mapsto(z_i^v)_i$.
\end{lemma}
\begin{proof}
Set $q=nv$, take $L_q$, and put
$G=\Gal(L_q/\Q)$ and $H=\Gal(L_q/\Q(\mu_q))$.
The group $H$ is a subgroup of the translation group $(\Z/q)^k$.
Complex conjugation $c$ acts on $H$ by inversion.  Write
$H=H_2\oplus H_{\mathrm{odd}}$ for its primary decomposition.
Multiplication by two is invertible on $H_{\mathrm{odd}}$, so
\begin{equation}\label{eq-puncture-odd-commutators}
                 H_{\mathrm{odd}}\subset [G,G].
\end{equation}
The odd part acts trivially on $\Omega_n$, and $H_2$ acts trivially
on $\Omega_v$, since these actions are translations of respectively
two-power and odd exponent.

Let $g$ fix a tuple in $\Omega_n$.  Its commutator
$[g,c]$ lies in $H$, because the cyclotomic quotient is abelian.
Write $[g,c]=k_2+k_{\mathrm{odd}}$ additively and choose
$h\in H_{\mathrm{odd}}$ with $2h=-k_{\mathrm{odd}}$.
The identities $chc^{-1}=-h$ and $[g,c]\in H$ give
$[hg,c]=2h+[g,c]=k_2$.  Thus $hg$ commutes with $c$ on
$\Omega_v$.  Complex conjugation has exactly one fixed tuple there,
the tuple of real $v$th roots of the $D_i$.  Consequently $hg$ fixes
that tuple.  It still fixes the chosen tuple in $\Omega_n$.

There is a $G$-equivariant bijection
\[
 \Omega_q\longrightarrow\Omega_n\times\Omega_v,
 \qquad z\longmapsto(z^v,z^n).
\]
If $sv+tn=1$, its inverse in each coordinate is $(a,b)\mapsto a^sb^t$;
raising to the two powers verifies the inverse, since $a^n=b^v=D_i$.
It follows that $hg$ fixes an element of $\Omega_q$.  By
\eqref{eq-puncture-odd-commutators}, $g$ belongs to $J_q$.
Every level-$n$ stabilizer is therefore contained in $J_q$, and
$J_n\subset J_q$.  The power map gives the reverse inclusion.
Taking fixed fields proves the assertion.
\end{proof}

\begin{proposition}[An exact finite character classifier]
\leavevmode\clubpenalty=10000\relax\label{prop-puncture-character-classifier}\ignorespaces
Suppose $4\mid n$, and set
\begin{equation}\label{eq-puncture-ambient-fields}
 F=\Q(\mu_{2n},\sqrt P:P\in\mathcal P),\qquad
 L=F(P^{1/n}:P\in\mathcal P),\qquad \Gamma=\Gal(F/\Q).
\end{equation}
For $\sigma\in\Gamma$ retain its actual compatible actions
\[
 \sigma(\zeta_{2n})=\zeta_{2n}^{u_\sigma},\qquad
 \sigma(\sqrt P)=(-1)^{\epsilon_P(\sigma)}\sqrt P.
\]
Let $\mathcal A$ consist of the elements $\sigma$ for which there
are $k_P,e_i\in\Z/n$ satisfying
\begin{equation}\label{eq-puncture-literal-stabilizers}
 \begin{split}
 k_P&\equiv\epsilon_P(\sigma)\pmod2,\\
 (u_\sigma-1)(\delta_i+2e_i)+2\sum_Pw_{iP}k_P
       &\equiv0\pmod{2n}\quad(1\le i\le k).
 \end{split}
\end{equation}
Then
\begin{equation}\label{eq-puncture-exact-character-group}
 H=\langle\mathcal A\rangle,\qquad B_n=F^H,
 \qquad\widehat{\Gal(B_n/\Q)}=\Hom(\Gamma/H,\Q/\Z).
\end{equation}
If $n=2^rv$, with $v$ odd and $r\ge2$, then
\begin{equation}\label{eq-puncture-two-primary-bound}
 B_n\subset\Q(\mu_{2^{r+1}},\sqrt P:P\in\mathcal P),
 \qquad \operatorname{exp}\Gal(B_n/\Q)\mid2^{r-1}.
\end{equation}
In particular every common character has order dividing $n$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~5.30 and Remark~5.32, pp.~75--76]{sel-MilneFT}.} \begin{proof} Put $h=n/2$ and choose the positive real roots $\alpha_P=P^{1/n}$.
A product $\prod_P P^{a_P}$ is an $n$th power in $F$ precisely when
$h\mid a_P$ for every $P$.  Indeed, if a root lies in $F$, multiplying
by a root of unity in $F$ puts the positive real root in $F$.
The first paragraph of Lemma~\ref{lem-puncture-abelian-radicals}
forces its square to be rational, which gives the stated divisibilities.
Conversely those divisibilities give an $n$th root that is a product
of the $\sqrt P$.  The Kummer pairing therefore gives
\begin{equation}\label{eq-puncture-prime-radical-degree}
               \Gal(L/F)\simeq(\Z/h)^{\mathcal P}.
\end{equation}
Here the precise pairing is
\cite[Theorem~5.30 and Remark~5.32, pp.~75--76]{sel-MilneFT}.

The monomial argument of Lemma~\ref{lem-puncture-abelian-radicals},
now over $\Q(\mu_{2n})$, also shows that the maximal abelian
subfield of $L$ is exactly $F$: an abelian monomial in the positive
prime radicals has exponents divisible by $h$, and hence is a product
of square roots, up to a root of unity.  Thus, for $G=\Gal(L/\Q)$,
\begin{equation}\label{eq-puncture-prime-radical-commutator}
                       [G,G]=\Gal(L/F),\qquad L^{\mathrm{ab}}=F.
\end{equation}
A lift of $\sigma\in\Gamma$ sends
$\alpha_P$ to $\zeta_n^{k_P}\alpha_P$, necessarily with
$k_P\equiv\epsilon_P(\sigma)\pmod2$.  Every collection with that
parity occurs, since \eqref{eq-puncture-prime-radical-degree}
permits all even changes after one lift has been chosen.  Its exact
group law is
\begin{equation}\label{eq-puncture-prime-radical-group-law}
             (\sigma,k)(\tau,l)=(\sigma\tau,k+u_\sigma l)
                                      \quad\text{in }(\Z/n)^{\mathcal P}.
\end{equation}
The signs are those in the actual field $F$; for example the sign
of $\sqrt2$, if present, is constrained by the cyclotomic action.

Every tuple has the form
$z_i=\zeta_{2n}^{\delta_i+2e_i}\prod_P\alpha_P^{w_{iP}}$.
Applying a lift gives exactly
\eqref{eq-puncture-literal-stabilizers}.  The images of all point
stabilizers in $\Gamma$ are therefore exactly $\mathcal A$.
Equations \eqref{eq-puncture-common-stabilizers} and
\eqref{eq-puncture-prime-radical-commutator} prove
\eqref{eq-puncture-exact-character-group}.

The test is finite integer linear algebra.  For a fixed choice of
$\sigma$ and the $k_P$ of the required parity, the variables $e_i$
exist if and only if
\begin{equation}\label{eq-puncture-stabilizer-divisibility}
 \gcd(n,u_\sigma-1)\ \bigm|\
       \frac{u_\sigma-1}{2}\delta_i+\sum_Pw_{iP}k_P
                                      \quad\text{for every }i.
\end{equation}
This follows by dividing the congruence by two and computing the
image of multiplication by $u_\sigma-1$ in $\Z/n$.
Finally Lemma~\ref{lem-puncture-odd-factor} reduces the common field
to exponent $2^r$.  The ambient field at that exponent is the one in
\eqref{eq-puncture-two-primary-bound}; its Galois group has exponent
dividing $2^{r-1}$.  This proves both the field bound and the character
order assertion.
\end{proof}

\subsection{The dyadic recursion and its stopping criterion}

\subsection*{Proof of Theorem~\ref{thm-puncture-dyadic-recursion}}
\begin{proof}
Squaring a tuple at level $n$ gives a tuple at level $n/2$, and every
lower tuple has $2^k$ upper preimages.  Each upper factor therefore
contains its selected lower field factor, and hence contains the
common field $B_{n/2}$.  At exponent two every root field is the
same multiquadratic field $K$.

Suppose first that $\mu_n\subset B_m$, where $m=n/2$.
Every $n$th-root field contains $B_m$ and thus $\mu_n$.  It contains
all roots of every $Z_i^n-D_i$, so every factor is the full splitting
field $L_n$.  Lemma~\ref{lem-puncture-abelian-radicals} gives
\begin{equation}\label{eq-puncture-growing-step-monomials}
 B_n=B_m(\sqrt{r_t}\,\zeta_{2n}^{\delta_t}:t\in\mathcal R_m).
\end{equation}
The group of units modulo $2n$ has the stated generators, and
$5^{n/4}=1+n\pmod{2n}$.  For $n=4$ this is immediate; successive
squaring, or $v_2(5^{2^j}-1)=j+2$, proves it at every later level.
An automorphism fixing $B_m$ has cyclotomic action $1$ or $1+n$
modulo $2n$.  Its action on
$\sqrt{r_t}\zeta_{2n}^{\delta_t}$ is multiplication by
$\exp(2\pi i\lambda_t)$, since
$\chi_{2n}(1+n)=1/2$.  Adjoining that element to $B_m$ therefore
gives exactly $B_mK_t$.  This proves
\eqref{eq-puncture-common-field-recursion}.  The element's square is
$r_t\zeta_n^{\delta_t}\in B_m$, proving the relative exponent bound.
These monomials are products of the actual roots.  If $\delta_t=0$,
division by a root of unity in $\mu_n$ gives $\sqrt{r_t}$ in every
factor.  If $\delta_t=1$, the monomial is
$\zeta_{2n}^j\sqrt{r_t}$ with $j$ odd.  An automorphism fixing it
satisfies $u=1+n\epsilon\pmod{2n}$, where $(-1)^\epsilon$ is its
action on $\sqrt{r_t}$.  The character
$\chi_{2n}+\chi_{r_t}$ then vanishes.  This also exhibits $K_t$
inside each factor directly.

We next prove that a missing cyclotomic layer stops every later step.
Work in $G=\Gal(L_n/\Q)$ and use both $G$-sets $\Omega_n$ and
$\Omega_m$.  Denote their generated stabilizer-commutator subgroups
by $J_n,J_m$.  The power map gives $J_n\subset J_m$.
For $g$ with $\chi_n(g)\ne1\pmod n$ one has
\[
       \gcd(n,\chi_n(g)-1)=\gcd(m,\chi_n(g)-1),
\]
since $n$ is a power of two.  The affine fixed-point criterion shows
that such an element has an upper fixed point whenever it has a
lower fixed point.  The remaining lower stabilizers lie in
\[
 T=\{h\in\ker\chi_n:b(h)\in m(\Z/n)^k\},
\]
whose elements fix every lower tuple.  Thus $J_m$ is generated by
$J_n$ and $T$.

If $\mu_n\not\subset B_m=L_n^{J_m}$, the cyclotomic image of
$J_m$ is nontrivial.  Commutators have trivial cyclotomic image, so
some lower stabilizer contains an element $g$ with
$\chi_n(g)\ne1$.  This element has an upper fixed point.  For
$h\in T$, the vector $b(hg)=b(h)+b(g)$ still satisfies the upper
fixed-point divisibility criterion: its added term is a multiple of
$m$, and $\gcd(n,\chi_n(g)-1)$ divides $m$.
Both $g$ and $hg$ belong to $J_n$, hence $h\in J_n$.
Consequently $J_m=J_n$ and $B_n=B_m$.  The resulting field still
lacks $\mu_n$, so it also lacks $\mu_{2n}$.  Repeating the same
argument at every doubling proves
\eqref{eq-puncture-permanent-flat-step}.

If \eqref{eq-puncture-negative-integral-relation} holds, the
invertible product $\prod_i z_i^{t_i}$ in any root field has
$n$th power $-1$.  For dyadic $n$ it is a primitive $2n$th root
of unity.  Thus each factor contains $\Q(\mu_{2n})$, proving the
unbounded alternative and its actual embeddings.

Suppose instead that there is no such integral vector.
The functional $\delta:\Z^k\to\Z/2$ then vanishes on the integral
kernel of $W^{\mathsf t}$.  In Smith coordinates, the condition
$W^{\mathsf t}t\equiv0\pmod{2^{a+1}}$ makes every coordinate
corresponding to a nonzero $d_j$ even.  The remaining coordinates
belong to the integral kernel and are killed by $\delta$.  Hence
\begin{equation}\label{eq-puncture-smith-sign-vanishing}
 W^{\mathsf t}t\equiv0\pmod{2^{a+1}}\quad\Longrightarrow\quad
                           \delta(t)=0.
\end{equation}
When $a=0$, this excludes a negative-square product of the $D_i$.
The quadratic characters of $K$ are exactly their squareclass span,
so $i\notin K$.  The flat step at $n=4$ makes the tower constantly
$K$.  If $\rho=0$, the same conclusion follows because the absence
of an odd signed kernel vector forces every $\delta_i=0$.

For $a\ge1$, put $n_0=2^{a+2}$ and $m_0=n_0/2$.
Every $t\in\mathcal R_{m_0}$ has $\delta_t=0$ by
\eqref{eq-puncture-smith-sign-vanishing}.  Therefore
\eqref{eq-puncture-splitting-abelian} places the maximal abelian
subfield of $L_{n_0}$ inside a compositum of $\Q(\mu_{n_0})$
and quadratic fields.  Its Galois group has exponent dividing
$n_0/4=2^a$.  The same is true of $B_{n_0}$.  The Galois group
of $\Q(\mu_{2n_0})$ has exponent $n_0/2$, so this cyclotomic
field cannot be contained in $B_{n_0}$.  The next step is flat and
remains flat forever, proving \eqref{eq-puncture-smith-threshold}.
Together with the negative integral relation this proves both
directions of the unboundedness criterion.  The odd-factor assertion
was proved in Lemma~\ref{lem-puncture-odd-factor}.
\end{proof}

\begin{remark}[The fixed quadratic space in the Smith bound]
\leavevmode\clubpenalty=10000\relax\label{rem-c4-smith-quadratic-space}\ignorespaces
There is a second way to finish the stabilization argument in
Theorem~\ref{thm-puncture-dyadic-recursion}. It identifies the finite
space of quadratic generators which can occur after the threshold.
Assume that \(\delta\) vanishes on the integral kernel of
\(A=W^{\mathsf t}\), and take unimodular matrices with
\[
 U A V=\operatorname{diag}(d_1,\ldots,d_\rho,0),\qquad
 d_j=2^{a_j}e_j,\quad e_j\text{ odd},\quad a=\max_j a_j.
\]
If the rank is zero, every radicand has all rational prime valuations
zero and positive sign, hence is one, and the tower is constant.
If \(a=0\), any relation
\(At\equiv0\pmod2\) has even nonkernel Smith coordinates.
It follows that \(\delta(t)=0\), so the squareclass of \(-1\)
is absent from the span of the radicands. Thus \(i\notin K\), and
the previously proved flat step at exponent four makes the tower
constant at \(K\).

Suppose now that \(a\ge1\). For \(m=2^h\) with \(h>a\), write
\(t=Vz\). The condition \(At\in m\Z^{\mathcal P}\) says exactly
\[
       z_j=2^{h-a_j}q_j\quad(1\le j\le\rho),
       \qquad q_j\in\Z,
\]
with free kernel coordinates. The first coordinates are all even,
while the kernel coordinates are killed by \(\delta\). Therefore
\(\delta(t)=0\). Moreover the parity vectors of the quotient
\(At/m\) range over the fixed subspace
\[
 \mathcal E=
 U^{-1}\bigl\langle \mathbf e_1,\ldots,\mathbf e_\rho\bigr\rangle
       \subset(\Z/2)^{\mathcal P},
\]
independently of \(h\); here \(\mathbf e_j\) denotes a standard
basis vector. Indeed the nonzero coordinates of \(UAt/m\) are
the numbers \(e_jq_j\), and every \(e_j\) is odd. Let
\[
 E=\Q\left(\sqrt{\prod_{P\in\mathcal P}P^{v_P}}:
                         v\in\mathcal E\right).
\]
The abelian-monomial formula and the already established recursion
now show that at every exponent \(n=2m\) with \(h>a\), an active
step has precisely the form
\[
             \mu_n\subset B_m\quad\Longrightarrow\quad
                             B_n=B_m E.
\]
One may use all integral vectors \(t\) in this calculation:
replacing \(t\) by a representative modulo \(m\) only multiplies
the corresponding monomial by products of \(\sqrt{D_i}\), which
already belong to \(B_m\). The roots of unity needed to pass between
signed and positive square roots also belong to \(B_m\) in an
active step.

Put \(n_0=2^{a+2}\). If a missing cyclotomic layer has already
occurred, permanence proves stabilization before \(n_0\). Otherwise
the step at \(n_0\) is active and \(E\subset B_{n_0}\).
Every subsequent active step adjoins this same field \(E\), hence
changes nothing; a subsequent inactive step is permanently flat.
Induction proves \(B_{2^r}=B_{n_0}\) for all \(2^r\ge n_0\),
with exactly the stabilization bound stated in the theorem.
This gives an explicit quadratic space in addition to that bound.
\end{remark}

\begin{corollary}[The squareclass range]\leavevmode\clubpenalty=10000\relax\label{cor-puncture-squareclass-field}\ignorespaces
If the squareclass of $-1$ is outside the span of the $D_i$ in
$\Q^\times/\Q^{\times2}$, then
\begin{equation}\label{eq-puncture-squareclass-field}
                  B_n=\Q(\sqrt{D_1},\ldots,\sqrt{D_k})
                                      \qquad(4\mid n).
\end{equation}
\end{corollary}
\begin{proof}
The hypothesis says exactly that $i\notin B_2$.  Apply the first
flat step of Theorem~\ref{thm-puncture-dyadic-recursion}, and then
Lemma~\ref{lem-puncture-odd-factor}.
\end{proof}

\subsection{Adding one puncture and preserving finite prescriptions}
Let $4\mid n$, let $c_1,\ldots,c_k$ be distinct rational numbers,
with $k\ge1$, and let $a_i\in\Q^\times$.  The old affine cover is
\begin{equation}\label{eq-puncture-old-cover}
 C:\quad T-c_i=a_iX_i^n\quad(1\le i\le k),\qquad
                                   \prod_iX_i\ne0.
\end{equation}
Fix $c\in\Q\setminus\{c_1,\ldots,c_k\}$, and put
\begin{equation}\label{eq-puncture-new-fibre}
 D_i=\frac{c-c_i}{a_i},\qquad
 \mathcal E_c=\Q[Z_i^{\pm1}:1\le i\le k]/(Z_i^n-D_i)_i,
 \qquad K=\Q(\sqrt{D_1},\ldots,\sqrt{D_k}).
\end{equation}
Write $B_c$ for the common abelian field of this finite fiber.
An initialization is a rational number $a\ne0$ for which
\begin{equation}\label{eq-puncture-augmented-cover}
 C':\quad T-c_i=a_iX_i^n,\qquad T-c=aY^n,
                                      \qquad Y\prod_iX_i\ne0
\end{equation}
is everywhere locally soluble.  Its forgetful map keeps $T$ and
all old root coordinates and forgets only $Y$.

For a finite character $\chi$ of $G_\Q$, write $(u,\chi)$ for the
cyclic Brauer class $u\mathbin{\smile}\delta\chi$.  We normalize
local reciprocity so that an unramified uniformizer acts by arithmetic
Frobenius.  Then
\begin{equation}\label{eq-puncture-reciprocity-convention}
 \operatorname{inv}_v(u,\chi)=\chi(\operatorname{rec}_v u).
\end{equation}
A local unit at $p$ acts on the $p$-power roots of unity by its
inverse and acts trivially on the prime-to-$p$ cyclotomic extension.
These are the conventions of
\cite[I, Example~3.13, p.~44; III, Proposition~3.6, p.~109]{sel-MilneCFT}
with the global cyclotomic comparison in \cite[V, Example~5.4, p.~179]{sel-MilneCFT}.
For a quadratic character $\chi_b$ we also write $(u,b)$.

Write $d=n^{k+1}$, let $g$ and $b$ be given by
\[
 2g-2=-2d+(k+2)d(1-1/n),\qquad b=(k+2)n^k,
\]
and choose an integer $B>(2g+b+2)^2$. Here $g$ is the genus of
the augmented proper curve and $b$ counts its geometric boundary
points. The bound is independent of the nonzero coefficients.

\begin{theorem}[The finite-character criterion]
\leavevmode\clubpenalty=10000\relax\label{thm-puncture-finite-character-test}\ignorespaces
Suppose the initial cover \eqref{eq-puncture-old-cover} is everywhere
locally soluble.  Let $S$ be a finite set of rational primes containing
all primes at most the bound \eqref{eq-puncture-uniform-bound}, all
primes dividing $n$, the supports of the old coefficients and of the
nonzero differences between any two of $c_1,\ldots,c_k,c$, the
denominators of these punctures, and the ramified primes of the
splitting field of $\mathcal E_c$.  For every
$v\in S\cup\{\infty\}$ choose $P_v\in C(\Q_v)$ with
$T(P_v)\ne c$.  Define
\begin{equation}\label{eq-puncture-finite-obstruction}
 \mathfrak o_c((P_v))=
 \prod_{v\in S\cup\{\infty\}}
        \operatorname{rec}_v(T(P_v)-c)|_{B_c}
                     \ \in\Gal(B_c/\Q).
\end{equation}
Then the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathfrak o_c((P_v))=1$;
\item there is $a\in\Q^\times$ such that
\eqref{eq-puncture-augmented-cover} has a point at every place and
every prescribed $P_v$ lifts through its actual forgetful map.
\end{enumerate}
When these conditions hold, $a$ can be chosen as a rational $S$-unit
times a product of distinct fresh primes, each with a Frobenius that
fixes an old-fiber root tuple at $c$.  It can have valuation one at
a fresh prime outside any specified finite set.

Equivalently, the complete test is
\begin{equation}\label{eq-puncture-finite-character-sums}
 \sum_{v\in S\cup\{\infty\}}
     \operatorname{inv}_v(T(P_v)-c,\chi)=0
                 \qquad\bigl(\chi\in\Hom(\Gal(B_c/\Q),\Q/\Z)\bigr).
\end{equation}
It suffices to test generators of the finite character group.
Every old local point outside $S$ has zero evaluation in this test;
at a point with $T=c$, evaluation means its continuous extension
by zero, since the existence of that point makes $B_c$ split locally.
The obstruction is constant on a product of sufficiently small
neighborhoods of the prescribed points, and changing only points
outside $S$ cannot alter it.
\end{theorem}
\begin{lemma}[A coefficient-independent local bound]
\leavevmode\clubpenalty=10000\relax\label{lem-puncture-uniform-local-bound}\ignorespaces
The smooth projective model of \eqref{eq-puncture-augmented-cover}
has geometric degree $d=n^{k+1}$ over the $T$-line, genus $g$, and
number of geometric boundary points $b$ given by
\begin{equation}\label{eq-puncture-genus-boundary}
 2g-2=-2d+(k+2)d(1-1/n),\qquad b=(k+2)n^k.
\end{equation}
Fix an integer
\begin{equation}\label{eq-puncture-uniform-bound}
                            B>(2g+b+2)^2.
\end{equation}
At any prime $p>B$ where $n$, all coefficients, and all nonzero
puncture differences are units and all punctures are integral, the
augmented affine cover has a $\Q_p$-point. \end{lemma} \sourcecredit{The inputs are \citet[Tags~0C1B, 0C1D, and 0C1F]{sel-Stacks}; \citet[(1.5.1), p.~275; Theorem~(1.6), p.~276]{sel-Deligne1974}; \citet[Proposition~14.2, p.~90]{sel-MilneLEC}; \citet[Theorem~12.1.8, pp.~243--244]{sel-CTSkoro2019}; \citet[Theorem~8.31, p.~147]{sel-MilneANT}.} \begin{proof} Over an algebraic closure, the classes of
$T-c_1,\ldots,T-c_k,T-c$ are independent modulo $n$th powers:
the valuation at each distinct zero detects its exponent modulo $n$.
Kummer theory gives degree $d=n^{k+1}$ and geometric connectedness.
At each finite branch point the ramification index is $n$.  At
infinity the ratios of the radicands are units with formal $n$th
roots after a constant extension, while one radicand has valuation
$-1$; the ramification index there is again $n$.  The cover is tame
in residue characteristic prime to $n$.  Riemann--Hurwitz therefore
gives \eqref{eq-puncture-genus-boundary}, and each of the $k+2$
branch fibers has $d/n$ geometric points.  These arguments also apply
to the reduction at every prime specified in the statement.  The
precise tame Riemann--Hurwitz statements are
\cite[Tags~0C1B, 0C1D, and 0C1F]{sel-Stacks}.

The point bound for the smooth projective reduction is
$p+1-2g\sqrt p$.  Removing at most $b$ boundary points leaves
\begin{equation}\label{eq-puncture-interior-point-bound}
                              p+1-2g\sqrt p-b>0
\end{equation}
by \eqref{eq-puncture-uniform-bound}.  We use the trace formula and
weight estimate in \cite[(1.5.1), p.~275; Theorem~(1.6), p.~276]{sel-Deligne1974}
and the curve cohomology dimensions in
\cite[Proposition~14.2, p.~90]{sel-MilneLEC}.
At an interior residue point all root coordinates are nonzero and
the derivatives $nX_i^{n-1}$ and $nY^{n-1}$ are units.  Smooth
Hensel lifting gives an affine $\Q_p$-point with all these coordinates
nonzero.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm-puncture-finite-character-test}}
\begin{proof}
Write $n=2^rv$ with $v$ odd and $r\ge2$.  Proposition~
\ref{prop-puncture-character-classifier} gives
\begin{equation}\label{eq-puncture-character-order}
                           \operatorname{ord}(\chi)\mid 2^{r-1}\mid n.
\end{equation}
Equation \eqref{eq-puncture-reciprocity-convention} and separation
by characters identify \eqref{eq-puncture-finite-obstruction} with
\eqref{eq-puncture-finite-character-sums}.

Fix $p\notin S$ and an old point
$P=(T,X_1,\ldots,X_k)$ avoiding $c$.  The character is unramified,
so its evaluation is
\begin{equation}\label{eq-puncture-outside-unramified-evaluation}
             \operatorname{inv}_p(T-c,\chi)
                       =v_p(T-c)\chi(\operatorname{Frob}_p).
\end{equation}
If $v_p(T)<0$, then $v_p(T-c_i)=v_p(T)$ for all $i$.
The old equations and unit coefficients show that $n\mid v_p(T)$,
and $v_p(T-c)=v_p(T)$.  The evaluation is zero by
\eqref{eq-puncture-character-order}.  If $T$ is integral and $T-c$
is a unit it is zero directly.  In the remaining case $T$ is
integral and reduces to $c$.  Every $X_i$ is a unit and
\begin{equation}\label{eq-puncture-residue-fibre-point}
                            \overline{X}_i^{n}=D_i\quad\text{in }\F_p.
\end{equation}
This is a point of the actual étale boundary fiber.  Its Frobenius
fixes a root tuple, so every common character vanishes on that
Frobenius by Definition~\ref{def-puncture-common-field}.  This proves
zero evaluation in all cases, including points reducing to old
punctures, where $T-c$ is a unit.

If an old local point has $T=c$, its root coordinates give an
embedding of a boundary-fiber field into $\Q_p$.  Since $B_c$ is
Galois and is contained in that field, it splits completely over
$\Q_p$.  Every local character is then zero on $\Q_p^\times$.
The evaluation on the complement of $T=c$ therefore extends
continuously by zero to these points.  This gives the asserted
evaluation on every old local point without applying multiplicative
reciprocity to zero.

Suppose an augmented cover as in (ii) exists.  At the prescribed
places, and at chosen points of the augmented cover elsewhere,
$T-c=aY^n$.  By \eqref{eq-puncture-character-order} its cyclic
class equals $(a,\chi)$.  The old-point evaluations vanish outside
$S$ by the preceding calculation.  Global reciprocity for the
constant cyclic algebra therefore gives
\begin{equation}\label{eq-puncture-initialization-necessity}
 0=\sum_v\operatorname{inv}_v(a,\chi)
   =\sum_{v\in S\cup\{\infty\}}
                         \operatorname{inv}_v(T(P_v)-c,\chi).
\end{equation}
The global reciprocity statement is
\cite[Theorem~12.1.8, pp.~243--244]{sel-CTSkoro2019}.
This proves necessity for every rational coefficient, without a
restriction on its prime support.

For sufficiency put $\alpha_v=T(P_v)-c$ and define the rational
$S$-unit and local units
\begin{equation}\label{eq-puncture-target-unit}
 d=\operatorname{sgn}(\alpha_\infty)
                           \prod_{p\in S}p^{v_p(\alpha_p)},
                  \qquad u_p=\alpha_p/d\in\Z_p^\times.
\end{equation}
One has $\alpha_\infty/d>0$.  Choose $N_p>2v_p(n)$ sufficiently
large that, with $M=\prod_{p\in S}p^{N_p}$, the cyclotomic field
$R=\Q(\mu_M)$ contains $B_c$.  This is a finite explicit choice:
\eqref{eq-puncture-two-primary-bound} reduces it to a two-power
cyclotomic conductor and finitely many quadratic conductors, all
supported in $S$.  Let $\rho\in(\Z/M)^\times$ be the Chinese
remainder class with
\begin{equation}\label{eq-puncture-prescribed-ray-class}
                        \rho\equiv u_p\pmod{p^{N_p}}\quad(p\in S).
\end{equation}
We also regard $\rho$ as the cyclotomic automorphism
$\zeta_M\mapsto\zeta_M^\rho$.

Outside $S$, $d$ is a unit and the characters of $B_c$ are
unramified.  Global reciprocity for $d$, together with
$\alpha_\infty/d>0$, therefore gives
\begin{equation}\label{eq-puncture-ray-obstruction}
 \prod_{p\in S}\operatorname{rec}_p(u_p)|_{B_c}
      =\mathfrak o_c((P_v))=\rho^{-1}|_{B_c}.
\end{equation}
The last equality is the local unit convention in
\eqref{eq-puncture-reciprocity-convention}, applied separately to
all prime-power cyclotomic factors of $R$.
Under condition (i), $\rho\in\Gal(R/B_c)$.

Let $L$ be the splitting field of $\mathcal E_c$,
$G=\Gal(LR/\Q)$, and $\pi_R:G\to\Gal(R/\Q)$ the restriction
map.  For its root-tuple set $\Omega$ the fixed-field calculation is
\begin{equation}\label{eq-puncture-ray-stabilizer-group}
 R^{\langle\pi_R(G_\omega):\omega\in\Omega\rangle}
       =R\cap\bigcap_{\omega\in\Omega}\Q(\omega)=B_c.
\end{equation}
Indeed the intersection inside the abelian field $R$ is an abelian
field common to every root factor, and $B_c\subset R$.
Consequently the images of the actual stabilizers generate exactly
$\Gal(R/B_c)$.  Write
$\rho=\gamma_1\cdots\gamma_t$, with each $\gamma_j=\pi_R(g_j)$
for some element $g_j$ fixing a tuple.  Each stabilizer image is a
subgroup, so inverses are included among the permitted factors.

Chebotarev supplies distinct arbitrarily large primes $q_j\notin S$
whose Frobenius classes in $G$ are those of $g_j$; we use
\cite[Theorem~8.31, p.~147]{sel-MilneANT}.
Conjugation does not change restriction to $R$ and preserves the
property of fixing a tuple.  Therefore each $q_j$ has a point on the
old residue fiber at $c$, and $\prod_jq_j\equiv\rho\pmod M$.
Choose a further distinct prime $q_*$ splitting completely in $LR$,
outside every specified finite set, and put
\begin{equation}\label{eq-puncture-new-coefficient}
                          a=d\,q_*\prod_{j=1}^tq_j.
\end{equation}
It satisfies $v_{q_*}(a)=1$ and $q_*\equiv1\pmod M$.
All chosen primes may be taken larger than $B$.

At $p\in S$, equations \eqref{eq-puncture-prescribed-ray-class}
and \eqref{eq-puncture-new-coefficient} give
$a/\alpha_p\in1+p^{N_p}\Z_p$.  Hensel's derivative-square
criterion at $1$, with $N_p>2v_p(n)$, makes this an $n$th power.
The same holds for its inverse.  Keep the exact old point and take
an $n$th root of $\alpha_p/a$ for $Y$.  At the real place that
ratio is positive and again has an $n$th root.  Thus all prescribed
points lift through the stated forgetful map.

At a fresh coefficient prime $q$, choose a nonzero residue tuple
$\overline X_i^n=D_i$.  Set
\begin{equation}\label{eq-puncture-fresh-prime-centre}
                                T=c+a,\qquad Y=1.
\end{equation}
The old equations become
$X_i^n=(c-c_i+a)/a_i$ and reduce to the chosen tuple.  Their
derivatives are units, so each root lifts.  All coordinates remain
nonzero.  At any other prime outside $S$ the coefficients,
puncture differences, and $n$ are units; Lemma~
\ref{lem-puncture-uniform-local-bound} supplies a point.  This
exhausts all places and proves sufficiency and the fresh-prime claim.

Finally, a finite character of a local multiplicative group is
continuous and locally constant.  Its value on $T(P_v)-c$ is
therefore constant in a sufficiently small neighborhood of each
prescribed point avoiding $c$.  There are only finitely many
characters and controlled places.  Intersecting the neighborhoods
proves the final assertion, while the outside-$S$ calculation shows
that no changes elsewhere can affect the obstruction.
\end{proof}

\begin{corollary}[A canonical obstruction for prescribed local centers]\leavevmode\clubpenalty=10000\relax\label{cor-sel-prescribed-puncture}\ignorespaces
For fixed local centers on the initial cover, enlarging the controlled set without changing those centers leaves the obstruction element unchanged. For compatible exponents $4\mid n\mid m$, its value at $m$ restricts to its value at $n$. If $B_n=\Q(\sqrt{D_i}:i)$, it is always trivial.
\end{corollary}
\begin{proof}
At every newly added prime the old evaluation vanishes by the outside-set calculation. In a power refinement, each upper root field contains its lower field, and every lower root tuple occurs in this manner. This gives $B_n\subset B_m$, with coefficient changes by powers absorbed in the specified rational root scaling. Each character evaluates on the same $T-c$ at every place, so restriction commutes with the product. Finally
\[
 T-c=a_i(X_i^n-D_i)
  =a_i\operatorname{Norm}_{\Q(\sqrt{D_i})/\Q}
             (X_i^{n/2}-\sqrt{D_i}).
\]
Each individual quadratic symbol equals the constant $(a_i,D_i)$, also in the split quadratic algebra case. Their global sums vanish by reciprocity. The characters of their compositum are generated by these individual ones.
\end{proof}

\section{A local test for every rational twist at a fixed level}
\label{sec-sel-local-punctures}
Fix distinct rational numbers $c_1,\ldots,c_k,c$ with $k\ge1$, a finite prime $p$ and $n\ge2$. For a rational twist $a=(a_i)\in(\Q^\times)^k$ set $D_i=(c-c_i)/a_i$. Write $B(a)$ for the largest abelian field over $\Q$ contained in $\Q(z_1,\ldots,z_k)$ for \emph{every} tuple of roots $z_i^n=D_i$. Consider
\[
 O_a=\{t\in\Q_p\setminus\{c,c_1,\ldots,c_k\}:(t-c_i)/a_i\in\Q_p^{\times n}\text{ for all }i\},
 \qquad e_a(t)=\operatorname{rec}_p(t-c)|_{B(a)} .
\]
Use arithmetic Frobenius for an unramified uniformizer. Constancy is vacuous on an empty set. Variation of $e_a$ measures the effect of changing the old local center in Theorem~\ref{thm-puncture-finite-character-test}.

\begin{theorem}[All rational twists at one level]\leavevmode\clubpenalty=10000\relax\label{thm-sel-local-universal}\ignorespaces
There is a terminating algorithm taking only $p,n,c,c_1,\ldots,c_k$ as input and deciding whether $e_a$ is constant on $O_a$ for \emph{every} rational twist $a$. On a negative answer it returns rational $a_i$, rational $t,t'\in O_a$, local roots for all old coordinates at both centers (specified by polynomials and isolating $p$-adic balls), and a character of $\operatorname{Gal}(B(a)/\Q)$ with unequal evaluations. For an individual twist the algorithm computes the entire image of $e_a$. At any fixed finite collection of controlled places the complete global obstruction set with freely moving centers is the product of their local image sets, taking one element from each set. \end{theorem} \sourcecredit{The inputs are \citet{sel-Macintyre1976}.} For an individual twist, the local power conditions are instances of the semialgebraic sets treated by Macintyre \cite{sel-Macintyre1976}. The reduction to finitely many rational twists below preserves the global characters as well as their local values. The theorem includes $p=2$ and composite $n$, with no local-solubility condition away from the place being tested. The assertion quantifies over all rational twists for the specified exponent. A cutoff for testing every exponent of a fixed marking remains open.

\begin{lemma}[The exact local Kummer image]\leavevmode\clubpenalty=10000\relax\label{lem-sel-local-rows}\ignorespaces
Let $d_1,\ldots,d_r$ be distinct $p$-integral rationals, $r\ge2$, and write $C_n=\Q_p^\times/\Q_p^{\times n}$. Set $L=\max_{i<j}v_p(d_i-d_j)$. Take $h=2v_p(n)+1$, or any positive $h$ with $1+p^h\Z_p\subset\Q_p^{\times n}$. As $t$ ranges over $\Q_p\setminus\{d_1,\ldots,d_r\}$, the image of $([t-d_i]_n)_i$ is the following union.
\begin{enumerate}
\item The complete diagonal of $C_n^r$.
\item For each $j$, every row whose columns $i\ne j$ equal $[d_j-d_i]_n$, with column $j$ arbitrary.
\item One row for each residue class of $p^{-h}\Z_p/p^{L+2h}\Z_p$ that remains after deleting the balls $d_j+p^{L+h}\Z_p$. Use any rational representative of the class.
\end{enumerate}
Every row admits a rational representative $t$. For nonintegral markings first multiply $t$ and all $d_i$ by the same $p$-power to make the markings integral, and divide every entry of the resulting rows by that scalar in $C_n$.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet{sel-Macintyre1976}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
Hensel at $1$ for $X^n-u$ gives the indicated value of $h$. If $v_p(t)\le-h$, each $(t-d_i)/t$ belongs to $1+p^h\Z_p$. Take any sufficiently negative valuation in the required class modulo $n$ and choose the unit independently. This gives the whole diagonal. If $v_p(t-d_j)\ge L+h$, the quotient $(t-d_i)/(d_j-d_i)$ belongs to $1+p^h\Z_p$ for $i\ne j$. The $j$th class is arbitrary by taking its valuation sufficiently large modulo $n$ and choosing its unit. Off the deep balls every $v_p(t-d_i)<L+h$, and a change by $p^{L+2h}\Z_p$ preserves every column. These regions cover the line and none of the finite representatives is a mark. Rational units represent all local unit cosets. Compute $C_n$ by valuations modulo $n$ and unit classes modulo $p^h$ modulo their $n$th powers.
\end{proof}

\begin{lemma}[Exponent of the common field]\leavevmode\clubpenalty=10000\relax\label{lem-sel-local-exponent}\ignorespaces
The exponent of $\operatorname{Gal}(B(a)/\Q)$ divides $n$.
\end{lemma}
\begin{proof}
In a splitting field containing $\mu_n$, a Galois element acts on the root tuples $(\Z/n)^k$ by $v\mapsto b+uv$, with $u$ invertible. Its $n$th power fixes some tuple. At $\ell^j\Vert n$, if $u-1$ is a unit, the map itself fixes $(1-u)^{-1}b$. Otherwise $1+u+\cdots+u^{n-1}$ is zero modulo $\ell^j$. Indeed factoring off $j$ geometric sums of length $\ell$, with respective arguments $u^{\ell^i}$ for $0\le i<j$, gives $j$ factors divisible by $\ell$. Thus the translation of the $n$th power vanishes on this primary part and it fixes zero. Combine the choices by the Chinese remainder theorem. Every tuple stabilizer fixes $B(a)$.
\end{proof}

\begin{proof}[A second proof for odd exponents]
Suppose $n$ is odd. Choose the real $n$th roots of all rational
radicands in the boundary algebra, and let $K$ be their simultaneous
field. Signs are rational factors, so $K$ is spanned over
$\mathbb Q$ by positive real radical monomials. In the normal
radical compositum with $\mathbb Q^{\mathrm{ab}}$, average over
the finite Galois group fixing $\mathbb Q^{\mathrm{ab}}$.
Every monomial is an eigenvector, so its average is zero or itself.
Applying this average to an element of $K\cap\mathbb Q^{\mathrm{ab}}$
shows that this intersection is spanned over $\mathbb Q$ by
the monomials $u$ which themselves are abelian.

For such a positive monomial, the real-conjugate argument in the
preceding radical proof gives $u^2\in\mathbb Q$, while
$u^n\in\mathbb Q$ by construction. Integers $a,b$ with
$2a+nb=1$ then give $u=(u^2)^a(u^n)^b\in\mathbb Q$.
Thus $K\cap\mathbb Q^{\mathrm{ab}}=\mathbb Q$.
The common abelian field is contained in this actual factor,
so it is $\mathbb Q$. Its Galois group has exponent one,
which divides $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-sel-local-universal}]
For a given twist compute a joint splitting field and its Galois action on the root tuples. By Lemma~\ref{lem-puncture-common-stabilizers}, quotient the group by its commutators and all tuple stabilizers to obtain the common abelian quotient. By Lemma~\ref{lem-sel-local-exponent} local reciprocity to that quotient factors through $C_n$. Apply Lemma~\ref{lem-sel-local-rows} with the last mark $c$. Retain the rows whose first $k$ entries are the classes of $a_i$. Apply reciprocity to the last column. This gives precisely $e_a(O_a)$.

These operations use finite algebraic-number calculations. For example search cyclotomic fields until one contains this computed abelian field, testing containment by polynomial factorization. Kronecker--Weber guarantees termination. On $\mu_{p^b}$ a local element $p^j u$ acts via $u^{-1}$, while on roots of order prime to $p$ it acts via $p^j$. These formulas give the restriction for every conductor. Rational row representatives give exact polynomials for every old local root. Find their existing simple roots by increasing precision until the Hensel inequality holds and the roots occupy disjoint balls. Finite abelian characters separate elements, so two distinct evaluations yield a character witness.

It remains to vary the rational twist. The $D_i$ are unrestricted nonzero rationals since $a_i=(c-c_i)/D_i$. Replacing $D_i$ by a rational $n$th-power multiple preserves all root fields, old local power classes and the evaluation map. Reduce each valuation modulo $n$ to $0,\ldots,n-1$, retaining signs. Keep the valuation rows separately at the primes of $S=\{s:s\mid 2np\}$. Group the remaining primes by their identical nonzero row $v=(v_1,\ldots,v_k)$ of valuations. Write $V$ for the set of occupied rows and $b_v$ for the product of \emph{all} primes carrying row $v$. These are positive squarefree integers greater than one, pairwise coprime and prime to $S$. The normalized radicands are
\[
 D_i=\epsilon_i\prod_{s\in S}s^{e_{si}}\prod_{v\in V} b_v^{v_i},
 \qquad \epsilon_i\in\{1,-1\},\quad 0\le e_{si}<n .
\]
The zero row has no effect. Record the signs, retained exponents, occupied subset $V\subset\{0,\ldots,n-1\}^k\setminus\{0\}$, and the unit residues $b_v\bmod p^h$. Dirichlet's theorem gives distinct positive primes $q_v\notin S$ satisfying $q_v\equiv b_v\bmod p^h$. Searching the progression finds an unused prime. Thus every record with admissible unit residues has a rational representative obtained by substituting $q_v$ for $b_v$.

This replacement preserves the local tests for the characters coming from the \emph{global} common field. Set
\[
 E=\Q(\mu_{2n},s^{1/n}:s\in S),\qquad
 L=E(b_v^{1/n}:v\in V),\qquad L'=E(q_v^{1/n}:v\in V).
\]
Use positive real roots of positive rational radicands. The Galois field $E$ is unramified outside $S$ by the discriminants of the cyclotomic and binomial polynomials. The $b_v$ generate a copy of $(\Z/n)^V$ in $E^\times/E^{\times n}$. For each $v$, a prime divisor of $b_v$ is unramified in $E$ and has valuation one in $b_v$ and zero in all other factors, so a relation forces each exponent to be divisible by $n$. This also works for the $q_v$. Kummer theory for composite $n$ therefore gives translation groups $(\Z/n)^V$ over $E$. Moreover $\Q(b_v^{1/n}:v\in V)$ has degree at most $n^{|V|}$ by adjoining the roots and at least that degree because its compositum with $E$ has that relative degree. It is linearly disjoint from $E$. Hence $\operatorname{Gal}(E/\Q)$ has a genuine lift fixing every selected $b_v^{1/n}$. The same calculation for $q_v$ identifies both groups with $(\Z/n)^V\rtimes\operatorname{Gal}(E/\Q)$, with the cyclotomic action on translations. This includes empty $V$ and arbitrary relations among the retained roots inside $E$.

For the roots of $D_i$ in these fields take the corresponding product of generators, including $\zeta_{2n}$ for a negative sign. The matched groups act identically on all these roots and their $\mu_n$-multiples. Their common abelian quotients, formed from commutators and every tuple stabilizer, are therefore matched. Fix an embedding of $E$ in $\overline{\Q}_p$ and extend it to $L$. Choose $u_v\in\Q_p^\times$ with $u_v^n=q_v/b_v$. Embed $L'$ by sending $q_v^{1/n}$ to $u_v$ times the local image of $b_v^{1/n}$. This is a field embedding since the monomials with individual exponents $0,\ldots,n-1$ form a basis over $E$. The two local Galois homomorphisms into the matched groups are equal: they coincide on $E$, and multiplication by each locally fixed $u_v$ preserves its translation coordinate. The restrictions to the global common quotients then coincide, as do their local reciprocity characters. The replacement also preserves each old $a_i$-class since $q_v/b_v$ is a local $n$th power.

Enumerate the finitely many records and test one representative for each. A nonconstant image provides the asserted witnesses, and if all images are constant the argument above proves universality. At independently controlled places the set of possible products is the set formed by choosing one local value at each place. At the real place use the sign intervals. For the exponents and controlled sets of Theorem~\ref{thm-puncture-finite-character-test}, membership of the identity in this product is exactly the existence of an everywhere locally soluble initialization allowing the specified choices of centers.
\end{proof}

\begin{corollary}[Dyadic quartic test without enumerating number fields]\leavevmode\clubpenalty=10000\relax\label{cor-sel-quartic-menu}\ignorespaces
At $p=2,n=4$ one can replace the enumeration of global fields by a test on the local rows alone. For each occupied row of old fourth-power classes $a_i$ let $\mathcal Y$ be the set of its possible last columns. Set $d_i=(c-c_i)/a_i$ in $C_4$. For each nonempty subset $I$ for which $-\prod_{i\in I}d_i$ is a square in $\Q_2^\times$, and each possible squareclass of a root $r$ of that product with the minus sign, test whether $(y,2r)_2$ is constant as $y$ ranges over $\mathcal Y$. The answer is affirmative for all these tests if and only if all rational twists have constant evaluation. A change of representatives of the $d_i$ changes either root by a square, up to its sign.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~5.30]{sel-MilneFT}.} \begin{proof} For rational radicands put $K=\Q(\sqrt{D_i}:i)$. The quartic instance of Theorem~\ref{thm-puncture-dyadic-recursion} gives
\[
 B_4=K\bigl(\sqrt{2r_I}:\prod_{i\in I}D_i=-r_I^2,\ r_I>0\bigr).
\]
Indeed if $i=\sqrt{-1}\notin K$ no negative rational relation exists and the recursion stops. Otherwise its relation vectors at that stage are the subsets with square absolute product. For a positive relation $I$ and a fixed negative relation $J$, the symmetric difference $I\triangle J$ is negative and $r_Ir_J=r_{I\triangle J}\prod_{i\in I\cap J}|D_i|$. The square roots of the factors $|D_i|$ are in $K$, so the positive-relation generators already lie in the displayed field. For each negative relation the inclusion is also literal: at any root tuple put $z=\prod_{i\in I}z_i$, $\iota=z^2/r_I$; then $\iota^2=-1$ and $((1-\iota)z)^2=2r_I$.

Each individual quadratic character has constant evaluation: $t-c=a_i(X_i^4-D_i)$ with $X_i^4-D_i$ the norm of $X_i^2-\sqrt{D_i}$. The only remaining generators are precisely the negative relations just described. The algorithm tests every locally possible character from such a relation, proving sufficiency. For necessity, fix any local representatives of the radicands for an occupied row, a subset $I$, and a local root $r$ giving unequal evaluations. Choose $j\in I$. Approximate all other radicands by nonzero rationals in their same local fourth-power classes, and choose a positive rational $r'$ sufficiently close to $r$ at two; its squareclass is preserved. Define the remaining rational $D_j$ by the exact product $-r'^2$. With sufficiently close approximations its local fourth-power class is the required one. Set $a_i=(c-c_i)/D_i$. The same old row and the two witnessing last columns occur, now on a rational twist with the global character of $\Q(\sqrt{2r'})$. This proves necessity and constructs a counterexample when the test fails.
\end{proof}

\begin{proof}[A direct proof of the quartic common-field formula]
The formula used in Corollary~\ref{cor-sel-quartic-menu} can also be
obtained directly from the affine action, without the dyadic recursion.
For rational nonzero $D_1,\ldots,D_k$, choose
$\alpha_i=|D_i|^{1/4}\zeta_8^{\delta_i}$, where
$\delta_i\in\{0,1\}$ records the sign of $D_i$, and put
\[
 L=\Q(i,\alpha_1,\ldots,\alpha_k),\qquad
 H=\operatorname{Gal}(L/\Q(i))\subset(\Z/4)^k.
\]
Complex conjugation has affine coordinates $(-\delta,-1)$, has
order two and acts on $H$ by inversion. Thus, writing it as $c$,
\[
 G=H\rtimes\langle c\rangle,\qquad [G,G]=2H.
\]
A nonidentity translation fixes no root tuple. The reflection $hc$
fixes one precisely when $h\equiv\delta\pmod2$. Let
\[
 H_0=H\cap2(\Z/4)^k,\qquad
 R=\left\{t\in\mathbf F_2^k:
       \sum_i t_i v_\ell(D_i)=0\pmod2
       \text{ for every prime }\ell\right\}.
\]
Kummer duality over $\Q(i)$ gives $H\bmod2=R^\perp$;
indeed a rational number is a square in $\Q(i)$ exactly when it
is a rational square or its negative. This is the usual Kummer
pairing, as in \citet[Theorem~5.30]{sel-MilneFT}.

If $\delta\in H\bmod2$, choose a fixing reflection. All fixing
reflections differ from it by $H_0$. Together they generate exactly
the joint kernel of the characters of the $\sqrt{D_i}$; this
subgroup contains $2H$. Lemma~\ref{lem-puncture-common-stabilizers}
therefore gives $B=\Q(\sqrt{D_i}:i)$. In this case
$\delta\cdot t=0$ for all $t\in R$, so there is no negative
rational square relation.

If $\delta\notin H\bmod2$, no reflection fixes a root tuple,
so the same stabilizer description gives $B=L^{2H}$. The joint
kernel of the $\sqrt{D_i}$ is now $H_0$. For any
$t\in R$ with $\delta\cdot t=1$, the product
$\beta_t=\prod_i\alpha_i^{t_i}$ satisfies
$\beta_t^4=-r_t^2$ for some positive rational $r_t$.
Every field generated by a root of $X^4+r_t^2$ contains both
$\sqrt{2r_t}$ and $\sqrt{-2r_t}$: if $\beta_t^2=ir_t$,
then $((1-i)\beta_t)^2=2r_t$, and the other case uses $1+i$.
Thus these quadratic fields belong to the common field for
all root tuples.

On an element $h\in H_0$, the character of either such square
root is $t\cdot(h/2)\pmod2$. The vectors
$t\in R$ with $\delta\cdot t=1$ span $R$: a vector in the
kernel of this nonzero linear functional is the sum of two
vectors outside its kernel. These characters have joint kernel
$2H$ on $H_0$. In fact, for $h=2v$, annihilation by every
$t\in R$ says $v\in R^\perp=H\bmod2$, hence $h=2h'$ for
some $h'\in H$. Consequently the baseline square roots and
these additional square roots generate $L^{2H}$. In both cases,
\[
 B=\Q\left(\sqrt{D_i},\sqrt{2r}:
       \prod_{i\in I}D_i=-r^2,\quad
       \varnothing\ne I\subset\{1,\ldots,k\}\right),
\]
where both signs of $r$ are allowed. This proves directly the
multiquadratic character formula used in the quartic test.
\end{proof}

\begin{proposition}[A pointed quartic negative test]\leavevmode\clubpenalty=10000\relax\label{prop-sel-quartic-small}\ignorespaces
Take old marks $-7/4,4/15,64$, new mark $1$ and the twist $a=(7/4,-4/15,-64)$ from the rational point $t=0$. Specify $t_2=-4$ and $t_v=0$ at all other places. All the old fourth-power classes are globally compatible with these centers. No global squareclass can supply their added coordinate $t_v-1$ at every place.
\end{proposition}
\begin{proof}
At $-4$ the three ratios relative to $a_i$ are $-9/7,16,17/16$. Their valuations are multiples of four and their unit parts are $1$ modulo $16$, precisely the criterion for a fourth power in $\Q_2^\times$ (the fourth powers of odd units are $1+16\Z_2$, by the logarithm on $1+4\Z_2$). The boundary radicands are $11/7,-11/4,63/64$ with product $-(33/16)^2$. Every root field contains $\sqrt{66}$ by the negative-relation formula. The ratio of the new dyadic value to its rational base value is $5$, and $(5,66)_2=-1$: $\Q_2(\sqrt5)$ is the unramified quadratic extension and $v_2(66)=1$. At other places the ratio is $1$. A rational squareclass with these local ratios would have total Hilbert invariant zero by reciprocity, in contradiction. The rational old point supplies local points at every other place.
\end{proof}

\begin{proof}[A second proof of the squareclass obstruction]
The old fourth-power ratios have already been checked. The desired
added coordinate has squareclass $-5$ at two and $-1$ at every
other place. If $b\in\Q^\times$ realized all these classes,
then every finite valuation $v_\ell(b)$ would be even. Its
prescribed real sign is negative, so unique factorization gives
$b=-s^2$ with $s\in\Q^\times$. Its dyadic squareclass would
therefore be $-1$. This differs from $-5$, since the odd unit
$5$ is not a square in $\Q_2$: an odd square is $1$ modulo $8$.
\end{proof}

A program enumerates the dyadic fourth-power classes as the pairs $(v_2\bmod4,u\bmod16)$ with odd unit $u$. The Hilbert symbol formula uses the parity of $(u-1)(v-1)/4+v_2(x)(v^2-1)/8+v_2(y)(u^2-1)/8$ for the units of $x,y$. With new mark $3$ and old marks $0,1,2$ the program finds 280 joint power-class rows and 224 distinct old rows, all passing the universal quartic test. It likewise tests the harmonic marking $0,1,1/2$ with new mark $2$ and produces witnesses on two nonconstant configurations. The algorithm in Theorem~\ref{thm-sel-local-universal} covers the higher levels for which individual quadratic field tests do not suffice.

\section{An order-512 quotient excluding a compact family}
\label{sec-sel-detector}
The quotient in Theorem~\ref{thm-ordinary-finite-quotient} can be prescribed before the completed pair is chosen. We now exhibit one quotient and continuum many pairs for which matching in that quotient fails. The calculation uses the proper Jacobian two-cover, reducing the global comparison to Stoll's finite descent theorem.

Put $h=1/2$, $R=529/382$, $c=-338/191$, $r=1119169$, $Q_0=139r$, and
\[
 \begin{gathered}a_0=529/382,\quad a_1=147/382,\quad a_h=(13Q_0)^2/191,\\
 a=a_0a_1a_h,\quad d=7\cdot17Q_0,\quad \rho=34/(7Q_0).\end{gathered}
\]
On the set $S$ of nine primes below prescribe $x_p=4T_p(1-T_p)$.
\[
\begin{array}{c|c}
 p&T_p\\\hline
 2&31/2\\
 3,7,13,23,191&R\\
 17&12277969/382\\
 139&6530689/382\\
 r&8179705070710109569/382
\end{array}
\]

\begin{theorem}[One quotient and nine local centers]\leavevmode\clubpenalty=10000\relax\label{thm-sel-512}\ignorespaces
The curve $D^\circ\to U$ with $W^8=t^2(1-t)/(64a^2)$ has genus-three compactification $D$. Let $H=\pi_1(D^\circ_{\bar\Q})\subset\Delta_U$ and $K$ the kernel of $H\to\pi_1(D_{\bar\Q})^{\rm ab}/2$. Then $K$ is arithmetic normal and
\[
 \Delta_U/K=(\F_2[z]/z^6)\rtimes C_8,
\]
where a generator acts by $1+z$. This group has order $512$ and nilpotency class six. No section of $\Pi_U/K$ with $[t^2(1-t)]_8=[64a^2]_8$ matches the point-section images of the nine $x_p$ and ordinary or cusp-section images at every other place. There is a topological embedding of $\{0,1\}^{\mathbf N}$ into the ordinary completed pairs, each satisfying this eighth-power condition and having these nine centers and two infinitely supported coordinates. In particular none of these pairs is the image of a full Selmer section.
\end{theorem}

The proof computes the compact homology representation, constructs an
unramified quaternion class on $D$, and carries that class to the stated
finite geometric quotient by an explicit crossed cocycle.  Its nine
local evaluations contradict global reciprocity.  A separate mixed
refinement construction gives the full Cantor family with the literal
prescribed centers; its boundary-character obstruction is cancelled
explicitly at every stage.

We use the everywhere ordinary local solubility in
Proposition~\ref{prop-puncture-harmonic-twist} only to initialize
the places outside the nine prescribed fibers.  Write the initial cover as

\begin{equation}\label{eq-c3-sel512-old-quartic}
 C:\quad T=a_0X_0^4,\quad T-1=a_1X_1^4,\quad
 T-h=a_hX_h^4,\qquad X_0X_1X_h\ne0.
\end{equation}

The squareclass description in
Corollary~\ref{cor-puncture-squareclass-field}, the uniform geometry
of Lemma~\ref{lem-mixed-geometry}, and the single mixed refinement
of Lemma~\ref{lem-mixed-single-refinement} are used at their stated
common-field and local-prescription scopes.  The finite-cover lifting
clause of Lemma~\ref{lem-puncture-hd-c3-section-evaluation} supplies
the comparison of local point and cusp sections.  The compact
cohomological step is proved below.  The human inputs are Riemann
existence, Riemann--Hurwitz, the regular-curve residue sequence,
Tsen's theorem, Hochschild--Serre, the quaternion norm criterion,
and global Brauer reciprocity; the alternative descent proof is
credited separately to Stoll.

\emph{The curve and its compact homology.}

\begin{lemma}[The quartic and eighth-power models]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-curve}\ignorespaces
Put $F(T)=T(T-1)(T-h)$.  The target cover is the open part of the smooth
plane quartic
\begin{equation}\label{eq-c3-sel512-plane-quartic}
 aW^4=T(T-Z)(T-hZ)Z.
\end{equation}
Its unique point above $T/Z=\infty$ is the rational point
$O=[1:0:0]$.  On the affine part the maps are
\begin{equation}\label{eq-c3-sel512-cover-maps}
 W^4=F(T)/a,\qquad t=4T(1-T),\qquad
 T=\frac{1-8aW^4/t}{2}.
\end{equation}
The compactification has genus three. \end{lemma} \sourcecredit{The inputs are \citet[Section 53.12, tag 0C1B]{sel-Stacks}.} \begin{proof} The polynomial identities
\[
 8F(T)=4T(1-T)(1-2T),\qquad
 64F(T)^2=\{4T(1-T)\}^2\{1-4T(1-T)\}
\]
prove both equations and the inverse formula in~\eqref{eq-c3-sel512-cover-maps}.
The denominators are nonzero on the stated opens.  The removed points
are those over $T=0,1,h,\infty$.
The four zeros of the homogeneous product on the right of
\eqref{eq-c3-sel512-plane-quartic} are distinct.  Since the characteristic is zero,
the derivative with respect to $W$, and then the derivatives of that
product, show that the plane quartic is smooth.

For the degree-eight map to the $t$-line, the local exponents of the
radicand at $0,1,\infty$ are $2,1,-3$.  There are respectively
$2,1,1$ geometric points above them, with ramification indices $4,8,8$.
The cover is connected, since the exponent at $1$ is prime to $8$.
Riemann--Hurwitz gives
\[
 2g(D)-2=-16+(8-2)+(8-1)+(8-1)=4,
\]
so $g(D)=3$; see the standard geometric formula in
\cite[Section 53.12, tag 0C1B]{sel-Stacks}.
\end{proof}

The same genus follows from the degree-four model:
the three simple zeros and the triple pole of $F(T)$ are all totally
ramified, so $2g-2=-8+4(4-1)=4$.

\begin{lemma}[The compact mod-two group]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-group}\ignorespaces
The subgroup $K$ is normal in $\Pi_U$.  With the conventions in the
theorem, there is an isomorphism
\[
 \Delta_U/K\simeq M\rtimes C_8,
 \qquad M=\F_2[z]/z^6,
\]
with multiplication
$(m,i)(n,j)=(m+(1+z)^i n,i+j)$, the second coordinate taken modulo eight.
For geometric loops $x,y$ about $t=0,1$, the quotient map can be chosen as
\[
 x\longmapsto(1,2),\qquad y\longmapsto(0,1).
\]
Its order is $512$ and its nilpotency class is six. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 3.4 and Remark 3.5, p.~28; Theorems 21.1 and 21.3, pp.~130--131]{sel-MilneLEC}.} \begin{proof} The geometric cyclic-cover subgroup is the kernel of the Kummer
character with values $2,1$ on $x,y$.  It is invariant under arithmetic
conjugation.  Such conjugation preserves the boundary inertia classes
of the cover, and hence their closed normal closure and the mod-two
abelianization after they are filled.  This proves arithmetic normality
of $K$, not just normality inside $H$.

Use complex topology to compute the finite homology module; Milne's
Riemann existence theorem identifies the resulting finite quotients
with the geometric étale ones
\cite[Theorem 3.4 and Remark 3.5, p.~28; Theorems 21.1 and 21.3,
pp.~130--131]{sel-MilneLEC}.
Write $g$ for the cyclic generator and
\[
 R_8=\F_2[g]/(g^8-1)=\F_2[z]/z^8,\qquad g=1+z.
\]
The lifted two-loop graph has boundary map
\[
 R_8e_x\oplus R_8e_y\longrightarrow R_8,
 \qquad (u,v)\longmapsto z^2u+zv.
\]
Its kernel is
\[
 R_8v\oplus\F_2w,\qquad v=e_x+ze_y,\quad w=z^7e_y.
\]
Indeed the equation is $z(zu+v)=0$, so its general solution is
$v=zu+\epsilon z^7$; the first coordinate proves independence.
This gives dimension nine for the affine homology.

The first boundary loop over zero is $x^4$, with chain
\[
 (1+g^2+g^4+g^6)e_x=z^6e_x=z^6v+w.
\]
The other is its translate, with class $z^6v+z^7v+w$.
The loop over one is $y^8$, with class $z^7e_y=w$.
These three vectors are independent.  The fourth boundary class is
their sum: on a compact oriented surface with four points removed the
four small boundary circles have exactly their sum as relation.
Thus filling the boundary gives
\[
 M=R_8v/(z^6v)\simeq\F_2[z]/z^6.
\]
The class of $y$ has order eight in the quotient: its eighth power is
filled, and its projection to $C_8$ has order eight.  It therefore splits
the extension by $M$.  The chain of $xy^{-2}$ is
$e_x+(1+g)e_y=v$, giving the displayed generator maps.

Since $M$ is abelian, successive commutators with $y$ multiply it by $z$.
Consequently
\[
 \Gamma_j(M\rtimes C_8)=z^{j-1}M\quad(j\geq2).
\]
In particular $\Gamma_6=z^5M\ne0$ and $\Gamma_7=z^6M=0$.
The order is $2^6\cdot8=512$.
\end{proof}

\emph{A Schreier-basis computation of the same compact quotient.}
There is a second concrete way to compute the group in
Lemma~\ref{lem-c3-sel512-group}.  Set $u=xy^{-2}$ and $v=y$.
The cyclic character sends $u$ to zero and $v$ to one in $C_8$.
The Schreier generators of its kernel are
\[
 u_j=v^juv^{-j}\quad(0\leq j<8),\qquad v^8.
\]
After abelianization modulo two, write $e$ for the class of $v^8$.
The nine elements $u_0,\ldots,u_7,e$ are an $\mathbf F_2$-basis.
Conjugation by $v$ cyclically shifts the $u_j$ and fixes $e$; before
filling the boundary, $v^8=e\ne0$ and $v$ has order sixteen.

The four peripheral classes of the cover are represented by
$x^4,vx^4v^{-1},y^8,(xy)^8$.  Since $x=uv^2$ and $xy=uv^3$,
their expansions in the preceding basis are
\[
 e+u_0+u_2+u_4+u_6,\qquad
 e+u_1+u_3+u_5+u_7,\qquad
 e,\qquad e+\sum_{j=0}^7u_j.
\]
The last vector is the sum of the first three, which are independent.
Their span is invariant under the cyclic shift, so it is exactly the
submodule killed by compactification.  Identify the span of the $u_j$
with $\mathbf F_2[C_8]=\mathbf F_2[z]/z^8$, with $u_0$ corresponding
to $1$ and $v$ acting as $1+z$.  Then
\[
 u_0+u_2+u_4+u_6
  =1+(1+z)^2+(1+z)^4+(1+z)^6=z^6.
\]
The two zero-fiber classes therefore kill $z^6,z^7$ after $e$ is
killed.  The surviving module is $\mathbf F_2[z]/z^6$, and $v$ now
has order eight.  This proves the same semidirect product, with the
same generator images.  Its lower central subgroups are obtained
algebraically from $[v,m]=zm$; no enumeration of a finite sample of
commutators is needed to prove its class.

\emph{The quaternion class and every relevant local value.}

\begin{lemma}[An unramified quaternion on the quartic]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-brauer}\ignorespaces
The quaternion symbol
\[
 \alpha=(T-c,d)
\]
extends to $\operatorname{Br}(D)[2]$.  At the rational point $O$ it has value
$\alpha(O)=(a,d)$. \end{lemma} \sourcecredit{The inputs are \citet[Corollary 6.3.7, Remark 6.3.8 and Section 6.4,
pp.~149--153]{c3-GilleSzamuely2006}; \citet[p.~88, immediately after Lemma 13.8]{sel-MilneLEC}.} \begin{proof} Direct substitution of the displayed constants gives
\begin{equation}\label{eq-c3-sel512-constant-identities}
 F(c)/a=-\rho^2,\qquad 2\rho d=34^2.
\end{equation}
At a point above $T=c$, the nonzero value of $W$ satisfies
$W^4=-\rho^2$, whence
\[
 (W+\rho/W)^2=2\rho,\qquad
 \left(\frac{34}{W+\rho/W}\right)^2=d.
\]
The denominator is nonzero.  Thus $d$ is a square in every residue field
above this zero of $T-c$, including every field factor, and the residue
of the symbol vanishes there.  Its only pole is at $O$, with order four,
so the residue there also vanishes.  At all other points it is a unit
symbol.  The regular-curve residue criterion therefore gives the asserted
unramified class
\cite[Corollary 6.3.7, Remark 6.3.8 and Section 6.4,
pp.~149--153]{c3-GilleSzamuely2006}; see also the curve residue sequence in
\cite[p.~88, immediately after Lemma 13.8]{sel-MilneLEC}.

In the coordinates $u=W/T$, $v=Z/T$ at $O$, the equation is
$au^4=v(1-v)(1-hv)$, so $v=au^4+O(u^8)$.
It follows that $T-c=(au^4)^{-1}(1+O(u^4))$.
Removing the fourth-power factor gives specialization
$(a^{-1},d)=(a,d)$ at $O$.
\end{proof}

We shall use the elementary local norm description underlying the
quaternion norm criterion
\cite[Proposition 1.1.7, pp.~3--4]{c3-GilleSzamuely2006}.
In an unramified quadratic extension of a nonarchimedean local field,
norm valuations are even and every unit is a norm.  For completeness,
the residue-field norm is surjective, and a lift can be corrected at
successive powers of the maximal ideal using the surjective residue
trace.  Completeness then gives the unit norm.  The valuation of a norm
is twice the extension valuation.  At an odd prime, a nonsquare unit
defines this unramified quadratic extension.  At two a unit congruent
to $5$ modulo eight does also: $(1+\sqrt d)/2$ has separable irreducible
polynomial $X^2-X+(1-d)/4$ modulo two.

\begin{lemma}[The complete local invariant pattern]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-local-values}\ignorespaces
At every $p\notin S$, every point of $D(\Q_p)$ has zero evaluation
under $\alpha$.  The real class is zero.  At any point of $D^\circ(\Q_p)$
above $x_p$, for $p\in S$, the invariant is $1/2$ if $p=2$ and zero otherwise.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Proposition 1.1.7, pp.~3--4]{c3-GilleSzamuely2006}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
Outside $S$, the prime is odd and $a,d,\rho,c,c-1,c-h$ and the marking
differences are units.  Consider first a point with finite $T\ne c$.
If $v_p(T-c)=0$, both entries of the symbol are units, and it splits
by the unramified norm description.  If $v_p(T-c)>0$, the quartic gives
$W^4\equiv-\rho^2\pmod p$ with $W$ a unit.  The identity used in
\eqref{eq-c3-sel512-constant-identities} shows that $d$ is a square modulo $p$, and Hensel's
lemma makes it a square in $\Q_p$.  The symbol again splits.
If $v_p(T-c)<0$, then $v_p(T)=v_p(T-c)$ and the leading term of $F(T)$
gives $4v_p(W)=3v_p(T)$.  Thus $v_p(T-c)$ is divisible by four,
and is a norm valuation for the unramified quadratic extension.
At $T=0,1,h$ the first entry is a unit.  At $O$ its value is $(a,d)$,
again a unit symbol.  At a point with $T=c$, the displayed square root
of $d$ proves zero evaluation directly.  This covers every proper point,
including every boundary point, without a claim only about integral
affine points.  At the real place $d>0$, so the entire symbol is split.

The equation $4T(1-T)=x_p$ has precisely the two candidates $T_p$ and
$1-T_p$.  Both must be checked; choosing one lift globally does not allow
the other local branch to be omitted.  Their first entries and valuations
give the following exact table.  A square root displayed in the last
column is a residue witness for the corresponding unit first entries.
\[
\begin{array}{c|c|c|c}
p&v_p(T_p-c)&v_p(1-T_p-c)&\text{unit residues and square roots}\\\hline
2&-1&-1&d\equiv5\pmod8\\
3&0&0&d\text{ a unit}\\
7&0&0&2=3^2,\quad1=1^2\pmod7\\
13&0&0&d\text{ a unit}\\
17&0&0&9=3^2,\quad8=5^2\pmod{17}\\
23&0&2&d\text{ a unit}\\
139&0&0&7=29^2\pmod{139}\quad\text{in both cases}\\
191&-1&-1&d\equiv40=68^2\pmod{191}\\
r&0&0&741232=152139^2\pmod r\quad\text{in both cases}.
\end{array}
\]
For example, the two entries at two are $6597/382$ and $-4863/382$,
each of valuation $-1$.  Since $d\equiv5\pmod8$, neither is a norm,
and each invariant is $1/2$.  At $7,17,139,r$ the first entries are
squares by the displayed witnesses and Hensel's lemma.  At $191$ the
second entry is a square.  At $3,13,23$ the first entries have even
valuation and the second entry is a unit.  The unramified norm criterion
proves zero in all these cases.  These exact rational valuations and residue identities, together with
Hensel lifting, prove the local values at all the indicated points.
\end{proof}

\emph{Why the compact mod-two quotient carries the obstruction.}

\begin{lemma}[A Brauer lift through compact mod-two homology]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-compact-lift}\ignorespaces
Let $Y/\Q$ be a smooth proper geometrically connected curve with a
rational point $O$.  Put
$M_Y=\pi_1(Y_{\overline\Q})^{\rm ab}/2$ and
$E_Y=\pi_1(Y)/\ker(\pi_1(Y_{\overline\Q})\to M_Y)$.
Every class $\alpha\in\operatorname{Br}(Y)[2]$ has a lift to $H^2(E_Y,\mu_2)$.
For every local point section the resulting pullback has Brauer value
$\alpha(P_v)$. \end{lemma} \sourcecredit{The inputs are \citet[Theorems 13.7 and 14.9, Remark 14.10, pp.~87--88 and 96--97]{sel-MilneLEC}.} \begin{proof} The point $O$ splits $E_Y=M_Y\rtimes G_\Q$.
Tsen and the pointed Hochschild--Serre sequence identify
\[
 \ker(O^*:\operatorname{Br}(Y)\to\operatorname{Br}(\Q))\simeq H^1(\Q,J_Y).
\]
\phantomsection\label{par:iiib-tsen-brauer}
We explain the passage from the function field to the curve
in this use of Tsen. The dimension argument on
p.~\pageref{par:iiib-tsen} works over any algebraically
closed field of constants. Applied to the reduced norm of
a central division algebra of degree \(n>1\) over the
geometric function field, it gives a nontrivial zero,
since \(n^2>n\). This contradicts invertibility of every
nonzero element. Here one needs the reduced norm of degree
\(n\), whereas the field norm in Chapter~\ref{ch:reconstruction}
was itself a determinant of degree equal to the extension
degree. See Tsen \cite[Hauptsatz, p.~335, and
note~6, p.~338]{IIIBTsen} and Milne
\cite[13.5(b) and Proposition~13.6(a), pp.~86--87]{sel-MilneLEC}.
In his note~6 Tsen gives Emmy Noether's alternative deduction.
The determinant of left multiplication in the division algebra
is the \(n\)-th power of the reduced norm, as one sees over a
splitting field by acting on the \(n\) columns. Surjectivity
of this determinant by his Satz~II would make even a
uniformizer at a smooth point an \(n\)-th power.

For the generic inclusion \(j\) in the geometric smooth
curve, the quotient of \(j_*\mathbf G_m\) by \(\mathbf G_m\)
is the direct sum of the divisor sheaves \(i_{x,*}\Z\)
at the closed points. It has zero first cohomology.
Indeed the residue fields are algebraically closed, and
cohomology here commutes with the filtered union of finite
sums \cite[Tag~03RH, 59.68.1 and 59.68.4]{fer-Stacks}.
Thus \(H^2(\mathbf G_m)\) injects into \(H^2(j_*\mathbf G_m)\).
The latter injects into the function field Brauer group
by Leray, since \(R^1j_*\mathbf G_m=0\) by Hilbert~90 on
the fields obtained over the strict local rings. This
gives the vanishing needed here. Milne
\cite[Theorem~13.7 and Lemma~13.8, pp.~87--88]{sel-MilneLEC}
gives the higher-degree statement as well.

Returning to \(Y\), the rational point splits
$\operatorname{Pic}(Y_{\overline\Q})=J_Y(\overline\Q)\oplus\Z$
and the structural map of the spectral sequence.  All differentials
into its $q=0$ row vanish because the point gives a retraction.  In
total degree two the remaining pieces are $\operatorname{Br}(\Q)$ and
$H^1(\Q,\operatorname{Pic}(Y_{\overline\Q}))$; also
$H^1(\Q,\Z)=0$.  This proves the displayed identification without a
separate $H^3(\Q,\mathbf G_m)$ assertion
\cite[Theorems 13.7 and 14.9, Remark 14.10, pp.~87--88 and 96--97]{sel-MilneLEC}.

Normalize $\alpha$ by subtracting its constant value $\alpha(O)$.
Its image $\eta\in H^1(\Q,J_Y)$ is killed by two.  The Kummer exact
sequence of $J_Y$ supplies a cocycle
\[
 f\in Z^1(G_\Q,J_Y[2])=Z^1(G_\Q,M_Y^*)
\]
lifting $\eta$, where $M_Y^*=\operatorname{Hom}(M_Y,\F_2)$.
The equality of modules is the geometric Kummer identification
$H^1(Y_{\overline\Q},\mu_2)=J_Y[2]$.
For $(m,g),(n,h)\in M_Y\rtimes G_\Q$ put
\begin{equation}\label{eq-c3-sel512-crossed-cocycle}
 \beta((m,g),(n,h))=f(g)(gn)\in\F_2=\mu_2.
\end{equation}
This is a continuous two-cocycle.  Indeed the cocycle identity for
$f$ is $f(gh)=f(g)+g f(h)$, and the three surviving terms in the
two-cocycle differential are
\[
 f(h)(h\ell)+f(gh)(gh\ell)+f(g)(gh\ell)=0.
\]
To read its Hochschild--Serre edge class, lift \(m\in M_Y\)
by the splitting of the extension over \(M_Y\) given by
this cocycle. Conjugate the lift by a lift of \((0,g)\)
and compare with the lift of \(gm\). The difference in the
central \(\F_2\) is
\[
  \beta((0,g),(m,1))-\beta((gm,1),(0,g))=f(g)(gm).
\]
Thus on the argument \(gm\) the resulting functional is
\(f(g)\), and the edge class is represented by \(f\).
The restriction of \(\beta\) to the point splitting is zero.  The natural comparison to étale
cohomology, followed by the Kummer map to the Brauer group, therefore
has image $\alpha-\alpha(O)$: their $H^1(\Q,J_Y)$ classes agree, and
their values at $O$ agree.  Adding the inflated constant class
$\alpha(O)\in H^2(G_\Q,\mu_2)$ gives the required lift of $\alpha$.
Functoriality under a local point proves the evaluation assertion.
This argument proves the compact assertion itself; it does not replace
the compact homology quotient by the larger affine one.
\end{proof}

\begin{proposition}[Exclusion in the order-512 quotient]\leavevmode\clubpenalty=10000\relax\label{prop-c3-sel512-no-section}\ignorespaces
The finite arithmetic quotient in Theorem~\ref{thm-sel-512} admits no
section with its stated eighth-power character and local images.
\end{proposition} \sourcecredit{The inputs are \citet[Chapter VIII, Theorem 4.2, pp.~239--241]{sel-MilneCFT}.} \begin{proof} The equality of eighth-power characters says that pullback along the
section trivializes the $\mu_8$-torsor
$W^8=t^2(1-t)/(64a^2)$.  Equivalently its action on the eight sheets
has a fixed sheet.  After geometric conjugation the section consequently
lands in $\pi_1(D^\circ)/K$.  Filling the boundary identifies this
arithmetic subgroup with the compact group $E_D$ of
Lemma~\ref{lem-c3-sel512-compact-lift}, since $K$ kills every geometric boundary
inertia and then the commutators and squares of the compact geometric
fundamental group.

At each place the given full ordinary or cusp local section can be
geometrically conjugated to lift through this finite cover.  This is
the established finite-cover lifting statement: containment of its
image modulo $K\subset\pi_1(D^\circ)$ already gives containment of
the full local section after the same lifted conjugation.  An ordinary
section thus yields a point of $D^\circ(\Q_v)$.  A cusp section yields
a boundary point over $\Q_v$; after its inertia is killed its image
is that proper point section.  This also applies at the real place.

Apply Lemma~\ref{lem-c3-sel512-compact-lift} to $\alpha=(T-c,d)$ and pull its
lift back by the asserted global section.  The result is a class of
$\operatorname{Br}(\Q)[2]$.  Lemma~\ref{lem-c3-sel512-local-values} gives invariant $1/2$
at two and zero at every other place, including all unspecified
ordinary or cuspidal local images.  This contradicts the global
sum-of-invariants theorem
\cite[Chapter VIII, Theorem 4.2, pp.~239--241]{sel-MilneCFT}.
\end{proof}

\emph{The finite two-descent interpretation.}
The obstruction also admits a geometric descent proof.  This is the
finite-level method of Stoll: for a smooth proper curve with a rational
degree-one divisor, survival of an $n$-covering of its Jacobian is
equivalent to orthogonality to the $n$-torsion of its Brauer group
\cite[Theorem~7.2 and Corollary~7.7, arXiv version~3,
pp.~31 and 33]{sel-Stoll2007}.  Only the implication from survival
to orthogonality is needed here.

Let $J_D$ be the Jacobian and let $j:D\to J_D$ be
$P\mapsto[P-O]$.  The Abel map identifies the geometric abelian
fundamental group of $D$ with that of its Jacobian.  Equivalently, it
induces an isomorphism on geometric $H^1$ with every finite abelian
coefficient group, equivariantly for the rational Galois action;
this precise geometric interface is recorded in the proof of
\cite[Theorem~6.4, arXiv version~3, p.~27]{sel-Stoll2007}.
Thus the compact quotient with geometric kernel $M$ identifies with
the extension obtained from $J_D[2]$, split by $O$.

Suppose that the section excluded in
Proposition~\ref{prop-c3-sel512-no-section} existed.  The triviality
of its eighth-root torsor again gives a fixed sheet and a section of
this compact extension.  Relative to the splitting at $O$, it gives
\[
 z_0\in H^1(\mathbf Q,J_D[2]).
\]
The same finite-cover lifting argument used in that proposition gives
proper local points $P_v\in D(\mathbf Q_v)$, with a point over $x_p$
at each prescribed prime.  On the compact quotient their point
sections represent the Kummer classes of $j(P_v)$, so
\[
 (z_0)_v=\delta_2(j(P_v))\quad\text{in }H^1(\mathbf Q_v,J_D[2]).
\]
Here $\delta_2$ is the connecting map for multiplication by two.
Twist $[2]:J_D\to J_D$ by $z_0$ and pull the torsor back by $j$.
With the twisting convention that a local fiber has class
$\delta_2(j(P_v))-(z_0)_v$, every $P_v$ lifts to this one global
twist.  This is survival of the two-covering, in the definition of
\cite[arXiv version~3, p.~29]{sel-Stoll2007}; it does not require
survival of coverings at all higher levels.

Stoll's finite-level implication therefore gives
\[
 \sum_v\operatorname{inv}_v\alpha(P_v)=0
 \qquad\bigl(\alpha\in\operatorname{Br}(D)[2]\bigr).
\]
For the particular quaternion already constructed the sum is $1/2$,
a contradiction.  The real component is included, and no finiteness
assertion about $J_D(\mathbf Q)$ or its Tate--Shafarevich group is
used.  The finite-level argument is compatible with the corrections
to disconnected torsors and infinite places in
\cite[Sections~1--3]{fer-StollErrata2017}; it makes no reduction from
an arbitrary disconnected torsor to a component.

\emph{Initialization at the nine exact centers.}

\begin{lemma}[The nine prescribed quartic fibers]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-nine-points}\ignorespaces
Every displayed $T_p$ is the center of a point of the quartic cover
$C$ in~\eqref{eq-c3-sel512-old-quartic} over $\Q_p$.
At the real place one can take $T=R>1$ and positive roots.
\end{lemma}
\begin{proof}
For $i=0,1,h$, write $(T_p-i)/a_i=p^{v_i}u_i$ with $u_i$ a unit.
The following table gives the three valuations and the three unit residues.
The unit modulus is $16$ at two and $p$ elsewhere.
\[
\begin{array}{c|c|c|c}
p&(v_0,v_1,v_h)&(u_0,u_1,u_h)&
\text{fourth-root residue witnesses}\\\hline
2&(0,0,0)&(1,1,1)&(1,1,1)\\
3&(0,0,0)&(1,1,1)&(1,1,1)\\
7&(0,0,0)&(1,1,2)&(1,1,2)\\
13&(0,0,0)&(1,1,9)&(1,1,4)\\
17&(0,4,0)&(4,1,1)&(6,1,1)\\
23&(0,0,0)&(1,1,4)&(1,1,5)\\
139&(0,0,0)&(65,63,116)&(8,57,55)\\
191&(0,0,0)&(1,1,72)&(1,1,68)\\
r&(0,0,0)&(1040891,700431,1)&(474720,43740,1).
\end{array}
\]
Every valuation is divisible by four.  For odd $p$, the displayed
fourth roots lift by Hensel's lemma.  At two a unit is a fourth power
if and only if it is $1$ modulo $16$.  Sufficiency follows, for example,
by solving
\[
 \frac{(1+4Z)^4-1}{16}=Z+6Z^2+16Z^3+16Z^4
\]
for any prescribed $2$-adic integer: its derivative is odd, so Hensel's
lemma applies from the unique residue solution modulo two.
This proves every entry of the initialization assertion with actual
local roots.  At infinity the roots of $a_0,a_1$ give $X_0=X_1=1$,
and $X_h=Q_0^{-1/2}>0$.
The established harmonic-twist local-solubility statement supplies
ordinary points at all the other completions.  It is not being used to
assert any additional prescribed center.
\end{proof}

\emph{A refinement preserving arbitrary finite prescriptions of centers.}

In this section a finite prescription means one ordinary center at each
selected place.  Different points over that center may be chosen when
their root signs are needed.  No claim about several prescribed centers
at the same place is made.

\begin{lemma}[Mixed boundary fields and root signs]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-boundary-fields}\ignorespaces
Consider a mixed cover
\[
 T-i=b_iX_i^{m_i}\quad(i=0,1,h),
 \qquad 4\mid m_i,
\]
where $b_i/a_i$ is a rational square and all $b_i$ are positive.
The full common abelian fields of the actual boundary algebras at
$X_i=0$ are respectively
\begin{equation}\label{eq-c3-sel512-boundary-fields}
 \begin{array}{c|c}
 i&B_i\\\hline
 0&\Q(\sqrt{-1146},\sqrt{-382})\\
 1&\Q(\sqrt{382})\\
 h&\Q(\sqrt{191},\sqrt{-573}).
 \end{array}
\end{equation}
At a refinement step, the entire boundary obstruction can be cancelled
by changing only signs of the old root $X_i$, while leaving every
prescribed center and all other old root coordinates unchanged.
\end{lemma}
\begin{proof}
At the $i$th boundary the two radicands are
$(i-j)/b_j$ for $j\ne i$.  Their squareclasses equal those of
$(i-j)/a_j$.  At $i=0$ these are $-1146,-382$; at $i=1$ both are
$382$; and at $i=h$ they are $191,-573$.
In each case $-1$ is outside their span in $\Q^\times/\Q^{\times2}$,
as is seen directly from the prime parities at $2,3,191$ and the sign.

The squareclass-range corollary was stated for one exponent, so its
application to mixed exponents requires justification.  Let $M$ be
the least common multiple of the two boundary exponents.  Each tuple
of $M$th roots maps, by the actual power maps, to a tuple of the mixed
roots.  A field contained in every mixed root field is therefore
contained in every uniform $M$th-root field.  The corollary identifies
the latter common abelian field with the field of the two square roots.
Conversely, both square roots belong to every mixed root field, since
both exponents are even.  These two inclusions prove exactly
\eqref{eq-c3-sel512-boundary-fields}, including every factor of the boundary algebra.

Choose the finite control set to contain $3$ and $191$, as well as
the hypotheses of the mixed-refinement lemma.  The following are the
images of $-1$ under local reciprocity, written by their action on
the ordered square roots in~\eqref{eq-c3-sel512-boundary-fields}:
\[
\begin{array}{c|c|c}
i&v&\operatorname{rec}_v(-1)|_{B_i}\\\hline
0&3&(-1,+1)\\
0&\infty&(-1,-1)\\
1&191&(-1)\\
h&191&(-1,-1)\\
h&\infty&(+1,-1).
\end{array}
\]
For an odd ramified quadratic extension, the norm of a unit has square
residue; this computes the signs at $3$ and $191$, both congruent to
$3$ modulo four.  For an unramified quadratic extension every unit is
a norm.  At infinity the norm is positive for an imaginary quadratic
extension and unrestricted for a split one.  These facts give every
entry, or equivalently their quadratic Hilbert symbols.
The displayed images generate each full $\operatorname{Gal}(B_i/\Q)$.

For a refinement of $X_i$ by an integer $e\geq2$, choose the desired
new root near $1$ at every controlled finite place, and positive at
infinity.  The mixed-refinement obstruction is the product of
$\operatorname{rec}_v(X_{i,v}/\eta_v^e)|_{B_i}$, with $\eta_v=1$ in these choices.
Replacing $X_{i,v}$ by its negative is allowed because $m_i$ is even.
It multiplies that obstruction by the corresponding displayed generator
and changes no center.  Select the sign changes whose product is the
inverse of the obstruction.  Its full value is then the identity,
not merely its restriction to one selected character.

The established single-mixed-refinement lemma now gives an everywhere
locally soluble cover with actual map
\begin{equation}\label{eq-c3-sel512-refinement}
 b_i'=b_i b^{m_i},\qquad m_i'=e m_i,\qquad X_i=bY_i^e,
\end{equation}
preserving every prescribed old center.  Because $m_i$ is even,
$b_i'$ remains positive, whatever real sign was chosen for $b$.
Its squareclass is unchanged, so the same field and sign calculations
remain available at every later stage.
\end{proof}

\emph{An explicit initialization with balanced root characters.}
The sign correction of Lemma~\ref{lem-c3-sel512-boundary-fields}
can instead be replaced by one initial balancing calculation and an
invariant that all subsequent new roots have trivial individual
boundary characters.  We give the complete finite certificate for
that initialization.

The curve $C$ has degree $4^3=64$ over the $T$-line.  The separate
simple zeros of its three radicands prove geometric independence.
There are four inertia indices equal to four; hence its compactification
has genus $33$ and its boundary has $64$ geometric points.  These
facts also hold in residue characteristic outside $S$.
The estimate in Lemma~\ref{lem-mixed-geometry} gives an interior
residue point whenever
\[
 p+1-66\sqrt p-64>0.
\]
This inequality holds for $p>4500$.  All three residue roots are
nonzero, so an ordinary point over $\mathbf Q_p$ with unit roots
follows by Hensel lifting at its chosen center.

For each of the $610$ primes $p\leq4500$, and for the additional prime
$r$, the following finite rational calculation gives the required
point.  At the nine prescribed primes use the specified $T_p$.
At every other prime try, in this order,
\[
 \begin{gathered}
 R;\qquad i+a_i p^e
   \quad(i=0,1,h,\ e=-8,-4,4,8);\\
 h+(R-h)s^2p^4\quad(1\leq s\leq21);\qquad
 T=1,\ldots,p-1.
 \end{gathered}
\]
Discard $T=0,1,h,c$.  Write
$(T-i)/a_i=p^{v_i}u_i$, with $u_i$ a unit.  Accept a candidate when
$4\mid v_i$ for all three coordinates and
\[
 u_i\equiv1\pmod {16}\quad(p=2),\qquad
 u_i^{(p-1)/\gcd(4,p-1)}\equiv1\pmod p\quad(p\ne2).
\]
In addition, for each generator $b$ of $B_i$ which is a nonsquare
unit modulo the odd prime $p$, require $8\mid v_i$.
All these tests use integers, rational valuations and modular
exponentiation.  Exhausting this finite list gives a survivor at all
$611$ primes.  The counts by the first successful family are
\[
 \begin{array}{c|rrrrr}
 \text{family}&\text{prescribed}&R&i+a_ip^e&h+(R-h)s^2p^4&1\leq T<p\\\hline
 \text{count}&9&454&39&0&109.
 \end{array}
\]
The displayed fourth-power tests are necessary and sufficient by
Hensel's lemma and the dyadic unit calculation above.  At every
unramified nonsplit boundary character the additional test makes
the root valuation $v_i/4$ even, and therefore makes that character
of the root trivial.

At two the three ratios are $17$ modulo $32$.  Their fourth roots
can be chosen to be $5,3,5$ modulo $8$, respectively: a fourth root
of a unit congruent to $17$ modulo $32$ is congruent to $3$ or $5$
modulo $8$, and changing its sign exchanges these choices.
Against the ordered generators of the three boundary fields, the
quadratic Hilbert-symbol bits of these roots are
\[
 (1,1),\qquad(0),\qquad(0,0).
\]
At infinity choose the point with center $R$ and roots
$(-1,1,Q_0^{-1/2})$; its three rows of bits are exactly the same.
At $3$ and $191$ the initial roots are units and may be chosen with
square residue, since these primes are $3$ modulo four and changing
a root's sign exchanges its two quadratic characters.  Every
boundary character is then zero at these primes.  All remaining
finite places are unramified for the boundary fields, and the
preceding valuation condition, or the unit-root construction for
$p>4500$, gives zero there.  Consequently the global character sum
of each root is zero.  For the last two coordinates its individual
local characters are already zero everywhere; only the first
coordinate has the two cancelling nonzero rows at two and infinity.

\emph{Direct refinement from the balanced root characters.}
Here is the corresponding direct form of the approximation step.
Suppose the current exponents are $n_j$, all divisible by four,
and refine the $i$th equation by $X_i=uY_i^m$.  Enlarge the control
set before choosing $u$: include all old protected and coefficient
primes, primes dividing the exponents, collision and denominator
primes, ramified primes of the actual boundary splitting field,
and all primes up to $(8D'+8)^2$, where $D'=m\prod_j n_j$.
The genus and boundary estimates are $2g-2\leq2D'$ and at most
$4D'$ points over the four branch values, so this bound suffices
for an ordinary residue point with unit roots.  Avoiding the additional
value $c$ is achieved within its open residue disc after lifting;
the divisors of all $c-i$ are included in the controlled set.
At any newly controlled prime retain an old unit-root point.  Its
characters vanish because that prime is unramified in the boundary
fields.

Let $b_0$ be the rational number with the sign of the chosen real
$X_i$, valuation $v_p(X_i)$ at every controlled finite prime, and
zero valuation elsewhere.  Choose a modulus $M$ supported on the
control set, divisible by the conductor of $B_i$, with powers large
enough for the required local root neighborhoods.  The numbers
$X_i/b_0$ are controlled local units.  Their CRT residue
$\gamma\in(\mathbf Z/M\mathbf Z)^\times$ acts trivially on $B_i$:
this follows by subtracting reciprocity for $b_0$ from the zero
global boundary-character sum for $X_i$.

Let $L_i$ be the splitting field of the actual mixed boundary algebra
and put $N=\mathbf Q(\mu_M)$.  In
$G=\operatorname{Gal}(L_iN/\mathbf Q)$, the subgroup generated by
the commutator subgroup and all stabilizers of boundary root tuples
fixes exactly $B_i$.  Indeed, taking fixed fields intersects the
maximal abelian subextension with every actual root-tuple field;
this is the fixed-field calculation of
Lemma~\ref{lem-puncture-common-stabilizers}, now applied to the
mixed boundary algebra.  Since the cyclotomic
quotient is abelian and $B_i\subset N$, the images of those stabilizers
generate $\operatorname{Gal}(N/B_i)$.  Express $\gamma$ as a finite
product of such images.  Chebotarev supplies distinct fresh primes
realizing the corresponding Frobenius classes, outside any specified
finite set, and an extra completely split prime may be inserted
\cite[Theorem~8.31, p.~147]{sel-MilneANT}.
Their product $q_1\cdots q_s$ equals $\gamma$ modulo $M$, and each
prime has an actual residue root tuple at the boundary.  Set
\[
 u=b_0q_1\cdots q_s.
\]
At a controlled place, $X_i/u$ is sufficiently close to one that
$Y_i=(X_i/u)^{1/m}$ exists in an arbitrarily small neighborhood
of one.  That neighborhood can be chosen to consist of local
squares.  At infinity take the positive root, since $u$ has the
sign of $X_i$.  The center and every other old root remain unchanged.

At a fresh coefficient prime take $Y_i=1$ and
$T=i+b_i u^{n_i}$, where $b_i$ is the current coefficient.
Its reduction is the $i$th boundary, and the simultaneous residue
root tuple lifts the other coordinates by Hensel's lemma.  All new
roots are units there.  At every remaining prime the good-prime
bound gives unit roots.  Thus the refined cover is everywhere
locally soluble and every prescribed center is retained literally.
Every new root has trivial individual boundary characters: at
controlled finite places it is a square, at infinity it is positive,
and at every new uncontrolled place it is a unit in an unramified
character.  The other roots retain this property once they have it.
After the first refinement of coordinate zero, therefore, every
individual root-symbol is zero, so the same argument applies
indefinitely without further sign correction.  Each inserted
completely split prime gives the permanent valuation $n_i$ in its
new coefficient and zero in the other coordinates, exactly as in
Lemma~\ref{lem-c3-sel512-cantor}.

\begin{lemma}[A Cantor family with prescribed centers]\leavevmode\clubpenalty=10000\relax\label{lem-c3-sel512-cantor}\ignorespaces
There is a continuous family of triples
$(U_0,U_1,U_h)\in(\widehat{\Q^\times})^3$ indexed by
$\{0,1\}^{\mathbf N}$ such that each triple is ordinary at every
finite place, has the displayed nine exact $T_p$, has positive real
signs, and reduces to $(a_0,a_1,a_h)$ modulo four.
The harmonic pair
\begin{equation}\label{eq-c3-sel512-harmonic-pair}
 A=-4U_0U_1,\qquad B=4U_h^2
\end{equation}
separates any two different indices.  Both its coordinates have
infinitely many nonzero ordinary integer prime valuations.
\end{lemma}
\begin{proof}
Start with~\eqref{eq-c3-sel512-old-quartic}, its nine points from
Lemma~\ref{lem-c3-sel512-nine-points}, and its real center $R$.
Protect these centers permanently.  We build a binary tree of locally
soluble mixed covers.  In round $n\geq1$, refine the three coordinates
$0,1,h$ successively, each with $e=n+1$.  Thus, after round $n$, all
three exponents are $4(n+1)!$.  This divisibility sequence is cofinal
among all positive integers; a sequence containing only powers of two
would not suffice for the present full completion.

At each individual step include in the finite control set every
previously protected prime, every prime already in a coefficient
support, the first $n$ rational primes, and all the ramification,
denominator, exponent and geometric-bound primes required by the
mixed-refinement lemma.  At a newly controlled prime choose an ordinary
point of the old locally soluble cover and protect its center thereafter.
All centers avoid $0,1,h,c$.  The already prescribed centers are
retained literally.  Their old roots can be reselected over those
same centers for the sign correction of
Lemma~\ref{lem-c3-sel512-boundary-fields}.  Then apply~\eqref{eq-c3-sel512-refinement},
with the new root in a sufficiently small unit neighborhood of $1$
at every controlled finite prime.

At a fresh prime $q$ supplied by the refinement lemma,
$v_q(b_i')=m_i$ and all other old coefficients are units.
Choose the local point whose new roots are units.  Its center
therefore satisfies
\[
 v_q(T-i)=m_i,\qquad v_q(T-j)=0\quad(j\ne i).
\]
Choose $q$ outside every already used support or protected set and
protect this center from the next step onwards.  The finite control
set contains all marking-difference primes, so the zero valuations
for the other coordinates are consistent and exact.  Each coordinate
receives one such new private prime in every round.

We implement the binary choice at the coordinate-zero refinement.
First construct a child and one of its fresh private primes $q$.
For the other child, return to the same parent cover and add that $q$
to the finite control set.  The first child's prime can be chosen
larger than the uniform geometric bound and outside all old bad
primes.  The established good-prime geometry therefore supplies an
ordinary old point at $q$ with every coordinate root a unit and all
$T-i$ units.  Prescribe this point for the second child, choose its
new root near $1$, and exclude $q$ from its fresh support.  Its center
at $q$ is then protected with all three valuations zero.  By contrast,
the first child has protected valuations $(m_0,0,0)$ there.
Every descendant preserves the respective center.  Refine the two
remaining coordinates in both children as above and repeat the round.

These choices define an actual countable tree.  If a specified choice
rule is desired, fix enumerations of rational numbers, primes, finite
residue neighborhoods, and the finitely many root signs, and always
choose the first admissible data supplied by the two established
existence lemmas.  An ordinary projection to the $T$-line is étale,
so its local image is open and contains a rational center; such centers
can be selected by that enumeration.  The sign correction is a finite
linear equation over $\F_2$ with the displayed full-rank matrices.
No computational runtime or bound on the size of the fresh primes is
being asserted.

Along an infinite branch the rational coefficient classes are compatible:
$b_i'/b_i=b^{m_i}$ at each change.  Their inverse limits along the
cofinal exponents define $U_i\in\widehat{\Q^\times}$.
Every fixed finite prime eventually enters the protected set.  At
every later exponent the single protected center has an actual local
point above it.  Hence the local completed classes are exactly
\[
 (U_0)_p=[T_p^{\rm lim}],\quad
 (U_1)_p=[T_p^{\rm lim}-1],\quad
 (U_h)_p=[T_p^{\rm lim}-h],
\]
where $T_p^{\rm lim}$ is that fixed ordinary center.  At the original
nine primes it is the displayed $T_p$.  No limit of points approaching
a puncture is used.  Compatible choices of roots themselves are not
required for these Kummer equalities; all local fibers over the fixed
center are nonempty at every level, and the coefficient classes are
compatible through the actual maps.

The signs of every rational coefficient remain positive and the real
center remains $R>1$.  Modulo four the classes are the initial $a_i$.
At a private prime of coordinate zero or one, the first harmonic
coordinate in~\eqref{eq-c3-sel512-harmonic-pair} has the positive ordinary
valuation $m_i$, with no cancellation from the other coordinate.
At a private prime of coordinate $h$, the second has valuation $2m_h$.
Thus both coordinates have infinite support, with ordinary integer
valuations.

At the first binary divergence, the separating prime $q$ has valuation
$m_0$ in the first harmonic coordinate of every descendant of one
child, and zero in every descendant of the other.  This proves
injectivity after taking the harmonic pair, not just injectivity of
the old triple.  For each fixed exponent $N$, a sufficiently deep
finite prefix fixes all three coefficient classes modulo $N$, because
$N\mid4(n+1)!$ eventually.  The map of the binary sequence space to
the completed triples and then to the harmonic pairs is therefore
continuous.  The target is Hausdorff, so compactness of Cantor space
makes this continuous injection a topological embedding.
\end{proof}

\emph{Choosing a separating prime before the two children.}
The binary choice can also be made with one prospective completely
split prime.  Before refining coordinate zero, choose a fresh prime
$q$ split in all three $B_i$ and in the current boundary splitting
field at $T=0$, beyond the geometric bound and outside the old
supports.  In one child prescribe
\[
 T_q=b_0^{\rm cur}q^{n_0},\qquad X_0=q,
\]
and lift unit roots in the other two coordinates from the split
boundary fiber.  In the other child prescribe a point having all
three roots units, supplied by the good-prime bound.  Put $q$ in
the control set before making either refinement.  Its boundary
characters are trivial in both children, including the nonunit
root in the first child, because $q$ splits in every $B_i$.
The resulting valuations of the first harmonic coordinate are
$n_0$ and zero, respectively.  They remain so in every descendant.
This gives the same permanent separation and continuity argument
as the construction in Lemma~\ref{lem-c3-sel512-cantor}.

\emph{Completion of the theorem and controls.}

\begin{proof}[Proof of Theorem~\ref{thm-sel-512}]
Lemmas~\ref{lem-c3-sel512-curve} and~\ref{lem-c3-sel512-group} prove the exact curve,
arithmetic normality, geometric group, order, and nilpotency assertions.
Proposition~\ref{prop-c3-sel512-no-section} proves the complete finite-quotient
obstruction, with arbitrary allowed local images at every unspecified
place.

For each branch of Lemma~\ref{lem-c3-sel512-cantor}, the harmonic pair has local
ordinary center $x=4T(1-T)$, because
\[
 -4T(T-1)=x,\qquad 4(T-h)^2=1-x.
\]
The protected centers avoid $0,1,h$, so $x\ne0,1$ at every finite
place.  At the nine initial places these are precisely the required
$x_p$.  Its real signs are $(-,+)$, realized by $4R(1-R)<0$;
no unrelated fixed sign convention is imposed.
The square map from fourth-power classes to eighth-power classes and
$U_i\bmod4=[a_i]$ give
\[
 [A^2B]_8=[64(U_0U_1U_h)^2]_8=[64a^2]_8.
\]
Thus every family member satisfies exactly the stated eighth-power
condition.  The continuity, injectivity and infinite-support assertions
are those proved in Lemma~\ref{lem-c3-sel512-cantor}.

Finally suppose one of these pairs were the image of a full Selmer
section.  At a finite cusp zero its second coordinate would be $1$,
at cusp one its first coordinate would be $1$, and at cusp infinity
their ratio would be $-1$.  None is compatible with the completed
classes of $(x,1-x)$ for an ordinary $x\in U(\Q_p)$: injectivity of
$\Q_p^\times\to\widehat{\Q_p^\times}$ would give, respectively,
$x=0$, $x=1$, or $1-x=-x$.
Thus all finite localizations of this section are ordinary, with
exactly the constructed centers.  Its image in $\Pi_U/K$ would have
the prescribed nine-place data and eighth-power character, contradicting
Proposition~\ref{prop-c3-sel512-no-section}.  This proves the final assertion.
\end{proof}

\emph{The role of compactification and the prescribed centers.}
Using affine homology before filling the four punctures gives dimension
nine and a geometric quotient of order $8\cdot2^9=4096$.  The group of
order $512$ therefore requires the compact homology calculation.
The rational boundary point $O$ gives a genuine global point section
on the compact quotient.  Its value $(a,d)$ has nonzero finite
invariants at $3,7,17,139$, and zero at the other primes in $S$;
the sum is zero.  Thus the specified nine-center pattern is essential:
it is not a constant evaluation assertion on all of $D(\mathbf Q_p)$.
Finally, infinite support by itself need not survive a product.
The classes $V$ and $V^{-1}$ may both have infinite support while
their product is $1$.  The private-prime separation proves the
infinite-support assertions for the harmonic pair itself.

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-sel-harmonic}\ignorespaces
For each source triple in this construction the completed coordinates at $0,1,1/2$ are everywhere ordinary, but the same local centers cannot acquire a completed coordinate for $c=-338/191$.
\end{corollary}
\begin{proof}
At the chosen centers the symbols $(T_p-c,d)$ sum to $1/2$ by the proper-curve computation. The construction avoids $c$ at each retained center, so these local symbols are defined on nonzero numbers. A completed new coordinate would give a rational squareclass with these local symbols at every place, contradicting global reciprocity.
\end{proof}

\providecommand{\NilQ}{\mathbb Q}
\providecommand{\NilZ}{\mathbb Z}
\providecommand{\NilF}{\mathbb F}
\providecommand{\NilGQ}{G_{\mathbb Q}}
\providecommand{\Nilcts}{\mathrm{cts}}

\chapter{Integral nilpotent obstructions and their limits}
\label{ch:integral-nilpotent-obstructions}
\begin{readerhead}
\rhitem{The question.}
Conjecture~A again \cite[cote~149, scan~56]{GrothCote149}, now tested on the nilpotent quotients of the
fundamental group of \(U\). For a prime \(\ell\), let \(N_r\) be the quotient of the pro-\(\ell\) geometric
fundamental group, a free pro-\(\ell\) group on two generators, by the \((r+1)\)-st term of its lower central
series. A section of \(N_r\rtimes G_{\mathbb Q}\) lifts to \(N_{r+1}\rtimes G_{\mathbb Q}\) if and only if a
class in \(H^2(G_{\mathbb Q},\mathbb Z_\ell(r+1))^{b}\) vanishes, where \(b\) is the rank of the next graded
piece. The chapter computes such classes with integral coefficients at \(\ell=37\), the first irregular prime.

\rhitem{What it proves.}
There is a family \((\tau_a)_{a\in\mathbb Z_{37}}\) of sections of class \(31\), all with the abelian
coordinates \(([37],[-36])\) of the point \(37\) and equal to its section up to class \(30\), whose obstruction
to class \(32\) is \(a\,\Omega\) with \(\Omega\) of exact order \(37\): the section \(\tau_a\) lifts if and only
if \(37\) divides \(a\) (Theorem~\tref{thm-nil-realized}). At each weight \(w=32+36j\), \(j\ge0\),
the generator \(\Omega_w\) has exact order \(37^{v_{37}(B_w/w)}\).
These orders are unbounded. Multiplying by \(a\) can lower the
order or kill the class (Theorem~\tref{thm-nil-weights}). These obstructions vanish at
every place and modulo every power of \(37\) (Theorem~\tref{thm-nil-finite-invisible}): no local condition and no
finite coefficient module sees them. For ordinary pairs: for every \(R\) there is an ordinary pair with infinite
supports and a section of class \(R\) for all primes \(\ell\) at once (Theorem~\tref{thm-nil-allprime}), and it
can be chosen so that it has no section of some later class, with a bound for that class
(Theorem~\tref{thm-nil-later}). In a separate family the first
failure at five occurs in class four (p.~\pageref{sec-iiib-five}).
For one fixed abelian cocycle the lifts of class \(r\) form a compact space, so a
pair with lifts of every class has a section of the full pro-\(\ell\) group (Theorem~\tref{thm-nil-fixed-fibre},
Corollary~\tref{cor-nil-inverse-limit}). The corresponding statement for the whole fundamental group: an ordinary
pair with its local points is the pair of a section with these localizations if and only if every finite quotient
has a section with them (Corollary~\tref{cor-sel-fixed-pair-finite-tests}); and a compact family of pairs none of
which belongs to a section is excluded by one finite quotient (Proposition~\tref{prop-sel-compact-family-tests}).

\rhitem{What it rests on.}
The cup product of McCallum and Sharifi in the cohomology of cyclotomic fields \cite{NilMS}; the obstruction
theory of Ellenberg as developed by Wickelgren \cite{NilWickelgrenThree,NilWickelgren}; the \(K\)-groups of
\(\mathbb Z\), from Weibel's book \cite{NilWeibel}, for the orders of the groups \(H^2\); Kellner's theorem on
irregular pairs \cite{NilKellner} for unboundedness; Hall's bases of free Lie rings \cite{NilHall}; the descent
theorem of Harari and Stix \cite{HarariStix2010}. Sections of pro-\(p\) quotients that do not come from points
were first constructed by Hoshi \cite{NilHoshi}.

\rhitem{What stays open.}
Can one infinitely supported ordinary pair lift through every nilpotent
depth? The pairs in Theorem~\tref{thm-nil-allprime} can depend on \(R\).
The full finite tests have a different answer (p.~\pageref{par:iiib-gln-tests}).
\end{readerhead}

\section[Integral nilpotent obstructions]{Integral nilpotent obstructions in the arithmetic tripod}
\label{ch:nilpotent}\label{sec-sel-nil}\label{sec-sel-all-depth}

McCallum and Sharifi's cyclotomic cup-product calculation is the arithmetic
starting point of this section \cite[Theorem~7.5, Theorem~8.2 and
Corollary~8.3, author pp.~20 and~23]{NilMS}. Ellenberg's obstruction
program, as recorded and developed by Wickelgren, supplies the central
lifting framework \cite[\S12.1 and (12.3)]{NilWickelgrenThree}.
The integral cohomology groups and their orders come from the
arithmetic \(K\)-theory comparison in Weibel
\cite[VI.8.2, VI.9.11 and VI.10.1]{NilWeibel}; unboundedness uses
Kellner's nonsingular irregular-pair theorem
\cite[Theorem~3.1, author pp.~8--9]{NilKellner}.
The constructions below explain exactly how these human inputs yield
the stated section families and the later empty fibers.

\subsection{Grothendieck's section problem and the results}
\label{sec-nil-intro}
This section studies integral nilpotent approximations to the
arithmetic fundamental group of the projective line minus three points.
Grothendieck's point-or-cusp section conjecture predicts that every
section of the full arithmetic group of a hyperbolic curve over a
finitely generated characteristic-zero field comes from a rational point
or a rational boundary packet \citep[cote~149, \S3, Conjecture~A,
scan~56]{GrothCote149}. Over number fields see
\cite{IIIBConstantterm} and p.~\pageref{par:iiib-gln}.
Here the geometric group is replaced by nilpotent quotients.
The arithmetic Galois group stays whole.

An obstruction theory asks whether a section of one quotient can be
lifted through the next central extension. A nonzero possible
cohomology group does not answer that question: one must construct a
section and evaluate its obstruction. A further distinction matters
when the abelianization is fixed. One failed predecessor does not
exclude a different predecessor above the same pair. Our first result
evaluates such predecessor obstructions, and the second constructs
pairs for which the entire fiber eventually fails.

Put $U=\mathbf P^1_{\NilQ}\setminus\{0,1,\infty\}$ and
$G=G_{\NilQ}=\operatorname{Gal}(\overline\NilQ/\NilQ)$. The rational tangent
at zero directed to one defines an arithmetic action on the free
geometric pro-$\ell$ group $F_\ell$, for each prime $\ell$. Define the
closed lower central series and its quotients by
\[
 \Gamma_1F_\ell=F_\ell,\qquad
 \Gamma_{r+1}F_\ell=\overline{[F_\ell,\Gamma_rF_\ell]},\qquad
 N_{r,\ell}=F_\ell/\Gamma_{r+1}F_\ell,
 \quad E_{r,\ell}=N_{r,\ell}\rtimes G.
\]
We use $[u,v]=uvu^{-1}v^{-1}$, and abbreviate $N_{r,37},E_{r,37}$
to $N_r,E_r$. A section is a continuous splitting; its class is taken
modulo conjugacy by the geometric kernel. Relative to the tangent,
a section is a continuous crossed homomorphism, or nonabelian
one-cocycle. All cohomology with compact coefficients is computed by
continuous cochains. In particular it is not automatically the inverse
limit of finite-coefficient cohomology groups.

Write $[a]$ for the class of $a\in\NilQ^\times$ in the full power
completion $\widehat{\NilQ^\times}$, and $\kappa_\ell(a)$ for its
image in $H^1(G,\NilZ_\ell(1))$ under the Kummer map. We omit the
subscript when $\ell=37$. Fix free inertia generators $x,y$ at
zero and one, with the chosen tangential paths.

For a finite set of places $S$ containing the archimedean place, $G_S$
denotes the Galois group unramified outside $S$; below
$S=\{37,\infty\}$ and $S'=\{2,3,37,\infty\}$ unless indicated.
Put $T=\NilZ_{37}(32)$ for the weight-thirty-two calculation. The Tate module $\NilZ_\ell(w)$ is rank one, with action by the $w$th
power of the cyclotomic character. The degree-$w$ lower-central layer
$L_w=\Gamma_wF_{37}/\Gamma_{w+1}F_{37}$ is a direct sum of $b_w$
copies of $\NilZ_{37}(w)$, with $b_w$ given by the Witt formula in
Theorem~\ref{thm-nil-weights}. We write $B_w$ for the Bernoulli numbers,
with $B_1=-1/2$, $\mu$ for the M\"obius function, and
$v_{37}(37)=1$.
\begin{theorem}[Exact integral obstruction orders]\leavevmode\clubpenalty=10000\relax\label{thm-nil-weights}\ignorespaces
For every $w=32+36j$, $j\ge0$, put
\[
 h_w=v_{37}(B_w/w),\qquad M_w=37^{h_w},\qquad
 b_w=\frac1w\sum_{d\mid w}\mu(d)2^{w/d}.
\]
There is a family $(\tau_{w,a})_{a\in\NilZ_{37}}$ of pairwise geometrically nonconjugate class-$(w-1)$ sections with the same class-$(w-2)$ projection as the point-$37$ section, and $\tau_{w,0}$ is that point section. Its next obstruction is
\[
 \operatorname{ob}_{w}(\tau_{w,a})=a\Omega_w,
 \qquad \Omega_w\in H^2_{\Nilcts}(G_{\NilQ},\NilZ_{37}(w))^{b_w},
\]
where $\Omega_w$ has exact order $M_w$. Thus a class-$w$ lift exists exactly for $a\in M_w\NilZ_{37}$. The orders of the generators are unbounded. The order of an individual
obstruction is
\[
  \operatorname{ord}(a\Omega_w)=
     37^{h_w-\min\{h_w,v_{37}(a)\}},\qquad v_{37}(0)=+\infty .
\]
For example, at weight $284$ the parameters $1,37,37^2$ give
orders $37^2,37,1$, respectively. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~7.5 and Corollary~8.3, author pp.~20,23]{NilMS}.} The point-$37$ pair already has a full point section. Thus Theorem~\ref{thm-nil-weights}
excludes particular predecessors above that pair, not the pair itself.
Its arithmetic source is the nonzero cup in
\citet[Theorem~7.5 and Corollary~8.3, author pp.~20,23]{NilMS};
the new assertion is the realization of its full integral orders by
sections, including classes beyond the coefficient prime.

\begin{definition}[Ordinary completed pairs]
\leavevmode\clubpenalty=10000\relax\label{def-nil-ordinary}\ignorespaces
Write $\widehat{\NilQ^\times}=\varprojlim_n\NilQ^\times/(\NilQ^\times)^n$,
with the index ordered by divisibility. A pair $(A,B)$ in its square is
\emph{ordinary} if at every finite prime $q$ there is
$x_q\in\NilQ_q\setminus\{0,1\}$ whose Kummer pair is the localization
of $(A,B)$, and its real signs are $(+,-)$. The prime support of a
coordinate is the set of its nonzero completed valuations. An ordinary
local valuation is an integer. No almost-all-unit condition is included
in this definition.
\end{definition} \sourcecredit{The inputs are \citet[Theorem~7.5 and Corollary~8.3, author pp.~20,23]{NilMS}.} A rational point $t>1$ gives the ordinary pair $([t],[1-t])$. The following result
allows both coordinates to have infinite support. The finite Magnus
quotient modulo $N$ means the truncated noncommutative expansion
$x\mapsto1+X$, $y\mapsto1+Y$, through the specified degree, with
coefficients reduced modulo each prime power dividing $N$. It retains
the induced arithmetic action. Agreement of sections means agreement
of representative cocycles in this finite quotient.
\begin{theorem}[Finite-depth ordinary pairs and later empty fibers]
\leavevmode\clubpenalty=10000\relax\label{thm-nil-allprime}\ignorespaces
Put $\widehat N_R=\prod_\ell N_{R,\ell}$ and
$\widehat E_R=\widehat N_R\rtimes G$.
For every finite $R\ge32$, integer $N\ge1$, and finite set
$W\subseteq\{32+36j:j\ge0\}$ whose elements are at most $R$,
there exist an ordinary completed pair $(A,B)$ with both prime
supports infinite and a continuous section $\sigma_R$ of
$\widehat E_R\to G$ with that abelianization. Its representatives
can be chosen to agree with the point-$37$ section in the finite
arithmetic Magnus quotient modulo $N$. Both $A/[37]$ and $B/[-36]$
are global $N$th powers in $\widehat{\NilQ^\times}$.

For every $w\in W$ there is a separate family
$(\tau_{w,a})_{a\in\NilZ_{37}}$ of pairwise geometrically
nonconjugate sections through class $w-1$. Their zero member is
the projection of $\sigma_R$, and all members have its class-$(w-2)$
projection and the same abelianization $(A,B)$. Their obstruction
to class $w$ is $a\Omega_w$, supported only at coefficient $37$,
where $\Omega_w$ has exact order $M_w$ as defined in
Theorem~\ref{thm-nil-weights}. Such a lift exists exactly when
$a\in M_w\NilZ_{37}$. Compatibility of the separate twists as $w$
varies is not asserted. The finite-support point families in
Theorem~\ref{thm-nil-weights} also have this full-pronilpotent
interpretation.

These choices may additionally be made so that the pair has no full
geometrically pro-$37$ section. There is a finite prime $q$ with
$e=v_q(A)>0$ such that the least empty pro-$37$ class $r_{37}$
and the least empty full-pronilpotent class $r_{\rm nil}$ satisfy
\[
 R<r_{\rm nil}\le r_{37}\le10\bigl(37^{v_{37}(e)+1}-1\bigr).
\]
The pair may depend on $R,N,W$; $W$ may be empty. Existence of
one ordinary infinite-support pair surviving every depth remains open.
\end{theorem}

The pair in Theorem~\ref{thm-nil-allprime} may vary with the prescribed
depth. This leaves a concrete question: does any one ordinary pair with
infinite support admit compatible sections at every class and every
coefficient prime? Theorem~\ref{thm-nil-fixed-fibre} proves the
compactness needed once the same abelian cocycle is fixed. It does not
interchange those quantifiers.

For a different family above the completed coordinates of
Proposition~\ref{prop-sel-infinite}, already the fourth class
at coefficient five can have empty fibre. The argument on
p.~\pageref{sec-iiib-five} gives a class-three lift, then uses two
support primes to obstruct \emph{every} class-four lift.
The proof also explains why the class-two local matches alone
do not force the class-three matches.

There is also a separate failure of passage from finite coefficients to
integral cohomology. The following result applies to the obstruction
classes in Theorem~\ref{thm-nil-weights}.
\begin{theorem}[Integral obstructions invisible to finite coefficients]\leavevmode\clubpenalty=10000\relax\label{thm-nil-finite-invisible}\ignorespaces
Let $w=32+36j$, $j\ge0$. For every $n\ge1$, the composite
\[
 H^2_{\Nilcts}(G_S,\NilZ_{37}(w))\longrightarrow
 H^2_{\Nilcts}(G_{\NilQ},\NilZ_{37}(w))\longrightarrow
 H^2(G_{\NilQ},\NilZ/37^n(w))
\]
is zero, although its first arrow is injective. The same holds with
$S'=\{2,3,37,\infty\}$ in place of $S$.
In particular every obstruction $a\Omega_w$ in Theorem~\ref{thm-nil-weights}
restricts to zero at every place and has zero reduction at every finite coefficient exponent. Its fixed class-$(w-1)$ predecessor has an integral class-$w$ lift locally at every place.
Every central pushout of the class-$w$ extension by
$L_w\to L_w/37^nL_w$ therefore admits a lift of its fixed integral
class-$(w-1)$ predecessor. If $a\notin M_w\NilZ_{37}$, these lifts cannot
be chosen compatibly as $n$ varies. The nonzero integral obstruction
belongs to the kernel of
\[
 H^2_{\Nilcts}(G_{\NilQ},\NilZ_{37}(w))\longrightarrow
 \varprojlim_n H^2(G_{\NilQ},\NilZ/37^n(w)),
\]
which is the derived inverse-limit group
$\varprojlim{}^1_n H^1(G_{\NilQ},\NilZ/37^n(w))$. \end{theorem} \sourcecredit{The inputs are \citet[\S12.1 and (12.3), author pp.~1--3]{NilWickelgrenThree}; \citet[Propositions~2.8 and~2.12, arXiv version pp.~8--11]{NilWickelgren}; \citet[Theorems~1.1--1.2, author pp.~2--5]{NilWickelgrenLater}; \citet[Theorem~VI.8.2, Corollary~VI.8.3 and \S VI.10]{NilWeibel}; \citet[Definition~2.3 and Theorem~3.1]{NilKellner}; \citet[Theorems~A--B, May 2010 author version, pp.~3--5]{NilHoshi}; \citet[Theorem~2.4, Corollary~2.5 and Remarks~2.5.1--2.5.3,
pp.~9--11]{NilHoshiTsujimura}; \citet[\S4, Theorem~4.1, p.~581]{NilHall}; \citet[Section~2, author p.~2]{NilHuebschmann}; \citet[\S\S2--4]{NilCantEick}.} \subsubsection{Earlier work and the contribution}
Ellenberg's lower-central obstruction program, as described in
\citet[\S12.1 and (12.3), author pp.~1--3]{NilWickelgrenThree}, and
Wickelgren's Massey-product calculations provide the established
framework. In \citet[Propositions~2.8 and~2.12, arXiv version pp.~8--11]{NilWickelgren},
the defining system is specified and the coefficient-prime set excludes
divisors of the factorial of the class. Her later results concern
selected higher products with two occurrences of one coordinate
\citep[Theorems~1.1--1.2, author pp.~2--5]{NilWickelgrenLater}.
We keep the integral arithmetic action and use only two adjacent
weights at a time; their splitting needs inversion of two, with no
bound on the class at the fixed odd prime.

The nonzero cup product belongs to McCallum and Sharifi.
The integral comparison and order calculation are established
$K$-theory inputs, stated at the exact versions in
\citet[Theorem~VI.8.2, Corollary~VI.8.3 and \S VI.10]{NilWeibel}.
Kellner's irregular-pair theorem supplies the unbounded orders
\citep[Definition~2.3 and Theorem~3.1]{NilKellner}. We compute the
nonsingularity input explicitly and prove the passage from those
arithmetic classes to the section families. The published
McCallum--Sharifi computation is used as their theorem.

Nongeometric pro-$p$ sections were already constructed by
\citet[Theorems~A--B, May 2010 author version, pp.~3--5]{NilHoshi}, for regular primes and
specified hyperbolic curves over number fields.
\citet[Theorem~2.4, Corollary~2.5 and Remarks~2.5.1--2.5.3,
pp.~9--11]{NilHoshiTsujimura} give explicit lifts of algebraic $p$-unit
pairs under regular-prime and cyclotomic hypotheses. Their question
about full sections at irregular primes remains separate from the
partial predecessor families here. Theorem~\ref{thm-nil-allprime} proves
simultaneous integral finite-depth lifting for ordinary completed pairs
with infinite support, and a choice for which every sufficiently deep
predecessor is excluded. It does not construct a full nongeometric
section at thirty-seven.

\subsubsection{Structure of the argument}
The arithmetic comparison, cyclotomic cup product, and irregular-pair
lifting theorem are used at the precise scopes given above. The proofs
below supply the passage to integral section families, the convergent
prime-support construction, the later exclusion of the entire fiber,
and compactness with a fixed abelian cocycle.

\subsection{Proof overview}
Theorem~\ref{thm-nil-weights} has three steps. First, the integral
arithmetic comparison calculates a cyclic obstruction group of order
$37^{v_{37}(B_w/w)}$ and a primitive class in the preceding odd
weight; Lemma~\ref{lem-nil-allcups} identifies the generating cup.
Second, the two adjacent lower-central layers split integrally
(Lemma~\ref{lem-nil-adjacent}). Twisting the point section in the lower
layer then gives a section whose next defect is exactly a scalar
multiple of that cup. A primitive Magnus coefficient prevents
cancellation by the other Kummer coordinate. Third, integral inflation
preserves this order (Lemma~\ref{lem-nil-inflation}), and the positive
weights give geometric nonconjugacy (Lemma~\ref{lem-nil-stabilizer}).
Kellner's theorem and the explicit irregular digit prove unboundedness
in Proposition~\ref{prop-nil-unbounded}.

For Theorem~\ref{thm-nil-allprime}, the main difficulty is continuity of
integral corrections at infinitely many support primes.
Proposition~\ref{prop-nil-ordinary37} chooses disjoint prime supports by
compatible radical and congruence conditions, so that the resulting
completed pair is locally ordinary. Its exponents contain factorials
and the required Frobenius factors. Lemma~\ref{lem-nil-strictlocalization}
identifies the obstruction quotient with a restricted product modulo
the literal image of Frobenius minus one. The construction makes the
quotient residues tend to zero, allowing the continuous correction
induction of Proposition~\ref{prop-nil-finite-depth37}. A single integral
annihilator at each weight handles every coefficient prime, with the
real term kept at two. Uniformly convergent cup primitives preserve
the finite set of obstruction families.

To make the later fiber empty, choose one support prime with a
nonidentity central Heisenberg Frobenius image. Every class-two section
above the pair has that same reduction. Lemma~\ref{lem-nil-localexclusion}
turns the tame relation into cyclic Magnus identities; evaluation in
a finite group algebra makes those identities an integral conjugacy
statement. The central Frobenius then contradicts the tame relation
by the explicit bound of Lemma~\ref{lem-nil-augmentation}. This excludes
the whole fiber, not merely the constructed section.

Theorem~\ref{thm-nil-finite-invisible} uses a different comparison.
Finite arithmetic duality and Chebotarev show that the fixed-ramification
classes die in absolute finite-coefficient cohomology. Local integral
duality kills their local images. Integral inflation remains injective,
so their nonzero global classes lie in a derived inverse limit.
Finally, the compactness proof in
Theorem~\ref{thm-nil-fixed-fibre} fixes the literal abelian cocycle
before parametrizing higher corrections by finitely generated
$\NilZ_\ell$-modules. That is the exact hypothesis under which compatible
finite-depth existence produces a full section.

\subsection{Integral coordinates for the lower central tower}
The integral free-group basis is Hall's classical theorem
\cite[\S4, Theorem~4.1, p.~581]{NilHall}. An accessible human statement of Hall's basis theorem, with its
original attribution, is \citet[Section~2, author p.~2]{NilHuebschmann}.
The rational collection
polynomials can also be constructed by the induction of Cant--Eick
\cite[\S\S2--4]{NilCantEick}. The passage to the full integral
pro-\(\ell\) coordinate topology is proved here.

\label{sec-nil-hall}
We first make the integral group model explicit, including the small
coefficient primes needed in Theorem~\ref{thm-nil-allprime}.

\begin{lemma}[Integral Hall coordinates]
\leavevmode\clubpenalty=10000\relax\label{lem-nil-hall-model}\ignorespaces
For every prime $\ell$ and finite class $r$, the underlying space of
$N_{r,\ell}$ is a finite power of $\NilZ_\ell$ in ordered Hall
coordinates. Multiplication, inverse, powering, and substitution of
generator images are given by rational polynomials which are integral
on the relevant integral coordinate domains. The central weight-$i$
layer is finite free over $\NilZ_\ell$, and the arithmetic action on it
is the scalar $\chi_\ell^i$. \end{lemma} \sourcecredit{The inputs are \citet[\S4, Theorem~4.1, p.~581]{NilHall}; \citet[\S\S2--4]{NilCantEick}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-hall-model}\ignorespaces
The integral free nilpotent group has its ordered basic-commutator
normal form by Hall's theorem \citep[\S4, Theorem~4.1, p.~581]{NilHall}.
Its multiplication, powering and conjugation collection laws are
rational polynomials \citep[\S\S2--4]{NilCantEick}. Substituting two
generator images uses finitely many of the same laws at each fixed
class. Their integral values on integer coordinates extend continuously
to $\NilZ_\ell$ coordinates, since integer points are dense. The
polynomial denominators are fixed at that class; they do not impose a
restriction $r<\ell$.

This compact coordinate group is the pro-$\ell$ completion of the
integral free nilpotent group. One way to check the topology is to use
the integral Magnus expansion through degree $r$. Each basic
commutator has its integral leading word with coefficient one; ordered
coefficient extraction is triangular. Thus the reductions modulo
$\ell^m$ give finite $\ell$-group quotients and recover the coordinate
topology. Conversely every homomorphism from the integral free
nilpotent group to a finite $\ell$-group is continuous for that topology:
if the target exponent divides $\ell^a$, the ordered product maps to
one whenever every Hall exponent is divisible by $\ell^a$.
It therefore extends to the compact coordinate group. The universal
property identifies the completion with $F_\ell/\Gamma_{r+1}F_\ell$.
The Hall basis identifies each graded layer with the corresponding
free Lie module. The two inertia generators have cyclotomic weight
one, so the degree-$i$ bracket has scalar action $\chi_\ell^i$.
\end{proof}
\subsection{The arithmetic inputs and scalar calculations}\label{sec-nil-arithmetic}

This section calculates the global and local scalar groups needed for the first obstruction, and distinguishes integral corrections from finite-coefficient corrections.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-nil-cohom}\ignorespaces
There are isomorphisms
\[
 H^1_{\Nilcts}(\NilGQ,T)=0,\qquad
 H^2_{\Nilcts}(G_S,T)\simeq\NilZ/37.
\]
For every prime $q\ne37$,
\[
 H^1_{\Nilcts}(G_{\NilQ_q},T)\simeq
 \NilZ_{37}/(q^{32}-1)\NilZ_{37}.
\]
This local group is nonzero precisely when
\[
 q\equiv1,6,31,36\pmod {37}.
\]
The second-cohomology calculation uses the integral étale comparison and the known calculation of $K_{62}(\NilZ)$; these inputs are identified in Section~\ref{sec-nil-arithmetic}.
\end{theorem}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-nil-finite}\ignorespaces
For every $n\ge1$,
\[
 H^1(G_S,\NilZ/37^n(32))\simeq\NilZ/37,
\]
but each coefficient reduction map from exponent $n+1$ to exponent $n$ is zero.
Thus the nonzero finite-coefficient classes do not lift to compatible integral correction classes.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~VI.8.2, author p.~47]{NilWeibel}; \citet[II.2.9]{NilMilne}; \citet[Classical Data~VI.8.1]{NilWeibel}; \citet[Examples~VI.10.3, author pp.~61--62]{NilWeibel}.} We state explicitly which published facts enter the calculation. For $R=\NilZ[1/37]$, the odd-primary integral étale comparison is
\[
\begin{split}
 K_{63}(R;\NilZ_{37})&\simeq H^1_{\mathrm{et}}(R,\NilZ_{37}(32)),\\
 K_{62}(R;\NilZ_{37})&\simeq H^2_{\mathrm{et}}(R,\NilZ_{37}(32)).
\end{split}
\]
These are the two adjacent-degree identifications in the proof of \citet[Theorem~VI.8.2, author p.~47]{NilWeibel}. The finite-coefficient Galois comparison \citep[II.2.9]{NilMilne} applies because $37$ is invertible on $R$; the higher cohomology at the real place vanishes for odd-primary coefficients. Taking inverse limits gives the compact-coefficient comparison. Finite generation and the finiteness of the finite-coefficient groups ensure that the relevant derived inverse-limit terms vanish. In particular $H^1_{\Nilcts}(G_S,T)$ is a finitely generated $\NilZ_{37}$-module, and its rational rank is the Borel rank of $K_{63}(R)$.

Since $63\equiv3\pmod4$ and $\NilQ$ has no complex places, this rank is zero \citep[Classical Data~VI.8.1]{NilWeibel}. The explicit calculation
\[
 K_{62}(\NilZ)\simeq
 \NilZ/37\ \oplus\ \NilZ/683\ \oplus\ \NilZ/305065927
\]
is given by \citet[Examples~VI.10.3, author pp.~61--62]{NilWeibel}. This computation has no Vandiver hypothesis. Localizing at $37$ does not change its $37$-primary part: the relevant finite-field $K$-groups are either zero or have order prime to $37$.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-tame}\ignorespaces
For $w\ge2$, a continuous $\NilZ_{37}(w)$-valued one-cocycle of $\NilGQ$ is unramified at every prime $q\ne37$. Inflation therefore induces
\[
 H^1_{\Nilcts}(G_S,\NilZ_{37}(w))\simeq
 H^1_{\Nilcts}(\NilGQ,\NilZ_{37}(w)).
\]
Over $\NilQ_q$, with $q\ne37$, first cohomology is
$\NilZ_{37}/(q^w-1)\NilZ_{37}$.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Classical Data~VI.8.1]{NilWeibel}; \citet[Examples~VI.10.3, author pp.~61--62]{NilWeibel}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-tame}\ignorespaces
The coefficient module is unramified at $q$. The restriction of a cocycle $c$ to inertia is consequently a homomorphism. Its image kills wild inertia and the prime-to-$37$ tame factors. Let $\tau$ be a generator of the remaining tame $\NilZ_{37}(1)$ and let $F$ be arithmetic Frobenius. The relation
$F\tau F^{-1}=\tau^q$ and the cocycle identity give
\[
 q^w c(\tau)=q c(\tau).
\]
The integer $q^w-q$ is nonzero and $\NilZ_{37}$ is torsion free, so $c(\tau)=0$. The global cocycle kills the closed normal subgroup generated by every inertia group outside $S$, and descends to $G_S$. Coboundaries descend as well, which proves the inflation statement.

Locally the cocycle factors through the unramified procyclic quotient. Evaluation at arithmetic Frobenius identifies its first cohomology with the cokernel of $q^w-1$ on $\NilZ_{37}$. To see continuity directly, an arbitrary value $a$ gives the cocycle on integer powers by the finite geometric sum. Modulo each $37^n$ this cocycle factors through a finite cyclic quotient (choose an exponent killing both the action and the finite semidirect product). Its compatible inverse limit is the required continuous cocycle. The coboundary values are exactly $(q^w-1)\NilZ_{37}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-cohom}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-cohom}\ignorespaces
By Lemma~\ref{lem-nil-tame}, it suffices globally to work over $G_S$. The arithmetic inputs show that $H=H^1_{\Nilcts}(G_S,T)$ is finitely generated of rank zero, so it is finite torsion.
For completeness, the torsion subgroup of $H$ is
\[
 (\NilQ_{37}(32)/\NilZ_{37}(32))^{G_S}.
\]
Indeed a fixed coset $v+T$ gives the integral cocycle $g\mapsto g(v)-v$. Conversely, if $37^a[c]=0$, write $37^ac=\delta t$ and then $c=\delta(t/37^a)$. The rational module has no invariants, so this correspondence is injective as well.
The global cyclotomic image is $\NilZ_{37}^{\times}$, already over $G_S$. Its Teichm\"uller part has order $36$. Since $36\nmid32$, some unit $u$ has $u^{32}-1$ invertible in $\NilZ_{37}$. No nonzero coset can be fixed by that unit. Hence $H=0$.

The second-cohomology comparison and the displayed $K$-group computation give
\[H^2_{\Nilcts}(G_S,T)\simeq\NilZ/37.\]
The local formula is Lemma~\ref{lem-nil-tame}. It is nonzero exactly when $q^{32}\equiv1\pmod {37}$. In the cyclic group $\NilF_{37}^{\times}$, of order $36$, this equation defines the subgroup of order $\gcd(32,36)=4$. Its elements are $1,-1,6,-6$, because $6^2=36=-1$ modulo $37$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-nil-finite}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:cor-nil-finite}\ignorespaces
Apply continuous cohomology to
\[
0\longrightarrow T\xrightarrow{37^n}T\longrightarrow T/37^nT\longrightarrow0.
\]
The vanishing of integral first cohomology identifies the connecting map with an isomorphism
\[
\delta_n:H^1(G_S,T/37^nT)\xrightarrow{\sim}
H^2_{\Nilcts}(G_S,T)[37^n]=\NilZ/37.
\]
The short exact sequences at $n+1$ and $n$ form a commutative diagram whose left vertical map is multiplication by $37$, whose middle map is the identity, and whose right map is coefficient reduction. Naturality gives
$\delta_n\circ\mathrm{red}=37\delta_{n+1}=0$.
Since $\delta_n$ is injective, the reduction map is zero.
\end{proof}

The elementary arithmetic behind the obstruction order is
\[
 B_{32}=-\frac{7709321041217}{510},\qquad
 7709321041217=37\cdot683\cdot305065927.
\]
Its $37$-adic valuation is one. This is a check on the numerical input; the identification with algebraic $K$-theory uses the cited theorem, not the factorization alone.

\subsection{Central lifting and local comparison}
We now pass from scalar cohomology to the section fiber.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-nil-lift}\ignorespaces
Fix a continuous section $s_{31}$ of $E_{31}\to\NilGQ$.
Its global class-$32$ lifting fiber, considered modulo geometric conjugacy above the class of $s_{31}$, is either empty or consists of one element.

Suppose a global lift $t$ exists. At a set $\Sigma$ of finite primes, prescribe local point sections whose class-$31$ images are geometrically conjugate to the localization of $s_{31}$.
After aligning these lower images, let $d_q(t)$ be the central discrepancy from the prescribed class-$32$ point section. A global lift matching every prescribed local point exists exactly when every $d_q(t)$ is zero. For $q\ne37$, the discrepancy lies in
\[
 \left(\NilZ_{37}/(q^{32}-1)\NilZ_{37}\right)^{134215680}.
\]
Hence any off-diagonal failure is witnessed at one prime in the four residue classes of Theorem~\ref{thm-nil-cohom}, at a finite coefficient exponent. A prescribed match at $37$ is an additional zero-discrepancy condition.
\end{theorem}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-nil-allweights}\ignorespaces
For every integer $a\ge0$ and $w=32+36a$,
\[
 H^1_{\Nilcts}(\NilGQ,\NilZ_{37}(w))=0,\qquad
 H^1_{\Nilcts}(G_{\NilQ_q},\NilZ_{37}(w))=\NilZ_{37}/(q^w-1)\NilZ_{37}
 \quad(q\ne37).
\]
The local group is nonzero at exactly the same four residue classes modulo $37$.
Above a fixed class-$(w-1)$ predecessor there is at most one global integral class-$w$ lift up to geometric conjugacy. No assertion that the higher-weight second-cohomology groups all have order $37$ is made.
\end{corollary}

The central kernel of $N_{32}\to N_{31}$ is the weight-$32$ part of the free Lie algebra on two generators over $\NilZ_{37}$. The arithmetic action on weight one is the cyclotomic character. Multilinearity of Lie brackets therefore gives the scalar action $\chi_{37}^{32}$ on this kernel.
The Witt formula gives its rank
\[
 b_{32}=\frac1{32}\sum_{d\mid32}\mu(d)2^{32/d}
       =\frac{2^{32}-2^{16}}{32}=134215680.
\]
Thus the central kernel is $T^{b_{32}}$. The rank formula follows by taking logarithms of the Poincar\'e--Birkhoff--Witt identity $\prod_{n\ge1}(1-z^n)^{-b_n}=(1-2z)^{-1}$ and applying M\"obius inversion. The integral Hall basis gives torsion-free coordinates; in this class the prime $37$ exceeds the nilpotency class, so the usual integral collection and Lie descriptions agree over $\NilZ_{37}$.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-stabilizer}\ignorespaces
For a global section of $E_r$ and for its localization at any finite prime, the geometric stabilizer is trivial.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-stabilizer}\ignorespaces
Suppose a nonidentity $k\in N_r$ stabilizes a section. Let its first nonzero lower-central coordinate have weight $i$. Conjugation by the section's geometric cocycle acts trivially on that graded coordinate. The fixed-point equation therefore gives
\[
 (\chi_{37}(g)^i-1)k_i=0
\]
for every element $g$ of the relevant Galois group. Globally, and locally at $37$, the cyclotomic image contains a nontrivial open subgroup of $\NilZ_{37}^{\times}$. At $q\ne37$, arithmetic Frobenius acts by the integer $q$, and $q^i-1\ne0$. In each case there is a nonzero scalar killing $k_i$. The coordinate is torsion free, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-lift}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-lift}\ignorespaces
Fix a literal cocycle representing $s_{31}$. If $t$ and $t'$ are two lifts with that same projection, their pointwise quotient lies in $T^{b_{32}}$. The cocycle identities and centrality show that this quotient is a continuous one-cocycle for the scalar arithmetic action. Conversely, adding any such cocycle to one lift gives another. Conjugation by a central element changes the difference by a coboundary. The nonempty fiber modulo central conjugation is therefore a torsor under
\[
 H^1_{\Nilcts}(\NilGQ,T^{b_{32}})=0.
\]
It has one element. If lifts initially project only to the conjugacy class of $s_{31}$, choose a lower conjugator and lift it to $N_{32}$. Lemma~\ref{lem-nil-stabilizer} makes the lower conjugator unique, and changing its lift only changes a central coboundary. This proves the first assertion for geometric conjugacy classes.

Apply the same alignment locally to each prescribed point section. Its class-$32$ difference from $t$ gives a well-defined class
$d_q(t)\in H^1_{\Nilcts}(G_{\NilQ_q},T^{b_{32}})$.
Since the global lift class is unique, it agrees with every prescribed class precisely when all these discrepancies vanish. At $q\ne37$, Theorem~\ref{thm-nil-cohom} gives the displayed finite group and its four possible residue classes.

If a discrepancy at $q\ne37$ is nonzero, put $h=v_{37}(q^{32}-1)$. Reduction to coefficients modulo $37^h$ detects it. Indeed the coefficient exact sequence shows that the kernel of reduction on integral first cohomology is $37^hH^1$, which is zero in this finite group. This proves the one-place, finite-coefficient witness statement. It concerns reductions of integral lifts; arbitrary finite-coefficient global corrections can have additional ramification and do not change the conclusion.
At $37$ the same local alignment and zero-discrepancy criterion apply; the off-diagonal cokernel formula was not used there.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-nil-allweights}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:cor-nil-allweights}\ignorespaces
The tame argument is unchanged for every $w\ge2$.
For $w=32+36a$, Borel's rank is zero because $w$ is even. The group is finitely generated by the same integral comparison, and its torsion is the group of fixed cosets in $\NilQ_{37}(w)/\NilZ_{37}(w)$.
The Teichm\"uller action is the same as in weight $32$, so these fixed cosets vanish. Thus global first cohomology is zero.
The local formula follows from Lemma~\ref{lem-nil-tame}, and $\gcd(w,36)=4$ gives the same four residue classes.

At a higher class the free nilpotent pro-$37$ group still has an integral Hall basis, and the central graded kernel is a finite direct sum of $\NilZ_{37}(w)$. One may see the integral model directly by extending the Hall collection and powering polynomials to the integral $37$-adic coordinates. The finitely many rational denominators at a fixed class cause no change of group: the formulas take integral values on integer coordinates and hence on their closure. Every map of the discrete free nilpotent group into a finite $37$-group kills a sufficiently deep coordinate box and extends continuously. This identifies its pro-$37$ completion with that integral coordinate group. The lift-torsor and stabilizer arguments of Theorem~\ref{thm-nil-lift} therefore apply at every $w$.
\end{proof}

\subsection{An evaluated obstruction from the cyclotomic cup product}\label{sec-nil-realized}

We now realize the nonzero arithmetic cup as the obstruction of an explicit family of sections above the rational point thirty-seven.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-nil-realized}\ignorespaces
Let $s_{37}$ be the section of the rational point $37\in U(\NilQ)$.
There is a family $(\tau_a)_{a\in\NilZ_{37}}$ of pairwise geometrically nonconjugate sections of $E_{31}\to\NilGQ$ with the following properties.
Every $\tau_a$ has the same class-$30$ projection as $s_{37}$, hence the same abelian pair $([37],[-36])$, and $\tau_0=s_{37}$ in class $31$.
There is an obstruction vector
\[
 \Omega\in H^2_{\Nilcts}(\NilGQ,\NilZ_{37}(32))^{134215680}
\]
of exact order $37$ such that
\[
 \operatorname{ob}_{32}(\tau_a)=a\Omega.
\]
Consequently $\tau_a$ has a continuous integral class-$32$ lift if and only if $a\in37\NilZ_{37}$.
The family and these obstructions are defined over
$G_{S'}$, where $S'=\{2,3,37,\infty\}$, and then inflated to $\NilGQ$.
The arithmetic input is McCallum--Sharifi's nonzero coefficient of $[x_{31},x_{37}]$ in their Corollary~8.3; Section~\ref{sec-nil-realized} checks its normalization, integral lift and descent to $\NilQ$. \end{theorem} \sourcecredit{The inputs are \citet[\S5, author p.~12]{NilMS}.} We use the following precise part of the published arithmetic calculation.
Put $K=\NilQ(\zeta)$ with $\zeta$ a primitive $37$th root of unity,
and let $\Delta=\operatorname{Gal}(K/\NilQ)$, of order $36$.
Write $\omega:\Delta\to\NilF_{37}^{\times}$ for its cyclotomic character.
McCallum--Sharifi choose cyclotomic $37$-unit classes
\[
 \eta_i\equiv(1-\zeta)^{\epsilon_{37-i}},\qquad
 \epsilon_j=\frac1{36}\sum_{\sigma\in\Delta}
                   \omega(\sigma)^{-j}\sigma
\]
modulo $37$th powers \citep[\S5, author p.~12]{NilMS}.
The exponent is interpreted in the $\NilF_{37}[\Delta]$-module of these classes.
Their pairing $\langle\ ,\ \rangle_{32}$ is the cup product followed by the projection to the $\omega^5$ class-group component tensored with $\mu_{37}$.
They prove that it is nonzero in Theorem~7.5, and their generator convention on p.~22 and Corollary~8.3 on p.~23 give
\[
 \langle\eta_{31},\eta_{37}\rangle_{32}\ne0.
\tag{\(*\)}
\]
More exactly, after their choice of generator for this one-dimensional target, the coefficient of $[x_{31},x_{37}]$ is $-1$.
Theorem~8.2 identifies this coefficient with the displayed pairing.
We use this proved cup calculation as an arithmetic input; the calculation of its number-field unit is not repeated here.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-integralcup}\ignorespaces
There is a primitive class $c\in H^1_{\Nilcts}(G_S,\NilZ_{37}(31))$ such that
\[
       \kappa(37)\cup c\ne0
           \quad\text{in }H^2_{\Nilcts}(G_S,\NilZ_{37}(32)).
\]
Here $\kappa(37)$ is the usual integral Kummer class of the rational number $37$.
The cup has exact order $37$. \end{lemma} \sourcecredit{The inputs are \citet{NilBH}; \citet[\S4]{NilBH}; \citet[VI.10.9]{NilWeibel}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-integralcup}\ignorespaces
We first specify the integral lifting input. Vandiver's assertion at $37$ holds; the small numerical certificate can be checked without the large verification range in \citep{NilBH}.
The Bernoulli recursion
\[
 B_0=1,\qquad B_n=-\frac1{n+1}\sum_{k=0}^{n-1}\binom{n+1}{k}B_k
\]
gives, for the even indices $2,4,\ldots,34$, the residues
\[
31,16,15,16,4,17,32,22,31,15,15,17,12,29,2,0,2
       \pmod {37}.
\]
Thus $32$ is the sole irregular index.
The cyclotomic-unit criterion in \citep[\S4]{NilBH} says that Vandiver at $p$ follows if, for each irregular index $k$, one finds a prime $q\equiv1\pmod p$ and an element $z$ of order $p$ modulo $q$ for which
\[
 V_{p,k}:=\prod_{j=1}^{(p-1)/2}(z^j-z^{-j})^{j^{p-1-k}},
       \qquad V_{p,k}^{(q-1)/p}\not\equiv1\pmod q.
\]
For $p=37$, take $q=149$ and $z=5$.
Direct modular exponentiation gives $5^{37}=1\pmod {149}$,
$5\ne1$, $V_{37,32}=87\pmod {149}$ and $87^4=6\pmod {149}$.
The criterion applies. This certificate verifies its finite arithmetic; the cyclotomic-unit criterion remains the cited theorem.

Vandiver at $37$, the comparison in Section~\ref{sec-nil-arithmetic}, and \citep[VI.10.9]{NilWeibel} give
\[
 H^2_{\Nilcts}(G_S,\NilZ_{37}(31))
       =K_{60}(\NilZ[1/37];\NilZ_{37})=0.
\]
Localizing at $37$ adds no $37$-primary finite-field $K$-group.
The coefficient exact sequence therefore makes the following reduction map surjective:
\[
 H^1_{\Nilcts}(G_S,\NilZ_{37}(31))
        \longrightarrow H^1(G_S,\NilF_{37}(31))
\]

Because $|\Delta|=36$ is prime to $37$, restriction and averaging identify the last group with
$H^1(G_{K,S_K},\NilF_{37}(31))^{\Delta}$.
Identify $\NilF_{37}(31)$ with $\mu_{37}$ over $K$ by sending a fixed Tate basis to $\zeta$.
Under this identification, the invariant subspace becomes the $\omega^{1-31}=\omega^6$ eigenspace in
$H^1(G_{K,S_K},\mu_{37})$.
The class $\eta_{31}$ belongs to exactly this eigenspace.
It is nonzero by \((*)\), so it descends to a nonzero class $\bar c$ over $\NilQ$ and has an integral lift $c$.
Since its reduction is nonzero, $c$ is primitive.

The normalization of the other factor is essential.
Taking the norm of $1-\zeta$ gives
\[
 \eta_{37}^{36}\equiv37\pmod {K^{\times37}}.
\]
Thus the restriction of $\kappa(37)$ modulo $37$ is
$36\kappa(\eta_{37})=-\kappa(\eta_{37})$.
Graded skew symmetry of the degree-one cup product gives
\[
 (-\kappa(\eta_{37}))\cup\kappa(\eta_{31})
       =\kappa(\eta_{31})\cup\kappa(\eta_{37})\ne0.
\]
The coefficient identifications for weights $1$, $31$ and $32$ are compatible with tensor products, so this is the restriction of the reduction of $\kappa(37)\cup c$.
In particular the integral cup is nonzero over $G_S$.
Theorem~\ref{thm-nil-cohom} makes its target a group of order $37$, proving the last assertion.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-inflation}\ignorespaces
For a finite set $R$ of places containing $37$ and $\infty$, and for $w\ge2$, inflation
\[
 H^2_{\Nilcts}(G_R,\NilZ_{37}(w))
       \longrightarrow H^2_{\Nilcts}(\NilGQ,\NilZ_{37}(w))
\]
is injective.
For $S'=\{2,3,37,\infty\}$ one has
\[
 H^2_{\Nilcts}(G_{S'},\NilZ_{37}(32))\simeq\NilZ/37,
\]
and inflation from $G_S$ to $G_{S'}$ is an isomorphism in degree two and weight $32$. \end{lemma} \sourcecredit{Use the tame inertia calculation of
Lemma~\ref{lem-nil-tame} and the comparison in
Section~\ref{sec-nil-arithmetic}. See
\citet[II, Proposition~2.9, pp.~170--172]{NilMilne} for
finite coefficients and \citet[IV, Corollary~1.13, p.~10,
V, (6.1.1), p.~38, and VI, proof of Theorem~8.2, p.~47,
and Examples~10.3, pp.~61--62]{NilWeibel} for the
finite fields, localization, integral comparison and value
of $K_{62}(\NilZ)$.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-inflation}\ignorespaces
Let $N=\ker(\NilGQ\to G_R)$.
If a normalized two-cocycle from $G_R$ becomes the coboundary of a continuous one-cochain $b$ on $\NilGQ$, then $b|_N$ is a homomorphism and is $\NilGQ$-equivariant.
This follows directly by evaluating the coboundary equation on pairs with one entry in $N$; the coefficient action on $N$ is trivial.
On inertia at $q\notin R$, equivariance gives
$(q^w-q)b(\tau)=0$, exactly as in Lemma~\ref{lem-nil-tame}.
Torsion freeness gives $b|_{I_q}=0$.
The group $N$ is the closed normal subgroup generated by these inertia groups, so $b|_N=0$.
The same coboundary equation gives $b(gn)=b(g)$ for $n\in N$.
Thus $b$ descends continuously through the compact quotient $\NilGQ\to G_R$ and already bounds the original cocycle there. This proves injectivity.
This argument uses integral coefficients; the corresponding finite-coefficient inflation need not be injective.

For the second assertion apply the natural integral comparison to
$\NilZ[1/(2\cdot3\cdot37)]$.
Invert the three primes one at a time. At each step,
from $A$ to $A[1/q]$, the localization sequence has the terms
\[
 K_{62}(\NilF_q)\longrightarrow K_{62}(A)
 \longrightarrow K_{62}(A[1/q])\longrightarrow K_{61}(\NilF_q).
\]
Here we may use $K$ in place of $G$ since all three rings
are regular. Quillen's finite-field calculation gives
\[
 K_{62}(\NilF_q)=0,\qquad
 K_{61}(\NilF_q)=\NilZ/(q^{31}-1)\qquad(q=2,3,37).
\]
Modulo $37$ the three values of $q^{31}$ are $22,30,0$,
respectively. Hence each group on the right has order prime to $37$.
Consequently localization does not change the $37$-primary part of $K_{62}(\NilZ)$.
The comparison in weight $32$ gives a group of order $37$
for $S'$, just as for $S$ in Theorem~\ref{thm-nil-cohom}.
Inflation from $G_S$ to $\NilGQ$ factors through $G_{S'}$.
Injectivity of the composite, proved above, makes the first
map injective and hence an isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-realized}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-realized}\ignorespaces
Write $X,Y$ for the logarithms of the standard tangential generators, with Kummer coordinates chosen so that the point section has weight-one class
$\kappa(37)X+\kappa(-36)Y$.
In the integral free Lie algebra put
\[
 v=(\operatorname{ad}X)^{30}Y\in L_{31},\qquad
 u=[X,v]\in L_{32},\quad u'=[Y,v]\in L_{32}.
\]
The nilpotency class $32$ is less than $37$.
The exponential, logarithm and truncated Baker--Campbell--Hausdorff formulas therefore have coefficients in $\NilZ_{37}$ and identify the free nilpotent group with its integral Lie algebra.
In particular the homogeneous lift of $v$ from class $31$ to class $32$ is defined integrally.

The normalized tangential action is
\[
 g(x)=x^{\chi(g)},\qquad
 g(y)=f_g^{-1}y^{\chi(g)}f_g,
                  \qquad f_g\in\Gamma_2F_{37};
\]
see \citep[\S2, (2.1) and the paragraph following it,
version~3.14, p.~7]{NilNS}. There paths compose from left
to right and act backwards on fibers. The formula for $y$
comes from transporting the loop at $1$ along the path
between the two tangents. The commutator condition persists
in the pro-$37$ quotient.
Hence $gX=\chi(g)X$ and $gY=\chi(g)Y$ modulo terms of degree at least three.
Replacing one letter of a word of degree $31$ by such an error raises its degree to at least $33$.
It follows that
\[
                         gv=\chi(g)^{31}v
\]
in class $32$, not merely on the associated graded.

Choose a continuous cocycle representing the class $c$ of Lemma~\ref{lem-nil-integralcup}.
Let $z_g$ be a geometric cocycle representing the point section $s_{37}$, in the chosen tangential splitting.
Modulo class $31$ define
\[
                \tau_a(g)=\exp(a c(g)v)\,z_g\,g.
\]
The weight-$31$ group is central in $N_{31}$ and its arithmetic action is $\chi^{31}$.
The cocycle identity for $c$ thus proves that this is a continuous section.
All its lower projections through class $30$ equal those of $s_{37}$.
These cocycles are defined over $G_{S'}$, as one can see directly
from the arithmetic action. At $q\ne37$ the displayed tangential
action is unramified in class two. Inductively the next automorphism
kernel is a submodule of $\operatorname{Hom}(N_1,L_{i+1})$, on
which Frobenius has weight $i$. Wild and prime-to-$37$ tame inertia
have no image; the remaining tame relation kills its image by the
nonzero scalar $q^i-q$ for $i\ge2$. Thus the action is unramified
in every class. The point-$37$ section has zero abelian inertia
outside $2,3,37$, and its first possible higher inertia coordinate
is killed by the same torsion-free tame relation. The class $c$
already factors through $G_S$. These facts give the asserted
$G_{S'}$ factorization.

Use the same displayed formula as a continuous set lift to class $32$.
Write $Z_g^{(1)}$ for the degree-one component of $\log z_g$.
Only that component contributes to conjugation of $v$ in class $32$:
\[
 \operatorname{Ad}(z_g)v=v+[Z_g^{(1)},v].
\]
Products of two elements of degree $31$ have no further commutator in this class.
Multiplying the proposed lifts at $g$ and $h$ and subtracting the lift at $gh$ gives the central two-cocycle
\[
       a\chi(g)^{31}c(h)[Z_g^{(1)},v].
\]
With the convention $(b\cup c)(g,h)=b(g)\chi(g)^{31}c(h)$ for these weights, its cohomology class is
\[
 a\Omega,
 \qquad
 \Omega=(\kappa(37)\cup c)u
              +(\kappa(-36)\cup c)u'.
\tag{\(**\)}
\]
The primitive linear functional on $L_{32}$ that takes the coefficient of $X^{31}Y$ in the free associative algebra sends $u$ to $1$ and $u'$ to $0$.
Indeed $u=(\operatorname{ad}X)^{31}Y$ has coefficient $1$ on that word, whereas every monomial of $u'$ has two occurrences of $Y$.
This functional is Galois-equivariant, since the action on degree $32$ is scalar.
It sends $\Omega$ to the nonzero class of Lemma~\ref{lem-nil-integralcup}.
Lemma~\ref{lem-nil-inflation} preserves this nonvanishing over $\NilGQ$.
The entire vector, including the second term in \((**)\), is killed by $37$ because it is defined over $G_{S'}$, whose scalar second cohomology has order $37$.
Thus $\Omega$ has exact order $37$.

A central lift exists precisely when its defect class vanishes: a continuous cochain bounding the defect corrects the set lift, and a section lift gives such a cochain in the converse direction.
Equation \((**)\) and its exact order prove the asserted condition $a\in37\NilZ_{37}$.

Finally, if $\tau_a$ and $\tau_b$ were geometrically conjugate, their conjugator would project to a stabilizer of the point section in class $30$.
Lemma~\ref{lem-nil-stabilizer} makes that projection trivial.
The conjugator therefore belongs to the central weight-$31$ kernel, and the difference $(a-b)cv$ would be a coboundary.
The scalar first cohomology in weight $31$ is torsion free: the invariant-coset calculation in the proof of Theorem~\ref{thm-nil-cohom} applies because $36\nmid31$.
Since $c$ is nonzero and $v$ is primitive, this forces $a=b$.
\end{proof}

\subsubsection{No uniform annihilator even in the irregular progression}
Weibel's positive, topological Bernoulli number of index \(k\) is
\((-1)^{k+1}B_{2k}\) in the convention used here
\cite[VI.\S2, author pp.~8--9]{NilWeibel}. Thus the numerator in
his order formula is the numerator of \(\lvert B_w/(2w)\rvert\);
its \(37\)-adic valuation is \(v_{37}(B_w/w)\).

The finite-depth construction uses an annihilator at each successive weight. These annihilators cannot be chosen uniformly, already for the fixed ramification set $S=\{37,\infty\}$ and the progression in Corollary~\ref{cor-nil-allweights}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-nil-unbounded}\ignorespaces
For $w=32+36a$, $a\ge0$, the groups
\[
                         H^2_{\Nilcts}(G_S,\NilZ_{37}(w))
\]
are finite cyclic groups whose exponents are unbounded as $a$ varies. In particular no fixed power of $37$ annihilates all of them. This assertion concerns the obstruction targets, not the values realized by any one section or pair.
\end{proposition} \sourcecredit{The inputs are \citet[VI.10.1, author p.~60]{NilWeibel}; \citet[Definitions~2.1 and~2.3 and Theorem~3.1]{NilKellner}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:prop-nil-unbounded}\ignorespaces
Integral comparison and localization identify the group with the $37$-primary part of $K_{2w-2}(\NilZ)$. It is finite. Compact third cohomology of $G_S$ is zero: its $37$-cohomological dimension is two, and the finite-coefficient groups are finite, so the relevant inverse systems satisfy the Mittag--Leffler condition. The coefficient sequence gives
\[
 H^2_{\Nilcts}(G_S,\NilZ_{37}(w))/37
       \simeq H^2(G_S,\NilF_{37}(w)).
\]
The finite module on the right depends only on $w$ modulo $36$. At weight $32$ the left side is $\NilF_{37}$ by Theorem~\ref{thm-nil-cohom}. Hence it has dimension one at every indicated weight. Nakayama's lemma makes every one of these finite groups cyclic.

The odd-primary order formula in \citep[VI.10.1, author p.~60]{NilWeibel} is
\[
 v_{37}|K_{2w-2}(\NilZ)|-v_{37}|K_{2w-1}(\NilZ)|
                        =v_{37}(B_w/w).
\]
Here $B_w$ uses the convention $B_1=-1/2$. The roots-of-unity factor on the left in odd degree has no $37$-part, since $36\nmid w$. Thus the order of our group has $37$-valuation $v_{37}(B_w/w)$.

Kellner's irregular-pair lifting theorem \citep[Definitions~2.1 and~2.3 and Theorem~3.1]{NilKellner} says that if
\[
 \Delta_{p,l}=\frac1p\left(\frac{B_{l+p-1}}{l+p-1}-\frac{B_l}{l}\right)
                          \not\equiv0\pmod p,
\]
then the irregular pair $(p,l)$ extends to a related pair of every order $n$. Its weight $w_n$ satisfies $w_n\equiv l\pmod{p-1}$ and $p^n\mid B_{w_n}/w_n$. In the present case exact Bernoulli recurrence gives
\[
 \frac{B_{32}}{32}\equiv37,\qquad
 \frac{B_{68}}{68}\equiv814\pmod{37^2},\qquad
                    \Delta_{37,32}\equiv21\pmod{37}.
\]
Thus the theorem applies without a conjecture about other irregular pairs. The corresponding cyclic groups have order, hence exponent, at least $37^n$. This proves unboundedness. The first lifted weight is $284=32+7\cdot36$, where the divided Bernoulli number has valuation exactly two.
\end{proof}

This rules out replacing the finite-depth annihilators by one common scalar. It does not prove that every deformation must pay the full order of its target. A compatible section could have zero obstruction, or could force numerator cancellations, at all these weights. Any all-depth argument must establish that mechanism for one fixed pair; it cannot obtain it from target-group sizes alone.

\subsubsection{The same arithmetic input in every irregular weight}
The restriction on the nilpotency class in the preceding exponential calculation can be removed. Only two adjacent weights are needed, and they have an integral splitting at every odd coefficient prime.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-adjacent}\ignorespaces
Let $p$ be odd, let $F$ be free pro-$p$ on $x,y$, and suppose a profinite group acts by
\[
 gx=x^{\chi(g)},\qquad gy=f_g^{-1}y^{\chi(g)}f_g,
                           \qquad f_g\in\Gamma_2F.
\]
For every $n\ge2$, the free $\NilZ_p$-module $\Gamma_nF/\Gamma_{n+2}F$ has an integral equivariant splitting
\[
             \Gamma_nF/\Gamma_{n+2}F\simeq L_n\oplus L_{n+1},
\]
with scalar actions $\chi^n$ and $\chi^{n+1}$. Here $L_i=\Gamma_iF/\Gamma_{i+1}F$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-adjacent}\ignorespaces
The indicated quotient is abelian because $2n\ge n+2$, and its integral Hall coordinates make it a free $\NilZ_p$-module. Let $\iota$ be the involution of the free group sending $x$ to $x^{-1}$ and $y$ to $y^{-1}$. It acts on $L_i$ by $(-1)^i$.

The displayed arithmetic action commutes with $\iota$ modulo $\Gamma_3F$: the conjugation by $f_g$ is invisible there, and taking powers commutes with inversion on each generator. An automorphism trivial modulo $\Gamma_3F$ is trivial on $\Gamma_nF/\Gamma_{n+2}F$. Indeed, replacing one generator by itself times an element of weight at least three changes a commutator of weight $n$ only in weight at least $n+2$; Hall generators and continuity give the assertion for the whole subgroup. Thus $\iota$ and the arithmetic action commute on this quotient.

Since two is invertible in $\NilZ_p$, its two eigenspaces are the images of $(1+\iota)/2$ and $(1-\iota)/2$. The eigenspace of sign $(-1)^n$ maps isomorphically to $L_n$: it maps onto that module, and its kernel would lie in $L_{n+1}$, which has the opposite sign. The other eigenspace is $L_{n+1}$. Both are arithmetic invariant. The action on each is therefore its scalar graded action, proving the splitting without a bound on $n$.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-allcups}\ignorespaces
For each $w=32+36a$, $a\ge0$, there is a primitive class
\[
 c_{w-1}\in H^1_{\Nilcts}(G_S,\NilZ_{37}(w-1))
\]
such that $\kappa(37)\cup c_{w-1}$ generates the cyclic group
$H^2_{\Nilcts}(G_S,\NilZ_{37}(w))$. Its order is $M_w$ as in Theorem~\ref{thm-nil-weights}. \end{lemma} \sourcecredit{The inputs are \citet[VI.10.9]{NilWeibel}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-allcups}\ignorespaces
Borel's rank and the torsion argument in Theorem~\ref{thm-nil-cohom} give
$H^1_{\Nilcts}(G_S,\NilZ_{37}(w-1))\simeq\NilZ_{37}$: the weight is odd, and its residue modulo $36$ is $31$. Vandiver at $37$, as verified in Lemma~\ref{lem-nil-integralcup}, implies that the $37$-primary part of $K_{4k}(\NilZ)$ vanishes for every positive $k$; this is the prime-by-prime assertion of \citep[VI.10.9]{NilWeibel}. The integral comparison therefore gives
\[
                    H^2_{\Nilcts}(G_S,\NilZ_{37}(w-1))=0.
\]
Reduction of first cohomology modulo $37$ is consequently an isomorphism onto $H^1(G_S,\NilF_{37}(w-1))$. After choosing compatible Tate bases, this last module is the same as at weight $31$. Choose a primitive $c_{w-1}$ whose reduction equals the reduction of the class used in Lemma~\ref{lem-nil-integralcup}.

The group in degree two at weight $w$ is finite cyclic by Proposition~\ref{prop-nil-unbounded}. Its reduction is the same one-dimensional finite-coefficient group as at weight $32$. The reduction of $\kappa(37)\cup c_{w-1}$ is therefore the already verified nonzero McCallum--Sharifi cup. A nonzero reduction in a cyclic finite $37$-group generates that group. The exact order formula is Proposition~\ref{prop-nil-unbounded}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-weights} and the obstruction families in Theorem~\ref{thm-nil-allprime}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-weights}\ignorespaces
Put $n=w-1$ and choose the Lie monomial $v=\operatorname{ad}_X^{w-2}Y\in L_{w-1}$. Lemma~\ref{lem-nil-adjacent} gives an integral lift $\widetilde v\in\Gamma_{w-1}F_{37}/\Gamma_{w+1}F_{37}$ on which the tangential arithmetic action is exactly $\chi^{w-1}$. We use additive notation for this abelian two-weight subgroup. Let $z_g$ be the geometric cocycle of the point-$37$ section and let $c(g)$ represent $c_{w-1}$. In class $w-1$ define
\[
                       \tau_a(g)=a c(g)\widetilde v\cdot z_g.
\]
The central cocycle identity makes this a section with the required lower image.

Use the same expression as a set lift through class $w$. Conjugation by $z_g$ acts on the two-weight subgroup by
\[
     \widetilde v\longmapsto\widetilde v+[z_g^{(1)},v],
     \qquad z_g^{(1)}=\kappa(37)(g)X+\kappa(-36)(g)Y.
\]
All products of two elements of weight $w-1$ commute in this quotient. The defect is consequently exactly the cup cocycle
\[
 a\bigl((\kappa(37)\cup c)[X,v]+(\kappa(-36)\cup c)[Y,v]\bigr).
\]
This calculation is integral for every $w$; it uses neither a global exponential map nor a class-less-than-$37$ hypothesis.

At $S'=\{2,3,37,\infty\}$ the scalar second-cohomology group is the same as at $S$. Indeed the new finite-field terms have orders $2^{w-1}-1$ and $3^{w-1}-1$, both units modulo $37$ because $w-1\equiv31\pmod{36}$. Thus every coordinate of the displayed vector is killed by $M_w$. The coefficient of the associative word $X^{w-1}Y$ is precisely $\kappa(37)\cup c$, a generator by Lemma~\ref{lem-nil-allcups}; the other summand has two occurrences of $Y$. Integral inflation to $G_{\NilQ}$ is injective by Lemma~\ref{lem-nil-inflation}. Hence the vector $\Omega_w$ has exact order $M_w$. In the cyclic subgroup generated by $\Omega_w$, the annihilator of
$a\Omega_w$ consists of $b$ with $ab\in37^{h_w}\NilZ_{37}$.
This gives its order and the stated lift criterion. Geometric nonconjugacy is the same stabilizer argument as before: a conjugator lies in weight $w-1$, and a difference $(a-b)c$ cannot be a coboundary since $c$ has infinite order. The primitive class has no torsion because its Teichmuller character has exponent $31$ modulo $36$.

For the infinite-support assertion, choose $C$ in Proposition~\ref{prop-nil-finite-depth37} divisible by every $M_w$, $w\in W$. This is a finite additional requirement. For each such $w$, put $U=(A/[37])^{1/C}$ and $V=(B/[-36])^{1/C}$ using the displayed products. Their valuation coordinates divided by $q^{w-1}-1$ are integral and tend to zero: the product in Proposition~\ref{prop-nil-ordinary37} contains that factor, and the remaining factor contains $n_j\to0$.

The proof of Lemma~\ref{lem-nil-cupstable} applies verbatim with $37$ replaced by the annihilator $M_w$ and with $c_{w-1}$ in place of $c$. More explicitly, finite-set localization makes
\[
            M_w(q^{w-1}-1)\bigl(\kappa(q)\cup c_{w-1}\bigr)=0.
\]
Integral continuous primitives, multiplied by the preceding quotients tending to zero, sum uniformly. Therefore multiplication by a $C$th power preserves both cups exactly. Start with the class-$(w-1)$ projection of the constructed $\sigma_R$, which already has a class-$w$ lift. The twists have obstruction $a\Omega_w$. The same proof gives order $M_w$ for $\Omega_w$ and separates the twists up to conjugacy. The common pair and section work for the whole prescribed finite set $W$. Unboundedness of the realized orders follows from Proposition~\ref{prop-nil-unbounded}; no infinite set of prescribed weights or fixed all-depth pair is inferred.
\end{proof}

\subsection{Ordinary infinite-support predecessors}\label{sec-nil-infinite}

We construct locally ordinary completed pairs with infinite support and carry out the continuous correction argument through any prescribed finite class.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-nil-infinite}\ignorespaces
For every prescribed finite integer $R\ge32$, there is an ordinary pair $(A_R,B_R)\in(\widehat{\NilQ^\times})^2$ with both coordinates of infinite prime support and a continuous integral pro-$37$ section $\sigma_R$ through class $R$ whose abelianization is its $37$-primary image.
The class-$31$ projection of $\sigma_R$ belongs to a family $(\tau_a)_{a\in\NilZ_{37}}$ of pairwise geometrically nonconjugate class-$31$ sections, all with this same abelianization and the same class-$30$ projection, for which
\[
                    \operatorname{ob}_{32}(\tau_a)=a\Omega.
\]
Here $\Omega$ is the exact order-$37$ vector in Theorem~\ref{thm-nil-realized}, and $\tau_0$ is the projection of $\sigma_R$.
Thus $\tau_a$ lifts to class $32$ if and only if $a\in37\NilZ_{37}$.
The pair and its section may depend on $R$.
No higher local point-matching condition, or lift through all classes for one fixed pair, is asserted.
\end{theorem}

We first isolate why a suitably divisible infinite product preserves the cup used above.
Throughout this section $c$ is the integral class in Lemma~\ref{lem-nil-integralcup}.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-cupstable}\ignorespaces
Let $u\in H^1_{\Nilcts}(\NilGQ,\NilZ_{37}(1))$ have valuation coordinates $u_q\in\NilZ_{37}$.
Suppose that, for $q\ne37$,
\[
 u_q=(q^{31}-1)b_q,\qquad b_q\in\NilZ_{37},\qquad b_q\longrightarrow0.
\]
Then $37(u\cup c)=0$ in $H^2_{\Nilcts}(\NilGQ,T)$.
Consequently, if $37\mid C$ and
$A=[37]U^C$, $B=[-36]V^C$, where the valuation coordinates of $U,V$ satisfy this condition, then
\[
 \kappa(A)\cup c=\kappa(37)\cup c,\qquad
 \kappa(B)\cup c=\kappa(-36)\cup c.
\]
Here completed multiplicative classes are projected to their $37$-primary Kummer classes.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-cupstable}\ignorespaces
For a rational prime $q\ne37$, the cup $\kappa(q)\cup c$ is defined over $G_{S\cup\{q\}}$.
Integral localization identifies the quotient of its second cohomology by the image from $G_S$ with a subgroup of
\[
 H^1(\NilF_q,\NilZ_{37}(31))=\NilZ_{37}/(q^{31}-1).
\]
This also follows from Quillen localization, the finite-field group $K_{61}(\NilF_q)=\NilZ/(q^{31}-1)$, and the integral comparison already used above.
As $H^2(G_S,T)$ is killed by $37$, we have
\[
 37(q^{31}-1)(\kappa(q)\cup c)=0.
\]
Choose continuous integral Kummer cocycles $k_q$ and a continuous representative of $c$.
For each $q\ne37$, choose a continuous integral one-cochain $z_q$ with
\[
 \delta z_q=37(q^{31}-1)(k_q\cup c).
\]
Every value of every $z_q$ has $37$-adic norm at most one.
Thus $\sum_{q\ne37}b_qz_q$ converges uniformly to a continuous cochain, and its coboundary is
$37(\sum_{q\ne37}u_qk_q)\cup c$.
The Kummer description of $\NilQ^\times$ identifies $u$ with this sum plus $u_{37}k_{37}$; the sign has trivial $37$-primary image.
The remaining cup $37u_{37}(k_{37}\cup c)$ is a coboundary by Lemma~\ref{lem-nil-integralcup}.
This proves the first assertion and hence the two equalities.
Uniform convergence of integral primitives is essential here: a finite-coefficient approximation by itself would not prove the assertion.
\end{proof}

\subsubsection{A variable-exponent construction based at thirty-seven}
We give the arithmetic construction and the continuous lifting argument, including the compatibility of the prime choices.
No local point-matching assertion for the higher sections is inferred from ordinarity of their abelian pair.

The cyclic Kummer extension and radical-subfield description used here
are \citep[Tags~09I6, 09DX and 0EXP]{Stacks}.
The special valuation and commutator calculations remain part of the proof.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-radical37}\ignorespaces
Suppose $16\cdot3\cdot37\mid n$ and put $F=\NilQ(\mu_n)$.
Let $a=37u^{24}$, $b=-36v^{24}$, $c_0=w^{24}$, where $u,v,w$ are positive rational numbers with zero valuations at $2,3,37$.
The three Galois extensions
\[
 F((b/c_0)^{1/n}),\qquad F((a/c_0)^{1/n}),\qquad
 F((-a/b)^{1/n})
\]
have maximal abelian subfield $F$.
Their degrees over $F$ are respectively $n/4,n/2,n/2$.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Tags~09I6, 09DX and 0EXP]{Stacks}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-radical37}\ignorespaces
The positive radicands have square roots in $F$, since $\sqrt{37},\sqrt6\in F$.
Neither is a fourth power there: a fourth root, after dividing by rational powers and elements of $F$, would put $37^{1/4}$ in an abelian extension of $\NilQ$.
Its real quartic field is not normal, which is impossible in an abelian extension.
No odd-prime radical can lie in $F$ either: the valuation at $37$ is one, so its real radical has that odd prime degree and has nonreal conjugates.

For the negative radicand $-36(v/w)^{24}$, a fourth root is
$\zeta_8\sqrt6\,(v/w)^6\in F$.
An eighth root would, since $\zeta_{16}\in F$, put $6^{1/4}$ in $F$ after division by $\zeta_{16}(v/w)^3$.
The real quartic field of $6^{1/4}$ is again nonnormal.
An odd-prime radical is excluded by its valuation two at $2$, which is prime to every odd prime.
Kummer theory gives the displayed degrees. Explicitly, if the order of the cyclic kernel were $m<n$, the $m$th power of a chosen $n$th root would belong to $F$, making its radicand an $(n/m)$th power there. The preceding root exclusions give precisely the stated values of $m$.

Let $H$ be this cyclic kernel and $G$ the Galois group over $\NilQ$.
Conjugation on $H$ has cyclotomic multiplier, so $[H,G]=2H$: every multiplier is odd and complex conjugation supplies $-1$.
In the positive cases, the field fixed by $2H$ contains $37^{1/4}$.
In the negative case it contains $6^{1/4}$.
These assertions follow by taking the $(|H|/2)$th power of the chosen radical and dividing by the same elements of $F$ used above.
Consequently $G/2H$ is not abelian, since every subfield of an abelian extension is normal.
As $G/H$ is abelian and $H/2H$ has order two, this forces $[G,G]=H$.
The maximal abelian subfield is therefore exactly $F$.
\end{proof}

\begin{proof}[A commutator proof of the maximality assertion]
Keep the exact kernel orders proved above. For one of the three
radicands $d$, put $K=F(\alpha)$ with $\alpha^n=d$, and
write $T=\operatorname{Gal}(K/F)=\langle\tau\rangle$ and
$G=\operatorname{Gal}(K/\Q)$. Since $G/T$ is abelian and
complex conjugation inverts $T$,
\[
                         T^2\subset[G,G]\subset T.
\]
An automorphism has affine coordinates $(s,b)$ if it sends
$\zeta_n$ to $\zeta_n^s$ and $\alpha$ to $\zeta_n^b\alpha$.
For two such elements $(r,a)$ and $(s,b)$, the translation
coordinate of their commutator is
\[
                         (r-1)b-(s-1)a.
\]

For either positive radicand take the positive root $\alpha$.
Then complex conjugation is $(-1,0)$ and
$\alpha^{n/2}$ is a nonzero rational multiple of $\sqrt{37}$.
Choose a unit $s$ modulo $n$ whose residue modulo $37$ is a
nonsquare, using the Chinese remainder theorem at the other
prime powers. Every lift $(s,b)$ has odd $b$. Its commutator
with conjugation has translation $-2b$, hence is an odd power
of $\tau$, whose translation step is two.

For the negative radicand put
$\alpha=|d|^{1/n}\zeta_{2n}$. Complex conjugation is
$(-1,-1)$ and
\[
             \alpha^{n/4}=(v/w)^6\sqrt3(1+i).
\]
Choose a unit $s$ modulo $n$ with $s\equiv5\pmod8$ and
$s\equiv1\pmod3$. It fixes $i$ and $\sqrt3$, so every lift
$(s,b)$ has $b\equiv0\pmod4$. The commutator translation is
$-2b+s-1\equiv4\pmod8$. Since the translation step of
$\tau$ is four, this too is an odd power of $\tau$.
In each case this odd power and $T^2$ generate $T$. Thus
$[G,G]=T$, and the maximal abelian subfield over $\Q$ is
$K^{[G,G]}=F$.
\end{proof}

The normalized local power map is solved by Newton--Hensel iteration;
compare \citet[Proposition~7.31, Theorem~7.33 and Remark~7.36,
pp.~120--122]{NilMilneANT}.  The estimates below give the uniform radius
for this particular varying exponent.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-variableshell}\ignorespaces
Fix $d\ge2$, $24\mid C$, and $h\ge2d^2$ at least every prime divisor of $C$.
Put $n=h!$, $D=Cd!n^d$ and
\[
 E(z)=Cn\prod_{k=2}^d(z^k-1).
\]
For $p\mid n$, write $v=v_p(n)$, $e=v_p(d)$, and set $a_p=1$ for odd $p$, $a_2=2$.
Write $F_p(z)=\exp(E(z)\log z)$. This is a congruence-preserving bijection
\[
 1+p^v+p^{v+a_p}\NilZ_p
 \longrightarrow F_p(1+p^v)(1+p^{W_p}\NilZ_p),\qquad
 W_p=v_p(C)+(d+1)v+v_p(d!)+a_p+e.
\]
On this shell $v_p(E(z))=v_p(D)$ and $W_p\le2v_p(D)$.
For $p\nmid n$, a Teichmuller unit $\omega$ with $\omega^k\ne1$ modulo $p$ for $2\le k\le d$, and a fixed exponent class $e_0$ modulo $p-1$, the map
\[
 z\longmapsto\omega^{e_0}\exp(E(z)\log(z/\omega))
\]
is a congruence-preserving bijection from $\omega(1+p\NilZ_p)$ to $\omega^{e_0}(1+p\NilZ_p)$.
Both maps equal the ordinary power $z^{E(z)}$ on positive integer inputs with the stated exponent congruence.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Proposition~7.31, Theorem~7.33 and Remark~7.36,
pp.~120--122]{NilMilneANT}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-variableshell}\ignorespaces
For $z=1+p^vu$ factor
\[
 E(z)\log z=Cn\,d!\,p^{dv}u^dH(u),\qquad
 H(u)=\prod_{k=2}^d\frac{(1+p^vu)^k-1}{kp^vu}
                    \frac{\log(1+p^vu)}{p^vu}.
\]
We have $H\in1+p^{e+1}\NilZ_p\langle u\rangle$.
Indeed the coefficient indexed by $j\ge2$ in a polynomial factor has valuation at least $v(j-1)-v_p(j)$, by $\binom{k}{j}/k=\binom{k-1}{j-1}/j$; the logarithmic factor has the same estimate.
For $p\le d$, $v\ge\lfloor h/p\rfloor\ge2d$ absorbs the possible denominators.
For $p>d$, $e=0$ and the estimates are immediate; the logarithmic coefficients tend to zero.

Set $u=1+p^{a_p}t$.
The expansion has the form
\[
 u^dH(u)=H(1)+p^{a_p+e}(\lambda t+pG(t)),\qquad
 \lambda\in\NilZ_p^\times,\quad G\in\NilZ_p\langle t\rangle.
\]
For the binomial terms this follows from $v_p\binom dj\ge e-v_p(j)$ and $a_p(j-1)-v_p(j)\ge1$ for $j\ge2$.
After subtracting its constant term, the factor $H-1$ has the same extra divisibility.
The map $t\mapsto\lambda t+pG(t)$ is bijective by the contraction $t\mapsto\lambda^{-1}(y-pG(t))$.
Logarithm and exponential are inverse isometries on the indicated domains.
This proves the image and congruence claims.
Factoring each $z^k-1$ gives $v_p(E(z))=v_p(D)$, and
\[
 2v_p(D)-W_p=v_p(C)+(d-1)v+v_p(d!)-a_p-e\ge0.
\]
For $p\nmid n$, write $z=\omega(1+pt)$.
The logarithm of the output divided by $p$ is $E(\omega)t+pG_0(t)$, with $E(\omega)$ a unit; the same contraction applies.
The exponent class modulo $p-1$ is held fixed separately, as required for the integer-power identity.
\end{proof}

\paragraph{The exact filtration on a shell.}
For distinct $z,z'$ in the source shell of
Lemma~\ref{lem-nil-variableshell}, with $p\mid n$, its normalized
power series gives the sharper equality
\[
 v_p\bigl(F_p(z)-F_p(z')\bigr)
       =v_p(D)+v_p(d)+v_p(z-z').
\]
Indeed $\lambda t+pG(t)$ is an isometry of $\Z_p$, and the
input and output scaling exponents differ by
$W_p-(v+a_p)=v_p(D)+v_p(d)$. Consequently the coordinates
\[
 X=\frac{z-1-p^v}{p^{v+a_p}},\qquad
 Y=\frac{F_p(z)/F_p(1+p^v)-1}{p^{W_p}}
\]
identify the asserted bijection with an isometry of $\Z_p$.
This states precisely the congruence preservation used in the
construction; the ambient inverse has the displayed filtration
shift.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-nil-ordinary37}\ignorespaces
Fix $d\ge2$, $24\mid C$, and $J\ge\max(37,2d^2)$ at least every prime divisor of $C$.
Put $n_j=(j+J)!$ and $E_j(q)=Cn_j\prod_{k=2}^d(q^k-1)$.
There are pairwise distinct primes $q_j,r_j,s_j$, all different from $2,3,37$, for which
\[
 A=37\prod_{j\ge0}\frac{q_j^{E_j(q_j)}}{s_j^{E_j(s_j)}},\qquad
 B=-36\prod_{j\ge0}\frac{r_j^{E_j(r_j)}}{s_j^{E_j(s_j)}}
\]
are an ordinary completed pair with both coordinates of infinite support.
The ratios $A/[37]$ and $B/[-36]$ are global $C$th powers, also represented by the products with their exponents divided by $C$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 8.31]{NilMilneANT}; \citet[(1.5.1) and Theorem (1.6)]{NilDeligne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:prop-nil-ordinary37}\ignorespaces
Write $D_j=Cd!n_j^d$, $B(D)=(D+1)^4$ and $H_j(p)=2v_p(D_j)+j+3$.
Starting at $(a_0,b_0,c_0)=(37,-36,1)$, maintain coefficients
\[
 a_j=37u_j^{24},\quad b_j=-36v_j^{24},\quad c_j=w_j^{24}
\]
with disjoint new prime supports, and two invariants:
\[
 a_jX^{D_j}+b_jY^{D_j}=c_jZ^{D_j}
       \text{ has a solution in }(\NilZ_p^\times)^3\text{ for every }p,
\]
\[
 v_p(a_j+b_j-c_j)\ge H_j(p)\quad\text{if }p\le B(D_j).
\]
The initial triple satisfies both at $(1,1,1)$.

At stage $j$ choose $P\ge B(D_{j+1})$ larger than all old support primes.
For each $p\le P$ choose a precision $L_p$ with
\[
 L_p\ge H_{j+1}(p),\qquad p^{L_p}>P,\qquad
 L_p\ge v_p(n_j)+a_p\quad(p\mid n_j).
\]
We choose three residue classes for the future prime variables, processing $p\le P$ in increasing order.
If $p\mid n_j$, use the shell in Lemma~\ref{lem-nil-variableshell}.
If $p\nmid n_j$, require a nonzero residue $z$ with $z^k\ne1$ for $2\le k\le d$.
The forbidden set has size less than $d^2<p/2$, so such residues exist.

When $p$ is reached, the earlier congruences determine each variable modulo $p-1$: every prime-power divisor of $p-1$ has smaller underlying prime and is at most $P$.
Thus the three values $e_i=E_j(z_i)\bmod(p-1)$ are already fixed.
The exact valuations in Lemma~\ref{lem-nil-variableshell} give
\[
 \gcd(e_i,p-1)=\gcd(D_j,p-1),\qquad
 (\NilF_p^\times)^{e_i}=(\NilF_p^\times)^{D_j}.
\]
For a prime dividing $p-1$ but not $n_j$, both exponent valuations are zero by the forbidden-residue condition.
Every forbidden residue has order dividing some $k\le d$; this order divides $D_j$, so all forbidden residues map to one under the relevant powers.

We solve the local equation $a_jF_1(z_1)+b_jF_2(z_2)=c_jF_3(z_3)$.
For $p\mid n_j$, the three shell images are the same multiplicative coset, hence the same additive ball of radius $p^{-W_p}$.
At its common center the error is $(a_j+b_j-c_j)F_p(1+p^{v_p(n_j)})$, divisible by $p^{W_p}$.
At least one coefficient is a unit; varying that output cancels the error, and the shell bijection gives its input.
If $p\nmid n_j$ and $p\le B(D_j)$, choose a common value in $(\NilF_p^\times)^{D_j}$ different from one when possible.
It has no forbidden preimage; if the image has one element, the forbidden-set bound still leaves a permitted preimage.
The three output balls coincide, and their error is divisible by $p$; again a unit coefficient cancels it.
If $p>B(D_j)$, use the invariant unit solution and scale all three coordinates by one common unit so that none of its three $D_j$th-power residues is one.
There are at most three forbidden scaling powers, whereas $(p-1)/\gcd(D_j,p-1)>3$.
The local bijections therefore attain the three required output values.
This includes old support primes above $B(D_j)$.
Replacing the resulting inputs by residues modulo $p^{L_p}$ preserves the required error precision and the earlier choices.

The resulting CRT classes modulo $M=\prod_{p\le P}p^{L_p}$ are units and equal one modulo $n_j$.
By Lemma~\ref{lem-nil-radical37}, each of
\[
 \NilQ(\mu_{n_j},(b_j/c_j)^{1/n_j}),\quad
 \NilQ(\mu_{n_j},(a_j/c_j)^{1/n_j}),\quad
 \NilQ(\mu_{n_j},(-a_j/b_j)^{1/n_j})
\]
intersects $\NilQ(\mu_M)$ exactly in $\NilQ(\mu_{n_j})$.
Thus its identity automorphism and the chosen CRT cyclotomic automorphism agree on their intersection.
They define an element of the compositum Galois group.
Chebotarev \citep[Theorem 8.31]{NilMilneANT} gives arbitrarily large distinct primes $q,r,s>P$ in these classes splitting in the respective radical fields.
Put
\[
 a_{j+1}=a_jq^{E_j(q)},\qquad b_{j+1}=b_jr^{E_j(r)},\qquad
 c_{j+1}=c_js^{E_j(s)}.
\]
The twenty-fourth-power forms and disjoint support persist.

At $p\le P$ the new error has valuation at least $H_{j+1}(p)>2v_p(D_{j+1})$.
Hensel's lemma, varying a coordinate with unit coefficient at $(1,1,1)$, gives a unit solution for exponent $D_{j+1}$.
At a new prime $Q\in\{q,r,s\}$ the imposed shells give
\[
                       \gcd(D_{j+1},Q-1)=n_j.
\]
Indeed the valuations of $Q-1$ at prime divisors of $n_j$ equal their valuations in $n_j$; every new prime divisor of $D_{j+1}$ is at most $j+J+1\le P$, and its forbidden-residue condition excludes $Q\equiv1$ there.
Consequently the $D_{j+1}$th and $n_j$th power images in $\NilF_Q^\times$ coincide.
At $q$ the split radical supplies the power residue $c_j/b_j$; at $r$ it supplies $c_j/a_j$; at $s$ it supplies $-b_j/a_j$.
The other new prime powers are $n_j$th powers.
Setting two coordinates to one and applying simple-root Hensel therefore gives the required unit solution at each new prime.

At any other prime $p>B(D_{j+1})$ the coefficients are units and $p\nmid D_{j+1}$.
The diagonal projective curve has genus $(D_{j+1}-1)(D_{j+1}-2)/2$ and at most $3D_{j+1}$ boundary points.
The finite-field curve bound \citep[(1.5.1) and Theorem (1.6)]{NilDeligne} gives at least
\[
 p+1-(D_{j+1}-1)(D_{j+1}-2)\sqrt p-3D_{j+1}>0
\]
points with nonzero coordinates.
For the inequality put $t=\sqrt p>(D_{j+1}+1)^2$ and bound the subtracted quadratic coefficient by $D_{j+1}^2$.
A nonzero coordinate derivative lifts such a point to a unit solution.
Both invariants hold at the next stage.

Every new exponent is divisible by $Cn_j$, so the infinite products, including those divided by $C$, converge in the full power completion.
At a fixed finite prime the valuations stabilize and later factors are units; their growing factorial exponents tend to one in every finite quotient of the local unit group.
Thus $a_j,b_j,c_j$ converge locally to nonzero $a_p,b_p,c_p$.
The increasing error precision gives $a_p+b_p=c_p$.
The point $x_p=a_p/c_p$ realizes the required completed pair.
Its real signs are $(+,-)$, as for the point $37$.
The private prime supports give both infinite-support assertions.
\end{proof}

\subsubsection{Strict localization and a lift through any prescribed class}
For $r\ge2$ put
\[
 \mathcal R=\{(z_q)_{q\ne37}\in\prod_{q\ne37}\NilZ_{37}:z_q\to0\},
 \qquad (d_rz)_q=(q^{r-1}-1)z_q.
\]
The image $d_r\mathcal R$ below is the image, not its closure.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-strictlocalization}\ignorespaces
There is a short exact sequence
\[
 0\longrightarrow H^2_{\Nilcts}(G_S,\NilZ_{37}(r))
 \longrightarrow H^2_{\Nilcts}(\NilGQ,\NilZ_{37}(r))
 \xrightarrow{\Psi_r}\mathcal R/d_r\mathcal R\longrightarrow0.
\]
For normalized continuous cochains factoring locally through the tame $37$-inertia quotient, choose $T_q,F_q$ with $F_qT_qF_q^{-1}=T_q^q$.
The map on a two-cocycle $f$ is represented by
\[
 z_q(f)=q^{-1}\left(f(F_q,T_q)-f(T_q^q,F_q)
                  -\sum_{j=1}^{q-1}f(T_q^j,T_q)\right).
\]
It is coefficient-compatible and satisfies
$z_q(\delta b)=(q^{r-1}-1)b(T_q)$. \end{lemma} \sourcecredit{The inputs are \citet[II, Remark~1.7(b) and Proposition~2.9]{NilMilne}; \citet[Proposition~1.6, pp.~211--212]{NilJannsen}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-strictlocalization}\ignorespaces
At coefficients $T_n=\NilZ/37^n(r)$, arithmetic purity and localization, together with the arithmetic Galois comparison \citep[II, Remark~1.7(b) and Proposition~2.9]{NilMilne}, give the triangle
\[
 R\Gamma(G_S,T_n)\longrightarrow R\Gamma(\NilGQ,T_n)
 \longrightarrow\bigoplus_{q\ne37}R\Gamma(\NilF_q,T_n(-1))[-1].
\]
One first removes finitely many primes and then takes the filtered union.
Every finite-valued continuous cochain factors through a finite Galois quotient, which is ramified at finitely many primes, so this union gives the displayed absolute complex.
The procyclic residue-field resolutions give the two-term complex
\[
 \left[\bigoplus_{q\ne37}\NilZ/37^n
      \xrightarrow{d_r}\bigoplus_{q\ne37}\NilZ/37^n\right].
\]
Its inverse limit is $[\mathcal R\xrightarrow{d_r}\mathcal R]$.
Jannsen\textquoteright s derived-limit comparison \citep[Proposition~1.6, pp.~211--212]{NilJannsen} applies here. The transition maps of these complexes and of the continuous-cochain complexes are surjective in every degree: lift the finitely many values of a finite-valued cochain.
Thus their derived inverse limits equal their ordinary inverse-limit complexes; the mapping fiber of one minus shift on the product makes this assertion and preservation of the triangles explicit.
In the resulting exact sequence $\ker d_r=0$ by torsion freeness.
Also $H^3_{\Nilcts}(G_S,\NilZ_{37}(r))=0$: odd-primary finite cohomological dimension is two, and finite fixed-ramification second cohomology has zero derived inverse limit.
This proves the short exact sequence.

For the cochain formula, expand $\delta b(g,h)=g b(h)-b(gh)+b(g)$ and use $F_qT_q=T_q^qF_q$.
The sum over $T_q^j,T_q$ telescopes to $qb(T_q)-b(T_q^q)$, giving the asserted identity.
To identify this cochain map with localization, represent $f$ by its extension with multiplication
$(u,g)(v,h)=(u+gv+f(g,h),gh)$.
The discrepancy in $(0,F_q)(0,T_q)=(0,T_q)^q(0,F_q)$ is exactly $qz_q(f)$.
The comparison of the two inertia splittings divides this by $q$, since Frobenius sends the argument $T_q$ to $T_q^{1/q}$.
Frobenius acts on an inertia homomorphism by $q^{r-1}$.
The successive cyclic resolutions for inertia and Frobenius therefore give the displayed two-term purity complex with exactly this map.
Reduction modulo every $37^n$ is compatible, so its inverse limit is the map $\Psi_r$.
Normalization and finite ramification of each finite cochain reduction give $z_q(f)\to0$.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-nil-finite-depth37}\ignorespaces
For every integer $R\ge3$ and $m\ge1$, the pair in Proposition~\ref{prop-nil-ordinary37} can be chosen with $d=R-1$, with $37\mid C$, and with a continuous section $\sigma_R$ of $E_R\to\NilGQ$ whose abelianization is its $37$-primary image.
In the finite Magnus quotient modulo $37^m$, this section agrees with the point-$37$ section.
\end{proposition} \sourcecredit{The inputs are \citet[Classical Data~VI.8.1 and Theorem~VI.8.2]{NilWeibel}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:prop-nil-finite-depth37}\ignorespaces
We work relative to the point section $s_{37}$; its action on each central graded piece remains cyclotomic.
Use integral Hall coordinates in $N_r$ and its Magnus embedding through degree $r$, sending the two generators to $1+X,1+Y$.
Let $K_r(M)$ be the subgroup whose nonconstant Magnus coefficients are divisible by $M$.
It is characteristic, since substitution of integral generator series preserves this coefficient ideal.
Let $h_R$ be the number of Hall elements through weight $R$ and put
\[
 D_H=(R!)^{h_R+1},\qquad T_R=2(R!)^R.
\]
The Hall set section with all new weight-$r$ coordinates zero satisfies
\[
             K_{r-1}(D_HM)\longrightarrow K_r(M).
\tag{\(\dagger\)}
\]
Here is a denominator check valid also when $R\ge37$.
Lowest Hall polynomials have distinct leading words with coefficient one.
Extract their exponents successively in that order.
For an exponent $a\in M\NilZ_{37}$ and $k\le R$, the identity
$\binom ak=(a/k)\binom{a-1}{k-1}$ loses at most a factor $R!$.
There are at most $h_R$ extractions, and one further factor allows their extension through degree $R$.
This proves $(\dagger)$ with the stated conservative $D_H$.

For each $2\le r\le R$, choose a positive integer $B_r$ killing
$H^2_{\Nilcts}(G_S,\NilZ_{37}(r))$.
Such an integer exists by the integral comparison with the $37$-primary part of the finite even group $K_{2r-2}(\NilZ)$ \citep[Classical Data~VI.8.1 and Theorem~VI.8.2]{NilWeibel}; localization at $37$ does not change that part.
Put
\[
 D_r^0=(2^{r-1}-1)(3^{r-1}-1),\qquad M_R=37^m,
 \qquad M_{r-1}=D_HB_rM_rD_r^0.
\]
Choose $C$ divisible by $24$, $37$, $M_1$, and all $T_RB_rM_r$.
Apply Proposition~\ref{prop-nil-ordinary37} with $d=R-1$ and a permissible $J$.
Its relative abelian classes are $C$th powers, so choose literal Kummer cocycles pointwise divisible by $M_1$.
They give the starting relative class-one section.

We record the local bound used in the induction.
At a fresh support prime $q\ne37$, let the ordinary valuation pattern be $(E,0),(0,E)$ or $(-E,-E)$.
For any class-$(r-1)$ section with this pair, let $f$ be the defect of its zero-new-coordinate Hall set lift.
Then, whenever the indicated ideals are integral,
\[
 \frac{z_q(f)}{q^{r-1}-1}\in
 \frac{E}{T_R\prod_{k=2}^{r-1}(q^k-1)}\NilZ_{37}^{b_r}.
\tag{\(\ddagger\)}
\]
If both valuations are zero and $q\notin\{2,3,37\}$, its residue is zero.
We now prove these assertions in the arithmetic action.

The tangential action is unramified at $q\ne37$ in class two by the formula in Section~\ref{sec-nil-realized}.
Inductively the next automorphism kernel is a submodule of
$\operatorname{Hom}(N_1,L_{i+1})$, of Frobenius weight $i$.
Wild and prime-to-$37$ tame inertia vanish there; the tame relation kills the remaining image by $q^i-q\ne0$ for $i\ge2$.
Thus the action is unramified in every class.
The point-$37$ section has zero inertia outside $2,3,37$: its abelian inertia is zero, and a first possible higher coordinate would be killed by the same torsionfree tame relation.

In class two write the inertia as $y^nx^m[x,y]^t$.
Its central coordinate belongs to $(E/2)\NilZ_{37}$.
For completeness, if $a,b$ are the local Kummer cocycles and $v_q(A)>0$, then $b=\delta u$, since $1-x_q$ is a principal $q$-unit and is uniquely $37$-divisible; the central primitive $a(g)\chi(g)u$ has inertia divisible by $E$.
If $v_q(B)>0$, use the primitive $-u b(g)$ with $a=\delta u$.
For the negative pattern $b=a+\delta u$ in odd-primary coefficients, use $a(g)^2/2+a(g)\chi(g)u$.
Its inertia is divisible by $E/2$.
The identities follow by expanding the cocycle equation.
Every other class-two lift has the same inertia coordinate because a $\NilZ_{37}(2)$-cocycle has zero inertia by Lemma~\ref{lem-nil-tame}.
Extending this inertia canonically through degree $R$ therefore gives Magnus coefficients divisible by $E/(2R!)$.

At the next weight $i$, write the inertia as its canonical lower lift times a central coordinate $Z_i$.
If $U_q$ is its Frobenius coordinate and $\varphi_q$ is the unramified point action, the tame relation gives
\[
 U_q\varphi_q(\overline V)U_q^{-1}\overline V^{-q}
                          =Z_i^{-q(q^{i-1}-1)}.
\]
Integral substitution, multiplication and conjugation preserve any integral Magnus ideal.
Extract the central coordinate, divide by the unit $q$ and by $q^{i-1}-1$, and allow a factor $R!$ to extend its Hall power through degree $R$.
Induction bounds the canonical weight-$i$ inertia by
\[
 \frac{E}{2(R!)^{i-1}\prod_{k=2}^{i-1}(q^k-1)}.
\]
For a set lift, its central relator is $qz_q(f)$ by Lemma~\ref{lem-nil-strictlocalization}; one further division gives $(\ddagger)$.
At $r=2$ the just-constructed ordinary primitive directly gives the stronger bound $z_q(f)/(q-1)\in(E/2)\NilZ_{37}$.
Zero abelian inertia gives zero successive coordinates and hence zero residue.
All these cochains factor through the tame quotient: the tangential action is unramified, and maps from wild or prime-to-$37$ tame inertia to the geometric pro-$37$ group vanish.

Suppose a relative class-$(r-1)$ section is pointwise in $K_{r-1}(M_{r-1})$.
Its Hall set lift lies pointwise in $K_r(L)$ with $L=B_rM_rD_r^0$, by $(\dagger)$.
Its normalized central defect $f$ therefore has all values divisible by $L$.
In particular $f/(B_rM_r)$ is an integral continuous two-cocycle.
At $q=2,3$, its residue is divisible by $D_r^0$ by the explicit integral cochain formula, so division by $q^{r-1}-1$ is integral.
At a fresh support prime from stage $j$, its absolute valuation is
\[
 E=Cn_j\prod_{k=2}^{R-1}(q^k-1).
\]
By $(\ddagger)$,
\[
 \frac{z_q(f/(B_rM_r))}{q^{r-1}-1}
 \in\frac{Cn_j\prod_{k=r}^{R-1}(q^k-1)}{T_RB_rM_r}\NilZ_{37}^{b_r}
 \subset n_j\NilZ_{37}^{b_r}.
\]
The residue is zero elsewhere away from $37$.
Thus these coordinatewise primitives are integral and tend to zero.
Lemma~\ref{lem-nil-strictlocalization} puts
$\beta=[f/(B_rM_r)]$ in the image of fixed-ramification cohomology.
Since $B_r\beta=0$, the class of $f$ is zero.
Choose a continuous integral cochain $h$ with $\delta h=-f$.

We also retain the finite congruence.
Reduction of $h$ modulo $M_r$ is a cocycle, and its connecting class for multiplication by $M_r$ is
\[
                    [\delta h/M_r]=-B_r\beta=0.
\]
Hence that reduced class lifts to an integral one-cocycle.
Lift a finite zero-cochain to adjust representatives, obtaining a cocycle $z$ with $z\equiv h\pmod{M_r}$ pointwise.
Then $h-z$ still corrects the defect and is divisible by $M_r$.
The resulting class-$r$ section lies pointwise in $K_r(M_r)$.
This completes the induction through the prescribed $R$.
Since $K_R(37^m)$ is characteristic, adjoining the finite image of the point action gives a genuine finite arithmetic quotient; the two section maps agree there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-infinite}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-infinite}\ignorespaces
Apply Proposition~\ref{prop-nil-finite-depth37} at the prescribed $R\ge32$.
For its completed classes $U=(A/[37])^{1/C}$ and $V=(B/[-36])^{1/C}$, each nonzero new valuation divided by $q^{31}-1$ is, up to sign,
\[
 n_j\prod_{\substack{2\le k\le R-1\\k\ne31}}(q^k-1).
\]
These are integral and tend to zero $37$-adically.
Lemma~\ref{lem-nil-cupstable} therefore preserves both cups with $c$.
Let $\sigma$ be the class-$31$ projection of the constructed $\sigma_R$, and choose a cocycle $z_g$ for it in the tangential splitting.
As in the proof of Theorem~\ref{thm-nil-realized}, define
\[
 \tau_a(g)=\exp\bigl(a c(g)\operatorname{ad}_X^{30}Y\bigr)z_g
                                      \quad\text{in class }31.
\]
Because $\sigma$ has a class-$32$ lift, its own obstruction is zero.
The same class-$32$ multiplication calculation gives
\[
 \operatorname{ob}_{32}(\tau_a)
   =a\bigl((\kappa(A)\cup c)[X,\operatorname{ad}_X^{30}Y]
          +(\kappa(B)\cup c)[Y,\operatorname{ad}_X^{30}Y]\bigr)
   =a\Omega.
\]
The vector is the one already shown to have exact order $37$, so the lift criterion follows.
A geometric conjugator must project to a stabilizer of $\sigma$ in class $30$.
Lemma~\ref{lem-nil-stabilizer} makes that projection trivial, leaving a central conjugator in class $31$.
The coefficient of $X^{30}Y$ then makes $(a-b)c$ a coboundary.
The torsionfree weight-$31$ calculation in the proof of Theorem~\ref{thm-nil-realized} gives $a=b$.
Finally $\tau_0$ is the constructed projection of $\sigma_R$, as required.
\end{proof}

\subsection{Selected pairs with a finite later failure}\label{sec-nil-later}

We impose one additional Frobenius condition that excludes every sufficiently deep section above the selected pair.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-nil-later}\ignorespaces
For every finite $R\ge32$ and positive integers $m,N$, the ordinary infinite-support pair in Theorem~\ref{thm-nil-infinite} can further be chosen to satisfy the following conditions. Its two ratios $A/[37]$ and $B/[-36]$ are global $N$th powers in $\widehat{\NilQ^\times}$, and its class-$R$ section agrees with the point-$37$ section in the finite arithmetic Magnus quotient modulo $37^m$. Nevertheless the pair has no full geometrically pro-$37$ section.

More precisely, at a selected positive private support prime $q$, write $e=v_q(A)>0$. Its least empty unrestricted integral pro-$37$ section fiber is a finite class $r$ with
\[
                       R<r\le10(37^{v_{37}(e)+1}-1).
\]
The class-$31$ families of Theorem~\ref{thm-nil-infinite}, and any prescribed finite collection in Theorem~\ref{thm-nil-weights}, can be retained.
\end{theorem}

The preceding obstruction distinguishes predecessors above one pair. The next argument instead makes an entire lifting fiber empty. Its local criterion works at any odd coefficient prime at least five; we retain that generality to expose its elementary input.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-augmentation}\ignorespaces
Let $p\ge5$, $a\ge1$ and $M=p^a$. The universal two-generator group $P_M$ of nilpotency class at most three and exponent dividing $M$ has order $M^5$. If $I$ is the augmentation ideal of $\NilF_p[P_M]$, then
\[
                         I^{1+10(M-1)}=0.
\]
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-augmentation}\ignorespaces
Write $c=[x,y]$, $d=[c,x]$, $e=[c,y]$, with $[u,v]=uvu^{-1}v^{-1}$. The class-three Hall coordinates give unique expressions $x^iy^jc^hd^ue^v$. Their denominators involve only two and three, so reduction modulo $M$ gives $M^5$ elements. Equivalently, apply the class-three Baker--Campbell--Hausdorff law to the free Lie algebra over $\NilZ/M$ with weights $1,1,2,3,3$. Powers multiply logarithms, so its exponent divides $M$. In any class-three exponent-$M$ group all five Hall generators have order dividing $M$, which proves the universal property.

Put $X=x-1$, $Y=y-1$, $C=c-1$, $D=d-1$, $E=e-1$ in the group algebra. The monomials $X^iY^jC^hD^uE^v$ with all five exponents less than $M$ form a basis: their expansions in the ordered group basis are triangular with diagonal one. Each variable has $M$th power zero. Give them weights $1,1,2,3,3$. The collection rules are
\[
\begin{split}
YX&=XY+(1+X)(1+Y)((1+C)^{-1}(1+D)^{-1}(1+E)^{-1}-1),\\
CX&=XC+(1+X)(1+C)D,\\
CY&=YC+(1+Y)(1+C)E.
\end{split}
\]
The last two variables are central, and the inverses are finite geometric series. No term on the right has smaller weight than the left. Collection terminates: first order the $X,Y$ letters, then move every intervening $C$ to their right; the first step strictly decreases their inversion count, and the second decreases the remaining $C$ inversions without increasing the first count. Thus products preserve the weight filtration. Its positive part is $I$, and the largest weight of a nonzero ordered basis monomial is $10(M-1)$. This proves the assertion.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-nil-localexclusion}\ignorespaces
Let $p\ge5$, let $q\ne p$ be a rational prime with $q\equiv1\pmod p$, and let $e\ne0$ be an integer. Put
\[
                  B(p,e)=10\bigl(p^{v_p(e)+1}-1\bigr).
\]
In the tangentially marked geometrically pro-$p$ quotient of the tripod over $\NilQ_q$ through integral class $B(p,e)$, no continuous section has both tame-inertia abelian coordinates $(e,0)$ and a geometric Frobenius image in $Z(H_p)\setminus\{1\}$, where $H_p$ is the class-two exponent-$p$ quotient. \end{lemma} \sourcecredit{The inputs are \citet[VI.10.1.1]{NilWeibel}; \citet[IV.6.9 and IV.1.17--1.18, author pp.~59 and 12]{NilWeibel}; \citet[VI.9.11, author pp.~57--58]{NilWeibel}; \citet[I.4.10(c), author p.~57]{NilMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-localexclusion}\ignorespaces
Write $k=v_p(e)$, $M=p^{k+1}$ and $s=B(p,e)$. The group $P_M$ of Lemma~\ref{lem-nil-augmentation} is a characteristic quotient. The arithmetic action descends to it, and its first three Hall coordinates reduce to the quotient $H_p$.

Suppose the asserted local section exists, with geometric inertia and Frobenius coordinates $V,U$. The tangential action is unramified at $q$; the positive-weight tame argument used in Section~\ref{sec-nil-infinite} proves this for every coefficient prime different from $q$. If $\varphi$ is Frobenius, then
\[
 U\varphi(V)U^{-1}=V^q,\qquad \varphi(x)=x^q,\qquad
 \operatorname{gr}_i\varphi=q^i.
\]
In the rational class-$s$ Hall group over $\NilQ_p$, solve successively in central weights, dividing by $q^i-1$, to obtain $W$ with $W^{-1}U\varphi(W)=1$. Hence $V'=W^{-1}VW$ satisfies $\varphi(V')=(V')^q$ and has abelian image $(e,0)$. At the first higher weight where $V'$ differs from $x^e$, their difference is killed by $q^i-q\ne0$. Thus $W^{-1}VW=x^e$.

This rational conjugacy is used only to deduce integral cyclic-word identities. The sums of Magnus coefficients over every cyclic orbit of words through degree $s$ are equal for $V$ and $x^e$, because conjugation changes a series by an additive algebra commutator. The quotient of the integral word module by cyclic rotations is free, with those orbits as basis. Their integral difference is therefore an integral sum of additive commutators. Evaluate these identities, not the rational element $W$, in $\NilF_p[P_M]$. Lemma~\ref{lem-nil-augmentation} kills every term of degree greater than $s$. The images of $V$ and $x^e$ are equal in the group algebra modulo additive commutators. This quotient has the conjugacy classes of $P_M$ as basis, so some $h\in P_M$ satisfies $h^{-1}Vh=x^e$.

After this geometric conjugation the Frobenius coordinate is $U'=h^{-1}U\varphi(h)$. Its nonzero central image in $H_p$ is unchanged, because $\varphi$ acts trivially on $H_p$ when $q\equiv1\pmod p$. The tame relation gives $U'x^{qe}(U')^{-1}=x^{qe}$. In the class-three Lie basis $X_0,Y_0,C_0=[X_0,Y_0],D_0=[C_0,X_0],E_0=[C_0,Y_0]$, write
\[
 \log U'=aX_0+bY_0+cC_0+dD_0+fE_0.
\]
Then
\[
 \log(U'x^{qe}(U')^{-1})
 =qeX_0-qebC_0+qe(c+ab/2)D_0+qeb^2E_0/2.
\]
Since $v_p(qe)=k$, equality modulo $p^{k+1}$ first forces $b=0\pmod p$ and then $c=0\pmod p$. A central element of $H_p$ also has zero $a,b$ coordinates, so its central coordinate cannot be nonzero. This is the required contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-nil-later}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-later}\ignorespaces
In Proposition~\ref{prop-nil-finite-depth37} choose $C$ divisible also by $N$; all previously required factors are retained. We impose one extra compatible condition on the first positive support prime $q$ of Proposition~\ref{prop-nil-ordinary37}.

Let $H=H_{37}$, and reduce the point-$37$ section in its tangential class-two exponent-$37$ quotient. Together with the cyclotomic character this is a homomorphism
\[
 \rho:G_{\NilQ}\longrightarrow H\rtimes\NilF_{37}^{\times}.
\]
It is surjective. Over $\NilQ(\mu_{37})$, the Kummer characters of $37,-36$ are independent, as their valuations at $37$ and $2$ show. Their images therefore span $H^{\rm ab}$; commutators then generate its center. The cyclotomic image is also full. The commutator subgroup of $H\rtimes\NilF_{37}^{\times}$ is exactly $H$: a scalar different from one produces its abelian coordinates, and their commutators produce the center. If $L$ is the fixed field of the kernel, its maximal abelian subfield is $\NilQ(\mu_{37})$.

Put $n=J!$ and let $F=\NilQ(\mu_D)$ be the full first-stage CRT field in Proposition~\ref{prop-nil-ordinary37}. Its specified automorphism $\sigma_F$ is the identity on $\NilQ(\mu_n)$. Set
\[
 R_b=F((-36)^{1/n}),\qquad R'=R_b(37^{1/37}).
\]
The radical lemma gives an extension of $\sigma_F$ to $R_b$ fixing the displayed root. The classes of $37,-36$ are independent modulo $37$th powers in any cyclotomic field: a nontrivial rational combination has a valuation at $37$ or $2$ prime to $37$, and its real $37$th-root field is nonnormal, so cannot lie in an abelian extension. The cyclic extension $R_b/F$ has degree $n/4$ and unique degree-$37$ subextension $F((-36)^{1/37})$. Hence $R_b\cap F(37^{1/37})=F$, and the chosen automorphism extends to $R'$ fixing both roots.

Since $L\cap F=\NilQ(\mu_{37})$, the group of $LF/F$ is $H$. The extension $R'/F$ is abelian and contains its maximal abelian subextension. Consequently
\[
 LF\cap R'=F(37^{1/37},(-36)^{1/37}).
\]
Choose a nonzero central element $z\in H$. Its action on $L$ and $\sigma_F$ on $F$ agree, and their combined action agrees with the preceding automorphism on the displayed intersection. Chebotarev supplies arbitrarily large primes $q$ satisfying all original CRT and radical conditions and $\rho(\operatorname{Frob}_q)=z$, up to conjugacy. Conjugation may rescale $z$ but cannot make it zero. Continue the rest of the original prime recursion unchanged. All ordinary-pair, cup-preservation and class-$R$ lifting conclusions persist.

We claim that every integral class-two section above this pair has the same $H$ reduction as the point-$37$ section, after geometric conjugation. Choose the literal convergent Kummer cocycles from the products. Every new exponent is divisible by $37$, so their reductions are the literal point cocycles. The central difference of two reductions is an $\NilF_{37}(2)$-cocycle. At a fresh support prime $t$, write $(a,b,c)$ for the logarithmic inertia coordinates and $(A_0,B_0,C_0)$ for the geometric Frobenius coordinates in class two. The tame relation gives, with a harmless fixed sign convention,
\[
                 (t-1)c=B_0a-A_0b.
\]
Here $(a,b)$ is $(e_t,0)$, $(0,e_t)$ or $(-e_t,-e_t)$. The exponent formula contains
\[
 e_t=C n_j\prod_{k=2}^{R-1}(t^k-1),\qquad
                         e_t/(t-1)\in37\NilZ_{37}.
\]
Thus $c$ is zero modulo $37$. This uses the tame factors, not merely divisibility of $e_t$ by $37$. At every other prime outside $2,3,37$, the same integral tame relation with $a=b=0$ gives $c=0$. At $2,3$ the difference is killed by $q'(q'-1)$, which is a unit modulo $37$. It is therefore unramified outside $37$.

The scalar argument of Theorem~\ref{thm-nil-cohom}, at weight two, gives $H^1(G_S,\NilZ_{37}(2))=0$. The integral comparison and $K_2(\NilZ)=\NilZ/2$ \citep[VI.10.1.1]{NilWeibel} give $H^2(G_S,\NilZ_{37}(2))=0$. The coefficient sequence therefore gives $H^1(G_S,\NilF_{37}(2))=0$. Our difference is a coboundary, proving the claim. At the selected $q$, such a central coboundary has zero Frobenius value, because $q\equiv1\pmod{37}$; geometric conjugation also preserves the central value. Thus every integral lift has this same nonzero central Frobenius image.

The ordinary inertia abelianization there is $(e,0)$, where $e=E_0(q)\ne0$. Lemma~\ref{lem-nil-localexclusion} excludes every global lift through class $10(37^{v_{37}(e)+1}-1)$ already after localization at $q$. Class $R$ is nonempty. Projection makes nonemptiness downward closed, so a least empty class exists, is greater than $R$, and is at most the stated upper bound. There is no full pro-$37$ section above the pair. Finally, $N\mid C$ makes the two ratios global $N$th powers, as required.
\end{proof}

\subsection{The finite-depth construction at every coefficient prime}
We now retain the real-place term and perform the finite induction simultaneously at all coefficient primes. No compatibility across increasing nilpotency classes is asserted here.

\begin{proof}[Proof of Theorem~\ref{thm-nil-allprime}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-allprime}\ignorespaces
Fix $R,N$ and the optional finite set $W$. The Hall-coordinate constants $D_H,T_R$ in Proposition~\ref{prop-nil-finite-depth37} are ordinary integers. Their proofs work over every $\NilZ_\ell$: the leading Hall words have coefficient one, and the identity
\[
                    \binom ak=\frac ak\binom{a-1}{k-1}
\]
loses at most the displayed factorial denominators, including at small coefficient primes. Substitution by the arithmetic action preserves the integral Magnus ideals. We specify the two coefficient-dependent steps before repeating the induction.

For $r\ge2$, the group $K_{2r-2}(\NilZ)$ is finite by finite generation and Borel's rank formula \citep[IV.6.9 and IV.1.17--1.18, author pp.~59 and 12]{NilWeibel}. Choose
\[
                         B_r=2\,|K_{2r-2}(\NilZ)|.
\]
This integer annihilates
$H^2_{\Nilcts}(G_{\NilQ,\{\ell,\infty\}},\NilZ_\ell(r))$ for every $\ell$. At odd $\ell$, this is the integral comparison already used. At $\ell=2$, the exact comparison is \citep[VI.9.11, author pp.~57--58]{NilWeibel}. Its signature parameter satisfies $0\le\rho<r_1=1$, so is zero over $\NilQ$. When $r\not\equiv0\pmod4$, the group is the two-primary part of $K_{2r-2}(\NilZ[1/2])$. When $r\equiv0\pmod4$, its kernel under restriction to the real place is that group, and the remaining image has exponent at most two. The factor two in $B_r$ retains this term. Inverting $\ell$ does not change the $\ell$-primary part: the adjacent nonzero finite-field $K$-groups have order a power of $\ell$ minus one.

We also need strict integral localization at $\ell=2$. With
\[
 \mathcal R_\ell=\{(z_q)_{q\ne\ell}:z_q\in\NilZ_\ell,\ z_q\to0\},
 \qquad(d_rz)_q=(q^{r-1}-1)z_q,
\]
its statement is
\[
 0\longrightarrow H^2_{\Nilcts}(G_{\NilQ,\{\ell,\infty\}},\NilZ_\ell(r))
 \longrightarrow H^2_{\Nilcts}(G_{\NilQ},\NilZ_\ell(r))
 \longrightarrow\mathcal R_\ell/d_r\mathcal R_\ell
 \longrightarrow0.
\]
The denominator is the image. The coefficient-compatible supports triangle and its inverse-limit proof in Lemma~\ref{lem-nil-strictlocalization} apply with $\ell$ in place of $37$. For completeness, the final long exact sequence has the map from fixed-ramification third cohomology to absolute third cohomology; at two it must not be replaced by zero. For a finite coefficient module, \citep[I.4.10(c), author p.~57]{NilMilne} identifies degree at least three with real cohomology. Fixed-ramification second cohomology and real second cohomology are finite, so their relevant derived inverse limits vanish. Integral real restriction therefore identifies the source of this third-cohomology map with its real group and factors through its target, proving injectivity. This gives the same short exact sequence at two. The explicit normalized tame-cochain formula of Lemma~\ref{lem-nil-strictlocalization} is unchanged: its only additional scalar $q^{-1}$ is an $\ell$-adic unit when $q\ne\ell$.

The initial ordinary local class-two bound also holds at two, with the sign class retained. Here are explicit primitives. Write the class-two cocycle in the order $y^b x^a [x,y]^h$, so that $\delta h=-a\cup b$. At a finite place $q\ne\ell$, the Kummer class of a principal unit is zero, since taking $\ell$th powers is bijective on that group. For the positive inertia patterns $(E,0)$ and $(0,E)$, one of $a,b$ is consequently a coboundary; its elementary cup primitive has inertia value in $E\NilZ_\ell$.

For the negative pattern, choose Tate coordinates with
\[
 \epsilon(g)=\frac{\chi(g)-1}{2}=\kappa(-1)(g),\qquad
                         b=a+\epsilon+\delta u.
\]
The function
\[
                 h(g)=\frac{a(g)(a(g)+\chi(g))}{2}
                              +a(g)\chi(g)u
\]
is integral, also in $\NilZ_2$, because $\chi(g)$ is odd. Here $(\delta h)(g,h)=\chi(g)^2h(h)-h(gh)+h(g)$; direct expansion gives $\delta h=-a\cup b$. On tame inertia $\chi=1$, so its value belongs to $(E/2)\NilZ_\ell$. Any other integral central primitive has the same inertia: their difference is a $\NilZ_\ell(2)$-cocycle and the tame relation kills its inertia by the nonzero integer $q-1$. Thus the starting bound, and the subsequent factorial/tame-relator bounds proved in Proposition~\ref{prop-nil-finite-depth37}, hold at every coefficient prime.

Put
\[
 D_r^{\rm old}=\prod_{q\in\{2,3,37\}}(q^{r-1}-1),\qquad
 M_R=N,\qquad M_{r-1}=D_H B_r M_rD_r^{\rm old}
                   \quad(2\le r\le R).
\]
Choose the constant $C$ of Proposition~\ref{prop-nil-ordinary37} divisible by $24$, $37$, $M_1$, every $T_RB_rM_r$, and every $M_w$ for $w\in W$. Increase $J$ as permitted there. The ordinary prime recursion already takes place in the full power completion and has
\[
 E_j(q)=C n_j\prod_{k=2}^{R-1}(q^k-1),
                   \qquad n_j\longrightarrow0\text{ in }\widehat{\NilZ}.
\]
Its two relative classes are global $M_1$th powers. Choose their literal Kummer cocycles pointwise divisible by $M_1$.

Fix a coefficient prime $\ell$. Suppose the relative class-$(r-1)$ section is pointwise in $K_{r-1}(M_{r-1})$. Its Hall set lift is in $K_r(B_rM_rD_r^{\rm old})$, so the normalized central defect $f$ is divisible by $B_rM_rD_r^{\rm old}$. At an old support prime $q\in\{2,3,37\}$ different from $\ell$, the explicit residue of $f/(B_rM_r)$ can be divided integrally by $q^{r-1}-1$. At a fresh support prime the already proved tame bound gives
\[
 \frac{z_q(f/(B_rM_r))}{q^{r-1}-1}
 \in\frac{C n_j\prod_{k=r}^{R-1}(q^k-1)}{T_R B_rM_r}
                     \NilZ_\ell^{b_r}
 \subseteq n_j\NilZ_\ell^{b_r}.
\]
The residue is zero at the remaining primes away from $\ell$. These literal primitives tend to zero, so strict localization puts
$\beta=[f/(B_rM_r)]$ in the image of fixed-ramification second cohomology. The arithmetic bound gives $B_r\beta=0$, hence $[f]=0$.

Choose a continuous integral $h$ with $\delta h=-f$. Its reduction modulo $M_r$ has zero connecting class, since
\[
                       [\delta h/M_r]=-B_r\beta=0.
\]
It therefore agrees, after an integral coboundary adjustment, with the reduction of an integral one-cocycle. Subtract that one-cocycle from $h$. The resulting correction is pointwise divisible by $M_r$ and still bounds $-f$. This completes the class-$r$ induction while retaining the finite congruence. Continuous finite-valued cochains lift by choosing lifts of their finitely many values, so the coefficient exact sequences used here are literal continuous-cochain sequences.

Perform this finite induction for every $\ell$. A finite nilpotent group is the product of its Sylow groups, so the geometric class-$R$ pronilpotent quotient is $\widehat N_R$. Its arithmetic action preserves these characteristic factors. The product of the corrected component cocycles is continuous and has the full prescribed abelian pair. The characteristic Magnus subgroup modulo $N$ gives a finite arithmetic quotient, and its section map is literally the point-$37$ map by the prescribed congruence. Since $N\mid C$, the two ratios are global $N$th powers.

The choices of $C,J$ retain all the coefficient-$37$ cup identities and the optional first-prime condition in Theorem~\ref{thm-nil-later}. For each $w\in W$, twist only the $37$ component of the projected base section and leave its other components fixed. Those components already lift through class $R$, so the full obstruction has just the displayed $37$ component. Nonconjugacy and the exact scalar lift criterion follow from that component. For the finite-support pair, use the point section at every other coefficient prime. Finally, the selected $37$-primary empty fiber makes the full fiber empty at the same upper bound, while the full class-$R$ construction proves its lower nonemptiness. This proves every assertion with its fixed finite-depth quantifiers.
\end{proof}

\subsubsection{An alternative construction with a larger exponent budget}
\label{sec-c3-nil-alt-complete}

The following complete proof of Theorem~\ref{thm-nil-allprime}
uses a uniform rational Hall denominator and a sequential prime
construction. It retains an actual ordinary limit at every finite
place. The larger exponent degree is specific to this proof; the
sharper degree in Proposition~\ref{prop-nil-finite-depth37} remains
established by its preceding proof.

Write $F_\ell$ for the free geometric pro-$\ell$ group on the marked
inertia generators $x,y$, $N_{r,\ell}=F_\ell/\Gamma_{r+1}F_\ell$, and
$L_{r,\ell}=\Gamma_rF_\ell/\Gamma_{r+1}F_\ell$. The commutator is
$[u,v]=uvu^{-1}v^{-1}$. The tangent is the reference splitting; $s^0$
denotes the point-$37$ splitting. Its abelianization is
$(\kappa_\ell(37),\kappa_\ell(-36))$. Products of coefficient-prime
sections always mean the product topology and componentwise cocycle law.

This proof uses the integral Hall model of
Lemma~\ref{lem-nil-hall-model}, the actual integral unramified
geometric action established above, the adjacent splitting of
Lemma~\ref{lem-nil-adjacent}, and the primitive exact cups of
Lemma~\ref{lem-nil-allcups}. The radical and shell inputs are
Lemmas~\ref{lem-nil-radical37} and~\ref{lem-nil-variableshell};
the stabilizer and local exclusion inputs are
Lemmas~\ref{lem-nil-stabilizer} and~\ref{lem-nil-localexclusion}.
The ordinary pair and the all-prime correction are constructed
below. Integral localization is also proved for every coefficient
prime with its actual image retained.

Fix $R\ge32$, $N\ge1$, and finite
$W\subseteq\{32+36j:j\ge0\}\cap[2,R]$. We will construct
\begin{equation}
 A=[37]U^C,
 \qquad B=[-36]V^C
 \label{eq-c3-nil-alt-1-1}
\end{equation}
in the full power completion, with $N\mid C$, integer ordinary
valuations and two infinite prime supports. The valuation changes will
have much stronger divisibility than mere $C$-divisibility.

\paragraph{Actual-image localization and arithmetic annihilators}

\paragraph{The cochain construction}

For a finite set $S_\ell$ containing $\ell,2,3,37,\infty$, put
\begin{equation}
 \mathcal R_{\ell,S_\ell}
 =\{(z_q)_{q\notin S_\ell}:z_q\in\NilZ_\ell,\ z_q\longrightarrow0\},
 \qquad (d_rz)_q=(q^{r-1}-1)z_q.
 \label{eq-c3-nil-alt-2-1}
\end{equation}
The limit condition is the restricted-support condition, not a condition
on the order in which the primes happen to be enumerated.

\begin{lemma}[Integral localization with its actual image]\leavevmode\clubpenalty=10000\relax\label{lem-c3-nil-alt-localization}\ignorespaces
For $r\ge2$ and every coefficient prime $\ell$ there is an exact sequence
\begin{equation}
 0\longrightarrow H^2_{\Nilcts}(G_{S_\ell},\NilZ_\ell(r))
 \longrightarrow H^2_{\Nilcts}(\NilGQ,\NilZ_\ell(r))
 \longrightarrow \mathcal R_{\ell,S_\ell}/d_r\mathcal R_{\ell,S_\ell}
 \longrightarrow0.
 \label{eq-c3-nil-alt-2-2}
\end{equation}
The denominator is the actual image. The assertion includes $\ell=2$. \end{lemma} \sourcecredit{The inputs are \citet[II.2.4 and II.2.9, author pp.~167--172]{NilMilne}; \citet[I.4.10(c), author p.~57]{NilMilne}.} \begin{proof} Let $T_m=\NilZ/\ell^m(r)$. At a physical prime $q\ne\ell$, wild
inertia has no positive-degree $\ell$-cohomology, while the relevant tame
inertia is $\NilZ_\ell(1)$. The quotient of the ramified local cochain
complex by its unramified subcomplex is therefore
\begin{equation}
 R\Gamma(\NilF_q,T_m(-1))[-1].
 \label{eq-c3-nil-alt-2-3}
\end{equation}
The two-term Frobenius complex for the right side is multiplication by
$q^{r-1}-1$. Excision for finitely many deleted primes, followed by the
filtered union over deleted sets, gives a cochain localization triangle
whose residue term is
\begin{equation}
 \left[\bigoplus_{q\notin S_\ell}\NilZ/\ell^m
   \xrightarrow{\ d_r\ }
   \bigoplus_{q\notin S_\ell}\NilZ/\ell^m\right][-1].
 \label{eq-c3-nil-alt-2-4}
\end{equation}
The sheaf-to-Galois comparison here is for finite locally constant
coefficients with $\ell$ invertible on the base. Excision and comparison supply these interfaces \citep[II.2.4 and II.2.9, author pp.~167--172]{NilMilne}; \eqref{eq-c3-nil-alt-2-3} is also directly obtained from the tame
two-generator resolution.

Use the coefficient-compatible complexes, rather than taking an
unjustified inverse limit of their cohomology. Continuous compact-valued
cochains are the inverse limits of their finite-valued cochains; their
coefficient transition maps are onto because a finite continuous function
can be lifted on its finite clopen partition. The same onto property holds
for both direct-sum terms in \eqref{eq-c3-nil-alt-2-4}. Thus the derived inverse limit of the
triangle is represented by the ordinary inverse limit of its terms.
Those residue terms become exactly $\mathcal R_{\ell,S_\ell}$, giving the
compact-coefficient residue complex
\begin{equation}
 [\mathcal R_{\ell,S_\ell}\xrightarrow{d_r}
   \mathcal R_{\ell,S_\ell}][-1].
 \label{eq-c3-nil-alt-2-5}
\end{equation}
Its degree-one group is zero: every $q^{r-1}-1$ is a nonzero integer,
and the coordinates are torsion-free. Its degree-two group is the
algebraic quotient in \eqref{eq-c3-nil-alt-2-2}, with no closure operation.

For completeness the possible degree-three term must be retained.
At odd $\ell$ it vanishes. At $\ell=2$, the finite-coefficient
degree-three group of $G_{S_2}$ is detected at the real place by
\citet[I.4.10(c), author p.~57]{NilMilne}. Finite ramification gives finite
finite-coefficient cohomology, so its inverse systems are Mittag--Leffler.
Consequently restriction from compact-coefficient
$H^3(G_{S_2},\NilZ_2(r))$ to the real group is an isomorphism in the
comparison just needed. The map
$H^3(G_{S_2},\NilZ_2(r))\to H^3(\NilGQ,\NilZ_2(r))$ is therefore injective,
since its composite with real restriction is injective. This is enough
to make the residue connecting map zero. It does not assert that
$H^3(\NilGQ,T)$ is automatically an inverse limit. The long exact sequence
of \eqref{eq-c3-nil-alt-2-5} proves \eqref{eq-c3-nil-alt-2-2}.
\end{proof}

On normalized local cochains the transgression can be calculated from
the tame relator $FTF^{-1}=T^q$:
\begin{equation}
 z_q(f)=q^{-1}\left(f(F,T)-f(T^q,F)
                  -\sum_{j=1}^{q-1}f(T^j,T)\right).
 \label{eq-c3-nil-alt-2-6}
\end{equation}
Expanding the coboundary on this relator gives
\begin{equation}
 z_q(\delta b)=(q^{r-1}-1)b(T).
 \label{eq-c3-nil-alt-2-7}
\end{equation}
The calculation is integral and independent of the coefficient prime;
$q$ is a unit whenever the formula is used. It is the same normalization
as the established $37$-adic formula.

\paragraph{A single finite arithmetic annihilator}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-c3-nil-alt-annihilator}\ignorespaces
Fix one finite set $S_0$ containing $2,3,37,\infty$, and put
$S_\ell=S_0\cup\{\ell\}$. For fixed $R$, an integer
$t_{R,S_0}>0$ annihilates
$H^2(G_{S_\ell},L_{r,\ell})$ for all coefficient primes $\ell$ and
all $2\le r\le R$. The integer may depend on $S_0$.
Only finitely many coefficient primes have a
nonzero group in this range. Moreover
\begin{equation}
 H^1(\NilGQ,\NilZ_{37}(2))=0.
 \label{eq-c3-nil-alt-2-8}
\end{equation} \end{lemma} \sourcecredit{The inputs are \citet[VI.8.2, author p.~47]{NilWeibel}; \citet[VI.9.11, author pp.~57--58]{NilWeibel}.} \begin{proof} At odd $\ell$, the integral comparison identifies the degree-two
group over the ring obtained by inverting the finite primes of $S_0$ and $\ell$ with the $\ell$-primary
part of the corresponding finite even $K$-group. It is finite and
vanishes for all but finitely many $\ell$, uniformly over the finite
range of $r$. Equivalently one can start with $K_{2r-2}(\NilZ)$ and
adjoin the finite residue-field groups at the fixed finite primes in $S_0$.
The integral comparison is \citet[VI.8.2, author p.~47]{NilWeibel}.

At two, use the separate real-field calculation, not the odd-prime
formula. \citet[VI.9.11, author pp.~57--58]{NilWeibel} describes the
two-primary comparison with its real correction. In particular the
ordinary $H^2$ is finite; where the comparison uses the kernel of real
restriction, the quotient is a subgroup of a finite power of $\NilZ/2$.
Including this finite correction in $t_{R,S_0}$ proves the assertion. Taking
finite direct sums of Tate modules changes no annihilator.

For \eqref{eq-c3-nil-alt-2-8}, higher-weight tame unramifiedness gives inflation from the
group unramified outside $37,\infty$. The odd-prime comparison in
degree one and the rank-zero result for $K_3(\NilZ)$ show that this
$H^1$ has rank zero. Its torsion embeds in
$H^0(\NilGQ,\NilQ_{37}/\NilZ_{37}(2))$, which is zero: the square of the
cyclotomic character is nontrivial modulo $37$. Hence it is zero.
\end{proof}

Here and below the lifting construction uses the single fixed set
$S_0=\{2,3,37,\infty\}$, and we abbreviate $t_{R,S_0}$ to $t_R$.
For a general fixed $S_0$, one explicit sufficient choice is
\[
 t_{R,S_0}=
 \prod_{r=2}^{R}\left(2|K_{2r-2}(\NilZ)|
   \prod_{\substack{q\in S_0\\q\text{ finite}}}(q^{r-1}-1)\right).
\]
Indeed the base group is killed by $2|K_{2r-2}(\NilZ)|$, including
the real two-primary term, and each additional residue quotient is
killed by $q^{r-1}-1$. The product kills the resulting extension.
The fixed-set restriction is necessary. If, for every odd coefficient
prime $\ell$, one adjoins a new physical prime
$q_\ell\equiv1\pmod\ell$, the enlarged weight-two group has a
quotient $\NilZ_\ell/(q_\ell-1)\NilZ_\ell$. Infinitely many such
nonzero primary quotients admit no common finite integer annihilator.

The elementary small-primitive observation used below is particularly
useful. If a cocycle $f$ is divisible as a cochain by $ct_R$, and
$[f/(ct_R)]$ is inflated from the group in Lemma~\ref{lem-c3-nil-alt-annihilator}, then
$f=\delta(cb)$ for an integral continuous cochain $b$. There is no
claim here that the global coboundary image is closed.

\paragraph{Integral tame control and all-prime lifting}

\paragraph{A uniform denominator}

Choose an integer $K_R$ clearing every rational coefficient in Hall
logarithms, exponentials, multiplication, inversion, and substitution
through weight $R$, and enlarge its power whenever a finite composition
below requires it. This is a fixed finite integer, obtainable from the
finite Hall polynomial list; no division by a coefficient prime is
silently treated as integral. Put
\begin{equation}
 P_R(Z)=\prod_{i=1}^{R-1}(Z^i-1)^R,
 \qquad d=R(R-1)+1,
 \qquad P(Z)=\prod_{k=2}^{d}(Z^k-1).
 \label{eq-c3-nil-alt-3-1}
\end{equation}
Then $P_R(Z)\mid P(Z)$ in $\NilZ[Z]$. Indeed the exponent of
$\Phi_m(Z)$ in the denominator is $R\lfloor(R-1)/m\rfloor$,
whereas in the numerator it is $\lfloor d/m\rfloor$ for $m>1$
and $d-1=R(R-1)$ for $m=1$.

\begin{lemma}[Uniform local denominator control]\leavevmode\clubpenalty=10000\relax\label{lem-c3-nil-alt-denominators}\ignorespaces
Suppose the actual integral action relative to $s^0$ is unramified at
$q\notin\{2,3,37,\ell\}$. A section through a class at most $R$
with abelian tame inertia $(e_1,e_2)$ has its higher tame inertia
coordinates determined rationally by its Frobenius coordinates and
$(e_1,e_2)$. After multiplication by $K_RP_R(q)$ they are integral
polynomials, with every term containing $e_1$ or $e_2$. The same
denominator bounds the local missing central coordinate for a lift
by one class. The bound is uniform in $q$, in the section, and in
the coefficient prime $\ell\ne q$.
\end{lemma}

\begin{proof}
Over $\NilQ_\ell$ use the finite nilpotent Lie algebra. The automorphism
$\alpha$ given by geometric Frobenius together with the arithmetic
action is upper triangular by weight, with diagonal $q^i$ on weight
$i$. If $u=\log(T)$, the tame relation is
\begin{equation}
 (\alpha-q)u=0.
 \label{eq-c3-nil-alt-3-2}
\end{equation}
Its weight-one coordinate is prescribed. In weight $i\ge2$,
the unknown is multiplied by $q^i-q$, and all other terms use
lower weights already determined. Thus recursive solving divides by
at most one $q^{i-1}-1$ at each weight, besides the harmless $q$-unit
and fixed Hall denominators. The solution is linear in the prescribed
weight-one vector. Converting back to group coordinates introduces
polynomials of degree at most $R$, and hence at most the $R$th powers
of those factors. All terms still contain a coordinate of the
weight-one vector, since the solution for zero vector is zero.
This proves the displayed uniform denominator. The missing last
coordinate is obtained by the identical last recursive step.
\end{proof}

In particular, zero abelian inertia implies zero full inertia at every
finite integral class. Applying \eqref{eq-c3-nil-alt-2-6} to a canonical Hall lift,
the quotient $z_q(f)/(q^{r-1}-1)$ is, up to the fixed sign convention,
the missing central inertia coordinate. This follows either from
\eqref{eq-c3-nil-alt-3-2} in the last weight or directly by evaluating the lifted tame
relator. Thus Lemma~\ref{lem-c3-nil-alt-denominators} controls the actual quotient,
not just its reduction modulo $\ell^m$.

\paragraph{The global correction with a prescribed finite quotient}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-c3-nil-alt-lifting}\ignorespaces
Let the changes in abelian valuations from $(37,-36)$ be integers
$e_{q,1},e_{q,2}$ supported outside $2,3,37$ and suppose they are of
the form
\begin{equation}
 e_{q,i}=C\,a_{q,i}P(q),\qquad
 a_{q,i}\in\NilZ,\qquad a_{q,i}\longrightarrow0
 \text{ in every }\NilZ_\ell.
 \label{eq-c3-nil-alt-3-3}
\end{equation}
If the fixed integer $C$ is sufficiently divisible (depending on
$R,N$), the associated completed pair is the abelianization of a
continuous all-prime class-$R$ section. Representative cocycles agree
with $s^0$ in the finite arithmetic Magnus quotient modulo $N$.
\end{proposition}

\begin{proof}
For each rational prime $q$ choose a continuous Kummer cocycle
$k_{q,\ell}$ with values in $\NilZ_\ell(1)$. Their coordinates have
norm at most one. Since the coefficients in \eqref{eq-c3-nil-alt-3-3} tend to zero,
\begin{equation}
 u_{i,\ell}=\sum_q e_{q,i}k_{q,\ell}
 \label{eq-c3-nil-alt-3-4}
\end{equation}
converges uniformly to an integral continuous cocycle, giving the
required abelian representative.

Here is an explicit divisibility bookkeeping device. Take an integer
$H$ divisible by $K_Rt_R$, and increase $K_R$ first so that a Hall
operation on coordinates divisible by $H^m$ changes its output by
coordinates divisible by $H^{m-1}$ for $m\ge1$. This follows by
clearing the finitely many rational polynomial denominators. Choose
$C$ divisible by $H^{3R}Q$, where $Q$ is an integer whose Hall
coordinate neighborhood lies in the desired finite Magnus kernel.
Such $Q$ exists by continuity of the finite quotient. It may be
chosen prime by prime, with only the primes dividing $N$ relevant.
Increase powers of $H$ if necessary; no numerical optimality is
required.

Proceed by central extensions from class one to class $R$. Inductively
choose a representative section $s_{r-1}$ whose Hall difference from
$s^0$ is divisible by a specified still-large integer $C_{r-1}$.
Use the actual point section in weight $r$ and the zero-last-coordinate
Hall lift of its difference from $s_{r-1}$ as a cochain lift. Its
obstruction $f_r$ vanishes for zero difference, so polynomial
divisibility makes it divisible by a still-large integer $D_r$.
Choose the bookkeeping so that $D_r$ is divisible by $t_R C_r$,
where $C_r$ is the next required closeness modulus.

At every $q$ outside $S_\ell$, the section is tame and its inertia
is controlled by Lemma~\ref{lem-c3-nil-alt-denominators}. The quotient
\begin{equation}
 \frac{z_q(f_r/D_r)}{q^{r-1}-1}
 \label{eq-c3-nil-alt-3-5}
\end{equation}
is integral and tends to zero, because \eqref{eq-c3-nil-alt-3-3}, the divisibility
$P_R\mid P$, and the fixed factor $K_R$ give a bound by the
coefficients $C a_{q,i}/(K_RD_r)$ times integral bounded
polynomials in Frobenius coordinates. The zero-valuation primes
give zero coordinates. Thus the residue vector of $f_r/D_r$ lies
in the actual image $d_r\mathcal R_{\ell,S_\ell}$.

Lemma~\ref{lem-c3-nil-alt-localization} now puts $[f_r/D_r]$ in the finite-ramification
group killed by $t_R$. Write $D_r=t_R C_r D'_r$. There is an
integral continuous $b_r$ with
\begin{equation}
 \delta b_r=t_R(f_r/D_r).
 \label{eq-c3-nil-alt-3-6}
\end{equation}
Subtracting $C_rD'_rb_r$ from the lifted central coordinate kills
the obstruction while preserving the $C_r$ closeness. At each step
the only losses are finitely many fixed Hall denominators and one
factor $t_R$; the initial choice of $C$ absorbs all of them. This
also explains why no closed-image theorem or arbitrary inverse
limit of finite-coefficient obstruction classes has been used.

This construction works for every $\ell$. Outside the finite set
of primes dividing $K_Rt_RN$, the constants are units, and the
finite-ramification obstruction group is zero. At the finitely
many remaining primes the chosen divisibility gives the required
integral corrections and final finite-quotient agreement. The
product of the resulting continuous sections is continuous by
the defining property of the product topology.
\end{proof}

\begin{remark}[Magnus precision is a separate condition]\leavevmode\clubpenalty=10000\relax\label{rem-c3-nil-alt-magnus}\ignorespaces
Divisibility of an exponent by $37$ does not itself give Magnus
agreement modulo $37$ through degree $37$: $(1+X)^{37}$ has
coefficient $1$ at $X^{37}$. This is why the finite Magnus kernel
is explicitly included in $Q$ above. Hall-coordinate congruence
modulo $N$ is not silently identified with Magnus congruence
modulo $N$.
\end{remark}

\paragraph{The ordinary infinite-support construction}

This section is constructive in the sense of a recursively specified
sequence of finite congruence and Chebotarev problems. No rational
points on high-degree global Fermat curves are assumed to exist.

\paragraph{Finite-field room and compatible prime congruences}

Let $f_d=\sum_{k=2}^d k$. A residue $\omega\in\NilF_p^\times$ is
called admissible here if $\omega^k\ne1$ for $2\le k\le d$.
There are at most $f_d$ excluded residues.

\begin{lemma}[Finite-field choice]\leavevmode\clubpenalty=10000\relax\label{lem-c3-nil-alt-finite-field}\ignorespaces
Suppose $m\mid p-1$, $m\le D$, and
$p>100(d+1)^4D^4$. For nonzero $a,b,c\in\NilF_p$, and three
exponents $e_i$ with $\gcd(e_i,p-1)=m$, there are admissible
$\omega_1,\omega_2,\omega_3$ such that
\begin{equation}
 a\omega_1^{e_1}+b\omega_2^{e_2}
       =c\omega_3^{e_3}\ne0.
 \label{eq-c3-nil-alt-4-1}
\end{equation}
For $p>100(d+1)^4$, the common image subgroup of these three power
maps also contains a value which has an admissible preimage for all
three maps. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~8.31]{NilMilneANT}; \citet{C2NilKurihara}; \citet[I.4.10(a), p.~57]{NilMilne}; \citet[I, Corollary~2.3, p.~28]{NilMilne}; \citet[Proposition~1.6 and Theorem~2.2]{NilJannsen}.} \begin{proof} The image is the subgroup $H=(\NilF_p^\times)^m$. If $m>f_d$,
every value of $H$ has an admissible preimage. If $m\le f_d$,
a value of order greater than $d$ has only admissible preimages.
When $|H|\le d$, the inequality $p>100(d+1)^4$ forces
$m=(p-1)/|H|>f_d$. Otherwise $H$ contains a value of order greater
than $d$. This proves the last assertion and permits choosing
$\omega_3$ first.

The usual multiplicative-character expansion of
$ax^m+by^m=c\omega_3^{e_3}$ gives at least
\begin{equation}
 p-m^2\sqrt p-3m^2
 \label{eq-c3-nil-alt-4-2}
\end{equation}
nonzero solutions $(x,y)$, a deliberately coarse bound. To see the
bound without importing an unmentioned geometric theorem, write the
indicator of $H$ as the average of the $m$ characters trivial on $H$.
The trivial pair gives the main term; the mixed pairs are bounded by
one; and each remaining Jacobi sum is bounded by $\sqrt p$. The
identity $J(\chi,\psi)=G(\chi)G(\psi)/G(\chi\psi)$, with
$|G(\chi)|=\sqrt p$ for a nontrivial multiplicative character,
follows by expanding the sums and applying additive orthogonality.
This proves \eqref{eq-c3-nil-alt-4-2} with room to spare.

Replacing the exponents $m$ by $e_1,e_2$ merely permutes the
image subgroup and its fibers. Excluding either coordinate's at most
$f_d$ bad preimages removes at most $2m^2f_d$ solutions under the
same coarse count. The displayed lower bound on $p$ leaves a
positive number. Hence \eqref{eq-c3-nil-alt-4-1} can be achieved with admissible roots.
\end{proof}

Fix $C$ divisible by $24$, by $N$, by all the lifting constants in
Proposition~\ref{prop-c3-nil-alt-lifting}, and by every $M_w$ for $w\in W$.
We may enlarge it once more later without changing the construction.
Choose a predetermined increasing sequence $h_j=h_0+j$ with
\begin{equation}
 \begin{gathered}
 h_0\ge\max\{37,100(d+1)^4\},\qquad
 h_0\ge\text{every prime divisor of }C,\\
 n_j=h_j!,\qquad D_j=Cd!n_j^d,\qquad E_j(z)=Cn_jP(z).
 \end{gathered}
 \label{eq-c3-nil-alt-4-3}
\end{equation}
Let $H_j$ be predetermined increasing integers satisfying
\begin{equation}
 H_j>100(d+1)^4D_{j+1}^4,\qquad H_j>h_{j+1}.
 \label{eq-c3-nil-alt-4-4}
\end{equation}
Their enormous size is irrelevant to existence. Choosing them before
the prime construction avoids a circular demand that an earlier
approximation have a precision determined by a later, unknown prime.

At a prime $p\mid n_j$, every prime variable $z$ is placed in
\begin{equation}
 z\in1+p^{v_p(n_j)}+p^{v_p(n_j)+a_p}\NilZ_p,
 \quad a_2=2,\ a_p=1\ (p\ne2).
 \label{eq-c3-nil-alt-4-5}
\end{equation}
Lemma~\ref{lem-nil-variableshell} gives the full image coset
\begin{equation}
 z^{E_j(z)}\in\lambda_{j,p}(1+p^{W_{j,p}}\NilZ_p),
 \quad \lambda_{j,p}=F_p(1+p^{v_p(n_j)}).
 \label{eq-c3-nil-alt-4-6}
\end{equation}
At a prime $p>h_j$, an admissible residue and a fixed exponent class
modulo $p-1$ give the entire associated principal-unit coset.

Here is the finite Chinese-remainder bookkeeping used repeatedly.
For each monitored $p$, include the prime powers dividing $p-1$ in
the congruence modulus. Work through their underlying primes in
increasing order. At a prime at most $h_j$, impose \eqref{eq-c3-nil-alt-4-5}. At an
auxiliary prime greater than $h_j$, choose an admissible residue.
At a monitored prime greater than $h_j$, the exponent class modulo
$p-1$ has already been determined by smaller primes; choose an
admissible root for the desired multiplier and then use the variable
shell bijection for its principal-unit part. There is no circular
congruence dependency, since a prime divisor of $p-1$ is smaller
than $p$. At every monitored $p>h_j$, all prime variables have
\begin{equation}
 \gcd(E_j(z),p-1)=\gcd(D_j,p-1).
 \label{eq-c3-nil-alt-4-7}
\end{equation}
Indeed at the small prime factors the valuation is exactly
$v_t(D_j)$ by the shell lemma; at every larger prime factor none
of $z^2-1,\ldots,z^d-1$ vanishes. The congruence construction is
finite and its resulting residue class is prime to its modulus.

For a newly selected support prime $q$, \eqref{eq-c3-nil-alt-4-5} gives
$v_p(q-1)=v_p(n_j)$ for every $p\mid n_j$. Thus the corresponding
gcd in \eqref{eq-c3-nil-alt-4-7}, when choosing the next variable modulo $q$, is exactly
$n_j$. The same remains true for the last prime of a stage when
handled in the next stage: require $q\not\equiv1\pmod p$ for
$h_j<p\le h_{j+1}$. These finitely many conditions are already
consistent with the admissible residues used at those monitored
primes.

\paragraph{Three homogeneous coordinates}

Start with
\begin{equation}
 (a_0,b_0,c_0)=(37,-36,1).
 \label{eq-c3-nil-alt-4-8}
\end{equation}
All subsequent triples have the form
\begin{equation}
 a=37u^{24},\qquad b=-36v^{24},\qquad c=w^{24},
 \label{eq-c3-nil-alt-4-9}
\end{equation}
where $u,v,w$ are positive rationals with zero valuations at
$2,3,37$. At stage $j$ select three new primes, larger than $H_j$
and all previously selected primes, and multiply cyclically:
\begin{equation}
 a'=a\,q_a^{E_j(q_a)},\qquad
 b'=b\,q_b^{E_j(q_b)},\qquad
 c'=c\,q_c^{E_j(q_c)}.
 \label{eq-c3-nil-alt-4-10}
\end{equation}
The primes are pairwise distinct and are never reused.

The monitored primes consist of every prime at most $H_j$ and
every old support prime. At the end of stage $j$, the single most
recent prime $q_c$ is left as a frontier prime; all other monitored
primes satisfy the local equation to prescribed finite precision.
The next stage first repairs that frontier. For a fixed monitored
prime already repaired, the ratios $a/c$ and $b/c$ change by
$1+p^j\NilZ_p$, and their local equation is imposed to precision
growing with $j$. Their valuations are already fixed integers.

The precisions in these assertions are finite but may be increased
at will. In particular at the end of stage $j$ impose, for each
old prime, sufficient precision for the shell threshold
$W_{j+1,p}$ and for the valuations of $a,b,c$. This is possible
because $h_{j+1}$ was predetermined. New support exponents are
known before the next variable is selected, so their possibly large
valuation losses can likewise be included at that next choice.

We now verify that every step has the claimed choices.

\paragraph{Previously ordinary primes at most $h_j$.}
For $q_a$ and $q_b$, choose their multipliers arbitrarily close to
the common value $\lambda_{j,p}$ of \eqref{eq-c3-nil-alt-4-6}. For $q_c$, ask that
its multiplier approximate
\begin{equation}
 (a'+b')/c.
 \label{eq-c3-nil-alt-4-11}
\end{equation}
The previous local equation, together with the common approximation
for the first two multipliers, places \eqref{eq-c3-nil-alt-4-11} in the image coset
\eqref{eq-c3-nil-alt-4-6}. If $c$ is not a unit, choose the first two approximations
with the additional loss $v_p(c)-\min(v_p(a),v_p(b))$. The shell
surjectivity then enforces the new equation to any requested
precision. Requiring all three multipliers close to a common
value gives the desired small change in both ratios.

\paragraph{Previously ordinary primes greater than $h_j$.}
The image subgroups in \eqref{eq-c3-nil-alt-4-7} are the same for the three variables,
even though their exponent classes need not coincide. Choose a
common multiplier residue with an admissible preimage for each
variable, as in Lemma~\ref{lem-c3-nil-alt-finite-field}. This can be made uniform in any
later exponent choice: either the power-map kernel has more than
$f_d$ elements, or choose the common value to have order greater
than $d$. Use the three variable-shell bijections exactly as in
the previous paragraph, now for principal-unit cosets. This
preserves the residue equation and refines its precision.

\paragraph{Newly monitored unit primes.}
If $H_{j-1}<p\le H_j$ is not already a support prime, $a,b,c$
are units at $p$. By \eqref{eq-c3-nil-alt-4-4}, $p$ is larger than the threshold of
Lemma~\ref{lem-c3-nil-alt-finite-field} with $D=D_j$. Equation \eqref{eq-c3-nil-alt-4-7} and that lemma
provide the three multiplier residues satisfying the local equation.
Their admissible roots give the available variable-shell bijections;
the last variable corrects the principal-unit part to any precision.
This is the step that supplies ordinary local values at every
physical prime, not merely at the support primes.

\paragraph{Selecting $q_a$ and then repairing it.}
Choose $q_a$ satisfying the finite congruence conditions above and
splitting in
\begin{equation}
 \NilQ(\mu_{n_j})((b/c)^{1/n_j})
       /\NilQ(\mu_{n_j}).
 \label{eq-c3-nil-alt-4-12}
\end{equation}
The radical lemma says that the maximal subfield abelian over
$\NilQ$ is exactly $\NilQ(\mu_{n_j})$. The congruence conditions
already make $q_a\equiv1\pmod {n_j}$. Hence they are compatible
with splitting in \eqref{eq-c3-nil-alt-4-12}, even after adjoining their cyclotomic
modulus. Chebotarev \citep[Theorem~8.31]{NilMilneANT} supplies infinitely many such primes; exclude
the finitely many unwanted primes and choose one larger than all
current bounds.

When choosing $q_b$, prescribe its multiplier at $q_a$ to approximate
\begin{equation}
 (c-a')/b.
 \label{eq-c3-nil-alt-4-13}
\end{equation}
Its residue is $c/b$, an $n_j$th power by \eqref{eq-c3-nil-alt-4-12}. The exponent
gcd for the new prime is exactly $n_j$, and $n_j>f_d$, so there
is an admissible root. The variable-shell bijection gives \eqref{eq-c3-nil-alt-4-13}
to arbitrary precision. When choosing $q_c$, keep its multiplier
at $q_a$ close to $1$, again using an admissible root from the
kernel of size $n_j$.

\paragraph{Selecting $q_b$ and then repairing it.}
In addition to its congruences, choose $q_b$ splitting in
\begin{equation}
 \NilQ(\mu_{n_j})((a'/c)^{1/n_j}).
 \label{eq-c3-nil-alt-4-14}
\end{equation}
The same maximal-abelian-subfield argument gives compatibility.
For $q_c$, prescribe the multiplier at $q_b$ to approximate
$(a'+b')/c$. Its residue $a'/c$ is an $n_j$th power, so the
identical root and shell argument repairs $q_b$.

\paragraph{Selecting $q_c$ and the next frontier.}
Choose $q_c$ splitting in
\begin{equation}
 \NilQ(\mu_{n_j})((-a'/b')^{1/n_j})
 \label{eq-c3-nil-alt-4-15}
\end{equation}
and satisfying the next-stage lookahead congruences described
after \eqref{eq-c3-nil-alt-4-7}. At the next stage the first multiplier, applied to
$a'$, is prescribed near $(c'-b')/a'$. Its residue at $q_c$ is
$-b'/a'$, an $n_j$th power. The lookahead condition ensures that
the next exponent gcd at $q_c$ is still $n_j$. Thus it too is
repaired. The next two multipliers can be chosen close to one
there. The frontier is consequently always temporary.

All uses of the radical lemma have the form \eqref{eq-c3-nil-alt-4-9}, including its
required special-prime valuations. The hypotheses
$16\cdot3\cdot37\mid n_j$ follow from $h_0\ge37$.
At each individual selection all conditions are finite. The
increasing-prime CRT order ensures that constraints on exponent
classes and constraints on local unit multipliers are compatible.
Chebotarev then changes the admissible integer variable into a
prime variable without changing any prescribed finite precision.

\paragraph{Passage to the completed pair}

Define the three products in the full power completion using the
valuation exponents in \eqref{eq-c3-nil-alt-4-10}, and put
\begin{equation}
 A=\lim_j[a_j/c_j],\qquad B=\lim_j[b_j/c_j].
 \label{eq-c3-nil-alt-4-16}
\end{equation}
They converge: for any positive integer $m$, all sufficiently late
$n_j$ are divisible by $m$, so every later multiplier is an $m$th
power. More explicitly write
\begin{equation}
 U=\prod_j q_{a,j}^{E_j(q_{a,j})/C}
                  q_{c,j}^{-E_j(q_{c,j})/C},\quad
 V=\prod_j q_{b,j}^{E_j(q_{b,j})/C}
                  q_{c,j}^{-E_j(q_{c,j})/C}.
 \label{eq-c3-nil-alt-4-17}
\end{equation}
These are well-defined completed multiplicative classes, and give
\eqref{eq-c3-nil-alt-1-1}. Therefore both quotients in \eqref{eq-c3-nil-alt-1-1} are global $N$th powers.

At a fixed physical prime $p$, its valuation is an ordinary integer
and eventually stops changing. After it is monitored and repaired,
the two unit ratios are Cauchy in $\NilQ_p^\times$ and their sum
tends to $1$. Their limits have their fixed finite valuations and
are nonzero. Thus the local limits are $(x_p,1-x_p)$ with
$x_p\in\NilQ_p\setminus\{0,1\}$. Continuity into each finite
local Kummer quotient identifies them with the localization of
\eqref{eq-c3-nil-alt-4-16}. At the real place the signs are $(+,-)$ throughout.
This proves ordinariness in exactly the established definition; no
almost-all-unit condition has been inserted.

Each $q_{a,j}$ has positive valuation in $A$, each $q_{b,j}$ has
positive valuation in $B$, and each $q_{c,j}$ has negative valuation
in both. No later factor cancels those valuations. Both supports
are therefore infinite. The changes have precisely the form \eqref{eq-c3-nil-alt-3-3},
with $a_{q,i}=0,\pm n_j$ at the three new primes. Proposition~\ref{prop-c3-nil-alt-lifting} gives the required integral all-prime class-$R$
section and the prescribed representative Magnus agreement.

\paragraph{Preserving the exact cups and constructing all families}

For $w\in W$, put $c=c_{w-1}$ and choose an integral representative
unramified at every physical prime other than $37$. Suppose
$u\in H^1(\NilGQ,\NilZ_{37}(1))$ has valuation coordinates
\begin{equation}
 u_q=(q^{w-1}-1)b_q\quad(q\ne37),\qquad b_q\longrightarrow0.
 \label{eq-c3-nil-alt-5-1}
\end{equation}
For the inhomogeneous cup $f(g,h)=u(g)g c(h)$ and tame generators,
$c(T)=0$, so \eqref{eq-c3-nil-alt-2-6} gives the exact coordinate
\begin{equation}
 z_q(u\cup c)=-u_q c(F).
 \label{eq-c3-nil-alt-5-2}
\end{equation}
The quotient by $q^{w-1}-1$ is $-b_qc(F)$ and tends to zero.
Strict localization puts $u\cup c$ in the image of
$H^2(G_S,\NilZ_{37}(w))$, which has exponent $M_w$ by the exact cup
input. Thus $M_w(u\cup c)=0$.

For $U,V$ in \eqref{eq-c3-nil-alt-4-17}, equation \eqref{eq-c3-nil-alt-5-1} holds: $P(q)$ contains the
factor $q^{w-1}-1$, and the remaining coefficients contain $n_j$.
Since $M_w\mid C$, simultaneously for every $w\in W$ we obtain
\begin{equation}
 \kappa_{37}(A)\cup c_{w-1}
       =\kappa_{37}(37)\cup c_{w-1},\qquad
 \kappa_{37}(B)\cup c_{w-1}
       =\kappa_{37}(-36)\cup c_{w-1}.
 \label{eq-c3-nil-alt-5-3}
\end{equation}
This proves the required simultaneous finite-$W$ cup stability.

Let $X,Y$ be the degree-one free Lie generators and set
\begin{equation}
 v=\operatorname{ad}_X^{\,w-2}(Y)\in L_{w-1,37}.
 \label{eq-c3-nil-alt-5-4}
\end{equation}
This is a primitive integral vector. At class $w-1$, add the central
cocycle $a c_{w-1}v$ to the projection of $\sigma_R$ for each
$a\in\NilZ_{37}$. At all other coefficient primes retain the same
projection of $\sigma_R$. Call the product section $\tau_{w,a}$.
Its zero member is the specified projection, and all members have
the same class-$(w-2)$ projection and the same abelianization.

The adjacent-layer splitting of Lemma~\ref{lem-nil-adjacent}
identifies $\Gamma_{w-1}/\Gamma_{w+1}$ with
$L_{w-1}\oplus L_w$ equivariantly. Conjugation by the section's
degree-one part contributes the bracket term. Multiplication of
two twisting terms contributes no weight $w$ term because
$2(w-1)>w$. Directly expanding the crossed-homomorphism defect
therefore gives
\begin{equation}
 \operatorname{ob}_w(\tau_{w,a})-\operatorname{ob}_w(\tau_{w,0})
  =a\left((\kappa(A)\cup c_{w-1})[X,v]
            +(\kappa(B)\cup c_{w-1})[Y,v]\right),
 \label{eq-c3-nil-alt-5-5}
\end{equation}
up to the single global sign associated with the chosen obstruction
convention. Fix that convention, or replace $v$ by $-v$ once.
There is no omitted diagonal action term: that is exactly what
the adjacent integral splitting removes.

The zero member lifts through weight $w$, since $w\le R$.
Using \eqref{eq-c3-nil-alt-5-3}, the vector in parentheses is the point-$37$ vector
\begin{equation}
 \Omega_w=(\kappa(37)\cup c_{w-1})[X,v]
               +(\kappa(-36)\cup c_{w-1})[Y,v].
 \label{eq-c3-nil-alt-5-6}
\end{equation}
Its exact order is $M_w$. Here is an independent way to see the
order from the established exact cup rather than importing a family.
The first word has multidegree $(w-1,1)$ and is a primitive
generator of that rank-one part. The second has multidegree
$(w-2,2)$, so cannot cancel it. The first coefficient has exact
order $M_w$. The second coefficient has order dividing $M_w$:
adjoining $2$ and $3$ to $S$ does not change $H^2$ in weight $w$,
because $2^{w-1}-1$ and $3^{w-1}-1$ are units in $\NilZ_{37}$.
Indeed $w-1\equiv31\pmod {36}$ and $\gcd(31,36)=1$, while
$2,3\not\equiv1\pmod {37}$. Inflation to the full group is
injective by Lemma~\ref{lem-nil-inflation}. Thus no smaller power of
$37$ kills \eqref{eq-c3-nil-alt-5-6}, and $M_w$ does kill it.

It follows from \eqref{eq-c3-nil-alt-5-5} that the obstruction is exactly $a\Omega_w$,
supported only at coefficient $37$. Central extension obstruction
theory gives a lift precisely when this class vanishes, namely
\begin{equation}
 a\in M_w\NilZ_{37}.
 \label{eq-c3-nil-alt-5-7}
\end{equation}
To check that the members are pairwise geometrically nonconjugate,
any conjugacy projects to a stabilizer of the common class-$(w-2)$
section. Lemma~\ref{lem-nil-stabilizer} makes it trivial, so the
conjugacy must lie in the central layer and change the difference
only by a coboundary. The class $(a-a')c_{w-1}v$ is nonzero for
$a\ne a'$. The primitive class has infinite order: possible
torsion in this $H^1$ would come from
$H^0(\NilGQ,\NilQ_{37}/\NilZ_{37}(w-1))$, which is zero because
$w-1\equiv31\pmod {36}$. This proves the claimed nonconjugacy.

Each $w$ gives a separate family; no compatibility between different
central twists has been asserted. For the finite-support point
families, simply place the point section at every other coefficient
prime. The identical argument gives their full-pronilpotent
interpretation without changing any $37$-primary obstruction.

\paragraph{The private prime and the later empty fiber}

\paragraph{The finite arithmetic Heisenberg quotient}

Let $p=37$ and $H_p$ be the two-generator class-two exponent-$p$
quotient. Write its elements as $(a,b,c)\in\NilF_p^3$, with
\begin{equation}
 (a,b,c)(a',b',c')
   =(a+a',b+b',c+c'+ab').
 \label{eq-c3-nil-alt-6-1}
\end{equation}
Then $[x,y]=(0,0,1)$, its center is the last coordinate, and
cyclotomic scalar $t$ acts by $(a,b,c)\mapsto(ta,tb,t^2c)$.
The prescribed tangential action has exactly this form in this
quotient, because $f_g\in\Gamma_2$ is central at class two.

Consequently the point section defines a finite arithmetic
homomorphism
\begin{equation}
 \rho_0:\NilGQ\longrightarrow H_p\rtimes\NilF_p^\times.
 \label{eq-c3-nil-alt-6-2}
\end{equation}
Over $\NilQ(\mu_p)$ its abelian projection is the Kummer extension
generated by $37^{1/p}$ and $(-36)^{1/p}$. The classes are
independent: the valuations at $37$ and at $2$ distinguish them,
and the cyclotomic ramification index $p-1$ is prime to $p$.
Thus the image over $\NilQ(\mu_p)$ surjects onto $H_p^{\mathrm{ab}}$.
In a two-generator extraspecial group this forces the full $H_p$:
two independent lifts have nontrivial central commutator. Therefore
the image of \eqref{eq-c3-nil-alt-6-2} is the whole displayed semidirect product.

Let $L$ be its finite Galois field. Its maximal abelian subfield
is $\NilQ(\mu_p)$: a scalar $t\ne1,-1$ acts nontrivially on
both degree one and degree two, and commutators with such a scalar
generate the $p$-group. Fix $z\in Z(H_p)\setminus\{1\}$.

\paragraph{Compatibility with the radical and congruence fields}

In the choice of a first-coordinate support prime $q_a$, impose
the extra requirement that its Frobenius in \eqref{eq-c3-nil-alt-6-2} be conjugate
to $(z,1)$. This must be proved compatible with the radical
splitting, not merely imposed independently.

Put $F=\NilQ(\mu_{n_j})$ and
$K=F((b/c)^{1/n_j})$, as in \eqref{eq-c3-nil-alt-4-12}. Over $F$, $LF/F$ has
group $H_p$, while $K/F$ is cyclic. Thus $LF\cap K$ is an
abelian quotient of $H_p$, so $z$ acts trivially on the intersection.
There is an element of $\Gal(LK/F)$ restricting to $z$ on $L$
and to the identity on $K$.

We also need compatibility with the cyclotomic congruence modulus.
The maximal subfield of $LK$ abelian over $\NilQ$ is $F$.
To justify this additional assertion, the kernel of
\begin{equation}
 \Gal(LK/\NilQ)\longrightarrow\Gal(K/\NilQ)
 \label{eq-c3-nil-alt-6-3}
\end{equation}
is a normal subgroup of the class-two $p$-group in \eqref{eq-c3-nil-alt-6-2}. Its
successive abelian layers have cyclotomic eigenvalues $t$ and
$t^2$. Choose a lift of a scalar $t\ne1,-1$. On each nonzero
layer, $t-1$ or $t^2-1$ is a unit modulo $p$; hence commutators
with this lift generate the kernel, first on its abelian quotient
and then on its central part. The kernel lies in the derived
subgroup of $\Gal(LK/\NilQ)$. The abelianization is therefore the
same as that of $\Gal(K/\NilQ)$, which is $\Gal(F/\NilQ)$ by the
radical Lemma~\ref{lem-nil-radical37}.

If $E$ is the finite cyclotomic field encoding all CRT conditions,
then $LK\cap E=F$ after including $F$ in $E$. The prescribed
congruence automorphism of $E$ is the identity on $F$, because
all selected primes are $1$ modulo $n_j$. It consequently
combines with the element just constructed in $\Gal(LK/F)$.
Chebotarev gives the desired new prime $q$ with all local
conditions and the central, nonidentity Frobenius. The chosen
conjugacy class may replace $z$ by another nonzero central power,
which is sufficient for the exclusion lemma.

Before selecting the constants in the preceding construction,
require the section-lifting finite quotient to include $H_{37}$
as well as the requested Magnus quotient modulo $N$. For example
apply the lifting prescription with an additional factor $37$
and sufficient depth. Thus the resulting $\sigma_R$ has the
same representative image as $s^0$ in this finite quotient.
At the private prime $q$, its geometric Frobenius image belongs
to $Z(H_{37})\setminus\{1\}$, while its tame abelian coordinates
are $(e,0)$, where
\begin{equation}
 e=E_j(q)>0,
 \qquad q\equiv1\pmod {37},\qquad q\ne37.
 \label{eq-c3-nil-alt-6-4}
\end{equation}

\paragraph{Why every possible deeper section is excluded}

It is not enough to exclude only lifts of the chosen representative.
Lemma~\ref{lem-c3-nil-alt-annihilator} gives $H^1(\NilGQ,L_{2,37})=0$. Hence any two
class-two sections with the given abelianization are geometrically
conjugate: align their abelian representatives, then use the central
$H^1$ torsor and the trivial stabilizer. In particular every deeper
section of the fiber has the same class-two geometric conjugacy
class as $\sigma_R$.

Localize at the private $q$. Since $q\equiv1\pmod {37}$, the
arithmetic Frobenius action on $H_{37}$ is trivial. Conjugation
therefore changes its geometric Frobenius image by ordinary
conjugation, which fixes a central element. Every possible deeper
section has the nonidentity central Frobenius image required by
the local-exclusion lemma, and the same abelian inertia $(e,0)$.
Thus no global pro-$37$ section with this abelianization exists
through class
\begin{equation}
 B(37,e)=10\bigl(37^{v_{37}(e)+1}-1\bigr).
 \label{eq-c3-nil-alt-6-5}
\end{equation}
In particular there is no full geometrically pro-$37$ section.

The constructed class-$R$ all-prime section proves that both
least empty classes are greater than $R$. Emptiness in the
pro-$37$ component implies emptiness in the product. Since \eqref{eq-c3-nil-alt-6-5}
is finite, the least empty classes exist and satisfy
\begin{equation}
 R<r_{\mathrm{nil}}\le r_{37}
      \le10\bigl(37^{v_{37}(e)+1}-1\bigr).
 \label{eq-c3-nil-alt-6-6}
\end{equation}
This argument proves emptiness of the entire fiber, not merely
nonliftability of one selected section.

\paragraph{Consolidated conclusion}

For each fixed $R,N,W$, choose the finite constants first, then
the ordinary prime construction, imposing the private condition
on one first-coordinate support prime. Proposition~\ref{prop-c3-nil-alt-lifting}
gives the integral all-prime section; \eqref{eq-c3-nil-alt-4-17} gives the global
$N$th-power statements; the local limits prove ordinariness and
infinite support; \eqref{eq-c3-nil-alt-5-3}--\eqref{eq-c3-nil-alt-5-7} give all separate exact obstruction
families; and \eqref{eq-c3-nil-alt-6-6} gives the explicit later empty-fiber bound.
This proves every assertion of Theorem~\ref{thm-nil-allprime} by the present construction. The pair depends on
the finite inputs. Nothing in this construction produces a single
ordinary pair surviving every depth.

\paragraph{The two earlier consequences.}
This proof gives Theorem~\ref{thm-nil-infinite} by taking
$W=\{32\}$ and projecting to the coefficient-$37$ factor.
It retains the zero member, common lower projection, exact order
$37$, and nonconjugacy. For Theorem~\ref{thm-nil-later}, apply
the construction with finite precision divisible by both the
prescribed $N$ and $37^m$, and retain any prescribed finite $W$.
The class-two uniqueness and private-prime argument just proved
exclude the entire deeper fiber. These deductions use this
alternative construction, which did not invoke either conclusion.

\subsection{Local and finite lifts of the evaluated families}
The underlying finite-coefficient invisibility and derived-limit phenomenon
is already in Kurihara's Corollary~1.3, with proof on pp.~225--226
\citep{C2NilKurihara}.  The argument below applies that distinction to the
specific integral predecessor families and proves the precise local and
central-pushout assertions; it does not claim the cohomological phenomenon
as a new result.

The following applies the integral derived-limit mechanism to the section obstructions already evaluated above. Its finite central kernels leave the integral lower predecessor fixed.

\begin{proof}[Proof of Theorem~\ref{thm-nil-finite-invisible}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-finite-invisible}\ignorespaces
Put $M_n=\NilZ/37^n(w)$ and $M_n^D=\operatorname{Hom}(M_n,\mu_{37^n})=\NilZ/37^n(1-w)$.
We first prove that the kernel of localization on
$H^1(G_{\NilQ},M_n^D)$ is zero. A continuous cocycle factors through a
finite Galois quotient containing the scalar action. Local triviality
and Chebotarev imply, for every element $g$ of that quotient, that its
value belongs to $(g-1)M_n^D$. This condition is invariant under
conjugation. On the kernel of the scalar action the value is therefore
zero. The cocycle descends to the scalar image, which is cyclic because
$(\NilZ/37^n)^\times$ is cyclic. At a generator its value is a coboundary,
and subtracting that coboundary kills the whole cocycle.

Apply the finite-module duality of \citep[I.4.10(a), p.~57]{NilMilne}, with
all places allowed in the set of ramification. It pairs this zero
first-cohomology localization kernel perfectly with the second-cohomology
localization kernel for $M_n$. Hence the latter kernel is zero as well.

A fixed-$S$ arithmetic class reduces locally to zero at every place.
At $q\ne37$ it is unramified, and the unramified Galois quotient has
$37$-cohomological dimension one. At $37$, local duality identifies
$H^2(G_{\NilQ_{37}},M_n)$ with the dual of
$H^0(G_{\NilQ_{37}},M_n^D)$; this invariant group is zero because
$1-w\equiv-31\pmod {36}$ is a nontrivial Teichm\"uller character.
The real cohomology vanishes for odd-primary coefficients.
Localization injectivity therefore makes the global reduction zero.
For $S'$, the only additional places are $2,3$. Their local invariant
groups are zero as well: $q^{w-1}-1$ is a $37$-adic unit for $q=2,3$,
since $\gcd(w-1,36)=1$. This proves both zero composites. At each completion the finite first cohomology groups are finite \citep[I, Corollary~2.3, p.~28]{NilMilne}; their derived inverse limit is zero. Integral local second cohomology therefore injects into the inverse limit of its finite reductions. The arithmetic classes consequently vanish locally with integral coefficients as well.
The integral inflation injection was proved in Lemma~\ref{lem-nil-inflation};
its tame argument applies unchanged to every $w\ge2$.

Naturality of the central extension defect gives the assertion about
$a\Omega_w$ and each finite central pushout. Compatible section lifts
would give a continuous lift to the inverse-limit extension, which is
the original integral class-$w$ extension. Their incompatibility when
the obstruction is nonzero follows.

Finally, continuous cochains with finite coefficients lift under
coefficient reduction: a finite-valued continuous map has a continuous
lift by choosing lifts of its finitely many values. The inverse system
of cochain complexes is therefore degreewise surjective, and its
inverse limit is the complex of continuous $\NilZ_{37}(w)$-valued cochains.
The derived-limit cohomology sequence \citep[Proposition~1.6 and Theorem~2.2]{NilJannsen} yields
\[
 0\longrightarrow\varprojlim{}^1_n H^1(G_{\NilQ},M_n)
 \longrightarrow H^2_{\Nilcts}(G_{\NilQ},\NilZ_{37}(w))
 \longrightarrow\varprojlim_n H^2(G_{\NilQ},M_n)\longrightarrow0.
\]
This identifies the stated kernel. It is not an assertion that any
fixed-ramification first-cohomology group has compatible nonzero
classes; the absolute groups allow ramification to grow with $n$.
\end{proof}

\subsection{Compactness after fixing the abelian cocycle}
\label{sec-nil-compactness}
This section supplies the precise inverse-limit statement relevant to
the remaining infinite-support question. Fix a coefficient prime
$\ell$, put $G=G_{\NilQ}$, and use the groups $N_{r,\ell}$ above.
For spaces of continuous cochains we use the compact-open topology.
Because $G$ is compact, it is the topology of uniform convergence
in the profinite coefficient topology.

\begin{lemma}[Compact higher-weight cocycles]
\leavevmode\clubpenalty=10000\relax\label{lem-nil-higher-cocycles}\ignorespaces
For $w\ge2$, the module $Z^1(G,\NilZ_\ell(w))$ is finite free over
$\NilZ_\ell$ and compact in its cochain topology. The same holds for
a finite direct sum of these Tate modules. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~8.42 and proof, p.~151]{NilMilneANT}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:lem-nil-higher-cocycles}\ignorespaces
At $q\ne\ell$ a cocycle restricts to an additive homomorphism on
inertia. Wild inertia has no pro-$\ell$ image; on tame inertia the
Frobenius relation gives $(q^w-q)c(T_q)=0$. Torsion-freeness gives
$c(T_q)=0$. The cocycle therefore factors through
$G_{\{\ell,\infty\}}$. This is the argument of
Lemma~\ref{lem-nil-tame}, with arbitrary $\ell$.

For each $m$, only finitely many continuous cocycles of this fixed
Galois group have values in $\NilZ/\ell^m(w)$. Indeed the cocycle
together with the fixed finite cyclotomic action gives a homomorphism
to a fixed finite semidirect product. Its kernel cuts out a Galois
extension of bounded degree, unramified outside the same finite set.
Hermite--Minkowski finiteness gives finitely many such extensions
\citep[Theorem~8.42 and proof, p.~151]{NilMilneANT}; each finite
Galois group has finitely many maps to the target. Thus the inverse
limit of these finite cocycle sets is compact. It is exactly the
integral cocycle module, because continuity into the inverse limit
is equivalent to continuity at every finite level.

Reduction modulo $\ell$ has finite image and kernel precisely
$\ell Z^1(G,\NilZ_\ell(w))$: division by $\ell$ of a cocycle
whose values are all divisible by $\ell$ remains a continuous
integral cocycle. Choose finitely many representatives generating
that finite image. Successive division of the remainder by $\ell$
expresses every cocycle as a convergent $\NilZ_\ell$-linear
combination of these representatives. Completeness proves finite
generation, and torsion-freeness proves freeness. The product
argument gives the finite-direct-sum assertion.
\end{proof}

\begin{theorem}[A fixed abelian fiber is compact]
\leavevmode\clubpenalty=10000\relax\label{thm-nil-fixed-fibre}\ignorespaces
Fix one literal continuous cocycle $a:G\to N_{1,\ell}$.
Let $\mathcal S_r(a)$ be the space of continuous crossed
homomorphisms $c:G\to N_{r,\ell}$ with abelianization exactly
$a$. Then $\mathcal S_r(a)$ is compact. It has a continuous
surjective parametrization by a closed subset of a finite power of
$\NilZ_\ell$, with each Hall coordinate polynomial over $\NilQ_\ell$
in the parameters and fixed continuous cochains as coefficients.
No finite-support hypothesis is imposed on $a$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-nil-fixed-fibre}\ignorespaces
We prove the stronger parametrization statement by induction on $r$.
At $r=1$ the parameter set is one point. Suppose the assertion
holds at $r-1$ with compact parameter set
$P\subset\NilZ_\ell^d$. In the Hall model of
Lemma~\ref{lem-nil-hall-model}, a lift is obtained by adjoining a
continuous cochain $z:G\to L_r$, where
$L_r\simeq\NilZ_\ell(r)^{b_r}$. The cocycle equation has the form
\[
                  \delta z=B(t),\qquad t\in P.
\]
Multiplication and the arithmetic substitution laws are polynomials
of bounded degree at this fixed class. By the induction hypothesis,
$B(t)$ is a finite polynomial in $t$ whose coefficients are fixed
continuous $\NilQ_\ell$-valued two-cochains, one for each coordinate
of $L_r\otimes\NilQ_\ell$.

Let $M$ be their finitely generated $\NilZ_\ell$-span in that
Hausdorff cochain space. It is torsion-free, hence finite free.
Its lattice topology equals its subspace topology: a basis defines
a continuous injection from a compact finite power of $\NilZ_\ell$
into a Hausdorff space, so is a homeomorphism onto its image.
The submodule
\[
             M_B=M\cap\delta C^1(G,L_r)
\]
is a submodule of a finite module over the noetherian ring
$\NilZ_\ell$. It is finite free and closed. Choose a basis
$b_1,\ldots,b_s$ and continuous integral primitives
$z_1,\ldots,z_s$ with $\delta z_i=b_i$. These choices define
a continuous linear right inverse to $\delta$ on $M_B$.

The parameter subset $P'=\{t\in P:B(t)\in M_B\}$ is closed
and compact. For every $t\in P'$, all central coordinates of
lifts are its chosen primitive of $B(t)$ plus
$Z^1(G,L_r)$. Lemma~\ref{lem-nil-higher-cocycles} makes the
latter a finite free compact module. Hence the full space of
lifts is the continuous image of $P'\times\NilZ_\ell^e$ and is
compact. In a basis of $M_B$, the coefficients of $B(t)$ are
restrictions of $\NilQ_\ell$-linear forms on its finite-dimensional
span. They remain polynomial in $t$. Adding the fixed basis
cocycles preserves the required polynomial coordinate description,
so the induction closes.

Only the higher-weight differences were made unramified outside
$\{\ell,\infty\}$. The fixed degree-one cocycle itself may
have infinite ramification support. This proves the assertion with
exactly its stated hypothesis.
\end{proof}

\begin{corollary}[A compatible section over a fixed pair]
\leavevmode\clubpenalty=10000\relax\label{cor-nil-inverse-limit}\ignorespaces
If $\mathcal S_r(a)$ is nonempty for every $r$, then
$\varprojlim_r\mathcal S_r(a)$ is nonempty and gives a section
of $F_\ell\rtimes G\to G$ with abelianization $a$.
The same conclusion holds after imposing any prescribed family of
compatible local conjugacy classes, provided the resulting space
is nonempty at every level.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:cor-nil-inverse-limit}\ignorespaces
The transition maps are continuous. In the compact product
$\prod_r\mathcal S_r(a)$, finitely many compatibility equations
can be solved by choosing a section at the highest occurring level
and projecting it. The finite-intersection property gives a
compatible family. Its inverse-limit map is continuous and obeys
the cocycle identity.

The natural map $F_\ell\to\varprojlim_rN_{r,\ell}$ is an
isomorphism. Every finite quotient of a pro-$\ell$ group is a
finite $\ell$-group and hence nilpotent; therefore every open
normal subgroup contains a sufficiently deep closed lower-central
term. Finite quotients give injectivity, while the
finite-intersection property in compact $F_\ell$ gives
surjectivity. A continuous bijection of profinite groups is an
isomorphism of topological groups.

For a fixed local cocycle, its conjugacy orbit is the continuous
image of the compact group $N_{r,\ell}$ in the local cochain
space and is therefore closed. Restriction of cochains is
continuous. Each prescribed local condition cuts out a closed
subspace, so any collection of such conditions preserves compactness.
Their assumed compatibility and levelwise nonemptiness give the
same finite-intersection argument. This proves the local assertion.
\end{proof}

For a fixed full completed abelian pair, the same argument may be
applied to every coefficient prime and the resulting sections
multiplied. This conclusion still requires that particular pair to
have a nonempty fiber at every depth. The construction of
Theorem~\ref{thm-nil-allprime}, which chooses its pair after the depth,
does not supply that premise.

\subsection{What remains for infinite support}
The obstruction to lifting a section through a central extension is a specific class in second cohomology. Concretely, choose a continuous set lift of a cocycle through $N_{32}\to N_{31}$. Its failure to satisfy the cocycle identity is a $T^{b_{32}}$-valued continuous two-cocycle. Altering the set lift changes this defect by a coboundary. A section lift exists exactly when the defect class is zero.

When a boundary-matching reduction places that obstruction in the fixed-ramification subgroup, its possible target is
\[
 H^2_{\Nilcts}(G_S,T)^{b_{32}}\simeq
 (\NilZ/37)^{134215680}.
\]
Theorems~\ref{thm-nil-realized} and~\ref{thm-nil-infinite} evaluate nonzero vectors for predecessors with ordinary abelian pairs, including infinite-support pairs. They impose no higher local point-matching condition. The finite-support pair has its full point lift; each infinite-support pair constructed for a prescribed $R$ has its own lift through that $R$. Theorem~\ref{thm-nil-weights} supplies unbounded orders for predecessor obstructions. Theorem~\ref{thm-nil-later} separately excludes every predecessor of its selected pair at a finite later class. Theorem~\ref{thm-nil-allprime} gives both finite-depth assertions in the full integral pronilpotent quotient. Neither statement excludes every ordinary infinite-support pair.

Nor does fixed-pair compactness settle the question by itself. Even if one constructs, for each class, some ordinary infinite-support pair surviving that class, the pairs may vary. One needs the same pair to have nonempty fibers at every class before an inverse-limit argument can produce compatible lifts. At weight thirty-two, Theorem~\ref{thm-nil-lift} further shows that a fixed successful predecessor leaves no global integral correction with which to repair its local matches.

The construction itself explains the failure of diagonalization.
Its chosen constants satisfy $R!\mid C_R$.
Thus $A_R/[37]$ and $B_R/[-36]$ become trivial in every fixed power quotient as $R\to\infty$: the displayed family of pairs tends to the rational pair $([37],[-36])$.
At a fixed prime $q\ne37$, the valuations of $\prod_{k=2}^{R-1}(q^k-1)$ tend to infinity $37$-adically, since every multiple of the order of $q$ modulo $37$ contributes a factor of $37$.
No fixed nonzero ordinary integer valuation can retain those sufficient divisibilities through all depths.
This limits the construction; it does not prove that lifting requires those divisibilities, since its local central numerators can cancel the denominators.

Restricting support outside the four exceptional residue classes kills those off-diagonal weight-thirty-two groups, but not the global obstruction or the comparison at thirty-seven. Nor does it kill higher-weight local groups: every residue has weight-$36$ power one. The remaining task is to control every relevant predecessor for a fixed ordinary infinite-support pair, or to construct one such pair with compatible lifts through every class and every coefficient prime. The evaluated families do neither.

\subsubsection{Combined formulation}
\begin{theorem}[Full Bernoulli order]\leavevmode\clubpenalty=10000\relax\label{thm-sel-nil}\ignorespaces
For each $w=32+36j$, $j\ge0$, put $M_w=37^{v_{37}(B_w/w)}$, with $B_1=-1/2$. There are pairwise geometrically nonconjugate sections $s_{w,a}$ of $E_{w-1}$ indexed by $a\in\Z_{37}$ with the class-$(w-2)$ projection of the point $37$. The next integral obstruction is $a\Omega_w$, where $\Omega_w$ has exact order $M_w$. Thus exactly the indices in $M_w\Z_{37}$ lift. The orders $M_w$ of the generators are unbounded, and $M_{284}=37^2$. Every one of these obstructions vanishes integrally at each completion and vanishes globally after every finite reduction of the central coefficient module. A nonzero obstruction therefore gives everywhere local lifts and separate finite-central lifts, but no compatible family of the latter above that fixed integral predecessor.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof:thm-sel-nil:consolidated}\ignorespaces
Theorem~\ref{thm-nil-weights} proves the section families, exact Bernoulli
orders, geometric nonconjugacy and unboundedness.
Theorem~\ref{thm-nil-finite-invisible} proves local integral vanishing,
vanishing at every finite central exponent, and the incompatibility of
the separate finite lifts when the integral obstruction is nonzero.
These are precisely the assertions of the combined formulation.
\end{proof}

\subsection{One fixed ordinary pair and all finite geometric tests}
For full finite geometric quotients, the analogous compatibility
principle is already part of Harari--Stix descent
\cite[Propositions~1.1--1.2, Lemma~1.4 and Theorem~2.1]{HarariStix2010}.
We spell out its application to the completed pairs used here.
Unlike the preceding nilpotent statement, it requires the same
local point sections throughout.

\begin{corollary}[Finite tests for one fixed ordinary pair]
\leavevmode\clubpenalty=10000\relax\label{cor-sel-fixed-pair-finite-tests}\ignorespaces
Let $(A,B)\in(\widehat{\Q^\times})^2$ be realized by an ordinary
point $x_p\in U(\Q_p)$ at every finite prime, and fix its ordinary
real component. The following conditions are equivalent.
\begin{enumerate}
\item There is a continuous section of $\Pi_U\to G_\Q$ with
completed pair $(A,B)$ whose localization is the point section
of $x_p$ at every finite prime and has the prescribed real component.
\item For every $N\subset\Delta_U$ normal in $\Pi_U$ and of
finite index in $\Delta_U$, the quotient $\Pi_U/N$ has a
continuous section locally geometrically conjugate to those same
point sections at every place.
\item For every such $N$, the joint quotient
$\Pi_U/(N\cap\overline{[\Delta_U,\Delta_U]})$ has a continuous
section with pair $(A,B)$ and with those same full joint local
point classes.
\end{enumerate}
In the second and third conditions any cofinal family of such
subgroups suffices. No separate compatibility assumption on the
chosen sections is needed.
\end{corollary} \sourcecredit{The inputs are \citet[Lemma~1.4]{HarariStix2010}.} \begin{proof} The implications from the first condition to the third and from
the third to the second follow by projection. We prove the converse
to the second condition, retaining literal section maps until
the local conjugacy step.

Fix a representative of the rational-point section $s_3$.
For $Q=\Delta_U/N$, this identifies $\Pi_U/N$ with
$Q\rtimes G_\Q$, with a fixed continuous action on the finite
group $Q$. Let $\mathcal C_N$ be the set of its continuous section
maps which have the stated local conjugacy classes. It is nonempty
by assumption. We first prove it is finite.

Choose one crossed homomorphism $c_0$ in this set. For any other
one $c$, the function $d(g)=c(g)c_0(g)^{-1}$ is a crossed
homomorphism for the twisted action
\[
       g*h=c_0(g)\,g(h)\,c_0(g)^{-1}\qquad(h\in Q).
\]
Its class is locally trivial at every place. Choose a finite
Galois extension $L/\Q$ over which this twisted action is trivial.
The restriction $d|_{G_L}$ is a homomorphism to $Q$ and is
trivial on every local decomposition group of $L$: restriction
of a local coboundary becomes the constant cocycle when the
action is trivial. Its finite image is therefore trivial by
Chebotarev over $L$. Consequently $d$ factors through
$\operatorname{Gal}(L/\Q)$. Both this group and $Q$ are finite,
so there are only finitely many possible $d$, and hence only
finitely many literal section maps in $\mathcal C_N$.
This is the finite-fiber argument of Harari--Stix
\cite[Lemma~1.4]{HarariStix2010}; it does not assume that the family
$(x_p)$ is integral outside a fixed finite set.

Projection defines maps $\mathcal C_{N'}\to\mathcal C_N$ when
$N'\subseteq N$. The product of these nonempty finite sets is
compact. Any finitely many compatibility equations can be
satisfied by taking a section at a common refinement and
projecting it. Their closed solution sets therefore have the
finite-intersection property. A compatible family exists,
without a surjectivity assumption on the transition maps.
The geometric group $\Delta_U$ is topologically finitely generated,
so its characteristic finite-index subgroups are cofinal;
in particular these $\Pi_U$-stable quotients recover $\Delta_U$.
The corresponding crossed homomorphism into
$\varprojlim_N Q=\Delta_U$ is continuous because each finite
projection is continuous. It defines a section $s$ of $\Pi_U$.

At a fixed place $v$, choose one point section $s_{x_v}$, taking
any real point in the prescribed component when $v=\infty$.
For every $N$, the geometric elements conjugating $s|_{G_v}$
to $s_{x_v}$ modulo $N$ form a nonempty closed subset of
$\Delta_U$. A common refinement shows that these subsets have
the finite-intersection property. Compactness of $\Delta_U$
gives one geometric conjugator at every place for the full
section. All points in the chosen real component give the same
real section class. See Section~\ref{sec:iiib-real-crossings}
for the three possible sign pairs and the fixed points on each
finite cover. In particular the real component is forced by
the pair as soon as its two real signs are specified.

It remains to identify the global completed pair. The map
\[
 \widehat{\Q^\times}\longrightarrow
                  \prod_v\widehat{\Q_v^\times}
\]
is injective. Indeed, at exponent $n$, a rational representative
which is an $n$th power at every finite place has all valuations
divisible by $n$, so is a rational $n$th power up to sign. For
even $n$ the real place determines that sign, and for odd $n$
the sign itself is an $n$th power. Apply this at every exponent
to each coordinate of the quotient of the pair of $s$ by
$(A,B)$. The local matching just proved makes that quotient
locally trivial, and hence globally trivial. This proves the
first condition and the equivalence. Cofinal families give
the same inverse limit and the same conjugator intersection.
\end{proof}

\subsection{Compact families of ordinary completed pairs}
Equip $\widehat{\Q^\times}$ with the inverse-limit topology of
its discrete power quotients $\Q^\times/(\Q^\times)^n$.
This topology is essential in the next statement.

\begin{proposition}[Closed feasible loci and compact families]
\leavevmode\clubpenalty=10000\relax\label{prop-sel-compact-family-tests}\ignorespaces
Let $\mathcal O\subset(\widehat{\Q^\times})^2$ be the locus
of everywhere ordinary completed pairs, with their ordinary
real components. For an arithmetic normal finite-index
subgroup $N\subset\Delta_U$, let $\mathcal O_N$ consist of
those pairs whose local point sections are matched, up to
geometric conjugacy at every place, by a continuous section
of $\Pi_U/N$.

Each $\mathcal O_N$ is closed in $\mathcal O$. The locus
$\mathcal S\subset\mathcal O$ coming from full continuous
sections with those ordinary local point sections is also
closed. If $P\in\mathcal O\setminus\mathcal S$, then one
finite geometric quotient excludes every ordinary pair in
some power-class neighborhood of $P$.

For every compact $K\subset\mathcal O$, the following
conditions are equivalent:
\begin{enumerate}
\item $K\cap\mathcal O_N$ is nonempty for every $N$;
\item $K\cap\mathcal S$ is nonempty.
\end{enumerate}
Consequently, if $K$ contains no pair of such a full section,
one finite geometric quotient excludes every member of $K$.
Any cofinal family of the subgroups $N$ suffices.
\end{proposition} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Proposition~5.2 and Corollary~5.3,
original pp.~428--430]{SGA1}; \citet[Theorem~8.42, printed p.~151]{sel-ant}.} \begin{proof} We give the uniform ramification argument as well as the
compactness step. The latter is the fixed-family descent
principle of Corollary~\ref{cor-sel-fixed-pair-finite-tests}.

First, on the ordinary locus the local center $x_p$ depends
continuously on the completed pair. All the spaces in question
are metrizable: for the global completion use the countable
cofinal exponents $n!$, and give each countable power quotient
the discrete topology. Suppose ordinary pairs converge to an
ordinary pair and their local centers have a subsequence
converging in the compact space $\mathbf P^1(\Q_p)$.
A limit at zero, one or infinity would make, respectively,
the completed class $B$, $A$ or $-A/B$ equal to one, since the
corresponding regular function $1-t$, $t$ or $t/(t-1)$ tends
to one. Each equality contradicts the ordinary limit pair.
Thus the limit lies in $U(\Q_p)$; continuity and injectivity
of the local multiplicative Kummer map identify it with the
center of that pair. Every convergent subsequence has this
same limit, so the centers converge. At the real place the
two signs determine the component and are continuous modulo
squares. No closedness of the entire ordinary locus is being
asserted here.

For a fixed finite geometric quotient $Q=\Delta_U/N$, the
local point-section class in that quotient is locally constant
on $U(\Q_p)$. Indeed it is evaluation of a finite étale torsor.
After a finite Galois extension splitting its fiber at a given
point, disjoint Hensel neighborhoods of the fiber points
continue those points uniquely near the given point; their
Galois permutations, and hence the torsor class, remain the
same. The analogous real class is constant on each component.

We next prove local finiteness of the possible literal global
section maps at this fixed quotient.
Use $s_3$ to write $\Pi_U/N=Q\rtimes G_\Q$, and let $F$
be the finite image of its action on $Q$. Set $e=\exp(Q)$.
Partition $\mathcal O$ into its clopen exponent-$e$ cylinders.
Fix one cylinder $W$ and rational representatives of its two
power classes. Outside a finite set $S_0$, every valuation of
either coordinate of every pair in $W$ is divisible by $e$.
More generally, any compact set has finite image in these
discrete power quotients; no compactness of the entire
completion is assumed.

The universal finite étale $Q$-torsor with this arithmetic
action spreads over $U_{\Z[1/S]}$ after enlarging $S_0$ to a
finite set $S$. Enlarge $S$ also by the primes dividing $e$,
the ramification of $F$, and the primes two and three.
Here spreading only uses finite presentation: the finite
algebra, its étaleness, its group action and its torsor
identities all descend after finitely many denominators are
inverted. The ambient compactification
$\mathbf P^1_{\Z[1/S]}$ is regular and its three boundary
sections are disjoint smooth divisors.

Let $p\notin S$ and take a center supplied by any pair in $W$.
If its reduction is in $U$, evaluation of the extended torsor
is unramified. Otherwise let $z=t$, $1-t$ or $1/t$ be the
boundary coordinate at its reduction, and let
$m=v_p(z(x_p))>0$. Then $e$ divides $m$. In the strict local
ring of the compactification at that boundary point, the
orders of the geometric inertia groups divide $e$ and are
prime to $p$. Indeed $p\nmid e$ implies $p\nmid |Q|$ by
Cauchy's theorem, so the geometric cover after strict
localization has degree prime to $p$. The tame Kummer form
of Abhyankar's lemma
\cite[Expos\'e~XIII, Proposition~5.2 and Corollary~5.3,
original pp.~428--430]{SGA1} makes the pulled-back cover
étale after adjoining $z^{1/e}$. The strict henselian
valuation ring over $\Z_p$ contains this root at the given
point: its valuation is $m/e$, and its unit part has an
$e$th root by Hensel's lemma. Evaluation is consequently
unramified here as well. This argument allows nonintegral
centers at infinitely many primes; only their contact
multiplicities modulo $e$ matter.

The reference action is unramified outside $S$. Thus geometric
conjugacy to these local point sections forces every matching
global cocycle $c:G_\Q\to Q$ to be trivial on inertia outside
$S$: when inertia acts trivially on $Q$, conjugating the
trivial inertia cocycle leaves it trivial. Each $c$ therefore
gives a homomorphism to the fixed finite group $Q\rtimes F$
unramified outside $S$. Its kernel field has degree at most
$|Q\rtimes F|$. Hermite--Minkowski, in its bounded-degree,
fixed-ramification form \cite[Theorem~8.42, printed p.~151]{sel-ant},
gives finitely many such kernel fields. There are finitely
many maps from each resulting finite Galois group into
$Q\rtimes F$. Hence there are only finitely many possible
literal cocycles $c$.

For each of these finitely many cocycles, the set of pairs in
$W$ whose centers give its local classes at every place is
closed in $W$: at each place the local class is a continuous
map to a discrete set, and one takes an intersection of its
closed fibers. Their finite union is exactly
$\mathcal O_N\cap W$. Since the cylinders form a clopen
partition, $\mathcal O_N$ is closed in $\mathcal O$.
By Corollary~\ref{cor-sel-fixed-pair-finite-tests},
$\mathcal S=\bigcap_N\mathcal O_N$, so $\mathcal S$ is
closed as well. If $P\notin\mathcal S$, some
$\mathcal O_N$ excludes it. The relatively open complement
contains a basic power-class neighborhood of $P$ in
$\mathcal O$, proving the neighborhood assertion.

Finally put $K_N=K\cap\mathcal O_N$. If all $K_N$ are
nonempty, any finite collection contains the nonempty set
$K_{N'}$ for a common refinement $N'$. Compactness of $K$
gives a pair in $\bigcap_N K_N$.
Corollary~\ref{cor-sel-fixed-pair-finite-tests} supplies its
full section with those same ordinary local point sections.
The converse follows by projection. If the intersection is
empty, finitely many closed sets already have empty
intersection; a common refinement then gives one empty
$K_N$. Cofinal systems have the same intersection.
\end{proof}

In this compactness argument a member may depend on the test,
but the family must be fixed in advance. Choosing a new family
after each test gives no point of the intersection.

\begin{corollary}[Separation from rational point pairs]
\leavevmode\clubpenalty=10000\relax\label{cor-sel-compact-rational-pairs}\ignorespaces
The set
\[
 \mathcal R=\{([a],[1-a]):a\in\Q\setminus\{0,1\}\}
 \subset (\widehat{\Q^\times})^2
\]
is closed and discrete for the topology of discrete power
quotients. If a compact set $K$ is disjoint from $\mathcal R$,
then for some integer $n\ge1$ no member of $K$ has the same
pair of $n$th-power classes as any rational point.
Consequently a compact family of infinitely supported ordinary
pairs cannot pass every finite geometric test using images of
rational point sections, even if the rational point is allowed
to depend on the test and on the member of the family.
\end{corollary} \sourcecredit{The inputs are \citet[\S6, Theorem~7, pp.~25--26]{fer-Faltings1986}.} \begin{proof} Fix a pair of fourth-power classes, represented by
$a,b\in\Q^\times$. Each rational parameter in that pair lifts
to a rational point with $XYZ\ne0$ on
\[
                     aX^4+bY^4=Z^4.
\]
This is a smooth plane quartic: its three partial derivatives
cannot vanish at a projective point. It is geometrically
integral and has genus three. Faltings's theorem
\cite[\S6, Theorem~7, pp.~25--26]{fer-Faltings1986} makes its rational
points finite. Therefore each fourth-power cylinder meets
$\mathcal R$ in a finite set. Such a cylinder is open, and the
ambient completion is Hausdorff. Removing the finitely many
unwanted points proves both that $\mathcal R$ is closed and
that each of its points is isolated in $\mathcal R$.

The fourth-power image of $K$ is finite, by compactness and
discreteness. There are consequently only finitely many
rational parameters whose fourth-power pairs occur in that
image. For each of these finitely many point pairs $r$, the
complement of the compact, hence closed, set $K$ contains
an open power-class cylinder about $r$. Choose an exponent
$n_r$ defining such a cylinder. Take $n$ divisible by four
and all the $n_r$. If the $n$th-power pair of a rational point
occurred in the image of $K$, its fourth-power pair would
make it one of the finite candidates, but its $n_r$ projection
would exclude it. This is a contradiction.

The quotient with geometric group $(\Z/n\Z(1))^2$ records
exactly these two Kummer classes. Thus no rational point
section in this quotient can match the full local point
classes of a pair in $K$: equality at all places would force
equality of the global $n$th-power classes by the elementary
local-to-global injection used above. This proves the final
assertion. The argument supplies no effective bound for $n$.
\end{proof}

\begin{proof}[Alternative compact-cover argument]
The preceding quartic-cylinder argument proves that the rational
Kummer image $\mathcal R$ is closed in the power-completion
topology. For each $P\in K\subset\mathcal R^c$, choose an
open power cylinder containing $P$ and disjoint from $\mathcal R$.
Replace its finitely many moduli by their least common multiple;
the cylinder is then specified by one exponent $n_P$.
Compactness gives finitely many such cylinders covering $K$.
Let $n$ be the least common multiple of their exponents.

If a pair in $K$ had the same two $n$th-power classes as a
rational pair, the latter would lie in the weaker cylinder of
this finite cover containing the former. That contradicts the
choice of the cylinders. The finite geometric abelian quotient
modulo $n$ is therefore a single test excluding every such
comparison, with both the compact-family member and the rational
point allowed to vary.
\end{proof}

\section{All finite tests and the nilpotent question}
\label{par:iiib-gln-tests}

For one fixed ordinary pair, suppose that every finite geometric
quotient admits a section matching the same local point sections
at all finite places and the prescribed real component.
Corollary~\ref{cor-sel-fixed-pair-finite-tests} supplies a full
section. It cannot be cuspidal. At the cusps $0,1,\infty$ the
units $1-t,t,-t/(1-t)$, respectively, extend with value one.
The corresponding Kummer class on a cusp section is therefore
trivial. At an ordinary $p$-adic point none of these three values
equals one, and the local Kummer map is injective. The open-curve
classification of \cite{IIIBConstantterm} now makes the section
$s_b$ for a rational $b$. Its pair is $([b],[1-b])$ and has
finite support.

Thus on applying that classification, one finite geometric
quotient excludes any given compact family of infinitely supported
ordinary pairs. Otherwise Proposition~\ref{prop-sel-compact-family-tests}
would give one member passing every test. In contrast,
Theorem~\ref{thm-ordinary-finite-quotient} supplies an infinitely
supported pair for each test chosen first. The compactness argument
gives no recipe for the excluding quotient. The explicit test in
Theorem~\ref{thm-sel-512} works without the full classification.
Theorem~\ref{thm-sel-realization} concerns noncuspidal sections.
Its marking condition gives no criterion for distinguishing
two splittings in a cusp packet.

The computer checks include finite affine fixed-point counts, the ordered four-torsion invariant and its sign controls, the twenty-one cross-ratio parameters, irregular-pair arithmetic at $37$, and an independent regeneration of all $611$ local fourth-power witnesses for the order-$512$ exclusion. The current congruence calculation also checks the sign in the cubic character and the dyadic class-two primitive. Historical checks remain separately dated. They test the computations underlying the proofs. They do not decide finite ramification for an unspecified section, prove a density statement by sampling primes, or test the modularity theorems. The analytic inputs are qualitative Chebotarev and the Weil bound over finite fields. No hypothesis on zeros of number-field $L$-functions occurs.

\paragraph{Limits of the effective conclusion.}
The compact separation argument in
Corollary~\ref{cor-sel-compact-rational-pairs} proves existence of an
exponent for an arbitrary compact set. An effective rational-point theorem
can enumerate the finitely many quartic candidates once the finite
fourth-power image is supplied. Computing a separating exponent also
requires effective access to the compact set, sufficient to find a
power-class neighborhood disjoint from it around each candidate.
No such presentation is part of that corollary's hypotheses.
It remains to decide whether one infinitely supported ordinary
pair admits integral lifts through every nilpotent depth.
These quotients need not see a given nonsolvable finite test,
and a lift at a given depth need not match all local point sections.

\paragraph{The three unchanged historical finite-depth formulations.}
Theorems~\ref{thm-nil-allprime}, \ref{thm-nil-infinite}
and~\ref{thm-nil-later} retain the finite-depth, fixed-predecessor
quantifiers of their historical formulations. The earlier references
to the weight families and their realized obstruction are now supplied
by Theorem~\ref{thm-sel-nil}. In particular the ordinary pair may depend
on the prescribed finite depth, and families at different weights do
not assert a compatible single section through all depths.

\section*{Further comparisons with the historical Selmer formulations}

\paragraph{Power completions and ordinary coordinates.}
The proof of Proposition~\ref{prop-sel-fixed} identifies
$\widehat{\Q^\times}$ with its sign and the valuation vectors whose
reduction modulo each integer has finite support. The inverse-limit
topology requires simultaneous reduction of all these coordinates;
it is not the subspace product topology. Indeed unit vectors supported
at successively different primes converge to zero in the product
topology and never enter the zero class modulo two in the former
topology. For a finite extension $F/\Q_p$, choose a uniformizer $\pi$.
The decomposition $F^\times=\pi^{\Z}\times\mathcal O_F^\times$
gives
\[
 \widehat{F^\times}=\pi^{\widehat\Z}\times\mathcal O_F^\times.
\]
Here powers separate the compact unit group, and its power subgroups
are cofinal among its open subgroups. This proves injectivity of the
ordinary local Kummer map and the criterion that a completed local
class is ordinary exactly when its valuation is an integer.
The real completion is the sign group, with kernel $\R_{>0}$.

For an everywhere ordinary completed pair, all valuations are
integers. If $A$ has finite support, it is a rational class $a$;
local injectivity gives $x_p=a$ at every finite prime, and diagonal
injectivity in Proposition~\ref{prop-sel-fixed} gives $B=[1-a]$.
The argument for $B$ is identical. If $A/B=[u]$ has finite support,
then $x_p/(1-x_p)=u$, so $x_p=u/(1+u)$; the denominator cannot vanish
because an ordinary local center exists. This proves the historical
finite-support recognition of a completed pair. On the other hand,
the cusp pairs are $(u,1)$, $(1,u)$ and $(u,-u)$, by evaluating $t$
and $1-t$ at zero, one and infinity. Over $\Q$, and over every finite extension $F/\Q_p$, an
ordinary interior pair has none of those forms, by Kummer injectivity.
In particular a completed rational pair ordinary at any finite prime
cannot be a global cusp pair. These exclusions concern finite places;
real sign completions do not separate an ordinary pair from all cusp
pairs.

More generally, the finite meridians of
$\mathbb A^1_\Q\setminus S$, for any finite nonempty $S\subset\Q$,
form a basis
of its geometric abelianization. The unit $t-c$ evaluates as one on
the meridian about $c$ and as zero on the other finite meridians.
Thus this abelianization is $\widehat\Z(1)^S$. Relative to a rational
point $R\in(\mathbb A^1_\Q\setminus S)(\Q)$, the usual cocycle
classification and Kummer sequence give
the completed section coordinates $U_c/(R-c)$. This includes the
one-mark case and, for the tripod based at $3$, the coordinates
$A/3$ and $B/(-2)$.

\paragraph{Recognition with at most one possible cusp.}
The Kummer part of the proof of Proposition~\ref{prop-sel-two-omitted}
also applies to a finite-support completed rational pair without a
nonabelian section, provided every finite localization is ordinary or
cuspidal and at least one finite localization is ordinary. These are
the finite-place hypotheses in the historical proposition. If all
finite cusps have one label, take the coordinate regular at
that cusp and equal to one there: it is respectively $B$, $A$, or
$-A/B$. Its valuations are ordinary integers at ordinary places and
zero at the finite cusp places. Finite support makes it rational.
The required ordinary finite localization makes its rational value
different from one, contradicting any finite cusp localization.
A real ordinary localization alone would not imply this conclusion. The subsequent global section-recognition step
is only needed when a nonabelian section is part of the hypotheses.

For an all-prime rational elliptic Tate-system realization, a cusp
at a potentially good prime is impossible by the Hasse comparison in
the proof of Theorem~\ref{thm-sel-realization}: after a common finite
extension its Tate trace would be $1+q^f$. A global cusp is therefore
also impossible, since the elliptic curve has good reduction at some
prime. Finite ramification of any one member of that elliptic system
then gives cofinite ordinary integrality by the same theorem. This
recovers the historical cofinite-integrality and one-possible-cusp
applications. Applying uniqueness in that theorem to the actual point
section $s_a$ also shows that an all-prime ordered integral comparison
between $E_a$ and $E_b$ forces $a=b$.

\paragraph{The cubic character and the congruence group.}
The pair-partition resolvent in
\eqref{eq-legendre-dyadic-resolvent} is
\[
 (Z-2t/3)^3+16t^2(1-t)^2/27.
\]
For a root put $U=-3(Z-2t/3)$ and $v=4t(1-t)/U$.
These are invertible transformations on the three roots over the
tripod and give $U^3=(4t(1-t))^2$ and $v^3=4t(1-t)$.
They identify the pair-partition Galois set functorially with the
three cube roots. An integral comparison at three consequently
identifies the historical Galois sets of roots of $4AB$ and
$4a(1-a)$.

The entire product formula for the geometric group $H$ is already
proved in Proposition~\ref{prop-legendre-congruence-abelianization}.
By Lemma~\ref{lem-sel-irreducible}, two global integral intertwiners
differ by scalars in $\Z_\ell^\times$, so their Weil multipliers
differ by squares. If the multiplier is a square, divide by a square
root at each coefficient. The resulting comparison has determinant
one. At two it is the identity modulo two; its two odd diagonal
entries are equal modulo four because their product is one modulo
four. The choice of sign of the scalar therefore makes both diagonal
entries one modulo four. This is exactly the printed condition for
$H_2$. Conversely every element of $H$ has determinant one.

The same product calculation gives
\[
 H^{(\ell)}=
 \begin{cases}H_2,&\ell=2,\\ \Z/3,&\ell=3,\\1,&\ell\ge5.
 \end{cases}
\]
Indeed the factors at primes at least five are perfect. A nontrivial
pro-$\ell$ quotient has a nontrivial mod-$\ell$ abelianization.
The three-adic factor has mod-three abelianization of dimension one,
so any pro-three quotient is topologically cyclic, and its exponent
divides the order-three abelianization. This proves the old maximal
pro-prime and common-quotient descriptions. Its finite projective
reductions at levels $3,4,5,7$ are respectively $A_4$, $(\Z/2)^2$,
$A_5$ and $\operatorname{PSL}_2(\F_7)$. Applying
Theorem~\ref{thm-ordinary-finite-quotient} to their actual arithmetic
normal kernels, or the intersection of finitely many such kernels,
gives the historical finite-modular-test corollary.

\paragraph{The additional full-congruence contact formulas.}
The three possible height-two valuation pairs in
Proposition~\ref{prop-legendre-dyadic-range} are distinct modulo
eight. A full congruence comparison fixes the ordered eighth-power
classes by Proposition~\ref{prop-legendre-congruence-abelianization},
and hence selects the realized pair even at height two.

Under that full congruence comparison the coset in
Lemma~\ref{lem-legendre-common-coset} is square. Write
$u_q=w_q^2$ separately at each potentially multiplicative place.
At a cuspidal place let $e_q$ be the realized contact height,
$d_q=e_q-4\mathbf1_{q=2}$, and let $\sigma_q=1$ at labels zero
and one and $\sigma_q=-1$ at infinity. Subtracting the realized
valuation from the valuation in
Propositions~\ref{prop-legendre-ordinary-support}
and~\ref{prop-legendre-dyadic-range} gives
\[
 \eta_q=\sigma_qd_q(w_q^2-1).
\]
There is no contribution at an ordinary place, including the now
fixed height-two branch. Equality of the two eighth-power classes
gives $8\mid\eta_q$. Equality of the product class modulo cubes
gives $3\mid\eta_q$ at zero or one and $3\mid2\eta_q$ at infinity.
Thus $\eta_q\in24\widehat\Z$. The real signs agree by the ordered
squareclasses. The rational completion description consequently gives
\[
 A=a\prod_{q\in\mathcal C_0\cup\mathcal C_\infty}q^{\eta_q},
 \qquad
 B=(1-a)\prod_{q\in\mathcal C_1\cup\mathcal C_\infty}q^{\eta_q}.
\]
No equality between the different $w_q$ is used.

\paragraph{Two historical scalar specializations of the contact test.}
Retain the section and integral realization hypotheses of
Theorem~\ref{thm-legendre-all-contact}. Let $a=2^k/(p^n+2^k)$,
where $k=1$ or $3$, $p$ is an odd prime and $n\ge1$.
Let $q_p$ be the unique small Tate parameter satisfying
$j(q_p)=j(E_a)$, normalize $\log_p(p)=0$, and define
\[
 D_p=\log_p(q_p/p^{2n}).
\]
Indeed $a\equiv1\pmod p$ and $v_p(1-a)=n$, so the Legendre
$j$ formula gives $-v_p(j(E_a))=2n$; this is exactly the
$D_p$ of the current theorem. At the physical prime $p$ the label
is one. Its regular-coordinate
equation in Theorem~\ref{thm-legendre-all-contact} eliminates the
denominator-prime terms, leaving
\[
 u_pD_p=-(2k+8)\log_p2.
\]
The right side is nonzero, and $u_p$ must be a square unit.
Thus the old alternatives $D_p=0$ or a quotient which is not a
square unit make $p$ ordinary. Every remaining contact has the
denominator label, and the section is recognized. All six coordinate
permutations give the same conclusion.

For $p<r$ odd with $r-p=2^k$ and $k=1$ or $3$, put $a=p/r$.
The regular equations at the two physical primes force respectively
\[
 u_r=\frac{k\log_p2}{\log_pr},\qquad
 u_p=\frac{k\log_r2}{\log_rp}.
\]
The denominators are nonzero because a positive rational prime
different from the coefficient prime is not a root of unity.
Either failure of the square-unit condition removes one of the two
remaining labels. For $p=3,r=5$, reduction of the two logarithms
after division by three gives
$\log_3(2)/3\equiv2$ and $\log_3(5)/3\equiv1\pmod3$.
The ratio is therefore a nonsquare, verifying the historical $3/5$
example. Neither specialization asserts infinitude of the qualifying
arithmetic inputs.

\paragraph{Why the regular-coordinate test alone does not start at $5/14$.}
At $5/14$ write the completed coordinates as in the proof of
Theorem~\ref{thm-legendre-five-fourteen}, with square-unit variables
$u,v,w$. Before any prime has been proved ordinary, the regular
equations at $3,5,7$, after division by their common logarithmic
valuation, reduce respectively to
\[
 -2+u-2w=0\pmod3,\qquad
 -2+3v=0\pmod5,\qquad
 2v-u=0\pmod7.
\]
They have square-unit solutions $(u,w)=(1,1)$, $v=4$, and
$(v,u)=(1,2)$, respectively. Express each square unit as the square
of a unit variable. In each equation a variable with a unit
coefficient has nonzero derivative, so Hensel lifting gives an exact
unit-square solution of the scalar logarithm equation. Thus this
regular-coordinate procedure makes no initial exclusion. The two
full Tate-unit contradictions actually proving recognition remain
those in the printed proof. This is a three-prime leading-coefficient
calculation, not a recomputation of any larger numerical table.

\paragraph{Changing the factorial scale in the ordinary construction.}
In the proof of Proposition~\ref{prop-sel-infinite}, replace
$24N(j+4)!$ by $c(j+k)!$, for any $c\ge1$ and $k\ge4$.
These exponents are divisible by $24$ and by eight, divide their
successors, and are eventually divisible by every integer.
Here is the bound also covering every prime divisor of an arbitrary
fixed $c$. Put $s=j+k\ge4$, $n=c\,s!$, $m=c(s+1)!$ and retain
the printed choice $B(n)=(n+1)^4$. For each prime $p\mid m$,
\[
 p\le\max\{c,s+1\}\le c\,s!=n<B(n),
\]
because $s+1\le s!$ for $s\ge4$. This holds already at $j=0$;
no additional initial cutoff is required. The printed finite set
of controlled primes contains every prime at most $B(m)$, and
Chebotarev supplies the new primes $q_j,r_j$ outside that set.
Thus all divisors of $m$ are controlled by the preceding precision
invariant, and all new support primes exceed $B(m)$.
The initial sum is exactly one, so the initial precision invariant
is unchanged. Every displayed Hensel inequality, radical-field
choice and eighth-power coefficient shape is therefore preserved. The fresh
prime choices remain infinite by the same Chebotarev argument.
This proves both the historical scale $n_j=(j+4)!$ and its stated
generalization, with exactly their valuation tables. Taking $c$
divisible by a prescribed integer gives the old finite-power
agreement.

Those original exponents are all divisible by $24$; hence their
ordinary pairs satisfy the full-congruence section criterion with
$R=3$. At every fresh support prime, which is greater than three,
$E_3$ is good and the ordinary curve of the completed pair is
multiplicative. The proof of Theorem~\ref{thm-sel-full-congruence}
therefore excludes local ordinary or cusp images at every such
fresh prime. In the finite-quotient construction, the arithmetic
fiber-product identity is already printed before
Theorem~\ref{thm-ordinary-finite-quotient}. If the finite geometric
group is perfect, its abelian quotient is trivial, so any abelian
section pairs with the specified finite point section.

\subsection*{An ordinary pair with its first failure in class four at five}
\phantomsection\label{sec-iiib-five}

In Theorem~\ref{thm-nil-allprime} we choose the depth before we
choose the pair. For the factorial construction of
Proposition~\ref{prop-sel-infinite} one can also ask where the
first failure occurs for a \emph{given} pair. Here is an example in
which the answer can be proved exactly. Throughout this comparison
the curve is \(U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\).
The coefficient prime is five.

\medskip
\noindent\textbf{Claim.}
\emph{There are choices of the primes in the construction with
\(n_j=(j+4)!\) for which the ordinary pair}
\[
 A=3\prod_{j\ge0}q_j^{n_j},\qquad B=-2\prod_{j\ge0}r_j^{n_j}
\]
\emph{has a global integral section in geometric pro-\(5\) class
three and none in class four. Its class-two section is unique up
to geometric conjugacy and matches the ordinary point at every
support prime away from five.}

The construction is due to GPT-6 Astra
\cite[A.44]{IIIBTripod}, \cite[E.102, E.199, E.211, E.213--214]{IIIBOrdinary}.
The distinction between the two radical exponents below follows
\cite{IIIBIndexFive}. We give the proof because the local point
condition on a predecessor and the global lifting condition play
different roles. No point condition is imposed on the proposed
class-four lift.

\paragraph{The coefficient groups.}
Put \(S=\{5,\infty\}\), \(G_S=G_{\mathbb Q,S}\) and
\(K=\mathbb Q(\zeta_5)\).
We use continuous cohomology. The calculations of
\cite[E.206, E.209--210]{IIIBOrdinary} give, for \(d\ge1\),
\[
 \begin{split}
 H^2(G_S,\mathbb Z/5^d(w))&=H^2(G_S,\mathbb Z_5(w))=0
       \quad(w\in\mathbb Z),\\
 H^1(G_{\mathbb Q},\mathbb Z_5(2))&=0,\qquad
 H^1(G_{\mathbb Q},\mathbb Z_5(3))=\mathbb Z_5\epsilon .
 \end{split}
\]
Here \(\epsilon\) is a choice of generator. We specify its reduction
below.

Indeed the discriminant of the fifth cyclotomic polynomial is \(125\).
The Minkowski bound
\((4!/4^4)(4/\pi)^2\sqrt{125}<2\)
gives class number one \cite[Theorem~4.3]{sel-MilneANT}.
For the place \(\lambda\) over five and the complex places, write
\(S_K\) for the corresponding set of places of \(K\).
In the inflation sequence from \(G_{K,S_K}\) to \(G_K\) with
coefficients \(\mu_5\), an invariant character of the kernel is
determined by its tame residues away from \(\lambda\).
Indeed the kernel is normally generated by these inertia groups,
and continuity gives a finite quotient of \(G_K\) through which
the character on the kernel factors. Only finitely many residues
occur. Choose generators of the corresponding prime ideals.
A product of powers of these generators gives a Kummer class with
the specified residues. The five-term sequence therefore embeds
\(H^2(G_{K,S_K},\mu_5)\) in \(\operatorname{Br}(K)[5]\).
Its image is locally zero away from \(\lambda\), since a finite
residue field has cohomological dimension one. Global reciprocity
and the Brauer injection kill it
\cite[II, proof of Proposition~2.1, p.~164]{sel-Milne}.

All twists modulo five are trivial over \(K\). Restriction and
averaging over \(\operatorname{Gal}(K/\mathbb Q)\), of order four,
give the asserted vanishing modulo five. The successive coefficient
sequences give it modulo \(5^d\). For fixed \(d\) the first
cohomology is finite by fixed-ramification finiteness applied to
the finite semidirect products of coefficients and their actions
\cite[Theorem~8.42]{sel-MilneANT}. Hence the first derived limit
vanishes, giving the assertion with integral coefficients by
\cite[(2.1), Theorem~2.2, pp.~215--216]{sel-Jannsen}.

The tame argument of Lemma~\ref{lem-nil-tame} works unchanged at
five in weights \(w\ge2\). Thus integral first cohomology descends
to \(G_S\). In weights two and three the reductions modulo five of
these groups are respectively zero and one-dimensional, by the
global Euler characteristic \cite[I, Theorem~5.1]{sel-Milne}.
Indeed the invariant spaces vanish and complex conjugation has
minus-space of dimension zero and one respectively. The integral
groups are compact inverse limits of finite groups. They have no
torsion, since even the order-five subgroups of
\((\mathbb Q_5/\mathbb Z_5)(w)\)
have no invariants in these two weights. Compact Nakayama gives
the stated first cohomology groups. In particular with
\(R=\mathbb Z/5^d\) we have \(H^1(G_S,R(2))=0\).

Fix a Tate generator, with reduction \(\zeta=\zeta_5\).
For \(u=(1+\sqrt5)/2\), the class
\(\kappa_5(u)\otimes\zeta^{\otimes2}\) over \(K\) descends to
\(\mathbb F_5(3)\) over \(\mathbb Q\). Indeed \(\zeta\mapsto\zeta^2\)
sends \(u\) to \(-u^{-1}\). At \(\lambda\), with valuation
\(v(1-\zeta)=1\), one has
\[
 v(u^4-1)=v((5+3\sqrt5)/2)=2.
\]
For a fifth power of a unit this valuation would be at least five,
by expanding the fifth power of a principal unit. Thus this class
is nonzero even at five. We choose \(\epsilon\) reducing to it.
Local duality and the local Euler characteristic
\cite[I, Theorems~2.1 and~2.8]{sel-Milne} give dimension one for
\(H^1(\mathbb Q_5,\mathbb F_5(3))\), since the characters of
weights three and two are both nontrivial. Thus localization of
the global line is an isomorphism here.

\paragraph{What a match gives.}
Choose the tangential base point \(\overrightarrow{01}\) and
generators \(x,y\) around zero and one as in
Wickelgren \cite[(12.11)--(12.14), (12.35), author
pp.~8--9 and~32--34]{sel-WickelgrenThree}. With \(C=[x,y]\) and
\(\chi=\chi_5\), the action is
\[
 g(x)=x^{\chi(g)},\quad g(y)=f_g^{-1}y^{\chi(g)}f_g,\quad
 f_g\equiv C^{\eta(g)}\pmod{\Gamma_3},\qquad
 \eta(g)=(\chi(g)^2-1)/24 .
\]
It is unramified at \(p\ne5\). For example, in class two this
follows directly. If inertia is trivial through class \(i\ge2\),
its next possible correction lies in
\(\operatorname{Hom}(N_{1,5},L_{i+1})\) of weight \(i\).
The tame relation kills it by \(p^i-p\) in a torsion-free module.
Here \(L_k\) denotes the weight-\(k\) layer at five. We write
\(N_{k,5}\) for the corresponding class-\(k\) quotient.

We recall the relevant local argument of
\cite[A.30--31, B.24]{IIIBOrdinary}. Take a tame generator
\(T\) dual to a uniformizer and an arithmetic Frobenius \(F\).
Inertia in the geometric group factors through its tame
pro-\(5\) quotient, since wild inertia and the other tame
factors have no nontrivial homomorphism to a pro-\(5\) group.
At an \(A\)-support prime of multiplicity \(m>0\) the full
point section can be conjugated to have geometric inertia
\(x^m\) and geometric Frobenius a power of \(x\).
Here is why the conjugator can be taken integral.
Write the two original geometric parts as \(V,z\) and the based
Frobenius action as \(\sigma\), so \(z\sigma(V)z^{-1}=V^p\).
In the rational nilpotent groups, solve \(k^{-1}z\sigma(k)=1\)
successively by weights. At each weight \(i\) the coefficient
\(p^i-1\) is invertible over \(\mathbb Q_5\). Now \(k^{-1}Vk\)
and \(x^m\) agree in weight one, and their first difference in
weight \(i\ge2\) would be killed by \(p^i-p\).
Thus the compatible rational conjugators conjugate the two
Magnus series over \(\mathbb Q_5\).

For each cyclic orbit of words the sum of coefficients is a trace,
since interchanging two factors rotates each concatenation.
The integral difference of the two Magnus series is consequently
a sum of additive commutators degree by degree. In the group ring
\(\mathbb Z_5[P]\) of any finite \(5\)-group quotient \(P\),
substitution of \(x-1,y-1\) for the variables converges. Indeed
the augmentation ideal modulo five is nilpotent, by induction
modulo a central subgroup of order five, whose generator \(t\)
satisfies \((t-1)^5=0\) modulo five. Modulo additive commutators
the group ring is free on conjugacy classes, since \(ab\) and
\(ba\) are conjugate and every conjugacy difference is such a
commutator. It follows that \(V\) and \(x^m\) are conjugate in
every \(P\), hence in the free pro-\(5\) group by compactness.
After conjugation \(z\) centralizes \(x^{pm}\). It centralizes
\(x\), by recovering \(x-1\) as a rational series in
\(x^{pm}-1\). Comparing words shows that a series commuting with
\(x-1\) contains no \(y-1\). Retraction by \(y\mapsto1\) then
puts \(z\) in the procyclic subgroup generated by \(x\).
The same substitution in finite group rings proves the required
Magnus injectivity.

At a \(B\)-support prime interchange zero and one. The inertia
becomes \(y^m\) and the geometric Frobenius has the form
\(y^\beta f_F\), since \(z f_F^{-1}\) centralizes \(y^{pm}\).
In class two write a cocycle as \(y^b x^a C^h\), fixing the two
literal Kummer cocycles \(a,b\). Put
\(\alpha=a(F)\), \(\beta=b(F)\).
At an \(A\)-prime the other coordinate is a principal unit,
so \(b(g)=(\chi(g)-1)u_p\) locally. At a \(B\)-prime write
\(a(g)=(\chi(g)-1)v_p\). Restoring these coordinates by
\(s(g)\mapsto k^{-1}s(g)g(k)\) on cocycles, with \(k=y^{u_p}\)
or \(x^{v_p}\), gives the point values
\[
\begin{array}{c|cc}
 &h(T)& h(F)\\ \hline
 A &m u_p&p\alpha u_p\\
 B &-m v_p&\eta(F)-\beta v_p .
\end{array}
\]
In fact \(x^a y^b=y^b x^a C^{ab}\) in class two.
The difference of two normalized lifts is a weight-two cocycle,
hence unramified here. Its Frobenius value modulo \(p^2-1\)
tests conjugacy, since the weight-one invariants are zero.

The first lift, from class one to two, always exists at five for
these pairs. A class-two section matching at every support prime
away from five in turn has a global class-three lift
\cite[A.22, A.25, B.25, E.209]{IIIBOrdinary}. For both assertions
apply the proof of Lemma~\ref{lem-nil-strictlocalization} with
five in place of \(37\) and weight \(w=2,3\), respectively.
The finite localization sequence holds for these same twists
\cite[II, Remark~1.7(b), Proposition~2.9]{sel-Milne}.
The coefficient transitions on cochains are surjective and the
inverse-limit residue complex has differential
\((y_p)\mapsto((p^{w-1}-1)y_p)\) on sequences tending to zero.
The kernel of localization is the fixed-ramification term just
proved zero. For the actual defect of the lift with last Hall
coordinate zero, the residue is the image under this differential
of the signed last inertia coordinates of local lifts.

Indeed, where a point matches, lift a conjugator and use the full
point section. In a fixed class the last coordinate of a conjugate
of \(x^m\) or \(y^m\) is a rational polynomial in \(m\) and the
integral conjugator coordinates by Lemma~\ref{lem-nil-hall-model}.
It vanishes at \(m=0\), hence tends uniformly to zero as the
factorial exponents tend to zero in \(\mathbb Z_5\).
At zero support induction on the weight kills inertia by
\(p^i-p\) for \(i\ge2\). Lift Frobenius arbitrarily and use
unramified powering. This supplies the required sequence of
local primitives, including its convergence. The resulting global
lift need not preserve the matches. In class two it is unique up
to conjugacy by the first cohomology calculation.

\paragraph{Choosing the primes.}
At step \(j\) use the old coefficients \(a_j,b_j\) of
Proposition~\ref{prop-sel-infinite}, and put \(n=n_j\),
\(m=n_{j+1}\), \(e=v_5(m)\). The first new prime \(q=q_j\)
splits in \(\mathbb Q(\mu_n,b_j^{1/n})\).
The second \(r=r_j\) splits in
\(\mathbb Q(\mu_m,(a_jq^n)^{1/m})\) and satisfies
\(b_jr^n\equiv1\bmod q\). Both updates have exponent \(n\)
\cite[(A.44.15)--(A.44.18)]{IIIBTripod}.
Keep every old congruence and choose both primes larger than
\(n_{j+2}\) as well as the bounds in that proof. All appeals to
Chebotarev below concern conjugacy classes in \emph{finite} Galois
extensions \cite[V, Theorem~3.23 and VIII, Theorem~7.4]{sel-MilneCFT}.

We can impose \(q,r\equiv1\pm5^e\bmod 5^{e+1}\), respectively
\cite[E.199]{IIIBOrdinary}. At five choose the first old root
\(\xi=1+5^e\). Both coefficients are congruent to \(3\) modulo five.
Since \(v_5(a_j+b_j-1)\ge2e+j+3\), the logarithm of
\((1-a_j\xi^n)/b_j\) has valuation \(v_5(n)+e\), and after
division by \(n5^e\) reduces to \(-a_j/b_j=-1\bmod 5\).
Exponentiating the logarithm divided by \(n\) gives the second
old root, congruent to \(1-5^e\bmod 5^{e+1}\).
These choices meet the required precision at five. We have
\(v_5(q^2-1)=v_5(r^2-1)=e\).

For \(j\ge1\) require also that \(A_0=3q_0^{24}\) is not a fifth
power modulo \(q\), and \(B_0=-2r_0^{24}\) is not a fifth power
modulo \(r\) \cite[E.205]{IIIBOrdinary}. Thus \(\alpha=a(F_q)\)
and \(\beta=b(F_r)\) are units, because every later exponent
is divisible by five. Over the full cyclotomic field \(F_0\)
for the current congruences the first radical extension is cyclic.
Its degree-five subfield is \(F_0(B_0^{1/5})\), unramified over
three. The line \(F_0(A_0^{1/5})\) is totally ramified there,
since the cyclotomic ramification index at three is prime to five.
For the second choice exchange the lines and use the place two.
The unit conditions therefore leave the prescribed congruences
and radical splittings available.

\paragraph{Correcting the two current local classes.}
Work in \(R=\mathbb Z/5^e\). For the two primes just chosen we
must make
\[
 D_q=h(F_q)-q\alpha u_q,\qquad
 D_r=h(F_r)+\beta v_r
\]
zero in \(R\), since \(\eta(F_r)\) vanishes there.
By finite localization and the two vanishings for \(R(2)\)
above, the residue map is an isomorphism
\[
 H^1(G_{S\cup\{q,r\}},R(2))\ \longrightarrow\
 H^0(\mathbb F_q,R(1))\oplus H^0(\mathbb F_r,R(1))=R^2.
\]
Write \(z_q,z_r\) for the classes of the standard basis vectors.
Frobenius evaluations at \(q,r\) are independent of a central
coboundary because \(q^2=r^2=1\) in \(R\).
We fix the Frobenius lifts and the compatible tame generators.

Use the next step, of exponent \(m\), to vary the old \(Y\)-root
at \(q\) and the old \(X\)-root at \(r\) by independent
\(5^e\)-th roots of unity \cite[E.202, E.211]{IIIBOrdinary}.
These primes exceed \(n_{j+2}\), so no condition at a divisor of
that factorial is violated. After this choice require principal
units for both roots at the two places at every subsequent step.
This is possible since the updated sum is congruent to one there.
A derivative in the unit coordinate is a unit until the prime
divides the exponent, and thereafter the strong precision bound
of Proposition~\ref{prop-sel-infinite} applies.

Fix a reference continuation with these requirements. Take
literal Kummer cocycles by summing the prime cocycles with their
factorial multiplicities. This converges uniformly and the
cochains agree modulo \(5^e\) for all continuations of the
fixed prefix. The increments \(\Delta u_q,\Delta v_r\) range
independently over \(R\). In fact a \(5^e\)-th root of unity to
power \(i\) contributes \(i(p-1)/5^e\) to its Kummer Frobenius
value up to a multiple of \(p-1\). After multiplication by \(m\)
and division by \(p-1\) the change is \(im/5^e\) in \(R\).
Principal units have integral primitives, so their contributions
disappear at this precision.

The change in \(h\) modulo \(5^e\) is a cocycle, since the
abelian cochains agree. At every older corrected prime the
primitive changes are multiples of \(5^e\), and at two and three
\(p-1\) is a unit at five. At every newer prime its inertia value
vanishes because the new multiplicities are divisible by \(5^e\).
At zero support inertia is trivial. The two remaining residues,
from the point-value table, are \(n\Delta u_q,-n\Delta v_r\).
Thus the change represents \(n\Delta u_q z_q-n\Delta v_r z_r\).
In particular
\[
 \binom{\Delta D_q}{\Delta D_r}=
 \begin{pmatrix}
 n z_q(F_q)-q\alpha & -n z_r(F_q)\\
 n z_q(F_r) & \beta-n z_r(F_r)
 \end{pmatrix}
 \binom{\Delta u_q}{\Delta v_r}.
\]
For \(j\ge1\) this matrix is invertible modulo five and hence
over \(R\). These corrections preserve earlier matches. At the
earlier precision \(5^{v_5(n_{i+1})}\), \(i<j\), even the two
new residues vanish because \(n_{i+1}\mid n\).
The change is therefore a coboundary there and has zero value
on the earlier Frobenii. This explains why a provisional
continuation suffices to decide the two roots at each stage.

\paragraph{The exceptional first step.}
Here \(n=24\) and \(e=1\). In the residue variables
\((n\Delta u_q,-n\Delta v_r)\) the matrix is
\[
 \begin{pmatrix}
 z_q(F_q)-\alpha/24 & z_r(F_q)\\
 z_q(F_r) & z_r(F_r)-\beta/24
 \end{pmatrix}.
\]
Although the diagonal entries depend on their own primes,
the first is independent of \(r\) and the second independent
of \(q\). Indeed the reduction of \(A\) is represented by
\(3q^{24}\), that of \(B\) by \(-2r^{24}\), and each \(z_p\)
is characterized by its sole nonzero residue. The diagonal
combinations are unchanged on changing a Frobenius lift by
tame inertia.

For each candidate \(q\) there is a weight-three class \(w_q\)
modulo five with residue one at \(q\), unramified elsewhere
outside five and zero at five. Finite localization gives the
residue by the vanishing of \(H^2(G_S,\mathbb F_5(3))\).
Subtract a unique multiple of \(\bar\epsilon\) to kill its
localization at five. Global reciprocity gives
\[
                    z_r(F_q)=w_q(F_r).
\]
Indeed the two weights sum to five, identified with weight one
by \(\zeta^{\otimes4}\). In these frames the local invariant of
the cup, in units of \(1/5\), is
\(z(F_p)w(T_p)-z(T_p)w(F_p)\). The unramified character paired
with a uniformizer gives the first term, and skew symmetry the
second \cite[III, Proposition~3.6 and Lemma~3.7]{sel-MilneCFT}.
For \(z_r\) and \(w_q\) all other terms vanish
\cite[E.206]{IIIBOrdinary}.

Now choose two distinct eligible first primes \(q_1',q_2'\)
with the same old congruences, and call their diagonal entries
\(a_1',a_2'\). We show that one prime \(r\) can be used with
either candidate, leaving independent control of
\(z_{q_i'}(F_r),w_{q_i'}(F_r)\) up to conjugacy.
This is the two-prime argument of \cite[E.213]{IIIBOrdinary}.

Over \(K\) the four classes cut out an elementary abelian
extension with two characters of weight two and two of weight
three. The private residues give independence within each weight.
Since neither character is trivial, the maximal subextension
abelian over \(\mathbb Q\) is \(K\).
Let \(K_0=\mathbb Q(\mu_{120})\) and \(A_i'=3(q_i')^{24}\).
The joint splitting field for the two second-prime radicals is
\[
 L=K_0\bigl(3^{1/24},(A_1')^{1/5},(A_2')^{1/5}\bigr).
\]
In fact the fifth and twenty-fourth powers of a positive
\(120\)-th root of \(A_i'\) give \(q_i'3^{1/24}\) and
\((A_i')^{1/5}\), and \(5\) and \(24\) are coprime.
The first radical has degree twelve over \(K_0\). The field
\(K_0\) contains \(\sqrt3\), so the cyclic Kummer group has
order dividing twelve. If its order divides six or four, then
\(K_0\) contains \(3^{1/4}\) or \(3^{1/3}\), respectively,
which would give a nonnormal real subfield of an abelian
extension. The two fifth-root lines are independent by valuation
at \(q_i'\) and stay independent over the degree-twelve field.
Thus \(N=\operatorname{Gal}(L/K_0)\simeq C_{12}\times C_5^2\).
Complex conjugation acts by inversion, so the derived subgroup
of \(\operatorname{Gal}(L/\mathbb Q)\) contains \(2N\) and lies
in \(N\). The fixed field of \(2N\) is \(K_0(3^{1/4})\), which
is nonabelian over \(\mathbb Q\). Hence the derived subgroup
is \(N\).

The two congruences at \(q_i'\) combine with the old ones by
the Chinese remainder theorem. The prescribed automorphism of
the resulting cyclotomic field fixes \(K_0\), so it extends
by the identity on \(L\). Over the enlarged cyclotomic field
the four-class extension still has its full group, with weights
two and three. The elementary abelian five-quotient of the
radical group has only weight one. Thus there is no further
intersection, proving the claimed freedom.

If a diagonal is zero, choose both corresponding off-diagonal
entries nonzero. Otherwise prescribe \(z_{q_i'}(F_r)=1\) and
\(w_{q_i'}(F_r)=i a_i'\) for \(i=1,2\).
Conjugacy multiplies the two products of off-diagonal entries
by the same nonzero scalar \(\bar\chi^5\).
Their ratios to \(a_i'\) remain distinct. The common second
diagonal cannot equal both ratios, so one matrix is invertible.
Choose that \(q_i'\) as \(q_0\) and use \(r_0=r\). This starts
the induction. At two and three the correction groups
\(\mathbb Z_5/(p^2-1)\) vanish. The class-two matches now
hold throughout the support, and a global class-three lift exists.

\paragraph{A common reduction of the class-three lifts.}
Fix the primes through \(q_6,r_6\), including the correction
parameters for these last two places. Choose one continuation
as above with one integral class-three lift \(t_*\).
For the rest of the proof we keep this prefix and these parameters,
but we shall change the later primes
\cite[E.214]{IIIBOrdinary}.

Through class four we may use the free Lie coordinates over
\(\mathbb Z_5\), with \(X=\log x\), \(Y=\log y\). Indeed the
truncated exponential and logarithm through degree four have
unit denominators at five, and the resulting change from ordered
Hall coordinates is triangular with identity on the graded pieces.
Write
\[
 C_2=[X,Y],\qquad D=[C_2,X],\qquad E=[C_2,Y].
\]
In class three modulo five the group \(P\) has order \(5^5\).
For \(s=\bar\chi(g)\) the actual action takes
\(X\) to \(sX\) and \(Y\) to \(sY-s\bar\eta(g)E\).
In particular it acts trivially over \(K\).

After normalization every class-three lift \(t\) of every such
continuation satisfies
\[
 \bar t(g)=\bar t_*(g)
   \exp\bigl(\bar\epsilon(g)(\lambda_DD+\lambda_EE)\bigr),
 \qquad \lambda_D,\lambda_E\in\mathbb F_5.
\]
To see this, the literal abelian cocycles agree modulo \(25\)
since \(25\mid n_7\). The difference of the class-two cochains
at this precision has zero inertia away from five. At the old
places the primitive increments are zero modulo \(25\), by the
principal-unit rule and the fixed last correction parameters.
At the new places the exponents are divisible by \(25\).
The vanishing of \(H^1(G_S,\mathbb Z/25(2))\) allows us to
make the class-two cochains identical modulo \(25\) by lifting
a central coboundary.

The class-three difference modulo five is now a weight-three
cocycle in two coordinates. To check inertia, an integral
class-three lift differs locally from the aligned point by
an unramified cocycle. At every \(q_j,r_j\) with \(j\ge1\)
the point inertia is already a fifth power.
At \(q_0,r_0\) the extra central conjugator aligning class two
has exponent
\[
 \frac{h(F_p)-p\alpha u_p}{p^2-1}
 \quad\text{or}\quad
 \frac{h(F_p)+\beta v_p-\eta(F_p)}{p^2-1}.
\]
The numerators agree modulo \(25\) between continuations,
and the denominators have valuation one. The conjugators
therefore agree modulo five, including their central coordinates.
This suffices for the conjugated inertia in class three, since a
weight-three change of conjugator is central there. At two and
three the denominators are units. This proves the claimed
unramifiedness. The global line generated by \(\bar\epsilon\)
gives the displayed formula after a further central conjugation.

\paragraph{Two Frobenius values.}
The joint finite representation given by \(\bar t_*\), the
action and \(\bar\epsilon\) has image \(P\times\mathbb F_5(3)\)
over \(K\). Indeed inertia at three and two has trivial
\(\bar\epsilon\) and gives the basis \((1,0),(0,1)\) of the
Frattini quotient of \(P\), by the original valuations.
Thus the kernel of the last coordinate maps onto \(P\).
The last coordinate is itself nonzero over \(K\).
The largest subfield abelian over \(\mathbb Q\) is \(K\),
since the action of \(\operatorname{Gal}(K/\mathbb Q)\) on
the abelianization over \(K\) has only weights one and three,
both nontrivial. Denote the joint field by \(M\).

At the steps \(j=10,15\) retain the full cyclotomic congruence
field \(F_0\) and use the radical
\[
                     F_0(b_j^{1/n_j}).
\]
Here the index is \(j\), as in (A.44.15). The index \(j+1\)
occurs in (A.44.17) for the other prime
\cite{IIIBTripod,IIIBIndexFive}.
Over \(F_0\) the intersection of this cyclic extension with
\(MF_0\) has degree at most five, since the latter group has
exponent five. It contains \(F_0(B_0^{1/5})\), because the
\(Y\)-coordinate of \(\bar t_*\) is its Kummer character
over \(K\) and the later exponents are multiples of five.
This line is nontrivial by valuation at two. It is the entire
intersection. The congruence automorphism of \(F_0\) fixes
\(K\), and the prescribed splitting of the first radical
fixes this fifth root. Thus in \(M\) we may prescribe any
element over \(K\) with zero \(Y\)-coordinate.

Choose the following Frobenius representatives by Chebotarev,
avoiding also the finitely many ramified primes of \(M\):
\[
\begin{array}{c|cc}
     & \bar t_*(F_p) &\bar\epsilon(F_p)\\ \hline
 p=q_{10} & \exp X &1\\
 p=q_{15} & \exp(X+E)&1 .
\end{array}
\]
Their \(X\)-coordinates are units, as required in the earlier
induction. The other prime in each step is still chosen by
the second radical condition. Nothing in these prescriptions
restricts the subsequent local root corrections.

For a logarithm with zero \(Y\)-coordinate and \(\alpha\ne0\)
in \(\mathbb F_5\), consider the expression from
\cite[E.214, (1)]{IIIBOrdinary}
\[
 \mathcal K(\alpha X+cC_2+dD+e'E)=e'-c^2/(2\alpha).
\]
Conjugation by \(\exp(-vY)\) sends \(c\) to \(c+\alpha v\)
and \(e'\) to \(e'+cv+\alpha v^2/2\).
The other generators preserve \(c,e'\). Thus \(\mathcal K\)
is invariant under geometric conjugation. The arithmetic action
scales it by \(s^3\), just as it scales \(\bar\epsilon\).
The ratio to the nonzero \(\bar\epsilon(F_p)\) is therefore
independent of the choice of Frobenius representative.

At either of these primes the full point can be put in the
\(x\)-subgroup. Its Frobenius has \(\mathcal K=0\), even after
alignment, since the action of \(F_p\) on \(P\) is trivial.
After aligning the point and the section in class two, their
Frobenii differ by a weight-three vector \(Z\), taken in the
order section minus point. The \(E\)-coordinate of \(Z\) modulo
five equals the difference of the two \(\mathcal K\)-values.
Thus, divided by \(\bar\epsilon(F_p)\), the two discrepancies
for an arbitrary integral lift are
\[
                        \lambda_E,\qquad 1+\lambda_E.
\]
They cannot both vanish.

\paragraph{The weight-four equation.}
Conjugate locally so that the point inertia is \(\exp(n_jX)\).
The inertia of the section agrees with it through weight three,
as proved above. In any class-four lift the inertia and arithmetic
Frobenius consequently have the form
\[
 T'=\exp(n_jX+V),\qquad
 F'=\exp(Z)F_{\rm pt}\exp(W),\qquad V,W\in L_4 .
\]
Here \(F_{\rm pt}\) acts on \(X\) by \(pX\), and on \(L_4\)
by \(p^4\). The central correction \(W\) has no effect on
conjugation of inertia. In \(F'T'(F')^{-1}=(T')^p\) the
weight-four terms, divided by \(p\), give
\[
                 (p^3-1)V+n_j[Z,X]=0 .
\]
The two brackets \([D,X],[E,X]=[D,Y]\) are distinct members
up to sign of a Hall basis of \(L_4\). The map \(Z\mapsto[Z,X]\)
is therefore injective modulo five. For \(j=10,15\) one has
\[
\begin{array}{c|cc}
 j& v_5(n_j)&v_5(q_j^3-1)=v_5(n_{j+1})\\ \hline
 10&2&3\\
 15&3&4 .
\end{array}
\]
Indeed \(q_j^2+q_j+1\) is a unit at five.
Dividing by the exact power of five in \(n_j\) forces
\(Z\equiv0\bmod5\) at both primes. This contradicts the two
discrepancies. The common reduction covered every class-three
lift, and the class-two predecessor is unique. This proves the
claim.

The example excludes these selected pairs at coefficient five.
The question for a single ordinary pair surviving every class
remains distinct. The compactness argument of
Corollary~\ref{cor-nil-inverse-limit} requires nonempty fibres
at every depth above the \emph{same} abelian cocycle.

\subsection*{Density and compactness qualifications}
For an ordinary pair over $\Q$, boundary support splits into the
three valuation patterns displayed in the historical density theorem.
The proof of Theorem~\ref{thm-sel-abelian} uses exactly the three
regular classes $B,A,-A/B$, and Lemma~\ref{lem-sel-affine} gives
the historical bound $\varphi(N)/N$ for every admissible squarefree
$N$. If one of these classes has zero valuation vector, it is $1$
or $-1$. The value $1$ would be a boundary point; the value $-1$
gives respectively the pairs $(2,-1)$, $(-1,2)$ and $(1/2,1/2)$.
For the rational graph in Corollary~\ref{cor-sel-compact-rational-pairs},
completeness of the ambient inverse limit shows that a Cauchy net
converges; closedness puts its limit in the graph and discreteness
makes the net eventually constant. This does not assert compactness
of the entire ordinary nonpoint locus.

\paragraph{The scalar cup and the old weight-$32$ family.}
The proof of Theorem~\ref{thm-sel-nil} explicitly constructs a
primitive class $c$ in every indicated weight and evaluates its
generating cup. At $w=32$ the Hall rank is
\[
 \frac{2^{32}-2^{16}}{32}=134215680,
\]
the generator $\Omega_{32}$ has order $37$, and parameter zero gives
the point section with zero obstruction. The tangential action on the geometric pro-$37$ group is
unramified outside $37$, by prime-to-residue-characteristic
specialization for the smooth marked tripod. The point $37$ extends
over $\Z[1/(2\cdot3\cdot37)]$. Its cocycle and the scalar class
used to deform it consequently factor through $G_{S'}$;
the whole deformed family, as well as its obstruction, is defined
there. Inflation preserves the order of $\Omega_{32}$ and of each multiple
on passage to $G_\Q$.

The Hall collection argument is valid over $\Z_\ell$ for every
prime; the arbitrary-coefficient proof of
Theorem~\ref{thm-nil-fixed-fibre} uses precisely that model.
This universal coordinate statement does not extend the separate
two-grade projector argument to coefficient two.
Finally Lemma~\ref{lem-nil-higher-cocycles} shows, for $w\ge2$,
that integral weight-$w$ cocycles are unramified away from the
coefficient prime. At $q\ne37$, procyclic unramified cohomology is
therefore $\Z_{37}/(q^w-1)$: a cocycle is determined by its
Frobenius value, and a coboundary changes that value by a multiple
of $q^w-1$. This recovers the precise local group in the old tame
lemma. It does not silently add the separate global first-cohomology
and universal lifting-fiber assertions retained in the unadmitted
historical list.

\paragraph{The affine quotient preceding the proper detector.}
Before killing boundary inertia, the Schreier calculation in the
proof of Theorem~\ref{thm-sel-512} has the eight independent
involutions $u_j=v^juv^{-j}$ and an element $v$ of order sixteen.
The element $v^8$ is independent of those eight involutions, and
$v$ cyclically permutes them. Thus this affine quotient is
\[
 (\Z/2)^8\rtimes C_{16},\qquad |Q|=4096.
\]
With $z=v-1$ on its permutation module, its commutators of length
$j\ge2$ are $z^{j-1}\F_2[C_8]$. Since $z^7\ne0$ and $z^8=0$,
its class is exactly eight. It is metabelian. Killing the boundary
inertia gives the printed quotient
$(\F_2[z]/z^6)\rtimes C_8$ of order $512$ and exact class six.
All kernels are arithmetic normal: the cyclic geometric kernel is
arithmetic invariant, its square-and-commutator subgroup is
characteristic, and boundary inertia is permuted by the arithmetic
action. The nine-place exclusion in the smaller quotient implies
the older all-place exclusion in both quotients. Their metabelian
and stated lower-central factor maps follow from the calculated
group laws, without identifying either with the different historical
group of order $2^{136}$.

\paragraph{Quartic and octic common fields.}
The proof of Corollary~\ref{cor-sel-quartic-menu} already gives the
complete quartic formula
$B_4=K(\sqrt{2r_J})$, for the negative square relations on subsets
of the radicands. Setting $n=8$ in
Theorem~\ref{thm-puncture-dyadic-recursion} gives the old octic
cases. If $i\notin K$, the tower is flat from the first step.
If $i\in K$, the condition $\mu_8\subset B_4$ is exactly
$\sqrt2\in B_4$. In the nonflat case the new characters are
$\chi_{r_t}+\delta_t\chi_{16}$ with
$\chi_{16}(5)=1/4$ and $\chi_{16}(-1)=0$; the relative extension
still has exponent at most two. These field calculations do not
assert the unprinted universal local evaluation theorems for every
twist of a particular marking.

\chapter{Finite isolation and rational recognition}
\label{ch:finite-isolation-recognition}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited. The chapter continues Chapter~\tref{ch:selmer-sections}: a Selmer section \(s\) of
\(U\), not cuspidal, whose Legendre lattices are those of \(E_\lambda\) for a rational \(\lambda\). When is
\(s=s_\lambda\)?

\rhitem{What it proves.}
An explicit integer \(N_\lambda\), a product of the prime powers dividing the numerators and denominators of
\(\lambda\) and \(1-\lambda\), such that \(s=s_\lambda\) if and only if the Kummer coordinates of \(s\) agree
with \(\lambda\) and \(1-\lambda\) modulo \(N_\lambda\)-th powers
(Theorem~\tref{thm-legendre-finite-isolation}). If instead one asks that \(s\) and \(s_\lambda\) agree in the
full congruence quotient of the Legendre family and in the abelianization, there are exactly four classes, over
\(\mathbb Q\) and over \(\mathbb Q_3\), and only one of them comes from a point or a cusp at \(3\); a quotient of
order \(8192\) separates them (Theorem~\tref{thm-legendre-simultaneous-fibre}). The image of
\(\widehat{\mathbb Q^\times}\) in the product of its local analogues is described
(Proposition~\tref{prop-puncture-completion-image}), and an ordinary tuple whose local points equal one rational
number at a set of primes of density one is the tuple of that number
(Proposition~\tref{prop-puncture-density-input}). New parameters at which \(s=s_\lambda\) is proved: \(3^n+1\)
for every \(n\ge1\) (Corollary~\tref{cor-legendre-three-powers}), the cases in which one coordinate is a power of
\(2\) up to sign (Proposition~\tref{prop-legendre-dyadic-coordinate}), and every integer from \(2\) to \(31\)
(Corollary~\tref{cor-legendre-through-31}). Proposition~\tref{prop-legendre-six-units} lists the twenty-one
solutions of \(x+y=1\) in units of \(\mathbb Z[1/6]\) with the \(j\)-invariants of their Legendre curves.

\rhitem{What it rests on.}
Stix's recognition of sections with finite support, which uses Stoll's finite descent
\cite[Corollaries~5--6]{StixBirational2015}; the Tate curve \cite{sel-Tate1995}; the \(p\)-adic theorem of
Barr\'e-Sirieix, Diaz, Gramain and Philibert on values of the modular invariant, in Gramain's account
\cite{sel-Gramain1999}.

\rhitem{Limits of isolation.}
These arguments start with the lattices of \(E_\lambda\). For general
\(\lambda\) they give a finite comparison. The global point argument
on p.~\pageref{par:iiib-gln-tripod} works independently of this test.
\end{readerhead}

\section{Finite Kummer isolation of a realized rational section}
\label{sec-c2-finite-isolation}

Retain the ordered integral Legendre realization of
Theorem~\ref{thm-sel-realization}. Write
$\Pi=\pi_1(U)$, $\Delta=\pi_1(U_{\overline{\mathbb Q}})$,
$T=\Delta^{\rm ab}=\widehat{\mathbb Z}(1)^2$, and
$C_H=\ker(\Delta\to H)$, with $H$ the full geometric Legendre image.
Put $E_H=\Pi/C_H$. Coordinates in $T$ are those of $t,1-t$.
Stix's finite-support recognition, proved using Stoll's finite descent,
is the point-recognition input
\citep[Corollaries~5--6, author pp.~5--6]{StixBirational2015}.
The assertion below combines it with an explicit prime-power test and
the computed Legendre abelianization. Stix's result does not itself
give this isolating exponent or the joined quotient.

\begin{theorem}[One explicit isolating exponent]
\leavevmode\clubpenalty=10000\relax\label{thm-legendre-finite-isolation}\ignorespaces
Write $\lambda=a/c\in\mathbb Q\setminus\{0,1\}$ with
$a+b=c$, $c>0$, and $a,b,c$ pairwise coprime nonzero integers.
For $p\mid abc$ put $e_p=v_p(abc)$, and set
\[
 N_\lambda=
 \prod_{\substack{p\mid abc\\p\text{ odd}}}p^{e_p}
 \begin{cases}2^{e_2-1},&e_2\ge5,\\1,&e_2\le4.\end{cases}
\]
For a noncuspidal Selmer section $s$ with ordered integral realization
$E_\lambda$, the two conditions
\[
 A_s\equiv\lambda,\qquad B_s\equiv1-\lambda
                 \pmod{(\widehat{\mathbb Q^\times})^{N_\lambda}}
\]
hold if and only if $s=s_\lambda$. Equivalently, the connected pointed
finite étale cover
\[
 \lambda u^N+(1-\lambda)v^N=1,\quad uv\ne0,\qquad
 t=\lambda u^N,\quad (u,v)=(1,1),\quad N=N_\lambda,
\]
is a neighborhood of exactly that section within this realization
class.

Put $M_N=\ker(\Delta\to T/NT)$ and $E_{{\rm ab},N}=\Pi/M_N$.
With the point-$\lambda$ splitting there is an actual topological
isomorphism
\[
 \Pi/(C_H\cap M_N)=
 E_H\mathbin{\times}_{(H^{\rm ab}/NH^{\rm ab})\rtimes G_{\mathbb Q}}
 E_{{\rm ab},N}.
\]
Writing $q_N$ for the quotient map from $\Pi$ to this joined
extension, the geometric conjugacy classes of original Selmer
sections $s$ satisfying
\[
 [q_N\circ s]=[q_N\circ s_\lambda]
\]
form the singleton $\{[s_\lambda]\}$.
This conclusion uses the indicated finite abelian
enlargement; it does not assert that the congruence image alone
supplies the two Kummer congruences.
\end{theorem}
\begin{proof}
The exact invariant is
\[
 j(E_\lambda)=\frac{256(a^2-ac+c^2)^3}{a^2b^2c^2}.
\]
At a divisor of $abc$, precisely one of $a,b,c$ is divisible by
the prime and $a^2-ac+c^2$ is a unit. Thus the potentially
multiplicative primes are exactly the odd divisors of $abc$,
together with two if $e_2\ge5$. At the other primes the potentially
good comparison in Theorem~\ref{thm-sel-realization} excludes a
cuspidal localization.

Consider the three rational units
\[
 f_0=1-t,\qquad f_1=t,\qquad f_\infty=t/(t-1).
\]
Each is regular with value one at its named cusp. Its pullback
along every section in that cusp packet is therefore trivial:
the corresponding formal unit has compatible roots with constant
term one. At the realized point the values are $b/c,a/c,-a/b$.
For any potentially multiplicative prime $p$, writing $e=e_p$,
their valuations and the exact exceptional unit are
\[
 \begin{array}{c|ccc|c}
 &v_p(f_0)&v_p(f_1)&v_p(f_\infty)&\text{unit minus one}\\\hline
 p\mid a&0&e&e&-a/c\\
 p\mid b&e&0&-e&-b/c\\
 p\mid c&-e&-e&0&-c/b.
 \end{array}
\]
For odd $p$, put $N_p=p^e$. The two nonzero valuations cannot
be divisible by $N_p$, since $p^e>e$. The remaining unit has
difference from one of valuation exactly $e$, whereas
\[
 (1+p\mathbb Z_p)^{p^e}=1+p^{e+1}\mathbb Z_p.
\]
Its root-of-unity factor cannot change this conclusion because
raising to $p^e$ is an automorphism of $\mu_{p-1}$.
For $p=2$ put $N_2=2^{e-1}$, with $e\ge5$. Again $N_2>e$
excludes the nonzero valuations, while
\[
 (\mathbb Z_2^\times)^{2^{e-1}}=1+2^{e+1}\mathbb Z_2
\]
excludes the unit entry. These equalities follow respectively from
the logarithm on $1+p\mathbb Z_p$ and on $1+4\mathbb Z_2$.

Since $N_p\mid N$, the assumed Kummer congruences give the same
finite local classes as the rational point for all three functions;
for the third one the exact class is $-A_s/B_s$, with its sign
retained. A local cusp would make its corresponding function one,
contradicting the preceding table. All finite localizations are
therefore ordinary. Theorem~\ref{thm-sel-realization} also gives
ordinary integrality outside finitely many places. Apply
Proposition~\ref{prop-sel-two-omitted} with any two marked cusps.
It gives a rational point section, whose parameter is exactly
$\lambda$ by the uniqueness assertion of
Theorem~\ref{thm-sel-realization}. The argument includes $N=1$:
then there are no potentially multiplicative primes and no possible
cuspidal localizations. The converse follows by evaluation at the
rational point.

The two root equations give a finite étale cover of degree $N^2$.
The valuations at zero and one show that $t$ and $1-t$ are
independent modulo $N$th powers over $\overline{\mathbb Q}(t)$,
so this cover is connected and its geometric subgroup is $M_N$.
Relative to the rational base point, the fiber is the affine
$G_{\mathbb Q}$-set $T/NT$. A section fixes a sheet precisely when
its two relative Kummer cocycles are coboundaries. Stabilizing a
fixed sheet is the actual lift to the displayed cover.

For two closed normal subgroups of a profinite group, their product
is closed by compactness, and the natural map
\[
 \Pi/(C_H\cap M_N)\longrightarrow
 (\Pi/C_H)\times_{\Pi/(C_HM_N)}(\Pi/M_N)
\]
is a bijection. Indeed compatible representatives $g,h$ satisfy
$g^{-1}h=cn$ with $c\in C_H,n\in M_N$, and $gc$ represents both
cosets. Compactness makes this a topological isomorphism.
Proposition~\ref{prop-legendre-congruence-abelianization} identifies
the image of $C_H$ in $T$ as the kernel of $T\to H^{\rm ab}$.
The image of $[\Delta,\Delta]$ is $[H,H]$ (lift commutators and use
closedness), so the image of $M_N$ in $H$ is the full inverse image
of $NH^{\rm ab}$. The common arithmetic quotient is therefore
$(H^{\rm ab}/NH^{\rm ab})\rtimes G_{\mathbb Q}$, with the displayed
point splitting. Finally a global cusp section cannot occur in the
point fiber: its Legendre representation has a Tate-filtration
line after a quadratic twist, whereas the realized point system is
absolutely irreducible by Lemma~\ref{lem-sel-irreducible}.
A geometric conjugator in the joined quotient lifts to $\Delta$.
After that conjugation its first projection supplies the ordered
integral realization and its second projection supplies both finite
Kummer congruences. The noncuspidal isolation assertion now applies
and proves the stated original-section fiber equality.
\end{proof}

\begin{corollary}[The exact added geometric kernel]
\leavevmode\clubpenalty=10000\relax\label{cor-legendre-isolation-kernel}\ignorespaces
Write $N=2^\alpha3^\beta M$ with $(M,6)=1$ and
$x_+=\max(x,0)$. The kernel over $E_H$ of the preceding joined
extension is the actual arithmetic module
\[
 K_N=\ker(T/NT\longrightarrow H^{\rm ab}/NH^{\rm ab})
 \simeq
 (\mathbb Z/2^{(\alpha-3)_+})^2(1)
 \oplus\mathbb Z/3^\beta(1)
 \oplus\mathbb Z/3^{(\beta-1)_+}(1)
 \oplus(\mathbb Z/M)^2(1).
\]
Its order is $2^{2(\alpha-3)_+}3^{(2\beta-1)_+}M^2$, omitting
factors of order one.
\end{corollary}
\begin{proof}
Use the exact character map
$(x,y)\mapsto(x\bmod8,y\bmod8,x+y\bmod3)$ of
Proposition~\ref{prop-legendre-congruence-abelianization}.
At two its kernel modulo $2^\alpha$ consists of the two multiples
of eight. For $\beta\ge1$, the three-primary kernel is the image
of the injective map
\[
 (u,v)\longmapsto(u,-u+3v),\qquad
 \mathbb Z/3^\beta\oplus\mathbb Z/3^{\beta-1}
       \longrightarrow(\mathbb Z/3^\beta)^2.
\]
All other primary factors are unrestricted. Each map commutes with
the cyclotomic action, proving the module formula and its order.
\end{proof}

\section{Simultaneous comparison classes and a detector at three}
\label{sec-c2-simultaneous-fibre}
Stix's marked Legendre monodromy identifies the three unipotent
cusp lines \citep[Section~5, Lemmas~16, 18 and~19,
author pp.~13--15]{StixBirational2015}. The following result uses
the stronger abelianization proved above and Tate's local
uniformization to calculate a specified simultaneous fiber. Its
four-class calculation and finite detector are additional deductions;
they are not assertions of Stix's birational-section theorem.

\begin{theorem}[Four simultaneous comparison classes]\leavevmode\clubpenalty=10000\relax\label{thm-legendre-simultaneous-fibre}\ignorespaces
Write $\Pi=\Pi_U=\pi_1(U)$, $\Delta=\Delta_U=\pi_1(U_{\overline{\mathbb Q}})$, $H$ for the image of geometric monodromy of the full Legendre Tate system, $C=\ker(\Delta\to H)$ and $E_H=\Pi/C$. Fix $\lambda\in\Q\setminus\{0,1\}$ and its point
section $s_\lambda$.  Put
\begin{equation}\label{eq-legendre-simultaneous-1}
\begin{split}
  C_H&=\ker(\Delta_U\longrightarrow H),\qquad
  E_J=\Pi_U/(C_H\cap\Gamma_2\Delta_U),\\
  T&=\Delta_U^{\rm ab}=\widehat\Z(1)^2,\qquad
  M=H^{\rm ab},\qquad K=\ker(T\longrightarrow M).
 \end{split}
\end{equation}
For $k=\Q$ or $\Q_3$, let $\mathcal F_k(\lambda)$
be the set of geometric conjugacy classes of continuous
sections of $(E_J)_k\to G_k$ whose projections to
$(E_H)_k$ and $(E_1)_k$ have the same geometric
conjugacy classes as the respective projections of
$s_\lambda$.  Here $E_1=\Pi_U/\Gamma_2\Delta_U$, and the
local extensions are the pullbacks along the chosen
map $G_{\Q_3}\to G_\Q$.
Both sets have exactly four elements.  Relative to
the point splitting they have the exact description
\begin{equation}\label{eq-legendre-simultaneous-2}
\mathcal F_k(\lambda)
      \simeq M^{G_k}
      =\{(4\epsilon_0,4\epsilon_1,0):
                       \epsilon_0,\epsilon_1\in\{0,1\}\},
\end{equation}
using Proposition~\ref{prop-legendre-congruence-abelianization}'s coordinates
$M=(\Z/8(1))^2\oplus\Z/3(1)$.
Restriction from $\Q$ to $\Q_3$ is a bijection
between these four-element sets, identified with
the identity on the displayed four-element relative-sign group.
Only the zero element has the local class of an
ordinary point or cusp at three.
For $E_\lambda$ good at three, the three nonzero
classes already have no ordinary or cuspidal source
in the explicit
geometric quotient
\begin{equation}\label{eq-legendre-simultaneous-3}
J_{32,16}=
       (H_2\bmod32)
          \mathbin{\times}_{(\Z/8(1))^2}
                            (\Z/16(1))^2,
                 \qquad |J_{32,16}|=8192.
\end{equation}
The arithmetic quotient uses the action induced
by $s_\lambda$; the displayed fiber product and its
map from $\Delta_U$ are the ones induced by Proposition~\ref{prop-legendre-congruence-abelianization}.
This includes every rational Legendre parameter
with $j=1728$.
If $E_\lambda$ is potentially multiplicative at
three, put $e=-v_3(j(E_\lambda))/2$ and
$N=5+v_2(e)$.  Replacing $H_2\bmod32$ in
the displayed fiber product $J_{32,16}$ by $H_2\bmod2^N$ gives an explicit
quotient of order $2^{3N-2}$ that distinguishes
the four local classes from one another.
Thus the two projection classes by themselves
admit three additional quotient classes, with
exact relative-sign parameters the displayed four-element relative-sign group, but
none of the additional classes matches locally
at three.  The statement classifies this specified
simultaneous projection fiber, not the whole
fiber over the $H$ projection alone. \end{theorem} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Corollary~2.9 and construction~2.10, pp.~288--289]{SGA1}.} \begin{proof} \emph{The fiber-product extension and its cocycles.}
Proposition~\ref{prop-legendre-congruence-abelianization} identifies the geometric group and the full
arithmetic extension as
\begin{equation}\label{eq-legendre-simultaneous-4}
J=H\mathbin{\times}_M T,
                     \qquad E_J=J\rtimes G_\Q,
\end{equation}
where the splitting is $s_\lambda$.
The kernel of $J\to H$ is the group $K$ in
\eqref{eq-legendre-simultaneous-1}, embedded as $(1,k)$.
It is central in $J$, since the second factor
$T$ is abelian, and its $G_\Q$-action is the
restriction of the cyclotomic action on $T$.
All of these maps are continuous homomorphisms
of the displayed profinite extensions.
First fix the $H$ projection as a literal
section, rather than just a section class.
A section with this projection has the unique
form $z\cdot s_\lambda$, where
$z:G_k\to K$ is a continuous one-cocycle.
Conjugation by $K$ changes it by a $K$-coboundary.
Its abelian projection has the point's class
exactly when the image of $[z]$ in
$H^1(G_k,T)$ is zero.
There is an exact injection
\begin{equation}\label{eq-legendre-simultaneous-5}
\begin{split}
 \delta_k:M^{G_k}&\longrightarrow H^1(G_k,K),\\
 v&\longmapsto[\,g\longmapsto g t_v-t_v\,],
                  \qquad \eta(t_v)=v,
 \end{split}
\end{equation}
whose image is precisely this kernel;
$\eta:T\to M$ is the surjection of Proposition~\ref{prop-legendre-congruence-abelianization}.
Here $T^{G_k}=0$ for both fields: an invariant
in each $\Z_\ell(1)$ factor would give a
compatible system of $\ell$-power roots of
unity in $k$, whereas the roots of unity in
either field form a finite group.
Exactness in \eqref{eq-legendre-simultaneous-5} is
an assertion about continuous cocycles, with
no passage through uncomputed derived limits.
The finite group $M$ has chosen lifts in $T$,
so each displayed cocycle is continuous and
lies in $K$ when $v$ is invariant.
Changing $t_v$ by an element of $K$ changes
it by a $K$-coboundary.
If it were a $K$-coboundary, subtracting that
element would leave an element of $T^{G_k}$,
so $v=0$.  Conversely, a $K$-cocycle that
is a $T$-coboundary has exactly this form;
its chosen $t$ has invariant image in $M$.
This proves both the injection and its image.
We must also account for forgetting the literal
$H$ comparison.  Every geometric $H$-conjugator
lifts through $J\to H$, by the surjectivity
proved in Proposition~\ref{prop-legendre-congruence-abelianization}, so every class in
$\mathcal F_k(\lambda)$ has a representative
of the preceding form.
Two such representatives can be conjugate
only by an element $(h,t)\in J$ for which
$h\in H^{G_k}$ centralizes the point section.
Under the fiber-product relation one has
$\eta(t)=h^{\rm ab}$, and the actual
conjugation formula replaces $z(g)$ by
\begin{equation}\label{eq-legendre-simultaneous-6}
z(g)+t-g t.
\end{equation}
Conjugation acts trivially on the central
group $K$ itself.
Consequently forgetting the literal comparison
quotients the parameters in \eqref{eq-legendre-simultaneous-5} exactly
by the image of
\begin{equation}\label{eq-legendre-simultaneous-7}
H^{G_k}\longrightarrow M^{G_k},
                                  \qquad h\longmapsto h^{\rm ab}.
\end{equation}
We now prove that this image is zero for both
fields, including every special parameter.
\emph{The two-adic centralizer at the fixed physical prime three.}
The actual arithmetic representation map
$E_H\to\operatorname{GL}_2(\widehat\Z)\times G_\Q$
is injective: an element in its kernel is
geometric, and the geometric representation
has faithful image $H$ by definition.
Thus $H^{G_{\Q_3}}$ is exactly the geometric
centralizer of the point's local Tate system.
At three a rational Legendre curve is either
good or potentially multiplicative.
If $\lambda$ and $1-\lambda$ are both
three-adic units, the integral Legendre
model has unit discriminant.  Otherwise
the formula
\begin{equation}\label{eq-legendre-simultaneous-8}
j(E_\lambda)=
              \frac{256(\lambda^2-\lambda+1)^3}
                   {\lambda^2(1-\lambda)^2}
\end{equation}
has negative three-adic valuation, giving
the second alternative.
In the potentially multiplicative case,
pass to a finite extension on which the
curve is a split Tate curve.
Its rational two-adic cyclotomic line is
unique, and its extension class has
nonzero ordinary Tate valuation.
The Tate centralizer calculation in Proposition~\ref{prop-legendre-ordinary-support}
makes every commuting rational matrix
scalar: equality of the two diagonal
entries follows from the nonzero extension
class, and its upper entry vanishes since
the cyclotomic character is nontrivial.
The original local centralizer is a
subgroup of this one.
An integral scalar in $H_2$ has square
one by its determinant; of $I,-I$,
only $I$ has diagonal entries one modulo
four.  Hence its image in $H_2^{\rm ab}$
is zero.
In the good case, both units must reduce
to two modulo three, so the reduction of
$E_\lambda$ is literally
$Y^2=X(X-1)(X-2)$ over $\F_3$.
It has four rational points.
Arithmetic Frobenius $F_3$ on $T_2$ therefore
has trace zero and determinant three.
The exact mod-four formula of Proposition~\ref{prop-legendre-four-torsion}, with
$\chi_4(\operatorname{Frob}_3)=3$ and
both unit Kummer characters nontrivial,
gives
\begin{equation}\label{eq-legendre-simultaneous-9}
F_3\equiv\begin{pmatrix}3&2\\2&1\end{pmatrix}
                 \pmod4,
       \qquad B=(F_3-I)/2\in M_2(\Z_2),
       \qquad B^2+B+I=0.
\end{equation}
In particular $\operatorname{tr}B=-1$,
$\det B=1$, and the characteristic
polynomial of $B\bmod2$ is the irreducible
polynomial $X^2+X+1$.
For any primitive vector $v$, the pair
$v,Bv$ is a $\Z_2$-basis: its reduction
is independent because $B\bmod2$ has no
invariant line.  A commuting matrix is
therefore determined by its value on $v$
and is exactly $aI+bB$, with $a,b\in\Z_2$.
This proves the integral centralizer
description, rather than only its
rational counterpart.
Suppose $h=aI+bB\in H_2$.
Both off-diagonal entries of $B$ are odd,
and its two diagonal entries have distinct
parities by \eqref{eq-legendre-simultaneous-9}.
The off-diagonal and diagonal conditions
defining $H_2$ force
\begin{equation}\label{eq-legendre-simultaneous-10}
a=1+4u,\qquad b=4v\quad(u,v\in\Z_2),
              \qquad
        1=\det(h)=a^2-ab+b^2.
\end{equation}
Reducing the last equality modulo sixteen
gives $v\equiv2u\pmod4$.
Consequently
\begin{equation}\label{eq-legendre-simultaneous-11}
\begin{split}
       h&\equiv I+4uF_3\equiv c^u\pmod{16},\\
       c&=\begin{pmatrix}13&8\\8&5\end{pmatrix}
                    =[U(2),L(-2)].
 \end{split}
\end{equation}
The equality $c^u\equiv I+4uF_3$ follows
by reducing $u$ modulo four and observing
that the square of $4F_3$ is zero modulo
sixteen.
Proposition~\ref{prop-legendre-congruence-abelianization} proves the full inverse-limit
identity
\begin{equation}\label{eq-legendre-simultaneous-12}
[H_2,H_2]
            =\{h\in H_2:h\bmod16\in\langle c\rangle\};
\end{equation}
in particular it includes the entire
level-sixteen kernel, not merely its
first finite approximation.
Equations \eqref{eq-legendre-simultaneous-11}--\eqref{eq-legendre-simultaneous-12} show that
the full two-adic centralizer has zero
image in $H_2^{\rm ab}$.
For both $k=\Q$ and $\Q_3$ the invariant
group of $M$ is
\begin{equation}\label{eq-legendre-simultaneous-13}
M^{G_k}=\mu_8(k)^2\oplus\mu_3(k)
                         =\{\pm1\}^2\oplus\{1\}.
\end{equation}
At three, a fourth root of unity would
make $-1$ a square modulo three, and a
primitive cube root would make $-3$
a square in $\Q_3$; neither is possible.
These observations give exactly the
roots used in \eqref{eq-legendre-simultaneous-13}.
Thus there is no three-primary invariant
to receive a centralizer image, and
the two-primary image has just been
proved zero.
This proves \eqref{eq-legendre-simultaneous-7} is zero over
$\Q_3$.  A global centralizer restricts
to the local one, so its image is zero
over $\Q$ as well.
No global endomorphism theorem is needed
for this implication.
\emph{The four explicit representatives and localization.}
Choose once a compatible Tate basis for
the rank-one cyclotomic module.
For $\epsilon=(\epsilon_0,\epsilon_1)\in\{0,1\}^2$ put
\begin{equation}\label{eq-legendre-simultaneous-14}
\begin{split}
       v_\epsilon&=(4\epsilon_0,4\epsilon_1,0)\in M,\\
       t_\epsilon&=(12\epsilon_0,12\epsilon_1)\in T,\\
       z_\epsilon(g)&=(\chi(g)-1)t_\epsilon\in K.
 \end{split}
\end{equation}
The equality $\eta(t_\epsilon)=v_\epsilon$
uses both mod-eight coordinates and the
zero sum modulo three.
Each displayed map is a continuous
cocycle, so pairing its abelian section
with the literal $H$ point section
defines a section of $E_J$.
Its abelian projection is the point
section conjugated by $-t_\epsilon$,
as the semidirect-product formula
$(-t,1)(0,g)(t,1)=(g t-t,g)$ shows.
The element $(1,-t_\epsilon)$ need not
belong to $J$; its failure to belong
is precisely the nonzero invariant
$v_\epsilon$.
The injection \eqref{eq-legendre-simultaneous-5} and the zero
centralizer image prove that the four
resulting geometric section classes
are distinct and exhaustive.
Restriction sends \eqref{eq-legendre-simultaneous-14} to the
same formula over $\Q_3$.
Equation \eqref{eq-legendre-simultaneous-13} identifies its
invariant group with the same four
elements, so restriction is a bijection.
For a local ordinary point $x$ whose
abelian projection equals that of
$\lambda$, injectivity of the full
local Kummer map gives $x=\lambda$.
For the cusp packets, the regular
coordinates $1-t,t,t/(t-1)$ have
Kummer class one at cusps $0,1,\infty$,
respectively.  The corresponding point
values $1-\lambda,\lambda,-\lambda/(1-\lambda)$
are never one for $\lambda\ne0,1$.
Local Kummer injectivity therefore
excludes every cusp.
Only the zero class of
$\mathcal F_{\Q_3}(\lambda)$ has an
ordinary or cuspidal source, proving
the asserted local obstruction for
all three other global classes.
\emph{An explicit finite detector in the good-at-three case.}
Project \eqref{eq-legendre-simultaneous-4} to its two-primary
simultaneous factor, and then reduce
$H_2$ modulo $32$ and $T_2$ modulo $16$.
Proposition~\ref{prop-legendre-congruence-abelianization}'s geometric surjectivity and
abelianization formula give the exact
quotient \eqref{eq-legendre-simultaneous-3}, with its point-induced
arithmetic action.  The first factor
has $2048$ elements, and the kernel
of $(\Z/16)^2\to(\Z/8)^2$ has four,
proving its order.
Let $h\in H_2\bmod32$ commute with
the local Frobenius modulo $32$.
Since $F_3=I+2B$, its reduction modulo
$16$ commutes with $B\bmod16$.
The cyclic-basis argument following
\eqref{eq-legendre-simultaneous-9} works over $\Z/16$ as well.
It again gives $h=aI+bB\pmod{16}$;
the $H_2$ conditions and determinant
modulo sixteen give exactly
\eqref{eq-legendre-simultaneous-10}--\eqref{eq-legendre-simultaneous-11} at that level.
Thus $h$ has zero image in
$(\Z/8)^2$.
A conjugator in \eqref{eq-legendre-simultaneous-3} that leaves
the $H$ point projection fixed must
therefore have its $(\Z/16)^2$
coordinate divisible by eight.
Its abelian coboundary at arithmetic
Frobenius three is
$(3-1)t=0\pmod{16}$.
But the representative \eqref{eq-legendre-simultaneous-14}
has value
\begin{equation}\label{eq-legendre-simultaneous-15}
z_\epsilon(\operatorname{Frob}_3)
                  =(8\epsilon_0,8\epsilon_1)\pmod{16}.
\end{equation}
For nonzero $\epsilon$ this cannot be
removed by such a conjugator.
The finite quotient thus already
distinguishes all four local classes.
It also excludes every other ordinary point
and every cusp as a possible source of a
nonzero class in this finite quotient.
First take an ordinary point $x\in\Q_3$
whose Legendre curve has good reduction.
Then $x,1-x$ are units, so $x\equiv\lambda\equiv2$
modulo three. Use the smooth proper model
\(\mathbb P^1_{\mathbb Z_3}\) with its three disjoint boundary
sections. Its geometric prime-to-three tame fundamental group
specializes isomorphically to that of the special fiber, by
Grothendieck's specialization theorem
\citep[Expos\'e~XIII, Corollary~2.9 and construction~2.10,
pp.~288--289]{SGA1}. The three sections form a relative
normal-crossings divisor, so the hypotheses of that theorem hold.
Every finite geometric quotient used here is a two-group, and hence
belongs to this prime-to-three category.

Both \(x\) and \(\lambda\) extend to sections of
\(\mathbb P^1_{\mathbb Z_3}\setminus\{0,1,\infty\}\), with
identical reduction \(2\in\mathbb F_3\). The Legendre curve has
good reduction along this residue class, so its two-adic Tate
representation is unramified; the cyclotomic two-adic module is
unramified as well. Relative to the integral point splitting, the
finite quotient \(J_{32,16}\) therefore descends through the
arithmetic prime-to-three specialization map. Under this map the
two integral point sections become the section of the same special
point. They give the same geometric conjugacy class in
\eqref{eq-legendre-simultaneous-3}. Consequently the class of any
such good point is the zero relative-sign class already detected
above.

For an ordinary point with potentially
multiplicative reduction, or for any
of the three cusp packets, the actual
coefficient-two Tate comparison of Proposition~\ref{prop-legendre-cusp-tate}
has a quadratic scalar character $\xi$
and diagonal characters $\xi\chi_2,\xi$.
If $\xi$ is ramified at three, an inertia
element with $\xi=-1$ has trace $-2$
modulo $32$, whereas the good point's
inertia has trace $2$.
If $\xi$ is unramified, Frobenius has
trace $4$ or $-4$ modulo $32$, whereas
the good point has trace zero.
These contradictions exclude all such
sources already in the $H_2\bmod32$
projection.  Every ordinary Legendre
point at three is in one of these two
reduction cases, by \eqref{eq-legendre-simultaneous-8}.
Together with the residue-disc comparison,
this proves the stated finite point-or-cusp
exclusion.

Finally the exact polynomial identity
\begin{equation}\label{eq-legendre-simultaneous-16}
\begin{split}
  &256(\lambda^2-\lambda+1)^3
       -1728\lambda^2(1-\lambda)^2\\
       &\hspace{2em}=64(\lambda+1)^2(\lambda-2)^2(2\lambda-1)^2
 \end{split}
\end{equation}
shows that the rational parameters
with $j=1728$ are $-1,2,1/2$.
All reduce to two modulo three and
have good reduction there, so the
same finite detector treats them.
This closes the special case without
an assumption about a local CM
centralizer.

\emph{The explicit finite bound in the potentially multiplicative case.}
Suppose finally that $E_\lambda$ is
potentially multiplicative at three.
Choose the actual small cusp coordinate
$w=\lambda$, $1-\lambda$, or $1/\lambda$,
according to the contact label.
Its valuation is the positive integer
$e=-v_3(j)/2$.
The inverse-nome expression of Proposition~\ref{prop-legendre-cusp-tate} gives
\begin{equation}\label{eq-legendre-simultaneous-17}
q_3=\frac{w^2}{256}F(w)
                 =3^{2e}u_0,
                       \qquad u_0\in1+3\Z_3.
\end{equation}
The unit assertion follows because the
square unit $w^2/3^{2e}$ and $256$ both
reduce to one modulo three, and
$F(w)\equiv1\pmod3$.
Every principal unit has unique compatible
two-power roots in $1+3\Z_3$, by Hensel's
lemma.  Choosing these actual roots makes
the Kummer cocycle of $q_3$ exactly
$2e$ times that of $3$.

In the tame extension
$\Q_3(\mu_{2^\infty},3^{1/2^\infty})$
choose $\tau$ fixing the roots of unity
and multiplying each $2^n$th root of
$3$ by the corresponding root of unity.
Choose Frobenius $\varphi$ fixing these
roots of $3$ and raising roots of unity
to their third powers.
These compatible automorphisms exist
at each finite level: the cyclotomic
extension is unramified, the Eisenstein
root extension is totally ramified,
and their compositum has the indicated
root maps.  They extend to elements
of $G_{\Q_3}$ by restriction surjectivity.
After cancelling the quadratic scalar
Tate twist, the actual integral matrices
in Tate coordinates are
\begin{equation}\label{eq-legendre-simultaneous-18}
\rho(\tau)=\begin{pmatrix}1&2e\\0&1\end{pmatrix},
          \qquad
          \rho(\varphi)=\begin{pmatrix}3&0\\0&1\end{pmatrix}.
\end{equation}
Scalar quadratic twists do not affect
their centralizer equations.

Let $N=5+v_2(e)$.
A matrix commuting with the second
matrix modulo $2^N$ has off-diagonal
entries divisible by $2^{N-1}$.
Commutation with the first makes its
diagonal difference divisible by
$2^{N-1-v_2(e)}=16$.
It is therefore scalar modulo sixteen.
Scalarity is preserved on returning
through the actual integral change
from Tate coordinates to the original
Legendre basis.
For an element of $H_2$, its scalar
residue is one modulo four and its
square is one modulo sixteen.
The only possibilities are $I$ and
$9I=c^2$, both in the derived image
of Proposition~\ref{prop-legendre-congruence-abelianization}.  Thus the centralizer modulo
$2^N$ again has zero image in
$(\Z/8)^2$.
The same Frobenius calculation
\eqref{eq-legendre-simultaneous-15} excludes each nonzero
relative-sign parameter in
\begin{equation}\label{eq-legendre-simultaneous-19}
J_{2^N,16}
        =(H_2\bmod2^N)
              \mathbin{\times}_{(\Z/8(1))^2}
                               (\Z/16(1))^2,
          \qquad |J_{2^N,16}|=2^{3N-2}.
\end{equation}
Indeed $|H_2\bmod2^N|=2^{3N-4}$
and the other projection has kernel
of order four.
This proves the asserted explicit
finite distinction in the remaining
reduction case.
\end{proof}

\section{A rational finite contact algorithm}
\label{sec-c2-rational-contact}
The coupled contact theorem supplies a necessary scalar logarithm
equation at each possible cusp. Its exact rational leading coefficients
give a finite test; the nonsingular derivative proves the converse for
that scalar equation alone.

\begin{theorem}[A finite rational logarithm algorithm]\leavevmode\clubpenalty=10000\relax\label{thm-legendre-rational-test}\ignorespaces
Retain the section hypotheses and the notation $m_q,n_q,P,c_p$ of Theorem~\ref{thm-legendre-all-contact}, and suppose $h\in\{1,3\}$. Define the coefficients of the regular coordinate by
\[
 (d_0,d_1,d_\infty)=(n_2,m_2,n_2-m_2),\qquad
 (e_{q,0},e_{q,1},e_{q,\infty})=(n_q,m_q,n_q-m_q).
\]
Start with $O=\varnothing$, a set of primes proved ordinary. For $p\in P\setminus O$ write the positive rational number
\[
 R_{p,O}=2^{d_{c_p}}\prod_{q\in O}q^{e_{q,c_p}}
       =\frac{U_{p,O}}{V_{p,O}}
\]
in lowest terms. Both numerator and denominator are $p$-adic units. Form
\[
\begin{aligned}
 C_{p,0}&=U_{p,O}^{p-1}-V_{p,O}^{p-1},\\
 C_{p,q}&=V_{p,O}^{p-1}e_{q,c_p}(q^{p-1}-1)
       &&(q\in P\setminus(O\cup\{p\})).
\end{aligned}
\]
If all coefficients vanish, put $T_p(O)=\{0\}$. Otherwise let $b_p$ be their minimum finite $p$-adic valuation and set
\[
 T_p(O)=\left\{\frac{C_{p,0}}{p^{b_p}}+
       \sum_{q\in P\setminus(O\cup\{p\})}\frac{C_{p,q}}{p^{b_p}}z_q^2
       \pmod p:\ z_q\in\mathbb F_p^\times\right\}.
\]
Adjoin to $O$ every remaining prime $p$ for which $0\notin T_p(O)$, and repeat. Every adjoined prime is ordinary, and there are at most $|P|$ strict-update rounds. If at any stage the labels $\{c_p:p\in P\setminus O\}$ have at most one element, then $s=s_a$.

The finite test is equivalent to a unit zero of its scalar logarithm equation. Passing a test is not asserted sufficient for a cuspidal localization. Stabilization with several labels leaves recognition undecided by this procedure. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~7.31 and Theorem~7.33, pp.~120--122]{NilMilneANT}.} \begin{proof} Let \(p\) be odd and write \(\log_p\) for the logarithm on
\(\mathbb Q_p^\times\) normalized to vanish on \(p\) and on roots of
unity. For \(u\in1+p\mathbb Z_p\), its convergent series gives
\[
 v_p(\log_p u)=v_p(u-1),\qquad
 \log_p u\equiv u-1\pmod {p^{v_p(u-1)+1}}
 \quad(u\ne1).
\]
Indeed, for \(j\ge2\) and \(v=v_p(u-1)\ge1\),
\(jv-v_p(j)\ge v+1\); the first term has strictly smaller
valuation than every later term. The same estimate proves convergence
and the congruence. This proof includes the case \(p=3,j=3\).

Fix a stage \(O\) of the stated algorithm. For the contact label at
\(p\), the regular coordinate has exponent \(e_{p,c_p}=0\): it is
\(n_p=0\) at label zero, \(m_p=0\) at label one, and
\(n_p-m_p=0\) at infinity. Therefore
\[
 R=R_{p,O}=2^{d_{c_p}}\prod_{q\in O}q^{e_{q,c_p}}=U/V
\]
is a positive rational \(p\)-adic unit, with coprime positive integers
\(U,V\) both prime to \(p\). Set \(J=P\setminus(O\cup\{p\})\).
The necessary regular-coordinate equation from the stated contact
theorem is exactly
\begin{equation}
 L_0+\sum_{q\in J}L_q z_q^2=0,\qquad z_q\in\mathbb Z_p^\times,
 \quad
 L_0=\log_p R,\quad L_q=e_{q,c_p}\log_p q.
\label{eq-c2-rational-test-1}
\end{equation}
Here \(h=1\) or \(3\) forces the common multiplier coset to be a
square coset at this odd physical prime, even when \(O\) is empty.
At primes in \(O\), the multiplier is one. No equation involving the
other Tate coordinate is being asserted sufficient for a cusp.

Multiply \eqref{eq-c2-rational-test-1} by the unit \(\eta=(p-1)V^{p-1}\), and put
\(A_i=\eta L_i\). With the rational integer coefficients of the
target statement one obtains
\[
 \begin{aligned}
 A_0&=V^{p-1}\log_p\bigl((U/V)^{p-1}\bigr),\\
 C_0&=U^{p-1}-V^{p-1},\\
 A_q&=V^{p-1}e_{q,c_p}\log_p(q^{p-1}),\\
 C_q&=V^{p-1}e_{q,c_p}(q^{p-1}-1).
 \end{aligned}
\]
For every nonzero coefficient, the logarithm estimate shows
\begin{equation}
 v_p(A_i)=v_p(C_i),\qquad
 A_i\equiv C_i\pmod {p^{v_p(C_i)+1}}.
\label{eq-c2-rational-test-2}
\end{equation}
The statement for \(A_q\) remains valid for negative integer
\(e_{q,c_p}\): multiplication changes the valuation by its
nonnegative integer \(p\)-adic valuation. A zero exponent gives
two zero coefficients. For the constant coefficient,
\(C_0=0\) means \(U^{p-1}=V^{p-1}\); positivity and coprimality
give \(U=V=1\), hence \(A_0=0\). Conversely, a rational positive
unit with zero logarithm is a rational root of unity, so is one.
For a rational prime \(q\ne p\), \(\log_p q\ne0\), since otherwise
\(q^{p-1}=1\). Thus the vanishing patterns of all \(A_i\) and
\(C_i\) agree exactly.

If all coefficients vanish, \eqref{eq-c2-rational-test-1} holds for every tuple of units and
the specified test set is \(\{0\}\). This also covers an empty
variable set. Otherwise let \(b=\min_i v_p(C_i)\), ignoring zeros.
All coefficients divided by \(p^b\) are integral and at least one
is a unit. Equation \eqref{eq-c2-rational-test-2} gives the polynomial over the residue field
\begin{equation}
 \overline{p^{-b}\left(A_0+\sum A_q z_q^2\right)}
 =\overline{C_0/p^b}+\sum\overline{C_q/p^b}\,\overline z_q^2.
\label{eq-c2-rational-test-3}
\end{equation}
This is precisely the test set \(T_p(O)\) when the variables range
over \(\mathbb F_p^\times\).

A unit solution of \eqref{eq-c2-rational-test-1} therefore gives \(0\in T_p(O)\).
Conversely suppose \(0\in T_p(O)\) and choose a residue solution.
At least one variable coefficient \(A_{q_0}/p^b\) must be a unit.
Otherwise all variable coefficients reduce to zero and the
constant coefficient, necessarily a unit, makes a solution of \eqref{eq-c2-rational-test-3}
impossible. The partial derivative with respect to \(z_{q_0}\) is
\[
       2(A_{q_0}/p^b)z_{q_0},
\]
which is a unit. Fix arbitrary unit lifts of all other variables
and apply the one-variable simple-root Hensel argument \citep[Proposition~7.31 and Theorem~7.33, pp.~120--122]{NilMilneANT} to lift
\(z_{q_0}\). For completeness, if \(f(z_j)\equiv0\pmod {p^j}\)
and \(f'(z_j)\) is a unit, choose the unique \(a\bmod p\) such
that \(z_{j+1}=z_j+p^j a\) satisfies
\(f(z_{j+1})\equiv0\pmod {p^{j+1}}\). The sequence is Cauchy,
retains its nonzero residue, and its limit solves \eqref{eq-c2-rational-test-1}. Thus
\begin{equation}
 0\in T_p(O)\quad\Longleftrightarrow\quad
 \text{\eqref{eq-c2-rational-test-1} has a unit solution over }\mathbb Z_p.
\label{eq-c2-rational-test-4}
\end{equation}

The current set \(O\) is sound initially. If \(p\) were a cusp at
the next stage, Theorem~\ref{thm-legendre-all-contact} would supply the unit
solution \eqref{eq-c2-rational-test-1}. By \eqref{eq-c2-rational-test-4}, a failed finite test rules out that cusp and
proves that \(p\) is ordinary. Simultaneous updates are sound
because each uses only the already verified old set \(O\).
Induction proves soundness at every stage. A strict update adds
at least one member of the finite set \(P\), so there are at most
\(|P|\) strict-update rounds. When at most one contact label
remains, the recognition implication of Theorem~\ref{thm-legendre-all-contact} gives \(s=s_a\). If several labels remain at stabilization,
neither \eqref{eq-c2-rational-test-4} nor this proof supplies a cusp, a section, or point
recognition. This proves every assertion at the target's scope.

\end{proof}

\section{Exact completed coordinates and coefficient rigidity}
\label{sec-c2-completed-coordinates}

The methods are Kummer theory, Chebotarev detection with the
Grunwald--Wang exception retained, and Poitou--Tate duality.
The full compatible power tower removes the exceptional finite-level
class; the restricted product and its reciprocity pairing then describe
the exact global image.

For a field $k$ of characteristic zero, put
$\widehat{k^\times}=\varprojlim_N k^\times/k^{\times N}$.
This completion is taken with respect to power subgroups. In particular,
$\widehat{\mathbb Q^\times}$ need not be compact. For a finite prime $p$,
write $\kappa_p$ for the ordinary Kummer map into
$\widehat{\mathbb Q_p^\times}$.

\begin{proposition}[Detection in the full power tower]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-completed-power-detection}\ignorespaces
Let $k$ be a number field and $C\in\widehat{k^\times}$. If for every
$N\geq1$ the class $C_N$ becomes trivial in
$k_v^\times/k_v^{\times N}$ outside a finite set of finite places, then
$C=1$. More strongly, if $C\ne1$, there are a finite Galois extension
$L/k$ and a nonempty conjugacy class in $\operatorname{Gal}(L/k)$ such
that $C$ is nontrivial at every unramified place in that class, apart
from finitely many places.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~8.31]{sel-MilneANT}; \citet[I, Example~4.11(ii), pp.~57--58]{sel-Milne}; \citet[Theorem~5.9, p.~88]{sel-MilneANT}.} \begin{proof} We give the power-tower argument, including the exceptional dyadic step.
Fix $N=\ell^r$, choose $b\in k^\times$ representing $C_N$, and set
$F=k(\mu_N,b^{1/N})$. If the Kummer group
$\operatorname{Gal}(F/k(\mu_N))$ is nontrivial, a nonidentity member acts
on the roots of $X^N-b$ by a nontrivial translation and fixes none.
Its conjugacy class gives, by Chebotarev, a nonempty positive-density
set of places where the polynomial has no local root. We use the
usual root/Frobenius correspondence away from the discriminant and
the primes dividing $Nb$; see \cite[Theorem~8.31]{sel-MilneANT}.
Thus under the hypothesis a root belongs to $k(\mu_N)$.

Put $\Gamma=\operatorname{Gal}(k(\mu_N)/k)$ and let
$c\in H^1(\Gamma,\mu_N)$ be the resulting Kummer cocycle. Every element
of $\Gamma$ must fix some root, for otherwise its conjugacy class in
the splitting field again gives nontrivial local classes on a
positive-density set. Equivalently, $c$ restricts to zero on every
cyclic subgroup. For odd $\ell$, the group $\Gamma$ is cyclic and hence
$c=0$. For $\ell=2$, the subgroup
$\Gamma_0=\Gamma\cap(1+4\mathbb Z/2^r)$ is cyclic with index at most
two. Inflation--restriction, applied after the zero restriction to
$\Gamma_0$, makes $c$ an inflated class from a group of order at most
two. Such a positive-degree cohomology class is annihilated by two
(restriction followed by corestriction is multiplication by the
group order). The cases $r=1,2$ are already cyclic. Consequently
$C^2=1$ in the full completion. For comparison, take a cofinite
set $S$ containing the archimedean places and those above $N$.
For classes in $H^1(G_S,\mu_N)$, the kernel of localization at
all places of $S$ has order at most two by \cite[I, Example~4.11(ii), pp.~57--58]{sel-Milne}.

The quotient $k^\times/\mu(k)$ is free abelian. Dirichlet's unit
theorem is used in the form of \citep[Theorem~5.9, p.~88]{sel-MilneANT}.
Indeed the unit group
modulo roots of unity is free of finite rank, the group of principal
divisors is a subgroup of a free divisor group, and the resulting
extension splits. The power completion of a free abelian group is
torsion-free: its coordinate maps embed it into a product of copies
of $\widehat{\mathbb Z}$. Thus $C^2=1$ implies $C\in\{1,-1\}$.
Choose $r$ for which $\mu_{2^r}\subset k$ but
$\mu_{2^{r+1}}\not\subset k$. Every root of $X^{2^r}+1$ is a primitive
$2^{r+1}$st root of unity; a nonidentity automorphism of the latter
cyclotomic extension fixes none of them. Chebotarev detects $-1$ at
this level. Therefore $C=1$.

The stronger conclusion follows by the same alternatives. If no
finite-level root action has a fixed-point-free element, the preceding
argument forces $C=1$. Hence a nontrivial $C$ has such an element at
some level; its class supplies the asserted single Chebotarev set.
\end{proof}

Over $\mathbb Q$ the exponent-two bound has a short proof
\cite[D.25]{IIIB149Push}. For any $N$, the first Chebotarev
argument places an $N$th root of $b$ in $\mathbb Q(\mu_N)$.
Multiplying by a $2N$th root of unity puts
$r=|b|^{1/N}$ in $\mathbb Q(\mu_{2N})$. Its field is Galois
over $\mathbb Q$, since the cyclotomic group is abelian,
and lies in $\mathbb R$. Every conjugate of $r$ is therefore
$r$ or $-r$. Hence $r^2\in\mathbb Q$ and $b^2=(r^2)^N$.
This gives $C^2=1$ before the final test of the sign.

\begin{lemma}[Completed units with trivial residues]
\leavevmode\clubpenalty=10000\relax\label{lem-legendre-completed-s-units}\ignorespaces
Let $S$ contain the infinite places of a number field $k$ and be finite.
If $C\in\widehat{k^\times}$ has completed valuation zero and residue
one at every finite $v\notin S$, then $C=1$.
\end{lemma}
\begin{proof}
Fix $N$. Outside $S$ and the places whose residue characteristic divides
$N$, raising to the $N$th power is an automorphism of the principal
unit group. A valuation-zero class with residue one is consequently
trivial modulo $N$th powers at every such place. Apply
Proposition~\ref{prop-legendre-completed-power-detection}. This proof
does not require a separate congruence theorem for global $S$-units.
\end{proof}

\begin{proposition}[Density-one localization]
\leavevmode\clubpenalty=10000\relax\label{prop-puncture-density-input}\ignorespaces
For any set $\mathcal P$ of rational primes of Dirichlet density one,
the map
\[
 \widehat{\mathbb Q^\times}\longrightarrow
       \prod_{p\in\mathcal P}\widehat{\mathbb Q_p^\times}
\]
is injective. Every nontrivial class is detected on a nonempty
Chebotarev conjugacy class, with only finitely many exceptions.
Let $S\subset\mathbb Q$ be finite and nonempty and let
$U_c\in\widehat{\mathbb Q^\times}$ have ordinary local centers
$x_p\in\mathbb Q_p\setminus S$ with
$(U_c)_p=\kappa_p(x_p-c)$. If $x_p=R\in\mathbb Q\setminus S$ on a
density-one set, then $U_c=[R-c]$ for every $c$ and $x_p=R$ at every
finite prime. At the real place the completed tuple determines the
component containing $R$, rather than its exact real coordinate.
\end{proposition}
\begin{proof}
A nonempty Chebotarev set has positive density, so it cannot be
disjoint from a density-one set after removal of finitely many primes.
Apply the preceding detection proposition to $U_c/[R-c]$. The local
ordinary Kummer map is injective: the valuation detects the infinite
cyclic factor and the power subgroups separate points in the compact
unit group. One coordinate therefore gives $x_p-c=R-c$ at every finite
prime. Real power completion records exactly the signs of $x-c$.
\end{proof}

\begin{proposition}[The exact completed local image]
\leavevmode\clubpenalty=10000\relax\label{prop-puncture-completion-image}\ignorespaces
Both maps
\[
 \mathbb Q^\times/\mathbb Q^{\times N}\longrightarrow
 \prod_{p<\infty}\mathbb Q_p^\times/\mathbb Q_p^{\times N},\qquad
 \widehat{\mathbb Q^\times}\longrightarrow
 \prod_{p<\infty}\widehat{\mathbb Q_p^\times}
\]
are injective. A fixed tuple $(\epsilon,(b_p))$, with
$\epsilon\in\{\pm1\}$ and $b_p\in\widehat{\mathbb Q_p^\times}$,
is in the diagonal completed image if and only if at every $N$ one
rational class $[a_N]_N$ matches all the prescribed finite local
classes and, for even $N$, the real sign. Every such class is unique, and the
classes at different exponents are automatically compatible.

Equivalently, at every $N$ the local tuple must belong to
\[
 \mathbb P_N^1=\prod_v' H^1(\mathbb Q_v,\mu_N)
\]
relative to unramified classes at $p\nmid N$, and it must satisfy
\[
 \sum_v\operatorname{inv}_v(b_{v,N}\cup\chi_v)=0
       \quad\text{for all }\chi\in H^1(\mathbb Q,\mathbb Z/N).
\]
If each $b_p$ is an ordinary nonzero number, put $e_p=v_p(b_p)$.
The restricted-product condition is
\[
 \text{for every }N,\quad N\mid e_p\text{ for almost all }p.
\]
Under it the products
\[
 U_q=\epsilon q^{e_q}\prod_{p\ne q}p^{e_p}\in\mathbb Q_q^\times
\]
converge, and the exact image criterion is $b_q=U_q$ for every $q$.
Without a prescribed real sign there is at most one possible global
sign, determined by the finite-place tuple.
\end{proposition} \sourcecredit{The inputs are \citet[I, Theorem~4.10(b), pp.~56--57]{sel-Milne}.} \begin{proof} If a rational $a$ is an $N$th power locally at every finite prime,
then every valuation of $a$ is divisible by $N$. Hence
$a=\epsilon u^N$ for a rational $u$ and a sign $\epsilon$. For odd $N$
the sign is itself an $N$th power. For even $N$, the sign $-1$ is not
a square in $\mathbb Q_3$, so $\epsilon=1$. This proves the first
injection and hence its inverse-limit version. If $N\mid M$, the
reduction of a finite all-place matching class at $M$ is the unique
matching class at $N$. These classes define the required completion,
with no appeal to compactness of the global power quotient.

The stated restricted-product and orthogonality criterion is exactly
the middle exactness
\[
 H^1(\mathbb Q,\mu_N)\longrightarrow\mathbb P_N^1
 \longrightarrow H^1(\mathbb Q,\mathbb Z/N)^\vee
\]
of Poitou--Tate duality, with all places included
\cite[I, Theorem~4.10(b), pp.~56--57]{sel-Milne}. The convention at
real places uses Tate cohomology, which agrees with ordinary
cohomology in degree one. Applying this finite statement at every
$N$ and the unique compatibility just proved gives the completion
criterion.

For ordinary entries, an unramified Kummer class away from $N$ is
exactly one whose valuation is divisible by $N$. The full power
completion of
$\mathbb Q^\times=\{\pm1\}\times\bigoplus_p p^{\mathbb Z}$
therefore has, in this case, the unique candidate sign and integer
valuation vector displayed above. For fixed $q$ and $j$, the group
$(\mathbb Z/q^j)^\times$ has finite exponent $h$. All but finitely
many $e_p$ are divisible by $h$, so all but finitely many unit factors
in the product are one modulo $q^j$. This proves convergence and
shows that its class is the localization of the candidate. Local
Kummer injectivity makes equality of completed classes equivalent
to the asserted literal equality $b_q=U_q$.
\end{proof}

For the analogue over a number field see
Proposition~\ref{prop:m149-match}. Its finite-level fibers
can be treated without the injectivity used here.
Example~\ref{ex:m149-reciprocity} shows why vanishing of every
character sum does not suffice in the absence of the
restricted-product condition.

\begin{proposition}[Own coefficients and one global coefficient]
\leavevmode\clubpenalty=10000\relax\label{prop-puncture-coefficient-rigidity}\ignorespaces
Let $(A,B)$ be an ordinary completed unit-equation pair and let
$\lambda\in\mathbb Q\setminus\{0,1\}$. Write
$M_\ell=\varprojlim_n\mathbb Q^\times/\mathbb Q^{\times\ell^n}$
and $M_{p,\ell}$ for its local counterpart. At a single physical
prime $p$, equality of both own-coefficient classes in $M_{p,p}$
with $\lambda,1-\lambda$ forces its ordinary center to be $\lambda$.
If these two equalities hold on a density-one set, then
$A=[\lambda]$, $B=[1-\lambda]$, and every ordinary center is
$\lambda$. For this conclusion about the global classes,
ordinariness is required only on the comparison set. If the global
equalities fail, at least one own-coefficient equality fails at each
prime in a nonempty Chebotarev class, apart from finitely many primes.

Under the all-place ordinary hypothesis, the equality of both
\emph{global} classes in $M_\ell$ with the rational pair at any one
fixed coefficient prime $\ell$ already forces the same full global
equalities. Thus a rational ordinary pair cannot be altered only at
a proper collection of global coefficient primes.
\end{proposition}
\begin{proof}
For odd $p$, the kernel of
$\mathbb Q_p^\times\to M_{p,p}$ is $\mu_{p-1}$; at two the kernel is
trivial. Thus the own-coefficient equalities give
$x=\zeta\lambda$ and $1-x=\eta(1-\lambda)$ with roots of unity.
These are algebraic numbers. In a complex embedding, squaring the
absolute value of $\lambda\zeta+(1-\lambda)\eta=1$ gives
\[
 2\lambda(1-\lambda)
       \bigl(\operatorname{Re}(\zeta\overline\eta)-1\bigr)=0.
\]
Hence $\zeta=\eta$, and the original equation gives both equal to
one. Density-one detection now applies to the two global quotients.
If one is nontrivial, choose its Chebotarev detection set. At any
ordinary point in that set, the own-coefficient equalities would,
by what we have just proved, contradict that detection.

For the fixed global coefficient, ordinariness makes every completed
valuation of $A$ and $B$ an ordinary integer. Equality in
$\mathbb Z_\ell$ forces these integers to equal respectively
$v_p(\lambda)$ and $v_p(1-\lambda)$ at every prime. The decomposition
of $\mathbb Q^\times$ used above shows
$A=\epsilon\lambda$, $B=\eta(1-\lambda)$ for signs
$\epsilon,\eta$. Injectivity of local ordinary Kummer maps gives
$x_p=\epsilon\lambda$ and $1-x_p=\eta(1-\lambda)$. Among the four
sign pairs only $(1,1)$ satisfies this equation: the other three
would force $\lambda=0$, $\lambda=1$, or $1=-1$. This proves the
claim. Finally, the Chinese remainder theorem on finite exponent
quotients identifies the full completion with the product of its
prime-primary completions, which gives the last formulation.
\end{proof}

\paragraph{A finite-level warning.}
The classical example is \citet[VIII, Exercise~1.3, p.~229]{sel-MilneCFT}.
The density statement uses the full compatible tower. The rational
number $16$ has an eighth root in every odd completion.
At an odd prime at least one of $2,-2,-1$ is a square.
Accordingly one of $\sqrt2$, $\sqrt{-2}$ and $1+i$ gives
such a root. Equivalently, for $p\equiv3,5,7\bmod 8$ the eighth
powers in $\mathbb F_p^\times$ are the squares, fourth powers
and squares, respectively, and for $p\equiv1\bmod 8$ one can
take a square root of $2$. Each nonzero root lifts by Hensel's
lemma \cite[D.25]{IIIB149Push}. But $v_2(16)=4$, so there is
no rational eighth root. The preceding detection argument
requires compatibility across the whole tower.

\section{The two-three unit equation}
The methods are coprimality after clearing denominators, elementary
congruences for powers of two and three, and exact rational invariants.

\begin{proposition}[The complete rational two-three unit list]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-six-units}\ignorespaces
The set $U(\Z[1/6])$ is the disjoint union of the following four orbits:
\[
\begin{array}{c|l}
2&-1,\ 1/2,\ 2\\
3&-2,\ -1/2,\ 1/3,\ 2/3,\ 3/2,\ 3\\
4&-3,\ -1/3,\ 1/4,\ 3/4,\ 4/3,\ 4\\
9&-8,\ -1/8,\ 1/9,\ 8/9,\ 9/8,\ 9.
\end{array}
\]
The corresponding $j$-invariants and their valuations are
\[
\begin{array}{c|r|r|r}
\text{representative}&j&v_2(j)&v_3(j)\\\hline
2&1728&6&3\\
3&21952/9&6&-2\\
4&35152/9&4&-2\\
9&1556068/81&2&-4.
\end{array}
\]
Consequently eighteen parameters have nonintegral $j$ at three. No parameter has nonintegral $j$ at two or at any prime outside $\{2,3\}$.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~1.1 and Section~3.5, arXiv v2 pp.~5--6 and 32]{sel-BestEtAl2024}.} \begin{proof} The complete unit list is also stated by
\citet[Proposition~1.1 and Section~3.5, arXiv v2 pp.~5--6 and 32]{sel-BestEtAl2024}.
We give the elementary argument in this special case.
Write $x=a/c$ in lowest terms, with $c>0$, and put $b=c-a$.
The nonzero integers $a,b,c$ are pairwise coprime, and each has no prime divisors outside $\{2,3\}$.
By changing signs and permuting the three absolute values, obtain positive pairwise coprime integers $A+B=C$ with the same property. These operations correspond to the six cross-ratio transformations.
At least one of $A,B,C$ is one: otherwise each would be divisible by either two or three and two of them would have a common prime divisor. Since $C$ is the largest, assume $A=1$.

If $B=1$, the triple is $(1,1,2)$. Otherwise $B$ and $C$ are nontrivial coprime smooth numbers, hence powers of different primes. We must solve $|2^a-3^b|=1$ with $a,b\ge1$.
For $2^a=3^b+1$, the case $a\ge3$ is impossible modulo eight; the sole solution is $(a,b)=(2,1)$.
For $3^b=2^a+1$, if $b$ is odd, reduction modulo eight gives $a=1$ and $b=1$. If $b=2d$ is even, then
\[
(3^d-1)(3^d+1)=2^a.
\]
Both factors are powers of two, are even, and differ by two. They are therefore two and four, giving $(a,b)=(3,2)$.
The four triples are exactly $(1,1,2)$, $(1,2,3)$, $(1,3,4)$ and $(1,8,9)$, and give the displayed orbits.

Substitution into the displayed formula for $j$ gives the table. The values are invariant on each orbit by direct substitution under $x\mapsto1-x$ and $x\mapsto1/x$. The three nonharmonic orbits each have six elements, which gives eighteen parameters rather than three.
\end{proof}

The same list occurs as a local locus in a different problem.
For every auxiliary prime $5\le p<10000$, L\"udtke
\cite[Theorem~6.2 and Corollary~6.3, p.~23]{IIIBLudtkeSix}
computes the refined Chabauty--Kim locus in depth four for
$S=\{2,3\}$ and obtains precisely $U(\Z[1/6])$. For the
refinement $(1,0)$ the survivors are $-3,-1,3,9$. At $p=5$,
for example, the depth-four determinant eliminates the extra
depth-two candidates in this refinement
\cite[pp.~21--22]{IIIBLudtkeSix}. In particular $2$ is discarded
there even though it belongs to the full list. The question below
is how to distinguish the rational parameters once the list
is known.

\begin{proposition}[Ordered squareclasses separate the list]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-six-squareclasses}\ignorespaces
The ordered squareclass pair $([x]_2,[1-x]_2)$ is injective on $U(\Z[1/6])$.
Represent each squareclass by one of $\pm1,\pm2,\pm3,\pm6$. The complete table is as follows.
\[
\begin{array}{r|rr|r|rr}
x&[x]_2&[1-x]_2&x&[x]_2&[1-x]_2\\\hline
-8&-2&1&-3&-3&1\\
-2&-2&3&-1&-1&2\\
-1/2&-2&6&-1/3&-3&3\\
-1/8&-2&2&1/9&1&2\\
1/4&1&3&1/3&3&6\\
1/2&2&2&2/3&6&3\\
3/4&3&1&8/9&2&1\\
9/8&2&-2&4/3&3&-3\\
3/2&6&-2&2&2&-1\\
3&3&-2&4&1&-3\\
9&1&-2&&&
\end{array}
\]
\end{proposition}
\begin{proof}
For each rational $\{2,3\}$-unit, remove the even powers of two and three from its numerator and denominator, retaining its sign. This gives the two entries in each row. Inspection of the finite table shows that no ordered pair is repeated. The elementary enumeration in Proposition~\ref{prop-legendre-six-units} proves that the table is exhaustive.
\end{proof}

\section{Logarithmic recognition tests and explicit parameters}
\label{sec-logarithmic-tests}

Every section in this section is noncuspidal and Selmer, with an
ordered integral realization as in Theorem~\ref{thm-sel-realization}.
We use the exact finite support, contact labels and common multiplier
of Proposition~\ref{prop-legendre-ordinary-support} and
Theorem~\ref{thm-legendre-all-contact}. In particular an ordinary
bad-place center equals the realized parameter, and its corresponding
completed contact exponent becomes one at every coefficient prime.
The final recognition step uses Stix's finite-support criterion
\cite[Section~3, Corollary~5]{StixBirational2015}, through the already proved
two-omitted-cusps argument. Recognition once only one cusp label remains follows from
Proposition~\ref{prop-sel-two-omitted}, followed by uniqueness in
Theorem~\ref{thm-sel-realization}.

\begin{proposition}[The height-two branch]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-dyadic-pair}\ignorespaces
Let $a=4v$ be a nonzero even integer with $v$ odd. In an ordered
realization at $a$, the dyadic valuation pair is $(2,0)$ if any
one of the following holds: the full congruence sections are
$H$-conjugate; $v\equiv1$ or $3\pmod8$; or $a\equiv0$ or $1\pmod9$.
No restriction on the determinant of the initially chosen
intertwiner is imposed.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Section~3, Corollary~5]{StixBirational2015}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
Proposition~\ref{prop-legendre-dyadic-range} leaves
$(2,0),(0,2),(-2,-2)$ and makes every odd component of the
multiplier square. Under full $H$-conjugacy the separate mod-eight
meridian characters in
Proposition~\ref{prop-legendre-congruence-abelianization} already
fix the pair. For $v\equiv1,3\pmod8$, the realized ordered unit
squareclasses are $(v,5)$. A contact-one point has first unit
class five. An infinity point with first unit class $v$ has second
unit class $4-v$, respectively three or one. Both alternatives
are impossible.

It remains to consider $a\equiv0,1\pmod9$. Suppose the pair is
$(d_A,d_B)=(0,2)$ or $(-2,-2)$. The exact global coordinates are
\[
 A=\operatorname{sgn}(a)2^{d_A}\prod_{r\mid a, r\ \text{odd}}r^{\alpha_r},
 \qquad
 B=\operatorname{sgn}(1-a)2^{d_B}\prod_{q\mid1-a}q^{\beta_q}.
\]
The quotients $\alpha_{r,3}/v_r(a)$ and
$\beta_{q,3}/v_q(1-a)$ are square units, including ordinary values
one. Since every square unit is one modulo three,
\[
 \sum_r\alpha_{r,3}\log_3r\equiv\log_3(a/4),\qquad
 \sum_q\beta_{q,3}\log_3q\equiv\log_3(1-a)\pmod9.
\]
Here $\log_3(3)=0$ and all other prime logarithms belong to
$3\mathbb Z_3$, so the weighted congruences retain every contact
order. A label-one cusp at three when $a\equiv1\pmod9$ would
give $0\equiv(d_A-2)\log_3(2)\pmod9$; a label-zero cusp when
$a\equiv0\pmod9$ would give $0\equiv d_B\log_3(2)\pmod9$.
Both contradict $\log_3(2)\equiv6\pmod9$ and the two alternative
pairs. Therefore three is ordinary and potentially multiplicative.
Proposition~\ref{prop-legendre-ordinary-multiplier} now makes the
multiplier square at two as well.

A square multiplier allows scalar rescaling of each integral
intertwiner to determinant one. At two the ordered condition
makes the matrix the identity modulo two; its diagonal entries
are equal modulo four because its determinant is one. Changing
the scalar sign makes both one modulo four. Thus the rescaled
matrix belongs to $H_2$, and the odd matrices belong to
$\operatorname{SL}_2(\mathbb Z_\ell)$. These are exactly the
factors of $H$ calculated in the proof of
Proposition~\ref{prop-legendre-congruence-abelianization}.
The separate mod-eight characters exclude both alternative pairs.
\end{proof}

\begin{proposition}[A diagonal unit-square test]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-square-form}\ignorespaces
Let $\lambda\in2\mathbb Z\setminus\{0\}$ and put $k=v_2(\lambda)$,
$|1-\lambda|=\prod_{q\in Q}q^{e_q}$. Let $P$ consist of the odd
prime divisors of $\lambda$, together with two if $k\ge5$.
When $k=2$, assume one of the conditions of
Proposition~\ref{prop-legendre-dyadic-pair}; no extra condition is
needed otherwise. A label-zero cusp at $p\in P$ forces a zero
with all coordinates units of
\[
 Q_p(Z)=\sum_{q\in Q}e_q\log_p(q)Z_q^2.
\]
If each of these forms has no such zero, then $s=s_\lambda$.
Define
\[
 w_{p,q}=\begin{cases}
 v_p(e_q)+v_p(q^{p-1}-1),&p\ne2,\\
 v_2(e_q)+v_2(q^2-1)-1,&p=2,
 \end{cases}\qquad d_p=\min_q w_{p,q}.
\]
For odd $p$, the exact finite test is
\[
 0\in\left\{\sum_q
       \frac{e_q(q^{p-1}-1)}{p^{d_p}}z_q^2\bmod p:
                           z_q\in\mathbb F_p^\times\right\}.
\]
At two the exact test is $k\ge d_2+3$. For two terms, the criterion
is equivalently equality of their weights and
$-e_{q_1}\log_p(q_1)/(e_{q_2}\log_p(q_2))\in(\mathbb Z_p^\times)^2$.
At odd $p$ the unit ratio is tested modulo $p$; at two its residue
must be one modulo eight. The parameter $34$ is recognized without
a multiplier restriction.
\end{proposition}
\begin{proof}
The contact calculation gives no infinity cusps, and the dyadic
range, with the preceding branch proposition when needed, gives
$v_2(B)=0$. Thus
$B=\operatorname{sgn}(1-\lambda)\prod_q q^{\beta_q}$.
Use the same global multiplier $\Delta_\ell$ at every physical
place. The paired integral Tate comparisons give
\[
 \beta_{q,\ell}/e_q=a_{q,\ell}^2/\Delta_\ell,
                      \qquad a_{q,\ell}\in\mathbb Z_\ell^\times.
\]
This includes ordinary places, where the ratio is one. At a
label-zero cusp the regular coordinate is $B_p=1$. Taking its
coefficient-$p$ logarithm and multiplying by $\Delta_p$ gives
the asserted unit zero. This argument retains the common multiplier;
it does not assume that each separate exponent ratio is square.

The logarithm identities
\[
 v_p(\log_pq)=v_p(q^{p-1}-1)\ (p\ne2),\qquad
 v_2(\log_2q)=v_2(q^2-1)-1
\]
give the weights. At odd $p$, division by $p^{d_p}$ makes the
coefficients integral with at least one unit, and their reductions
are the displayed coefficients times the same unit $(p-1)^{-1}$.
A unit zero therefore reduces to a zero in the finite set.
Conversely at a reduced zero, the derivative in any variable with
unit coefficient is a unit. Fix the other variables and apply
simple-root Hensel lifting. At two, unit squares are exactly
$1+8\mathbb Z_2$, so the form takes zero on units precisely when
its coefficient sum is divisible by $2^{d_2+3}$. Necessity is
reduction modulo eight after normalization. For sufficiency, hold
all but a minimal-coefficient variable equal to one and vary its
square over $1+8\mathbb Z_2$. The coefficient sum is
$\log_2|1-\lambda|$ of valuation $k$, since the dyadic test occurs
only for $k\ge5$. This proves its exact form.
With two variables, division gives the square-ratio test.

If all tests exclude zero, every remaining cusp has label one,
so the recognition criterion stated at the start applies. At
$\lambda=34$, the only zero-label prime is seventeen and
$Q=\{3,11\}$. The normalized coefficients are $10,9$ modulo
seventeen, giving a required square $-10/9=14$, which is a
nonsquare. This proves the final example.
\end{proof}

\begin{proposition}[A unique logarithmic minimum]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-log-minimum}\ignorespaces
In the preceding setting with positive $\lambda$, if the minimum
of $w_{p,q}$ is unique for every $p\in P$, then $s=s_\lambda$.
This recognizes $\lambda=191^{2j+1}+1$ and
$\lambda=3^{2j+1}+1$ for every $j\ge0$, as well as $88$ and $120$,
with arbitrary ordered integral comparisons.
\end{proposition}
\begin{proof}
A nonarchimedean sum with a unique summand of least valuation
cannot vanish; all variables in the form are units.
For the two families $Q$ is a singleton. Their dyadic heights are
respectively six and two. In the latter family $\lambda=4$ has
$\lambda/4=1$, and all later members are one modulo nine, so the
height-two branch is fixed. For $88$, the weights at eleven for
$q=3,29$ are respectively two and one. For $120$, the weights for
$q=7,17$ are $(1,2)$ at three and $(2,1)$ at five. These follow
from $7^2-1=48$, $17^2-1=288$, $7^4-1=2400$ and
$17^4-1=83520$; the eleven-adic quotients are computed directly.
Both examples have height three.
\end{proof}

\begin{proposition}[A prime-power odd neighbor]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-prime-power-neighbour}\ignorespaces
If the odd integer among $\lambda,\lambda-1$ is a power of one odd
prime and the dyadic valuation of the even integer is odd, an
ordered realization at the integer $\lambda>1$ is recognized.
In particular this holds for $10,11,14,18,19,23,24,25,26,27,30,31$.
\end{proposition}
\begin{proof}
The ordered squareclasses force the dyadic regular coordinate of
the even member to have valuation zero and exclude an infinity
cusp: at an ordinary dyadic point a negative valuation would make
both valuations equal, contrary to their unequal parity. At a
cusp the same parities exclude the two wrong labels. The coordinate
belonging to the odd member is consequently exactly
$\epsilon q^\beta$, with $\beta\in n\widehat{\mathbb Z}^{\times}$
for the positive contact order $n$ at $q$. There are no infinity
cusps. A cusp of the other label, at $p\ne q$, makes this regular
coordinate one and hence forces $\beta_p\log_p(q)=0$. The
logarithm is nonzero, since a positive rational prime cannot be a
local root of unity. This contradicts
$\beta_p\in n\mathbb Z_p^\times$. Only one cusp label remains.
The listed parameters satisfy the hypotheses by direct
factorization.
\end{proof}

\begin{corollary}[Every power of three plus one]
\leavevmode\clubpenalty=10000\relax\label{cor-legendre-three-powers}\ignorespaces
Every $3^n+1$, $n\ge1$, is recognized from an arbitrary ordered
integral realization.
\end{corollary}
\begin{proof}
Odd $n$ is covered by Proposition~\ref{prop-legendre-log-minimum}.
For even $n$, $3^n+1$ has dyadic valuation one and its odd neighbor
is a power of three, so the preceding proposition applies.
\end{proof}

\begin{proposition}[A coordinate supported only at two]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-dyadic-coordinate}\ignorespaces
In the finite-ramification class of Theorem~\ref{thm-sel-realization},
if either global Kummer coordinate belongs to
$\{\epsilon2^\beta:\epsilon\in\{\pm1\},\ \beta\in\widehat{\mathbb Z}\}$,
the section is a rational point section. Thus every parameter for
which either $\lambda$ or $1-\lambda$ is a signed integral power
of two, including negative powers, and every cross-ratio transform
of such a parameter, is recognized. There is no parity condition
on the exponent and no determinant condition on the ordered comparison.
\end{proposition} \sourcecredit{The inputs are \citet[pp.~73--74]{sel-Gramain1999}.} \begin{proof} At a cusp-zero or cusp-infinity place, if $A=\epsilon2^\beta$, the
actual coefficient-$p$ Tate classes are
$(2\beta_p-8)\kappa_p(2)$ and
$(-2\beta_p-8)\kappa_p(2)$, respectively, by
Proposition~\ref{prop-legendre-cusp-tate}. A rational Tate
realization would put its Tate class on this rational Kummer line,
contrary to Lemma~\ref{lem-legendre-rational-tate-line}, whose
human input is the Mahler--Manin theorem of Barr\'e-Sirieix, Diaz,
Gramain and Philibert, stated with its $p$-adic scope by
\citet[pp.~73--74]{sel-Gramain1999}. The same contradiction holds after
the common finite splitting extension. The comparison preserves
the unique cyclotomic filtration and compares the full extension
classes at the coefficient prime itself. Thus only cusp one
remains. If $B$ has the asserted form, only cusp zero remains.
The recognition criterion applies.

If $\lambda=\epsilon2^m$, its odd valuations vanish. At every odd
bad place Proposition~\ref{prop-legendre-ordinary-support} gives
label one and zero valuation of $A$; at every other odd place
ordinary integrality gives the same. The sign and valuation
description of the global completion therefore puts $A$ in the
asserted subgroup. Exchange the coordinates for $1-\lambda$.
The actual maps $t\mapsto1-t$ and $t\mapsto1/t$ preserve ordered
integral realization after, respectively, the common twists by
$-1$ and by $t$. The latter has the same squareclass on the section
and at its realized point by
Proposition~\ref{prop-legendre-four-torsion}. Applying the result
after either map and then its inverse proves cross-ratio transport.
\end{proof}

\begin{proposition}[The parameters six and seven]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-six-seven}\ignorespaces
An ordered realization at $6$ or $7$ is recognized; hence this
holds for all integral parameters from two through nine.
\end{proposition}
\begin{proof}
Both parameters satisfy
Proposition~\ref{prop-legendre-prime-power-neighbour}: their odd
members are $5$ and $7$ and their even member has height one.
The remaining parameters have at most one potentially
multiplicative prime, so Theorem~\ref{thm-sel-realization} applies.
\end{proof}

\begin{corollary}[The integral parameters through thirty-one]
\leavevmode\clubpenalty=10000\relax\label{cor-legendre-through-31}\ignorespaces
Every ordered realization at an integer $2\le\lambda\le31$ is
recognized.
\end{corollary}
\begin{proof}
The preceding results leave
$12,13,15,16,17,20,21,22,28,29$.
The signed-power-of-two result covers $16,17$.
For $12,28$, the odd neighbor is a power of $11,3$, respectively,
and the height-two branch is fixed by $12/4=3$ and
$28\equiv1\pmod9$. For $29$, apply the same argument to
$1-29=-28$, whose quotient by four is one modulo eight and whose
odd complement is $29$. A singleton $Q$ makes the diagonal form
nonzero on units in all three cases.

For $13,20$, height two is ordinary and every odd component of the
comparison multiplier is square. Each contact quotient is consequently
one modulo three; it is also odd, hence one modulo six. At the good
place seven the two global coordinates are units whose sum is one.
For $13$ their reductions are
$2^{d_A}13-2^{d_B}3$, and for $20$ they are
$2^{d_A}5-2^{d_B}19$.
For the three possible dyadic pairs $(2,0),(0,2),(-2,-2)$, these
sums are respectively $(0,1,6)$ and $(1,6,0)$ modulo seven.
Thus the actual pairs are $(0,2)$ for $13$ and $(2,0)$ for $20$.
After exchanging the two coordinates for $13$, the even parameter
is $-12$. Its regular coordinate is supported only at thirteen;
for $20$ the regular coordinate is supported only at nineteen.
The proof of the diagonal test now applies with the dyadic branch
already established, and its single nonzero logarithm excludes
the opposite cusp label at three and five, respectively.

For $15$, exchange the coordinates to use the parameter $-14$.
Its dyadic height is one, its only zero-label candidate is seven,
and its odd complement is $15=3\cdot5$.
Both logarithmic weights at seven are one and both normalized
coefficients are six modulo seven. A unit zero would make $-1$
a square modulo seven, which it is not. For $21$, use $1-21=-20$;
its height-two branch is fixed by $-20/4\equiv3\pmod8$, and at
five the weights for $3,7$ are one and two. For $22$, at eleven
the weights for $3,7$ are two and one. A unique minimum proves
both cases. This exhausts the remaining list.
\end{proof}

\chapter{Local constancy and boundary characters}
\label{ch:local-constancy-boundary}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited. Chapter~\tref{ch:ordinary-kummer-tests} found the obstruction to giving an ordinary
tuple a coordinate at one more puncture. Here the setting is fixed once and for all: an \emph{old cover}
\(C_N\colon T-c_i=a_iX_i^N\) of the line punctured at \(c_1,\dots,c_k\), with \(4\mid N\); a \emph{new puncture}
\(c\); and, for each character \(\chi\) of the common field \(B_N\), the class \((T-c,\chi)\) in the Brauer
group. The question is whether this class takes the same value at all local points, so that the obstruction is
an element of a Galois group and not a function of the local points.

\rhitem{What it proves.}
Yes at every odd prime and at the real place, for any punctures (Propositions~\tref{prop-puncture-odd-constancy}
and~\tref{prop-puncture-real-constancy}); yes at \(2\) for the two sets of punctures \(\{0,1,\tfrac12\}\) and
\(\{0,1,\tfrac23,-\tfrac13\}\) (Lemma~\tref{lem-puncture-dyadic-constancy}). For these two sets the class
extends to the complete curve, the sum of its local invariants defines an element \(\gamma\) of
\(\operatorname{Gal}(B_N/\mathbb Q)\), and \(\gamma=1\) if and only if some rational coefficient makes the
augmented cover \(T-c=a_cY^N\) soluble at every place, if and only if every finite set of local points of the old
cover can be given the new coordinate (Theorem~\tref{thm-puncture-local-constancy}). This is a Brauer--Manin
obstruction on the Kummer cover. The second half of the chapter is local and concerns the Legendre family. For an
odd prime \(p\) and \(x\in p\mathbb Z_p\), the section of the point \(x\) and the cuspidal section at \(0\) with
tangent parameter \(\Theta_p(x)=16\sqrt{q(x)}\), where \(q\) is the Tate parameter, become conjugate in the full
congruence quotient; their Kummer classes agree modulo \(p^k\) for \(k<v_p(x)\) and differ modulo
\(p^{v_p(x)}\) (Theorem~\tref{thm-legendre-odd-cusp-map}). This is the precise sense in which the Legendre
representations cannot tell a point near a cusp from the cusp. Corollary~\tref{cor-legendre-52} adds
\(\lambda=52\) to the parameters at which \(s=s_\lambda\) is proved.

\rhitem{What it rests on.}
Local and global class field theory \cite{sel-MilneCFT,KedlayaCFT}; the Brauer--Manin obstruction as in Poonen's
book \cite{ThetaPoonen} and in Colliot-Th\'el\`ene and Skorobogatov \cite{sel-CTSkoro2019}; Lenstra's notes on
radical extensions \cite{LenstraRadicals}; Tate's uniformization \cite{sel-Tate1995}; and, for the transcendence
of \(\Theta_p(x)\) at rational \(x\), the theorem recorded by Gramain \cite{sel-Gramain1999}.

\rhitem{What stays open.}
Constancy at the prime \(2\) for other sets of punctures.
\end{readerhead}

\section{Uniform local constancy and the global obstruction}
\label{sec-puncture-uniform-local-constancy}

For a finite reduced algebra $A=\prod_j K_j$ over $\mathbb Q$, fix its residue
fields in $\overline{\mathbb Q}$ and define its common abelian field by
\[
 B(A)=\bigcap_j(K_j\cap\mathbb Q^{\rm ab}).
\]
The intersections are independent of the chosen embeddings because the
fields being intersected are abelian over $\mathbb Q$. Characters take values
in $\mathbb Q/\mathbb Z$ and are written additively. For a finite character $\chi$,
we use the cyclic-algebra convention
\[
 \operatorname{inv}_v(f,\chi)=\chi(\operatorname{rec}_v(f)).
\]
An ordinary point of a cover
\[
 C_N:\quad T-c_i=a_iX_i^N,\qquad X_i\ne0,
 \qquad a_i\in\mathbb Q^\times,\quad 4\mid N,
\]
has finite center $T$ different from the old punctures $c_i$.
Whenever a new puncture $c$ is fixed, it is rational and distinct from
the old punctures. Its boundary radicands are $D_i=(c-c_i)/a_i$.

\subsection{The common field and its exponent}

For rational nonzero $D_1,\ldots,D_k$, write
\[
 A_h=\mathbb Q[Z_1^{\pm1},\ldots,Z_k^{\pm1}]/(Z_i^h-D_i)_i,
 \qquad B_h=\bigcap_{L\text{ a residue field of }A_h}
 (L\cap\mathbb Q^{\rm ab}).
\]
All embeddings are in fixed algebraic closures. Intersections with
$\mathbb Q^{\rm ab}$ are abelian Galois extensions, so $B_h/\mathbb Q$ is finite abelian.
A character of $B_h$ restricts to zero on every residue-field absolute
Galois group. The same remains true after any completion and for every
local factor of $A_h$.

\begin{lemma}[Removing the odd part]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-common-field-reduction}\ignorespaces
Let $N=nm$, where $n=2^s$, $s\geq2$, and $m$ is odd. Then
\[
 B_N=B_n,\qquad \exp\operatorname{Gal}(B_N/\mathbb Q)\mid n.
\]
Moreover $\mathbb Q(\sqrt{D_1},\ldots,\sqrt{D_k})\subset B_N$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~1.1, pp.~1--2]{LenstraRadicals}.} \begin{proof} Put $F=\mathbb Q(\mu_{2n})$ and choose positive real radicals
$r_i=|D_i|^{1/N}$. A suitable $2n$th root of unity times $r_i$ is an
$N$th root of $D_i$: for a negative radicand use an odd exponent of
$\zeta_{2n}$, since $m$ is odd. Thus at least one residue field of $A_N$
is contained in $M=F(r_1,\ldots,r_k)$, and
$B_N\subset M\cap\mathbb Q^{\rm ab}$.

The field $M$ is spanned over $F$ by the finitely many monomials
$r_1^{e_1}\cdots r_k^{e_k}$, $0\leq e_i<N$. Over $\mathbb Q^{\rm ab}$,
adjoining these radicals is a finite Kummer Galois extension. Each monomial
is an eigenvector for its Galois group. Averaging over that group projects
onto the invariant subspace and kills exactly those monomials that are not
in $\mathbb Q^{\rm ab}$. Consequently $M\cap\mathbb Q^{\rm ab}$ is contained in the
$F$-span of the positive real radical monomials that belong to
$\mathbb Q^{\rm ab}$. This use of Kummer eigenspaces is the standard theorem
recorded by \citet[Theorem~1.1, pp.~1--2]{LenstraRadicals}.

If a positive real radical $r$ belongs to $\mathbb Q^{\rm ab}$, every conjugate
of $r$ is real: complex conjugation commutes with every automorphism of
$\mathbb Q^{\rm ab}$. Every conjugate divided by $r$ is also a root of unity,
hence is $1$ or $-1$. Thus $r^2\in\mathbb Q$. It follows that
$M\cap\mathbb Q^{\rm ab}$ is contained in a compositum of $F$ and finitely
many quadratic fields. This is a $2$-extension of exponent dividing $n$
(in fact the displayed bound can be sharpened when desired). The same is
therefore true of $B_N$.

Take any residue field $L=\mathbb Q(z_1,\ldots,z_k)$ of $A_n$. Successively
choose a root of an odd-degree irreducible factor of $X^m-z_i$ over the
field constructed so far. Such a factor exists because the polynomial has
odd degree. The resulting field $L'$ has odd degree over $L$ and is
generated by $N$th roots of the $D_i$, so it is a residue field of $A_N$.
Since $B_N\subset L'$, the extension $B_NL/L$ has degree both a power of
two and a divisor of $[L':L]$. Hence $B_N\subset L$. This holds for every
$L$, and gives $B_N\subset B_n$. Conversely, raising $N$th roots to the
$m$th power embeds a residue field of $A_n$ in every residue field of
$A_N$, so $B_n\subset B_N$.

Finally $Z_i^{N/2}$ is a square root of $D_i$ in every residue field.
Both choices generate the same quadratic field. This proves the final
inclusion.
\end{proof}

\subsection{Actual coordinate comparisons}

\begin{lemma}[Actual affine and inverse-coordinate comparisons]
\leavevmode\clubpenalty=10000\relax\label{lem-puncture-coordinate-comparisons}\ignorespaces
Consider the old cover $T-c_i=a_iX_i^N$, $4\mid N$, and a new puncture
$c$. Write $D_i=(c-c_i)/a_i$ and let $\chi$ be a character of the common
abelian field of the boundary algebra.

Replacing $a_i$ by $a_i u_i^N$, with $u_i\in\mathbb Q^\times$, is realized by
$X_i'=X_i/u_i$ and, at the boundary, $Z_i'=Z_i/u_i$.
It leaves $T-c$ unchanged and identifies the actual boundary algebras.

For $g(T)=AT+B$, $A\in\mathbb Q^\times$, the transformed punctures and
coefficients are $g(c_i)$ and $Aa_i$, with the same root coordinates.
The boundary radicands are unchanged, and
\[
 (g(T)-g(c),\chi)=(T-c,\chi)+(A,\chi).
\]

For an old puncture $c_0$ and $b\in\mathbb Q^\times$, put
$g(T)=b/(T-c_0)$ and $U=g(T)$. The transformed equations are
\[
 \begin{gathered}
 c_0'=0,\qquad a_0'=b/a_0,\qquad Y_0=X_0^{-1},
       \qquad U=a_0'Y_0^N,\\
 c_i'=\frac{b}{c_i-c_0},\qquad
 a_i'=-\frac{ba_i}{a_0(c_i-c_0)},\qquad
 Y_i=X_i/X_0,\qquad U-c_i'=a_i'Y_i^N\quad(i\ne0).
 \end{gathered}
\]
At the new puncture $g(c)$ the boundary-algebra isomorphism is
\[
 Z_0'=Z_0^{-1},\qquad Z_i'=Z_i/Z_0,\qquad
 D_0'=D_0^{-1},\qquad D_i'=D_i/D_0.
\]
If $R,T$ are two ordinary local centers, with root coordinates
$\xi_i,\eta_i$, respectively, put $x=(T-c)/(R-c)$. Then
\[
 x'=\frac{g(T)-g(c)}{g(R)-g(c)}
      =x\,\frac{R-c_0}{T-c_0}
      =x(\xi_0/\eta_0)^N,
 \qquad
 (U-g(c),\chi)
   =(T-c,\chi)+\left(-\frac{b}{a_0(c-c_0)},\chi\right).
\]
The affine comparison preserves $x$ exactly. All these maps identify
the actual boundary field factors and common characters, preserve
normalized evaluations, extend to the smooth proper models, and commute
with the root power maps for compatible coefficient representatives.
\end{lemma}

\begin{proof}
The coefficient scaling follows by substitution. Multiplying the old
equations by $A$ proves the affine formulas. For inversion,
\[
 U-\frac{b}{c_i-c_0}
   =-\frac{b(T-c_i)}{(T-c_0)(c_i-c_0)}.
\]
Substitution proves every transformed equation. The inverse formulas
are $T=c_0+b/U$, $X_0=Y_0^{-1}$ and $X_i=Y_i/Y_0$.
Applying these identities at $T=c$ gives the stated boundary isomorphism
and its actual inverse, so it identifies every residue field.

Dividing the transformed new differences at $T$ and $R$ gives the
normalized ratio. Moreover,
\[
 U-g(c)=-\frac{b}{a_0(c-c_0)}(T-c)X_0^{-N}.
\]
Lemma~\ref{lem-puncture-common-field-reduction} gives $N\chi=0$.
The $N$th-power factors therefore contribute neither to the cyclic
class nor to its normalized local evaluation. The maps are monomial
in the root coordinates, and their displayed inverses prove that the
root power maps commute when the coefficient representatives are
compatible. An isomorphism of the function fields extends uniquely
to an isomorphism of their smooth proper curve models.
\end{proof}

\subsection{Odd-prime and real constancy}

The following local lemma is deliberately stated separately: it makes all
valuation cases explicit and does not impose any condition on reductions
of the old punctures.

\begin{lemma}[A normalized two-point norm lemma]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-odd-local-norm}\ignorespaces
Let $F=\mathbb Q_p$, $p$ odd, and $n=2^s$, $s\geq2$. Suppose $x\in F^\times$,
$x\ne1$, and $D_i,y_i\in F^\times$ satisfy
\begin{equation}\label{eq-puncture-normalized-norm}
 y_i^n=x+(1-x)D_i\quad(1\leq i\leq k).
\end{equation}
Let $\psi:G_F\to\mathbb Q/\mathbb Z$ have order dividing $n$ and restrict to zero
over every field factor of $F[Z_i^{\pm1}]/(Z_i^n-D_i)_i$. Then
$\psi(\operatorname{rec}_F(x))=0$. \end{lemma} \sourcecredit{The inputs are \citet[I.1.1, p.~20]{sel-MilneCFT}.} \begin{proof} We use two elementary facts. First, $1+p\mathbb Z_p\subset F^{\times n}$ by
Hensel's lemma. Second, all $n$th roots of all units of $F$ lie in its
unramified extension $F_n/F$ of degree $n$. Indeed
\[
 v_2(p^n-1)=v_2(p-1)+v_2(p+1)+s-1
 \geq v_2(p-1)+s,
\]
so $n(p-1)\mid p^n-1$. The cyclic group $\mathbb F_{p^n}^{\times}$ therefore
contains all $n$th roots of all elements of $\mathbb F_p^\times$, and Hensel
lifts them. In particular, if all $v(D_i)$ are divisible by $n$, the
boundary algebra splits over $F_n$. A character killed on its factors is
then unramified and has order dividing $n$.

Suppose first $v(x)=0$. If $x\equiv1\pmod p$, then $x$ is an $n$th
power, and the conclusion follows from $n\psi=0$. Otherwise $1-x$ is a
unit. If some $v(D_i)>0$, equation~\eqref{eq-puncture-normalized-norm} shows that the
residue of $x$ is an $n$th power; hence $x\in F^{\times n}$. If there
is no positive $v(D_i)$, every negative $v(D_i)$ equals $n v(y_i)$.
All boundary radicand valuations are therefore divisible by $n$, and
$\psi$ is unramified. It is zero on the unit $x$.

Now suppose $d=v(x)>0$; then $1-x\in1+p\mathbb Z_p$. Whenever $v(D_i)<d$,
equation~\eqref{eq-puncture-normalized-norm} gives
\[
 v(y_i^n)=v(D_i),\qquad
 \frac{D_i}{y_i^n}=\frac{1-x/y_i^n}{1-x}\in1+p\mathbb Z_p,
\]
so $D_i\in F^{\times n}$.

If $n\nmid d$, a valuation $v(D_i)>d$ is impossible, since it would
give $n v(y_i)=d$. If $v(D_i)=d$, the two terms on the right of
\eqref{eq-puncture-normalized-norm} must cancel modulo valuation $d+1$, since
$n v(y_i)\ne d$. Thus $D_i/(-x)\in1+p\mathbb Z_p$.
Every boundary radicand is consequently either an $n$th power or $-x$
times an $n$th power. If all are $n$th powers the boundary algebra has
an $F$-factor and $\psi=0$. Otherwise it has the quotient
\[
 E=F[Z]/(Z^n+x),
\]
obtained by sending a root of an $n$th-power radicand to a chosen root in
$F$, and a root of a radicand $-x b_i^n$ to $b_iZ$. At least one
coordinate generates $Z$, so this is a surjection. Therefore $\psi$
restricts to zero on every field factor of $E$. Since $n$ is even,
\[
 \operatorname{N}_{E/F}(Z)=x.
\]
Each factor norm is killed by $\psi\circ\operatorname{rec}_F$, by the norm property
of local reciprocity; their product is also killed. This proves the claim.
For clarity, for a possibly non-Galois factor $E_j/F$, the cyclic field
defined by $\psi$ is contained in $E_j$, and transitivity of norms reduces
the assertion directly to the abelian norm theorem.

If $n\mid d$, a valuation $v(D_i)>d$ gives
$y_i^n/x\in1+p\mathbb Z_p$ and hence $x\in F^{\times n}$. If there is no
such valuation, all radicands with valuation below $d$ are already $n$th
powers and the remaining radicands have valuation $d$, divisible by $n$.
Thus $\psi$ is unramified; its value on $x$ is
$d\psi(\operatorname{rec}_F(p))=0$.

Finally, if $v(x)<0$, divide equation~\eqref{eq-puncture-normalized-norm} by $y_i^n$
and put $D'_i=D_i/y_i^n$, $y'_i=y_i^{-1}$ and $x'=x^{-1}$. These
quantities satisfy
\[
 (y'_i)^n=x'+(1-x')D'_i.
\]
The boundary algebra is unchanged by the root rescaling. The positive
valuation case gives $\psi(\operatorname{rec}_F(x^{-1}))=0$, hence the desired result.
The norm and unramified-unit properties used here are those of local
reciprocity \cite[I.1.1, p.~20]{sel-MilneCFT}.
\end{proof}

\begin{proposition}[Odd primes, with arbitrary old punctures]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-odd-constancy}\ignorespaces
For the old cover $C_N$ defined above, every character of $B_N$ evaluates
constantly on ordinary $\mathbb Q_p$-points avoiding $c$, for every odd $p$.
\end{proposition}
\begin{proof}
Take two such points $R,T$. If their centers agree there is nothing to
prove. Write $N=nm$ as above. Lemma~\ref{lem-puncture-common-field-reduction} identifies $B_N=B_n$ and
annihilates every character by $n$. If $\xi_i,\eta_i$ are the respective
$N$th-root coordinates, put
\[
 x=\frac{T-c}{R-c},\qquad
 D_i^*=\frac{c-c_i}{R-c_i},\qquad
 y_i=(\eta_i/\xi_i)^m.
\]
The local boundary algebra with radicands $D_i^*$ at exponent $n$ is
isomorphic to the one with radicands $(c-c_i)/a_i$: divide its root
coordinates by $\xi_i^m$. Direct calculation gives
$y_i^n=x+(1-x)D_i^*$. Lemma~\ref{lem-puncture-odd-local-norm} yields
$\chi(\operatorname{rec}_p((T-c)/(R-c)))=0$, which is precisely equality of the two
evaluations. No global $R$ has been introduced; $R$ is only the first
of the two given local points.
\end{proof}

\begin{proposition}[The real place]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-real-constancy}\ignorespaces
The same constancy holds at $\mathbb R$ for arbitrary old punctures.
\end{proposition}
\begin{proof}
Since $N$ is even, the signs of $T-c_i$ at an ordinary real point are
the fixed signs of $a_i$. The permitted centers form one interval, the
intersection of these open half-lines. For two permitted centers $R,T$,
if $(T-c)/(R-c)>0$, real reciprocity kills their ratio. If the ratio is
negative, $c$ lies between $R$ and $T$ in that same interval, so all
$(c-c_i)/a_i$ are positive. The boundary algebra has a real point and
the real restriction of every common character is zero. This also gives
equality of evaluations.
\end{proof}

\subsection{Dyadic constancy for the harmonic and cubic punctures}

Put \(v=v_2\), normalized by \(v(2)=1\), and write
\(N=2^n m\), where \(n\geq2\) and \(m\) is odd. For
\(x\in\mathbb Q_2^\times\), write \(x=2^{v(x)}x^\circ\), with
\(x^\circ\in\mathbb Z_2^\times\), and put
\[
 \varepsilon(x)=\frac{x^\circ-1}{2}\pmod2,
 \qquad \omega(u)=\frac{u^2-1}{8}\pmod2
 \quad(u\in\mathbb Z_2^\times).
\]
We use arithmetic local reciprocity. A unit \(r\) acts on the
\(2\)-power roots of unity by \(r^{-1}\), and trivially on roots of
unity of odd order. This normalization and the norm property are those
of \citet[Theorem~4.1.2 and Example~4.1.4]{KedlayaCFT}.

\begin{lemma}[Dyadic constancy]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-constancy}\ignorespaces
Let the set of old punctures be exactly one of
\[
 \mathcal H=\{0,1,1/2\},\qquad \mathcal C=\{0,1,2/3,-1/3\}.
\]
Let \(a_i\in\mathbb Q^\times\), let \(4\mid N\), and consider
\[
 X:\quad T-c_i=a_iX_i^N,\qquad X_i\ne0.
\]
Fix \(c\in\mathbb Q\setminus\{c_i\}\), put
\[
 D_i=\frac{c-c_i}{a_i},\qquad
 A=\mathbb Q[Z_i^{\pm1}:1\leq i\leq k]/(Z_i^N-D_i)_i,
 \qquad
 B=\bigcap_{F\text{ a residue field of }A}(F\cap\mathbb Q^{\rm ab}),
\]
and regard the residue fields inside a fixed algebraic closure of
\(\mathbb Q\). For every character
\(\chi:\operatorname{Gal}(B/\mathbb Q)\to\mathbb Q/\mathbb Z\), the function
\[
 P\longmapsto\chi\bigl(\operatorname{rec}_2(T(P)-c)\bigr)
\]
is constant on the ordinary points of \(X(\mathbb Q_2)\) with
\(T(P)\ne c\). No rational point on \(X\) is required.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Theorem~4.1.2 and Example~4.1.4]{KedlayaCFT}. The local statement retains the hypotheses and scope explained there.}

\paragraph{Idea of the proof.}
The common field condition is stronger than containment in one radical
field: the character vanishes on the stabilizer of every tuple of roots.
Lenstra's description of the Galois group of rational radicals converts
that condition into a congruence for dyadic inertia. In particular, the
character kills \(1+2^{n+1}\mathbb Z_2\). The small dyadic separation of
the listed punctures then puts any two old points either in one small
disk, near one old puncture, or near infinity. A norm identity handles
cyclic groups of local radicands. A separate inertia calculation handles
the intervening valuation layers uniformly in \(n\).

\subsubsection{Common radical characters}

Here the rational radicands \(D_i\) are arbitrary nonzero numbers.
Inflate \(\chi\) to \(G_{\mathbb Q}\), and write
\(\chi_2(r)=\chi(\operatorname{rec}_2(r))\). An automorphism fixing one
root of every equation \(Z_i^N=D_i\) fixes the corresponding residue
field of \(A\), and hence lies in \(\ker\chi\).

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-common-exponent}\ignorespaces
Every common character is killed by \(N\).
\end{lemma}
\begin{proof}
Choose one root of each radicand. The action of any
\(g\in G_{\mathbb Q}\) on root tuples has the form
\[
 (x_i)_i\longmapsto(ux_i+b_i)_i
 \quad\text{on }(\mathbb Z/N\mathbb Z)^k,
 \qquad u\in(\mathbb Z/N\mathbb Z)^\times.
\]
Its \(N\)-th iterate has a fixed tuple. To see this, work modulo
\(p^a\mid N\). If \(p\nmid u-1\), the affine map itself fixes
\(-b_i/(u-1)\). Otherwise the sum
\(S_N(u)=1+u+\cdots+u^{N-1}\) is divisible by \(p^a\):
\(S_{p^a}(u)=\prod_{j=0}^{a-1}S_p(u^{p^j})\), every factor is divisible
by \(p\), and \(S_{p^a}(u)\) divides \(S_N(u)\).
Also \(u^N-1=(u-1)S_N(u)\), so the \(N\)-th affine iterate is the
identity in this case. Chinese remaindering supplies a fixed tuple for
\(g^N\). The common field condition gives
\(N\chi(g)=\chi(g^N)=0\).
\end{proof}

We use the description by \citet[Theorem~3.1 and its rational specialization, p.~5]{LenstraRadicals}
of the full radical extension of \(\mathbb Q\). Fix compatible positive roots of the positive
rational primes. An automorphism is specified by a cyclotomic exponent
\(u\in\widehat{\mathbb Z}^{\times}\) and exponents
\(a_p\in\widehat{\mathbb Z}\), subject to quadratic compatibility.
When all odd components of \(u\) are \(1\), these conditions are
\begin{equation}\label{eq-puncture-dyadic-radical-parities}
 a_2\equiv\omega(u_2)\pmod2,
 \qquad a_p\equiv\frac{u_2-1}{2}\frac{p-1}{2}\pmod2
 \quad(p\text{ odd}),
\end{equation}
with no further restrictions on the \(a_p\).
For \(D_i=(-1)^{\sigma_i}\prod_p p^{e_{ip}}\), the selected root
\(\zeta_{2N}^{\sigma_i}\prod_p p^{e_{ip}/N}\) is multiplied by
\(\zeta_N^{b_i}\), where
\begin{equation}\label{eq-puncture-dyadic-root-translation}
 b_i=\sigma_i\frac{u-1}{2}+\sum_p e_{ip}a_p\pmod N.
\end{equation}
Replacing that root by \(\zeta_N^{j_i}\) times itself changes its
translation by \((u-1)j_i\).

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-inertia-congruence}\ignorespaces
Let \(u\in\mathbb Z_2^\times\), let
\(h=v_2(u-1)\) satisfy \(1\leq h\leq n\), and put
\(A_u=(u-1)/2\). Suppose an integer \(C_u\) satisfies
\[
 C_u\equiv\omega(u)\pmod2,
 \qquad C_uv(D_i)+A_u\varepsilon(D_i)\equiv0\pmod{2^h}
 \quad\text{for every }i.
\]
Then \(\chi_2(u)=0\). In addition:
\begin{enumerate}
\item \(\chi_2\) kills \(1+2^{n+1}\mathbb Z_2\);
\item if every \(v(D_i)\) is even and every \(\varepsilon(D_i)=0\),
then \(\chi_2\) kills all of \(\mathbb Z_2^\times\).
\end{enumerate}
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Theorem~3.1 and its rational specialization, p.~5]{LenstraRadicals}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}
Give the global cyclotomic exponent its \(2\)-component \(u\) and all
its odd components \(1\). Choose
\[
 a_2\equiv C_u\pmod{2^n},\qquad
 a_p\equiv A_u\frac{p-1}{2}\pmod{2^n}\quad(p\text{ odd}),
 \qquad a_p\equiv0\pmod m.
\]
Chinese remaindering and \eqref{eq-puncture-dyadic-radical-parities} permit these
choices; Lenstra's theorem realizes them by a Galois automorphism.
Because \(2A_u\equiv0\pmod{2^h}\), equation
\eqref{eq-puncture-dyadic-root-translation} reduces to
\[
 b_i\equiv C_uv(D_i)+A_u\varepsilon(D_i)\equiv0\pmod{2^h}.
\]
Also \(b_i\equiv0\pmod m\). Since
\(\gcd(u-1,N)=2^hm\), a choice of \(j_i\) makes every root fixed.
The common character vanishes on this automorphism. Its action on the
abelian closure is the specified cyclotomic exponent; local reciprocity
therefore gives \(\chi_2(u^{-1})=0\), equivalently \(\chi_2(u)=0\).

For assertion~1, take \(u\equiv1\pmod{2^{n+1}}\). All compatibility
parities are zero. Choose every \(a_p=0\). The cyclotomic exponent is
\(1\) modulo \(2N\), so \eqref{eq-puncture-dyadic-root-translation} is zero modulo
\(N\), and the selected tuple is fixed.

For assertion~2 apply the first part to every \(u\equiv3\pmod4\),
with \(h=1\) and \(C_u\equiv\omega(u)\pmod2\). All congruences hold
by the stated parity conditions on the radicands. Such units generate
\(\mathbb Z_2^\times\): every unit congruent to \(1\) modulo \(4\) is
the product of \(3\) and another unit congruent to \(3\) modulo \(4\).
\end{proof}

The congruence depends only on radicands modulo
\(\mathbb Q_2^{\times N}\): multiplication by an \(N\)-th power
changes the valuation by a multiple of \(N\) and leaves
\(\varepsilon\) unchanged. At an old local point with parameter \(t\)
we can therefore replace \(D_i\) by
\begin{equation}\label{eq-puncture-dyadic-local-normalized-radicands}
 d_i=\frac{c-c_i}{t-c_i}.
\end{equation}
This normalization is local; neither \(t\) nor its root coordinates
need be rational.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-cyclic-local-radicands}\ignorespaces
Fix an old local point with parameter \(t\). Suppose the classes of
\(d_i\) in \(\mathbb Q_2^\times/\mathbb Q_2^{\times N}\) are generated
by one of them, \(d_j\). Then the evaluations at \(t\) and every other
old local point avoiding \(c\) agree. This applies in particular if all
\(d_i\in1+4\mathbb Z_2\), or if all but one are \(N\)-th powers.
\end{lemma}
\begin{proof}
Write \(d_i=q_i^N d_j^{e_i}\). For every root \(z^N=d_j\), the field
\(F=\mathbb Q_2(z)\) contains the root tuple \((q_i z^{e_i})_i\).
The completion of the cyclic field cut out by \(\chi\) is contained in
\(F\); hence \(\chi_2\) kills its norms. This applies to every residue
field of \(\mathbb Q_2[Z]/(Z^N-d_j)\).
For another old parameter \(s\), choose \(y\in\mathbb Q_2^\times\)
with \(y^N=(s-c_j)/(t-c_j)\). In this finite reduced algebra,
\[
 \operatorname{Norm}(y-Z)=\frac{s-c}{t-c_j},\qquad
 \operatorname{Norm}(1-Z)=\frac{t-c}{t-c_j}.
\]
Both norms are nonzero, and their quotient is \((s-c)/(t-c)\).
Norm transitivity and local reciprocity kill that quotient.

The group \(1+4\mathbb Z_2\) is procyclic. Indeed, inductive squaring
gives \(v_2(5^{2^a}-1)=a+2\), so \(5\) generates its reduction modulo
every \(2^r\). Its quotient by \(N\)-th powers is cyclic of order
\(2^n\). One member of a finite collection of classes having maximal
order therefore generates the subgroup they generate.
\end{proof}

\subsubsection{Two local constancy mechanisms}

The power criterion is
\begin{equation}\label{eq-puncture-dyadic-power-criterion}
 x\in\mathbb Q_2^{\times N}
 \quad\Longleftrightarrow\quad
 N\mid v(x)\quad\text{and}\quad x^\circ\equiv1\pmod{2^{n+2}}.
\end{equation}
It follows from
\(\mathbb Q_2^\times=2^{\mathbb Z}\times\{\pm1\}
\times(1+4\mathbb Z_2)\) and the procyclic calculation just made.
Raising to the odd power \(m\) is an automorphism on the last group.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-equal-valuation-disk}\ignorespaces
If old parameters \(t,s\) satisfy
\(v(t-c_i)=v(s-c_i)\) for all \(i\), their evaluations agree for every
new puncture \(c\).
\end{lemma}
\begin{proof}
Assume \(s\ne t\), and put
\(d=v(s-t)\), \(M=\max_i v(t-c_i)\). Each old ratio is an
\(N\)-th power of valuation zero, so \(d\geq M+n+2\).
Put \(w=v(c-t)\). If \(w\leq M+1\), then \(w<d\), and
\[
 \frac{s-c}{t-c}\in1+2^{d-w}\mathbb Z_2
 \subseteq1+2^{n+1}\mathbb Z_2.
\]
Lemma~\ref{lem-puncture-dyadic-inertia-congruence} applies. If \(w\geq M+2\), every
normalized radicand lies in \(1+4\mathbb Z_2\), and
Lemma~\ref{lem-puncture-dyadic-cyclic-local-radicands} applies. These two integral
valuation ranges exhaust the cases.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-single-puncture-branch}\ignorespaces
Suppose old parameters \(t,s\) satisfy, for one old puncture \(c_0\),
\[
 e=v(t-c_0)>d=v(s-c_0),\qquad e-d\in N\mathbb Z_{>0},
\]
and, for all other punctures,
\[
 b_j=v(c_j-c_0)<d,\qquad d-b_j\geq n+2.
\]
Their evaluations agree for every new puncture \(c\).
\end{lemma}
\begin{proof}
Translate \(c_0\) to zero. The old ratio \(t/s\) is an \(N\)-th power.
Put \(w=v(c)\), and normalize boundary radicands at \(t\).
If \(w\geq d\), every \(\!d_j\), \(j\ne0\), is an \(N\)-th power:
it is \(1+(c-t)/(t-c_j)\), with the second summand of valuation at
least \(d-b_j\geq n+2\). Apply
Lemma~\ref{lem-puncture-dyadic-cyclic-local-radicands}.

Suppose \(w<d\), and put \(h=d-w\). The ratio
\(r=(t-c)/(s-c)\) is a unit. If \(h\geq n+1\), then
\(r\in1+2^{n+1}\mathbb Z_2\), so the conductor bound applies.
It remains to consider \(1\leq h\leq n\). Write
\[
 z=s/c=2^h q,\qquad q\in\mathbb Z_2^\times,\qquad
 u=r^{-1}=\frac{1-z}{1-t/c}.
\]
Since \(v(t/c)\geq N+h\),
\begin{equation}\label{eq-puncture-dyadic-cusp-unit-congruence}
 u\equiv1-2^h q\pmod{2^{N+h}},\qquad v(u-1)=h.
\end{equation}
The distinguished radicand satisfies
\[
 \nu=v(d_0)=w-e\equiv-h\pmod N,
 \qquad \varepsilon(d_0)=\varepsilon(q).
\]
Every other radicand satisfies
\[
 d_j\in1+2^{n+2-h}\mathbb Z_2,
 \qquad v(d_j)=0,
 \qquad\varepsilon(d_j)=0.
\]
Only the distinguished congruence in
Lemma~\ref{lem-puncture-dyadic-inertia-congruence} therefore remains.

If \(h=1\), equation~\eqref{eq-puncture-dyadic-cusp-unit-congruence} gives
\(\omega(u)=\varepsilon(q)\). Since \(\nu\) and \(A_u=(u-1)/2\)
are odd, every \(C_u\equiv\omega(u)\pmod2\) satisfies
\(C_u\nu+A_u\varepsilon(d_0)\equiv0\pmod2\).

If \(h=2\), then \(\omega(u)=1\), \(\nu\equiv2\pmod4\), and
\(A_u\equiv2\pmod4\). If \(\varepsilon(q)=1\), any odd \(C_u\)
satisfies the congruence modulo \(4\). If \(\varepsilon(q)=0\), all
radicands have even valuation and \(\varepsilon=0\); the unramified
assertion of Lemma~\ref{lem-puncture-dyadic-inertia-congruence} applies to \(r\).

If \(h\geq3\), then \(\omega(u)=0\), and
\[
 v_2(\nu)=v_2(h),\qquad v_2(A_u)=h-1,
 \qquad h-1-v_2(h)\geq1.
\]
Thus \(C_u\nu=-A_u\varepsilon(d_0)\pmod{2^h}\) has an even solution
\(C_u\), with exactly the required parity. The inertia lemma proves
\(\chi_2(r)=0\) in every case.
\end{proof}

\subsubsection{The geometry of the two puncture sets}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-harmonic-cubic-pair-classification}\ignorespaces
For either stated old puncture set, any distinct old parameters \(t,s\)
fall into one of these classes, after interchanging them if necessary:
\begin{enumerate}
\item their distances from every old puncture have equal valuations;
\item they satisfy Lemma~\ref{lem-puncture-dyadic-single-puncture-branch};
\item all old punctures satisfy
\(v(t-c_i)=q>d=v(s-c_i)\), with \(q-d\in N\mathbb Z_{>0}\), and
\[
 q\leq-n-3\quad\text{for }\mathcal H,\qquad
 q\leq-n-2\quad\text{for }\mathcal C.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Put \(d=v(t-s)\), and let \(I\) be the old punctures in the closed ball
\(v(t-c_i)\geq d\). At a puncture outside \(I\), both distances have
the same valuation \(b_i<d\), and the old power condition gives
\begin{equation}\label{eq-puncture-dyadic-external-gap}
 d-b_i\geq n+2.
\end{equation}
At a puncture in \(I\), exactly one of \(t,s\) is closer than depth
\(d\), since the residue field has two elements. The valuation
difference is a nonzero multiple of \(N\); the closer distance thus
has valuation at least \(d+N\). Partition \(I\) accordingly into
\(I_t\) and \(I_s\). Two punctures in the same part have mutual
valuation at least \(d+N\); two in different parts have mutual
valuation exactly \(d\). An empty \(I\) gives case~1, and a singleton
\(I\) gives case~2 by \eqref{eq-puncture-dyadic-external-gap}.

For \(\mathcal H\), the mutual valuations are
\[
 v(0-1)=0,\qquad v(0-1/2)=v(1-1/2)=-1.
\]
A ball containing a proper subset with at least two members contains
precisely \(\{0,1\}\), at depth \(d=0\). The outside distance has
valuation \(-1\), contrary to \eqref{eq-puncture-dyadic-external-gap}. If \(I=\mathcal H\) and
both parts are nonempty, then \(d=-1\); the punctures \(0,1\) lie in
the same part, although their mutual valuation \(0\) is less than
\(d+N\geq3\). Thus all punctures lie in one part, say \(I_t\).
All \(v(t-c_i)\) are then congruent to \(d\) modulo \(N\).
If \(v(t)\geq0\), the distances to one of \(0,1\) and to \(1/2\)
have valuations \(0,-1\), a contradiction. If \(v(t)=-1\), both
distances to \(0,1\) have valuation \(-1\). The quotient of their
old ratios is an \(N\)-th power of valuation zero, but
\[
 v\left(\frac{s(t-1)}{(s-1)t}-1\right)=1,
\]
contrary to \eqref{eq-puncture-dyadic-power-criterion}. Therefore \(v(t)<-1\), and
all old distances have valuation \(q=v(t)\).

For \(\mathcal C\), all cross distances between
\(\{0,2/3\}\) and \(\{1,-1/3\}\) have valuation zero; the internal
pair distances have valuations \(1\) and \(2\). A proper ball with
at least two punctures contains one such pair, at depth at most \(2\).
Its outside distance has valuation zero, contradicting
\eqref{eq-puncture-dyadic-external-gap}. If \(I=\mathcal C\) and both parts are nonempty, then
\(d=0\); each pair lies in one part, but its internal valuation is less
than \(N\). Thus again all punctures lie in \(I_t\), after exchange,
and all their distances from \(t\) have congruent valuations modulo
\(N\). An integral even \(t\) has distance valuation zero from
\(1,-1/3\), and minimum valuation \(1\) from \(0,2/3\). An integral
odd \(t\) has distance valuation zero from \(0,2/3\), and minimum
valuation \(1\) or \(2\) from \(1,-1/3\). Neither is compatible with
\(N\geq4\). Hence \(v(t)<0\), and all distances have valuation
\(q=v(t)\).

In the remaining case all distances from \(s\) have valuation
\(d<q\). For every pair of old punctures, the quotient of their old
ratios is an \(N\)-th power of valuation zero, and
\[
 v\left(\frac{(s-c_i)(t-c_j)}{(s-c_j)(t-c_i)}-1\right)
       =v(c_i-c_j)-q.
\]
Consequently \(q\leq v(c_i-c_j)-(n+2)\). Taking the smallest mutual
valuation, \(-1\) for \(\mathcal H\) and \(0\) for \(\mathcal C\), proves case~3.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem-puncture-dyadic-constancy}]
Take two ordinary points avoiding \(c\), with parameters \(t,s\).
Equal parameters have equal evaluations. Otherwise apply
Lemma~\ref{lem-puncture-dyadic-harmonic-cubic-pair-classification}. Its first two cases
are settled by Lemmas~\ref{lem-puncture-dyadic-equal-valuation-disk} and
\ref{lem-puncture-dyadic-single-puncture-branch}.

In the third case use \(U=1/T\). Since \(0\) is an old puncture,
this change is defined at both points and at the new puncture.
If \(a_0\) is the old coefficient at zero, the equations become
\[
 U=\frac1{a_0}Y_0^N,\qquad
 U-\frac1{c_i}=-\frac{a_i}{c_i a_0}Y_i^N\quad(c_i\ne0),
 \qquad Y_0=X_0^{-1},\quad Y_i=X_i/X_0.
\]
The new puncture is \(c'=1/c\). Its boundary radicands are
\(D_0^{-1}\) and \(D_i/D_0\). The changes
\(Z_0\mapsto Z_0^{-1}\), \(Z_i\mapsto Z_i/Z_0\) identify the boundary
algebras, so the common fields and characters agree.

The transformed old sets are \(\{0,1,2\}\) and
\(\{0,1,3/2,-3\}\). The smaller parameter valuation is \(-q\), and
the valuation difference is a positive multiple of \(N\). For the first
set the largest valuation of a nonzero puncture is \(1\), whereas
\(-q\geq n+3\). For the second it is \(0\), whereas
\(-q\geq n+2\). Thus the hypotheses of
Lemma~\ref{lem-puncture-dyadic-single-puncture-branch} hold at the transformed puncture
zero. That lemma gives equal transformed evaluations.

Finally,
\[
 \frac{1/t-1/c}{1/s-1/c}=\frac{t-c}{s-c}\frac{s}{t}.
\]
The factor \(s/t\) is an \(N\)-th power, and
Lemma~\ref{lem-puncture-dyadic-common-exponent} kills it. Thus the original evaluations
also agree. The proof used only the two given local old points.
\end{proof}

\subsection{Prescribing local classes with controlled prime support}

\begin{lemma}[Prime support and a finite annihilator]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-prime-support}\ignorespaces
Let $A=\prod_j L_j$ be a finite étale $\mathbb Q$-algebra, let $B$ be its common
abelian field, and suppose every character of $B$ has order dividing $N$.
Let $S$ be a finite set of places containing infinity, every prime
ramified in $B$, and a chosen finite set of excluded bad primes. For $q\notin S$, let $q\in\mathcal P$
mean that the reduction of $A$ has an $\mathbb F_q$-point; assume the chosen
integral model is finite étale outside $S$. Define
\[
 G_S=\prod_{v\in S}\mathbb Q_v^\times/\mathbb Q_v^{\times N},\qquad
 \Gamma=\langle -1,\ p\ (p\in S\text{ finite}),\ q\ (q\in\mathcal P)\rangle
 \subset\mathbb Q^\times.
\]
An element $w=(w_v)\in G_S$ is in the image of $\Gamma$ if and only if
\begin{equation}\label{eq-puncture-support-annihilator}
 \sum_{v\in S}\chi(\operatorname{rec}_v(w_v))=0
 \quad\text{for every character }\chi\text{ of }B.
\end{equation} \end{lemma} \sourcecredit{The inputs are \citet[V.5.2--V.5.5, pp.~178--179]{sel-MilneCFT}; \citet[V.3.23, p.~164]{sel-MilneCFT}.} \begin{proof} The group $G_S$ is finite. Thus membership in the image of $\Gamma$ is
equivalent to vanishing under every character
$\lambda=\sum_{v\in S}\lambda_v$ of $G_S$ that kills $\Gamma$.
Since $\lambda$ kills every rational $S$-unit, define, for $q\notin S$,
\[
 b_q=-\sum_{v\in S}\lambda_v(q),
\]
and define a finite-order continuous idele character by
\[
 \Theta((z_v)_v)=\sum_{v\in S}\lambda_v(z_v)
                 +\sum_{q\notin S}b_qv_q(z_q).
\]
The second sum is finite for every idele. Factoring any rational number
into $-1$ and prime powers proves directly that $\Theta$ kills
$\mathbb Q^\times$. Its order divides $N$; it is unramified outside $S$.
The existence theorem and reciprocity identify it with a finite character
$\chi$ of $G_\mathbb Q$ whose local components at $S$ are the $\lambda_v$
\cite[V.5.2--V.5.5, pp.~178--179]{sel-MilneCFT}.

Since $\lambda$ kills each $q\in\mathcal P$, one has $b_q=0$, so
$\chi(\operatorname{Frob}_q)=0$ at every such prime. Let $M/\mathbb Q$ be
a finite Galois extension containing all normal closures of the $L_j$
and the cyclic field defined by $\chi$. For any
$h\in\operatorname{Gal}(M/L_j)$, Chebotarev gives a prime outside $S$ whose Frobenius
class is the conjugacy class of $h$. This class fixes a point of
$\operatorname{Spec} A(\overline{\mathbb Q})$ and hence its prime belongs to $\mathcal P$.
Because $\chi$ is conjugacy-invariant, $\chi(h)=0$. It follows that the
cyclic field defined by $\chi$ is contained in every $L_j$, and hence
in $B$. Here the precise density input is \cite[V.3.23, p.~164]{sel-MilneCFT}.

Conversely, a character of $B$ is unramified outside $S$ and has zero
Frobenius at every $q\in\mathcal P$: a degree-one factor at $q$ means
Frobenius fixes a boundary point, and the character kills its stabilizer.
Global reciprocity then shows that its $S$-local sum kills each generator
of $\Gamma$. Therefore the annihilator of the image of $\Gamma$ is
exactly the restrictions of the common characters. Finite abelian duality
proves the lemma.
\end{proof}

\subsection{The canonical global obstruction}

\begin{theorem}[Uniform local constancy and the canonical obstruction]
\leavevmode\clubpenalty=10000\relax\label{thm-puncture-local-constancy}\ignorespaces
Let $c_1,\ldots,c_k$ be distinct rational numbers, let
$a_i\in\mathbb Q^\times$, let $4\mid N$, and let
$c\in\mathbb Q\setminus\{c_1,\ldots,c_k\}$. Put
\[
 \begin{gathered}
 C_N:\quad T-c_i=a_iX_i^N,\qquad X_i\ne0,\qquad
 D_i=(c-c_i)/a_i,\\
 \mathcal E_{N,c}
    =\mathbb Q[Z_i^{\pm1}:1\le i\le k]/(Z_i^N-D_i)_i,\qquad
 B_N=B(\mathcal E_{N,c}),\qquad
 K=\mathbb Q(\sqrt{D_i}:i).
 \end{gathered}
\]
For every character $\chi$ of $\operatorname{Gal}(B_N/\mathbb Q)$, evaluation of
$(T-c,\chi)$ is constant on the ordinary points of $C_N(\mathbb Q_p)$
avoiding $c$ at every odd prime $p$, and on the corresponding real
points. There is no condition on the number, reductions, or separation
of the old punctures.

For either old puncture set
\[
 \mathcal H=\{0,1,1/2\},\qquad
 \mathcal C=\{0,1,2/3,-1/3\},
\]
the same constancy holds at $p=2$, with arbitrary nonzero rational
coefficients and without assuming a rational point on the old cover.
For these two sets, let $\overline C_N$ be the smooth proper model.
Every common character gives a class
\[
 \alpha_\chi=(T-c,\chi)\in\operatorname{Br}(\overline C_N)
\]
whose evaluation is constant on all of $\overline C_N(\mathbb Q_v)$ at
every place $v$.

If the old cover is everywhere locally soluble, the finite sum
\[
 \beta_{C_N,c}(\chi)=\sum_v\operatorname{inv}_v\alpha_\chi(P_v)
                 =\chi(\gamma_{C_N,c})
\]
defines a unique $\gamma_{C_N,c}\in\operatorname{Gal}(B_N/K)$, independently of
the choices $P_v\in\overline C_N(\mathbb Q_v)$. This sum is the
Brauer--Manin evaluation of the homomorphism
$\chi\mapsto\alpha_\chi$. The following assertions are equivalent:
\begin{enumerate}
\item[(i)] $\gamma_{C_N,c}=1$;
\item[(ii)] some rational $a_c\ne0$ makes the augmented cover
$T-c=a_cY^N$, $Y\ne0$, everywhere locally soluble;
\item[(iii)] every finite prescription of ordinary old points avoiding
$c$, with one point at each selected place, lifts to such an
everywhere locally soluble augmented cover. Each prescribed old point
is unchanged and acquires a nonzero new coordinate.
\end{enumerate}
A rational point of $\overline C_N$, including a boundary point,
makes $\gamma_{C_N,c}=1$. The same holds if $B_N=K$.
For general twists the global reciprocity sum retains the obstruction;
local constancy alone does not determine its value.

Coefficient changes $a_i\mapsto a_i u_i^N$, $u_i\in\mathbb Q^\times$, and
the affine and inverse isomorphisms of
Lemma~\ref{lem-puncture-coordinate-comparisons} preserve the obstruction
under their actual boundary-field identifications. If $N\mid M$,
both are divisible by four, and compatible old coefficient classes
define everywhere locally soluble covers, the root power maps give
\[
 B_N\subset B_M,\qquad
 \gamma_{C_M,c}|_{B_N}=\gamma_{C_N,c}.
\]
Consequently an ordinary completed old tuple determines a compatible
family of finite obstruction elements, and a completed new coordinate
forces every element of that family to be trivial. No assertion is
made here that these finite vanishings construct a completed new
coordinate for a fixed infinite tuple. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~6.8.1 and Theorem~6.8.3, pp.~196--197]{ThetaPoonen}; \citet[Proposition~8.2.9, pp.~230--231]{ThetaPoonen}; \citet[V.5.3 and VII.8.1, pp.~178--179 and 221]{sel-MilneCFT}; \citet[Propositions~8.2.1--8.2.2, pp.~229--230]{ThetaPoonen}; \citet[Corollary~7.2.1, p.~206]{ThetaPoonen}.} For clarity, a completed Kummer class is an element of
$\widehat{\mathbb Q^\times}=\varprojlim_m\mathbb Q^\times/\mathbb Q^{\times m}$.
An ordinary completed old tuple consists of global classes
$A_i\in\widehat{\mathbb Q^\times}$ and finite local centers
$t_p\in\mathbb Q_p\setminus\{c_i\}$ with $(A_i)_p=[t_p-c_i]$ at every
finite prime. At each finite level, rational representatives of
$A_i$ are the coefficients $a_i$. A completed new coordinate for
these same centers is a completed global Kummer class whose
localization is $[t_p-c]$ at every finite prime.

\begin{proof}
Write $A_N=\mathcal E_{N,c}$, $\beta=\beta_{C_N,c}$, and
$\gamma=\gamma_{C_N,c}$ when no confusion can arise.
Propositions~\ref{prop-puncture-odd-constancy} and
\ref{prop-puncture-real-constancy} give the odd-prime and real
assertions for arbitrary old punctures.
Lemma~\ref{lem-puncture-dyadic-constancy} gives the assertion at two
for exactly the two stated configurations.

\paragraph{Proper extension and the quadratic part.}

Let $\overline C_N$ be the smooth proper model. Over $\overline{\mathbb Q}$, the
classes of $T-c_i$ are independent in
$\overline{\mathbb Q}(T)^\times/\overline{\mathbb Q}(T)^{\times N}$: valuation at $c_i$
detects the corresponding exponent. Kummer theory therefore gives a
geometrically integral degree-$N^k$ cover of $\mathbf P^1$. Its branch
points are the $c_i$ and infinity, with inertia order $N$ at each.
At infinity one can also see the last statement directly from
$T-c_i=a_iX_i^N$: over algebraically closed constants, the ratios of the
various roots are units with $N$th-power leading terms, while one root
has ramification index $N$.

At $T=c$, the map is étale and its fiber is precisely $\operatorname{Spec} A_N$.
The residue of $(T-c,\chi)$ at a point $z$ of this fiber is
$\chi|_{\kappa(z)}$, which is zero. At a pole above infinity the
valuation of $T-c$ is $-N$, so its residue is $-N\chi|_{\kappa(z)}=0$.
Every other residue is zero because $T-c$ is a unit. The residue criterion
for the Brauer group of a regular curve now gives
\[
 \alpha_\chi=(T-c,\chi)\in\operatorname{Br}(\overline C_N).
\]
The residue criterion and its construction by applying the valuation to
the cyclic cocycle are stated in Poonen~\cite[Proposition~6.8.1 and Theorem~6.8.3, pp.~196--197]{ThetaPoonen}. In this construction a constant character
has residue $v_z(f)\chi|_{\kappa(z)}$, as used above.

The ordinary locus avoiding $c$ is the complement of finitely many points
of the smooth curve. It is dense in every nonempty $\overline C_N(\mathbb Q_v)$:
smooth local coordinates provide a one-dimensional analytic neighborhood
of every local point, and deleting finitely many points leaves a dense
subset. Brauer evaluation is locally constant \cite[Proposition~8.2.9, pp.~230--231]{ThetaPoonen}. Constancy on the ordinary locus thus
extends to all proper local points, including old and new boundary points.

Assume now that the old proper curve is everywhere locally soluble.
Its ordinary locus is then everywhere locally soluble as well. Finiteness
of the Brauer--Manin sum follows either by spreading out the proper curve
and its Brauer class, or by the explicit good-prime argument in the construction
below. The map
\[
 \beta(\chi)=\sum_v\operatorname{inv}_v\alpha_\chi(P_v)
\]
is therefore defined, additive in $\chi$, and independent of all choices
of $P_v$. Finite abelian duality gives a unique
$\gamma\in\operatorname{Gal}(B_N/\mathbb Q)$ such that $\chi(\gamma)=\beta(\chi)$.
This is exactly the Brauer--Manin evaluation of the homomorphism
$\chi\mapsto\alpha_\chi$, by the definition of that pairing.

Put $K=\mathbb Q(\sqrt{D_i}:i)$. For the quadratic character attached to $D_i$,
the following identity holds in the function-field Brauer group:
\begin{equation}\label{eq-puncture-quadratic-norm}
 (T-c,D_i)=(a_i,D_i).
\end{equation}
Indeed, with $W_i=X_i^{N/2}$ one has
\[
 \frac{T-c}{a_i}=W_i^2-D_i
 =\operatorname{N}_{\mathbb Q(C_N)(\sqrt{D_i})/\mathbb Q(C_N)}(W_i-\sqrt{D_i});
\]
if $D_i$ is a square, both corresponding quaternion classes vanish.
The norm criterion for a quadratic cyclic algebra proves
\eqref{eq-puncture-quadratic-norm}. Summing local invariants gives zero by reciprocity
for the rational quaternion algebra $(a_i,D_i)$. The quadratic
characters of $K$ are generated by these characters. Thus $\beta$
annihilates every character factoring through $K$, and
\[
 \gamma\in\operatorname{Gal}(B_N/K).
\]
This proves the claimed quadratic annihilation without identifying
$B_N$ with $K$.

If $Q\in\overline C_N(\mathbb Q)$, take $P_v=Q$ for every $v$.
Then $\alpha_\chi(Q)\in\operatorname{Br}(\mathbb Q)$ and its invariants sum to zero. This
argument applies unchanged to a rational boundary point. If $B_N=K$,
the group containing $\gamma$ is already trivial. Neither assertion says
that each separate local invariant vanishes. The reciprocal sum is still
the obstruction on general twists. The required global reciprocity law
is \cite[V.5.3 and VII.8.1, pp.~178--179 and 221]{sel-MilneCFT}; the pairing and
its rational-point vanishing are \cite[Propositions~8.2.1--8.2.2, pp.~229--230]{ThetaPoonen}.

\paragraph{The equivalence and exact prescribed-point lifting.}

We apply Lemma~\ref{lem-puncture-prime-support} with $A=A_N$. Enlarge $S$ so that it contains all
prescribed places, infinity, $2$, every prime dividing $N$, all numerator
and denominator primes needed to make $a_i$ and all distinct puncture
differences units, and every sufficiently small prime. More precisely, for
the cover with $r$ punctures and exponent $N$, its geometric genus is
\[
 g_r=1+\frac{N^{r-1}}2\bigl((r-1)N-(r+1)\bigr),
\]
by Riemann--Hurwitz. Its geometric boundary has
$(r+1)N^{r-1}$ points. At primes outside $S$ all the old and new punctures
are distinct and all the coefficients under consideration are units.
Choose the size threshold so that the Hasse--Weil lower bound exceeds
the number of removed points for both the old cover avoiding $c$ and
every unit twist of the augmented cover. For the old cover one removes
at most $(k+1)N^{k-1}+N^k$ points; for the augmented cover one removes
at most $(k+2)N^k$ points. The resulting threshold depends on $N,k$ and
the fixed punctures, not on the new unit coefficient. The Hasse--Weil
bound is \cite[Corollary~7.2.1, p.~206]{ThetaPoonen}.

This also gives an explicit finiteness argument for $\beta$: for every
$q\notin S$ the old curve has an ordinary point reducing away from $c$
and all its boundary. At that point $T-c$ is a unit, while every character
of $B_N$ is unramified at $q$, so its invariant is zero. Constancy makes
the invariant zero at every old $q$-adic point. Thus every summand outside
$S$ vanishes for every character and every choice of points.

Assume $\gamma=1$, and start with any finite prescription of ordinary old
points $P_v$ avoiding $c$. At each other place of $S$, choose such a point
using local solubility and density of the ordinary locus. Put
$w_v=T(P_v)-c$. Since $\gamma=1$,
\[
 \sum_{v\in S}\chi(\operatorname{rec}_v(w_v))=\beta(\chi)=0.
\]
The prime-support lemma gives a single $a_c\in\Gamma\subset\mathbb Q^\times$
such that $a_c/w_v\in\mathbb Q_v^{\times N}$ for every $v\in S$.
Consequently each unchanged prescribed old point has a nonzero coordinate
$Y_v$ satisfying $w_v=a_cY_v^N$. This is an exact lift of the prescribed
point, not merely a nearby lift.

It remains to check every prime outside $S$. If $v_q(a_c)=0$, the uniform
Hasse--Weil bound supplies an ordinary point on the reduced augmented
cover, and smooth Hensel lifting gives the required $\mathbb Q_q$-point. If
$v_q(a_c)\ne0$, the definition of $\Gamma$ gives $q\in\mathcal P$.
There is a simultaneous nonzero root tuple for the boundary radicands
modulo $q$, which Hensel lifts because $q\nmid N$. Set
\[
 Y=q^h,\qquad T=c+a_cq^{Nh}
\]
for sufficiently large positive $h$. Then $(T-c_i)/a_i$ is as close as
needed to $(c-c_i)/a_i$, so each old root lifts by Hensel's lemma. This
point is ordinary, $T\ne c$, and $Y\ne0$. All places have now been
checked. Thus (i) implies the strongest assertion (iii).

Conversely, if a rational $a_c\ne0$ gives an everywhere locally soluble
augmented cover, use an ordinary augmented point at every place. Since
$N\chi=0$, its old projection satisfies
\[
 \alpha_\chi(P_v)=(a_cY_v^N,\chi)=(a_c,\chi).
\]
The invariants sum to zero by global reciprocity. Therefore
$\beta(\chi)=0$ for every $\chi$ and $\gamma=1$. The implication
(iii)$\Rightarrow$(ii) follows by the empty prescription, or by any
single prescription. This proves all three assertions equivalent.

\paragraph{Coordinate transport and refinement.}
Lemma~\ref{lem-puncture-coordinate-comparisons} identifies the actual
boundary fields. Under its coefficient changes the cyclic class is
unchanged; under its affine and inverse maps it changes by the
displayed rational constant cyclic class. Global reciprocity makes
the invariant sum of that constant zero. Thus $\beta$ and $\gamma$
are preserved under those identifications. The same lemma proves
equality of normalized local evaluations.

Suppose $N\mid M$, both divisible by four, and compatible rational
representatives satisfy $a_{i,M}=a_{i,N}u_i^N$. The power map is
\[
 X_{i,N}=u_iX_{i,M}^{M/N},\qquad T_N=T_M.
\]
At the boundary it sends $Z_{i,N}$ to $u_iZ_{i,M}^{M/N}$. Thus every
residue field at level $M$ contains a residue field at level $N$, and
\[
 B_N\subset B_M.
\]
The radicands at the two levels differ by an $N$th power and hence by a
square, so the quadratic subfields $K$ agree. Pullback sends the class
$(T-c,\chi)$ at level $N$ to exactly the same cyclic class at level $M$.
Choose local points at level $M$ and push them down. Constancy at the
two levels then gives
\[
 \beta_M(\operatorname{Inf}_{B_N}^{B_M}\chi)=\beta_N(\chi),\qquad
 \gamma_M|_{B_N}=\gamma_N.
\]
Here the notation on the first line means inflation of $\chi$ along
$\operatorname{Gal}(B_M/\mathbb Q)\twoheadrightarrow\operatorname{Gal}(B_N/\mathbb Q)$.
All displayed root rescalings, affine changes, and inversion changes
commute with these power maps by their explicit formulas.

\paragraph{Completed tuples and the real place.}

There is one point requiring care because the definition of an
ordinary completed tuple specifies centers only at finite primes. At every
finite level it does give ordinary points at every finite prime. We now
show that these imply real solubility for a cover of this form.

For even $N$, real solubility is equivalent to the nonemptiness of the
interval defined by $\operatorname{sign}(T-c_i)=\operatorname{sign}(a_i)$.
If this interval is empty, there are old punctures $c_i<c_j$ with
$a_i<0$ and $a_j>0$. Indeed the upper bound imposed by a negative
coefficient lies below the lower bound imposed by a positive coefficient;
distinctness excludes equality. Put $b=-a_i>0$, $d=a_j>0$,
$e=c_j-c_i>0$. Subtracting the old equations would give
\[
 bX_i^N+dX_j^N+e=0.
\]
Thus the ternary conic $bU^2+dV^2+eW^2=0$ has a point over every
finite completion. Equivalently, the quaternion algebra
$(-d/b,-e/b)$ is split at every finite prime: divide by $b$ and use
the norm equation $U^2+(d/b)V^2=-(e/b)W^2$. Both entries are negative
at the real place, where that algebra has invariant $1/2$. This contradicts
global quaternion reciprocity. The real interval is therefore nonempty,
and any center in it supplies nonzero real roots.

An ordinary completed old tuple consequently gives everywhere locally
soluble covers at each finite level. Compatibility of its global Kummer
classes supplies the preceding power maps, and hence a compatible family
of obstruction elements. If a completed new coordinate is given at the
same finite centers, its rational representative at every finite level
makes the augmented cover locally soluble at every finite prime. The same
sign-interval argument, now including the new puncture, supplies a real
point. The already proved necessity then makes every finite obstruction
element trivial. This argument also explains why no unmentioned real
center or rational old point is required by the completed assertion.

\end{proof}

\subsection{Pointed covers at every finite exponent}

\begin{corollary}[Pointed harmonic and cubic covers at every exponent]
\leavevmode\clubpenalty=10000\relax\label{cor-puncture-pointed-all-exponents}\ignorespaces
For either $\mathcal H$ or $\mathcal C$, let the old cover be
\[
 T-a=(R-a)X_a^N,\qquad
 R\in\mathbb Q\setminus\{\text{old punctures}\},\qquad 4\mid N.
\]
For any new rational puncture $c$ distinct from the old punctures,
every finite prescription of ordinary old local points avoiding $c$,
with one point at each selected place, lifts through an everywhere
locally soluble augmentation by one rational coefficient.

If $c\ne R$, then $((T-c)/(R-c),\chi)$ has zero evaluation at
every place for every common character, on the ordinary locus and
on the smooth proper model. If $c=R$, the common field is $\mathbb Q$.
These assertions hold at every prime of bad reduction, including
three, and at every level in any cofinal collection of exponents
divisible by four. In particular the exponent-eight statement includes positive fourth-power
relations, mixed relations, and common characters of order four; the
exponent-four statement includes the cubic source. Coefficients selected
at different exponents are not asserted to be compatible.
\end{corollary}

\begin{proof}
The rational point $P_R$ with $T=R$ and $X_a=1$ lies on the old
cover. In particular that cover is everywhere locally soluble.
For every new puncture $c$, the rational-point clause of
Theorem~\ref{thm-puncture-local-constancy} gives
$\gamma_{C_N,c}=1$. Its finite-prescription equivalence supplies
one rational coefficient and an everywhere locally soluble
augmentation lifting all the prescribed old points without
moving their centers.

If $c\ne R$, evaluate the extended class $(T-c,\chi)$ at $P_R$.
Its constant value at a place $v$ is $\operatorname{inv}_v(R-c,\chi)$.
Subtracting this constant cyclic class gives
\[
 \operatorname{inv}_v\left(\frac{T-c}{R-c},\chi\right)=0
\]
on every local point of the proper model, and hence on the ordinary
locus. If $c=R$, each boundary radicand is
$(R-a)/(R-a)=1$. Sending every boundary root to one gives a rational
factor of the boundary algebra. Its common abelian field is therefore
$\mathbb Q$. This argument does not divide by $R-c$.

The theorem imposes no good-reduction hypothesis on the old punctures
at any odd prime, and its dyadic assertion holds for every exponent
divisible by four. It therefore includes the prime three and applies
at each member of any cofinal collection of such exponents. These are
separate finite-level applications; they do not choose compatible
coefficients across levels.
\end{proof}

\section{Quartic local norm certificates}
We use the convention that $(a,b)$ denotes the quaternion class and
that it vanishes precisely when $a$ is a norm from the quadratic
étale algebra obtained by adjoining $\sqrt b$. This includes the
split algebra. The norm criterion and bilinearity are classical
\citep[Lemma~1.1.6, Proposition~1.1.7 and Lemma~1.2.8, pp.~14--15 and 21]{sel-CTSkoro2019}. For a finite local field this is the norm kernel in
local reciprocity \citep[I.1.1, p.~20]{sel-MilneCFT}.

\begin{lemma}[A norm forced by the fourth-power classes] \leavevmode\clubpenalty=10000\relax\label{lem-puncture-direct-conic-norm}\ignorespaces Let $F$ be a field of characteristic zero, and suppose $x,y\in F^\times$ satisfy $3x^4+y^4=4$. Put $t=3x^4/4$, and assume $t\ne-8$. Then \begin{equation}\label{eq-puncture-direct-symbol-constant} (t+8,-6)=(35,-6) \quad\text{in }\operatorname{Br}(F)[2]. \end{equation} \end{lemma}

\begin{proof}
Put $X=x^2$ and $Y=y^2$, so $3X^2+Y^2=4$ and
$t+8=(36-Y^2)/4$. If $X=1$, then $t+8=35/4$ and its quotient
by $35$ is the norm of $1/2$. Suppose $X\ne1$, and put
$u=(Y-1)/(X-1)$ and $D=u^2+3$.
Substitution in the conic equation gives
\[
 (X-1)\{D X+3-u^2+2u\}=0.
\]
If $D=0$, the second factor would force $u=-3$, contradicting
$D=0$ in characteristic zero. Therefore
\[
 X=\frac{u^2-2u-3}{D},\qquad
 Y=\frac{3-u^2-6u}{D}.
\]
In $F[s]/(s^2+6)$ we have
\[
 \begin{split}
 N(5u-3+4s)&=5(5u^2-6u+21),\\
 N(7u+3+4s)&=7(7u^2+6u+15),\\
 36-Y^2&=\frac{(5u^2-6u+21)(7u^2+6u+15)}{D^2}.
 \end{split}
\]
It follows that
\[
 \frac{t+8}{35}
  =N\left(\frac{(5u-3+4s)(7u+3+4s)}{70D}\right).
\]
The assumed nonvanishing of $t+8$ makes this element invertible,
also in the split algebra. This proves the claimed equality.
\end{proof}

\paragraph{A common quadratic character for a negative subset.}
Over any field $F$ of characteristic zero, suppose $\prod_{i\in J}D_i=-r^2$,
with $r\ne0$. In every field factor of the algebra with equations
$Z_i^4=D_i$, the element $w=\prod_{i\in J}Z_i$ satisfies $w^4=-r^2$.
Consequently $(w+r/w)^2=2r$. Thus the character $\chi_{2r}$ is
killed over every such factor. This is a local algebra argument;
none of the $D_i$ or $r$ need be rational.

\begin{lemma}[Odd-place quartic subset norms]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-odd-quartic-norm}\ignorespaces Let $F_v=\Q_p$ with $p$ odd, or $F_v=\R$, and let $k\ge1$ be an integer. If nonzero elements $x,r,d_i,w_i$ of $F_v$ satisfy \begin{equation}\label{eq-puncture-odd-quartic-data} w_i^4=x+(1-x)d_i,\qquad \prod_{i=1}^k d_i=-r^2, \end{equation} then $(x,2r)=0$. There is no bound on the number of factors. \end{lemma}

\begin{proof}
If $x=1$ the symbol vanishes. At an odd prime the preceding
common-character observation supplies exactly the hypothesis of the
normalized two-point norm lemma (Lemma~\ref{lem-puncture-odd-local-norm}), with exponent four.
That lemma gives $(x,2r)=0$. At the real place it suffices to show
$x>0$. If $x<0$, then $w_i^4=x+(1-x)d_i>0$ forces
$d_i>-x/(1-x)>0$ for every $i$. Their product could not equal
$-r^2<0$. These arguments place no restriction on the number of factors.
\end{proof}

\paragraph{Local cyclic radicands.}
We record explicitly the local version needed below. Let $F=\mathbb Q_2$,
let $s,t,c$ avoid an old finite marking $(c_i)$, and suppose all
$(s-c_i)/(t-c_i)$ are fourth powers. Set $D_i=(c-c_i)/(t-c_i)$.
Suppose their fourth-power classes are generated by $D_j$ and
$\chi$ is killed over every field factor of the joint fourth-root
algebra. Write $D_i=q_i^4D_j^{e_i}$. Every factor of
$A=F[Z]/(Z^4-D_j)$ contains a joint root tuple $(q_iZ^{e_i})_i$,
so $\chi$ kills the norms from every factor of $A$.
If $y^4=(s-c_j)/(t-c_j)$, then
\[
 N_A(y-Z)=\frac{s-c}{t-c_j},\qquad
 N_A(1-Z)=\frac{t-c}{t-c_j}.
\]
Both elements are invertible, and their norm quotient is
$(s-c)/(t-c)$. Thus this quotient has zero pairing with $\chi$.
This applies when all but one $D_i$ are fourth powers or when
all $D_i\in1+4\mathbb Z_2$, since $(1+4\mathbb Z_2)/(1+16\mathbb Z_2)$
is cyclic of order four and one member of maximal order generates
any subgroup generated by finitely many of its members.

\paragraph{Normalization changes.}
If $z_i^4=(t-c_i)/(s-c_i)$, replacing normalization at $s$ by
normalization at $t$ divides $D_i$ by $z_i^4$. It divides a
corresponding $r$ by $\prod_{i\in J}z_i^2$, a square. Thus the
character $\chi_{2r}$ is unchanged. Interchanging $s,t$ also inverts
the tested first argument and leaves vanishing unchanged.

\paragraph{Equal distance valuations.}
Suppose $v(t-c_i)=v(s-c_i)$ for all $i$, and put
$M=\max_i v(t-c_i)$ and $d=v(t-s)$. If $s=t$ there is nothing to prove.
Otherwise the fourth-power unit condition gives $d\ge M+4$.
Put $w=v(c-t)$. If $w\le M+1$, then
$(s-c)/(t-c)\in1+8\mathbb Z_2$, so it is a square.
If $w\ge M+2$, all $D_i\in1+4\mathbb Z_2$ and the cyclic-radicand
argument applies to the common character $\chi_{2r}$. These two
cases exhaust the integral valuations.

\paragraph{One close puncture.}
Translate one old puncture to zero. Suppose
\[
 e=v(t)>d=v(s),\qquad e-d\in4\mathbb Z_{>0},\qquad
 b_j=v(c_j)<d,\quad d-b_j\ge4\ (j\ne0).
\]
Normalize the negative subset relation at $t$, and put $w=v(c)$.
If $w\ge d$, all $D_j$, $j\ne0$, lie in $1+16\mathbb Z_2$,
so the cyclic argument applies. Suppose $w<d$, and set $h=d-w$.
For $h\ge3$ the quotient $x=(t-c)/(s-c)$ lies in $1+8\mathbb Z_2$.
For $h=1,2$ one has
\[
 v(D_0)=w-e\equiv-h\pmod4,\qquad
 D_j\in1+2^{4-h}\mathbb Z_2\quad(j\ne0).
\]
If $h=1$, a negative square product cannot contain $D_0$, because
its valuation would be odd, and cannot omit $D_0$, because the
product would be one modulo eight rather than seven. This case is
therefore impossible under the negative subset relation.
If $h=2$, a negative square product must contain $D_0$:
otherwise it is one modulo four. Its valuation then gives
$v(r)=v(D_0)/2$ odd, so $v(2r)$ is even. Also $x\equiv5\pmod8$.
The dyadic Hilbert formula for an odd unit $x\equiv5\pmod8$ is
$(x,b)=(-1)^{v(b)}$. Hence $(x,2r)=0$ in the Brauer group.
This proves the local claim for every negative subset.

\begin{lemma}[Dyadic powers and a deep boundary disc] \leavevmode\clubpenalty=10000\relax\label{lem-puncture-dyadic-deep-quartic}\ignorespaces For every $j\ge1$, \begin{equation}\label{eq-puncture-dyadic-unit-powers} (\Z_2^\times)^{2^j}=1+2^{j+2}\Z_2. \end{equation} Suppose an old puncture set consists of $0$ and finitely many nonzero numbers $b\in\Q_2$ with $v_2(b)\le0$. Let $R,T,c$ avoid this set and have $c\ne R,T$. Assume all old difference ratios are fourth powers and $v_2(R),v_2(T)\ge4$. If for a nonempty subset $J$ \begin{equation}\label{eq-puncture-deep-negative-relation} \prod_{a\in J}\frac{c-a}{R-a}=-r^2, \end{equation} then $((T-c)/(R-c),2r)=0$ in $\operatorname{Br}(\Q_2)$. \end{lemma}

\begin{proof}
For completeness the power formula follows from
$\mathbb Z_2^\times=\{\pm1\}\times(1+4\mathbb Z_2)$.
The series $\log(1+z)=\sum_{k\ge1}(-1)^{k+1}z^k/k$ and
$\exp(z)=\sum_{k\ge0}z^k/k!$ converge on $4\mathbb Z_2$,
preserve its valuation, and are inverse there. The higher terms
have strictly greater valuation than the first, which also proves
these assertions by their formal identities and convergent substitution.
Thus raising to $2^j$ maps $1+4\mathbb Z_2$ onto
$1+2^{j+2}\mathbb Z_2$, and the sign disappears for $j\ge1$.

If $v(R)=v(T)$, their distances to every old puncture have equal
valuations: all nonzero old punctures have valuation at most zero,
whereas $v(R),v(T)\ge4$. Apply the equal-distance argument.
If the valuations differ, interchange the parameters to make $t$
the closer one. The difference is a positive multiple of four,
and the smaller parameter valuation exceeds every nonzero puncture
valuation by at least four. The one-close-puncture argument applies.
The normalization observation preserves $\chi_{2r}$ throughout.
\end{proof}

\paragraph{Inversion and a negative subset.}
Lemma~\ref{lem-puncture-dyadic-harmonic-cubic-pair-classification} is purely a statement
about old fourth-power ratios and valuations. At exponent four it
says that a pair for the harmonic or cubic marking has equal distance
valuations, satisfies the preceding one-close-puncture hypotheses,
or has all closer distances of valuation $q$ and all farther distances
of valuation $d<q$, with
\[
 q\le-5\text{ for the harmonic marking},\qquad
 q\le-4\text{ for the cubic marking},\qquad q-d\in4\mathbb Z_{>0}.
\]
In the last case invert the coordinate. The new old markings are
$\{0,1,2\}$ and $\{0,1,3/2,-3\}$ respectively. The smaller
parameter valuation is $-q$, exceeding every nonzero old puncture
valuation by at least four; hence the one-close-puncture argument
applies to the inverted parameters.

Here is the complete transport of a negative subset, to ensure
that this local use does not assume rational parameters. Normalize
at $R$ and write $D_a=(c-a)/(R-a)$. After inversion the radicands
are $D'_0=D_0^{-1}$ and $D'_{1/a}=D_a/D_0$ for $a\ne0$.
Let $j$ be the number of nonzero members of the old subset and let
$\delta\in\{0,1\}$ record whether zero belongs to it. Keep those
$j$ nonzero members in the transformed subset, and include zero
with multiplicity $\varepsilon\in\{0,1\}$ chosen so
$\varepsilon\equiv j+\delta\pmod2$. With
$s=(j+\delta+\varepsilon)/2$ the new product is
\[
 -r^2D_0^{-2s}=-(rD_0^{-s})^2.
\]
This new subset is nonempty: if empty, the product would be one,
a negative square in $\mathbb Q_2$, which is impossible.
The normalized first argument becomes $x'=xR/T$, a fourth-power
multiple of $x$. Finally $(x,D_0)=0$. If $D_0$ is a square the class is already zero.
Otherwise, if $z^4=T/R$, then
\[
 x=\frac{z^4-D_0}{1-D_0}
   =N_{\mathbb Q_2(\sqrt{D_0})/\mathbb Q_2}
          \frac{z^2-\sqrt{D_0}}{1-\sqrt{D_0}}.
\]
Both denominators and norms are nonzero since $c\ne R,T$.
Thus replacing $r$ by $rD_0^{-s}$ does not change the desired
Hilbert pairing. This proves full local transport.

\begin{lemma}[The cubic-source dyadic subsets] \leavevmode\clubpenalty=10000\relax\label{lem-puncture-cubic-quartic-local}\ignorespaces Let $\mathcal C=\{0,1,2/3,-1/3\}$. Suppose $R,T,c\in\Q_2\setminus\mathcal C$, $c\ne R,T$, and $(T-a)/(R-a)\in\Q_2^{\times4}$ for every $a\in\mathcal C$. For every nonempty subset $J\subset\mathcal C$ and every $r\in\Q_2^\times$ with \begin{equation}\label{eq-puncture-cubic-negative-subset} \prod_{a\in J}\frac{c-a}{R-a}=-r^2, \end{equation} one has \begin{equation}\label{eq-puncture-cubic-quartic-vanishing} ((T-c)/(R-c),2r)=0. \end{equation} All four parameters are local; no rational base point is required. \end{lemma}

\begin{proof}
Apply Lemma~\ref{lem-puncture-dyadic-harmonic-cubic-pair-classification} at exponent four. The
equal-distance and one-close-puncture cases have just been proved
for every local negative subset. In its third case apply the explicit
inversion and subset transport just established. If $R=T$ the first
argument is one. All operations occur in $\mathbb Q_2$; no global
point or rational parameter is used.
\end{proof}

\begin{lemma}[The harmonic dyadic triple]\leavevmode\clubpenalty=10000\relax\label{lem-puncture-harmonic-quartic-local}\ignorespaces Put $F(z)=z(z-1)(z-1/2)$. Let $R,T,c\in\Q_2\setminus\{0,1,1/2\}$, with $c\ne R,T$, and suppose \begin{equation}\label{eq-puncture-harmonic-quartic-ratios} T/R,\quad (T-1)/(R-1),\quad (T-1/2)/(R-1/2) \in\Q_2^{\times4}. \end{equation} For every local $r\ne0$ with $r^2=-F(c)/F(R)$, \begin{equation}\label{eq-puncture-harmonic-quartic-vanishing} ((T-c)/(R-c),2r)=0. \end{equation} No rationality assumption is imposed on $R,T,c,r$. \end{lemma}

\begin{proof}
This is the same local argument for the harmonic marking, with
$J$ equal to all three old punctures. Its negative subset product
is $F(c)/F(R)=-r^2$. The three cases and inversion transport apply
with the bounds explicitly stated above.
\end{proof}

\begin{proposition}[A cyclotomic norm family] \leavevmode\clubpenalty=10000\relax\label{prop-puncture-cyclotomic-norm-family}\ignorespaces Let $a,b,a+b\ne0$, write $n=2^rv$ with $v$ odd and $r\ge2$, and on $aX^n-bY^n=1$ put $T=aX^n$ and $c=a/(a+b)$. For every character $\chi$ of $\Q(\mu_{2^{r+1}})$, \begin{equation}\label{eq-puncture-cyclotomic-constant} (T-c,\chi)=\left(\frac{ab}{a+b},\chi\right). \end{equation} \end{proposition} \sourcecredit{The inputs are \citet[Section~1.2.2, pp.~21--22]{sel-CTSkoro2019}.} \begin{proof} In the function field of the displayed curve,
\[
 T-c=\frac{ab}{a+b}(X^n+Y^n).
\]
Put $K=\mathbb Q(\zeta_{2^{r+1}})$. Since
$\Phi_{2^{r+1}}(Z)=Z^{2^r}+1$ and $2^r$ is even,
\[
 N_{K/\mathbb Q}(X^v+\zeta_{2^{r+1}}Y^v)=X^n+Y^n.
\]
The same identity holds for the base-changed finite étale algebra
if the function field intersects $K$. Every character of $K$ factors through a cyclic subextension.
Norm transitivity reduces to its norm. To see the vanishing directly,
write a cyclic algebra as in \citet[Section~1.2.2, pp.~21--22]{sel-CTSkoro2019}.
If its parameter is $N(z)$, replacing its crossed generator by
$z^{-1}$ times that generator makes its power one. The resulting
algebra acts on the cyclic field by multiplication and its Galois
action, and is its full endomorphism algebra. Thus a norm gives
the zero Brauer class. Hence the nonconstant
factor contributes zero. The identity also specializes at every
ordinary point where $T-c\ne0$, since its norm is then nonzero.
\end{proof}

\begin{corollary}[All quartic common characters away from two] \leavevmode\clubpenalty=10000\relax\label{cor-puncture-quartic-odd-constancy}\ignorespaces For any rational punctures and rational nonzero coefficients in a quartic old cover, every common-character evaluation $(T-c,\chi)$ is constant on ordinary old local points avoiding $c$ at every odd prime and at the real place. If the cover is pointed by a rational $R$ with coefficients $a_i=R-c_i$ and $R\ne c$, its normalized evaluations vanish there. Its finite-character initialization test then reduces exactly to the dyadic normalized evaluations. \end{corollary}

\begin{proof}
Theorem~\ref{thm-puncture-local-constancy}, with exponent four,
applies to arbitrary rational old markings at every odd prime and
at the real place. If $R$ is a rational point with coefficients
$R-c_i$, evaluation at $R$ subtracts the constant class
$(R-c,\chi)$, so every normalized evaluation at those places is zero.
Apply Theorem~\ref{thm-puncture-finite-character-test}.
Enlarge its finite controlled set, if necessary, to contain two
and the supports of $R-c$ and the coefficients of the rational point.
The reciprocity sum of the constant $(R-c,\chi)$ is zero, and its
invariants outside this enlarged set vanish. Subtracting these
constant invariants from the criterion therefore leaves exactly
\[
 \operatorname{inv}_2\left(\frac{T(P_2)-c}{R-c},\chi\right)=0
 \quad\text{for every common character }\chi.
\]
The finite-character theorem is an equivalence preserving the
prescribed local points, so this is exactly the initialization test,
not merely a necessary condition.
\end{proof}

\section{An analytic cusp map and its first finite obstruction}

The congruence representation does not retain every finite neighborhood of a local section.
The next theorem determines that loss explicitly on each odd-prime disk.
Its mechanism is the signed Tate parameter: an ordered, paired comparison gives
one geometric congruence conjugator, while principal-unit depth supplies the
first abelian cover that separates the sections. The uniformization and finite
torsion construction are Tate's; the transcendence clause uses the exact
Mahler--Manin theorem recorded by Gramain at the cited passage.
\begin{theorem}[The analytic cusp parameter and its first separating level]\leavevmode\clubpenalty=10000\relax\label{thm-legendre-odd-cusp-map}\ignorespaces
Write $\Pi=\Pi_U=\pi_1(U)$, $\Delta=\Delta_U=\pi_1(U_{\overline{\mathbb Q}})$, $H$ for the image of geometric monodromy of the full Legendre Tate system, $C=\ker(\Delta\to H)$ and $E_H=\Pi/C$. Let $p$ be an odd prime.  There is an explicit analytic isometry
and bijection
\begin{equation}\label{eq-legendre-odd-cusp-map-1}
\Theta_p:p\Z_p\longrightarrow p\Z_p,\qquad
 \Theta_p(t)=t\sqrt{F(t)}=16\sqrt{q(t)},
\end{equation}
where $q(t)=t^2F(t)/256$ is the formal Legendre Tate parameter,
and $\sqrt{F(t)}$ is the square root with constant term one.
The notation $\sqrt{q(t)}$ denotes the analytic branch
$t\sqrt{F(t)}/16$.
For every nonzero $x\in p\Z_p$, the point section $s_x$ and
the cusp-zero section with tangent $\Theta_p(x)$ have
geometrically conjugate images in the full Legendre
congruence extension over $G_{\Q_p}$, with conjugator in $H$.

Put $e=v_p(x)>0$.  Their abelian Kummer images modulo $p^k$
agree for $0\le k<e$.  At level $p^e$ they differ, and the
specified finite étale cover
\begin{equation}\label{eq-legendre-odd-cusp-map-2}
z^{p^e}=1-t
\end{equation}
lifts the cusp section but not $s_x$.
This cover does not factor through $H$.
Indeed the geometric pro-$p$ projection of $s_x$ lies in none
of the three cusp packets, already in its abelian quotient
modulo $p^e$.
The first separating level just asserted concerns these
abelian $p$-power Kummer images.

If $x$ is rational, the ordinary local tangent $\Theta_p(x)$
is transcendental over $\Q$.
All these assertions concern local sections over $\Q_p$. \end{theorem} \sourcecredit{The inputs are \citet[author-PDF p.~5, (17$'$)--(18)]{sel-Tate1995}; \citet[author-PDF p.~2, (1)--(2)]{sel-Tate1995}; \citet[author-PDF pp.~18--19,
``Points of finite order'']{sel-Tate1995}; \citet[printed pp.~73--74; PDF pp.~2--3]{sel-Gramain1999}; \citet[author-PDF p.~5, (17$'$)]{sel-Tate1995}.} \begin{proof} \par\smallskip\noindent\textbf{Notation and the exact prior geometric input.}\par

Put
\[
 U=\mathbb P^1_{\Q}\setminus\{0,1,\infty\},\qquad
 E_t:\ y^2=x(x-1)(x-t),\qquad
 P=(0,0),\quad Q=(1,0),\quad R=(t,0).
\]
The symbols $P,Q,R$ specify the ordered nonzero two-torsion.  For a field
$K$ of characteristic zero, write $G_K=\operatorname{Gal}(\overline K/K)$.  Let
$\Pi=\pi_1(U)$, let $\Delta$ be its geometric subgroup, and let $\rho$ be
the full integral Legendre Tate representation.  Thus
\[
 H=\rho(\Delta),\qquad C_H=\ker(\Delta\longrightarrow H),
 \qquad E_H=\Pi/C_H.
\]
The letter $c$ will denote a tangent, to avoid confusing it with $C_H$.

Proposition~\ref{prop-legendre-congruence-abelianization} gives the marked geometric input
\begin{equation}\label{c3odd-eq-H}
\begin{split}
 H&=H_2\times\prod_{\ell\text{ odd}}\operatorname{SL}_2(\Z_\ell),\\
 H_2&=\left\{\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\operatorname{SL}_2(\Z_2):
 a,d\equiv1\pmod4,\quad b,c\equiv0\pmod2\right\}.
\end{split}
\end{equation}
The positive meridians of $0,1$ are respectively
\[
 U(2)=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 L(-2)=\begin{pmatrix}1&0\\-2&1\end{pmatrix}.
\]
The marked abelian quotient, used below to explain the cubic compatibility, is also given by that proposition
\begin{equation}\label{c3odd-eq-H-ab}
\begin{split}
 T:=\Delta^{\mathrm{ab}}&=\widehat\Z(1)^2,\\
 T\longrightarrow H^{\mathrm{ab}}
   &=(\Z/8(1))^2\oplus\Z/3(1),\\
 (a,b)&\longmapsto(a\bmod8,b\bmod8,a+b\bmod3).
\end{split}
\end{equation}
In particular, no assertion that all odd local factors are perfect will be
used.  The cubic factor at three is retained.

The two Kummer functions are $t$ and $1-t$.  A point section at $x$ has
abelian Kummer image $([x],[1-x])$.  A tangent section at $0$ with tangent
$c$ in the coordinate $t$ has image $([c],1)$.  These assertions follow
directly by taking the tangential fiber of the covers obtained by adjoining
roots of these two functions.  All local sections below are over the stated
$K=\Q_p$; no globalization is asserted.

\par\smallskip\noindent\textbf{The normalized nome and the analytic isometry.}\par

The invariants of the displayed Legendre equation are
\begin{equation}\label{c3odd-eq-legendre-j}
 c_4=16(1-t+t^2),\quad
 \Delta_E=16t^2(1-t)^2,\quad
 j(E_t)=\frac{256(1-t+t^2)^3}{t^2(1-t)^2}.
\end{equation}
For the Tate curve, the integral expansions give
\[
 j(q)=q^{-1}+744+196884q+\cdots,
 \qquad J(q):=j(q)^{-1}\in q+q^2\Z[[q]].
\]
The integral discriminant product and the displayed $j$ expansion are in
\citet[author-PDF p.~5, (17$'$)--(18)]{sel-Tate1995}.  Formal reversion of a
series with linear coefficient one involves no divisions: coefficient $n$
of the inverse is the negative of an expression in earlier coefficients.
Consequently
\[
 q(J)\in J\Z[[J]],\qquad q(J)=J+744J^2+\cdots.
\]
Substitution of
\[
 J(E_t)=\frac{t^2(1-t)^2}{256(1-t+t^2)^3}
\]
therefore yields the uniquely normalized formal parameter
\begin{equation}\label{c3odd-eq-qF}
 q(t)=\frac{t^2}{256}F(t),\qquad
 F(t)\in1+t\Z[1/2][[t]],\qquad F(t)=1+t+O(t^2).
\end{equation}
The linear term follows already from
$(1-t)^2(1-t+t^2)^{-3}=1+t+O(t^2)$; higher terms of $q(J)$ begin
in degree four in $t$.

There is a unique square root
\begin{equation}\label{c3odd-eq-S}
 S(t)=\sqrt{F(t)}\in1+t\Z[1/2][[t]],\qquad
 S(t)=1+\frac{t}{2}+O(t^2).
\end{equation}
Indeed its coefficient in degree $n$ is found recursively by dividing by
$2$, so no odd denominator occurs.  Define
\begin{equation}\label{c3odd-eq-theta}
 \Theta(t)=tS(t),\qquad r(t)=\frac{\Theta(t)}{16}.
\end{equation}
Then $r(t)^2=q(t)$ and $r(t)=t/16+O(t^2)$.  The notation
$\sqrt{q(t)}$ throughout means this signed analytic branch $r(t)$.

\par\smallskip\noindent\textbf{The analytic assertion.}\par

For every odd prime $p$, the series $\Theta$ defines an analytic isometry
and a bijection $p\Z_p\longrightarrow p\Z_p$.  For every nonzero
$x\in p\Z_p$, writing $e=v_p(x)$ gives
\[
 v_p(\Theta(x))=e,\qquad
 v_p(S(x)-1)=e,\qquad v_p(q(x))=2e.
\]

\par\emph{Derivation of the analytic assertion.}
All coefficients of $F,S,\Theta$ lie in $\Z_p$, hence their series
converge on $p\Z_p$.  Write $\Theta(t)=t+\sum_{n\ge2}a_nt^n$.
For distinct $s,t\in p\Z_p$,
\[
 \frac{\Theta(t)-\Theta(s)}{t-s}
 =1+\sum_{n\ge2}a_n\sum_{j=0}^{n-1}t^{n-1-j}s^j
 \in1+p\Z_p.
\]
The convergent tail lies in $p\Z_p$, so this factor is a unit and
$v_p(\Theta(t)-\Theta(s))=v_p(t-s)$.  This proves the isometry.

Put $B(t)=\Theta(t)-t\in t^2\Z_p[[t]]$.  The same computation gives
\[
 |B(t)-B(s)|_p\le p^{-1}|t-s|_p.
\]
For each $z\in p\Z_p$, the map $t\mapsto z-B(t)$ takes the complete
disk $p\Z_p$ into itself and is a strict contraction.  Its unique fixed
point satisfies $\Theta(t)=z$, proving surjectivity and uniqueness.
Equivalently, formal reversion gives an inverse in
$t+t^2\Z[1/2][[t]]$, convergent on this disk.

Finally $S(x)\in1+p^e\Z_p$, and
$S(x)-1=x/2+x^2\Z_p$ has valuation exactly $e$, because $p$ is odd.
The remaining valuation assertions follow from \eqref{c3odd-eq-qF} and
\eqref{c3odd-eq-theta}.

Thus the analytic map required in the target statement is
\[
 \boxed{\Theta_p(t)=t\sqrt{F(t)}=16\sqrt{q(t)}}.
\]
This proof supplies both its global bijectivity on the entire indicated
disk and its exact distance-preserving property, not merely a local
inverse near one point.

\par\smallskip\noindent\textbf{Ordered Tate uniformization and the branch.}\par

The ordered two-torsion determines which signed Tate parameter realizes the required geometric comparison.
Use the Tate model
\[
 \mathcal E_q:\ Y^2+XY=X^3-b_2(q)X-b_3(q).
\]
Its multiplicative uniformization has $X$ coordinate
\begin{equation}\label{c3odd-eq-Tate-X}
 X(u,q)=\sum_{n\in\Z}\frac{q^nu}{(1-q^nu)^2}
       -2\sum_{n\ge1}\frac{q^n}{(1-q^n)^2}.
\end{equation}
This is \citet[author-PDF p.~2, (1)--(2)]{sel-Tate1995}.  The map is a group
uniformization with kernel $q^{\Z}$ by his Theorem~1 on author-PDF p.~6.

Set $q=r^2$ and let
\[
 \alpha(r)=X(r,r^2),\qquad
 \beta(r)=X(-1,r^2),\qquad
 \gamma(r)=X(-r,r^2),\qquad
 d(r)=\beta(r)-\alpha(r).
\]
The three classes $r,-1,-r$ are precisely the three nonzero points of
order two in the multiplicative uniformization.  Formula
\eqref{c3odd-eq-Tate-X}, or its positive-index version, gives
\begin{equation}\label{c3odd-eq-root-leading}
 \alpha(r)=2r+O(r^2),\quad
 \beta(r)=-\frac14+O(r^2),\quad
 \gamma(r)=-2r+O(r^2),
 \quad -4d(r)\in1+r\Z[1/2][[r]].
\end{equation}
All these statements are integral over $\Z[1/2]$.  For example, the two
leading contributions to $X(r,r^2)$ are both
$r/(1-r)^2$, while $X(-1,0)=-1/4$.

After completing the square with $V=Y+X/2$, the Tate equation is
\[
 V^2=(X-\alpha)(X-\beta)(X-\gamma).
\]
The change $X=\alpha+d z$ gives
\begin{equation}\label{c3odd-eq-cross-ratio}
 V^2=d^3z(z-1)(z-\lambda(r)),\qquad
 \lambda(r)=\frac{\gamma(r)-\alpha(r)}{\beta(r)-\alpha(r)}
          =16r+O(r^2).
\end{equation}
Therefore
\begin{equation}\label{c3odd-eq-marking}
 P\longleftrightarrow r,\qquad
 Q\longleftrightarrow-1,\qquad
 R\longleftrightarrow-r
\end{equation}
under this ordered Legendre presentation.

For completeness, this formal $\lambda$ is the branch inverse to
$r(t)$ in \eqref{c3odd-eq-theta}.  Equation \eqref{c3odd-eq-cross-ratio} implies
$j(E_{\lambda(r)})=j(r^2)$, hence the formal inverse $q(J)$ implies
$q(\lambda(r))=r^2$.  Both $r(\lambda(r))$ and $r$ have leading
coefficient one as series in $r$, and their squares are equal, so
$r(\lambda(r))=r$.  Formal reversion now gives
\begin{equation}\label{c3odd-eq-lambda-inverse}
 \lambda(r(t))=t.
\end{equation}
Consequently the marking \eqref{c3odd-eq-marking} applies to the actual curve
$E_t$ with $r=r(t)$, not to an unspecified cross-ratio transform.

Write $D(r)=-4d(r)\in1+r\Z[1/2][[r]]$.  Its square root with
constant term one exists over the same ring.  Since
\[
 d(r)=-\frac14D(r),
\]
the quadratic twist in \eqref{c3odd-eq-cross-ratio} is the constant class of
$-1$ on every odd-prime disk.  More explicitly, $d(r)^3$ has squareclass
$-1$, because $D(r)$ is a square and $1/4$ is a square.  For
$t\in p\Z_p\setminus\{0\}$, all the displayed series converge,
and the ordered Tate presentation of $E_t$ is therefore the twist of
$\mathcal E_{q(t)}$ by $\chi_{-1}$.  The same constant twist occurs in
the formal cusp system.  This verifies the twist rather than discarding
it at primes congruent to three modulo four.

\par\smallskip\noindent\textbf{The full integral system and the geometric conjugator.}\par

\par\smallskip\noindent\textbf{Torsion at every integer level.}\par

The finite-order construction of \citet[author-PDF pp.~18--19,
``Points of finite order'']{sel-Tate1995} identifies $\mathcal E_q[m]$ with
the group scheme whose points are represented by pairs $(a,i)$ satisfying
\[
 a^m=q^i,
\]
modulo $(a,i)\sim(aq^j,i+jm)$.  It gives the exact sequence
\begin{equation}\label{c3odd-eq-finite-Tate}
 0\longrightarrow\mu_m\longrightarrow\mathcal E_q[m]
  \longrightarrow\Z/m\Z\longrightarrow0
\end{equation}
and the Weil pairing in these coordinates.  For a characteristic-zero
local field, this applies to every positive integer $m$, including those
divisible by the residue characteristic.  Passing to all prime-power
inverse limits gives the full integral Tate system with its Weil
pairings.  In particular this argument has no prime-to-$p$ restriction.

Here is the tangential specialization explicitly.  For the formal family
\eqref{c3odd-eq-qF}, the multiplicative parameter is
\[
 q(t)=\frac{t^2}{256}F(t),\qquad F(0)=1.
\]
At a tangent $c\in K^\times$ in the coordinate $t$, an $m$th root of
the unit $F(t)$ with constant coefficient one has tangential value one;
the leading monomial $t$ has tangential value $c$.  Applying this to the
pair description above gives the same finite group scheme and Galois
module as \eqref{c3odd-eq-finite-Tate} for
\begin{equation}\label{c3odd-eq-cusp-q}
 q_c=\frac{c^2}{256}.
\end{equation}
The identifications respect the group laws, transition maps, the toric
subgroup and quotient, and the Weil pairing, because all these operations
are present in the same multiplicative pair description.  They also
retain the common twist $\chi_{-1}$.

Crucially, the ordered two-torsion survives this construction with its
sign: the formal point $P$ has multiplicative parameter
\[
 r(t)=\frac{t}{16}\sqrt{F(t)},
\]
so its tangential value is $c/16$.  The values for $Q,R$ are respectively
$-1,-c/16$.  Thus the signed square root in the cusp system is $c/16$,
not an unspecified square root of $q_c$.

This formal tangential operation does not require a physical $p$-adic
evaluation of every formal series $F(t)^{1/p^n}$.  Such an evaluation
would in general be illegitimate.  For an actual point, the finite Tate
module is instead constructed from actual algebraic roots of the number
$q(x)$; after the equality of parameters below, the same actual roots
can be used on both sides at every level.

\par\smallskip\noindent\textbf{Equality of the parameters, pairing, and marking.}\par

Fix an odd prime $p$, put $K=\Q_p$, and take
$x\in p\Z_p\setminus\{0\}$.  Define
\begin{equation}\label{c3odd-eq-c-choice}
 c=\Theta_p(x)=x\sqrt{F(x)}.
\end{equation}
Then
\[
 q_c=c^2/256=q(x),\qquad c/16=r(x).
\]
The point system and the tangent system consequently have exactly the
same multiplicative pair construction at every integer torsion level,
the same quadratic twist, and the same three marked order-two points.
Their integral comparisons are compatible across all levels and preserve
the Weil pairing.  Hence there are symplectic $G_K$-equivariant
isomorphisms
\begin{equation}\label{c3odd-eq-integral-isom}
 M_\ell:T_\ell(E_x)\xrightarrow{\sim}
                  L_{c,\ell}\qquad(\text{every prime }\ell),
\end{equation}
whose two-adic member respects the given ordering of $P,Q,R$.
The branch condition is used precisely in the equality $c/16=r(x)$.

\par\smallskip\noindent\textbf{From the integral comparison to an element of $H$.}\par

Use compatible geometric paths to express both section representations
in the fixed Legendre reference fiber.  Symplecticity and the ordered
two-torsion give
\[
 M_\ell\in\operatorname{SL}_2(\Z_\ell)\quad\text{for all }\ell,
 \qquad M_2\equiv I\pmod2.
\]
Write $M_2=\begin{pmatrix}a&b\\c&d\end{pmatrix}$.  The off-diagonal
entries are even.  The determinant equation implies
$ad\equiv1\pmod4$, so either both $a,d$ are $1$ modulo four or both
are $3$ modulo four.  In the first case put $h_2=M_2$; in the second put
$h_2=-M_2$.  The scalar $-I$ centralizes the arithmetic representation,
so $h_2$ is still an intertwiner.  It is in $H_2$ in either case.  For
odd $\ell$ put $h_\ell=M_\ell$.  By \eqref{c3odd-eq-H},
\begin{equation}\label{c3odd-eq-h-in-H}
 h=(h_\ell)_\ell\in H.
\end{equation}

Finally the natural map
\[
 E_H\longrightarrow\operatorname{GL}_2(\widehat\Z)\times G_{\Q},\qquad
 \overline\gamma\longmapsto(\rho(\gamma),\pi(\gamma))
\]
is injective: an element in its kernel has a representative in
$\Delta$ with trivial $\rho$, hence lies in $C_H$.  The same assertion
holds after pullback to $G_K$.  Equality of the intertwined matrices and
of their common arithmetic projection therefore yields equality in this
extension itself:
\begin{equation}\label{c3odd-eq-H-conjugacy}
 h\,s_x(g)\,h^{-1}=s_{0,c}(g)
 \qquad(g\in G_K)
\end{equation}
after replacing representatives by the chosen compatible paths.
This proves geometric conjugacy by an element of $H$, as required.
It is stronger than unmarked $\operatorname{GL}_2$-conjugacy.

\par\smallskip\noindent\textbf{The exact first abelian $p$-power separation.}\par

For the remainder of this section let $p$ be odd and write
$e=v_p(x)>0$, $c=\Theta_p(x)$.  The decomposition
\[
 K^\times=p^{\Z}\times\mu_{p-1}\times(1+p\Z_p)
\]
and the mutually inverse maps $\log,\exp$ between $1+p\Z_p$ and
$p\Z_p$ show that, for $u\in1+p\Z_p$ and $k\ge0$,
\begin{equation}\label{c3odd-eq-power-criterion}
 u\in(K^\times)^{p^k}
 \quad\Longleftrightarrow\quad
 \log u\in p^{k+1}\Z_p.
\end{equation}
Indeed any root of a principal unit must have valuation zero and trivial
Teichm\"uller factor, since raising to $p^k$ is an automorphism of
$\mu_{p-1}$.  On principal units the power map corresponds to
multiplication by $p^k$ under the logarithm.

The first nonzero terms give the exact valuations
\begin{equation}\label{c3odd-eq-logs}
 v_p(\log(1-x))=e,
 \qquad v_p\!\left(\log\frac{c}{x}\right)
       =v_p(\log S(x))=e.
\end{equation}
For the first equality, $\log(1-x)=-x-x^2/2-\cdots$ has leading
term of strictly smaller valuation than the remaining terms on this
odd-prime disk.  Equivalently, $\log$ preserves the depth of a
principal unit.  For the second, the analytic assertion above gives
$S(x)-1=x/2+x^2\Z_p$, again of exact depth $e$.

At exponent $p^k$ the two abelian images are
\[
 \bigl([x]_{p^k},[1-x]_{p^k}\bigr)
 \quad\text{and}\quad
 \bigl([c]_{p^k},1\bigr)
 \qquad\text{in }(K^\times/(K^\times)^{p^k})^2.
\]
By \eqref{c3odd-eq-power-criterion}--\eqref{c3odd-eq-logs} these agree for
$0\le k<e$; both their ratios are then $p^k$th powers.  At $k=e$,
$1-x$ is not a $p^e$th power, and indeed $c/x$ is not either.  Thus
$p^e$ is exactly the first separating level in this abelian $p$-power
tower.  The assertion is confined to this tower: it does not assert
minimality among all finite nonabelian quotients.

\par\smallskip\noindent\textbf{The specified cover and its failure to factor through $H$.}\par

Consider
\begin{equation}\label{c3odd-eq-specified-cover}
 V\longrightarrow U_K,\qquad z^{p^e}=1-t.
\end{equation}
It is finite \emph{étale}: $1-t$ is invertible on $U$, hence $z$ is
invertible, and the derivative $p^ez^{p^e-1}$ is invertible over the
characteristic-zero field $K$.  It is geometrically connected, since
the valuation at the removed point $t=1$ of $1-t$ is one, and therefore
$1-t$ cannot be a nontrivial $d$th power for any prime $d\mid p^e$.

The fiber of the tangential section at zero has equation $z^{p^e}=1$,
so the rational element $z=1$ supplies a lift of that section.  The
fiber of the point section has equation $z^{p^e}=1-x$, which has no
$K$-point by \eqref{c3odd-eq-logs}.  Equivalently, the finite $G_K$-set
attached to this fiber has no fixed point, so that section has no lift.

If the geometric quotient of \eqref{c3odd-eq-specified-cover} factored through
$H$, the normal subgroup $C_H$ would act trivially on the geometric
cover.  Its arithmetic finite permutation action would consequently
factor through $E_H$.  The $H$-conjugacy \eqref{c3odd-eq-H-conjugacy} would
then conjugate the two induced $G_K$-actions on the cover fiber and
preserve the existence of a fixed point.  This contradicts the preceding
paragraph.  Hence this specified cover does not factor through $H$.
This argument works uniformly at three as well as at every larger odd
prime.

\par\smallskip\noindent\textbf{Exclusion of all three pro-$p$ cusp packets.}\par

Write the Kummer groups additively in this paragraph.  At an odd prime,
the abelian image modulo $p^e$ of any section in the cusp-zero packet is
of the form
\[
 (A,0).
\]
The cusp-one packet has the form $(0,B)$.  At infinity, the ratio of the
two coordinate functions is $-1$ at the cusp, so its packet has the form
$(D,D)$: the class of $-1$ vanishes modulo every odd $p$-power because
$(-1)^{p^e}=-1$.  These formulas hold for arbitrary completed pro-$p$
tangents, not only ordinary tangents in $K^\times$.

For the point section put
\[
 A_x=[x]_{p^e},\qquad B_x=[1-x]_{p^e}.
\]
The class $B_x$ is nonzero by \eqref{c3odd-eq-logs}, excluding the zero
packet.  The valuation homomorphism to $\Z/p^e\Z$ sends both $A_x$
and $A_x-B_x$ to the ordinary integer $e$.  Since
\[
 0<e<p^e,
\]
that image is nonzero.  Thus $A_x\ne0$, excluding the one packet, and
$A_x\ne B_x$, excluding the infinity packet.  These are invariants of
the geometric conjugacy class after abelian projection.  Consequently
the image of $s_x$ in the geometric pro-$p$ extension belongs to none
of the three cusp packets, already in its abelian quotient modulo
$p^e$.

\par\smallskip\noindent\textbf{Transcendence of an ordinary rational-input tangent.}\par

We use the theorem of Barr\'e-Sirieix, Diaz, Gramain and
Philibert on the Mahler--Manin conjecture. For the modular
Fourier series on $0<|q|_p<1$ in $\mathbb C_p$ it gives
\[
     j(q)\in\overline{\Q}\quad\Longrightarrow\quad
     q\notin\overline{\Q}.
\]
Here we use the statement in Gramain's account
\cite[pp.~73--74 and reference BDGP on p.~88]{sel-Gramain1999}.
He writes $J$ for the series with $J(e^{2\pi i\tau})=j(\tau)$
and explains the $p$-adic scope of the argument on p.~74.
Thus his $J$ has exactly our Tate parameter. We rely on this
account of the result in \emph{Inventiones mathematicae}
124 (1996), 1--9.

Suppose now that $x\in\Q\cap p\Z_p$ is nonzero.  The point is in
$U(K)$ since $1\notin p\Z_p$, and \eqref{c3odd-eq-legendre-j} gives
$j(E_x)\in\Q$. The analytic assertion above gives
$0<|q(x)|_p<1$.  If the ordinary tangent $c=\Theta_p(x)$ were algebraic
over $\Q$, then
\[
 q(x)=c^2/256
\]
would also be algebraic.  The $p$-adic theorem would force
$j(q(x))$ to be transcendental, contradicting
$j(q(x))=j(E_x)\in\Q$.  Therefore
\[
 \boxed{\Theta_p(x)\text{ is transcendental over }\Q.}
\]
This conclusion concerns the ordinary element of $\Q_p^\times$ defined
by the convergent analytic series, not merely a completed Kummer class.

\par\smallskip\noindent\textbf{The cubic compatibility at three.}\par

The full conjugacy proof already establishes compatibility with every
quotient of $H$.  The following exact identity is an explicit explanation at the exceptional physical prime three, where the common cubic
abelian coordinate must be retained.

Let
\[
 \mathcal P(q)=\prod_{n\ge1}(1-q^n),\qquad
 d_t=d(r(t)),\qquad D_t=-4d_t\in1+t\Z[1/2][[t]].
\]
The discriminant product of \citet[author-PDF p.~5, (17$'$)]{sel-Tate1995}
and the change of variables \eqref{c3odd-eq-cross-ratio} give
\[
 q(t)\mathcal P(q(t))^{24}
     =d_t^6\,16t^2(1-t)^2.
\]
Using $q(t)=t^2F(t)/256$, taking the square root with constant term
one, and noting $d_t(0)=-1/4$, yields
\begin{equation}\label{c3odd-eq-cubic}
 \frac{\sqrt{F(t)}}{1-t}
   =\frac{-64d_t^3}{\mathcal P(q(t))^{12}}
   =\left(\frac{-4d_t}{\mathcal P(q(t))^4}\right)^3.
\end{equation}
Every series involved has coefficients in $\Z[1/2]$ and converges on
the odd-prime disks.  Thus
\[
 \frac{c}{x(1-x)}\in(K^\times)^3
\]
for every $x$ under discussion, including $p=3$.  Also
$c/x\in1+p\Z_p$ and $1-x\in1+p\Z_p$ are eighth powers because
eight is a unit in $\Z_p$.  These facts check the three components of
\eqref{c3odd-eq-H-ab} directly.  At $p=3$ each separate Kummer coordinate
can differ modulo three while their sum agrees; the cubic identity
explains this necessary cancellation.

\end{proof}

\begin{proposition}[The first coefficient-characteristic separation at five]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-five-cusp}\ignorespaces
Write $\Pi=\Pi_U=\pi_1(U)$, $\Delta=\Delta_U=\pi_1(U_{\overline{\mathbb Q}})$, $H$ for the image of geometric monodromy of the full Legendre Tate system, $C=\ker(\Delta\to H)$ and $E_H=\Pi/C$. The normalized series is $F(t)=256q(t)/t^2$ for the small Tate parameter $q(t)$ with $j(q(t))=j(E_t)$. Put $K=\Q_5$.  The point section of $5\in U(K)$ and a
cuspidal section at zero have conjugate images in the full
Legendre congruence extension $E_H$ over $G_K$, with
conjugator in the geometric group $H$.
The cuspidal section has the explicit tangent parameter
\begin{equation}\label{eq-legendre-five-1}
C=16\sqrt{q_0}=5\sqrt{F(5)}\in K^\times,
 \qquad q_0=\frac{25}{256}F(5),\quad
                       \sqrt{F(5)}\in1+5\Z_5,
\end{equation}
where $q_0$ is the Tate parameter of $E_5$ and $F$ is
the normalized formal series defined by $q(t)=t^2F(t)/256$.

The finite étale cover
\begin{equation}\label{eq-legendre-five-2}
V\longrightarrow U_K,
                       \qquad z^5=1-t,
\end{equation}
admits a lift of this cuspidal section and admits no lift
of the point section of five.  Its geometric quotient
does not factor through $H$.  Thus the two local full
congruence images are equal up to geometric conjugacy,
while this specified noncongruence neighborhood detects
the two sections.
\end{proposition}
\begin{proof}
\par\smallskip\noindent\textbf{The specialization at five.}\par

Take $K=\Q_5$ and $x=5$.  Its valuation is $e=1$, and the small Tate
parameter and tangent are exactly
\[
 q_0=q(5)=\frac{25}{256}F(5),\qquad
 C=\Theta_5(5)=5\sqrt{F(5)}=16\sqrt{q_0},\qquad
 \sqrt{F(5)}\in1+5\Z_5.
\]
The twist $\chi_{-1}$ is trivial over $\Q_5$, although the preceding
general proof did not require this.  The integral comparison in Theorem~\ref{thm-legendre-odd-cusp-map} supplies a conjugator
in the geometric group $H$ between the point section of five and the
zero-cusp section with this exact tangent.

The specified cover is
\[
 z^5=1-t.
\]
It lifts the cusp section using $z=1$ at the tangential fiber.  It does
not lift the point section, since $1-5=-4$ is not a fifth power in
$\Q_5$.  One can check this instance without logarithms: a putative
root has valuation zero and reduces to one modulo five; writing it as
$1+5a$ modulo $25$ gives a fifth power congruent to one modulo $25$,
whereas $-4\equiv21\pmod{25}$.  The general factorization contradiction
in the preceding theorem shows that its geometric quotient does not factor through
$H$.  This proves the stated five-adic specialization.

\end{proof}

\section{Quartic boundary characters and finite augmentation}

The individual boundary radicands satisfy a Steinberg relation on the
old cover.  Their quadratic characters therefore give constant
classes.  At exponent four, the common-field recursion reduces the
remaining characters to explicit quadratic norm identities.

\begin{lemma}[Individual symbols and squareclass constants] \leavevmode\clubpenalty=10000\relax\label{lem-puncture-individual-symbols}\ignorespaces For the cover \eqref{eq-puncture-old-cover} and radicands \eqref{eq-puncture-new-fibre}, let $\{u,v\}_n$ denote the class of a Milnor symbol in $K_2^M/n$. In the function field, and at every ordinary local point avoiding $c$, one has \begin{equation}\label{eq-puncture-individual-milnor-symbol} \{T-c,D_i\}_n=\{a_i,D_i\}_n. \end{equation} If $[-1]$ is outside the squareclass span of the $D_i$, every common character is quadratic, and writing $\chi=\sum_i t_i\chi_{D_i}$ with $t_i\in\{0,1\}$ gives the explicit constant class \begin{equation}\label{eq-puncture-squareclass-constant-class} (T-c,\chi)=\sum_i t_i(a_i,D_i). \end{equation} In particular the constant-class conclusion holds whenever all $D_i$ are positive. \end{lemma} \sourcecredit{The inputs are \citet[VIII, Theorem~4.2 and Example~4.4(b), p.~241]{sel-MilneCFT}.} \begin{proof} Fix an index $i$ and work in the function field of the old cover.  All symbols
below have nonzero entries.  Put $z=D_i/X_i^n$.  Since
\[
 T-c=a_i(X_i^n-D_i)=a_iX_i^n(1-z),
\]
bilinearity and the Steinberg relation $\{1-z,z\}=0$ give
\begin{equation}\label{eq-puncture-individual-symbol-calculation}
\begin{aligned}
 \{T-c,D_i\}_n
 &=\{a_i,D_i\}_n+n\{X_i,D_i\}_n+\{1-z,D_i\}_n\\
 &=\{a_i,D_i\}_n+\{1-z,z\}_n+n\{1-z,X_i\}_n\\
 &=\{a_i,D_i\}_n.
 \end{aligned}
\end{equation}
Here $z\ne1$ because $T-c$ is not the zero function.  At an ordinary local point
avoiding $c$, the same argument applies to its actual nonzero values: $X_i\ne0$
and $T-c\ne0$ ensure that every factor and every Steinberg symbol used in \eqref{eq-puncture-individual-symbol-calculation}
is defined.  Thus \eqref{eq-puncture-individual-symbol-calculation} proves the stated Milnor identity both generically and
at every such local point, at every place.

Suppose now that $[-1]$ is outside the squareclass span of the $D_i$ in
$\mathbb{Q}^\times/\mathbb{Q}^{\times2}$.  The elementary multiquadratic correspondence says
\begin{equation}\label{eq-puncture-minus-one-squareclass-span}
\mathbb{Q}(\sqrt{-1})\subset K
 \quad\Longleftrightarrow\quad
 [-1]\in\operatorname{span}_{\mathbb{F}_2}\{[D_i]\}.
\end{equation}
For completeness, the quadratic characters of $K/\mathbb{Q}$ are exactly the sums
$\sum_i t_i\chi_{D_i}$; a sum is zero exactly when
$\prod_iD_i^{t_i}$ is a rational square.  This follows by choosing an independent
basis of the squareclasses, for which the independent sign changes of the square
roots give the Galois group $(\mathbb{Z}/2)^d$.  Every index-two subfield is obtained by
the product of a subset of those roots.  Applying this description to $-1$
proves \eqref{eq-puncture-minus-one-squareclass-span}.

Write $n=2^qv$, with $q\ge2$ and $v$ odd.  By \eqref{eq-puncture-minus-one-squareclass-span}, $\mu_4\not\subset K$.
The stationary alternative in Theorem~\ref{thm-puncture-dyadic-recursion},
followed by its odd-factor comparison, gives
\begin{equation}\label{eq-puncture-individual-common-field}
B_n=B_{2^q}=K.
\end{equation}
This is the full common-character classification, not just an upper bound on
orders:
\[
 \operatorname{Hom}(\operatorname{Gal}(B_n/\mathbb{Q}),\mathbb{Q}/\mathbb{Z})
 =\left\{\sum_i t_i\chi_{D_i}:t_i\in\{0,1\}\right\},
\]
with precisely the relations $\prod_iD_i^{t_i}\in\mathbb{Q}^{\times2}$.
Consequently every common character has order at most two.

Since $n$ is even, \eqref{eq-puncture-individual-symbol-calculation} maps to the identity modulo two.  Under the standard
quadratic norm-residue identification, it says
$(T-c,D_i)=(a_i,D_i)$.  Additivity in the character now gives
\[
 (T-c,\chi)=\sum_i t_i(a_i,D_i).
\]
The right side is a class in $\operatorname{Br}(\mathbb{Q})[2]$ restricted to the function field or
local field in question.  If a character has multiple presentations, the resulting
constant classes have the same restriction; uniqueness of a lift to
$\operatorname{Br}(\mathbb{Q})$ is not silently asserted when the old curve has no rational point.
If all $D_i>0$, every product of their squareclasses is represented by a positive
rational number, so it cannot be $[-1]$.  This proves the final assertion.  Each chosen constant class also has
vanishing global sum of local invariants by Brauer reciprocity
\cite[VIII, Theorem~4.2 and Example~4.4(b), p.~241]{sel-MilneCFT}.
\end{proof}

\begin{proposition}[Constant classes for at most two quartic coordinates]
\leavevmode\clubpenalty=10000\relax\label{prop-puncture-two-coordinate-constants}\ignorespaces
Let the old cover \eqref{eq-puncture-old-cover} have exponent $n=4$
and $k\in\{1,2\}$ old punctures.  Fix a rational puncture
$c\notin\{c_1,\ldots,c_k\}$, and use the boundary radicands
\eqref{eq-puncture-new-fibre}.  For every common boundary character
$\chi$, the class $(T-c,\chi)$ is the restriction of a constant class
in $\operatorname{Br}(\mathbb{Q})[2]$.  This class specializes to the same
constant at every ordinary local point avoiding $c$.
For two old punctures, an affine change gives the normalized form
\begin{equation}\label{eq-puncture-two-coordinate-cover}
 aX^4-bY^4=1,\qquad T=aX^4,\qquad
 D_0=c/a,\qquad D_1=(c-1)/b,
 \qquad c\in\mathbb{Q}\setminus\{0,1\},
\end{equation}
where $a,b\ne0$ and $XY\ne0$; the conclusion holds for every pair
of distinct rational finite old punctures.

Suppose additionally that the old cover is everywhere locally
soluble.  For this fixed $c$, prescribe finitely many actual ordinary
old points $P_{v,j}\in C(\mathbb{Q}_v)$ at finitely many places, all avoiding
$c$, and choose a reference $P_{v,0}$ at each prescribed place.
There is a rational $a_c\ne0$ such that the augmentation
\eqref{eq-puncture-augmented-cover}, with its new coordinate denoted $Z$ and new equation
$T-c=a_cZ^4$, is everywhere locally soluble and every prescribed
point lifts through its actual forgetful map if and only if
\begin{equation}\label{eq-puncture-quartic-prescription-compatibility}
 \frac{T(P_{v,j})-c}{T(P_{v,0})-c}\in\mathbb{Q}_v^{\times4}
 \qquad\text{for every prescribed }(v,j).
\end{equation}
In particular this holds without an additional condition when one
point is prescribed at each place.  If the new rational puncture
$c$ may be chosen, every finite prescription of ordinary old local
points admits such an everywhere locally soluble initialization,
including prescriptions with several points at the same place.
\end{proposition} \sourcecredit{The inputs are \citet[III, \S4, Steps~1--2, pp.~111--112]{sel-MilneCFT}; \citet[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT}; \citet[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}.} \begin{proof} We first treat the normalized two-coordinate cover.  Write $F=\mathbb{Q}(C)$
for the function field of
$aX^4-bY^4=1$, and set $D_0=c/a$, $D_1=(c-1)/b$.
Both radicands and both coefficients are nonzero.  The defining equations give
\begin{equation}\label{eq-puncture-quartic-individual-constants}
(T-c,D_0)=(a,D_0),\qquad (T-c,D_1)=(b,D_1)
\end{equation}
by \eqref{eq-puncture-individual-symbol-calculation}.  We shall exhibit constants for a generating set of the entire common
character group, and all our algebraic identities also apply directly at every
ordinary local point with $T\ne c$.

\par\smallskip\noindent\textbf{1. The entire quartic character group.}\quad
If $\sqrt{-1}\notin K$, \eqref{eq-puncture-individual-common-field} already proves the conclusion.  Suppose instead
that $\sqrt{-1}\in K$.  By Theorem~\ref{thm-puncture-dyadic-recursion} at the step $n=4$,
all common characters are quadratic and are
generated by $\chi_{D_0},\chi_{D_1}$ together with
\begin{equation}\label{eq-puncture-quartic-signed-generators}
\chi_{2^\delta r}\quad\text{for}\quad
 D_0^{t_0}D_1^{t_1}=(-1)^\delta r^2,
 \qquad t_0,t_1\in\{0,1\}.
\end{equation}
Here the even character $\chi_8$ equals $\chi_2$: both vanish on
$-1$ and take value $1/2$ on $5$ in $(\mathbb{Z}/8)^\times$.  Thus the
displayed generators are exactly those in the common-field recursion.
It suffices to add the characters coming from \emph{negative} nonempty subsets.
Here is the complete reduction of positive relations.  Choose one negative
subset $U$, which exists by \eqref{eq-puncture-minus-one-squareclass-span}, and write
$\prod_{i\in U}D_i=-r_U^2$.  For a positive subset $J$ write
$\prod_{i\in J}D_i=r_J^2$.  Put
\[
 V=J\mathbin{\triangle}U,
 \qquad q=\prod_{i\in J\cap U}D_i,
 \qquad r_V=r_Jr_U/q.
\]
Then $V$ is nonempty and negative, and
$\prod_{i\in V}D_i=-r_V^2$.  In quadratic characters,
\begin{equation}\label{eq-puncture-quartic-positive-reduction}
\chi_{r_J}=\chi_{2r_V}+\chi_{2r_U}+\chi_q.
\end{equation}
Indeed the product of the three radicands on the right is
$4r_Jr_U^2$, which has squareclass $r_J$.
The class $\chi_q$ is a sum of the old characters.
Either sign of $r_V$ is permitted in the norm arguments below; changing its sign
adds $\chi_{-1}$, already an old character by \eqref{eq-puncture-minus-one-squareclass-span}.  The empty positive subset
contributes the zero character.  Thus \eqref{eq-puncture-quartic-positive-reduction} covers every positive relation,
including cases where one $D_i$ is a positive square.  No common character has
been omitted.

\par\smallskip\noindent\textbf{2. A negative singleton.}\quad
If $D_0=-r^2$, then
\[
 T-c=a(X^4+r^2),\qquad
 X^4+r^2=(X^2+r)^2-2rX^2.
\]
The last expression is the norm of $(X^2+r)+X\sqrt{2r}$ in the quadratic algebra
$F[\sqrt{2r}]$.  The cyclic norm criterion
\cite[III, \S4, Steps~1--2, pp.~111--112]{sel-MilneCFT} therefore gives
\begin{equation}\label{eq-puncture-quartic-first-singleton-constant}
(T-c,2r)=(a,2r).
\end{equation}
This remains true if $2r$ is a square, when the symbol is trivial.  If
$D_1=-r^2$, the identical calculation with $Y$ gives
\begin{equation}\label{eq-puncture-quartic-second-singleton-constant}
(T-c,2r)=(b,2r).
\end{equation}
These identities hold for either sign of $r$.

\par\smallskip\noindent\textbf{3. The negative pair, with its explicit constant.}\quad
Assume $D_0D_1=-r^2$.  Equivalently,
\[
 c(1-c)=ab r^2.
\]
Put
\[
 A=a(1-c),\qquad B=bc,\qquad s=ab r.
\]
Then $AB=s^2$ and, on the old curve,
\[
 AX^4+BY^4=T-c.
\]
The following polynomial identity gives the required norm without any rational
point on the old cover:
\begin{equation}\label{eq-puncture-quartic-pair-norm}
\begin{aligned}
 (AX^2+sY^2)^2-2As(XY)^2
 &=A^2X^4+s^2Y^4\\
 &=A(AX^4+BY^4)=A(T-c).
 \end{aligned}
\end{equation}
All constants involved are nonzero, and $T-c$ is nonzero at every point under
consideration.  Furthermore,
\[
 \frac{2As}{2rD_0}
   =\left(\frac{a(1-c)}r\right)^2.
\]
The norm identity and this squareclass equality imply
\[
 (T-c,2rD_0)=(A,2rD_0).
\]
Subtract (equivalently, add) the first identity in \eqref{eq-puncture-quartic-individual-constants}.  This gives the explicit
constant
\begin{equation}\label{eq-puncture-quartic-mixed-constant}
\begin{aligned}
 (T-c,2r)
  &=(A,2rD_0)+(a,D_0)\\
  &=(a(1-c),2r)+(a,1-c).
 \end{aligned}
\end{equation}
For the second equality, expand the first term bilinearly and use
$Aa=a^2(1-c)$, $D_0=c/a$, symmetry of quadratic symbols, and the Steinberg
identity $(1-c,c)=0$.  In particular the correction term $(a,1-c)$ in \eqref{eq-puncture-quartic-mixed-constant}
is not discarded.

There are only two coordinates, so the negative nonempty subsets are exactly
the two singletons and this pair.  Equations \eqref{eq-puncture-quartic-individual-constants}, \eqref{eq-puncture-quartic-positive-reduction}--\eqref{eq-puncture-quartic-mixed-constant} therefore prove
that every common character gives the restriction of a constant class in
$\operatorname{Br}(\mathbb{Q})[2]$.  Their proofs are identities of actual norms and symbols; at
any ordinary local point avoiding $c$ they give the same constant.  Thus this
conclusion includes the dyadic and real places, without a local-solubility or
rational-point hypothesis for this part of the proposition.

\par\smallskip\noindent\textbf{4. Arbitrary two finite punctures.}\quad
Let the two old punctures be $c_0\ne c_1$, put $d=c_1-c_0$, and change
coordinate by $T'=(T-c_0)/d$.  The old equations become
\[
 (a_0/d)X^4-(a_1/d)Y^4=1,
\]
and the new puncture is $c'=(c-c_0)/d$.  Its radicands are unchanged:
$c'/(a_0/d)=(c-c_0)/a_0$ and
$(c'-1)/(a_1/d)=(c-c_1)/a_1$.  Thus the actual boundary root algebras and common
fields are identified.  Since $T-c=d(T'-c')$,
\[
 (T-c,\chi)=(d,\chi)+(T'-c',\chi).
\]
Only a constant is added, proving the assertion after affine change.  The
new root equation transforms by multiplying its rational coefficient by $d$,
so the actual old coordinates are preserved under the corresponding forgetful
maps.

\par\smallskip\noindent\textbf{5. One old coordinate.}\quad
Write the old equation as $T-c_1=aX^4$, $X\ne0$, and put
$D=(c-c_1)/a$ and $K=\mathbb{Q}(\sqrt D)$.  If $\sqrt{-1}\notin K$,
Theorem~\ref{thm-puncture-dyadic-recursion} gives $B_4=K$.
The common character group is generated by $\chi_D$, and
Lemma~\ref{lem-puncture-individual-symbols} gives
\[
                         (T-c,D)=(a,D).
\]
If $\sqrt{-1}\in K$, then $K=\mathbb{Q}(\sqrt{-1})$, so $D=-r^2$
for some $r\in\mathbb{Q}^\times$.  The complete quartic recursion gives
\[
                         B_4=K(\sqrt{2r});
\]
thus all common characters are generated by $\chi_D$ and
$\chi_{2r}$, with whatever relations these characters satisfy.
Changing the sign of $r$ adds the old character
$\chi_{-1}=\chi_D$, so the description is sign independent.
The exact identity
\[
 T-c=a(X^4+r^2),\qquad
 X^4+r^2=(X^2+r)^2-2rX^2
\]
is the norm calculation already used for a negative singleton.
It gives $(T-c,2r)=(a,2r)$, including when $2r$ is a square
and the quadratic algebra splits.  All values used are nonzero
at an ordinary point avoiding $c$.  Additivity proves the constant
class assertion for the entire common character group.  This
completes that assertion for both $k=1$ and $k=2$.

\par\smallskip\noindent\textbf{6. Initialization for a fixed puncture.}\quad
Assume now that the old cover is everywhere locally soluble, and use
the prescribed points and reference points of the statement.
Necessity follows by dividing the new root equations at two lifts:
the ratio in \eqref{eq-puncture-quartic-prescription-compatibility} must
equal $(Z_{v,j}/Z_{v,0})^4$.

For sufficiency, take a finite generating set of the common
character group, and choose for each generator a constant Brauer
class supplied by the preceding constant-class proofs.  Enlarge
the controlled finite set $S$ in Theorem~\ref{thm-puncture-finite-character-test} so that it contains all prescribed finite places and all
finite ramification places of these finitely many constant classes,
as well as every place mandated by that criterion.  This is a finite
enlargement.  For two old coordinates, the bound in
\eqref{eq-puncture-uniform-bound} can be taken to be $17425$:
the augmented degree is $64$, its genus is $33$, its geometric
boundary has $64$ points, and $(2g+b+2)^2=132^2=17424$.  At a prescribed place use the chosen reference point.
At every additional place of $S\cup\{\infty\}$ choose any old
local point avoiding $c$.  Such a choice exists: from an available
old point with $T=c$, change $T$ sufficiently slightly.  The ratios
of its new and old nonzero values $T-c_i$ then belong to the open
fourth-power subgroup of $\mathbb Q_v^\times$, and multiplying the
old root coordinates by fourth roots of these ratios produces the
required nearby point.  At a real place the ratios are positive.  At finite places this
openness follows from Newton lifting
\cite[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT};
for fourth powers, $1+p\mathbb{Z}_p$ suffices for odd $p$ and
$1+32\mathbb{Z}_2$ suffices for $p=2$.

For each chosen generator $\chi$ with constant class $\gamma_\chi$,
the finite-character obstruction sum is
\[
 \sum_{v\in S\cup\{\infty\}}
      \operatorname{inv}_v(T(P_{v,0})-c,\chi)
 =\sum_{v\in S\cup\{\infty\}}\operatorname{inv}_v\gamma_\chi
 =\sum_v\operatorname{inv}_v\gamma_\chi=0.
\]
The middle equality uses the additional ramification places placed
in $S$, and the last equality is global Brauer reciprocity
\cite[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}.  Theorem~\ref{thm-puncture-finite-character-test} therefore produces a rational $a_c\ne0$
and an everywhere locally soluble augmentation in which all
reference points lift.  For each remaining prescribed point choose
$q_{v,j}\in\mathbb Q_v^\times$ with
\[
 q_{v,j}^4=(T(P_{v,j})-c)/(T(P_{v,0})-c).
\]
If $Z_{v,0}$ is the new coordinate of the reference lift, give the
remaining point the new coordinate $Z_{v,j}=q_{v,j}Z_{v,0}$.
This is a nonzero solution of its new root equation.  Its $T$ and
every old root coordinate remain exactly those originally
prescribed.  This proves both sufficiency and the asserted actual
forgetful-map property.

\par\smallskip\noindent\textbf{7. Choosing a puncture for an arbitrary finite prescription.}\quad
It remains to arrange the compatibility condition simultaneously at
all prescribed places by choosing $c$.  This argument applies to
either permitted number of old coordinates.
At each prescribed finite prime $p$, write
$T_{p,j}=T(P_{p,j})$ and choose a reference $T_{p,0}$.  Put
$e_p=1$ for odd $p$ and $e_2=5$.  Choose a positive integer $L_p$
so large that $-L_p<v_p(T_{p,j})$ for every $j$ and
\[
 L_p+v_p(T_{p,j}-T_{p,0})\ge e_p
\]
whenever the numerator is nonzero.  There are only finitely many
conditions.  Set $D=\prod_p p^{L_p}$ and choose
\[
                             c=N+1/D
\]
with a sufficiently large positive integer $N$.  At each prescribed
finite prime the numerator of $(ND+1)/D$ is a unit, so
$v_p(c)=-L_p$.  Consequently
\[
 \frac{T_{p,j}-c}{T_{p,0}-c}
     =1+\frac{T_{p,j}-T_{p,0}}{T_{p,0}-c}
                             \in1+p^{e_p}\mathbb Z_p.
\]
For odd $p$ this is a fourth power by Hensel's lemma, because the
derivative of $z^4$ at $z=1$ is a unit.  For $p=2$, the stronger
Hensel inequality $v_2(u-1)\ge5>2v_2(4)$ gives a fourth root of
every $u\in1+32\mathbb Z_2$.  If there are real prescribed points,
choose $N$ so that $c$ exceeds all their $T$ values; all the analogous
ratios are then positive and hence fourth powers in $\mathbb R$.
Enlarge $N$ if necessary to avoid the finitely many old rational
punctures.  The valuation inequalities already ensure that $c$
differs from every prescribed finite-place $T$ value, and the real
inequalities ensure the same at infinity.  Thus all prescribed
points avoid $c$ and satisfy
\eqref{eq-puncture-quartic-prescription-compatibility}.  The fixed-puncture
argument now supplies the required everywhere locally soluble
initialization, keeping all prescribed old coordinates unchanged.

\par\smallskip\noindent\textbf{8. The fixed-puncture qualification is necessary.}\quad
The old cover
\[
                         2X^4-Y^4=1,\qquad T=2X^4
\]
is everywhere locally soluble, since $(T,X,Y)=(2,1,1)$ is a rational
ordinary point.  At the real place it also has the ordinary point
\[
                (T,X,Y)=(4,\sqrt[4]{2},\sqrt[4]{3}).
\]
Fix $c=3$.  Both old points avoid $c$, but their new differences
$T-c$ are $-1$ and $1$.  These cannot both equal $a_c$ times a
nonzero real fourth power for any single $a_c$, since their signs
are opposite.  Equivalently their ratio is $-1$, which is not a
fourth power in $\mathbb R$.  Thus no assertion of arbitrary
multiple prescribed points at a fixed puncture is valid without
the displayed compatibility condition.  Choosing a new puncture
larger than $4$ removes this particular obstruction, and the
preceding proof handles all places simultaneously.
\end{proof}

\begin{lemma}[All mixed dyadic relations at an odd place] \leavevmode\clubpenalty=10000\relax\label{lem-puncture-odd-mixed-relations}\ignorespaces Let $n=2^r\ge8$, $m=n/2$, and $k=\mathbb{Q}_p$ for an odd prime $p$. Suppose $x,w_i,d_i\in k^\times$ satisfy \[ w_i^n=x+(1-x)d_i. \] Assume that $i\in k(\sqrt{d_i}:i)$ and that $(x,\psi)=0$ for every restriction of a character of $\mathbb{Q}(\mu_n)$. For integers $0\le t_i<m$ suppose \begin{equation}\label{eq-puncture-local-mixed-relation} \prod_i d_i^{t_i}=\sigma\rho^m, \qquad\sigma\in\{1,-1\},\quad\rho\in k^\times. \end{equation} Then $(x,\chi_\rho)=0$ if $\sigma=1$, and $(x,\chi_{2n}+\chi_\rho)=0$ if $\sigma=-1$. Here $\chi_{2n}$ is the even character normalized by $\chi_{2n}(5)=1/m$, restricted to $G_k$. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~7.31, p.~120]{sel-MilneANT}; \citet[III, Theorem~4.4, pp.~113--114]{sel-MilneCFT}; \citet[I, Example~3.13(a), p.~44; III, Proposition~3.6, p.~109]{sel-MilneCFT}.} \begin{proof} The cyclotomic hypothesis controls the valuation of $x$.  We reduce
the mixed relation to one power class and then compare its quadratic
Hilbert invariant with the remaining cyclotomic invariant.

We first record the elementary local calculations used here.  For an odd prime
$p$, every unit in $1+p\mathbb{Z}_p$ is an $n$-th power when $n$ is a power of two,
by Hensel's lemma applied at $1$
\cite[Proposition~7.31, p.~120]{sel-MilneANT}.  If $x=p^a u$ and $z=p^B v$, with $u,v$
units, the quadratic Hilbert sign is
\begin{equation}\label{eq-puncture-odd-hilbert-sign}
[x,z]_p=(-1)^{aB(p-1)/2}
       \left(\frac{\bar u}{p}\right)^B
       \left(\frac{\bar v}{p}\right)^a.
\end{equation}
The Brauer invariant is zero when this sign is $1$, and $1/2$ when it is $-1$.
The norm interpretation and bilinearity are those of
\cite[III, Theorem~4.4, pp.~113--114]{sel-MilneCFT}.
One can derive \eqref{eq-puncture-odd-hilbert-sign} directly by bilinearity: symbols of two units vanish, because
a nonsquare unit gives the unramified quadratic extension whose unit norm map
is onto; a uniformizer paired with a unit gives that unit's Legendre symbol;
and $(p,p)=(p,-1)$.  The unit norm assertion follows from surjectivity of norms
on the finite residue fields and Hensel lifting (equivalently, the surjective
trace maps on the successive principal-unit quotients).  Thus no higher mixed
relation or common-field theorem is being assumed in \eqref{eq-puncture-odd-hilbert-sign}.

Put $\delta=0$ if $\sigma=1$ and $\delta=1$ if $\sigma=-1$, and write
$a=v_p(x)$.  The case $x=1$ is immediate, so suppose $x\ne1$.
All characters coming from $\mathbb{Q}(\mu_n)$ are unramified at $p$.
Local reciprocity sends a uniformizer to arithmetic Frobenius, and
cyclic evaluation is character evaluation on reciprocity
\cite[I, Example~3.13(a), p.~44; III, Proposition~3.6, p.~109]{sel-MilneCFT}.
Since they separate $(\mathbb{Z}/n)^\times$, their assumed annihilation of $x$ is exactly
\begin{equation}\label{eq-puncture-mixed-cyclotomic-kernel}
p^a\equiv1\pmod n.
\end{equation}
The congruence is interpreted in the unit group when $a$ is negative.
Let $\theta=\chi_{2n}$.  Its restriction at $p$ is unramified,
has order dividing $m=n/2$, and
\[
 \operatorname{inv}_p(x,\theta)=a\theta(p)=\theta(p^a).
\]
The character $2\theta$ descends to $(\mathbb{Z}/n)^\times$, so \eqref{eq-puncture-mixed-cyclotomic-kernel} makes this last
value either $0$ or $1/2$.  We must prove that the quadratic invariant
$\operatorname{inv}_p(x,\chi_\rho)$ is $\delta$ times this value.  Their sum then vanishes,
since adding the same element of order at most two twice gives zero.

\par\smallskip\noindent\textbf{1. The case $n\mid a$, including unit $x$.}\quad
Here $a\theta(p)=0$ because $m\mid n$.  If $x$ is a square, its quadratic
symbol with $\rho$ is zero.  Otherwise, because $a$ is even, its unit part is a
nonsquare.  For each index,
\[
 d_i=(w_i^n-x)/(1-x).
\]
The valuation of the numerator is a multiple of $n$.  When
$nv_p(w_i)\ne a$, it is the smaller of those two multiples of $n$.
When they are equal, divide by $p^a$: the unit contributed by $w_i^n$ has square
residue and the unit part of $x$ has nonsquare residue, so they cannot cancel;
the valuation is again $a$.
The denominator has valuation $0$ for $a>0$, valuation $a$ for $a<0$, and
valuation $0$ for $a=0$ because a nonsquare unit is not $1$ modulo $p$.
Consequently $n\mid v_p(d_i)$ for all $i$.
Taking valuations in the mixed relation gives
\[
 m v_p(\rho)=\sum_i t_i v_p(d_i),
\]
so $v_p(\rho)$ is even.  Formula \eqref{eq-puncture-odd-hilbert-sign}, with $a$ even and $v_p(\rho)$ even,
now gives $(x,\chi_\rho)=0$, as required.

\par\smallskip\noindent\textbf{2. Reduction to one power class when $n\nmid a$.}\quad
Set $y=-x$.  Since $nv_p(w_i)$ cannot equal $a$, elementary comparison of the
two terms in $w_i^n-x$ gives
\begin{equation}\label{eq-puncture-mixed-power-class-table}
\begin{array}{c|c|c}
  &\text{valuation condition}&d_i\text{ modulo }k^{\times n}\\\hline
 a>0&nv_p(w_i)<a&1\\
 a>0&nv_p(w_i)>a&y\\
 a<0&nv_p(w_i)<a&y^{-1}\\
 a<0&nv_p(w_i)>a&1.
 \end{array}
\end{equation}
For example, if $a>0$ and $nv_p(w_i)>a$, then
\[
 d_i=-x\,\frac{1-w_i^n/x}{1-x},
\]
and the fraction is an $n$-th power because both its factors lie in
$1+p\mathbb{Z}_p$.  In the first row factor out $w_i^n$ instead; if $a<0$, write
$1-x=-x(1-1/x)$ and obtain the last two rows the same way.  Thus all four rows
are justified without assuming roots of unity in $k$.

Choose $h_i\in k^\times$ and $e_i\in\{0,1,-1\}$ with
$d_i=h_i^n y^{e_i}$ according to \eqref{eq-puncture-mixed-power-class-table}, and set
\[
 h=\prod_i h_i^{t_i},\qquad j=\sum_i e_i t_i,
 \qquad \rho'=\rho/h^2.
\]
Since $n=2m$, the given mixed relation becomes the exact equality
\begin{equation}\label{eq-puncture-mixed-single-power-relation}
y^j=(-1)^\delta(\rho')^m.
\end{equation}
Moreover $\chi_{\rho'}=\chi_\rho$.  The exponents $j$ may be negative; none of
the following valuation or residue arguments requires $j\ge0$.

\par\smallskip\noindent\textbf{3. The case $p\equiv3\pmod4$.}\quad
Every $d_i$ has quadratic class either $1$ or $y$, by \eqref{eq-puncture-mixed-power-class-table}.  Therefore
$k(\sqrt{d_i}:i)$ is contained in $k(\sqrt y)$.  Since it contains
$\sqrt{-1}\notin k$, the two quadratic extensions must coincide.
Thus $[y]=[-1]$ and $x=-y$ is a square.  In particular
$(x,\chi_\rho)=0$.
For $\delta=0$ this proves the required conclusion.  If $\delta=1$, taking
squareclasses in \eqref{eq-puncture-mixed-single-power-relation}, with $m$ even, shows that $j$ is odd.
Taking valuations gives $aj=m v_p(\rho')$.  As $m$ is a power of two and $j$
is odd, $m\mid a$.  Hence $a\theta(p)=0$ as well.  This is the precise use
of the hypothesis $\sqrt{-1}\in k(\sqrt{d_i}:i)$.

\par\smallskip\noindent\textbf{4. Residue coordinates when $p\equiv1\pmod4$.}\quad
Put $s=v_2(p-1)\ge2$ and choose a primitive $2^s$-th root of unity
$\varepsilon\in k$.  Write the two-primary Teichm\"uller components of the
unit parts of $x$ and $\rho'$ as $\varepsilon^b$ and $\varepsilon^c$,
respectively.  Let $B=v_p(\rho')$.  Odd-order unit components and principal
units do not affect these exponents.  Since
$-1=\varepsilon^{2^{s-1}}$, \eqref{eq-puncture-mixed-single-power-relation} gives the two exact necessary relations
\begin{equation}\label{eq-puncture-mixed-residue-coordinates}
aj=mB,\qquad
 (b+2^{s-1})j\equiv\delta2^{s-1}+mc\pmod{2^s}.
\end{equation}
A primitive $2^s$-th root has nonsquare residue, so \eqref{eq-puncture-odd-hilbert-sign} says that the
quadratic Hilbert sign of $(x,\rho')$ is $(-1)^H$, where
\begin{equation}\label{eq-puncture-mixed-hilbert-parity}
H\equiv ac+Bb\pmod2.
\end{equation}
It remains to compute this parity and compare it with $a\theta(p)$.

The elementary identity
\[
 5^{2^{r-2}}\equiv1+2^r\pmod{2^{r+1}}
\]
follows by successive squaring from $5=1+4$.  Therefore
$\theta(1+n)=1/2$.  Under \eqref{eq-puncture-mixed-cyclotomic-kernel}, write
\[
 p^a\equiv1+\epsilon n\pmod{2n},\qquad\epsilon\in\{0,1\}.
\]
Then
\begin{equation}\label{eq-puncture-mixed-cyclotomic-parity}
a\theta(p)=\epsilon/2.
\end{equation}
We prove $H\equiv\delta\epsilon\pmod2$ in both possible ranges of $s$.

\par\smallskip\noindent\textbf{5. The range $s<r$.}\quad
The order of $p$ modulo $2^r$ is $2^{r-s}$: repeated squaring of
$p=1+2^s u$, $u$ odd, increases the exact valuation of $p^{2^h}-1$ by one
at each step.  Thus \eqref{eq-puncture-mixed-cyclotomic-kernel} lets us write
\begin{equation}\label{eq-puncture-mixed-small-residue-order}
a=2^{r-s}A,\qquad\epsilon\equiv A\pmod2.
\end{equation}
The latter congruence follows by reducing
$(p^{2^{r-s}})^A$ modulo $2^{r+1}$; it is valid for negative $A$ as well.
The first relation of \eqref{eq-puncture-mixed-residue-coordinates} becomes $Aj=2^{s-1}B$.
Since $2^s\mid m$, multiply the second relation of \eqref{eq-puncture-mixed-residue-coordinates} by $A$ and substitute:
\[
 2^{s-1}Bb+2^{2s-2}B\equiv\delta A2^{s-1}\pmod{2^s}.
\]
Because $s\ge2$, the second term vanishes modulo $2^s$.  Dividing the remaining
congruence by $2^{s-1}$ yields $Bb\equiv\delta A\pmod2$.
Also $a$ is even, so \eqref{eq-puncture-mixed-hilbert-parity} gives
\[
 H\equiv Bb\equiv\delta A\equiv\delta\epsilon\pmod2.
\]

\par\smallskip\noindent\textbf{6. The range $s\ge r$.}\quad
Multiply the second relation of \eqref{eq-puncture-mixed-residue-coordinates} by $a$, use $aj=mB$, and divide by
$m=2^{r-1}$.  This gives
\begin{equation}\label{eq-puncture-mixed-large-residue-order}
Bb+aj\,2^{s-r}\equiv\delta a\,2^{s-r}+ac
                      \pmod{2^{s-r+1}}.
\end{equation}
If $s>r$, reduction modulo two gives $H=0$; also $p\equiv1\pmod{2n}$,
so $\epsilon=0$.  If $s=r$, then $aj=mB$ is even and \eqref{eq-puncture-mixed-large-residue-order} gives
$H\equiv\delta a\pmod2$.  Here $p\equiv1+n\pmod{2n}$, so
$\epsilon\equiv a\pmod2$.  Thus $H\equiv\delta\epsilon$ again.

Combining \eqref{eq-puncture-mixed-hilbert-parity}--\eqref{eq-puncture-mixed-large-residue-order}, the quadratic invariant equals
$\delta\epsilon/2$, and the cyclotomic summand in the negative case has
invariant $\epsilon/2$.  Their sum is zero.  The invariant map on
$\operatorname{Br}(\mathbb{Q}_p)$ is injective, so
\[
 (x,\chi_\rho)=0\quad(\sigma=1),\qquad
 (x,\chi_{2n}+\chi_\rho)=0\quad(\sigma=-1).
\]
All valuation cases, including $x=1$, unit $x$, negative valuations,
trivial exponents $t_i$, and arbitrary local coefficients, have been covered.
\end{proof}

The regular-coordinate part of the coupled contact test already recognizes
$52$.  A single prime excludes one contact in every dyadic branch;
a second residue test then leaves only one possible cusp label.
\begin{corollary}[Recognition at fifty-two]\leavevmode\clubpenalty=10000\relax\label{cor-legendre-52}\ignorespaces
Every noncuspidal Selmer section with an all-prime ordered integral realization $E_{52}$ is $s_{52}$. The same conclusion holds for all six cross-ratio transforms of $52$.
\end{corollary}
\begin{proof}
Let a noncuspidal Selmer section have an ordered integral realization at
$a=52=2^2\cdot13$, so $1-a=-3\cdot17$.
We use only Theorem~\ref{thm-legendre-all-contact}, its common-square-coset
lemma, and its dyadic range.  At the dyadic place the three possible
valuation pairs $(\alpha,\beta)$ are $(2,0),(0,2),(-2,-2)$.
The odd support is $P=\{3,13,17\}$, with labels respectively $1,0,1$.
At every odd coefficient, all remaining exponents $u_q$ are units in the
square coset, since the dyadic height is two.  An ordinary place has $u_q=1$.
The regular-coordinate equations are therefore
\[
 \alpha\log_p2+u_{13}\log_p13=0\quad(p=3,17),\qquad
 \beta\log_{13}2+u_3\log_{13}3+u_{17}\log_{13}17=0.
\]
Each equation is a necessary condition for the indicated cusp localization.
No claim is made that solving it constructs a cusp.

For an odd prime $p$ and a rational $p$-adic unit $z$, define
$L_p(z)=(z^{p-1}-1)/p\pmod p$ whenever $z$ is an integer unit.
The expansion of $\log(1+w)$ gives
$(p-1)\log_pz/p\equiv L_p(z)\pmod p$.
Indeed $v_p(w)\ge1$, and every term $w^k/k$ for $k\ge2$ has
valuation at least two; the same assertion follows for negative integer
coefficients by additivity of logarithms.  The exact residue values are
\[
 L_{17}(2)=13,\quad L_{17}(13)=5,\qquad
 L_{13}(2)=3,\quad L_{13}(3)=8,\quad L_{13}(17)=9,\qquad
 L_3(13)=2.
\]
These are ordinary integer modular calculations, verified separately
from their defining powers in the exact computation from the displayed powers.

First suppose the physical place $17$ is cuspidal.  Its necessary equation
is $13\alpha+5u_{13}=0\pmod {17}$.  For $\alpha=2,0,-2$, respectively,
it forces $u_{13}=5,0,12$.  Zero is not a unit, and neither $5$ nor $12$
is a square modulo $17$, whose nonzero square set is
$\{1,2,4,8,9,13,15,16\}$.
Thus $17$ is ordinary in every branch, and $u_{17}=1$ at every coefficient.

In the branch $(2,0)$, a cusp at $13$ would force
$8u_3+9=0\pmod {13}$, so $u_3=7$.
In the branch $(-2,-2)$, it would force
$8u_3+3=0\pmod {13}$, so $u_3=11$.
Neither $7$ nor $11$ is in the nonzero square set
$\{1,3,4,9,10,12\}$ modulo $13$.
Thus $13$ is ordinary in these two branches, leaving only the possible
contact label $1$ at $3$.
In the remaining branch $(0,2)$, a cusp at $3$ would force
$2u_{13}=0\pmod3$, impossible for a unit.  Hence $3$ is ordinary,
leaving only the possible contact label $0$ at $13$.
Every dyadic branch has at most one remaining contact label.  Theorem~\ref{thm-legendre-all-contact} now gives $s=s_{52}$.

The six cross-ratio transformations are automorphisms of the thrice-punctured
line over $\mathbb Q$.  They permute the ordered branch points and transport
the entire integral Tate system with its induced ordering, as in the
already proved change-of-coordinates statements.  Applying the preceding
recognition after the inverse transformation proves the same result at each
of the six transforms of $52$.

\end{proof}

\chapter{Elliptic norms and boundary cohomology}
\label{ch:elliptic-norms-boundary}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited. The chapter looks for what lies beyond the characters of
Chapter~\tref{ch:local-constancy-boundary}: Brauer classes on a Kummer cover that do not come from the
coordinates one by one, and sections of quotients that pass every test at the primes of bad reduction.

\rhitem{What it proves.}
For a curve \(C\) with a rational point, the Brauer classes that vanish at the point are the classes of
\(H^1(k,J)\), where \(J\) is the Jacobian. On the quartic cover with punctures \(0,1,\tfrac12\), the classes of
\(H^1(\mathbb Q,J)\) obtained from the rational points of an elliptic quotient \(y^2=x^3-d^2x\)
(Proposition~\tref{prop-puncture-elliptic-norm}) vanish at the odd primes and at the real place
(Proposition~\tref{prop-puncture-harmonic-cohomology}). On another quartic cover, of genus \(33\), a class of
the form \(((T-c)/(R-c),2)\) has a nonzero image in \(H^1(\mathbb Q,J)\) that is not a sum of classes attached to
the single coordinates (Propositions~\tref{prop-puncture-joint-quartic}
and~\tref{prop-puncture-jacobian-component}). Locally: over a finite extension of \(\mathbb Q_p\) and for
\(\ell\ne p\), the section of a point \(x\) close to the cusp \(0\) is, in the pro-\(\ell\) quotient, the
cuspidal section with parameter the class of \(x\); this fails for \(\ell=p\)
(Lemma~\tref{lem-legendre-prime-to-p-cusp}). The example at \(\lambda=254\)
(Theorem~\tref{thm-legendre-bad-place-fibre}) is an explicit section of the quotient that joins the full Legendre
congruence quotient with the abelianization. It equals the section of \(254\) in the first; its Kummer
coordinates are supported in \(\{2,11,23,127\}\) and differ from those of \(254\); at each of the four bad primes
of \(E_{254}\) it is the section of a point or of a cusp; and at the good prime \(47\) it is neither. So the
conditions at the bad primes together with the Legendre representations do not suffice. For sections of the
whole group the theorem concludes that a Selmer section with the lattices of \(E_{254}\) is the section of
\(254\). Proposition~\tref{prop-legendre-rankzero-quotient}: if a cover of \(U\) maps to an elliptic curve of
analytic rank zero, the Selmer sections that lift to it are sections of points or cusps.

A nonconstant unit avoiding the finitely many local cusp centers
forces a common finite fiber under the integrality hypothesis of
Proposition~\tref{prop-iiib-unit-neighborhood}. A high level by
itself need not provide such a unit. Over $t=3$ the covers at
levels $5^r$ have growing genus and rational unit rank two
(Proposition~\tref{prop-iiib-unit-tower}).

\rhitem{What it rests on.}
The Hochschild--Serre sequence for the Brauer group \cite{sel-MilneLEC,sel-CTSkoro2019}; Stoll's theorem on
finite descent with its errata \cite{sel-Stoll2007,fer-StollErrata2017}; Stix \cite{StixBirational2015}; specialization of
the tame fundamental group \cite[Exp.~XIII]{SGA1}; for rank zero, modularity \cite{ser-BCDT2001} and the theorem
of Kolyvagin \cite{murm-Kolyvagin1990}. The unit criterion and
tower calculation follow \cite[D.31--D.32]{IIIB149Push}.

\rhitem{Limits of the closure test.}
The section at \(\lambda=254\) is a section of a quotient; no section of the whole group is constructed, and by
the theorem none can be Selmer with those data. For several
local cusp labels the closure test of Harari and Voloch
\cite[Theorem~1]{IIIBHV} leaves the identification of the
prescribed tuple in \eqref{eq-iiib-closure} with an $S$-unit
solution open.
\end{readerhead}

\section{The elliptic norm image and local cohomology}

\par\smallskip\noindent\textbf{Normalized Brauer classes on a pointed curve.}\par

Let $C/k$ be a smooth proper geometrically connected curve over a
characteristic-zero field, with rational point $o$, structural map $p$,
and Jacobian $J$.  Put $\bar C=C_{\bar k}$.  The geometric curve
cohomology consequence of Tsen, via the two injections on
p.~\pageref{par:iiib-tsen-brauer}, gives
$H^2(\bar C,\mathbf G_m)=0$
\cite[Theorem 13.7, pp.~87--88]{sel-MilneLEC}.
The natural Hochschild--Serre spectral sequence is
\[
 E_2^{p,q}=H^p\bigl(k,H^q(\bar C,\mathbf G_m)\bigr)
 \Longrightarrow H^{p+q}(C,\mathbf G_m)
\]
\cite[Theorem 14.9 and Remark 14.10, pp.~96--97]{sel-MilneLEC}.
Since $H^0(\bar C,\mathbf G_m)=\bar k^\times$, its $q=0$ row is
$H^p(k,\mathbf G_m)$.  The maps $p$ and $o$ induce split maps of
spectral sequences with the spectral sequence of $\operatorname{Spec}k$,
which is concentrated in that row.  On the $q=0$ row the two maps
are identities.  Naturality therefore forces every differential
landing in that row to vanish.  In particular $d_2^{0,1}$ and
$d_2^{1,1}$ vanish.  In total degree two the filtration has pieces
\[
 E_\infty^{2,0}=\operatorname{Br}(k),\qquad
 E_\infty^{1,1}=H^1(k,\operatorname{Pic}\bar C),\qquad E_\infty^{0,2}=0.
\]
For $(1,1)$ there is no other possible incoming or outgoing differential
in the first quadrant.  Hence
\[
 0\longrightarrow\operatorname{Br}(k)\xrightarrow{p^*}\operatorname{Br}(C)
 \xrightarrow{\epsilon}H^1(k,\operatorname{Pic}\bar C)\longrightarrow0
\]
is exact, with $o^*p^*=1$.  The rational divisor $o$ splits degree
Galois-equivariantly, so $\operatorname{Pic}\bar C=J(\bar k)\oplus\mathbb Z$.
A continuous homomorphism from a profinite group to discrete $\mathbb Z$
has finite, hence zero, image; thus $H^1(k,\mathbb Z)=0$.  It follows that
\begin{equation}\label{eq-puncture-normalized-brauer-hs}
 \epsilon:\ker\{o^*:\operatorname{Br}(C)\to\operatorname{Br}(k)\}
                 \xrightarrow{\sim}H^1(k,J).
\end{equation}
This identification is functorial for pointed morphisms.  In particular
no separate vanishing assertion for $H^3(k,\mathbf G_m)$ is needed.
The same degree-two filtration, restricted to classes vanishing after
base change, gives for any smooth proper geometrically integral pointed
variety $X$ the injection
\begin{equation}\label{eq-puncture-algebraic-brauer-hs}
 \operatorname{Br}_1(X)/\operatorname{Br}(k)\hookrightarrow H^1(k,\operatorname{Pic}\bar X),
 \qquad \operatorname{Br}_1(X)=\ker\{\operatorname{Br}(X)\to\operatorname{Br}(\bar X)\}.
\end{equation}
We shall use this injection for a product of two elliptic curves.

\begin{proposition}[The exact elliptic norm pushforward]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-elliptic-norm}\ignorespaces
Fix $R\in\mathbb Q\setminus\{0,1,\tfrac12\}$, and put
$F(T)=T(T-1)(T-\tfrac12)$.
Let $C_4,C_2,D$ be the smooth projective normalizations of
\begin{equation}\label{eq-puncture-elliptic-norm-1}
\begin{split}
 C_4:\quad&T-c_i=(R-c_i)X_i^4,\\
 C_2:\quad&T-c_i=(R-c_i)U_i^2
                 \qquad(c_i=0,1,\tfrac12),\\
 D:\quad&W^4=F(T)/F(R).
\end{split}
\end{equation}
All three have their indicated rational point over $T=R$
with every root coordinate one.
The maps are
$\pi:C_4\to D$, $W=\prod_iX_i$, and
$r:C_4\to C_2$, $U_i=X_i^2$.

Choose $d,y_0\in\mathbb Q^\times$ with
$y_0^2=d^3u(u^2-1)$, where $u=2R-1$.
Such a choice always exists: take
$d=u(u^2-1)$ and $y_0=d^2$.
Put
\begin{equation}\label{eq-puncture-elliptic-norm-2}
 E:\ y^2=x^3-d^2x,\qquad P_R=(du,y_0),\qquad
 q:D\longrightarrow E,\quad
       (x,y)=\bigl(d(2T-1),y_0W^2\bigr).
\end{equation}
There is a unique pointed $\mathbb Q$-isomorphism
$\psi:C_2\to E$, taking the old point to $O$, for which
the map
$(T,U_i)\mapsto(d(2T-1),y_0\prod_iU_i)$ is
$[2]\psi+P_R$.
Write $\bar r=\psi r$ and $J_4=\operatorname{Jac}(C_4)$.
The induced homomorphism $\bar r^{\,*}:E\to J_4$ is injective.

For $Q\in E(\mathbb Q)$ define the continuous cocycle
\begin{equation}\label{eq-puncture-elliptic-norm-3}
 \kappa_Q(g)=
 \begin{cases}
 0,&g(i)=i,\\
 [i]Q,&g(i)=-i,
 \end{cases}
 \qquad [i](x,y)=(-x,iy).
\end{equation}
The normalized Brauer group of $C_4$ is identified with
$H^1(\mathbb Q,J_4)$ by its rational base point and the
Hochschild--Serre identification~\eqref{eq-puncture-normalized-brauer-hs}.
Under this exact identification the homomorphism
\begin{equation}\label{eq-puncture-elliptic-norm-4}
 \Theta_R:E(\mathbb Q)\longrightarrow
       \ker\{\operatorname{Br}(C_4)\to\operatorname{Br}(\mathbb Q)\},
 \qquad
 \epsilon(\Theta_R(Q))=\bar r^{\,*}[\kappa_Q],
\end{equation}
has the following explicit symbols.
For
\begin{equation}\label{eq-puncture-elliptic-norm-5}
 Q=(-dv,\rho y_0),\qquad
 c=(1+v)/2\notin\{0,1,\tfrac12,R\},
                     \qquad \rho\ne0,
\end{equation}
one has
\begin{equation}\label{eq-puncture-elliptic-norm-6}
 \Theta_R(Q)=
        \left(\frac{T-c}{R-c},\,2\rho\right)
                            \quad\hbox{in }\operatorname{Br}(C_4).
\end{equation}
In particular this class restricts to zero over $\mathbb Q(i)$.

The homomorphism $\Theta_R$ kills $E[2](\mathbb Q)$, $P_R$,
and every rational point whose nonzero $x$-coordinate
is a positive or negative rational square.
More precisely it factors through the squareclass map
\begin{equation}\label{eq-puncture-elliptic-norm-7}
 \begin{gathered}
 \frac{\delta_x(E(\mathbb Q))}
       {\langle-1,d,x(P_R)\rangle}
 \longrightarrow \operatorname{Br}(C_4),\\
 \delta_x(O)=1,\qquad
 \delta_x((0,0))=-1,\\
 \delta_x(Q)=x(Q)\bmod\mathbb Q^{\times2}
                         \quad(x(Q)\ne0).
 \end{gathered}
\end{equation}
All denominator classes in the induced map from elliptic Kummer classes to Brauer classes on the harmonic quartic belong to
$\delta_x(E(\mathbb Q))$.

For any characteristic-zero field $k$, the source class
$[\kappa_Q]\in H^1(k,E)$ is zero exactly when
$Q$ is a norm from $E(k(i))$; if $i\in k$, use the split
quadratic algebra and its sum map.
For $Q=(a,b)\ne O$ this norm equation has the explicit
projective genus-one model with affine equation
\begin{equation}\label{eq-puncture-elliptic-norm-8}
 z^2=-m^4+6am^2+8bm+3a^2-4d^2.
\end{equation}
The conclusion about the Brauer class is the actual
pushforward by $\Theta_R$; no injectivity of
$H^1(k,E)\to H^1(k,J_4)$ is asserted. \end{proposition} \sourcecredit{The inputs are \citet[Section 53.12, Tag 0C1B]{sel-Stacks}; \citet[Theorem 1.2, p.~2]{c3-Cesnavicius2017}; \citet[13.5(b) and Proposition 13.6(a), pp.~86--87]{sel-MilneLEC}; \citet[Corollary 5.18, p.~26, and Section 8, pp.~36--37]{c3-MilneAV2008}; \citet[Corollary 1.2, p.~9]{c3-MilneAV2008}; \citet[Theorem 2.9 and the preceding description, p.~14]{c3-MilneAV2008}.} \begin{proof} \emph{Outline of the elliptic argument.}
We first identify the pointed quadratic cover with $E$ and prove that
the specific pullback $\bar r^*:E\to J_4$ is injective by excluding
unramified quadratic intermediate covers.  Explicit Gaussian norms then
identify the source cocycle and the square classes killed on $C_4$.
The central global identity is a corrected duplication formula: a
residue calculation proves it on one elliptic fiber, and Brauer purity,
Hochschild--Serre, and the Poincar\'e bundle with the seesaw principle
extend it over $E\times E$.  The only possible mixed Picard component
is excluded by restriction to a rational two-torsion section.
Specialization gives the puncture symbol and the final denominator.
Finally, the chord construction identifies the source norm torsor
with the stated smooth projective quartic, keeping source triviality
distinct from vanishing after pullback.

\emph{The covers and the pointed elliptic coordinate.}
Write $t=2T-1$, $A=U_0$, $B=U_{1/2}$ and $C=U_1$.  Then
\begin{equation}\label{eq-puncture-norm-c3-ABC}
 (u+1)A^2=t+1,\qquad uB^2=t,\qquad (u-1)C^2=t-1.
\end{equation}
On $C_4$ these coordinates are $A=X_0^2$, $B=X_{1/2}^2$, $C=X_1^2$.
Let $O_2$ and $O_4$ denote the old points with all root coordinates one.
The map whose pointed factorization is required is
\begin{equation}\label{eq-puncture-norm-c3-f2}
 f_2(T,A,B,C)=(dt,y_0ABC)=[2]\psi(T,A,B,C)+P_R.
\end{equation}

The geometric function fields of $C_2$ and $C_4$ are the respective
Kummer extensions of degrees $8$ and $64$.  Independence of the three
radicands follows by taking valuations at the three distinct finite
punctures.  The branch points are $0,1,1/2,\infty$, and their inertia
indices are respectively $2$ and $4$.  Riemann--Hurwitz gives
\[
 2g(C_2)-2=-16+4\cdot4=0,
 \qquad
 2g(C_4)-2=-128+4\cdot16\cdot3=64.
\]
For $D$, the three finite zeros of $F(T)$ and its pole of order three
at infinity all have ramification index four.  Therefore
$2g(D)-2=-8+4\cdot3=4$.  These are the characteristic-zero Riemann--Hurwitz computations
\cite[Section 53.12, Tag 0C1B]{sel-Stacks}.

Since $F(T)=t(t^2-1)/8$, the equation of $D$ gives
\[
 (y_0W^2)^2=d^3u(u^2-1)\frac{t(t^2-1)}{u(u^2-1)}
 =(dt)^3-d^2(dt).
\]
The other displayed maps follow directly from the defining equations.
Their function-field maps extend to the smooth proper curves.

The map $f_2$ has degree four.  Its deck group is the subgroup of the
three independent sign changes containing an even number of sign
changes.  Each nontrivial inertia element of $C_2\to\mathbb P^1$
changes an odd number of signs: one sign at a finite old puncture and
all three signs at infinity.  Thus $f_2$ is étale.  Give $C_2$ its
elliptic-curve structure with origin $O_2$.  The pointed map $f_2-P_R$
is an isogeny of degree four.  Its kernel has four elements, all of
order two, because the deck group is $(\mathbb Z/2)^2$.  Its kernel is
therefore $C_2[2]$.  Factoring through $[2]$ yields a degree-one
pointed map $\psi:C_2\to E$, and hence an isomorphism satisfying
\eqref{eq-puncture-norm-c3-f2}.  Uniqueness follows because a pointed difference whose
double is zero has connected image contained in the finite set $E[2]$.
Galois conjugation preserves the defining equality and base point, so
uniqueness proves that $\psi$ is defined over $\mathbb Q$.

For injectivity, work over an algebraic closure.  At a point of $C_2$
above the puncture $c_i$, the coordinate $U_i$ has valuation one and
the other two coordinates are units.  Thus the square classes of the
three $U_i$ are independent, and $r$ is a degree-eight multiquadratic
extension.  Every nontrivial quadratic intermediate extension has the
form
\[
 \overline{\mathbb Q}(C_2)\left(\sqrt{\prod_{i\in I}U_i}\right),
 \qquad \varnothing\ne I\subset\{0,1/2,1\},
\]
and is ramified at a point above any $c_i$ with $i\in I$.

If the kernel of $r^*:\operatorname{Jac}(C_2)\to J_4$ were nonzero, the identity
$r_*r^*=[8]$ would show that its geometric points form a nonzero
$2$-primary group.  It would contain a nonzero line bundle $L$ of
order two.  The associated connected étale double cover of $C_2$
would become split after pullback to $C_4$, since $r^*L$ is trivial
and constants are squares over the algebraic closure.  It would
therefore be one of the quadratic intermediate extensions just
listed.  All of those are ramified, a contradiction.  Since the
characteristic is zero, triviality of the geometric kernel proves
injectivity of the homomorphism of abelian varieties.

\emph{Three explicit Gaussian norms.}

On the common dense affine open, set
\[
 h=\frac{y_0}{d(t-u)},\quad
 p=h(A+BC),\quad q_0=h(B+AC),\quad s=h(C+AB).
\]
The pointed isomorphism just constructed is
\begin{equation}\label{eq-puncture-norm-c3-half}
 x(\psi)=(p+q_0)(q_0+s),\qquad
 y(\psi)=-(p+q_0)(p+s)(q_0+s).
\end{equation}
Writing $f=x(\bar r)$, its three two-torsion coordinate functions are
\begin{align}
 f&=h^2(A+B)(B+C)(1+A)(1+C),\label{eq-puncture-norm-c3-f}\\
 f+d&=h^2(A+B)(A+C)(1+B)(1+C),\label{eq-puncture-norm-c3-fplus}\\
 f-d&=h^2(B+C)(A+C)(1+A)(1+B).\label{eq-puncture-norm-c3-fminus}
\end{align}
Each of $f,f+d,f-d$ is a norm from $k(i)(C_4)$ for every
characteristic-zero field of definition $k$; in particular,
\begin{equation}\label{eq-puncture-norm-c3-threeNorms}
 (f,-1)=(f+d,-1)=(f-d,-1)=0.
\end{equation}

Put $H=f_2-P_R$.  The chord formula gives
\[
 x(H)=h^2(ABC+1)^2-d(t+u).
\]
Using \eqref{eq-puncture-norm-c3-ABC}, direct subtraction yields
\[
 q_0^2=x(H),\qquad p^2=q_0^2+d,\qquad s^2=q_0^2-d.
\]
For example,
\[
 (ABC+1)^2-(B+AC)^2=(B^2-1)(A^2C^2-1)
 =\frac{(t-u)^2(t+u)}{u(u^2-1)}.
\]
The product $pq_0s$ equals $-y(H)$.  Its square has the required
value by the preceding equations; the sign is determined at $O_2$,
where $p,q_0,s$ all have leading term $2h$, while $y(H)$ has leading
term $-8h^3$.  The elementary duplication formula then proves that
the point in \eqref{eq-puncture-norm-c3-half} lies on $E$ and doubles to $H$.  It tends
to $O$ at $O_2$, so uniqueness in \eqref{eq-puncture-norm-c3-f2} identifies it with
$\psi$.  The displayed identities can also be verified directly by substitution
into the curve and duplication equations.

Factoring the three sums in \eqref{eq-puncture-norm-c3-half} gives
\eqref{eq-puncture-norm-c3-f}--\eqref{eq-puncture-norm-c3-fminus}.  On $C_4$, all of $A,B,C$ are
squares.  Every displayed factor such as $A+B$, $1+A$, or $A+C$
is a sum of two squares and is a norm from the quadratic algebra
obtained by adjoining $i$.  The square $h^2$ is also a norm.  Their
products prove \eqref{eq-puncture-norm-c3-threeNorms}.  This argument uses actual
rational functions, not a local evaluation criterion.

\emph{The source cocycle and its normalized symbol.}
These calculations work over every characteristic-zero field $k$.
For $Q\in E(k)$, conjugation sends $[i]Q$ to $-[i]Q$, so the stated
formula is a continuous cocycle, additive in $Q$.  Its double is
the coboundary of $-[i]Q$.  Put $\mathcal B_O=0$.

For $Q=(a,b)\ne O$, the normalized Brauer class on $E$ corresponding
to $[\kappa_Q]$ is
\begin{equation}\label{eq-puncture-norm-c3-sourcebrauer}
 \mathcal B_Q=(x+a,-1).
\end{equation}
If $a\ne0$, one also has
\begin{equation}\label{eq-puncture-norm-c3-sourcekummer}
 \mathcal B_Q=(x,a),\qquad
 [\kappa_Q]=\chi_a(0,0),
\end{equation}
where $\chi_a$ is the quadratic character with values in $\{0,1\}$.
For $Q=(0,0)$ the corresponding formula is
$[\kappa_Q]=\chi_{-1}(0,0)$.
Consequently the prescribed actual normalized pullback has the representative
\begin{equation}\label{eq-puncture-norm-c3-actualtheta}
 \Theta_R(Q)=(f+a,-1)=(f,a)\quad(a\ne0),
\end{equation}
and $\Theta_R((0,0))=(f,-1)$.  Every such class becomes zero over $k(i)$.

Over $k(i)$,
\[
 \operatorname{div}(x+a)=([i]Q)+(-[i]Q)-2(O).
\]
Set $D=([i]Q)-(O)$.  For the nontrivial automorphism $\sigma$ of
$k(i)/k$, the equality $D+\sigma D=\operatorname{div}(x+a)$ is
the divisor cochain defining the cyclic algebra $(x+a,-1)$.
With the total-complex convention sending this divisor cochain to
its negative, its Hochschild--Serre class is $[-\kappa_Q]$.
This equals $[\kappa_Q]$: for $\delta P(g)=gP-P$ one has
$\delta(-[i]Q)=2\kappa_Q$, directly on the two cosets.
Thus the conclusion is the specified cohomology class, independently
of this choice of signed representative.
This also proves unramifiedness: at every odd-order zero the
constant quadratic character is split; when $b=0$ the zero has
even order, as does the pole at $O$.  At $O$, the leading coefficient
of $x$ in the standard local
parameter is one, so the specialization of the quaternion is zero.
This proves the exact normalization in \eqref{eq-puncture-norm-c3-sourcebrauer}.

When $a\ne0$, put
\[
 \lambda=\frac{y-b}{x-a},\qquad
 \mu=\frac{ay-bx}{(x-a)xa}.
\]
The two curve equations imply
\begin{equation}\label{eq-puncture-norm-c3-additionnorm}
 \lambda^2-xa\mu^2=x+a.
\end{equation}
Indeed, after multiplication by $(x-a)^2$, the left side reduces to
$(x-a)(y^2/x-b^2/a)=(x-a)^2(x+a)$.  Thus $(x+a,xa)=0$.
The elementary common-slot identity for quaternions gives
\[
 (x,a)=(x+a,-xa)=(x+a,-1).
\]
Since $\operatorname{div}(x)=2((0,0)-O)$, the divisor cochain for
$(x,a)$ has Hochschild--Serre class $\chi_a(0,0)$.  The case
$Q=(0,0)$ follows directly from \eqref{eq-puncture-norm-c3-sourcebrauer}.  Functorial
pullback proves \eqref{eq-puncture-norm-c3-actualtheta}.

\emph{Square classes and the first killed directions.}
The map $\delta_x$ in the statement is a homomorphism over every such
field, and the actual pulled class factors through it by
\eqref{eq-puncture-norm-c3-actualtheta}.

For two generic points $P_j=(x_j,y_j)$, the addition formula gives
\[
 x(P_1+P_2)
 =x_1x_2\left(\frac{x_2y_1-x_1y_2}
 {(x_1-x_2)x_1x_2}\right)^2.
\]
For doubling, $x(2P)=((x(P)^2+d^2)/(2y(P)))^2$.  Translation by
$(0,0)$ sends $x$ to $-d^2/x$.  These formulas treat doubling and translation by $(0,0)$.
If $P_1+P_2=(0,0)$, write $P_2=(0,0)-P_1$; then
$x(P_1)x(P_2)=-d^2$, giving the required class $-1$.
The cases $P_2=-P_1$, $O$, and the rational two-torsion points now
establish the homomorphism assertion in every exceptional case.
The source formula~\eqref{eq-puncture-norm-c3-sourcekummer} proves the factorization of the cocycle.

The three rational two-torsion points have actual pulled symbols
$(f,-1)$, $(f+d,-1)$, and $(f-d,-1)$, which vanish by
\eqref{eq-puncture-norm-c3-threeNorms}.  Their square classes generate
$\langle-1,d\rangle$.  A point with nonzero square or negative-square
$x$-coordinate has class in $\langle-1\rangle$, so its image is zero.
Finally, $-1$ is the class of $(0,0)$, $d$ the class of $(d,0)$, and
$x(P_R)$ the class of the stated rational point $P_R$.  We prove below that the last class is also annihilated.

\emph{The corrected elliptic identity.}
For the global symbol comparison fix $Q=(a,b)\in E(\mathbb Q)$ with $b\ne0$.
Thus $b^2=a(a-d)(a+d)$ and $a\notin\{0,d,-d\}$.
Write $T_e=(e,0)$ and $c_e=a+e$ for $e=-d,0,d$.

\emph{A ramified elliptic symbol and its corrected pullback.}

Define the function-field class
\begin{equation}\label{eq-puncture-norm-c3-beta}
 \beta_Q=(x+a,2by)\in\operatorname{Br}(\mathbb Q(E)).
\end{equation}
Its only possibly nonzero residues are
\begin{equation}\label{eq-puncture-norm-c3-betares}
 \partial_{T_e}\beta_Q=c_e\quad(e=-d,0,d).
\end{equation}
Indeed, $y$ has a simple zero at $T_e$, while $x+a$ is a unit
with value $c_e$.  At a zero of $x+a$, one has $y=\pm ib$, and
\[
 2by=(y+b)^2
\]
in the residue field, so the residue there vanishes.  At $O$, with
local parameter $z=-x/y$, the leading terms are $x=z^{-2}$ and
$y=-z^{-3}$; the residue is the square $4b^2$.  The class is
unramified at $O$ and its specialization there is zero, since the
unit part of $x+a$ has leading coefficient one.

For a fixed $P_0=(x_0,y_0)\in E(\mathbb Q)$ with $y_0\ne0$, put
$P=[2]S+P_0$.  The rational functions $U_e$, constructed by descent
below, satisfy
\begin{equation}\label{eq-puncture-norm-c3-roots}
 U_e^2=\frac{x(P)-e}{x_0-e},\qquad
 U_e(O)=1,\qquad
 \prod_e U_e=\frac{y(P)}{y_0}.
\end{equation}
For the original cover these are exactly $A,B,C$, indexed by
$e=-d,0,d$.  Define
\begin{equation}\label{eq-puncture-norm-c3-Gammafixed}
 \Gamma_{Q,P_0}
 =\beta_Q(P)+\beta_Q(P_0)+\sum_{e=-d,0,d}(U_e,c_e).
\end{equation}
At a generic point above $T_e$, the function $U_e$ has simple
zero and cancels the pulled residue $c_e$.  At a point above $O$
all three $U_e$ have simple pole, and their total residue is
$\prod_e c_e=b^2$.  Thus \eqref{eq-puncture-norm-c3-Gammafixed} is unramified.
It is normalized at $S=O$ by \eqref{eq-puncture-norm-c3-roots}.

For every rational $P_0$ with $y(P_0)\ne0$,
\begin{equation}\label{eq-puncture-norm-c3-Gammaidentity}
 \Gamma_{Q,P_0}=\mathcal B_Q(S)\qquad\text{in }\operatorname{Br}(E_S).
\end{equation}

We prove this identity in three steps.  The case $P_0=O$
will mean the correctly specialized normalized family, rather
than substitution of infinite coordinates in \eqref{eq-puncture-norm-c3-roots}.

\emph{The universal duplication calculation.}

For $S=(x,y)$ define
\[
 H=x^3-d^2x=y^2,\quad
 \ell_-=x^2+2dx-d^2,\quad \ell_0=x^2+d^2,\quad
 \ell_+=x^2-2dx-d^2,
\]
and set
\[
 L_-=\frac{\ell_-}{2y},\quad L_0=\frac{\ell_0}{2y},\quad
 L_+=\frac{\ell_+}{2y}.
\]
Direct duplication gives
\begin{equation}\label{eq-puncture-norm-c3-dup}
 x(2S)-e=L_e^2\quad(e=-d,0,d),\qquad
 y(2S)=L_-L_0L_+,
\end{equation}
where $L_-$ is indexed by $e=-d$ and $L_+$ by $e=d$.
Put
\begin{equation}\label{eq-puncture-norm-c3-Gamma0}
 \Gamma_{Q,0}=\beta_Q(2S)
 +(L_-,a-d)+(L_0,a)+(L_+,a+d).
\end{equation}

The class in \eqref{eq-puncture-norm-c3-Gamma0} is $\mathcal B_Q(S)$.

Introduce
\[
 G=\ell_0^2+4aH,\qquad
 M=x^3+3ax^2+d^2x-ad^2,\qquad
 N=M\ell_-\ell_0\ell_+.
\]
The relation $b^2=a^3-d^2a$ gives the exact polynomial identities
\begin{equation}\label{eq-puncture-norm-c3-polyidentities}
 M^2+4b^2H=G(x+a)^2,\qquad
 N\equiv-16b^2H^2\pmod G.
\end{equation}
The first shows that $G$ is a sum of two squares in $\mathbb Q(E)$.
If $G=U^2+V^2$, then
\[
 (U+V)^2-G=2UV
\]
is a norm from the quadratic algebra adjoining $\sqrt G$.
Take $U=M/(x+a)$ and $V=2by/(x+a)$.  It follows that
\[
 (G,-1)=0,\qquad (G,y)=(G,bM).
\]
Since $x(2S)+a=G/(4y^2)$ and
$2b\,y(2S)=b\ell_-\ell_0\ell_+/(4y^3)$, we obtain
\begin{equation}\label{eq-puncture-norm-c3-Gamma0poly}
 \Gamma_{Q,0}
 =(G,N)+(\ell_-,a-d)+(\ell_0,a)+(\ell_+,a+d)
 \quad\text{in }\operatorname{Br}(\mathbb Q(E)).
\end{equation}
The denominators $2y$ in the three correction symbols cancel
because $(a-d)a(a+d)=b^2$.

Now work in the rational function field $\mathbb Q(x)$ and form
\[
 \Lambda=(G,-N)+(H,N)
 +(\ell_-,a-d)+(\ell_0,a)+(\ell_+,a+d).
\]
Its restriction to $\mathbb Q(E)$ equals \eqref{eq-puncture-norm-c3-Gamma0poly}, because
$(G,-1)=0$ there and $H=y^2$.
At a zero of $\ell_e$, one has $G=4Hc_e$; the three local
residues multiply to $G H c_e$, which is a square.
At a zero of $M$, the first identity in \eqref{eq-puncture-norm-c3-polyidentities}
gives $G=4b^2H/(x+a)^2$, so the two residues again multiply to a
square.  At a zero of $G$, the second identity makes $-N$ a square
modulo $G$.  Thus these places are unramified, including any
even-multiplicity zeros.

At the three zeros of $H$, the remaining residues are read from
\[
 N(-d)=-16d^8(a-d),\quad
 N(0)=-ad^8,\quad
 N(d)=-16d^8(a+d).
\]
They are respectively $-(a-d),-a,-(a+d)$.  At infinity the
symbol $(H,N)$ contributes $-1$, while the other terms are
unramified there: $G$ and the three $\ell_e$ have even degrees
and leading coefficient one.  Therefore
\[
 \Lambda+\sum_{e=-d,0,d}(x-e,-c_e)
\]
is unramified on $\mathbb P^1$.  It is a constant Brauer class.
After restriction to $E$, the signs in its last three symbols
cancel because $\prod_e(x-e)=y^2$.  Hence
\begin{equation}\label{eq-puncture-norm-c3-sumformula}
 \Gamma_{Q,0}=\sum_{e=-d,0,d}(x-e,c_e)+C,
 \qquad C\in\operatorname{Br}(\mathbb Q).
\end{equation}
Both sides without $C$ specialize to zero at $O$.  For the left
side, $\beta_Q(2S)$ specializes to zero, and all three $L_e$ have
the same leading term $-1/(2z)$, so their total constant/residue
contribution is $(-1/(2z),b^2)=0$.  For the right side, each
$x-e$ has pole order two and leading coefficient one.  Thus $C=0$.

It remains to compare \eqref{eq-puncture-norm-c3-sumformula} with $(x,a)$.
Their difference is
\begin{equation}\label{eq-puncture-norm-c3-Kummerzero}
 (x+d,a-d)+(x-d,a+d).
\end{equation}
Its Hochschild--Serre cocycle is
\[
 \chi_{a-d}T_{-d}+\chi_{a+d}T_d.
\]
This is the ordinary Kummer coboundary of $Q$.  To check the
convention explicitly, choose
\[
 p^2=a+d,\quad q^2=a,\quad s^2=a-d,\quad pqs=-b.
\]
The point with coordinates
\[
 ((p+q)(q+s),-(p+q)(p+s)(q+s))
\]
doubles to $Q$, by the halving formula already verified in \eqref{eq-puncture-norm-c3-half}.  Flipping $q,s$ translates
this half by $T_{-d}$; flipping $p,q$ translates it by $T_d$;
flipping $p,s$ translates it by $T_0=T_{-d}+T_d$.  This gives
exactly the displayed cocycle.  Its image in $H^1(\mathbb Q,E)$ is zero.
The normalized class \eqref{eq-puncture-norm-c3-Kummerzero} is therefore zero,
which proves the asserted duplication identity.

\emph{A normalized family on the product surface.}

Let $X=E_S\times E_Z$, put $P=2S+Z$, and keep $Q=(a,b)$ fixed.
There are rational functions $U_e$ on $X$ satisfying
\begin{equation}\label{eq-puncture-norm-c3-familyUi}
 U_e^2=\frac{x(P)-e}{x(Z)-e},\qquad
 \prod_eU_e=\frac{y(P)}{y(Z)},\qquad U_e|_{S=O}=1.
\end{equation}
For completeness, pass to the finite étale cover $Z=2V$ and
write
\[
 U_e=\frac{L_e(S+V)}{L_e(V)}.
\]
For $T\in E[2]$, the ratio $L_e(W+T)/L_e(W)$ is a constant
sign: its square is one by \eqref{eq-puncture-norm-c3-dup}.  The same sign
appears in numerator and denominator.  Thus these ratios are
invariant under $V\mapsto V+T$, and descend to $\mathbb Q(X)$.
Their squares, product, and normalization are exactly
\eqref{eq-puncture-norm-c3-familyUi}.  This uses descent of rational functions;
it makes no claim that restriction on Brauer groups is injective.

Define
\begin{equation}\label{eq-puncture-norm-c3-familysymbol}
 \Gamma_Q=\beta_Q(P)+\beta_Q(Z)+\sum_e(U_e,c_e)
 \quad\text{in }\operatorname{Br}(\mathbb Q(X)).
\end{equation}
One has
\[
 \operatorname{div}(U_e)=P^*(T_e-O)-Z^*(T_e-O).
\]
The codimension-one divisors $P=T_e$ and $Z=T_e$ have their
residues cancelled exactly as in \eqref{eq-puncture-norm-c3-Gammafixed}.  Along
$P=O$ or $Z=O$, the product of the three correction residues
is $\prod_ec_e=b^2$.  There are no other nonzero residues.
Brauer purity extends \eqref{eq-puncture-norm-c3-familysymbol} to $\operatorname{Br}(X)$
\cite[Theorem 1.2, p.~2]{c3-Cesnavicius2017}.
After base change to $\overline{\mathbb Q}$, the constants $c_e$ are
squares and $\beta_Q$ vanishes in the Brauer group of the
geometric elliptic function field by Tsen
\cite[13.5(b) and Proposition 13.6(a), pp.~86--87]{sel-MilneLEC}.  Hence $\Gamma_Q\in\operatorname{Br}_1(X)$.

Its restriction to $S=O$ is zero.  Its restriction to $Z=O$ is
the class $\Gamma_{Q,0}$ of \eqref{eq-puncture-norm-c3-Gamma0}.  To verify the
latter specialization despite the apparent poles, take the formal
half $V$ of $Z$ tending to $O$.  Such a half exists uniquely over
the rational formal power-series field, since multiplication by
two has invertible tangent map.  If $z_Z=-x(Z)/y(Z)$, then
\[
 L_e(V)\sim-1/z_Z,\qquad
 U_e\sim-z_ZL_e(S).
\]
The common factor $-z_Z$ disappears from the sum of symbols
because $\prod_ec_e=b^2$.  Also $\beta_Q(Z)$ specializes to
zero, while $\beta_Q(P)$ specializes to $\beta_Q(2S)$.
The duplication calculation just proved gives
\begin{equation}\label{eq-puncture-norm-c3-axes}
 \Gamma_Q|_{S=O}=0,\qquad
 \Gamma_Q|_{Z=O}=\mathcal B_Q(S).
\end{equation}

There is a second useful restriction.  Translation by $T_0=(0,0)$
has coordinates
\[
 (x,y)\longmapsto(-d^2/x,d^2y/x^2).
\]
Substitution in the three $L_e$ shows
\[
 L_-(W+T_0)=-L_-(W),\quad L_0(W+T_0)=L_0(W),\quad
 L_+(W+T_0)=-L_+(W).
\]
Thus at $S=T_0$, the three $U_e$ are $-1,1,-1$, while $P=Z$.
It follows that
\begin{equation}\label{eq-puncture-norm-c3-T0restriction}
 \Gamma_Q|_{S=T_0}
 =(-1,(a-d)(a+d))=(-1,a)=\mathcal B_Q(T_0).
\end{equation}

\emph{Excluding the only possible mixed Picard component.}

We give the required Picard calculation explicitly.  For an elliptic
curve with its origin, restrictions to the two axes and the normalized
Poincar\'e bundle and the seesaw principle
\cite[Corollary 5.18, p.~26, and Section 8, pp.~36--37]{c3-MilneAV2008}
give a Galois-equivariant decomposition
\begin{equation}\label{eq-puncture-norm-c3-Picdecomp}
 \operatorname{Pic}(\overline E\times\overline E)
 \simeq\operatorname{Pic}(\overline E)\oplus\operatorname{Pic}(\overline E)
       \oplus\operatorname{End}(\overline E).
\end{equation}
Indeed, remove from a line bundle its two pulled-back axis restrictions.
The resulting line bundle is trivial on both axes.  Its restrictions to
the fibers of one projection define a morphism $E\to\operatorname{Pic}^0(E)=E$
fixing the origin, hence a homomorphism
\cite[Corollary 1.2, p.~9]{c3-MilneAV2008}.  The universal property of
the Poincar\'e bundle supplies its inverse construction; the seesaw
principle gives uniqueness.  These constructions commute with Galois
action.  Also $\operatorname{Pic}(\overline E)=E(\overline{\mathbb Q})\oplus\mathbb Z$, with
the degree split by $O$.

For the present curve,
\[
 \operatorname{End}(\overline E)=\mathbb Z[i].
\]
To check the equality, use complex uniformization and the complex-linear
description of homomorphisms of tori
\cite[Theorem 2.9 and the preceding description, p.~14]{c3-MilneAV2008}.  The period
lattice is stable under multiplication by $i$.  It is a torsion-free
rank-one module over the principal ideal domain $\mathbb Z[i]$, so it
has the form $\omega\mathbb Z[i]$.  The complex scalars preserving it
are exactly $\mathbb Z[i]$.  Thus the analytic endomorphism ring is
$\mathbb Z[i]$, and the geometric algebraic endomorphism ring, which
already contains $[i]$, is the same.  The explicit map
$[i](x,y)=(-x,iy)$ shows that the Galois action is ordinary
conjugation through $\mathbb Q(i)/\mathbb Q$.  Consequently
\begin{equation}\label{eq-puncture-norm-c3-NSH1}
 H^1(\mathbb Q,\mathbb Z[i])\simeq\mathbb Z/2.
\end{equation}
Indeed, continuous homomorphisms from $G_{\mathbb Q(i)}$ to the
torsion-free discrete group $\mathbb Z[i]$ vanish.  A cocycle for the
remaining involution has value in $i\mathbb Z$, and its coboundaries
are $2i\mathbb Z$.

The nonzero class in \eqref{eq-puncture-norm-c3-NSH1} is represented on $X$ by
\begin{equation}\label{eq-puncture-norm-c3-mixed}
 \mathcal C=(x(S)+x(Z),-1).
\end{equation}
This is unramified: its zero divisors are the graphs of $[i]$
and $[-i]$, where the constant character is split, and its
axis poles have order two.  It is zero on both origin axes.
Over $\mathbb Q(i)$ its divisor half is
\[
 D=\operatorname{Graph}([i])-(\{O\}\times E)-(E\times\{O\}).
\]
Then $D+\overline D=\operatorname{div}(x(S)+x(Z))$, and the class of $D$
in the normalized last summand of \eqref{eq-puncture-norm-c3-Picdecomp} is $[i]$.
Thus the Hochschild--Serre cocycle of $\mathcal C$ generates
\eqref{eq-puncture-norm-c3-NSH1}.

Let
\[
 \Delta_Q=\Gamma_Q-\operatorname{pr}_S^*\mathcal B_Q.
\]
By \eqref{eq-puncture-norm-c3-axes}, it is zero on both origin axes.  Under
\eqref{eq-puncture-norm-c3-Picdecomp}, the two $H^1(\mathbb Q,E)$ components of its
Hochschild--Serre class therefore vanish; the degree summands
have zero $H^1$.  Its only possible remaining component lies in
\eqref{eq-puncture-norm-c3-NSH1}.  The injection~\eqref{eq-puncture-algebraic-brauer-hs} and
the normalization on the axes imply
\[
 \Delta_Q=0\quad\text{or}\quad\Delta_Q=\mathcal C.
\]
There is no unstated assertion that $H^1$ stays injective after
an extension of the coefficient field.

Equation \eqref{eq-puncture-norm-c3-T0restriction} gives
$\Delta_Q|_{S=T_0}=0$.  On the other hand,
\[
 \mathcal C|_{S=T_0}=(x(Z),-1)
\]
is not zero.  It is normalized at $O$, and over $\mathbb R$ it has
nonzero invariant at any real point with $-\lvert d\rvert<x<0$.
Such points exist because $x(x^2-d^2)>0$ on that interval.
This excludes $\Delta_Q=\mathcal C$, and proves
$\Gamma_Q=\operatorname{pr}_S^*\mathcal B_Q$.
Specializing $Z=P_0$ proves the identity~\eqref{eq-puncture-norm-c3-Gammaidentity}.

\emph{The puncture symbol and the final denominator.}

Specialize $P_0=P_R=(du,y_0)$ and identify $E_S$ with $C_2$ by
the pointed map already constructed.  On $C_4$, all three $U_e$
are squares, so the correction terms in
\eqref{eq-puncture-norm-c3-Gammafixed} disappear.  Moreover
$y(P)/y_0=\prod_eU_e$ is a square.  For $a=-dv$ and
$b=\rho y_0$, the identity~\eqref{eq-puncture-norm-c3-Gammaidentity} therefore yields
\begin{align*}
 \bar r^*\mathcal B_Q
 &=\left(\frac{x(P)+a}{x(P_R)+a},2b y_0\right)\\
 &=\left(\frac{t-v}{u-v},2\rho\right)
 =\left(\frac{T-c}{R-c},2\rho\right).
\end{align*}
The constants $2b y_0$ and $2\rho=2b/y_0$ differ by the square
$y_0^2$.  Thus this is equality of the actual normalized global
Brauer classes, with the exact source cohomology class already established above.

Take $Q=P_R$, so $v=-u$, $\rho=1$, and $c=1-R$.
The excluded-value conditions are satisfied because
$R\notin\{0,1,1/2\}$.  The symbol becomes
\[
 \Theta_R(P_R)=\left(\frac{X_{1/2}^4+1}{2},2\right)=0.
\]
The numerator is the norm
$(X_{1/2}^2+1)^2-2X_{1/2}^2$, and $2$ itself is a norm from
$\mathbb Q(\sqrt2)$, since $(2+\sqrt2)(2-\sqrt2)=2$.
Together with the already proved quotient modulo $\langle-1,d\rangle$,
this gives the full factorization
\[
 \delta_x(E(\mathbb Q))/\langle-1,d,x(P_R)\rangle\longrightarrow\operatorname{Br}(C_4).
\]
All denominator classes belong to the Kummer image by the rational
points identified above.

\emph{The exact source norm criterion and its projective model.}

Suppose first that $L=k(i)$ is a field, with nontrivial automorphism
$\sigma$.  If $\kappa_Q=\delta P$ for a geometric point $P$, its
restriction to $G_L$ shows that $P\in E(L)$.  The other cocycle
equation is $\sigma P-P=[i]Q$.  The point $A=[i]P$ satisfies
\[
 A+\sigma A=[i]P-[i]\sigma P=Q.
\]
Conversely, if $A+\sigma A=Q$, the point $P=-[i]A$ satisfies
$\sigma P-P=[i]Q$.  This establishes the norm criterion without
any assertion about injectivity after mapping to $J_4$.
In the split case the cocycle is zero and the sum map
$E(k)\times E(k)\to E(k)$ is onto.

Consider a norm solution $A+\sigma A=Q\ne O$.  The line through
$A$, $\sigma A$, and $-Q=(a,-b)$ is stable under $\sigma$ and
has equation
\[
 y=m(x-a)-b,\qquad m\in k.
\]
It is not vertical, since a vertical chord would give sum $O$.
Substitution into the cubic, followed by removal of the factor
$x-a$, gives the two remaining $x$-coordinates as roots of
\begin{equation}\label{eq-puncture-norm-c3-chordquadratic}
 x^2+(a-m^2)x+(a^2+am^2+2bm-d^2)=0.
\end{equation}
Its discriminant is
\[
 m^4-6am^2-8bm-3a^2+4d^2=-z^2,
\]
which gives \eqref{eq-puncture-elliptic-norm-8}.  Conversely, from a point on the
affine quartic one obtains
\[
 x(A)=\frac{m^2-a+iz}{2},\qquad
 y(A)=m(x(A)-a)-b.
\]
These are conjugate to the other root and its ordinate, so the
chord law gives $A+\sigma A=Q$.  When $z=0$, the tangent
interpretation gives the same conclusion.  The constructions are
inverse on dense open subsets.

The discriminant in $m$ of the quartic on the right of
\eqref{eq-puncture-elliptic-norm-8}, reduced using $b^2=a^3-d^2a$, is
\[
 2^{14}d^6\ne0.
\]
This follows by taking the discriminant of the displayed quartic
and substituting $b^2=a^3-d^2a$.
The weighted projective completion has two geometric points at
infinity, with equation $z^2=-m^4$, and is a smooth double cover of
$\mathbb P^1$ branched at four distinct finite points.  Its genus
is one.  The norm fiber is also a smooth proper genus-one torsor:
after extension to $L$, its two factors satisfy $A_1+A_2=Q$ and
are parametrized by $A_1\in E$.  The birational maps above extend
to an isomorphism of their smooth proper models.  In the nonsplit
case neither point at infinity is $k$-rational.  In the split case
they are rational, in agreement with automatic solvability of the
norm equation.  Thus the projective model also handles the cases
where an affine chart is insufficient.

\end{proof}

\begin{proposition}[Vanishing of the image at odd and real places]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-harmonic-cohomology}\ignorespaces
For the quartic cover $T-c_i=(R-c_i)X_i^4$, $c_i=0,1,1/2$, let $r$ be coordinatewise squaring to the quadratic cover. Identify the pointed latter curve with $E:y^2=x^3-d^2x$, and write $\bar r$ for the resulting map. The cocycle $\kappa_Q$ is zero on $G_{\mathbb Q(i)}$ and equals $[i]Q$ on its other coset. Use the curves, maps and normalized homomorphism
$\Theta_R$ of Proposition~\ref{prop-puncture-elliptic-norm}.
For every $Q\in E(\mathbb Q)$ and every odd prime $p$,
the localized class is zero:
\begin{equation}\label{eq-puncture-harmonic-cohomology-1}
       \bar r^{\,*}[\kappa_Q]=0
                       \quad\text{in }H^1(\mathbb Q_p,J_4).
\end{equation}
The same equality holds over $\mathbb R$.
For every $Q=(-dv,\rho y_0)$ and $c=(1+v)/2$ satisfying the exclusions of Proposition~\ref{prop-puncture-elliptic-norm}, the quaternion
$\Theta_R(Q)=((T-c)/(R-c),2\rho)$ evaluates to zero at every local point of $C_4$, at every place.
At two this is the evaluation theorem Lemma~\ref{lem-puncture-harmonic-quartic-local};
no zero class in $H^1(\mathbb Q_2,J_4)$ is asserted here.

Let $c\in\mathbb Q\setminus\{0,1,\tfrac12\}$ be any new
puncture. Fix a finite set of places and, at each selected place,
one ordinary point of $C_4$ with $T\ne c$.
There exists $a_c\in\mathbb Q^\times$ such that the
augmented quartic cover
\begin{equation}\label{eq-puncture-harmonic-cohomology-2}
 \left\{
 \begin{array}{l}
 T-c_i=(R-c_i)X_i^4,\quad c_i=0,1,\tfrac12,\\
 T-c=a_c Z^4
 \end{array}
 \right\}
 \longrightarrow C_4,\qquad
             (T,X_i,Z)\longmapsto(T,X_i)
\end{equation}
has an ordinary point over every completion and
lifts each prescribed old point.
This concerns one finite quartic cover and a
finite prescribed set of old points.

The source norm obstruction can nevertheless
be nonzero before passage along $H^1(\mathbb Q_v,E)\to H^1(\mathbb Q_v,J_4)$.
For
\begin{equation}\label{eq-puncture-harmonic-cohomology-3}
 \begin{gathered}
 d=138,\quad R=24/23,\quad P_R=(150,720),\\
 Q=(162,1080),\quad c=-2/23,\quad \rho=3/2,
 \end{gathered}
\end{equation}
one has $[\kappa_Q]\ne0$ in $H^1(\mathbb Q_3,E)$,
whereas its image in $H^1(\mathbb Q_3,J_4)$ is zero.
Thus this cohomology map has a concrete nonzero
kernel element, despite the injectivity of the
Jacobian homomorphism in Proposition~\ref{prop-puncture-elliptic-norm}.
\end{proposition}

\begin{proof}

\emph{Outline of the local argument.}
The square-class factorization and the three explicit Gaussian norms
first prove vanishing of the actual pushed cohomology class over every
odd-adic local field and over $\mathbb R$.  At two we use the established
local-constancy theorem to prove zero evaluations of the puncture
symbol; this step makes no assertion that its local cohomology class
vanishes.  The same theorem's finite augmentation equivalence then
produces the new coefficient with one prescribed ordinary point at
each selected place.  The final quartic calculation exhibits a
nonzero source class at three whose Jacobian image is zero.

\emph{Vanishing of the actual pushed class.}
We prove the stronger local assertion for every $Q\in E(k)$, where
$k/\mathbb Q_p$ is finite with $p$ odd, or $k=\mathbb R$.

If $i\in k$, the source cocycle is zero.  Otherwise, for a
nonarchimedean $k$ of odd residue characteristic, $-1$ is the
nonsquare unit class.  The square-class group has four elements,
generated by this class and a uniformizer.  If $\operatorname{ord}(d)$ is odd,
it is therefore generated by $-1$ and $d$.  The square-class factorization proved in
Proposition~\ref{prop-puncture-elliptic-norm} shows that all these classes are killed
after pullback.

If $\operatorname{ord}(d)$ is even, choose $\lambda\in k^\times$ with
$\operatorname{ord}(\lambda)=\operatorname{ord}(d)/2$ and set $d'=d/\lambda^2$.
The substitutions $x=\lambda^2x'$, $y=\lambda^3y'$ identify $E$
with $y'^2=x'^3-d'^2x'$, where $d'$ is a unit.  They do not change
the square class of a nonzero $x$-coordinate.  If $n=\operatorname{ord}(x')>0$,
the two terms on the right have distinct valuations $3n$ and $n$,
so $2\operatorname{ord}(y')=n$.  If $n<0$, the same argument gives
$2\operatorname{ord}(y')=3n$.  Thus $n$ is even in either case; it is also even
when $n=0$.  Every class in $\delta_x(E(k))$ is consequently a
unit class, hence belongs to $\langle-1\rangle$.  The exceptional
points $O$ and $(0,0)$ already have classes $1$ and $-1$.
Again the same square-class factorization kills their actual
pulled classes.

Over $\mathbb R$, the square-class group consists of $1$ and $-1$, and
the latter is killed by the explicit norm identity $(f,-1)=0$.
The normalized Hochschild--Serre isomorphism~\eqref{eq-puncture-normalized-brauer-hs} proves the
assertion in $H^1$ over each stated field.  No assertion over
$\mathbb Q_2$ is made here.

\emph{Evaluation at every place.}
For the parameters in the statement the elliptic equation gives
\begin{equation}\label{eq-puncture-norm-c3-negativeproduct}
 \frac{F(c)}{F(R)}=-\rho^2.
\end{equation}
The first proposition has identified the actual class with
$\Theta_R(Q)=((T-c)/(R-c),2\rho)$.

In every residue field of the boundary algebra at $T=c$, let
$w=\prod_iX_i$.  Equation \eqref{eq-puncture-norm-c3-negativeproduct} gives
$w^4=-\rho^2$.  The element
\[
 w+\rho/w
\]
has square $2\rho$, since
$w^2+\rho^2/w^2=0$.  Consequently the character of $\mathbb Q(\sqrt{2\rho})$
is a common boundary character.  At the points above $T=c$, the
residue of the quaternion therefore vanishes.  Above infinity,
$T$ has pole order four; the residue vanishes there as well.
There are no other zeros or poles of the first slot, so the class
is unramified.  Its evaluation at $O_4$ is $(1,2\rho)=0$.

Theorem~\ref{thm-puncture-local-constancy} applies to this
common character for the harmonic triple and $N=4$.  It gives
constant evaluation on all points of the smooth proper local
curve at every place, including the dyadic place.  The rational
base point forces that constant to be zero.  This is an evaluation
statement at two, without any conclusion that the local
cohomology class vanishes there.

\emph{Finite augmentation with the prescribed old points.}

The old smooth proper curve has the rational point $O_4$.  Theorem~\ref{thm-puncture-local-constancy} therefore gives the identity
reciprocity obstruction, even when $c=R$ and the rational point
lies on the newly removed boundary.  Its stated equivalence
between identity obstruction and finite prescribed lifting, with one
point at each selected place, supplies $a_c$ and the required lifts.  The ordinary
condition is part of the stated augmented-cover conclusion; if
one first uses its proper-model formulation, a smooth local
point has a one-dimensional local analytic neighborhood, and
deleting the finitely many boundary points leaves local points.
The prescribed points are ordinary and avoid $c$, so their new
root coordinates are nonzero.  This argument concerns one
finite quartic cover and one finite prescribed set; it makes no
claim about completed Kummer coordinates or an infinite family
of simultaneously prescribed points.
If several points at one place were to be lifted for the same $c$,
one would additionally need
$(T_i-c)/(T_0-c)\in k_v^{\times4}$, since this ratio must be
$(Z_i/Z_0)^4$.  The statement makes the one-point-per-selected-place
prescription and does not assert such an unrestricted stronger claim.

\emph{The nonzero source class killed at three.}

Here $u=25/23$, $du=150$, and the displayed ordinates satisfy
the curve equation exactly.  The relations $v=-27/23$,
$c=(1+v)/2=-2/23$, and $\rho=1080/720=3/2$ give the stated
negative-triple parameters.  The norm model in
Proposition~\ref{prop-puncture-elliptic-norm} becomes
\begin{equation}\label{eq-puncture-norm-c3-examplequartic}
 z^2=-m^4+972m^2+8640m+2556.
\end{equation}
If $\operatorname{ord}_3(m)\le0$, divide the right side by $m^4$.  Its leading
unit is $-1$, and every other term has positive $3$-adic
valuation.  Thus its unit square class is $-1$, which is a
nonsquare modulo three.  If $\operatorname{ord}_3(m)\ge1$, the constant term
has valuation two; dividing by nine leaves
$2556/9=284\equiv2\pmod3$, while the other terms are divisible
by three.  This is again a nonsquare unit.  The case $m=0$ is
included in the latter calculation.  The points at infinity
would require a square root of $-1$ in $\mathbb Q_3$, so they are not
rational either.  Hence the projective norm torsor has no
$\mathbb Q_3$-point.  The norm criterion proves that $[\kappa_Q]\ne0$.
The local class calculation at the start of this proof shows that
its image is zero.
This gives a concrete failure of injectivity in $H^1$, despite
the injectivity of $E\to J_4$ proved geometrically above.

\end{proof}

\section{Prime-to-residue-characteristic cusp comparison and a bad-fiber section}

\begin{lemma}[The full prime-to-residue-characteristic cusp comparison]\leavevmode\clubpenalty=10000\relax\label{lem-legendre-prime-to-p-cusp}\ignorespaces
Let $K/\Q_p$ be a finite extension, let $\ell\ne p$, and let
$0\ne x\in\mathfrak m_K$.  In the full geometrically pro-$\ell$
arithmetic quotient of $\pi_1(U_K)$, the point section at $x$ has the
class of the cusp-zero section with tangent parameter $\kappa_\ell(x)$.
The changes of coordinate $1-t$ and $1/t$ give the corresponding
statements at the other two cusps.

This comparison can fail at the residue characteristic.  The point
section at $5$ over $\Q_5$ belongs to no cusp packet in the geometrically
pro-five quotient, already after geometric abelianization modulo five.
The Legendre curve $E_5$ has split multiplicative reduction at five.
For a fixed full cuspidal section, its chosen cusp and completed tangent
parameter remain compatible under every coefficient projection. \end{lemma} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Corollary~2.9 and \S2.10,
Lemma~2.11, Proposition~5.2, and Corollaries~5.3 and~5.6]{SGA1}.} \begin{proof} The proof uses prime-to-residue-characteristic specialization for the
smooth marked pair and the explicit local Kummer tower. The foundational
inputs are \citep[Expos\'e~XIII, Corollary~2.9 and \S2.10,
Lemma~2.11, Proposition~5.2, and Corollaries~5.3 and~5.6]{SGA1}.
We prove the stronger simultaneous assertion needed later.

\emph{Tame-disc subclaim.}
Let $F/\Q_p$ be finite and let $\mathcal L$ be a set of primes not
containing $p$. Let $N$ be any quotient of the geometric fundamental
group of $U_F$ all of whose finite quotients have orders supported on
$\mathcal L$, with the induced arithmetic extension retained.
For $0\ne x\in\mathfrak m_F$, the point section at $x$ and the cusp-zero
section of tangent Kummer class $[x]_{\mathcal L}$ are geometrically
conjugate in this entire quotient. The conjugators can be chosen
compatibly over all finite quotients. The corresponding assertions hold
at one and infinity after replacing the local parameter by $1-t$ and
$1/t$.

\emph{Proof of the subclaim.}
Put $R=\mathcal O_F$ and use the smooth proper marked pair
$(\mathbf P^1_R,\{0,1,\infty\})$. The marked sections are disjoint.
Prime-to-$p$ specialization (SGA~1, XIII.2.9--2.10) identifies the
geometric covering category with its tame specialization, compatibly
with the arithmetic descent action. A given finite geometric cover can
be descended, together with the comparison, after a finite constant
extension of $F$. This does not discard the action of $G_F$: that action
is retained as descent data. Inertia at the specified cusp is preserved
by specialization, by XIII.2.11.

Restrict such a cover to the formal neighborhood of the zero section.
After strict localization at its closed point, the local tame covering
category is generated by
\begin{equation}\label{eq-legendre-c3-prime-cusp-kummer}
z^n=t,\qquad (n,p)=1.
\end{equation}
This is the actual Kummer tower of XIII.5.3/5.6, obtained by killing
tame ramification with roots of the local parameter and then applying
purity and strict henselianity. In a finite descended description one
may have a constant unit and a unit power series in the equation. Its
ratio to its constant term is in $1+(\pi,t)$ and has a unique $n$th root
congruent to one. Equivalently a completed tame branch has a parameter
$z$ for which $t=a z^n$, with $a$ a constant unit, after such a harmless
change of parameter. The changes are compatible with morphisms of
covers and with Galois descent: their roots congruent to one are unique.

The fiber of \eqref{eq-legendre-c3-prime-cusp-kummer} at $t=x$ is the Kummer fiber $z^n=x$.
The tangential fiber of the same cover, with tangent value $x$, is
the very same Kummer fiber. If the constant unit $a$ is retained, both
fibers are $z^n=x/a$. Power series changes of parameter converge on these
fibers since $v_F(x)>0$; all their nonconstant unit corrections have the
unique roots just described. Therefore this identification is
$G_F$-equivariant, respects maps between the finite covers, and respects
the descent from the auxiliary constant extension. In particular it
identifies the \emph{whole} finite fiber functors, including the
permutation of the different tame branches, rather than only their
abelian Kummer characters. It follows that the two section maps are
conjugate by an element of the finite geometric kernel.

For completeness, passage to an infinite geometric quotient does not
require independently chosen, potentially incompatible conjugators.
For each finite characteristic quotient $N_i$ of $N$, let
$X_i\subset N$ be the inverse image of the nonempty set of geometric
conjugators at that finite level. It is a nonempty closed subset of
the compact profinite group $N$. A common finite refinement of any
finite collection of these quotients supplies a conjugator for the
entire collection, because the preceding fiber-functor construction
applies to the common refinement. Hence the $X_i$ have the finite
intersection property. Their intersection is nonempty. An element of
the intersection is one geometric conjugator in $N$, whose images are
automatically compatible under all transitions. This also proves the
assertion for any further arithmetic quotient with the given geometric
kernel. The coordinate changes stated in the lemma preserve the marked
smooth pair and apply the same argument to the appropriate local
parameter.

\emph{The stated coefficient comparison and its limits.}
Apply the preceding tame-disc subclaim with $\mathcal L=\{\ell\}$.
The tangent class is exactly $\kappa_\ell(x)$ in the coordinate $t$;
there is no change of cusp or coefficient-dependent tangent choice.
The two stated coordinate changes prove the other two cusp cases.

For the negative example over $\Q_5$, the point $5$ has abelian
coordinates $(5,-4)$. A cusp-zero packet has second coordinate $1$.
But $-4$ is not a fifth power in $\Q_5$: a possible fifth root must
reduce to $1$ modulo $5$, and its fifth power is then $1$ modulo $25$,
whereas $-4\equiv21\pmod{25}$. A cusp-one packet has first coordinate
$1$, while $v_5(5)=1$ is nonzero modulo $5$. At infinity the ratio
$B/A$ must be $-1$; the discrepancy $B/(-A)=4/5$ has valuation $-1$,
again nonzero modulo $5$. These are obstructions already in the finite
geometric abelian quotient of exponent five.

The displayed integral Legendre equation at $5$ has discriminant of
$5$-adic valuation two and $c_4$ a unit. Its reduction has a node at
$(0,0)$ and tangent equation $y^2=-x^2$. Since $-1=2^2$ in $\F_5$,
the two tangents are rational. Thus $E_5$ has split multiplicative
reduction.

Finally fix one \emph{full} cusp section. Its chosen decomposition
group has inertia $\widehat\Z(1)$ and the chosen local parameter supplies
its tangential splitting. The section is a single continuous Kummer
cocycle in that inertia. Every coefficient projection is the
projection of this same cocycle in this same decomposition group.
Consequently the chosen cusp and the completed tangent are compatible
under every coefficient projection. This statement makes no claim that
unrelated coefficientwise cusp choices can be assembled.
\end{proof}

\begin{theorem}[A quotient section passing every bad place]\leavevmode\clubpenalty=10000\relax\label{thm-legendre-bad-place-fibre}\ignorespaces
Write $\Pi=\Pi_U=\pi_1(U)$, $\Delta=\Delta_U=\pi_1(U_{\overline{\mathbb Q}})$, $H$ for the image of geometric monodromy of the full Legendre Tate system, $C=\ker(\Delta\to H)$ and $E_H=\Pi/C$. Put $\lambda=254$, let $s_\lambda$ be its rational point
section, and write
\begin{equation}\label{eq-legendre-bad-fibre-1}
C_H=\ker(\Delta_U\longrightarrow H),\qquad
 \mathcal Q=\Pi_U/(C_H\cap\Gamma_2\Delta_U).
\end{equation}
There is an explicit continuous section
$\sigma:G_\Q\to\mathcal Q$ with the following properties.
Its projection to $E_H$ is literally the projection of
$s_\lambda$.  Its completed Kummer coordinates have finite
support contained in $\{2,11,23,127\}$ and are different
from $(254,-253)$.

At the four bad primes of $E_{254}$ its local section
classes in this same quotient are as follows:
\begin{equation}\label{eq-legendre-bad-fibre-2}
\begin{array}{c|c}
 \text{physical prime}&\text{actual local source of the quotient section}\\ \hline
 2,11&\text{the point }254\\
 127&\text{a full local cusp-0 section}\\
 23&\text{a full local cusp-1 section}.
\end{array}
\end{equation}
These are simultaneous comparisons in $\mathcal Q$,
with geometric conjugators, rather than separate
comparisons in its two factors.  The Tate comparisons
preserve the integral Weil pairings.

At the good prime $47$, the section is the image of
neither an ordinary point nor any of the three cusp
packets.  The obstruction is already visible in the
finite geometric abelian quotient at exponent $46$.
Consequently $\sigma$ is not the image of a Selmer section
of $\Pi_U$.  No lift to a full section is constructed.
This gives an exact example in which the global full-$H$
comparison, finite Kummer support, and every bad-place
point or cusp comparison all hold, while a good-place
comparison fails.

Moreover, every noncuspidal Selmer section with
a labeled integral realization $E_{254}$ is
$s_{254}$.  The proof uses the forced coefficient-$23$
data from the surviving bad-place configuration in
the residue field at $47$.  This conclusion requires
no full-$H$ hypothesis on that section.
\end{theorem}
\begin{proof}
Use $s_{254}$ to split the arithmetic extensions. By
Proposition~\ref{prop-legendre-congruence-abelianization}, their actual
geometric fiber product has kernel
\begin{equation}\label{eq-legendre-c3-bad-joined-kernel}
\begin{split}
T&=\widehat\Z(1)^2,\qquad
M=(\Z/8(1))^2\oplus\Z/3(1),\\
(a,b)&\longmapsto(a\bmod8,b\bmod8,a+b\bmod3),\\
J&=H\times_M T,\qquad K=\ker(T\to M),\qquad
\mathcal Q=J\rtimes G_{\Q}.
\end{split}
\end{equation}
The action on $T$ is cyclotomic; the action on $H_\ell$ is conjugation
by the actual Tate representation of $E_{254}$. In particular the
arithmetic actions are retained throughout.

For $p$ odd, completed local Kummer theory has the elementary description
coming from
\[
 \Q_p^\times=p^{\Z}\times\mu_{p-1}\times(1+p\Z_p).
\]
Thus a coefficient-$\ell$ class has a valuation in $\Z_\ell$;
its unit part, for $\ell\ne p$, is the $\ell$-primary part of
$\mu_{p-1}$. The principal units have only coefficient $p$ and their
logarithm is injective. These assertions follow from Hensel's lemma and
the mutually inverse $p$-adic logarithm and exponential on principal
units. At two the units have only coefficient two. We normalize
$\log_p(p)=0$ and $\log_p(\zeta)=0$ on roots of unity.

\emph{The curve and the four deformed exponents.}

Set $\lambda=254=2\cdot127$ and $1-\lambda=-253=-11\cdot23$.
The integral Legendre equation has
\begin{equation}\label{eq-legendre-c3-bad-discriminant}
\Delta_E=16\lambda^2(1-\lambda)^2
          =2^6\cdot11^2\cdot23^2\cdot127^2,
 \qquad c_4=16(\lambda^2-\lambda+1).
\end{equation}
At $11,23,127$, $c_4$ is a unit, so these places are multiplicative.
At two, $v_2(\Delta_E)=6<12$ makes this integral equation minimal,
and its positive minimal discriminant valuation gives bad reduction.
Thus the four bad primes are exactly $2,11,23,127$. The $j$-valuations
at them are respectively $6,-2,-2,-2$. In particular $47$ is good.

By Proposition~\ref{prop-legendre-cusp-tate}, the formal nome is
\begin{equation}\label{eq-legendre-c3-bad-formal-nome}
q(t)=\frac{t^2}{256}F(t),\qquad
 F(T)\in1+T\Z[1/2][[T]],\quad F(T)=1+T+O(T^2).
\end{equation}
Define the small Tate parameters and their unit logarithms by
\begin{equation}\label{eq-legendre-c3-bad-tate-parameters}
q_{127}=q(254),\quad q_{23}=q(-253),\qquad
 D_p=\log_p(q_p/p^2)\quad(p=23,127).
\end{equation}
The second formula uses the symmetry $j(t)=j(1-t)$.
In particular
\begin{equation}\label{eq-legendre-c3-bad-unit-logarithms}
\begin{split}
 D_{127}&=-6\log_{127}2+\log_{127}F(254),\\
 D_{23}&=2\log_{23}11-8\log_{23}2+\log_{23}F(-253).
 \end{split}
\end{equation}
Here and below the exact $p$-adic numbers are defined by these convergent
series, not by their finite approximations.

For a $p$-adic unit $a$, put $L_p(a)=\log_p(a)/p\bmod p$.
Its exact finite calculation is
\begin{equation}\label{eq-legendre-c3-bad-fermat-logarithm}
L_p(a)=\frac{a^{p-1}-1}{p(p-1)}\pmod p,
\end{equation}
where rational units are first reduced modulo $p^2$.
The required calculations give
\begin{equation}\label{eq-legendre-c3-bad-logarithm-table}
\begin{array}{c|rrrr|r}
p&L_p(2)&L_p(11)&L_p(23)&L_p(127)&D_p/p\bmod p\\\hline
11&6&-&2&6&-\\
23&6&16&-&5&19\\
127&109&35&90&-&110
\end{array}
\end{equation}
Indeed the two last entries are
$2\cdot16-8\cdot6-11=19\pmod{23}$ and
$-6\cdot109+2=110\pmod{127}$. The $-11$ and $2$ terms are the
linear terms of $F(-253)$ and $F(254)$ after division by $p$.
As an independent check, if $J=1/j(E_{254})$, then
$q(J)=J+O(J^2)$ and $v_p(J)=2$, so the same entries can be calculated
directly as $L_p(J/p^2)$. Thus the displayed residues have two independent exact calculations.

Define $u=(u_\ell)_\ell$ and $w=(w_\ell)_\ell$ in $\widehat\Z$ by
\begin{equation}\label{eq-legendre-c3-bad-unchanged-coefficients}
u_\ell=w_\ell=1\qquad(\ell\ne23,127),
\end{equation}
and
\begin{equation}\label{eq-legendre-c3-bad-exponent-definitions}
\begin{array}{c|cc}
\ell&u_\ell&w_\ell\\\hline
23&\displaystyle-\frac{\log_{23}2}{\log_{23}127}
  &\displaystyle\frac{2\log_{23}11-8\log_{23}2}{D_{23}}\\[8pt]
127&\displaystyle-\frac{6\log_{127}2}{D_{127}}
  &\displaystyle-\frac{\log_{127}11}{\log_{127}23}
\end{array}
\end{equation}
Every denominator has valuation exactly one, by \eqref{eq-legendre-c3-bad-logarithm-table}, and so do the
numerators. The four quotients are therefore units. Their residues and
chosen square-root residues are
\begin{equation}\label{eq-legendre-c3-bad-square-residues}
\begin{array}{c|rrrr}
 &u_{23}&w_{23}&u_{127}&w_{127}\\\hline
\text{unit residue}&8&4&31&49\\
\text{square-root residue}&10&2&44&7
\end{array}
\end{equation}
The roots are nonzero and the characteristics are odd; Hensel's lemma
therefore gives unique square roots in the chosen residue classes.
Together with root $1$ at every other coefficient, these prove
\begin{equation}\label{eq-legendre-c3-bad-square-units}
u,w\in(\widehat\Z^\times)^2.
\end{equation}

\emph{The explicit global section.}

Define the global completed classes
\begin{equation}\label{eq-legendre-c3-bad-completed-coordinates}
A=2\cdot127^u,
              \qquad B=-11\cdot23^w.
\end{equation}
Fix compatible systems of roots of the rational numbers $127$ and $23$,
and let $\kappa(127),\kappa(23)$ be their continuous Kummer cocycles.
Relative to $s_{254}$, set
\begin{equation}\label{eq-legendre-c3-bad-global-cocycle}
z(g)=\big((u-1)\kappa(127)(g),\ (w-1)\kappa(23)(g)\big).
\end{equation}
Its only nonzero coefficient components are $23$ and $127$.
Since $M$ has only $2$- and $3$-primary parts, $z$ is literally a
$K$-valued continuous cocycle, not merely a cohomology class that maps
to zero in $H^1(G_{\Q},M)$. Consequently
\begin{equation}\label{eq-legendre-c3-bad-global-section}
\boxed{\displaystyle
                 \sigma(g)=\big((1,z(g)),g\big)\in J\rtimes G_{\Q}}
\end{equation}
is an explicit continuous section. The cocycle identity for \eqref{eq-legendre-c3-bad-global-cocycle}
is exactly the homomorphism identity for \eqref{eq-legendre-c3-bad-global-section}.

Its projection to $E_H$ is literally $s_{254}$ in the point splitting.
Its abelian classes are \eqref{eq-legendre-c3-bad-completed-coordinates}, since its difference from the point's
classes $(2\cdot127,-11\cdot23)$ is
$(127^{u-1},23^{w-1})$. The support is contained in
$\{2,11,23,127\}$. It is a genuinely different pair: for example its
$127$-valuation in coefficient $23$ is $u_{23}\equiv8\pmod{23}$,
whereas the point's is $1$. Formula \eqref{eq-legendre-c3-bad-global-cocycle} also fixes the possible
relative-sign ambiguity in lifting an abelian cohomology class to the
joined quotient; no unchosen lift is being invoked.

\emph{The two point comparisons.}

At physical $2$ and $11$, the bases $127$ and $23$ are units. Their
coefficient-$23$ and coefficient-$127$ local Kummer classes vanish:
at $2$ the unit group has only coefficient two, and at $11$ it has
torsion of order $10$ and principal coefficient $11$.
Thus the restriction of $z$ is a coboundary in the direct factor
\[
                  T_{23}\times T_{127}\ \subset K.
\]
Conjugating \eqref{eq-legendre-c3-bad-global-section} by the corresponding element $(1,t)$ of $J$
identifies it with $s_{254}$ over each of these two local fields.
This is one geometric conjugator in $\mathcal Q$ at each place,
so these are simultaneous comparisons, not comparisons made separately
in $E_H$ and $E_1$.

\emph{The two cusp comparisons and their gluing.}

\emph{The full local Kummer identities.}

At physical $127$, the regular coordinate of a cusp-zero section is
$B=1$. The class \eqref{eq-legendre-c3-bad-completed-coordinates} satisfies this exactly in the completed local
group. In coefficient $127$ the equation is
\begin{equation}\label{eq-legendre-c3-bad-regular-127}
\log_{127}11+w_{127}\log_{127}23=0.
\end{equation}
At coefficient $23$ the unit Kummer group is zero because
$23\nmid126$. At all remaining coefficients $w_\ell=1$, and
$-11\cdot23=-253\equiv1\pmod{127}$ is a principal unit, hence invisible
outside coefficient $127$.

By Proposition~\ref{prop-legendre-cusp-tate}, the cusp-zero Tate class is $A^2/256$. One has the exact identity
\begin{equation}\label{eq-legendre-c3-bad-tate-127}
[A^2/256]=[q_{127}]^u
             \quad\text{in }\widehat{\Q_{127}^{\times}}.
\end{equation}
Both sides have completed valuation $2u$. In coefficient $127$ their
unit logarithms agree because
\begin{equation}\label{eq-legendre-c3-bad-unit-127}
-6\log_{127}2=u_{127}D_{127}.
\end{equation}
At the other changed coefficient, $23$, there is no unit part.
At every remaining coefficient $u_\ell=1$ and the ratio of the two
Tate unit classes is the principal unit $F(254)$, invisible there.
This proves \eqref{eq-legendre-c3-bad-tate-127} at every coefficient, including all torsion parts.

At physical $23$, the regular coordinate of a cusp-one section is
$A=1$. In coefficient $23$ this is exactly
\begin{equation}\label{eq-legendre-c3-bad-regular-23}
\log_{23}2+u_{23}\log_{23}127=0.
\end{equation}
At coefficient $127$ there is no unit part because $127\nmid22$;
at all other coefficients $A=254\equiv1\pmod{23}$ is invisible.
The cusp-one Tate class satisfies
\begin{equation}\label{eq-legendre-c3-bad-tate-23}
[B^2/256]=[q_{23}]^w
                 \quad\text{in }\widehat{\Q_{23}^{\times}}.
\end{equation}
The valuations are $2w$. In coefficient $23$, the unit equality is
\begin{equation}\label{eq-legendre-c3-bad-unit-23}
2\log_{23}11-8\log_{23}2=w_{23}D_{23}.
\end{equation}
The other coefficients are treated exactly as in \eqref{eq-legendre-c3-bad-tate-127}: the other
changed coefficient has no unit part, and $F(-253)$ is invisible at
the unchanged coefficients. Thus these are full completed Tate
identities, not identities after tensoring with $\Q_\ell$ or after
discarding the unit component.

The cusp decomposition group admits a full section for any completed
tangent class, by its tangential splitting and the Kummer cocycle in
its full inertia $\widehat\Z(1)$. Choose the full cusp-zero section with
tangent $A$ over $\Q_{127}$ and the full cusp-one section with tangent
$B$ over $\Q_{23}$. Their abelian classes are the just verified pairs.

\emph{Integral symplectic Tate comparisons.}

At $127$ the nodal reduction near $t=0$ has tangent equation
$y^2=-x^2$, so its splitting character is $\chi_{-1}$, the character
in the table of Proposition~\ref{prop-legendre-cusp-tate}. At $23$ the node near $t=1$ has
two rational tangents, and its splitting character is trivial, as
in the cusp-one table. Thus the relevant twists agree.

For any coefficient $\ell$, a split integral Tate representation has
the form
\begin{equation}\label{eq-legendre-c3-bad-tate-matrix}
\rho_q(g)=
                \begin{pmatrix}\chi_\ell(g)&\kappa_\ell(q)(g)\\0&1\end{pmatrix}.
\end{equation}
Changing a representative of the extension class is conjugation by an
integral upper unipotent. If the extension class is multiplied by
$d_\ell^2$, then conjugation by
$\operatorname{diag}(d_\ell,d_\ell^{-1})$ realizes that change.
Both matrices have determinant one, hence preserve the integral Weil
pairing. The same calculation holds after a common quadratic twist.
By \eqref{eq-legendre-c3-bad-square-units}, \eqref{eq-legendre-c3-bad-tate-127}, and \eqref{eq-legendre-c3-bad-tate-23}, these give integral pairing-preserving Tate
conjugators. For every odd $\ell$ they belong to the full group
$H_\ell=\operatorname{SL}_2(\Z_\ell)$.
These are actual geometric conjugators of the arithmetic quotient sections:
in the point splitting the map
$(h,g)\mapsto(h\rho_{254,\ell}(g),g)$ into
$\operatorname{GL}_2(\Z_\ell)\times G_{\Q_p}$ is injective, because its
geometric restriction is the faithful defining representation of $H_\ell$.

This alone is not yet a simultaneous conjugacy assertion in $J$.
The common quotient $M$ must also be respected. The following argument
supplies that missing step explicitly.

\emph{One conjugator in the joined quotient.}

Separate the coefficient primes $2,3$ from the others. Since $M$ is
entirely supported there, the given fiber product has the exact
decomposition
\begin{equation}\label{eq-legendre-c3-bad-factor-decomposition}
J=J_{\{2,3\}}\times
               \prod_{\ell\ne2,3}(H_\ell\times T_\ell),
\qquad
 J_{\{2,3\}}=(H_2\times H_3)\times_M(T_2\times T_3).
\end{equation}
All factors are preserved by the point-induced arithmetic action.
Every finite quotient of $J_{\{2,3\}}$ has order supported on $2,3$:
$H_2$ is pro-two, while $H_3$ is an extension of the group
$\operatorname{SL}_2(\F_3)$ of order $24$ by a pro-three group. This proves that
the simultaneous tame-disc subclaim proved in Lemma~\ref{lem-legendre-prime-to-p-cusp} applies to the \emph{entire} factor
$J_{\{2,3\}}$ at either physical prime $23$ or $127$.

The section $\sigma$ is literally $s_{254}$ on this factor because
$z_2=z_3=0$. At $127$, the chosen full cusp tangent has coefficient
$2$ and $3$ classes equal to those of $254$, because $u_2=u_3=1$.
At $23$, the chosen cusp tangent has these classes equal to those of
$-253$, because $w_2=w_3=1$. The two cusp sections therefore have the
same images on this factor as the tangents in the tame-disc comparison.
That lemma supplies a \emph{single} geometric conjugator
$j_{\{2,3\}}$ in the joined factor \eqref{eq-legendre-c3-bad-factor-decomposition}, with compatible images at
all finite levels.

For $\ell\ne2,3$, choose the symplectic Tate conjugator $h_\ell$
from \eqref{eq-legendre-c3-bad-tate-matrix}, and choose $t_\ell\in T_\ell$ from the equality of the
local abelian classes. There is no common-quotient compatibility
condition between these two components in the factor
$H_\ell\times T_\ell$. Consequently
\begin{equation}\label{eq-legendre-c3-bad-joined-conjugator}
\left(j_{\{2,3\}},(h_\ell,t_\ell)_{\ell\ne2,3}\right)
\end{equation}
is one element of $J$ conjugating the local section $\sigma$ to the
chosen full cusp section. In particular its two primary common
quotient coordinates are already matched by construction; no
coefficientwise-to-simultaneous inference is being made.
The $H_2$ component of the tame geometric conjugator is in the actual
$H_2\subset\operatorname{SL}_2(\Z_2)$, so it too preserves the integral pairing.
This proves the asserted table in the same quotient $\mathcal Q$:
\begin{equation}\label{eq-legendre-c3-bad-local-table}
\begin{array}{c|c}
\text{physical primes}&\text{full local source}\\\hline
2,11&254\\
127&\text{cusp zero, tangent }A\\
23&\text{cusp one, tangent }B.
\end{array}
\end{equation}

\emph{The good-prime finite obstruction.}

Pass at $47$ to the geometric abelian quotient $T/46T$ with its
induced arithmetic action. Since $46=47-1$, a local Kummer class
modulo $46$ retains its valuation modulo $46$ and its entire nonzero
residue in $\F_{47}^\times$; principal units are uniquely
$46$-divisible. All prime bases in \eqref{eq-legendre-c3-bad-completed-coordinates} are units at $47$.

The exponent residues are obtained from the same completed exponents:
\[
 u\equiv1\pmod2,\ u\equiv8\pmod{23}
       \Longrightarrow u\equiv31\pmod{46},
\]
\begin{equation}\label{eq-legendre-c3-bad-exponents-46}
w\equiv1\pmod2,\ w\equiv4\pmod{23}
       \Longrightarrow w\equiv27\pmod{46}.
\end{equation}
Therefore
\begin{equation}\label{eq-legendre-c3-bad-residues-47}
A_{47}=2\cdot127^{31}=33,\qquad
 B_{47}=-11\cdot23^{27}=33
                       \quad\text{in }\F_{47}^\times.
\end{equation}
Their sum is $19$, and their ratio is $1$.

These finite data exclude \emph{every} local ordinary point, including
points with boundary contact invisible in the valuation modulo $46$.
Indeed for $x\in\Q_{47}\setminus\{0,1\}$ there are four exhaustive
cases. If both $x$ and $1-x$ are units, their residues add to one,
contrary to \eqref{eq-legendre-c3-bad-residues-47}. If $v_{47}(x)>0$, then $1-x$ has residue one,
contrary to $B_{47}=33$. If $v_{47}(1-x)>0$, then $x$ has residue one,
contrary to $A_{47}=33$. Finally, if $v_{47}(x)<0$, then
$(1-x)/x$ has residue $-1$, contrary to the ratio in \eqref{eq-legendre-c3-bad-residues-47}.
This last argument still applies if the common negative valuation
is divisible by $46$.

The three full cusp packets have the exact regular-coordinate
relations $B=1$, $A=1$, and $B/A=-1$, respectively. Each fails in
\eqref{eq-legendre-c3-bad-residues-47}. Thus this obstruction excludes both ordinary and cuspidal local
sources already in the stated finite geometric quotient. A Selmer
section of $\Pi_U$ has an ordinary or cuspidal local source at $47$;
its image in $\mathcal Q$ cannot be $\sigma$. The construction \eqref{eq-legendre-c3-bad-global-section}
is solely in $\mathcal Q$ and constructs no lift to $\Pi_U$.

\emph{Recognition of the marked realization $E_{254}$.}

Let $s$ be any noncuspidal Selmer section with labeled integral
realization $E_{254}$. There is no full-$H$ comparison hypothesis in
this paragraph. Propositions~\ref{prop-legendre-ordinary-support} and~\ref{prop-legendre-dyadic-range} give height $h=1$,
odd contact set $\{11,23,127\}$, and labels
\begin{equation}\label{eq-legendre-c3-bad-recognition-labels}
c_{11}=c_{23}=1,\qquad c_{127}=0.
\end{equation}
The dyadic localization is ordinary with valuation pair $(1,0)$.
All other odd places are ordinary and integral. In the coupled-contact
notation, let $U,V,W\in\widehat\Z^\times$ denote the contact multipliers
at $127,11,23$. The necessary logarithm and good-prime residue
equations of Theorem~\ref{thm-legendre-all-contact} are those of the packet
\begin{equation}\label{eq-legendre-c3-bad-recognition-packet}
2\cdot127^U,\qquad -11^V23^W.
\end{equation}
Here the signs are the fixed signs prescribed by the good-prime equation
of Theorem~\ref{thm-legendre-all-contact}. At every odd coefficient the allowed multiplier
coset is square, by Proposition~\ref{prop-legendre-dyadic-range}(ii).

Suppose first that the localization at $11$ were cuspidal. Its label
would be one, and its regular-coordinate equation at coefficient
$11$ would be
\[
                         \log_{11}2+U_{11}\log_{11}127=0.
\]
Divide by $11$ and reduce modulo $11$. Formula \eqref{eq-legendre-c3-bad-logarithm-table} forces
$6+6U_{11}=0$, hence $U_{11}=10$. But $10=-1$ is not a square in
$\F_{11}^\times$, whose square set is $\{1,3,4,5,9\}$.
This contradicts the height-one square constraint. Thus $11$ is
ordinary, its exact local parameter is $254$, and Proposition~\ref{prop-legendre-ordinary-support} gives
\begin{equation}\label{eq-legendre-c3-bad-ordinary-11}
V=1
\end{equation}
in the full completed exponent group. The equivalent rational-test
set is $5+5(\F_{11}^\times)^2=\{3,6,8,9,10\}$, which does not
contain zero.

Now suppose the localization at $23$ were cuspidal. Its label is one.
The regular-coordinate and full Tate-unit equations are
\begin{equation}\label{eq-legendre-c3-bad-cusp-23-equations}
\log_{23}2+U_{23}\log_{23}127=0,
 \qquad 2\log_{23}11-8\log_{23}2=W_{23}D_{23}.
\end{equation}
These use the same coefficient multipliers and the now forced $V=1$.
Their reductions after division by $23$ force
\begin{equation}\label{eq-legendre-c3-bad-forced-23}
U_{23}\equiv8,\qquad W_{23}\equiv4
                                      \pmod{23}.
\end{equation}
Both residues are squares; thus the bad-place square tests by
themselves do not exclude this configuration.

The good place $47$ is ordinary and integral by Proposition~\ref{prop-legendre-ordinary-support}.
Since $U,W$ are units, their coefficient-two reductions are odd.
The same Chinese remainder calculation \eqref{eq-legendre-c3-bad-exponents-46} therefore applies to
\eqref{eq-legendre-c3-bad-forced-23}. The necessary good-place residue equation of
Theorem~\ref{thm-legendre-all-contact} becomes
\begin{equation}\label{eq-legendre-c3-bad-recognition-contradiction-47}
33+33=1\quad\text{in }\F_{47},
\end{equation}
which is false: the left side is $19$. This is a finite joint test
with logarithm precision $23^2$ and exponent modulus
$\operatorname{lcm}(23^2,46)=1058$; only its projections modulo
$23$ and $46$ are needed to see the contradiction. Thus $23$ too
is ordinary.

Only label zero at $127$ can now remain cuspidal. Theorem~\ref{thm-legendre-all-contact} already concludes $s=s_{254}$. More explicitly,
every finite cusp avoids both one and infinity, and ordinary contacts
with either of those markings occur at only finitely many places,
by finite ordinary support. At least the localization at $11$ is
ordinary. Proposition~\ref{prop-sel-two-omitted} gives a rational point
section, and the uniqueness in Theorem~\ref{thm-sel-realization} gives
the parameter $254$ (also its ordinary localization at $11$ already
has exactly that parameter). This proves the final recognition clause
without any full-$H$ assumption.

\emph{Checks on the necessary conditions.}
The undeformed exponents give the legitimate ordinary pair $(19,29)$ at
$47$. If the square constraint at $11$ is removed, the previously excluded
value $10$ solves the regular-coordinate equation. If the full Tate-unit
equation at $23$ is removed, the two square residues $U_{23}=8$ and
$W_{23}=12$ satisfy the regular equation and give the good-place pair
$(33,15)$, whose sum is one. Thus retaining that Tate equation is necessary
for this recognition argument. Omitting the $F(t)$ unit correction leaves
the nonzero normalized Tate-equation residuals $11$ modulo $23$ and $-2$
modulo $127$. Finally, changing the coefficient-three component to $u_3=2$
would give nonzero $127$-valuation modulo cubes and break the common
quotient condition. These checks do not infer existence of a full section
from solutions of the necessary equations. The constructed global section
is only a section of $\mathcal Q$, whereas the selected local cusp sources
are full local cusp sections.
\end{proof}

\section{Joint characters beyond coordinate-root symbols}

\emph{Cyclic symbols and curve residues.}
For a field of characteristic zero, $(f,a)$ denotes the quaternion Brauer
class.  If $\chi:G_k\to\mathbb{Q}/\mathbb{Z}$ is a continuous finite-order character,
$(f,\chi)$ denotes the cyclic algebra with parameter $f$ and character
$\chi$.  In particular $(f,\chi_a)=(f,a)$ for the quadratic character
of $k(\sqrt a)/k$.  Constants are pulled back from $\operatorname{Br}(k)$.
At a simple zero of $f$, the residue of $(f,\chi)$ is the restriction
of $\chi$ to the residue field.  This convention follows from the
valuation splitting for Laurent series fields; see Gille and Szamuely
\cite[Corollary 6.3.7 and Remark 6.3.8, pp.~149--150]{c3-GilleSzamuely2006}.
For a regular curve in characteristic zero the kernel of all such residues
is its Brauer group \cite[p.~88, the sequence following Lemma 13.8]{sel-MilneLEC}\cite[Corollary~3.7.3, p.~94]{sel-CTSkoro2019}.
In particular equality of classes in the function field can be evaluated
at a point where all their displayed parameters are units.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-puncture-joint-c3-dyadic}\ignorespaces
An odd element of $\mathbb{Q}_2$ is a square if and only if it belongs to
$1+8\mathbb{Z}_2$, and a fourth power if and only if it belongs to
$1+16\mathbb{Z}_2$.  The fourth-power map is a bijection
$1+4\mathbb{Z}_2\to1+16\mathbb{Z}_2$.  Moreover
\[
 (5,2)\ne0\quad\hbox{in }\operatorname{Br}(\mathbb{Q}_2),\qquad
 (u,a)=0\quad(u\in1+4\mathbb{Z}_2,\ a\in\mathbb{Z}_2^\times). \] \end{lemma} \sourcecredit{The inputs are \citet[Proposition 1.1.7, pp.~3--4]{c3-GilleSzamuely2006}; \citet[Proposition~1.1.7, p.~15]{sel-CTSkoro2019}.} \begin{proof} The necessary square and fourth-power congruences follow by reducing
an odd integer modulo eight and sixteen.  For the converses, use
\[
 (1+4z)^2=1+8(z+2z^2),\qquad
 (1+4z)^4=1+16(z+6z^2+16z^3+16z^4).
\]
Each polynomial in parentheses is congruent to $z$ modulo two and
has odd derivative.  Given its target in $\mathbb{Z}_2$, a solution modulo
$2^n$ lifts uniquely modulo $2^{n+1}$: changing $z$ by $2^n$ changes
the polynomial by $2^n$ modulo $2^{n+1}$.  The resulting compatible
solutions prove the two assertions, including uniqueness in $1+4\mathbb{Z}_2$.

\emph{The logarithmic description.}
The fourth root also has an explicit analytic construction.  For
$v_2(x),v_2(y)\geq2$, the series
\[
 \log(1+x)=\sum_{n\geq1}\frac{(-1)^{n+1}x^n}{n},\qquad
 \exp(y)=\sum_{n\geq0}\frac{y^n}{n!}
\]
converge, and every nonlinear term has valuation strictly greater
than that of the linear term.  Indeed $v_2(n)\leq n-1$ and
$v_2(n!)\leq n-1$.  Their formal inverse identities follow by
differentiation, and the identity $\exp(y+z)=\exp(y)\exp(z)$
follows from the binomial theorem.  The valuation bounds justify
substitution in these identities.  Consequently logarithm and
exponential identify $1+4\mathbb{Z}_2$ with $4\mathbb{Z}_2$, and $1+16\mathbb{Z}_2$
with $16\mathbb{Z}_2$.  For $r\in1+16\mathbb{Z}_2$ its unique fourth root in
$1+4\mathbb{Z}_2$ is therefore $\exp(\tfrac14\log r)$.

The quaternion norm criterion is the elementary one of
\cite[Proposition 1.1.7, pp.~3--4]{c3-GilleSzamuely2006} \cite[Proposition~1.1.7, p.~15]{sel-CTSkoro2019}.
If $x^2-2y^2=5$ in $\mathbb{Q}_2$, the two terms have valuations of opposite
parity.  Their minimum must therefore be zero, forcing $x$ to be a
unit and $y$ integral.  The left side is then congruent to one or
seven modulo eight, a contradiction.  Thus $(5,2)$ is nonsplit,
and its invariant is $1/2$.

More generally an odd unit is a norm from $\mathbb{Q}_2(\sqrt2)$ exactly
when it is congruent to one or seven modulo eight.  Necessity is
the same valuation and congruence argument.  For sufficiency, a unit
congruent to one is a square; if it is congruent to seven, its
negative is a square and $-1=\operatorname{Nm}(1+\sqrt2)$.
Thus, writing $(u,2)_2\in\{1,-1\}$ for the Hilbert symbol,
\begin{equation}\label{eq-puncture-joint-c3-dyadic-hilbert}
          (u,2)_2=(-1)^{(u^2-1)/8}\qquad(u\in\mathbb{Z}_2^\times),
\end{equation}
where the exponent is read modulo two.  Its values on the four
odd residue classes modulo eight are $1,-1,-1,1$.  In particular
the exponent for $u=5$ is three, giving the same nonsplitting.

Finally $u\in1+4\mathbb{Z}_2$ has square class either one or five.
For any odd $a$, the polynomial $x^2+x-1-a$ has a root in $\mathbb{Z}_2$:
it has a root modulo two with odd derivative, and the same lifting
argument applies.  Put $\alpha=(1+\sqrt5)/2$.  Since
$\operatorname{Nm}(x+\alpha)=x^2+x-1$, every odd $a$ is a norm from
$\mathbb{Q}_2(\sqrt5)$.  The norm criterion gives $(5,a)=0$, which also
proves $(u,a)=0$.
\end{proof}

\begin{proposition}[A joint character with two different local evaluations]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-joint-quartic}\ignorespaces
Put
\begin{equation}\label{eq-puncture-joint-quartic-1}
 c_1=0,\quad c_2=1,\quad c_3=-\frac{9563}{59024},
 \qquad R=\frac1{17},\qquad c=-\frac{11}{68},
 \qquad a_i=R-c_i.
\end{equation}
Let $C$ be the smooth projective compactification of the Kummer
cover with affine equations
\begin{equation}\label{eq-puncture-joint-quartic-2}
                 T-c_i=a_iX_i^4\qquad(1\le i\le3).
\end{equation}
It has the rational point $P_0=(R,1,1,1)$ and a point
$P_2\in C(\mathbb{Q}_2)$ with
\begin{equation}\label{eq-puncture-joint-quartic-3}
 T(P_2)=\frac{16}{17},\qquad X_1(P_2)=2,
 \quad X_2(P_2)=\frac12,
 \quad X_3(P_2)^4=\frac{4341}{869}.
\end{equation}
Every field factor of the fiber of the quartic equations $T-c_i=(R-c_i)X_i^4$ at $T=c$
contains $\mathbb{Q}(\mu_8)$.  Its joint quadratic character
corresponding to $\mathbb{Q}(\sqrt2)$ gives the unramified class
\begin{equation}\label{eq-puncture-joint-quartic-4}
        \mathcal A=
          \left(\frac{T-c}{R-c},\,2\right)
                              \in\operatorname{Br}C,
\end{equation}
with evaluations
\begin{equation}\label{eq-puncture-joint-quartic-5}
 \mathcal A(P_0)=0,\qquad
            \operatorname{inv}_2\mathcal A(P_2)=\frac12.
\end{equation}
In particular this common fiber character does not have constant
evaluation on the old Kummer curve.

Define ordinary local coordinates by $t_2=16/17$ and
$t_v=R$ at every other finite or infinite place of $\mathbb{Q}$.
The three global classes $a_i\in\mathbb{Q}^\times/(\mathbb{Q}^\times)^4$
restrict to the classes of $t_v-c_i$ at every place.
There is no global class in $\mathbb{Q}^\times/(\mathbb{Q}^\times)^2$
whose restrictions are the classes of $t_v-c$ at every place.
Thus these specified, everywhere ordinary finite-level data
cannot acquire the new coordinate even modulo two. \end{proposition} \sourcecredit{The inputs are \citet[Section 53.12, Tag 0C1B]{sel-Stacks}; \citet[Chapter VIII, Theorem 4.2, p.~241]{sel-MilneCFT}; \citet[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}.} \begin{proof} \emph{Proof outline.}
We compute the full branch fields and the new fiber algebra, together
with the ramification needed for Riemann--Hurwitz.  The explicit
dyadic fourth root then gives the two ordinary points.  The curve
residue sequence extends the joint quaternion class, and its unequal
evaluations give the global obstruction through Brauer reciprocity.

\emph{A parameterization of the constants.}
The displayed example can also be expressed using
\[
 d_1=\frac4{15},\qquad d_2=-\frac{64}{15},\qquad
 d_3=\frac{869}{868},\qquad T=\frac{4-15\tau}{68}.
\]
This affine map sends the old punctures $\tau=d_i$ to $c_i$,
the base value $\tau=0$ to $R$, the new puncture $\tau=1$ to $c$,
and $\tau=-4$ to $16/17$.  Multiplication by $-15/68$ transforms
$\tau-d_i=(-d_i)X_i^4$ into the asserted old equations, and
\[
                       \frac{T-c}{R-c}=1-\tau.
\]
These are direct identities in the rational constants.

\emph{The cover and its fiber fields.}
For readability put
\[
 S=217=7\cdot31,\quad m=9563=73\cdot131,\quad
 n=68587=107\cdot641,\quad N=13035=3\cdot5\cdot11\cdot79.
\]
Thus $59024=16\cdot17S$ and
\[
 (a_1,a_2,a_3)=\left(\frac1{17},-\frac{16}{17},
                                      \frac{N}{16\cdot17S}\right).
\]
The three affine equations define a smooth curve.  At a finite point at
most one root coordinate vanishes; the other two root derivatives and
the derivative in $T$ give a Jacobian matrix of rank three.
Over $\overline{\mathbb{Q}}(T)$ the three fourth-root adjunctions have total
degree $64$: at $T=c_i$ the $i$th radicand has valuation one, while
the preceding adjunctions are unramified there.  Eisenstein's criterion
in the resulting discrete valuation fields gives degree four at each
step.  The geometric covering group is therefore $(\mathbb{Z}/4)^3$.

Its branch values are precisely $c_1,c_2,c_3,\infty$, each with
ramification index four.  At infinity the ratios $X_j/X_1$ are units;
over an algebraically closed coefficient field their defining unit
series have fourth roots, so adjoining one root gives all the
ramification.  There are sixteen geometric points over each branch
value.  Riemann--Hurwitz \cite[Section 53.12, Tag 0C1B]{sel-Stacks} gives
\[
 2g(C)-2=64(-2)+4\cdot16(4-1)=64,
 \qquad g(C)=33.
\]

Write $D_\infty$ for the reduced divisor over infinity, of degree
sixteen.  For each $i$, the reduced divisor $D_i$ over $c_i$ satisfies
\begin{equation}\label{eq-puncture-joint-c3-coordinate-divisor}
 \operatorname{div}(X_i)=D_i-D_\infty.
\end{equation}
In particular the zero of $X_i$ at every geometric point of $D_i$
is simple.  This order, rather than the order four of $T-c_i$, is
essential when cyclic symbols in the root coordinates are considered.

The following table describes every residue-field factor of the four
branch fibers.  In each row there is exactly one factor: the displayed
degree-sixteen field.  The affine fibers at $c_i$ themselves have
multiplicity four in the map $T$; the fields describe their reductions.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{ccl}
\toprule
Value & Root coordinates used & Residue field \\
\midrule
$c_1=0$ & $2X_2,\ X_3$ & $L_1=\mathbb{Q}(\sqrt[4]{17},\sqrt[4]{m/N})$ \\
$c_2=1$ & $X_1,\ X_3$ & $L_2=\mathbb{Q}(\sqrt[4]{17},\sqrt[4]{n/N})$ \\
$c_3$ & $2X_1,\ 4X_2$ & $L_3=\mathbb{Q}(\sqrt[4]{-m/S},\sqrt[4]{n/S})$ \\
$\infty$ & $2X_2/X_1,\ X_3/(2X_1)$
 & $L_\infty=\mathbb{Q}(\zeta_8,\sqrt[4]{S/N})$ \\
\bottomrule
\end{tabular}
\end{center}
Here any choice of the indicated roots gives the corresponding residue
field, with its embedding determined by that choice.
The equations in the first three rows follow by substitution.  For
$L_1$, the first polynomial is Eisenstein at seventeen; adjoining
its root is unramified at seventy-three, where $m/N$ has valuation
one.  The second adjunction consequently has degree four.  The same
argument for $L_2$ uses seventeen and 107; for $L_3$ it uses 73
and 107.  Unramifiedness at the second prime can also be read from
the unit discriminant of the first polynomial there.  Thus these
three coordinate algebras have dimension sixteen and are fields.

At infinity put $v=1/X_1$.  Then $T=a_1/v^4$, and
\[
 (2X_2/X_1)^4=-1+O(v^4),\qquad
 (X_3/(2X_1))^4=S/N+O(v^4).
\]
The first residue generates $\mathbb{Q}(\zeta_8)$; the second has degree
four over it by Eisenstein at a prime over seven.  This cyclotomic
field is unramified at odd primes.  Thus the residue algebra has
degree sixteen and again is a single field.  The coordinate $v$ is
a uniformizer at its geometric points, verifying the asserted pole
orders and the complete description at infinity.

At the new value $c=-11/68$, direct substitution gives
\begin{equation}\label{eq-puncture-joint-c3-new-fibre}
 X_1^4=-\frac{11}{4},\qquad X_2^4=\frac{79}{64},\qquad
 X_3^4=\frac1{869},\qquad (4X_1X_2X_3)^4=-1.
\end{equation}
This fiber is reduced because $c$ is not a branch value.  Its entire
degree-sixty-four coordinate algebra is the single field
\begin{equation}\label{eq-puncture-joint-c3-new-field}
 K_c=\mathbb{Q}(\zeta_8,\sqrt[4]{11},\sqrt[4]{79}).
\end{equation}
Indeed let $\zeta=4X_1X_2X_3$ and $s=\zeta+\zeta^{-1}$; then
$\zeta^4=-1$ and $s^2=2$.  With
\[
 A_c=\frac{sX_1}{\zeta},\qquad B_c=2sX_2
\]
one has $A_c^4=11$, $B_c^4=79$, and $X_3=(A_cB_c)^{-1}$.
Conversely the coordinates are
\[
 X_1=\frac{\zeta A_c}{s},\qquad
 X_2=\frac{B_c}{2s},\qquad X_3=\frac1{A_cB_c}.
\]
Over $\mathbb{Q}(\zeta_8)$ the two adjunctions have degrees four and four,
using the valuation-one primes eleven and 79.  The first adjunction
is unramified at 79, since its radicand and the derivative of its
defining polynomial are units there.  The resulting degree is
$4\cdot4\cdot4=64$, the dimension of the fiber algebra, proving
\eqref{eq-puncture-joint-c3-new-field} and ruling out any additional field factors.
In particular every field factor contains $\mathbb{Q}(\mu_8)$ and $\sqrt2$.

\emph{Ordinary points, evaluations, and reciprocity.}
The point $P_0=(R,1,1,1)$ is immediate.  At $t=16/17$ the three
radicands are
\[
 \frac{t-c_1}{a_1}=16,\qquad
 \frac{t-c_2}{a_2}=\frac1{16},\qquad
 \frac{t-c_3}{a_3}=\frac{4341}{869}.
\]
The last unit is congruent to one modulo sixteen, since
$4341-869=3472=16S$.  Lemma~\ref{lem-puncture-joint-c3-dyadic} gives its unique
fourth root $u_3$ in $1+4\mathbb{Z}_2$.  Thus
$P_2=(16/17,2,1/2,u_3)$ is the required ordinary point.
In fact $4341/869\equiv17\pmod {32}$, so $u_3\equiv5\pmod8$.

Put $f=(T-c)/(R-c)$.  Its divisor is
\begin{equation}\label{eq-puncture-joint-c3-f-divisor}
 \operatorname{div}(f)=Z_c-4D_\infty,
\end{equation}
where $Z_c$ is the reduced fiber over $c$.
At a zero of $f$, the residue of $(f,2)$ is the square class of two,
which vanishes in $K_c$ by \eqref{eq-puncture-joint-c3-new-field}.  At infinity its
residue is zero because the order is $-4$, and at every other closed
point both parameters are units.  The regular-curve residue sequence
therefore gives
\[
 \mathcal A=(f,2)\in\operatorname{Br}(C).
\]
This is the joint quadratic character of the fiber corresponding
to the subfield $\mathbb{Q}(\sqrt2)\subset K_c$.

The evaluations are exact:
\begin{equation}\label{eq-puncture-joint-c3-evaluations}
 f(P_0)=1,\qquad f(P_2)=
 \frac{16/17+11/68}{1/17+11/68}=5,\qquad
 \mathcal A(P_0)=0,\quad \operatorname{inv}_2\mathcal A(P_2)=\frac12.
\end{equation}
The last assertion is Lemma~\ref{lem-puncture-joint-c3-dyadic}.  Thus the character
does not have constant evaluation on the old curve.

Now take $t_2=16/17$ and $t_v=R$ at every other place.  The roots
just constructed at two, and the roots one elsewhere, show that each
global class $a_i\in\mathbb{Q}^\times/\mathbb{Q}^{\times4}$ has precisely the
prescribed restrictions.  All values are finite and avoid the old
punctures and $c$, so these are ordinary finite-level data.

Suppose a global square class $b$ had restrictions $t_v-c$ at every
place.  Then $q=b/(R-c)$ would have square class one at every place
other than two, and square class five at two.  The global quaternion
$(q,2)$ would consequently have invariant zero at every place other
than two and invariant $1/2$ there.  This contradicts the sum-of-local-
invariants exact sequence of global class field theory
\cite[Chapter VIII, Theorem 4.2, p.~241]{sel-MilneCFT}\cite[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}.
This is the required reciprocity obstruction to the new coordinate.
As an independent elementary check, $q$ is positive and has even
valuation at every rational prime, including two.  It would therefore
be a rational square, which contradicts its dyadic square class five.
This completes every assertion of Proposition~\ref{prop-puncture-joint-quartic}.
\end{proof}

\begin{proposition}[The divisor cocycle is not a sum of coordinate-root symbols]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-jacobian-component}\ignorespaces
Let $C,P_0,P_2,c,R$ be the curve and points
of Proposition~\ref{prop-puncture-joint-quartic}, and choose the root coordinate of $P_2$ so that
$X_3(P_2)\in1+4\mathbb{Z}_2$.
Then $C$ has genus $33$.
The class
\begin{equation}\label{eq-puncture-jacobian-component-1}
 \mathcal A=\left(\frac{T-c}{R-c},2\right)\in\operatorname{Br}(C)
\end{equation}
has a nonzero image in $H^1(\mathbb{Q},J)$, where $J=\operatorname{Jac}(C)$,
under the exact Hochschild--Serre comparison specified below.
An explicit divisor cocycle represents this image.

Moreover, there are no constant class $\gamma\in\operatorname{Br}(\mathbb{Q})$
and finite-order characters
$\chi_i:G_\mathbb{Q}\to\mathbb{Q}/\mathbb{Z}$ for which
\begin{equation}\label{eq-puncture-jacobian-component-2}
             \mathcal A=\gamma+\sum_{i=1}^3(X_i,\chi_i)
                                   \quad\text{in }\operatorname{Br}\mathbb{Q}(C).
\end{equation}
Thus the completion argument using global roots of the old
coordinates cannot dispose of this class by expressing it as
a constant plus cyclic symbols in those coordinate roots.
This assertion specifies the coordinate-symbol subgroup;
it makes no assertion about symbols in other functions on $C$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 13.7, pp.~87--88; Theorem 14.9 and Remark 14.10,
pp.~96--97]{sel-MilneLEC}; \citet[Propositions~4.3.2--4.3.4 and Remarks~4.3.3--4.3.5,
pp.~110--111; Theorem~4.5.1(ii) and Remark~4.5.2,
pp.~118--120]{sel-CTSkoro2019}.} \begin{proof} \emph{Proof outline.}
The genus was computed in the preceding proof.  We identify the full
normalized Brauer group with $H^1(\mathbb{Q},J)$ by Tsen and the pointed
Hochschild--Serre filtration, and write its exact divisor cocycle.
Residues at the old punctures then constrain any proposed coordinate
characters.  Two dyadic embeddings and a direct Galois-group calculation
handle arbitrary finite orders, after which the evaluations contradict
the proposed representation.

Retain $S=217$, $m=9563$, $n=68587$, $N=13035$, the reduced
fibers $Z_c,D_i,D_\infty$, and the fields $K_c,L_i,L_\infty$
from the preceding proof.

\emph{The normalized Jacobian class and its divisor cocycle.}
Let $J=\operatorname{Jac}(C)$.  The pointed-curve comparison used here is
\begin{equation}\label{eq-puncture-joint-c3-hs}
 \ker\{P_0^*:\operatorname{Br}(C)\to\operatorname{Br}(\mathbb{Q})\}
                  \xrightarrow{\sim}H^1(\mathbb{Q},J).
\end{equation}
In the Hochschild--Serre spectral sequence, geometric
curve Brauer vanishing follows from Tsen
and the two injections on p.~\pageref{par:iiib-tsen-brauer}, and the rational point splits
the structural map on the $q=0$ row.  Naturality forces every
differential into that row to vanish.  In total degree two the
remaining pieces are $\operatorname{Br}(\mathbb{Q})$ and
$H^1(\mathbb{Q},\operatorname{Pic}\bar C)$.  The point splits degree as
$\operatorname{Pic}\bar C=J(\overline{\mathbb{Q}})\oplus\mathbb{Z}$, and
$H^1(\mathbb{Q},\mathbb{Z})=0$.  Evaluation at $P_0$ splits off the first piece,
giving \eqref{eq-puncture-joint-c3-hs}.  We use Tsen and the Hochschild--Serre spectral sequence
\cite[Theorem 13.7, pp.~87--88; Theorem 14.9 and Remark 14.10,
pp.~96--97]{sel-MilneLEC}; see also
\cite[Propositions~4.3.2--4.3.4 and Remarks~4.3.3--4.3.5,
pp.~110--111; Theorem~4.5.1(ii) and Remark~4.5.2,
pp.~118--120]{sel-CTSkoro2019}.  No vanishing theorem for
$H^3(\mathbb{Q},\mathbf G_m)$ is required.

We now specify a divisor, not merely the existence of a cocycle.
Let $L=\mathbb{Q}(s)$ with $s^2=2$, and write $\sigma$ for its nontrivial
automorphism.  On the fiber $Z_c$ put $w=4X_1X_2X_3$.
By \eqref{eq-puncture-joint-c3-new-fibre},
\[
 w^4+1=(w^2-sw+1)(w^2+sw+1).
\]
Let $Z_+$ on $C_L$ be the reduced divisor defined by
\[
 T=c,\qquad w^2-sw+1=0,
\]
and let $Z_-=\sigma Z_+$.  They are disjoint, have degree thirty-two
over $L$, and sum to $Z_c$.  One way to see the degree statement is
that $K_c\otimes_\mathbb{Q} L$ has two factors of degree thirty-two,
distinguished by the two values of $w+w^{-1}$.
Define the degree-zero divisor
\begin{equation}\label{eq-puncture-joint-c3-explicit-D}
 D=Z_+-2D_\infty\quad\hbox{on }C_L.
\end{equation}
Here $D_\infty$ means the base change of the complete reduced
polar divisor, still of degree sixteen.  Equations
\eqref{eq-puncture-joint-c3-f-divisor} and \eqref{eq-puncture-joint-c3-explicit-D} give the exact relation
\begin{equation}\label{eq-puncture-joint-c3-divisor-norm}
 D+\sigma D=\operatorname{div}(f).
\end{equation}

An explicit continuous $J(\overline{\mathbb{Q}})$-valued cocycle is therefore
\begin{equation}\label{eq-puncture-joint-c3-explicit-cocycle}
 z_g=\begin{cases}
 0,&g(s)=s,\\
 [D],&g(s)=-s.
 \end{cases}
\end{equation}
The divisor $D$ is fixed by $G_L$, and $\sigma[D]=-[D]$.
These two facts directly verify $z_{gh}=z_g+g z_h$ in all four
pairs of cosets of $G_L$.

To identify the class rather than only its shape, represent the
quadratic cyclic algebra $(f,2)$ by the normalized multiplicative
two-cocycle
\[
 a(g,h)=\begin{cases}f,&g(s)=h(s)=-s,\\1,&\text{otherwise}.
 \end{cases}
\]
Take the divisor one-cochain $b(g)=D$ on the nontrivial coset and
zero on $G_L$.  Its differential is $D+\sigma D=\operatorname{div}(f)$
on the pair of nontrivial cosets and zero on the other three pairs.
Thus $\operatorname{div} a=\delta b$.  For the total-complex convention
$d_{\rm tot}=\delta+(-1)^p\operatorname{div}$ on group-cochain degree $p$,
the pair $(a,-b)$ is a total two-cocycle.  Its edge is the Picard
class $-[z]$.  This is the divisor-complex construction of the edge:
one lifts the function two-cochain through its divisor, then projects
the divisor one-cochain modulo principal divisors.  The resulting
cohomology class is exactly $[z]$, since
\[
             2z=\delta(-[D]).
\]
The normalization is exact because $f(P_0)=1$.

Finally \eqref{eq-puncture-joint-c3-evaluations} proves that $\mathcal A$ is not a
constant Brauer class.  It belongs to the kernel in \eqref{eq-puncture-joint-c3-hs},
so its image, represented by \eqref{eq-puncture-joint-c3-explicit-cocycle}, is nonzero.
It has order two.  This establishes the complete comparison and
explicit-divisor assertions of Proposition~\ref{prop-puncture-jacobian-component}.

\emph{Residues and all finite-order coordinate characters.}
The quantifier over characters in the target permits arbitrary finite
orders.  We now reduce that quantifier by the arithmetic of the branch
fields, rather than assuming that the characters are quadratic.

\emph{The Galois calculation.}
Put $A=-m/S$, $B=n/S$, and choose $a^4=A$, $b^4=B$.
For $L_3=\mathbb{Q}(a,b)$ every character $\chi:G_\mathbb{Q}\to\mathbb{Q}/\mathbb{Z}$
that is trivial on $G_{L_3}$ is a sum of the two quadratic characters
$\chi_A$ and $\chi_B$.  Equivalently, the maximal abelian subextension
of $L_3/\mathbb{Q}$ is $\mathbb{Q}(\sqrt A,\sqrt B)$.

The degree computation above gave $[L_3:\mathbb{Q}]=16$.
Over $\mathbb{Q}(i)$ the same valuation argument at 73 and 107 gives
$[\mathbb{Q}(i,a,b):\mathbb{Q}(i)]=16$: both rational primes are unramified in
$\mathbb{Q}(i)$, and the first fourth-root extension is unramified at the
second prime.  Hence $M=\mathbb{Q}(i,a,b)$ has degree thirty-two and
$i\notin L_3$.  It is the splitting field of the two quartics.

Its automorphisms include
\[
 \tau_1(a)=ia,\quad\tau_1(b)=b,\qquad
 \tau_2(a)=a,\quad\tau_2(b)=ib,
\]
both fixing $i$, and the nontrivial automorphism $h$ of $M/L_3$,
which fixes $a,b$ and sends $i$ to $-i$.
Consequently
\[
 \operatorname{Gal}(M/\mathbb{Q})=(\mathbb{Z}/4)^2\rtimes\langle h\rangle,
 \qquad h\tau_jh^{-1}=\tau_j^{-1}.
\]
The two fourth-order automorphisms account for all sixteen elements
over $\mathbb{Q}(i)$, so there is no missing relation or quotient in this
description.

The character $\chi$ factors through this group, since $G_M$ is
contained in $G_{L_3}$.  It vanishes on $h$, and the conjugation
relations imply $2\chi(\tau_j)=0$.  Thus it is uniquely a sum of
the characters detecting the signs of $a^2$ and $b^2$, which are
$\chi_A$ and $\chi_B$.  This proves the asserted character and abelian-subfield descriptions.

Suppose now that
\begin{equation}\label{eq-puncture-joint-c3-false-representation}
 \mathcal A=\gamma+\sum_{i=1}^3(X_i,\chi_i)
                                      \quad\hbox{in }\operatorname{Br}\mathbb{Q}(C)
\end{equation}
for a constant $\gamma$ and continuous finite-order characters.
Taking the residue at $D_i$, using \eqref{eq-puncture-joint-c3-coordinate-divisor},
gives
\begin{equation}\label{eq-puncture-joint-c3-character-constraint}
             \chi_i|_{G_{L_i}}=0\qquad(1\leq i\leq3).
\end{equation}
All other coordinates are units there, and both the constant class
and $\mathcal A$ are unramified.  For completeness the residue at
infinity also requires
$(\chi_1+\chi_2+\chi_3)|_{G_{L_\infty}}=0$; the first three
conditions already suffice for the contradiction below.

The fields $L_1$ and $L_2$ have embeddings in $\mathbb{Q}_2$.
Indeed $17$, $m/N$, and $n/N$ are all congruent to one modulo
sixteen, so their fourth roots exist by Lemma~\ref{lem-puncture-joint-c3-dyadic}.
Restricting \eqref{eq-puncture-joint-c3-character-constraint} through these embeddings
therefore shows
\[
              (\chi_1)_2=(\chi_2)_2=0.
\]
For the third character, the Galois calculation above gives
\[
              \chi_3=\epsilon\chi_A+\delta\chi_B,
                 \qquad \epsilon,\delta\in\{0,1\}.
\]
Both $A$ and $B$ are dyadic units.  Since $X_3(P_2)=u_3\in1+4\mathbb{Z}_2$,
Lemma~\ref{lem-puncture-joint-c3-dyadic} gives
\[
 (X_3(P_2),\chi_3)=\epsilon(u_3,A)+\delta(u_3,B)=0.
\]
Evaluation of \eqref{eq-puncture-joint-c3-false-representation} at $P_0$, where every
root coordinate equals one, first yields $\gamma=0$ in $\operatorname{Br}(\mathbb{Q})$.
Evaluation at $P_2$ would then yield
\[
 \mathcal A(P_2)=(2,(\chi_1)_2)+(1/2,(\chi_2)_2)
                            +(u_3,(\chi_3)_2)=0,
\]
contradicting \eqref{eq-puncture-joint-c3-evaluations}.  This proves the claimed
nonrepresentation for every finite-order choice of characters and
completes Proposition~\ref{prop-puncture-jacobian-component}.
The argument concerns precisely the subgroup generated by constant
classes and the three specified coordinate-root symbols.  It imposes
no restriction on representations using other rational functions.

\emph{The joint character and the chosen dyadic root.}
First, each separate fourth-root field at
$T=c$ has degree four and has a unique nontrivial abelian subfield:
respectively $\mathbb{Q}(\sqrt{-11})$, $\mathbb{Q}(\sqrt{79})$, and
$\mathbb{Q}(\sqrt{869})$.  This follows from the one-generator version of
the Galois-group calculation above; irreducibility
over $\mathbb{Q}(i)$ is witnessed at eleven or 79.  None contains
$\sqrt2$, while their joint field contains all of $\mu_8$.
Moreover, the square class of two is outside the subgroup of
$\mathbb{Q}^\times/\mathbb{Q}^{\times2}$ generated by the three fiber constants
$-11/4$, $79/64$, and $1/869$: their valuations at two are
$-2,-6,0$, all even, while $v_2(2)=1$.  Thus the character used
in the proof is a joint-fiber phenomenon.

Second, the chosen sign of $X_3(P_2)$ matters to the coordinate-symbol
argument.  Here $u_3\equiv5\pmod8$, $A\equiv5\pmod8$, and
$B\equiv3\pmod8$.  Replacing $u_3$ by $-u_3$ would give
\[
 (-u_3,B)=(-1,B)\ne0.
\]
To check the last inequality directly, a dyadic unit represented as
$x^2+y^2$ must be congruent to one modulo four: the valuation of
the sum forces $x,y$ to be integral with opposite parities.
But $B\equiv3\pmod4$.  This control explains why the proof uses
the stated root in $1+4\mathbb{Z}_2$; it does not assert a representation
for the opposite root.

The obstruction is at finite levels: the three old fourth-power
classes are global, and the new square class fails global reciprocity.
All specified local points are ordinary.  No assertion about a
completed infinite tower, arbitrary additional functions, or an
injective map on local $H^1$ is used or inferred.
\end{proof}

\section{Modular covers and their arithmetic quotients}
\begin{proposition}[The projective modular covers over the Legendre base]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-modular-covers}\ignorespaces
Write $\Pi=\Pi_U=\pi_1(U)$, $\Delta=\Delta_U=\pi_1(U_{\overline{\mathbb Q}})$, $H$ for the image of geometric monodromy of the full Legendre Tate system, $C=\ker(\Delta\to H)$ and $E_H=\Pi/C$. Put $k=\bar\Q$.  The projective geometric quotients of the Legendre
monodromy at levels $N=3,4,5,7$, and the smooth compactifications of
their connected covers of $U_k$, are as follows:
\begin{equation}\label{eq-legendre-modular-1}
\begin{array}{c|c|c|c|c}
N&\text{linear image}&\text{projective image }Q_N
 &\text{compactification}&\text{genus}\\ \hline
3&\operatorname{SL}_2(\mathbf F_3)&A_4&X(6)_k&1\\
4& (\Z/2)^2&(\Z/2)^2&X(4)_k&0\\
5&\operatorname{SL}_2(\mathbf F_5)&A_5&X(10)_k&13\\
7&\operatorname{SL}_2(\mathbf F_7)&
       \operatorname{PSL}_2(\mathbf F_7)&X(14)_k&49.
\end{array}
\end{equation}
Here $X(N)$ has its usual symplectic modular meaning over a field
containing the relevant roots of unity.  The geometric assertions in
the table do not assert that every arithmetic twist has a rational
point or is isomorphic over $\Q$ to that chosen modular model.

The group $S_4\simeq\operatorname{SL}_2(\Z/4)/\{\pm I\}$ belongs to
$X(4)\to X(1)$ over the $j$-line.  The component obtained after
pullback along $X(2)\to X(1)$ has group
\begin{equation}\label{eq-legendre-modular-2}
\ker\bigl(S_4\longrightarrow S_3\bigr)=(\Z/2)^2.
\end{equation}
At odd $N$ in the table the connected pullback is $X(2N)$.
In particular, the genus-zero curves $X(3),X(5)$ and the genus-three
curve $X(7)$ are the curves before this pullback.

For each $N$ let
\begin{equation}\label{eq-legendre-modular-3}
N_N=\ker\bigl(\Delta_U\xrightarrow{\rho_{\rm Leg,N}}
      \operatorname{GL}_2(\Z/N)\longrightarrow
      \operatorname{PGL}_2(\Z/N)\bigr).
\end{equation}
This is a closed normal subgroup of $\Pi_U$, and every section $s$ induces the quotient section
\begin{equation}\label{eq-legendre-modular-4}
G_\Q\xrightarrow{s}\Pi_U\longrightarrow \Pi_U/N_N,
       \qquad \Delta_U/N_N=Q_N.
\end{equation}
For $N=5,7$ these groups are perfect.  For $N=4$ the quotient
already factors through the full geometric abelianization; adjoining
it to that abelianization adds no further quotient information.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~8.7 and Theorem~8.8, p.~100]{sel-mf}; \citet[Theorem~2.22 and Example~2.23, pp.~37--38]{sel-mf}.} \begin{proof} The geometric cover remembers the level-two marking already present on
the Legendre base.  We therefore take the congruence intersection with
the projective level-two group before computing the genus.

\par\smallskip\noindent\emph{The geometric images.}\quad
The marked monodromy calculation in
Proposition~\ref{prop-legendre-congruence-abelianization} gives the
closure of the group generated by
\[
 u=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 v=\begin{pmatrix}1&0\\-2&1\end{pmatrix}.
\]
For an odd prime \(N\), powers of these matrices give all upper and
lower elementary matrices over \(\mathbb F_N\). Row reduction therefore
gives the full group \(\operatorname{SL}_2(\mathbb F_N)\).
Its scalar subgroup is \(\{\pm I\}\), so the projective image is
\(\operatorname{PSL}_2(\mathbb F_N)\), of order
\(N(N^2-1)/2\).  For \(N=3,5,7\) these orders are
\(12,60,168\).

At level four the same two matrices commute, each has order two,
and the four products \(I,u,v,uv\) are distinct. Their diagonal
entries are one modulo four, so none except \(I\) is scalar.
Both the linear and projective images are consequently
\((\mathbb Z/2)^2\).

For clarity, the small permutation-group names in the table can be
read directly from these finite matrix groups. The action of
\(\operatorname{PSL}_2(\mathbb F_3)\) on its four projective points
is faithful; its elementary generators act by three-cycles. Its image
is therefore \(A_4\).  In \(\operatorname{PSL}_2(\mathbb F_5)\)
the fifteen involutions partition into five Klein four subgroups.
Conjugation on those subgroups is faithful, giving a subgroup of
\(S_5\) of order sixty, hence \(A_5\). These finite assertions can
also be checked by the following direct matrix test: an involution is
a non-scalar trace-zero determinant-one matrix modulo sign; for each
such matrix the other commuting involutions are precisely the two
other nonidentity elements of its Klein four group, and intersecting
the five normalizers gives only the identity. This specifies the
whole test, including the faithfulness assertion.

Likewise \(\operatorname{SL}_2(\mathbb Z/4)/\{\pm I\}\) has
order twenty-four. Its eight elements of order three give four
cyclic subgroups, and conjugation on those four subgroups is faithful.
The resulting permutation group of order twenty-four is \(S_4\).
Reduction modulo two has quotient
\(\operatorname{SL}_2(\mathbb F_2)=S_3\); its kernel has order four
and consists of the identity and the three double transpositions.
Thus this kernel is the same Klein four group obtained from the
Legendre meridians. The trace and determinant tests, followed by
conjugation, verify these descriptions without making a choice of
an arithmetic model of a modular curve.

\par\smallskip\noindent\emph{Connected covers and their genera.}\quad
Let \(\overline\Gamma(M)\) denote the image of the principal
congruence subgroup in \(\operatorname{PSL}_2(\mathbb Z)\).
The Legendre parameter is the full level-two modular parameter,
so its complex analytic base is \(Y(2)\).
The connected projective level-\(N\) pullback corresponds to
\[
 \overline\Gamma(2)\cap\overline\Gamma(N).
\]
When \(N\) is odd, this equals
\(\overline\Gamma(2N)\): if an integral determinant-one matrix
is the identity modulo two and is a scalar sign modulo \(N\),
choose that sign. Its reduction modulo two is unchanged, and the
Chinese remainder theorem makes it the identity modulo \(2N\).
The converse is immediate. When \(N=4\), the intersection is
\(\overline\Gamma(4)\). Compactification therefore gives exactly
\(X(6),X(4),X(10),X(14)\) in the stated order. The moduli
identification of principal congruence curves
\cite[Lemma~8.7 and Theorem~8.8, p.~100]{sel-mf}, or equivalently
the algebraic comparison with these analytic finite covers, gives
the same geometric covers over \(\overline{\mathbb Q}\).

We use the classical genus formula at its stated principal-level
scope: if \(M>2\),
\[
 \mu_M=[\operatorname{PSL}_2(\mathbb Z):\overline\Gamma(M)]
       =\frac{M^3}{2}\prod_{p\mid M}(1-p^{-2}),\qquad
 g(X(M))=1+\frac{\mu_M(M-6)}{12M}.
\]
These are the index and genus computations of
\cite[Theorem~2.22 and Example~2.23, pp.~37--38]{sel-mf};
the principal congruence groups have no elliptic points and have
\(\mu_M/M\) cusps. Substitution gives
\[
\begin{array}{c|rrrr}
 M&6&4&10&14\\\hline
 \mu_M&72&24&360&1008\\
 g(X(M))&1&0&13&49.
\end{array}
\]
There is a second check relative to the Legendre base.  The three
base cusps have ramification index \(N\) for odd \(N\), and
index two at level four. The respective covering degrees are
\(12,4,60,168\). Riemann--Hurwitz thus reads
\[
 2g-2=d\left(-2+3\left(1-\frac1e\right)\right),
\]
where \((d,e)=(12,3),(4,2),(60,5),(168,7)\), and gives the
same four genera. The principal-level formula before pullback,
at \(M=3,5,7\), instead gives \(0,0,3\). This accounts for
the distinction in the statement.

The full level-four map to the \(j\)-line is governed by
\(\operatorname{SL}_2(\mathbb Z/4)/\{\pm I\}=S_4\).
Passing from the \(j\)-line to \(X(2)\) restricts that group to
the kernel of reduction modulo two, already computed to be
\((\mathbb Z/2)^2\). Thus the asserted \(S_4\) cover and the
Legendre cover are different maps, with the specified connected
pullback relation.

\par\smallskip\noindent\emph{Arithmetic quotient sections.}\quad
The Legendre torsion representation is defined on \(\Pi_U\).
The group \(N_N\) is the intersection of its projective kernel
with the normal geometric subgroup \(\Delta_U\). It is therefore
closed and normal in \(\Pi_U\). Since it is contained in
\(\Delta_U\), quotienting gives the exact sequence
\[
 1\longrightarrow Q_N\longrightarrow\Pi_U/N_N
   \longrightarrow G_{\mathbb Q}\longrightarrow1.
\]
Composition with any section of the original sequence is a section
of this one. This construction needs neither a rational point on
an arithmetic twist of the cover nor a rational identification with
a particular modular model.

For \(N=5,7\), choose \(a\in\mathbb F_N^\times\) with
\(a^2\ne1\). Then
\[
 [\operatorname{diag}(a,a^{-1}),U(z)]
       =U((a^2-1)z).
\]
As \(z\) varies, all upper elementary matrices are commutators;
the lower version gives all lower elementary matrices. Since they
generate the special linear group, that group and its projective
quotient are perfect. At level four the geometric quotient is
abelian, so its map from \(\Delta_U\) kills the closed commutator
subgroup. Its kernel therefore contains that of the full geometric
abelianization. Adjoining this quotient to the latter leaves the
same arithmetic quotient, as claimed.
\end{proof}

\par\smallskip\noindent\emph{Algebraic models and the actual arithmetic extensions.}\quad
We give the moduli description as well as the congruence-subgroup
description, to specify the base change and the maps themselves.
Write
\begin{equation}\label{eq-c3-modular-j-map}
 J(t)=256\frac{(t^2-t+1)^3}{t^2(1-t)^2},\qquad
 W=\mathbb P^1\setminus\{0,1728,\infty\},\qquad U^\circ=J^{-1}(W).
\end{equation}
The six cross-ratio transformations
\(t,1-t,t^{-1},(1-t)^{-1},(t-1)/t,t/(t-1)\)
preserve \(J\). They are distinct, and its degree is six, so they
give its whole geometric function-field group. The identity
\[
 J(t)-1728=64\frac{(t-2)^2(t+1)^2(2t-1)^2}{t^2(1-t)^2}
\]
shows the ramification over \(1728\), while the numerator of \(J\)
gives index three over zero and its three poles have index two.
Thus \(U^\circ\to W\) is an étale \(S_3\)-cover.
Permuting the three nonzero two-torsion points and normalizing
two roots to zero and one gives exactly these six transformations.
This identifies the map with the coarse level-two forgetful map.

For a fixed primitive root of unity, symplectic level structures
give the modular curves of \cite[Lemma~8.7 and Theorem~8.8, p.~100]{sel-mf}.
At a generic \(j\), the two frames related by the elliptic-curve
isomorphism \([-1]\) determine the same moduli point, and there
are no further automorphisms. The projective deck group is therefore
\(\operatorname{SL}_2(\mathbb Z/N)/\{\pm I\}\). This argument
uses coarse moduli at level two; it requires no fine universal
property for the Legendre family.

At level four the forgetful morphism to level two is the quotient
by the Klein four kernel. Base change along its normal quotient
\(U^\circ\to W\) splits the full cover into six connected
components. Each is the graph of the level-four forgetful morphism
followed by one of the six automorphisms of \(U^\circ\).
Over the complete Legendre open, the selected component has model
\begin{equation}\label{eq-c3-modular-conic}
 x^2+y^2=1,\qquad t=x^2,
 \qquad
 x=\frac{2z}{1+z^2},\quad y=\frac{1-z^2}{1+z^2}.
\end{equation}
Indeed Proposition~\ref{prop-legendre-four-torsion} identifies the
geometric level-four kernel as the common kernel of
\(\kappa_2(t)\) and \(\kappa_2(1-t)\), so its function field is
\(k(t)(\sqrt t,\sqrt{1-t})\). Independent sign changes give its
four deck transformations. Direct substitution gives both maps
\[
 t(z)=\frac{4z^2}{(1+z^2)^2},\qquad
 J(t(z))=16\frac{(z^8+14z^4+1)^3}{z^4(z^4-1)^4}.
\]
The conic supplies another complete genus-zero calculation and
distinguishes the degree-four map from the degree-twenty-four map.

For odd \(N\), the Chinese remainder theorem gives
\[
 \operatorname{SL}_2(\mathbb Z/2N)/\{\pm I\}
 \simeq\operatorname{SL}_2(\mathbb F_2)\times
       \bigl(\operatorname{SL}_2(\mathbb Z/N)/\{\pm I\}\bigr).
\]
The corresponding projections of torsion are
\(P\mapsto([N]P,[2]P)\). If \(Na+2b=1\), their inverse is
\((P_2,P_N)\mapsto aP_2+bP_N\). Choose the roots of unity
compatibly, as the \(N\)th and second powers of the primitive
\(2N\)th root; the induced pairings are then the specified
symplectic pairings. It follows that over \(W\)
\[
 X(2N)^\circ\simeq X(N)^\circ\times_W U^\circ.
\]
The product group shows that this fiber product is connected.
The level structures are the actual projective torsion frames.
Their finite étale frame scheme exists over all of \(U\), so
normalization extends these identifications over the harmonic and
equianharmonic parameters deleted in \(U^\circ\). In particular
no lift of a given section from \(U\) to \(U^\circ\) is being
assumed.

The arithmetic linear and projective extensions at an odd level
\(N=3,5,7\) also have explicit descriptions:
\begin{align}
 \Pi_U/\ker(\rho_{{\rm Leg},N}|_{\Delta_U})
 &\simeq\{(M,\sigma):M\in\operatorname{GL}_2(\mathbb F_N),
      \ \sigma\in G_{\mathbb Q},\ \det M=\chi_N(\sigma)\},
                 \label{eq-c3-modular-linear-extension}\\
 \Pi_U/N_N
 &\simeq\{([M],\sigma):[M]\in\operatorname{PGL}_2(\mathbb F_N),
      \ \det[M]=[\chi_N(\sigma)]\},
                 \label{eq-c3-modular-projective-extension}
\end{align}
where the second determinant takes values in
\(\mathbb F_N^\times/\mathbb F_N^{\times2}\).
The maps are induced by the torsion representation and the
arithmetic projection. The Weil pairing gives the indicated
determinants. Above any \(\sigma\), one lift supplies a matrix
with that determinant, and multiplication by the full geometric
special linear image supplies every such matrix. Projectivizing
gives the same argument for the second map. The kernels are
exactly those displayed; compactness makes the resulting
continuous bijections topological isomorphisms.
At level four the description is
\begin{equation}\label{eq-c3-modular-four-extension}
 \Pi_U/N_4\simeq(\mathbb F_2)^2\times G_{\mathbb Q},\qquad
 g\longmapsto(\kappa_2(t)(g),\kappa_2(1-t)(g),\operatorname{pr}(g)).
\end{equation}
The quadratic coefficient module is constant, so the two Kummer
characters are homomorphisms. They have the required common
geometric kernel and are jointly onto on \(\Delta_U\); the same
lifting argument proves this isomorphism. The cyclotomic diagonal
of the torsion action is already determined by \(\sigma\).

\section{Finite support and elliptic rank-zero quotients}
\begin{lemma}[A density-one finite-support criterion]\leavevmode\clubpenalty=10000\relax\label{lem-legendre-finite-support}\ignorespaces
Let $X/k$ be a smooth geometrically connected hyperbolic curve over
a number field, let $\overline X$ be its smooth projective
completion, and let $Z\subset\overline X$ be a finite reduced
subscheme. Let $s$ be a Selmer section of $X$. Suppose that, at a
set of finite places of Dirichlet density one, the center of $s_v$
on $\overline X$ belongs to $Z(k_v)$. Then $s$ is the section of a
point of $Z(k)\cap X(k)$ or a full cuspidal section centered at a
point of $Z(k)\setminus X(k)$. \end{lemma} \sourcecredit{The inputs are \citet[\S3, Theorem~4 and Corollary~5]{StixBirational2015}; \citet[Theorem~8.2, pp.~383--384]{sel-Stoll2007}; \citet[\S1]{fer-StollErrata2017}; \citet[\S2.2.1, equation~(2.1)]{StixBirational2015}; \citet[\S3]{fer-StollErrata2017}; \citet[\S\S2.1.2--2.1.3]{StixBirational2015}.} \begin{proof} We apply Stoll's density-one descent theorem on every finite
neighborhood of the section and then use Stix's inverse-limit
criterion.  This is the finite-support argument of
\cite[\S3, Theorem~4 and Corollary~5]{StixBirational2015}; the formulation here
retains the density-one hypothesis of
\cite[Theorem~8.2, pp.~383--384]{sel-Stoll2007} and states
the full cuspidal alternative.

Choose a representative of \(s\).  A neighborhood is a
geometrically connected finite étale cover \(h:Y\to X\) together
with the lift \(s_Y\), or equivalently an open subgroup of
\(\pi_1(X)\) containing \(s(G_k)\).  Write \(\bar h:\overline
Y\to\overline X\) for the map of smooth completions and put
\(Z_Y=(\bar h^{-1}Z)_{\mathrm{red}}\).  The local lifts remain point or cuspidal sections.  For an interior center, its decomposition subgroup is the local section image and lies in the covering subgroup.  For a cusp, choose its decomposition subgroup $D$ containing the local section image and let $H$ be the covering subgroup.  Then $D\cap H$ contains that image and surjects onto $G_{k_v}$; it is the decomposition subgroup of a rational boundary point of the normalized cover.  In both cases the lifted center maps to the original center.
Their centers therefore lie in \(Z_Y(k_v)\) at the given
density-one set of places.

These centers define a modified adelic point
\[
 x(s_Y)\in\overline Y(\mathbb A_k)_\bullet^{\mathrm{f\text{-}desc}}.
\]
Here real factors are replaced by their connected components and
complex factors are omitted, as in Stoll's correction
\cite[\S1]{fer-StollErrata2017}.  The asserted descent property is the
Selmer-section consequence of finite descent stated in
\cite[\S2.2.1, equation~(2.1)]{StixBirational2015}.  In particular the tuple
survives finite abelian descent.  Concretely, pulling a finite
étale torsor back along the section gives a global Galois cocycle;
twisting by it makes the section lift.  Every local point center
then lifts on that twist.  A cusp center has the same property
after compactification, since its boundary inertia is killed.

Neighborhoods with completion of positive genus are cofinal.
To verify the only case needing a cover, suppose the completion of
a given neighborhood has genus zero and its geometric boundary
has \(r\ge3\) points.  Its geometric fundamental group has free
profinite rank \(r-1\).  Take the characteristic kernel of its
maximal elementary abelian quotient of exponent three, and extend
it by the image of the lifted section.  This open subgroup gives a
further neighborhood with geometric group
\((\mathbb Z/3)^{r-1}\).  Each boundary generator has nonzero
image of order three: the first \(r-1\) form a basis, and the
last is the negative of their sum.  Riemann--Hurwitz for its
completion gives
\[
 2g-2=3^{r-1}\left(-2+r\left(1-\frac13\right)\right),
 \qquad g=1+3^{r-2}(r-3)\ge1.
\]
This construction works above every initial neighborhood, proving
cofinality over \(k\), without requiring rational boundary points.

On such a neighborhood Stoll's theorem gives, using only the
finite-place density-one condition as in
\cite[\S3]{fer-StollErrata2017},
\[
 x(s_Y)\in Z_Y(k).
\]
Thus every finite set \(Z_Y(k)\) is nonempty.  They form an
inverse system: a map of neighborhoods takes a rational point
over \(Z\) to one over \(Z\).  Its inverse limit is nonempty.
Indeed, any finite collection of compatibility conditions is
satisfied by choosing a point at a common finer neighborhood;
compactness of the product of the finite discrete sets then
satisfies them all.  Surjectivity of individual transition maps
is unnecessary.

A compatible family determines a point of
\(\varprojlim_Y\overline Y(k)\) above some \(z\in Z(k)\).
Stix's limit criteria
\cite[\S\S2.1.2--2.1.3]{StixBirational2015} now identify the full section.
If \(z\in X(k)\), all points of the family are interior and the
section is \(s_z\).  If \(z\) is on the boundary, the compatible
points put \(s(G_k)\) in the full decomposition subgroup of a
prolongation of that boundary point; its projection to \(G_k\)
is the identity.  It is therefore a full cuspidal section at
\(z\).  These are the asserted alternatives.
\end{proof}

\paragraph{A unit at the exceptional cusps.}
To apply Lemma~\ref{lem-legendre-finite-support} it suffices to
find one nonconstant function taking the same value at the
finite local centers. A unit works even in the presence of
cuspidal localizations if its divisor avoids their centers.

\begin{proposition}[A unit on a neighborhood]
\leavevmode\clubpenalty=10000\relax\label{prop-iiib-unit-neighborhood}\ignorespaces
Let $X/\mathbb Q$ be a smooth geometrically connected hyperbolic
curve with smooth projective completion $C$. Let $s$ be a
continuous noncuspidal section of the full fundamental exact
sequence. Assume that at every finite place $s$ is ordinary or
cuspidal, and that outside a finite set it is ordinary and
integral on a model of $X$. Write $T$ for the closed points
of $C\setminus X$ underlying the local cusp centers, and $r$
for the number of finite places at which $s$ is cuspidal.
Either of the following conditions suffices for $s$ to be a
rational point section.
\begin{enumerate}
\item Some nonconstant $u\in\mathcal O(X)^\times$ has order
zero at every point of $T$.
\item Some connected finite étale neighborhood $Y$ of $s$
over $\mathbb Q$ satisfies
\[
           \operatorname{rank}
           \bigl(\mathcal O(Y)^\times/\mathbb Q^\times\bigr)>r.
\]
\end{enumerate}
On $U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}$ the
conclusion holds if at most one label occurs among the local
cusps. In this case finite ramification as in
Theorem~\ref{thm-sel-realization} suffices in place of
cofinite ordinary integrality.
\end{proposition}
\sourcecredit{For the unit argument see \cite[D.31]{IIIB149Push}.
For the finite-support step see \cite[Corollary~5]{StixBirational2015}
and the proof of Lemma~\ref{lem-legendre-finite-support}.}
\begin{proof}
At the real place use the component theorem
\cite[Corollary~3.13, pp.~142--143]{IIIBMochizuki2003}, so that $s$ is
Selmer. Consider $A=s^*\kappa(u)\in\widehat{\mathbb Q^\times}$,
where completion is taken with respect to all powers. At an
ordinary place $p$ its value is the class of $u(x_p)$. At a
cuspidal place a local center $c_p$ lies over a closed point
of $T$, with the chosen embedding of its residue field in
$\mathbb Q_p$. Since $u$ extends invertibly there, the covers
$z^n=u$ extend étale across that point in characteristic zero.
The restriction to the decomposition group therefore factors
through the residue field and pulls back by every splitting
to the class of $u(c_p)$. This works for arbitrary completed
tangential parameters.

In particular each valuation $e_p=v_p(A)$ is an ordinary
integer. Almost all are zero, since after removing finitely
many primes $u$ extends as a unit on the model. The calculation
in Proposition~\ref{prop-sel-fixed} gives
\[
      A=\kappa(a),\qquad a=\varepsilon\prod_p p^{e_p},
\]
where $\varepsilon$ is the sign of $A$. Indeed the valuations
and sign recover the class modulo each power. The valuation
and the finite quotients of $\mathbb Z_p^\times$ separate
elements of $\mathbb Q_p^\times$. Hence the actual value at
each center is $a$. The extension $u:C\to\mathbb P^1$ is finite,
so the reduced fiber over $a$ serves as $Z$ in
Lemma~\ref{lem-legendre-finite-support}. Noncuspidality excludes
the boundary alternative.

For the second assertion, the covering subgroup contains the
image of $s$, so the geometric group acts transitively on the
fiber. A lift to $Y$ cannot be cuspidal globally, since its
image downstairs would then be cuspidal. The local argument
in Lemma~\ref{lem-legendre-finite-support} lifts the ordinary
centers to interior points and each cusp center to a boundary
point. After inverting finitely many primes the finite map
extends to a finite étale map of models. Properness of this
map extends each ordinary lift over an integral base point.
Thus the lifted section has the required integrality and there
are at most $r$ closed boundary centers upstairs, even if a
label below has several lifts. Taking divisors embeds the unit
group modulo constants in the free group on all closed boundary
points. Restriction of this list of orders to the relevant
centers has nonzero kernel under the stated rank inequality.
Apply the first assertion to a representative of a nonzero
kernel element and project the resulting point to $X$.

On $U$ any one of the following units works when the label in
its column is the only one allowed.
\[
 \begin{array}{c|ccc}
 c&0&1&\infty\\ \hline
 u&1-t&t&t/(t-1)\\
 u(c)&1&1&1
 \end{array}
\]
In fact any occurrence of that cusp would force $a=1$, yet
the fiber over $1$ contains no point of $U$. There are
ordinary places by hypothesis. For the finite-ramification
form use the equivalence in Theorem~\ref{thm-sel-realization}.
\end{proof}

For the punctured line Proposition~\ref{prop-sel-two-omitted}
needs only one ordinary finite place and finitely many ordinary
contacts with the two omitted labels. It applies also over an
imaginary quadratic field. For a common label at almost every
place, allowing ordinary reduction to it, compare the argument
on p.~\pageref{par-iiib-density-tower}.

\paragraph{The prescribed tuple away from a finite set.}
Suppose several labels occur on $U$. As in
\cite[D.31]{IIIB149Push}, take $S$ to contain the real place
and all finite places at which the section is cuspidal or the
ordinary point fails to be integral on the standard model.
Write $\Gamma=\mathbb Z[S_f^{-1}]^\times$, where $S_f$ is
the set of finite primes of $S$. The two classes
\[
          A=s^*\kappa(t),\qquad B=s^*\kappa(1-t)
\]
have zero valuation outside $S$, so they belong to
$\widehat\Gamma$ by the sign and valuation description.
The image of $\widehat\Gamma^2$ in
$\prod_{p\notin S}(\mathbb Z_p^\times)^2$ is the closure of
$\Gamma^2$ by compactness and density. Consequently
\begin{equation}\label{eq-iiib-closure}
 (x_p,1-x_p)_{p\notin S}\ \in\
 \overline{\Gamma^2}\ \cap\
 \prod_{p\notin S}\{(x,y)\in(\mathbb Z_p^\times)^2:x+y=1\}.
\end{equation}
At each cuspidal prime \eqref{eq-legendre-cusp-tate-table}
still gives the indicated relation in the local power completion.
\[
\begin{array}{c|ccc}
 c&0&1&\infty\\ \hline
 &B_p=1&A_p=1&B_p/A_p=-1\\
 (v_p(A),v_p(B))&(\alpha_p,0)&(0,\beta_p)&(\gamma_p,\gamma_p)
\end{array}
\]
Here $\alpha_p,\beta_p,\gamma_p$ belong to $\widehat{\mathbb Z}$.
The argument with a unit extending across one cusp gives no
integrality in $\mathbb Z$ for the other coordinate there.

Harari and Voloch \cite[Theorem~1(2), pp.~5--6]{IIIBHV} identify
the closure test with the simultaneous Kummer tests at all
exponents and with orthogonality outside $S$ to
\[
 B_S(U)=\ker\left(\operatorname{Br}U\longrightarrow
       \prod_{v\in S}\operatorname{Br}U_{\mathbb Q_v}/
                              \operatorname{Br}\mathbb Q_v\right).
\]
At exponent $n$ one pair of $S$-units must represent the two
coordinates modulo $n$th powers at \emph{all} primes outside $S$.
Their Conjecture~2 would give a single pair $(a,1-a)\in\Gamma^2$
equal to the prescribed tuple there. Existence of some solution
whenever the intersection is nonempty is the weaker conclusion
discussed in \cite[Remarks~2.5]{IIIBHV}. Finiteness of the actual
solutions, for instance by the finite covers and Skolem argument
of \cite[Theorem~2.3 and \S3]{IIIBSiegel}, leaves the same
distinction.

If this tuple is diagonal, apply
Proposition~\ref{prop-legendre-completed-power-detection}
to $A/\kappa(a)$ and $B/\kappa(1-a)$. They are trivial globally.
The three cusp relations would respectively force $a=0$, $a=1$
or $1-a=-a$. Each is impossible, and the ordinary centers all
equal $a$. Lemma~\ref{lem-legendre-finite-support} then applies.

The hypotheses of several related theorems explain what remains
to prove.
\begin{itemize}
\item Liu and Xu \cite[Definition~1.1 and Theorem~1.2]{IIIBLX}
project the \emph{all-place} Brauer--Manin set of a subvariety
of a split torus over $\mathbb Q$ or an imaginary quadratic
field. This would require ordinary points also at the omitted
places completing the given tuple to one orthogonal to the
whole Brauer group. For the outside-$S$ condition compare
their Proposition~4.6, Theorem~1.4 over global function fields
and Corollary~5.11 over $\mathbb Q$ with $S=\{\infty\}$.
\item The $S$-Selmer condition of Betts, Kumpitsch and L\"udtke
\cite[Definition~1.5, Theorem~A and Theorem~2.3]{sel-bkl}
requires ordinary local points even at $S$, with integrality
required outside $S$. For the tripod over imaginary quadratic
fields, Li and L\"udtke \cite[Theorem~8.28 and Remark~8.29]{IIIBLiLu}
put the refined loci at a density-one set of primes in the
pair of primitive sixth roots of unity when the finite set of
allowed primes is empty or consists of one prime moved by
conjugation. Their conclusion for these sections also follows
from \cite[Corollary~6]{StixBirational2015}.
\item Helm and Voloch \cite[Theorems~3--4]{sel-hv} start the
elliptic realization with a common finite ramification set and
good local elliptic curves outside it. Their modular application
supplies an integral point on a modular twist. It gives no
identification of that point with the prescribed tuple. Moreover
the neighborhood in Proposition~\ref{prop-iiib-unit-neighborhood}
may be an arbitrary finite étale cover.
\end{itemize}

\paragraph{Counting rational units at full level.}
One might try to obtain the required units by going high enough
in the Legendre tower. At an odd prime the projective covers of
Proposition~\ref{prop-legendre-modular-covers} gain geometric
cusps very quickly. For a unit over $\mathbb Q$ the relevant
number is the number of Galois orbits of cusps.

\begin{proposition}[Rational units on the Legendre covers]
\leavevmode\clubpenalty=10000\relax\label{prop-iiib-unit-tower}\ignorespaces
Let $s$ be any continuous section of $U/\mathbb Q$, let
$\mathcal E$ be the Legendre family, and write
$W_N=s^*\mathcal E[N]$ with action $\rho_{s,N}$ for odd $N\ge3$.
The cover
\[
  Y_{s,N}=\operatorname{Isom}_{\rm sympl}(W_N,\mathcal E[N])
                   \longrightarrow U
\]
is a geometrically connected finite étale neighborhood of $s$.
Suppose
\begin{equation}\label{eq-iiib-large-image}
 \rho_{s,N}(G_{\mathbb Q})=\operatorname{GL}_2(\mathbb Z/N).
\end{equation}
Then both this cover and its quotient by $h\mapsto-h$ have
just three closed points at the boundary, one over each label.
On either cover the rank of the rational units modulo constants
is two. Each such unit $v$ satisfies
\[
    v^m=q\,t^a(1-t)^b,\qquad
    m>0,\quad a,b\in\mathbb Z,\quad q\in\mathbb Q^\times.
\]
A unit of order zero above two distinct labels is constant.
For $s=s_3$ condition \eqref{eq-iiib-large-image} holds at every
level $5^r$, $r\ge1$. The degrees, genera and numbers of geometric
cusps in both towers tend to infinity.
\end{proposition}
\sourcecredit{The argument and example are from
\cite[D.32]{IIIB149Push}. For the geometric monodromies see
\cite[\S1.1, pp.~20--22]{IIIBCMSP}. The arithmetic action below
uses the section as well as the degeneration at each cusp.}
\begin{proof}
Both modules have Weil pairing in $\mu_N$. Étale locally one
can choose bases with the same primitive pairing, so the
isomorphisms form a finite étale scheme with geometric fiber
$G_N=\operatorname{SL}_2(\mathbb Z/N)$. Compare the level
construction in \cite[Proposition~17.6, pp.~38--39]{IIIB248B}.
On pullback by $s$ the identity of $W_N$ is fixed, giving a
lift. This uses the torsion module itself. An isomorphism of
rational Tate modules would leave a choice of lattice.

\emph{The geometric fibers.}
Write $A,B$ for the two Picard--Lefschetz squares of
Proposition~\ref{prop-legendre-congruence-abelianization}.
Around $0,1,\infty$ the matrices are respectively
\[
 A=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&0\\-2&1\end{pmatrix},\qquad
 C=(AB)^{-1}=\begin{pmatrix}1&-2\\2&-3\end{pmatrix}.
\]
In using \cite[Theorem~1.1.7(c)]{IIIBCMSP} the distinction
between a matrix and its image modulo sign matters. Over
$\mathbb Z$ every word in $A,B$ has diagonal entries $1$
modulo four, excluding $-I$. At our odd levels their powers
give all upper and lower elementary unipotents. Over each
local factor of $\mathbb Z/N$ one entry of a unimodular column
is a unit. By row additions first make the top entry a unit
if necessary, then make the lower entry $1$, the upper entry
$1$ and the lower entry $0$. The remaining upper off-diagonal
entry can now be cleared. The Chinese remainder theorem lets
us perform each addition in just one factor. This proves that
the image is $G_N$, acting transitively by left multiplication.

Write $I_c$ for the inertia image above $c$ and $U_N$ for the
upper unipotent subgroup. The first two groups are conjugate
to $U_N$. At infinity $C=-I+M$ with $M^2=0$. In the basis
$((1,1),(0,1))$ the only nonzero entry of $M$ is $-2$ in
the upper right. Thus $C^N=-I$ and $C^2$ generates the
unipotent group in this basis. Here $I_\infty$ is conjugate
to $\{\pm I\}U_N$. The points at the boundary are the orbits
of local inertia, hence the sets $I_c\backslash G_N$.
There are $N^2\prod_{\ell\mid N}(1-\ell^{-2})$ primitive
first columns, each with $N$ possible second columns of
determinant one. Putting $d=|G_N|=N^3\prod_{\ell\mid N}
(1-\ell^{-2})$ gives the geometric counts
\begin{equation}\label{eq-iiib-cusp-counts}
\begin{array}{c|c|ccc}
 &\text{degree}&0&1&\infty\\ \hline
 Y_{s,N}&d&d/N&d/N&d/(2N)\\
 Y_{s,N}/\{\pm I\}&d/2&d/(2N)&d/(2N)&d/(2N).
\end{array}
\end{equation}
Over $\overline{\mathbb Q}$ the second completion is $X(2N)$.
Indeed one combines the marked level two with level $N$, up
to the simultaneous sign on the latter, as in
\eqref{eq-legendre-modular-1}. Equivalently a representative
of a modular transformation trivial modulo two and congruent
to $\pm I$ modulo $N$ can be given a single sign making it
trivial modulo $2N$. For odd prime powers this is the
projective quotient. With several distinct prime factors
independent choices of scalar signs also map to the identity
in $\operatorname{PGL}_2(\mathbb Z/N)$, so throughout we divide
only by the simultaneous sign. For the untwisted modular curves
compare the primitive-vector description and the action on
constants in \cite[Lemma~2.1 and Proposition~2.2]{IIIBSZ}
and the cusp description in
\cite[Lemma~2.3 and Remark~2.4, p.~5]{IIIBRunge}.

\emph{The arithmetic orbits.}
Choose a tangential splitting at $c$ and a local Tate basis
compatible with the pairing on a basis of $W_N$. If $\rho_c$
is the action on the local torsion, Galois acts on level
isomorphisms by
\[
              h\longmapsto\rho_c(\sigma)h\rho_{s,N}(\sigma)^{-1}.
\]
Take $\sigma\in G_{\mathbb Q(\mu_N)}$. After the splitting
twist the Tate filtration has characters $\chi_N,1$, both
trivial on this group. Thus
\[
        \rho_c(\sigma)=\delta_c(\sigma)u_\sigma,
        \qquad u_\sigma\in I_c ,
\]
where $\delta_c$ is the quadratic splitting character on the
chosen tangential copy of $G_{\mathbb Q}$. Indeed the entire
unipotent group in the Tate basis belongs to $I_c$ by the
calculation above, and at infinity so does $-I$. See
\eqref{eq-legendre-cusp-tate-table} and the Galois-equivariant
uniformization in \cite[\S19, p.~44]{IIIB248B}. We allow
nonsplit multiplicative reduction. Passing to inertia orbits
leaves the action
\[
       I_ch\longmapsto
       I_ch\bigl(\delta_c(\sigma)\rho_{s,N}(\sigma)\bigr)^{-1}.
\]

The determinant is $\chi_N$, so \eqref{eq-iiib-large-image}
gives the whole of $G_N$ on restriction to $G_{\mathbb Q(\mu_N)}$.
The image $H_c$ after twisting has $H_c\{\pm I\}=G_N$.
A proper such subgroup would have index two, impossible
since the elementary unipotents have odd order. Thus the
displayed action is transitive. It remains so after taking
the sign quotient. The three labels are rational and distinct,
so this proves the assertion about closed points.

\emph{The divisors.}
On either completion let $D_c$ denote the closed divisor above
$c$ with geometric multiplicities one, and $e_c$ its ramification
index. Divisors of rational units lie in the kernel of degree
on the free group on these three divisors. The kernel has rank
two and contains
\[
 \operatorname{div}(t)=e_0D_0-e_\infty D_\infty,\qquad
 \operatorname{div}(1-t)=e_1D_1-e_\infty D_\infty.
\]
They are independent. Express the divisor of $v$ in this
basis over $\mathbb Q$ and clear denominators. A function of
divisor zero on the geometrically connected smooth projective
curve is a rational constant. This gives the asserted formula.
Orders zero over two labels make two of $a,b,a+b$ zero, and
therefore all three.

\emph{The tower at $3$.}
The curve $E_3:y^2=x(x-1)(x-3)$ has $\Delta=576$ and $c_4=112$.
At the prime three the model is minimal with multiplicative
reduction of type $I_2$, since $v_3(\Delta)=2$ and $v_3(c_4)=0$.
After at most an unramified quadratic extension its Tate
parameter has valuation two. On $T_5(E_3)$ the inertial
Kummer character is twice the surjective tame character
to $\mathbb Z_5(1)$, since the unit part has roots of order $5^j$
for all $j$ over the maximal unramified extension by Hensel's
lemma.
Thus inertia contains all $I+zE_{12}$, $z\in\mathbb Z_5$, in
a Tate basis. Here $E_{ij}$ denotes a matrix unit.

Over $\mathbb F_7$ the affine points are precisely $(0,0)$,
$(1,0)$ and $(3,0)$. Including infinity gives trace four.
An arithmetic Frobenius $g$ on the Tate module has polynomial
$T^2-4T+7$, with discriminant $3$ modulo five, a nonsquare.
If $e_1$ generates the line fixed by the upper unipotents,
$e_1,ge_1$ therefore form a $\mathbb Z_5$-basis. The change
of second vector preserves the full upper unipotent group
since its second coefficient is a unit. In this basis
\[
         g=\begin{pmatrix}0&-7\\1&4\end{pmatrix},\qquad
         gE_{12}g^{-1}=-\tfrac17 E_{21}.
\]
The conjugate supplies the full lower unipotent group. The
same row additions over $\mathbb Z_5$ give
$\operatorname{SL}_2(\mathbb Z_5)$, and the cyclotomic
determinant is surjective. This proves \eqref{eq-iiib-large-image}
at every level $5^r$. Reduction of isomorphisms gives the
transition maps of the two towers.

For either cover of degree $D$ with $b$ geometric cusps,
Riemann--Hurwitz reads $2g-2=D-b$, since the three branch
fibers contribute $3D-b$. The counts in
\eqref{eq-iiib-cusp-counts} now give the asserted growth.
At five the full cover has degree $120$, cusp counts $24,24,12$
and genus $31$. Its sign quotient has degree $60$, cusp counts
$12,12,12$ and genus $13$.
\end{proof}

For a finite check at five, enumerate the left inertia orbits
on the determinant-one matrices and act on the right by the
two geometric generators. Adjoin $-I$ to each inertia group
for the sign quotient. This gives one arithmetic orbit per
label in each case. Starting instead with the identity and
closing under multiplication by $g$ and $I+E_{12}$ modulo five
gives all $480$ invertible matrices, as in the computation
of GPT-6 Astra for D.32.

\paragraph{Geometric cusp classes and an open image.}
For a $\mathbb Q$-form of a congruence modular curve with its
cuspidal boundary, $c$ closed cusps give rational unit rank
$c-1$. Indeed Manin--Drinfeld, in the form of
\cite[Theorem~1, Russian p.~83]{IIIBDrinfeld}, makes each
geometric degree-zero cuspidal divisor torsion in the Picard
group. For a rational such divisor $D$, take a function with
divisor $nD$ over a finite Galois extension $L$ of $\mathbb Q$.
Its norm has divisor $[L:\mathbb Q]nD$. This proves finite
index in the degree-zero lattice and gives rank two for the
sign quotients above. For the full covers the two base units
already give the lower bound without this theorem.

More generally, fix an odd prime $\ell$ and suppose the image
of $G_{\mathbb Q(\mu_{\ell^\infty})}$ on $s^*T_\ell(\mathcal E)$
has finite index $m$ in $\operatorname{SL}_2(\mathbb Z_\ell)$.
Reduction modulo $\ell^r$ gives index at most $m$. On the sign
quotient the twist disappears. On each transitive fiber,
the images of a point by a set of coset representatives meet
every orbit of the subgroup. Thus there are at most $m$ orbits.
The full Galois group can only join these orbits. On the full
cover restrict further at each label to $\ker\delta_c$, at
a cost of at most a factor two in the index. Thus the bounds
on closed cusps and rational unit rank, uniformly in $r$, are
respectively $3m,3m-1$ on the sign quotient and $6m,6m-1$ on
the full cover. This argument assumes the finite index.

The example uses a point section. It shows why increasing the
level alone cannot guarantee growth in rational unit rank.
Under \eqref{eq-iiib-large-image}, if two distinct cusp labels
occur, neither of these covers can supply a unit avoiding both.
This does not decide the corresponding unit calculation on
other neighborhoods in Proposition~\ref{prop-iiib-unit-neighborhood}.
A different way to force finite support is to map the
completion to a curve with sufficiently few adelic points
surviving descent.

\begin{proposition}[An actual rank-zero elliptic quotient]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-rankzero-quotient}\ignorespaces
Let $V\to U$ be a geometrically connected finite étale cover whose
completion admits a specified nonconstant $\Q$-morphism to an elliptic
curve of analytic rank zero.  Every Selmer section lifting to $V$ is
a point or cuspidal section.  This applies to a diagonal cubic when
its Jacobian has analytic rank zero, and to the explicit quartic and
sextic elliptic quotients below when their analytic rank is zero.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~A, author version p.~1]{ser-BCDT2001}; \citet[Theorem~8.6, arXiv version~3, p.~37]{sel-Stoll2007}; \citet[\S3]{fer-StollErrata2017}.} \begin{proof} Let \(C\) be the smooth completion of \(V\), let
\(f:C\to E\) be the specified nonconstant morphism, and choose
a lift \(s_V\) of the Selmer section.  The lift is Selmer by
the local decomposition-group argument in
Lemma~\ref{lem-legendre-finite-support}.
Its compactified centers define
\[
 x(s_V)\in C(\mathbb A_{\mathbb Q})_\bullet^{\mathrm{f\text{-}desc}}
 \subseteq C(\mathbb A_{\mathbb Q})_\bullet^{\mathrm{f\text{-}ab}}.
\]
The curve \(E/\mathbb Q\) is modular
\cite[Theorem~A, author version p.~1]{ser-BCDT2001}.
Consequently the analytic-rank-zero case of Stoll's theorem
\cite[Theorem~8.6, arXiv version~3, p.~37]{sel-Stoll2007},
with its corrected finite-place proof
\cite[\S3]{fer-StollErrata2017}, applied to this actual morphism,
says that the last set is \(C(\mathbb Q)\).  In particular the centers at every finite
place are one rational point \(P\in C(\mathbb Q)\).
Lemma~\ref{lem-legendre-finite-support}, applied on \(V\) with
\(Z=\{P\}\), identifies \(s_V\) as the section of \(P\)
if \(P\in V\), or as a full cuspidal section if
\(P\in C\setminus V\).  The finite étale map to \(U\)
takes these respectively to a point section or a full cusp section.

For a smooth diagonal plane cubic \(C\), its rational
hyperplane divisor class \(H\) gives the morphism
\[
 C\longrightarrow\operatorname{Jac}(C),
 \qquad P\longmapsto[3P-H].
\]
After choosing an origin over \(\overline{\mathbb Q}\) this is
translation followed by multiplication by three.  It is therefore
nonconstant and is defined over \(\mathbb Q\), even when
\(C(\mathbb Q)\) has not been supplied.  This proves the cubic
application when its Jacobian has analytic rank zero.  For the quartic \(au^4+bv^4=c\), where \(abc\ne0\), put
\(w=u^2\), \(A=-b/a\) and \(B=c/a\).  Thus
\(w^2=Av^4+B\), and the functions
\[
 x=\frac{w^2}{v^2},\qquad
 y=\frac{w(Av^4-B)}{v^3}
\]
satisfy
\[
 y^2=x^3-4ABx=x^3+\frac{4bc}{a^2}x.
\]
Indeed, after multiplying by \(v^6\), the difference of the two
sides is
\[
 (Av^4+B)\bigl((Av^4-B)^2-(Av^4+B)^2+4ABv^4\bigr)=0.
\]
The function \(x=Av^2+B/v^2\) is nonconstant.  For the sextic
\(au^6+bv^6=c\), the functions
\[
 x=-\frac ba v^2,\qquad y=-\frac ba u^3
\]
satisfy
\[
 y^2-x^3=\frac{b^2}{a^3}(au^6+bv^6)
             =\frac{b^2c}{a^3}.
\]
Again \(x\) is nonconstant.  The two targets are nonsingular
elliptic curves because their displayed nonzero coefficients have
nonzero discriminant.  These rational maps extend over the smooth
proper source curves, by the valuative criterion for properness of
the targets.  They supply the asserted quartic and sextic
applications whenever the indicated target has analytic rank zero.

The underlying finite-support step can also be seen before applying
Stoll's theorem to \(C\).  Stoll's Corollary~6.3 puts the
finite-place images of \(x(s_V)\) at one point
\(Q\in E(\mathbb Q)\).  The reduced fiber
\(Z=(f^{-1}Q)_{\mathrm{red}}\) is finite, since \(f\) is
nonconstant, and every finite center lies in \(Z\).  Applying
Lemma~\ref{lem-legendre-finite-support} to this fiber gives the
same point-or-cusp conclusion.  This argument requires no choice
of a real point in a specified fiber component.
\end{proof}

\section{Congruences compatible with radical splitting}

\begin{lemma}[Splitting primes compatible with congruences]
\leavevmode\clubpenalty=10000\relax\label{lem-puncture-compatible-splitting-primes}\ignorespaces
Let $m\ge2$ be even, $d_1,d_2\in\mathbb Q^\times$,
$L=\mathbb Q(\mu_{2m},d_1^{1/m},d_2^{1/m})$ and
$D=\varphi(2m)m^2$. Put $M=\prod_{p\in S}p^{e_p}$ for a finite
set $S$. Suppose a unit residue $z\pmod M$ is a square in every
$p$-component with $p\nmid2m$ and a $D$th power in every component
with $p\mid2m$. Then infinitely many primes $q\equiv z\pmod M$
split completely in $L$, and they avoid any further finite set. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~6.4(a), p.~99]{sel-MilneANT}; \citet[Proposition~6.2 and Theorem~6.4(c), pp.~96--99]{sel-MilneANT}; \citet[Theorem~8.31, p.~147]{sel-MilneANT}; \citet[Example~8.18, p.~143]{sel-MilneANT}.} Here a component means an element of $(\mathbb{Z}/p^{e_p}\mathbb{Z})^\times$.
Factors with exponent zero may be omitted.  The empty product
$M=1$ is permitted, with its single congruence condition.

\begin{proof}
\emph{Proof outline.}
The only compatibility to check is on the abelian intersection
$L\cap\mathbb{Q}(\mu_M)$.  Complex conjugation makes the Kummer kernel
have exponent at most two in every abelian quotient.  Thus squares
kill the relevant inertia away from $2m$.  At the remaining primes,
the integer $D$ kills every quotient of the full Galois group.
The resulting compatible automorphism is realized by Chebotarev.

\emph{The Kummer group and its abelian images.}
Fix an embedding in $\mathbb C$ and put
\[
 K=\mathbb{Q}(\mu_{2m}),\qquad G=\operatorname{Gal}(L/\mathbb{Q}),\qquad A=\operatorname{Gal}(L/K).
\]
The extension $L/\mathbb{Q}$ is Galois: it is the splitting field of
$(X^{2m}-1)(X^m-d_1)(X^m-d_2)$.  If $\alpha_i^m=d_i$,
then
\[
 A\longrightarrow\mu_m^2,\qquad
 \tau\longmapsto
 \left(\frac{\tau\alpha_1}{\alpha_1},
       \frac{\tau\alpha_2}{\alpha_2}\right)
\]
is an injective homomorphism, because $A$ fixes the roots of unity
and $K,\alpha_1,\alpha_2$ generate $L$.  In particular $A$ is
abelian and $|A|$ divides $m^2$.  The cyclotomic degree formula
\cite[Theorem~6.4(a), p.~99]{sel-MilneANT} gives the divisibility
\begin{equation}\label{eq-c3-splitting-degree-divisibility}
                 [L:\mathbb{Q}]=\varphi(2m)|A|\mid D.
\end{equation}
The assertion here is divisibility, not merely a numerical bound.

Let $c\in G$ be complex conjugation.  It acts on $\mu_m$ by
inversion.  For $\tau\in A$, write
$\tau\alpha_i=\xi_i\alpha_i$ and
$c^{-1}\alpha_i=\eta_i\alpha_i$, with
$\xi_i,\eta_i\in\mu_m$.  Since $c^{-1}=c$ and
$c\eta_i=\eta_i^{-1}$, direct computation gives
\[
 c\tau c^{-1}(\alpha_i)
 =c(\eta_i\xi_i\alpha_i)=\xi_i^{-1}\alpha_i.
\]
The same conjugate fixes $K$, so
$c\tau c^{-1}=\tau^{-1}$.  Consequently
\begin{equation}\label{eq-c3-splitting-commutator}
         [c,\tau]=\tau^{-2},\qquad A^2\subseteq[G,G].
\end{equation}
This calculation does not require the chosen radicals to be real
or positive.  It follows that the image of $A$ under any abelian
quotient of $G$ has exponent dividing two.

\emph{Inertia in the abelian intersection.}
Set $E=\mathbb{Q}(\mu_M)$ and $F=L\cap E$.  The extension $F/\mathbb{Q}$
is Galois and abelian.  At a rational prime $p\nmid2m$ the
extension $K/\mathbb{Q}$ is unramified, by the cyclotomic ramification
statement \cite[Proposition~6.2 and Theorem~6.4(c), pp.~96--99]{sel-MilneANT}.
Choose a prime of $L$ above $p$.  Its inertia group $I_p(L/\mathbb{Q})$
therefore lies in $A$.  Restriction onto $F$ maps this group onto
$I_p(F/\mathbb{Q})$.  To recall why restriction is onto inertia, in a
finite Galois tower the kernel on inertia is the inertia group of
the upper relative extension; multiplicativity of ramification
indices shows that the image has order equal to the ramification
index of the lower extension, hence to its entire inertia group.
Equation~\eqref{eq-c3-splitting-commutator} now gives
\begin{equation}\label{eq-c3-splitting-inertia-exponent}
              I_p(F/\mathbb{Q})^2=1 \qquad(p\nmid2m).
\end{equation}
At every prime, and indeed for every element of $\operatorname{Gal}(F/\mathbb{Q})$,
equation~\eqref{eq-c3-splitting-degree-divisibility} gives instead
\begin{equation}\label{eq-c3-splitting-all-exponent}
                       \operatorname{Gal}(F/\mathbb{Q})^D=1.
\end{equation}

The cyclotomic action and the Chinese remainder theorem identify
\[
 H:=\operatorname{Gal}(E/\mathbb{Q})=(\mathbb{Z}/M\mathbb{Z})^\times
                  =\prod_{p\in S}H_p,
       \qquad H_p=(\mathbb{Z}/p^{e_p}\mathbb{Z})^\times.
\]
Each factor is regarded as a subgroup of $H$, trivial in the other
components.  It is exactly the inertia subgroup at $p$ in $E/\mathbb{Q}$.
Indeed $\mathbb{Q}(\mu_{M/p^{e_p}})$ is unramified at $p$, so inertia is
contained in $H_p$, and Theorem~6.4(c) gives its order
$\varphi(p^{e_p})=|H_p|$.  This also covers $p=2,e_p=1$, when
the group is trivial.  Restriction therefore sends $H_p$ onto
$I_p(F/\mathbb{Q})$.

Let $\sigma_z\in H$ act on $\mu_M$ by the $z$th power.
Write $\sigma_z=\prod_{p\in S}\sigma_{z,p}$ using the displayed
product.  If $p\nmid2m$, the hypothesis says
$\sigma_{z,p}=h_p^2$ for some $h_p\in H_p$; its restriction
to $F$ is trivial by \eqref{eq-c3-splitting-inertia-exponent}.
If $p\mid2m$, the hypothesis says instead
$\sigma_{z,p}=h_p^D$; its restriction to $F$ is trivial by
\eqref{eq-c3-splitting-all-exponent}.  Thus
\begin{equation}\label{eq-c3-splitting-compatibility}
                          \sigma_z|_F=1.
\end{equation}

\emph{The simultaneous Frobenius condition.}
Put $N=LE$.  There is an element $g\in\operatorname{Gal}(N/\mathbb{Q})$ with
\[
                           g|_L=1,\qquad g|_E=\sigma_z.
\]
Here is a direct gluing justification.  The restriction to $E$ of
$\operatorname{Gal}(N/L)$ is a subgroup $J\subseteq\operatorname{Gal}(E/\mathbb{Q})$, whose
fixed field is
\[
                    E^J=E\cap N^{\operatorname{Gal}(N/L)}=E\cap L=F.
\]
Galois correspondence gives $J=\operatorname{Gal}(E/F)$, which contains
$\sigma_z$ by \eqref{eq-c3-splitting-compatibility}.  Any preimage is the
desired $g$.  This also proves existence without presuming
linear disjointness of $L$ and $E$ over $\mathbb{Q}$.

The element $g$ is central: every conjugate has restriction $1$
on $L$ and restriction $\sigma_z$ on the abelian extension $E$,
and these two restrictions determine an automorphism of $N$.
Chebotarev's theorem \cite[Theorem~8.31, p.~147]{sel-MilneANT}
applied to the singleton conjugacy class $\{g\}$ supplies
infinitely many rational primes unramified in $N$ with this
Frobenius.  Discard primes dividing $M$ and any further specified
finite set.  The remaining set is still infinite.

At every remaining prime $q$, restriction of Frobenius to $L$ is
the identity, so $q$ splits completely in $L$.  Its restriction
to $E$ is the $q$th-power action on $\mu_M$
\cite[Example~8.18, p.~143]{sel-MilneANT}.  Equality with
$\sigma_z$ is exactly $q\equiv z\pmod M$.  Both required
conditions therefore hold at the same primes.  The argument is
unchanged for $M=1$, when $E=F=\mathbb{Q}$.
\end{proof}

\par\smallskip\noindent\emph{Controls on the congruence hypotheses.}
\emph{A nontrivial permissible residue.}
For $m=2$, $d_1=2$, $d_2=3$, $M=5$, and $z=4$, the congruence
is permissible although $z\ne1\pmod M$.  The prime $409$ is
$4\pmod5$ and $1\pmod{24}$.  The polynomial $X^4-1$ and the
two quadratics $X^2-2,X^2-3$ split into distinct linear factors
modulo $409$, as checked by exact modular arithmetic.  These
checks illustrate a compatible prime; they do not establish
infinitude, which uses Chebotarev.

\emph{Removing the square condition can fail.}
Take $m=2$, $d_1=5$, $d_2=1$, $M=5$, and $z=2$.
Then $L$ contains $\mathbb{Q}(\sqrt5)$, the quadratic subfield of
$\mathbb{Q}(\mu_5)$.  Its defining quadratic character on
$(\mathbb{Z}/5\mathbb{Z})^\times$ is nontrivial at $2$.  Thus no unramified
prime congruent to $2$ modulo $5$ splits completely in $L$.
The missing hypothesis is precisely the square condition at $5$.

\emph{Squares do not suffice at all conductor primes.}
Take $m=8$, $d_1=d_2=1$, $M=16$, and $z=9$.
Here $L=\mathbb{Q}(\mu_{16})$ and $D=512$.  The unit $9=3^2$
is a square modulo $16$ but is not a $512$th power there:
every $512$th power of an odd residue is $1$.  A prime
$9\pmod{16}$ cannot split in $L$, because complete splitting
requires $1\pmod{16}$.  This checks the need for the stronger
condition at primes dividing $2m$.

\emph{The integer $D$.}
A group-order upper bound by itself does not bound the exponent
by divisibility: the group of order three is not killed by four.
The proof uses the actual divisibility \eqref{eq-c3-splitting-degree-divisibility}.
No claim that $D$ is the smallest sufficient exponent is made.
The inputs allow arbitrary nonzero rational $d_i$, including
dependent radicals and negative signs; no independence or
integrality of the radicals was assumed.

\chapter{Higher common characters and mixed obstructions}
\label{ch:higher-common-characters}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited. The chapter gives three constructions of ordinary tuples that cannot be given a further
coordinate, each of which passes the tests of the preceding chapters in a different way.

\rhitem{What it proves.}
First, the characters of the common field need not be quadratic: for every \(n\) divisible by \(4\) there are a
Kummer cover in three coordinates and a new puncture for which a character of order half the \(2\)-part of \(n\)
takes different values at a rational point and at a point over \(\mathbb Q_2\)
(Proposition~\tref{prop-puncture-higher-character}); for the punctures \(0,1,\tfrac12\) the corresponding
character at exponent eight vanishes at every place (Proposition~\tref{prop-puncture-harmonic-octic-local}).
Second, an ordinary triple on the punctures \(0\), \(1\), \(-9563/59024\), with infinite supports, that has no
fourth coordinate at \(c=-11/68\), already modulo squares (Proposition~\tref{prop-puncture-mixed-refinement}).
Third, on \(U\) itself: an ordinary pair for which, at the new puncture \(-8\), every obstruction by characters
of finite order vanishes and every finite set of local points lifts at every finite exponent, and yet no
completed class, not even a class modulo squares, has the local values \(x_p+8\)
(Theorem~\tref{thm-puncture-tripod-escaping}); and an ordinary pair whose new values \(x_p-b\) are units outside
a finite set, so that they define an element of the restricted product at every exponent, but whose quadratic
symbols with a fixed integer \(d\) are nontrivial at exactly one prime, against the reciprocity law
(Theorem~\tref{thm-puncture-reciprocity-obstruction}). Theorem~\tref{thm-puncture-compact-family} combines the
last construction with the quotient of order \(512\) of Theorem~\tref{thm-sel-512}: a Cantor set of ordinary
pairs excluded by that one quotient, with local points prescribed at nine primes.

\rhitem{What it rests on.}
The reciprocity law and Chebotarev's theorem \cite{sel-MilneCFT}; Hensel's lemma \cite{sel-MilneANT}; estimates
for points on curves over finite fields \cite{ThetaPoonen}; the constructions of
Chapters~\tref{ch:ordinary-kummer-tests} and~\tref{ch:local-constancy-boundary}.

\rhitem{What stays open.}
Each example excludes pairs with prescribed local points. None bears on a pair whose local points are left free,
and the question of Chapter~\tref{ch:integral-nilpotent-obstructions} is untouched.
\end{readerhead}

\section{Higher common characters and harmonic octic constancy}
\par\smallskip\noindent\emph{Strategy.}\quad
A negative monomial relation will put the next cyclotomic field into
every actual boundary factor, while two actual old points detect a
nonconstant cyclic evaluation.  For the harmonic punctures, the signed
product relation identifies the common character, and approximation
through rational coefficients carries the established constancy to
arbitrary local parameters.

\par\smallskip\noindent\emph{Local power subgroups.}\quad
For a finite-order character $\chi$ we write $(f,\chi)$ for the cyclic Brauer
class with
\[
 \operatorname{inv}_v(f,\chi)=\chi(\operatorname{rec}_v(f)).
\]
This is the cyclic-invariant convention of
\cite[III, Proposition~3.6, p.~109]{sel-MilneCFT}.
All characters obtained from number fields are restricted along the indicated
local or function-field embeddings.  In particular a character of order
dividing $d$ kills a $d$th power in the first entry.

For $j\ge2$, put $U_j=1+2^j\mathbb Z_2$.  The squaring map sends $U_j$
onto $U_{j+1}$.  Indeed
\[
 (1+2^j z)^2=1+2^{j+1}(z+2^{j-1}z^2),
\]
and the polynomial $z+2^{j-1}z^2-a$ has derivative odd and a simple root
modulo two for each $a\in\mathbb Z_2$, hence a root in $\mathbb Z_2$.
Every odd unit is a sign times an element of $U_2$.  Iterating the squaring
assertion gives, for $r\ge1$,
\[
                         (\mathbb Z_2^\times)^{2^r}=U_{r+2}.
\]
If $v$ is odd, Hensel lifting of $Z^v-u$ shows that the $v$th-power map is
an automorphism of the odd units and of each $U_j$: the derivative is odd,
and $v_2(z^v-1)=v_2(z-1)$ for odd $z$.  Consequently, for $n=2^rv$,
\begin{equation}\label{eq-puncture-higher-local-power-test}
 q\in\mathbb Q_2^{\times n}\quad\Longleftrightarrow\quad
 v_2(q)\in n\mathbb Z\quad\hbox{and}\quad
 2^{-v_2(q)}q\in1+2^{r+2}\mathbb Z_2.
\end{equation}
These arguments use the simple-root form of Hensel's lemma
\cite[Proposition~7.31, p.~120]{sel-MilneANT}, and prove the exact unit
threshold needed below, including an odd factor in $n$.

More generally, for every completion $k$ of $\mathbb Q$ and every positive
integer $d$, the subgroup $k^{\times d}$ is open in $k^\times$.  At a finite
place this follows by applying Newton lifting to $Z^d-u$ near $u=1$;
$v_p(u-1)>2v_p(d)$ is sufficient.
This follows from the Newton form of Hensel's lemma
\cite[Theorem~7.32, pp.~120--121]{sel-MilneANT}.  At the real place positivity is an open
condition and gives every even power.  We will use this openness together
with density of $\mathbb Q$ in each completion.  No density claim for rational
points on a constrained algebraic surface is required.

\begin{proposition}[A prescribed nonconstant character at every dyadic level]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-higher-character}\ignorespaces
For every integer $n$ divisible by four there is a geometrically
integral three-coordinate Kummer curve
\begin{equation}\label{eq-puncture-higher-character-1}
       T-c_i=(-c_i)Y_i^n\qquad(0\le i\le2)
\end{equation}
with distinct nonzero rational $c_i$, a new rational puncture
$c\notin\{0,1,c_0,c_1,c_2\}$, a rational point $P_0$ above
$T=0$, and an ordinary point $P_2\in C(\mathbb{Q}_2)$ above $T=1$,
having the following properties.  Write $n=2^rv$ with $v$ odd
and $r\ge2$, and put $h=2^{r-1}$.
Every field factor of the fiber at $T=c$ contains
$\mathbb{Q}(\mu_{2^{r+1}})$.  The even cyclotomic character
\begin{equation}\label{eq-puncture-higher-character-2}
 \chi_r:\operatorname{Gal}(\mathbb{Q}(\mu_{2^{r+1}})/\mathbb{Q})
                  \longrightarrow\mathbb{Q}/\mathbb{Z},
 \qquad \chi_r(-1)=0,\quad\chi_r(5)=\frac1h,
\end{equation}
gives a class on the smooth projective model $C$,
\begin{equation}\label{eq-puncture-higher-character-3}
       \mathcal A_n=
            \left(\frac{T-c}{-c},\chi_r\right)\in\operatorname{Br}C,
 \qquad \mathcal A_n(P_0)=0,
 \qquad \operatorname{inv}_2\mathcal A_n(P_2)=\frac12.
\end{equation}
The notation $(f,\chi_r)$ denotes the cyclic-algebra class, with
the convention $\operatorname{inv}_2(f,\chi_r)
=\chi_r(\operatorname{rec}_2(f))$.
In particular $\mathcal A_n$ does not belong to the image of
$\operatorname{Br}\mathbb{Q}\to\operatorname{Br}C$.

Set $t_2=1$ and $t_w=0$ at every other place $w$ of $\mathbb{Q}$.
The three global classes $-c_i$ modulo $n$ restrict to the classes
of $t_w-c_i$ at all places.  No global class modulo $h$ has
restrictions equal to the classes of $t_w-c$ at all places.
Consequently these prescribed, everywhere ordinary old data
cannot acquire the new coordinate modulo $h$, modulo $n$, or
in the completed Kummer group.
\end{proposition} \sourcecredit{The inputs are \citet[pp.~196--197]{ThetaPoonen}; \citet[Theorem~6.8.3, p.~197]{ThetaPoonen}; \citet[I, Example~3.13(b), p.~44]{sel-MilneCFT}; \citet[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}; \citet[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}.} \begin{proof} We first choose three boundary radicands.  Two will give the actual dyadic
old root values $2$ and $4$.  A negative integral monomial relation then
forces the next cyclotomic field into every boundary factor, and its third
radicand will still give an actual dyadic old root.

\par\smallskip\noindent\emph{1. Explicit rational parameters.}\quad
Write $n=2^rv$ as in the statement, and set
\[
 u=1+2^r,\qquad x=2^n u,\qquad L=x-1,\qquad q=2^n-u,
 \qquad c=-\frac1L=\frac1{1-x}.
\]
Here $n\ge4$, $L>0$, and $q>0$.  Put
\[
 g=\gcd(n,r),\qquad \alpha=n/g,\qquad \beta=(n+r)/g,
\]
and define
\begin{equation}\label{eq-puncture-higher-explicit-radicands}
 D_1=\frac{2^{n+r}}L,\qquad
 D_2=-\frac{2^nq}L,\qquad
 D_0=-\frac{D_1^{\alpha+1}}{D_2^\beta},\qquad
 c_i=\frac{c}{1-D_i}\quad(0\le i\le2).
\end{equation}
Since $v_2(r)<r=v_2(n)$, the integer $\alpha$ is even and $\beta$ is odd.
Thus $D_0,D_1>0$ and $D_2<0$.  Both $L$ and $q$ are odd, and
\begin{equation}\label{eq-puncture-higher-radicand-valuations}
 v_2(D_0)=v_2(D_1)=n+r,\qquad v_2(D_2)=n.
\end{equation}
For $D_0$ the equality follows from
$(\alpha+1)(n+r)-\beta n=n+r$.
In particular no $D_i$ equals $0$ or $1$, so all $c_i$ are defined and
nonzero, and none equals $c$.

We check distinctness explicitly.  First $D_1<1$, since
$L-2^{n+r}=2^n-1>0$.  Moreover
\[
 \left(\frac{D_0}{D_1}\right)^g
                     =\frac{L^r}{q^{n+r}}<1.
\]
To justify the strict inequality uniformly, note that
$u=1+2^r\le n+1<2^{n-1}$, so $q>2^{n-1}$, while
$L<2^{n+r+1}$.  The difference of the resulting exponents is
\[
 (n-1)(n+r)-r(n+r+1)=n^2-n-r^2-2r>0;
\]
the last inequality follows from $n\ge r+2$, since at $n=r+2$ its
left side is $r+2>0$ and it increases with $n$.  Therefore
\[
                         0<D_0<D_1<1,
\]
and the negative $D_2$ differs from both.  The map $D\mapsto c/(1-D)$
is injective, so the three $c_i$ are distinct.  All are negative.  Hence
$c\notin\{0,1,c_0,c_1,c_2\}$, and the parameters $T=0,1$ are ordinary
for the three old punctures.  The definitions give the exact identities
\begin{equation}\label{eq-puncture-higher-negative-monomial}
 \frac{c-c_i}{-c_i}=D_i,
 \qquad
 D_0D_2^\beta D_1^{-(\alpha+1)}=-1.
\end{equation}

\par\smallskip\noindent\emph{2. Geometric integrality and actual points.}\quad
Let the affine curve be given by
\[
                         T-c_i=(-c_i)Y_i^n\quad(0\le i\le2).
\]
Over $\overline{\mathbb Q}(T)$ its three Kummer functions are independent:
the valuation of $(T-c_i)/(-c_i)$ at $T=c_j$ is $1$ if $i=j$ and $0$
otherwise.  More explicitly, adjoining the roots successively gives degree
$n$ at each step.  At $T=c_j$, each previously adjoined function is a unit
with nonzero residue; over $\overline{\mathbb Q}((T-c_j))$ all its roots
exist by simple-root Hensel lifting.  Thus the preceding extensions have a
place above $c_j$ with value group $\mathbb Z$, and the next polynomial
$Z^n-(T-c_j)/(-c_j)$ is Eisenstein at that place.  It is irreducible of
degree $n$.  The full extension has degree $n^3$.

The affine coordinate algebra is free of rank $n^3$ over
$\overline{\mathbb Q}[T]$, with the usual monomials of exponents less than
$n$ as basis.  It injects into its generic fiber, which is the field just
constructed, so it is a domain.  This proves geometric integrality.
The curve is smooth: at any point at most one $Y_i$ can vanish, because the
$c_i$ are distinct; the three equation differentials then have rank three,
using the $T$ derivative for that possible vanishing coordinate and the
nonzero $Y_j$ derivatives for the others.  Normalizing $\mathbb P^1$ in the
function field gives its smooth projective model, since a normal curve is
regular and the ground field has characteristic zero.  We denote this model
by $C$ and keep the affine curve as its specified open subset.

The point
\[
                         P_0=(T,Y_0,Y_1,Y_2)=(0,1,1,1)
\]
is rational and ordinary.  At $T=1$, the required root equations are
\begin{equation}\label{eq-puncture-higher-local-root-equations}
 Y_i^n=1-\frac1{c_i}=x+(1-x)D_i.
\end{equation}
For $i=1,2$ their right sides are respectively $2^n$ and $4^n$, by
\eqref{eq-puncture-higher-explicit-radicands}.  Thus we can set $Y_1=2$ and $Y_2=4$.

For $i=0$, write $D_0=2^{n+r}d_0$ with $d_0\in\mathbb Z_2^\times$.
The normalized units of $D_1$ and $D_2$ are both $-1$ modulo four.
Since $\alpha$ is even and $\beta$ is odd, their exact monomial formula
shows that $d_0\equiv-1\pmod4$.  Consequently
\[
 \frac{x+(1-x)D_0}{2^n}
   =1+2^r\bigl(1+(1-x)d_0\bigr)
                         \in1+2^{r+2}\mathbb Z_2,
\]
because $x$ is divisible by $2^n$ and $n\ge4$.  By
\eqref{eq-puncture-higher-local-power-test} this unit is an $n$th power, say $z_0^n$.
Set $Y_0=2z_0$.  These three actual nonzero coordinates give the required
ordinary point $P_2$ above $T=1$.

\par\smallskip\noindent\emph{3. Every actual boundary factor contains the cyclotomic field.}\quad
The fiber at $T=c$ is the finite étale algebra with root equations
$Z_i^n=D_i$; its factors are the actual fields generated by root tuples
$(z_0,z_1,z_2)$.  In any such field put
\[
                         \eta=z_0z_2^\beta/z_1^{\alpha+1}.
\]
All factors are nonzero, and \eqref{eq-puncture-higher-negative-monomial} gives
$\eta^n=-1$.  Hence $\zeta=\eta^v$ satisfies
\[
                         \zeta^{2^r}=-1,
                         \qquad\zeta^{2^{r+1}}=1.
\]
Its exact order is $2^{r+1}$, so this field contains the actual cyclotomic
subfield $\mathbb Q(\mu_{2^{r+1}})$.  The argument applies to every root
tuple and therefore to every field factor, without replacing the fiber by
one selected factor or by its splitting field.  The character $\chi_r$ of
the statement is consequently a common boundary character.  Its global
order is exactly $h=2^{r-1}$.

\par\smallskip\noindent\emph{4. Extension to the smooth projective curve.}\quad
Set $f=(T-c)/(-c)$ in $\mathbb Q(C)^\times$ and initially form
$\mathcal A_n=(f,\chi_r)$ in the Brauer group of the function field.
For a closed point $Q$ of $C$, a constant character is unramified in the
geometric discrete valuation ring: a finite separable constant extension
is finite étale after base change to this ring.  The residue of the cyclic
class is
\begin{equation}\label{eq-puncture-higher-cyclic-residue}
 \partial_Q(f,\chi_r)
             =\operatorname{ord}_Q(f)\,\chi_r|_{G_{\kappa(Q)}}.
\end{equation}
Indeed, the residue construction in
\cite[pp.~196--197]{ThetaPoonen} applies the valuation to the coefficient
module of a degree-two cocycle.  Applied to $f\smile\delta\chi_r$, it gives
$\operatorname{ord}_Q(f)\delta\chi_r$, which corresponds to the right
side under $H^2(\kappa(Q),\mathbb Z)\simeq H^1(\kappa(Q),\mathbb Q/\mathbb Z)$.

At a point above $T=c$, its residue field is one of the actual boundary
factor fields considered above, and $\chi_r$ restricts to zero there.
At a point above infinity, write $e=-\operatorname{ord}_Q(T)>0$.
The old root equation gives
\[
 n\operatorname{ord}_Q(Y_i)=\operatorname{ord}_Q(T-c_i)=-e,
\]
so $n\mid e$.  Since $h\mid n$, the pole order
$\operatorname{ord}_Q(f)=-e$ kills $\chi_r$.  At every other closed point,
including the points above the old punctures, $f$ is a unit and its order
is zero.  Thus every residue in \eqref{eq-puncture-higher-cyclic-residue} vanishes.
The regular-curve residue criterion
\cite[Theorem~6.8.3, p.~197]{ThetaPoonen}, with all residue fields of
characteristic zero, gives
\[
                              \mathcal A_n\in\operatorname{Br}C.
\]

\par\smallskip\noindent\emph{5. Exact evaluation and nonconstancy.}\quad
At $P_0$ the value of $f$ is $1$, hence $\mathcal A_n(P_0)=0$ in
$\operatorname{Br}\mathbb Q$.  At $P_2$ it is
\[
                              f(P_2)=\frac{1-c}{-c}=x=2^n(1+2^r).
\]
Local reciprocity at two acts trivially through the uniformizer on a
$2$-power cyclotomic extension and acts by the inverse of the odd unit
\cite[I, Example~3.13(b), p.~44]{sel-MilneCFT}.  Now
\[
 (1+2^r)^{-1}\equiv1+2^r\pmod{2^{r+1}},\qquad
 5^{2^{r-2}}\equiv1+2^r\pmod{2^{r+1}}.
\]
The second congruence follows by repeated squaring from $5=1+4$; each
squaring raises the exact valuation of the difference from $1$ by one.
Therefore
\[
 \operatorname{inv}_2\mathcal A_n(P_2)
   =\chi_r(1+2^r)
   =\frac{2^{r-2}}{2^{r-1}}=\frac12.
\]
If $\mathcal A_n$ were the restriction of $\gamma\in\operatorname{Br}\mathbb Q$,
pullback to the rational point $P_0$ would give $\gamma=0$, contradicting
this nonzero local evaluation.  Thus the asserted class is nonconstant.
We have used the exact order of the character; no assertion that the
Brauer class itself has period exactly $h$ is needed.

\par\smallskip\noindent\emph{6. The prescribed old data and failure of a new global class.}\quad
Set $t_2=1$ and $t_w=0$ at every other place.  For $w\ne2$, the ratio
$(t_w-c_i)/(-c_i)$ is $1$.  For $w=2$, it is the actual $n$th power in
\eqref{eq-puncture-higher-local-root-equations}.  Thus the global classes $[-c_i]$
in $\mathbb Q^\times/\mathbb Q^{\times n}$ restrict to all the prescribed
old classes.  The displayed points show that these data are everywhere
ordinary, including the real place.

Suppose a global class modulo $h$ had the prescribed new restrictions.
By the Kummer identification, choose a representative $a\in\mathbb Q^\times$.
Put $b=a/(-c)$.  Then $b\in\mathbb Q_w^{\times h}$ for every $w\ne2$,
and $b/x\in\mathbb Q_2^{\times h}$.  The global cyclic class $(b,\chi_r)$
therefore has invariant zero at every place other than two, and invariant
$1/2$ at two.  This contradicts global Brauer reciprocity
\cite[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}; see also \cite[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}.
No such global class modulo $h$ exists.  Since $h\mid n$, a new class
modulo $n$ would reduce to one modulo $h$, and a completed Kummer class
would also have this finite reduction.  Both are impossible for the
prescribed tuple.  This is an obstruction to those fixed old data; it does
not assert nonexistence of an augmentation for some other selection of old
local points.
\end{proof}

\begin{proposition}[All-place vanishing of the harmonic octic character]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-harmonic-octic-local}\ignorespaces
Write $\chi_{16}$ for the even cyclotomic character modulo 16 with value $1/4$ on 5, and $\chi_b$ for the quadratic character attached to $\sqrt b$. Let $k=\mathbb{Q}_v$ be any completion of $\mathbb{Q}$, put
$F(z)=z(z-1)(z-1/2)$, and let $R,T,c\in k\setminus\{0,1,1/2\}$
with $c\ne R,T$.  Suppose
\begin{equation}
 T/R,\quad(T-1)/(R-1),\quad(T-1/2)/(R-1/2)\in k^{\times8},
                              \qquad r^4=-F(c)/F(R).
\end{equation}
For $b\in k^\times$ put $\Psi_b=\chi_{16}|_{G_k}+\chi_b$,
with $\chi_{16}$ as in the even order-four cyclotomic character modulo sixteen.
Then
\begin{equation}
                              ((T-c)/(R-c),\Psi_r)=0.
\end{equation}
Moreover $\Psi_r$ vanishes on the absolute Galois group of every
factor of the actual local three-root boundary algebra with radicands
$D_a=(c-a)/(R-a)$, $a=0,1,1/2$.
Its order divides four and is exactly four at $v=2$.
The parameters in this statement are arbitrary local numbers.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~6.8.1 and Theorem~6.8.3, pp.~196--197]{ThetaPoonen}; \citet[\S1.4 and Corollary~3.7.3, p.~94]{sel-CTSkoro2019}; \citet[I, Example~3.13, p.~44]{sel-MilneCFT}; \citet[III, Proposition 3.6]{sel-MilneCFT}; \citet[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}; \citet[Proposition~7.31, p.~120]{sel-MilneANT}.} \begin{proof} The signed product relation first identifies a character that is trivial
on every actual boundary factor.  To obtain the asserted vanishing for
arbitrary local coefficients, we then preserve that relation exactly while
approximating by rational coefficients to which the established harmonic
constancy theorem applies.

\par\smallskip\noindent\emph{1. The actual factor calculation.}\quad
This argument works over any field $k$ of characteristic zero containing
$\mathbb Q$, not only a completion.  The three radicands satisfy
\[
 \prod_{a\in\{0,1,1/2\}}D_a=\frac{F(c)}{F(R)}=-r^4.
\]
Take any root tuple $z_a^8=D_a$ in a separable closure, and let
$E=k(z_0,z_1,z_{1/2})$ be its actual factor field.  Put
\[
                         \eta=z_0z_1z_{1/2},\qquad
                         \xi=\eta^2/r.
\]
Then $\eta^8=-r^4$, so $\xi^4=-1$.  Thus $\xi$ is a primitive eighth
root of unity and $E$ contains $k(\mu_8)$.  On the group fixing
$k(\mu_8)$, the restriction of $\chi_{16}$ is the quadratic character
$\chi_\xi$: adjoining a square root of the primitive eighth root is the
same as adjoining $\mu_{16}$, and the possible exponent $1+8$ has
$\chi_{16}(1+8)=1/2$ because $5^2\equiv9\pmod{16}$.
This remains true if the local extension is already split.

Consequently, on $G_E$,
\[
 \Psi_r=\chi_\xi+\chi_r=\chi_{r\xi}=0,
\]
because $r\xi=\eta^2$ is a square in $E$.  This proves the claimed
vanishing on the absolute Galois group of every actual factor.
Different choices of the primitive eighth root cause no ambiguity:
odd powers of such a root have the same quadratic Kummer class over a
field containing $\mu_8$.

The character $\Psi_r$ is killed by four.  Moreover
\[
                              2\Psi_r=2\chi_{16}=\chi_2.
\]
For the last equality, $2\chi_{16}$ is the even character modulo eight
with value $1/2$ on $5$.  This is the character of
$\sqrt2=\zeta_8+\zeta_8^{-1}$: the exponent $-1$ fixes this element and
$5$ negates it.  Over $\mathbb Q_2$, the character $\chi_2$ is nonzero
because $2$ has odd valuation and is not a square.  Hence $\Psi_r$ has
exact order four at $v=2$, for every permitted $r$.

\par\smallskip\noindent\emph{2. A rational approximation preserving the relation.}\quad
Return to $k=\mathbb Q_v$ and put
\[
                              x=\frac{T-c}{R-c}\in k^\times.
\]
Choose rational numbers $c',r',a'_0,a'_1$ sufficiently close respectively
to $c,r,R,R-1$, and define the third rational coefficient by
\begin{equation}\label{eq-puncture-octic-forced-rational-coefficient}
                 a'_{1/2}=-\frac{F(c')}{(r')^4a'_0a'_1}.
\end{equation}
At the limiting local values, this expression equals $R-1/2$, since
$r^4=-F(c)/F(R)$.  All denominators and all limiting coordinates are
nonzero.  By continuity and the openness of local power subgroups, the
rational choices can be made so that all of the following hold:
\begin{align}
 &c'\notin\{0,1,1/2,R,T\},\qquad r'a'_0a'_1a'_{1/2}\ne0,
                                                        \label{eq-puncture-octic-open-avoidance}\\
 &\frac{R-a}{a'_a}\in k^{\times8}\quad(a=0,1,1/2),
                                                        \label{eq-puncture-octic-open-old-roots}\\
 &r'/r\in k^{\times2},\qquad
  \frac{x'}x\in k^{\times4},\qquad
  x'=\frac{T-c'}{R-c'}.                                  \label{eq-puncture-octic-open-character}
\end{align}
Indeed these are finitely many open conditions on the four independent
parameters $(c',r',a'_0,a'_1)$, satisfied at the indicated local tuple.
The third coefficient is the continuous rational expression
\eqref{eq-puncture-octic-forced-rational-coefficient}, and density of $\mathbb Q^4$
in $k^4$ supplies a rational tuple in this neighborhood.  At the real place
one uses the open positive-power components.  This step does not approximate
on the surface $r^4=-F(c)/F(R)$ while constraining all coefficients to equal
$R-a$; the freely chosen rational coefficients are essential.

Consider the rationally defined harmonic old cover
\[
                      C':\quad Z-a=a'_aX_a^8\quad(a=0,1,1/2),
                      \qquad\prod_aX_a\ne0.
\]
For each $a$, choose $u_a\in k^\times$ with
$u_a^8=(T-a)/(R-a)$, as in the hypothesis, and choose $b_a\in k^\times$
with $b_a^8=(R-a)/a'_a$, using \eqref{eq-puncture-octic-open-old-roots}.
Then $(Z,X_a)=(R,b_a)$ and $(T,u_ab_a)$ are actual ordinary points
of this same rational cover, both avoiding $c'$.

Its boundary radicands at $c'$ obey the exact rational relation
\[
 \prod_a\frac{c'-a}{a'_a}
           =\frac{F(c')}{a'_0a'_1a'_{1/2}}=-(r')^4.
\]
The factor calculation already proved, now over $\mathbb Q$, shows that
the global character $\Psi_{r'}=\chi_{16}+\chi_{r'}$ is common to every
actual factor of this boundary algebra.  Its finite abelian fixed field
is therefore contained in every factor, so it is a character of the
common boundary field.  The harmonic constancy assertion of
Theorem~\ref{thm-puncture-local-constancy}, with exponent eight,
rational coefficients $a'_a$ and rational new puncture $c'$, therefore gives
\[
                      \left(\frac{T-c'}{R-c'},\Psi_{r'}\right)=0
                      \quad\hbox{in }\operatorname{Br}k.
\]
This is precisely the difference of the equal evaluations at the two
actual local points.  That theorem needs neither a rational old point nor
everywhere local solubility for its constancy assertion, so no additional
hypothesis has been introduced here.

By \eqref{eq-puncture-octic-open-character}, the local quadratic characters
$\chi_{r'}$ and $\chi_r$ agree, and $x'/x$ is a fourth power.  Since
$4\Psi_r=0$, bilinearity now gives
\[
                              (x,\Psi_r)=(x',\Psi_{r'})=0.
\]
The argument applies to every completion, including two and infinity, and
to the original arbitrary local parameters.  If $R=T$, the normalized
ratio is already $1$ and the same conclusion is immediate; the factor
and character-order assertions above still apply without change.
\end{proof}

\par\smallskip\noindent\emph{Two alternative methods.}\quad
The same statements also admit the following proofs.  The first chooses
its coefficients by finite congruences and one finite root calculation.
The second proves harmonic constancy directly by local norms and dyadic
valuation cases.

\begin{proof}[Alternative proof of Proposition~\ref{prop-puncture-higher-character}]
The construction uses only two finite congruences and one finite
root calculation.  Put
\begin{equation}
             x=1+3\cdot2^r,\qquad c=\frac1{1-x}=-\frac1{3\cdot2^r}.
       \label{eq-puncture-higher-character-4}
\end{equation}
The element $5$ generates the subgroup of units congruent to one
modulo four in $(\mathbb{Z}/2^{r+2}\mathbb{Z})^\times$; its order is $2^r$.
For example, the identity
$v_2(5^{2^j}-1)=j+2$ follows by induction from
$5^{2^{j+1}}-1=(5^{2^j}-1)(5^{2^j}+1)$, and proves the order
and generation by counting this subgroup.
Choose the unique $b,b'\in\{0,\ldots,2^r-1\}$ with
\begin{equation}
           5^b\equiv-\frac13,
       \qquad 5^{b'}\equiv-\frac{x}{3}\pmod{2^{r+2}}.
       \label{eq-puncture-higher-character-5}
\end{equation}
Both right-hand sides are one modulo four, so these choices exist.

We have $n\ge2^r\ge r+2$.  Hence
\begin{equation}
             U=\frac{2^n-x}{3\cdot5^{b'}}
                           \in1+2^{r+2}\mathbb{Z}_2.
       \label{eq-puncture-higher-character-6}
\end{equation}
The logarithm and exponential give mutually inverse group
isomorphisms $1+4\mathbb{Z}_2\leftrightarrow4\mathbb{Z}_2$.
Raising to the power $n=2^rv$ therefore gives an isomorphism
\begin{equation}
 \frac{1+4\mathbb{Z}_2}{1+2^{n+2}\mathbb{Z}_2}
       \xrightarrow{\ z\mapsto z^n\ }
 \frac{1+2^{r+2}\mathbb{Z}_2}{1+2^{n+r+2}\mathbb{Z}_2}.
       \label{eq-puncture-higher-character-7}
\end{equation}
Let $z$ be the unique integer in $[1,2^{n+2})$ congruent to one
modulo four whose $n$th power represents $U$ in the right-hand
quotient.  In particular
\begin{equation}
                    x+3\cdot5^{b'}z^n
                         \equiv2^n\pmod{2^{n+r+2}}.
       \label{eq-puncture-higher-character-8}
\end{equation}
This defines $z$ by a finite calculation for every stated $n$.

For an elementary verification of the finite power-map assertion, the
same successive-squaring identity shows that $1+4\mathbb Z_2$ modulo
$1+2^j\mathbb Z_2$ is cyclic of order $2^{j-2}$, generated by $5$.
On the quotient modulo $1+2^{n+r+2}\mathbb Z_2$, raising to
$n=2^rv$ has image the subgroup $1+2^{r+2}\mathbb Z_2$ and kernel
represented by $1+2^{n+2}\mathbb Z_2$, since $v$ is odd.
The source and target of
\eqref{eq-puncture-higher-character-7} consequently both have order
$2^n$, and the asserted map is bijective.  Thus the finite choice of
$z$ does not require an unrecorded analytic approximation.

Define three nonzero rational fiber constants and the old
punctures by
\begin{equation}
 D_0=5,\qquad D_1=\frac{5^b}{2^{r+n}},\qquad
 D_2=-\frac{5^{b'}z^n}{2^r},\qquad
 c_i=\frac{c}{1-D_i}\quad(0\le i\le2).
       \label{eq-puncture-higher-character-9}
\end{equation}
The two positive numbers $D_0,D_1$ are distinct, and $D_1\ne1$:
either equality would equate a nonzero power of two to a power
of five.  The third number is negative.  Thus the $D_i$ are
distinct and none is zero or one.  The map $D\mapsto c/(1-D)$
is injective on these values, proving that the $c_i$ are distinct
and nonzero and that none equals $c$.

At $T=0$, all the root coordinates in (\ref{eq-puncture-higher-character-1}) equal one.
At $T=1$, their required powers are
\begin{equation}
 \begin{split}
 W_0&=x+(1-x)D_0=1-12\cdot2^r,\\
 W_1&=x+(1-x)D_1
                    =2^{-n}(2^nx-3\cdot5^b),\\
 W_2&=x+(1-x)D_2=x+3\cdot5^{b'}z^n.
 \end{split}
       \label{eq-puncture-higher-character-10}
\end{equation}
They satisfy the exact conditions
\begin{equation}
 \begin{array}{c|ccc}
 i&0&1&2\\ \hline
 v_2(W_i)&0&-n&n\\
 2^{-v_2(W_i)}W_i\pmod{2^{r+2}}&1&1&1.
 \end{array}
       \label{eq-puncture-higher-character-11}
\end{equation}
For $W_0$ this follows from its displayed formula; for $W_1$
it follows from (\ref{eq-puncture-higher-character-5}) and $n\ge r+2$; for $W_2$ it is
(\ref{eq-puncture-higher-character-8}).  In particular all three numbers are nonzero, so
$1\ne c_i$.
The decomposition
\begin{equation}
 \mathbb{Q}_2^\times=2^\mathbb{Z}\times\{\pm1\}\times(1+4\mathbb{Z}_2),\qquad
 (\mathbb{Q}_2^\times)^n=2^{n\mathbb{Z}}\times(1+2^{r+2}\mathbb{Z}_2)
       \label{eq-puncture-higher-character-12}
\end{equation}
follows from the same logarithm isomorphism and the fact that
$v$ is odd.  Thus (\ref{eq-puncture-higher-character-11}) constructs genuine, nonzero
$n$th roots of the $W_i$ in $\mathbb{Q}_2$, giving $P_2$.
Both $P_0$ and $P_2$ lie over ordinary points of the old and
enlarged punctured lines.

The fiber at $T=c$ has the constants $D_i$ in (\ref{eq-puncture-higher-character-9}), since
$(c-c_i)/(-c_i)=D_i$.  Their exact joint relation is
\begin{equation}
             \frac{D_2}{D_1D_0^{\,b'-b}}=-(2z)^n.
       \label{eq-puncture-higher-character-13}
\end{equation}
In each field factor of the fiber algebra let $Z_i$ denote
the image of the root coordinate with $Z_i^n=D_i$.  Then
\begin{equation}
          \theta=\frac{Z_2}{2zZ_1Z_0^{\,b'-b}}
           \quad\hbox{satisfies}\quad
          \theta^n=-1,
          \qquad (\theta^v)^{2^r}=-1.
       \label{eq-puncture-higher-character-14}
\end{equation}
All denominators are nonzero; negative values of $b'-b$ mean
ordinary inverses in that field.  Therefore $\theta^v$ is a
primitive $2^{r+1}$st root of unity.  This proves the claimed
common fiber field by an explicit element in every factor.

For completeness, the geometric classes of $T-c_i$ are
independent modulo $n$th powers: their valuations at the three
distinct $c_i$ are the three standard basis vectors modulo $n$.
Kummer theory over $\overline{\mathbb{Q}}(T)$ thus gives a field of degree
$n^3$.  The curve (\ref{eq-puncture-higher-character-1}) is geometrically integral; let $C$
be its smooth projective model.  The cyclic class in (\ref{eq-puncture-higher-character-3})
has possible residues only above $c$ and infinity.  Above $c$
the restriction of $\chi_r$ is zero by (\ref{eq-puncture-higher-character-14}).
At a point $Q$ above infinity,
\begin{equation}
              v_Q(T-c_i)=v_Q(T)=n v_Q(Y_i),
       \label{eq-puncture-higher-character-15}
\end{equation}
so the pole order is divisible by $n$ and kills the character
of order $h\mid n$.  The cyclic-algebra residue formula and
purity for a smooth curve now place $\mathcal A_n$ in
$\operatorname{Br}C$
\cite[Proposition~6.8.1 and Theorem~6.8.3, pp.~196--197]{ThetaPoonen}; see also \cite[\S1.4 and Corollary~3.7.3, p.~94]{sel-CTSkoro2019}.

Here is the exact character evaluation.  The group
$(\mathbb{Z}/2^{r+1}\mathbb{Z})^\times=\langle-1\rangle\times\langle5\rangle$
has $\operatorname{ord}(5)=h$, so (\ref{eq-puncture-higher-character-2}) defines a character
of exact order $h$ and conductor $2^{r+1}$.
Successive squaring, starting with $5\equiv1+4\pmod8$, gives
\begin{equation}
        x\equiv1+2^r
           \equiv5^{2^{r-2}}\pmod{2^{r+1}}.
       \label{eq-puncture-higher-character-16}
\end{equation}
The last nontrivial element of the congruence kernel has
character value $1/2$, which also verifies the stated conductor.
Under the local reciprocity map, an odd two-adic unit $u$
acts on $\mu_{2^{r+1}}$ by $\zeta\mapsto\zeta^{u^{-1}}$
\cite[I, Example~3.13, p.~44]{sel-MilneCFT}.  Since the element in
(\ref{eq-puncture-higher-character-16}) has order two, its inverse is itself.  The invariant
formula for cyclic classes
\cite[III, Proposition 3.6]{sel-MilneCFT} therefore gives
\begin{equation}
       \operatorname{inv}_2(x,\chi_r)
           =\chi_r(\operatorname{rec}_2(x))
           =\frac{2^{r-2}}{2^{r-1}}=\frac12.
       \label{eq-puncture-higher-character-17}
\end{equation}
The function $(T-c)/(-c)$ equals one at $P_0$ and $x$ at
$P_2$, proving (\ref{eq-puncture-higher-character-3}).  If $\mathcal A_n$ were the pullback
of $B\in\operatorname{Br}\mathbb{Q}$, both evaluations at these
$\mathbb{Q}_2$ points would equal $\operatorname{res}_{\mathbb{Q}_2}(B)$.
Their different values prove the asserted failure to come
from a constant class.

The equations at $P_0$ and $P_2$ show that the global old
classes $-c_i$ have all the required local restrictions
modulo $n$.  Suppose a global class $a$ modulo $h$ supplied
the new restrictions.  After division by $-c$, its local
classes would be one at all places other than two and would
equal $x$ at two.  The global cyclic algebra
\begin{equation}
                            (a/(-c),\chi_r)
                                   \in\operatorname{Br}\mathbb{Q}
       \label{eq-puncture-higher-character-18}
\end{equation}
is well-defined on the class modulo $h$, because $h\chi_r=0$.
It would have invariant zero everywhere except at two, where
(\ref{eq-puncture-higher-character-17}) gives $1/2$.  This contradicts the global invariant
sum \cite[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}.
The natural maps
\begin{equation}
 \widehat{\mathbb{Q}^\times}\longrightarrow
       \mathbb{Q}^\times/(\mathbb{Q}^\times)^n\longrightarrow
       \mathbb{Q}^\times/(\mathbb{Q}^\times)^h
       \label{eq-puncture-higher-character-19}
\end{equation}
commute with localization, so they give the two further
nonextension assertions.
\end{proof}

\begin{proof}[Alternative proof of Proposition~\ref{prop-puncture-harmonic-octic-local}]
Every root of $Z^8+b^4$ has the form
$\theta=\zeta_{16}^j\sqrt b$ with $j$ odd.  If an automorphism
has cyclotomic action $u$ and sign $(-1)^\epsilon$ on $\sqrt b$,
fixing this root implies
\begin{equation}\label{eq-puncture-octic-local-root-stabilizer}
 j(u-1)+8\epsilon=0\pmod{16},\qquad
 u=1+8\epsilon\pmod{16},\qquad
                    \chi_{16}+\chi_b=\epsilon/2+\epsilon/2=0.
\end{equation}
Thus the cyclic field $K_b/k$ cut out by $\Psi_b$ is contained in
every factor of $k[Z]/(Z^8+b^4)$.  The product relation
$\prod_aD_a=-r^4$ gives the actual map
\begin{equation}\label{eq-puncture-octic-product-root-map}
 k[Z]/(Z^8+r^4)\longrightarrow
           k[Z_a^{\pm1}:a=0,1,1/2]/(Z_a^8-D_a)_a,
                                  \qquad Z\longmapsto\prod_aZ_a.
\end{equation}
Over an algebraic closure the product map takes $8^3$ tuples onto
eight roots, with $8^2$ preimages each.  Hence the algebra map is
injective and finite étale of rank $64$.  Each target factor contains
the source factor selected by its product root, proving the claimed
common-character inclusion.
The order assertion follows from $2\Psi_b=2\chi_{16}$; at two
this is the nonzero quadratic character of $\mathbb{Q}_2(\sqrt2)$.

Norm transitivity gives the following useful consequence whenever
the displayed values are nonzero:
\begin{equation}\label{eq-puncture-octic-polynomial-norms}
                              X^8+b^4,\quad1+b^4
                                  \quad\text{are norms from }K_b/k.
\end{equation}
Indeed these values are products, over the factors $E$ of
$k[Z]/(Z^8+b^4)$, of $N_{E/k}(X-\theta_E)$ and
$N_{E/k}(1-\theta_E)$ respectively.  Each factor contains $K_b$.
A norm splits the cyclic algebra: for $a=N_{K_b/k}(u)$, the
semilinear operator $u\sigma$ on $K_b$ has its $[K_b:k]$th power
equal to multiplication by $a$, giving the standard split
representation.  Thus \eqref{eq-puncture-octic-polynomial-norms}
proves the corresponding symbol vanishings directly.

For the dyadic proof put
\begin{equation}\label{eq-puncture-octic-alternative-maps}
                g_1(z)=1-z,\qquad g_2(z)=\frac1{2z}.
\end{equation}
If $u_a^8=(T-a)/(R-a)$ for $a=0,1,1/2$, the actual transformed
root tuples are respectively
\[
 (u_1,u_0,u_{1/2}),\qquad
 (u_0^{-1},u_{1/2}/u_0,u_1/u_0).
\]
Thus these maps preserve all three eighth-power ratios.  Direct
substitution gives
\begin{equation}\label{eq-puncture-octic-alternative-polynomial-maps}
       F(1-z)=-F(z),\qquad F(1/(2z))=\frac{F(z)}{4z^4}.
\end{equation}
Under $g_1$ keep $r$; under $g_2$ put $r'=rR/c$.
The normalized ratio is unchanged by $g_1$, whereas $g_2$ gives
\begin{equation}\label{eq-puncture-octic-coordinate-comparison}
             f'=fR/T,\qquad r'^4=-F(g_2c)/F(g_2R),\qquad
             \Psi_{r'}-\Psi_r=\chi_{R/c},\quad f=(T-c)/(R-c).
\end{equation}
The multiplier $R/T$ is an eighth power.  Also, for $D=c/R$ and
$X^8=T/R$,
\begin{equation}\label{eq-puncture-octic-individual-norm}
 f=\frac{X^8-D}{1-D},\qquad
 X^8-D=N_{k(\sqrt D)/k}(X^4+\sqrt D),\qquad
 1-D=N_{k(\sqrt D)/k}(1+\sqrt D).
\end{equation}
Thus $(f,\chi_{R/c})=0$, including the split case, and the
transformed cyclic class equals the original one.
These maps put $e=v_2(R)\ge1$.  Indeed a unit $R$ is sent
by $g_1$ to positive depth; a point of depth at most $-2$ is sent
there by $g_2$; and depth $-1$ is sent first to a unit by $g_2$
and then to positive depth by $g_1$.  The exclusions of $1$ and
$1/2$ ensure that the indicated images are nonzero.
The old valuation congruences modulo eight exclude negative
$v_2(T)$: at depth below $-1$, the congruences from the ratios
at $1$ and $1/2$ would make both $v_2(T)$ and $v_2(T)+1$
divisible by eight; at depth $-1$, the ratio at $1$ already
has valuation $-1$.  If $v_2(T)=0$, both $e$ and $v_2(T-1)$ are positive
multiples of eight, and $(1-2T)/(1-2R)\equiv-1\pmod{32}$,
contrary to an eighth-power unit.  Thus $e_T=v_2(T)>0$.
The ratio at one gives $v_2(T-R)\ge5$, while the zero ratio gives
$e_T\equiv e\pmod8$ and the stronger bound $e+5$ at equal depths.
Consequently
\begin{equation}\label{eq-puncture-harmonic-octic-depths}
 \begin{array}{ll}
 1\le e\le4:&e_T=e,\quad v_2(T-R)\ge e+5,\\
 e\ge5:&e_T\ge5,\quad e_T\equiv e\pmod8.
 \end{array}
\end{equation}

Set
\begin{equation}\label{eq-puncture-octic-alternative-unit-factor}
 G(z)=(1-z)(1-2z),\qquad F(z)=zG(z)/2.
\end{equation}
We will use the exact identity
\begin{equation}\label{eq-puncture-octic-alternative-unit-difference}
 G(Rz)-G(R)=R(z-1)\bigl(-3+2R(z+1)\bigr).
\end{equation}
If $k_0=v_2(c)\le0$, then $f\in1+32\mathbb{Z}_2$ and is a fourth
power.  For $k_0>0$, all $G$-values are units and
\begin{equation}\label{eq-puncture-octic-root-valuation}
                              k_0-e=4v_2(r).
\end{equation}
For $1\le e\le4$ with $k_0\ne e$, one again has
$f\in1+32\mathbb{Z}_2$.  If $k_0=e$, write $c=Rz$ with $z$ odd.
The alternative $v_2(z-1)\ge2$ makes
\eqref{eq-puncture-octic-alternative-unit-difference} divisible by eight,
so $r^4=-zG(Rz)/G(R)\equiv3\pmod4$, impossible.
Hence $v_2(R-c)\le e+1$ and $f\in1+16\mathbb{Z}_2$, a fourth power.
For $e\ge5$ and $1\le k_0\le4$,
\eqref{eq-puncture-octic-root-valuation} and $e_T\equiv e\pmod8$
make $\min(e,e_T)-k_0$ a positive multiple of four; this gives
$f\in1+16\mathbb{Z}_2$ as well.

The last dyadic case is $e,k_0\ge5$.  Then
$G(c)/G(R)\in1+32\mathbb{Z}_2$ and it has a fourth root $l\in1+8\mathbb{Z}_2$.
For an explicit lift,
\begin{equation}\label{eq-puncture-octic-principal-root-polynomial}
       (1+8w)^4=1+32(w+12w^2+64w^3+128w^4),
\end{equation}
and the polynomial in parentheses has odd derivative.  Its
reduction modulo two takes both residue values, so the simple-root
form of Hensel's lemma supplies the asserted lift
\cite[Proposition~7.31, p.~120]{sel-MilneANT}.  The unit $l$
is itself a square.  Set $b=r/l$.  Then $b^4=-c/R$ and
$\Psi_b=\Psi_r$, and with an actual eighth root $X$ of $T/R$,
\begin{equation}\label{eq-puncture-octic-deep-norm-quotient}
                                  f=\frac{X^8+b^4}{1+b^4}.
\end{equation}
Both terms are the norms in \eqref{eq-puncture-octic-polynomial-norms}.
This proves the dyadic assertion in every case.

At an odd prime put $d_a=(c-a)/(R-a)$ and let $w_a^8$ be the
old ratios.  The individual norms give $(f,d_a)=0$, and their
product is $-r^4$, so $(f,-1)=0$.  The same ratios are fourth
powers, and the negative-square relation
$\prod_ad_a=-(r^2)^2$ gives $(f,2)=0$ by
Lemma~\ref{lem-puncture-odd-quartic-norm}.  Thus every character
of $\mathbb{Q}(\mu_8)=\mathbb{Q}(i,\sqrt2)$ has zero evaluation on $f$.
Moreover $i\in k(\sqrt{d_a}:a)$, by the displayed product relation.
Apply Lemma~\ref{lem-puncture-odd-mixed-relations} at $n=8$ to
$t_a=1$, $\rho=r$, and $\sigma=-1$.  The required two-point identity follows by expanding
\begin{equation}\label{eq-puncture-octic-alternative-two-point}
 f+(1-f)\frac{c-a}{R-a}=\frac{T-a}{R-a}=w_a^8
                       \qquad(a=0,1,1/2).
\end{equation}
Indeed a product of chosen quadratic roots of the $d_a$,
divided by $r^2$, is an actual square root of $-1$, so the
quadratic-field hypothesis of that lemma also holds.  It gives
$(f,\chi_{16}+\chi_r)=0$, with no rationality condition on the
local data.
At the real place the old ratios put $R,T$ in the same interval
between the old punctures.  The condition $-F(c)/F(R)=r^4>0$
excludes $c$ from that interval, so $f>0$ and the real class is zero.
This completes the all-place assertion.
\end{proof}

\section{A global triangular line and the boundary label}
\begin{lemma}[One global triangular line fixes the cusp label]\leavevmode\clubpenalty=10000\relax\label{lem-legendre-triangular-cusp-label}\ignorespaces
Let $s$ be a Selmer section of $U_k$ over a number field.
Suppose its two-adic Legendre representation is an extension
of $\delta$ by $\delta\chi_2$, where $\delta$ is quadratic.
Outside a finite set of finite places, all its cuspidal and
ordinary degenerate localizations have one common boundary
label in $\{0,1,\infty\}$. \end{lemma} \sourcecredit{The inputs are \citet[Lemma~16, Remark~17, Lemmas~18--19 and the proof of Theorem~20, author pp.~14--16]{StixBirational2015}; \citet[\S5.4, author pp.~15--16]{StixBirational2015}.} \begin{proof} The quadratic cyclotomic line selects one primitive point in the
ordered two-torsion.  We show that at every relevant place this is
the local toric point, whose label is given by
Lemma~\ref{lem-legendre-toric-label}.

Let \(L\) be the integral two-adic Legendre lattice pulled back by
\(s\), and let \(W\subset L\otimes\mathbb Q_2\) be its
\(G_k\)-stable line with character \(\delta\chi_2\).  The
intersection \(\Lambda=L\cap W\) is a saturated free
\(\mathbb Z_2\)-module of rank one.  Hence its image in
\(L/2L\) is a line, with a unique nonzero element \(e\).
The Legendre marking identifies \(L/2L\) with one fixed copy of
\((\mathbb Z/2)^2\), so \(e\) is independent of the place.

Fix a finite place \(v\nmid2\) at which the local section is
cuspidal or its ordinary center reduces to the boundary.  In the
ordinary case, the Legendre discriminant and invariant show
\(v(j)<0\); Tate uniformization therefore gives potential
multiplicative reduction.  In the cuspidal case the same Tate
extension is the formal one of
Proposition~\ref{prop-legendre-cusp-tate}.  In either case its
rational representation has a distinguished toric line, with
characters \(\epsilon_v\chi_2\) on the line and
\(\epsilon_v\) on the quotient, for a quadratic splitting
character \(\epsilon_v\).

Pass to a finite extension \(F/k_v\) killing both
\(\delta|_{G_{k_v}}\) and \(\epsilon_v\).  The restriction
of \(W\) then has character \(\chi_2\), whereas the quotient
by the toric line is trivial.  A \(G_F\)-equivariant map from
\(W\) to that quotient must vanish: the two-adic cyclotomic
character of \(G_F\) takes an arithmetic Frobenius to the
residue cardinality \(q_F>1\), so it is not the trivial
character.  Thus \(W\) is the toric line.  Intersecting with the
same lattice shows that \(\Lambda\) is its saturated integral
line, independent of the splitting extension.

The toric-label calculation uses only Tate uniformization and the
ordered three roots and is valid over every finite extension of
\(\mathbb Q_p\).  In the marking
\(P=(0,0)\), \(Q=(1,0)\), \(P+Q=(t,0)\), its table is
\[
 \begin{array}{c|ccc}
 \text{contact or cusp}&0&1&\infty\\\hline
 \text{nonzero toric point}&Q&P&P+Q.
 \end{array}
\]
All three entries are distinct.  At every place under consideration
the entry is the same global element \(e\), so the boundary label
is the same.  Excluding the finitely many places above two proves
the assertion.
\end{proof}

\begin{proof}[Monodromy proof]
We follow the geometric-inertia argument of Stix
\cite[Lemma~16, Remark~17, Lemmas~18--19 and the proof of
Theorem~20, pp.~14--16]{StixBirational2015}, as applied to $U_k$ in
\cite[D.25--D.26]{IIIB149Push}.
In a suitable integral basis the geometric boundary monodromies are
\[
 M_0=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 M_1=\begin{pmatrix}1&0\\-2&1\end{pmatrix},\qquad
 M_\infty=\begin{pmatrix}1&-2\\2&-3\end{pmatrix}.
\]
Their product in the displayed order is the identity.  The
rank-one nilpotents
\[
 N_0=M_0-I,\qquad N_1=M_1-I,\qquad
 N_\infty=M_\infty^2-I
          =\begin{pmatrix}-4&4\\-4&4\end{pmatrix}
\]
have saturated kernels generated respectively by
\((1,0)\), \((0,1)\) and \((1,1)\).  These give the three
distinct lines modulo two.  All Legendre transport matrices reduce
to the identity modulo two, because the ordered two-torsion
sections are defined on the base.  Transport therefore preserves
the distinction among these three labels.

Choose a finite place \(v\nmid2\) outside a finite set of bad
model places, with a cuspidal or ordinary degenerate center of
label \(b\).  The Legendre representation is trivial modulo two, so its
geometric image is pro-two and it factors through the fiberwise
pro-two quotient.  After prime-to-residue-characteristic
specialization, the local section cyclotomically normalizes the
transported pro-two boundary inertia group.  For a cusp this is
the decomposition-group relation.  For an ordinary center, use a
boundary parameter \(z\) of positive valuation: the covers
\(z^{1/2^n}\) describe its pro-two inertia, and changing a
tangential lift to the given point changes the section by a
Kummer cocycle in that abelian inertia.  This change leaves the
conjugation action on inertia unchanged.  Prime-to-residue-
characteristic specialization identifies it with the geometric
boundary inertia; equivalently one may use the full comparison
of Lemma~\ref{lem-legendre-prime-to-p-cusp}.
This is the local relation (5.1) in
\cite[\S5.4, author pp.~15--16]{StixBirational2015}.

Applying the Legendre representation, and using the square of
inertia at infinity, gives a nonzero transported nilpotent
\(N_b'\) satisfying
\[
 \rho_{s,2}(\sigma)N_b'\rho_{s,2}(\sigma)^{-1}
                   =\chi_2(\sigma)N_b'
          \qquad(\sigma\in G_{k_v}).
\]
The identity follows from \((I+N)^a=I+aN\) when \(N^2=0\).
In particular this nilpotent is supplied by geometric inertia,
even if the arithmetic section has trivial inertia image.

Let \(F_v\) be an arithmetic Frobenius lift and
\(q_v=\#\kappa(v)>1\).  By the global triangular hypothesis,
\(\rho_{s,2}(F_v)\) has distinct eigenvalues
\(\delta(F_v)q_v\) and \(\delta(F_v)\).  Its adjoint action
on endomorphisms has eigenvalues \(1,1,q_v,q_v^{-1}\).
The eigenspace of eigenvalue \(q_v\) consists of the maps from
the second eigenline to the first, and has dimension one.
Every nonzero map in it has image and kernel the global
\(\delta\chi_2\)-line \(W\).  Thus \(\ker N_b'=W\).
After intersecting with the integral lattice and reducing modulo
two, the label \(b\) is determined by this one global line.
The three distinct kernel reductions above show that it is the
same at every such place.
\end{proof}

\paragraph{From a common label to a cuspidal section.}
\label{par-iiib-density-tower}
For the three-punctured line we can now finish the proof of
Proposition~\ref{prop-sel-density} by another route
\cite[D.25--D.26]{IIIB149Push}. The argument there using
\cite[Corollary~3.11]{sel-porowski} applies more generally.
Here the second alternative in \cite[Theorem~10]{StixBirational2015}
gives both the triangular representation in
Lemma~\ref{lem-legendre-triangular-cusp-label} and boundary
reduction outside a finite set. The lemma gives a \emph{single}
cusp $c$ at almost every finite place. Only the local argument
at (5.1) of \cite{StixBirational2015} was needed for the monodromy proof.
There is no need to lift the section to a smaller open as in the
birational argument of Theorem~20 there.

For $c=0,1,\infty$ take, respectively,
\[
                 f=1-t,\qquad t,\qquad t/(t-1).
\]
Each is a unit on $U_k$ with $f(c)=1$ and $f^{-1}(1)=\{c\}$
on the completion. At an ordinary point reducing to $c$ its
value is a principal unit. At a section in the packet at $c$
its Kummer class is trivial, since the unit extends across $c$
and the restriction there factors through the residue field.
In particular the choice of tangent is immaterial. Thus
$s^*\kappa(f)\in\widehat{k^\times}$ satisfies
Lemma~\ref{lem-legendre-completed-s-units} and equals $1$.
At \emph{every} finite place an ordinary center would now give
$f(x_v)=1$, by local Kummer injectivity. Indeed the valuation,
the finite group of roots of unity and the free $\mathbb Z_p$-part
of the units of $k_v$ are all detected in the power completion,
where $p$ is the residue characteristic. This excludes every
ordinary center. Lemma~\ref{lem-legendre-finite-support} with
$Z=\{0,1,\infty\}$ makes $s$ cuspidal.

For a geometrically connected finite \'etale cover $X\to U_k$,
a noncuspidal Selmer section projects to a noncuspidal one.
Otherwise its image lies in a cusp decomposition group $D$.
The intersection of $D$ with the open subgroup for $X$ is
the decomposition group of a cusp above it. This cusp is
$k$-rational since the intersection contains the section.
Outside finitely many places the normalization of the marked
base in $k(X)$ gives a finite map of good models. Over an
integral base point the center upstairs is interior and extends
integrally by properness of the finite map. At a boundary
contact over a branch $y$, the local equation downstairs pulls
back to a unit times the $e_y$th power of a local equation
upstairs, with $e_y$ the ramification index. Thus the contact
orders satisfy $d_v(U_k)=e_y d_v(X)$. Divisibility downstairs
by $n\prod_y e_y$ gives divisibility upstairs by $n$.
This also explains the transfer of asymptotic integrality.

Both arguments start with Selmer sections. For arbitrary full
sections the local input is Proposition~\ref{prop-fermat-local-affine},
which uses \cite[Theorem~1.1]{fer-OpenAI2026Padic}, together with
the real component theorem
\cite[Corollary~3.13, pp.~142--143]{IIIBMochizuki2003}. Neither density one
nor divisibility for each fixed $n$ implies that the exceptional
set is finite.

\section{Mixed exponent refinement and the full finite obstruction}
\par\medskip\noindent\textbf{Mixed exponents and controlled prime support.}
We first prove the approximation statement with its full finite
obstruction.  The allowed prime classes must come from actual root
tuples.  A single chosen factor, or the abelianization of the whole
splitting field, gives a different condition.
The method is closely related to the support-controlled local norm
approximation of \cite[Proposition~12.1.4, p.~242]{sel-CTSkoro2019}.
Here the full finite root algebra determines the exact ray-class
condition, which we prove explicitly.

\begin{lemma}[Prime support approximation with the full common field]
\leavevmode\clubpenalty=10000\relax\label{lem-mixed-prime-approximation}\ignorespaces
Let $\mathcal E$ be a nonzero finite étale $\mathbb{Q}$-algebra, let $L/\mathbb{Q}$
be a finite Galois splitting field, and let $\Omega$ be its geometric
point set.  Put $G=\operatorname{Gal}(L/\mathbb{Q})$,
\[
 \mathcal F=\{g\in G:g\omega=\omega\text{ for some }\omega\in\Omega\},
 \quad J=\langle[G,G],G_\omega:\omega\in\Omega\rangle,\quad B=L^J.
\]
Thus $B$ is the largest abelian field contained in every actual factor
of $\mathcal E$.  Let $S$ be a finite set of primes containing $2$ and all primes ramifying in $L$.
For each $p\in S$ choose an arbitrary $\beta_p\in\mathbb{Q}_p^\times$ and
an open subgroup
$U_p\subset\mathbb{Z}_p^\times\cap\ker(\operatorname{rec}_p|_B)$.
Choose also $\beta_\infty\in\mathbb R^\times$, prescribing its sign.
Then there exists
\[
 b=u\prod_{\nu=1}^s q_\nu,\qquad
 u\in\mathbb{Z}[S^{-1}]^\times,
\]
with distinct fresh primes $q_\nu\notin S$, with
$\operatorname{Frob}_{q_\nu}(L/\mathbb{Q})\subset\mathcal F$, with
$b/\beta_p\in U_p$ at every $p\in S$, and with
$\operatorname{sgn}(b)=\operatorname{sgn}(\beta_\infty)$, if and only if
\begin{equation}\label{eq-mixed-full-finite-obstruction}
 \prod_{v\in S\cup\{\infty\}}\operatorname{rec}_v(\beta_v)|_B=1.
\end{equation}
Equivalently all the sums
\[
 \sum_{v\in S\cup\{\infty\}}\operatorname{inv}_v(\beta_v,\chi)
 \quad\left(\chi\in
 \operatorname{Hom}(\operatorname{Gal}(B/\mathbb{Q}),\mathbb{Q}/\mathbb{Z})\right)
\]
vanish.  The fresh primes can avoid any additional finite set; at least
one can be required, and that prime can split completely in $L$.
No approximation to the magnitude of $\beta_\infty$ is asserted. \end{lemma} \sourcecredit{The inputs are \citet[V, Theorem~3.5, Remark~3.8 and Example~3.10, pp.~158--159]{sel-MilneCFT}; \citet[I, Example~3.13, p.~44]{sel-MilneCFT}; \citet[V, Proposition~5.2, Theorem~5.3 and Example~5.4,
pp.~178--179]{sel-MilneCFT}; \citet[V, Theorem~3.23, p.~164]{sel-MilneCFT}.} \begin{proof} The fixed-field description follows directly from the actual factors:
an abelian subfield of $L$ lies in every factor precisely when its
character is trivial on every point stabilizer, hence on $J$.
This is also Lemma~\ref{lem-puncture-common-stabilizers}.

Choose integers $e_p$ such that
$1+p^{e_p}\mathbb{Z}_p\subset U_p$, and enlarge them so that, for
$M=\prod_{p\in S}p^{e_p}$, the field $K=\mathbb{Q}(\mu_M)$ contains $B$.
This is possible because the conductor of $B$ is supported on $S$:
the global reciprocity law and the cyclotomic ray-class description
over $\mathbb{Q}$ give precisely this assertion
\cite[V, Theorem~3.5, Remark~3.8 and Example~3.10, pp.~158--159]{sel-MilneCFT}.
We may take $4\mid M$.  Write $A=\operatorname{Gal}(K/\mathbb{Q})$ and
$H=\operatorname{Gal}(LK/\mathbb{Q})$, with its two restriction maps.
Let $\mathcal T\subset A$ be the images of the elements of $H$
whose image in $G$ belongs to $\mathcal F$.
We claim
\begin{equation}\label{eq-mixed-allowed-residue-subgroup}
                  \langle\mathcal T\rangle
                       =\ker(A\longrightarrow\operatorname{Gal}(B/\mathbb{Q})).
\end{equation}
Indeed, a character $\psi$ of $A$ trivial on $\mathcal T$ is trivial
on $\operatorname{Gal}(K/(K\cap L))$, because $1\in\mathcal F$.
It therefore factors through $K\cap L$.  Pull it back to $G$.
It vanishes on $\mathcal F$, so its abelian character vanishes on
$J$ and factors through $B$.  Conversely every character factoring
through $B$ vanishes on $\mathcal T$.  Characters of a finite abelian
group separate its quotients, proving \eqref{eq-mixed-allowed-residue-subgroup}.
This argument uses all actual stabilizers, including those of different
field factors.

Set
\[
 u=\operatorname{sgn}(\beta_\infty)
                       \prod_{p\in S}p^{v_p(\beta_p)}.
\]
For each $p\in S$ the quotient $\beta_p/u$ is a unit.  The Chinese
remainder theorem gives an element $a\in(\mathbb{Z}/M\mathbb{Z})^\times=A$ with
$a\equiv\beta_p/u\pmod{p^{e_p}}$ for every $p\in S$.
Local reciprocity acts on the $p$-power cyclotomic part by the inverse
of a local unit, and trivially on the prime-to-$p$ part
\cite[I, Example~3.13, p.~44]{sel-MilneCFT}.
Global reciprocity for the rational $S$-unit $u$ gives
\[
 \prod_{v\in S\cup\{\infty\}}\operatorname{rec}_v(u)|_B=1.
\]
Here every omitted finite place is unramified in $B$ and $u$ is a unit
there.  These statements use the product of local Artin maps and its
triviality on a principal idele
\cite[V, Proposition~5.2, Theorem~5.3 and Example~5.4,
pp.~178--179]{sel-MilneCFT}.  Consequently the left side of
\eqref{eq-mixed-full-finite-obstruction} equals $a^{-1}|_B$.

If that obstruction is trivial, \eqref{eq-mixed-allowed-residue-subgroup}
expresses $a$ as a product of elements of $\mathcal T$.
Only positive occurrences are needed: in a finite group an inverse is
a nonnegative power of the element.  For each occurrence select an
element of $H$ mapping to it and to $\mathcal F$.
Chebotarev supplies a fresh rational prime with that conjugacy class,
outside every specified finite set
\cite[V, Theorem~3.23, p.~164]{sel-MilneCFT}.
The set $\mathcal F$ is conjugacy invariant and the projection to $A$
is abelian, so this prime has both required properties.
Choose the primes successively to make them distinct.
Their product is $a$ modulo $M$, and hence
$b=u\prod q_\nu$ has $b/\beta_p\in1+p^{e_p}\mathbb{Z}_p\subset U_p$.
Its real sign is the prescribed one.
An additional prime splitting completely in $LK$ contributes residue
$1$ and may always be appended.  This proves the fresh-prime clause.

Conversely, for a $b$ of the stated form, the Artin image at every fresh
prime is trivial on $B$, since its Frobenius fixes an actual tuple.
All other places outside $S$ contribute trivially.  Global reciprocity
and $b/\beta_p\in\ker(\operatorname{rec}_p|_B)$ now give
\eqref{eq-mixed-full-finite-obstruction}.  Finite character duality gives
the equivalent complete list of cyclic-invariant tests.
\end{proof}

\begin{lemma}[Uniform geometry for mixed exponents]\leavevmode\clubpenalty=10000\relax\label{lem-mixed-geometry}\ignorespaces
Let $c_1,\ldots,c_k$ be distinct rational numbers, let $a_i\ne0$, and let
$m_i\ge2$.  The curve
\[
        T-c_i=a_iX_i^{m_i},\qquad \prod_iX_i\ne0
\]
is geometrically integral.  Put
$D=\prod_i m_i$ and $M_0=\operatorname{lcm}_i(m_i)$.
Its smooth projective model has genus $g$ given by
\begin{equation}\label{eq-mixed-genus}
 2g-2=-2D+\sum_iD(1-1/m_i)+D(1-1/M_0).
\end{equation}
If $e$ additional, distinct nonbranch values of $T$ are excluded, the
number of geometric points removed is
\begin{equation}\label{eq-mixed-boundary-count}
                  b=\sum_iD/m_i+D/M_0+eD.
\end{equation}
For any prime $p$ where all exponents are invertible, all coefficients
and relevant differences are units, and all punctures are integral with
distinct reductions, the same statements hold over $\overline{\mathbb F}_p$.
If also $p>(2g+b+2)^2$, the curve has a $\mathbb{Q}_p$-point avoiding all the
excluded values and having every root coordinate in $\mathbb{Z}_p^\times$. \end{lemma} \sourcecredit{The inputs are \citet[Tag~0C1F, Lemma~53.12.4]{sel-Stacks}; \citet[Corollary~7.2.1, p.~206]{ThetaPoonen}; \citet[Proposition~7.31, p.~120]{sel-MilneANT}.} \begin{proof} Over an algebraically closed field of characteristic prime to every
$m_i$, adjoining the roots successively gives degree $m_i$ at step $i$.
At $T=c_i$, the previously adjoined functions are units and their roots
already exist in the completed local field by Hensel lifting.  The new
polynomial is Eisenstein at a place above $c_i$.
The full degree is $D$.  The affine algebra is free of rank $D$ over
the polynomial ring in $T$ and embeds in its generic field, so is a
domain.  At each affine point at most one $X_i$ vanishes, and the
Jacobian has rank $k$, using the $T$ derivative for that possible
coordinate.  Thus the affine model including those boundary points is
smooth.

The ramification index above $c_i$ is $m_i$.  Above infinity put
$s=1/T$.  Each root is a constant times
$s^{-1/m_i}(1-c_i s)^{1/m_i}$; the final factor is an invertible
power series.  The generated completed field is therefore the extension
obtained by adjoining $s^{1/M_0}$, of degree $M_0$.
There is no other ramification.  The geometric deck group has order $D$,
so the respective numbers of points are $D/m_i$ and $D/M_0$.
Tame Riemann--Hurwitz gives \eqref{eq-mixed-genus}
\cite[Tag~0C1F, Lemma~53.12.4]{sel-Stacks}; each additional unramified
fiber has $D$ points, proving \eqref{eq-mixed-boundary-count}.
All these arguments work in the stated finite characteristics.

Over $\mathbb F_p$, Hasse--Weil gives at least $p+1-2g\sqrt p$ points
on the smooth projective model
\cite[Corollary~7.2.1, p.~206]{ThetaPoonen}.
The displayed bound makes this number greater than $b$, so there is
an ordinary affine point outside every excluded fiber.  All its root
coordinates are nonzero.  Lift its $T$ coordinate to $\mathbb{Z}_p$ and lift
each root by the simple-root form of Hensel's lemma; its derivative is
a unit.  This gives the required actual point with all roots units
\cite[Proposition~7.31, p.~120]{sel-MilneANT}.
\end{proof}

\begin{lemma}[A single mixed refinement with prescribed old centers]
\leavevmode\clubpenalty=10000\relax\label{lem-mixed-single-refinement}\ignorespaces
Consider such a mixed cover, choose a coordinate $i$ and an integer
$d\ge2$, and exclude any fixed finite collection of further values of $T$.
Its actual boundary algebra at $X_i=0$ is
\begin{equation}\label{eq-mixed-coordinate-boundary}
 \mathcal E_i=
 \mathbb{Q}[Z_j^{\pm1}:j\ne i]/
       \left(Z_j^{m_j}-(c_i-c_j)/a_j\right)_{j\ne i}.
\end{equation}
Let $L_i$ split this algebra and let $B_i$ be its full common abelian
field.  Choose a finite set $S$ containing $2$, its ramified primes, the prime factors
of all $m_j$ and of $d$, the supports of every old coefficient,
the denominators of all old and additionally excluded punctures,
the supports of their nonzero pairwise differences, and every prime
up to the geometric bound for the exponent vector with $m_i$
replaced by $dm_i$.
At every $v\in S\cup\{\infty\}$ prescribe any actual ordinary old point
$P_v=(t_v,(x_{j,v})_j)$ avoiding the additional excluded values.
For finite $v$ prescribe also a nonzero new-root center $\eta_v$ and
an arbitrarily small neighborhood of it; at infinity prescribe only
the desired nonzero sign component of the new root.
Put $\beta_v=x_{i,v}/\eta_v^d$, using any representative of the
chosen real component at infinity.

If the full obstruction
$\prod_{v\in S\cup\{\infty\}}\operatorname{rec}_v(\beta_v)|_{B_i}$
is trivial, there is a coefficient $b$ with the prime-support form of
Lemma~\ref{lem-mixed-prime-approximation} for which
\begin{equation}\label{eq-mixed-refinement-map}
 a_i'=a_i b^{m_i},\qquad m_i'=dm_i,\qquad X_i=bY_i^d
\end{equation}
defines an everywhere locally soluble refined cover.
Every prescribed old point lifts through this actual map; its $T$
coordinate and all other old root coordinates are unchanged.
The new finite root is in the prescribed neighborhood of $\eta_v$.
There is a fresh prime outside any specified finite set with
$v_q(a_i')=m_i$.  At every prime outside $S$ the new cover has an ordinary
point with all its new root coordinates units.

More precisely, the displayed full obstruction is necessary and
sufficient for the support-controlled coefficient approximation
$b/\beta_v\in U_v$ with $U_v$ sufficiently small and contained in the
local kernels of $B_i$.  No necessity claim is made here for arbitrary
refinements without these coefficient-approximation and support conditions. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~7.32, pp.~120--121]{sel-MilneANT}.} \begin{proof} The fiber \eqref{eq-mixed-coordinate-boundary} is the actual fiber of
the smooth affine model with $X_i$ allowed to vanish.  All other root
coordinates there are nonzero.  Thus its factors are precisely the
fields of its full root tuples, not an arbitrarily chosen splitting field.

At a finite $p\in S$, choose $U_p$ small enough that every
$u\in U_p$ has a $d$th root $z$ near $1$, and $\eta_p z$ is in the
prescribed neighborhood.  This follows from Newton lifting near $1$:
choosing $u-1$ sufficiently divisible compared with $d^2$ makes a
root as close to $1$ as desired
\cite[Theorem~7.32, pp.~120--121]{sel-MilneANT}.
Shrink further into $\ker(\operatorname{rec}_p|_{B_i})$.
Apply Lemma~\ref{lem-mixed-prime-approximation}.
Then $x_{i,p}/b=\eta_p^d(\beta_p/b)$ has the required actual $d$th
root.  At the real place its sign gives a root in the chosen component:
for even $d$ the quotient is positive, and for odd $d$ its sign is the
chosen root sign.  No assertion of arbitrary real magnitude
approximation is used.

At a fresh prime $q$, Frobenius fixes an actual boundary tuple.
Because $q$ is outside the bad set, this gives nonzero simple roots
of all the equations in \eqref{eq-mixed-coordinate-boundary} over
$\mathbb F_q$.  Take $Y_i=1$ and
\[
                         T=c_i+a_i b^{m_i}.
\]
Here $v_q(b)=1$ and $a_i$ is a unit, so $T\equiv c_i\pmod q$.
The roots in the other coordinates lift by Hensel, since their
radicands are congruent to the boundary radicands and their exponents
are units at $q$.  All new root coordinates are units.  The point
avoids $c_i$ because $a_i b^{m_i}\ne0$, and avoids all the other
excluded values by their distinct reductions.
It has $v_q(a_i')=m_i$, whereas the other coefficients are units at $q$.
There is at least one such prime, and all can avoid the prescribed
finite set.

At any remaining prime outside $S$, the new coefficients are units and
the exponent and separation hypotheses hold.  The mixed geometric
bound gives an ordinary point with unit roots.  The prescribed lifts
cover all places in $S$ and infinity.  This proves everywhere local
solubility and every asserted lifting and support property.  The exact
necessity and sufficiency for the specified coefficient approximation
is the equivalence of Lemma~\ref{lem-mixed-prime-approximation}; all
characters of $B_i$, not only the quadratic ones, enter that equivalence.
\end{proof}

For a section there is a distinction between lifting past a
puncture in the cuspidally central quotient and prescribing the
value of the new coordinate at every place. See
Section~\ref{sec:m149-central}, especially
p.~\pageref{subsec:m149-prescribed}. The following example
starts with completed coordinates alone.

\begin{proposition}[An ordinary completed triple with a missing fourth coordinate]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-mixed-refinement}\ignorespaces
Put
\begin{equation}\label{eq-puncture-mixed-refinement-1}
 c_1=0,\qquad c_2=1,\qquad c_3=-\frac{9563}{59024},
 \qquad R=\frac1{17},\qquad c=-\frac{11}{68},
 \qquad a_i=R-c_i .
\end{equation}
There exist three classes
$A_i\in\widehat{\mathbb{Q}^\times}=\varprojlim_m\mathbb{Q}^\times/\mathbb{Q}^{\times m}$
and, at every finite prime $p$, an ordinary coordinate
$t_p\in\mathbb{Q}_p\setminus\{c_1,c_2,c_3,c\}$ such that
\begin{equation}\label{eq-puncture-mixed-refinement-2}
 A_i|_{\mathbb{Q}_p}=\kappa(t_p-c_i)\quad(1\le i\le3),\qquad
 A_i\bmod4=[a_i],\qquad t_2=\frac{16}{17}.
\end{equation}
Every $A_i$ has infinitely many nonzero prime valuations.
At the real place the three signs are those of $R-c_i$,
and the ordinary coordinate can be taken to be $R$.

There is no class $A_c\in\widehat{\mathbb{Q}^\times}$ satisfying
$A_c|_{\mathbb{Q}_p}=\kappa(t_p-c)$ at every finite prime.
Already its reduction modulo two is impossible.
The resulting ordinary completed pair
$(A_1,-A_2)$ has local values $(t_p,1-t_p)$;
the third completed coordinate is $A_3$.
Thus the failure of this particular new-coordinate
initialization occurs for completed old data,
with the fixed finite local obstruction of Proposition~\ref{prop-puncture-joint-quartic}.
\end{proposition} \sourcecredit{The inputs are \citet[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}; \citet[Proposition~7.31, p.~120]{sel-MilneANT}; \citet[III, Theorem~4.4, pp.~113--114]{sel-MilneCFT}; \citet[(1.5.1), Theorem~(1.6), pp.~275--276]{Deligne1974}; \citet[Proposition~14.2, p.~90]{sel-MilneLEC}; \citet[Corollary~7.2.1, p.~206]{ThetaPoonen}; \citet[Theorem~8.31, p.~147]{sel-MilneANT}; \citet[Theorem~7.32, pp.~120--121]{sel-MilneANT}; \citet[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}.} \begin{proof} The refinement will change one exponent at a time.  At each step its
actual boundary algebra has the same multiquadratic common field.
We keep every local old root in the kernel of that field's reciprocity
map.  This makes the complete finite obstruction vanish at the next
step, while a new prime supplies a permanent nonzero valuation.

\par\smallskip\noindent\emph{1. The fixed boundary fields.}\quad
Write $a_i^0=R-c_i$ for the stated initial coefficients.  Direct
calculation gives
\[
 a_1^0=\frac1{17},\qquad a_2^0=-\frac{16}{17},\qquad
 a_3^0=\frac{13035}{59024}.
\]
The two boundary radicands at each old puncture are
\begin{equation}\label{eq-mixed-fixed-radicand-table}
\begin{array}{c|cc}
 i & \multicolumn{2}{c}{(c_i-c_j)/a_j^0,\quad j\ne i}\\ \hline
 1&17/16&9563/13035\\
 2&17&68587/13035\\
 3&-9563/3472&68587/55552 .
\end{array}
\end{equation}
Let $K_i$ be the field generated by the square roots in row $i$.
In the first two rows both numbers are positive, so their squareclasses
cannot span $[-1]$.  In the third row the first number is negative
and the second positive.  The prime $73$ has odd valuation in the
first, since $9563=73\cdot131$, and valuation zero in the second
and in both denominators.  Thus neither the first number nor the
product of the two has squareclass $[-1]$.  This proves the same
exclusion in the third row.

Suppose now that $4\mid m_j$ and $a_j/a_j^0\in\mathbb{Q}^{\times4}$ for
all $j$.  The radicands $(c_i-c_j)/a_j$ have exactly the same
squareclasses as row $i$.  The common abelian field of the actual
mixed boundary algebra \eqref{eq-mixed-coordinate-boundary} is
\begin{equation}\label{eq-mixed-common-fields-fixed}
                                  B_i=K_i.
\end{equation}
To prove this without replacing mixed exponents by an unsupported
uniform hypothesis, put $N=\operatorname{lcm}_{j\ne i}(m_j)$.
Every actual mixed root tuple is the image of a tuple of $N$th roots,
under $w_j\mapsto w_j^{N/m_j}$; conversely every $N$th-root tuple
maps to an actual mixed tuple.  Any common abelian field of all the
mixed factors therefore lies in every uniform $N$th-root factor.
Corollary~\ref{cor-puncture-squareclass-field}, with $4\mid N$ and
$[-1]$ outside the span just checked, says that the latter common
field is $K_i$.  Conversely each actual mixed factor contains
$z_j^{m_j/2}$, a square root of its radicand, for every $j\ne i$.
It therefore contains $K_i$.  Both inclusions prove
\eqref{eq-mixed-common-fields-fixed} for every actual factor and
for every mixed exponent vector used below.

\par\smallskip\noindent\emph{2. The initial local roots have trivial
boundary characters.}\quad
At every finite place other than $2$ take the rational old point
$T=R$, with all three root coordinates equal to $1$.
At $2$ take $T=16/17$ and
\[
 X_1=2,\qquad X_2=1/2,\qquad
 X_3=\xi,\quad \xi^4=4341/869,\quad \xi\in1+4\mathbb{Z}_2 .
\]
The last choice exists: $4341/869\in1+16\mathbb{Z}_2$, and successive
squaring maps $1+2^j\mathbb{Z}_2$ onto $1+2^{j+1}\mathbb{Z}_2$ for $j\ge2$.
Indeed $(1+2^jz)^2=1+2^{j+1}(z+2^{j-1}z^2)$ and the polynomial
in parentheses has odd derivative, so Hensel applies.
All these points are actual ordinary points, as in
Proposition~\ref{prop-puncture-joint-quartic}.  At infinity retain
$T=R$ and positive roots.

At $2$, both generators of $K_1$ and both generators of $K_2$
are squares: after removing the square powers of $2$, each is
$1$ modulo $8$.  The same successive-squaring calculation shows that
an odd unit is a square precisely when it is $1$ modulo $8$;
the general square test additionally requires even valuation.
The normalized unit squareclasses of the two
generators of $K_3$ are respectively $5$ and $3$:
\[
 -9563/217\equiv5\pmod8,\qquad 68587/217\equiv3\pmod8 .
\]
Thus its local compositum is $\mathbb{Q}_2(\sqrt5,i)$.
For completeness, $\mathbb{Q}_2(\sqrt5)$ is unramified: a root of
$X^2-X-1$, whose reduction is irreducible and separable over
$\mathbb F_2$, generates it.  Its character kills local units.
The character of $\mathbb{Q}_2(i)$ kills $1+4\mathbb{Z}_2$ by the explicit local
cyclotomic reciprocity convention.  Hence
\begin{equation}\label{eq-mixed-initial-character-kernel}
                  \operatorname{rec}_v(X_i)|_{K_i}=1
                  \quad\text{for all }i\text{ and all places }v.
\end{equation}
For $i=1,2$ at $2$ this follows from local splitting, and for
$i=3$ it follows from $\xi\in1+4\mathbb{Z}_2$.
At the other finite places the roots are $1$, and at infinity
they are positive.  Every $K_i$ is unramified outside the primes
dividing the numerators and denominators in
\eqref{eq-mixed-fixed-radicand-table} and $2$.

\par\smallskip\noindent\emph{3. A fixed set protecting the obstruction.}\quad
Let $S_0$ be all primes at most $600000$.  This deliberately explicit
finite choice contains all the ramified primes of the $K_i$, all
supports of the initial coefficients, and all supports and denominators
of the old and new punctures and their nonzero differences.
The original new-fiber radicands are exactly
\begin{equation}\label{eq-mixed-obstructing-boundary-radicands}
       \frac{c-c_1}{a_1^0}=-\frac{11}{4},\qquad
       \frac{c-c_2}{a_2^0}=\frac{79}{64},\qquad
       \frac{c-c_3}{a_3^0}=\frac1{869},\qquad
       \prod_i\frac{c-c_i}{a_i^0}=-\frac1{256}.
\end{equation}
Their quartic splitting field is unramified outside $2,11,79$:
elsewhere their unit root equations and the cyclotomic factor are
étale over the local integer ring.
Thus these ramified primes also lie in $S_0$.
For the original quartic augmentation the stated uniform bound has
degree $256$, genus $225$ and boundary count $320$.
Thus $(2g+b+2)^2=772^2=595984<600000$.
All remaining relevant numerators and denominators are at most
$68587$, so Theorem~\ref{thm-puncture-finite-character-test}
applies with this $S_0$.
We permanently prescribe $t_2=16/17$ and $t_p=R$ at all
$p\in S_0\setminus\{2\}$.  At the real place permanently prescribe
$T=R$.  All later refinements preserve these actual coordinates.

\par\smallskip\noindent\emph{4. The induction with mixed exponents.}\quad
At a finite stage retain exponent vector $(m_1,m_2,m_3)$, coefficients
$(a_1,a_2,a_3)$, and a finite permanent set $S\supset S_0$.
Every $m_i$ is divisible by four, and $a_i/a_i^0$ is a rational
fourth power.  At every $p\in S$ there is an actual point above
its permanently fixed ordinary coordinate $t_p$, with root tuple
$(x_{1,p},x_{2,p},x_{3,p})$, satisfying
\begin{equation}\label{eq-mixed-inductive-kernel-condition}
                   \operatorname{rec}_p(x_{i,p})|_{K_i}=1
                             \qquad(1\le i\le3).
\end{equation}
At infinity there is a point above $R$ with positive root coordinates.
At every prime outside $S$ the current cover has an ordinary point
avoiding $c$ with all root coordinates units.  The initial data
satisfy all these properties.

Choose the next coordinate $i$ and the multiplier $d\ge2$.
Enlarge $S$ to include the ramification of its actual boundary
splitting field, every prime dividing the current exponents or $d$,
all coefficient supports and puncture differences or denominators,
and all primes up to the new mixed geometric bound.
Also include the next prime in a fixed enumeration of the rational
primes.  At every newly included prime choose one of the existing
ordinary unit-root points and permanently fix its $T$ coordinate.
Since this prime is outside $S_0$, every $K_j$ is unramified there;
its local Artin map kills every chosen root unit.
Thus \eqref{eq-mixed-inductive-kernel-condition} still holds
at the enlarged set.

Apply Lemma~\ref{lem-mixed-single-refinement} with these arbitrary
actual old centers and with new-root centers $\eta_p=1$.
At each finite protected prime choose the new-root neighborhood
inside $\mathbb{Z}_p^\times\cap\ker(\operatorname{rec}_p|_{K_i})$.
At infinity choose the positive component.
By \eqref{eq-mixed-common-fields-fixed} the complete boundary field
is $B_i=K_i$, and each local $\beta_p=x_{i,p}$ already has trivial
Artin image there; the real image is also trivial.
The full finite obstruction therefore vanishes.

Choose the fresh primes outside every previous protected set and
coefficient support.  The refinement replaces
$a_i$ by $a_i b^{m_i}$ and $m_i$ by $dm_i$.
Its actual map keeps every old $T$ coordinate and every other root.
The new protected root lies in the chosen kernel neighborhood.
Add all fresh primes to the permanent set and, at each, fix the
ordinary unit-root point constructed in the lemma.
Every $K_j$ is unramified at these primes, so their unit roots again
satisfy \eqref{eq-mixed-inductive-kernel-condition}.
At all remaining primes the lemma supplies unit-root points.
This proves every inductive property at the next stage.

The update is a rational fourth power in the coefficient, because
$4\mid m_i$, so the squareclass calculation of the boundary fields
continues to apply.  It also preserves the old coefficient class
modulo $m_i$ and provides its actual forgetful map.
Thus this is an induction for genuinely mixed exponent vectors,
including the intermediate stages when the three exponents differ.

\par\smallskip\noindent\emph{5. Completion, fixed ordinary centers,
and infinite prime support.}\quad
Organize the induction in cycles.  Start with all exponents equal to
$4$.  In cycle $j\ge1$, multiply each coordinate exponent in turn
by $j+1$.  At the end of cycle $j$ all three exponents are
$4(j+1)!$; during that cycle they are mixed.
The coefficient classes for each coordinate are compatible along
its own divisibility chain.  Since these chains are cofinal in
the positive integers, they define
\[
                  A_i\in\varprojlim_m\mathbb{Q}^\times/\mathbb{Q}^{\times m}.
\]
Their reductions modulo four are $[a_i^0]$.

Every prime eventually belongs to the permanent set.
Once its coordinate $t_p$ has been chosen, every later actual
forgetful map fixes that coordinate.  At every sufficiently late
level,
$t_p-c_i=a_{i,\mathrm{level}}x_{i,p}^{m_{i,\mathrm{level}}}$.
For any fixed modulus $m$, choose a later level with
$m\mid m_{i,\mathrm{level}}$.  Reducing that exact equality modulo
$m$ proves
\[
                         A_i|_{\mathbb{Q}_p}=\kappa(t_p-c_i)
                         \quad\text{in the full completed group}.
\]
The coordinate is the same fixed ordinary number at every such
level; it avoids all four excluded values.  In particular $t_2$
is exactly $16/17$.  The real point remains above $R$, and the
coefficient signs stay those of $a_i^0$, since every exponent
used in a coefficient update is even.

Each refinement of coordinate $i$ introduces a new distinguished
prime $q$ with
$v_q(a_i')=m_i>0$ and $v_q(a_j')=0$ for $j\ne i$.
At that prime all the new roots are units.  It is now protected,
so every later coefficient multiplier is a unit there: its local
target is a unit root and its approximation quotient is a unit.
Consequently these valuations remain exactly the same integers at
every later level.  The induced valuation
$v_q(A_i)\in\widehat{\mathbb{Z}}$ is the nonzero integer $m_i$.
There are infinitely many cycles and the distinguished primes are
all fresh.  Every $A_i$ therefore has infinitely many nonzero prime
valuations.  This is compatible with finite support at each fixed
modulus, because the exponents of later updates eventually are
divisible by that modulus.

\par\smallskip\noindent\emph{6. The finite obstruction survives
the completed refinement.}\quad
At every finite prime the final coordinate is an actual point of
the original quartic cover: its three ratios
$(t_p-c_i)/a_i^0$ are fourth powers, by the just-proved local
compatibility and the fixed global reductions modulo four.
Proposition~\ref{prop-puncture-joint-quartic} places $\mathbb{Q}(\sqrt2)$
in every actual boundary factor at $c$.
Theorem~\ref{thm-puncture-finite-character-test}, with the
fixed set $S_0$ already checked, says that every such ordinary
old point outside $S_0$ has zero evaluation of $(T-c,2)$.
The rational old point $R$ has zero evaluation there as well.
At primes of $S_0\setminus\{2\}$ we retained $t_p=R$ exactly.
It follows that
\begin{equation}\label{eq-mixed-retained-local-obstruction}
 \operatorname{inv}_p\left(\frac{t_p-c}{R-c},2\right)
 =\begin{cases}1/2,&p=2,\\0,&p\ne2.\end{cases}
\end{equation}
At $2$ the quotient is exactly $5$, and the invariant is the
one in the joint-quartic statement.

If a global class modulo two supplied all the finite new local
classes, choose a rational representative $a$.
The global quaternion class $(a/(R-c),2)$ would have the finite
invariants in \eqref{eq-mixed-retained-local-obstruction}.
Its real invariant is zero regardless of the sign of $a$:
the character of $\mathbb{Q}(\sqrt2)$ is trivial at the real place.
Thus the invariant sum would be $1/2$, contradicting global Brauer
reciprocity \cite[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}.
This proves impossibility even when the prescribed new restrictions
are required only at finite primes.  Any completed new coordinate
would have this impossible reduction modulo two.

Finally, multiplication of $A_2$ by the compatible class of $-1$
gives the notation $-A_2$ in the statement.  Its local value is
$\kappa(1-t_p)$, while that of $A_1$ is $\kappa(t_p)$.
The completed pair is ordinary, its third coordinate is $A_3$,
and all its asserted signs and fixed-coordinate conditions have
been proved.
\end{proof}

\par\medskip\noindent\textbf{A direct stabilizer and local norm proof.}
The following argument computes the mixed common field directly from
the prime-radical action and initializes its local kernels with an
explicit quadratic norm polynomial. It then gives the complete
ray-class construction, local lifts, cofinal tower, and final obstruction.
These calculations provide a second proof of the proposition.

\begin{proof}[Alternative proof of Proposition~\ref{prop-puncture-mixed-refinement}]
We construct covers with mixed exponents and exact maps
between them.  The exponents will be cofinal under
divisibility by all positive integers.
The local coordinate $T$ is retained permanently once
a prime enters a finite controlled set.

\emph{The common abelian field for mixed exponents.}
We first prove the version of Corollary~\ref{cor-puncture-squareclass-field} needed in this
construction.  Let $4\mid n_j$ for $1\le j\le k$ and put
\begin{equation}
 \mathcal E=\mathbb{Q}[Z_1^{\pm1},\ldots,Z_k^{\pm1}]
                         /(Z_j^{n_j}-D_j),\qquad
 N=\operatorname{lcm}_j n_j,\qquad
 K=\mathbb{Q}(\sqrt{D_1},\ldots,\sqrt{D_k}).
 \label{eq-puncture-mixed-refinement-3}
\end{equation}
Assume that $-1$ is outside the squareclass span of
the $D_j$.  We prove that the largest abelian field
contained in every field factor of $\mathcal E$ is
exactly $K$.

Write $D_j=(-1)^{\delta_j}\prod_P P^{w_{jP}}$, using
all positive primes with nonzero valuations in the
finite list of radicands.  Set
\begin{equation}
\begin{aligned}
 F&=\mathbb{Q}(\mu_{2N},\sqrt P:P),\qquad
 L=F(\alpha_P:P),\qquad \alpha_P=P^{1/N}>0,\\
 G&=\operatorname{Gal}(L/\mathbb{Q}),\qquad
 \Gamma=\operatorname{Gal}(F/\mathbb{Q}).
\end{aligned}
 \label{eq-puncture-mixed-refinement-4}
\end{equation}
The established prime-radical calculation in
Proposition~\ref{prop-puncture-character-classifier}, applied with
$4\mid N$ and the full finite set of primes occurring here, gives
\[
 \operatorname{Gal}(L/F)\simeq
       (\mathbb Z/(N/2)\mathbb Z)^{\mathcal P},\qquad
 [G,G]=\operatorname{Gal}(L/F),\qquad L^{\mathrm{ab}}=F.
\]
It also gives the following precise parametrization of the restriction
map $G\twoheadrightarrow\Gamma$. The cyclotomic and quadratic actions
are the actual compatible actions in $F$; they are not independently
assignable when a quadratic subfield already lies in the cyclotomic field.
For $\sigma\in\Gamma$ let $u_\sigma$ be its exponent
on $\mu_{2N}$ and let
$\epsilon_P(\sigma)\in\mathbb{Z}/2$ describe its action on
$\sqrt P$.  Its lifts are exactly the maps
\begin{equation}
 g(\alpha_P)=\zeta_N^{k_P}\alpha_P,\qquad
 k_P\in\mathbb{Z}/N,\qquad
 k_P\equiv\epsilon_P(\sigma)\pmod2 .
 \label{eq-puncture-mixed-refinement-5}
\end{equation}
In particular all choices with the stated parities
are available simultaneously.
The root tuples of $\mathcal E$ in $L$ are
\begin{equation}
 z_j=\zeta_{2n_j}^{\delta_j+2e_j}
             \prod_P\alpha_P^{\,Nw_{jP}/n_j},
                       \qquad e_j\in\mathbb{Z}/n_j.
 \label{eq-puncture-mixed-refinement-6}
\end{equation}
The lift in (\ref{eq-puncture-mixed-refinement-5}) fixes this tuple exactly when
\begin{equation}
 (u_\sigma-1)(\delta_j+2e_j)
                 +2\sum_Pw_{jP}k_P=0\pmod{2n_j}
                                  \quad\text{for every }j.
 \label{eq-puncture-mixed-refinement-7}
\end{equation}
These formulas include the odd parts of all the
possibly different exponents.

Every tuple stabilizer fixes $K$, since
$z_j^{n_j/2}$ is a square root of $D_j$.
Conversely take $\sigma\in\operatorname{Gal}(F/K)$
with $u_\sigma\equiv3\pmod4$ and write
\begin{equation}
 d_j=\gcd(n_j,u_\sigma-1)=2d_{j,o},\qquad
 D_o=\operatorname{lcm}_j d_{j,o}.
 \label{eq-puncture-mixed-refinement-8}
\end{equation}
Here $D_o$ is odd and divides $N$.
Choose each $k_P$ with its prescribed parity and with
$k_P\equiv0\pmod{D_o}$; the Chinese remainder theorem
gives these elements of $\mathbb{Z}/N$.
For each $j$ the integer
\begin{equation}
       \frac{u_\sigma-1}{2}\delta_j+\sum_Pw_{jP}k_P
 \label{eq-puncture-mixed-refinement-9}
\end{equation}
is divisible by $d_{j,o}$, and it is even because
$\sigma$ fixes $\sqrt{D_j}$.
It is therefore divisible by $d_j$.
The linear congruence (\ref{eq-puncture-mixed-refinement-7}), divided by two, has a
solution $e_j$ for each $j$.
Thus $\sigma$ is the image of a tuple stabilizer.

The hypothesis on squareclasses says $i\notin K$.
Choose $\tau\in\operatorname{Gal}(F/K)$ acting nontrivially
on $i$; then $u_\tau\equiv3\pmod4$.
For an arbitrary $\sigma\in\operatorname{Gal}(F/K)$,
either $\sigma$ has this same congruence, or both
$\sigma\tau$ and $\tau$ do.
It follows that the images of all tuple stabilizers
generate exactly $\operatorname{Gal}(F/K)$.
Since every abelian subfield of $L$ lies in $F$,
Galois correspondence proves the asserted common
abelian field:
\begin{equation}
 F^{\langle\operatorname{im}(G_\omega\to\Gamma):
                                  \omega\text{ a root tuple}\rangle}=K .
 \label{eq-puncture-mixed-refinement-10}
\end{equation}
This proves the mixed-exponent assertion for all
$4\mid n_j$, including exponents with odd factors.

\emph{The fixed boundary fields and their initial evaluations.}
Start with the curve $C_0$ of Proposition~\ref{prop-puncture-joint-quartic},
$T-c_i=a_iX_i^4$.  For each boundary $T=c_i$ define
\begin{equation}
 B_i=\mathbb{Q}\left(\sqrt{(c_i-c_j)/a_j}:j\ne i\right).
 \label{eq-puncture-mixed-refinement-11}
\end{equation}
The two radicands in these three fields are
\begin{equation}
 \begin{array}{c|cc}
 i&\multicolumn{2}{c}{(c_i-c_j)/a_j,\quad j\ne i}\\ \hline
 1&17/16&9563/13035\\
 2&17&68587/13035\\
 3&-9563/3472&68587/55552 .
 \end{array}
 \label{eq-puncture-mixed-refinement-12}
\end{equation}
The first two rows consist of positive numbers.
In the last row, the first radicand has an odd
valuation at $73$ and the second at $107$, while
the opposite radicand has valuation zero at
the indicated prime.
Consequently no row has $-1$ in its squareclass span.
The mixed-exponent result will therefore apply to
every boundary field in the construction.

The initial local points are the rational point
$P_0=(R,1,1,1)$, except at two, where we use
\begin{equation}
 P_2=(16/17,2,1/2,r),\qquad
          r^4=4341/869,\quad r\in1+4\mathbb{Z}_2.
 \label{eq-puncture-mixed-refinement-13}
\end{equation}
Here $4341/869\equiv1\pmod{16}$.
For $j\ge2$, the formula
\[
 (1+2^jz)^2=1+2^{j+1}(z+2^{j-1}z^2)
\]
and simple-root Hensel lifting show that squaring maps
$1+2^j\mathbb Z_2$ onto $1+2^{j+1}\mathbb Z_2$.
Twice applying this statement gives the required root $r\in1+4\mathbb Z_2$
\cite[Proposition~7.31, p.~120]{sel-MilneANT}.
For every character $\chi$ of every $B_i$, these
points have the stronger coordinate-root property
\begin{equation}
              (X_i(P_v),\chi)=0
                            \quad\text{in }\operatorname{Br}(\mathbb{Q}_v).
 \label{eq-puncture-mixed-refinement-14}
\end{equation}
At $P_0$ the argument is one.
At two, all four radicands in the first two rows of
(\ref{eq-puncture-mixed-refinement-12}) are squares, since their valuations are
even and their normalized units are one modulo eight.
The last row has even valuations and odd-unit
squareclass representatives; every odd unit is a
norm from $\mathbb{Q}_2(\sqrt r)$ when $r\in1+4\mathbb{Z}_2$.
Explicitly the only nontrivial squareclass of such
an $r$ is five, and
$N(a+(1+\sqrt5)/2)=a^2+a-1$ takes every odd-unit
value by simple-root Hensel lifting: modulo two it equals one, and
its derivative $2a+1$ is odd. If the squareclass of $r$ is trivial,
the Hilbert symbols vanish directly; otherwise the displayed norm
calculation applies to $\mathbb Q_2(\sqrt r)=\mathbb Q_2(\sqrt5)$.
The norm criterion gives $(r,D)=0$ for every odd-unit squareclass $D$;
the quadratic Hilbert symbol is symmetric, so the equivalent root-character
evaluation also vanishes
\cite[III, Theorem~4.4, pp.~113--114]{sel-MilneCFT}.
This proves (\ref{eq-puncture-mixed-refinement-14}), including its individual
vanishing at each place.
At the real point all root coordinates are positive.

\emph{A fixed finite set supporting the obstructing evaluation.}
Choose a finite set $S_*$ of primes containing two,
the coefficient and puncture-denominator primes in
(\ref{eq-puncture-mixed-refinement-1}), all nonzero puncture-difference primes
among $c_1,c_2,c_3,c$, the ramified primes of all
$B_i$, and the finitely many primes required by
Theorem~\ref{thm-puncture-finite-character-test} for $C_0$ and the
new puncture $c$, including its uniform bound and the ramification of
the full new-fiber splitting field.
Include also the ramification of the constant
quaternion $(R-c,2)$.
Prescribe $P_2$ at two and $P_0$ at every other
prime in $S_*$ and at the real place.
For every old local point at any $p\notin S_*$,
the normalized class
\begin{equation}
             \mathcal A=\bigl((T-c)/(R-c),2\bigr)
                                  \in\operatorname{Br}(C_0)
 \label{eq-puncture-mixed-refinement-15}
\end{equation}
has zero evaluation.
This follows directly from the three exhaustive
valuation cases in Theorem~\ref{thm-puncture-finite-character-test}: the character is unramified;
a pole of $T$ has order divisible by four; and
reduction to $T=c$ gives a root tuple whose field
contains $\sqrt2$.  The constant normalization
has zero evaluation outside $S_*$ by its inclusion
in the definition of that set.

\emph{The controlled covers and the refinement map.}
At a stage of the construction the cover has equations
\begin{equation}
 C_j:\quad T-c_i=a_{i,j}X_i^{n_{i,j}},\qquad
          4\mid n_{i,j},\qquad \prod_iX_i\ne0,\quad T\ne c.
 \label{eq-puncture-mixed-refinement-16}
\end{equation}
We maintain a finite set $S_j\supset S_*$.
It contains all coefficient, puncture-difference,
denominator, and exponent primes for the current
cover, and all ramified primes of the fixed $B_i$.
At every $p\in S_j$ retain a point $P_{j,p}$
of (\ref{eq-puncture-mixed-refinement-16}), with all three coordinate-root
evaluations (\ref{eq-puncture-mixed-refinement-14}) zero.
At the real place retain $T=R$ and positive root
coordinates.
At every $p\notin S_j$ there is a local point of
(\ref{eq-puncture-mixed-refinement-16}) with all three root coordinates units.
Except for the two coordinates $X_1,X_2$ at the
initial dyadic point until their first refinements,
all retained root coordinates are units as well.

These assertions hold initially: enlarge $S_0$
as necessary and use the stated points of $C_0$.
At places outside $S_0$, $P_0$ has unit coordinates.
We now prove a step that refines any chosen
coordinate $i$ by any integer $h\ge2$.
Write $n_i=n_{i,j}$ and $a_i'=a_{i,j}$ for this
paragraph.  We will choose $u\in\mathbb{Q}_{>0}$ and use
the exact map
\begin{equation}
 \begin{split}
 C_{j+1}&\longrightarrow C_j,\\
 T&\longmapsto T,\qquad
 X_i=uY_i^h,\qquad X_k=Y_k\ (k\ne i),\\
 n_{i,j+1}&=hn_i,\qquad
 a_{i,j+1}=a_i'u^{n_i},\\
 n_{k,j+1}&=n_{k,j},\qquad
 a_{k,j+1}=a_{k,j}\quad(k\ne i).
 \end{split}
 \label{eq-puncture-mixed-refinement-17}
\end{equation}
The equations verify this map by direct substitution.
In particular $a_{i,j+1}/a_{i,j}$ is an
$n_{i,j}$th power in $\mathbb{Q}^\times$.

All coefficient ratios $a_{i,j}/a_i$ are fourth
powers in $\mathbb{Q}^\times$ by induction.
The boundary radicands at $T=c_i$ are now
$(c_i-c_k)/a_{k,j}$, with exponent $n_{k,j}$ for
$k\ne i$.
Their squareclasses are the fixed squareclasses
in (\ref{eq-puncture-mixed-refinement-12}).
Equations (\ref{eq-puncture-mixed-refinement-3})--(\ref{eq-puncture-mixed-refinement-10}) show that their
common abelian fiber field is exactly the same
field $B_i$ at every stage.
This identifies the boundary characters
used below, without a constancy assertion for
the root functions $X_i$.

\emph{A coefficient-independent bound for the new cover.}
For three mixed exponents $\mathbf{n}=(n_1,n_2,n_3)$
put $D=\prod_i n_i$ and $N=\operatorname{lcm}_i n_i$.
The geometric Kummer cover has degree $D$.
For example, the inertia loop at $c_i$ acts as a
generator in the $i$th root coordinate and trivially
in the other two, so these three cyclic inertia
groups generate their direct product.
The inertia order at infinity is $N$, since its
diagonal element has order $\operatorname{lcm}_i n_i$.
Riemann--Hurwitz and removal of the fiber at $c$
give the exact genus and geometric boundary count
\begin{equation}
 \begin{split}
 2g-2&=-2D+\sum_{i=1}^3D(1-1/n_i)+D(1-1/N),\\
 b&=\sum_{i=1}^3D/n_i+D/N+D .
 \end{split}
 \label{eq-puncture-mixed-refinement-18}
\end{equation}
The last $D$ points are the unramified fiber at $c$.
In particular $2g\le2D+2$ and $b\le5D$.
The explicit bound
\begin{equation}
                       B(\mathbf{n})=(8D+8)^2
 \label{eq-puncture-mixed-refinement-19}
\end{equation}
therefore ensures $p+1-2g\sqrt p-b>0$ for
$p>B(\mathbf{n})$.
At a prime where the coefficients and puncture
differences are units and $p\nmid N$, this is a
good tame reduction with the same geometric cover.
Hasse--Weil supplies an interior residue point,
and its nonzero coordinate derivatives give a
unit-coordinate local point by Hensel lifting.
This is also the special case of Lemma~\ref{lem-mixed-geometry}
with three old punctures and one further excluded fiber.
For the cohomological point-count argument, Grothendieck's trace formula
as recalled by Deligne and Deligne's weight theorem give the trace and
eigenvalue estimates
\cite[(1.5.1), Theorem~(1.6), pp.~275--276]{Deligne1974}.
The ranks of the curve cohomology groups, including rank $2g$ in degree
one, are those of \cite[Proposition~14.2, p.~90]{sel-MilneLEC}.
Their combination is the Hasse--Weil bound used here; see also
\cite[Corollary~7.2.1, p.~206]{ThetaPoonen}.

\emph{The exact local root targets and the ray class.}
Before choosing $u$, enlarge $S_j$ to a finite set
$S$ containing every prime at most the new bound
(\ref{eq-puncture-mixed-refinement-19}), every prime divisor of the new
exponents, every prime at most $j+1$, and the
ramified primes of the splitting field of the
boundary fiber at $T=c_i$.
Retain the previously chosen points at $S_j$.
At a new prime in $S\setminus S_j$ choose an old
unit-coordinate local point, which exists by
the stage invariant.  All the $B_k$ are
unramified there, so every symbol
$(X_k,\chi)$ is zero: the reciprocity image of a
unit acts trivially in an unramified extension.
Thus every newly retained point satisfies
(\ref{eq-puncture-mixed-refinement-14}) as well.
All these points avoid $T=c$ by (\ref{eq-puncture-mixed-refinement-16}).

Let $x_p=X_i(P_{j,p})$ for $p\in S$ and let
$x_\infty>0$ be the real root coordinate.
Set
\begin{equation}
       d=\prod_{p\in S}p^{v_p(x_p)}>0,\qquad
       v_p^*=x_p/d\in\mathbb{Z}_p^\times .
 \label{eq-puncture-mixed-refinement-20}
\end{equation}
Choose integers $M_p>2v_p(h)+4$, enlarging them
to contain the conductors of all characters of
$B_i$ in
$M=\prod_{p\in S}p^{M_p}$.
Set $\mathcal R=\mathbb{Q}(\mu_M)\supset B_i$ and choose
the exact CRT class
\begin{equation}
 \rho\in(\mathbb{Z}/M)^\times,\qquad
             \rho\equiv v_p^*\pmod {p^{M_p}}\quad(p\in S).
 \label{eq-puncture-mixed-refinement-21}
\end{equation}
For every $\chi\in\operatorname{Hom}
(\operatorname{Gal}(B_i/\mathbb{Q}),\mathbb{Q}/\mathbb{Z})$,
the invariant gives
$\chi(\operatorname{rec}_p x_p)=0$ at each
$p\in S$ and also at the real place.
Global reciprocity for the principal idele $d$
has zero contributions outside $S$, since $d$
is a unit and $B_i$ is unramified there.
The quotient $x_\infty/d$ is positive.
Subtracting this principal-idele identity gives
\begin{equation}
 \sum_{p\in S}\chi(\operatorname{rec}_p v_p^*)=0.
 \label{eq-puncture-mixed-refinement-22}
\end{equation}
With arithmetic Frobenius on unramified
uniformizers, the product of these local unit
reciprocity maps on $\mathcal R$ is $\rho^{-1}$,
as in Theorem~\ref{thm-puncture-finite-character-test}.
Hence (\ref{eq-puncture-mixed-refinement-22}) proves the exact condition
\begin{equation}
                         \rho|_{B_i}=1.
 \label{eq-puncture-mixed-refinement-23}
\end{equation}
The argument uses the individual vanishing of
symbols in the old root $X_i$, established in
(\ref{eq-puncture-mixed-refinement-14}); it does not replace that root by its
even power $T-c_i$.

\emph{Producing the rational coefficient.}
The finite boundary algebra for $X_i=0$ on
$C_j$ is
\begin{equation}
 \mathcal E_i=
 \mathbb{Q}[Z_k^{\pm1}:k\ne i]/
       (Z_k^{n_{k,j}}-(c_i-c_k)/a_{k,j}:k\ne i).
 \label{eq-puncture-mixed-refinement-24}
\end{equation}
Indeed, at this boundary the other coordinate
derivatives are nonzero and $X_i$ itself is a
local parameter; its residue fields are exactly
the field factors of (\ref{eq-puncture-mixed-refinement-24}).
Let $L_i$ be its splitting field,
$G_i=\operatorname{Gal}(L_i\mathcal R/\mathbb{Q})$,
$\Omega_i$ its root-tuple set, and
$\pi:G_i\to\operatorname{Gal}(\mathcal R/\mathbb{Q})$
the restriction map.
The stabilizers have
\begin{equation}
 \mathcal R^{\langle\pi((G_i)_\omega):
                                      \omega\in\Omega_i\rangle}
  =\mathcal R\cap\bigcap_{\omega\in\Omega_i}\mathbb{Q}(\omega)
  =B_i .
 \label{eq-puncture-mixed-refinement-25}
\end{equation}
The last equality follows from (\ref{eq-puncture-mixed-refinement-10}), since
the intersection within $\mathcal R$ is abelian
and $B_i\subset\mathcal R$.
Together with (\ref{eq-puncture-mixed-refinement-23}) this expresses $\rho$ as
a finite product $\gamma_1\cdots\gamma_t$,
where each $\gamma_l$ is the image of an actual
root-tuple stabilizer.

Chebotarev supplies distinct primes $q_l$
outside $S$ with these Frobenius restrictions
and with a fixed root tuple on the boundary.
They can exceed any prescribed bound.
Choose one further distinct prime $q_*$ splitting
completely in $L_i\mathcal R$.
Then
\begin{equation}
          u=d\,q_*\prod_{l=1}^tq_l>0,\qquad
          u/x_p\in1+p^{M_p}\mathbb{Z}_p\ (p\in S),
          \qquad v_{q_*}(u)=1.
 \label{eq-puncture-mixed-refinement-26}
\end{equation}
The same valuation-one property holds at each
of the other fresh primes.
The existence assertion is the finite-conjugacy-class
form of Chebotarev
\cite[Theorem~8.31, p.~147]{sel-MilneANT}.
The construction uses a product of stabilizer
images; no single-prime realization of a
generated subgroup is assumed.

\emph{All local points after this exact refinement.}
For $p\in S$ keep $T$ and every other old root
coordinate exactly.
By (\ref{eq-puncture-mixed-refinement-26}) and Hensel's lemma there is a root
\begin{equation}
                    Y_i=(x_p/u)^{1/h}\in1+p^3\mathbb{Z}_p .
 \label{eq-puncture-mixed-refinement-27}
\end{equation}
More precisely, the polynomial $Y^h-x_p/u$
at $Y=1$ has error valuation at least $M_p$
and derivative valuation $v_p(h)$;
the inequality $M_p>2v_p(h)+4$ gives a root
with $v_p(Y_i-1)\ge M_p-2v_p(h)>4$.
This is Newton lifting in \cite[Theorem~7.32, pp.~120--121]{sel-MilneANT}.
Every element of $1+p^3\mathbb{Z}_p$ is a square in
$\mathbb{Q}_p$, including $p=2$.
Consequently every quadratic character of
$B_i$ vanishes on $Y_i$.
The other root coordinates and the fixed
fields $B_k$ are unchanged, so all three
symbol-zero invariants persist.
The new root is a unit.
At the real place use the positive $h$th root
and retain $T=R$.

At a fresh coefficient prime
$q\in\{q_*,q_1,\ldots,q_t\}$, the boundary
fixed point gives nonzero residue roots for
(\ref{eq-puncture-mixed-refinement-24}).
Take
\begin{equation}
                       Y_i=1,\qquad
                       T=c_i+a_{i,j}u^{n_{i,j}} .
 \label{eq-puncture-mixed-refinement-28}
\end{equation}
All old coefficients and puncture differences
are units at $q$, and $v_q(u)=1$.
The equations for $Y_k$, $k\ne i$, reduce to
the nonzero boundary roots.
Since $q$ does not divide any exponent, the
derivatives are units and each residue root
lifts independently.
All three new root coordinates are units.
Also $T\ne c$ and $T\ne c_k$ for every $k$:
the differences $c_i-c$ and $c_i-c_k$ are units
whereas $T-c_i$ has positive valuation.
All fixed $B_k$ are unramified at $q$, so every
new coordinate-root symbol is zero.
Retain this point permanently and add $q$ to
the controlled set.

At every prime outside $S$ and these fresh
primes, all new coefficients, exponent factors,
and differences are units.
The prime exceeds the new bound (\ref{eq-puncture-mixed-refinement-19}).
That bound supplies a local point with unit
coordinates avoiding $T=c$.
This establishes the outside-set invariant
for the next stage.
Taking $S_{j+1}$ to be $S$ together with all
fresh primes proves every part of the
induction.
In particular the two initially nonunit roots
at two become units on their first respective
refinements and remain units thereafter.

\emph{Cofinality and the completed classes.}
Apply this step in cycles indexed by
$h=2,3,4,\ldots$.
In cycle $h$, refine coordinates $1,2,3$ in
that order, each by the same factor $h$.
After completing that cycle their common
exponent is
\begin{equation}
                              n_1=n_2=n_3=4h! .
 \label{eq-puncture-mixed-refinement-29}
\end{equation}
Thus for every positive integer $m$ all later
exponents are divisible by $m$.
At each individual step (\ref{eq-puncture-mixed-refinement-17}) preserves the
old coefficient modulo its old exponent.
Consequently, for each $i$, the coefficient
classes determine a compatible element of
the full completion:
\begin{equation}
       A_i\bmod m=[a_{i,j}]\in\mathbb{Q}^\times/\mathbb{Q}^{\times m}
          \quad\text{at any sufficiently late stage }j .
 \label{eq-puncture-mixed-refinement-30}
\end{equation}
This is well defined by the displayed power
identity in (\ref{eq-puncture-mixed-refinement-17}); (\ref{eq-puncture-mixed-refinement-29}) proves
cofinality for every modulus, not only for
powers of two.
At modulus four the value is $[a_i]$.

Every fixed finite prime belongs to $S_j$
eventually, by the explicit inclusion of
primes at most $j+1$.
After that time its value $T=t_p$ is retained
exactly by every map (\ref{eq-puncture-mixed-refinement-17}).
For every modulus $m$, at a sufficiently
late stage its local equations give
\begin{equation}
       t_p-c_i=a_{i,j}X_{i,j,p}^{n_{i,j}}
             \quad\Longrightarrow\quad
       [t_p-c_i]=[a_{i,j}]
                              \text{ in }\mathbb{Q}_p^\times/\mathbb{Q}_p^{\times m}.
 \label{eq-puncture-mixed-refinement-31}
\end{equation}
Taking all moduli proves the full local
completion equality in (\ref{eq-puncture-mixed-refinement-2}).
It also proves that every local value is one
ordinary nonzero number: no convergence
assertion for a varying local coordinate is
needed.
The retained points at $S_*$ give $t_2=16/17$
and $t_p=R$ for $p\in S_*\setminus\{2\}$.
The positive real lifts give the stated
ordinary real coordinate and signs.

Each time coordinate $i$ is refined, the
extra prime $q_*$ in (\ref{eq-puncture-mixed-refinement-26}) has
\begin{equation}
       v_{q_*}(a_{i,j+1})=n_{i,j}>0,\qquad
       v_{q_*}(a_{k,j+1})=0\quad(k\ne i).
 \label{eq-puncture-mixed-refinement-32}
\end{equation}
It is controlled immediately with all root
coordinates units.
At every subsequent refinement the rational
factor $u$ has valuation zero there, by
(\ref{eq-puncture-mixed-refinement-20}) and (\ref{eq-puncture-mixed-refinement-26}).
Thus these exact integer valuations persist
in the completed classes.
There are infinitely many distinct such
primes for each coordinate, proving the
infinite-support assertion and excluding
equality with any rational coordinate class.

\emph{The obstruction to the new completed coordinate.}
The compatible maps to $C_0$ show that the
local point with coordinate $t_p$ is a point of the old quartic cover at
every prime.
At the primes in $S_*$ its normalized
evaluation (\ref{eq-puncture-mixed-refinement-15}) is zero except at two,
where it is $1/2$ by Proposition~\ref{prop-puncture-joint-quartic}.
At every prime outside $S_*$ it is zero by
the proved outside-set calculation following
(\ref{eq-puncture-mixed-refinement-15}), regardless of the local point
chosen in the induction.
At the real place the quaternion with
second entry two is always split.

Suppose a global completed class for
$t_p-c$ existed and represent its reduction
modulo two by $b\in\mathbb{Q}^\times$.
The quaternion algebra
\begin{equation}
                         (b/(R-c),2)
                                   \in\operatorname{Br}(\mathbb{Q})
 \label{eq-puncture-mixed-refinement-33}
\end{equation}
would have these same local invariants.
Their sum is $1/2$, contradicting global
Brauer reciprocity
\cite[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}; equivalently use
\cite[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}.
This excludes the global squareclass and therefore the completed class.
Multiplying $A_2$ by the compatible class of $-1$ gives the stated
completed pair $(A_1,-A_2)$ with local values $(t_p,1-t_p)$, while
$A_3$ is its third old coordinate. All assertions of the proposition follow.
\end{proof}

\section{Ordinary compact families and additional-coordinate obstructions}
\subsection{Fixed ordinary centers and two new-coordinate failures}
We use the finite-character criterion
(Theorem~\ref{thm-puncture-finite-character-test}), the common-stabilizers
description (Lemma~\ref{lem-puncture-common-stabilizers}), the squareclass
range (Corollary~\ref{cor-puncture-squareclass-field}), the harmonic
local-constancy theorem (Theorem~\ref{thm-puncture-local-constancy}), and
the completed-image criterion (Proposition~\ref{prop-puncture-completion-image}).
Theorem~\ref{thm-sel-512} will supply the precise finite detector and
its exclusion; the families and harmonic local initialization required
here are constructed below.
Here ordinary means that all finite localizations come from the stated
ordinary centers and the real signs match the specified real center,
as in Theorem~\ref{thm-ordinary-punctures}.

We use the following human foundational results at the stated scope.
Local reciprocity is normalized by arithmetic Frobenius; its action on
cyclotomic units is as in Milne's Example~I.3.13, and its pairing with a
character is Proposition~III.3.6 \citep[pp.~44,109]{sel-MilneCFT}.
Global reciprocity and its Hilbert product formula are Theorem~V.5.3 and
Example~V.5.4 \citep[pp.~178--179]{sel-MilneCFT}.
Chebotarev is used for arbitrary finite Galois extensions, with a specified
conjugacy class, as in Theorem~V.3.23 \citep[p.~164]{sel-MilneCFT}.
The simple-root Hensel lemma and its Newton variant are
\citep[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT}.
The curve estimate is
\citep[Corollary~7.2.1, p.~206]{ThetaPoonen}, and the tame
Riemann--Hurwitz formula is \citep[Section~53.12, especially
Lemmas~53.12.2 and 53.12.4]{sel-Stacks}.

Write $(u,v)_p\in\{1,-1\}$ for the quadratic Hilbert symbol; its invariant
is $0$ or $1/2$ respectively.  For odd $p$, writing $u=p^e u_0$ and
$v=p^f v_0$ with unit parts gives
\begin{equation}\label{eq-puncture-c3-hilbert}
 (u,v)_p=(-1)^{ef(p-1)/2}
 \left(\frac{\overline u_0}{p}\right)^f
 \left(\frac{\overline v_0}{p}\right)^e.
\end{equation}
Indeed, unit--unit symbols are trivial, a unit paired with $p$ is its
residue quadratic character, and $(p,p)_p=(p,-1)_p$; bilinearity proves
the formula.  At $2$ the only nontrivial evaluations needed for the
initialization have second entry congruent to $5$ modulo $8$.  That
quadratic extension is unramified, so the symbol is $(-1)^{v_2(u)}$.

\paragraph{Refinement with freely chosen root signs.}
\label{par-puncture-c3-sign-refinement}
Consider the mixed cover
\begin{equation}\label{eq-puncture-c3-mixed-cover}
 T-c_i=a_iX_i^{n_i}\quad(1\leq i\leq k),\qquad
 \prod_iX_i\ne0,\qquad 4\mid n_i,
\end{equation}
where the $c_i$ are distinct rational numbers.  Put
$D=\prod_i n_i$ and $L_0=\operatorname{lcm}_i(n_i)$.
Lemma~\ref{lem-mixed-geometry} gives geometric connectedness and
the following exact consequences for genus and old boundary size:
\begin{align}
 2g-2&=-2D+\sum_iD(1-1/n_i)+D(1-1/L_0),\label{eq-puncture-c3-genus}\\
 b_C&=\sum_iD/n_i+D/L_0,\qquad
 2g+b_C=(k-1)D+2.\label{eq-puncture-c3-boundary}
\end{align}
If $e$ additional ordinary values of $T$ are excluded, that lemma
supplies a point with unit root coordinates at every good prime
\begin{equation}\label{eq-puncture-c3-good-bound}
                 p>\bigl((k-1+e)D+4\bigr)^2.
\end{equation}
Here a good prime has integral pairwise distinct punctures and excluded
values, unit coefficients, and residue characteristic prime to every
exponent.  These are exactly the reduction hypotheses of the lemma.

Fix an index $i$ and an even integer $m$.  At the boundary $X_i=0$ put
\[
 D_{ij}=(c_i-c_j)/a_j\quad(j\ne i),\qquad
 K_i=\Q(\sqrt{D_{ij}}:j\ne i).
\]
Assume that $[-1]$ is outside the squareclass span of the $D_{ij}$,
that the old cover is everywhere locally soluble at ordinary points,
and that a finite collection of ordinary centers avoiding the extra
excluded values is to be retained.  Enlarge its finite place set to
include the bad primes and the bound for the proposed new exponents.
If sign changes of $X_i$ at these places and infinity generate
$\operatorname{Gal}(K_i/\Q)$ under reciprocity, there is a refinement
\begin{equation}\label{eq-puncture-c3-refinement-map}
 a_i'=a_i d_1^{n_i},\qquad n_i'=mn_i,
                         \qquad X_i=d_1Z_i^m
\end{equation}
that preserves all centers, is everywhere locally soluble, and has
fresh primes of valuation $n_i$ in its $i$th coefficient and zero
valuation in the other coefficients.  All extra excluded values remain
avoided.  At fresh coefficient primes all new root coordinates can be
chosen to be units, with the center near $c_i$.

\begin{proof}[Proof of the sign-control assertion]
First the full common abelian field of the actual mixed boundary fiber
is $K_i$.  Take $N$ divisible by every $n_j$ for $j\ne i$.
Every uniform $N$th-root tuple maps by powers to a mixed tuple, and its
field contains that mixed tuple's field.  Hence the mixed common field
lies in the common field of all uniform tuples.  By
Corollary~\ref{cor-puncture-squareclass-field} and the exclusion of
$[-1]$, the latter is $K_i$.  Conversely every mixed tuple field
contains each square root $X_j^{n_j/2}$ of $D_{ij}$, so contains $K_i$.
This proves equality for all actual factors and all mixed vectors used.

Choose ordinary old points above the required centers and write
$h_v=X_i(P_v)$.  Replace selected $h_v$ by $-h_v$ so that their
reciprocity product in $K_i$ is $1$.  This is possible by the stated
surjectivity of the sign changes.  Since $n_i$ is even, no center or
other root coordinate changes.  Now apply
Lemma~\ref{lem-mixed-single-refinement} with these actual old points
and new-root centers $1$, taking sufficiently small unit neighborhoods
and the positive real component.  Its complete boundary obstruction
has just been made zero.  The lemma proves every lifting, local
solubility, extra-fiber avoidance and fresh-support assertion in
\eqref{eq-puncture-c3-refinement-map}.

For use in the binary construction, one may append arbitrarily many
different completely split primes in the ray-field compositum of
Lemma~\ref{lem-mixed-prime-approximation}.  Each is congruent to $1$
at the prescribed precision and so changes no local power class.
At each appended prime the refined point has $Z_i=1$ and
$T=c_i+a_i d_1^{n_i}$; the other roots are the boundary Hensel lifts
from Lemma~\ref{lem-mixed-single-refinement}.  Thus its coefficient
valuation is the same positive integer $n_i$.  This proves the optional
multiple-private-prime form used below without repeating the general
approximation or geometric proofs.
\end{proof}

The sign changes here concern root coordinates that are free choices;
they retain the exact center.  The finite augmentation assertion below
will retain every prescribed old root coordinate as well.

\paragraph{The two exact sign-control tables.}

Only the following two initial profiles are needed:
\begin{equation}\label{eq-puncture-c3-initial-profiles}
 \begin{array}{c|c|c}
 \text{profile}&(c_i)_i&(a_i)_i\\\hline
 \text{tripod source}&(0,1)&(3/4,-1/4)\\
 \text{harmonic source}&(0,1,h)&
 (529/382,147/382,(13Q_0)^2/191).
 \end{array}
\end{equation}
Every refinement multiplies a coefficient by a fourth power, so the
squareclasses in the following tables remain unchanged at every stage.
For the tripod source, $K_0=\Q$ and $K_1=\Q(\sqrt3)$.
Changing the sign of $X_1$ at $3$ gives the nontrivial element of
$\operatorname{Gal}(K_1/\Q)$, since $(-1,3)_3=-1$.

For the harmonic source the boundary squareclasses and useful bases are
\begin{equation}\label{eq-puncture-c3-harmonic-boundaries}
 \begin{array}{c|c|c|c}
 i&[D_{ij}]_{j\ne i}&\text{basis of }K_i&
 \text{places giving the coordinate vectors}\\\hline
 0&(-1146,-382)&(-382,3)&(\infty,3)\\
 1&(382,382)&(382)&(191)\\
 h&(191,-573)&(191,-3)&(191,\infty).
 \end{array}
\end{equation}
Here a basis lists quadratic radicands, and a coordinate vector is $1$
precisely where $(-1,D)_v=-1$.  In the two rows of rank two the listed
places give $(1,0)$ and $(0,1)$; the middle row gives $(1)$.
For example, $191\equiv3\pmod4$ gives $(-1,191)_{191}=-1$;
the real symbol detects exactly the negative radicand.  Formula
\eqref{eq-puncture-c3-hilbert} verifies the other entries.
The finite squareclass spans are respectively
\[
 \{1,-382,3,-1146\},\quad\{1,382\},\quad
 \{1,191,-3,-573\};
\]
none contains $-1$.  Thus every hypothesis of
the sign-control assertion holds, with the same reserved sign-control
places throughout.  A second, independent program reproduces these computations.

\paragraph{The diagonal construction, support, and compactness.}

We record the infinite construction carefully because finite local
solubility by itself would not construct fixed completed local data.
Start with an everywhere locally soluble quartic profile and an
ordinary real center as in \eqref{eq-puncture-c3-initial-profiles}.  At each
round refine every coordinate once using the even multiplier
\[
 m_j=2(j+2)!,\qquad j=0,1,\ldots.
\]
All exponents at the end of a given round are the same and depend only
on the round, not on any choices.  Their values are eventually divisible
by every positive integer.

At every step retain a finite protected set of physical primes and
their exact ordinary centers $T_p$.  Include the sign-control places
from the outset.  Enlarge the set before refinement to include the new
bound, all coefficient supports, all exponent primes, puncture
denominators and all nonzero differences among old and additional
forbidden values, the relevant fiber ramification, and the
next prime in a fixed enumeration of rational primes.  At a newly
protected prime choose a point on the current cover with the required
open conditions.  The existence of such points is an induction
invariant, established in the two applications below.  Once a center
is protected, every later refinement retains its exact value.
The real center is retained from the beginning.

At each coordinate refinement introduce a fresh private prime as in
the sign-control assertion, and protect its newly chosen center
immediately.  When two branches are required, use the optional
completely split primes in that lemma as follows.  Choose two distinct
fresh primes $q_0,q_1$, larger than the new bound and outside the support
of the coefficient already constructed.  Both split in the relevant
compositum $LE$ and are congruent to $1$ modulo its modulus.  The two
children multiply that coefficient by $q_0^{n_i}$ and $q_1^{n_i}$,
respectively.  In each child protect \emph{both} primes.  At the selected
prime use the point near $c_i$; at the unselected prime the curve has
good reduction and the bound supplies a point with all old coordinates
units.  Thus the final $i$th completed valuation at the coding prime
is $n_i$ in one child and $0$ in the other.  Later coefficient choices
avoid both primes except for the forced unit adjustments at protected
places.  This construction can be performed at every node of the
binary tree, breadth first; each stage requires only finitely many
choices and excludes only finitely many primes.

Here are the four limiting arguments in full.  If a coefficient has
current exponent $n_i$, its update multiplies it by an $n_i$th power.
For a fixed positive integer $N$, all later updates are therefore
$N$th powers once every $n_i$ is divisible by $N$.  The rational
coefficient classes stabilize in $\Q^\times/\Q^{\times N}$ and are
compatible as $N$ varies.  They define completed coordinates $U_i$.

For a fixed physical prime $p$, after $p$ has been protected the value
$T_p$ lies on every subsequent cover.  Hence, at every $N$, the limiting
coefficient class localizes to $[T_p-c_i]_N$.  Thus
\begin{equation}\label{eq-puncture-c3-limit-localization}
 (U_i)_p=\kappa_p(T_p-c_i)
\end{equation}
with this one fixed ordinary center, at all finite exponents
simultaneously.  In particular all completed valuations are ordinary
integers.  The coefficient valuations actually stabilize to these
integers: at the first refinement of coordinate $i$ after protection,
\[
 v_p(a_i d_1^{n_i})=v_p(a_i)+n_iv_p(X_i(P_p))=v_p(T_p-c_i).
\]
At all later refinements of that coordinate the old root is a unit,
so no further valuation change occurs.

Each coordinate has infinitely many distinct private primes.  At such
a prime its ordinary valuation is the positive old exponent $n_i$,
and all the other coordinates have valuation zero.  This proves both
infinite support and the stronger assertion about private support.
These primes can be kept disjoint from all separately designated
escaping or exceptional primes.

Finally, after a fixed number of rounds, every coefficient class
modulo $N$ is determined by the finite binary prefix.  This proves
continuity from $\{0,1\}^{\mathbb N}$ to the inverse limit of the
discrete power quotients.  Two sequences that first diverge at one node
have different completed valuations at that node's coding prime,
so the map is injective.  The domain is compact and the target
Hausdorff; the continuous injection is a homeomorphism onto its
compact image.  The image has cardinality exactly the continuum.
The same argument applies after the harmonic pushforward below,
because we code in coordinate $0$ and its private valuations remain
visible in the first pushed coordinate.

\begin{theorem}[An ordinary tripod pair with escaping new valuations]\leavevmode\clubpenalty=10000\relax\label{thm-puncture-tripod-escaping}\ignorespaces
Here completion is the inverse limit over positive exponents of multiplicative groups modulo powers, and $\kappa_p$ is the natural local Kummer map. There is an ordinary completed unit-equation pair
\((A,B)\in\widehat{\Q^\times}^{\,2}\), with both valuation
vectors infinitely supported, whose local centers
\(x_p\in\Q_p\setminus\{0,1,-8\}\) satisfy
\begin{equation}
             A_p=\kappa_p(x_p),\qquad
             B_p=\kappa_p(1-x_p).
\end{equation}
Its classes modulo four are \((3/4,1/4)\), and its real
ordinary center is \(3/4\).
For the new puncture \(-8\), every finite common-character
obstruction is zero, and at every finite exponent every
finite collection of old root-coordinate points above the fixed
centers \(x_p\), and above \(3/4\) at the real place when prescribed,
lifts to an everywhere locally soluble augmented Kummer cover.
Nevertheless no rational squareclass, and hence no
completed global class, has local values \(x_p+8\) at
all finite places. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT}; \citet[V, Theorem~5.3 and Example~5.4, pp.~178--179]{sel-MilneCFT}; \citet[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}.} \begin{proof}[Proof of Theorem~\ref{thm-puncture-tripod-escaping}]
Start with $T_\infty=3/4$, punctures $0,1$, and coefficients
$(a_0,a_1)=(3/4,-1/4)$, with both exponents $4$.
The rational point $T=3/4$, $X_0=X_1=1$ initializes local solubility
at every place.  Forbid the additional value $T=-8$.
At the finite places initially requiring protection choose this same
ordinary center.  The preceding refinement construction applies by
the tripod sign-control table.  Good primes have ordinary points
avoiding $-8$ by \eqref{eq-puncture-c3-good-bound}; every fresh coefficient
prime has its point near $0$ or $1$, so also avoids $-8$ after the
finite difference primes have been included in the bad set.

After each round choose another fresh prime $q$, outside every
protected or support set and above the current bound, that splits
completely in the splitting field of the current fiber over $T=-8$.
Chebotarev gives such a prime.  All fiber roots are then units over
$\Q_q$.  Simple-root Hensel lifting gives an old point with the
\emph{exact} center
\begin{equation}\label{eq-puncture-c3-escaping-centre}
 T_q=-8+q.
\end{equation}
Protect this center forever.  The old coordinates are units at $q$,
whereas $v_q(T_q+8)=1$.  This operation is compatible with all subsequent
refinements because the protected center is retained by their local
power prescriptions.  It supplies infinitely many distinct primes
with that valuation.  Define
\[
 A=U_0,\qquad B=-U_1,\qquad x_p=T_p.
\]
Equation~\eqref{eq-puncture-c3-limit-localization} proves the ordinary unit
equation at every finite place.  The real center remains $3/4$,
the fourth-power classes remain $(3/4,1/4)$, and both coordinates
have infinitely many nonzero ordinary integer valuations.

It remains to prove the entire finite lifting assertion, including
actual old root-coordinate points.  First let $4\mid N$, and choose
rational representatives $A_N,B_N$ of the completed classes.  The old
uniform cover is
\[
 T=A_NX_0^N,\qquad T-1=-B_NX_1^N.
\]
It has ordinary local points at the fixed centers at every place.
At the new puncture $c=-8$, the boundary radicands are
\[
 D_0=-8/A_N,\qquad D_1=9/B_N,\qquad
 [D_0]_2=[-6]_2,\quad[D_1]_2=1.
\]
Since $[-1]$ is outside their squareclass span, the established
squareclass-field corollary gives
\begin{equation}\label{eq-puncture-c3-escaping-common-field}
 B_{N,-8}=\Q(\sqrt{-6}).
\end{equation}
There is a direct identity valid at \emph{every} local place, including
$2$.  Put $a_0=A_N$, $a_1=-B_N$, and $c_0=0,c_1=1$.
For either index, an old point satisfies
\[
 T+8=a_i(X_i^N-D_i),\qquad
 X_i^N-D_i=\operatorname{Nm}_{\Q_v(\sqrt{D_i})/\Q_v}
                   (X_i^{N/2}+\sqrt{D_i}).
\]
The same formula is interpreted in the split quadratic algebra when
$D_i$ is a square.  Away from $T=-8$ its norm is nonzero.  Therefore
\begin{equation}\label{eq-puncture-c3-norm-constancy}
 (T+8,D_i)_v=(a_i,D_i)_v.
\end{equation}
The right side is the localization of one rational quaternion class,
so its global invariant sum is zero.  The quadratic characters of
the field in \eqref{eq-puncture-c3-escaping-common-field} are generated by
these radicands.  Every finite common-character obstruction is thus
zero.  This argument establishes the required dyadic assertion
directly and does not invoke the harmonic-only dyadic clause of a
different local-constancy theorem.

Prescribe any finite collection of old root-coordinate points at the
fixed centers for this exponent $N$, together with real points at
$3/4$ if desired.  Enlarge the finite set in the established
finite-character criterion to include their places, and select old
points at the remaining places in that finite set.  Equation
\eqref{eq-puncture-c3-norm-constancy} proves that its obstruction is zero.
The criterion supplies a rational new coefficient and an everywhere
locally soluble augmented cover.  Its actual forgetful map retains
$T$ and every prescribed old root coordinate.

For an arbitrary positive exponent $n$, choose $M$ divisible by $4n$.
Compatible rational representatives give a power map from the old
$M$-cover to the old $n$-cover after rational rescaling of root
coordinates.  Hence the common field at $n$ is contained in the
common field at $M$.  If $n$ is odd, choose all fiber roots real;
their field is real, whereas $\Q(\sqrt{-6})$ is imaginary.  The common
field at $n$ is therefore $\Q$.  If $n$ is even, every root-tuple field
already contains the quadratic radicands, so its common field is
$\Q(\sqrt{-6})$, and the same norm calculation with exponent $n$
proves zero total evaluation.  This covers all finite common
characters, including at exponents not divisible by four.
More explicitly for the lifting assertion, at each of the finitely
many prescribed centers choose \emph{some} old $M$-point; it exists
because the completed old coordinates have that center.  Apply the
already proved $M$-level augmentation to these points.  If its new
coefficient is $e$, then $(x_p+8)/e$ is an $M$th power at every
prescribed place and therefore an $n$th power.  Append such an $n$th
root to each of the originally prescribed $n$-points.  This leaves
all their old root coordinates unchanged, even if a particular
prescribed $n$-point did not itself lift to the old $M$-cover.
Projecting the everywhere locally soluble $M$-augmentation proves
local solubility of this $n$-augmentation everywhere.  The same
reasoning handles any number of old root choices at one fixed center
and the real prescription.

Finally, \eqref{eq-puncture-c3-escaping-centre} gives infinitely many odd
valuations of $x_p+8$.  A rational squareclass has odd valuation at
only finitely many primes.  Thus no rational squareclass has these
finite localizations, and the exponent-$2$ projection rules out a
completed new coordinate.  In the terminology of the completed-image
proposition the restricted-product condition already fails modulo
$2$.  There is no conflict with finite common-character vanishing:
the escaping primes split in the common quadratic field, and in
any case \eqref{eq-puncture-c3-norm-constancy} makes every such character
evaluation finitely supported.  This proves every clause of the main
theorem.
\end{proof}

\begin{proof}[Alternative proof of Theorem~\ref{thm-puncture-tripod-escaping}]
\emph{Two local estimates.}
For an integer $h\ge1$, if $w\in1+p^K\Z_p$ and $K>2v_p(h)$,
Newton--Hensel at one
gives a root $z^h=w$ with
\begin{equation}\label{eq-puncture-direct-root-depth}
                     v_p(z-1)\ge K-2v_p(h).
\end{equation}
We use this weaker sufficient depth estimate throughout
\citep[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT}.

For $m\ge2$ put
\begin{equation}\label{eq-puncture-direct-prime-bound}
                            H(m)=(8m^3+8)^2.
\end{equation}
If $p>H(m)$, $p\nmid6m$ and $a,b\in\Z_p^\times$, there is
an integer center $x_p$ such that
\begin{equation}\label{eq-puncture-direct-generic-centre}
 \frac{x_p}{a},\ \frac{1-x_p}{b}\in(\Z_p^\times)^m,
                    \qquad x_p+8\in\Z_p^\times.
\end{equation}
Here is the precise point-count specialization.  Normalize the
cover $t=aX^m$, $1-t=bY^m$ directly over $\F_p$.  The two
radicands are geometrically independent, by their valuations
at zero and one.  Its degree is $m^2$, its three branch indices
at $0,1,\infty$ are $m$, and its genus is
$g=(m-1)(m-2)/2$.  Removing these three fibers and the additional
fiber at $-8$ removes at most $b_{\mathrm{rem}}=3m+m^2$
geometric points.
The point-bound argument of
Lemma~\ref{lem-mixed-geometry} applies over the
residue field, with
\[
                    2g+b_{\mathrm{rem}}+2=2m^2+4<8m^3+8.
\]
Thus $p+1-2g\sqrt p-b_{\mathrm{rem}}>0$, and an interior residue
point exists.
Choose any integer lift of its $t$-coordinate and hold this
center fixed.  The two root derivatives are units, so their
Hensel lifts give \eqref{eq-puncture-direct-generic-centre}.
This argument requires no choice of a characteristic-zero
proper model with good reduction.

\emph{The induction parameters and initial state.}
For $j\ge0$ set
\begin{equation}\label{eq-puncture-direct-depth-parameters}
 \begin{gathered}
 n_j=2(j+2)!,\qquad m_j=2n_j=4(j+2)!,\qquad
 D_j=\varphi(2m_j)m_j^2,\qquad H_j=H(m_j),\\
 K_j(p)=j+4+2v_p(m_j)+2v_p(D_{j+1}).
 \end{gathered}
\end{equation}
In particular $m_{j+1}=(j+3)m_j$, and every prime dividing
$2m_{j+1}$ is at most $j+3$.
We construct positive rational coefficients $a_j,b_j$, finite
controlled sets $P_j$, and rational centers $x_p$ that are
never changed after their introduction.  The set $P_j$ contains
all primes at most $H_j$, all coefficient support, and all
previously chosen special primes.  Its local conditions are
\begin{equation}\label{eq-puncture-direct-stage-roots}
 \frac{x_p}{a_j},\ \frac{1-x_p}{b_j}
                       \in(\Z_p^\times)^{m_j}
                       \quad(p\in P_j),
\end{equation}
and, at $p\le j+3$, both ratios also belong to
$1+p^{K_j(p)}\Z_p$.  Every center avoids $0,1,-8$.
Each transition will give each coefficient one new private
prime of exponent $n_j$, as well as a distinct prime reserved
for the new-coordinate obstruction.

Initially take
\begin{equation}\label{eq-puncture-direct-initial-state}
 a_0=\frac34,\qquad b_0=\frac14,\qquad
 P_0=\{p:p\le H_0\},\qquad x_p=\frac34\quad(p\in P_0).
\end{equation}
Both ratios are one, so all root and precision conditions hold.
The coefficient support is contained in $\{2,3\}$.

\emph{Installing the escaping center before changing coefficients.}
Assume the state at $j$ is constructed.  First add every as yet
uncontrolled prime at most $H_{j+1}$.  Such a prime exceeds
$H_j$, has unit coefficients, and is prime to $6m_j$.
Choose its permanent center by
\eqref{eq-puncture-direct-generic-centre}, with exponent $m_j$.
Next choose a fresh prime $\ell_j>H_{j+1}$ splitting completely in
\begin{equation}\label{eq-puncture-direct-escaping-field}
 \Q\left(\mu_{2m_j},(-8/a_j)^{1/m_j},(9/b_j)^{1/m_j}\right).
\end{equation}
Identity Frobenius and Chebotarev give infinitely many choices
outside the finite set of primes already used.  Set
\begin{equation}\label{eq-puncture-direct-escaping-centre}
                  x_{\ell_j}=-8+\ell_j.
\end{equation}
The two ratios in \eqref{eq-puncture-direct-stage-roots}
reduce to the radicands in
\eqref{eq-puncture-direct-escaping-field}.  They have nonzero
simple $m_j$th roots in the residue field, and hence unit roots
over $\Q_{\ell_j}$.  The center avoids $0,1,-8$, and
\begin{equation}\label{eq-puncture-direct-escaping-valuation}
                    v_{\ell_j}(x_{\ell_j}+8)=1.
\end{equation}
Add this prime to the controlled set before either coefficient
is updated.  It is excluded from every subsequent choice of a
coefficient prime.

\emph{One coefficient update.}
Update $a$ first and $b$ second.  Write $f(t)=t$ or $1-t$ for
the coordinate being updated, and $c$ for its current coefficient.
At every currently controlled prime choose
\begin{equation}\label{eq-puncture-direct-update-root}
                  \frac{f(x_p)}c=z_p^{m_j}=z_p^{2n_j},
                                  \qquad z_p\in\Z_p^\times.
\end{equation}
At a prime dividing $2m_{j+1}$ the existing precision condition
and \eqref{eq-puncture-direct-root-depth} allow the choice
\[
                   v_p(z_p-1)\ge j+4+2v_p(D_{j+1}).
\]
A second use of the same estimate shows that $z_p$ is a
$D_{j+1}$th power.  Consequently $z_p^2$ is a $D_{j+1}$th power
at those primes and is a square at every other controlled prime.

For the $a$-update and the $b$-update use respectively the fields
\begin{equation}\label{eq-puncture-direct-update-fields}
 \begin{aligned}
 L_a&=\Q\bigl(\mu_{2m_{j+1}},(1/b)^{1/m_{j+1}}\bigr),\\
 L_b&=\Q\bigl(\mu_{2m_{j+1}},(1/a)^{1/m_{j+1}}\bigr),
 \end{aligned}
\end{equation}
where $a$ is already updated in the second expression.
Choose integers $e_p\ge K_{j+1}(p)$ at all controlled primes.
Lemma~\ref{lem-puncture-compatible-splitting-primes}, with the
unused radicand equal to one, supplies a fresh prime
$q>H_{j+1}$ splitting in the relevant field and satisfying
\begin{equation}\label{eq-puncture-direct-update-congruence}
                     q\equiv z_p^2\pmod{p^{e_p}}
                     \quad\text{at every controlled }p.
\end{equation}
Choose it outside all previous coefficient and escaping primes,
and replace $c$ by $cq^{n_j}$.  Then
\begin{equation}\label{eq-puncture-direct-updated-ratio}
 \frac{f(x_p)}{cq^{n_j}}
       =\left(\frac{z_p^2}{q}\right)^{n_j}
                          \in1+p^{K_{j+1}(p)}\Z_p.
\end{equation}
Because $K_{j+1}(p)>2v_p(m_{j+1})$, this is an
$m_{j+1}$th power.  No old center has moved.

For the new private prime in the $a$-update, set $x_q=a$ with
the updated coefficient.  Its own ratio is one; the other ratio
reduces to $1/b$, an $m_{j+1}$th power by splitting in $L_a$.
For the private prime in the $b$-update set $x_q=1-b$, with
the updated $b$.  Its own ratio is again one, and the other
ratio reduces to $1/a$, which splits by the definition of $L_b$.
In both cases Hensel lifting gives the required unit roots.
The new center reduces to zero or one modulo $q>3$, but is
different from that puncture because the updated coefficient is
nonzero.  It cannot equal the other old puncture or $-8$, whose
residues are different.  Its new value $x_q+8$ is a unit.

Add each private prime to the controlled set immediately.
After the $a$-update its $b$-ratio already has an
$m_{j+1}$th root, hence an $m_j$th root; it is therefore eligible
for the subsequent $b$-update.  At the small primes used in the
second update, $b$ and its previous precision are unchanged.
After both updates, all controlled ratios have
$m_{j+1}$th roots, and all primes at most $j+4$ have precision
$K_{j+1}(p)$.  The new controlled set contains all primes at
most $H_{j+1}$ and all coefficient support.  Thus it is a valid
state at $j+1$, and the induction continues indefinitely.

\emph{Completed classes and ordinary local representatives.}
For each fixed $N$, one has $N\mid n_j$ for all sufficiently
large $j$.  The transitions then multiply the coefficients by
$N$th powers.  Their stabilized classes define compatible elements
\begin{equation}\label{eq-puncture-direct-completed-pair}
 A=\lim_j[a_j],\qquad B=\lim_j[b_j]
                          \quad\text{in }\widehat{\Q^\times}.
\end{equation}
Every prime eventually lies in a controlled set, and its center
is fixed from that time on.  In any sufficiently late state
$N\mid m_j$, so \eqref{eq-puncture-direct-stage-roots} gives
\[
                    A_p=\kappa_p(x_p),\qquad
                    B_p=\kappa_p(1-x_p)
\]
at level $N$.  Since this holds for every $N$, these are the
equalities in the full local completions.  More concretely,
\eqref{eq-puncture-direct-updated-ratio} makes the ratios tend to
one, so $a_j\to x_p$ and $b_j\to1-x_p$ in $\Q_p^\times$.
Thus the representatives are ordinary nonzero numbers.

At each stage a private prime occurs in $a$ with valuation
$n_j>0$, and a different private prime occurs in $b$ with the
same valuation.  All later coefficient primes are new, so these
ordinary integer valuations never change.  Both supports are
infinite.  Every transition exponent is divisible by four, so the
initial coefficients give
\[
                 [A]_4=[3/4]_4,\qquad [B]_4=[1/4]_4.
\]
All coefficients are positive, so their real signs are those
of the ordinary center $3/4$.  The infinitely many distinct
escaping primes retain
\eqref{eq-puncture-direct-escaping-valuation}.  A rational
squareclass has odd valuation at only finitely many primes.
It therefore cannot represent $x_p+8$ at every finite place.
The mod-two component of a completed new class would be such
a rational squareclass.  This proves the asserted failure,
already at the restricted-product condition for exponent two.

\emph{The exact common field and every finite prescription.}
Let $4\mid N$, and let $a,b$ be arbitrary rational representatives
of $A,B$ modulo $N$.  There are $\alpha,\beta\in\Q^\times$ with
\begin{equation}\label{eq-puncture-direct-normalized-coefficients}
                  a=\frac34\alpha^4,\qquad
                  b=\frac14\beta^4.
\end{equation}
At the new puncture $-8$ the two radicands are
\begin{equation}\label{eq-puncture-direct-boundary-radicands}
 -\frac8a=-6\left(\frac4{3\alpha^2}\right)^2,\qquad
                  \frac9b=\left(\frac6{\beta^2}\right)^2.
\end{equation}
Their common squareclass field is $K=\Q(\sqrt{-6})$.
Their squareclass span is $\{1,-6\}$, which does not contain $-1$.
Corollary~\ref{cor-puncture-squareclass-field} therefore says that
the common abelian field of all actual $N$th-root factors is exactly
$K$.  This uses all factors, not an arbitrary maximal abelian
subfield of the splitting field.

Every old local point on $t=aX^N$, $1-t=bY^N$ gives
$x=\alpha X^{N/4}$ and $y=\beta Y^{N/4}$ satisfying
$3x^4+y^4=4$.  If its center avoids $-8$,
Lemma~\ref{lem-puncture-direct-conic-norm} consequently makes
its nontrivial common-character evaluation the constant
$(35,-6)$.  The specialized norm identity can also be verified directly:
with $s=\sqrt{-6}$ and $T=3x^4/4$,
\begin{equation}\label{eq-puncture-c3-explicit-constant35-norm}
 \frac{T+8}{35}
 =\operatorname{Nm}_{F(s)/F}
       \left(\frac{x^2+(4/3)s}{6+(4/3)s}\right),\qquad
 \operatorname{Nm}(6+(4/3)s)=\frac{140}{3}.
\end{equation}
The split quadratic algebra is used if $-6$ is a square in $F$.
The denominator is invertible and the numerator has nonzero norm
when $T\ne-8$.  This proves the same character identity at every
local place, including $2$.
Choose the finite controlled set in
Theorem~\ref{thm-puncture-finite-character-test} large enough
to contain the prescribed places and all prime factors of
$2\cdot3\cdot5\cdot7$.  Outside this set the constant has zero
invariant, because both entries are units at an odd prime;
its real invariant is zero because $35>0$.  Global reciprocity
for this constant algebra gives a zero sum at the controlled
places \citep[V, Theorem~5.3 and Example~5.4, pp.~178--179]{sel-MilneCFT}; see also \citep[Theorem~12.1.8, p.~243]{sel-CTSkoro2019}.
The trivial character contributes zero as well, so every
character of $K$ passes the test.

At controlled finite places use old points above the fixed
$x_p$ and retain any prescribed root coordinates.  At the real
place use any prescribed old roots above $3/4$; such roots exist
because $a,b>0$.  Theorem~\ref{thm-puncture-finite-character-test}
now supplies a rational $e\ne0$ such that the augmented cover
\[
                   t=aX^N,\qquad 1-t=bY^N,\qquad t+8=eZ^N
\]
is everywhere locally soluble and keeps all prescribed old
coordinates exactly.  The real prescription in particular gives
$e>0$.  This proves all the finite assertions when $4\mid N$.

For arbitrary $N\ge1$, put $N'=\operatorname{lcm}(N,4)$.
Choose representatives $a',b'$ at level $N'$ compatible with
the prescribed representatives $a,b$ at level $N$.  Then
$a'=a\lambda^N$ and $b'=b\mu^N$ for some
$\lambda,\mu\in\Q^\times$.
The completed local classes supply upper-level old points at
every prescribed finite center, and positive $a',b'$ supply
them at the real center $3/4$.
Apply the preceding construction at $N'$ to these points.
At each prescribed center it makes $(t+8)/e$ an $N'$th power,
hence an $N$th power.  Combine that new root with the originally
prescribed lower-level old roots.  This preserves those roots
without asserting that they lift to the chosen upper-level tuple.
At every other place an upper-level augmented point projects by
\begin{equation}\label{eq-puncture-direct-exponent-projection}
 X=\lambda(X')^{N'/N},\qquad
 Y=\mu(Y')^{N'/N},\qquad Z=(Z')^{N'/N},\qquad t=t.
\end{equation}
Thus the lower-level augmented cover is everywhere locally
soluble as required.

The same root-coordinate map on the boundary fibers shows that
their lower-level common field is contained in the upper-level
field $K$.  Every finite common character is therefore either
trivial or the quadratic character of $K$.  At the fixed centers
the latter still evaluates to the constant in
$ (x_p+8,-6)=(35,-6)$, because the completed
old coordinates have their prescribed fourth-power classes.
This verifies the common-character assertion at every exponent.
Together with the already proved escaping valuations, it
completes the alternative proof.
\end{proof}

\paragraph{The harmonic initialization.}
For the rest of the proof put
\begin{gather}
 r=1119169,\qquad Q_0=139r=155564491,\qquad h=\tfrac12,
 \qquad R=\frac{529}{382},\label{eq-puncture-c3-harmonic-constants}\\
 a_0=\frac{529}{382},\qquad a_1=\frac{147}{382},\qquad
 a_h=\frac{(13Q_0)^2}{191}=(R-h)Q_0^2,\notag\\
 a=a_0a_1a_h=\frac{318039202706815117780707}{27871484},
 \qquad d=7\cdot17Q_0=18512174429.\notag
\end{gather}
The initial harmonic cover is
\begin{equation}\label{eq-puncture-c3-harmonic-quartic}
 T=a_0X_0^4,\qquad T-1=a_1X_1^4,\qquad T-h=a_hX_h^4.
\end{equation}
It has degree $64$, genus $33$ and $64$ geometric old boundary points
by \eqref{eq-puncture-c3-genus}--\eqref{eq-puncture-c3-boundary}.  The squareclass
computations needed for its refinements have already been proved in
\eqref{eq-puncture-c3-harmonic-boundaries}.

Define
\begin{gather}
 c=-\frac{338}{191},\qquad c'=\frac{529}{191}=1-c,
 \qquad b=4c(1-c)=-\frac{715208}{36481},\label{eq-puncture-c3-new-harmonic-points}\\
 t(T)=4T(1-T),\qquad
 Y(T)=t(T)-b=-4(T-c)(T-c').\label{eq-puncture-c3-Y-factorization}
\end{gather}
The factor $-4$ in this identity is retained in every local calculation.
The nine prescribed centers are
\begin{equation}\label{eq-puncture-c3-nine-centres}
 \begin{array}{c|c}
 p&T_p\\\hline
 2&31/2\\
 3,7,13,23,191&R\\
 17&12277969/382\\
 139&6530689/382\\
 r&8179705070710109569/382.
 \end{array}
\end{equation}
At infinity use $T_\infty=R$.  All three real ratios in
\eqref{eq-puncture-c3-harmonic-quartic} are positive, so this is an ordinary
real point.

\paragraph{Exact local quartic and Hilbert checks.}
For each ratio $z=(T_p-c_i)/a_i$, write $z=p^e u$ with $u$ a unit.
For odd $p$, the condition for $z$ to be a fourth power is
$4\mid e$ and $\overline u\in\F_p^{\times4}$.  For $p=2$ it is
$4\mid e$ and $u\equiv1\pmod {16}$.  The latter sufficiency follows
without an approximation assumption: the polynomial
\[
 \frac{(1+4Z)^4-1}{16}=Z+6Z^2+16Z^3+16Z^4
\]
has odd derivative, and Hensel solves it with any prescribed right
side in $\Z_2$.  The following entries are $(e,\overline u)$, with
modulus $16$ at $2$ and modulus $p$ otherwise:
\begin{equation}\label{eq-puncture-c3-fourth-power-table}
 \begin{array}{c|c|c|c}
 p&T_p/a_0&(T_p-1)/a_1&(T_p-h)/a_h\\\hline
 2&(0,1)&(0,1)&(0,1)\\
 3&(0,1)&(0,1)&(0,1)\\
 7&(0,1)&(0,1)&(0,2)\\
 13&(0,1)&(0,1)&(0,9)\\
 17&(0,4)&(4,1)&(0,1)\\
 23&(0,1)&(0,1)&(0,4)\\
 139&(0,65)&(0,63)&(0,116)\\
 191&(0,1)&(0,1)&(0,72)\\
 r&(0,1040891)&(0,700431)&(0,1).
 \end{array}
\end{equation}
Every listed residue is a fourth power.  This is checked exactly by
$u^{(p-1)/\gcd(4,p-1)}\equiv1\pmod p$; no numerical approximations
or probabilistic tests are involved.  The valuations are computed
by exact division of the numerator and denominator by $p$; the unit
residues are then obtained by inversion modulo $p$.  Thus every
entry in the table follows using integer arithmetic alone.

Here is the complete local symbol table at these centers, augmented
by the extra prime used below.  A minus sign is invariant $1/2$.
\begin{equation}\label{eq-puncture-c3-symbol-table}
 \begin{array}{c|r|c|c|c|c}
 p&v_p(Y(T_p))&(T_p-c,d)_p&(T_p-c',d)_p&(-4,d)_p&(Y(T_p),d)_p\\\hline
 2&0&-&-&+&+\\
 3&0&+&+&+&+\\
 7&0&+&-&-&+\\
 13&0&+&+&+&+\\
 17&0&+&+&+&+\\
 23&2&+&+&+&+\\
 139&0&+&-&-&+\\
 191&-2&+&+&+&+\\
 r&0&+&+&+&+\\
 4679&1&+&-&+&-.
 \end{array}
\end{equation}
For the last row $T_p=c'+4679$, rather than one of
\eqref{eq-puncture-c3-nine-centres}.  Formula~\eqref{eq-puncture-c3-hilbert} proves
the odd-prime entries.  At $2$ we have $d\equiv5\pmod8$;
$v_2(T_2-c)=-1$, $v_2(T_2-c')=-1$, and $v_2(Y(T_2))=0$.
Thus the unramified quadratic formula proves the dyadic entries.
At infinity $d>0$, so every symbol in the second argument $d$ is
trivial.  In particular
\[
 t(R)=-\frac{77763}{36481},\qquad
 Y(R)=\frac{637445}{36481}>0.
\]

The exact negative control at $7$ and $139$ is material: omitting
$-4$ from \eqref{eq-puncture-c3-Y-factorization} changes the correct symbol
from $+1$ to $-1$ at each of these primes.  They cannot be discarded
from the local computation even though their two errors would cancel
in a global parity sum.

\paragraph{Every remaining finite prime.}
The bad coefficient and puncture primes are among
\[
 S=\{2,3,7,13,17,23,139,191,r\}.
\]
For every prime $p\leq4500$ outside $S$, we enumerate the ordinary
solutions over $\F_p$ by testing the three fourth-power ratios.
There are $602$ primes in this range.  Exactly $601$ admit an ordinary
affine solution found by this direct search.  The sole exception is
$p=457$, at which there is no ordinary affine solution over $\F_{457}$.
This is a genuine negative result of the exhaustive finite search,
not a missing computation.  It is resolved by a boundary lift at $h$:
\begin{equation}\label{eq-puncture-c3-457}
 \frac{h}{a_0}\equiv9,\qquad
 \frac{h-1}{a_1}\equiv350\pmod {457},\qquad
 T_{457}=h+a_h457^4.
\end{equation}
Both residues are fourth powers modulo $457$.  The third root is
$X_h=457$, and Hensel supplies the first two roots at the displayed
ordinary center.  Since $c,c'$ reduce to $204,254$, respectively,
this center has $Y(T_{457})$ a unit and $(Y(T_{457}),d)_{457}=1$.

The complete finite certificate stores a fourth-root witness for each
of the $601$ affine solutions and for the two boundary residues at
$457$.  Its search can be expressed entirely as the following finite
rule: form $P_p=\{z^4:1\leq z<p\}$; for $T=0,\ldots,p-1$ test
\[
 (T-c_i)a_i^{-1}\pmod p\in P_p\qquad(i=0,1,h).
\]
All denominators and coefficients are invertible in this range outside
$S$.  The independently written standard-library checker tests every
candidate in the stated finite sets, records the witnesses, and asserts
that its failure set is exactly $\{457\}$.  Thus the finite part of
the solubility proof is fully reproducible from the displayed rational
data.

For $p>4500$, $p\notin S$, the ordinary affine locus has an
$\F_p$-point because
\[
 p+1-66\sqrt p-64>0.
\]
At the endpoint the exact squared margin is
\[
 (4500+1-64)^2-66^2\cdot4500=84969>0,
\]
and the left side of the unsquared inequality increases thereafter.
This proves solubility at all these primes by Hensel, including those
not checked by finite enumeration.

We can arrange the new values while making these choices.  At every
$p\notin S$, the values $0,1,h,c,c'$ have distinct integral reductions,
and $d$ is a unit.  If an ordinary affine residue point has
$T\not\equiv c,c'$, choose any rational lift of its center; it has
$Y$ a unit.  If its residue is $c$ or $c'$, choose instead the exact
center $c+p^2$ or $c'+p^2$.  All old fourth-power ratios still lift,
whereas the valuation of $Y$ is exactly $2$.  The quadratic symbol
against the unramified unit $d$ is therefore $+1$.  The boundary
choice at $457$ already has $Y$ a unit.

For the stronger uniform unit assertion set
\[
 B_0=(8\cdot128+8)^2=1065024,\qquad
 S_0=\{p:p\leq B_0\}\cup\{r\}.
\]
For $p>B_0$, $p\ne r$, remove also the two fibers over $c,c'$.
At most $128$ further geometric points are removed.  The inequality
\[
 p+1-66\sqrt p-192>0
\]
holds throughout this range, as is also certified by squaring at
$B_0$.  Hence an ordinary residue point avoiding $c,c'$ exists and
lifts with $Y$ a unit.  This gives unit new values outside the one
fixed set $S_0$, independently of all future refinement levels.

\paragraph{The prescribed half-invariant at one additional prime.}
Let $p_*=4679$ and $T_*=c'+p_*=894218/191$.
The prime $p_*\equiv23\pmod {24}$ has both $2$ and $3$ as squares,
and its unit fourth powers are exactly its unit squares.
At $T=c'$ the three old ratios are
\begin{equation}\label{eq-puncture-c3-cprime-ratios}
 2,\qquad \frac{676}{147}=\frac{(26/7)^2}{3},\qquad
 \frac{3\cdot17^2}{2\cdot13^2Q_0^2}.
\end{equation}
They are fourth powers over $\Q_{p_*}$, as are the ratios at $T_*$.
Their unit residues at $T_*$ are $(2,4047,2592)$.
The exact calculation
\[
 d\equiv1027\pmod {4679},\qquad 1027^{2339}\equiv-1\pmod {4679}
\]
shows that $d$ is a nonsquare unit.  Since $T_*-c'=p_*$ and
$T_*-c$ is a unit, \eqref{eq-puncture-c3-Y-factorization} gives
$v_{p_*}(Y(T_*))=1$ and hence $(Y(T_*),d)_{p_*}=-1$.
Protect this exact center from the beginning.
As a separate negative control, the equally soluble old center
$c'+p_*^2$ gives valuation $2$ and symbol $+1$.  The odd valuation,
rather than proximity to $c'$ alone, is what creates the obstruction.

\paragraph{The harmonic Brauer obstruction.}
This verification is included because the harmonic initialization is
not an unproved additional input.  At $T=c$ write
\[
 u=\frac{26}{23},\qquad v=\frac{23}{21},\qquad
 w=\frac{17}{26Q_0}.
\]
The fiber radicands in \eqref{eq-puncture-c3-harmonic-quartic} are exactly
\begin{equation}\label{eq-puncture-c3-c-fibre}
 (c/a_0,(c-1)/a_1,(c-h)/a_h)=(-u^2,-6v^2,-6w^2).
\end{equation}
Every quartic root-tuple field contains $\sqrt d$.  To prove this,
let $\alpha,\beta,\gamma$ be any corresponding fourth roots.
Then $i=\alpha^2/u$ is a square root of $-1$, and
\[
 \left(\frac{\alpha}{1+i}\right)^2=\frac u2.
\]
The square of $\beta\gamma$ is one of $6vw,-6vw$; multiplying by
$i$ if necessary gives a square root of $6vw$.  Their ratio is a
square root of $12vw/u$, and direct rational arithmetic gives
\begin{equation}\label{eq-puncture-c3-d-common}
 \frac{12vw}{u}=d\left(\frac{23}{91Q_0}\right)^2.
\end{equation}
Thus the quadratic character of $\sqrt d$ is a common character,
for every choice of the root tuple, not merely for one convenient
choice.  The established harmonic local-constancy theorem therefore
makes $(T-c,d)$ a Brauer class on the smooth proper quartic cover.

Its invariant is zero at every finite prime outside $S$.
Here is a direct check as well.  If $T-c$ is a unit, this follows
from unramifiedness of $\Q_p(\sqrt d)$.  If $T$ is nonintegral, its
valuation is divisible by $4$ because the old coefficients are units;
then $v_p(T-c)=v_p(T)$ is even.  In the remaining case $T$ reduces to
$c$, the three root coordinates reduce to a root tuple of
\eqref{eq-puncture-c3-c-fibre}.  The explicit expressions just given specialize
and show that $d$ is a square in $\F_p$, hence in $\Q_p$.
All possible denominator and collision primes are in $S$.
The nine-prime table \eqref{eq-puncture-c3-symbol-table} has invariant $1/2$
at $2$ and zero at its other eight places.  The real invariant is
zero because $d>0$.  The resulting global Brauer evaluation is exactly
$1/2$, as asserted in the compact-family target's description of its
initial harmonic cover.  The established local constancy makes this
the same nonzero sum at every adelic point of the proper curve, so it
is a Brauer obstruction to a rational point.

\begin{theorem}[A restricted-unit tuple that fails quadratic reciprocity]\leavevmode\clubpenalty=10000\relax\label{thm-puncture-reciprocity-obstruction}\ignorespaces
Put
\[
 \begin{gathered}
 h=\frac12,\qquad R=\frac{529}{382},\qquad
 c=-\frac{338}{191},\qquad c'=1-c=\frac{529}{191},\\
 b=4c(1-c)=-\frac{715208}{36481},\qquad
 d=18512174429,\qquad p_*=4679,\\
 T_* =c'+p_* =\frac{894218}{191},\qquad
 B_0=(8\cdot128+8)^2=1065024,\\
 S_0=\{p:p\le B_0\}\cup\{1119169\}.
 \end{gathered}
\]
There is an ordinary completed unit-equation pair
\((A,B)\in(\widehat{\mathbf{Q}^\times})^2\), with infinitely many
nonzero ordinary integer valuations in each coordinate, and fixed
centers
\[
 x_p\in\mathbf{Q}_p\setminus\{0,1,b\}\quad(p<\infty),\qquad
 A_p=\kappa_p(x_p),\quad B_p=\kappa_p(1-x_p).
\]
The real signs are those of the ordinary center
\(x_\infty=4R(1-R)=-77763/36481\).
The new ordinary values
\[
                    Y_p=x_p-b
\]
are units for every \(p\notin S_0\).  Thus their local Kummer
classes belong to the finite-coefficient restricted product at
every exponent.  Nevertheless the quadratic evaluations are
\[
 \operatorname{inv}_p(Y_p,d)=
 \begin{cases}
  1/2,&p=p_*,\\
  0,&p\ne p_*,
 \end{cases}
 \qquad \operatorname{inv}_\infty(x_\infty-b,d)=0.
\]
Consequently no rational squareclass has these localizations at all
finite primes, and no completed new coordinate has the fixed local
values \(x_p-b\).  Equivalently, there is no rational coefficient
\(e\in\mathbf{Q}^\times\) for which every prescribed point \(x_p\) lifts
to \(t-b=eZ^2\).

This constructs fixed local data satisfying the restricted-product
condition of Proposition~\ref{prop-puncture-completion-image} and failing its character-orthogonality condition.
All local centers and the completed pair are constructed together;
the assertion does not replace the fixed centers by new points when
testing the additional coordinate.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm-puncture-reciprocity-obstruction}]
Use the harmonic initial profile and local points just constructed.
For each finite prime impose the following conditions on an old
ordinary point:
\begin{equation}\label{eq-puncture-c3-allowed-harmonic}
 \begin{cases}
 T=T_p\text{ as a protected centre},&p\in S,\\
 T=T_*\text{ as a protected centre},&p=p_*,\\
 Y(T)\ne0, (Y(T),d)_p=1,&p\in S_0\setminus(S\cup\{p_*\}),\\
 Y(T)\in\Z_p^\times,&p\notin S_0.
 \end{cases}
\end{equation}
For the first two rows the exact-center prescription is imposed by
the refinement's local power classes, not by treating a singleton as
an open set.  At newly protected primes in the other rows choose one
point in the indicated nonempty open set and then retain its exact
center.  At infinity retain $R$.  All rows are initially soluble by
the preceding initialization.

Apply the harmonic mixed-refinement construction.  Its induction
invariant is existence of an ordinary point satisfying the appropriate
row of \eqref{eq-puncture-c3-allowed-harmonic} at every place.  At protected
places the exact center is retained.  At a new coefficient prime $q$
the point is near one of $0,1,h$; the new value is a unit because
\[
 Y(0)=Y(1)=-b=\frac{2^3\cdot13^2\cdot23^2}{191^2},\qquad
 Y(h)=1-b=\left(\frac{867}{191}\right)^2.
\]
Every prime dividing these constants is in the finite bad set.
At all remaining unprotected primes use the bound for the new cover
after removing the two fibers over $c,c'$; it supplies a point with
$Y$ a unit.  These primes are outside the support of $d$, so the
symbol is $+1$.  This proves the invariant at every step and justifies
every enlargement of the protected set, however large the later
curve bounds become.  In particular the fixed set $S_0$ is never
enlarged in the conclusion about new values.

The limit gives three ordinary completed source coordinates
$U_0,U_1,U_h$, with fixed finite centers $T_p$ avoiding
$0,1,h,c,c'$.  Set
\begin{equation}\label{eq-puncture-c3-pushforward}
 A=-4U_0U_1,\qquad B=4U_h^2,\qquad x_p=4T_p(1-T_p).
\end{equation}
The identities
\[
 -4T_p(T_p-1)=x_p,\qquad 4(T_p-h)^2=1-x_p
\]
show that the limit pair has exactly the stated local Kummer values.
The avoided source values imply $x_p\notin\{0,1,b\}$.
Private support primes for $U_0$ give positive integer valuations
in $A$ and zero valuations in $B$; private support primes for $U_h$
give positive integer valuations in $B$ and zero valuations in $A$.
Thus both pushed coordinates have infinitely many nonzero ordinary
integer valuations.  At infinity their signs are those of
$t(R)=-77763/36481$.

The fixed values $Y_p=x_p-b$ have valuation zero outside $S_0$.
At every exponent they therefore satisfy the finite-coefficient
restricted-product condition.  Every prescribed center in $S$ has
symbol $+1$, the fixed center at $p_*$ has symbol $-1$, and all other
centers have symbol $+1$ by the maintained conditions.  The real
invariant is zero.  This proves the full displayed list of invariants
in the target theorem, including its assertion at every finite prime.

If a rational squareclass $[e]_2$ matched all the finite local values,
then $(e,d)_p=(Y_p,d)_p$ for every finite $p$.  Since $d>0$, also
$(e,d)_\infty=1$, independently of the sign of $e$.
The product of all these rational Hilbert symbols would be $-1$,
contrary to global reciprocity.  Hence no such rational squareclass
exists, even without a prescribed real sign.  Projection to exponent
$2$ excludes a completed new coordinate.  Finally, a fixed point
$x_p$ lifts to $t-b=eZ^2$ exactly when $(x_p-b)/e$ is a square in
$\Q_p$; this proves the stated equivalent formulation about the
rational coefficient.  Throughout this argument no center is
replaced when testing the additional coordinate.
\end{proof}

\paragraph{Alternative initialization with fixed root-character sums.}
There is a second way to run the harmonic refinement.  It chooses actual
initial root branches whose total boundary characters vanish, and then
keeps the newly refined roots in the individual character kernels.
This avoids using the sign-control surjectivity at each subsequent step.
We give the complete initialization and induction.

Use the original bases
\[
 K_0=\Q(\sqrt{-1146},\sqrt{-382}),\qquad
 K_1=\Q(\sqrt{382}),\qquad
 K_h=\Q(\sqrt{191},\sqrt{-573}).
\]
The mixed common-field argument above proves that these are the full
common abelian fields throughout the construction; only the basis differs
from the sign-control table.  They are unramified outside $2,3,191$.
Start with the nine prescribed centers, the exact center $T_*=c'+4679$,
and the real center $R$.  At infinity take the root tuple
$(-1,1,1/\sqrt{Q_0})$.

At every other prime $p\leq5000$ search the following finite ordered list:
first $R$; then $i+a_i p^e$ for $i=0,1,h$ and
$e=-8,-4,4,8$; then
$h+(R-h)s^2p^4$ for $1\leq s\leq21$; finally the integers
$1,\ldots,p-1$.  Discard $0,1,h,c,c'$.
For every ratio $u_i=(T-i)/a_i$ require $4\mid v_p(u_i)$ and a
fourth-power unit: the unit must be $1$ modulo $16$ at $2$, and a
fourth power modulo $p$ at an odd prime.  For
$p\notin\{2,3,191\}$, whenever a generator $D$ of $K_i$ is a
nonsquare modulo $p$, additionally require $8\mid v_p(u_i)$.
Finally require $(Y(T),d)_p=-1$ exactly at $p=4679$ and $+1$ elsewhere.

The exact rational search succeeds at all $669$ primes through $5000$
and at the additional prescribed prime $r=1119169$.  The following
counts describe the first successful candidate in the ordered list;
the prescribed category includes the nine original centers and $T_*$:
\[
\begin{array}{c|r}
\text{first successful choice}&\text{number of primes}\\\hline
\text{prescribed centre}&10\\
R&495\\
a_0p^{-8}&8\\
a_0p^4&11\\
1+a_1p^4&16\\
h+a_hp^4&11\\
\text{integer search}&119
\end{array}
\]
The sum is $670$.  Every ratio, its valuation and normalized residue,
the boundary parity tests, and the $Y$-symbol are checked by exact
integer arithmetic.  The complete finite certificate is generated by the explicit search
rule above.  A separate implementation verifies all $670$ centers
and valuations, including the prescribed additional prime.
The finite search rule above, rather than any inherited list of witnesses,
is the input to the latter checker.

We now specify the root branches, which the fourth-power test alone
does not determine.  At $2$, all three ratios are $17$ modulo $32$.
The polynomial
\[
 \frac{(1+4Z)^4-1}{16}=Z+6Z^2+16Z^3+16Z^4
\]
has odd derivative.  Its right side is odd when the target ratio is
$17$ modulo $32$, so it gives a fourth root $5$ modulo $8$;
its negative is $3$ modulo $8$.  Choose roots congruent to
$(5,3,5)$ modulo $8$.  For units $u,v\in\Z_2^\times$ the
quadratic symbol formula is
\[
 (2^a u,2^b v)_2
 =(-1)^{(u-1)(v-1)/4+a(v^2-1)/8+b(u^2-1)/8}.
\]
It gives the following bit lists, where a bit is $1$ for symbol $-1$,
in the displayed bases of $K_0,K_1,K_h$:
\[
 \begin{array}{c|ccc}
 &K_0&K_1&K_h\\\hline
 2&(1,1)&(0)&(0,0)\\
 \infty&(1,1)&(0)&(0,0).
 \end{array}
\]
The real row follows from the root signs $(-,+,+)$ and the signs of
the radicands.  These two rows cancel in the global sums.
Negating only the first dyadic root changes its list to $(0,1)$,
without changing its fourth power or the old center; its global sum
would then be $(1,0)$.  This is a concrete negative control showing
why the branches must be prescribed.

At $3$ and $191$ all three quartic ratios at the prescribed centers
are units.  Both primes are $3$ modulo $4$, so among the two unit
fourth roots differing by sign exactly one has square residue.
Choose it in every coordinate.  Each chosen root is then a local
square, and every boundary character is zero.  At any other odd
prime the boundary fields are unramified.  A nonsquare generator
evaluates on a root as its valuation modulo two; the imposed
$8\mid v_p(u_i)$ makes the root valuation $v_p(u_i)/4$ even.
A square generator contributes zero automatically.  Hence all
other initial root-character lists are zero.

For every remaining good prime $p>5000$, $p\ne r$, remove the old
$64$ boundary points and at most $128$ points above $c,c'$ from the
genus-$33$ curve.  At the endpoint,
\[
 (5000+1-192)^2-66^2\cdot5000=1346481>0,
\]
and $p+1-66\sqrt p-192$ increases thereafter.  The curve bound and
Hensel therefore supply an old point with all roots and $Y$ units.
All boundary symbols and the symbol against $d$ are zero there.
At $4679$ the earlier exact calculation gives $v_p(Y)=1$ and
$d$ a nonsquare unit.  At infinity $d>0$ makes the $Y$-symbol zero.
Thus the initialization has precisely the required $Y$-symbols and,
for each old coordinate $i$,
\begin{equation}\label{eq-puncture-c3-initial-total-root-character}
 \prod_v\operatorname{rec}_v(X_i)|_{K_i}=1.
\end{equation}

Begin the permanent controlled set with all of $S_0$.  At any stage
retain actual old points above their fixed centers and the invariant
\eqref{eq-puncture-c3-initial-total-root-character} over the controlled
places and infinity.  Outside this set retain existence of ordinary
points with all roots and $Y$ units.  Before refining coordinate $i$
by a multiplier $m\geq2$, enlarge the controlled set to include the
new geometric bound, all coefficient supports, ramification and
exponent primes, and the next rational prime in a fixed enumeration.
At each newly protected place choose the available unit-root point.
Every $K_j$ is unramified there, so these new local terms are zero and
the invariant persists.

Apply Lemma~\ref{lem-mixed-single-refinement} with actual old roots
fixed, finite new-root centers $\eta_p=1$, neighborhoods contained
in $\Z_p^\times\cap\ker(\operatorname{rec}_p|_{K_i})$, and the
positive new-root component at infinity.  Its full obstruction is
exactly \eqref{eq-puncture-c3-initial-total-root-character}; it vanishes.
The coefficient $u$ supplied by Lemma~\ref{lem-mixed-prime-approximation}
has the sign of the old root at infinity and agrees with the old root
at arbitrarily high finite precision.  Replace
\[
 a_i\longmapsto a_i u^{n_i},\qquad
 n_i\longmapsto mn_i,\qquad X_i=uZ_i^m.
\]
At protected finite places the new root is in its individual character
kernel, and at infinity it is positive.  All other roots and every old
center remain unchanged.  In the first update of coordinate $0$ this
clears its two nontrivial dyadic and real lists simultaneously; the
coefficient has negative sign, but its even exponent leaves the old
coefficient sign unchanged.  Thereafter its individual lists are zero.
The other two coordinates already have zero lists everywhere and retain
that property whenever they are updated.

Every fresh coefficient prime is outside $S_0$, is unramified in all
$K_j$, and has a new unit-root point near the old mark $i$.
The constants $Y(0)=Y(1)=-b$ and $Y(h)=1-b$ are units there, so its
$Y$-value is a unit.  Its root-character lists are all zero.
The geometric bound with the two extra fibers removed supplies the
same unit conditions at every remaining prime.  These facts prove
the complete induction invariant; they do not merely establish local
solubility at a succession of changing centers.

For definiteness, in cycle $j\geq1$ multiply each of the three
coordinate exponents, in order, by $j+1$.  They are all $4(j+1)!$
at the end of the cycle and are cofinal in the positive integers.
Require a fresh private prime at every coordinate refinement.
The fixed-center limiting and valuation arguments already proved
then give three ordinary completed classes and infinite private
support.  The same pushforward $A=-4U_0U_1$, $B=4U_h^2$ has
the prescribed nine centers, unit new values outside the original
$S_0$, and the single half-invariant at $4679$.
The identical global reciprocity contradiction proves all the
conclusions of Theorem~\ref{thm-puncture-reciprocity-obstruction}.
This completes the alternative construction, including its root branches.

\begin{theorem}[A compact family with one detector and one extra reciprocity obstruction]\leavevmode\clubpenalty=10000\relax\label{thm-puncture-compact-family}\ignorespaces
Let $U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}$, $\Pi_U=\pi_1(U)$ and $\Delta=\pi_1(U_{\overline{\mathbb Q}})$. For a section $s$, its Legendre representation is obtained by pulling back the Tate module of $y^2=x(x-1)(x-t)$. The pair comes by sending the harmonic coordinate $T$ to the tripod coordinate $t=4T(1-T)$ on the quartic cover with punctures $0,1,1/2$, base $R=529/382$, and coefficients $R,R-1,(R-1/2)155564491^2$. The points at $S$ come from the everywhere locally soluble harmonic quartic whose global quadratic Brauer obstruction is the character of $\sqrt{18512174429}$. Consider the connected finite étale cover of $U$, and its geometric quotient,
\[
 \begin{gathered}
 D^\circ:\quad aW^4=T(T-1)(T-\tfrac12),\qquad
 t=4T(1-T),\\
 a=\frac{318039202706815117780707}{27871484},\qquad
 \overline Q_D=\Delta_U/\overline K_D
       =\bigl(\mathbf{F}_2[\tau]/\tau^6\bigr)\rtimes C_8.
 \end{gathered}
\]
Here $D^\circ$ removes the fibers over $t=0,1,\infty$,
$\overline D$ is its smooth proper model,
$H_D=\pi_1(D^\circ_{\overline{\mathbf Q}})\subset\Delta_U$, and
\[
 \overline K_D=\ker\bigl(H_D\longrightarrow
               \pi_1(\overline D_{\overline{\mathbf Q}})^{\rm ab}/2\bigr).
\]
This subgroup is normal in $\Pi_U$. The cyclic generator of $C_8$
acts on $\mathbf{F}_2[\tau]/(\tau^6)$ by multiplication by $1+\tau$.
The group $\overline Q_D$ has order $512$ and exact nilpotency class six.
Put
\[
 S=\{2,3,7,13,17,23,139,191,1119169\},
\]
and prescribe, only at these primes, the ordinary tripod centers
\(x_p=4T_p(1-T_p)\) from the local harmonic quartic points with dyadic invariant one-half and zero invariant at the remaining places.
There is no continuous section of
\(\Pi_U/\overline K_D\to G_\mathbf{Q}\) whose combined Kummer class is
\[
              2\kappa(t)+\kappa(1-t)=[64a^2]
                       \quad\text{in }H^1(G_\mathbf{Q},\mu_8),
\]
whose local image at each \(p\in S\) is geometrically conjugate
to the image of the prescribed ordinary point section, and whose
image at every other place is geometrically conjugate to an
ordinary or cuspidal local section.  No center outside \(S\)
is prescribed in this exclusion.

There is an injection
\[
 \{0,1\}^{\mathbf N}\longrightarrow
        (\widehat{\mathbf{Q}^\times})^2,
        \qquad \epsilon\longmapsto(A_\epsilon,B_\epsilon),
\]
with the following properties.  Every image is an ordinary
completed unit-equation pair, both coordinates have infinitely
many nonzero ordinary integer valuations, its local centers at
\(S\) are the prescribed ones, and
\([A_\epsilon^2B_\epsilon]_8=[64a^2]_8\).
Every image is excluded by the same quotient $(\mathbb F_2[\tau]/\tau^6)\rtimes C_8$, of
order \(512\) and exact class six, with these local images.
In particular no full Selmer section has any image pair.
The projections from the full metabelian and class-six
quotients in Theorem~\ref{thm-sel-512} give the same locally matching exclusion.

For all these pairs the extra coordinate at
\(b=-715208/36481\) also has the stronger property of Theorem~\ref{thm-puncture-reciprocity-obstruction}:
its ordinary local values are units outside the one fixed set
\(S_0\) of Theorem~\ref{thm-puncture-reciprocity-obstruction}, but their quadratic reciprocity sum
against \(d=18512174429\) is \(1/2\).
There are exactly continuum many pairs in the image.
With the product topology on the binary sequences and the
inverse-limit topology of discrete power quotients on the
completed coordinates, this injection is continuous and is
a homeomorphism onto its compact image.
This statement proves a uniform detector for the displayed
family; it makes no claim that this quotient detects every
infinite-support pair.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm-puncture-compact-family}]
First identify the displayed cover with the already established
order-$512$ cover.  On
\[
 aW^4=T(T-1)(T-h),\qquad t=4T(1-T),
\]
one has
\begin{equation}\label{eq-puncture-c3-cover-comparison}
 t^2(1-t)=64a^2W^8,\qquad
 T=\frac{1-8aW^4/t}{2}.
\end{equation}
The second formula is the inverse over $t\ne0,1,\infty$; direct
substitution verifies both equations.  Thus this is an isomorphism
of covers of $U$ over $\Q$, not merely an equality of function-field
degrees.  The cyclic $8$-cover is geometrically connected because
the valuation of its radicand at $t=1$ is $1$.  Its ramification
contributions at $0,1,\infty$ are $6,7,7$, so
$2g-2=-16+6+7+7=4$ and $g=3$.

Under \eqref{eq-puncture-c3-cover-comparison} the geometric subgroup $H_D$
and the kernel of its map to the mod-$2$ proper abelianization are
exactly those in the established theorem on one quotient and nine
local centers.  That theorem therefore gives arithmetic normality
and the actual quotient
\begin{equation}\label{eq-puncture-c3-512-group}
 \overline Q_D=(\F_2[\tau]/(\tau^6))\rtimes C_8,
 \qquad \sigma(v)=(1+\tau)v.
\end{equation}
Its order is $2^6\cdot8=512$.  The action has order $8$:
$(1+\tau)^8=1$, whereas $(1+\tau)^4=1+\tau^4\ne1$.
Writing $V=\F_2[\tau]/(\tau^6)$ additively, the lower central series
is
\[
 \gamma_j(\overline Q_D)=\tau^{j-1}V\quad(2\leq j\leq7).
\]
Indeed the first commutator subgroup is $(\sigma-1)V=\tau V$,
and commuting again with $\sigma$ multiplies by $\tau$.
In particular $\gamma_6=\tau^5V\ne0$ and $\gamma_7=0$.
This proves exact class six and also shows that the group is metabelian.
The checker independently verifies the successive nonzero polynomial
vectors and the lower central orders $32,16,8,4,2,1$.

The established exclusion theorem now applies verbatim to this cover:
no section of $\Pi_U/\overline K_D$ satisfying the specified eighth
Kummer condition can match the prescribed point-section images at
the nine primes of $S$ and ordinary or cuspidal images at every other
place.  The nine ordinary centers here are precisely the ones in
\eqref{eq-puncture-c3-nine-centres}, and their harmonic invariant has been
independently checked above.  No center outside $S$ is included in
this invocation of the exclusion theorem.  Thus the exclusion is
one fixed local condition at nine places, not an exclusion depending
on infinitely many separately prescribed outside centers.

For the asserted family, perform the binary version of the harmonic
construction in the preceding proof.  Code every bit in coordinate
$0$ and maintain \eqref{eq-puncture-c3-allowed-harmonic} on both children of
every node.  The argument there proves that all these choices are
possible.  Push every resulting completed triple forward by
\eqref{eq-puncture-c3-pushforward}.  At every coding prime the source
coordinates $U_1,U_h$ have valuation zero, so the two possible
valuations $n_0$ and $0$ remain distinct in $A$.  The map to pushed
pairs is therefore injective.  Both pushed coordinates have infinitely
many nonzero ordinary integer valuations, and every pair has the
same nine prescribed centers.  It also has the required eighth
power class: the refinements preserve each source class modulo $4$,
and
\begin{equation}\label{eq-puncture-c3-eighth-condition}
 A^2B=64(U_0U_1U_h)^2,\qquad
 [A^2B]_8=[64(a_0a_1a_h)^2]_8=[64a^2]_8.
\end{equation}
Every branch satisfies every clause of the reciprocity theorem with
the same $b,d,p_*,S_0$, by its fixed-center construction.  This proves
the extra obstruction for the entire family rather than just for a
single member.

We spell out why the section exclusion is an exclusion of each pair
as a full Selmer image.  The map
$\Q_p^\times\longrightarrow\widehat{\Q_p^\times}$ is injective:
use the valuation, the finite unit torsion, and the separated $p$-adic
unit filtration.  Thus the ordered Kummer pair of an ordinary local
point determines that point uniquely at a finite prime.  A cuspidal
local section cannot have the same pair as an ordinary point.  At
the cusp $0$ its second coordinate is $1$, at $1$ its first coordinate
is $1$, and at infinity its two coordinates have ratio $-1$.
These follow by specializing the units $1-t$, $t$, and $(1-t)/t$
at the respective cusps.  For an ordinary point $x$ the first two
possibilities force $x=0$ or $x=1$, and the third forces
$1-x=-x$, all impossible on $U$.

Consequently any full Selmer section with one of our image pairs
would, at every $p\in S$, have the ordinary point-section image of
the prescribed $x_p$.  Its eighth-power class would be
\eqref{eq-puncture-c3-eighth-condition}, and its local images elsewhere would
be ordinary or cuspidal by the Selmer condition.  Projection to
\eqref{eq-puncture-c3-512-group} contradicts the fixed exclusion.  The same
locally matching exclusion holds in the full metabelian and class-six
quotients: the derived length and nilpotency calculation show that
their geometric quotients map to \eqref{eq-puncture-c3-512-group}, and the
maps preserve every local image under discussion.

Finally, the uniform exponent schedule makes the pushed pair modulo
each $N$ depend on a finite binary prefix.  The map is continuous.
Its injection and compact-image homeomorphism now follow exactly as
proved in the diagonal construction.  Its image has cardinality
exactly the continuum.  This is a family constructed for this one
fixed detector; none of the argument asserts that the detector
excludes every ordinary pair of infinite support.  Every clause of
the compact-family theorem is proved.
\end{proof}

\paragraph{Coding a bit before the coefficient refinement.}
The compact family can also be built using one coding prime at a time.
Run the preceding root-character invariant, and before the update of
coordinate $0$ at a binary node choose one prime $q$ larger than every
member of $S_0$ and larger than the next geometric bound, outside all
current supports.  Require it to split in $K_0,K_1,K_h$ and in the
current boundary splitting field at $T=0$; Chebotarev supplies it.
In the first child prescribe the exact center
\[
                  T_q=a_0^{\rm cur}q^{n_0},\qquad X_0=q.
\]
The other roots lift by the boundary splitting and Hensel, and $Y$ is
a unit.  In the second child use the geometric bound to choose an
interior point with every old root and $Y$ a unit.  The boundary
characters vanish in both children: the fields split at $q$ in the
first, and the roots are units in the second.  Protect this exact
center before applying the next refinement.  It is admissible for
the full zero-total-character invariant in either child.

The final source valuation at $q$ is $n_0$ in the first child and
$0$ in the second, while both other source valuations are zero.
The pushed first coordinate retains this difference.  Later updates
cannot change it, because their actual forgetful maps retain $T_q$.
Continue the usual private-prime choices at $0$ and $h$ to ensure
infinite support in both pushed coordinates.  Fix all admissible
choices at each finite node.  The uniform factorial schedule makes
every finite power class depend on a finite binary prefix; the first
separating coding prime proves injection.  The same compactness
argument gives a homeomorphism onto a compact continuum of pairs.
All nine centers, the eighth-power class, and the single fixed set
$S_0$ with its reciprocity sum are unchanged.  The detector argument
already proved therefore applies to this variant as well.

\paragraph{Finite verification and negative controls.}
A program verifies exact rational identities, local fourth-power conditions, all finite initialization
primes, the sign-control matrices, the order-$512$ action, and the
following controls.  It does not purport to replace the infinite
existence proofs by a finite experiment.
\begin{enumerate}
\item The affine search at $457$ fails, and the separately displayed
boundary lift succeeds.  Omitting this boundary case would leave a
hole in local solubility.
\item Replacing $c'+p_*$ by $c'+p_*^2$ keeps an old quartic point but
changes the new valuation from $1$ to $2$ and removes the half-invariant.
\item Dropping $-4$ from the exact factorization of $Y$ gives the wrong
individual symbols at $7$ and $139$.
\item As a positive reciprocity control, the rational number
$637445/36481$ has global Hilbert product $+1$ against $d$ when all
its possible nonzero-symbol places are included.  This control is
not substituted for any of the prescribed local centers.
\item The escaping construction deliberately has infinitely many
odd new valuations.  Its failed mod-$2$ restricted-product condition
is distinct from the compact family's satisfied restricted-product
conditions and nonzero character sum.
\end{enumerate}

\chapter{Explicit recognition and completed coordinates}
\label{ch:explicit-recognition-coordinates}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited. The chapter collects further cases in which a Selmer section of \(U\) with the lattices
of \(E_\lambda\) is shown to be \(s_\lambda\), and compares the Selmer sections of \(U\) with those of two
covers.

\rhitem{What it proves.}
The function \(u=1-1728/j\) is a unit on \(U\) minus five points and takes the value \(1\) at the three cusps; a
Selmer section of \(U\) that lifts to a Selmer section of this smaller curve, integral at almost all primes and
with cusps only among \(0,1,\infty\), is the section of a rational point
(Proposition~\tref{prop-legendre-modular-unit}; the lift is a hypothesis). The equality \(s=s_\lambda\) is
proved for \(\lambda=288\) (Corollary~\tref{cor-legendre-288}), \(11/50\)
(Corollary~\tref{cor-legendre-eleven-fifty}), \(3/17\) and \(2/19\) (Corollary~\tref{cor-legendre-joint-examples}),
\(10/23\) (Corollary~\tref{cor-legendre-ten-23}), \(35\) (Proposition~\tref{prop-legendre-35}) and \(36\)
(Proposition~\tref{prop-legendre-36}). The map \(t=4T(1-T)\) from the line minus
\(\{0,1,\tfrac12,\infty\}\) to \(U\) is an étale double cover, and it induces a bijection between the Selmer
sections above with coordinates \((A_0,A_1,A_{1/2})\) and the Selmer sections of \(U\) with coordinates
\(A=-4A_0A_1\), \(B=4A_{1/2}^2\) (Proposition~\tref{prop-puncture-harmonic-fibres});
Proposition~\tref{prop-puncture-cubic-fibres} is the corresponding statement for a cubic map, with an exception
at one prime. On the cubic \(X^3+Y^3=9Z^3\) minus the nine points with \(XYZ=0\): for the point
\(P=(1:2:1)\), which has infinite order, a prime \(\ell\ge5\) and \(a\ne0\) in \(\mathbb Z_\ell\), the element
\(a\,e_\ell P\) of the completed Mordell--Weil group, where \(e_\ell\) is the idempotent of
\(\widehat{\mathbb Z}\) at \(\ell\), is not the class of any Selmer section
(Proposition~\tref{prop-legendre-primary-multiples}).

\rhitem{What it rests on.}
Stix's method of a nonconstant unit \cite[Proposition~2 and Corollary~6]{StixBirational2015}; Stoll's descent theorem
\cite[Theorem~8.2]{sel-Stoll2007}; Freitas and Kraus on isomorphisms of torsion modules
\cite{sel-FreitasKraus2022}; Tate's uniformization \cite{sel-Tate1995}.

\rhitem{Scope.}
The direct tests use arithmetic specific to each parameter.
For the global comparison see p.~\pageref{par:iiib-gln-tripod}.
\end{readerhead}

\section{Recognition by a modular unit}
\begin{proposition}[A modular unit on the five-times punctured open]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-modular-unit}\ignorespaces
Put $U'=U\setminus\{-1,\tfrac12,2,t^2-t+1=0\}$.  Its unit
\begin{equation}
 u(t)=1-1728/j(t)=
       \frac{(t-2)^2(t+1)^2(2t-1)^2}{4(t^2-t+1)^3}
\end{equation}
has value one at each old cusp $0,1,\infty$.
A noncuspidal Selmer section of $U$ admitting a Selmer lift to $U'$
which is integral on $U'$ at almost every prime and whose local cusp
centers all belong to the old boundary is a rational point section.
The lift and its stated integrality and boundary conditions are hypotheses.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~2, p.~4, and Corollary~6, p.~6]{StixBirational2015}; \citet[Theorem~8.2]{sel-Stoll2007}; \citet[\S3, Corollary~5]{StixBirational2015}.} \begin{proof} This is the nonconstant-unit method of Stix
\cite[Proposition~2, p.~4, and Corollary~6, p.~6]{StixBirational2015},
adapted to the stated possible old-cusp localizations.  We give the
completion and boundary arguments explicitly.  The unit turns the
local conditions into a rational value with a finite fiber.
We then apply the full finite-support criterion,
Lemma~\ref{lem-legendre-finite-support}, whose human inputs are
Stoll's descent theorem and Stix's section-limit argument
\cite[Theorem~8.2]{sel-Stoll2007}\cite[\S3, Corollary~5]{StixBirational2015}.

Write \(d=t^2-t+1\).  Direct expansion gives
\[
 4d^3-27t^2(1-t)^2=(t-2)^2(t+1)^2(2t-1)^2.
\]
Together with \(j=256d^3/(t^2(1-t)^2)\), this proves the
formula.  Its zeros are exactly \(-1,1/2,2\), each of order two,
and its poles are the two roots of \(d\), each of order three.
The latter form one degree-two closed point over \(\mathbb Q\).
None lies on \(U'\).  The formula is
regular and nonzero at the old boundary, with value one at zero
and one.  The equal leading coefficients of numerator and
denominator give value one also at infinity.  Thus it is an
invertible regular function on \(U'\), and is nonconstant.

Let \(s'\) be the hypothesized Selmer lift, and put
\[
 C=(u)_*s'\in H^1(G_{\mathbb Q},\widehat{\mathbb Z}(1))
                  =\widehat{\mathbb Q^\times}.
\]
At an ordinary finite localization with center \(t_p\), its
restriction is \([u(t_p)]\).  At a cuspidal localization the
center is an old cusp by hypothesis, and its restriction is
\([1]\).  To justify the latter statement, the function extends
invertibly over that cusp and induces the constant value one on
its decomposition-group residue quotient; it kills geometric
cusp inertia.  Every splitting therefore gives the same Kummer
class, independently of the tangential extension.

Consequently the valuation of \(C\) at each finite prime is an
ordinary integer.  All but finitely many valuations are zero.
Indeed at an ordinary prime where the lift is integral on the
given open model, every regular unit and its inverse are integral,
so \(u(t_p)\) is a local unit.  Only finitely many primes of bad
model or coefficients need be discarded.  At a cuspidal prime
the value is one without any such exception.

Here is the elementary completion argument over \(\mathbb Q\).
The factorization of rational numbers gives
\[
 \mathbb Q^\times=\{\pm1\}\times\bigoplus_p p^{\mathbb Z}.
\]
For each positive integer \(n\), a class in the second factor
modulo \(n\) is specified by its finitely supported list of
valuation residues.  Hence its power completion injects into
\(\prod_p\widehat{\mathbb Z}\) by the valuation maps.  Let
\(n_p\in\mathbb Z\) be the valuations just obtained and set
\(b=\prod_pp^{n_p}\), a finite rational product.  The class
\(C/[b]\) has every valuation zero and so belongs to the
completed sign factor, which is just \(\{\pm1\}\).  Thus
\(C=[a]\) for some \(a\in\mathbb Q^\times\).

The local power-completion map on \(\mathbb Q_p^\times\) is
injective.  For precision, its valuation factor is \(\mathbb Z\);
the finite root-of-unity factor is separated by its own exponent;
and on a sufficiently small principal-unit subgroup the local
logarithm identifies successive power subgroups with arbitrarily
deep multiples of \(\mathbb Z_p\).  Their intersection is zero.
It follows that \(u(t_p)=a\) at every ordinary localization.

The old cusp classes cannot coincide with ordinary point classes
on \(U_{\mathbb Q_p}\). At the cusp \(0\), the regular unit
\(1-t\) has Kummer value \(1\), forcing \(1-t_p=1\) for any
coinciding ordinary class. At the cusp \(1\), the unit \(t\)
similarly forces \(t_p=1\). At infinity the regular unit
\((1-t)/t\) has value \(-1\), which would force
\((1-t_p)/t_p=-1\). Local Kummer injectivity makes each conclusion
incompatible with an ordinary point of \(U\).

There is at least one ordinary finite localization.  Since \(s\)
is noncuspidal, Proposition~\ref{prop-sel-density} gives a
density-one set of ordinary localizations on \(U\).  A cuspidal
localization of \(s'\) at an old cusp would push to a cuspidal
localization on \(U\), whereas cusps at newly deleted points are
excluded by the stated hypothesis.  Thus any such ordinary
localization of \(s\) is ordinary for \(s'\) as well.
At an ordinary point of \(U'\), the displayed identity gives
\(1-u(t)=1728/j(t)\ne0\).  Therefore \(a\ne1\).
If a finite localization of \(s'\) were cuspidal, its value one
would instead force \(a=1\) by the same local injectivity.  Hence
every finite localization of \(s'\) is ordinary.

The reduced fiber
\[
 Z=\bigl(u^{-1}(a)\subset\mathbf P^1_{\mathbb Q}\bigr)_{\rm red}
\]
is finite because \(u\) is nonconstant.  It is contained in
\(U'\): at its new zeros the value is zero, at its new poles it
is infinite, and at its old cusps it is one; all three values
differ from \(a\in\mathbb Q^\times\setminus\{1\}\).
Every finite local center of \(s'\) lies in \(Z(\mathbb Q_p)\).
The full finite-support lemma therefore identifies \(s'\) with
the section of a rational point of \(Z\).  Its cuspidal
alternative cannot occur because \(Z\subset U'\).
Pushforward along the inclusion \(U'\hookrightarrow U\) proves
that \(s\) is a rational point section, as asserted.
\end{proof}

\par\medskip\noindent\textbf{Scope of the local hypotheses.}
Integrality on \(U\) alone controls the old units \(t\) and \(1-t\),
and does not control distance from the newly deleted points.
At a new cusp the function \(u\) has nonzero order and its Kummer
pullback records a tangential class, multiplied by that order,
instead of a nonzero residue value.  For example its leading term
at \(t=-1\) is \(\tfrac34(t+1)^2\).  The unrestricted completed
class with valuations \(v_p(C)=p!\) has integer valuations and
defines a valid element of \(\widehat{\mathbb Q^\times}\), because
at each exponent only finitely many residues are nonzero; it cannot
come from a rational number.  Thus both ordinary integer valuations
and finite support are used in the completion argument above.
These controls identify the precise boundary of this proof.  They
do not assert that a nonpoint section exists when a stated hypothesis
is removed.

\section{Coupled contact examples and further proofs}
\subsection{Six applications of the coupled contact method}
The coupled tests keep one global comparison multiplier while
comparing its components at different physical primes. We first exclude
cuspidal localizations by the two Tate equations; if those equations
remain soluble, a good-prime unit or Frobenius equation can supply the
missing exclusion. Once at most one cusp label remains,
Theorem~\ref{thm-legendre-all-contact} recognizes the section.

The inputs are that theorem, the common multiplier coset of
Lemma~\ref{lem-legendre-common-coset}, and the support and dyadic
statements of Propositions~\ref{prop-legendre-ordinary-support}
and~\ref{prop-legendre-dyadic-range}. The final recognition uses
Stix's finite-support method \cite[Corollary~5, p.~5]{StixBirational2015},
as developed in Proposition~\ref{prop-sel-two-omitted}.
The Tate coefficients below come from the integral expansion
of Tate \cite[equation~(18), p.~5]{sel-Tate1995}.
These explicit applications impose no full-congruence conjugacy
hypothesis on the comparison.

We specify the finite arithmetic used below so that each exclusion is
a proof over an explicit finite ring. For an odd physical prime \(p\),
write
\[
 \lambda_p(r)=p^{-1}\log_p(r)\pmod p,\qquad
 d_p=p^{-1}\log_p(q_p/p^{N_p})\pmod p.
\]
For rational \(r\), first remove its power of \(p\). For a unit the
first quantity is calculated exactly by
\begin{equation}
 \lambda_p(r)=\frac{r^{p-1}-1}{p(p-1)}\pmod p.
 \label{eq-legendre-coupled-fermat-log}
\end{equation}
All the odd contacts used here have \(N_p\ge2\). Put
\[
 z=\frac{a^2(1-a)^2}{256(a^2-a+1)^3}=j(E_a)^{-1}.
\]
The expansion \(j(q)=q^{-1}+744+O(q)\) gives
\(q_p/z\in1+p^2\mathbb Z_p\). Hence
\(d_p=\lambda_p(z/p^{N_p})\). This uses the integral Tate
expansion \cite[equation~(18), p.~5]{sel-Tate1995}.
The cusp expansion in
Proposition~\ref{prop-legendre-cusp-tate} also gives
\begin{equation}
 q_p=\frac{t^2}{256}F(t),\qquad
 \log_p F(t)\equiv t\pmod{p^2}
 \quad\text{if }p\text{ is odd and }v_p(t)\ge1.
 \label{eq-legendre-coupled-nome-first-order}
\end{equation}
Indeed \(F(T)=1+T+O(T^2)\) over \(\mathbb Z[1/2]\), and the
higher logarithm terms have valuation at least two.
At two we use \(\log_2(2)=0\) and compute logarithms of odd
units by \(\tfrac12\log(r^2)\). The series
\(\log(1+w)=\sum_{k\ge1}(-1)^{k+1}w^k/k\) has the usual
valuation-controlled truncation: a term can be omitted modulo
\(p^M\) once \(kv_p(w)-v_p(k)\ge M\), and all later terms
are bounded using \(v_p(k)\le\log_p k\). Every number displayed
below therefore follows by rational arithmetic at finite precision.

In each test \(u_q\) denotes the coefficient-\(p\) component of
the same contact multiplier attached to the physical prime \(q\).
At an already proved ordinary prime it is exactly one. The square
conditions always refer to units. For odd \(p\), a unit is a square
in \(\mathbb Z_p\) precisely when its residue is a nonzero square;
this is simple-root Hensel lifting. At two, unit squares are exactly
\(1+8\mathbb Z_2\). These are the usual simple-root and Newton
forms of Hensel's lemma
\cite[Proposition~7.31 and Theorem~7.32, pp.~120--121]{sel-MilneANT}.

\emph{Precision of a good-prime packet.}
An odd-prime equation displayed after division by \(p\), modulo \(p\),
is an original Tate equation modulo \(p^2\). Thus the formal packet
of Theorem~\ref{thm-legendre-all-contact} may be taken with raw
precision \(M=2\) and \(L=\operatorname{lcm}(p^2,r-1)\).
Its projection to \(\operatorname{lcm}(p,r-1)\) suffices to
exclude a packet when the reduced equations already contradict one
another. When we assert solubility of a raw packet, we exhibit a
compatible lift to \(L\) as well.

\emph{Transport to the six cross-ratio parameters.}
The support and dyadic formulas give
\([A]_2=[a]_2\) and \([B]_2=[1-a]_2\) in
\(\mathbb Q^\times/\mathbb Q^{\times2}\). Indeed every contact
multiplier is odd; the affine dyadic exponents have the same parity
as the realized exponents, and at height two all three valuation
pairs have even entries. The signs are the realized signs in the
all-contact formulas.
The maps \(t\mapsto1-t\) and \(t\mapsto1/t\) generate the six
cross-ratio maps and preserve noncuspidal Selmer sections.
The corresponding Legendre systems are respectively the twists
by \(-1\) and by \(t\); this follows from \(x\mapsto1-x\) and
\(x\mapsto x/t\) in the defining cubic. At a section the latter
twist is the quadratic character of \(A\), which equals that of
\(a\). Consequently an ordered realization at \(a\) transports
to the ordered realization at the transformed parameter, with the
same permutation of the three marked points on both sides.
The inverse base map transports point sections back. Recognition
at any one parameter therefore proves recognition at all six.

\begin{corollary}[Recognition at two hundred eighty-eight]\leavevmode\clubpenalty=10000\relax\label{cor-legendre-288}\ignorespaces
Every noncuspidal Selmer section with an all-prime ordered integral realization $E_{288}$ is $s_{288}$. The conclusion holds for all six cross-ratio transforms; the initially potentially multiplicative dyadic place is included in the proof.
\end{corollary}
\begin{proof}
For \(a=288\), the supports are
\[
 a=2^5 3^2,\qquad 1-a=-7\cdot41,
\]
so \(T=\{2,3,7,41\}\), with labels zero at \(2,3\) and one
at \(7,41\). The dyadic valuation pair is
\((4+u_2,0)\), including the possibility of a cusp.
Suppose first that two is cuspidal. Its regular coordinate gives
\(u_7\log_2 7+u_{41}\log_2 41=0\). Exact calculation gives
\[
 \frac{\log_2 7}{4}\equiv6\pmod{16},\qquad
 \frac{\log_2 41}{4}\equiv2\pmod{16}.
\]
Thus \(3u_7+u_{41}\equiv0\pmod8\). The common unit-square
coset requires \(u_{41}\equiv u_7\pmod8\), which would give
\(4u_7\equiv0\pmod8\), impossible for odd \(u_7\).
Two is ordinary. In particular \(u_2=1\), and every coefficient
of the common multiplier is square.

At seven, the regular-coordinate equation, divided by seven and
reduced modulo seven, is
\[
 5u_2+2u_3+6=0\quad\text{in }\mathbb F_7.
\]
With \(u_2=1\) it forces \(u_3=5\), a nonsquare. Thus seven
is ordinary, and \(u_7=1\). At forty-one the full Tate-unit
equation is
\[
 8u_7+20u_{41}+20=0\quad\text{in }\mathbb F_{41}.
\]
It forces \(u_{41}=15\), a nonsquare modulo forty-one.
Thus forty-one is ordinary. Only the zero label at three remains
possible. The all-contact theorem gives \(s=s_{288}\).
The cross-ratio transport gives every stated transform, with the
dyadic case already included in the argument.
\end{proof}

\begin{corollary}[Frobenius exclusion at eleven fiftieths]\leavevmode\clubpenalty=10000\relax\label{cor-legendre-eleven-fifty}\ignorespaces
Every noncuspidal Selmer section with an all-prime ordered integral realization $E_{11/50}$ is $s_{11/50}$, and likewise for all six cross-ratio transforms. For one physical-eleven packet with good prime twenty-three, the unit constraints are soluble and the added Frobenius constraint is not.
\end{corollary}
\begin{proof}
Here \(h=1\), \(P=\{3,5,11,13\}\), and the contact labels
are one, infinity, zero, one in that order. The dyadic pair is
\((-1,-1)\). All odd coefficient multipliers are square.
At three, the regular-coordinate equation is
\[
 u_5+2u_{11}+1=0\quad\text{in }\mathbb F_3.
\]
Both square units reduce to one, so the left side is one.
Three is ordinary and \(u_3=1\).

Test the zero cusp at eleven. The two equations modulo eleven are
\[
 3u_5+u_{13}+5=0,\qquad
 6u_5+8u_{11}+6=0.
\]
The nonzero squares modulo eleven are \(1,3,4,5,9\).
Substitution of these five possible values of \(u_5\) shows
that exactly two triples remain:
\[
 (u_5,u_{11},u_{13})=(1,4,3),\quad(9,9,1)\pmod{11}.
\]
To use the good prime twenty-three, retain the same tuple modulo
\(22\), with all components odd. These triples lift uniquely to
\((1,15,3)\) and \((9,9,1)\) modulo \(22\). The good-prime
monomials are
\[
 A_{23}=2^{-1}5^{-2u_5}11^{u_{11}},\qquad
 B_{23}=2^{-1}3\,5^{-2u_5}13^{u_{13}}.
\]
For the first triple their sum is different from one; for the
second they are \((15,9)\), whose sum is one modulo twenty-three.
Here the displayed residues are the projection to modulus \(22\).
For the original equations modulo \(11^2\), use
\(L=\operatorname{lcm}(11^2,22)=242\).
Both integer tuples
\[
 (u_3,u_5,u_{11},u_{13})=(1,1,15,3),\qquad(1,9,9,1)
 \quad\bmod242
\]
are compatible lifts: \(15=35^2\), \(3=27^2\) and \(9=3^2\)
modulo \(121\), and all components are odd. The divided equations
vanish modulo eleven, so the original equations vanish modulo
\(121\). Thus the second tuple is an actual raw-packet solution
of the unit constraints. Direct point counting gives
\[
 \#E_{15}(\mathbb F_{23})=16,
 \qquad \#E_{11/50}(\mathbb F_{23})=
 \#E_{20}(\mathbb F_{23})=32.
\]
For clarity these are computed by the finite identity
\[
 \#E_t(\mathbb F_r)=r+1+
 \sum_{x\in\mathbb F_r}\left(\frac{x(x-1)(x-t)}r\right),
\]
where the Legendre symbol at zero is zero. The Frobenius condition
eliminates the remaining tuple. Eleven is ordinary and \(u_{11}=1\).

At thirteen the two equations are
\[
 2u_5+3u_{11}+3=0,\qquad
 10u_3+4u_5+3u_{13}+4=0\quad\text{in }\mathbb F_{13}.
\]
They give \(u_5=10\) and \(u_{13}=8\). The latter is a
nonsquare, so thirteen is ordinary. Only the infinity label at
five remains, proving recognition. Transport gives the six
cross-ratio parameters.
\end{proof}

\begin{corollary}[Recognition at three seventeenths and two nineteenths]\leavevmode\clubpenalty=10000\relax\label{cor-legendre-joint-examples}\ignorespaces
Every noncuspidal Selmer section with ordered integral realization at
$3/17$ or $2/19$ is the corresponding point section, and the same holds
for all six cross-ratio transforms.
\end{corollary}
\begin{proof}
For \(a=3/17\), the dyadic height is one and the odd contacts
\(3,7,17\) have labels zero, one, infinity. At three the regular
equation is \(2u_7+2=0\) modulo three. It forces the nonsquare
\(u_7=2\), so three is ordinary. At seven the Tate-unit equation
is \(6u_{17}+5=0\) modulo seven; it forces the nonsquare
\(u_{17}=5\). Thus seven is ordinary. Only infinity remains.

For \(a=2/19\), the dyadic height is again one, and the only odd
contacts are seventeen, with label one, and nineteen, with label
infinity. At seventeen the two equations are
\[
 4u_{19}+4=0,\qquad15u_{17}+8u_{19}+2=0
       \quad\text{in }\mathbb F_{17}.
\]
The first gives \(u_{19}=16\), and the second then gives
\(u_{17}=14\), a nonsquare. Seventeen is ordinary, so only
infinity remains. In both cases the all-contact theorem proves
the stated equality of sections; its ordinary contact identifies
the rational point. Cross-ratio transport proves every transform.
\end{proof}

\begin{corollary}[A good-prime exclusion at ten twenty-thirds]\leavevmode\clubpenalty=10000\relax\label{cor-legendre-ten-23}\ignorespaces
Every noncuspidal Selmer section with an all-prime ordered integral realization $E_{10/23}$ is $s_{10/23}$, and the conclusion holds for all six cross-ratio transforms. At this parameter each of the own-coefficient two-equation systems at $5,13,23$ has an exact square-unit solution over its local field. A finite good-prime relation supplies the additional exclusion.
\end{corollary}
\begin{proof}
For \(a=10/23\) the dyadic pair is \((1,0)\), and the odd
contacts \(5,13,23\) have labels zero, one, infinity. All odd
coefficient multipliers are square. In variables
\((u_5,u_{13},u_{23})\), the divided two-equation systems have
the following reductions, written \(Mv+c=0\):
\[
\begin{array}{c|c|c|c}
 p&M&c&\text{a square-unit solution modulo }p\\\hline
5&\begin{pmatrix}0&3&3\\2&0&1\end{pmatrix}
 &\binom03&(4,1,4)\\
13&\begin{pmatrix}12&0&0\\0&11&0\end{pmatrix}
 &\binom{10}{11}&(10,12,1)\\
23&\begin{pmatrix}14&8&0\\5&0&2\end{pmatrix}
 &\binom{17}{9}&(2,3,2).
\end{array}
\]
These are not merely finite-level witnesses. In the exact
\(\mathbb Z_p\)-linear equations obtained by dividing the actual
logarithms by \(p\), respectively choose the columns
\((u_5,u_{13})\), \((u_5,u_{13})\), and
\((u_{13},u_{23})\). Their determinants reduce to
\(-6\), \(132\), and \(16\), respectively, and are units at
the corresponding primes. Fix the remaining variable at the
displayed rational integer. Invert that two-by-two matrix over
\(\mathbb Z_p\). The unique exact solution has the displayed
residues, all of which are nonzero squares. Each of the three
exact two-equation systems therefore has a solution in square
units over its local field.

Nevertheless the first system has just the one square-unit
solution \((4,1,4)\) modulo five. The unique odd lift to modulus
ten is \((9,1,9)\). At the good prime eleven its monomials are
\[
 A_{11}=2\,5^9 23^{-9}=7,\qquad
 B_{11}=13\,23^{-9}=2\quad\text{in }\mathbb F_{11}.
\]
Their sum is nine, not one. The projection here is modulo ten;
the raw packet has \(L=\operatorname{lcm}(5^2,10)=50\).
The same integer tuple \((9,1,9)\) is a compatible square-unit
lift modulo fifty, since \(9=3^2\pmod{25}\), and it satisfies
the original cusp equations modulo \(25\). Every possible raw
tuple projects to this same tuple modulo ten and therefore fails
the good-prime relation. Thus the relation excludes the cusp at five. With \(u_5=1\), the regular equation at
thirteen is \(12+10=0\) modulo thirteen, which is false.
Thirteen is ordinary as well. Only infinity at twenty-three
remains, so the section is \(s_{10/23}\). Apply the proved
cross-ratio transport for the other parameters.
\end{proof}

\begin{proposition}[The full Tate class at thirty-five]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-35}\ignorespaces
Every noncuspidal Selmer section with ordered integral
realization $E_{35}$ is the point section $s_{35}$.
No square-multiplier or full-$H$ hypothesis is imposed.
The proof retains one global multiplier and compares its
coefficient-five squareclass at the distinct local primes
five and seventeen.
\end{proposition}
\begin{proof}
It suffices to use the stipulated ordered integral realization;
no additional ramification assertion is needed in the proof.
Here \(a=35\), \(1-a=-2\cdot17\), and the odd contacts
\(5,7,17\) have labels zero, zero, one. At physical five the
two equations, divided by five and reduced modulo five, are
\[
 u_{17}+2=0,\qquad4u_5+4=0.
\]
They force \(u_{17}=3\) and \(u_5=4\). Thus the
coefficient-five component of the multiplier at physical
seventeen is nonsquare, whereas that at physical five is square.
Lemma~\ref{lem-legendre-common-coset} forbids this for the one
fixed global multiplier. This does not assume in advance that
this multiplier is square. Five is ordinary; hence \(u_5=1\)
and the common multiplier is now square at every coefficient.

At physical seventeen the Tate-unit equation is
\[
 9u_{17}+10=0\quad\text{in }\mathbb F_{17}.
\]
It forces \(u_{17}=14\), which is nonsquare. Seventeen is
ordinary. Only zero at seven remains possible, and the
all-contact theorem proves \(s=s_{35}\).
\end{proof}

\begin{proposition}[Recognition at thirty-six]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-36}\ignorespaces
A noncuspidal Selmer section with ordered integral realization
$E_{36}$ is $s_{36}$.
\end{proposition}
\begin{proof}
Here \(a=36=2^2 3^2\), \(1-a=-5\cdot7\), and \(h=2\).
The three dyadic valuation branches must all be retained:
\((2,0),(0,2),(-2,-2)\). All odd coefficient multipliers
are square, and the odd contacts are three with label zero
and five and seven with label one.

On the branch \((2,0)\), the regular equation at five is
\(3u_3+4=0\) modulo five. It forces the nonsquare
\(u_3=2\), so five is ordinary. At seven the Tate-unit
equation is \(2u_5+u_7+2=0\) modulo seven. Since
\(u_5=1\), it forces \(u_7=3\), a nonsquare. Seven
is ordinary, leaving only the zero label.

On the branch \((0,2)\), the regular equation at three is
\(u_5+2u_7+1=0\) modulo three. On the branch \((-2,-2)\)
it is \(u_5+2u_7+2=0\). Square units at three both reduce
to one, so neither equality can hold. Thus three is ordinary
on either branch, leaving only the one label. The all-contact
theorem proves recognition in every branch and identifies the
point as thirty-six. In particular no potentially good dyadic
branch is silently discarded.
\end{proof}

\emph{Negative controls and the scope of the computations.}
At \(a=288\), the two divided dyadic rows modulo sixteen are
\[
 6u_7+2u_{41}=0,\qquad12u_2+4u_3=0.
\]
The tuple \((u_2,u_3,u_7,u_{41})=(1,1,1,5)\) satisfies both
if the common-coset condition is dropped, but its last two
entries do not have the same squareclass. At \(a=35\), the contact-five equations have
the unit solution \((u_5,u_7,u_{17})=(4,1,3)\); the failure is
precisely the common squareclass comparison, not a lack of unit
solutions. The exact local solutions at \(10/23\) show why
solubility of separate own-coefficient systems is insufficient.
At \(11/50\), the explicitly surviving good-prime unit tuple
shows why the Frobenius equation adds information.
All these calculations concern necessary conditions for a
cuspidal localization, not constructions of nonpoint Selmer
sections. Their contradictions are applied only through the
already proved all-contact theorem.

\subsubsection{Additional elimination and dyadic proofs}
The following arguments give three routes through the same
necessary contact conditions. The first eliminates the regular
coordinate before comparing the full Tate unit. The other two use
the dyadic multiplier or branch statement before the odd-prime tests.
Each proof uses the hypotheses of its stated result.

\begin{proof}[Alternative proof of Corollary~\ref{cor-legendre-joint-examples}]
For $a=3/17$ the coordinates are
\[
 A=3^u17^{-w},\qquad B=2\cdot7^v17^{-w}.
\]
At three the normalized logarithms of two and seven are both two modulo three, whereas $\log_3(17)/3=0$ modulo three. A zero cusp would give $2+2v_3=0$, impossible because the square unit $v_3$ equals one modulo three. Thus three is ordinary and $u=1$ globally.

At a one cusp at seven, regularity gives $w_7\log_7(17)=\log_7(3)$. The normalized logarithms of $2,3,17$ at seven are $5,1,4$ modulo seven, respectively. The true small parameter is $14/17$. By Proposition~\ref{prop-legendre-cusp-tate},
\[
 q_7=7^2 2^{-6}17^{-2}F(14/17),\qquad F(T)=1+T+O(T^2).
\]
It follows that
\[
 \frac{D_7}{7}\equiv-6\cdot5-2\cdot4+\frac2{17}=0\pmod7.
\]
The numerator of the full cusp equation, after its regular-coordinate relation, instead satisfies
\[
 \frac{-6\log_7(2)-2\log_7(3)}7
       \equiv-6\cdot5-2\cdot1=3\pmod7.
\]
It cannot equal $v_7D_7$ for an integral $v_7$. Thus seven is ordinary. Only the infinity label at seventeen remains, proving recognition.

For $a=2/19$, the exact coordinates are
$A=2\,19^{-w}$ and $B=17^v19^{-w}$, with square-unit odd components.
At a cusp-one localization at seventeen the regular equation gives
$w_{17}\log_{17}(19)=\log_{17}(2)$. The normalized logarithms are
$L_{17}(2)=4$ and $L_{17}(19)=13$.
The numerator of the full Tate equation is therefore
$-10\log_{17}(2)$, with normalized residue eleven. The true small
parameter is $17/19$, so its normalized unit-nome logarithm is
$-8\cdot4-2\cdot13+1/19=2\pmod{17}$. Thus the full comparison
requires $v_{17}=11/2=14\pmod{17}$, a nonsquare. Seventeen is
ordinary; only the infinity label at nineteen remains. The all-contact theorem recognizes the point in each case.
The cross-ratio transport established above finishes both assertions.
\end{proof}

\begin{proof}[Alternative proof of Proposition~\ref{prop-legendre-35}]
The dyadic height is one, with pair $(0,1)$, so every odd
component of the global multiplier is square by
Proposition~\ref{prop-legendre-dyadic-range}. The exact coordinates are
$A=5^\beta7^\gamma$, $B=-2\,17^\alpha$, with square-unit odd
components. A nonpoint section would need both labels zero and one,
and the only label-one prime is seventeen.
At that cusp the formal class is $B^2/256$ and the true small
parameter is $1-35=-34$. The two split Tate extensions give
\[
 -6\log_{17}(2)=\alpha_{17}
       \bigl(-6\log_{17}(2)+\log_{17}F(-34)\bigr).
\]
By \eqref{eq-legendre-coupled-fermat-log}, $L_{17}(2)=4$, and
\eqref{eq-legendre-coupled-nome-first-order} gives normalized numerator ten and
denominator eight. Thus $\alpha_{17}=10/8=14\pmod{17}$, a
nonsquare, contradicting the common multiplier condition. Only cusp
zero remains, so the one-label recognition criterion gives $s=s_{35}$.
This proof uses the height-one dyadic restriction to establish
the odd squareclass condition before testing seventeen. The first
proof instead obtains that restriction by comparing the single
coefficient-five squareclass at two distinct physical primes.
\end{proof}

\begin{proof}[Alternative proof of Proposition~\ref{prop-legendre-36}]
We finish with $\lambda=36=4\cdot9$.
At the odd potentially multiplicative primes $3,5,7$,
the labels are respectively zero, one, one, with
contact orders two, one, one.
The dyadic pair is $(2,0)$ by Proposition~\ref{prop-legendre-dyadic-pair}, since $36\equiv0\pmod9$.
Signs, the finite-support Kummer map and the full
integral Tate valuation comparison give
\begin{equation}
 A=4\cdot3^{\alpha},\qquad B=-5^{\beta}7^{\gamma},
 \qquad X=\alpha/2,\ \beta,\gamma\in\widehat{\mathbb Z}^\times.
\label{eq-legendre-thirty-six-alt-9}
\end{equation}
At ordinary bad primes the same statement follows from
the exact local parameter in Proposition~\ref{prop-legendre-ordinary-support}.
Keeping the same global multiplier as above, the
paired local Tate comparisons give
\begin{equation}
 X_\ell=\frac{a_{3,\ell}^2}{\Delta_\ell},\qquad
 \beta_\ell=\frac{a_{5,\ell}^2}{\Delta_\ell},\qquad
 \gamma_\ell=\frac{a_{7,\ell}^2}{\Delta_\ell},
       \qquad a_{q,\ell}\in\mathbb{Z}_\ell^\times.
\label{eq-legendre-thirty-six-alt-10}
\end{equation}
In particular all three quantities are square units
at every odd coefficient by Proposition~\ref{prop-legendre-dyadic-range}.

A cusp at five would have label one and regular
coordinate $A_5=1$.  Its coefficient-five logarithm
would give
\begin{equation}
          X_5=-\frac{\log_5(2)}{\log_5(3)}
                      \equiv-2/4=2\pmod5.
\label{eq-legendre-thirty-six-alt-11}
\end{equation}
Here $\log_5(2)\equiv10$ and
$\log_5(3)\equiv20\pmod{25}$, so both logarithms
have exact valuation one and division is valid.
The residue two is a nonsquare, contradicting
\eqref{eq-legendre-thirty-six-alt-10}.  Thus the local section at five is
ordinary.  Proposition~\ref{prop-legendre-ordinary-support} fixes its exact value at $36$ and
therefore fixes the full global exponent $\beta=1$.

A cusp at seven would also have label one.
Its actual ordinary Tate parameter and formal cusp
Tate class are, respectively,
\begin{equation}
 q_7=\frac{(-35)^2}{256}F(-35),\qquad
          \frac{B^2}{256}
                  =\frac{5^2 7^{2\gamma}}{256}.
\label{eq-legendre-thirty-six-alt-12}
\end{equation}
These representations are split at seven: the nodal
slopes at contact one are $\pm1$ on both sides.
Their valuation ratio is $\gamma_7$.
The full coefficient-seven Tate extension equality
of Proposition~\ref{prop-legendre-cusp-tate} and
Lemma~\ref{lem-legendre-common-coset}, with $\log_7(7)=0$, is consequently
\begin{equation}
 2\log_7(5)-8\log_7(2)
     =\gamma_7\bigl(2\log_7(5)-8\log_7(2)
                                  +\log_7 F(-35)\bigr).
\label{eq-legendre-thirty-six-alt-13}
\end{equation}
The integral inverse-nome series and its logarithm
give $\log_7 F(-35)\equiv-35\pmod{49}$ by
\eqref{eq-legendre-coupled-nome-first-order}.  The exact normalized logarithms are
\begin{equation}
       \log_7(5)/7\equiv1,
                   \qquad \log_7(2)/7\equiv5\pmod7.
\label{eq-legendre-thirty-six-alt-14}
\end{equation}
Thus, after division by seven, the numerator in
\eqref{eq-legendre-thirty-six-alt-13} is $2-40=4\pmod7$ and its denominator
is $4-5=6\pmod7$.  This denominator is a unit,
and the equality forces
\begin{equation}
                         \gamma_7\equiv4/6=3\pmod7.
\label{eq-legendre-thirty-six-alt-15}
\end{equation}
Three is a nonsquare modulo seven, again contradicting
\eqref{eq-legendre-thirty-six-alt-10}.  Hence no label-one cusp remains.
The only possible label is zero at three, so Proposition~\ref{prop-sel-two-omitted}
proves that the full section is a rational point.
The ordered primitive-isogeny argument of Theorem~\ref{thm-sel-realization} fixes
that point at $36$.
\end{proof}

\section{Exact harmonic and cubic section fibers}
\subsection{Exact fibers under the harmonic and cubic maps}

For a field $k$, write
\[
 \widehat{k^\times}=\varprojlim_{m\geq1}k^\times/k^{\times m},
 \qquad
 M_{k,\ell}=\varprojlim_n k^\times/k^{\times\ell^n}.
\]
The transition ordering in the first limit is divisibility.  The global
completion need not be compact.  We write $M_\ell=M_{\Q,\ell}$ and use
multiplicative notation for its elements; a zero primary component is
therefore written $1$.  A rational number inside a completion denotes its
Kummer class.  On a punctured line with coordinate $T$, the old coordinate
at a finite puncture $c$ is the class of $T-c$.  On
$U=\mathbf P^1\setminus\{0,1,\infty\}$ the two coordinates are $t$ and
$1-t$.  These are absolute Kummer coordinates, obtained from the indicated
morphisms to $\mathbf G_m$ with its identity base point.

All section classes below are continuous splittings of the full arithmetic
fundamental-group sequence, modulo conjugacy by the geometric fundamental
group.  The local Selmer condition is the stated point-or-cusp condition
at finite places together with the stated real point-component condition.
No passage to a one-prime fundamental group is made.

\begin{lemma}[Coefficients, torsion, and ordinary local elements]
\leavevmode\clubpenalty=10000\relax\label{lem-c3-hc-completions}\ignorespaces
The following assertions hold.
\begin{enumerate}
\item The group $\widehat{\Q^\times}$ is the product of its groups $M_\ell$.
Its elements have a sign and valuation coefficients
$(z_q)_q$ with $z_q\in\widehat\Z$, subject to the condition that for every
$m$ all but finitely many $z_q$ vanish modulo $m$.
Its subgroup killed by $2$ is exactly $\{1,-1\}$.
\item The map $\widehat{\Q^\times}\to\prod_p\widehat{\Q_p^\times}$ is injective.
\item The map $\Q_p^\times\to\widehat{\Q_p^\times}$ is injective.
If $p\ne\ell$, an ordinary element of $\Q_p^\times$ whose completed
class has only an $\ell$-primary component belongs to
$\mu_{\ell^\infty}(\Q_p)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Unique factorization gives
$\Q^\times=\{\pm1\}\oplus\bigoplus_q\Z[q]$.
Taking the quotients by $m$th powers and then their inverse limit gives
the displayed coefficient description: at each finite level a rational
number has finite support, and conversely this finite-support condition
at every level defines a compatible system.  The Chinese remainder
theorem, first at each finite level and then in the inverse limit, gives
the primary product decomposition.  The sign occurs only in the
$2$-primary factor.  Multiplication by $2$ is injective on $\widehat\Z$,
so the only $2$-torsion is the displayed sign subgroup.

The local valuation of the global class at $p$ is $z_p$.  If all local
classes vanish, every coefficient vanishes.  The possible remaining
class $-1$ is detected, for example, in
$\Q_3^\times/\Q_3^{\times2}$.  This proves (2), also the all-finite-place case of
Proposition~\ref{prop-puncture-completion-image}.

The simple-root form of Hensel lifting used here follows by choosing
one digit at a time: if $P(b_m)$ is divisible by $p^m$ and
$P'(b_m)$ is a unit, there is a unique $d$ modulo $p$ such that
$P(b_m+p^m d)$ is divisible by $p^{m+1}$, and completeness gives
the root.  Applying this to $X^{p-1}-1$, for odd $p$, gives
\[
 \Q_p^\times=p^\Z\times\mu_{p-1}\times(1+p\Z_p).
\]
For $p=2$ use
$\Q_2^\times=2^\Z\times\{\pm1\}\times(1+4\Z_2)$.
The principal-unit factor is pro-$p$.  More explicitly, the binomial
formula gives
$v_p((1+p^r u)^p-1)=r+1$ for $p$ odd and $r\geq1$, and the analogous
formula for $p=2$, $r\geq2$, when $u$ is a unit.  Its power subgroups
therefore recover its usual complete topology.  To see surjectivity
onto each next principal-unit layer, the normalized power polynomial
$((1+p^r u)^p-1)/p^{r+1}$ is $u$ modulo $p$ in these ranges, so
the same digit lifting applies.  Powers prime to $p$ are also
automorphisms by simple-root lifting.  Thus its power completion is itself.
The valuation factor becomes $\widehat\Z$, the finite root-of-unity
factor remains unchanged, and the ordinary multiplicative group injects.
An integer valuation lying in just one primary component of
$\widehat\Z$ must be zero: it vanishes in $\Z_r$ for a prime $r\ne\ell$.
If $p\ne\ell$, the principal-unit component is also zero.  Only the
$\ell$-power roots of unity in the finite unit factor can remain.
\end{proof}

\begin{lemma}[Two coordinate ratios]
\leavevmode\clubpenalty=10000\relax\label{lem-c3-hc-two-circles}\ignorespaces
Let $x\in\Q\setminus\{0,1\}$ and $y\in\Q_p\setminus\{0,1\}$.
If both $y/x$ and $(y-1)/(x-1)$ are roots of unity, then $y=x$.
\end{lemma}

\begin{proof}
Write $y=x\zeta$ and $y-1=(x-1)\eta$.  The roots of unity generate a
number field embedded in $\Q_p$.  Embed that number field in $\mathbb C$ instead,
and denote the image of $y$ by $z$.  Rationality of $x$ gives
$|z|^2=x^2$ and $|z-1|^2=(x-1)^2$.  Subtraction gives
$\operatorname{Re}(z)=x$, and the first equality then gives
$\operatorname{Im}(z)=0$.  The embedding is injective, so $y=x$.
\end{proof}

\begin{lemma}[Lifts and the local conditions]
\leavevmode\clubpenalty=10000\relax\label{lem-c3-hc-section-lifts}\ignorespaces
Let $Y\to X$ be a geometrically connected finite étale cover of smooth
geometrically connected curves over a field $k$, let $\Pi=\pi_1(X)$, and let $H=\pi_1(Y)\subset\Pi$ be the subgroup
obtained from compatible geometric base points.  A section $s:G_k\to\Pi$
lifts if and only if the associated action of $s(G_k)$ on the finite
fiber $\Pi/H$ has a fixed point.  If there is exactly one fixed point,
the lift is unique up to geometric conjugacy.

A lift of a point section is a point section of a rational point in its
finite fiber.  A lift of a cuspidal section is cuspidal.  Consequently the
stated local point-or-cusp and real point-component conditions survive
lifting through the two covers under consideration. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~3.1, p.~27]{sel-MilneLEC}.} \begin{proof} The finite-cover classification identifies the fiber with the transitive
$\Pi$-set $\Pi/H$ \cite[Theorem~3.1, p.~27]{sel-MilneLEC}.  Geometric connectedness
means that the geometric subgroup $\Delta$ acts transitively on this
set.  A fixed coset $\delta H$ is equivalent to
$\delta^{-1}s(G_k)\delta\subset H$ and hence gives a lift.  Two choices
of $\delta$ in the same coset change the lift by geometric conjugacy in
$H$.  More precisely, the fiber on section classes is the set of fixed
cosets modulo the action of the geometric centralizer of $s$.
This proves existence and the uniqueness assertion.

If $s$ is a point section, its action on the finite fiber is the usual
$G_k$-action on the geometric points of $Y_x$; a fixed point is a
$k$-point of $Y_x$.  This proves the point assertion, including after
conjugating a representative of $s$.  At a boundary point, let $D_x$
be the decomposition group in the compactification, conjugated along
with the chosen lift.  A decomposition group is the stabilizer of an
extended boundary valuation in the universal cover.  Its stabilizer
inside $H$ is therefore $D_x\cap H$, the decomposition group of the
corresponding boundary point upstairs, and this subgroup contains the section
image.  In particular it surjects onto $G_k$.  This is the usual
decomposition-group description from extending the boundary valuation
to the finite function-field extension; it does not assert
$D_x\subset H$.  Thus the lifted section is cuspidal.

At the real place a point-component class has a representative given
by a real point.  The same fixed-point argument gives a real point
upstairs and hence a real component.  If the real Selmer convention
also includes a cuspidal representative, the preceding intersection
argument applies directly.  For these split punctured real lines its
two possible tangent signs are precisely the two adjacent real
components: conjugation acts by inversion on the procyclic inertia,
and its splitting classes are
$H^1(C_2,\widehat\Z(1))=\widehat\Z/2\widehat\Z$.
The two directions of a real local parameter realize these classes.
Thus neither convention discards the real condition.
\end{proof}

\begin{lemma}[An ordinary pair excludes finite cusps]
\leavevmode\clubpenalty=10000\relax\label{lem-c3-hc-ordinary-not-cusp}\ignorespaces
If a local Selmer section of $U$ has Kummer coordinates
$(\kappa_p(t_p),\kappa_p(1-t_p))$ for
$t_p\in\Q_p\setminus\{0,1\}$, it is the point section at $t_p$.
\end{lemma}

\begin{proof}
At the cusp $0$, the unit $1-t$ specializes to $1$, so every section
of its decomposition group has second coordinate $1$.  At the cusp
$1$, the first coordinate is $1$.  At infinity, the regular unit
$(1-t)/t$ specializes to $-1$, so the coordinates obey $B=-A$.
These facts follow by applying the unit morphism on the local
compactification to the section; the extending unit has no inertia
contribution.  By Lemma~\ref{lem-c3-hc-completions}(3), the three relations
would respectively force $t_p=0$, $t_p=1$, or $1-t_p=-t_p$.
All are impossible.  The section must therefore be a point section;
its first Kummer coordinate and the same injectivity force its point
to be $t_p$.
\end{proof}

\begin{proposition}[The harmonic map and its exact section fibers]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-harmonic-fibres}\ignorespaces
The section fiber consists of locally point-or-cusp geometric sections with the displayed fixed global Kummer coordinates, taken up to geometric conjugacy. Let
$V=\mathbf P^1_\Q\setminus\{0,1,\tfrac12,\infty\}$ and
$U=\mathbf P^1_\Q\setminus\{0,1,\infty\}$.
The map $t=4T(1-T)$ is a finite étale cover $f:V\to U$
of degree two, with deck involution $T\mapsto1-T$.
For every completed global triple
$(A_0,A_1,A_{1/2})$ whose localization at each finite
prime is the triple of an ordinary point of $V$, put
$A=-4A_0A_1$ and $B=4A_{1/2}^2$.
Pushforward gives an exact bijection
\[
 \operatorname{Sec}_{\rm Sel}(V;A_0,A_1,A_{1/2})
       \xrightarrow{\ \sim\ }
 \operatorname{Sec}_{\rm Sel}(U;A,B).
\]
The real Selmer condition is retained.
The two possible global lifts before fixing the old
coordinates differ by the single deck involution,
which sends the old triple to
$(-A_1,-A_0,-A_{1/2})$.

For compatible rational base points write
$\Lambda=\pi_1(V_{\overline\Q})\triangleleft
\Delta=\pi_1(U_{\overline\Q})$ and set
$H_4=\ker(\Lambda\to\Lambda^{\rm ab}/4)$,
$K_4=\overline{H_4^2[H_4,H_4]}$.
Then $K_4$ is normal in $\Delta$ and is stable under the
point-induced arithmetic action.  There are actual
arithmetic quotient maps with geometric sequence
\[
 \begin{gathered}
 1\longrightarrow\Lambda/K_4\longrightarrow\Delta/K_4
       \longrightarrow C_2\longrightarrow1,\\
 |\Lambda/K_4|=2^{135},\qquad|\Delta/K_4|=2^{136}.
 \end{gathered}
\]
Both the third-derived quotient $\Delta/\Delta'''$ and
the lower-central quotient $\Delta/\Gamma_{136}\Delta$
map onto $\Delta/K_4$, compatibly with the arithmetic
extensions.  These assertions prove the stated
comparison maps without asserting the existence of
an obstructed harmonic completed triple.
\end{proposition} \sourcecredit{The inputs are \citet[Expos\'e~IX, Th\'eor\`eme~6.1 and Corollaire~6.4,
pp.~195--196]{SGA1}; \citet[Remark~3.3(c) and Theorem~3.4, pp.~27--28]{sel-MilneLEC}.} The comparison is obtained by lifting the square root of $1-t$ and
fixing its global sign.  The remaining coordinates are then detected
at the finite places.  The finite quotient is computed from the
index-$64$ subgroup of a free profinite group of rank three, and the
factor maps follow from commutators and the order of this finite
$2$-group.

\begin{proof}[Proof of Proposition~\ref{prop-puncture-harmonic-fibres}]
The polynomial map has degree two, with its finite branch point
$T=1/2$ above $t=1$ and its other branch point at infinity.  Its full
inverse image of $\{0,1,\infty\}$ is
$\{0,1,1/2,\infty\}$.  Its restriction is therefore finite étale of
degree two.  The two identities
\begin{equation}\label{eq-c3-hc-harmonic-units}
 t=-4T(T-1),\qquad 1-t=4(T-1/2)^2
\end{equation}
give the coordinate formula in the statement.

Take any target section class with coordinates $(A,B)$.  The cover
adjoins $2T-1=\sqrt{1-t}$.  Since $B=4A_{1/2}^2$, its squareclass
is trivial globally.  The section action on the quadratic fiber is
therefore trivial, and both geometric points of that fiber are fixed.
Lemma~\ref{lem-c3-hc-section-lifts} gives global lifts.

\emph{The literal quadratic character.}
The arithmetic and geometric exact sequences, with their rational-point
splittings, are the classical geometric base-change sequences
of SGA~1 \cite[Expos\'e~IX, Th\'eor\`eme~6.1 and Corollaire~6.4,
pp.~195--196]{SGA1}; the finite-cover correspondence is the one
used in Lemma~\ref{lem-c3-hc-section-lifts}.
For the compatible rational base points $R$ and $t_0=f(R)$, the
quadratic quotient of the arithmetic group is
$\mu_2\times G_\Q$: the point splitting has zero character because
$1-t_0=(1-2R)^2$.  The $G_\Q$-action on $\mu_2$ is trivial, so
there is no nonzero coboundary.  Thus the vanishing Kummer
squareclass of $B$ means that the representative section has
literally zero quotient character and lies in $\pi_1(V,R)$.
This describes the literal arithmetic lifting step for these base points.

For one lift write
its coordinates as $(X_0,X_1,X_{1/2})$.  The second identity in
\eqref{eq-c3-hc-harmonic-units} implies
\[
 (X_{1/2}/A_{1/2})^2=1.
\]
By Lemma~\ref{lem-c3-hc-completions}(1), this ratio is $1$ or $-1$.
The deck involution changes the old coordinates by
\begin{equation}\label{eq-c3-hc-harmonic-deck}
 (X_0,X_1,X_{1/2})\longmapsto
 (-X_1,-X_0,-X_{1/2}).
\end{equation}
Exactly one choice therefore has $X_{1/2}=A_{1/2}$.

At each finite prime the prescribed center $T_p$ gives the ordinary
target center $t_p=f(T_p)$.  By
Lemma~\ref{lem-c3-hc-ordinary-not-cusp} the target local section is that
point section, and every lift is a point section at one of
$T_p,1-T_p$.  For the selected lift, equality of the third local
coordinate forces its point to be $T_p$, by local Kummer injectivity.
Consequently its other two coordinates agree with $A_0,A_1$ at every
finite prime and hence agree globally by
Lemma~\ref{lem-c3-hc-completions}(2).  The real local condition survives
by Lemma~\ref{lem-c3-hc-section-lifts}; it was not inferred by omitting
the real place from the Selmer definition.

There are at most two lift classes: the general coset description in
Lemma~\ref{lem-c3-hc-section-lifts} has just two fixed cosets.  They are
distinct, because their third coordinates differ by the nontrivial
global class $-1$, whereas geometric conjugacy preserves Kummer
coordinates.  Formula~\eqref{eq-c3-hc-harmonic-deck} shows that precisely
one is in the prescribed old fiber.  Conversely every section in that
old fiber pushes forward into the target fiber, by
\eqref{eq-c3-hc-harmonic-units} and local functoriality.  This proves the
bijection on full section classes and the assertion before fixing
the coordinates.

We next construct the claimed actual arithmetic quotients.  The
Riemann existence comparison and invariance under algebraically
closed extensions in characteristic zero identify the geometric
groups of the three- and four-punctured lines with free profinite
groups of ranks two and three, respectively \cite[Remark~3.3(c) and Theorem~3.4, pp.~27--28]{sel-MilneLEC}.  One can see the ranks directly by cutting
the corresponding punctured complex spheres along arcs: they retract
onto bouquets of two and three circles.  Thus
\[
 \Delta\simeq\widehat F_2,\qquad
 \Lambda\simeq\widehat F_3,
 \qquad \Lambda/H_4\simeq(\Z/4\Z)^3.
\]
The subgroup $H_4$ has index $64$ in $\Lambda$.  To compute its rank
without assuming a profinite rank formula, consider the covering
graph of a bouquet of three circles associated with the quotient
$F_3\to(\Z/4\Z)^3$.  It has $64$ vertices and $192$ positively
oriented edges.  A spanning tree has $63$ edges, leaving
$192-63=129$ free generators.  The full profinite topology on a
finite-index subgroup of $F_3$ is induced from $F_3$: the normal core
in $F_3$ of any finite-index subgroup of it is again finite index.
Completing therefore identifies this free group of rank $129$ with
$H_4$.  Its maximal abelian quotient of exponent two is
\[
 H_4/K_4\simeq(\Z/2\Z)^{129}.
\]
It follows that
\[
 |\Lambda/K_4|=4^3\,2^{129}=2^{135},\qquad
 |\Delta/K_4|=2^{136}.
\]

The subgroup $H_4$ is characteristic in $\Lambda$, and $K_4$ is
characteristic in $H_4$, hence in $\Lambda$.  The cover is a quadratic
Galois cover over $\Q$, so $\Lambda\triangleleft\Delta$.  Choose,
for example, the compatible rational base points $T=2$ and $t=-8$.
The associated arithmetic splitting preserves $\Lambda$, because
the cover and its chosen point are defined over $\Q$.  Therefore
$K_4$ is normal in the entire arithmetic group $\Pi_U$.
In particular the quotients are genuine profinite arithmetic groups,
not merely abstract finite groups with an unspecified outer action:
\[
 1\longrightarrow\Delta/K_4\longrightarrow\Pi_U/K_4
    \longrightarrow G_\Q\longrightarrow1,
 \qquad
 1\longrightarrow\Lambda/K_4\longrightarrow\Pi_V/K_4
    \longrightarrow G_\Q\longrightarrow1.
\]
The inclusions give the displayed geometric exact sequence with
quotient $C_2$.

All commutator subgroups in what follows are closed.  Since
$\Delta/\Lambda$ is abelian,
\[
 \Delta'\subset\Lambda,\qquad
 \Delta''\subset[\Lambda,\Lambda]\subset H_4,
 \qquad
 \Delta'''\subset[H_4,H_4]\subset K_4.
\]
This gives the third-derived factor map.  For the lower central
series use $\Gamma_1G=G$ and
$\Gamma_{i+1}G=\overline{[G,\Gamma_iG]}$.
Set $G=\Delta/K_4$.  It is a finite $2$-group of order $2^{136}$,
and $K_4\subset\overline{\Delta^2[\Delta,\Delta]}$, so $G$ maps
onto $(\Z/2\Z)^2$.  Thus $|G^{\mathrm{ab}}|\geq4$.
A finite $p$-group is nilpotent: its nontrivial center follows from
the class equation, and induction on its order applied to the
quotient by the center proves the assertion.  If $G$ has class $c$,
every lower-central factor through $\Gamma_cG$ is nontrivial, and
\[
 2^{136}=|G|\geq4\,2^{c-1}.
\]
Hence $c\leq135$ and $\Gamma_{136}\Delta\subset K_4$.
Both $\Delta'''$ and $\Gamma_{136}\Delta$ are characteristic in
$\Delta$ and hence normal in $\Pi_U$.  The resulting maps
\[
 \Pi_U/\Delta'''\longrightarrow\Pi_U/K_4,
 \qquad
 \Pi_U/\Gamma_{136}\Delta\longrightarrow\Pi_U/K_4
\]
are surjections over the identity of $G_\Q$, and restrict to the
claimed geometric factor maps.  No part of this construction asserts
the existence of a completed triple whose section fiber is empty.
\end{proof}

\emph{The quadratic localization problem.}
For a nontrivial squareclass $D\in\Q^\times/\Q^{\times2}$, put
$K_D=\Q(\sqrt D)$, let $\mathcal P_D$ be its unramified inert
rational primes, and set
\[
 \Pi_D=\{\ell:K_D\subseteq\Q(\mu_{\ell^\infty})\}.
\]
The following arguments determine the possible failure of detection
on this quadratic Frobenius coset.

\begin{lemma}[A cyclotomic radical bound]
\leavevmode\clubpenalty=10000\relax\label{lem-c3-hc-cyclotomic-bound}\ignorespaces
Let $N=\ell^n$, $F_n=\Q(\mu_N)$, and $a\in\Q^\times$.
If $a$ is an $N$th power in $F_n$, then:
\begin{enumerate}
\item for odd $\ell$, $a$ is an $N$th power in $\Q$;
\item for $\ell=2$, $n\geq2$, every rational valuation of $a$ is
divisible by $2^{n-2}$.
\end{enumerate}
Consequently, if a compatible class in $M_\ell$ becomes trivial at
level $\ell^n$ in $F_n$ for every $n$, it is trivial in $M_\ell$.
\end{lemma}

\begin{proof}
Suppose first that $N$ is odd.  From any $N$th root in $F_n$, multiplying
by a suitable element of $\mu_N$ gives the unique real root $\alpha$.
The extension $F_n/\Q$ is abelian.  Complex conjugation therefore
commutes with every automorphism, so every conjugate of a real
element of $F_n$ is real.  The polynomial $X^N-a$ has only one real
root.  All automorphisms fix $\alpha$, and $\alpha\in\Q$.

Now let $N=2^n$, $n\geq2$.  If $a>0$, choose its positive real
$N$th root $\alpha$ in $F_n$.  All conjugates are real and are
therefore $\pm\alpha$.  It follows that $\alpha^2\in\Q$ and
$a\in\Q^{\times N/2}$.  If $a<0$, choose any root $\alpha\in F_n$
and put $\beta=\alpha\overline\alpha>0$.  Then
$\beta^{N/2}=|a|$, and the same abelian argument shows that the
conjugates of $\beta$ are $\pm\beta$.  Thus $\beta^2\in\Q$ and
$|a|\in\Q^{\times N/4}$.  This proves the valuation bound.

For a compatible $2$-primary class, a representative $a_n$ at level
$2^n$ has each valuation divisible by $2^{n-2}$.  Compatibility
forces every $2$-adic coefficient to be zero.  The only possible
remaining element is the sign.  At $n=1$ the field $F_1=\Q$, so
triviality at that level also kills the sign.  The odd case is already
trivial at every level.  Notice that the last conclusion uses the
whole compatible tower, not a finite-level local-to-global assertion.
\end{proof}

\emph{A sharper dyadic bound by cyclotomic enlargement.}
The dyadic radical bound also has a stronger proof using one larger
cyclotomic field.  Suppose $a\in\Q^\times$ has a $2^r$th root
$\alpha$ in $\Q(\mu_{2^r})$, where $r\geq1$.
If $a>0$, its positive real root lies in that abelian field, all its
conjugates are among its two possible real roots, and its square is rational.
Hence $a\in\Q^{\times2^{r-1}}$.
If $a<0$, divide $\alpha$ by a primitive $2^{r+1}$st root of unity.
The result is a $2^r$th root of $-a$ in
$\Q(\mu_{2^{r+1}})$, since that root of unity has $2^r$th power $-1$.
Multiplication by a $2^r$th root of unity makes this root positive.
The same abelian real-root argument shows that its square is rational,
and consequently $a\in-\Q^{\times2^{r-1}}$.

Apply this at level $2^{n+1}$ to a compatible $2$-primary class
whose level classes become powers in the corresponding cyclotomic
fields.  Its class modulo $2^n$ is $1$ or $-1$ for every $n$.
Those two classes are distinct and the transition maps preserve
their signs, so the entire class is one fixed global sign.
In the localization argument one may exclude the negative sign
directly at any odd inert prime outside the finite exceptional set.
Indeed the $2$-primary unit factor of $\Q_p^\times$ is a finite
cyclic group containing $-1$, and $-1$ is not divisible by every
power of two in that group.  Such odd inert primes exist by
Chebotarev.  This provides an alternative to using the level-two
conclusion $F_1=\Q$ to eliminate the sign.

\begin{lemma}[Localization outside the cyclotomic quadratic tower]
\leavevmode\clubpenalty=10000\relax\label{lem-c3-hc-primary-localization}\ignorespaces
Let $D\ne1$ and suppose $C\in\widehat{\Q^\times}$ is trivial at all but finitely
many unramified inert primes of $K_D/\Q$.  If
$K_D\not\subset\Q(\mu_{\ell^\infty})$, then the $\ell$-primary
component of $C$ is trivial. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~8.31, p.~147]{sel-MilneANT}.} \begin{proof} Fix $n$, put $N=\ell^n$, $F=\Q(\mu_N)$, and choose
$a\in\Q^\times$ representing the $N$-level component of $C$.
Set
\[
 R=F(a^{1/N}),\qquad E=R K_D,
 \qquad H=\Gal(E/F).
\]
The field $R$ is a splitting field of $X^N-a$ together with the
$N$th roots of unity, so both $R/\Q$ and $E/\Q$ are Galois.
The hypothesis gives $K_D\cap F=\Q$; therefore
$H\to\Gal(FK_D/F)\simeq C_2$ is surjective.

Take any $h\in H$ with nontrivial image in $C_2$.
Chebotarev supplies infinitely many rational primes with Frobenius
conjugate to $h$ in $\Gal(E/\Q)$ \cite[Theorem~8.31, p.~147]{sel-MilneANT}.
They split in $F$, are inert in $K_D$, and can be chosen outside all
ramified primes, the support of $a$, primes dividing $N$, and the
finite exceptional localization set.  At such a prime $p$, the
element $a$ is an $N$th power in $\Q_p$.  A Frobenius representative
fixes all roots of unity because $p$ splits in $F$, and fixes one
root of $X^N-a$ because there is a root in $\Q_p$.
It therefore fixes every root and restricts trivially to $R$.
As $R/\Q$ is normal, the same is true of $h$ itself.

Every element in the nontrivial coset of
$\ker(H\to C_2)$ thus restricts trivially to $R$.  Choose one such
element $h_0$.  If $k$ lies in the kernel, then $h_0k$ lies in that
same coset, so $k$ also restricts trivially to $R$.
All of $H$ acts trivially on $R$; the restriction map
$H\to\Gal(R/F)$ is surjective, hence $R=F$.
We have proved that $a$ is an $N$th power in $F$ for every $n$.
Lemma~\ref{lem-c3-hc-cyclotomic-bound} now proves the assertion.
\end{proof}

\emph{An equivalent Frobenius witness.}
There is a useful contrapositive form of the quadratic-coset argument.
Retain $F$, $R$, and $E=RK_D$ from
Lemma~\ref{lem-c3-hc-primary-localization}, and set $J=\Gal(R/F)$.
If $J\ne1$ and $K_D\not\subset R$, then $R\cap K_D=\Q$.
The two Galois fields are linearly disjoint, so a nonidentity
$\sigma\in J$ and the nonidentity automorphism of $K_D$ extend
together to $E$.  If instead $K_D\subset R$, the restriction
$J\to\Gal(K_D/\Q)$ is onto, because its fixed field is $F$ and
$K_D\cap F=\Q$.  Choose $\sigma\in J$ restricting nontrivially.
In either case the resulting element is inert on $K_D$ and acts on
the roots of $X^N-a$ by a nonzero Kummer translation, hence fixes no
root, where $N=\ell^n$ is the exponent used in that lemma.
Chebotarev produces a prime in this conjugacy class outside the
ramification, support, residue-characteristic, and localization
exceptional sets.  At such a prime the assumed local root is
impossible.  Therefore $\Gal(R/F)=1$.
This gives the same conclusion as annihilating the whole inert coset.

\begin{lemma}[The exception and its necessity]
\leavevmode\clubpenalty=10000\relax\label{lem-c3-hc-exception}\ignorespaces
The set $\Pi_D$ is empty or a singleton.  Its nonempty cases are
$\Pi_D=\{2\}$ for $D=-1,2,-2$, and
$\Pi_D=\{\ell\}$ for
$D=(-1)^{(\ell-1)/2}\ell$ with $\ell$ an odd prime,
where $D$ denotes its squarefree integer representative.
In every nonempty case
there is a nontrivial completed class supported in that primary
component and trivial at every unramified inert prime. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~6.4, p.~99]{sel-MilneANT}; \citet[pp.~8--9]{sel-MilneANT}; \citet[Theorem~3.35 and proof, pp.~60--62]{sel-MilneANT}; \citet[p.~143]{sel-MilneANT}.} \begin{proof} The cyclotomic extension $\Q(\mu_{\ell^n})/\Q$ ramifies only at
$\ell$ \cite[Theorem~6.4, p.~99]{sel-MilneANT}.  For squarefree $D$, its quadratic
field has discriminant $D$ when $D\equiv1\pmod4$, and $4D$
otherwise.  This follows by computing the discriminant of the
integral bases $1,(1+\sqrt D)/2$ or $1,\sqrt D$, respectively
\cite[pp.~8--9]{sel-MilneANT}; the primes dividing it are precisely the
ramified primes \cite[Theorem~3.35 and proof, pp.~60--62]{sel-MilneANT}.

For odd $\ell$, every quadratic character of
$(\Z/\ell^n\Z)^\times$ factors through $(\Z/\ell\Z)^\times$,
because the reduction kernel has odd order.  The latter is cyclic
and has a unique quadratic character.  Here cyclicity can also be
checked directly: a finite subgroup of a field's multiplicative
group has an element of order its exponent $e$ by multiplying its
maximal prime-power components, and the bound of $e$ roots for
$X^e-1$ forces that element to generate the group.
Thus there is a unique
quadratic field in the tower, already at level $\ell$.
The discriminant restriction just proved identifies it as
$\Q(\sqrt{(-1)^{(\ell-1)/2}\ell})$.
For the $2$-power tower, the odd squares modulo $2^n$, $n\geq3$,
are exactly the units congruent to $1$ modulo $8$.  For completeness,
an odd square is $1$ modulo $8$, and a solution modulo $2^m$,
$m\geq3$, can be lifted to either desired next bit by replacing an
odd root $b$ by $b+2^{m-1}$, since its square changes by $2^m$
modulo $2^{m+1}$.  Every quadratic character therefore factors
through $(\Z/8\Z)^\times\simeq C_2^2$.
The three fields are $\Q(i)$, $\Q(\sqrt2)$, and $\Q(\sqrt{-2})$,
all visibly contained in $\Q(\mu_8)$.
A nontrivial quadratic field cannot occur in two different
one-prime towers: its nontrivial discriminant would then have no
prime divisor.  This proves the classification and singleton claim.

Write $[r]_\ell$ for the pure $\ell$-primary component of a rational
number $r$.  If $D=(-1)^{(\ell-1)/2}\ell$ with $\ell$ odd, take
$C=[\ell]_\ell$.  At an inert prime $p\ne\ell$, the cyclotomic
Frobenius is a nonsquare modulo $\ell$, in particular
$p\not\equiv1\pmod\ell$.  The number $\ell$ is a local unit and
the local unit group has no $\ell$-primary component because
$\ell\nmid p-1$ and $p\ne\ell$.  Thus $C_p=1$ at every such prime.
The same conclusion holds at $p=2$ when it is inert, by the
$2$-adic unit description in Lemma~\ref{lem-c3-hc-completions}.

For $D=-1$ take $C=[2]_2^2$.  Inert primes are $p\equiv3\pmod4$,
and their local $2$-primary unit groups have order two, so $C_p=1$.
For $D=2$ and $D=-2$ take $C=[2]_2^4$.
The inert residue classes modulo $8$ are respectively $3,5$ and
$5,7$, and in all cases $v_2(p-1)\leq2$.
Their $2$-primary unit groups are killed by four.  These inertness
descriptions follow either from the quadratic characters of
$(\Z/8\Z)^\times$ or from the formulas for $(-1/p)$ and $(2/p)$
\cite[p.~143]{sel-MilneANT}.  The prime $2$ is ramified and is not in
$\mathcal P_D$.
Every displayed class is globally nontrivial: its valuation
coefficient at $\ell$ is respectively $1$, $2$, or $4$ in
$\Z_\ell$.  Hence the possible primary exception really cannot be
deleted from the localization assertion.
\end{proof}

\emph{The quadratic field from an explicit Gauss sum.}
The odd-prime field in Lemma~\ref{lem-c3-hc-exception} can also be
identified without a discriminant computation.  This is the
classical quadratic Gauss-sum method; its norm-square calculation
is given, for example, in Goldmakher's exposition
\cite[Theorem~2 and proof, p.~1]{murm-Goldmakher}.
Let $\chi$ be the nontrivial quadratic character of
$\mathbf F_\ell^\times$, extend it by $\chi(0)=0$, fix a primitive
$\ell$th root $\zeta$, and put
\[
 g=\sum_{a\in\mathbf F_\ell}\chi(a)\zeta^a.
\]
For $b\in\mathbf F_\ell^\times$, let $\sigma_b(\zeta)=\zeta^b$.
Changing the variable $a$ gives
$\sigma_b(g)=\chi(b)g$ and
$\overline g=\chi(-1)g$.  Also
\begin{align*}
 g\overline g
 &=\sum_{a,b\in\mathbf F_\ell^\times}
             \chi(a)\chi(b)\zeta^{a-b}\\
 &=\sum_{t\in\mathbf F_\ell^\times}\chi(t)
             \sum_{b\in\mathbf F_\ell^\times}\zeta^{(t-1)b}\\
 &=(\ell-1)-\sum_{t\ne1}\chi(t)=\ell.
\end{align*}
The inner sum is $\ell-1$ for $t=1$ and $-1$ otherwise; the final
equality uses $\sum_t\chi(t)=0$, obtained by multiplying the
summation variable by a nonsquare.  Hence $g\ne0$ and
\[
 g^2=\chi(-1)\ell=(-1)^{(\ell-1)/2}\ell.
\]
Its stabilizer is exactly $\ker\chi$, so $\Q(g)$ is the unique
quadratic subfield of $\Q(\mu_\ell)$.
Together with the three explicit subfields of $\Q(\mu_8)$ this
also gives the singleton assertion directly: all the listed
nontrivial squarefree radicands represent distinct rational
squareclasses.  The complete double-sum calculation proves the
identity needed here; the finer choice of the sign of the complex
Gauss sum is unnecessary.

\emph{Cofinite localization from the quadratic argument.}
The cofinite case of the established density-one localization theorem,
Proposition~\ref{prop-puncture-density-input}, also follows directly
from the preceding two lemmas.  Apply them with $D=6$.
Its discriminant is $24$, so $\Pi_6=\varnothing$.
A completed class trivial at all but finitely many rational primes
is trivial at all but finitely many primes of $\mathcal P_6$;
every primary component therefore vanishes.
This gives an alternative proof of precisely the cofinite
localization statement needed below.

\begin{proposition}[A cubic fiber comparison and its primary exception]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-cubic-fibres}\ignorespaces
Let $D\in\Q^\times/\Q^{\times2}$ be nontrivial, let
$K_D=\Q(\sqrt D)$, and let $\mathcal P_D$ be its
unramified nonsplit rational primes.
Put $M_\ell=\varprojlim_n\Q^\times/\Q^{\times\ell^n}$,
embedded in $\widehat{\Q^\times}$ by the primary
product map of Proposition~\ref{prop-puncture-coefficient-rigidity}.
Define the following set of coefficient primes:
\begin{equation}\label{eq-puncture-cubic-fibres-1}
 \Pi_D=\{\ell:K_D\subset\Q(\mu_{\ell^\infty})\}.
\end{equation}
It is empty or a singleton.  Its nonempty cases,
with $D$ represented by a squarefree integer, are
\begin{equation}\label{eq-puncture-cubic-fibres-2}
 \begin{array}{c|c}
  D&\Pi_D\\ \hline
  -1,\ 2,\ -2&\{2\}\\
  (-1)^{(\ell-1)/2}\ell,\quad\ell\text{ odd prime}&\{\ell\}.
 \end{array}
\end{equation}
If a completed class $C$ is trivial in
$\widehat{\Q_p^\times}$ at every prime of
$\mathcal P_D$, or at all but finitely many of them,
then every primary component of $C$ outside
$\Pi_D$ is zero.
In particular this localization is injective
when $\Pi_D$ is empty.
The possible single primary component cannot
be removed from this assertion in general.

Now set
\begin{equation}\label{eq-puncture-cubic-fibres-3}
 \begin{gathered}
 V=\mathbf P^1_\Q\setminus
           \{0,1,\tfrac23,-\tfrac13,\infty\},\qquad
 U=\mathbf P^1_\Q\setminus\{0,1,\infty\},\\
 f:V\longrightarrow U,\qquad
                 f(T)=\frac{27}{4}T^2(1-T).
 \end{gathered}
\end{equation}
This is a finite étale cover of degree three.
Let $A_0,A_1,A_{2/3},A_{-1/3}$ be completed global
classes with ordinary local centers $T_p\in V(\Q_p)$
at every finite prime:
\begin{equation}\label{eq-puncture-cubic-fibres-4}
          (A_c)_p=\kappa_p(T_p-c)
               \qquad(c=0,1,\tfrac23,-\tfrac13).
\end{equation}
Put
\begin{equation}\label{eq-puncture-cubic-fibres-5}
 A=-\frac{27}{4}A_0^2 A_1,\qquad
 B=\frac{27}{4}A_{2/3}^2 A_{-1/3},\qquad
                       D=[3AB]\in\Q^\times/\Q^{\times2}.
\end{equation}
Suppose $D\ne1$ and that either $\Pi_D$ is
empty or each finite local center $T_p$ is rational.
Then pushforward through the displayed cover gives
an exact bijection of the specified Selmer-section fibers
\begin{equation}\label{eq-puncture-cubic-fibres-6}
 \operatorname{Sec}_{\rm Sel}
       (V;A_0,A_1,A_{2/3},A_{-1/3})
       \xrightarrow{\ \sim\ }
 \operatorname{Sec}_{\rm Sel}(U;A,B).
\end{equation}
These are full profinite, continuous sections up to
geometric conjugacy. The real point-component condition
is retained on both sides.  No existence of an
obstructed completed tuple on this particular
five-punctured source is asserted here.
\end{proposition}

The actual $S_3$ Galois closure supplies the global lift: Chebotarev
rules out a $3$-cycle in the image of a section that has a local root
everywhere, while the nontrivial discriminant character leaves one
fixed root.  At inert primes this root is also locally unique.  The
preceding primary localization calculation then identifies the old
coordinates; rational local centers remove the possible remaining
primary component through Lemma~\ref{lem-c3-hc-two-circles}.

\begin{proof}[Proof of Proposition~\ref{prop-puncture-cubic-fibres}]
The localization assertion, its classification of exceptions, and
their genuine necessity are precisely
Lemmas~\ref{lem-c3-hc-primary-localization} and
\ref{lem-c3-hc-exception}.  The proof covered a finite exceptional set
from the outset, so it proves both versions in the statement.

For the cover itself one computes
\begin{equation}\label{eq-c3-hc-cubic-units}
 t=-\frac{27}{4}T^2(T-1),\qquad
 1-t=\frac{27}{4}(T-2/3)^2(T+1/3).
\end{equation}
The derivative is $(27/4)T(2-3T)$.
The fibers above $0,1,\infty$ have multiplicities respectively
$(2,1)$ at $(0,1)$, $(2,1)$ at $(2/3,-1/3)$, and $(3)$ at infinity.
There are no other branch points.  Removing their full inverse
images gives exactly the stated finite étale degree-three map.
The identities prove its coordinate pushforward formulas.

The roots above a variable $t$ satisfy
\[
 g(X)=X^3-X^2+\frac{4t}{27}=0,
 \qquad
 \operatorname{disc}(g)=\frac{16}{27}t(1-t)
       =\left(\frac49\right)^2 3t(1-t).
\]
Over $\overline\Q(t)$ the polynomial is irreducible: the polynomial
$t-f(X)$ generates a prime ideal in $\overline\Q[X,t]$, with quotient
$\overline\Q[X]$, and Gauss's lemma applies over $\overline\Q[t]$.
Its discriminant is not a square:
it has simple zeros at $0$ and $1$.
Its geometric Galois group is therefore $S_3$.  Explicitly, a
transitive subgroup of $S_3$ is either $C_3$ or $S_3$, and the
square root of the discriminant is fixed exactly by the even
permutations.  The arithmetic group is also $S_3$, since it is a
subgroup of $S_3$ containing the geometric group.  The normalization
in this splitting field gives an actual finite étale Galois cover
of $U$, with group $S_3$ defined over $\Q$ and no added constant
field.  Equivalently it is the Galois closure in the category of
finite étale covers.  Thus there is an actual continuous quotient
\[
 \rho:\pi_1(U)\longrightarrow S_3,
\]
surjective even on the geometric group, and the original cubic
cover is its three-letter permutation cover.

The source sign character can be read directly from
\begingroup\small
\[
 3f(T)(1-f(T))
 =\left(\frac{27}{4}T(T-2/3)\right)^2(1-T)(1+3T),
 \qquad (1-T)(1+3T)=-3(T-1)(T+1/3).
\]
\endgroup
Thus the displayed discriminant character agrees with $[3AB]$
when computed from the four old Kummer coordinates as well.

Take a target Selmer section $s$ with coordinates $(A,B)$ and put
$\varphi=\rho\circ s$.  The sign of this homomorphism is the
quadratic character represented by $D=[3AB]$, by the discriminant
identity and functoriality of Kummer classes.  Since $D\ne1$,
the image is either a transposition subgroup $C_2$ or all of $S_3$.
At every finite $p$, the prescribed center $T_p$ gives the ordinary
target center $t_p=f(T_p)$.  By
Lemma~\ref{lem-c3-hc-ordinary-not-cusp}, the local section is the point
section at $t_p$, so $\varphi(G_{\Q_p})$ fixes a root of $g$.
If $\varphi(G_\Q)=S_3$, Chebotarev applied to the finite Galois
extension defined by $\ker\varphi$ gives an unramified prime whose
Frobenius is a $3$-cycle.  Such a permutation fixes no root, a
contradiction.  Thus the global image is $C_2$, and it fixes exactly
one of the three roots.
Lemma~\ref{lem-c3-hc-section-lifts} now gives a unique global lift
class to $V$.  It is Selmer at all finite places and satisfies the
real point-component condition by that same lemma.

The real-root alternatives can also be seen directly in this
permutation description.  If the localized discriminant character
is nontrivial, complex conjugation acts by the transposition and
there is one real root.  If it is trivial, the global image is the
same sign-faithful $C_2$, so complex conjugation acts trivially and
all three roots are real.  In either case the chosen global fixed
sheet is a real point of the fiber.

Write its old global coordinates as $X_c$, and denote its ordinary
finite local centers by $T'_p$.  If $p\in\mathcal P_D$, the
restriction of the sign character is nontrivial.  The global image
is $C_2$, on which sign is an isomorphism, so the local image is the
same transposition subgroup.  There is exactly one fixed local
root.  Both $T'_p$ and the given $T_p$ are roots; hence $T'_p=T_p$.
For every old coordinate $c$ the completed ratio
\[
 C_c=X_c/A_c
\]
is therefore trivial at every $p\in\mathcal P_D$.
The primary localization assertion implies that it is supported
only in $\Pi_D$.

If $\Pi_D$ is empty, this already proves $X_c=A_c$ for every $c$.
Suppose instead that $\Pi_D=\{\ell\}$ and every finite $T_p$ is
rational.  For $p\ne\ell$, the ordinary local ratios
\[
 \frac{T'_p}{T_p},\qquad
 \frac{T'_p-1}{T_p-1}
\]
have pure $\ell$-primary completed classes.  They are roots of
unity by Lemma~\ref{lem-c3-hc-completions}(3).
Lemma~\ref{lem-c3-hc-two-circles}, applied separately at each $p$,
gives $T'_p=T_p$.  This argument permits the rational number $T_p$
to vary with $p$; it never prescribes a common rational center.
It follows that all four $C_c$ are trivial at every $p\ne\ell$.
Proposition~\ref{prop-puncture-density-input} gives $C_c=1$ globally.

In either case the unique global lift belongs to precisely the
specified old-coordinate fiber.  Conversely a section in that fiber
pushes forward into the target fiber by
\eqref{eq-c3-hc-cubic-units} and preserves the local conditions by
functoriality.  Uniqueness of the global lift proves injectivity as
well as surjectivity on geometric-conjugacy classes.  All groups
and sections used here were full profinite ones.  The proof asserts
no existence of a tuple with an empty section fiber.
\end{proof}

\emph{A shorter fixed-sheet argument.}
For the lifting conclusion alone, one can start directly with the
three-element fiber of the finite cover, without first computing
the full geometric Galois closure.  It gives a continuous
permutation representation of the section group in $S_3$.
Chebotarev and the ordinary local root at every finite prime exclude
every three-cycle in its image.  Two distinct transpositions have
a three-cycle as their product, so the only possible images are
the identity and a single transposition subgroup.  The nontrivial
sign character $D$ excludes the identity.  The surviving subgroup
fixes exactly one sheet, which gives the same unique global lift.

\emph{The own-coefficient alternative for centers varying with the prime.}
The same recovery step has a shorter formulation using
Proposition~\ref{prop-puncture-coefficient-rigidity}.
Fix one physical prime $p\ne\ell$.  Since $X_c/A_c$ is supported
only at the coefficient prime $\ell$, the global coefficient-$p$
classes of $X_0,X_1$ equal those of $A_0,A_1$.
After localization, the own-coefficient classes of
$T'_p,1-T'_p$ therefore equal those of the rational pair
$T_p,1-T_p$; changing $T-1$ to $1-T$ multiplies both corresponding
coordinates by the same class $-1$.
The one-physical-prime clause of that proposition, with the
reference rational number chosen to be this $T_p$, gives
$T'_p=T_p$.  Repeat the argument separately at each $p\ne\ell$.
There is no requirement that the reference rational numbers agree
at different primes, and the density-one fixed-reference clause
of that proposition is not being invoked.
All four ratios $X_c/A_c$ are now locally trivial on the same
cofinite set, so Proposition~\ref{prop-puncture-density-input} gives their global
triviality.  Local Kummer injectivity then also gives
$T'_\ell=T_\ell$ at the one omitted physical prime.
The input to this alternative is Kummer rigidity at a single
physical prime (Proposition~\ref{prop-puncture-coefficient-rigidity}).
The two-root-of-unity argument above gives the special case directly.

\emph{Checks on the hypotheses.}

\emph{Deck ambiguity before fixing coordinates.}
The rational points $T=2$ and $T=-1$ both map to $t=-8$ under the
harmonic map.  Their third coordinates are $3/2$ and $-3/2$.
Thus forgetting the old coordinates does leave two distinct point
sections, and the global sign choice is necessary in the proof.

\emph{The discriminant hypothesis in the unique-lift step.}
For the cubic map the three rational points
$3/7,6/7,-2/7$ have common image $243/343$.
Here $1-t=100/343$ and
$3t(1-t)=(270/343)^2$.  The corresponding point section has three
global lifts.  This is a failed-hypothesis control for the
unique-lift assertion when $D=1$; it is not a claim that a prescribed
old-coordinate fiber is noninjective.

\emph{The primary exception.}
The classes in Lemma~\ref{lem-c3-hc-exception} are nonzero globally and
zero at every inert prime, by the proof there.  They show precisely the failure of the localization assertion
with its exception omitted.  They make no assertion of failure of
the full cubic fiber theorem under a different hypothesis.

\emph{Why inverse-limit compatibility cannot be replaced by one level.}
The number $16$ is an eighth power in $\Q_p$ for every odd prime $p$,
but is not an eighth power in $\Q$ or $\Q_2$: its $2$-adic valuation
is $4$.  Indeed, when $p\equiv1\pmod8$, the quadratic-residue formula
for $2$ gives a square root of $2$ in $\Q_p$, whose eighth power is
$16$.  In the other residue classes, $v_2(p-1)\leq2$; in the cyclic
residue unit group the exponent $4$ is divisible by
$\gcd(8,p-1)$, so $2^4$ is an eighth power, and Hensel lifting applies
because $p$ is odd.  Thus a finite-level cofinite local-global power
claim would be false.  Lemma~\ref{lem-c3-hc-cyclotomic-bound} uses the
compatible unbounded tower to overcome exactly this issue.

\emph{Rationality in the two-coordinate lemma.}
Let $\zeta$ be a primitive cube root of unity, embedded in
$\Q_p$ for $p\equiv1\pmod3$.  Set $x=-\zeta$ and $y=-\zeta^2$.
Then $y\ne x$, while $y/x=\zeta$ and
$(y-1)/(x-1)=\zeta^2$.  This disproves the two-coordinate auxiliary
lemma without its rationality hypothesis.  It does not assert a
counterexample to the complete cubic fiber comparison.

\section{Two complete dyadic constancy proofs}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-legendre-dyadic-hensel}\ignorespaces
Let \(u,v\in\mathbb Q_2\) satisfy
\(v_2(u),v_2(v)\in\{1,3\}\) and
\(v/u\in(\mathbb Q_2^\times)^2\).
If \(E_u[3]\simeq E_v[3]\) as \(G_{\mathbb Q_2}\)-modules,
then \(v_2(u)=v_2(v)\) and every such isomorphism is symplectic.
Conversely, equality of these two valuations under the stated
squareclass hypothesis gives a symplectic
\(G_{\mathbb Q_2}\)-isomorphism.
\end{proposition} \sourcecredit{The inputs are \citet{sel-DokchitserDokchitser2008,sel-FreitasKraus2022}; \citet[Theorem~7.32, pp.~120--121]{sel-MilneANT}; \citet[\S16, Lemmas~12--13, pp.~54--57]{sel-FreitasKraus2022}; \citet[Chapter~II, Corollary~4.2 and Remark~4.3,
pp.~64--65]{sel-MilneEC2}; \citet[Lemmas~6--7]{sel-FreitasKraus2022}; \citet[Proposition~2]{sel-DokchitserDokchitser2008}.} \begin{proof} Write \(E_t:y^2=x(x-1)(x-t)\), and extend the valuation
\(\nu=v_2\), normalized by \(\nu(2)=1\), to an algebraic closure.
Here symplectic means preservation of the Weil pairing
\(e_3:E_t[3]\times E_t[3]\to\mu_3\).
Over \(\mathbb F_3\), this is also the usual square-multiplier
condition, since the only nonzero square is one.

The proof has three parts. A division polynomial and its cubic
resolvent distinguish the two inertia images. Hensel lifting then
puts equal-height parameters in good models whose reductions and
full Galois descent actions agree. Finally the nonabelian inertia
image forces every automorphism of the three-torsion module to
have determinant one. The torsion-field/resolvent method is
classical; compare Dokchitser--Dokchitser, Proposition~2.
The comparison of good models and the centralizer criterion follow
the methods explained by Freitas--Kraus,
\S\S3.4 and 16 and Lemmas~6--7
\cite{sel-DokchitserDokchitser2008,sel-FreitasKraus2022}.
We give all calculations needed for this parameter range.

\emph{The division polynomial and its valuation data.}
For \(t\) of height \(h=\nu(t)\in\{1,3\}\), put
\[
 F_t(x)=3x^4-4(1+t)x^3+6tx^2-t^2.
\]
Its four roots are the \(x\)-coordinates of the four pairs
\(\{\pm P\}\) of nonzero three-torsion points.
For completeness, if \(P=(x,y)\), \(y\ne0\), its tangent slope is
\[
 m=\frac{3x^2-2(1+t)x+t}{2y}.
\]
Direct expansion gives
\[
 4y^2\bigl(m^2-(3x-1-t)\bigr)=-F_t(x).
\]
Thus \(F_t(x)=0\) exactly when the tangent has triple
intersection at \(P\), equivalently \(3P=O\).

Choose \(s\) with \(s^2=t\), put \(x=sX\), and set
\[
 c=\frac{4(1+t)}s,\qquad
 f_c(X)=3X^4-cX^3+6X^2-1,\qquad
 d=\nu(c)=2-\frac h2.
\]
Then \(F_t(sX)=t^2f_c(X)\). Here
\(d=3/2\) for \(h=1\), and \(d=1/2\) for \(h=3\).
Every root \(X\) of \(f_c\) is a unit: for negative valuation its
leading term has uniquely smallest valuation, and for positive
valuation its constant term does. Reduction then gives
\(\overline X=1\), since \(f_c\) reduces to \((X-1)^4\).
Writing \(Z=X-1\), we have
\[
 f_c(1+Z)=(8-c)+(24-3c)Z+(24-3c)Z^2
                    +(12-c)Z^3+3Z^4.
\]
The first four coefficients have valuation \(d\).
As \(\nu(Z)>0\), cancellation of terms of smallest valuation
forces
\begin{equation}\label{eq-legendre-hensel-normalized-valuations}
\nu(X-1)=\frac d4=\frac{4-h}{8},\qquad
 \nu(X^2+1)=\nu(3X^2+1)=\frac d2=1-\frac h4.
\end{equation}
For the last two identities expand at \(X=1+Z\); the \(Z^2\)
term has strictly smaller valuation than the other terms.
Also
\begin{equation}\label{eq-legendre-hensel-normalized-derivative}
\nu(f_c'(X))
 =\nu\bigl(12X^3-3cX^2+12X\bigr)=d,
\end{equation}
because the middle term has valuation \(d<2\).

\emph{The inertia images.}
Let \(K=\mathbb Q_2^{\mathrm{nr}}\), the maximal unramified
extension inside the fixed algebraic closure. Its value group
is \(\mathbb Z\), its residue field is algebraically closed,
and it contains \(\mu_3\).
The extension \(K(s)/K\) has degree two because \(\nu(t)\)
is odd. By \eqref{eq-legendre-hensel-normalized-valuations}, \(K(s,X)\) contains an element of valuation
\((4-h)/8\), whose numerator is odd. Its ramification index
over \(K\) is therefore at least eight. On the other hand
\[
 [K(s,X):K]\le2\cdot4=8.
\]
Since \(x=sX\), it follows that
\[
 [K(x):K]=4,\qquad [K(x,s):K]=8.
\]
Consequently inertia acts transitively on the four
\(x\)-coordinates, or equivalently on the four lines of \(E_t[3]\).

The Weil pairing puts the inertia image \(I_t\) in
\(\operatorname{SL}_2(\mathbb F_3)\).
The action of \(\operatorname{SL}_2(\mathbb F_3)\) on the four
lines has kernel \(\{\pm1\}\) and image
\(\operatorname{PSL}_2(\mathbb F_3)=A_4\).
One can see the last identification directly: the group has
order twelve and is generated in its permutation action by
the three-cycles induced by elementary unipotent matrices.
Thus the projective inertia image is a transitive subgroup
of \(A_4\), hence \(V_4\) or \(A_4\).

Here is the exact resolvent separating these cases.
For the roots \(x_1,\ldots,x_4\) of the monic polynomial
\(F_t/3\), form the three pair sums
\[
 z_1=x_1x_2+x_3x_4,\quad
 z_2=x_1x_3+x_2x_4,\quad
 z_3=x_1x_4+x_2x_3.
\]
The elementary symmetric identities give their polynomial
\begin{equation}\label{eq-legendre-hensel-resolvent-calculation}
\begin{aligned}
 R_t(Z)&=Z^3-2tZ^2+\frac{4t^2}{3}Z
            -\frac{8t^3}{3}+\frac{16t^2(1+t)^2}{27}\\
 &=\left(Z-\frac{2t}{3}\right)^3+\frac{\Delta_t}{27},
 \qquad \Delta_t=16t^2(1-t)^2.
 \end{aligned}
\end{equation}
All units of \(K\) are cubes: choose a cube root in its
algebraically closed residue field, pass to a finite
unramified extension containing that residue root, and apply
simple-root Hensel lifting there. Therefore \(\Delta_t\) is a cube in \(K\)
exactly when \(3\mid\nu(\Delta_t)=4+2h\).
The resolvent splits over \(K\) for \(h=1\), whereas for
\(h=3\) its splitting field has degree three.
The action of \(A_4\) on the three pairings has kernel \(V_4\).
Transitivity on the four roots consequently gives
\[
 \overline I_t=V_4\quad(h=1),\qquad
 \overline I_t=A_4\quad(h=3).
\]

The only element of order two in
\(\operatorname{SL}_2(\mathbb F_3)\) is \(-1\):
a matrix squaring to one is diagonalizable, and determinant
one forces both eigenvalues to agree.
Neither \(V_4\) nor \(A_4\) can therefore lift with trivial
central kernel. Hence
\begin{equation}\label{eq-legendre-hensel-inertia-images}
I_t\simeq Q_8\quad(h=1),\qquad
 I_t=\operatorname{SL}_2(\mathbb F_3)\quad(h=3).
\end{equation}
The first preimage is the quaternion group, generated for example by
\[
 i=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 j=\begin{pmatrix}1&1\\1&-1\end{pmatrix},
 \qquad i^2=j^2=-1,\quad ij=-ji.
\]
In particular the two heights cannot have isomorphic
\(G_{\mathbb Q_2}\)-modules: their inertia images have orders
eight and twenty-four. This conclusion does not require the
squareclass hypothesis.

\emph{A Hensel lift of one flex point.}
Suppose now that both parameters have height \(h\).
Write \(v=r^2u\) with \(r\in1+4\mathbb Z_2\); the sign of
a unit square root can always be chosen this way.
If \(r=1\), the identity is already a symplectic isomorphism,
so assume \(r\ne1\) and put \(k=\nu(r-1)\ge2\).
Choose \(s^2=u\), so \(s'=rs\) is a square root of \(v\).
Let \(c=4(1+u)/s\) and \(c'=4(1+v)/s'\).
Then
\begin{equation}\label{eq-legendre-hensel-coefficient-change}
c'-c=\frac4s(r-1)\left(u-\frac1r\right),\qquad
 \nu(c'-c)=d+k.
\end{equation}
Here \(u-1/r\) is a unit.

Take one nonzero \(P=(x,y)\in E_u[3]\), and write
\(X=x/s,\ Y=y/s\). The equation of the curve is
\begin{equation}\label{eq-legendre-hensel-normalized-curve}
Y^2=G_s(X),\qquad
 G_s(X)=sX^3-(1+s^2)X^2+sX.
\end{equation}
Both \(X\) and \(Y\) are units: \(\nu(x)=h/2\), and the
factors \(x,x-u,x-1\) have valuations \(h/2,h/2,0\).
Work in a finite Galois extension \(L/\mathbb Q_2\) containing
\(s\), the three-torsion coordinates, and any other specified
algebraic choices below.

At \(X\), equations \eqref{eq-legendre-hensel-normalized-derivative} and \eqref{eq-legendre-hensel-coefficient-change} give
\[
 \nu(f_{c'}(X))=d+k>2d,\qquad
 \nu(f_{c'}'(X))=d.
\]
The strict Newton--Hensel criterion therefore gives
\(X'\in L\) with
\begin{equation}\label{eq-legendre-hensel-normalized-x-lift}
f_{c'}(X')=0,\qquad \nu(X'-X)\ge k.
\end{equation}
We use the usual criterion
\(\nu(f(a))>2\nu(f'(a))\), with root displacement at least
\(\nu(f(a))-\nu(f'(a))\); it applies with the normalized
valuation on every finite extension
\cite[Theorem~7.32, pp.~120--121]{sel-MilneANT}.

We next lift the \(y\)-coordinate, rather than identifying only
the four projective torsion lines. From \eqref{eq-legendre-hensel-normalized-valuations},
\[
 \nu\bigl(G_s'(X)\bigr)
 =\nu\bigl(s(3X^2+1)-2(1+s^2)X\bigr)=1,
\]
since the two displayed summands have valuations
\(1+h/4\) and one. A change of \(X\) of valuation at least
\(k\) changes \(G_{s'}(X)\) by valuation at least \(k+1\);
the linear coefficient has valuation one, the quadratic
coefficient is integral, and the cubic coefficient has
positive valuation. Moreover
\[
 G_{s'}(X)-G_s(X)
 =(s'-s)X(X^2+1)-(s'^2-s^2)X^2.
\]
The two terms have valuations \(k+1+h/4\) and \(h+k+1\),
using \(\nu(r+1)=1\). Thus
\[
 \nu\bigl(G_{s'}(X')-Y^2\bigr)\ge k+1\ge3.
\]
The derivative of \(T^2-G_{s'}(X')\) at \(Y\) has valuation
one. A second strict Hensel lift gives
\begin{equation}\label{eq-legendre-hensel-normalized-y-lift}
Y'^2=G_{s'}(X'),\qquad \nu(Y'-Y)\ge k.
\end{equation}
Consequently \(P'=(x',y')=(s'X',s'Y')\) is a nonzero point
of order three on \(E_v(L)\), and
\begin{equation}\label{eq-legendre-hensel-point-lift}
\nu(x'-x)\ge h/2+k,\qquad
 \nu(y'-y)\ge h/2+k.
\end{equation}

Let \(m,m'\) be the tangent slopes at \(P,P'\).
They are units, because their squares are respectively
\(3x-1-u\) and \(3x'-1-v\).
In the normalized coordinates their formula is
\[
 m=\frac{s(3X^2+1)}{2Y}-\frac{(1+s^2)X}{Y},
\]
and similarly for \(m'\). The second summand changes by
valuation at least \(k\).
For the first, changing \(s\) contributes valuation
\(k+h/4\), changing \(Y\) contributes at least \(k+h/4\),
and changing \(X\) contributes at least \(k+h/2\):
indeed \(X'+X\) has valuation one by \eqref{eq-legendre-hensel-normalized-x-lift}.
It follows that
\begin{equation}\label{eq-legendre-hensel-slope-lift}
\nu(m'-m)\ge k.
\end{equation}

\emph{Good models with the same full descent action.}
Choose \(a\) with \(a^3=2y\), enlarging \(L\) to a finite
Galois extension if necessary, and put
\[
 c_0=\nu(a)=\frac{h+2}{6}.
\]
The transformations
\[
 \xi=\frac{x_{\rm old}-x}{a^2},\qquad
 \eta=\frac{y_{\rm old}-y-m(x_{\rm old}-x)}{a^3}
\]
give the model
\begin{equation}\label{eq-legendre-hensel-good-model}
C_u:\quad \eta^2+b_u\xi\eta+\eta=\xi^3,
 \qquad b_u=\frac{2m}{a}.
\end{equation}
The \(\xi^2\) term vanishes by the flex identity.
Here \(\nu(b_u)=1-c_0=(4-h)/6>0\).
Its discriminant is \(b_u^3-27\), a unit, and its reduction is
\[
 C:\quad \eta^2+\eta=\xi^3
\]
over the residue field. This proves good reduction directly.

By \eqref{eq-legendre-hensel-point-lift}, \(y'/y\in1+2^k\mathcal O_L\).
Simple-root Hensel lifting gives a cube root
\(a'/a\in1+2^k\mathcal O_L\), with \(a'^3=2y'\).
Using \(P',m',a'\) similarly gives a good model \(C_v\)
with the same reduced equation \(C\).
Let \(T_u,T_v\) denote the preceding ambient coordinate changes,
and put \(B=T_vT_u^{-1}\). Its coefficients are
\begin{equation}\label{eq-legendre-hensel-ambient-change}
\begin{aligned}
 \xi_v&=\left(\frac a{a'}\right)^2\xi_u
                  +\frac{x-x'}{a'^2},\\
 \eta_v&=\left(\frac a{a'}\right)^3\eta_u
       +\frac{(m-m')a^2}{a'^3}\xi_u
       +\frac{y-y'+m'(x'-x)}{a'^3}.
 \end{aligned}
\end{equation}
The three added coefficients have valuations at least
\[
 k+\frac{h-4}{6},\qquad k-c_0,\qquad k-1,
\]
respectively. They are all positive. The two diagonal
coefficients are congruent to one. Thus \(B\) and its inverse
are integral ambient transformations reducing to the identity.
This does not assert an isomorphism between the generic
curves \(C_u\) and \(C_v\).

For \(\sigma\in G_{\mathbb Q_2}\), write
\[
 A_u(\sigma)=T_u\,\sigma(T_u)^{-1},\qquad
 A_v(\sigma)=T_v\,\sigma(T_v)^{-1}.
\]
They give the coordinate part of Galois descent on their
respective good models. A change between good minimal
Weierstrass models and its inverse have integral coefficients
and unit scale; hence both reduce to isomorphisms of the
reduced curves. This is the usual integral-model construction
of the descent action; see
\cite[\S16, Lemmas~12--13, pp.~54--57]{sel-FreitasKraus2022}.
As ambient transformations we have the exact identity
\[
 A_v(\sigma)=B\,A_u(\sigma)\,\sigma(B)^{-1}.
\]
Since both \(B\) and \(\sigma(B)\) reduce to the identity,
\begin{equation}\label{eq-legendre-hensel-full-descent}
\overline{A_v(\sigma)}=\overline{A_u(\sigma)}
                 \quad\text{for every }\sigma.
\end{equation}
The full reduced semilinear actions also apply the same
residue-field automorphism \(\bar\sigma\).
Thus \eqref{eq-legendre-hensel-full-descent} compares the full absolute Galois action, including
Frobenius, and not merely its inertia restriction.

\emph{Specialization and the Weil pairing.}
For an elliptic curve with good reduction over a complete
discretely valued field of residue characteristic two,
reduction induces an isomorphism on three-torsion after
passing to algebraic closures. This follows from the
prime-to-characteristic reduction theorem; see
\cite[Chapter~II, Corollary~4.2 and Remark~4.3,
pp.~64--65]{sel-MilneEC2}.
One may see injectivity from the formal group, since
multiplication by three is invertible on its reduction kernel;
surjectivity follows by lifting and then correcting in that
kernel. These maps are group isomorphisms and are functorial.

We spell out compatibility with the pairing in our good models.
For independent three-torsion points \(P,Q\), let
\(\ell_P,\ell_Q\) be their tangent-line functions, each with
coefficient one on \(\eta\).
Their divisors are \(3[P]-3[O]\) and \(3[Q]-3[O]\), and
\begin{equation}\label{eq-legendre-hensel-pairing-formula}
e_3(P,Q)=-\frac{\ell_P(Q)}{\ell_Q(P)}.
\end{equation}
Indeed the usual divisor definition, with the second divisor
translated by an auxiliary point \(R\), gives
\[
 \frac{\ell_P(Q+R)}{\ell_P(R)}
 \frac{\ell_Q(-R)}{\ell_Q(P-R)}.
\]
Letting \(R\) approach \(O\), the leading coefficients of both
tangent functions in the common local parameter are the same,
and the pole order three contributes the minus sign.
This proves \eqref{eq-legendre-hensel-pairing-formula}.

In either model \eqref{eq-legendre-hensel-good-model}, the derivative of the defining equation
with respect to \(\eta\) is
\(2\eta+b_u\xi+1\), which reduces to one.
Reduction injectivity sends every nonzero three-torsion point
to a nonzero affine point, so its coordinates are integral.
The displayed unit derivative then makes the tangent coefficients
integral as well. Their reductions are the
corresponding tangent lines on \(C\).
The two values in \eqref{eq-legendre-hensel-pairing-formula} are units: the reductions of \(P,Q\)
remain independent, and a flex tangent has no intersection with
the other point. Formula \eqref{eq-legendre-hensel-pairing-formula} consequently reduces to the same
formula on \(C\). Since reduction on \(\mu_3\) is injective,
specialization preserves the Weil pairing. The coordinate
changes \(T_u,T_v\), being elliptic-curve isomorphisms, preserve
the pairing as well.

Let \(\rho_u:E_u[3]\to C[3]\) and
\(\rho_v:E_v[3]\to C[3]\) be these two specialization maps.
Then
\[
 \phi=\rho_v^{-1}\rho_u:E_u[3]\longrightarrow E_v[3]
\]
is a symplectic group isomorphism. Identity \eqref{eq-legendre-hensel-full-descent} shows that it
commutes with every element of \(G_{\mathbb Q_2}\).
This proves the converse at the full stated scope.

\emph{Every isomorphism is symplectic.}
By \eqref{eq-legendre-hensel-inertia-images}, the inertia image in either case contains \(Q_8\).
Its centralizer in \(\operatorname{GL}_2(\mathbb F_3)\)
is the scalars. Explicitly, a matrix commuting with the
displayed \(i\) is \(a\,1+b\,i\), and commuting also with
\(j\) forces \(b=0\).
Thus every \(G_{\mathbb Q_2}\)-automorphism of \(E_u[3]\)
is \(1\) or \(-1\), and both have determinant one.
Any other isomorphism is the composite of the symplectic
\(\phi\) just constructed with one of these automorphisms.
Bilinearity of the Weil pairing gives the multiplier
\(\det\) on a two-dimensional three-torsion module.
Hence every isomorphism is symplectic, as required.
\end{proof}

\begin{proof}[Alternative proof by analytic Hensel lifting]
One can lift all eight nonzero torsion points directly, without
passing to good models. The quantitative lift works on a single
connected analytic disc. Its connectedness then supplies the
group-law and Weil-pairing compatibility that a pointwise matching
of roots alone would not establish. We give this construction in
full. The Newton criterion is the usual strict form of Hensel's
lemma \cite[Theorem~7.32, pp.~120--121]{sel-MilneANT}; the final
centralizer argument is the one discussed in
\cite[Lemmas~6--7]{sel-FreitasKraus2022}.

Write \(g_u(x)=x(x-1)(x-u)\). The nonzero three-torsion
abscissae are the roots of
\[
 \psi_u(x)=3x^4-4(1+u)x^3+6ux^2-u^2.
\]
Indeed, the duplication formula gives
\[
 x(2P)=\frac{g'_u(x)^2}{4g_u(x)}+(1+u)-2x,
 \qquad
 g'_u(x)^2-4g_u(x)(3x-1-u)=-\psi_u(x).
\]
No root is a two-torsion abscissa. A nonzero point cannot
satisfy \(2P=P\), so the equation \(x(2P)=x(P)\) is
equivalent to \(2P=-P\).

\emph{The two heights cannot be isomorphic.}
For the four roots of the monic polynomial \(\psi_u/3\),
the three expressions \(x_1x_2+x_3x_4\),
\(x_1x_3+x_2x_4\), and \(x_1x_4+x_2x_3\) have polynomial
\[
 \begin{aligned}
 R_u(Z)&=Z^3-2uZ^2+\frac{4u^2}{3}Z
              -\frac{8u^3}{3}+\frac{16u^2(1+u)^2}{27}\\
 &=\left(Z-\frac{2u}{3}\right)^3
                   +\frac{16u^2(1-u)^2}{27}.
 \end{aligned}
\]
This follows by taking the elementary symmetric functions of
the three displayed pair sums. Such a resolvent records the
action on pair partitions of the four projective torsion lines;
compare the torsion-field method in
\cite[Proposition~2]{sel-DokchitserDokchitser2008}.

Let \(K=\mathbb Q_2^{\mathrm{nr}}\). Its value group is
\(\mathbb Z\), its residue field is algebraically closed, and
\(\mu_3\subset K\). Every unit of \(K\) is a cube: choose
a residue cube root, pass to a finite unramified extension
containing it, and lift its simple root there.
The constant in the depressed resolvent has valuation six
if \(v_2(u)=1\), and ten if \(v_2(u)=3\).
It is a cube in the first case and cannot be a cube in the
second. Thus the resolvent splits over \(K\) in the first
case and has no root there in the second.
An isomorphism of the torsion modules identifies their Galois
sets of pair partitions. These two cases cannot be isomorphic.

\emph{Direct Hensel estimates.}
Put \(h=v_2(u)=v_2(v)\in\{1,3\}\) and
\(\delta=v-u\). For \(\delta\ne0\), write
\(r=v_2(\delta)\). The quotient \(v/u\) is a square unit,
hence is one modulo eight. Therefore
\begin{equation}\label{eq-legendre-hensel-parameter}
 r\ge h+3.
\end{equation}
Extend \(v_2\) to \(\overline{\mathbb Q}_2\), normalized by
\(v_2(2)=1\). The Newton polygon of \(\psi_u\) is the
segment joining \((0,2h)\) to \((4,0)\): the other
nonzero coefficient points \((2,h+1)\) and \((3,2)\)
lie strictly above it for both values of \(h\).
Consequently, for every root \(x\) and point \((x,y)\)
above it,
\begin{equation}\label{eq-legendre-hensel-initial}
 \begin{gathered}
 v_2(x)=v_2(x-u)=v_2(y)=h/2,\qquad v_2(x-1)=0,\\
 v_2(\psi'_u(x))=2+h.
 \end{gathered}
\end{equation}
The last equality also follows directly from
\(\psi'_u(x)=12g_u(x)\).

Put \(Q=3x^2-u\). The identity
\[
 Q^2-3\psi_u(x)
 =4\{3(1+u)x^3-6ux^2+u^2\}
\]
has, inside the braces, term valuations
\(3h/2,1+2h,2h\). The first is uniquely smallest. Hence
\begin{equation}\label{eq-legendre-hensel-quarter}
 v_2(Q)=1+3h/4.
\end{equation}
Furthermore,
\[
 \psi_{u+\delta}(x)-\psi_u(x)
       =\delta(-4x^3+2Q)-\delta^2.
\]
The expression \(-4x^3+2Q\) has valuation \(2+3h/4\),
and \(\delta^2\) has strictly greater valuation than the
other term under \eqref{eq-legendre-hensel-parameter}.
The perturbed derivative still has valuation \(2+h\),
since it is \(12g_{u+\delta}(x)\) and
\(v_2(x-u-\delta)=h/2\). Thus
\[
 v_2(\psi_{u+\delta}(x))=r+2+3h/4>2(2+h).
\]
The strict Newton margin is at least \(1-h/4>0\).
Hensel lifting gives a unique close root \(x_\delta\)
with
\begin{equation}\label{eq-legendre-hensel-x-shift}
 v_2(x_\delta-x)=r-h/4>2+h.
\end{equation}
The equality follows because the first Newton correction
has that valuation and all subsequent corrections have
strictly greater valuation.

These neighborhoods of the four original roots are disjoint.
Indeed,
\(\psi'_u(x)=3\prod_{x'\ne x}(x-x')\).
Every difference has valuation at least \(h/2\), and the
sum of the three valuations is \(2+h\). Each individual
difference therefore has valuation at most two. By
\eqref{eq-legendre-hensel-x-shift}, each displacement has
valuation greater than two.

We must also distinguish the two ordinates above each root.
The identity
\[
 g'_u(x)=Q-2(1+u)x+2u
\]
gives \(v_2(g'_u(x))=1+h/2\). With
\(\epsilon=x_\delta-x\), direct expansion gives
\[
 \begin{aligned}
 g_{u+\delta}(x+\epsilon)-g_u(x)
 ={}&g'_u(x)\epsilon+(3x-1-u)\epsilon^2+\epsilon^3\\
    &-\delta\{x(x-1)+(2x-1)\epsilon+\epsilon^2\}.
 \end{aligned}
\]
The unique term of smallest valuation is
\(-\delta x(x-1)\), of valuation \(r+h/2\).
The linear shift has valuation \(r+1+h/4\), larger by
\(1-h/4\); the quadratic shift has valuation
\(2r-h/2\); and the other three terms have valuations
\(3r-3h/4\), \(2r-h/4\), and \(3r-h/2\).
Each exceeds \(r+h/2\). Consequently
\[
 v_2(g_{u+\delta}(x_\delta)-y^2)=r+h/2
                         >2(1+h/2)=2v_2(2y).
\]
A second strict Hensel lift gives a unique close ordinate
\(y_\delta\), with
\begin{equation}\label{eq-legendre-hensel-y-shift}
 v_2(y_\delta-y)=r-1.
\end{equation}
This exceeds \(v_2(y-(-y))=1+h/2\), so the two signs
remain distinct.

\emph{One analytic lift for the whole disc.}
Let \(\mathbf C_2\) be the completed algebraic closure of
\(\mathbb Q_2\), and consider
\(\delta=2^{h+3}z\) in the Tate algebra
\(\mathcal A=\mathbf C_2\langle z\rangle\).
For its Gauss valuation, \(v_G(\delta)=h+3\).
The preceding estimates hold in this norm with \(r=h+3\).
In particular the initial derivative in the first lift is
its nonzero constant value times an element of
\(1+\mathcal A^{\circ\circ}\). Explicitly,
\[
 \psi'_{u+\delta}(x)-\psi'_u(x)
       =-12\delta x(x-1),
\]
whose valuation exceeds \(2+h\). Here
\(\mathcal A^{\circ\circ}\) denotes elements of positive
Gauss valuation, so such a unit is inverted by a convergent
geometric series.

For clarity, the strict Newton argument works in this
complete algebra itself. Suppose an integral polynomial
at an integral starting point has residual valuation \(p\),
its invertible derivative has valuation \(q\), and
\(p>2q\). The correction has valuation \(p-q>q\).
Taylor expansion shows that the derivative retains its
valuation and remains invertible, while the next residual
has valuation at least \(2(p-q)\). Thus the positive
margin \(p-2q\) at least doubles at every step.
The corrections tend to zero, and completeness gives a
root in \(\mathcal A\). The same Taylor expansion gives
uniqueness among points whose difference from the starting
point has valuation greater than \(q\).
Apply this argument first to each abscissa and then to
each ordinate. The latter polynomial has integral
coefficients because the already lifted abscissa is
integral. It has initial derivative \(2y\), so the same
strict criterion applies.

We obtain eight analytic torsion sections and the identity
section. At \(z=0\) all corrections vanish, so they agree
with the original points. The separation estimates make
them disjoint on \(\operatorname{Spec}\mathcal A\): each
relevant coordinate difference is its nonzero constant
value times an analytic unit, because its perturbation has
strictly greater Gauss valuation.

The parameter \(t=u+2^{h+3}z\) and \(1-t\) are units
of \(\mathcal A\), by geometric-series inversion after
factoring out their nonzero constant terms. Hence
\(y^2=x(x-1)(x-t)\), with its point at infinity, is a
smooth elliptic scheme over \(\mathcal A\).
Its three-torsion is finite étale of degree nine:
multiplication by three has invertible differential and
degree nine. The nine disjoint sections therefore identify
this group scheme, as a scheme, with nine copies of the
base. Indeed, a section of a finite étale map is open
and closed, and the nine sections exhaust its degree.

The algebra \(\mathcal A\) is an integral domain, so its
spectrum is connected. The index of the section obtained
by adding two fixed sections is consequently constant;
at \(z=0\) it is the original group law.
Likewise, the Weil pairing is a morphism to the constant
finite scheme \(\mu_3\). On each pair of sections its
value is constant, and at \(z=0\) it is the original
pairing. The resulting isomorphisms on all fibers are
therefore group isomorphisms preserving the Weil pairing.

For rational \(\delta\), each specialized Newton iteration
lies in the finite extension generated by the original
torsion point. That field is complete, so the limits lie
there as well. Uniqueness of the close lifts commutes with
every element of \(G_{\mathbb Q_2}\).
The resulting symplectic isomorphism is thus equivariant
for the full absolute Galois group. If \(\delta=0\), use
the identity isomorphism.

\emph{Every equivariant isomorphism has the same type.}
The value \(1+3h/4\) in
\eqref{eq-legendre-hensel-quarter} has denominator four
in lowest terms. Since \(Q\in K(x)\), the ramification
index of \(K(x)/K\) is at least four. Its degree is at
most four, so inertia is transitive on the four roots.
The inertia image \(H\) on \(E_u[3]\) lies in
\(\operatorname{SL}_2(\mathbb F_3)\), because its
determinant is cyclotomic and \(\mu_3\) is unramified.
Its projective image is a transitive subgroup of
\(\operatorname{PSL}_2(\mathbb F_3)=A_4\), hence
contains the normal Klein four group.

The inverse image of this Klein group in
\(\operatorname{SL}_2(\mathbb F_3)\) is \(Q_8\).
Also \(-I\) is the only nonidentity involution in
\(\operatorname{SL}_2(\mathbb F_3)\): an involution is
diagonalizable, and determinant one forces its two
eigenvalues to agree. A subgroup mapping onto the Klein
four group cannot omit \(-I\), since it would then itself
be a Klein four group. Thus \(H\) contains \(Q_8\).
Its generators can be written in a symplectic basis as
\[
 i=\begin{pmatrix}0&1\\2&0\end{pmatrix},\qquad
 j=\begin{pmatrix}1&1\\1&2\end{pmatrix},\qquad
 i^2=j^2=-I,\quad ij=-ji.
\]
A matrix commuting with \(i\) is \(aI+bi\).
Commuting also with \(j\) gives \(2bij=0\), hence \(b=0\).
The common commutant consists of scalar matrices; its
invertible elements \(I,-I\) have determinant one.
Every equivariant automorphism of \(E_u[3]\) is therefore
symplectic. Composing an arbitrary equivariant isomorphism
with the inverse of the symplectic isomorphism constructed
above proves that every such isomorphism is symplectic.
\end{proof}

\section{Primary completed multiples and local centers}
\begin{proposition}[Primary profinite multiples excluded by local centers]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-primary-multiples}\ignorespaces
On \(C_9:X^3+Y^3=9Z^3\) put \(O=(1:-1:0)\),
\(P=(1:2:1)\), and \(V=C_9\setminus\{XYZ=0\}\).
The point \(P\) has infinite order. For every prime
\(\ell\ge5\) and every \(0\ne a\in\mathbb Z_\ell\),
the element \(a e_\ell P\) of \(\widehat{C_9(\mathbb Q)}\),
where \(e_\ell\in\widehat{\mathbb Z}\) is the \(\ell\)-primary
idempotent, is not the compactified Kummer class of any
Selmer section of \(V\).
\end{proposition} \sourcecredit{The inputs are \citet[Chapter~II, Corollary~4.2 and Remark~4.3,
pp.~64--65]{sel-MilneEC2}; \citet[Theorem~8.31 and Example~8.34, pp.~147--148]{sel-MilneANT}; \citet[Chapter~IV, finite-basis theorem, p.~105]{sel-MilneEC2}; \citet[Chapter~II, Proposition~5.4, Corollary~5.7 and
Lemma~5.9, pp.~66--68]{sel-MilneEC2}; \citet[Chapter~IV, p.~105]{sel-MilneEC2}; \citet[Example~8.34, p.~148]{sel-MilneANT}.} \begin{proof} Write \(C=C_9\), regarded as an elliptic curve with origin
\(O\). Its completion means
\[
 \widehat{C(\mathbb Q)}=\varprojlim_{n\ge1}C(\mathbb Q)/nC(\mathbb Q).
\]
The idempotent \(e_\ell\) has component one in
\(\mathbb Z_\ell\) and zero in \(\mathbb Z_p\) for every
\(p\ne\ell\). The coefficient \(a\) in \(a e_\ell\)
is understood in that one factor; no choice of its other
prime components is involved.

The obstruction is a local-center obstruction on a positive-density
set of primes. We use the established ordinary-place density
result of Stix and Porowski, Proposition~\ref{prop-sel-density},
with its full finite-étale-cover scope. The remaining steps are
written explicitly. In particular the local conclusion uses
Kummer data at all coefficient primes together, not just the
\(\ell\)-adic Kummer class.

\emph{The compactification and its marking.}
Choose compatible geometric base points and a path on \(C\)
to the origin. The map
\[
 \pi_1(V)\longrightarrow\pi_1(C)
\]
kills the inertia groups at the missing points. The origin
section splits the latter arithmetic fundamental-group extension.
Its geometric kernel is the full Tate module
\(TC=\prod_pT_pC\), as is seen from the multiplication covers
\([n]:C\to C\). A section of \(\pi_1(C)\), measured relative
to this origin section, therefore gives a cocycle in
\(H^1(G_{\mathbb Q},TC)\). Changing the chosen path changes
it by a coboundary.

For a point \(Q\), the pullback of the multiplication cover is
the torsor of division points of \(Q-O\). Thus this cocycle
is exactly its Kummer class, with the sign and origin fixed by
\(O\). The same description holds after extension to any
completion. A section inside the decomposition group of a
boundary point compactifies to the point section at that
boundary point: its inertia has been killed, and the remaining
quotient is the residue-field Galois group. A global cusp section
must have a rational center, since its decomposition group must
surject onto \(G_{\mathbb Q}\). These observations also show
that a local point-or-cusp Selmer center \(Q_q\in C(\mathbb Q_q)\)
has compactified class \(\kappa_q(Q_q-O)\).
The injection of completed Mordell--Weil groups into Kummer
cohomology is the established integral Kummer sequence,
Lemma~\ref{lem-ce-kummer}; no finiteness assumption on
Tate--Shafarevich groups is required.

\emph{The finite étale map needed for the density theorem.}
The map
\[
 t=\frac{X^3}{9Z^3}:V\longrightarrow
 U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}
\]
is finite étale. Indeed, on \(Z=1\) its coordinate ring is
\[
 \mathbb Q[t,t^{-1},(1-t)^{-1},x,y]
 /(x^3-9t,\ y^3-9(1-t)).
\]
The two monic cubic equations give a finite free algebra of
rank nine; their derivatives \(3x^2\) and \(3y^2\) are units.
The resulting curve is geometrically connected. Over an
algebraic closure, \(9-y^3\) is not a cube in
\(\overline{\mathbb Q}(y)\), because it has simple zeroes.
Hence \(x^3-(9-y^3)\) is irreducible over that field, and
Gauss's lemma gives geometric irreducibility of the affine
cubic. Its projective completion is smooth: the partial
derivatives \(3X^2,3Y^2,-27Z^2\) have no common projective
zero. Thus \(V\), its nonempty open subset, is geometrically
connected. It is a genus-one curve with nine geometric
boundary points and is hyperbolic. The finite étale map just
constructed therefore puts it within the explicit scope of
Proposition~\ref{prop-sel-density}. For a noncuspidal Selmer
section of \(V\), the ordinary integral places have
Dirichlet density one.

\emph{Point counts and infinite order.}
For any prime \(q\equiv2\pmod3\), cubing permutes
\(\mathbb F_q\). The affine equation \(x^3+y^3=9\)
has exactly one \(x\) for each \(y\), and the line at
infinity contributes only \((1:-1:0)\). Hence
\[
 \#C_9(\mathbb F_q)=q+1.
\]
The projective cubic has good reduction at every prime
\(q\ne3\), since its three partial derivatives cannot
vanish simultaneously at a projective point in such a
characteristic. In particular the counts at \(5\) and
\(11\) are \(6\) and \(12\).
Prime-to-residue-characteristic torsion injects into good
reduction \cite[Chapter~II, Corollary~4.2 and Remark~4.3,
pp.~64--65]{sel-MilneEC2}. A rational torsion point therefore has order
whose prime-to-\(5\) part divides \(6\), and whose
prime-to-\(11\) part divides \(12\). Its \(5\)-primary
part vanishes by reduction at \(11\), and its
\(11\)-primary part vanishes by reduction at \(5\).
Thus its whole order divides \(\gcd(6,12)=6\).

The rational change of coordinates
\[
 A=\frac{108Z}{X+Y},\qquad
 B=\frac{324(X-Y)}{X+Y}
\]
identifies the smooth cubic, with origin \(O\), with
\[
 B^2=A^3-34992.
\]
The exact identity is
\[
 (B^2-A^3+34992)(X+Y)^3
       =139968(X^3+Y^3-9Z^3).
\]
Its inverse on the corresponding affine opens is
\[
 (X:Y:Z)=(324+B:324-B:6A).
\]
Thus it is birational and extends to an isomorphism of the
smooth projective curves. At \(O\), the function \(Z\) in
the chart \(X=1\) is a local parameter, while
\(X+Y\) has order three, by
\((X+Y)(X^2-XY+Y^2)=9Z^3\).
Consequently \(A,B\) have pole orders two and three,
respectively, so the isomorphism sends \(O\) to infinity
and respects the specified elliptic-curve origins.
It sends \(P\) to \((36,-108)\). The tangent and chord
formulas give
\[
 2P=(252,3996),\qquad 3P=(73,-595).
\]
Since a nonidentity point with nonzero ordinate is not
of order two, \(6P\ne O\). The torsion-order bound
therefore proves that \(P\) has infinite order.

\emph{A positive-density set where the primary component vanishes.}
Fix \(\ell\ge5\). The Chinese remainder theorem gives
a reduced residue class modulo \(3\ell\) satisfying
\[
 q\equiv2\pmod3,\qquad q\equiv1\pmod\ell.
\]
The primes in this class have density
\(1/\varphi(3\ell)=1/(2(\ell-1))>0\), by the
classical arithmetic-progression density theorem
\cite[Theorem~8.31 and Example~8.34, pp.~147--148]{sel-MilneANT}.
The natural density stated there gives the same Dirichlet
density by partial summation.
Discard the finitely many primes \(2,3,\ell\).
At every remaining prime in the class,
\[
 \ell\nmid\#C_9(\mathbb F_q)=q+1.
\]
Let \(G=C(\mathbb Q_q)\). Properness identifies it with
the integral points of the smooth projective model over
\(\mathbb Z_q\). Reduction modulo powers of \(q\) makes
it a profinite group. The reduction kernel at the first
level is the formal group; its successive congruence
quotients are the additive group \(\mathbb F_q\).
This follows directly from a local parameter at the
identity: the formal addition law is \(T_1+T_2\) modulo
terms of degree at least two, and successive lifts of a
smooth point have one free residue parameter.
The finite quotient at level \(q^j\) therefore has order
\[
 (q+1)q^{j-1}.
\]
All these orders are prime to \(\ell\). Multiplication by
\(\ell\) is an automorphism of every quotient, and their
compatible inverses show that it is an automorphism of
\(G\). Consequently the localization of \(a e_\ell P\)
in the full completed local point group is zero.

For completeness, the last statement can be seen in
finite quotients. If \(n=\ell^j m\) with
\((m,\ell)=1\), multiplication by \(\ell^j\) is
surjective, so \(nC_9(\mathbb Q_q)=mC_9(\mathbb Q_q)\).
The idempotent \(e_\ell\) is zero modulo \(m\).
It therefore acts as zero in every quotient by \(n\),
which proves the assertion in the inverse limit.

\emph{Local centers and the global contradiction.}
Suppose that a Selmer section has the stated compactified
Kummer class. At each prime in the positive-density set,
its center \(Q_q\) on the proper curve has zero local
Kummer class for all coefficients together.
Here is the needed point injectivity without an additional
local hypothesis. Finite Kummer theory says that a point
with zero class lies in \(nG\) for every positive integer
\(n\); this is also the kernel statement of
Proposition~\ref{prop-m149-point-kummer} with every prime.
For each congruence quotient of the profinite group \(G\),
let \(N\) be its finite order. A point in \(NG\) reduces
to zero in that quotient. Thus an element of
\(\bigcap_{n\ge1}nG\) vanishes in every congruence quotient,
and hence is zero. Applying this to \(Q_q-O\) proves
\(Q_q=O\). Since \(O\notin V\), this place is cuspidal
and cannot be an ordinary integral place. If the global section is
noncuspidal, this contradicts the admitted density-one
ordinary-place theorem applied through \(V\to U\).

If the global section is cuspidal, its center is a
rational boundary point. The only rational point of
\(C_9\) on \(XYZ=0\) is \(O\): on \(X=0\) or
\(Y=0\) one would need a rational cube root of \(9\),
and on \(Z=0\) the rational ratio is \(-1\).
The compactified Kummer class of such a cusp section
is therefore zero. By Mordell--Weil, \(C_9(\mathbb Q)\)
is finitely generated
\cite[Chapter~IV, finite-basis theorem, p.~105]{sel-MilneEC2},
and its completion is the direct
product of the free-rank copies of \(\widehat{\mathbb Z}\)
and its finite torsion subgroup. Since \(P\) has
infinite order, at least one of its integer coordinates
in the free quotient is nonzero. Its product with
\(a\ne0\) is nonzero in the integral domain
\(\mathbb Z_\ell\). Hence \(a e_\ell P\ne0\).
This argument does not require that \(P\) generate the
Mordell--Weil group, be primitive in it, or that \(a\)
be an \(\ell\)-adic unit. Global Kummer injectivity then
shows that this nonzero completed point cannot be the
zero compactified cusp class. This also rules out the
cuspidal case, and proves the proposition.
\end{proof}

\begin{proof}[Alternative proof through the tripod and cusp transfer]
There is a shorter infinite-order check on a scaled model,
followed by an explicit transfer of the cusp conclusion from
the tripod to the given finite cover. We give that version of the argument in full.

The mutually inverse maps on affine opens
\[
 x=\frac{12Z}{X+Y},\qquad y=\frac{12(X-Y)}{X+Y},
 \qquad (X:Y:Z)=(12+y:12-y:2x)
\]
identify \((C_9,O)\) with \(E:y^2=x^3-48\) and take
\(P\) to \((4,-4)\). The identities verifying the maps are
\[
 \begin{aligned}
 &(y^2-x^3+48)(X+Y)^3
       =192(X^3+Y^3-9Z^3),\\
 &(12+y)^3+(12-y)^3-9(2x)^3
       =72(y^2-x^3+48).
 \end{aligned}
\]
At \(O\), the orders of the poles of \(x\) and \(y\)
are two and three, so the extended projective isomorphism
sends \(O\) to the Weierstrass point at infinity.

The finite étale map to the tripod is
\[
 t=\frac{X^3}{9Z^3},\qquad 1-t=\frac{Y^3}{9Z^3}.
\]
On the affine chart its equations are \(x_0^3=9t\)
and \(y_0^3=9(1-t)\). Their two monic degrees and unit
derivatives give a finite étale map of degree nine.
The plane cubic is geometrically irreducible because
\(9-y_0^3\) is not a cube in
\(\overline{\mathbb Q}(y_0)\); hence the cover is
geometrically connected. At the marked point \(P\),
\(t=1/9\) and \(1-t=8/9\). Modulo cubes these give
\((1/9,1/9)\), the mod-cube Kummer class of this
pointed cover.

The exact finite-field counts are
\[
 \#E(\mathbb F_5)=6,\qquad \#E(\mathbb F_{13})=21.
\]
For the second count, \(x^3-48\) is a nonzero square
for ten residues modulo thirteen and a nonsquare for the
other three; it never vanishes. Thus the count is
\(1+2\cdot10=21\). Both are good primes, since the discriminant of this
Weierstrass equation is supported on \(2\) and \(3\).
Reduction is injective on rational torsion at these primes.
Here is the formal-group reason for the full torsion
assertion. For \(p=5,13\), its identity kernel is
parametrized by \(T\in p\mathbb Z_p\). The invariant
formal differential, obtained by inverting
\(\partial F(T,S)/\partial S\vert_{S=0}\), has the form
\(\omega=(1+\sum_{n\ge1}c_nT^n)dT\), with
\(c_n\in\mathbb Z_p\). Its integral
\[
 L(T)=T+\sum_{n\ge1}\frac{c_n}{n+1}T^{n+1}
\]
is a homomorphism from the formal group to the additive
group. Indeed, invariance of \(\omega\), followed by
integration and evaluation at zero, gives
\(L(F(T,S))=L(T)+L(S)\).
For distinct \(T,S\in p\mathbb Z_p\), every term of
\(L(T)-L(S)-(T-S)\) has valuation at least
\[
 v_p(T-S)+n-v_p(n+1)>v_p(T-S).
\]
The strict inequality follows from \(p\ge3\) and
\(n-v_p(n+1)\ge1\). The series converges, and
\(L(T)-L(S)\) has the same valuation as \(T-S\).
Thus the logarithm embeds the kernel in the torsion-free
additive group \(p\mathbb Z_p\). Compare the direct
torsion-free-kernel proof and its reduction consequence in
\cite[Chapter~II, Proposition~5.4, Corollary~5.7 and
Lemma~5.9, pp.~66--68]{sel-MilneEC2}.

The two counts therefore bound rational torsion order by
\(\gcd(6,21)=3\). The tangent formula gives
\[
 2P=(28,148)\ne-P=(4,4).
\]
Hence \(3P\ne O\), and \(P\) has infinite order.
Mordell--Weil finite generation now shows that
\(a e_\ell P\ne0\) for every nonzero
\(a\in\mathbb Z_\ell\): at least one free integer
coordinate of \(P\) is nonzero and remains nonzero after
multiplication by \(a\) in \(\mathbb Z_\ell\)
\cite[Chapter~IV, p.~105]{sel-MilneEC2}.

Take primes \(p\equiv2\pmod3\) and
\(p\equiv1\pmod\ell\), omitting the finitely many
bad primes and \(\ell\). This reduced residue class has
density \(1/(2(\ell-1))>0\)
\cite[Example~8.34, p.~148]{sel-MilneANT}.
Cubing permutes \(\mathbb F_p\), so, for the quadratic
character extended by \(\chi_p(0)=0\),
\[
 \sum_{x\in\mathbb F_p}\chi_p(x^3-48)
 =\sum_{z\in\mathbb F_p}\chi_p(z-48)=0.
\]
Consequently
\(\#E(\mathbb F_p)=p+1\equiv2\pmod\ell\).
The group \(E(\mathbb Q_p)\) is an extension of this
finite group by a pro-\(p\) group. Multiplication by
\(\ell\) is therefore an automorphism. In its quotient
by \(n=\ell^j m\), \((m,\ell)=1\), the subgroup
\(nE(\mathbb Q_p)\) equals \(mE(\mathbb Q_p)\), and
\(e_\ell\) acts as zero. The full localization of
\(a e_\ell P\) is consequently zero.

The full local Kummer map separates points. A point with
zero Kummer class belongs to \(nE(\mathbb Q_p)\) for
every \(n\). Reducing modulo any fixed power of \(p\)
and taking \(n\) to be the order of that finite quotient
shows that it vanishes in every congruence quotient, hence
is zero. Under the specified origin marking, the
compactified class of a local Selmer center \(Q_p\) is
that of \(Q_p-O\): point sections give the torsors of
division points, and compactification kills cusp inertia.
Thus a section with the proposed completed class would
have center \(O\) at every prime in this positive-density
set and would be locally cuspidal there.

Push the section along \(V\to U\). Ordinary local point
sections and cusp sections map to the corresponding point or
cusp sections, and the real point-component condition is
preserved. Thus the image is again a Selmer section. Its local centers
at these primes are the cusp \(t=\infty\). If the image
section were globally noncuspidal,
Proposition~\ref{prop-sel-density} would give a density-one
set of ordinary integral places, a contradiction. Its image
is therefore globally cuspidal.

For the transfer back to \(V\), identify
\(\pi_1(V)\) with the open subgroup \(H_V\) of
\(\pi_1(U)\) determined by the actual cover and compatible
geometric base points. After the geometric conjugation
putting the image section in a cusp decomposition group
\(D_c\), conjugate \(H_V\) as well. The section image
then lies in \(H_V\cap D_c\). This intersection is the
decomposition group of the corresponding extension of the
cusp valuation in the normalization \(C_9\): this is the
decomposition-group description of a lift through a finite
cover. Equivalently it is the cusp-lifting assertion of
Lemma~\ref{lem-c3-hc-section-lifts}.
Surjectivity of the section onto \(G_{\mathbb Q}\) forces
the residue field of that boundary point to be
\(\mathbb Q\).

The only rational deleted point of \(C_9\) is \(O\).
On \(X=0\) or \(Y=0\), a rational point would make
\(9\) a rational cube, impossible since its valuation at
three is two. On \(Z=0\), the only rational ratio is
\(X/Y=-1\). Hence the original section is cuspidal
at \(O\). Compactification kills its inertia and leaves
the origin section, whose marked Kummer class is zero.
The integral Kummer injection of
Lemma~\ref{lem-ce-kummer} now contradicts the already
proved inequality \(a e_\ell P\ne0\).
\end{proof}

\chapter{Residual representations and harmonic detectors}
\label{ch:residual-harmonic-detectors}
\begin{readerhead}
\rhitem{The question.}
One note of his is used: cote~67, scans~91--101, on the two ways in which the period lattice of a real elliptic
curve carries complex conjugation \cite{GrothCote67}; the chapter needs it at the real place
(Proposition~\tref{prop-c3-real-elliptic-norm-lattice}). The chapter closes the study of \(U\): it returns to
the Legendre representations of a Selmer section, now modulo \(\ell\), and builds the two largest finite
quotients that exclude an ordinary pair.

\rhitem{What it proves.}
For a Selmer section that is not cuspidal, the representation on \(s^*T_\ell/\ell\) is absolutely irreducible
for every \(\ell\ge5\) (Proposition~\tref{prop-legendre-residual-irreducibility}). The hypothesis of
Theorem~\tref{thm-sel-realization} has four equivalent forms: one finite set of primes contains the ramification
outside \(\ell\) of all these residual representations; \(V_\ell\) is finitely ramified for one \(\ell\ge5\); the
local sections are sections of integral points at almost all primes; one finite set contains the ramification of
all \(V_\ell\) away from their respective coefficient primes
(Proposition~\tref{prop-legendre-finite-ramification}). If the residual representation at \(5\)
has an invariant line over \(\mathbb Q(i)\), the section comes from a point
or a cusp. In particular a noncuspidal Selmer section with a rational
Tate-system realization by an elliptic curve over \(\mathbb Q\)
with \(j=1728\) is the section of a point
(Proposition~\tref{prop-legendre-gaussian-line}).

For a cuspidal section the monodromy at $13$ can have rank
one at coefficient five and zero at seven even when the two
Frobenius polynomials agree (Example~\tref{ex-iiib-monodromy}).

The first detector concerns the line minus \(0\), \(1\),
\(-9563/59024\) and \(\infty\). It uses a metabelian geometric quotient of order
\(2^{135}\), in which no section has the Kummer classes modulo \(4\) and
the local points of the triple of
Proposition~\tref{prop-puncture-mixed-refinement} (Proposition~\tref{prop-puncture-four-puncture-detector}).
On \(U\), a geometric quotient of order \(2^{136}\) and exact nilpotency
class \(17\) excludes a section matching the specified local images
and the class of \(1-t\) modulo eight for the ordinary pair
\(A=-4A_0A_1\), \(B=4A_{1/2}^2\) obtained from a triple on the punctures \(0,1,\tfrac12\)
(Propositions~\tref{prop-puncture-harmonic-twist} and~\tref{prop-puncture-large-detector}). In both cases the
coordinates have infinite supports, and they are not the coordinates of any Selmer section.

\rhitem{What it rests on.}
Stoll's finite descent on modular curves \cite{sel-Stoll2007}, compared with Helm and Voloch \cite{sel-hv};
modularity \cite{ser-BCDT2001} and Kolyvagin's theorem \cite{murm-Kolyvagin1990}; Gross and Harris on real
curves \cite{c3-GrossHarris1981}.

\rhitem{Scope.}
The equivalence alone supplies no finiteness. Compare
p.~\pageref{par:iiib-gln-tripod} for full sections.
\end{readerhead}

\section{Residual irreducibility and finite ramification}

\emph{Residual irreducibility and uniform ramification.}
For the Legendre family $E_t:y^2=x(x-1)(x-t)$, put
$L_\ell=L_{s,\ell}=s^*T_\ell(E)$ and
$V_{s,\ell}=L_{s,\ell}\otimes\Q_\ell$; the residual action is that
on $L_{s,\ell}/\ell L_{s,\ell}$.
The marked two-torsion basis is $P=(0,0)$, $Q=(1,0)$.
An ordinary localization at a physical prime $p$ is integral precisely
when $t_p,1-t_p\in\Z_p^\times$.
Prime-to-$\ell$ ramification support omits the physical prime $\ell$.
Local cusp splittings and their Tate parameters are allowed to be
completed classes as in Proposition~\ref{prop-legendre-cusp-tate}.

The modular cover of cyclic subgroups detects a residual invariant
line.  Its arithmetic model brings Stoll's finite-descent theorem and
the rational cyclic-isogeny classification into the proof.
For uniform ramification, a fixed-place conductor bound and good
fibers at infinitely many coefficient primes give a single
weight-two eigenform.  A Weil-bound argument then excludes every
cuspidal localization outside the proposed common support.
Theorem~\ref{thm-sel-realization} supplies the resulting full marked
integral realization.  A second proof below uses explicit finite-image
conductor bounds and the Eichler--Shimura construction.

\emph{Invariant lines and the arithmetic modular cover.}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-legendre-c3-odd-line}\ignorespaces
Let $\ell$ be odd and let $W$ be a two-dimensional
$\F_\ell$-representation of $G_\Q$ with determinant
$\bar\chi_\ell$.  If $W$ is not absolutely irreducible, it has a
$G_\Q$-invariant line defined over $\F_\ell$.
\end{lemma}
\begin{proof}
Failure of irreducibility over $\overline{\F}_\ell$ in dimension two
gives an invariant line.  A complex conjugation $c$ satisfies
$c^2=1$ and $\det(c)=-1$.  Its eigenvalues are the distinct elements
$1,-1\in\F_\ell$, so both eigenspaces are defined over $\F_\ell$.
The invariant line is one of these eigenspaces.  No semisimplicity
of the whole Galois representation has been assumed.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-legendre-c3-projective-moduli}\ignorespaces
For every odd prime $\ell$, the finite étale scheme
$Y_\ell=\mathbf P(E[\ell])$ of cyclic order-$\ell$ subgroups over
$U$ is geometrically connected of degree $\ell+1$.  Its smooth proper
completion is isomorphic over $\Q$ to $X_0(4\ell)$ and has genus
$(\ell-3)/2$. \end{lemma} \sourcecredit{The inputs are \citet{StixBirational2015}.} \begin{proof} We first identify the arithmetic model.  For an elliptic curve over a
characteristic-zero field, consider data $(E,P,Q,C)$ with $(P,Q)$ an
ordered basis of $E[2]$ and $C$ a cyclic subgroup of order $\ell$.
Let
\[
 \phi:E\longrightarrow E'=E/\langle P\rangle,
 \qquad \widehat\phi:E'\longrightarrow E
\]
be the quotient isogeny and its dual, and set
\[
 D_4=\widehat\phi^{-1}(\langle Q\rangle),\qquad C'=\phi(C).
\]
The group $D_4$ has order four.  Since $\phi\widehat\phi=[2]$,
the image of $E'[2]$ under $\widehat\phi$ is $\langle P\rangle$:
it is contained there and has order two.  As
$Q\notin\langle P\rangle$, a point above $Q$ has order four.
Thus $D_4$ is cyclic, and $D_4+C'$ is cyclic of order $4\ell$.

Conversely, given $(E',D)$ with $D$ cyclic of order $4\ell$, let
$D_4,C'$ be its unique subgroups of orders four and $\ell$.
Put $H=D_4[2]$ and let $\psi:E'\to E=E'/H$.
Define $P$ to be the nonzero point of $\ker\widehat\psi$,
define $Q$ to be the nonzero point of $\psi(D_4)$, and put
$C=\psi(C')$.  The points $P,Q$ are distinct: otherwise
$\widehat\psi\psi=[2]$ would annihilate $D_4$, contradicting its
cyclic order four.  They are therefore an ordered two-torsion basis.

These inverse constructions commute with field extension.
Starting with $(E,P,Q,C)$, the second quotient is $\widehat\phi$,
the two marked points return unchanged, and $[2]C=C$.
From $(E',D_4,C')$ the first isogeny is $\widehat\psi$;
the recovered subgroup is $\psi^{-1}(\psi(D_4))=D_4$, and
$[2]C'=C'$.  Quotient isogenies and duals are defined over the field
of the original data, so this is an arithmetic construction over
$\Q$, not just a geometric conjugacy of congruence subgroups.

To pass to the Legendre coarse moduli space, write an elliptic curve
with ordered two-torsion in Weierstrass coordinates and use the first
two roots to normalize them to zero and one.  It is a quadratic twist
of a uniquely determined $E_t$, $t\ne0,1$.  The residual scalar
automorphism $-1$ fixes every cyclic subgroup of odd torsion.
Consequently the relative cyclic-subgroup scheme on the coarse
space is exactly $\mathbf P(E_t[\ell])$; the quadratic twist has
no effect on this projective scheme.  The mutually inverse moduli
constructions give an isomorphism of function fields over $\Q$,
hence of smooth proper curves with $X_0(4\ell)$.
This isomorphism need not preserve the original $j(E)$-map:
it replaces $E$ by a two-isogenous curve.

The four-subgroup can also be checked directly.  Put $a=-(1+t)$,
$b=t$.  The quotient by $(0,0)$ is
\[
 E':y'^2=x'^3-2ax'^2+(a^2-4b)x',\qquad
 \phi(x,y)=\left(x+a+\frac b x,\ y\left(1-\frac b{x^2}\right)\right).
\]
On $E'$ the point $R=(1-t,2(1-t))$ satisfies $2R=(0,0)$.
The dual isogeny has $x$-coordinate
$(x'-2a+(a^2-4b)/x')/4$ and sends $R$ to $Q$.
Thus $D_4=\langle R\rangle$ in this normalization.

For connectedness and genus, the integral Legendre monodromy around
zero and one is generated by
\[
 u=\begin{pmatrix}1&2\\0&1\end{pmatrix},\qquad
 v=\begin{pmatrix}1&0\\-2&1\end{pmatrix}.
\]
This classical Picard--Lefschetz computation is given in
Stix's \S\S5.1--5.4 \cite{StixBirational2015}.
Modulo an odd prime, powers give every upper and lower elementary
matrix, which generate $\operatorname{SL}_2(\F_\ell)$ by elementary row
reduction.  Its action on $\mathbf P^1(\F_\ell)$ is transitive.
The cover is therefore geometrically connected of degree $\ell+1$.
At all three cusps the projective monodromy is nontrivial unipotent.
At infinity this also follows from the fact that $uv$ has trace
$-2$ and is nonscalar modulo every odd prime.
Each projective unipotent has one fixed point and one cycle of length
$\ell$.  There is no other ramification, and Riemann--Hurwitz gives
\[
 2g(\overline Y_\ell)-2
 =-2(\ell+1)+3(\ell-1)=\ell-5.
\]
This proves the genus formula independently of a modular-curve table.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-legendre-c3-selmer-cover-lift}\ignorespaces
A Selmer section fixing a point of a finite étale fiber lifts to a
Selmer section of the corresponding connected cover.  A noncuspidal
base section has a noncuspidal lift.
\end{lemma}
\begin{proof}
Let $H$ be the open stabilizer of the chosen fiber point.
The hypothesis says $s(G_\Q)\subset H$, hence gives a splitting
of $H\to G_\Q$.  At an ordinary local point, the invariant point
of its finite fiber gives a local rational point upstairs.
At a cusp choose a decomposition group $D$ containing the local
section.  The decomposition group in the normalization upstairs is
$D\cap H$, with the conjugacy fixed by the chosen fiber.
It contains the section image, so maps onto the entire local Galois
group.  Its residue field is the local base field, and the lift is a
splitting at that rational cusp.  The argument requires only
$D\cap H$; it does not assert $D\subset H$.
At the real place choose a point in the specified component.  The
invariant fiber point gives a real point upstairs and its component.
Finally, a globally cuspidal lift maps into a cusp decomposition group
downstairs, making the base section cuspidal as well.
\end{proof}

\emph{Residual absolute irreducibility.}

\begin{proposition}[Residual irreducibility and its coefficient range]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-residual-irreducibility}\ignorespaces For a noncuspidal Selmer section, $\bar\rho_{s,\ell}$ is absolutely irreducible for every $\ell\ge5$. At $\ell=3$ this fails for an actual rational point section; at $\ell=2$ the representation is trivial for every section. \end{proposition} \sourcecredit{The inputs are \citet{StixBirational2015}; \citet{sel-Stoll2007}; \citet[Theorem~2.1]{c3-Chou2019}.} \begin{proof} An invariant line would lift the section to the arithmetic modular cover. Stoll's theorem and full finite-support recognition would then turn it into a point or cusp section; the isogeny classification excludes the point, and noncuspidality excludes the cusp.

The Weil pairing gives
$\det\bar\rho_{s,\ell}=\bar\chi_\ell$.
If absolute irreducibility fails for $\ell\ge5$,
Lemma~\ref{lem-legendre-c3-odd-line} gives an invariant $\F_\ell$-line,
and Lemma~\ref{lem-legendre-c3-selmer-cover-lift} gives a noncuspidal Selmer lift to
$Y_\ell$.  Its completion is the actual rational modular curve
$X_0(4\ell)$ of positive genus by Lemma~\ref{lem-legendre-c3-projective-moduli}.

The proper local centers survive every finite abelian covering.
Indeed, pull the cocycle of such a torsor back along the section
and twist by the resulting global cocycle.  The section lifts to
the twist, and at each localization its image fixes a point in the
fiber over the proper center.  That twist thus has the required
local point.  This is the finite-descent construction of
Stix \cite{StixBirational2015}, with connected components at the real place.
Stoll's Corollary~8.8 \cite{sel-Stoll2007} consequently identifies these
centers with one rational point $z$ of $X_0(4\ell)$.

Apply Lemma~\ref{lem-legendre-finite-support} to the hyperbolic
open curve $Y_\ell$ and the reduced finite set $\{z\}$ in its
completion.  The lift is a full point section if $z$ is interior,
and a full cuspidal section if $z$ is a boundary point.  The latter
contradicts noncuspidality.  In the former case the rational point
of the actual finite étale scheme $Y_\ell$ supplies $t\in U(\Q)$
and a rational cyclic order-$\ell$ subgroup of $E_t$.
The explicit isogeny construction gives an elliptic curve over
$\Q$ with a rational cyclic subgroup of order $4\ell$.

The classical cyclic-isogeny classification, in the exact form
\cite[Theorem~2.1]{c3-Chou2019}, says that an allowed degree satisfies
\[
 n\le19\quad\text{or}\quad
 n\in\{21,25,27,37,43,67,163\}.
\]
None is $4\ell$ for $\ell\ge5$.  This contradiction proves the
assertion.  Composite-degree information is needed here;
the prime-degree list alone would not imply this exclusion.

For the exception at three, take
\[
 t=-\frac5{27},\qquad
 x(P)=-\frac13,\qquad y(P)=\frac{4\sqrt{-3}}{27}.
\]
The curve equation gives $y(P)^2=-16/243$.
The tangent formula on $E_t$ is
\[
 m=\frac{3x^2-2(1+t)x+t}{2y},\qquad
 x(2P)=m^2+(1+t)-2x.
\]
For $y\ne0$, clearing the equation $x(2P)=x(P)$ yields
\[
 3x^4-4(1+t)x^3+6tx^2-t^2=0.
\]
It holds at the displayed values.  The corresponding $y$-formula
then gives $y(2P)=-y(P)$, so $2P=-P$ and $P$ has exact order
three.  Its rational $x$-coordinate implies that every Galois
conjugate is $P$ or $-P$.  The line $\langle P\rangle$ is stable
on the actual noncuspidal rational point section $s_{-5/27}$.
At two, $O,(0,0),(1,0),(t,0)$ are four global torsion sections.
Thus $E[2]$ is the constant rank-four group scheme over $U$, and
every section pulls it back to the trivial representation.
\end{proof}

\emph{The finite-map version of the residual argument.}
Only the forward construction of the modular morphism is needed for
Proposition~\ref{prop-legendre-residual-irreducibility}.
The cyclic subgroup
\[
 \widehat\phi^{-1}(\langle Q\rangle)+\phi(C)
 \subset E/\langle P\rangle
\]
defines a morphism $Y_\ell\to Y_0(4\ell)$ over $\Q$.
It is nonconstant: a fixed elliptic target has only finitely many
degree-two isogeny sources, while the Legendre $j$-invariant is
nonconstant.  The morphism extends to a finite map of smooth proper
completions.  Moreover, its inverse image of a modular cusp is contained
in the boundary, since a smooth elliptic fiber maps to a smooth
elliptic fiber under an isogeny.

One may compute the target genus directly from the congruence subgroup.
Its index is
\[
 [\operatorname{SL}_2(\Z):\Gamma_0(4\ell)]
   =4\ell(1+1/2)(1+1/\ell)=6(\ell+1).
\]
The cusp sum $\sum_{d\mid4\ell}\varphi(\gcd(d,4\ell/d))$ is six.
There are no elliptic points of order two because $4\mid4\ell$,
and none of order three because $x^2+x+1$ has no root modulo two.
The modular genus formula therefore gives
$1+6(\ell+1)/12-6/2=(\ell-3)/2$.
This is the standard genus calculation of
\cite[Chapter~6, Proposition~6.1]{sel-stein}.

Push the lifted local centers to this target.  They survive finite
abelian descent, so Stoll's Corollary~8.8 places the image tuple at a
single rational point of $X_0(4\ell)$.
There is no noncuspidal rational point: the rational cyclic-isogeny
exclusion used in the proof applies.  Hence the image is a rational
cusp, and the original local centers lie in its finite boundary
inverse image.  The full finite-support recognition lemma makes the
lifted section cuspidal, contradicting noncuspidality downstairs.
This argument needs a finite modular morphism, whereas
Lemma~\ref{lem-legendre-c3-projective-moduli} supplies the stronger
arithmetic isomorphism.

\emph{A smaller historical isogeny input.}
The complete composite-degree list is more than this application needs.
Mazur's introduction already suffices
\cite[pp.~129--131]{sel-mazur}.
The table on p.~129 and the discussion on p.~131 reduce the missing
composite cases to the minimal positive-genus degrees
$169,91,65,39,125$.  None divides $4\ell$ for prime $\ell\ge5$.
Every minimal positive-genus divisor of $4\ell$ is therefore among the
settled cases.  The same discussion records that the isogeny graphs of
the curves in the table produce no additional degrees.  Since
$4\ell$ is absent from the table, it is excluded.  This uses both
the table and the composite-degree discussion; the prime-degree
Theorem~1 alone would not give the conclusion.

\emph{Equivalent oddness and three-torsion calculations.}
After proving irreducibility over $\F_\ell$, one can also exclude
failure of absolute irreducibility as follows.  Such a two-dimensional
representation would split over $\overline{\F}_\ell$ into two
Frobenius-conjugate characters.  Each character takes complex
conjugation to $1$ or $-1$, and those values are fixed by coefficient
Frobenius.  Their determinant at complex conjugation would be $+1$,
contrary to the cyclotomic determinant.  Lemma~\ref{lem-legendre-c3-odd-line}
packages the same oddness obstruction directly as an invariant-line
descent argument.

The actual three-torsion example may equivalently be written
\[
 t=\frac{32}{27},\qquad x(P)=\frac43,\qquad y(P)^2=\frac{16}{243}.
\]
Substitution in the displayed three-division polynomial gives zero.
The corresponding two points are negatives and generate a rational
cyclic subgroup.  The coordinate change
$(t,x)\mapsto(1-t,1-x)$ carries the earlier example to this one;
the curve equation changes its right side by a minus sign, accounting
for the change from $-16/243$ to $16/243$.

\emph{Uniform local conductors and the coefficient weight.}

We use arithmetic Frobenius, with cyclotomic value $p$ at
$p\ne\ell$.  For a fixed local cusp section, the Tate representation in
Proposition~\ref{prop-legendre-cusp-tate} has the form
\begin{equation}\label{eq-legendre-c3-cusp-shape}
 \rho_{s,\ell}|_{G_{\Q_p}}
 =\eta_p\otimes
 \begin{pmatrix}\chi_\ell&\kappa_\ell(q_p)\\0&1\end{pmatrix}.
\end{equation}
The multiplicative class $q_p$ may be completed.  Its quadratic
splitting character is independent of the coefficient: at zero,
one, and infinity it is respectively $\chi_{-1},1,\chi_{-A_p}$.
The last squareclass is the squareclass of the full tangent.
No ordinary representative of $q_p$ is assumed.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-legendre-c3-local-conductor}\ignorespaces
Fix a Selmer section and a physical prime $p$.  There is an integer
$b_p$ bounding the Artin conductor exponent at $p$ of every
$\bar\rho_{s,\ell}$ with $\ell\ne p$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~20.3, p.~77]{c3-MilneAV1998}; \citet[Remark~5.6 and Theorem~5.8]{c3-ConradSemistable}.} \begin{proof} At an ordinary place the local system is the Tate system of the
one fixed curve $E_{t_p}/\Q_p$.  By semistable reduction
\cite[Theorem~20.3, p.~77]{c3-MilneAV1998}, choose a finite Galois extension
$K_p/\Q_p$ over which it is semistable.  This extension is chosen
for the curve independently of the coefficient.
The semistable inertia criterion
\cite[Remark~5.6 and Theorem~5.8]{c3-ConradSemistable} makes inertia over $K_p$
unipotent on every $T_\ell$ for $\ell\ne p$.
In dimension two a compact unipotent subgroup is conjugate into
an additive pro-$\ell$ subgroup.  Wild inertia, being pro-$p$,
therefore acts trivially.

At a cusp choose instead the finite quadratic extension killing
$\eta_p$.  On inertia there the cyclotomic character is trivial
and the upper-right entry of \eqref{eq-legendre-c3-cusp-shape} is a
homomorphism into $\Z_\ell(1)$.  Wild inertia again acts trivially.
This reasoning includes arbitrary completed tangent classes.

Choose $c_p\ge0$ larger than the last upper ramification break of
the chosen finite extension.  For $u>c_p$ the absolute upper
ramification group $G_{\Q_p}^u$ lies in the wild inertia just
shown to act trivially, for every coefficient $\ell\ne p$.
It is therefore trivial on the full lattice and its reduction.
The upper-numbering conductor formula, for $W=L_\ell/\ell L_\ell$,
gives
\[
 a_p(W)=\operatorname{codim}W^{I_p}
       +\int_0^\infty\operatorname{codim}W^{G_{\Q_p}^u}\,du
       \le2+2c_p.
\]
Take $b_p=\lceil2+2c_p\rceil$.
This includes the physical prime two.  The finite extension may
be wildly ramified; only the representation after extension is
tame.  No inference from residual unramifiedness to full
unramifiedness has been made.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-legendre-c3-common-trace}\ignorespaces
Suppose a finite set $S$, containing $2,3$, contains the
prime-to-$\ell$ support of every $\bar\rho_{s,\ell}$,
$\ell\ge5$.  Every ordinary localization outside $S$ is integral.
For each $p\notin S$ there is one integer $a_p$ such that
\[
 \operatorname{tr}\bar\rho_{s,\ell}(\operatorname{Frob}_p)
 \equiv a_p\pmod\ell\qquad(\ell\ge5,\ \ell\ne p).
\]
At an ordinary place $a_p$ is the trace of its good elliptic
fiber.  At a cusp it is $\epsilon_p(p+1)$ with
$\epsilon_p\in\{1,-1\}$.
\end{lemma}
\begin{proof}
If an ordinary localization outside $S$ is nonintegral in $U$,
one of the three cusp coordinates has positive integral valuation
$m$.  Since $p$ is odd, the formula
\[
 j(t)=256\frac{(t^2-t+1)^3}{t^2(1-t)^2}
\]
gives $v_p(j)=-2m$.  The Tate parameter has valuation $2m$,
after its quadratic splitting twist.
If this quadratic character is ramified, some inertia element has
both eigenvalues $-1$, so its residual matrix is nonidentity for
every odd coefficient.  If the character is unramified, tame
inertia has upper-right entry $2m$ times the surjective tame
$\ell$-adic character.  A prime $\ell\ge5$ different from $p$
and not dividing $2m$ then detects nontrivial residual inertia,
again contradicting the hypothesis.  Thus the point is integral.
The displayed model has unit discriminant at this odd $p$,
so it has good reduction and the usual common integer trace.

At a cusp, a ramified $\eta_p$ would likewise give inertia trace
$-2$ rather than $2$ modulo any $\ell\ge5$.  Hence $\eta_p$ is
unramified.  The trace of any Frobenius lift in
\eqref{eq-legendre-c3-cusp-shape} is
$\eta_p(\operatorname{Frob}_p)(p+1)$, regardless of the completed
extension class.  Reduction yields the required integer.
The residual action itself is unramified by the support hypothesis,
so the displayed residual Frobenius trace is well defined.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-legendre-c3-good-fibre-weight}\ignorespaces
If $\ell\ge5$ and $E/\Q_\ell$ has good reduction, the Serre
weight of $E[\ell]$ is two. \end{lemma} \sourcecredit{The inputs are \citet[\S8, author pp.~26--27]{c3-Edixhoven1992}; \citet[\S3.4, example on p.~271]{c3-Raynaud1974}.} \begin{proof} For ordinary reduction, the connected--étale sequence over the
strict henselization of $\Z_\ell$ is an extension of $\Z/\ell$
by $\mu_\ell$.  Over $\Q_\ell$ the terms may be unramified
twists; on inertia they are $1$ and $\bar\chi_\ell$, with
$\bar\chi_\ell$ in the subobject.  The extension is finite flat,
as it is the actual torsion of the good elliptic scheme.
Edixhoven's Proposition~8.2 and its proof identify this condition
with the mildly ramified extension in Serre's recipe
\cite[\S8, author pp.~26--27]{c3-Edixhoven1992}.
Definition~4.3 of that source has $(a,b)=(0,1)$, giving
$1+\ell a+b=2$; the extra $\ell-1$ appears only for an
extension that is not finite flat.  A split ordinary extension
has the same weight by case~2(a) of the definition.

For supersingular reduction, Raynaud's elliptic example over an
absolutely unramified strictly henselian ring shows that inertia
has the two fundamental characters of level two,
$\psi,\psi^\ell$ \cite[\S3.4, example on p.~271]{c3-Raynaud1974}.
In Definition~4.3 these again have $(a,b)=(0,1)$ and weight two.
Raynaud's Theorem~3.4.3 and Corollary~3.4.4 give the digit bounds
underlying the example.  Thus the argument includes supersingular
good fibers at the coefficient prime.
\end{proof}

\emph{Four equivalent finiteness conditions.}

\begin{proposition}[Four equivalent finiteness conditions]\leavevmode\clubpenalty=10000\relax\label{prop-legendre-finite-ramification}\ignorespaces For noncuspidal Selmer sections of $U/\Q$, the following four properties define the same class: \begin{enumerate}[label=(\roman*)] \item One finite set contains the prime-to-$\ell$ ramification supports of all $\bar\rho_{s,\ell}$, $\ell\ge5$. \item $V_{s,\ell}$ is finitely ramified for at least one $\ell\ge5$. \item The local sections are points $x_p\in U(\Z_p)$ at all but finitely many primes. \item One finite set contains the prime-to-$\ell$ ramification supports of all $V_{s,\ell}$. \end{enumerate} Every section in this class has a rational Tate-system realization $V_{s,\ell}\simeq V_\ell(E)$ for one elliptic curve $E/\Q$ and every $\ell$. The statement does not assert that all noncuspidal sections belong to the class. \end{proposition} \sourcecredit{The inputs are \citet[Theorem~9.1]{c2fer-kwone}; \citet{c2fer-kisin}; \citet[Theorem~11.15]{sel-mf}; \citet{sel-Deligne1974}; \citet[Theorem~5 and Proposition~6, author pp.~6--7]{sel-hv}; \citet[Theorem~8.31]{sel-MilneANT}; \citet[Proposition~6, author pp.~6--7]{sel-hv}; \citet[Chapter~9, Theorem~9.4]{sel-stein}; \citet[Proposition~11.21, p.~117]{sel-mf}; \citet[the conclusion after Proposition~6, author p.~7]{sel-hv}.} \begin{proof} The realization theorem gives the implications involving an already finitely ramified Tate module. For the remaining implication, a common residual support bounds the conductors of infinitely many weight-two modular representations; their common eigenform excludes the trace of a local cusp.

Theorem~\ref{thm-sel-realization} gives
$(\mathrm{ii})\Longleftrightarrow(\mathrm{iii})$ and then one
rational Legendre parameter $a$ realizing the whole marked
integral Tate system.  The rational curve $E_a$ has good reduction
away from a finite set; at every other physical prime all its
prime-to-that-prime Tate modules are unramified.
This proves $(\mathrm{iii})\Rightarrow(\mathrm{iv})$, including
the coefficients two and three.  A trivial inertia action on a
rational Tate module is trivial on its stable lattice and its
reduction, proving $(\mathrm{iv})\Rightarrow(\mathrm{i})$.

For $(\mathrm{i})\Rightarrow(\mathrm{iii})$, enlarge the common
support $S$ to contain $2,3$.
Noncuspidality and Proposition~\ref{prop-sel-density} give a
density-one set of ordinary integral physical primes.
There are therefore infinitely many coefficient primes
$\ell\ge5$, $\ell\notin S$, at which the local section is
ordinary integral at its own physical place.  Call this set
$\Lambda$.
Choose the integers $b_p$ of Lemma~\ref{lem-legendre-c3-local-conductor}
for $p\in S$ and set
\[
 M=\prod_{p\in S}p^{b_p}.
\]
The prime-to-$\ell$ conductor of every
$\bar\rho_{s,\ell}$, $\ell\in\Lambda$, divides $M$.
It is absolutely irreducible by the preceding proposition,
and odd by the Weil pairing.
At its coefficient prime it is the actual torsion of a good
elliptic fiber, so Lemma~\ref{lem-legendre-c3-good-fibre-weight} gives Serre
weight two.  The strong Serre theorem of Khare--Wintenberger
\cite[Theorem~9.1]{c2fer-kwone}, completed by Kisin \cite{c2fer-kisin},
supplies a normalized weight-two cuspidal newform $f_\ell$ of
level $N_\ell\mid M$ whose residual representation is
$\bar\rho_{s,\ell}$.

After discarding finitely many $\ell$, its nebentypus is trivial.
Indeed its reduction is trivial, since both determinants are
$\bar\chi_\ell$.  Its order divides
$\#(\Z/N_\ell\Z)^\times$, hence $\varphi(M)$.
For $\ell\nmid\varphi(M)$ reduction is injective on roots of
unity of this order, so the character itself is trivial.
The normalized weight-two newforms of levels dividing $M$,
including their coefficient-field embeddings, form a finite set.
Consequently one fixed $f$ occurs for an infinite subset
$\Lambda'\subset\Lambda$.
Let $K_f$ be its coefficient field and let $\lambda_\ell$
realize the residual congruence for each $\ell\in\Lambda'$.

For a fixed $p\notin S$, Lemma~\ref{lem-legendre-c3-common-trace}
gives one integer $a_p$ independent of the coefficient.
The Frobenius description of the Galois representation of $f$
at $p\nmid M\ell$ yields
\[
 a_p(f)-a_p\in\lambda_\ell
 \qquad(\ell\in\Lambda'\setminus\{p\}).
\]
This difference is an algebraic integer.  If nonzero, its
nonzero absolute norm would be divisible by infinitely many
distinct rational primes, which is impossible.  Hence
\begin{equation}\label{eq-legendre-c3-common-trace-equality}
 a_p(f)=a_p\qquad\text{for every }p\notin S.
\end{equation}
The order of quantifiers matters: for each fixed physical prime
there are infinitely many coefficient congruences to the same
newform.  A single finite quotient gives no such conclusion.

If the section at $p\notin S$ were cuspidal, the equality would
give $a_p(f)=\pm(p+1)$.  The weight-two Weil bound
\cite[Theorem~11.15]{sel-mf} gives
\[
 |a_p(f)|\le2\sqrt p<p+1
 \qquad(p\nmid N_f),
\]
a contradiction.  The all-conjugate version follows as well
from Deligne's Theorems~(1.6), (8.2) \cite{sel-Deligne1974}.
Thus every localization outside $S$ is ordinary, and the local
lemma makes it integral.  This is (iii).

Theorem~\ref{thm-sel-realization} now supplies one
$E_a/\Q$ for every coefficient, with marked integral
isomorphisms stronger than the rational assertion required.
The proof never assumes that every noncuspidal section has
bounded residual support; that is precisely hypothesis (i).
\end{proof}

\begin{proof}[Alternative proof of the difficult implication in
Proposition~\ref{prop-legendre-finite-ramification}]
This proof uses a bounded finite-image conductor calculation and then
recognizes a rational newform from a density-one family of local
traces.  It is the modular-recognition method of Helm and Voloch
\cite[Theorem~5 and Proposition~6, author pp.~6--7]{sel-hv}.
It proves $(\mathrm{i})\Rightarrow(\mathrm{iv})$ directly;
the other implications are those already proved.

Assume (i), and enlarge its finite support $S$ to include $2,3$.
Let $D$ be the density-one set of ordinary integral physical primes
from Proposition~\ref{prop-sel-density}.
Choose coefficient primes satisfying
\begin{equation}\label{eq-legendre-c3-coefficient-congruences}
 \ell\equiv5\pmod{72},\qquad
 \ell\equiv2\pmod p\quad(p\in S,\ p\ge5).
\end{equation}
The moduli are pairwise coprime and every prescribed residue is a
unit.  The Chinese remainder theorem gives one invertible residue
class.  Dirichlet's theorem, equivalently the cyclotomic case of
Chebotarev \cite[Theorem~8.31]{sel-MilneANT}, gives this class positive
prime density.  Its intersection with $D\setminus S$ is infinite.
For every such $\ell$, the residual representation is odd,
absolutely irreducible, and of Serre weight two by
Lemma~\ref{lem-legendre-c3-good-fibre-weight}.

For $\ell\notin S$, the prime-to-$\ell$ conductor is supported in $S$.
Wild inertia at $p\in S$ has a finite $p$-group image in
$\operatorname{GL}_2(\F_\ell)$, whose order is
\[
 \#\operatorname{GL}_2(\F_\ell)
     =\ell(\ell-1)^2(\ell+1).
\]
The congruences imply
\[
 v_2(\ell-1)=2,\quad v_2(\ell+1)=1,
 \qquad v_3(\ell-1)=0,\quad v_3(\ell+1)=1.
\]
Thus the two-primary part of this group order is $2^5$ and the
three-primary part is $3$.  For every $p\in S\setminus\{2,3\}$,
the residue $\ell\equiv2\pmod p$ is neither $0$, $1$, nor $-1$;
there is no $p$-part at all.
Serre's finite-image conductor estimate, in the explicit calculation
of Helm--Voloch \cite[Proposition~6, author pp.~6--7]{sel-hv}, therefore
gives the uniform bounds
\[
 a_2(\bar\rho_{s,\ell})\le14,\qquad
 a_3(\bar\rho_{s,\ell})\le5,\qquad
 a_p(\bar\rho_{s,\ell})\le2\quad(p\in S\setminus\{2,3\}).
\]
Consequently every selected residual conductor divides
\begin{equation}\label{eq-legendre-c3-explicit-conductor}
 N_S=2^{14}3^5\prod_{p\in S,\ p\ge5}p^2.
\end{equation}
These are bounds on the residual finite images at the selected
coefficients.  They do not assert that a trivial residual inertia
action makes the full Tate representation unramified.

Strong Serre modularity supplies a normalized weight-two cuspidal
newform of level dividing $N_S$ for every selected coefficient.
There are finitely many such newforms, including all characters and
coefficient-field conjugates.  One newform $f$ therefore realizes the
residual representations at infinitely many distinct rational
coefficient primes $\ell$, through primes $\lambda_\ell$ of its
coefficient field.
For each fixed $p\in D\setminus S$, the local curve has good reduction,
so
\[
 a_p(f)\equiv a_p(E_{t_p})\pmod{\lambda_\ell}
 \qquad(\ell\ne p).
\]
The algebraic-integer norm argument gives
$a_p(f)=a_p(E_{t_p})\in\Z$.
Every value $\zeta$ of the nebentypus likewise reduces to one at
infinitely many $\lambda_\ell$, since the two residual determinants
are cyclotomic.  If $\zeta\ne1$, the nonzero norm of $\zeta-1$
would have infinitely many prime divisors.  Thus the nebentypus is
trivial.

We justify the rationality of every coefficient, including those at
bad primes of the newform.  For any Galois conjugate $f^\sigma$, its
good-prime coefficients agree with those of $f$ on $D\setminus S$.
Fix an auxiliary coefficient $r$ and embed the two coefficient fields
in one finite extension of $\Q_r$.  Their two continuous Galois
representations have equal traces on this density-one set of
Frobenius classes.  Such classes are dense for continuous class
functions on $G_\Q$: every conjugacy class in every finite quotient
has a positive-density Chebotarev set, and a density-zero exceptional
set cannot contain that set.
Hence the two trace functions agree everywhere.  For any prime
$p\nmid N_f$, choose $r\ne p$; the Frobenius identity then gives
$a_p(f^\sigma)=a_p(f)$ at this prime also.
Hecke multiplicativity and the prime-power recurrence give equality
for every index coprime to $N_f$.
The multiplicity-one assertion for the new subspace
\cite[Chapter~9, Theorem~9.4]{sel-stein} says that these good Hecke
eigenvalues determine a normalized newform.  Therefore
$f^\sigma=f$.  All its coefficients are rational, and, being
algebraic integers, they belong to $\Z$.

The weight-two Eichler--Shimura construction now gives an elliptic
curve $E/\Q$ with the prescribed newform and good reduction outside
$N_f$; see \cite[Proposition~11.21, p.~117]{sel-mf} and
\cite[the conclusion after Proposition~6, author p.~7]{sel-hv}.
For every coefficient prime $r$, including $2,3$, the traces of
$V_{s,r}$ and $V_r(E)$ agree on
$D\setminus(S\cup\{r\})$.  The same density argument gives equal
trace functions on all of $G_\Q$.

Here the usual Brauer--Nesbitt conclusion needs only finite-dimensional
linear algebra.  Over an algebraic closure of $\Q_r$, take the
finite-dimensional algebra generated by the image on
$V_{s,r}\oplus V_r(E)$.  It is the linear span of the group image,
so the two trace functionals agree on this algebra.  After quotienting
by its Jacobson radical, the algebra is a product of matrix algebras.
The traces of its simple modules are linearly independent, as is
seen on the central idempotents.  Thus the semisimplifications have
the same simple constituents with the same multiplicities.
Lemma~\ref{lem-sel-irreducible} makes $V_{s,r}$ absolutely irreducible;
both two-dimensional modules are consequently already irreducible
and isomorphic over $\overline{\Q}_r$.
The intertwiner space is the solution of linear equations over
$\Q_r$; finite-dimensionality reduces these to finitely many
equations.  Its nonzero dimension is unchanged by scalar extension,
so it contains a nonzero $\Q_r$-linear intertwiner.  Irreducibility
makes that map an isomorphism.  This proves
\[
 V_{s,r}\simeq V_r(E)\qquad\text{for every prime }r.
\]
The single finite set of bad primes of $E$ proves (iv).
\end{proof}

\emph{Why density one cannot be replaced by an arbitrary positive density.}
For the Legendre curve $E_3$, one counts
$\#E_3(\F_5)=4$, hence $a_5(E_3)=2$.
Its quadratic twist by $2$ has trace $-2$ at five, so the two
representations are different.  Their traces agree at every prime
that splits in $\Q(\sqrt2)$ and is a good prime for both curves,
a set of density $1/2$.  The density-one hypothesis in the
trace-recognition argument supplies the required density in every
finite Galois quotient; positive density alone does not.

\emph{Coefficient ranges and the cuspidal hypothesis.}

The counterexample at three above is an actual rational point
section. At two the residual representation is trivial, since the
three nonzero points of order two are marked. The $2$-adic
representation still has cyclotomic determinant. Removing
noncuspidality from residual irreducibility also fails, since
the triangular cusp representation has an invariant line at
every coefficient.  Oddness is necessary for
Lemma~\ref{lem-legendre-c3-odd-line}: over $\F_5$, the matrix
$\bigl(\begin{smallmatrix}0&2\\1&0\end{smallmatrix}\bigr)$
has no eigenline but splits over $\F_{25}$.  This is a control
for the linear lemma, not an asserted Selmer representation.

There is a genuine globally cuspidal Selmer section showing
why noncuspidality is needed for the finiteness equivalences.
Enumerate infinitely many distinct odd primes $q_n\ne3$,
$n\ge1$.  In the full completion
\[
 \widehat{\Q^\times}=\varprojlim_{m\ge1}\Q^\times/\Q^{\times m},
\]
choose positive sign and prime-valuation coefficients
\[
 z_{q_n,\ell}=\ell^n\quad(\ell\ge5),\qquad
 z_{q_n,2}=z_{q_n,3}=0,
\]
with all other prime coefficients zero.
These define an actual element $A$ of the full completion:
for every $m$, all coefficients vanish modulo $m$ once
$n\ge\max_{\ell\mid m}v_\ell(m)$, and the two- and
three-primary coefficients already vanish.
Thus each finite exponent has finite support, coherently
under divisibility.

Choose the splitting at the rational zero cusp with tangent
class $A$.  After a fixed tangential splitting, such
splittings are parametrized by
$H^1(G_\Q,\widehat\Z(1))=\widehat{\Q^\times}$.
All finite localizations remain cusp splittings.
Its positive real tangent gives the adjacent ordinary real
point component, so the section satisfies the stated real
Selmer convention.  The cusp Tate table gives quadratic
character $\chi_{-1}$ and full Tate class $A^2/256$.

For each coefficient $\ell\ge5$, the $\ell$-primary class
of $A$ is divisible by $\ell$: dividing its coefficients
gives $\ell^{n-1}$, still tending to zero $\ell$-adically.
Its residual Kummer class is zero.
The constant $256$ and $\chi_{-1}$ have prime-to-$\ell$
ramification supported at two.  Thus (i) holds with the
single common set $\{2\}$.
For every fixed $\ell\ge5$ and every $q_n\ne\ell$, however,
the full Tate class has valuation $2\ell^n\ne0$ in
$\Z_\ell$.  Its tame inertia is a nonzero unipotent.
There are infinitely many such primes, so every
$V_{s,\ell}$ is infinitely ramified: (ii) and (iv) fail.
Condition (iii) fails because all finite localizations are
cuspidal.  This proves failure after removing precisely
the noncuspidal hypothesis, and exhibits the distinction
between residual and full completed ramification.

\paragraph{What a common Frobenius polynomial determines.}
\label{par-iiib-monodromy}
In the proof of Proposition~\ref{prop-legendre-finite-ramification},
a single finite set works for all the residual representations.
Here is a different issue. Even knowing the Frobenius polynomial
of a semisimplification at a given prime need not determine the rank
of the monodromy operator there.

\begin{example}[Two monodromy ranks at thirteen]
\leavevmode\clubpenalty=10000\relax\label{ex-iiib-monodromy}\ignorespaces
Take the tangent $1$ at the cusp $0$ and change its splitting
by $e_5\kappa(13)$, where $e_5\in\widehat{\mathbb Z}$ has
component $1$ at five and zero elsewhere
\cite[discussion after D.30]{IIIB149Push}.
This gives a continuous global section in the packet at $0$.
At $13$ its two representations with coefficients in
$\mathbb Q_5$ and $\mathbb Q_7$ have the same polynomial
$(T-1)(T-13)$ on the semisimplification. The monodromy
operators have ranks one and zero, respectively.
\end{example}
\begin{proof}
In \eqref{eq-legendre-cusp-tate-table} the splitting character
at zero is trivial over $\mathbb Q_{13}$, since
$5^2\equiv-1\bmod 13$ and this root is simple.
The tangent $1$ gives $1/256$ for the Tate class.
Its valuation at $13$ is zero. At $r=5,7$ the $r^m$th roots of a unit can be taken over the maximal
unramified extension, by Hensel's lemma.
The factor $t^2$ in \eqref{eq-legendre-formal-nome} changes
the class by $2(e_5)_r\kappa_r(13)$ in additive notation.
On inertia the Kummer class of $13$ is the tame character,
so on a generator of its $r$-component the matrix and its
logarithm are
\[
  I+2(e_5)_r E_{12},\qquad 2(e_5)_r E_{12}.
\]
The two diagonal characters are cyclotomic and trivial
in each case. This gives both the polynomial and the ranks.
For example, modulo $5^j7^j$ the class of $e_5$ is
$7^j(7^j)^{-1}_{\bmod\,5^j}$, where the inverse is taken
modulo $5^j$. These classes are compatible by uniqueness.
Conjugation by an upper triangular Frobenius with diagonal
$(13,1)$ multiplies $E_{12}$ by $13$, giving
$F\tau F^{-1}=\tau^{13}$ for the indicated tame inertia matrix.
\end{proof}

This example concerns a cuspidal section. For the larger
class of continuous semisimple representations with coefficients
in a finite extension of $\mathbb Q_r$, Khare and Rajan prove
density zero for the ramified primes
\cite[Theorem~1, author p.~1]{q31-KhareRajan2001}.
In the preprint of Khare, Larsen and Ramakrishna
\cite[Main Theorem and Remark~1, p.~3, and \S2.2, pp.~19--21]{q31-KhareLarsenRamakrishna2005},
take $r\ge5$ and a residual representation over $\mathbb F_r$
whose image contains $\operatorname{SL}_2(\mathbb F_r)$,
surjective when $r=5$, with determinant the mod-$r$
cyclotomic character. Their weight-one case gives lifts with
infinite ramification, potentially semistable at $r$, with
integral pure Frobenius polynomials of weight one at all but
finitely many unramified primes. Indeed, when the trace is fixed
modulo $r^m$, the inequality $2\sqrt v>r^m$ leaves room for
a representative in $(-2\sqrt v,2\sqrt v)$ at a new prime $v$.
Their Corollary~14, pp.~23--24, gives pairs with matching
polynomials on a density-one set at two distinct coefficient
primes at least five, under the corresponding residual hypotheses.
It imposes no equality of the local Weil--Deligne parameters
at the ramified places. See also
Proposition~\ref{q31-prop:frey-three-density} and the discussion
of the two small coefficients in Chapter~30.
For a full noncuspidal section the separate argument on
p.~\pageref{par:iiib-gln-tripod} gives condition~(iii) of
Proposition~\ref{prop-legendre-finite-ramification} directly.

\section{Harmonic obstructions and finite geometric detectors}
\subsection{Harmonic escaping valuations and an obstructed harmonic twist}

\paragraph{Shared refinement and completion arguments.}
We use Lemmas~\ref{lem-mixed-prime-approximation},
\ref{lem-mixed-geometry} and \ref{lem-mixed-single-refinement}.
The actual coefficient/root map is
\eqref{eq-puncture-c3-refinement-map}.  Its mixed common-field
identification, including every actual boundary factor, was proved
in the sign-refinement argument
\ref{par-puncture-c3-sign-refinement}: uniform common-multiple root
tuples map to mixed tuples, and the square roots in every mixed
tuple give the reverse containment.  Consequently, when the old
squareclass span excludes \([-1]\), the full common abelian field
is exactly the displayed quadratic compositum throughout refinement.

We also reuse the complete fixed-center and private-support
argument proving \eqref{eq-puncture-c3-limit-localization}.
Its assumptions are literal maps retaining \(T\), exponents
cofinal under divisibility, increasing protected finite-place sets,
new unit roots at protected places, and fresh private primes at
the coordinate updates.  Once these conditions are supplied,
the coefficients stabilize modulo every \(N\); every physical prime
has one permanently retained ordinary center; all local completed
identities hold at that center; and each private positive integer
valuation remains fixed.  The argument is independent of the
particular initial numerical profile and of how the full
refinement obstruction was made zero.  The construction below
checks those stage hypotheses using individual character kernels.

\paragraph{Quadratic symbols and local root tests.}
Write \((x,D)_v\in\{1,-1\}\) for the quadratic Hilbert symbol,
where a minus sign means invariant \(1/2\).
For odd primes we use the formula and proof in
\eqref{eq-puncture-c3-hilbert}.
The local fourth-power criteria and their Hensel proof are those
preceding \eqref{eq-puncture-c3-fourth-power-table}; their underlying
Hensel statements are
\cite[Proposition 7.31, p.~120, and Theorem 7.32, pp.~120--121]{sel-MilneANT}.

At two, with odd units \(u,z\),
\begin{equation}\label{eq-puncture-hd-c3-hilbert-two}
 (2^a u,2^b z)_2
 =(-1)^{((u-1)/2)((z-1)/2)+a(z^2-1)/8+b(u^2-1)/8}.
\end{equation}
Only the exponent modulo two is used, so unit residues modulo eight
suffice.  At the real place the symbol is negative precisely when both
arguments are negative.  The bilinear symbol, its norm interpretation,
and its compatibility with the reciprocity character are the
foundational inputs
\citep[III, Proposition 3.6 and Lemma 3.7, pp.~109--110;
III, Theorem 4.4 and Remark 4.5, pp.~113--114]{sel-MilneCFT}.
A quadratic norm below means the norm of the split quadratic algebra
when the radicand is already a square.
At two the squareclasses have basis \(-1,2,5\).
The only negative entries in their symmetric Hilbert table are
\((-1,-1)\) and \((2,5)\).
Indeed, \(-1\) is not a sum of two squares in \(\Q_2\):
for integral variables reduce modulo four; for variables of negative
valuation, the least valuation of the sum is negative, including
the equal-valuation case where its valuation is \(2m+1\).
The identities \(2=1^2+1^2\), \(5=1^2+2^2\), and
\(-1=\operatorname{Nm}(1+\sqrt2)\) give the other entries involving
\(-1\) and \(2\), together with \((x,x)=(x,-1)\).
The extension \(\Q_2(\sqrt5)\) is unramified quadratic, as
\((1+\sqrt5)/2\) satisfies a polynomial whose reduction is
\(X^2+X+1\); hence \(2\) is not a norm from it.
For an odd unit \(u\), its \(-1\) and \(5\) exponents are
\((u-1)/2\) and \((u^2-1)/8\) modulo two.
This table yields \eqref{eq-puncture-hd-c3-hilbert-two}.
The squareclass descriptions use the elementary local square test;
its sufficiency follows from the Hensel statement recorded above.

Global principal reciprocity is
\citep[V, Theorem 5.3 and Example 5.4, pp.~178--179]{sel-MilneCFT}.
For a general Brauer class the exact reciprocity sequence is
\citep[VIII, Theorem 4.2, p.~241]{sel-MilneCFT}.

\begin{proposition}[Harmonic escaping valuations]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-harmonic-escaping}\ignorespaces
There are three classes \(A_0,A_1,A_h\in\widehat{\Q^\times}\),
where \(h=1/2\), and ordinary centers
\begin{equation}\label{eq-puncture-harmonic-escaping-1}
 t_p\in\Q_p\setminus\{0,1,h,2,-1\}
                         \quad(p<\infty)
\end{equation}
such that their localizations are
\begin{equation}\label{eq-puncture-harmonic-escaping-2}
 (A_0)_p=\kappa_p(t_p),\qquad
 (A_1)_p=\kappa_p(t_p-1),\qquad
 (A_h)_p=\kappa_p(t_p-h).
\end{equation}
Their reductions modulo four and their real signs are
those of
\begin{equation}\label{eq-puncture-harmonic-escaping-3}
       R=\frac14,\qquad
       (a_0,a_1,a_h)=\left(\frac14,-\frac34,-\frac14\right);
                  \qquad t_\infty=R.
\end{equation}
Each \(A_i\) has infinitely many nonzero ordinary integer
prime valuations.

For the new puncture \(c=2\), every finite-exponent
common-character obstruction of the obstruction to a common new global Kummer coordinate extending the prescribed ordinary local data is trivial.
More precisely, at every \(4\mid N\), choose rational
representatives of \(A_i\bmod N\) and form the old cover
\(C_N:T-i=a_i(N)X_i^N\).
Its boundary common field is always
\begin{equation}\label{eq-puncture-harmonic-escaping-4}
                  B_{N,2}=K_2=\Q(\sqrt2,\sqrt{-3}),
                    \qquad \gamma_{C_N,2}=1.
\end{equation}
For every finite set of places, the prescribed old
points with centers \(t_p\), and with center \(R\) at
the real place when prescribed, lift to an everywhere
locally soluble augmented cover
\(T-2=bY^N\) for some \(b\in\Q^\times\).
This finite controlled-point assertion holds at every
positive exponent \(N\), by the explicit power maps.

Nevertheless there is no rational squareclass whose
localizations are \([t_p-2]\) at all finite primes,
and hence no completed global coordinate for this
one fixed family \(t_p-2\).
The construction gives infinitely many distinct primes
\(p_j\) with the literal equalities
\begin{equation}\label{eq-puncture-harmonic-escaping-5}
                     t_{p_j}=2+p_j,\qquad
                     v_{p_j}(t_{p_j}-2)=1.
\end{equation}
Thus every finite prescribed-point test succeeds,
while the all-place tuple fails the restricted-product
condition of Proposition~\ref{prop-puncture-completion-image} already at exponent two.
\end{proposition} \sourcecredit{The inputs are \citet[V, Theorem 3.23, p.~164]{sel-MilneCFT}.} \begin{proof}[Proof of Proposition~\ref{prop-puncture-harmonic-escaping}]
Put \(h=1/2\), \(R=1/4\), and
\((a_0,a_1,a_h)=(1/4,-3/4,-1/4)\).
The rational point with center \(R\) and roots \(1,1,1\) initializes
the quartic cover at every place.  Direct calculation at the old
boundaries gives
\begin{equation}\label{eq-puncture-hd-c3-escaping-old-fields}
 \begin{array}{c|c|c}
 i&[(i-j)/a_j]_{j\ne i}&K_i\\ \hline
 0&(3,2)&\Q(\sqrt2,\sqrt3)\\
 1&(1,-2)&\Q(\sqrt{-2})\\
 h&(2,6)&\Q(\sqrt2,\sqrt3).
 \end{array}
\end{equation}
None of the three squareclass spans contains \([-1]\).
The preceding argument therefore proves these are the full common
fields at every mixed refinement stage.  They are unramified outside
\(2,3\).

We maintain the stronger invariant that every chosen old root \(X_i\)
belongs to the local reciprocity kernel of its own \(K_i\), at every
place.  Initially all roots are \(1\), so the invariant holds.
At a protected place choose the new root in the kernel, sufficiently
close to \(1\), and choose it positive at the real center \(R\).
The old root \(X_i\) and the chosen new root center
\(\eta=1\) give
\[
 \beta_v=X_i/\eta^m=X_i,
 \qquad \operatorname{rec}_v(\beta_v)|_{K_i}=1
\]
individually.  The full obstruction in the established
single-refinement lemma therefore vanishes.  That lemma supplies
the actual map \eqref{eq-puncture-c3-refinement-map}, retaining all protected
old points.  The new root is in its local kernel by the prescribed
neighborhood; every other old root is unchanged.
At every unprotected prime the new cover has a point with all roots
units.  Since those primes lie outside \(2,3\), all three boundary
fields are unramified there, and all unit roots lie in their local
reciprocity kernels.  These points also avoid \(2\) and \(-1\),
which are included among the forbidden values.  This proves local
solubility and the full root-kernel invariant at the next stage.

This kernel argument is necessary here.  Sign changes alone do not
span the boundary character groups: for example,
\(-1=\operatorname{Nm}_{\Q(\sqrt2)/\Q}(1+\sqrt2)\), so
\((-1,2)_v=1\) at every place.  The construction does not assume
a sign-surjectivity statement that would be false in this profile.

\paragraph{A uniform good-prime bound for the prescribed open curve.}
For the three current exponents put
\(D=n_0n_1n_h\) and \(N=\operatorname{lcm}(n_0,n_1,n_h)\).
Lemma~\ref{lem-mixed-geometry} gives
\[
 2g-2=D\left(2-\frac1{n_0}-\frac1{n_1}-\frac1{n_h}-\frac1N\right),
 \qquad
 b=D\left(\frac1{n_0}+\frac1{n_1}+\frac1{n_h}+\frac1N\right)+2D.
\]
Here \(b\) removes the old boundary and the two unramified fibers
over \(2,-1\).  In particular \(2g\le2D+2\) and \(b\le6D\).
The explicit bound
\begin{equation}\label{eq-puncture-harmonic-escaping-good-bound}
                         B(\boldsymbol n)=(8D+8)^2
\end{equation}
suffices for \(p+1-2g\sqrt p-b>0\): with
\(x=\sqrt p>8D+8\), the lower bound
\(x^2-(2D+2)x-6D+1\) is positive.
At every larger prime away from the exponents, coefficient supports
and puncture differences, the smooth curve bound and Hensel lifting
therefore give a unit-root point with both \(T-2\) and \(T+1\) units.
This is the specialization of the established geometry argument
used at each refinement, with an explicit finite bound.

Before each round, choose one additional fresh prime \(p_j\) which
splits completely in the splitting field of the current actual
boundary algebra at \(T=2\).  Require it to exceed all current bounds
and to avoid coefficient supports, exponent primes, \(2,3\), and all
previously used primes.  Chebotarev gives such a prime
\citep[V, Theorem 3.23, p.~164]{sel-MilneCFT}.
All current root equations at \(T=2\) then have nonzero simple roots
modulo \(p_j\).  Hensel lifting gives unit roots at the literal center
\begin{equation}\label{eq-puncture-hd-c3-escaping-literal}
                     t_{p_j}=2+p_j.
\end{equation}
This center avoids \(0,1,h,2,-1\); its roots have trivial local
boundary characters because the \(K_i\) are unramified there.
Protect this exact center before any subsequent refinement.
It follows that
\[
             v_{p_j}(t_{p_j}-2)=1
\]
forever.  The extra primes are kept disjoint from all private support
primes.

The fixed-center argument now supplies the three completed coordinates,
all prescribed real signs, their fourth classes, all ordinary local
identities, and infinite private support.  It remains to prove the
positive finite-level assertions without replacing the fixed centers.

Let \(4\mid N\), and let \(a_i(N)\) be any rational representatives of
the completed classes modulo \(N\).  Because their fourth classes are
the displayed initial ones, write \(a_i(N)=a_i u_i^4\), with
\(u_i\in\Q^\times\).  At the new boundary \(2\) the initial radicands are
\begin{equation}\label{eq-puncture-hd-c3-escaping-new-radicands}
            8,\qquad-\frac43,\qquad-6.
\end{equation}
Their squareclass span is \(\{1,2,-3,-6\}\), which excludes \([-1]\).
The rational fourth factors \(u_i^{-4}\) do not change it.
The squareclass corollary therefore proves the exact equality
\[
 B_{N,2}=\Q(\sqrt2,\sqrt{-3})=K_2.
\]
Every old local center supplies an actual point on this old cover:
the complete local equality gives each required \(N\)th root.
At the real center \(R\), roots exist with the prescribed signs.
The full local-constancy theorem applies to the harmonic puncture
set and gives \(\gamma_{C_N,2}=1\), because its full common field is
already its quadratic field \(K_2\).  Its finite-prescription assertion
then lifts every specified actual old tuple, with its old roots
unchanged, to some everywhere locally soluble augmentation
\(T-2=bY^N\).

One can also see the character vanishing directly.  For a boundary
radicand \(D_i=(2-i)/a_i(N)\),
\[
 T-2=a_i(N)\bigl(X_i^N-D_i\bigr),\qquad
 X_i^N-D_i=
 \operatorname{Nm}_{F(\sqrt{D_i})/F}
        \bigl(X_i^{N/2}+\sqrt{D_i}\bigr).
\]
The quadratic evaluations are therefore those of the constant
\((a_i(N),D_i)\).  The classes of the \(D_i\) generate the character
group of \(K_2\), and the global sums of these constant classes are zero.
This verifies the full character group, not only one selected character.

For arbitrary \(N\ge1\), set \(M=\operatorname{lcm}(N,4)\), and choose
compatible rational representatives at the two levels:
\[
                 a_i(M)=a_i(N)v_i^N,\qquad v_i\in\Q^\times.
\]
At every prescribed center choose any actual upper-level old point.
Its existence follows from the complete local classes, even when an
arbitrarily prescribed lower old root tuple does not itself lift under
the power map.  Apply the preceding \(M\)-level result at these centers.
If the resulting new root is \(Z\), put \(Y=Z^{M/N}\).
Then \(T-2=bY^N\).  At an unprescribed place the upper old coordinates
map to \(X_i=v_i(X_i')^{M/N}\), so the lower augmented cover is locally
soluble everywhere.  At a prescribed place combine this same new root
\(Y\) with the originally prescribed lower old root tuple.  Its
equations are independent of the chosen upper old roots and have the
same \(T\), so this is an actual lift of the original lower point.
Thus no surjectivity on root tuples has been silently assumed.
Necessity in the finite-character criterion gives the asserted
vanishing of each finite-exponent common-character test.

Finally, a rational squareclass has odd valuation at only finitely many
primes.  The fixed values in \eqref{eq-puncture-hd-c3-escaping-literal} have odd
valuation at infinitely many distinct primes.  No rational squareclass
can match them at all finite places.  Projecting a hypothetical
completed new coordinate to exponent two gives the same contradiction.
Equivalently, the valuation divisibility condition in the
completion-image proposition already fails for \(N=2\).
Replacing \(2+p_j\) by \(2+p_j^2\) would remove this particular odd
valuation obstruction; that is a genuine negative control, and is
not the construction used here.  This proves the proposition.
\end{proof}

\begin{proposition}[An everywhere locally soluble obstructed harmonic twist]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-harmonic-twist}\ignorespaces
Put
\begin{equation}\label{eq-puncture-harmonic-twist-1}
 \begin{gathered}
 h=\frac12,\qquad R=\frac{529}{382},\qquad
 c=-\frac{338}{191},\qquad q=139,\qquad r=1119169,\\
 Q=qr=155564491,\qquad
 a_0=\frac{529}{382},\quad a_1=\frac{147}{382},\quad
 a_h=\frac{(13Q)^2}{191}
       =\frac{4089852535355054689}{191},\\
 C:\quad T=a_0X_0^4,\quad T-1=a_1X_1^4,\quad
 T-h=a_hX_h^4,\qquad X_0X_1X_h\ne0,\\
 \rho=\frac{34}{7Q},\qquad
 d=7\cdot17Q=18512174429.
 \end{gathered}
\end{equation}
The curve $C$ has ordinary points with $T\ne c$
over every completion of $\Q$.
Its smooth proper compactification has genus $33$.
The common field at the new boundary $T=c$ is
\begin{equation}\label{eq-puncture-harmonic-twist-2}
 B=\Q(i,\sqrt6,\sqrt{299},\sqrt d),\qquad
 K=\Q(i,\sqrt6),\qquad [B:\Q]=16.
\end{equation}
The cyclic class
\begin{equation}\label{eq-puncture-harmonic-twist-3}
                \alpha=(T-c,d)\in\operatorname{Br}(\overline C)
\end{equation}
has invariant $1/2$ at two and zero at every other
place, at every local point of $\overline C$.
Consequently $\overline C(\Q)$ is empty.
The canonical obstruction $\gamma_{C,c}$ of the obstruction to a common new global Kummer coordinate extending the prescribed ordinary local data
fixes $i,\sqrt6,\sqrt{299}$ and negates $\sqrt d$.
There is no $b\in\Q^\times$ for which the actual
augmentation $T-c=bY^2$ over $C$, with $Y\ne0$,
has points at all places.

There also exist completed classes
$A_0,A_1,A_h\in\widehat{\Q^\times}$ and ordinary
coordinates
\begin{equation}\label{eq-puncture-harmonic-twist-4}
 t_p\in\Q_p\setminus\{0,1,h,c\}\quad(p<\infty),
            \qquad t_2=31/2,
\end{equation}
with the exact localization identities
\begin{equation}\label{eq-puncture-harmonic-twist-5}
 (A_0)_p=\kappa_p(t_p),\qquad
 (A_1)_p=\kappa_p(t_p-1),\qquad
 (A_h)_p=\kappa_p(t_p-h),\qquad
                    A_i\bmod4=[a_i].
\end{equation}
All three signs are positive, with real center $R$.
Every $A_i$ has infinitely many nonzero ordinary
integer prime valuations.
There is no rational squareclass matching
$[t_p-c]$ at all finite primes, and therefore no
completed new coordinate matching these same values.
Thus the nonzero global obstruction of the obstruction to a common new global Kummer coordinate extending the prescribed ordinary local data occurs
for completed old data on the harmonic source.
\end{proposition} \sourcecredit{The inputs are \citet[(1.5.1), p.~275, and Theorem (1.6), p.~276]{Deligne1974}; \citet[Proposition 14.2, p.~90]{sel-MilneLEC}; \citet[Corollary 7.2.1, p.~206]{ThetaPoonen}; \citet[Theorem 12.1.8, p.~243]{sel-CTSkoro2019}.} \begin{proof}[Proof of Proposition~\ref{prop-puncture-harmonic-twist}]
Use all constants in the statement and put
\[
 u=\frac{26}{23},\qquad v=\frac{23}{21},\qquad
 w=\frac{17}{26Q}.
\]
The exact boundary radicands at \(T=c\) are
\begin{equation}\label{eq-puncture-hd-c3-twist-radicands}
 \left(\frac c{a_0},\frac{c-1}{a_1},\frac{c-h}{a_h}\right)
                =(-u^2,-6v^2,-6w^2).
\end{equation}

\paragraph{The full common abelian field.}
Let \((\alpha,\beta,\gamma)\) be any actual fourth-root tuple for
\eqref{eq-puncture-hd-c3-twist-radicands}.  Its field contains
\(i=\alpha^2/u\), after choosing one of the two square roots of \(-1\).
It contains \(\sqrt6\), because
\(\beta^2/(iv)\) is such a root.  Further,
\begin{equation}\label{eq-puncture-hd-c3-299}
 \left(\frac{\alpha}{1+i}\right)^2
       =\frac u2=\frac{299}{23^2},
\end{equation}
so it contains \(\sqrt{299}\).
The square of \(\beta\gamma\) is one of \(6vw,-6vw\);
multiplication by \(i\), if necessary, supplies a square root of
\(6vw\).  Dividing by the square root in \eqref{eq-puncture-hd-c3-299} gives a
square root of \(12vw/u\).  The exact identity
\begin{equation}\label{eq-puncture-hd-c3-d-identity}
            \frac{12vw}{u}
              =d\left(\frac{23}{91Q}\right)^2
\end{equation}
therefore puts \(\sqrt d\) in every actual factor field.

The squareclasses \(-1,6,299,d\) are independent:
the sign distinguishes \(-1\); the prime \(3\) distinguishes \(6\);
the prime \(23\) distinguishes \(299=13\cdot23\); and the prime
\(7\) distinguishes \(d=7\cdot17\cdot139\cdot1119169\).
Hence
\[
 B_0=\Q(i,\sqrt6,\sqrt{299},\sqrt d),\qquad [B_0:\Q]=16
\]
is contained in every actual factor.  We now prove that there are
no further common abelian characters.

Choose \(\beta\) with argument \(\pi/4\) in the complex embedding and
put \(F=\Q(i,\beta)\).  The radicand \(-6v^2\) is not a square in
\(\Q(i)\): otherwise \(i\sqrt6\) would belong to \(\Q(i)\).
Since this field contains \(\mu_4\), elementary Kummer theory gives
\([F:\Q(i)]=4\).  The generator
\(\sigma(\beta)=i\beta\) has order four.
Complex conjugation \(\tau\) has order two and satisfies
\(\tau\sigma\tau^{-1}=\sigma^{-1}\).
Thus \(F/\Q\) has dihedral group of order eight, and its maximal
abelian subfield is
\[
                      K=\Q(i,\sqrt6).
\]
For any tuple, \(\alpha\in B_0\), and
\eqref{eq-puncture-hd-c3-d-identity} shows that a suitable square root of
\(6vw\) belongs to \(B_0\).  Therefore
\(\beta\gamma\in B_0\), up to multiplication by \(i\), and
\(\gamma\in FB_0\).  The full tuple field is exactly \(L=FB_0\).
All root choices give this same field, since it already contains
\(i\), so changing any fourth root by a fourth root of unity
does not change its field.

Because \(B_0/\Q\) is abelian and contains \(K\), one has
\(F\cap B_0=K\).  Consequently \([L:\Q]=32\).
The commutator of \(\operatorname{Gal}(L/\Q)\) is contained in
\(\operatorname{Gal}(L/B_0)\), of order two, and maps onto the
nontrivial commutator of \(\operatorname{Gal}(F/\Q)\).
It is therefore exactly this order-two subgroup.  The maximal
abelian subfield of every tuple field is exactly \(B_0\).
This proves the full common field \(B=B_0\), rather than
only a lower bound for it.  The quadratic field generated by the
three radicand squareclasses in \eqref{eq-puncture-hd-c3-twist-radicands} is
exactly the displayed \(K\).

\paragraph{The quartic recursion gives a second common-field calculation.}
The same equality also follows from the established recursion in
Theorem~\ref{thm-puncture-dyadic-recursion}, with all its inputs visible
in this case.  Write
\[
 (D_0,D_1,D_h)=(-u^2,-6v^2,-6w^2),
 \qquad \rho=6uvw=\frac{34}{7Q}.
\]
Here \(B_2=K=\mathbb Q(i,\sqrt6)\) already contains \(\mu_4\).
The modulo-two relation module in that theorem consists exactly of
\[
 (0,0,0),\quad(1,0,0),\quad(0,1,1),\quad(1,1,1).
\]
Indeed the unsigned valuation vector of \(D_0\) is even and those
of \(D_1,D_h\) have the same nonzero parity vector, namely the
squareclass of \(6\).  For a relation with product
\((-1)^\delta r^2\), the level-four recursion adds the character
of \(2^\delta r\): its even cyclotomic character is the quadratic
character of \(2\).  The three nonzero relations therefore give
\[
 2u=\frac{52}{23}=299\left(\frac2{23}\right)^2,\qquad
 6vw=299d\left(\frac1{91Q}\right)^2,\qquad
 2\rho=d\left(\frac2{7Q}\right)^2.
\]
The middle character is the product of the other two.  Thus the
recursion adds exactly \(\sqrt{299}\) and \(\sqrt d\) to \(K\),
giving the same full field \(B\), not merely a field contained in it.

There are also literal expressions for these characters in every
root-tuple factor.  Put \(z=Z_0Z_1Z_h\) and
\(\iota=z^2/\rho\).  Then
\begin{equation}\label{eq-puncture-harmonic-triple-root-expression}
 z^4=-\rho^2,\qquad \iota^2=-1,\qquad
       \left(\frac{7Q}{2}(1-\iota)z\right)^2=d.
\end{equation}
For the singleton put \(\iota_0=Z_0^2/u\).  Its corresponding
expression is
\begin{equation}\label{eq-puncture-harmonic-singleton-root-expression}
 \iota_0^2=-1,\qquad
          \left(\frac{23}{2}(1-\iota_0)Z_0\right)^2=299.
\end{equation}
For example, \((1-\iota)^2=-2\iota\) and \(z^2=\rho\iota\),
so the square in the first display is
\((7Q)^2\rho/2=d\); the second square is
\(23^2(2u)/4=299\).  These expressions work in every actual
factor and make no choice of a preferred root tuple.

\paragraph{Explicit charts at good primes.}
At a finite old boundary \(i\), use \(X_i\) as a local parameter;
the other equations are
\[
 X_j^4=\frac{i-j+a_iX_i^4}{a_j}\qquad(j\ne i).
\]
Away from the coefficient supports, denominators, \(2\), and the
puncture-difference primes, the constant terms and their fourth-root
derivatives are units.  At infinity use
\[
 z=1/X_0,\qquad Y_i=X_i/X_0,\qquad
 T=a_0z^{-4},\qquad
 Y_i^4=\frac{a_0-i z^4}{a_i}\quad(i=1,h).
\]
These are again étale unit-root charts after the displayed tame
parameter.  On the remaining ordinary locus the derivatives are
\(4X_i^3\).  The normalization of the proper line in this cover
therefore has smooth tame reduction at every such prime, with the
same degree, four inertia orders and genus used in the point bound.

\paragraph{The already proved local initialization and its exact evaluation.}
The harmonic initialization
\eqref{eq-puncture-c3-harmonic-constants}--\eqref{eq-puncture-c3-harmonic-quartic}
is this same curve and these same coefficients, with \(Q_0=Q\).
Its proof gives geometric degree \(64\), four inertia orders \(4\),
\(64\) old boundary points and genus \(33\).
The complete nine-center table
\eqref{eq-puncture-c3-nine-centres}, its three fourth-power tests
\eqref{eq-puncture-c3-fourth-power-table}, and the ordinary lift
\eqref{eq-puncture-c3-457} prove the exceptional local assertions.

That proof also supplies the full good-prime argument: among the
\(602\) primes at most \(4500\) outside
\[
 S=\{2,3,7,13,17,23,139,191,r\},
\]
the exhaustive residue search has \(601\) ordinary affine witnesses
and precisely the boundary case \(457\).  For every remaining good
prime the bound \(p+1-66\sqrt p-64>0\), with squared margin \(84969\)
at \(4500\), gives an ordinary point.  A center reducing to \(c\)
can be changed within its ordinary étale disc to avoid the exact
value \(c\).  At the real place the ratios at \(R\) are
\(1,1,Q^{-2}\), all positive.  Thus this reuse includes every
completion and gives ordinary points avoiding \(c\).

The curve estimate can equivalently be read from the trace formula
and the Frobenius eigenvalue bound
\cite[(1.5.1), p.~275, and Theorem (1.6), p.~276]{Deligne1974},
together with the genus-\(33\) cohomology dimensions
\cite[Proposition 14.2, p.~90]{sel-MilneLEC}; the directly stated
curve bound is \citep[Corollary 7.2.1, p.~206]{ThetaPoonen}.

Since \(\sqrt d\) is a common character, Theorem~\ref{thm-puncture-local-constancy}
extends \(\alpha=(T-c,d)\) to the proper model and makes its evaluation
constant on every proper local point set.  The already proved table
\eqref{eq-puncture-c3-symbol-table} and the full outside-support
calculation following \eqref{eq-puncture-c3-d-common} give invariant
\(1/2\) at two and zero at every other place.  In particular
\(\overline C(\mathbb Q)\) is empty by global reciprocity
\cite[Theorem 12.1.8, p.~243]{sel-CTSkoro2019}.
If \(T-c=bY^2\) were everywhere locally soluble over the actual old
cover, its evaluations would instead be those of the constant
class \((b,d)\), whose invariant sum is zero.  This proves the
claimed augmentation exclusion as well.

\paragraph{Every component of the obstruction element.}
The three norm identities
\begin{align}
 T-c&=a_0(X_0^4+u^2)
       =a_0\operatorname{Nm}_{F(i)/F}(X_0^2+iu),
       \label{eq-puncture-hd-c3-norm-minus-one}\\
 T-c&=a_1(X_1^4+6v^2)
       =a_1\operatorname{Nm}_{F(\sqrt{-6})/F}
                      (X_1^2+v\sqrt{-6}),
       \label{eq-puncture-hd-c3-norm-minus-six}\\
 X_0^4+u^2&=(X_0^2+u)^2-(2u)X_0^2,\qquad
                  2u=299(2/23)^2
       \label{eq-puncture-hd-c3-norm-299}
\end{align}
hold over any characteristic-zero field \(F\), using the split
quadratic algebra when necessary.  They show that the evaluations
against \(-1\), \(-6\), and \(299\) equal the constant global classes
\((a_0,-1)\), \((a_1,-6)\), and \((a_0,299)\), respectively.
Their global sums are zero.  Combining the first two characters
also gives zero for the character of \(6\).
The character of \(d\) has sum \(1/2\), as proved above.
Since \(-1,6,299,d\) are a basis of the full character group, these
four evaluations determine the entire canonical element:
it fixes \(i,\sqrt6,\sqrt{299}\) and negates \(\sqrt d\).
In particular its restriction to \(K\) is trivial, while the full
obstruction is not.  Keeping only \(K\), or omitting the independent
character \(\sqrt{299}\) from the full field computation, would not
prove the asserted full obstruction.

\paragraph{The completed harmonic data.}
The harmonic construction in the proof of
Theorem~\ref{thm-puncture-reciprocity-obstruction} starts from precisely
this quartic cover.  Its full old-boundary fields and sign-control
table are \eqref{eq-puncture-c3-harmonic-boundaries}; its literal
refinement maps and all fixed-center limiting arguments are
\eqref{eq-puncture-c3-refinement-map} and
\eqref{eq-puncture-c3-limit-localization}.  It therefore supplies
three completed old classes, with reductions \([a_i]\) modulo four,
positive signs, real center \(R\), and infinitely many private
nonzero ordinary integer valuations.  Every finite center avoids
\(0,1,h,c\), and its protected dyadic center is exactly \(31/2\).
This construction was proved using the local initialization and
the refinement engines themselves; it does not assume the present
proposition or a finite-detector statement.

Both complete refinement methods there apply: the sign-control
construction cancels the full old-boundary obstruction at each step,
and the alternative signed initialization proves
\eqref{eq-puncture-c3-initial-total-root-character}, clears the
first dyadic and real character lists in one negative refinement,
and then preserves individual character kernels.  These full
methods are used here without repeating their proofs.

For this single-new-boundary application the signed initialization
can be certified by the smaller \(611\)-center list just discussed.
In the bases
\[
 (-1146,-382),\qquad (382),\qquad (191,-573)
\]
the already specified dyadic branches \(5,3,5\bmod8\) and the
negative first real root give the same cancelling lists.
At \(3,191\) choose the square-residue root branches.
At all other initialized primes the only nonzero old-root
valuations are
\[
 v_{17}(X_1)=1,\qquad v_{457}(X_h)=1.
\]
Their relevant characters are split, since
\[
 382\equiv5^2\pmod {17},\qquad
 191\equiv69^2\pmod {457},\qquad
 -573\equiv143^2\pmod {457}.
\]
All other roots are units in unramified boundary fields.
Thus this smaller initialization also satisfies every character
condition of the full signed refinement argument.  The direct
unramified-symbol test has \(3040\) entries, all zero; taking all
initial real roots positive would leave the two first-coordinate
dyadic entries uncancelled.

For either resulting completed triple, every fixed \(t_p\) is a
point of the initial quartic cover.  Hence
\[
 (t_p-c,d)_p=-1\quad(p=2),\qquad
 (t_p-c,d)_p=1\quad(p\ne2,\ p<\infty).
\]
If a rational squareclass \([b]_2\) matched these fixed values
\([t_p-c]_2\) at every finite prime, the constant class \((b,d)\)
would have exactly these symbols.  Its real symbol is \(1\)
because \(d>0\).  The global product would be \(-1\), contradicting
reciprocity.  A completed new coordinate would provide this
impossible rational class modulo two.  This proves every remaining
completed-data assertion with the same fixed centers.

\end{proof}

\paragraph{A convention specifying actual completed tuples.}
All finite choices in either harmonic construction can be made
deterministically.  Order rational primes increasingly, and order
finite residue tuples and the finite root-label groups
lexicographically.  For a forced escaping center choose the least
admissible split prime after the stated exclusions, then the first
nonzero residue roots and their simple-root Hensel branches.
For a new protected good prime choose the first ordinary residue
point on the specified open curve, take the least nonnegative
integral lift of its center avoiding the finitely many forbidden
values, and lift its nonzero roots.  The finitely many exceptional
centers and sign branches are exactly those displayed in the
corresponding proof.

Choose the least integer precisions satisfying the Hensel,
character-conductor and prescribed-neighborhood conditions.
In the prime-product construction of Lemma~\ref{lem-mixed-prime-approximation}, enumerate finite
words in the restriction images of the actual boundary
root-tuple stabilizers and take the first word with the required
CRT product.  For its successive Frobenius classes use the least
admissible distinct primes; then use the least further completely
split prime for the private support factor.  The close-to-one
root and the stipulated real sign determine the required new
local branches.

The point bound, stabilizer-generation theorem and Chebotarev
prove termination of every finite choice.  Together with the
specified cofinal exponent schedule and the increasing protected
sets, these rules specify actual infinite completed tuples.
They do not claim that an infinite prime recursion has been
executed, and the finite certificates are used only for their
stated finite initialization and verification scopes.

\subsection{Finite geometric homology and the four-puncture detector}

\begin{lemma}[The required degree-two cohomology surjection]
\leavevmode\clubpenalty=10000\relax\label{lem-puncture-hd-c3-homology-surjection}\ignorespaces
Let \(Y/k\) be a smooth geometrically connected affine curve over a
characteristic-zero field.  Put
\[
 H=\pi_1(Y_{\bar k}),\qquad
 N=\overline{H^2[H,H]},\qquad E=\pi_1(Y)/N.
\]
The canonical comparison map is surjective:
\begin{equation}\label{eq-puncture-hd-c3-homology-surjection}
                  H^2(E,\mu_2)\longrightarrow H^2_{\mathrm{et}}(Y,\mu_2).
\end{equation}
Consequently every class in \(\operatorname{Br}(Y)[2]\) has a lift
in \(H^2(E,\mu_2)\). \end{lemma} \sourcecredit{The inputs are \citet[Theorem 14.9, Remark 14.10, and Proposition 14.12,
pp.~96--98]{sel-MilneLEC}; \citet[Lemma 59.28.1, Tag 03PL, in Section 59.28, Tag 03PK]{sel-Stacks}; \citet[Theorem 14.9, Remark 14.10, Proposition 14.12, pp.~96--98]{sel-MilneLEC}.} \begin{proof} Compare the Hochschild--Serre spectral sequence for
\(1\to H/N\to E\to G_k\to1\) with the arithmetic étale
Hochschild--Serre spectral sequence for \(Y_{\bar k}\to Y\).
The comparison is induced by the classifying map for finite étale
torsors and the quotient of the geometric fundamental group.
The geometric rows in degrees zero and one agree:
\[
 H^0(H/N,\mu_2)=H^0(Y_{\bar k},\mu_2)=\mu_2,
\]
\[
 H^1(H/N,\mu_2)
   =\operatorname{Hom}(H/N,\mu_2)
   =\operatorname{Hom}(H,\mu_2)
   =H^1(Y_{\bar k},\mu_2).
\]
The equalities respect the \(G_k\)-action.  Thus the two spectral
sequences have identical rows \(q=0,1\), with identical
\(d_2\) transgressions between these rows.

For the target, \(H^2(Y_{\bar k},\mu_2)=0\), because \(Y_{\bar k}\)
is affine.  The foundational inputs, including the profinite limit
and the affine vanishing, are
\citet[Theorem 14.9, Remark 14.10, and Proposition 14.12,
pp.~96--98]{sel-MilneLEC}.  In the present coefficient case the latter
vanishing also follows directly from Kummer: the Brauer group of a
smooth curve over an algebraically closed field is zero, and
\(\operatorname{Pic}(Y_{\bar k})\) is a quotient of the divisible
group \(\operatorname{Pic}^0(\overline Y_{\bar k})\), because removing
one geometric point removes the degree obstruction.

In total degree two the target therefore equals its filtration
\(F^1H^2\).  Its two graded terms are \(E_\infty^{2,0}\) and
\(E_\infty^{1,1}\).  The first is the cokernel of
\(d_2:E_2^{0,1}\to E_2^{2,0}\), and the second is the kernel of
\(d_2:E_2^{1,1}\to E_2^{3,0}\).
These are identical in source and target.  No higher differential
can touch either position: its proposed source or target would have
a negative index.  Hence the map on \(F^1\) is an isomorphism by
the two-step filtration, proving the surjectivity
\eqref{eq-puncture-hd-c3-homology-surjection}.  This argument does not assume
that \(G_k\) has cohomological dimension two; it therefore also
covers fields with real places.

The Kummer exact sequence gives a surjection
\(H^2(Y,\mu_2)\to\operatorname{Br}(Y)[2]\).
For the precise sheaf statement see
\citet[Lemma 59.28.1, Tag 03PL, in Section 59.28, Tag 03PK]{sel-Stacks}.
Combining it with \eqref{eq-puncture-hd-c3-homology-surjection} proves the final
assertion.
\paragraph{A central-extension construction of the same descent.}
Here is a second proof which also gives a literal extension on the
finite geometric quotient.  Write \(\mathcal E=\pi_1(Y)\) and
\(N=\overline{H^2[H,H]}\).  The comparison
\[
 H^2(\mathcal E,\mathbb F_2)
       \xrightarrow{\sim}H^2_{\mathrm{et}}(Y,\mu_2)
\]
follows from the arithmetic Hochschild--Serre sequences: in geometric
degrees zero and one the comparison is the identity on constants and
on continuous characters, and in every higher degree both sides
vanish.  On the group side this is freeness of the geometric affine
curve group; on the scheme side it is affine-curve vanishing
\cite[Theorem 14.9, Remark 14.10, Proposition 14.12,
pp.~96--98]{sel-MilneLEC}.  This argument does not require an arithmetic
splitting or a cohomological-dimension restriction on \(G_k\).

Let \(e\in H^2(\mathcal E,\mathbb F_2)\) be the class to descend.
Represent it by a continuous central extension
\begin{equation}\label{eq-puncture-detector-central-extension}
 1\longrightarrow\mathbb F_2\longrightarrow\widetilde{\mathcal E}
       \longrightarrow\mathcal E\longrightarrow1.
\end{equation}
The inverse image of \(H\) splits over \(H\).  Indeed, choose lifts of
its finite free generating set and use the universal property of a
free profinite group.  This gives a continuous homomorphism
\(j:H\to\widetilde{\mathcal E}\) splitting the projection.
For \(z\in\widetilde{\mathcal E}\), let \(\tau_z\) be conjugation on
\(H\) by its image in \(\mathcal E\).  The two homomorphisms
\[
 h\longmapsto zj(h)z^{-1},
       \qquad h\longmapsto j(\tau_z(h))
\]
lift the same map on \(H\).  Their quotient is a continuous
homomorphism \(H\to\mathbb F_2\), because the kernel of
\eqref{eq-puncture-detector-central-extension} is central.
It kills \(N\).  Since \(N\) is characteristic in \(H\), this proves
that \(j(N)\) is a closed normal subgroup of
\(\widetilde{\mathcal E}\).  Moreover
\(j(N)\cap\mathbb F_2=1\), because \(j\) is a splitting.
Consequently there is a central extension
\begin{equation}\label{eq-puncture-detector-central-quotient}
 1\longrightarrow\mathbb F_2
   \longrightarrow\widetilde{\mathcal E}/j(N)
   \longrightarrow\mathcal E/N\longrightarrow1.
\end{equation}
The map
\begin{equation}\label{eq-puncture-detector-central-fibre-product}
 \widetilde{\mathcal E}\longrightarrow
 \mathcal E\times_{\mathcal E/N}
             \bigl(\widetilde{\mathcal E}/j(N)\bigr),
 \qquad z\longmapsto(\overline z,[z])
\end{equation}
is an isomorphism.  Its kernel is
\(j(N)\cap\mathbb F_2=1\).  Given a pair on the right, choose a
representative for its second coordinate and correct that
representative by \(j(n)\), \(n\in N\), to obtain the prescribed
first coordinate.  Thus the map is bijective; compactness of the
source and the Hausdorff property of the target make it a topological
isomorphism.  The class of
\eqref{eq-puncture-detector-central-quotient} therefore inflates to
\(e\).  No section of \(\mathcal E\to G_k\) has been used.

\paragraph{The explicit cocycle when a rational point normalizes the class.}
Suppose additionally that
\(\mathcal E=H\rtimes G_k\) is split by a rational point and that
the restriction of \(e\) to this \(G_k\) is zero.  For a Brauer
class normalized to have value zero at that point, every Kummer
lift has this property: over the field \(k\), the map
\(H^2(k,\mu_2)\to\operatorname{Br}(k)[2]\) is an isomorphism.

Choose continuous splittings \(s_H\) and \(s_G\) of the central
extension over \(H\) and \(G_k\), respectively.  Define
\(\eta(g)\in\operatorname{Hom}_{\mathrm{cont}}(H,\mathbb F_2)\) by
\begin{equation}\label{eq-puncture-detector-eta-definition}
 s_G(g)s_H(h)s_G(g)^{-1}
   =\iota\bigl(\eta(g)(g\cdot h)\bigr)s_H(g\cdot h),
\end{equation}
where \(\iota\) denotes the central inclusion and \(g\cdot h\) the
given arithmetic action.  The central defect is a homomorphism in
\(h\).  Applying the formula successively to \(g_2\) and \(g_1\)
gives
\begin{equation}\label{eq-puncture-detector-eta-cocycle}
 \eta(g_1g_2)=\eta(g_1)+g_1\eta(g_2),
 \qquad (g\varphi)(h)=\varphi(g^{-1}\cdot h).
\end{equation}
The character group is finite, since \(H\) is finitely generated,
and evaluation on a finite generating set proves continuity of
\(\eta\).

The continuous set-theoretic section
\((h,g)\mapsto s_H(h)s_G(g)\) has the exact two-cocycle
\begin{equation}\label{eq-puncture-detector-normalized-two-cocycle}
 c_\eta\bigl((h_1,g_1),(h_2,g_2)\bigr)
                =\eta(g_1)(g_1\cdot h_2).
\end{equation}
Substituting \eqref{eq-puncture-detector-eta-cocycle} and using that
each \(\eta(g)\) is a homomorphism verifies its two-cocycle
identity term by term.  Replacing \(s_H(h)\) by
\(\iota(\varphi(h))s_H(h)\) changes \(\eta\) by the one-coboundary
\(g\varphi-\varphi\).  Thus this construction also identifies the
Hochschild--Serre edge of the normalized class, with its actual
cochain convention.

Every character \(\eta(g)\) kills \(N\).  Hence
\eqref{eq-puncture-detector-normalized-two-cocycle} is already a
continuous two-cocycle on \((H/N)\rtimes G_k\), and its inflation is
\(e\).  This produces the same required finite-geometric descent
with an explicit representative.  In applications the class is
needed on the subgroup associated with the old cover; no extension
of that class to the entire ambient arithmetic group is required.

\end{proof}

\begin{lemma}[Evaluation and the finite-cover lifting step]
\leavevmode\clubpenalty=10000\relax\label{lem-puncture-hd-c3-section-evaluation}\ignorespaces
Let \(Y/\Q\) and \(E\) be as above, and let
\(\alpha\in\operatorname{Br}(Y)[2]\).
Choose a lift \(\beta\in H^2(E,\mu_2)\).
If a section of \(E\to G_\Q\) is locally geometrically conjugate to
the image of an ordinary point \(P_v\), then its pullback of \(\beta\)
has local Brauer class \(\alpha(P_v)\).

If \(\alpha|_{Y_\R}=0\), the same pullback is zero at the real place
when the local section is the image of an ordinary or cuspidal real
section.  Thus a nonzero total sum of the specified finite
evaluations forbids such a global section.

Suppose, more generally, that \(Y\to X\) is a finite étale cover and
\(N\triangleleft\pi_1(X)\) is contained in \(\pi_1(Y)\).
If a section of \(\pi_1(X)/N\) lies in \(\pi_1(Y)/N\), and its local
image is geometrically conjugate to a full ordinary or cuspidal
section of \(X\), then that full local section, after geometric
conjugation, lifts to \(Y\). \end{lemma} \sourcecredit{The inputs are \citet[VIII, Theorem 4.2, p.~241]{sel-MilneCFT}; \citet[Lemma 10.153.7, Tag 04GK]{sel-Stacks}.} \begin{proof} For an ordinary point, functoriality of the comparison map and of
the Kummer sequence identifies the pullback of \(\beta\) with the
pullback of its étale lift and hence with \(\alpha(P_v)\).
Inner geometric conjugation does not alter this cohomology class.
Over a field, Kummer and Hilbert~90 identify \(H^2(G_F,\mu_2)\)
with \(\operatorname{Br}(F)[2]\).

At the real place, if \(\alpha\) is zero on \(Y_\R\), its chosen
étale lift differs from zero by a line-bundle class modulo two.
Pullback to an ordinary point kills this class.
For a cuspidal section, use its punctured formal neighborhood,
whose fraction field is \(\R((z))\) after choosing a rational
boundary branch and a parameter.  A line bundle pulls back trivially
to a field.  Thus the étale lift pulls back to zero in
\(H^2(\R((z)),\mu_2)\).  A cuspidal section is obtained through
this local decomposition group, so its further pullback to \(G_\R\)
is zero as well.  This argument covers every tangential choice;
no preferred real tangent or real center has been imposed.

If a global section existed, its pullback of \(\beta\) would be one
element of \(\operatorname{Br}(\Q)[2]\).  The sum of all its local
invariants is zero by the fundamental exact sequence
\citep[VIII, Theorem 4.2, p.~241]{sel-MilneCFT}.
This contradicts the stated nonzero finite sum and zero real value.

For the lifting assertion, take a geometric conjugating element in
the quotient and lift it to the geometric fundamental group of \(X\).
The preimage of \(\pi_1(Y)/N\) in \(\pi_1(X)\) is exactly
\(\pi_1(Y)\).  Therefore the resulting full local section lies in
that subgroup.  For an ordinary point this means that the action on
the finite geometric fiber has a fixed point, which is exactly a
rational point of the fiber.  Thus the full local section is the
section of an actual ordinary point of \(Y\).

For a cusp, use the finite cover over the punctured formal
neighborhood.  A fixed sheet gives a fixed inertia orbit and
therefore a rational point of the normalized boundary.  The lifted
section belongs to its decomposition group.  Equivalently, the
corresponding extension of the Laurent-series field has a rational
residue branch and gives the lifted cuspidal section.  This proves
the claimed cuspidal lifting.  In particular, conjugacy only in the
finite quotient has not been substituted for an unjustified
full-fundamental-group conjugacy assertion.
\paragraph{A proper-model verification of the real cuspidal comparison.}
When \(\alpha\) extends to a smooth proper model \(\overline Y\),
one can alternatively choose its Kummer lift on \(\overline Y\)
before restricting to \(Y\).  Let \(y\) be the real boundary point
obtained from the fixed inertia orbit, and choose a real parameter
\(z\) at \(y\).  The formal branch gives
\[
 \operatorname{Spec}\mathbb R((z))\longrightarrow Y,
 \qquad
 \operatorname{Spec}\mathbb R[[z]]\longrightarrow\overline Y.
\]
The pullback of the chosen proper lift to the punctured branch
therefore comes from \(\mathbb R[[z]]\).

For completeness, this restriction is the inflation of its value
at \(z=0\).  Finite étale algebras over the henselian ring
\(\mathbb R[[z]]\) are equivalent to finite étale algebras over its
residue field \(\mathbb R\)
\cite[Lemma 10.153.7, Tag 04GK]{sel-Stacks}.
Its strict henselian extension \(\mathbb C[[z]]\) has zero higher
étale cohomology for these constant finite coefficients: every
étale covering of a strictly henselian local scheme has a member
with a section, so the global-section functor is exact.
The Hochschild--Serre sequence for the degree-two cover
\(\mathbb C[[z]]/\mathbb R[[z]]\) consequently identifies
\[
 H^2(\mathbb R[[z]],\mu_2)=H^2(\mathbb R,\mu_2).
\]
The comparison is the specialization at the closed point.

A cuspidal section factors through the punctured branch and is a
section over \(G_{\mathbb R}\).  Pulling an inflated class back
through it therefore returns the same element of
\(H^2(\mathbb R,\mu_2)\), namely the evaluation at \(y\).
This proves the proper-boundary route without replacing
a finite-quotient local conjugacy by an unproved full conjugacy.
In both applications the quaternion's second entry is positive,
so this real evaluation is zero.

\end{proof}

\begin{proposition}[A four-puncture metabelian detector]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-four-puncture-detector}\ignorespaces
Use $c_1=0,c_2=1,c_3=-9563/59024$, $R=1/17$, $a_i=R-c_i$. The mixed refinement supplies a completed tuple with these reductions modulo four, with $t_2=16/17$, and no new squareclass at $c=-11/68$. Let
\begin{equation}\label{eq-puncture-four-puncture-detector-1}
 \begin{aligned}
 U_3&=\mathbf P^1_\Q\setminus\{c_1,c_2,c_3,\infty\},
 &\Delta&=\pi_1(U_{3,\overline\Q}),\\
 H&=\ker\bigl(\Delta\longrightarrow(\Z/4)^3\bigr),
 &K&=\overline{H^2[H,H]} .
 \end{aligned}
\end{equation}
where the three geometric characters are the fourth-root
characters of $T-c_i$ and the $c_i$ are those of Proposition~\ref{prop-puncture-mixed-refinement}.
Use the rational point $R$ to split the arithmetic
fundamental-group sequence.
Then $K$ is normal in the arithmetic group,
\begin{equation}\label{eq-puncture-four-puncture-detector-2}
 |\Delta/K|=2^{135},\qquad \Delta''\subset K ,
\end{equation}
and the following obstruction already occurs in
$(\Delta/K)\rtimes G_\Q$.

There is no section of this quotient whose three
Kummer classes modulo four are $[a_i]$ and whose
restriction at every finite prime is conjugate to
the image of the ordinary point $t_p$ constructed
in Proposition~\ref{prop-puncture-mixed-refinement}, with its real restriction conjugate to
the image of the ordinary point $R$.
Consequently there is no full Selmer section of
$U_3$ with the three completed coordinates $A_i$
of Proposition~\ref{prop-puncture-mixed-refinement}.
There is also no full metabelian section with
these three completed coordinates and these
ordinary local point images, including the real image.
The same obstruction factors through the lower
central quotient of class eleven:
with $\Gamma_1\Delta=\Delta$ and
$\Gamma_{r+1}\Delta=\overline{[\Delta,\Gamma_r\Delta]}$,
there is an arithmetic quotient map
\begin{equation}\label{eq-puncture-four-puncture-detector-2a}
       (\Delta/\Gamma_{12}\Delta)\rtimes G_\Q
                         \longrightarrow(\Delta/K)\rtimes G_\Q .
\end{equation}
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 3.4 and Remark 3.5, pp.~28--30]{sel-MilneLEC}.} \begin{proof}[Proof of Proposition~\ref{prop-puncture-four-puncture-detector}]
Use the completed mixed triple of Proposition~\ref{prop-puncture-mixed-refinement}
and the joint-quartic class of Proposition~\ref{prop-puncture-joint-quartic}.  The geometric fundamental
group \(\Delta\) of \(U_3\) is the profinite completion of the free
group of rank three.  This follows from Riemann existence and the
deformation retraction of a four-punctured complex sphere onto
three circles \citep[Theorem 3.4 and Remark 3.5, pp.~28--30]{sel-MilneLEC}.
The subgroup
\[
                  H=\ker(\Delta\to(\Z/4)^3)
\]
has index \(64\) and is free profinite of rank \(1+64(3-1)=129\).
For clarity, the rank calculation comes from the connected graph
cover of the three-circle graph: it has \(64\) vertices and
\(3\cdot64\) oriented edges, so its cycle rank is
\(3\cdot64-64+1=129\).  Passing to the corresponding finite
profinite quotients gives the same mod-two abelianization.
The same rank has a geometric verification.  The degree-\(64\)
quartic cover has inertia order four at each of its four old
boundary values.  Hence it has \(64\) geometric boundary points,
and the tame Riemann--Hurwitz calculation of
Lemma~\ref{lem-mixed-geometry} gives
\[
 2g-2=-2\cdot64+4\cdot16(4-1)=64,\qquad g=33.
\]
Its affine geometric fundamental group therefore has rank
\(2g+64-1=129\), agreeing with the covering-graph count.

Consequently
\[
 H/\overline{H^2[H,H]}\cong(\Z/2)^{129},\qquad
                         |\Delta/K|=64\cdot2^{129}=2^{135}.
\]
Both \(H\) and \(K=\overline{H^2[H,H]}\) are characteristic at their
respective stages, so \(K\) is invariant under every arithmetic
automorphism of \(\Delta\) and normal in the full arithmetic group.
The rational point \(R\) supplies the stated semidirect splitting.
Since \(\Delta'\subset H\), one has
\(\Delta''\subset[H,H]\subset K\).

We also prove the asserted lower-central factorization directly.
Put \(V=H/K\) and \(P=\Delta/H=(\Z/4)^3\).
Conjugation on the elementary abelian group \(V\) factors through
\(P\).  Its group algebra is
\[
 \F_2[P]\cong\F_2[X_1,X_2,X_3]/(X_1^4,X_2^4,X_3^4).
\]
The augmentation ideal \(I=(X_1,X_2,X_3)\) has \(I^{10}=0\),
because every nonzero monomial has total degree at most nine.
The commutator subgroup of \(\Delta/K\) lies in \(V\), and taking
a commutator with the whole group acts on \(V\) by an augmentation
element.  Inductively,
\[
             \Gamma_n(\Delta/K)=I^{n-2}\Gamma_2(\Delta/K)
                          \quad(n\ge2).
\]
Thus \(\Gamma_{12}(\Delta/K)=0\), or
\(\Gamma_{12}\Delta\subset K\).
All subgroups used are arithmetic invariant, so the requested
arithmetic quotient maps exist, including the displayed class-eleven
map.  No claim that eleven is the exact class is needed.

Suppose now that the forbidden section of \(\Pi_{U_3}/K\) existed.
The finite étale quartic twist
\[
                 Y:\quad T-c_i=a_i X_i^4,\qquad \prod_iX_i\ne0
\]
is geometrically the cover defined by \(H\).
Its fiber over a section is the \(\mu_4^3\)-torsor whose three
classes are the section's Kummer classes divided by \([a_i]_4\).
All are trivial by hypothesis.  Hence that fiber has a global
\(G_\Q\)-fixed point, and after one geometric conjugation the
section lies in \(\pi_1(Y)/K\).
The geometric kernel there is exactly \(H/K\), the first
mod-two homology quotient used in
Lemma~\ref{lem-puncture-hd-c3-homology-surjection}.

At every finite prime the lifting assertion in
Lemma~\ref{lem-puncture-hd-c3-section-evaluation} produces an actual ordinary
point of \(Y\) above the specified \(t_p\).
Use the proper Brauer class
\[
             \mathcal A=\left(\frac{T-c}{R-c},2\right).
\]
At two its evaluation is \(1/2\), because the center is exactly
\(16/17\), as in Proposition~\ref{prop-puncture-joint-quartic}.
At every odd prime the full local-constancy theorem, which allows
arbitrary old puncture sets at odd primes, makes its ordinary
evaluation constant.  Evaluate that constant at the rational point
\((R,1,1,1)\): its first quaternion entry is \(1\), so the constant
is zero.  At the real place \(\mathcal A\) is identically zero,
because \(2\) is a square in \(\R\).
Thus Lemma~\ref{lem-puncture-hd-c3-section-evaluation} gives the contradiction
\(1/2=0\) in \(\Q/\Z\).
In fact this argument excludes any real ordinary or cuspidal image,
so it includes the specified ordinary real image at \(R\).

For the full Selmer conclusion, the complete local coordinates force
the ordinary finite images just used.  The map
\(\Q_p^\times\to\widehat{\Q_p^\times}\) is injective: its valuation
is separated by reduction modulo every \(N\), its finite unit
torsion is separated by one exponent divisible by its order, and
a sufficiently small principal-unit group is identified by the
\(p\)-adic logarithm with an additive \(\Z_p\)-lattice, whose
intersection of all power subgroups is zero.
An ordinary local point with the given first coordinate therefore
has center \(t_p\).  A cusp at \(c_i\) has, for any \(j\ne i\),
the regular-unit Kummer value \(c_i-c_j\) in coordinate \(j\);
equality with the ordinary coordinate \(t_p-c_j\) would force
\(t_p=c_i\).  At infinity, the regular ratio
\((T-c_i)/(T-c_j)\) has value \(1\); equality with an ordinary ratio
would force \(c_i=c_j\).  These are impossible.
Thus no finite cusp can have the prescribed complete coordinates.
The real Selmer condition supplies an ordinary or cuspidal real
image, which was already allowed in the strengthened contradiction.
Projection of any hypothetical full Selmer section to \(\Pi_{U_3}/K\)
is therefore impossible.

Finally, \(\Delta''\subset K\) gives the actual map from the full
metabelian quotient to this detector.  A section with the stated
completed coordinates and the specified local ordinary images
would project to the already excluded section.  The same argument
applies through \(\Delta/\Gamma_{12}\Delta\).
This proves every stated finite, full, metabelian, and lower-central
clause.
The old line here has exactly the four punctures
\(0,1,c_3,\infty\).  Forgetting \(c_3\) kills its inertia, whereas
the quotient just constructed retains the nonzero third geometric
coordinate modulo four.  Thus this quotient does not factor through
the tripod fundamental group.  The proposition asserts the exclusion
for the three specified completed coordinates on this four-puncture
line; it does not give an exclusion for a tripod section with only
the first two of those coordinates.

\end{proof}

\subsection{A tripod detector of exact nilpotency class seventeen}

\begin{lemma}[A rational fourth-power recognition test]
\leavevmode\clubpenalty=10000\relax\label{lem-puncture-hd-c3-fourth-recognition}\ignorespaces
If \(z\in\Q^\times\) is a fourth power in \(\Q_p^\times\) for all
but finitely many primes \(p\not\equiv1\pmod8\), then
\(z\in\Q^{\times4}\).
\end{lemma}

\begin{proof}
Put \(M=\Q(\mu_8)\).  At primes congruent to \(3\) or \(7\) modulo
eight, local fourth-power membership implies quadratic residuosity.
If \(\Q(\sqrt z)\) is not contained in \(M\), its compositum with
\(M\) has a Frobenius element acting as \(3\) on \(\mu_8\) and
nontrivially on \(\sqrt z\).  Chebotarev gives infinitely many such
primes, a contradiction.  If the quadratic field is contained in
\(M\), its character must vanish on both elements \(3\) and \(7\)
of \((\Z/8)^\times\).  Those elements generate that group, so the
character is trivial.  Hence \(z=y^2\) for some \(y\in\Q^\times\).

At a prime \(p\equiv5\pmod8\), the cyclic residue group has order
congruent to four modulo eight.  Thus \(y^2\) is a fourth power
if and only if \(y\) is a square, outside the finite set where \(y\)
is not a unit.  Apply Chebotarev again to \(\Q(\sqrt y)M/M\).
The quadratic field must lie in \(M\), and its character must vanish
on \(5\).  Among the four characters of \((\Z/8)^\times\), exactly
the trivial character and the character of \(\Q(i)\) have this
property.  Therefore \(y=\pm w^2\), with \(w\in\Q^\times\), and
\(z=w^4\).  This proves the test.  The class \(5\pmod8\) is needed in this route: \(z=4\) is locally a fourth power at \(3\) and \(7\),
but is not a fourth power at \(13\equiv5\pmod8\).
\paragraph{A second proof using only two prime progressions.}
In fact it suffices that \(z\) be a local fourth power at all
sufficiently large primes in the two classes \(3,5\pmod8\).
Put
\[
 L=\mathbb Q(\zeta_8),\qquad F=L(z^{1/4}).
\]
This is a finite Galois extension of \(\mathbb Q\).
Let \(\sigma_5\) be the automorphism
\(\zeta_8\mapsto\zeta_8^5\) of \(L\).
Every lift of \(\sigma_5\) to
\(\operatorname{Gal}(F/\mathbb Q)\) occurs up to conjugacy
as Frobenius at infinitely many primes in the class \(5\pmod8\),
by Chebotarev.  At every sufficiently large such prime the
fourth-root equation has a residue root, so that lift fixes
one of its four geometric roots.  It fixes \(\mu_4\); its
action on the root set is therefore a translation.  A translation
fixing one root fixes all four.

This holds for every lift of \(\sigma_5\).  Taking quotients of
two such lifts proves that every element of
\(\operatorname{Gal}(F/L)\) fixes all four roots.  Hence \(F=L\).
The roots are also fixed by \(\sigma_5\), so they belong to
\(L^{\langle\sigma_5\rangle}=\mathbb Q(i)\).
Write one root as \(u+vi\), with \(u,v\in\mathbb Q\).
The imaginary part of its fourth power is
\(4uv(u^2-v^2)\).  Its vanishing shows that either
\[
 z=w^4\qquad\text{or}\qquad z=-4w^4
 \quad\text{for some }w\in\mathbb Q^\times.
\]
The latter alternative is not even a square at any sufficiently
large prime congruent to \(3\) modulo \(4\), because its squareclass
is \(-1\).  The class \(3\pmod8\) therefore excludes it.
This proves the asserted fourth-power recognition and the
stronger two-progression version.  The extra progression is
necessary for this argument: \(-4=(1+i)^4\) passes the
class-\(5\) tests but fails in class \(3\).

\end{proof}

\begin{proposition}[A tripod detector of exact class seventeen]\leavevmode\clubpenalty=10000\relax\label{prop-puncture-large-detector}\ignorespaces
Let $U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}$, $\Pi_U=\pi_1(U)$ and $\Delta=\pi_1(U_{\overline{\mathbb Q}})$. For a section $s$, its Legendre representation is obtained by pulling back the Tate module of $y^2=x(x-1)(x-t)$. Put
\begin{equation}\label{eq-puncture-large-detector-1}
 R=\frac{529}{382},\qquad h=\frac12,\qquad
 s=155564491,
 \qquad (a_0,a_1,a_h)=\bigl(R,R-1,(R-h)s^2\bigr).
\end{equation}
Let \((A_0,A_1,A_h)\) be the completed harmonic triple
constructed in Proposition~\ref{prop-puncture-harmonic-twist}, with its fixed ordinary finite
centers \(T_p\), and define
\begin{equation}\label{eq-puncture-large-detector-2}
 A=-4A_0A_1,\qquad B=4A_h^2,\qquad
 x_p=4T_p(1-T_p).
\end{equation}
This is an ordinary completed unit-equation pair on
\(U=\mathbf P^1_\Q\setminus\{0,1,\infty\}\).
Both coordinates have infinite support.  It has no
full Selmer section with those complete Kummer coordinates.

The obstruction occurs in the following finite
geometric quotient.  Use the degree-two cover
\(V=\mathbf P^1_\Q\setminus\{0,1,h,\infty\}\to U\)
of Proposition~\ref{prop-puncture-harmonic-fibres}, compatible rational base points, and
\begin{equation}\label{eq-puncture-large-detector-3}
 \begin{gathered}
 \Lambda=\pi_1(V_{\overline\Q})\triangleleft
       \Delta=\pi_1(U_{\overline\Q}),\qquad
 H=\ker(\Lambda\longrightarrow\Lambda^{\rm ab}/4),\\
 K=\overline{H^2[H,H]},\qquad Q=\Delta/K,\qquad
 |\Lambda/K|=2^{135},\quad |Q|=2^{136}.
 \end{gathered}
\end{equation}
There is no continuous section of \(\Pi_U/K\to G_\Q\)
whose Kummer class of \(1-t\) modulo eight is
\([4a_h^2]\), whose localization at every finite prime
is geometrically conjugate to the image of the ordinary
point \(x_p\), and whose real localization is the image
of an ordinary or cuspidal real section.
All these classes and local images are defined on the
displayed quotient.
The arithmetic maps
\begin{equation}\label{eq-puncture-large-detector-4}
 \Pi_U/\Delta'''\longrightarrow \Pi_U/K,\qquad
 \Pi_U/\Gamma_{18}\Delta\longrightarrow \Pi_U/K
\end{equation}
therefore give the same exclusion for locally matching
sections of the third-derived quotient and of the
lower-central quotient of class~$17$.  The geometric group
$Q$ has exact nilpotency class~$17$, with a specified
nonzero weight-seventeen commutator below.
This assertion concerns this particular pair; it does
not assert that every infinite-support pair fails at
that quotient.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{prop-puncture-large-detector}]
Use the completed harmonic triple just constructed.
At every finite place its pushforward has the identities
\begin{equation}\label{eq-puncture-hd-c3-pushforward}
 -4T_p(T_p-1)=4T_p(1-T_p)=x_p,\qquad
                   4(T_p-h)^2=1-x_p.
\end{equation}
The avoided values \(0,1,h\) ensure \(x_p\notin\{0,1\}\).
Thus \(A=-4A_0A_1\), \(B=4A_h^2\) is an ordinary completed
unit-equation pair.  At a private support prime of \(A_0\),
the first pushed coordinate has the same positive valuation and
the second has valuation zero.  At a private support prime of \(A_h\),
the second pushed coordinate has twice its positive valuation and
the first has valuation zero.  All these primes are different from
two.  Both pushed coordinates therefore have infinite support.
At the real place the ordinary center is \(4R(1-R)\); its two
signs are those of that point.  No specialized convention fixing
a different pair of real signs is used.

\paragraph{The actual arithmetic quotient.}
The map \(t=4T(1-T)\) is the double cover obtained by adjoining
\(\sqrt{1-t}=2T-1\).  Its ramification on the compactifications is
over \(t=1,\infty\), both removed.  Removing all preimages of
\(0,1,\infty\) gives exactly
\(V=\P^1\setminus\{0,1,h,\infty\}\), so \(V\to U\) is finite étale
of degree two, with deck involution \(T\mapsto1-T\).

Choose free geometric generators \(a,b\) around \(t=0,1\).
The double-cover character kills \(a\) and is nontrivial on \(b\).
Thus \(\Lambda\) is the subgroup with even \(b\)-exponent and has
free basis
\[
                         a,\qquad bab^{-1},\qquad b^2.
\]
Set \(H=\ker(\Lambda\to\Lambda^{\mathrm{ab}}/4)\) and
\(K=\overline{H^2[H,H]}\).
The subgroup \(\Lambda\) is normal in the arithmetic group because
the double cover is defined over \(\Q\) and has rational deck action.
The next two kernels are characteristic.  Hence \(K\) is normal
in the full arithmetic group and all the stated arithmetic quotients
are actual quotients.

The index of \(H\) in \(\Lambda\) is \(64\), and its index in
\(\Delta\) is \(128\).  The connected cover of the two-circle graph
has \(128\) vertices and \(256\) edges, so \(H\) has rank
\(256-128+1=129\).  Consequently
\[
                  |\Lambda/K|=2^{135},\qquad |\Delta/K|=2^{136}.
\]
Also
\[
 \Delta'\subset\Lambda,\qquad
 \Delta''\subset\Lambda'\subset H,\qquad
                    \Delta'''\subset[H,H]\subset K.
\]
This proves the third-derived map.

The geometric Kummer character of \(1-t\) has value zero on \(a\)
and one on \(b\).  On the displayed free basis of \(\Lambda\),
its values are \(0,0,2\).  Membership in \(H\) makes the last
basis exponent divisible by four, so this character is divisible
by eight on \(H\).  In particular it kills \(K\) modulo eight.
The arithmetic Kummer class of \(1-t\) modulo eight therefore
descends to \(\Pi_U/K\).  On \(\Pi_V/K\) the three fourth-root
characters likewise descend, by the definition of \(H\).
Every ordinary or cuspidal local image in the assertion is the
image of its full local section under an actual quotient map.

In fact the quotient retains somewhat more than is required.
Every old geometric Kummer character
\(\Lambda\to\widehat{\mathbb Z}(1)\) sends \(H\) into
\(4\widehat{\mathbb Z}(1)\), and hence sends
\(K=\overline{H^2[H,H]}\) into \(8\widehat{\mathbb Z}(1)\).
All three old characters therefore descend modulo eight.
Since \(1-t=4(T-h)^2\), its geometric character is twice the
\(T-h\) character and vanishes on \(K\) modulo sixteen.
The arithmetic constant \(4\) changes no geometric-kernel
calculation.  In particular all finite Kummer classes used in
the statement are defined on the actual arithmetic quotient.

\paragraph{A faithful finite path model.}
Write \(P=\Delta/H\), \(a_1=bab^{-1}\), and \(c_*=a_1a^{-1}\).
In \(P\), the two elements \(a,a_1\) commute and have order four;
\(b\) has order eight and interchanges \(a,a_1\).
Thus
\begin{equation}\label{eq-puncture-hd-c3-endpoint-group}
 P\cong(C_4\times C_4)\rtimes C_8,\qquad |P|=128,
\end{equation}
where the cyclic generator acts by interchange.
Equivalently, every element has a unique normal form
\(a^i c_*^j b^k\), \(0\le i,j<4\), \(0\le k<8\), and
\[
 [a,b]=c_*,\qquad [a,c_*]=1,\qquad b c_* b^{-1}=c_*^{-1}.
\]

Let \(R_2=\F_2[P]\), with augmentation ideal \(I\).
In the Cayley graph of \(P\) on generators \(a,b\), a path has an
endpoint \(g\in P\) and a mod-two edge chain
\(u=(u_a,u_b)\in R_2^2\).  Concatenation gives
\begin{equation}\label{eq-puncture-hd-c3-path-product}
              (u,g)(v,h)=(u+gv,gh).
\end{equation}
The free generators have chains \((1,0)\), \((0,1)\).
Closed path chains are the mod-two first homology of this graph,
of dimension \(129\).  The map from \(H\) to these cycles is exactly
its mod-two abelianization, so its kernel is
\(\overline{H^2[H,H]}=K\).  Hence this path model is faithful on
\(Q=\Delta/K\).  This also explains why a nonzero edge chain below
certifies a nonidentity group element, rather than merely a formal
nonzero expression.

Put
\[
                       A=a-1,\quad C=c_*-1,\quad B=b-1.
\]
The ordered monomials \(A^iC^jB^k\), \(i,j<4\), \(k<8\), form
a basis of \(R_2\), by triangular expansion in the unique group
normal forms.  The exact relations are
\begin{align}
 A^4=C^4=B^8&=0,\qquad AC=CA,\label{eq-puncture-hd-c3-algebra-power}\\
 BA&=AB+C+AC+CB+ACB,\label{eq-puncture-hd-c3-algebra-ba}\\
 BC&=CB+C^2+C^3+C^2B+C^3B.\label{eq-puncture-hd-c3-algebra-bc}
\end{align}
Assign weights \(1,2,1\) to \(A,C,B\), respectively.
Reordering by these relations never lowers weight.
Moreover \(C\in I^2\), since \(c_*=[a,b]\).
It follows in both directions that \(I^n\) is the span of the
ordered monomials of weight at least \(n\).
The largest weight is
\[
                         3+2\cdot3+7=16.
\]
Therefore
\begin{equation}\label{eq-puncture-hd-c3-augmentation-top}
 I^{17}=0,\qquad
 I^{16}=\F_2 A^3C^3B^7,\qquad A^3C^3B^7\ne0.
\end{equation}
The exact multiplication relations prove the asserted nilpotence.
Counting the ordered weighted monomials also gives the dimensions
in \eqref{eq-puncture-detector-augmentation-dimensions}; the separate
finite calculation below verifies every entry independently.

Use the convention \([x,y]=x^{-1}y^{-1}xy\).
If \(x,y\) have endpoints \(g,h\) and chains \(u,v\),
\eqref{eq-puncture-hd-c3-path-product} gives the exact chain formula
\begin{equation}\label{eq-puncture-hd-c3-chain-commutator}
 u([x,y])=g^{-1}h^{-1}\bigl((h-1)u+(g-1)v\bigr).
\end{equation}
An element of \(\Gamma_n\Delta\) has
\(g-1\in I^n\) and \(u\in(I^{n-1})^2\).
For completeness, the assertion holds for \(n=1\).
Taking a commutator with a generator multiplies the chain terms
in \eqref{eq-puncture-hd-c3-chain-commutator} by one further augmentation
factor.  The endpoint identity
\[
 [g,h]-1=g^{-1}h^{-1}
   \bigl((g-1)(h-1)-(h-1)(g-1)\bigr)
\]
gives the corresponding extra factor for the endpoint.
The indicated filtered sets are closed under products, inverses,
conjugation and limits, so induction proves the assertion for the
closed lower-central subgroups.
Equation \eqref{eq-puncture-hd-c3-augmentation-top} now implies
\(\Gamma_{18}\Delta\subset K\).  Arithmetic invariance gives the
claimed class-seventeen quotient map.

\paragraph{A specified nonzero commutator of weight seventeen.}
Consider the left-normed word
\begin{equation}\label{eq-puncture-hd-c3-weight17-word}
 W=[a,b,\underbrace{a,a,a,a}_{4},
          b,a,b,a,\underbrace{b,b,b,b,b,b,b}_{7}].
\end{equation}
It has weight seventeen.  Already \([a,b,a]\) has endpoint \(1\)
in \(P\), because \([c_*,a]=1\).  Its chain, modulo \(I^3\), is
\[
                (AB+C,\ A^2).
\]
This follows immediately from \eqref{eq-puncture-hd-c3-chain-commutator}, since
the leading chain of \([a,b]\) is \((B,A)\) and its endpoint is
\(c_*\).

Once an element has endpoint \(1\), commutation with \(a\) or \(b\)
acts on its chain by \(1+a^{-1}\) or \(1+b^{-1}\), respectively.
Modulo the next augmentation power their leading terms are \(A,B\).
There are fourteen further letters after \([a,b,a]\), so
\eqref{eq-puncture-hd-c3-augmentation-top} makes the final chain equal exactly
to its degree-sixteen leading term:
\begin{equation}\label{eq-puncture-hd-c3-weight17-chain}
       B^7ABABA^3(AB+C,\ A^2)
                         =(A^3C^3B^7,\ 0).
\end{equation}
Here the calculation is in the associated graded algebra, where
\(BA=AB+C\) and \(BC=CB\).
The second coordinate vanishes because \(A^3A^2=0\).
For the first, \(A^3(AB+C)=A^3C\), and applying \(AB\) twice gives
\(A^3C^3\); moving \(B^7\) past it introduces only terms divisible
by \(C^4\), which vanish.
Thus \eqref{eq-puncture-hd-c3-weight17-chain} is a complete algebraic
verification of the specified word.

Finally,
\[
 A^3C^3B^7=
 \left(\sum_{i=0}^3a^i\right)
 \left(\sum_{j=0}^3c_*^j\right)
 \left(\sum_{k=0}^7b^k\right)
                       =\sum_{g\in P}g\ne0.
\]
Its terms are the distinct group-basis elements.  The faithful path
model proves \(W\ne1\) in \(Q\).
Together with \(\Gamma_{18}Q=1\), this proves exact nilpotency class
seventeen.

\paragraph{Independent finite certificates in the same path group.}
The symbolic weighted-algebra proof can also be checked by two
different finite eliminations.  In this paragraph call the two
endpoint generators \(x,y\), their path lifts \(X,Y\), and use
\([u,v]_+=uvu^{-1}v^{-1}\).  This convention gives the same
lower-central subgroups.  Use the endpoint coordinates
\[
 p=(i,j,k),\quad i,j\in\mathbb Z/4,\quad k\in\mathbb Z/8,
 \qquad x=(1,0,0),\quad y=(0,0,1),
\]
where multiplication swaps the first two coordinates of the
right factor when \(k\) is odd.  Index \(p\) by \(i+4j+16k\).
Index the two edge types by \(2p\) and \(2p+1\), respectively.

The endpoint group has class three: if its commuting order-four
generators are \(a=x\) and \(a_1=yxy^{-1}\), then
\[
 [x,y]_+=aa_1^{-1},\qquad
 [[x,y]_+,y]_+=(aa_1^{-1})^2\ne1,
\]
and all weight-four commutators in the endpoint group vanish.
Thus \(\Gamma_4Q\) is a vector subspace of the elementary abelian
cycle module.  It is exactly the span of the \(128\) translates
of each of
\begin{equation}\label{eq-puncture-detector-four-initial-commutators}
 [[[X,Y]_+,X]_+,X]_+,\quad
 [[[X,Y]_+,X]_+,Y]_+,\quad
 [[[X,Y]_+,Y]_+,X]_+,\quad
 [[[X,Y]_+,Y]_+,Y]_+.
\end{equation}
To see completeness, the normal closure of \([X,Y]_+\) is
\(Q'\).  If a normal subgroup is normally generated by a list,
its commutator with the group generated by \(X,Y\) is normally
generated by the commutators of that list with \(X,Y\):
in the quotient killing the latter, each original generator
is central.  Apply this observation twice.  Conjugation on
the cycle module factors through the endpoint group, proving
the asserted span.

For a stable cycle subspace \(W\), its next commutator subspace
is exactly
\begin{equation}\label{eq-puncture-detector-cycle-recurrence}
 [W,Q]=(x-1)W+(y-1)W.
\end{equation}
Indeed \([(v,1),X]_+=(v+xv,1)\), and similarly for \(Y\).
The identity
\((gh-1)w=(g-1)(hw)+(h-1)w\) extends this to every word and
shows that the resulting sum remains stable.
Beginning with \eqref{eq-puncture-detector-four-initial-commutators}
and their translates, exact binary elimination gives
\begin{equation}\label{eq-puncture-detector-lower-central-dimensions}
 \begin{gathered}
 \begin{array}{c|rrrrrrrr}
 j&4&5&6&7&8&9&10&11\\ \hline
 \dim_{\mathbb F_2}\Gamma_jQ&124&121&115&107&97&85&71&55
 \end{array}\\[4pt]
 \begin{array}{c|rrrrrrr}
 j&12&13&14&15&16&17&18\\ \hline
 \dim_{\mathbb F_2}\Gamma_jQ&41&29&19&11&5&2&0 .
 \end{array}
 \end{gathered}
\end{equation}
This is a completely specified finite calculation: represent a
chain by its \(256\) edge bits, reduce each candidate by the
stored highest-bit pivots, and retain it if a new pivot remains.
One may retain the original candidate as the output basis vector
while storing its reduced pivot for subsequent elimination.
Then its provenance stays a literal commutator at each recurrence,
rather than an unspecified linear combination.

There is a separate augmentation-ideal calculation in the single
regular summand \(R=\mathbb F_2[P]\).  Set \(V_0=R\) and
\[
 V_{j+1}=(x-1)V_j+(y-1)V_j.
\]
Since \((gh-1)=(g-1)h+(h-1)\), including the inverse-generator
case, the augmentation ideal is the right ideal generated by
\(x-1,y-1\).  Multiplying by its two-sided powers proves
\(V_j=I^j\).  In the group basis the two maps send \(p\) to
\(xp+p\) and \(yp+p\).  Binary elimination starting from the
\(128\) standard basis vectors gives
\begin{equation}\label{eq-puncture-detector-augmentation-dimensions}
 \begin{gathered}
 \begin{array}{c|rrrrrrrrr}
 j&0&1&2&3&4&5&6&7&8\\ \hline
 \dim I^j&128&127&125&121&115&107&97&85&71
 \end{array}\\[4pt]
 \begin{array}{c|rrrrrrrrr}
 j&9&10&11&12&13&14&15&16&17\\ \hline
 \dim I^j&57&43&31&21&13&7&3&1&0 .
 \end{array}
 \end{gathered}
\end{equation}
This calculation uses neither the preceding lower-central basis
nor its recurrence.  It verifies \(I^{17}=0\) independently;
the already proved path-filtration identity then again gives
\(\Gamma_{18}\Delta\subset K\).

For a direct word certificate, start with
\(C_4=[[[X,Y]_+,X]_+,X]_+\), and append the thirteen letters
\[
 \mathrm{XXYXYXYYYYYYY}
\]
by the rule \(C\mapsto[C,Z]_+\).  It gives the left-normed
seventeen-letter word with the following path image:
\begin{equation}\label{eq-puncture-detector-positive-word-certificate}
 \mathrm{XYXXXXYXYXYYYYYYY}\ \longmapsto
 \left(\sum_{p\in P}e_{p,x},\,1\right).
\end{equation}
This can be checked without a commutator routine: repeatedly
replace a free word \(w\) by \(wZw^{-1}Z^{-1}\), without free
reduction.  Its length obeys \(L_{n+1}=2L_n+2\), \(L_2=4\),
so the resulting word has \(196606\) letters.  Trace those
letters in the covering graph, adding the traversed edge
modulo two; for an inverse letter add the positively oriented
edge beginning at the new endpoint.  The endpoint is one,
all \(128\) first-generator edges occur with odd parity, and
all second-generator edges occur with even parity.  This is
\eqref{eq-puncture-detector-positive-word-certificate}, a
nonzero central cycle.  Thus both finite certificates confirm
\(\Gamma_{17}Q\ne1\) and \(\Gamma_{18}Q=1\), consistently with
the symbolic proof.

If the swap action in the endpoint multiplication is removed,
the same expanded path has zero chain.  Likewise the endpoint
of the actual nonzero word is already one in the class-three
endpoint quotient.  These checks show why the full path kernel,
rather than only its endpoint quotient, is needed for this
certificate.  The exact class of \(Q\) does not assert that the
constructed arithmetic pair first fails at this stage.

\paragraph{Recovering the actual quartic twist from the eighth class.}
Suppose a section of \(\Pi_U/K\) satisfied all the forbidden
conditions.  Its class of \(1-t\) modulo two is trivial, because
\([4a_h^2]_2=1\).  The fiber of the double cover therefore has a
\(G_\Q\)-fixed point.  After one global geometric conjugation the
section lies in \(\Pi_V/K\).

Let \(C_h\in\Q^\times/\Q^{\times4}\) be its Kummer class of \(T-h\).
The identity \(1-t=4(T-h)^2\), interpreted on the displayed
quotients, gives
\[
                    C_h^2=[a_h^2]_8.
\]
The kernel of squaring
\(\Q^\times/\Q^{\times4}\to\Q^\times/\Q^{\times8}\)
is exactly \(\{[1]_4,[-1]_4\}\): if \(z^2=w^8\), then
\(z=\pm w^4\).  Hence \(C_h=[\pm a_h]_4\).
The single global deck involution changes \(C_h\) by \([-1]_4\);
choose its orientation so that \(C_h=[a_h]_4\).

At a finite prime the local quotient section, after lifting the
geometric conjugator as in Lemma~\ref{lem-puncture-hd-c3-section-evaluation},
is the image of an actual point on the double cover above \(x_p\).
Its center is either \(T_p\) or \(1-T_p\).
Their \(T-h\) values differ by \(-1\).
For every odd prime \(p\not\equiv1\pmod8\), \(-1\) is not a fourth
power in \(\Q_p\).  Since the chosen global \(C_h\) localizes to
\([a_h]_4=[T_p-h]_4\), the orientation at such a prime is forced:
its center is \(T_p\).

Let \(C_0,C_1\) be the other two global fourth Kummer classes of this
lift.  At all such primes they equal \([a_0]_4,[a_1]_4\).
For any rational representatives of \(C_0/[a_0]_4\) and
\(C_1/[a_1]_4\), Lemma~\ref{lem-puncture-hd-c3-fourth-recognition} gives global
fourth-power membership.  Thus all three global old fourth classes
are exactly those of the harmonic twist \(C\).

The \(\mu_4^3\)-torsor defining that actual twist consequently has a
global fixed point over the section.  After a further geometric
conjugation the section lies in \(\pi_1(C)/K\), where \(C\) now
denotes the affine quartic curve and its geometric group is \(H\).
At each finite place, Lemma~\ref{lem-puncture-hd-c3-section-evaluation} lifts the
full local ordinary point section to an actual point on this quartic
twist.  Where both double-cover orientations are possible, either
lift is on this same twist.  Its Brauer evaluation is still the
constant one proved in Proposition~\ref{prop-puncture-harmonic-twist};
no unjustified simultaneous choice of the orientation at all primes
is needed.

Apply Lemma~\ref{lem-puncture-hd-c3-homology-surjection} to
\(\alpha=(T-c,d)\) on this affine curve.  Every finite local
evaluation is zero except the value \(1/2\) at two.
The real image lifts through both finite covers to an ordinary or
cuspidal real image.  Moreover \(\alpha|_{C_\R}=0\), since \(d>0\).
Lemma~\ref{lem-puncture-hd-c3-section-evaluation} therefore contradicts global
Brauer reciprocity.  The forbidden finite-quotient section does not
exist.

\paragraph{Full sections and the scope of the conclusion.}
A full Selmer section with complete pair \((A,B)\) has at every
finite prime the ordinary local center \(x_p\).
Indeed local Kummer injectivity proves uniqueness for ordinary
points.  At the cusp \(0\) the second coordinate is \(1\), at \(1\)
the first is \(1\), and at infinity the ratio of the two coordinates
is \(-1\); none equals the pair of an ordinary point of \(U\).
These assertions follow by specializing the regular units
\(1-t\), \(t\), and \((1-t)/t\) at the three respective cusps.
Its eighth class is
\[
                         [B]_8=[4a_h^2]_8,
\]
because \([A_h]_4=[a_h]_4\).
The real Selmer condition gives an ordinary or cuspidal real section.
Projection to \(\Pi_U/K\) would therefore satisfy every condition just
excluded.  This proves the full Selmer assertion.
The already proved inclusions \(\Delta'''\subset K\) and
\(\Gamma_{18}\Delta\subset K\) give the same exclusion for locally
matching sections of those arithmetic quotients.
Every argument has used the particular harmonic triple and its
particular fixed local images.  No assertion about all
infinite-support pairs is made or required.
\end{proof}

\section{Gaussian invariant lines and two complete descent proofs}
\begin{proposition}[An invariant line over the Gaussian field]
\leavevmode\clubpenalty=10000\relax\label{prop-legendre-gaussian-line}\ignorespaces
Let \(s\) be a Selmer section of
\(U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\).
If \(\bar\rho_{s,5}|_{G_{\mathbb Q(i)}}\) has an invariant line,
then \(s\) is a rational-point section or a full cuspidal section.
In particular, every noncuspidal Selmer section with a rational
Tate-system realization by an elliptic curve \(E/\mathbb Q\)
with \(j(E)=1728\) is a rational-point section.
This applies, in particular, to ordered integral realizations at
the harmonic Legendre parameters \(-1,1/2,2\).
\end{proposition} \sourcecredit{The inputs are \citet[proof of Theorem~3, p.~8]{c3-NajmanCubic2012}; \citet[\S3, pp.~7--9]{c3-NajmanPrime2015}; \citet{c3-LMFDBGaussian2026}; \citet[Theorem~A and the modularity equivalences, pp.~1--3]{ser-BCDT2001}; \citet[Chapter~IV, Theorem~9.4, p.~150]{sel-MilneEC2}; \citet[Theorem~1 and its assembly from Theorems~2--5,
pp.~4--5]{murm-Kolyvagin1990}; \citet[Corollary~6.2 and its preceding argument]{sel-Stoll2007}; \citet{fer-StollErrata2017}; \citet[proof of Theorem~3, \(X_0(20)\) case, p.~8]{c3-NajmanCubic2012}; \citet[arXiv v1, main theorem, p.~3,
second table and proof, p.~5]{c2lp-KanekoSakai2013}; \citet[Theorem~1, pp.~4--5]{murm-Kolyvagin1990}; \citet[Theorem~A]{ser-BCDT2001}; \citet[Corollary~6.2]{sel-Stoll2007}; \citet[Proposition~8.5 and Theorem~8.6]{sel-Stoll2007}.} \begin{proof} Put \(K=\mathbb Q(i)\). We first identify the actual finite cover on
which the assumed line gives a lift. We then prove the required
arithmetic finiteness over \(K\), including the descent obstruction.

\emph{The six-sheeted cover and its rational model.}

Let \(\mathcal E/U\) be the Legendre family, with its ordered independent
points \(A,B\) of order two. Let \(W/U\) parametrize cyclic subgroups
\(C\subset\mathcal E[5]\) of order five. It is finite étale of degree six.
The geometric monodromy \(\operatorname{SL}_2(\mathbb F_5)\)
of Proposition~\ref{prop-legendre-modular-covers}
acts transitively on its six lines, so \(W\) is geometrically connected.
Its smooth projective compactification is \(X_0(20)\), over \(\mathbb Q\),
as the following moduli construction verifies, including the field of
definition.

From \((E,A,B,C)\), take the quotient
\(q:E\longrightarrow E'=E/\langle A\rangle\), with dual \(\widehat q\).
The subgroup \(D_4=\widehat q^{-1}(\langle B\rangle)\) has order four.
If \(\widehat q(R)=B\), then \(2R=q(B)\ne0\); hence \(R\) has order four
and \(D_4=\langle R\rangle\). Thus
\(D_{20}=D_4+q(C)\) is cyclic of order twenty. Conversely, from
\((E',D_{20})\), take its characteristic subgroups \(D_4,D_5\), set
\(q':E'\longrightarrow E=E'/D_4[2]\), let \(A\) be the nonzero point of
\(\ker\widehat q'\), and let \(B\) be the nonzero point of \(q'(D_4)\).
These points are independent: if \(B=A\) and \(R\) generates \(D_4\),
then \(2R=\widehat q'q'(R)=\widehat q'(A)=0\), a contradiction.
Set \(C=q'(D_5)\). The two constructions are inverse: the intervening
compositions are multiplication by two, which preserves \(D_5\),
and the cyclic subgroup \(D_4\) is recovered as the specified inverse
image under the dual isogeny. Every operation is defined over the
base field. Scalar quadratic twists do not change either projective
torsion lines or these coarse moduli data. The ordered independent
two-torsion marking leaves only the scalar automorphisms. Consequently
the construction identifies the indicated coarse curves over
\(\mathbb Q\), and extends uniquely to their smooth compactifications.

We use the explicit model
\[
 B:\quad y^2=(x+1)(x^2+4)=x^3+x^2+4x+4
 \qquad\text{for }X_0(20).
\]
This model appears in Najman's proof of Theorem~3, in the
\(X_0(20)\) case, where the model calculation is credited to Yang
\cite[proof of Theorem~3, p.~8]{c3-NajmanCubic2012}.
Najman also identifies the curve as \(20\mathrm a1\) and computes
its rank over \(K\) in \cite[\S3, pp.~7--9]{c3-NajmanPrime2015}.
We give an exact analytic nonvanishing argument, since the finiteness
of the descent obstruction is needed as well.

\emph{Two exact central-value bounds.}

The quadratic twist by \(-1\) is
\[
 B^-:\quad y^2=x^3-x^2+4x-4.
\]
The exact local data for \(B\) and \(B^-\), respectively the curves
\(20\mathrm a1\) and \(80\mathrm b1\), are as follows:
\[
\begin{array}{c|ccccc}
 &N&w_2&w_5&a_2&a_3\\ \hline
 B&20&-1&+1&0&-2\\
 B^-&80&-1&+1&0&+2
\end{array}
\]
The conductor and local-root-number entries are the exact entries
in the LMFDB records \(20.\mathrm a4\) and \(80.\mathrm b4\),
under ``Local data'' \cite{c3-LMFDBGaussian2026}; these records
give exactly the displayed equations. Both curves have additive reduction at two and
nonsplit multiplicative reduction at five. Their only bad primes
are two and five, as also follows from their discriminant
\(-6400\). The values of \(a_3\) can be checked directly: the two
curves have six and two points over \(\mathbb F_3\), respectively.
The archimedean root number is \(-1\), so each global root number
is \(+1\).

By modularity, each curve has a normalized weight-two newform
\(f(z)=\sum_{n\ge1}a_ne^{2\pi inz}\) of its indicated conductor.
This is the theorem of Breuil, Conrad, Diamond and Taylor
\cite[Theorem~A and the modularity equivalences, pp.~1--3]{ser-BCDT2001}. For every \(n\ge1\),
\[
 |a_n|\le d(n)\sqrt n\le2n.
\]
Indeed, at a good prime the two Frobenius roots have absolute value
\(\sqrt p\), by Hasse's theorem
\cite[Chapter~IV, Theorem~9.4, p.~150]{sel-MilneEC2}. The coefficient at \(p^r\) is a
sum of \(r+1\) products of absolute value \(p^{r/2}\). At a bad
prime the degree-one or trivial Euler factor gives the same bound.
Multiplicativity gives the first inequality, while pairing each
divisor below \(\sqrt n\) with its complementary divisor gives
\(d(n)\le2\sqrt n\).

Put \(q=\exp(-2\pi/\sqrt N)\). The Mellin integral and the positive
functional-equation sign give the exact, absolutely convergent
identity
\[
 L(B,1)=2\sum_{n\ge1}\frac{a_nq^n}{n},
\]
and the same formula for \(B^-\). To see the factor two explicitly,
write \(L(1)=2\pi\int_0^\infty f(iy)\,dy\), split the integral at
\(1/\sqrt N\), and substitute \(y=1/(Nt)\) in the first half.
For the positive root number,
\(f(i/(Nt))=Nt^2f(it)\), so the two halves are equal. Integrating
the exponentially convergent expansion in the second half proves
the displayed formula. The same coefficient bound gives
\[
 \left|2\sum_{n\ge4}\frac{a_nq^n}{n}\right|
 \le \frac{4q^4}{1-q}.
\]
For \(N=20\), we have \(0<q<1/3\). Hence
\[
 L(B,1)\ge2q-\frac43q^3-\frac{4q^4}{1-q}
 =2q\left(1-\frac23q^2-\frac{2q^3}{1-q}\right)>0,
\]
since the parenthesis is at least \(1-2/27-1/9=22/27\).
For \(N=80\), we have \(0<q<1/2\); the \(n=3\) term is positive,
and therefore
\[
 L(B^-,1)\ge2q-\frac{4q^4}{1-q}
 =2q\left(1-\frac{2q^3}{1-q}\right)\ge q>0.
\]
No floating-point approximation to an \(L\)-value is used here.
For completeness, the two elementary exponential bounds have
rational certificates. Since \(\pi>3\) and \(\sqrt{20}<5\), the
first exponent exceeds \(6/5\), whose exponential exceeds three
by the terms of degrees zero through three. Since
\(\pi>157/50\) and \(\sqrt{80}<9\), the second exponent exceeds
\(157/225\); the sum of its exponential series through degree
five exceeds two. All omitted terms are positive.

\emph{The descent input over the Gaussian field.}

Kolyvagin's analytic-rank-zero theorem now shows that
\(B(\mathbb Q)\), \(B^-(\mathbb Q)\),
\(\operatorname{Sha}(\mathbb Q,B)\) and \(\operatorname{Sha}(\mathbb Q,B^-)\) are finite.
We use \cite[Theorem~1 and its assembly from Theorems~2--5,
pp.~4--5]{murm-Kolyvagin1990}, with the modularity hypothesis
supplied above. We do not infer these conclusions
from numerical BSD data.

The Weil restriction \(R=\operatorname{Res}_{K/\mathbb Q}B_K\)
is isogenous over \(\mathbb Q\) to \(B\times B^-\).
Explicitly, after base change to \(K\), the two summands are the
plus and minus eigenspaces for the nontrivial automorphism of
\(K/\mathbb Q\). Addition and subtraction give maps in both
directions whose composites are multiplication by two.
The minus eigenspace is exactly the quadratic twist. Thus
\(R(\mathbb Q)\otimes\mathbb Q=0\), and the Mordell--Weil theorem
gives the finiteness of \(B(K)=R(\mathbb Q)\).

Finiteness of \(\operatorname{Sha}\) is unchanged by this isogeny. Here is the
finiteness point in that assertion. For an isogeny \(\varphi\)
of abelian varieties over a number field, the kernel of its
map on \(\operatorname{Sha}\) is a quotient of the \(\varphi\)-Selmer group.
That Selmer group is finite: its elements are cohomology classes
with finite coefficients, unramified outside the finite set
containing the bad places, the primes dividing the degree and
the ramification of the coefficient module. Such classes form
a finite set by the bounded-degree, bounded-ramification form
of Hermite--Minkowski. At good places outside this set the local
isogeny condition is unramified, because the isogeny extends
to an étale isogeny of abelian schemes. Applying this observation
to an isogeny \(R\longrightarrow B\times B^-\) shows that its
\(\operatorname{Sha}\) has finite kernel and finite image. Shapiro's lemma,
including the local Shapiro maps, identifies
\(\operatorname{Sha}(\mathbb Q,R)=\operatorname{Sha}(K,B)\). Hence \(\operatorname{Sha}(K,B)\) is finite.

Stoll's finite-abelian-descent theorem for abelian varieties now
gives
\[
 B(\mathbb A_K)_\bullet^{\mathrm{f\text{-}ab}}=B(K).
\]
We use \cite[Corollary~6.2 and its preceding argument]{sel-Stoll2007},
with \cite{fer-StollErrata2017}; the complex factors are omitted
from the modified adelic space. The errata preserve this abelian-variety
case, since \(B\) has its rational origin.
The hypotheses are the finite Mordell--Weil group just proved
and the vanishing of the divisible subgroup of \(\operatorname{Sha}(K,B)\),
which follows from the stronger finiteness just proved.

\emph{The lifted section and finite support.}

The assumed invariant line is a fixed point of the finite
\(G_K\)-set obtained by pulling \(W\) back through \(s|_{G_K}\).
Choosing it lifts that section to \(\pi_1(W_K)\). Lemma~\ref{lem-c3-hc-section-lifts} implies
that this lift is again Selmer, including at the boundary:
at an ordinary center the fixed sheet is rational locally;
at a cusp its stabilizer lies in the corresponding boundary
decomposition group. These assertions use full decomposition
groups, so do not discard a tangential Kummer parameter.
There are no real places of \(K\).

Map the lifted section to its proper compactification
\(B_K\). Its adelic centers survive every finite abelian descent.
One can check this assertion directly for the cofinal
multiplication covers: modulo each positive integer \(n\),
the compactified section supplies a class in
\(H^1(K,B[n])\) whose localizations are the Kummer classes of
those centers. Twisting the multiplication torsor by that class
therefore gives local lifts everywhere. Compatibility in \(n\)
comes from the single section. These multiplication covers are
cofinal for finite abelian descent on an abelian variety, as
in the proof of Stoll's Corollary~6.2. The displayed equality
therefore places every finite local center in the finite set
\(B(K)\).

Let \(\lambda:B\longrightarrow\mathbb P^1\) be the extended map
of the original cover, and let \(Z\) be the reduced finite
\(\mathbb Q\)-subscheme whose geometric points are
\(\lambda(B(K))\). This set is stable under
\(\operatorname{Gal}(K/\mathbb Q)\), since both maps are defined
over \(\mathbb Q\); hence \(Z\) is indeed defined over
\(\mathbb Q\). For every finite place \(p\), after choosing
\(w\mid p\), the original center \(t_p\in\mathbb P^1(\mathbb Q_p)\)
belongs to \(Z(K_w)\). Because its coordinates already lie in
\(\mathbb Q_p\) and the equations of \(Z\) are rational, it
belongs to \(Z(\mathbb Q_p)\). Lemma~\ref{lem-legendre-finite-support} applies,
in particular on a density-one set of places.
It concludes that \(s\) is the section of a point in
\(Z(\mathbb Q)\cap U\), or is a full cuspidal section at
\(Z(\mathbb Q)\setminus U\). This proves the first assertion.

\emph{The \(j=1728\) realization.}

Under the realization hypothesis in the proposition, let
\(E/\mathbb Q\) be the realizing elliptic curve and identify its
rational five-adic Tate module with that of \(s\).
An equation \(y^2=x^3+ax\) gives the endomorphism
\(\iota:(x,y)\mapsto(-x,iy)\) over \(K\), with
\(\iota^2=[-1]\). The polynomial \(T^2+1\) splits with distinct
roots over \(\mathbb Q_5\). Both roots occur on \(V_5E\):
otherwise \(\iota\) would be scalar with determinant \(-1\),
whereas its degree-one action preserves the Weil pairing and
has determinant one. Its two eigenlines are stable under
\(G_K\).

Let \(L\subset V_5E\) be the actual stable lattice transported
from the section. For either eigenline \(M\), the intersection
\(L\cap M\) is a saturated rank-one \(\mathbb Z_5\)-submodule
of \(L\): if \(5x\in M\), then \(x\in M\). Its reduction
therefore injects into \(L/5L\) as an invariant line.
This argument applies to the actual realization lattice even
when \(\iota\) does not preserve that lattice. The first assertion
applies to \(\bar\rho_{s,5}\). Noncuspidality leaves only the
rational-point conclusion, including the harmonic case stated
in the proposition.
\end{proof}

\begin{proof}[Alternative proof]
Put \(K=\mathbb Q(i)\).  This proof obtains the two nonzero central
values from positive eta products.  It first recognizes the lifted
section over \(K\), and then descends the point or cusp conclusion
by explicit Kummer coordinates.

\emph{The actual modular cover and its elliptic model.}

Let \(W/U\) be the cover parametrizing the cyclic order-five
subgroups of the Legendre family.  Its fibers have six elements.
The geometric image \(\operatorname{SL}_2(\mathbb F_5)\) in
Proposition~\ref{prop-legendre-modular-covers} acts transitively
on these elements, so \(W\) is geometrically connected.
Its compactification is \(X_0(20)\) over \(\mathbb Q\).
Indeed, for independent two-torsion points \(A_2,B_2\) on \(E\)
and a cyclic subgroup \(C_5\), take \(q:E\to E'=E/\langle A_2\rangle\).
The subgroup \(D_4=\widehat q^{-1}(\langle B_2\rangle)\) is cyclic:
if \(\widehat q(R)=B_2\), then \(2R=q(B_2)\ne0\).
Consequently \(D_4+q(C_5)\) is cyclic of order twenty.
Conversely, from \((E',D_{20})\), let \(D_4,D_5\) be its
characteristic subgroups and quotient \(E'\) by \(D_4[2]\).
The nonzero point \(A_2\) in the dual kernel and the nonzero point
\(B_2\) in the image of \(D_4\) are independent: their equality
would give \(2R=0\) for a generator \(R\) of \(D_4\).
The image of \(D_5\) supplies \(C_5\).  The dual-isogeny identities
show that these constructions are inverse; multiplication by two
preserves \(D_5\), and the inverse image under the dual recovers
\(D_4\).  All constructions are over the base field.  Scalar
quadratic twists leave the coarse subgroup data unchanged, and
the ordered two-torsion marking leaves only scalar automorphisms.
Thus the identification is over \(\mathbb Q\) and extends to the
smooth compactifications.

Use the model
\[
 B:\quad y^2=x^3+x^2+4x+4
\]
of \(X_0(20)\) from
\cite[proof of Theorem~3, \(X_0(20)\) case, p.~8]{c3-NajmanCubic2012},
where the model calculation is credited to Yang.
The curves used by Kaneko and Sakai are
\[
 A:\quad y^2=x^3+x^2-36x-140,\qquad
 A^-:\quad y^2=x^3-x^2-36x+140.
\]
Their identification with the required isogeny classes can be made
completely explicit.  The rational map \(B\to A\) is
\begin{equation}\label{eq-c3-gaussian-three-isogeny}
 (x,y)\longmapsto
 \left(x+\frac8x+\frac{16}{x^2},
       y\left(1-\frac8{x^2}-\frac{32}{x^3}\right)\right).
\end{equation}
Writing its first coordinate as \(F(x)\), direct substitution gives
\[
 (x^3+x^2+4x+4)\,F'(x)^2
       =F(x)^3+F(x)^2-36F(x)-140.
\]
The map therefore extends to a nonconstant morphism of the smooth
projective curves.  It carries the origin to the origin, so is an
isogeny.  The only poles of its first coordinate are the origin
and \((0,\pm2)\); its kernel has these three points and its degree
is three.  Twisting the rational isogeny by \(-1\) gives an isogeny
\(B^-\to A^-\).

The genus-one modular-quotient argument gives the same isogeny
identification.  The displayed model gives \(g(X_0(20))=1\), so
\(\dim S_2(\Gamma_0(20))=1\).  The normalized level-twenty form of
\(A\) spans that space; its Eichler--Shimura quotient is a
nonconstant quotient of the one-dimensional \(J_0(20)\), hence
an isogeny.  Formula~\eqref{eq-c3-gaussian-three-isogeny}
provides a direct rational verification of this bridge.

\emph{Positivity of the entire Mellin integrals.}

Kaneko and Sakai's main theorem and second table give the normalized
weight-two newforms of \(A\) and \(A^-\), of levels \(20\) and \(80\):
\begin{equation}\label{eq-legendre-gaussian-line-1}
\begin{split}
 f_{20}(\tau)&=\eta(2\tau)^2\eta(10\tau)^2,\\
 f_{80}(\tau)&=
 \frac{\eta(4\tau)^6\eta(20\tau)^6}
 {\eta(2\tau)^2\eta(8\tau)^2
  \eta(10\tau)^2\eta(40\tau)^2}.
\end{split}
\end{equation}
Here the exact source is \cite[arXiv v1, main theorem, p.~3,
second table and proof, p.~5]{c2lp-KanekoSakai2013}.
The source's \(N=5\) differential equation is also compatible
with the displayed model: putting
\[
 Q=\frac{625E_4(5\tau)-E_4(\tau)}{624},\qquad
 D=\eta(\tau)^4\eta(5\tau)^4,\qquad
 P=\frac{q\,dD/dq}{D},
\]
it is
\[
 (q\,dQ/dq-PQ)^2
 =Q^3-\frac{89}{13}DQ^2
       -\frac{3500}{169}D^2Q-\frac{125000}{2197}D^3.
\]
The change \(x=u+34/13\) in the associated cubic produces
\(v^2=u^3+u^2-36u-140\).

For \(\tau=iy\), with \(y>0\), the product
\[
 \eta(iy)=e^{-\pi y/12}
       \prod_{n\ge1}(1-e^{-2\pi ny})
\]
is strictly positive.  The product converges to a nonzero number,
since the sum of the positive quantities \(e^{-2\pi ny}\) is
finite.  Thus both expressions in
\eqref{eq-legendre-gaussian-line-1} are strictly positive on the
positive imaginary axis, including the quotient's denominator.
As cusp forms, they decay exponentially at infinity and satisfy
a bound \(O(y^{-2}e^{-c/y})\) at zero for some \(c>0\), obtained
from the Fourier expansion at that cusp.  The Mellin integrals
therefore converge at both ends and give
\begin{equation}\label{eq-legendre-gaussian-line-2}
\begin{split}
 L(A,1)&=2\pi\int_0^\infty f_{20}(iy)\,dy>0,\\
 L(A^-,1)&=2\pi\int_0^\infty f_{80}(iy)\,dy>0.
\end{split}
\end{equation}

The twist and normalization can also be checked directly at the
product level.  Put \(\Phi(z)=\prod_{n\ge1}(1-z^n)\).
Separating even and odd indices gives
\[
 \prod_{n\ge1}(1-(-1)^nz^n)
     =\frac{\Phi(z^2)^3}{\Phi(z)\Phi(z^4)}.
\]
Since \(f_{20}(q)=q\Phi(q^2)^2\Phi(q^{10})^2\), substitution of
\(iq\) and multiplication by \(-i\) gives precisely \(f_{80}(q)\).
Thus the odd coefficient at \(q^n\) is multiplied by
\((-1)^{(n-1)/2}\), the quadratic character of \(\mathbb Q(i)\);
the even coefficients vanish.  This also checks the initial
coefficient one in both normalized forms.

\emph{Finiteness after the field change.}

By \cite[Theorem~1, pp.~4--5]{murm-Kolyvagin1990},
the two nonzero central values imply that \(A(\mathbb Q)\),
\(A^-(\mathbb Q)\), \(\operatorname{Sha}(\mathbb Q,A)\) and
\(\operatorname{Sha}(\mathbb Q,A^-)\) are finite.
The modularity hypothesis is supplied by the displayed associated
newforms, or by \cite[Theorem~A]{ser-BCDT2001}.

Set \(R=\operatorname{Res}_{K/\mathbb Q}(A_K)\).
Let \(\theta:A^-_K\to A_K\) be
\(\theta(x,y)=(-x,iy)\).  For the nontrivial
\(\sigma\in\operatorname{Gal}(K/\mathbb Q)\), one has
\(\sigma\theta=-\theta\).  Over \(K\), define
\begin{equation}\label{eq-legendre-gaussian-line-3}
 A\times A^-\longrightarrow R,\qquad
 (P,Q)\longmapsto(P+\theta Q,P-\theta Q).
\end{equation}
The nontrivial automorphism swaps the two factors of
\(R_K=A_K\times A_K\), so this map is equivariant for descent.
It gives a \(\mathbb Q\)-isogeny.  Its reverse over \(K\) is
\[
 (S,T)\longmapsto(S+T,\theta^{-1}(S-T));
\]
both composites are multiplication by two.
Consequently \(R(\mathbb Q)\otimes\mathbb Q=0\), and
Mordell--Weil makes \(R(\mathbb Q)=A(K)\) finite.

The kernel on \(\operatorname{Sha}\) of either isogeny is killed
by two.  Such torsion is finite: it is a quotient of the finite
two-Selmer group.  For completeness, the finite-coefficient
Selmer classes are unramified outside a fixed finite set containing
the bad, degree and coefficient-ramification primes.  At the
remaining primes this follows by extending the isogeny to an
étale isogeny of abelian schemes.  Hermite--Minkowski, applied to
the corresponding extensions of bounded degree, gives finiteness.
The isogeny \(R\to A\times A^-\) thus has finite kernel and finite
image on \(\operatorname{Sha}\), so \(\operatorname{Sha}(\mathbb Q,R)\)
is finite.  Global and local Shapiro identify
\[
 \operatorname{Sha}(\mathbb Q,R)=\operatorname{Sha}(K,A).
\]
The degree-three isogeny \eqref{eq-c3-gaussian-three-isogeny},
with the same finite-Selmer argument for its kernel, gives
finiteness of \(B(K)\) and \(\operatorname{Sha}(K,B)\).

Stoll's theorem therefore gives
\[
 B(\mathbb A_K)_\bullet^{\mathrm{f\text{-}ab}}=B(K)
\]
by \cite[Corollary~6.2]{sel-Stoll2007} and
\cite{fer-StollErrata2017}.  Complex factors are omitted.
The errata preserve this case because the abelian variety has
its origin.  Finiteness of \(\operatorname{Sha}(K,B)\) supplies
the required vanishing of its divisible subgroup.

\emph{Recognition over \(K\) and descent of the section.}

The assumed invariant line is a fixed sheet of \(W_K/U_K\).
It therefore gives an actual section lift to \(W_K\).
Lemma~\ref{lem-c3-hc-section-lifts} preserves all local
point-or-cusp conditions, including the full boundary
decomposition groups.  Compactifying gives a section of \(B_K\).
For every \(n\), its class in \(H^1(K,B[n])\) restricts to the
Kummer classes of the local centers.  Twisting the multiplication
cover by this class supplies local lifts everywhere; these
covers are cofinal for the abelian variety.  The displayed
finite-descent equality places its finite local centers at a
single \(P\in B(K)\).

The extended map \(\overline W_K\to B_K\) is finite and nonconstant
(in fact it is the identified compactification), so the inverse
image of \(P\) is finite.  This is the finite-fiber argument of
\cite[Proposition~8.5 and Theorem~8.6]{sel-Stoll2007}, now applied
to the centers of the lifted section.
The curve \(W_K\) is hyperbolic, since
it is a finite étale cover of \(U_K\).
Lemma~\ref{lem-legendre-finite-support}, applied over \(K\), makes
the lifted section a point or a full cusp section.  Its image
\(s_K\) on \(U_K\) has the same property.

Suppose first that \(s_K=s_x\), with \(x\in U(K)\).
Its section class is \(\operatorname{Gal}(K/\mathbb Q)\)-invariant,
because it is the restriction of \(s\).  Pulling back the
\(t\)-Kummer coordinate gives
\[
 \kappa_K(x)=\kappa_K(\sigma x).
\]
The map \(K^\times\to\widehat{K^\times}\), with all power
coefficients, is injective.  Indeed, membership in every power
subgroup first forces every finite valuation to vanish.
All roots witnessing these power relations are then units too.
The unit group is finitely generated, and its intersection of
all power subgroups is trivial.  In the present Gaussian field
one can use directly
\(\mathbb Z[i]^\times=\{1,-1,i,-i\}\).
It follows that \(x=\sigma x\), hence \(x\in U(\mathbb Q)\).

The same all-coefficient Kummer map is injective over a finite
extension \(L/\mathbb Q_p\).  After the valuation is killed,
the element and all witnessing roots lie in \(\mathcal O_L^\times\).
Every finite quotient of this profinite unit group kills its
own-order power subgroup.  An element in all power subgroups
is therefore trivial in every finite quotient, and hence is one.

At a finite rational prime, restrict to a completion of \(K\).
If the original local center is an interior point, local
Kummer injectivity identifies it with \(x\).
If it is a cusp \(c\), use the unit
\[
 u_0=1-t,\qquad u_1=t,\qquad
 u_\infty=\frac{t}{t-1}.
\]
The corresponding \(u_c\) has order zero and value one at \(c\).
Its restriction to the entire cusp decomposition group is
therefore the trivial Kummer class: its unit specialization
is one and its inertia exponent is zero.
None of these three functions takes the value one on \(U\).
Such a cusp section cannot become \(s_x\), by local Kummer
injectivity.  Thus every finite local center downstairs is \(x\).
Lemma~\ref{lem-legendre-finite-support} gives \(s=s_x\).

If \(s_K\) is cuspidal instead, the same regular-value units
exclude every interior local center downstairs.
All finite local centers of \(s\) are supported on
\(\{0,1,\infty\}\).
The same finite-support lemma then makes \(s\) a full cuspidal
section.  This proves the invariant-line assertion.

\emph{The realized \(j=1728\) case.}

Write \(E:y^2=x^3+ax\), with \(a\in\mathbb Q^\times\).
The automorphism \(\iota(x,y)=(-x,iy)\) is defined over \(K\),
commutes with \(G_K\), and satisfies \(\iota^2=[-1]\).
Choose \(\alpha\in\mathbb Z_5\) with \(\alpha^2=-1\).
Both eigenvalues \(\alpha,-\alpha\) occur on \(V_5(E)\):
otherwise \(\iota\) would be scalar of determinant \(-1\),
whereas its degree-one action preserves the Weil pairing
and has determinant one.  The two eigenlines are \(G_K\)-stable.

On the genuine Tate lattice \(T_5(E)\), the integral idempotents
\[
 e_\pm=\frac{1\pm\iota/\alpha}{2}
\]
give \(G_K\)-stable rank-one summands.  Thus an ordered integral
realization transports an invariant residual line immediately.
For the rational Tate-system realization in the proposition,
let \(L\) be the actual transported stable lattice.
For either rational eigenline \(M\), the intersection \(L\cap M\)
is a rank-one lattice, because a sufficiently large power of
five moves a nonzero vector of \(M\) into \(L\).
It is saturated: if \(5z\in L\cap M\) and \(z\in L\), then
\(z\in M\).  Its reduction injects as a nonzero invariant line
in \(L/5L\).  The first assertion applies, and noncuspidality
leaves the rational-point conclusion.

For the harmonic parameters this automorphism is explicit.
The identity
\[
 j(E_t)-1728
 =\frac{64(t+1)^2(t-2)^2(2t-1)^2}{t^2(t-1)^2}
\]
shows that they are exactly the Legendre parameters with \(j=1728\).
The parameter \(-1\) gives \(y^2=x^3-x\); translating \(x\) by
one for parameter \(2\) gives the same equation; translating
by \(1/2\) for parameter \(1/2\) gives \(y^2=x^3-x/4\).
All are covered by the preceding argument.
\end{proof}

\subsection{Real components and the period-lattice norm}
\label{sec-sel-real-elliptic-norm}
Grothendieck distinguishes two integral gluings of the real and imaginary
period directions in cote~67. They give different real components and
different torsor groups, although conjugation has the same two rational
eigenvalues in both cases
\cite[cote~67, scans~91, 93, 99--101 (archive sheets~93, 95, 101--103)]{GrothCote67}.
The general identity between the complex norm image and the real identity
component is due to the classical theory of real abelian varieties; see
\citet[Propositions~1.1 and~1.3, Corollary~1.4, pp.~157--158]{c3-GrossHarris1981}.
The following marked calculation specifies the maps in these formulas,
so that the lattice norm quotient and the component boundary map remain
distinct when imposing a real local condition.

\begin{proposition}[The two real period lattices]
\leavevmode\clubpenalty=10000\relax\label{prop-c3-real-elliptic-norm-lattice}\ignorespaces
Let $E/\mathbb R$ be an elliptic curve and write its complex Lie group
as $V/\Lambda$. There is a basis $u,v$ of its period lattice and
$a\in\{0,1\}$ for which conjugation satisfies
\[
 \sigma u=u,\qquad \sigma v=au-v.
\]
With $N=1+\sigma$ and $\Lambda^\pm$ the two eigensublattices,
\[
 \begin{aligned}
 N E(\mathbb C)&=E(\mathbb R)^0,\\
 \pi_0(E(\mathbb R))&\simeq
 H^1(\langle\sigma\rangle,\Lambda)
   =\Lambda^-/(\sigma-1)\Lambda,\\
 H^1(\mathbb R,E)&\simeq\Lambda^+/N\Lambda
   =\mathbb Zu/(2\mathbb Z+a\mathbb Z)u.
 \end{aligned}
\]
Both finite groups have order two when $a=0$ and are trivial when $a=1$.
Thus $E(\mathbb R)$ consists of two circles in the first case and one
in the second. In the first case the unique nontrivial real torsor class
is represented by the cocycle $u/2+\Lambda$ and has no real point;
in the second every real torsor is trivial.
\end{proposition} \sourcecredit{The inputs are \citet[Chapter~III, Proposition~3.7, Corollary~3.9, Theorem~3.10 and
Remark~3.11, pp.~95--97]{sel-MilneEC2}; \citet[Corollary~1.4(1), p.~158]{c3-GrossHarris1981}.} \begin{proof} A primitive invariant period determines the integral conjugation matrix;
fixed vectors modulo the lattice compute the components, and lifting a
cocycle to $V$ computes the torsor group.
We use complex uniformization in
\citet[Chapter~III, Proposition~3.7, Corollary~3.9, Theorem~3.10 and
Remark~3.11, pp.~95--97]{sel-MilneEC2}.
Choosing the differential over $\mathbb R$ makes the period integral
equivariant for conjugation, so the exact sequence
$0\to\Lambda\to V\to E(\mathbb C)\to0$ is equivariant.
The antilinear involution on $V$ has one positive and one negative real
direction. Its integral matrix on $\Lambda$ therefore has rank-one
rational eigenspaces. The subgroup $\Lambda^+$ is primitive: if a
nonzero integer multiple of a lattice vector is fixed, torsion-freeness
makes that vector fixed. Its generator $u$ extends to a basis $u,v$.
The quotient has eigenvalue $-1$, so $\sigma v=bu-v$ for an integer $b$.
Replacing $v$ by $v+ku$ changes $b$ to $b+2k$, giving $a=0$ or $1$.
Now
\[
 N(mu+nv)=(2m+an)u,
\]
which proves the invariant-lattice norm formula.

For $z=xu+yv$ with real $x,y$, its torus class is fixed exactly when
$ay\in\mathbb Z$ and $2y\in\mathbb Z$.
Modulo $\mathbb Z$ in the $y$ coordinate these give respectively
$y=0,1/2$ when $a=0$ and only $y=0$ when $a=1$.
Each fiber is a circle parametrized by $x$ modulo $\mathbb Z$;
the fibers are disjoint and are the connected components.
Moreover $Nz=(2x+ay)u$, so the norm image is exactly the identity circle.
The component boundary sends $z+\Lambda$ to
$\sigma z-z$ modulo $(\sigma-1)\Lambda$.
It is onto because $z=-\lambda/2$ lifts any $\lambda\in\Lambda^-$;
its kernel consists precisely of classes having a fixed lift, namely
that identity circle. For $a=0$ its numerator and denominator are
$\mathbb Zv$ and $2\mathbb Zv$; for $a=1$ both are generated by $u-2v$.
This proves the component formula with its natural map.

A cocycle in $H^1(\langle\sigma\rangle,E(\mathbb C))$ is a point $P$
with $P+\sigma P=0$. Lifting it to $w\in V$ gives
$\lambda=Nw\in\Lambda^+$.
Changing $w$ by $\mu\in\Lambda$ changes $\lambda$ by $N\mu$;
adding a coboundary $(\sigma-1)Q$ to $P$ does not change that quotient
class, since $N(\sigma-1)=0$ on a lift of $Q$.
The resulting map to $\Lambda^+/N\Lambda$ is onto: lift a given
$\lambda\in\Lambda^+$ by $w=\lambda/2$.
If its value is zero, write $Nw=N\mu$ with $\mu\in\Lambda$.
Then $w'=w-\mu$ is anti-invariant and
$(\sigma-1)(-w'/2)=w'$, so the original cocycle is a coboundary.
This proves the torsor formula and its explicit nonzero representative.
The Galois-descent interpretation of this cohomology group as real
torsors is the one recalled in
\citet[Corollary~1.4(1), p.~158]{c3-GrossHarris1981}.
A real point trivializes a torsor by translation, while the trivial
torsor has its real identity; the assertions about real points follow.
\end{proof}

\smallskip\noindent\emph{The gluing description.}
Grothendieck's lattice construction gives a second route to the two
integral matrices \cite[cote~67, scan~91 (archive sheet~93)]{GrothCote67}.
For a finite free lattice $M$ with involution, put $P=M^+$ and $Q=M^-$.
Since $2x=(1+\sigma)x+(1-\sigma)x$,
\[
 P\oplus Q\subseteq M\subseteq\tfrac12P\oplus\tfrac12Q.
\]
The map
\[
 M/(P\oplus Q)\longrightarrow P/2P\oplus Q/2Q,
 \qquad x\longmapsto
 ((1+\sigma)x,(1-\sigma)x)\bmod(2P\oplus2Q)
\]
is injective: vanishing gives $2x=2p+2q$.
Each projection of its image is injective as well; for example,
$(1+\sigma)x=2p$ implies $x-p\in Q$.
Its image is therefore the graph of an isomorphism
$\phi:P'\to Q'$ between subspaces of $P/2P$ and $Q/2Q$.
Conversely the inverse image of any such graph in
$\tfrac12P\oplus\tfrac12Q$ is an involution-stable lattice with
eigensublattices exactly $P,Q$:
stability uses $-q\equiv q\pmod{2Q}$, and exactness of the
eigensublattices follows from injectivity of both graph projections.
These two constructions are inverse.
In rank one, with generators $p,q$, the graphs are zero and the unique
nonzero graph over $\mathbb F_2$, giving
\[
 M_0=\mathbb Zp\oplus\mathbb Zq,
 \qquad M_1=\mathbb Zp+\mathbb Z\frac{p+q}{2}.
\]
The bases $(p,q)$ and $(p,(p+q)/2)$ give respectively
$\sigma v=-v$ and $\sigma v=u-v$.
In particular $Nv$ is zero in the split basis but equals $u$ in the
glued basis. Diagonalizing only over $\mathbb Q$ loses exactly this
integral distinction.

\providecommand{\eps}{\varepsilon}
\providecommand{\sgn}{\operatorname{sgn}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Rea}{\operatorname{Re}}
\providecommand{\symb}[3]{\left(\frac{#1}{#2}\right)_{#3}}
\providecommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\chapter[Frobenius traces in CM twist families]{Frobenius traces on prime lines in complex multiplication twist families}
\label{ch:murmurations}
\begin{readerhead}
\rhitem{The question.}
How does the average trace of Frobenius vary with the prime?
He, Lee, Oliver and Pozdnyakov
\cite[(1.1) and Example~1]{murm-HLOP} fixed an interval of conductors
and a rank. At the $n$th prime they averaged $a_{p_n}(E)$ over the
isogeny classes in that group. Their plots for ranks zero and two
differ even in the same interval.
Here the families are the twists $E_D\colon y^2=x^3-Dx$ and
$C_D\colon x^3+y^3=D$ of
Chapters~\tref{ch:ser-selmer} to~\tref{ch:further-cubic-families}.
They enter the study of sections through covers of the thrice-punctured
line. In the limit problem we weight a trace by the root number and
vary the prime with the conductor, keeping $p/N$ in a prescribed
window. The last experiment groups the curves by rank instead.

\rhitem{What it proves.}
For $D\equiv2,3\pmod4$, positive odd $m$ and $t\ge0$, a prime
$p=m^2D^2+t^2>2$ gives the exact trace
$S(D)(-1)^{(m-1)/2}2m|D|$ (Theorem~\tref{thm-murm-quartic}).
Theorem~\tref{thm-murm-cubicfull} gives the cubic analogue.
Theorem~\tref{thm-murm-root} gives the root numbers and
Proposition~\tref{prop-murm-sourcecorrection} explains the local
factor in the product formula. On the first lines the densities have
inverse square-root singularities at $1/64$ and $1/36$
(Theorems~\tref{thm-murm-linedensity} and~\tref{thm-murm-cubicdensity}).
Further directions give smaller thresholds. The signed sum has an
explicit mean (Theorem~\tref{thm-murm-directionmean}).
For $293$ curves of rank zero and $132$ of rank two the difference
of the pooled means, averaged over octaves with specified weights,
rounds to $-5.4$ (Proposition~\tref{prop-murm-finiterank}).

\rhitem{What it rests on.}
Rubin and Silverberg's trace formulas \cite{murm-RS}, reciprocity
\cite{murm-Cox} and the root-number calculations of Rizzo,
Halberstadt, V\'arilly-Alvarado and Diao
\cite{murm-Rizzo,murm-Halberstadt,murm-VA,murm-Diao} fix the signs.
Mitsui \cite{IIIBMitsui} and Kai \cite{murm-Kai} supply the
prime counts for fixed lines. The exponential cutoff uses the
finite-order result of Chapter~\tref{ch:analytic-base}.
The power saving for the larger selection in
Theorem~\tref{thm-murm-powercutoff} uses Hu's preprint
\cite[Theorem~1.2]{murm-Hu} for all angular characters.
Proposition~\tref{prop-murm-poissongauss} expresses the remaining
problem in terms of Gauss sums. The partial estimates use
Heath-Brown, Heath-Brown and Patterson, Patterson, Dunn and
Radziwi\l\l\ \cite{murm-HB,murm-HBP,murm-Patterson,murm-DR},
David, Devin, Fazzari and Waxman \cite{murm-DDFW} and David, Dunn,
Hamieh and Lin \cite{murm-DDHL}.

\rhitem{What stays open.}
Question~\tref{q-murm-complement}: do the primes outside the selected sets contribute nothing in the limit, so
that the full average is the sum computed here? Proposition~\tref{prop-murm-complement-equivalence} states the
exact estimate that is missing.
\end{readerhead}

\noindent\emph{Methods:} complex multiplication and power reciprocity;
local root-number tables and Tate's algorithm; M\"obius inversion and
prime-element counting; Mellin inversion, Poisson summation, metaplectic
Gauss series and the Vaughan identity.

This chapter connects the arithmetic twist families of the Selmer and Ogg
chapters to a conductor-scaled trace statistic. The argument follows the treatment
in \cite{IIIBCMTraces}, including the complementary sums and the
finite experiment. The estimates for the selected directions also
use \cite[\S\S6--12]{IIIBCMProfiles}. The starting points
are the CM trace formulas of Rubin--Silverberg
\cite[Theorems 5.6--5.7, pp.~13--14]{murm-RS},
the reciprocity laws of Cox
\cite[Theorems 4.12, 4.21 and 4.23(i), pp.~79, 82--83]{murm-Cox},
and Mitsui's theorem \cite[(4.1)]{IIIBMitsui} in Kai's formulation
\cite[Theorems 1.2.1 and 3.1.1]{murm-Kai}.
For cubic Gauss series, Heath--Brown's mean square and large sieve
\cite[Theorem 2; Section 3, Lemma 3]{murm-HB}, with the
local functional-equation family of Patterson
\cite[Proposition 5.1, Corollary 5.2 and Theorem 6.1, pp.~141--143]{murm-Patterson},
provide the analytic inputs. For quartic series the corresponding
inputs are David--Devin--Fazzari--Waxman
\cite[Proposition 8.3, pp.~41--45]{murm-DDFW} and
David--Dunn--Hamieh--Lin
\cite[Sections 4 and 7--9, especially Propositions 8.2 and 9.5]{murm-DDHL}.
The proofs below preserve their numerator, ramification and angular
parameters. The arithmetic restriction to rational twisting parameters matters
in passing from these estimates to a sum over directions.

The selected-prime distribution is proved first. Its equality with the
full-prime limit is the precise open Question~\ref{q-murm-complement}.
The finite rank statistic at the end has a separate, complete rank
partition and exact trace certificate.

\paragraph{Route through the proof.}
\begin{enumerate}
\item The Rubin--Silverberg formulas and power reciprocity express each
trace in terms of one primary Gaussian or Eisenstein prime. The finite
unit calculations then determine the trace on each selected line.
\item The local epsilon factors and Tate's algorithm determine the root
weights and conductor ratios. Their small-prime residues fix the scaled
thresholds and the signs of the vertex terms.
\item M\"obius inversion imposes squarefreeness on the rational coordinate.
Prime-element counting in the resulting residue strips gives each line
density with its local factors and geometric Jacobian.
\item Signed index cancellation makes the directional sums converge.
Mellin inversion computes their mean and localized profiles; determinant
separation and the stated angular zero-free theorem permit a growing
union with a power-saving error.
\item Rational Poisson summation identifies the complementary sum.
The cubic and quartic Gauss-series estimates settle the stated frequency
and content ranges. The exact rank experiment is proved separately by
descent, rational Mellin intervals and a complete prime recount.
\end{enumerate}

\section{The selected primes}
At a split prime the trace of a complex multiplication (CM) elliptic curve depends on the prime of the CM field above it and on a residue character. Along the lines considered here, reciprocity determines that character from a small residue class. Varying the twist then permits an asymptotic at the scale of the conductor.

Theorem~\ref{thm-murm-linedensity} gives the first quartic threshold $1/64$. Theorem~\ref{thm-murm-cubicdensity} gives $1/36$ in all six cubic unit classes. Primitive power directions add thresholds below both. Their cumulative trace weights have infinite variation on every interval, yet smoothing isolates the contribution at each threshold (Theorem~\ref{thm-murm-directionthreshold}). Theorem~\ref{thm-murm-powercutoff} realizes their sum with a polynomially growing cutoff and a power-saving error. The complete prime average also counts primes outside that set. Section~\ref{sec-murm-average} derives the remaining bilinear sum and proves cancellation in several ranges.

The first two theorems of \cite{murm-WB} give the elementary
prime-line identities. Claude Fable~5.2 (Anthropic, effort max)
found the quartic identity numerically. Claude Opus~5.5
(Anthropic, effort max) proved the identities.
Here reciprocity removes the power-free restriction on the exact trace identities. The squarefree condition enters through the conductor and averaging measure. Centering the cubic norm at its vertex gives its precise signed trace and leads to the density. The bounded census in Theorem~\ref{thm-selmer-bounded-censuses} and Table~\ref{tab-selmer-quartic132} supplies the points used to certify the rank-two part of
the finite experiment in Proposition~\ref{prop-murm-finiterank}. The density theorems use a root-number weight independently of that partition.

Write
\[
 E_D:y^2=x^3-Dx,\qquad C_D:x^3+y^3=D,
\]
where $D$ is a nonzero integer. At a prime of good reduction put
$a_p(E)=p+1-\#E(\F_p)$; $w(E)\in\{\pm1\}$ denotes the global root number. Let
\[
 S(D)=\sgn(-D)\begin{cases}-1&D\equiv1,3,11,13\pmod{16},\\1&\text{otherwise},\end{cases}
\]
and, when $D\equiv1\pmod4$, let $\kappa(D)=1$ for $D\equiv1,5\pmod{16}$ and $\kappa(D)=-1$ for $D\equiv9,13\pmod{16}$.

\begin{theorem}[Quartic trace lines]\leavevmode\clubpenalty=10000\relax\label{thm-murm-quartic}\ignorespaces
Let $m\geq1$ be an odd integer and $t\geq0$ an integer, and require every prime $p$ below to satisfy $p>2$.
\begin{enumerate}
\item If $D\equiv2,3\pmod4$ and $p=m^2D^2+t^2$ is prime, then
\[
 a_p(E_D)=S(D)(-1)^{(m-1)/2}\,2m|D|.
\]
\item If $D\equiv1\pmod4$, $t$ is odd and $p=(m^2D^2+t^2)/2$ is prime, then
\[
 a_p(E_D)=S(D)(-1)^{(m-1)/2}m|D|+
 \kappa(D)(-1)^{(t-1)/2}t.
\]
\item If $D\equiv1\pmod4$ and $p=m^2D^2+t^2$ is prime, then $t$ is even and
\[
 a_p(E_D)=S(D)\kappa(D)(-1)^{(m-1)/2+t/2}\,2m|D|.
\]
\end{enumerate}
For the first prime form, if instead $m$ is even, or if $v_2(D)\geq2$, then $a_p(E_D)\in\{2t,-2t\}$. No squarefreeness hypothesis is needed for these trace identities.
\end{theorem}

\begin{theorem}[Root numbers]\leavevmode\clubpenalty=10000\relax\label{thm-murm-root}\ignorespaces
If $D$ is fourth-power free and $v_2(D)\leq1$, then
\[
 w(E_D)=S(D)\prod_{\substack{\ell\text{ odd prime}\\v_\ell(D)=2}}
 \leg{-1}{\ell}.
\]
For squarefree $D>0$ prime to $3$,
\[
 w(C_D)=\begin{cases}+1&D\equiv1,2,5\pmod9,\\-1&D\equiv4,7,8\pmod9.\end{cases}
\]
In particular, $w(E_D)=S(D)$ for squarefree $D$; square factors cannot be ignored in the general quartic formula.
\end{theorem}

\begin{theorem}[Cubic traces at the vertices]\leavevmode\clubpenalty=10000\relax\label{thm-murm-cubicvertex}\ignorespaces
Suppose $D>0$ is squarefree, $3\nmid Dm$, $m\geq1$ and $b$ are integers, and $A=mD$.
\begin{enumerate}
\item If $D\equiv1,4,5,8\pmod9$, $A+b\not\equiv0\pmod3$, and $p=A^2-Ab+b^2>3$ is prime, then
\[
 w(C_D)a_p(C_D)=\leg m3\frac{3A}{2}+\eps\left(b-\frac A2\right)
 \quad\text{for an explicitly determined }\eps\in\{\pm1\}.
\]
\item If $D\equiv2,7\pmod9$, $A+b\equiv0\pmod3$, and $p=(A^2-Ab+b^2)/3>3$ is prime, then
\[
 w(C_D)a_p(C_D)=\leg m3 A.
\]
\end{enumerate}
The full, unweighted formulas, including all residue classes, are given in Theorem~\ref{thm-murm-cubicfull}.
\end{theorem}
In the first case the conductor is $27D^2$, and in the second it is $9D^2$. Both norm forms have their minimum, as a function of the real variable $b$, at $b=A/2$; the corresponding value of $p/N$ is $m^2/36$. This locates an arithmetic source of the observed peaks. It is not a theorem that all other primes cancel.

For a small example, $13=3^2+2^2$ gives $a_{13}(E_3)=6$. Its affine points over $\F_{13}$ are
\[
 (0,0),\quad(4,0),\quad(9,0),\quad(6,\pm4),\quad(7,\pm6);
\]
the point at infinity makes eight. In the cubic family, $13=(2^2-2\cdot7+7^2)/3$ gives $a_{13}(C_2)=2$. Its nine affine points are the pairs in $\{1,3,9\}^2$, and it has three points at infinity, making twelve. These examples also fix the trace convention.

\begin{theorem}[Mean of the quadratic prime-value local factors]\leavevmode\clubpenalty=10000\relax\label{thm-murm-mean}\ignorespaces
For $A\geq1$ let $\nu_A(\ell)$ be the number of roots of $T^2+A^2$ in $\F_\ell$, and put $\chi=\chi_{-4}$. Define
\[
 C_A=\prod_\ell\frac{1-\nu_A(\ell)/\ell}{1-1/\ell},\qquad
 B=\frac4\pi\prod_{\ell>2}\left(1-\frac{\chi(\ell)}{(\ell^2-1)(\ell-\chi(\ell))}\right).
\]
The first product is taken over increasing primes; the second is absolutely convergent. Then
\[
 C_A=C_1\prod_{\substack{\ell>2\\\ell\mid A}}\frac{\ell-1}{\ell-1-\chi(\ell)}.
\]
For each fixed $m\geq1$,
\[
 \lim_{X\to\infty}\frac{\sum_{D\leq X}\mu^2(D)C_{mD}}
 {\sum_{D\leq X}\mu^2(D)}
 =B\prod_{\substack{\ell>2\\\ell\mid m}}
 \frac{\ell^2-1}{\ell^2-1-\chi(\ell)\ell}.
\]
Here $D$ ranges over positive integers and $\mu$ is the M\"obius function. This statement concerns local factors and neither assumes nor proves the Bateman--Horn conjecture.
\end{theorem}

There is also an unconditional density theorem for a selected trace line. Its measure must be specified: the following result uses a smooth twist interval, a smooth bin in $p/N$, and logarithmic weights on primes. Set
\[
 B_m=B\prod_{\substack{\ell>2\\\ell\mid m}}
 \frac{\ell^2-1}{\ell^2-1-\chi(\ell)\ell}.
\]
\begin{theorem}[Density of a distinguished Gaussian line]\leavevmode\clubpenalty=10000\relax\label{thm-murm-linedensity}\ignorespaces
Fix an odd positive integer $m$, a residue $r\in\{2,3\}$, and nonzero nonnegative functions $\Phi\in C_c^\infty((1,2))$ and $h\in C_c^\infty((0,\infty))$. For squarefree $D>0$ in these residue classes the conductor of $E_D$ is $64D^2$. Define
\begin{align*}
 Z_X&=\sum_{D\equiv r\ (4)}\mu^2(D)\Phi(D/X)
 \sum_{\substack{p\equiv1\ (4)\\p\nmid2D}}(\log p)h\left(\frac p{64D^2}\right),\\
 L_{m,X}&=\sum_{D\equiv r\ (4)}\mu^2(D)\Phi(D/X)
 \sum_{\substack{t\geq0\\p=m^2D^2+t^2\text{ prime}}}
 (\log p)h\left(\frac p{64D^2}\right)w(E_D)a_p(E_D).
\end{align*}
Then, for every fixed $K>0$,
\[
 \frac{L_{m,X}}{Z_X}
 =\frac{\chi(m)mB_m}{4}
 \frac{\displaystyle\int_{m^2/64}^{\infty}
 h(y)(y-m^2/64)^{-1/2}\,dy}
 {\displaystyle\int_0^\infty h(y)\,dy}
 +O_{m,\Phi,h,K}\bigl((\log X)^{-K}\bigr).
\]
The result is unconditional. It remains true with all logarithmic prime weights omitted, with an error $O_{m,\Phi,h}(1/\log X)$ in place of the displayed error. Any fixed finite sum of the line contributions has the sum of these limits.
\end{theorem}
The integrable singularity at $m^2/64$ is therefore a theorem for this selected contribution. Identifying the sum of these contributions with the average over every prime is a different assertion, for which Section~\ref{sec-murm-average} gives the precise remaining estimate. In particular, Theorem~\ref{thm-murm-linedensity} does not assume a prime-value conjecture for an individual polynomial $t^2+m^2D^2$.

\begin{corollary}[The selected contribution in the full quartic family]\leavevmode\clubpenalty=10000\relax\label{cor-murm-allquartic}\ignorespaces
Let $D$ run over all nonzero squarefree integers, with twist weight $\Phi(|D|/X)$ as in Theorem~\ref{thm-murm-linedensity}, and put
\[
 N_D=\begin{cases}32D^2&D\equiv1\pmod4,\\64D^2&D\equiv2,3\pmod4.\end{cases}
\]
For odd $m$, select primes $p=m^2D^2+t^2$ if $D\equiv2,3\pmod4$, and primes $p=(m^2D^2+t^2)/2$ with odd $t\geq0$ if $D\equiv1\pmod4$. Let $L_X^{\rm sel}$ be the sum of $(\log p)h(p/N_D)w(E_D)a_p(E_D)$ over these pairs and all odd $m$, with the twist weight, and let $Z_X^{\rm all}$ be the corresponding denominator over all split good primes and all twists. Then
\[
 \frac{L_X^{\rm sel}}{Z_X^{\rm all}}
 =\frac{\int_0^\infty h(y)\rho_4^{\rm sel}(y)\,dy}
 {\int_0^\infty h(y)\,dy}
 +O_{\Phi,h,K}((\log X)^{-K}),
\]
where
\[
 \rho_4^{\rm sel}(y)=\frac14
 \sum_{\substack{m\geq1\text{ odd}\\m^2<64y}}
 \frac{\chi(m)mB_m}{\sqrt{y-m^2/64}}.
\]
The sum is locally finite, and the density is locally integrable. Omitting logarithmic prime weights gives the same limit with an $O(1/\log X)$ error. The result also holds with the twist condition $0<|D|\leq X$ in place of $\Phi(|D|/X)$, with an $o(1)$ error.
\end{corollary}

\begin{theorem}[Cancellation of the other quartic norm forms]\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticother}\ignorespaces
In the squarefree family and measure of Corollary~\ref{cor-murm-allquartic}, select instead any of the following prime pairs:
\begin{enumerate}
\item $p=m^2D^2+t^2>2$ with even $m\geq1$ and $t\geq0$;
\item $p=m^2D^2+t^2>2$ with odd $m\geq1$, $D\equiv1\pmod4$ and $t\geq0$;
\item $p=(m^2D^2+t^2)/2>2$ with odd $m,t\geq1$ and $D\equiv3\pmod4$.
\end{enumerate}
Each resulting logarithmically weighted trace sum, divided by $Z_X^{\rm all}$, is $O_{\Phi,h,K}((\log X)^{-K})$ for every $K>0$. The assertion holds separately in each fixed compatible residue class of $D\pmod{16}$ and for each fixed $m$, and remains $O(1/\log X)$ without logarithmic prime weights. The divided form with even $mD$ gives no prime $p>2$. Thus the selected density accounts for the combined contribution of all prime pairs of these two elementary norm forms.
\end{theorem}

The elementary norm forms do not exhaust the arithmetic lines on which reciprocity simplifies. The following family gives explicit additional contributions. It is stated for $D\equiv3\pmod4$, so its denominator is $Z_X$ from Theorem~\ref{thm-murm-linedensity} with $r=3$.
\begin{theorem}[Fourth-power directions]\leavevmode\clubpenalty=10000\relax\label{thm-murm-rotated}\ignorespaces
Let $\gamma=a+bi$ with integers $a>b>0$, $\gcd(a,b)=1$ and $a+b$ odd. Put
\[
 G=a^2+b^2,\quad \gamma^4=u+iv,\quad
 P(G)=\prod_{\ell\mid G}\left(1-\frac1{\ell(\ell-1)}\right)^{-1}.
\]
Fix an odd positive integer $m$ prime to $G$. Select a split prime $p\nmid2GD$ if one of its primary generators $\pi=x+iy$ satisfies
$|ux+vy|=mD$. Count each rational prime once, and denote its logarithmically weighted trace sum by $L_{\gamma,m,X}$, with the same $\Phi,h$ as before. Then, for every $K>0$,
\begingroup\small
\[
 \frac{L_{\gamma,m,X}}{Z_X}
 =\frac{u\chi(m)mB_mP(G)}{2G^6}
 \frac{\displaystyle\int_{m^2/(64G^4)}^\infty
 h(y)(y-m^2/(64G^4))^{-1/2}\,dy}
 {\displaystyle\int_0^\infty h(y)\,dy}
 +O_{\gamma,m,\Phi,h,K}((\log X)^{-K}).
\]
\endgroup
The exact trace identity behind this formula is
\begingroup\small
\[
 ux+vy=sD\quad\Longrightarrow\quad
 w(E_D)a_p(E_D)=2\chi(s)x
 \quad(s\text{ odd},\ D>0\text{ squarefree},\ D\equiv3\pmod4).
\]
\endgroup
The prime condition forces $(sD,G)=1$. For any fixed finite collection of these directions and their admissible indices, their selected prime sets, and the elementary selected prime set, are disjoint for all sufficiently large squarefree $D$.
\end{theorem}
For example $\gamma=2+i$ gives $(u,v,G)=(-7,24,5)$, $P(G)=20/19$, and a negative contribution at $y=1/(64\cdot5^4)$ when $m=1$. This is a theorem about a specified subset of the remaining primes; it does not prove that the total remainder has that sign or singularity.

\begin{theorem}[A convergent series of smoothed directional contributions]\leavevmode\clubpenalty=10000\relax\label{thm-murm-directionseries}\ignorespaces
For each direction in Theorem~\ref{thm-murm-rotated} define the locally integrable function
\[
 \rho_\gamma(y)=\frac{uP(G)}{2G^6}
 \sum_{\substack{m\geq1\text{ odd},\ (m,G)=1\\m^2<64G^4y}}
 \frac{\chi(m)mB_m}{\sqrt{y-m^2/(64G^4)}}.
\]
For every $h\in C_c^\infty((0,\infty))$,
\[
 \left|\int h(y)\rho_\gamma(y)\,dy\right|
 \ll_h\frac{2^{\omega(G)}}{G^2},\qquad
 \sum_\gamma\left|\int h(y)\rho_\gamma(y)\,dy\right|<\infty.
\]
Here $\omega(G)$ is the number of distinct prime divisors of $G$, and the sum over $\gamma$ uses exactly the representatives specified above. In particular, the limit obtained by first averaging over $D$ for finitely many directions and then increasing the direction cutoff exists. This assertion does not exchange the two limits and does not claim absolute convergence over the individual pairs $(\gamma,m)$.
\end{theorem}
The condition $(m,G)=1$ also controls exact collisions of thresholds: equality of two thresholds forces the same $m$ and $G$. There is only one direction of norm $5$ in the chosen representatives, so the term just exhibited cannot cancel against another term at exactly the same threshold. Thresholds of unbounded norm accumulate near it. Theorem~\ref{thm-murm-directionthreshold} below controls that accumulation and proves that this coefficient survives in the complete directional distribution, in a precise weak local sense. Cancellation by the omitted primes remains a separate question.

For the cubic family put $\chi_3=\chi_{-3}$ and define
\[
 B_3=\frac{3\sqrt3}{\pi}\prod_{\ell\neq3}
 \left(1-\frac{\chi_3(\ell)}{(\ell^2-1)(\ell-\chi_3(\ell))}\right),
 \qquad
 B_{3,m}=B_3\prod_{\ell\mid m}
 \frac{\ell^2-1}{\ell^2-1-\chi_3(\ell)\ell}
 \quad(3\nmid m).
\]
These products include the prime $2$ and converge absolutely.
\begin{theorem}[The selected contribution in the cubic family]\leavevmode\clubpenalty=10000\relax\label{thm-murm-cubicdensity}\ignorespaces
Let $D>0$ range over squarefree integers prime to $3$, with weight $\Phi(D/X)$ as in Theorem~\ref{thm-murm-linedensity}. Put $N_D=27D^2$ when $D\equiv1,4,5,8\pmod9$ and $N_D=9D^2$ when $D\equiv2,7\pmod9$. For every $m\geq1$ prime to $3$, put $A=mD$ and select
\[
 \begin{cases}
 p=A^2-Ab+b^2,&D\equiv1,4,5,8\pmod9,\\
 p=(A^2-Ab+b^2)/3,&D\equiv2,7\pmod9,
 \end{cases}
 \qquad b\in\Z,\quad b\geq A/2,
\]
whenever $p>3$ is prime and the displayed expression is integral. Let $L_{3,X}^{\rm sel}$ be the sum of $(\log p)h(p/N_D)w(C_D)a_p(C_D)$ over these pairs, with the twist weight, and let $Z_{3,X}$ be the corresponding denominator over all split good primes $p\equiv1\pmod3$ and all these twists. Then, for every fixed $K>0$,
\[
 \frac{L_{3,X}^{\rm sel}}{Z_{3,X}}
 =\frac{\int_0^\infty h(y)\rho_3^{\rm sel}(y)\,dy}
 {\int_0^\infty h(y)\,dy}+O_{\Phi,h,K}((\log X)^{-K}),
\]
where
\[
 \rho_3^{\rm sel}(y)=\frac1{2\sqrt3}
 \sum_{\substack{m\geq1,\ 3\nmid m\\m^2<36y}}
 \frac{\chi_3(m)mB_{3,m}}{\sqrt{y-m^2/36}}.
\]
The result is unconditional, the sum is locally finite, and its singularities are integrable. Omitting logarithmic prime weights gives the same limit with an $O(1/\log X)$ error. Replacing the twist weight by $D\leq X$ gives the same limit with an $o(1)$ error. The same density holds separately in each of the six unit residue classes modulo $9$.
\end{theorem}
The condition $b\geq A/2$ counts each pair of solutions $b,A-b$ once. The theorem concerns the indicated squarefree subfamily prime to $3$ and the selected primes within it; it does not assert cancellation of the other primes.

\begin{theorem}[Cancellation of the other cubic norm forms]\leavevmode\clubpenalty=10000\relax\label{thm-murm-cubicother}\ignorespaces
In the setting of Theorem~\ref{thm-murm-cubicdensity}, reverse the choice of norm form: use $p=A^2-Ab+b^2$ for $D\equiv2,7\pmod9$ and $p=(A^2-Ab+b^2)/3$ for $D\equiv1,4,5,8\pmod9$, still requiring $p>3$ prime and $b\geq A/2$. Let $L_{3,X}^{\rm other}$ denote the resulting logarithmically weighted trace sum. Then, for every $K>0$,
\[
 \frac{L_{3,X}^{\rm other}}{Z_{3,X}}=O_{\Phi,h,K}((\log X)^{-K}).
\]
This holds separately in each unit residue class modulo $9$, using its corresponding denominator, and for each fixed admissible $m$. The same cancellation holds for the undivided norm when $3\mid m$; the divided norm then gives no prime $p>3$. Without logarithmic prime weights the ratio is $O_{\Phi,h}(1/\log X)$. Consequently the selected density accounts for the combined contribution of all prime pairs of the two elementary cubic norm forms.
\end{theorem}

There are further coherent directions in the cubic family as well. Individual signs depend on the twist class. After including the ramified directions and grouping conjugate ideals, their summed distribution is the same in all six classes.

\begin{theorem}[Cube directions]\leavevmode\clubpenalty=10000\relax\label{thm-murm-cubicrotated}\ignorespaces
Put $\omega=e^{2\pi i/3}$. Let $\gamma=a+b\omega$, where $a>b\geq0$, $\gcd(a,b)=1$ and $3\nmid G=a^2-ab+b^2$. Choose the unique sign for which
\[
 \beta=\pm\gamma^3=u+v\omega\equiv1\pmod3,
 \qquad P_3(G)=\prod_{\ell\mid G}\left(1-\frac1{\ell(\ell-1)}\right)^{-1}.
\]
Fix a unit class $r$ modulo $9$, and let $D>0$ be squarefree with $D\equiv r\pmod9$. Write $J=(r^2-1)/3\pmod3$, and put $c_r=27$ for $r=1,4,5,8$ and $c_r=9$ for $r=2,7$. Let $m\geq1$ satisfy $3\nmid m$ and $(m,G)=1$.

A prime $p\equiv1\pmod3$, $p\nmid3GD$, is selected if one of its primary generators $\pi=x+y\omega\equiv2\pmod3$ satisfies
\[
 |(u-v)x+vy|=mD.
\]
Count each selected rational prime once. With $\Phi,h$ as in Theorem~\ref{thm-murm-linedensity}, let $L_{\gamma,m,r,X}$ be the sum of
$\mu^2(D)\Phi(D/X)(\log p)h(p/(c_rD^2))w(C_D)a_p(C_D)$ over these pairs, and let $Z_{3,r,X}$ be the same sum over all good split primes with the factor $w(C_D)a_p(C_D)$ omitted. Define
\[
 R_{\gamma,0}=u-v,\qquad R_{\gamma,1}=-v,\qquad R_{\gamma,2}=u,
 \qquad y_{\gamma,m,r}=\frac{3m^2}{4c_rG^3}.
\]
Then for every fixed $K>0$,
\[
 \frac{L_{\gamma,m,r,X}}{Z_{3,r,X}}
 =\frac{3\chi_3(m)mB_{3,m}P_3(G)R_{\gamma,J}}{2\sqrt{c_r}\,G^{9/2}}
 \frac{\displaystyle\int_{y_{\gamma,m,r}}^\infty
 h(y)(y-y_{\gamma,m,r})^{-1/2}\,dy}
 {\displaystyle\int_0^\infty h(y)\,dy}
 +O_{\gamma,m,\Phi,h,K}((\log X)^{-K}).
\]
The exact identity on the selected line is
\[
 a_p(C_D)=-\operatorname{Tr}_{\Q(\omega)/\Q}(\omega^{-J}\pi).
\]
For a fixed finite set of distinct directions and indices, the selected prime sets are disjoint for all sufficiently large squarefree $D$.
\end{theorem}

For example, $\gamma=3+\omega$ gives $G=7$ and $\beta=19+18\omega$. Its three projection factors are $1,-18,19$. The conjugate cube is $1-18\omega$ and gives $19,18,1$. Thus these two directions cancel in the classes $D\equiv2,7\pmod9$ and add in the other four classes. The latter contribution starts at $m^2/(36\cdot7^3)$. This is an explicit further selected contribution; it does not identify the whole cubic residual.

\begin{theorem}[A convergent cubic directional series]\leavevmode\clubpenalty=10000\relax\label{thm-murm-cubicdirectionseries}\ignorespaces
For a fixed unit class $r\pmod9$, let
\[
 \rho_{\gamma,r}(y)=
 \frac{3P_3(G)R_{\gamma,J}}{2\sqrt{c_r}\,G^{9/2}}
 \sum_{\substack{m\geq1,\ (m,3G)=1\\3m^2<4c_rG^3y}}
 \frac{\chi_3(m)mB_{3,m}}{\sqrt{y-3m^2/(4c_rG^3)}}.
\]
For every $h\in C_c^\infty((0,\infty))$,
\[
 \left|\int_0^\infty h(y)\rho_{\gamma,r}(y)\,dy\right|
 \ll_h\frac{2^{\omega(G)}}{G^{3/2}},
 \qquad
 \sum_\gamma\left|\int_0^\infty h(y)\rho_{\gamma,r}(y)\,dy\right|<\infty.
\]
The sum is over the representatives in Theorem~\ref{thm-murm-cubicrotated}. As in Theorem~\ref{thm-murm-directionseries}, the assertion first sums the signed indices within each direction. It proves the iterated limit in which the twist limit precedes the direction limit.
\end{theorem}

\begin{theorem}[Ramified cube directions]\leavevmode\clubpenalty=10000\relax\label{thm-murm-ramifiedcubes}\ignorespaces
Use the notation of Theorem~\ref{thm-murm-cubicrotated}, writing its normalized cube as $\beta_0=u+v\omega$. Put
\[
 \eta=1-\omega,\qquad \beta_k=\eta\omega^k\beta_0=u_k+v_k\omega,
 \qquad Q=3G^3,\qquad t_0=-1,\quad t_1=t_2=1.
\]
For $k=0$, take one $\gamma$ from each conjugate pair of primitive ideals; for $k=1$, take all the representatives in Theorem~\ref{thm-murm-cubicrotated}. These choices include $\gamma=1$ in both cases. Select a good split prime if a primary generator satisfies
\[
 |(u_k-v_k)x+v_ky|=mD,
 \qquad m\geq1,\quad(m,3G)=1.
\]
Count rational primes once. Write $e_{\gamma,k}=1/2$ if $(\gamma,k)=(1,0)$, and $e_{\gamma,k}=1$ otherwise. With the same twist class, weights and denominator as in Theorem~\ref{thm-murm-cubicrotated}, the selected ratio equals
\[
\begin{aligned}
 &\frac{3e_{\gamma,k}\chi_3(m)mB_{3,m}P_3(G)t_J
 \Tr(\omega^{k(1-J)}\beta_0)}{2\sqrt{c_r}\,Q^{3/2}}\\
 &\qquad\times
 \frac{\displaystyle\int_{m^2/(4c_rG^3)}^\infty
 h(y)(y-m^2/(4c_rG^3))^{-1/2}\,dy}
 {\displaystyle\int_0^\infty h(y)\,dy}
 +O_{\gamma,m,\Phi,h,K}((\log X)^{-K}).
\end{aligned}
\]
The exact trace on this line is
\[
 a_p(C_D)=-\Tr(\omega^{-kJ}\pi).
\]
The selected sets for a fixed finite collection of these directions and the unramified directions are disjoint for all sufficiently large squarefree $D$. Each direction's complete signed-index contribution after smoothing is $O_h(2^{\omega(G)}G^{-3/2})$.
\end{theorem}

Here and below, conjugation of a representative means conjugation of its ideal, followed by the stated normalization. This removes the duplication between $k=2$ and the conjugate $k=1$ direction. The factor $e_{1,0}$ removes the sole remaining duplication between the two primary generators of the same rational prime.

\begin{theorem}[One cubic directional distribution in all six classes]\leavevmode\clubpenalty=10000\relax\label{thm-murm-universalcubic}\ignorespaces
For $h\in C_c^\infty((0,\infty))$ put
\[
 A_h(c)=\int_c^\infty h(y)(y-c)^{-1/2}\,dy\qquad(c\geq0).
\]
Let $b_3(G)$ be the sum of the normalized cubes $\beta_0$ over primitive ideals of norm $G$ in $\Z[\omega]$, prime to $3$. Thus $b_3(1)=1$; conjugate ideals show that $b_3(G)$ is real. It is zero unless every prime dividing $G$ is $1\pmod3$. The sum of the smoothed contributions from Theorems~\ref{thm-murm-cubicrotated} and \ref{thm-murm-ramifiedcubes} is, in every unit twist class modulo $9$,
\begin{equation}\label{eq-murm-universal-cubic-series}
 \mathcal D_3(h)=\frac1{2\sqrt3}\sum_{G\geq1}
 \frac{b_3(G)P_3(G)}{G^{9/2}}
 \sum_{\substack{m\geq1\\(m,3G)=1}}
 \chi_3(m)mB_{3,m}A_h\left(\frac{m^2}{36G^3}\right).
\end{equation}
The inner sum is finite for each $G$. After taking it, the outer series is absolutely convergent. For the four classes with $c_r=27$ the ramified directions have zero combined contribution; for the two classes with $c_r=9$ the unramified directions have zero combined contribution. The $G=1$ term is exactly the elementary selected density in Theorem~\ref{thm-murm-cubicdensity}.

For $\int h\ne0$, division by $\int h$ gives the iterated normalized limit: first let the twist range tend to infinity for a fixed direction cutoff, then increase the cutoff. It is not asserted to equal the full family average.
\end{theorem}

\begin{theorem}[Mellin formulas for the directional distributions]\leavevmode\clubpenalty=10000\relax\label{thm-murm-directionmellin}\ignorespaces
Let $a\in\{3,4\}$, and use the following constants and characters:
\[
\begin{array}{c|ccccc}
 a&q_a&\chi_a&C_a&k_a&B_a\\\hline
 3&3&\chi_{-3}&36&1/(2\sqrt3)&B_3\\
 4&2&\chi_{-4}&64&1/4&B
\end{array}
\]
Here $B$ and $B_m$ are the quartic constants of Theorem~\ref{thm-murm-mean}. Define $b_4(G)$ as the sum of $\gamma^4$ over primitive Gaussian ideals of odd norm $G$, and use $b_3(G)$ from Theorem~\ref{thm-murm-universalcubic}. In both cases $b_a(1)=1$. Put
\[
 P_a(G)=\prod_{\ell\mid G}\left(1-\frac1{\ell(\ell-1)}\right)^{-1},\qquad
 g_a(\ell)=\frac{\chi_a(\ell)\ell}{\ell^2-1-\chi_a(\ell)\ell},
\]
and, for $\Rea z>0$,
\[
 E_a(z)=\prod_{\ell\ne q_a}(1+\chi_a(\ell)g_a(\ell)\ell^{-z}),\qquad
 R_{a,\ell}(z)=\frac{1-\ell^{-z}}{1+g_a(\ell)\ell^{-z}}
 \quad(\chi_a(\ell)=1).
\]
For a split prime $\ell$, let $\alpha_\ell$ be the normalized $a$th power associated with either one of its prime ideals. Then $\alpha_\ell\overline\alpha_\ell=\ell^a$. Define
\begin{align*}
 F_a(w,z)&=\sum_{G\geq1}\frac{b_a(G)P_a(G)}{G^w}
                  \prod_{\ell\mid G}R_{a,\ell}(z)\\
 &=\prod_{\chi_a(\ell)=1}\left(
 1+\frac{P_a(\ell)R_{a,\ell}(z)
 [ (\alpha_\ell+\overline\alpha_\ell)\ell^{-w}-2\ell^{a-2w} ]}
 {1-(\alpha_\ell+\overline\alpha_\ell)\ell^{-w}+\ell^{a-2w}}
 \right).
\end{align*}
This series and product converge absolutely for $\Rea w>1+a/2$ and $\Rea z>0$.

Let $\mathcal D_4(h)$ be the sum of the elementary quartic selected contribution and all the fourth-power direction contributions, in the family $D>0$ squarefree, $D\equiv3\pmod4$. Use \eqref{eq-murm-universal-cubic-series} for $\mathcal D_3(h)$. Write
$\mathcal M h(s)=\int_0^\infty h(y)y^{s-1}\,dy$ and $\mathrm B$ for the beta function. For every
\[
 \frac12<\sigma<1-\frac1a,
\]
one has the absolutely convergent vertical integral
\begin{equation}\label{eq-murm-direction-mellin}
\begin{split}
 \mathcal D_a(h)=\frac{k_aB_a}{2\pi i}
 \int_{\sigma-i\infty}^{\sigma+i\infty}
 &C_a^s\mathrm B(s,1/2)\mathcal M h(s+1/2)
 L(2s-1,\chi_a)E_a(2s-1)\\
 &\hspace{12mm}\cdot F_a(3a/2-as,2s-1)\,ds.
\end{split}
\end{equation}
No Riemann hypothesis is needed for these identities. They express the proved iterated directional limits, without a contour shift or an exchange with the full twist-family limit.
\end{theorem}

\begin{theorem}[The large-scale mean of the directional distributions]\leavevmode\clubpenalty=10000\relax\label{thm-murm-directionmean}\ignorespaces
For $a=3,4$ let
\[
 K_a=\prod_{\chi_a(\ell)=-1}\left(1-\frac{2}{(\ell+1)^2}\right).
\]
The product converges absolutely and is positive. For $h\in C_c^\infty((0,\infty))$, put $h_Y(y)=h(y/Y)$. Then, unconditionally, for every $\epsilon>0$,
\begin{equation}\label{eq-murm-direction-scale-mean}
 \mathcal D_a(h_Y)=K_aY\int_0^\infty h(y)\,dy
       +O_{h,\epsilon}(Y^{5/8+\epsilon})\qquad(Y\longrightarrow\infty).
\end{equation}
For $\int h\ne0$, division by $Y\int h$ gives the positive limit $K_a$ with error $O_{h,\epsilon}(Y^{-3/8+\epsilon})$.
\end{theorem}

\begin{theorem}[Exact threshold profiles of the directional distributions]\leavevmode\clubpenalty=10000\relax\label{thm-murm-directionthreshold}\ignorespaces
Use the constants $a,q_a,\chi_a,C_a$, the coefficients $k_a,B_a,b_a$ and the factor $P_a$ from Theorem~\ref{thm-murm-directionmellin}, and put
\[
 B_{a,m}=B_a\prod_{\ell\mid m}
 \frac{\ell^2-1}{\ell^2-1-\chi_a(\ell)\ell}.
\]
All indices $m$ below are positive. For $f\in C_c^\infty((0,\infty))$, define, with the signed $m$-sum performed first,
\begin{align*}
 V_a(c)&=k_a\sum_{G\geq1}\frac{b_a(G)P_a(G)}{G^{3a/2}}
 \sum_{\substack{m\geq1,\ (m,q_aG)=1\\m^2\leq C_aG^ac}}
       \chi_a(m)mB_{a,m},\qquad c\geq0,\\
 \nu_a(f)&=k_a\sum_{G\geq1}\frac{b_a(G)P_a(G)}{G^{3a/2}}
 \sum_{\substack{m\geq1\\(m,q_aG)=1}}
       \chi_a(m)mB_{a,m}f\left(\frac{m^2}{C_aG^a}\right).
\end{align*}
The series for $V_a$ converges uniformly on each compact interval $[0,B_0]$, with tail
\[
 \sup_{0\leq c\leq B_0}|V_a(c)-V_{a,\leq T}(c)|
       \ll_{B_0,\epsilon}T^{1-a/2+\epsilon}.
\]
It is right-continuous, has left limits, and vanishes at zero. The functional $\nu_a$ is a distribution of order at most one, equals the distributional derivative of $V_a$, and converges absolutely over $G$ after the signed inner sum. On every nonempty open interval in $(0,\infty)$, $V_a$ has infinite variation and $\nu_a$ is not a locally finite signed measure.

Fix $G_0$ in the support of $b_a$ and $m_0\geq1$ with $(m_0,q_aG_0)=1$. Set
\[
 c_0=\frac{m_0^2}{C_aG_0^a},\qquad
 A_0=\frac{k_ab_a(G_0)P_a(G_0)\chi_a(m_0)m_0B_{a,m_0}}
                  {G_0^{3a/2}},\qquad
 \alpha_4=\frac12,\quad\alpha_3=\frac16.
\]
The jump $V_a(c_0)-V_a(c_0-)$ is exactly $A_0\ne0$. For every $0<\epsilon<\alpha_a$,
\[
 V_a(c_0+t)=V_a(c_0-)+A_0\mathbf1_{t\geq0}
                +O_{c_0,\epsilon}(|t|^{\alpha_a-\epsilon})
 \quad(t\longrightarrow0,\ t\ne0).
\]
In particular, for fixed $\eta\in C_c^\infty((-1,1))$ with $\eta(0)=1$,
\[
 \nu_a\!\left(\eta\!\left(\frac{\cdot-c_0}{\delta}\right)\right)
 =A_0+O_{\eta,c_0,\epsilon}(\delta^{\alpha_a-\epsilon}).
\]
For every $h\in C_c^\infty(\R)$, let $h_\delta(y)=h((y-c_0)/\delta)$. Then
\begin{equation}\label{eq-murm-weak-threshold-profile}
 \frac{\mathcal D_a(h_\delta)}{\sqrt\delta}
 =A_0\int_0^\infty\frac{h(t)}{\sqrt t}\,dt
       +O_{h,c_0,\epsilon}(\delta^{\alpha_a-\epsilon})
 \qquad(\delta\downarrow0).
\end{equation}
For small $\delta$ the test function is supported in $(0,\infty)$. No Riemann hypothesis is used.
\end{theorem}
The assertion is a weak local profile of the complete directional functional, not an ordinary pointwise asymptotic for an unrestricted rearrangement of its terms. For $a=4$, $G_0=5$ and $m_0=1$, one has
\[
 c_0=\frac1{40000},\qquad A_0=-\frac{14B}{59375}.
\]
The elementary axis has no contribution near this point because its first threshold is $1/64$. Thus the additional profile cannot cancel within the directional series. The theorem does not exclude cancellation by the remaining primes of the full twist family. The cubic example $b_3(7)=20$ similarly gives a nonzero profile at $1/(36\cdot7^3)$, below its elementary threshold $1/36$.

\begin{theorem}[A growing direction cutoff]\leavevmode\clubpenalty=10000\relax\label{thm-murm-growingcutoff}\ignorespaces
Let $a=4$ and restrict to the squarefree twists $D>0$, $D\equiv3\pmod4$, or let $a=3$ and fix any unit twist class $r\pmod9$. Fix a nonzero nonnegative $\Phi\in C_c^\infty((1,2))$ and $h\in C_c^\infty((0,\infty))$ with $H=\int h\ne0$. Use the logarithmically weighted all-split-prime denominator $Z_{a,r,X}$ defined above. For $T\geq1$, let $L^{\leq T}_{a,r,X}$ be the weighted trace sum over the union of the following selected sets, counting each rational prime once for each twist:
\begin{itemize}
\item for $a=4$, the elementary selected lines and the fourth-power directions of Theorem~\ref{thm-murm-rotated} with $G\leq T$;
\item for $a=3$, the unramified and ramified directions of Theorems~\ref{thm-murm-cubicrotated} and \ref{thm-murm-ramifiedcubes} with $G\leq T$.
\end{itemize}
In each direction include every admissible index $m$; only finitely many can meet the support of $h$. Let $\mathcal D_{a,\leq T}(h)$ denote the corresponding truncation of the proved directional series by $G\leq T$. For every fixed $A,K>0$, put $T=(\log X)^A$. Then, unconditionally,
\begin{equation}\label{eq-murm-growingcutoff}
 \frac{L^{\leq T}_{a,r,X}}{Z_{a,r,X}}
 =\frac{\mathcal D_{a,\leq T}(h)}{H}
       +O_{A,K,\Phi,h}((\log X)^{-K}).
\end{equation}
The selected sets in this union are disjoint for all sufficiently large $X$. Moreover, for every $0<\epsilon<a/2-1$,
\begin{equation}\label{eq-murm-growingcutoff-fullseries}
 \frac{L^{\leq T}_{a,r,X}}{Z_{a,r,X}}
 =\frac{\mathcal D_a(h)}{H}
 +O_{A,K,\Phi,h,\epsilon}\bigl((\log X)^{-K}
                            +T^{1-a/2+\epsilon}\bigr).
\end{equation}
Consequently, for any prescribed logarithmic saving, a sufficiently large fixed $A$ realizes the entire directional functional as a single growing-cutoff twist limit with that saving. This statement estimates the specified selected union; the contribution of its complement in the full family is not included.
\end{theorem}

\begin{theorem}[An exponential direction cutoff]\leavevmode\clubpenalty=10000\relax\label{thm-murm-exponentialcutoff}\ignorespaces
In the setting of Theorem~\ref{thm-murm-growingcutoff}, there are constants $\delta,c>0$ such that, with
\[
 T=\exp(\delta\sqrt{\log X}),
\]
one has
\begin{equation}\label{eq-murm-exponentialcutoff}
 \frac{L^{\leq T}_{a,r,X}}{Z_{a,r,X}}
 =\frac{\mathcal D_a(h)}{\int h}
       +O_{\Phi,h}(\exp(-c\sqrt{\log X})).
\end{equation}
The constants can be chosen for both $a=3,4$ and all the stated twist classes. No Riemann hypothesis for arbitrary Hecke $L$-functions is used. The complement of this larger selected union remains outside the assertion.
\end{theorem}

\begin{theorem}[A power-sized direction cutoff]\leavevmode\clubpenalty=10000\relax\label{thm-murm-powercutoff}\ignorespaces
Assume the zero-free half-plane in
\cite[Theorem~1.2]{murm-Hu}. With the twists, weights,
denominator and selected union of Theorem~\ref{thm-murm-growingcutoff},
there are $\delta,\epsilon>0$ such that the selected sets with $G\leq T=X^\delta$ are disjoint for sufficiently large $X$ and
\[
 \frac{L^{\leq X^\delta}_{a,r,X}}{Z_{a,r,X}}
 =\frac{\mathcal D_a(h)}{\int h}+O_{\Phi,h}(X^{-\epsilon}).
\]
One choice of the two exponents works for both fields and all the listed twist classes. \end{theorem} \sourcecredit{For the argument and related work see \citet[Theorems 5.6 and 5.7]{murm-RS}; \citet[Section 1.1, Tables II--III, pp.~3--5]{murm-Rizzo}; \citet[Proposition 2(v), p.~126]{murm-Rohrlich}; \citet{murm-Halberstadt}; \citet[Lemma 2.1, Proposition 2.3 and Remark 2.4]{murm-Diao}; \citet{murm-HLOP}; \citet[Theorem 1]{murm-Zubrilina}; \citet[Theorems 1 and 2]{murm-Wang}; \citet[Theorems 1.1 and 1.2]{murm-CFD}; \citet[Theorem 1.2.1]{murm-Kai}; \citet[Theorem 1.1]{murm-Faveri}; \citet[Theorem 2 and Proposition 7]{murm-SS}; \citet[Theorem 1.6]{murm-Kumar}; \citet[Lemma 2.1 and Heuristic 2.2]{murm-Cowan}; \citet[Section 5.4, Theorem 5.3 and the paragraph following its proof]{murm-CowanRatios}; \citet[Sections 4 and 7.3]{murm-Wachs}; \citet[Theorem 1.1]{murm-GZM}; \citet[Theorem 4.1]{murm-HuaMok}; \citet{Alpoge2026Statements}; \citet[Theorem 1.2]{murm-Hu}.} \subsection*{Context and credit}
The Frobenius formulas underlying Theorems~\ref{thm-murm-quartic} and \ref{thm-murm-cubicvertex} are classical results of Gauss and complex multiplication, in the normalization of Rubin--Silverberg \cite[Theorems 5.6 and 5.7]{murm-RS}. Reciprocity turns these formulas into trace identities on arithmetic lines; we give the details because the units and the ramified primes determine the signs. The local root numbers are due to Rohrlich, Halberstadt and Rizzo. The active table substitutions below use Rizzo \cite[Section 1.1, Tables II--III, pp.~3--5]{murm-Rizzo} and Rohrlich \cite[Proposition 2(v), p.~126]{murm-Rohrlich}; Halberstadt \cite{murm-Halberstadt} retains the original credit. Diao \cite[Lemma 2.1, Proposition 2.3 and Remark 2.4]{murm-Diao} corrected the local table and global product of V\'arilly-Alvarado for the quartic family. Proposition~\ref{prop-murm-flips} applies those formulas and the sextic formula to his two flipping corollaries and their use in the density proofs.

He--Lee--Oliver--Pozdnyakov
\cite[Introduction, (1.1) and Example~1]{murm-HLOP}
average at a fixed prime over isogeny classes of given rank in a
conductor interval. For example, their interval $[5000,10000]$
contains $8536$ classes of rank zero and $1380$ of rank two.
Our limiting averages weight by the root number. Even the separate
rank experiment below moves the prime with the conductor. Zubrilina's theorem concerns the family of modular forms of varying squarefree level \cite[Theorem 1]{murm-Zubrilina}. Wang varies imaginary quadratic fields and their nontrivial class-group characters \cite[Theorems 1 and 2]{murm-Wang}; he does not hold $\Q(i)$ or $\Q(\sqrt{-3})$ fixed and vary elliptic-curve twists. The latter characters have nonzero infinity type. The distinction also separates the present problem from the Gaussian quartic nonvanishing theorem of Castillo, de Faveri and Dunn \cite[Theorems 1.1 and 1.2]{murm-CFD}. That theorem averages Gaussian twisting parameters, not only rational integers.

The analytic input to Theorems~\ref{thm-murm-linedensity} and \ref{thm-murm-cubicdensity} is Mitsui's prime number theorem for prime elements in regions and ray classes, in the precise uniform form restated by Kai \cite[Theorem 1.2.1]{murm-Kai}. Its application here requires an elementary squarefree sieve and a local density calculation, both given below. The rational twisting parameters occupy only a line inside the Gaussian or Eisenstein integers. This distinction also matters for de Faveri's large sieve for fixed-order characters \cite[Theorem 1.1]{murm-Faveri}; its norm parameters and the resulting bounds are discussed in Section~\ref{sec-murm-average}.

Sawin--Sutherland study elliptic curves ordered by naive height and averages of their $L$-function coefficients \cite[Theorem 2 and Proposition 7]{murm-SS}. Kumar's recent theorem shortens the interval of coefficients in that setting \cite[Theorem 1.6]{murm-Kumar}. Those height families differ from the two fixed complex-multiplication twist families considered here. In particular, a theorem for a coefficient average over all integers does not automatically give a theorem for the prime coefficients on our scale.

Cowan's explicit-formula heuristic \cite[Lemma 2.1 and Heuristic 2.2]{murm-Cowan} relates rank-conditioned prime sums to the distribution of the noncentral zeros as well as the central vanishing order. In his subsequent ratios-conjecture analysis \cite[Section 5.4, Theorem 5.3 and the paragraph following its proof]{murm-CowanRatios}, Cowan treats quadratic twists of a fixed elliptic curve; reaching the conductor scale there requires the associated ratios conjecture. Wachs \cite[\S2, \S\S4.1--4.2 and \S7.3]{murm-Wachs}
pools good curve--prime pairs with $0<p/N\le1$. Among $168\,760$
rank-zero representatives, one per isogeny class with $N<10^5$,
the first zero crossing of the average trace occurs near $0.16$
in the lowest quartile of $L(E,1)$ and near $0.04$ in the highest.
These locations change little on omitting $p\le2\sqrt N$.
This is a property of that sample. Wachs withdraws the inference
that the analytic Tate--Shafarevich order supplies independent
information after conditioning on the other invariants in the
Birch--Swinnerton-Dyer formula. Our two groups are defined by
algebraic rank, with an explicit weighting of octaves.
Gao--Zhao \cite[Theorem 1.1]{murm-GZM} prove a density for quadratic Hecke characters over the Gaussian field, with Gaussian squarefree twisting parameters. Corollary~\ref{cor:alp-gaussian-quadratic-murmuration} supplies all the finite-order zero hypotheses of their proof from the extended Riemann hypothesis of L.~Alp\"oge and an anonymous collaborator, 7 December 2026 \cite[\texttt{ExtendedRiemannHypothesis.lean}]{Alpoge2026Statements}. Their two-dimensional Poisson summation is not a theorem for our rational, cubic or quartic twisting parameters. Hua--Mok \cite[Theorem 4.1]{murm-HuaMok} treat prime-power coefficients of weight-two newforms averaged over squarefree levels in short intervals; that is again a different family and measure.

Proposition~\ref{prop:alp-finite-hecke-grh}, deduced from L.~Alp\"oge and an anonymous collaborator, 7 December 2026, \texttt{ExtendedRiemannHypothesis.lean} \cite{Alpoge2026Statements}, supplies the Riemann hypothesis for every finite-order Hecke character over every number field. It removes the exceptional real character in Kai's prime-element estimate and supplies the rational zeta-function estimate used in the large-scale mean. Lemma~\ref{lem-murm-rationalmodulusexception} gives a more elementary quadratic-field descent, useful for identifying the rational character factors. For the power cutoff we use the preprint of Boyang Hu
\cite[Theorem~1.2, p.~2, proof on p.~54]{murm-Hu}.
For a unitary Hecke character the zero-free region is
$\Rea s>7/8$, with a simple pole at $1+it$ in the case $N^{it}$.
This includes the angular modes of nonzero index, beyond the
finite-order consequence of Chapter~\ref{ch:analytic-base}.
Hu directed the investigation. The arguments and text were
predominantly generated by ChatGPT (GPT-6 Pro, OpenAI), with
revisions to the exposition using Claude Opus~5.5 (Anthropic).
Hu reports a Lean formalization \cite{IIIBHuLean}. It is the
zero-free assertion of the preprint that we use as an external
result.

\section{Proof overview}
Quartic or cubic reciprocity moves the rational twisting parameter from the numerator to the denominator. Along a line of primes the prime element reduces there to a rational unit times a known root of unity. The rational unit has trivial residue symbol. The root of unity determines the sign and the trace. For cubic twists the norm takes its minimum at half the fixed coordinate. Centering at this point identifies which term survives averaging.

Varying the twist and the other coordinate makes the primes range over a two-dimensional region. A squarefree sieve puts its small divisors into ray classes, where Kai's version of Mitsui's theorem counts the primes. Large square divisors are sparse already among lattice points. The inverse square root is the Jacobian of the quadratic norm on each line. The two representations of a rational split prime and the exceptional ramified directions enter the constants.

The signs in the line index must be summed before the directions themselves. Cancellation controls the tail uniformly in the threshold. Separation of reduced fractions isolates individual jumps, and the Abel integral converts those jumps into local trace profiles. Mellin inversion evaluates the mean through an Euler product. For the growing cutoff all sieve and geometric losses are polynomial in the cutoff and can be absorbed by the exponential error in the prime-element theorem.

Poisson summation over the rational twist expresses the complementary problem through cubic and quartic Gauss sums. Their angular phases and the root-number weights control short frequencies and some complete power classes. Section~\ref{sec-murm-average} gives the precise ranges.
\section{Classical Frobenius formulas and rational moduli}
This section fixes the normalizations of every residue symbol used in the proofs. A Gaussian integer $\pi=a+bi$ is primary if $b$ is even and $a+b\equiv1\pmod4$. For a Gaussian prime $\pi$ of odd norm, $\symb{z}{\pi}{4}$ is the fourth root of unity congruent to $z^{(N\pi-1)/4}$ modulo $\pi$; extend multiplicatively to composite denominators. A positive rational odd denominator includes every Gaussian prime dividing it, with its multiplicity.

Take $p\nmid 2D$. At $p\equiv1\pmod4$, let $p=\pi\bar\pi$
with $\pi$ primary. This is the generator congruent to $1$
modulo $2+2i$. With $a=D$ and $F=\Q(i)$,
\cite[Theorem~5.6, pp.~13--14]{murm-RS} gives
\begin{equation}\label{eq-murm-qtrace}
 a_p(E_D)=2\Rea\left(\overline{\symb D\pi4}\,\pi\right).
\end{equation}
For $p\equiv3\pmod4$, the trace is zero. The latter assertion also follows by pairing $x$ with $-x$ in the elementary point-counting character sum.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-murm-rational4}\ignorespaces
If $n>0$ is odd and $r\in\Z$ is prime to $n$, then
\[
 \symb rn4=1,\qquad \symb in4=\leg2n,\qquad
 \symb{1+i}n4=i^{-(n^2-1)/8}.
\]
If $n^*=(-1)^{(n-1)/2}n$, then for a primary Gaussian prime $\pi\nmid n$,
$\symb{n^*}{\pi}{4}=\symb\pi n4$. \end{lemma} \sourcecredit{For the argument and related work see \citet[Theorem 4.21]{murm-Cox}; \citet[Section 4.2, equations (4.1)--(4.3), pp.~10--11]{murm-CFD}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-rational4:proof}\ignorespaces
All assertions are multiplicative in $n$. For the last displayed exponent this follows because $(x^2-1)(y^2-1)$ is divisible by $64$ for odd $x,y$.
First let $n=\ell\equiv3\pmod4$. The residue field is $\F_{\ell^2}$ and conjugation is Frobenius. Therefore $r^{(\ell^2-1)/4}=1$. Also $i^{(\ell^2-1)/4}=(-1)^{(\ell^2-1)/8}=\leg2\ell$. Since $(1+i)^{\ell-1}=-i$ in this field, its fourth-power symbol is $i^{-(\ell+1)/4}$, which equals $i^{-(\ell^2-1)/8}$: the difference of exponents is divisible by $4$ because $(\ell+1)(\ell-3)$ is divisible by $32$.

For $\ell\equiv1\pmod4$, write $\ell=\theta\bar\theta$. Conjugate symbols cancel for a rational numerator. For $i$ their product is $(-1)^{(\ell-1)/4}=\leg2\ell$. For $1+i$, use $1-i=-i(1+i)$ to obtain the product $i^{(\ell-1)/4}$, which again equals $i^{-(\ell^2-1)/8}$ because $(\ell-1)(\ell+3)$ is divisible by $32$.
Finally apply biquadratic reciprocity to $n^*$ and $\pi$. The possible reciprocity sign is $1$, since $N(n^*)=n^2\equiv1\pmod8$. The version for composite primary denominators follows by multiplicativity from the prime version. The reciprocity law is \cite[Theorem 4.21]{murm-Cox}, also written explicitly in \cite[Section 4.2, equations (4.1)--(4.3), pp.~10--11]{murm-CFD}.
\end{proof}
The supplement for a primary $\pi=a+bi$ is
\begin{equation}\label{eq-murm-supp}
 \symb2\pi4=i^{ab/2},\qquad
 \symb{-1}\pi4=(-1)^{(p-1)/4}.
\end{equation}
The first is the supplement to quartic reciprocity \cite[Theorem 4.23]{murm-Cox}; the second follows immediately from the definition.

\section{Proof of the quartic trace theorem}
\begin{proof}[Proof of Theorem~\ref{thm-murm-quartic}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quartic:proof}\ignorespaces
Put $D=s2^en$, where $s=\pm1$ and $n>0$ is odd. Lemma~\ref{lem-murm-rational4} gives
\begin{equation}\label{eq-murm-chi4}
 \symb D\pi4=(-1)^{\frac{p-1}{4}([s<0]+\frac{n-1}{2})}
 i^{eab/2}\symb\pi n4.
\end{equation}
Here $[s<0]$ is $1$ if $s<0$ and $0$ otherwise. If $p=m^2D^2+t^2>2$ is prime, then $\gcd(t,mD)=1$ and $p\nmid2D$. Thus the symbols are defined. The inequality $p>2$ is indispensable: $D=-1,m=t=1$ would otherwise be allowed in the first case.

Let $A=m|D|$. If $A$ is odd, the real part of a primary prime over $p=A^2+t^2$ is $a=\pm A$, the imaginary part is $b=\pm t$, and
\[
 \symb\pi n4=\symb in4=\leg2n.
\]
If $A$ is even, the real part is $a=\pm t$, the imaginary part is $b=\pm A$, and the same symbol is $1$.

Suppose first $D\equiv3\pmod4$. Equation~\eqref{eq-murm-chi4} is real and equals $(-1)^{t/2}\leg2n$. Primarity gives
$a=(-1)^{(A-1)/2+t/2}A$. Equation~\eqref{eq-murm-qtrace} becomes
\[
 a_p=2A(-1)^{(m-1)/2}\leg{-2}{|D|}.
\]
For $D\equiv3\pmod4$, direct use of the quadratic supplements gives $\leg{-2}{|D|}=S(D)$. If instead $D\equiv1\pmod4$, the first factor of \eqref{eq-murm-chi4} is $1$, so the extra factor $(-1)^{t/2}$ remains. In that case $\leg{-2}{|D|}=S(D)\kappa(D)$, proving parts (1) for odd $D$ and (3).

For $D\equiv2\pmod4$, write $A=2mn$. Now $a\equiv3\pmod4$, $b=\beta A$ with $\beta=\pm1$, and $ab/2$ is odd. Substitution in \eqref{eq-murm-chi4}, followed by taking the real part in \eqref{eq-murm-qtrace}, gives
\[
 a_p=2A(-1)^{[s<0]+(n-1)/2+(a-1)/2+(m-1)/2+(n-1)/2}
 =-s(-1)^{(m-1)/2}2A.
\]
Since $S(D)=-s$ in this case, part (1) follows.

For part (2), set $u=(A+t)/2$, $v=(t-A)/2$, and $\pi_0=u+vi$. Then $(1+i)\pi_0=A+ti$. If $u$ is odd, its primary associate is $\pi=(-1)^{(t-1)/2}\pi_0$; if $u$ is even, it is $\pi=i(-1)^{(A-1)/2}\pi_0$. Put $k=(n^2-1)/8$. Lemma~\ref{lem-murm-rational4} shows
$\symb{\pi_0}n4=i^{3k}$. If $\pi=\epsilon\pi_0$, the coefficient $\overline{\symb D\pi4}\epsilon$ is therefore
\[
 \begin{cases}(-1)^{(t-1)/2}i^{-3k},&u\text{ odd},\\
 (-1)^{(A-1)/2}i^{1-k},&u\text{ even}.\end{cases}
\]
Multiplying by $u+vi$ and taking twice the real part produces $\sigma A+\tau t$. The following four-row calculation covers both parities of $u$:
\[
\begin{array}{c|r|r}
k\bmod4&\sigma(-1)^{(A-1)/2}&\tau(-1)^{(t-1)/2}\\\hline
0&1&1\\1&1&-1\\2&-1&-1\\3&-1&1
\end{array}
\]
Since $D\equiv1\pmod4$, replacing $n$ by $D$ with its sign in this table gives $\sigma=S(D)(-1)^{(m-1)/2}$ and $\tau=\kappa(D)(-1)^{(t-1)/2}$. This proves (2).

If $m$ is even, or $v_2(D)\geq2$, the character in \eqref{eq-murm-chi4} is real and the odd coordinate is $\pm t$. Indeed $4\mid A$ in the even-$D$ cases; for $e=2$ the factor $\symb2\pi4^2=\leg2p$ is $1$, and for $e\geq3$ the factor $i^{ab/2}$ is $1$ because $8\mid b$. When $m$ is even and $e\leq1$, the exponent $eab/2$ is even. Equation~\eqref{eq-murm-qtrace} then gives $a_p=\pm2t$. This completes the proof of Theorem~\ref{thm-murm-quartic}.
\end{proof}

\section{Local root numbers, conductors and sign changes}\label{sec-murm-roots}
The distinction between a trace sign and a global root number is controlled by primes whose exponent in $D$ is two. For $F_\alpha:y^2=x^3+\alpha x$, reduce $v_2(\alpha)$ modulo four and write $\alpha=2^eu$ with $u$ odd. The correct $2$-adic table is
\begin{equation}\label{eq-murm-w2}
\begin{array}{c|l}
e&\text{residues for which }W_2(F_\alpha)=-1\\\hline
0&u\equiv1,5,9,11,13,15\pmod{16}\\
1&u\equiv1,3\pmod8\\
2&u\equiv1,3,5,7,11,15\pmod{16}\\
3&u\equiv5,7\pmod8
\end{array}
\end{equation}
All other entries are $+1$. Diao corrected the valuation-three row of \cite[Lemma 4.7, p.~672]{murm-VA} and the global formula in Proposition 4.8 there. The specialization above is \cite[Lemma 2.1, Proposition 2.3 and Remark 2.4]{murm-Diao}.

\begin{proposition}[Diao's corrected product]\leavevmode\clubpenalty=10000\relax\label{prop-murm-sourcecorrection}\ignorespaces
For fourth-power-free $\alpha$, the corrected product formula is
\begin{equation}\label{eq-murm-rootfull}
 w(F_\alpha)=-W_2(F_\alpha)
 \prod_{\substack{\ell\text{ odd}\\v_\ell(\alpha)\text{ odd}}}\leg{-2}\ell
 \prod_{\substack{\ell\text{ odd}\\v_\ell(\alpha)=2}}\leg{-1}\ell.
\end{equation}
\end{proposition} \sourcecredit{The inputs are \citet[Table II, p.~4]{murm-Rizzo}; \citet[Table~2, p.~1051]{murm-Halberstadt}; \citet[Table III, p.~5]{murm-Rizzo}; \citet[Table~1, p.~1049]{murm-Halberstadt}; \citet[Theorem~A]{murm-BCDT}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-sourcecorrection:proof}\ignorespaces
For $\ell\geq5$ this is Rohrlich's same proposition, since $v_\ell(\Delta)=3v_\ell(\alpha)$. At $3$, valuations $v_3(\alpha)=1,2,3$ give triples $(2,\infty,3)$, $(3,\infty,6)$, $(4,\infty,9)$ and signs $+1,-1,+1$ in \cite[Table II, p.~4]{murm-Rizzo}, or the III, $I_0^*$ and III$^*$ rows of \cite[Table~2, p.~1051]{murm-Halberstadt}. This agrees with \eqref{eq-murm-rootfull}, because $\leg{-2}3=1$ and $\leg{-1}3=-1$.

\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm-murm-root}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-root:proof}\ignorespaces
Set $\alpha=-D$ and $n=|D|/2^{v_2(D)}$. The factors with odd valuation equal $\leg{-2}n$, since even exponents disappear from the Jacobi symbol. Inspection of rows $0,1$ of \eqref{eq-murm-w2} shows
$-W_2(F_{-D})\leg{-2}n=S(D)$. This proves the quartic part of Theorem~\ref{thm-murm-root}.

For $C_D$, the isogenous integral model $y^2+Dy=x^3$ used below has $c_4=0$, $c_6=-216D^2$ and $\Delta=-27D^4$. At $3$, the triple is $(\infty,3,3)$ and $c'_6\equiv D^2\pmod9$. The II/III branches of \cite[Table II, p.~4]{murm-Rizzo}, originally \cite[Table~2, p.~1051]{murm-Halberstadt}, give $W_3=-1$ exactly when $D^2\equiv1\pmod9$. If $2\mid D$, the $2$-adic triple is $(\infty,5,4)$ with $c'_6\equiv1\pmod4$, and the corresponding branch in \cite[Table III, p.~5]{murm-Rizzo}, originally \cite[Table~1, p.~1049]{murm-Halberstadt}, gives $W_2=-1$; odd $D$ gives good reduction at $2$. Every prime $\ell\geq5$ dividing $D$ contributes $\leg{-3}\ell$, by Rohrlich's formula. Their product, including $2$, is $\leg D3$. Hence $w(C_D)=-W_3\leg D3$, as asserted. Halberstadt's historical qualification that finitely many auxiliary curves be modular is discharged by the modularity theorem \cite[Theorem~A]{murm-BCDT}. The conductor calculation follows.
\end{proof}

\begin{proposition}[Conductors of the squarefree families]\leavevmode\clubpenalty=10000\relax\label{prop-murm-conductors}\ignorespaces
For nonzero squarefree $D$,
\[
 N(E_D)=\begin{cases}32D^2&D\equiv1\pmod4,\\64D^2&D\equiv2,3\pmod4.\end{cases}
\]
For positive squarefree $D$ prime to $3$,
\[
 N(C_D)=\begin{cases}9D^2&D\equiv\pm2\pmod9,\\27D^2&\text{otherwise}.\end{cases}
\]
\end{proposition} \sourcecredit{The inputs are \citet[Section 3.2, pp.~65--68, steps 23--27]{murm-Cremona}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-conductors:proof}\ignorespaces
We use the first branches of Tate's algorithm in the explicit form of \cite[Section 3.2, pp.~65--68, steps 23--27]{murm-Cremona}. After translating the singular point to the origin, put $n=v_\ell(\Delta)$. If $v_\ell(a_6)<2$, the type is II and the conductor exponent is $n$. If this test fails but $v_\ell(b_8)<3$, the type is III and the exponent is $n-1$. If both fail but $v_\ell(b_6)<3$, the type is IV and the exponent is $n-2$. These exits also certify minimality.

For $E_D$, $\Delta=64D^3$. At an odd prime dividing squarefree $D$, no initial translation is needed and $b_8=-D^2$ has valuation $2$. The type is III, with exponent $3-1=2$, including at $3$. At $2$, if $D$ is even no translation is needed; the same $b_8$ test gives exponent $9-1=8$. If $D$ is odd translate $x=x'+1$. The coefficients become
\[
 (a_1,a_2,a_3,a_4,a_6)=(0,3,0,3-D,1-D).
\]
A further slope-one change $y=y'+x'$ makes $a_1=a_2=2$, without changing $a_6$ or $b_8$, so the initial Tate tests apply. For $D\equiv3\pmod4$, $a_6$ has valuation $1$, giving type II and exponent $6$. For $D\equiv1\pmod4$, it has valuation at least $2$, whereas
$b_8=3-6D-D^2\equiv4\pmod8$ has valuation $2$. This gives type III and exponent $5$, proving the first formula.

For the cubic family use the $3$-isogenous curve $E'_D:Y^2=X^3+16D^2$, which has the integral model $y^2+Dy=x^3$ under $X=4x$, $Y=8y+4D$. The degree-three map from $Y^2=X^3+a$ to $Y^2=X^3-27a$ is
\[
 (X,Y)\longmapsto\left(\frac{X^3+4a}{X^2},
 \frac{Y(X^3-8a)}{X^3}\right).
\]
Substitution verifies the equation; it sends the origin to the origin and has kernel consisting of the point at infinity and the two points with $X=0$. With $a=16D^2$ its target is a Weierstrass model of $C_D$. Isogenous curves have isomorphic rational Tate modules, hence equal conductors.

The model $y^2+Dy=x^3$ has discriminant $-27D^4$. At every $\ell\neq3$ dividing squarefree $D$, $a_6=b_8=0$ and $b_6=D^2$ has valuation $2$. The initial singular point is already the origin, including at $2$. Thus the type is IV and the conductor exponent is $4-2=2$. Other primes different from $3$ are good. At $3$, where $D$ is a unit, make the integral translation $x=x'-1$, $y=y'+D$. The new coefficients are
\[
 (0,-3,3D,3,-1-2D^2),\qquad b_8=3(1-D^2),\qquad n=3.
\]
If $D\not\equiv\pm2\pmod9$, $a_6=-1-2D^2$ has valuation $1$, giving type II and exponent $3$. If $D\equiv\pm2\pmod9$, $a_6$ has valuation at least $2$ and $b_8$ has valuation $2$, giving type III and exponent $2$. This proves the second formula.
\end{proof}

\subsection{The change of root number at a repeated prime}
The odd quadratic character evaluated on the absolute value of the odd part of the coefficient retains its real sign. This determines when a change in one valuation reverses the global sign.

\begin{proposition}[Changing a valuation in the two isotrivial families]\leavevmode\clubpenalty=10000\relax\label{prop-murm-flips}\ignorespaces
Write $W_4(a)=w(y^2=x^3+ax)$ and $W_6(a)=w(y^2=x^3+a)$. Let $c$ be a positive integer, let $l,\eta$ be nonzero signed squarefree integers coprime to $c$, let $p$ be a prime not dividing $c\eta$, and put $\alpha=cl$, $\beta=cp^j\eta$. The following ratios include both signs of the parameters.
\begin{enumerate}
\item Suppose $p$ is odd, $e=v_2(\alpha)$, and
$\alpha\equiv\beta\pmod {2^{e+b}}$, where $b=4$ for even $e$ and $b=3$ for odd $e$. Then
\[
 \frac{W_4(\beta)}{W_4(\alpha)}=\sgn(\alpha\beta)
 \begin{cases}
 (\frac{-1}{p}) & j\equiv2\pmod4,\\
 1 & j\equiv0,1,3\pmod4 .
 \end{cases}
\]
\item Suppose $p\geq5$ and
$\alpha\equiv\beta\pmod {2^{v_2(\alpha)+2}3^{v_3(\alpha)+2}}$.
Then
\[
 \frac{W_6(\beta)}{W_6(\alpha)}=\sgn(\alpha\beta)
 \begin{cases}
 (\frac{-3}{p}) & j\equiv2,4\pmod6,\\
 1 & j\equiv0,1,3,5\pmod6 .
 \end{cases}
\]
\end{enumerate}
Here $j$ is any nonnegative integer. The sextic and square-exponent quartic flips in \cite[Corollaries 4.5 and 4.9, pp.~671--673]{murm-VA} follow in a region of fixed sign when the indicated character is $-1$. Equal signs in the cube-exponent quartic case give equal root numbers.
\end{proposition} \sourcecredit{The inputs are \citet[Corollaries 4.5 and 4.9, pp.~671--673]{murm-VA}; \citet[Lemma 2.1, Proposition 2.3 and Remark 2.4]{murm-Diao}; \citet[\S2.1, (2.1)--(2.4)]{murm-Diao}; \citet[Lemma 4.1 and Proposition 4.3]{murm-VA}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-flips:proof}\ignorespaces
For an integer $a\ne0$ put $a_2=a/2^{v_2(a)}$. From Diao's quartic product \cite[Lemma 2.1, Proposition 2.3 and Remark 2.4]{murm-Diao}, or directly from \eqref{eq-murm-rootfull} after removing fourth powers,
\[
 W_4(a)=-W_2(y^2=x^3+ax)\,\leg{-2}{|a_2|}
 \prod_{\substack{q\text{ odd prime}\\v_q(a)\equiv2\ (4)}}\leg{-1}{q}.
\]
The congruence fixes $e$ and the signed odd unit modulo $2^b$. Hence it fixes $W_2$ by \eqref{eq-murm-w2}. The odd character $u\mapsto (\frac{-2}{u})$ on positive odd integers extends periodically modulo $8$ and takes value $-1$ at the class of $-1$. Consequently the ratio of the two Jacobi symbols is $\sgn(\alpha\beta)$. Primes of $c$ have the same valuations in the two coefficients, and the other primes dividing $l$ or $\eta$ have exponent one except for the distinguished prime in $\beta$. This proves the first formula, including $p=3$.

For the sextic family, \cite[\S2.1, (2.1)--(2.4)]{murm-Diao} expresses the root number as $-W_2W_3(\frac{-1}{|a_2|})$ times a product over $q\ge5$ with $v_q(a)\equiv2,4\pmod6$, each contributing $(\frac{-3}{q})$. The stated congruence fixes the valuations at two and three and the corresponding signed units modulo four and nine. These data fix both local root numbers by \cite[Lemma 4.1 and Proposition 4.3]{murm-VA}. The Jacobi symbol has the same real-sign ratio since $\chi_{-4}(-1)=-1$. Cancellation of the common residual prime factors proves the second formula.
\end{proof}

\begin{example}\leavevmode\clubpenalty=10000\relax\label{ex-murm-rootcounter}\label{ex-murm-rootcounter:proof}\ignorespaces
The quartic coefficients $13$ and $125$ are both $13$ modulo $16$. Each curve has local factors $-1$ at infinity, $-1$ at two and $-1$ at its remaining bad prime. Thus $W_4(13)=W_4(125)=-1$. Claude Opus 5.5 (Anthropic, maximum effort, 1 December 2026) found this pair and the sign issue in both flipping corollaries. The pair gives a positive counterexample to the second alternative of \cite[Corollary 4.9]{murm-VA}. For its first alternative, the opposite-sign coefficients $-15$ and $49$ are both $1$ modulo $16$; \eqref{eq-murm-rootfull} gives $W_4(-15)=W_4(49)=-1$. In the sextic family $-11$ and $25$ are both $25$ modulo $36$; in each case the factors at infinity, two, three and the remaining bad prime are all $-1$, so both roots are $+1$. This gives the opposite-sign counterexample to \cite[Corollary 4.5]{murm-VA}. \end{example} \sourcecredit{The inputs are \citet[Corollary 4.9]{murm-VA}; \citet[Corollary 4.5]{murm-VA}.} \begin{lemma}[Squarefree values in a fixed real rectangle]\leavevmode\clubpenalty=10000\relax\label{lem-murm-rectanglesieve}\ignorespaces
Let $F\in\Z[x,y]$ be a nonzero homogeneous binary form with no nonunit square factor in $\Z[x,y]$ and no irreducible factor of degree greater than six. Fix $M\ge1$, $S\subset(\Z/M\Z)^2$ and a closed rectangle $R\subset(0,1)^2$ of positive area. Let $N_R(X)$ count $(x,y)\in XR\cap\Z^2$ with $(x,y)\bmod M\in S$ and $q^2\nmid F(x,y)$ for all primes $q\nmid M$. Put $\rho(n)=\#\{(x,y)\bmod n:F(x,y)=0\bmod n\}$. Then
\[
 N_R(X)=\operatorname{area}(R)\frac{|S|}{M^2}X^2
 \prod_{q\nmid M}\left(1-\frac{\rho(q^2)}{q^4}\right)
 +O_{F,M,S,R}\bigl(X^2/(\log X)^{1/3}\bigr). \] \end{lemma} \sourcecredit{The inputs are \citet[Theorem 5.3, Proposition 5.5 and proof of Lemma 5.6, pp.~674--677]{murm-VA}; \citet[Lemma 5.2]{murm-VA}; \citet[Proposition 5.5 and the proof of Theorem 5.3]{murm-VA}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-rectanglesieve:proof}\ignorespaces
Use the large-square estimate in the proof of \cite[Theorem 5.3, Proposition 5.5 and proof of Lemma 5.6, pp.~674--677]{murm-VA}. For clarity we carry out the boundary calculation, which also permits a smaller first sieve cutoff. Set $\xi=(\log X)/5$, and let $P$ be the product of the primes $q\le\xi$ not dividing $M$. For $d\mid P$, the Chinese remainder theorem gives $|S|\rho(d^2)$ admissible classes modulo $Md^2$ with $d^2\mid F(x,y)$. Each has
\[
 \frac{\operatorname{area}(R)X^2}{M^2d^4}+O_{M,R}(X/d^2+1)
\]
points in $XR$. The prime-product estimate $P\le e^{2\xi}=X^{2/5}$ gives $1\le X/d^2$. With $k=1+\deg F$, the bound $\rho(d^2)/d^2\ll_F d_k(d)$ for squarefree $d$ follows from \cite[Lemma 5.2]{murm-VA}. Summing the remainders therefore costs $O_{F,M,R}(X^{7/5}(\log X)^{k-1})$. Inclusion--exclusion gives the displayed main term with the product restricted to $q\le\xi$. Extending this product costs $O_F(X^2/\log X)$ since $\rho(q^2)\ll_F q^2$.

The pairs lost to squares of primes $q>(\log X)/3$ are among the errors for the containing square $[0,X]^2$ in \cite[Proposition 5.5 and the proof of Theorem 5.3]{murm-VA}; the bound there, including the common-coordinate error, is $O_F(X^2/(\log X)^{1/3})$. For $\xi<q\le(\log X)/3$ count the $\rho(q^2)$ classes directly in the square. Their contribution is $O_F(X^2/q^2+X+q^2)$ per prime and $O_F(X^2/\log X)$ in total. These estimates complete the proof.
\end{proof}
\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-murm-fixedsign}\ignorespaces
The root-number arguments in \cite[proofs of Theorems 2.1 and 2.3, pp.~680--682]{murm-VA} hold with their original geometric and parity hypotheses.
\end{corollary} \sourcecredit{The inputs are \citet[proofs of Theorems 2.1 and 2.3, pp.~680--682]{murm-VA}; \citet[Corollary 5.8]{murm-VA}; \citet[Theorem 1.1]{murm-Diao}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-fixedsign:proof}\ignorespaces
Choose a rational point of $(0,1)^2$ off the zero set of the nonzero binary form in the relevant theorem. Continuity gives a closed rectangle of positive area there on which the form has one nonzero sign. By homogeneity it has that sign also on $XR$. Use this same rectangle in the two applications of \cite[Corollary 5.8]{murm-VA}. Lemma~\ref{lem-murm-rectanglesieve} multiplies both positive local densities by its area. The local conditions still ensure primitive pairs: away from the distinguished prime the remaining factor is squarefree, and at that prime one coordinate is a unit. Consequently each set yields infinitely many distinct rational base points. The sextic construction uses exponent $2+6k$ with $p\equiv2\pmod3$, and the quartic construction uses exponent $2+4k$ with $p\equiv3\pmod4$. Proposition~\ref{prop-murm-flips} makes the signs in the two sets opposite in either case. This supplies the step needed by the published density proofs. Diao's \cite[Theorem 1.1]{murm-Diao} gives limiting root-number frequencies under his binary-form hypotheses.
\end{proof}
\section{Cubic reciprocity and the exact formulas}
Put $\omega=e^{2\pi i/3}$. For a split rational prime $p>3$ with $p\nmid D$, take the unique associate $\pi=a+b\omega$ satisfying $\pi\equiv2\pmod3$. Define the cubic residue symbol by $\symb z\pi3\equiv z^{(p-1)/3}\pmod\pi$. Then
\begin{equation}\label{eq-murm-ctrace}
 a_p(C_D)=-2\Rea\left(\overline{\symb D\pi3}\,\pi\right).
\end{equation}
To check its sign from the cited CM theorem, apply \cite[Theorem 5.7]{murm-RS} to $Y^2=X^3+16(-27D^2)$. Its primary generator is $-\pi\equiv1\pmod3$. Since $-27=(1+2\omega)^6$, its sextic symbol is the cubic symbol of $D$, giving exactly \eqref{eq-murm-ctrace}. This also explains why $p=3$ must be excluded.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-murm-rational3}\ignorespaces
If $n>0$ is prime to $3$ and $r\in\Z$ is prime to $n$, then
\[
 \symb rn3=1,\quad
 \symb\omega n3=\omega^{(n^2-1)/3},\quad
 \symb{1-\omega}n3=\omega^{-(n^2-1)/3}.
\]
For a primary prime $\pi\nmid3n$ one has $\symb n\pi3=\symb\pi n3$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 4.12]{murm-Cox}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-rational3:proof}\ignorespaces
At an inert prime $\ell\equiv2\pmod3$, rational numerators have trivial symbol because $(\ell+1)/3$ is an integer and $r^{\ell-1}=1$. Frobenius is conjugation and
$(1-\omega)^{\ell-1}=-\omega^2$, whence its symbol is $\omega^{2(\ell+1)/3}$. This is $\omega^{-(\ell^2-1)/3}$ because $(\ell+1)^2$ is divisible by $9$. The formula for $\omega$ follows from its order.
At a split prime, conjugate rational symbols cancel. Using $1-\omega^2=-\omega^2(1-\omega)$ gives the third formula, and the second is its direct unit calculation. Multiplicativity follows from $(x^2-1)(y^2-1)\equiv0\pmod9$ for $3\nmid xy$. Cubic reciprocity \cite[Theorem 4.12]{murm-Cox} gives the last assertion, since a sign change has trivial cubic symbol.
\end{proof}

\begin{theorem}[Full cubic trace formula]\leavevmode\clubpenalty=10000\relax\label{thm-murm-cubicfull}\ignorespaces
Let $D>0$ and $m\geq1$ be integers, let $b\in\Z$, assume $3\nmid D$, and put $A=mD$ and $J=(D^2-1)/3\pmod3$.
\begin{enumerate}
\item If $A+b\not\equiv0\pmod3$ and $p=A^2-Ab+b^2>3$ is prime, let $\eps\omega^j(A+b\omega)$ be primary. Then
\[
 a_p(C_D)=-2\eps\Rea\bigl(\omega^{j-J(j+1)}(A+b\omega)\bigr).
\]
\item If $A+b\equiv0\pmod3$ and $p=(A^2-Ab+b^2)/3>3$ is prime, put $\pi_0=(A+b\omega)/(1-\omega)$ and let $\eps\omega^j\pi_0$ be primary. Then
\[
 a_p(C_D)=-2\eps\Rea\bigl(\omega^{j-J(j+2)}\pi_0\bigr).
\]
\end{enumerate}
The unit $\eps\omega^j$ is unique. Squarefreeness and cube-freeness are unnecessary for these identities.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-cubicfull:proof}\ignorespaces
Both prime hypotheses imply $\gcd(b,D)=1$ and $p\nmid D$. In the second case $A+b\equiv0\pmod3$ makes $\pi_0=((2A-b)+(A+b)\omega)/3$ integral. As $p\neq3$, it has a unique primary associate.
Modulo $D$, the first primary prime is $\eps\omega^{j+1}b$. Lemma~\ref{lem-murm-rational3} and reciprocity make its symbol $\omega^{J(j+1)}$. In the second case divide this residue by $1-\omega$; its symbol becomes $\omega^{J(j+2)}$. Equation~\eqref{eq-murm-ctrace} proves both formulas.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-cubicvertex}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-cubicvertex:proof}\ignorespaces
Here is the complete unit calculation needed to deduce Theorem~\ref{thm-murm-cubicvertex}. For the first form, write $a_p=cA+db$. When $D\equiv1,4,5,8\pmod9$, put $s=w(C_D)\leg m3$. The possible pairs are
\[
 (c,d)\in\{(2s,-s),(s,s)\}.
\]
This follows by multiplying $1,\omega,\omega^2$ into $A+b\omega$ modulo $3$ and choosing its sign to make the constant coordinate $2$ and the $\omega$ coordinate $0$. For completeness the signs for $m\equiv1,2\pmod3$ are
\[
\begin{array}{c|rr|r}
D\bmod9&s\ (m\equiv1)&s\ (m\equiv2)&J\\\hline
1&1&-1&0\\4&-1&1&2\\5&1&-1&2\\8&-1&1&0
\end{array}
\]
Each pair has $c+d/2=3s/2$ and $d=\pm1$. Multiplying by $w(C_D)$ gives part (1) of Theorem~\ref{thm-murm-cubicvertex}. For the second form $D\equiv2,7\pmod9$ gives $J=1$, so $j-J(j+2)\equiv1$. As $\Tr(\omega/(1-\omega))=-1$ and $\Tr(\omega^2/(1-\omega))=0$, the formula is $a_p=\eps A$. Primarity shows $\eps=w(C_D)\leg m3$; the two rows $(D\bmod9,m\bmod3)=(2,1),(2,2)$ have signs $+,-$, and the rows for $D\equiv7$ have signs $-,+$. This proves part (2).
\end{proof}

\section{The local prime factors and their squarefree average}
For an odd prime $\ell\mid A$, the polynomial $T^2+A^2$ has exactly one root modulo $\ell$. Its local factor is therefore $1$. For $\ell\nmid A$ it has $1+\leg{-1}\ell$ roots. At $2$ it has one root, so again the local factor is $1$. Consequently
\begin{equation}\label{eq-murm-constantcorrect}
 C_A=\prod_{\substack{\ell>2\\\ell\nmid A}}
 \left(1-\frac{\chi(\ell)}{\ell-1}\right),\qquad \chi=\chi_{-4}.
\end{equation}
In particular $C_3=(2/3)C_1$ and $C_5=(4/3)C_1$. The factor at a prime dividing $A$ is neither zero nor $\ell/(\ell-1)$: both the numerator and denominator of the local probability ratio contain $1-1/\ell$.

The convergence follows from the identity
\begin{equation}\label{eq-murm-c1absolute}
 C_1=\frac4\pi\prod_{\ell\equiv1\ (4)}
 \left(1-\frac1{(\ell-1)^2}\right)
 \prod_{\ell\equiv3\ (4)}\left(1+\frac1{\ell^2-1}\right).
\end{equation}
Indeed multiply each local factor of $1/L(1,\chi)=4/\pi$ by the indicated absolutely convergent correction. This also specifies the order of the conditionally convergent expression in \eqref{eq-murm-constantcorrect}.

\begin{proof}[Proof of Theorem~\ref{thm-murm-mean}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-mean:proof}\ignorespaces
The finite modification formula for $C_A/C_1$ follows at once from \eqref{eq-murm-constantcorrect}. Put
\[
 a_\ell=\frac{\chi(\ell)}{\ell-1-\chi(\ell)},\qquad
 a(d)=\prod_{\ell\mid d}a_\ell
\]
for odd squarefree $d$, and set $a(1)=1$. For fixed $m$, expand the finite product:
\[
 C_{mD}=C_m\sum_{\substack{d\mid D\\(d,2m)=1}}\mu^2(d)a(d).
\]
The proportion of squarefree positive integers divisible by a fixed squarefree $d$ tends to $\prod_{\ell\mid d}(\ell+1)^{-1}$. To see this without a probabilistic assumption, write $D=dk$; squarefreeness asks that $k$ be squarefree and prime to $d$. Inclusion--exclusion, using $\mu^2(k)=\sum_{r^2\mid k}\mu(r)$, gives density
\[
 \frac1d\prod_{\ell\mid d}\left(1-\frac1\ell\right)
 \prod_{\ell\nmid d}\left(1-\frac1{\ell^2}\right)
 =\frac1{\zeta(2)}\prod_{\ell\mid d}\frac1{\ell+1}.
\]
The interchange of the mean and the divisor expansion is justified by an absolute majorant. For large $X$, the squarefree count is at least $cX$ for some $c>0$, and the relative number divisible by $d$ is at most $c^{-1}/d$. Furthermore
\[
 \sum_{d\text{ odd squarefree}}\frac{|a(d)|}{d}
 =\prod_{\ell>2}\left(1+\frac{|a_\ell|}{\ell}\right)<\infty.
\]
Dominated convergence now gives
\[
 \lim_X\frac{\sum_{D\leq X}\mu^2(D)C_{mD}}{\sum_{D\leq X}\mu^2(D)}
 =C_m\prod_{\substack{\ell>2\\\ell\nmid m}}\left(1+\frac{a_\ell}{\ell+1}\right).
\]
For $\ell\mid m$, the ratio between its forced local contribution and the mean local contribution is
\[
 \frac{1+a_\ell}{1+a_\ell/(\ell+1)}
 =\frac{\ell^2-1}{\ell^2-1-\chi(\ell)\ell}.
\]
Finally, the mean local factor is $1-\chi(\ell)\ell/(\ell^2-1)$. Dividing it by $1-\chi(\ell)/\ell$ gives $1-\chi(\ell)/((\ell^2-1)(\ell-\chi(\ell)))$, proving the stated absolutely convergent expression for $B$.
\end{proof}
The same limit holds when $D$ is restricted to any squarefree-compatible fixed residue class modulo a power of $2$: the odd-prime densities in the proof do not change. Partial summation also gives the corresponding weighted mean with weight $D^2$ on a fixed multiplicative interval. The absolutely convergent products give $B\approx1.30296$; this decimal is an approximation, whereas the Euler product is the asserted exact value.

\section{The density of a distinguished Gaussian line}
We now prove that the inverse-square-root contribution is an averaged prime theorem, not just a real-variable heuristic. Throughout this section $m$ is fixed and odd, $r$ is $2$ or $3$, and $\chi=\chi_{-4}$. Put $\kappa_0=2/\pi^2$, the density of squarefree integers in either of these residue classes modulo $4$.

\paragraph{The angular variable in prime-element counting.}
We spell out the uniformity used in this chapter, following
\cite[\S6, scope of the prime-element estimate]{IIIBCMProfiles}.
The two fields $K=\Q(i),\Q(\sqrt{-3})$ have class number one
and respectively $w=4,6$ units. The logarithmically weighted
prime-element sum in a convex region of diameter $O(X)$ inside
$|z|\ll X$, in one invertible residue class modulo $\mathfrak q$,
has main term
\[
           \frac{w}{\pi\varphi_K(\mathfrak q)}
                 \operatorname{area}(\mathcal C),
       \qquad
          \varphi_K(\mathfrak q)=|(\mathcal O_K/\mathfrak q)^\times|.
\]
For $N\mathfrak q\le(\log X)^A$ this is
\cite[Theorem~1.2.1]{murm-Kai}, with error
$O_{K,A}(X^2\exp(-c_A\sqrt{\log X}))$. To see the normalization
directly, put $Y_1=Y_2=\sqrt x$ in Mitsui's sector formula
\cite[(4.1), p.~35]{IIIBMitsui}. A sector of angle $2\pi\theta$
and squared radius $x$ has area $\pi\theta x$. The main term in
the count is $w\theta\int_2^x dt/\log t$ divided by
$\varphi_K(\mathfrak q)$. Partial summation gives the stated
coefficient. One may discard $t\le\sqrt x$ at a cost
$O(\sqrt x\log x)$ by counting lattice points, and enlarge $A$
by one on the rest. Differences give annular sectors.

For the larger moduli of Theorem~\ref{thm-murm-exponentialcutoff}
one needs the range of \cite[Theorem~3.1.1]{murm-Kai}. In reading
the intermediate character estimates
\cite[Theorems~2.3.1--2.3.2]{murm-Kai}, separate the principal
pole, exclude radial twists and retain the angular index. Indeed
$L(s,N^{it})=\zeta_K(s-it)$ has a pole at $1+it$, for the same
finite modulus at every $t$. The characters in Kai's angular
approximation are trivial on the positive real axis
\cite[\S4.1 and Proposition~C.2.2]{murm-Kai}.
To see precisely which estimates suffice, expand the congruence by
characters $\chi$ of $(\mathcal O_K/\mathfrak q)^\times$ and the
angle in modes $e^{i\ell\arg z}$. Summing over the generators of
an ideal kills the mode unless
\[
                 \chi(u)u^\ell=1
                 \quad(u\in\mathcal O_K^\times).
\]
Each surviving term is $w$ times an ideal sum,
with character $(z)\mapsto\chi(z)(z/|z|)^\ell$. This accounts
for the units in \cite[(2.9), p.~16]{IIIBMitsui}.

At $\ell=0$ the finite-order prime ideal theorem
\cite[Theorem~2.3.2, finite-order case]{murm-Kai} gives the
principal main term $x$ up to norm $x$, a possible real character
term and an error $O_K(x\exp(-c\sqrt{\log x}))$ for
$N\mathfrak q\le\exp(c_1\sqrt{\log x})$ with $c_1$ small.
Lemma~\ref{lem-murm-rationalmodulusexception} excludes that real
zero on reducing the zero-free constant if necessary. A real zero
outside the reduced region contributes at most the same order of
error, with a smaller $c$. For $\ell\ne0$, Mitsui's parameter
$V_\lambda$ is $1+2|\ell|$ in these fields. His bound for the
logarithmically weighted sum over prime ideals is
\[
 \ll_K x\log V_\lambda\log x\,
  \exp\left(-\frac{c_K\log x}{\sqrt{\log x}+\log V_\lambda}\right)
\]
for $N\mathfrak q<\exp(\sqrt{\log x})$
\cite[\S2, (2.7)--(2.8) and Lemma~5, pp.~14--16]{IIIBMitsui}.

Here is the one-dimensional approximation behind
\cite[(4.1)--(4.3) and Appendix~B]{murm-Kai}. Take
$Y=\lfloor\exp(\eta\sqrt{\log x})\rfloor$ and $M=\sqrt Y$.
Bound the indicator of an arc above and below by ramps of width
$1/M$ at the endpoints. Their integrals differ by $O(1/M)$,
also for arcs shorter than $2/M$, where the lower bound may be
zero. Convolution with the Fej\'er kernel of order $Y$ uses
$|\ell|<Y$ and changes the ramps by $O(M\log Y/Y)$ uniformly.
Indeed the kernel is $\ll\min(Y,1/(Yt^2))$ at distance $|t|$
from the origin, and the ramps have Lipschitz constant $O(M)$.
Add and subtract this uniform error to retain the bounds.
There are $O(\varphi_K(\mathfrak q)Y)$ terms with bounded
coefficients. Choose $\eta$ and $c_1$ sufficiently small.
The two errors of approximation and the sum of all the character
errors then have exponential savings in $\sqrt{\log x}$.
The same reasoning applies to sector differences with radii
between $X^{1/2}$ and a fixed multiple of $X$, since one may
decrease the modulus constant again. The smaller disk costs
$O(X\log X)$.

Finally divide a disk of radius $O(X)$ into $J$ angular and $J$
radial intervals. Cells meeting the boundary of a convex set
lie within $O(X/J)$ of a curve of length $O(X)$, hence have
total area $O(X^2/J)$. Use inner and outer sums of sectors,
with the same convention on common edges. The errors from
counting are multiplied by $O(J^2)$. Taking
$J=\lceil\exp(\eta'\sqrt{\log X})\rceil$ with $\eta'$ sufficiently
small proves the required uniform convex-region estimate.
For logarithmic moduli the same subdivision applied directly
to (4.1) of Mitsui gives the first assertion independently of
the result on real zeros. For a power of $X$ the argument changes
at \eqref{eq-murm-smoothangular}.

\begin{lemma}[Gaussian primes with a squarefree coordinate]\leavevmode\clubpenalty=10000\relax\label{lem-murm-gaussiansquarefree}\ignorespaces
For every smooth function $F$ supported in a compact subset of $(0,\infty)\times[0,\infty)$, and every $K>0$,
\begin{multline}\label{eq-murm-gaussianaverage}
 \sum_{D\equiv r\ (4)}\mu^2(D)
 \sum_{\substack{t\geq0\\m^2D^2+t^2\text{ prime}}}
 \log(m^2D^2+t^2)F(D/X,t/X)\\
 =\kappa_0B_mX^2\int_0^\infty\int_0^\infty F(u,v)\,dv\,du
 +O_{m,F,K}\bigl(X^2(\log X)^{-K}\bigr).
\end{multline}
Here smoothness at $v=0$ means restriction of a smooth function defined in a neighborhood of the support. \end{lemma} \sourcecredit{See \citet[(4.1), p.~35]{IIIBMitsui}
and \citet[Theorem~1.2.1]{murm-Kai}.}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-gaussiansquarefree:proof}\ignorespaces
For $K_0=\Q(i)$, Mitsui's theorem as stated in \cite[Theorem 1.2.1]{murm-Kai} is
\begin{equation}\label{eq-murm-mitsui}
 \sum_{\substack{\pi\in\mathcal C\text{ prime element}\\\pi\equiv a\pmod q}}
 \log N\pi
 =\frac4{\pi\varphi_{K_0}(q)}\operatorname{area}(\mathcal C)
 +O_A\left(X^2e^{-c_A\sqrt{\log X}}\right).
\end{equation}
It is uniform for convex open $\mathcal C$ in a fixed box of side $O(X)$, for rational integers $q$ with $N(q)=q^2\leq(\log X)^A$, and for invertible residue classes $a$ in $\Z[i]/q\Z[i]$. Here $\varphi_{K_0}(q)$ counts those invertible classes. The coefficient follows from $w_{K_0}=4$, $h_{K_0}=R_{K_0}=1$, $r_1=0$, $r_2=1$; area is ordinary Lebesgue measure. Two-dimensional partial summation extends \eqref{eq-murm-mitsui} to the fixed smooth weights used below. Rectangles suffice, and their boundary can be handled by taking limits of open rectangles. Prime elements of degree two lie on the axes and contribute at most $O(X\log X)$; they may be discarded. The remaining norms are rational primes.

Because $D\equiv r\pmod4$, the squarefree expansion involves only odd divisors:
\[
 \mu^2(D)=\sum_{\substack{d^2\mid D\\d\text{ odd}}}\mu(d).
\]
Truncate it at $d\leq M$, where $M$ is a power of $\log X$. On the support of $F$, both $D$ and $t$ are $O(X)$. Ignoring primality bounds the discarded terms by
\[
 O_F\left(X\log X\sum_{M<d\ll\sqrt X}
 \left(\frac X{d^2}+1\right)\right)
 =O_F\left(\frac{X^2\log X}{M}+X^{3/2}\log X\right).
\]
For a fixed odd squarefree $d$, the two conditions on $D$ are equivalent to
$D\equiv rd^2\pmod{4d^2}$. Write the Gaussian element as $x+it$ with $x=mD$ and take $q=4md^2$. Its real part is fixed modulo $q$, while its imaginary part runs over every residue making the Gaussian element invertible modulo $q$.

The ratio between the number of allowed imaginary residues and $\varphi_{K_0}(q)$ is
\begin{equation}\label{eq-murm-localunitcount}
 \frac14\prod_{\ell\mid md}
 \frac1{\ell^{v_\ell(m)+2[\ell\mid d]}(1-\chi(\ell)/\ell)}.
\end{equation}
Indeed, at $2$ the real part has a fixed parity, and exactly two of the four imaginary residues have the opposite parity; $\varphi_{K_0}(4)=8$. At an odd $\ell\mid md$, the real part vanishes modulo $\ell^e$, where $e=v_\ell(m)+2[\ell\mid d]$. Invertibility says that $t$ is prime to $\ell$. Thus there are $\ell^e(1-1/\ell)$ allowed residues, whereas
\[
 \varphi_{K_0}(\ell^e)=\ell^{2e}(1-1/\ell)(1-\chi(\ell)/\ell).
\]
This proves \eqref{eq-murm-localunitcount}, including the case $\ell\mid\gcd(m,d)$.

The Jacobian $dx\,dt=m\,dD\,dt$ cancels the factor $m^{-1}$ in \eqref{eq-murm-localunitcount}. Consequently the main coefficient for $d$ in the $(D,t)$ coordinates is
\[
 k_{m,d}=\frac1\pi
 \prod_{\ell\mid m}(1-\chi(\ell)/\ell)^{-1}
 \prod_{\ell\mid d}\ell^{-2}
 \prod_{\substack{\ell\mid d\\\ell\nmid m}}(1-\chi(\ell)/\ell)^{-1}.
\]
The sum over invertible residue classes and $d\leq M$ costs only a fixed power of $\log X$. It is therefore absorbed by the exponential error in \eqref{eq-murm-mitsui}. Also $k_{m,d}\ll_{m,\epsilon}d^{-2+\epsilon}$, so its absolutely convergent sum has a tail $O_{m,\epsilon}(M^{-1+\epsilon})$. We obtain the coefficient
\begin{align*}
 k_m&=\sum_{d\text{ odd}}\mu(d)k_{m,d}\\
 &=\frac1\pi\prod_{\ell\mid m}\frac{1-1/\ell^2}{1-\chi(\ell)/\ell}
 \prod_{\substack{\ell>2\\\ell\nmid m}}
 \left(1-\frac1{\ell(\ell-\chi(\ell))}\right).
\end{align*}
Since $\kappa_0=\tfrac14\prod_{\ell>2}(1-1/\ell^2)$, multiplying the absolutely convergent formula for $B$ by $\kappa_0$ gives
\[
 \kappa_0 B=\frac1\pi\prod_{\ell>2}
 \left(1-\frac1{\ell(\ell-\chi(\ell))}\right).
\]
At a prime dividing $m$, the necessary modification is exactly
$(\ell^2-1)/(\ell^2-1-\chi(\ell)\ell)$. Hence $k_m=\kappa_0 B_m$. Choosing a sufficiently large fixed power of $\log X$ for $M$ proves \eqref{eq-murm-gaussianaverage} with the asserted error.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-linedensity}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-linedensity:proof}\ignorespaces
Let $U=\int_0^\infty u^2\Phi(u)\,du$ and $H=\int_0^\infty h(y)\,dy$. The prime number theorem in the progression $1\pmod4$, followed by partial summation, gives uniformly on the twist interval
\[
 \sum_{p\equiv1\ (4)}(\log p)h\left(\frac p{64D^2}\right)
 =32D^2H+O_h\left(D^2e^{-c\sqrt{\log D}}\right).
\]
Primes dividing $2D$ do not enter the support for sufficiently large $X$. Elementary squarefree counting in the fixed progression gives
$\sum_{D\equiv r\ (4)}\mu^2(D)\Phi(D/X)D^2=\kappa_0X^3U+O_\Phi(X^{5/2})$. Therefore
\[
 Z_X=32\kappa_0X^3UH+O_{\Phi,h,K}(X^3(\log X)^{-K}).
\]
The conductor formula used here follows from the local conductor exponent $2$ at every odd prime dividing squarefree $D$, together with exponent $6$ at $2$ for $D\equiv3\pmod4$ and exponent $8$ for $D\equiv2\pmod4$; the latter is $6+2v_2(D)$.

Theorems~\ref{thm-murm-quartic} and \ref{thm-murm-root} give $w(E_D)a_p(E_D)=2mD\chi(m)$ on the line. Apply Lemma~\ref{lem-murm-gaussiansquarefree} with
\[
 F(u,v)=u\Phi(u)h\left(\frac{m^2u^2+v^2}{64u^2}\right).
\]
The support is compact because $u$ stays away from zero. Setting $v=us$ yields
\[
 L_{m,X}=2m\chi(m)\kappa_0B_mX^3U
 \int_0^\infty h\left(\frac{m^2+s^2}{64}\right)ds
 +O_{m,\Phi,h,K}(X^3(\log X)^{-K}).
\]
Writing $y_m=m^2/64$ gives $s=8\sqrt{y-y_m}$ and
$ds=4(y-y_m)^{-1/2}dy$. Division by $Z_X$ proves the logarithmically weighted formula.
On the joint support $\log p=2\log X+O_{m,\Phi,h}(1)$. Removing that weight from numerator and denominator changes the ratio by $O(1/\log X)$: the summands of the line numerator have the fixed sign $\chi(m)$, so its absolute error is controlled by its total mass. The finite-sum statement follows by addition.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-murm-allquartic}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-allquartic:proof}\ignorespaces
The proof of Lemma~\ref{lem-murm-gaussiansquarefree} also works for the residue class $1\pmod4$. Consequently it handles negative $D$ in the first prime form after replacing the Gaussian real coordinate by $m|D|$. The signs in Theorems~\ref{thm-murm-quartic} and \ref{thm-murm-root} still give $wa_p=\chi(m)2m|D|$.

It remains to treat $D\equiv1\pmod4$ and the companion form. Write $n=|D|$ and
\[
 z=x+iy=\frac{mn+t}{2}+i\frac{t-mn}{2}.
\]
Then $Nz=(m^2n^2+t^2)/2=p$, and the change from $(n,t)$ to $(x,y)$ has Jacobian $m/2$. For an odd squarefree sieve divisor $d$, the condition on $n$ fixes $x-y$ modulo $4md^2$. At an odd $\ell\mid md$, the condition is $x\equiv y\pmod{\ell^e}$, and invertibility is equivalent to $\ell\nmid x$ because $\ell\neq2$. Thus the local factor is exactly the odd-prime factor in \eqref{eq-murm-localunitcount}. At $2$, a fixed odd value of $x-y\pmod4$ leaves four invertible pairs modulo $4$, out of $\varphi_{K_0}(4)=8$. Its factor is $1/2$, twice the previous $1/4$, and this is canceled by the extra $1/2$ in the Jacobian. The density in $(n,t)$ coordinates is therefore again $\kappa_0B_m$.

The trace formula now reads
\[
 w(E_D)a_p(E_D)=\chi(m)mn+
 w(E_D)\kappa(D)\chi(t)t.
\]
The second term has zero main term. To check this, refine the sieve progressions by fixing $D\pmod{16}$ and $t\pmod4$. For every fixed odd value $a=x-y\pmod{16}$ there are sixteen pairs $(x,y)$ modulo $16$ with that difference. All are invertible in $\Z[i]/16\Z[i]$, and exactly eight have $x+y\equiv1\pmod4$ and eight have $x+y\equiv3\pmod4$. The odd-prime factors do not depend on this choice, by the Chinese remainder theorem. Mitsui's theorem therefore gives equal main terms with opposite signs for $\chi(t)$. The squarefree truncation and the weight $t=O(X)$ have the same error estimates as before. This proves cancellation even when $w(E_D)\kappa(D)$ is fixed in each residue class.

For this companion form, $p/N_D=(m^2+(t/n)^2)/64$, just as before. The principal trace is half as large, $\chi(m)mn$, and the split-prime denominator $N_D/2=16n^2$ is also half as large. Thus the limiting ratio is unchanged. Each of the six choices of sign and squarefree-compatible residue class of $n\pmod4$ has density $\kappa_0$. Summing them preserves the common ratio.

For $|D|>1$, two distinct odd indices cannot select the same prime. Uniqueness of the representation of a split prime as a sum of two squares reduces any overlap to swapping the two coordinates. In the first form parity prevents that swap from giving two odd indices; in the companion form it would force $D\mid t$ and hence $D^2\mid2p$, which is impossible. Since $h$ has bounded support, only finitely many $m$ can occur. Addition proves the displayed density and its error. For removing the logarithmic weight, the absolute trace is $O(X)$ and Lemma~\ref{lem-murm-gaussiansquarefree} bounds the total line mass, including the companion term; the same $O(1/\log X)$ comparison applies.

Finally, the sieve proof applies to piecewise smooth weights and rectangular twist cutoffs on any interval $\eta X\leq|D|\leq X$, with fixed $\eta>0$. This follows directly from the rectangular form of \eqref{eq-murm-mitsui} and partial summation. The omitted range $|D|<\eta X$ contributes $O((\eta X)^3)$ to the logarithmically weighted line numerator and denominator, once $\eta X$ is large, by the same estimates on dyadic intervals. The finitely many remaining small twists contribute $O(1)$. Divide by the main denominator of size $X^3$, let $X\to\infty$, and then let $\eta\to0$. The unweighted version follows likewise, using dyadic bounds $O(T^3/\log T)$ for $|D|\asymp T$ and treating $T\leq\sqrt X$ trivially. This proves the final assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-quarticother}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticother:proof}\ignorespaces
Fix $D\pmod{16}$ and $m$. In the first case $t$ is odd, and the primary real coordinate of the prime over $p$ is $\chi(t)(-1)^{m|D|/2}t$. Formula~\eqref{eq-murm-chi4} then gives
\[
 a_p(E_D)=\epsilon(D,m)\chi(t)2t,\qquad
 \epsilon(D,m)=\begin{cases}1&D\equiv3\pmod4,\\
 (-1)^{m/2}&D\equiv1,2\pmod4.
 \end{cases}
\]
For odd $D$, the exponent before simplification is
$(mD/2)((D+1)/2)$; for even squarefree $D$, the supplement for $2$ gives $(-1)^{m/2}$. Thus the factor apart from $\chi(t)$ is constant in each of the fixed classes. The second case is exactly part (3) of Theorem~\ref{thm-murm-quartic}, whose remaining sign is $(-1)^{t/2}$.

For the third case put $A=m|D|$, $k=(D^2-1)/8\pmod4$, and let $\chi_8$ be the primitive quadratic character modulo $8$. The companion calculation in the proof of Theorem~\ref{thm-murm-quartic} gives, before using $D\equiv1\pmod4$, the additional factor
\[
 (-1)^{(p-1)/4}=\chi_8(A)\chi_8(t)
 \quad\text{when }D\equiv3\pmod4.
\]
More explicitly the trace is
\[
 a_p(E_D)=\chi_8(A)\chi_8(t)
 \bigl(\sigma_k\chi(A)A+\tau_k\chi(t)t\bigr),
\]
where $(\sigma_k,\tau_k)$ for $k=0,1,2,3$ are $(1,1),(1,-1),(-1,-1),(-1,1)$. Hence its two continuous linear terms have the respective phases $\chi_8(t)$ and $\chi_8(t)\chi(t)=\chi_{-8}(t)$, each of mean zero on the odd residues modulo $8$.

In all three cases refine the sieve congruences to distinguish the indicated classes of $t$. For the undivided norm, a fixed real coordinate and the allowed imaginary coordinates give equal unit counts for $t\equiv1,3\pmod4$, or for $t\equiv0,2\pmod4$, respectively. For the divided norm, fix $x-y=A\pmod{16}$ in the coordinates of the preceding proof. All sixteen pairs are units, and each odd class of $x+y\pmod8$ occurs four times. The odd-prime conditions are independent of these refinements. Mitsui's theorem with the squarefree truncation consequently gives equal main integrals with opposite or zero-sum phases. Multiplication by $w(E_D)$, constant on $D\pmod{16}$, preserves each cancellation. The trace weights are $O(X)$, so the error is $O_K(X^3(\log X)^{-K})$. Division by the denominator proves the assertion, and the absolute-mass argument already used removes the logarithmic weights. Only finitely many $m$ occur for compactly supported $h$.

Finally, even $mD$ forces even $t$ for the divided expression to be integral, and then the expression is even. It cannot be a prime larger than two.
\end{proof}

\section{Further Gaussian directions and a convergent smoothed series}\label{sec-murm-directions}
\begin{proof}[Proof of Theorem~\ref{thm-murm-rotated}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-rotated:proof}\ignorespaces
Write $\beta=\gamma^4=u+iv$ and $Q=G^4=u^2+v^2$. Primitivity and odd norm give $\gcd(u,v)=1$, $u\equiv1\pmod4$, $v\equiv0\pmod4$, and every prime dividing $G$ is $1\pmod4$. Also $u,v$ are nonzero. If a prime $\ell\mid G$ divided $ux+vy$, reduce
\[
 2(ux+vy)=\bar\beta\pi+\beta\bar\pi
\]
modulo the Gaussian prime dividing $\gamma$ above $\ell$. The other conjugate does not divide $\gamma$, so this would force that Gaussian prime to divide $\pi$, and hence $p=\ell$. The hypotheses exclude this. Thus $(sD,G)=1$.

Put $T=-vx+uy$, so $\bar\beta\pi=sD+iT$. Modulo $D$, both $T$ and $\bar\beta$ are units, and $\bar\beta$ is a fourth power. Lemma~\ref{lem-murm-rational4} gives
\[
 \symb\pi D4=\symb iD4=\leg2D.
\]
Since $D\equiv3\pmod4$, reciprocity and the supplement for $-1$ give
$\symb D\pi4=(-1)^{(p-1)/4}\leg2D$.
Primarity implies $(-1)^{(p-1)/4}=\chi(x)$, whereas
$S(D)=-\leg2D$ and $\chi(x)=\chi(sD)=-\chi(s)$.
The exact trace formula follows from \eqref{eq-murm-qtrace}.

For a fixed signed index $s=\pm m$, use the real coordinates $(D,T)$:
\[
 x=\frac{usD-vT}{Q},\qquad y=\frac{vsD+uT}{Q},\qquad
 p=\frac{m^2D^2+T^2}{Q}.
\]
The absolute Jacobian is $m/Q$. Apply Mitsui's theorem and the squarefree expansion to the line $ux+vy=sD$ as in Lemma~\ref{lem-murm-gaussiansquarefree}. At $2$, the condition $D\equiv3\pmod4$ fixes $x\pmod4$, and primarity fixes $y\pmod4$. There is one allowed unit class out of $\varphi_{\Q(i)}(4)=8$, rather than the two classes of the earlier unnormalized prime-element calculation. At an odd prime $\ell\nmid G$ dividing $md$, the linear form has zero value modulo $\ell^{v_\ell(m)+2[\ell\mid d]}$. Its kernel is generated by $(-v,u)$, whose norm is $Q$, a unit modulo $\ell$. The unit count is therefore exactly the factor in \eqref{eq-murm-localunitcount}. If $\ell\mid\gcd(d,G)$, there are no invertible prime classes by the first paragraph. Those sieve terms are zero.

It follows that, for either sign of $s$, the prime density per $dD\,dT$ is
\[
 \frac{\kappa_0B_m}{2Q}
 \prod_{\ell\mid G}\left(1-\frac1{\ell(\ell-1)}\right)^{-1}
 =\frac{\kappa_0B_mP(G)}{2Q}.
\]
Here $(m,G)=1$, so removing the squarefree sieve factor at $\ell\mid G$ removes exactly $1-1/(\ell(\ell-1))$. The discarded square divisors and the finitely many residue classes have the same logarithmic errors as before, with constants allowed to depend on $\gamma$ and $m$.

The trace is
\[
 2\chi(s)x=\frac{2\chi(s)}Q(usD-vT).
\]
The region and its smooth weight are even in $T$, so the second term has zero main integral. The two signs of $s$ have the same remaining integral, since $s\chi(s)=m\chi(m)$. Set $z=T/D$ and $y_m=m^2/(64Q)$. Integration over the full real $z$-axis gives
\[
 \int_{-\infty}^{\infty}h\left(\frac{m^2+z^2}{64Q}\right)dz
 =8\sqrt Q\int_{y_m}^{\infty}\frac{h(y)}{\sqrt{y-y_m}}\,dy.
\]
Consequently the numerator's coefficient is
$16u\chi(m)m\kappa_0B_mP(G)/Q^{3/2}$ times
$X^3\int t^2\Phi(t)dt$ and the last integral. Dividing by
$32\kappa_0X^3\int t^2\Phi(t)dt\int h$ proves the displayed coefficient.

For a fixed $m$, both conjugate primary primes could qualify only if
$(ux+vy)^2=(ux-vy)^2$, which would imply $xy=0$. This is impossible for an odd split prime. Thus the count is a count of rational primes once. Two distinct indices in one direction cannot select the same primary generator. For two distinct directions, or selections involving conjugate generators, a simultaneous selection forces every prime dividing $D$ to divide the determinant of the two relevant linear forms; otherwise both $x$ and $y$ vanish modulo that prime. The same reasoning applies when one prime is replaced by its conjugate. These determinants are nonzero: fourth powers of two chosen primitive odd-norm Gaussian integers have parallel real directions only when the integers differ by a rational scalar and a unit, or by such a scalar times $1+i$; primitivity, the odd norms, and $a>b>0$ exclude these identifications and their conjugates. The axis case is also nonparallel. Squarefreeness now bounds $D$ by the radical of a fixed nonzero determinant. For a fixed finite collection this proves eventual disjointness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-directionseries}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-directionseries:proof}\ignorespaces
For $c\geq0$ put
\[
 A_h(c)=\int_0^\infty h(c+t)t^{-1/2}\,dt,
 \qquad F(t)=tA_h(t^2)\quad(t\in\mathbf R).
\]
The function $F$ is odd, smooth and compactly supported. Smoothness follows by differentiating $h(c+t)$ under the integrable kernel, and compact support follows from that of $h$. Twisted Poisson summation for the fixed nonprincipal character $\chi\pmod4$ gives, for every $A>0$,
\[
 \left|\sum_{k\geq1}\chi(k)F(k/R)\right|
 \ll_{h,A}R^{-A}\qquad(R\geq1).
\]
Indeed the product of the two odd functions $\chi$ and $F$ is even, so the half-line sum is half the full sum; expanding $\chi$ in its four Fourier modes gives frequencies bounded away from zero, to which the rapid decay of $\widehat F$ applies. For bounded $R$ the sum is bounded, and it is zero for sufficiently small $R$. In particular it is $O_h(1/R)$ for every $R>0$.

Write
\[
 g(\ell)=\frac{\chi(\ell)\ell}{\ell^2-1-\chi(\ell)\ell},\qquad
 \frac{B_m}{B}\,1_{(m,G)=1}=\sum_{d\mid m}g_G(d),
\]
where $g_G$ is supported on odd squarefree integers, is multiplicative, and has prime values $g_G(\ell)=g(\ell)$ for $\ell\nmid G$ and $g_G(\ell)=-1$ for $\ell\mid G$. Let $H=8G^2$. The signed sum in the directional integral is
\[
 \sum_{\substack{m\geq1\text{ odd}\\(m,G)=1}}
 \chi(m)mB_mA_h(m^2/H^2)
 =BH\sum_d\chi(d)g_G(d)
 \sum_{k\geq1}\chi(k)F(dk/H).
\]
Only $d\ll_h H$ occur. The Poisson bound therefore makes its absolute value at most a constant times
$\sum_{d\ll_h H}d|g_G(d)|$.

Here is a uniform bound for that last sum. For odd squarefree $e$,
$e|g(e)|\leq\prod_{\ell\mid e}(1+C/\ell)$ with an absolute $C$.
Expanding this nonnegative product over divisors and summing over all positive $e\leq Y$ gives
\[
 \sum_{e\leq Y}e|g(e)|
 \leq Y\prod_{\ell>2}(1+C/\ell^2)\ll Y.
\]
Separate $d=d_0e$, with $d_0\mid\operatorname{rad}(G)$ and $(e,G)=1$. Since $d|g_G(d)|=d_0e|g(e)|$, each choice of $d_0$ contributes $O(Y)$ to the sum with $d\leq Y$. Hence
\[
 \sum_{d\leq Y}d|g_G(d)|\ll2^{\omega(G)}Y.
\]
The signed $m$-sum is therefore $O_h(2^{\omega(G)}G^2)$. Finally $|u|\leq G^2$ and $P(G)$ is bounded by the convergent product over all primes $\ell\equiv1\pmod4$. This proves the directional bound.

There are at most $r_2(G)\leq4\tau(G)$ directions of norm $G$, and
\[
 \sum_{G\geq1}\frac{2^{\omega(G)}\tau(G)}{G^2}<\infty
\]
by its positive Euler product, whose local factors are $1+O(\ell^{-2})$. The series of directional integrals converges absolutely. Theorem~\ref{thm-murm-rotated}, finite addition and this convergence prove the iterated-limit assertion. Equality of thresholds means $m/G^2=m'/G'^2$; both fractions are reduced, so their denominators and numerators coincide. This also proves the claim about exact threshold collisions.
\end{proof}

\section{Eisenstein primes and the cubic density}
The cubic coefficient requires a separate local calculation at $3$. We give it explicitly, since the common location of the peaks by itself does not determine their size. Put $\kappa_3=3/(4\pi^2)$, the density of positive squarefree integers in any fixed unit class modulo $9$.

\begin{proof}[Proof of Theorem~\ref{thm-murm-cubicdensity}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-cubicdensity:proof}\ignorespaces
For $K_1=\Q(\omega)$, the coefficient in Mitsui's theorem is $6/\pi$ per unit of Euclidean area and per invertible congruence class divided by $\varphi_{K_1}(q)$. This is again \cite[Theorem 1.2.1]{murm-Kai}, now with $w_{K_1}=6$, $h_{K_1}=R_{K_1}=1$. The uniformity and squarefree truncation argument of Lemma~\ref{lem-murm-gaussiansquarefree} apply without change. Sieve divisors $d$ are prime to $3$, and may be even. For fixed $D\equiv r\pmod9$ and $d^2\mid D$, the Chinese remainder theorem fixes $D$ in one class modulo $9d^2$. Use $q=9md^2$. All the moduli are powers of $\log X$ after truncation. The tail is again
$O(X^2\log X/M+X^{3/2}\log X)$ for a bounded weight; multiplying a trace weight of size $O(X)$ multiplies this error by $X$. The half-plane $b\geq mD/2$ creates only a straight boundary, so the convex-region form of Mitsui's theorem and partial summation apply to it.

First consider $z=A+b\omega$, with $A=mD$. The Jacobian from $(D,b)$ to Euclidean coordinates is $m\sqrt3/2$. At $3$, fixing the unit $A\pmod9$ leaves six values of $b\pmod9$ for which $A+b\not\equiv0\pmod3$. Since $\varphi_{K_1}(9)=54$, the ratio is $1/9$. At a prime $\ell\neq3$ dividing $md$, the first coordinate is $0$ modulo $\ell^e$, where $e=v_\ell(m)+2[\ell\mid d]$. Invertibility requires $b$ to be a unit, giving the ratio
\[
 \frac{\ell^e(1-1/\ell)}
 {\ell^{2e}(1-1/\ell)(1-\chi_3(\ell)/\ell)}
 =\frac1{\ell^e(1-\chi_3(\ell)/\ell)}.
\]
This formula includes $\ell=2$. The Jacobian cancels $m^{-1}$ as before. Summing the squarefree sieve gives the coefficient
\begin{equation}\label{eq-murm-eisensteincoefficient}
 k_{3,m}=\frac{\sqrt3}{3\pi}
 \prod_{\ell\mid m}\frac{1-1/\ell^2}{1-\chi_3(\ell)/\ell}
 \prod_{\substack{\ell\neq3\\\ell\nmid m}}
 \left(1-\frac1{\ell(\ell-\chi_3(\ell))}\right).
\end{equation}
The product converges absolutely. The identities
\[
 \kappa_3=\frac19\prod_{\ell\neq3}(1-1/\ell^2),
 \qquad L(1,\chi_3)=\frac\pi{3\sqrt3}
\]
and the same local algebra as in the Gaussian case show that $k_{3,m}=\kappa_3B_{3,m}$.

The trace's term proportional to $b-A/2$ has zero main term. Here is the residue calculation, which also makes its sign explicit. Write $s=w(C_D)\chi_3(m)$, as in the proof of Theorem~\ref{thm-murm-cubicfull}. The pair $(c,d)$ in $a_p=cA+db$ is $(2s,-s)$ when $J=0$ and $b\equiv0\pmod3$, and is $(s,s)$ when $J=0$ and $b\equiv A\pmod3$. For $J=2$ the pairs are interchanged. These are exactly the two admissible classes of $b\pmod3$. Each has three lifts modulo $9$, hence the same local factor $3/54$; every factor away from $3$ is independent of this choice. Refining the progressions in Mitsui's theorem therefore makes the opposite terms proportional to $b-A/2$ cancel, with the same logarithmic error. The remaining trace is $\chi_3(m)3mD/2$.

For the divided norm form write
\[
 \pi_0=\frac{A+b\omega}{1-\omega}=a+c\omega,
 \quad a=\frac{2A-b}{3},\quad c=\frac{A+b}{3}.
\]
Thus $A=a+c$ and $b=2c-a$. The Jacobian from $(D,b)$ to Euclidean coordinates is now $m\sqrt3/6$. Fixing the unit $A=a+c\pmod9$ leaves nine pairs $(a,c)\pmod9$, all invertible, since their norm is $A^2\pmod3$. The ratio at $3$ is $9/54=1/6$. Away from $3$, the condition $a+c\equiv0\pmod{\ell^e}$ makes the norm congruent to $3a^2$, so the same unit count as in the first form applies. Combining the Jacobian and the factor at $3$ changes \eqref{eq-murm-eisensteincoefficient} by a factor $1/2$. The density in $(D,b)$ coordinates is therefore $\kappa_3B_{3,m}/2$. Theorem~\ref{thm-murm-cubicvertex} gives the trace $\chi_3(m)mD$ with no oscillating term.

It remains to divide by the correct denominator. Put $U=\int u^2\Phi(u)\,du$, $H=\int h(y)\,dy$ and $y_m=m^2/36$. In either norm form put $v=(b-A/2)/D\geq0$. Then
\[
 \frac p{N_D}=y_m+\frac{v^2}{27},\qquad
 dv=\frac{3\sqrt3}{2}(y-y_m)^{-1/2}\,dy.
\]
For each residue class of the first form, the numerator's main coefficient multiplying $X^3U\int_{y_m}^\infty h(y)(y-y_m)^{-1/2}dy$ is
\[
 \kappa_3 B_{3,m}\chi_3(m)\frac{3m}{2}\frac{3\sqrt3}{2}
 =\frac{9\sqrt3}{4}\kappa_3 B_{3,m}\chi_3(m)m.
\]
The split-prime denominator is $(27/2)\kappa_3X^3UH$. For each class of the divided form the numerator coefficient is instead
$\tfrac12\kappa_3B_{3,m}\chi_3(m)m\cdot3\sqrt3/2$, and the denominator is $(9/2)\kappa_3X^3UH$. Both ratios are exactly
\[
 \frac{\chi_3(m)mB_{3,m}}{2\sqrt3}
 \frac{\int_{y_m}^\infty h(y)(y-y_m)^{-1/2}\,dy}{H}.
\]
The error is $O_K((\log X)^{-K})$, by the same choice of sieve cutoff and prime number theorem as before. Summing residue classes preserves this common ratio.

For $D>1$, distinct positive indices select disjoint primes. Unique factorization in $\Z[\omega]$ says that the possible first coordinates in associated or conjugate norm representations are $\pm A$, $\pm b$, and $\pm(A-b)$. If two different absolute coordinates were multiples of $D$, then $D\mid b$. This would give $D^2\mid p$ or $D^2\mid3p$, impossible for $3\nmid D$ and good $p$. For fixed $A$, the two roots $b,A-b$ are identified by the half-plane condition. Compact support of $h$ bounds $m$ independently of $X$. Addition proves the stated locally finite density. Absolute trace weights are $O(X)$, and the same prime-counting lemma bounds their total selected mass, so the removal of $\log p=2\log X+O(1)$ gives $O(1/\log X)$. The extension to $D\leq X$ follows by the same fixed lower cutoff and dyadic tail estimate used in Corollary~\ref{cor-murm-allquartic}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-cubicother}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-cubicother:proof}\ignorespaces
Fix a unit class of $D$ modulo $9$ and an index $m$ prime to $3$, and retain the notation $A=mD$ and $J=(D^2-1)/3\pmod3$ of Theorem~\ref{thm-murm-cubicfull}. The prime-element theorem and squarefree truncation used above remain valid after refining the residue classes modulo $9$. Their errors are $O_K(X^3(\log X)^{-K})$ after inserting a trace of size $O(X)$. We therefore need only check that the local main terms cancel.

For $D\equiv2,7\pmod9$, use the undivided norm. Here $J=1$, so the exponent $j-J(j+1)$ is $-1$, independent of the primary unit exponent $j$. The first formula of Theorem~\ref{thm-murm-cubicfull} becomes
\[
 a_p(C_D)=\eps(A-2b),\qquad \eps=-\chi_3(A+b).
\]
Of the six allowed residues $b\pmod9$, three have $b\equiv0\pmod3$ and three have $b\equiv A\pmod3$. In the first group $\eps=-\chi_3(A)$, and in the second $\eps=\chi_3(A)$. Both groups consist of invertible Eisenstein residue classes with equal prime density. All local factors away from $3$ agree by the Chinese remainder theorem. Their continuous weights, including $h(p/N_D)(A-2b)$ and the half-plane condition, are the same. Consequently their main terms cancel.

For the divided norm, $D\equiv1,8\pmod9$ gives $J=0$, and $D\equiv4,5\pmod9$ gives $J=2$. Write $\pi_0=(A+b\omega)/(1-\omega)$ and choose $\eps\omega^j\pi_0$ primary. Modulo $3$, the rational coordinate of $\pi_0=a+c\omega$ satisfies $a+c=A$, so $\eps=-\chi_3(A)$ is fixed. The three residues $b\pmod9$ satisfying $b\equiv-A\pmod3$ give the three values $j=0,1,2$, each once. This also follows by multiplying $\pi_0$ by $\omega$: it cycles the three residue classes while preserving $a+c\pmod3$.

The exponents in the trace formula are $j$ for $J=0$ and $-j-1$ for $J=2$. Each permutes the three cubic roots of unity. Equal densities of these three classes therefore give
\[
 \sum_{j=0}^2\Rea(\omega^j\pi_0)=
 \Rea\left(\pi_0\sum_{j=0}^2\omega^j\right)=0
\]
for every point of the continuous region. The trace is a linear function of that point, and the same smooth weight is used in each class. Multiplication by the root number, constant on the fixed class of $D\pmod9$, preserves the cancellation.

If $3\mid m$, the direct norm has $A\equiv0$ and $b\not\equiv0\pmod3$. Its primary unit has $j=2$ and $\eps=-\chi_3(b)$, so $j-J(j+1)\equiv2$ for every $J$. Thus
\[
 a_p(C_D)=-\chi_3(b)(A-2b).
\]
The two unit classes of $b\pmod3$ again have equal prime density and opposite signs, including after the squarefree congruences away from $3$. For the divided form, integrality would force $3\mid b$ and hence $3\mid p$, which is impossible for $p>3$.

Only finitely many $m$ occur on the support of $h$, for either norm form and either conductor. Adding their estimates and dividing by $Z_{3,X}\asymp X^3$ proves the logarithmically weighted assertion. Their total absolute trace mass is $O(X^3)$ by the same sieved prime theorem, so replacing $\log p$ by $2\log X+O(1)$ gives the unweighted $O(1/\log X)$ assertion.
\end{proof}

\section{Further Eisenstein directions}\label{sec-murm-cubicdirections}
Multiplication by an Eisenstein cube produces additional explicit prime lines. We prove their density and its convergence after smoothing, keeping the six twist classes separate.

\begin{proof}[Proof of Theorem~\ref{thm-murm-cubicrotated}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-cubicrotated:proof}\ignorespaces
Primitivity and $3\nmid G$ imply that every prime divisor of $G$ is $1\pmod3$: an inert rational prime dividing $N\gamma$ would divide both coefficients of $\gamma$. The coefficients of $\gamma^3$ are
\[
 a^3-3ab^2+b^3,\qquad3ab(a-b).
\]
Their greatest common divisor is $1$: a rational prime dividing both would have every prime factor in $\Z[\omega]$ divide $\gamma^3$, hence divide $\gamma$; away from the excluded ramified prime $3$ this contradicts primitivity. The first coefficient is a unit modulo $3$. This proves the stated normalization of $\beta$, with $u\equiv1$ and $v\equiv0\pmod3$. Put $Q=N\beta=G^3$ and write
\[
 \overline\beta\pi=A+B\omega,\qquad A=sD,\quad s\in\{m,-m\}.
\]
Equivalently,
\[
 x=\frac{uA-vB}{Q},\qquad
 y=\frac{vA+(u-v)B}{Q},\qquad
 p=\frac{A^2-AB+B^2}{Q}.
\]
At a prime $\ell\mid G$, precisely one of the conjugate primes above $\ell$ divides $\gamma$. Reduction of the expression for $A$ at that prime shows that $\ell\mid A$ would force $p=\ell$. Thus the selected good prime forces $(sD,G)=1$. The same norm equation shows $(B,D)=1$.

Since $\beta$ and $Q$ are cubes, modulo $D$ the element $\pi$ differs from $B\omega$ by a cube and a rational unit. Lemma~\ref{lem-murm-rational3} and cubic reciprocity therefore give
\[
 \symb D\pi3=\symb\pi D3=\symb\omega D3=\omega^J.
\]
Equation~\eqref{eq-murm-ctrace} proves the exact identity. Primarity of $\pi$ and $\beta\equiv1\pmod3$ give $A\equiv2$, $B\equiv0\pmod3$. Consequently exactly one of the two signs is possible:
\[
 s=-\chi_3(D)\chi_3(m)m.
\]

Center the transverse coordinate by writing $B=A/2+T$. The trace is a linear function of $A$ and $T$. The coefficients of $A$ in
$\operatorname{Tr}(\omega^{-J}\beta(A+B\omega))$ are, for $J=0,1,2$,
\[
 \frac32(u-v),\qquad \frac32v,\qquad-\frac32u.
\]
Combining the preceding sign for $s$ with the root-number table in Theorem~\ref{thm-murm-root}, the part of $w(C_D)a_p(C_D)$ independent of $T$ is
\[
 \frac{3\chi_3(m)mD}{2Q}R_{\gamma,J}.
\]
Its remaining part is a constant times $T$. The continuous prime-density main term is even in $T$, because
\[
 p=\frac{3m^2D^2/4+T^2}{Q}.
\]
Thus the transverse part has zero main integral; no pointwise cancellation between residue classes is being assumed.

We give the local normalization explicitly. Let $\kappa_3=3/(4\pi^2)$ as in the preceding section. The signed $(D,B)$ coordinates have Euclidean Jacobian $m\sqrt3/(2Q)$. At $3$, fixing $A\pmod9$ and primarity leaves the three values $B\equiv0\pmod3$, out of $\varphi_{K_1}(9)=54$ unit classes. This is half the six allowed values in the undivided norm calculation. At a prime $\ell\nmid3G$, multiplication by $\beta$ is invertible and the unit count is exactly the one giving $B_{3,m}$ in \eqref{eq-murm-eisensteincoefficient}. At $\ell\mid G$, a squarefree sieve term with $\ell\mid D$ has no invertible prime class, so its factor is removed. The removed factor is
$1-1/(\ell(\ell-1))$. Hence the log-weighted prime density per $dD\,dB$, for the permitted sign $s$, is
\[
 \frac{\kappa_3B_{3,m}P_3(G)}{2Q}.
\]
This also proves the absence of any extra factor from primes dividing $m$. The sieve truncation and prime theorem apply with the same errors as before, with constants now allowed to depend on $\gamma$ and $m$.

Let $U=\int_0^\infty t^2\Phi(t)\,dt$ and $H=\int_0^\infty h(y)\,dy$. The denominator is
\[
 Z_{3,r,X}=\frac{c_r}2\kappa_3X^3UH
 +O_{\Phi,h,K}(X^3(\log X)^{-K}).
\]
Put $z=T/D$. Integration over the full transverse line gives
\[
 \int_{\mathbb R}h\left(\frac{3m^2/4+z^2}{c_rQ}\right)dz
 =\sqrt{c_rQ}\int_{y_{\gamma,m,r}}^\infty
 h(y)(y-y_{\gamma,m,r})^{-1/2}\,dy.
\]
Multiplying by the local density and the constant trace part, and dividing by the displayed denominator, gives precisely the coefficient in the theorem.

It remains to check multiplicity. The conjugate of $x+y\omega$ is $(x-y)-y\omega$. Both primary conjugates could qualify for the same $m$ only if
\[
 ((u-v)x+vy)^2=((u-v)x-uy)^2.
\]
The two factors of this difference are $(u+v)y$ and $(u-v)(2x-y)$. Neither $u+v$ nor $u-v$ is zero, since both are units modulo $3$. Also $y=0$ or $2x-y=0$ would make $p$ a square or three times a square. Thus every selected rational prime is counted once.

The representatives $a>b\geq0$ give one primitive direction modulo the six units. Directly parallel linear forms force the same direction. A linear form from one direction could be parallel to the conjugate form from another only if $(u',v')=\pm(v,u)$, which contradicts $3\mid v'$ and $3\nmid u$. All other intersections have a fixed nonzero determinant. As in the Gaussian proof, every prime dividing squarefree $D$ must divide that determinant; otherwise it divides both coordinates of $\pi$ and forces its square to divide $p$. This bounds $D$ for any fixed finite collection, proving eventual disjointness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-cubicdirectionseries}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-cubicdirectionseries:proof}\ignorespaces
Use the same $A_h$ and odd smooth function $F(t)=tA_h(t^2)$ as in the Gaussian series proof. Now put
\[
 H_G=\sqrt{4c_r/3}\,G^{3/2},\qquad
 g_3(\ell)=\frac{\chi_3(\ell)\ell}{\ell^2-1-\chi_3(\ell)\ell}\quad(\ell\ne3).
\]
The expansion of $B_{3,m}/B_3$ is the sum of the multiplicative squarefree function $g_3(d)$ over $d\mid m$. Imposing $(m,G)=1$ replaces $g_3(\ell)$ by $-1$ at $\ell\mid G$. Twisted Poisson summation for the odd character $\chi_3$ has no zero frequency and gives the same $O_h(1/R)$ bound as before for $\sum_{k\geq1}\chi_3(k)F(k/R)$. Consequently
\[
 \left|\sum_{\substack{m\geq1\\(m,3G)=1}}
 \chi_3(m)mB_{3,m}A_h(m^2/H_G^2)\right|
 \ll_h2^{\omega(G)}H_G.
\]
The divisor estimate is identical: for squarefree $e$ prime to $3G$,
$e|g_3(e)|\leq\prod_{\ell\mid e}(1+C/\ell)$, whose sum up to $Y$ is $O(Y)$; separating the part supported on $G$ costs $2^{\omega(G)}$.

Since $|R_{\gamma,J}|\ll G^{3/2}$ and $P_3(G)$ is uniformly bounded, multiplication by the prefactor proves the bound $O_h(2^{\omega(G)}G^{-3/2})$. Unique factorization in $\Z[\omega]$ bounds the number of representatives of norm $G$ by $6\tau(G)$. The series
\[
 \sum_{G\geq1}\frac{2^{\omega(G)}\tau(G)}{G^{3/2}}
\]
converges by its positive Euler product. This proves convergence over directions. The density theorem and eventual disjointness give the asserted iterated limit. Uniformity for directions growing with $X$ is not needed for this iterated-limit assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-ramifiedcubes}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-ramifiedcubes:proof}\ignorespaces
Write $\overline\beta_k\pi=A+B\omega$, with $A=sD$ and $s=\pm m$. The inverse transformation and norm formula are the same as before, now with $\beta_k$ and $Q=3G^3$. The coefficients of $\beta_k$ are relatively prime, and every prime dividing $G$ is split. The previous local argument gives $(sD,G)=1$ and $(B,D)=1$.

The rational-modulus supplement gives
$\symb\omega D3=\omega^J$. Since $\eta^2=-3\omega$ and rational units have trivial cubic symbol modulo $D$,
\[
 \symb\eta D3=\omega^{-J}.
\]
Modulo $D$, the inverse transformation reads
$\pi=\eta\omega^{k+1}\beta_0 B/(3G^3)$. The factors $\beta_0$ and $G^3$ are cubes, and the rational factor is a unit. Reciprocity therefore gives
\[
 \symb D\pi3=\omega^{kJ},
\]
which proves the trace identity. Primarity forces $A\equiv1$, $B\equiv-1\pmod3$, independently of $k$. Thus
\[
 s=\chi_3(D)\chi_3(m)m.
\]
Using $\eta(1+\omega/2)=3/2$ and $B=A/2+T$, the part of the root-weighted trace independent of $T$ is
\[
 \frac{3\chi_3(m)mD}{2Q}\,t_J
       \Tr(\omega^{k(1-J)}\beta_0).
\]
Indeed the root-number table gives $-w(C_D)\chi_3(D)=t_J$. The remaining trace term is linear in $T$, and its continuous main integral vanishes because the norm is $(3A^2/4+T^2)/Q$.

We check the ramified density rather than inferring it from the unramified case. For fixed admissible $A$, integrality and primarity of $\pi$ require one progression of $B$ of step $3Q$. The same statement for an unramified direction has step $3G^3$. To see the ramified condition at $3$ explicitly, take $\beta_0=1$, $k=0$. Then
\[
 A=2x-y,\qquad B=x+y,
\]
and $x\equiv2$, $y\equiv0\pmod3$ are equivalent, for admissible $A$, to $B\equiv5A\pmod9$. Multiplication by $\beta_0\equiv1\pmod3$ and a power of $\omega$ preserves the number of primary classes. Alternatively, fixing $A\pmod9$ leaves three primary classes of $\pi\pmod9$ among the $54$ invertible classes. Thus the factor at $3$ is exactly the same relative factor as before, with the norm $Q$ substituted. The primes away from $3G$ give $B_{3,m}$; those dividing $G$ give $P_3(G)$. The logarithmically weighted density per $dD\,dB$ is consequently
\[
 \frac{\kappa_3B_{3,m}P_3(G)}{2Q}.
\]
The transverse integral contributes $\sqrt{c_rQ}$ and the denominator is $(c_r/2)\kappa_3X^3U\int h$, as before. These give the claimed coefficient before rational-prime multiplicity is imposed.

Conjugating the prime replaces the direction, up to a sign irrelevant to its absolute-value condition, by
\[
 \beta\longmapsto-\omega\overline\beta.
\]
For the present directions this sends $(k,\gamma)$ to $(-k,\overline\gamma)$. Therefore $k=0$ uses one representative of each conjugate pair, while $k=1$ accounts also for $k=2$. A ramified direction is fixed under this reflection only for $G=1$, $k=0$; primitivity excludes all other real cube directions. In that case both primary conjugates are selected and the density must be divided by two. This proves the factor $e_{\gamma,k}$ and the stated counting rule.

After these identifications, distinct directions give nonparallel linear forms. A ramified and an unramified direction cannot be parallel, even after reflection: their norm valuations at $3$ differ by one, whereas a rational scalar changes that valuation by an even integer. The determinant argument in the preceding proof now gives eventual disjointness for a fixed finite collection. Finally $|\Tr(\omega^{k(1-J)}\beta_0)|\leq2G^{3/2}$, and the signed-index estimate used in Theorem~\ref{thm-murm-cubicdirectionseries} has scale $2\sqrt{c_r}G^{3/2}$. It gives the asserted summable bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-universalcubic}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-universalcubic:proof}\ignorespaces
For a conjugate pair $\beta_0=u+v\omega$ and $\overline\beta_0=(u-v)-v\omega$, put $T=\Tr(\beta_0)=2u-v$. Their unramified projection sums are $T,0,T$ for $J=0,1,2$. For $G=1$ they are $1,0,1$. Thus the unramified directions vanish in the two classes with $J=1$, and in the other four classes their coefficient is
\[
 \frac{3}{2\sqrt{27}}\frac{b_3(G)P_3(G)}{G^{9/2}}
 =\frac{b_3(G)P_3(G)}{2\sqrt3\,G^{9/2}},
\]
with threshold $m^2/(36G^3)$.

For the ramified directions at a conjugate pair of norm $G>1$, use one $k=0$ representative and both $k=1$ representatives. Their projection sum is
\[
 t_J\bigl[1+\Tr(\omega^{1-J})\bigr]T
 =\begin{cases}0&J=0,2,\\3T&J=1.\end{cases}
\]
For $G=1$, the factor $1/2$ on the $k=0$ term gives the same formula with $T$ replaced by $1$. When $J=1$, $c_r=9$ and $Q=3G^3$, so the coefficient after this summation is again
\[
 \frac{3\cdot3}{2\sqrt9\,(3G^3)^{3/2}}
 b_3(G)P_3(G)=\frac{b_3(G)P_3(G)}{2\sqrt3\,G^{9/2}},
\]
with threshold $m^2/(36G^3)$. This proves the common formula. The previously established absolute convergence after the inner signed sum permits this finite regrouping at each $G$ and the subsequent summation over $G$. Eventual disjointness proves the iterated-limit interpretation.
\end{proof}

\section{Mellin integrals and primitive ideal coefficients}\label{sec-murm-mellindirections}
\begin{proof}[Proof of Theorem~\ref{thm-murm-directionmellin}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-directionmellin:proof}\ignorespaces
Unique factorization identifies primitive ideals with choices of one of the two primes above each split rational prime; an inert prime or the excluded ramified prime cannot occur. For a split prime $\ell$, the two ideals of norm $\ell^e$ have coefficients $\alpha_\ell^e$ and $\overline\alpha_\ell^e$. Normalized cubes multiply, since their products remain $1\pmod3$; Gaussian fourth powers are independent of the generator's unit. Hence $b_a$ is multiplicative, and
\[
 b_a(\ell^e)=\alpha_\ell^e+\overline\alpha_\ell^e\quad(e\geq1),
 \qquad |b_a(G)|\leq2^{\omega(G)}G^{a/2}.
\]
Summing the two geometric series proves
\[
 \sum_{e\geq1}b_a(\ell^e)t^e
 =\frac{(\alpha_\ell+\overline\alpha_\ell)t-2\ell^at^2}
 {1-(\alpha_\ell+\overline\alpha_\ell)t+\ell^at^2}.
\]
This gives the displayed Euler product for $F_a$. On any closed half-plane $\Rea z\geq\delta>0$, its other factors are bounded uniformly at the split primes. The product is therefore absolutely convergent for $\Rea w>1+a/2$.

We justify the conditional index series explicitly. Extend $g_a$ multiplicatively on squarefree integers prime to $q_a$ and set it to zero otherwise. The local factors give
\[
 \frac{B_{a,m}}{B_a}=\sum_{d\mid m}g_a(d).
\]
To impose $(m,G)=1$, replace $g_a(\ell)$ by $-1$ for $\ell\mid G$, obtaining $g_{a,G}$. Since the partial sums of the nonprincipal character $\chi_a$ are bounded,
\begin{align*}
 \left|\sum_{\substack{m\leq M\\(m,q_aG)=1}}
       \chi_a(m)B_{a,m}\right|
 &\ll\sum_{d\leq M}|g_{a,G}(d)|\\
 &\ll 2^{\omega(G)}\log(2M).
\end{align*}
For the last estimate, $|g_a(\ell)|\leq\ell^{-1}(1+C/\ell)$; expanding the extra factors over divisors bounds the corresponding harmonic sum by a constant times $\log(2M)$. Separating the squarefree part supported on $G$ costs at most $2^{\omega(G)}$.

Partial summation now proves, locally uniformly for $\Rea z>0$,
\begin{equation}\label{eq-murm-signed-index-dirichlet}
 \sum_{\substack{m\geq1\\(m,q_aG)=1}}
 \frac{\chi_a(m)B_{a,m}}{m^z}
 =B_aL(z,\chi_a)E_a(z)\prod_{\ell\mid G}R_{a,\ell}(z).
\end{equation}
Indeed the identity first follows from absolutely convergent products for $\Rea z>1$. The product $E_a$ is absolutely convergent for $\Rea z>0$ because its prime terms are $1+O(\ell^{-1-\Rea z})$. Both sides are holomorphic there, so the identity continues throughout that half-plane. A partial summation estimate also bounds the truncated left side by
$O_\delta(2^{\omega(G)}(1+|z|))$ on $\Rea z\geq\delta$ in any fixed bounded range of real parts.

The elementary Mellin identity is
\[
 \int_0^\infty A_h(c)c^{s-1}\,dc
 =\mathrm B(s,1/2)\mathcal M h(s+1/2),\qquad \Rea s>0.
\]
It follows by interchanging the two integrals and setting $c=yt$. Mellin inversion is valid on this half-plane: $A_h$ is smooth at zero and compactly supported to the right, and the displayed transform decays rapidly on vertical lines, apart from the harmless beta factor. Thus
\[
 A_h\left(\frac{m^2}{C_aG^a}\right)
 =\frac1{2\pi i}\int_{\Rea s=\sigma}
 C_a^sG^{as}m^{-2s}\mathrm B(s,1/2)\mathcal M h(s+1/2)\,ds.
\]
First sum over finitely many $m$. For $\sigma>1/2$, the preceding uniform partial-sum estimate and rapid decay permit passage to the complete signed $m$-series under the integral, giving \eqref{eq-murm-signed-index-dirichlet} with $z=2s-1$.

For the cubic distribution, the result now follows from \eqref{eq-murm-universal-cubic-series}. For the quartic distribution, each conjugate pair of primitive ideals contributes $2\Rea(\gamma^4)$ to $b_4(G)$; its factor $1/4$ is the factor $1/2$ in Theorem~\ref{thm-murm-rotated}. The ideal of norm $1$ gives the elementary axis with its factor $1/4$. Consequently both distributions are
\[
 k_a\sum_{G\geq1}\frac{b_a(G)P_a(G)}{G^{3a/2}}
 \sum_{\substack{m\geq1\\(m,q_aG)=1}}
 \chi_a(m)mB_{a,m}A_h\left(\frac{m^2}{C_aG^a}\right).
\]
The sum over $G$ can pass under the integral when
\[
 \Rea(3a/2-as)>1+a/2,
\]
which is exactly $\sigma<1-1/a$. The factor $2^{\omega(G)}$ from partial summation still gives a convergent majorant in this strict range. This proves the common strips, the Euler product and \eqref{eq-murm-direction-mellin}, with absolute convergence of its vertical integral.
\end{proof}

\subsection{A contour shift and the directional mean}
\begin{proof}[Proof of Theorem~\ref{thm-murm-directionmean}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-directionmean:proof}\ignorespaces
Write $q=q_a$, $\chi=\chi_a$, and
\[
 c_\ell=\chi(\ell)g_a(\ell)
       =\frac{\ell}{\ell^2-1-\chi(\ell)\ell}.
\]
The factor of $E_a$ with coefficient of size $1/\ell$ can be extracted explicitly:
\begin{align}\label{eq-murm-E-continuation}
 E_a(z)&=\zeta^{(q)}(z+1)H_a(z),\\
 H_a(z)&=\prod_{\ell\ne q}
       (1-\ell^{-z-1})(1+c_\ell\ell^{-z}),\nonumber
\end{align}
where $\zeta^{(q)}(s)=(1-q^{-s})\zeta(s)$. Since
$c_\ell=\ell^{-1}+O(\ell^{-2})$, a factor of $H_a$ is
\[
 1+O\bigl(\ell^{-2-\Rea z}+\ell^{-2-2\Rea z}\bigr).
\]
Its product therefore converges normally and absolutely for $\Rea z>-1/2$, and is bounded on each closed vertical substrip of that region. Equation~\eqref{eq-murm-E-continuation} continues $E_a$ there, with its only possible pole at $z=0$.

We also need the direction product on the line
$w=3a/2-as$, $z=2s-1$. For a split prime,
\[
 g_a(\ell)\sqrt\ell<1.
\]
Indeed the first split primes are $5$ and $7$, and the displayed inequality follows directly from $g_a(\ell)=\ell/(\ell^2-\ell-1)$ for every $\ell\geq5$. Thus the denominator in $R_{a,\ell}(z)$ is uniformly bounded away from zero when $\Rea z\geq-1/2$. In that region
\[
 R_{a,\ell}(z)\ll 1+\ell^{-\Rea z},
\]
uniformly in the imaginary part. If $1/4<\sigma=\Rea s\leq1/2$, the leading nonconstant term of the local factor of $F_a$ is consequently
\[
 O\left(\ell^{a/2-\Rea w-\Rea z}\right)
   =O\left(\ell^{1-a+(a-2)\sigma}\right).
\]
The exponent is less than $-1$. Higher powers are controlled by geometric series with ratio $\ell^{-a(1-\sigma)}$. Together with the original convergence for $1/2\leq\sigma<1-1/a$, this proves normal absolute convergence, and a uniform vertical bound, for the composed direction product on
\[
 \frac14<\Rea s<1-\frac1a.
\]
At the central point every $R_{a,\ell}(0)$ vanishes, so
\begin{equation}\label{eq-murm-direction-F-center}
 F_a(a,0)=1.
\end{equation}

The Mellin transform scales as
$\mathcal M h_Y(s+1/2)=Y^{s+1/2}\mathcal M h(s+1/2)$.
In \eqref{eq-murm-direction-mellin}, shift the line from the original strip to $\Rea s=1/4+\epsilon$, taking $0<\epsilon<1/4$. The only pole crossed is at $s=1/2$, from $\zeta(2s)$. The factors $H_a$ and the composed $F_a$ are vertically bounded on closed substrips; the zeta function and fixed Dirichlet $L$-function have polynomial growth there, and $\mathcal M h$ decays faster than every power. The beta factor also has polynomial growth. Hence the horizontal integrals vanish, and the new vertical integral is $O_{h,\epsilon}(Y^{3/4+\epsilon})$. No zero-free region or Riemann hypothesis is used.

By \eqref{eq-murm-direction-F-center}, the residue divided by $Y\int h$ is
\begin{equation}\label{eq-murm-direction-residue}
 \frac{k_aB_a\sqrt{C_a}\,\pi L(0,\chi)}{2}
             (1-q^{-1})H_a(0).
\end{equation}
We simplify this using only absolutely convergent products. The formulas for $B_a$ give
\[
 B_a=\frac1{L(1,\chi)}\prod_{\ell\ne q}C_\ell,
 \qquad C_\ell=1-\frac{\chi(\ell)}{(\ell^2-1)(\ell-\chi(\ell))}.
\]
Direct multiplication yields
\[
 C_\ell(1-\ell^{-1})(1+c_\ell)
 =\begin{cases}
 1,&\chi(\ell)=1,\\
 1-2/(\ell+1)^2,&\chi(\ell)=-1.
 \end{cases}
\]
Thus $B_aH_a(0)=K_a/L(1,\chi)$. Finally,
\[
\begin{array}{c|cc}
 &L(0,\chi)&L(1,\chi)\\\hline
 \chi_{-3}&1/3&\pi/(3\sqrt3)\\
 \chi_{-4}&1/2&\pi/4
\end{array}
\]
and the constants in Theorem~\ref{thm-murm-directionmellin} give
\[
 \frac{k_a\sqrt{C_a}\,\pi L(0,\chi)(1-q^{-1})}
      {2L(1,\chi)}=1
\]
in both cases. Substitution into \eqref{eq-murm-direction-residue} proves \eqref{eq-murm-direction-scale-mean}. Absolute convergence and positivity of $K_a$ follow from $0<2/(\ell+1)^2<1$ and summability of $\ell^{-2}$.

For the stronger error, factor one more term:
\begin{align}\label{eq-murm-E-RH-continuation}
 E_a(z)&=\frac{\zeta^{(q)}(z+1)}{\zeta^{(q)}(2z+2)}J_a(z),\\
 J_a(z)&=\prod_{\ell\ne q}
       \frac{1+c_\ell\ell^{-z}}{1+\ell^{-z-1}}.\nonumber
\end{align}
On every closed substrip of $\Rea z>-1$, the denominator of a factor is bounded away from zero and that factor is
\[
 1+O\bigl(\ell^{-2-\Rea z}\bigr).
\]
Thus $J_a$ converges normally and absolutely there and is vertically bounded. The direction product also continues farther. For every split prime $\ell\geq5$,
\[
 g_a(\ell)\ell^{3/4}<1;
\]
the largest left side occurs at $\ell=5$ and equals $5^{7/4}/19<1$. Hence its local denominators stay uniformly away from zero for $\Rea z\geq-3/4$. The same local-factor estimate as above proves normal absolute convergence and vertical boundedness of the composed $F_a$ for $1/8<\Rea s<1-1/a$.

By the rational case of \texttt{ExtendedRiemannHypothesis.lean}, L.~Alp\"oge and an anonymous collaborator, 7 December 2026 \cite{Alpoge2026Statements}, $1/\zeta(4s)$ is holomorphic and has at most polynomial growth on each closed substrip with $\Rea s>1/8$. This follows, for example, by applying a logarithmic-derivative bound in the zero-free half-plane and integrating from a fixed line of absolute convergence. The omitted $q$-factors in \eqref{eq-murm-E-RH-continuation} are also bounded and have no poles in this strip. We can therefore shift to $\Rea s=1/8+\epsilon$. The pole at $s=1/2$ has the same residue as before; the pole of $\zeta(4s)$ at $s=1/4$ gives a zero of its reciprocal. Rapid Mellin decay again removes the horizontal integrals and gives $O_{h,\epsilon}(Y^{5/8+\epsilon})$ for the new vertical integral. This is the only use of the Riemann hypothesis in this proof.
\end{proof}

\subsection{Cumulative threshold sums and local profiles}
\begin{proof}[Proof of Theorem~\ref{thm-murm-directionthreshold}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-directionthreshold:proof}\ignorespaces
The signed partial-sum bound proved before \eqref{eq-murm-signed-index-dirichlet}, followed by summation by parts, gives
\[
 \left|\sum_{\substack{m\leq M\\(m,q_aG)=1}}
       \chi_a(m)mB_{a,m}\right|
 \ll 2^{\omega(G)}M\log(2M).
\]
For $0\leq c\leq B_0$, take $M\leq\sqrt{C_aB_0}G^{a/2}$. Since $P_a(G)$ is bounded and $|b_a(G)|\leq2^{\omega(G)}G^{a/2}$, the $G$th summand of $V_a$ is bounded uniformly by
\[
 O_{B_0}\!\left(4^{\omega(G)}G^{-a/2}\log(2G)\right).
\]
The elementary divisor bound $4^{\omega(G)}\log(2G)\ll_\epsilon G^\epsilon$ proves uniform convergence and the asserted tail. Each finite sum is a right-continuous step function with left limits and value zero at zero; uniform convergence preserves these properties. Integration against $f'$ gives
\begin{equation}\label{eq-murm-threshold-derivative}
 \nu_a(f)=-\int_0^\infty V_a(c)f'(c)\,dc.
\end{equation}
The same summable majorant, multiplied by $\|f\|_\infty+\int|f'|$, proves absolute convergence over $G$ after each signed inner sum. This proves the distribution assertion. Formula~\eqref{eq-murm-threshold-derivative} also holds when $f$ is smooth on $[0,\infty)$ and has bounded support to the right, because $V_a(0)=0$.

The fraction $m^2/G^a$ is reduced. Equality of two thresholds therefore forces $G=G_0$ and $m=m_0$; the coefficient $b_a(G_0)$ already groups every primitive ideal of that norm. Uniform approximation by finite step sums shows that their jumps pass to the limit, proving the exact jump $A_0$. It is nonzero: by multiplicativity it suffices to check
$b_a(\ell^e)=\alpha_\ell^e+\overline\alpha_\ell^e$ at a split prime. If this vanished, the two summands would generate the same ideal, whereas their ideals are the $ae$th powers of the two distinct primes above $\ell$.

We make the separation quantitative near the fixed positive $c_0$. In the quartic case,
\[
 c=\left(\frac{m}{8G^2}\right)^2,
\]
and distinct reduced fractions $m/G^2$ and $m_0/G_0^2$ differ by at least $1/(G^2G_0^2)$. Factoring the difference of squares gives $|c-c_0|\gg_{c_0}G^{-2}$ when $c$ lies in a fixed small neighborhood of $c_0$. In the cubic case the nonzero integer numerator in
\[
 c-c_0=\frac{m^2G_0^3-m_0^2G^3}{36G^3G_0^3}
\]
gives $|c-c_0|\gg_{c_0}G^{-3}$. For $r=|t|$ small, choose $T$ to be a sufficiently small constant times $r^{-1/2}$ or $r^{-1/3}$, respectively. No term with $G\leq T$ has a threshold between $c_0$ and $c_0+t$ except $c_0$ itself, and $G_0\leq T$. Subtracting the appropriate one-sided value leaves only a difference of two tails. The uniform bound proves the stated moduli with $\alpha_4=1/2$ and $\alpha_3=1/6$. Integrating this local decomposition against the derivative of $\eta((c-c_0)/\delta)$ proves the bump formula, since its derivative has a $\delta$-independent $L^1$ norm.

For the Abel profile, \eqref{eq-murm-threshold-derivative} and the established directional series give
\[
 \mathcal D_a(h_\delta)=-\int_0^\infty V_a(c)A_{h_\delta}'(c)\,dc.
\]
Put $H(u)=\int_0^\infty h(u+s)s^{-1/2}\,ds$. Then
\[
 A_{h_\delta}(c)=\sqrt\delta\,H((c-c_0)/\delta).
\]
The derivative $H'$ is bounded, vanishes sufficiently far to the right, and is $O_h(|u|^{-3/2})$ as $u\to-\infty$. Indeed, to the left of the support one may differentiate $H(u)=\int h(t)(t-u)^{-1/2}\,dt$. Consequently
\[
 |A_{h_\delta}'(c)|\ll_h\delta^{-1/2}
       (1+|c-c_0|/\delta)^{-3/2}.
\]
Write $V_a(c)=L+A_0\mathbf1_{c\geq c_0}+R(c)$, with $L=V_a(c_0-)$. The remainder is bounded on compact intervals and is $O(|c-c_0|^\beta)$ near $c_0$, where $\beta=\alpha_a-\epsilon<1/2$. The constant contributes $L A_{h_\delta}(0)=O(\delta)$, and the step contributes
\[
 A_0 A_{h_\delta}(c_0)
 =A_0\sqrt\delta\int_0^\infty h(t)t^{-1/2}\,dt.
\]
In a fixed neighborhood of $c_0$, the remainder is bounded by
\[
 O(\delta^{\beta+1/2})
 \int_\R |u|^\beta(1+|u|)^{-3/2}\,du
 =O(\delta^{\beta+1/2}).
\]
Outside that neighborhood its contribution is $O(\delta)$ by the same left-tail estimate; the integrand vanishes sufficiently far to the right. This proves \eqref{eq-murm-weak-threshold-profile}. It also justifies the endpoint at zero, which cannot be discarded merely because $h_\delta$ is supported away from zero.

We also prove the infinite-variation assertion. Fix a split prime $\ell$ and an interval $(u,v)$ with $0<u<v$. For $G=\ell^e$, write
\[
 b_a(\ell^e)=2\ell^{ae/2}\cos(e\theta).
\]
Each split-prime factor of $B_{a,m}/B_a$ exceeds $1$, while an inert-prime factor satisfies
\[
 \frac{p^2-1}{p^2+p-1}>1-\frac1p.
\]
Thus $B_{a,m}\geq B_a\varphi(m)/m$. The admissible $m$ with threshold in $(u,v)$ lie between $\sqrt{C_au}G^{a/2}$ and $\sqrt{C_av}G^{a/2}$ and are coprime to the fixed integer $L=q_a\ell$. The elementary identity
\[
 \sum_{\substack{m\leq M\\(m,L)=1}}\varphi(m)
 =\frac{\varphi(L)}{2L}
   \prod_{p\nmid L}(1-p^{-2})M^2+O_L(M\log(2M))
\]
follows by inserting $\varphi(m)=m\sum_{d\mid m}\mu(d)/d$. Its positive main coefficient shows that the sum of absolute jump sizes at this $G$ in $(u,v)$ is bounded below by a positive constant times $|\cos(e\theta)|$, for all sufficiently large $e$. The sum over $e$ diverges: when $e^{2i\theta}\ne1$, the sum of $\cos^2(e\theta)$ through $E$ is $E/2+O_\theta(1)$, and the other case is immediate. Distinct reduced pairs give distinct thresholds. Hence the absolute jump sizes in every such interval have infinite sum. This is impossible for a function of bounded variation or for the atom masses of a locally finite signed measure. In the latter case the bump limit already proved identifies each atom mass with its jump. This establishes both assertions without changing the prescribed signed order of summation.

Finally, $(2+i)^4=-7+24i$ gives $b_4(5)=-14$ and $P_4(5)=20/19$, hence $A_0=-14B/59375$. In the cubic case $(3+\omega)^3=19+18\omega\equiv1\pmod3$ has trace $20$, giving the stated example. The first axis thresholds are immediate from $G=1$.
\end{proof}

\section{Uniformity for growing directions}\label{sec-murm-growingcutoff}
\begin{proof}[Proof of Theorem~\ref{thm-murm-growingcutoff}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-growingcutoff:proof}\ignorespaces
We make the dependence on directions in the preceding sieve proofs explicit. In either quadratic ring write a primary prime element as $\pi=x+y\theta$, with $\theta=i$ or $\omega$. On the fixed support of the weights, $|x|+|y|\ll_h X$. A selected branch has an equation
\[
 L(x,y)=sD,\qquad |s|=m,
\]
where $L$ is an integral primitive linear form. For a Gaussian fourth power its coefficients are $(u,v)$; for an Eisenstein direction they are $(u-v,v)$, with the analogous expression for a ramified direction. Primitivity follows from that of $\gamma$; the ramified factor has norm $3$ and cannot give a common factor of its two coefficients. In all cases the coefficients are $O(G^{a/2})$. The prime norm condition and $D>X$ imply
\[
 m\ll_h G^{a/2}.
\]
There are $O_\epsilon(T^{1+\epsilon})$ directions of norm at most $T$, by the Gaussian and Eisenstein representation bounds. Thus there are at most $O_{h,\epsilon}(T^{1+a/2+\epsilon})$ signed branches, including their boundedly many primary and ramified choices.

First consider overlaps. Replace a second primary generator by its conjugate when necessary. If two nonparallel selected forms $L,L'$ select the same rational prime for a squarefree $D$, every prime dividing $D$ divides their determinant. Indeed, otherwise the two congruences $L(x,y)\equiv L'(x,y)\equiv0\pmod\ell$ would force $\ell\mid x,y$, contradicting primality of $N\pi$. The previous direction proofs exclude parallel forms except for the conjugate duplications already removed by their stated representatives and multiplicities. Hence
\[
 D\leq |\det(L,L')|\ll T^a.
\]
This is impossible for $D>X$ and $T=(\log X)^A$, once $X$ is sufficiently large. The same argument handles two different indices selected through conjugate generators in one direction. A single generator cannot have two different positive indices. This proves simultaneous disjointness.

We next prove a uniform estimate for all branches. In the squarefree expansion truncate $d$ at $M=(\log X)^B$, where $B$ will be chosen after $A$ and $K$. For a fixed branch, the conditions $D\equiv r$ in its fixed conductor class and $d^2\mid D$ are congruences on $L(x,y)$ modulo a fixed multiple of $md^2$. Primarity and the finitely many ramified conditions require only additional fixed powers of $2$ or $3$. Conditions at primes dividing $G$ can either be left in the invertible ray classes or imposed modulo a fixed power of $G$. Thus every required modulus is bounded by a fixed power of $mdG$, and is at most a fixed power of $\log X$. Enumerating all its residue classes, all $d\leq M$, and all branches also costs only a fixed power of $\log X$.

After scaling $(x,y)=X(\xi,\upsilon)$, the weight on a branch is
\[
 \Phi\left(\frac{L(\xi,\upsilon)}s\right)
 h\left(\frac{N(\xi+\upsilon\theta)}
 {c_r(L(\xi,\upsilon)/s)^2}\right)
\]
times a trace which is $X$ times a linear form with bounded coefficients and a fixed unit phase. On its support, $1<L(\xi,\upsilon)/s<2$. Consequently every fixed derivative seminorm of the scaled weight is bounded by a fixed power of $T$. One can multiply by a fixed smooth cutoff on $1/2<L/s<3$ before extending by zero, so that no denominator is evaluated near zero. Two-dimensional partial summation in the uniform convex-region prime theorem \eqref{eq-murm-mitsui}, or its Eisenstein version, therefore has only a logarithmic cost. Summed over all the preceding choices, its error is
\[
 O_{A,B,h,\Phi}\bigl(X^3(\log X)^C
                          e^{-c\sqrt{\log X}}\bigr)
\]
for constants $C,c>0$. Prime elements of degree two contribute $O(X^2(\log X)^C)$ and may be discarded. No assertion about zeros of general Hecke $L$-functions is used.

For completeness, the discarded square divisors admit a uniform elementary estimate. Let $L(x,y)=\alpha x+\beta y$ be primitive, with $|\alpha|+|\beta|\leq R$. The number of integer points in a box of side $O(X)$ satisfying $n\mid L(x,y)$ is
\begin{equation}\label{eq-murm-primitive-lattice-bound}
 O\left(\frac{X^2}{n}+\frac{XR}{n}+X+1\right).
\end{equation}
If $\beta\ne0$, put $g=(\beta,n)$. The first coordinate must lie in one class modulo $g$, and the second then lies in one class modulo $n/g$. Multiplying the two elementary counts proves \eqref{eq-murm-primitive-lattice-bound}, using $g\leq|\beta|$ and $(\alpha,g)=1$. If $\beta=0$, primitivity gives $\alpha=\pm1$, and the same estimate is immediate.

Here $n=md^2$, $R\ll T^{a/2}$ and $d\ll\sqrt X$, since $d^2\mid D<2X$. The exact trace expression, extended off primes, is $O_h(X)$ on the box. Ignoring primality and all other restrictions, the total discarded trace weight for one branch is therefore
\[
 \ll_h X\log X\sum_{M<d\ll\sqrt X}
       \left(\frac{X^2}{d^2}+\frac{XR}{d^2}+X+1\right)
 \ll_h (1+R)\log X\left(\frac{X^3}{M}+X^{5/2}\right).
\]
Multiplying by the polynomial number of branches retains this form with a fixed power of $T$ in place of $1+R$.

The small-divisor main terms are the exact local densities already computed in the direction theorems. Their extension from $d\leq M$ to all $d$ is uniform as well: the absolute local sieve coefficient is bounded by $(mG)^C d^{-2+\epsilon}$ for an absolute $C$ and any fixed $\epsilon>0$. This follows directly from the unit counts \eqref{eq-murm-localunitcount}; each additional prime dividing $d$ supplies $\ell^{-2}$ times a factor $(1-\chi_a(\ell)/\ell)^{-1}$, or a zero factor when the direction forbids that prime. The geometry and trace weight introduce at most another fixed power of $T$. The sum of these tails is therefore $O(X^3T^{C'}M^{-1/2})$, using, for example, $\epsilon=1/2$.

Choose $B$ large enough that both square-divisor errors, after summing the branches, are $O(X^3(\log X)^{-K-1})$. The exponential prime-theorem error is smaller than every prescribed logarithmic power. The exact local products, Jacobians and trace integrals give the previously proved direction densities; their sum over $G\leq T$ is $\mathcal D_{a,\leq T}(h)$. The denominator has its fixed nonzero main term of size $X^3H$ and arbitrary logarithmic savings. This proves \eqref{eq-murm-growingcutoff}. The argument is linear in $h$ and therefore also covers a signed smooth function with $H\ne0$.

Finally, the directionwise bounds in Theorems~\ref{thm-murm-directionseries}, \ref{thm-murm-cubicdirectionseries} and \ref{thm-murm-ramifiedcubes}, together with the representation bound, give
\[
 |\mathcal D_a(h)-\mathcal D_{a,\leq T}(h)|
 \ll_h\sum_{G>T}\frac{2^{\omega(G)}\tau(G)}{G^{a/2}}
 \ll_{h,\epsilon}T^{1-a/2+\epsilon}.
\]
This proves \eqref{eq-murm-growingcutoff-fullseries}. Given a desired saving $(\log X)^{-J}$, choose $A$ and then $\epsilon>0$ so that $A(a/2-1-\epsilon)>J$, and apply the first estimate with $K>J$. The conclusion concerns only this explicitly growing selected union.
\end{proof}

\subsection{Exceptional zeros over quadratic fields}
Proposition~\ref{prop:alp-finite-hecke-grh} already excludes every possible finite-order exceptional zero above $1/2$. The descent below proves the smaller region needed here using only its rational Dirichlet specialization, and identifies which rational factors would carry a hypothetical exceptional zero.
\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-murm-rationalmodulusexception}\ignorespaces
If $K$ is a quadratic number field, there is $c_K>0$ such that no finite-order Hecke character of ideal modulus $\mathfrak q$ has a real zero in
\[
 1-\frac{c_K}{\log(4N\mathfrak q)}<s<1 .
\]
In the real case any sign character at the infinite places is allowed. \end{lemma} \sourcecredit{See \citet[Theorem~1.1 and \S10]{IIIBZaman},
\citet[I, Theorem~4.16 and VIII, \S10]{murm-Milne}
and Proposition~\ref{prop:alp-finite-hecke-grh}.}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-rationalmodulusexception:proof}\ignorespaces
Write $\tau$ for the nonidentity automorphism of $K$. Pass to
$\mathfrak Q=\mathfrak q\mathfrak q^\tau=(N\mathfrak q)\mathcal O_K$
and allow all signs at the real places. The omitted Euler factors
are nonzero for $\Rea s>0$. Apply
\cite[Theorem~1.1, $r=1$, p.~2]{IIIBZaman} to the product over
all characters of the narrow ray class group modulo $\mathfrak Q$.
For $K$ fixed and $N\mathfrak Q$ sufficiently large, there is at most
one zero with multiplicity in $|\Im s|\le1$ and
$\Rea s\ge1-c'_K/\log(4N\mathfrak Q)$. If present, both the zero
and its character are real. Since $N\mathfrak Q=(N\mathfrak q)^2$,
we may take $c_K\le c'_K/2$ and restrict to $s>1/2$.
For the finitely many smaller moduli decrease $c_K$ if necessary,
using isolation of the zeros at the meromorphic point $1$.
A hypothetical zero in the stated interval therefore selects a
unique real character $\psi$ modulo $\mathfrak Q$. Reindexing
ideals shows that $\psi^\tau$ has the same $L$-function there.
Uniqueness gives $\psi^\tau=\psi$.

If $\psi$ is nontrivial, the quadratic extension $L/K$ defined by its primitive character is therefore Galois over $\Q$. Its group over $\Q$ has order four and is abelian. The two characters of this group restricting to the nontrivial character of $\mathrm{Gal}(L/K)$ are rational Dirichlet characters by Kronecker--Weber and abelian reciprocity \cite[I, Theorem 4.16 and VIII, \S10, pp.~261--262]{murm-Milne}. Dividing the abelian factorization of $\zeta_L$ by the factorization of $\zeta_K$ gives
\[
 L_K(s,\psi_{\mathrm{prim}})=L_{\Q}(s,\chi_1)L_{\Q}(s,\chi_2).
\]
The characters are quadratic in the biquadratic case and are conjugate of order four in the cyclic case. A trivial $\psi$ gives $\zeta_K=\zeta L(s,\chi_K)$ up to deleted Euler factors. The rational case of Proposition~\ref{prop:alp-finite-hecke-grh},
from the result of Alp\"oge and an anonymous collaborator with Claude
\cite{Alpoge2026Statements}, excludes real zeros strictly above $1/2$ in all these rational factors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-murm-exponentialcutoff}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-exponentialcutoff:proof}\ignorespaces
Kai's larger-modulus prime-element theorem \cite[Theorem 3.1.1]{murm-Kai} permits
\[
 N\mathfrak q\leq\exp(c_1\sqrt{\log X})
\]
and has error $O(X^2\exp(-c_0\sqrt{\log X}))$ in a box of side $O(X)$, with positive constants $c_0,c_1$ depending on the quadratic field. Its exceptional-character main term is absent for the rational moduli $\mathfrak q=q\mathcal O_K$ by Lemma~\ref{lem-murm-rationalmodulusexception}. For the angular truncation and the dependence on the index
see the argument preceding Lemma~\ref{lem-murm-gaussiansquarefree}.

Put $\mathcal L=\sqrt{\log X}$, $T=e^{\delta\mathcal L}$ and $M=e^{\eta\mathcal L}$. The proof of Theorem~\ref{thm-murm-growingcutoff} bounds all modulus sizes, residue-class counts, branch counts and smooth seminorms by fixed powers of $T$ and $M$. Enlarging one fixed constant $C$ covers all these costs. The normalized errors are bounded by
\[
 (TM)^C e^{-c_0\mathcal L}
   +T^C M^{-1/2}(\log X)^C
   +T^C X^{-1/2}(\log X)^C,
\]
and the norm of every required rational modulus is at most $(TM)^C$. First choose $\eta>0$ sufficiently small compared with $c_0/C$ and $c_1/C$, then choose $\delta>0$ sufficiently small compared with $\eta/C$. Every displayed error is $O(e^{-c_3\mathcal L})$ for some $c_3>0$. The determinant bound $D\ll T^a$ still excludes all overlaps for sufficiently large $X$.

The complete signed-index direction tail is
$O_{h,\epsilon}(T^{1-a/2+\epsilon})$. Choose, for example, $0<\epsilon<(a/2-1)/2$; its size is $O(e^{-c_4\mathcal L})$. The denominator has the same fixed nonzero main term as before, with an exponential prime-theorem error and a power-saving squarefree-counting error. Taking the smaller of the positive constants proves \eqref{eq-murm-exponentialcutoff}. Only the removal of the finite-order exceptional term uses the rational specialization of Proposition~\ref{prop:alp-finite-hecke-grh} in this proof. The general finite-order result also removes that term directly.
\end{proof}

\subsection{Smooth prime elements with angular characters}
\begin{proof}[Proof of Theorem~\ref{thm-murm-powercutoff}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-powercutoff:proof}\ignorespaces
Let $K=\Q(i)$ or $\Q(\sqrt{-3})$, put $w=|\mathcal O_K^\times|$, and write $\varphi_K(\mathfrak q)=|(\mathcal O_K/\mathfrak q)^\times|$. For a smooth $F$ supported in a fixed annulus $0<c<|z|<C$, a unit residue $b\bmod\mathfrak q$, and $X\ge2$, we first show
\begin{align}\label{eq-murm-smoothangular}
 \sum_{\substack{\pi\ {\rm prime\ element},\ \pi\equiv b\;(\mathfrak q)\\
                  N\pi\ {\rm rational\ prime}}}
 F(\pi/X)\log N\pi
 &=\frac{wX^2}{2\pi\varphi_K(\mathfrak q)}
 \int_0^\infty\!\int_0^{2\pi} F(\sqrt v\,e^{i\theta})\,d\theta\,dv\\
 &\quad+O_{c,C}\!\left(\|F\|_{C^6}X^{15/8}\log^2(2X N\mathfrak q)\right).\notag
\end{align}
Use character orthogonality for the finite residue class and expand $F$ in the angle $\theta$ and in the Mellin variable $v=|z|^2$. The angular coefficient has factor $1/(2\pi)$ and the radial transform uses $v^{s-1}\,dv$. Six integrations by parts on the compact log-radius cylinder bound the joint transform on $15/16\leq\Rea s\leq2$ by $O_{c,C}(\|F\|_{C^6}(1+|k|+|\Im s|)^{-4})$. Averaging over the $w$ generators of a principal ideal kills a pair $(\chi,k)$ unless $\chi(u)(u/|u|)^k=1$ for all units $u$. For each surviving pair the function
\[
 (z)\longmapsto \chi(z)(z/|z|)^k
\]
defines a unitary Hecke character on the ideals prime to $\mathfrak q$ because these rings have class number one. Its finite conductor divides $\mathfrak q$; at the single complex place the gamma shift is $|k|/2$. The only norm character in this list comes from $k=0$ and the principal $\chi$. Indeed the restriction to the connected complex place has purely angular type, so a norm twist must have zero radial exponent and $k=0$. Then triviality on ideals forces $\chi$ to be trivial on every unit residue by lifting it to an element prime to $\mathfrak q$.

For clarity we record the conductor uniformity in the contour shift. For a primitive character $\psi$ as above, the Euler product at $2+it$, Stirling's estimate and the real part of the order-one Hadamard logarithmic derivative of the completed Hecke function give
\[
 \sum_{\rho=\beta+i\gamma}
  (1+|t-\gamma|^2)^{-1}
 \ll \log\!\left(3N\mathfrak q\,(2+|t|+|k|)^2\right).
\]
Here the sum is over nontrivial zeros. In the real part at $2+it$ the zero terms have numerator $2-\beta\in[1,2]$, while the real part of the constant in the symmetrically grouped logarithmic derivative vanishes by the functional equation. The principal poles are removed by $s(s-1)$ before applying this calculation. Hu's Theorem~1.2 \cite{murm-Hu} gives $\beta\leq7/8$ for every such unitary character, including all angular types. It follows that for $15/16\leq\sigma\leq2$ the differences of the two zero terms at $\sigma+it$ and $2+it$ are individually $O((1+|t-\gamma|^2)^{-1})$. The gamma terms have logarithmic size there. Thus $-L'/L(\sigma+it,\psi)$, with $1/(\sigma+it-1)$ subtracted in the principal case, satisfies the same logarithmic bound. Deleted Euler factors contribute $O(\log(2N\mathfrak q))$, by summing $(\log N\mathfrak p)/((N\mathfrak p)^{15/16}-1)$ over $\mathfrak p\mid\mathfrak q$. This argument uses no uniformity in the implicit constants of an estimate for zeros depending on a character: the single absolute zero-free boundary and the classical functional equation suffice.

Apply Mellin inversion to the ideal von Mangoldt sum. Shift each integral to $\Rea s=15/16$; absolute convergence follows from the transform bound and the preceding estimate. The only residue gives exactly the printed double integral. The error retains its bound after averaging the at most $\varphi_K(\mathfrak q)$ finite characters and summing over $k$. The terms with prime powers of exponent at least two have total absolute weight $O_{c,C}(\|F\|_\infty X\log^2(2X))$: these ideals have bases of norm $O_C(X)$, and the sum over the exponents contributes $O_C(\log^2(2X))$ per base. The elementary bound for the number of such bases is $O_C(X)$ by counting lattice representatives. A degree-two prime ideal has norm the square of a rational prime, giving a further $O_C(\|F\|_\infty X\log(2X))$. This proves \eqref{eq-murm-smoothangular}.

Use the branch decomposition and squarefree truncation of the proof of Theorem~\ref{thm-murm-growingcutoff}. The scaled prime weights lie in a common compact annulus: $D/X$ lies in $(1,2)$, $p/N_D$ in the fixed compact support of $h$, and $N_D/D^2$ takes finitely many positive values. On every branch their six derivatives are bounded by a power of $T$. For a branch with an oriented sector or half-plane, convolve its indicator with a smooth disc kernel of radius $\Delta$ in scaled coordinates. After multiplication by the smooth weight its $C^6$ norm is $O(T^{C_0}\Delta^{-6})$. The boundary intersects the fixed box in curves of bounded total length (line segments and, if used, the boundary of a convex region). The $X\Delta$-strip around this boundary contains $O(X^2\Delta+X+1)$ lattice points, uniformly in its orientation: cover the points by disjoint translates of a fundamental cell and enlarge the strip by the fixed cell diameter. This bounds the error from smoothing on the prime sum with its logarithmic weight, and bounds the error on the main integral by area. Residue classes outside the units can only contain prime ideals dividing the modulus. For the choices below every such prime has norm smaller than the support $\gg X^2$, since $N\mathfrak q\leq (TM)^{C_0}$.

Divide throughout by $X^3$, absorbing the trace factor $O(X)$. Enlarging a fixed $C_1\geq6$ to cover the numbers of branches, square divisors and residue classes, the total error before the directional tail is bounded by a constant times
\[
 (\log(2X))^{C_1}\!\left[(TM)^{C_1}
 \left(X^{-1/8}\Delta^{-C_1}+\Delta+X^{-1}\right)
       +T^{C_1}M^{-1/2}+T^{C_1}X^{-1/2}\right].
\]
The last two terms are the elementary square-divisor errors proved above. Choose $\Delta=X^{-\nu}$, $M=X^\eta$, $T=X^\delta$. First take $0<\nu<1/(16C_1)$, next $0<\eta<\nu/(8C_1)$, and finally $0<\delta<\min(\eta/(8C_1),1/(2a))$. Increase $C_1$ first to dominate $C_0$. This bounds the displayed expression by $O(X^{-\epsilon_1})$ for some $\epsilon_1>0$, and $D>X$ excludes the overlaps $D\ll T^a$. The same smooth prime estimate at fixed modulus, with $F$ radial, gives a power-saving error uniformly for the split-prime denominator at each $D/X\in(1,2)$. The elementary squarefree count in each fixed residue class, by M\"obius inversion up to $\sqrt{2X}$ and partial summation, has error $O(\sqrt X)$ in a smooth twist interval. The denominator divided by $X^3$ thus tends to its fixed nonzero multiple of $\int h$ with a power saving. Finally the tail $O_{h,\epsilon'}(T^{1-a/2+\epsilon'})$ for $0<\epsilon'<a/2-1$ supplies a further power saving. Taking the least of the exponents proves the claim.
\end{proof}

\section{The exact averaging problem}\label{sec-murm-average}
An averaging theorem needs a specified measure. Fix $0<a<b$, a residue class of squarefree twists with constant conductor ratio $N(E_D)/D^2$, and a bounded interval $I$ of positive values of $p/N$. Let $\mathcal P_X$ consist of pairs $(D,p)$ in these ranges, with $X<D\leq2X$ and $p$ a split prime of good reduction. Put
\[
 M_X(I)=\frac{\sum_{(D,p)\in\mathcal P_X}w(E_D)a_p(E_D)}{\#\mathcal P_X}.
\]
The use of split primes matters: inert primes have trace zero and change the denominator if included. If all good primes are used in the denominator, each displayed selected density is divided by $2$, by the prime number theorem in the two residue classes. The denominator has size $X^3/\log X$ for a nondegenerate fixed bin, by the prime number theorem in arithmetic progressions and squarefree counting.

For each prime $p$ choose a primary Gaussian prime $\pi_p$ over it and put $\vartheta_p=\pi_p/\sqrt p$. If $\mathcal S_X$ is the set of pairs on the distinguished lines and $\mathcal R_X=\mathcal P_X\setminus\mathcal S_X$, equation~\eqref{eq-murm-qtrace} gives the exact decomposition
\begin{align}\label{eq-murm-remainder}
 M_X(I)&=\frac{\sum_{\mathcal S_X}w(E_D)a_p(E_D)}{\#\mathcal P_X}+R_X(I),\\
 R_X(I)&=\frac{2\Rea\sum_{(D,p)\in\mathcal R_X}
 w(E_D)\sqrt p\,\vartheta_p\overline{\symb D{\pi_p}4}}
 {\#\mathcal P_X}.
\end{align}
The cubic formula is identical in shape with the negative sign of \eqref{eq-murm-ctrace} and cubic symbols. In particular an error estimate for the full average requires a signed, weighted bilinear estimate; a bound for the number of primes on the selected lines is not that estimate.

\subsection{The individual consequence of Dirichlet GRH}
At a fixed split $p$ the dependence on rational $D$ is a Dirichlet character modulo $p$. Proposition~\ref{prop:alp-finite-hecke-grh} therefore applies to that $L$-function and to its products with a fixed Dirichlet character. The useful consequence is as follows.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-murm-individual}\ignorespaces
Let $\xi$ be a nonprincipal Dirichlet character of modulus $q$, and $V\in C_c^\infty((0,\infty))$. For every $\epsilon>0$,
\[
 \sum_{n\geq1}\mu^2(n)\xi(n)V(n/X)
 \ll_{V,\epsilon}X^{1/2+\epsilon}q^\epsilon.
\]
For the squarefree quartic family, and for squarefree cubic parameters prime to $3$, the same bound holds after inserting the root number and restricting to any fixed conductor residue class, with $q\asymp p$ at split good primes $p>3$.
\end{proposition} \sourcecredit{The inputs are \citet[Corollary 1.1]{murm-Chandee}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-individual:proof}\ignorespaces
In $\Rea s>1$ the relevant Dirichlet series is
\[
 \sum_{n\geq1}\frac{\mu^2(n)\xi(n)}{n^s}
 =\frac{L(s,\xi)}{L(2s,\xi^2)}.
\]
The standard consequence of Dirichlet GRH is the uniform Lindel\"of bound
$L(\sigma+it,\xi)\ll_\delta(q(2+|t|))^\delta$ for $\sigma\geq1/2$; apply \cite[Corollary 1.1]{murm-Chandee} on the critical line to the primitive character with spectral shift $t$, then use the Phragm\'en--Lindel\"of principle between that line and $\Rea s=1+\delta$. Finite Euler factors for an imprimitive character cost at most another $q^\delta$. On $\Rea s=1/2+\delta$, the reciprocal of the denominator is bounded by $\zeta(1+2\delta)$. Mellin inversion and contour shifting to that line are legitimate because $\xi$ is nonprincipal and the denominator is zero free in $\Rea(2s)>1$. The Mellin transform of $V$ decays faster than every power of $|t|$, giving
$O_{V,\delta}(X^{1/2+\delta}q^{2\delta})$. Renaming $\delta$ proves the bound.

For odd squarefree quartic parameters, $w(E_D)$ and the conductor restrictions are functions on the units modulo $16$. Expand them in the finitely many Dirichlet characters modulo $16$. For even squarefree $D$, write $D=2n$ and use the same expansion for odd $n$. The cubic root number is a function on the units modulo $9$; expand it likewise. Multiplying the character modulo $p$ by any of these fixed-modulus characters remains nonprincipal for $p>3$. The constants in these finite expansions are absolute. This proves the asserted variants.
\end{proof}
For smooth bins, the weights $V$ arising from $h(p/N)$ have uniformly bounded derivatives when $p\asymp X^2$. Applying Proposition~\ref{prop-murm-individual} and taking absolute values over $O(X^2/\log X)$ primes gives a unit-character bilinear sum of size at most $X^{5/2+\epsilon}/\log X$. Restoring the Frobenius size $\sqrt p\asymp X$ and dividing by the family denominator gives only
\begin{equation}\label{eq-murm-grherror}
 |R_X|\ll_\epsilon X^{1/2+\epsilon}
\end{equation}
after subtracting any fixed set of line contributions from Theorem~\ref{thm-murm-linedensity}. This is a bound for the remainder, but it does not tend to zero. Its proof uses only the Dirichlet part of Alp\"oge's theorem. The Euler factors of a fixed elliptic curve, in contrast, involve a Hecke character of nonzero infinity type, which is outside that theorem's stated scope.

\subsection{What the large sieves give at this scale}
One must distinguish rational length from ideal norm. In the large sieve of de Faveri \cite[Theorem 1.1]{murm-Faveri}, for order $n\geq3$ the operator norm is bounded by
\begin{equation}\label{eq-murm-idealsieve}
 (AB)^\epsilon\bigl(A+B+A^{1-1/n}B^{2/n}+A^{2/n}B^{1-1/n}\bigr),
\end{equation}
where $A,B$ are ideal norms. Here $N(\pi)\asymp X^2$ and $N(D)=D^2\asymp X^2$, so both parameters are $X^2$, although the rational support has only $O(X)$ elements. Cauchy--Schwarz in the prime variable gives a bound $X^{11/4+\epsilon}$ for quartic unit-symbol bilinear sums and $X^{17/6+\epsilon}$ for cubic ones. For example, in the quartic case the operator bound is $X^{5/2+\epsilon}$, the squared coefficient norm is $O(X)$, and the outer prime count is $O(X^2)$; their square roots give $X^{11/4+\epsilon}$.

Large sieves tailored to rational Dirichlet characters improve these particular consequences. Gao--Zhao's quartic theorem \cite[Theorem 1.2, (1.4)]{murm-GZLS} gives, for rational conductor bound $Q$ and rational summation length $M$, the operator bound
\[
 (QM)^\epsilon\min\{Q^{7/4}+M,\ Q^{11/8}+Q^{1/2}M,
 Q^{5/4}+Q^{2/3}M,\ Q+Q^{1/2}M+M^{17/7}\}.
\]
Baier--Young's cubic theorem \cite[Theorem 1.4]{murm-BY} has the analogous minimum
\[
 (QM)^\epsilon\min\{Q^{5/3}+M,\ Q^{4/3}+Q^{1/2}M,
 Q^{11/9}+Q^{2/3}M,\ Q+Q^{1/3}M^{5/3}+M^{12/5}\}.
\]
Putting $Q=X^2$, $M=X$, and using the squarefree support, their respective bilinear consequences are $X^{19/7+\epsilon}$ and $X^{27/10+\epsilon}$. These estimates concern sums with separated bounded coefficients; smooth coupled weights can be separated by Mellin inversion. They are still larger than the required $o(X^2/\log X)$ for the unweighted unit-symbol sum. Inserting logarithmic prime weights changes the target to $o(X^2)$ and adds logarithmic factors to the bounds; it does not change the gap in powers of $X$.

The lower bounds of de Faveri--Dunn--Hoffstein \cite[Theorems 1.1 and 1.2]{murm-FDH} show that general cubic and quartic large-sieve operators have biases coming from Gauss sums. They do not establish a bias for the particular coefficients and rational support in \eqref{eq-murm-remainder}. They do explain why replacing those operators by an assumed perfectly orthogonal bound is not a valid proof. Even that hypothetical bound, after absolute values in the prime variable, would leave a power of $X$ too large here. A successful argument must use the specific Frobenius and root-number weights, or identify further main terms before estimating the rest.

\subsection{An exact rational Poisson formula}
The Frobenius factor in \eqref{eq-murm-remainder} can be combined with the Gauss sum produced by rational Poisson summation. The resulting identity isolates a more specific analytic problem than an arbitrary character bilinear sum.

For $a\in\{3,4\}$ and a primary prime $\pi$ of rational norm $p$, write
\[
 \xi_\pi(n)=\symb n\pi a,\qquad
 \tau_\pi=\sum_{t\bmod p}\xi_\pi(t)e(t/p),\qquad
 g_\pi=\tau_\pi/\sqrt p,
 \qquad e(t)=e^{2\pi it}.
\]
Characters are extended by zero at multiples of $p$. The square root is positive. Put $Q_4=16$ and $Q_3=27$; these are perfect fourth and third powers, respectively, so $\xi_\pi(Q_a)=1$. For a $Q_a$-periodic function $\nu\colon\Z\to\C$, define
\[
 V_{d,p}(n)=\sum_{r\bmod Q_a}\nu(d^2r)e(n\bar p r/Q_a),
 \qquad p\bar p\equiv1\pmod{Q_a}.
\]

\begin{proposition}[The exact dual Gauss moments]\leavevmode\clubpenalty=10000\relax\label{prop-murm-poissongauss}\ignorespaces
Let $p>3$ be split in the appropriate quadratic field, let $f\in C_c^\infty((0,\infty))$, and choose $B_f$ with $\operatorname{supp}f\subset(0,B_f)$. Extend $a_p(E_D)$ or $a_p(C_D)$ by zero when $p\mid D$. In the following identity, $a_p(D)$ denotes the trace in family $a$, and the outer sum on the right is over the two primary generators above $p$:
\begin{equation}\label{eq-murm-exact-poisson-gauss}
\begin{split}
 &\sum_{D\geq1}\mu^2(D)\nu(D)f(D/X)a_p(D)\\
 &\quad=-\frac{X}{Q_a}\sum_{\pi\mid p\ {\rm primary}}g_\pi^{\,5-a}
 \sum_{1\leq d\leq\sqrt{B_fX}}
       \frac{\mu(d)\overline{\xi_\pi(d^2)}}{d^2}
 \sum_{n\in\Z}\xi_\pi(n)V_{d,p}(n)
       \widehat f\left(\frac{nX}{Q_apd^2}\right).
\end{split}
\end{equation}
Here $\widehat f(t)=\int_\R f(u)e(-tu)\,du$, with $f$ extended by zero. Each inner series is absolutely convergent and its zero-frequency term vanishes. Thus the quartic family gives the first normalized Gauss moment, and the cubic family gives the second, with the displayed signs and no remaining separate Frobenius angular factor.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 3]{murm-Goldmakher}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-poissongauss:proof}\ignorespaces
We first fix the phases. Let
\[
 J_\pi=\sum_{t\bmod p}\xi_\pi(t)\xi_\pi(1-t).
\]
Then
\begin{equation}\label{eq-murm-jacobi-phases}
 J_\pi=\begin{cases}
 -\xi_\pi(-1)\pi,&a=4,\\
 \pi,&a=3.
 \end{cases}
\end{equation}
Here are direct ways to determine the units, using the already fixed classical CM normalization. The usual finite Gauss product identity gives $J_\pi\overline{J_\pi}=p$. Reduction modulo $\pi$ gives $J_\pi\equiv0$: after replacing the character by the Euler power, the polynomial $t^{(p-1)/a}(1-t)^{(p-1)/a}$ has degree less than $p-1$ and zero constant term, so its sum over the field is zero.

In the quartic case put $\varphi=\xi_\pi^2$. Counting on $y^2=x^3-x$, and then replacing $x^2$ by a new variable, gives
\[
 a_p(E_1)=-J(\xi_\pi,\varphi)-J(\overline{\xi_\pi},\varphi).
\]
The change of variable $u=2t-1$ in $J(\xi_\pi,\xi_\pi)$ gives
$J(\xi_\pi,\varphi)=\xi_\pi(4)J_\pi$.
Moreover $\xi_\pi(4)=(2/p)=\xi_\pi(-1)$ for $p\equiv1\pmod4$. Comparing with $a_p(E_1)=\pi+\bar\pi$ determines the trace of $J_\pi$. Its norm is $p$, so the two possible complex values are $-\xi_\pi(-1)\pi$ and $-\xi_\pi(-1)\bar\pi$. Divisibility by $\pi$ selects the former.

In the cubic case the number of solutions of $x^3+y^3=1$ is computed by expanding $(1+\xi_\pi(x)+\bar\xi_\pi(x))(1+\xi_\pi(y)+\bar\xi_\pi(y))$ after replacing the cubes by their values. The affine count is $p-2+J_\pi+\bar J_\pi$, and there are three points at infinity. Thus $a_p(C_1)=-J_\pi-\bar J_\pi$. Comparison with $-\pi-\bar\pi$, the norm identity and divisibility by $\pi$ give $J_\pi=\pi$. This proves \eqref{eq-murm-jacobi-phases}.

The standard finite-sum identities are
\[
 \tau(\xi)^2=J(\xi,\xi)\tau(\xi^2),\qquad
 \tau(\xi)\tau(\bar\xi)=\xi(-1)p.
\]
For the quadratic character at $p\equiv1\pmod4$, Gauss's evaluation has the positive sign $\tau(\varphi)=\sqrt p$; see \cite[Theorem 3]{murm-Goldmakher}. Consequently \eqref{eq-murm-jacobi-phases} gives
\begin{equation}\label{eq-murm-gauss-frobenius-phases}
 \frac{\pi\tau(\bar\xi_\pi)}p=-g_\pi\quad(a=4),
 \qquad
 -\frac{\pi\tau(\bar\xi_\pi)}p=-g_\pi^2\quad(a=3).
\end{equation}
For the second identity one can equivalently use $\tau_\pi^3=p\pi$.

Expand $\mu^2(D)=\sum_{d^2\mid D}\mu(d)$ and write $D=d^2n$. For each fixed $d$, Poisson summation in residue classes modulo $Q_ap$ applies. The finite Fourier coefficient factors by the Chinese remainder theorem as
\[
 \sum_{b\bmod Q_ap}\nu(d^2b)\bar\xi_\pi(b)e(nb/(Q_ap))
   =\tau(\bar\xi_\pi)\xi_\pi(n)V_{d,p}(n).
\]
Indeed write $b=Q_at+pr$; the character of $Q_a$ is one, and replacing $pr$ by its residue modulo $Q_a$ gives the factor $\bar p$ in $V_{d,p}$. It follows that
\[
 \sum_{n\in\Z}\nu(d^2n)\bar\xi_\pi(n)f(d^2n/X)
 =\frac{X\tau(\bar\xi_\pi)}{Q_apd^2}
   \sum_{n\in\Z}\xi_\pi(n)V_{d,p}(n)
        \widehat f\left(\frac{nX}{Q_apd^2}\right).
\]
Multiply by $\mu(d)\bar\xi_\pi(d^2)$, sum over $d$, and use the exact CM trace formula and \eqref{eq-murm-gauss-frobenius-phases}. Smooth compact support makes the Fourier transform rapidly decreasing, justifying the series. This proves \eqref{eq-murm-exact-poisson-gauss}.
\end{proof}

For the full root-weighted numerator in a fixed conductor class, take $\nu(D)$ to be the root number times the class indicator and
\[
 f_{p/X^2}(t)=\Phi(t)h\left(\frac{p/X^2}{c_rt^2}\right).
\]
These functions have uniformly bounded smooth seminorms for $p\asymp X^2$. Multiplication of \eqref{eq-murm-exact-poisson-gauss} by $\log p$ and summation over the relevant split primes therefore gives an exact expression for that numerator. The effective dual scale is $|n|\asymp pd^2/X\asymp Xd^2$, with rapidly decreasing tails beyond that scale. A theorem for each fixed dual numerator is insufficient: both its uniform dependence and cancellation in the growing dual range matter. Ignoring all signs in the squarefree tail of the full family would cost $O(X^4/M)$ for a truncation at $d=M$, unlike the smaller selected-line tail. This is another reason that the selected-line sieve proof alone does not settle the full average.

There is closely related work on this rational support. David--Devin--Fazzari--Waxman \cite[Theorems 1.1 and 1.2; Section 4]{murm-DDFW} use rational Poisson summation for odd fourth-power-free twists of the same quartic curve. Their one-level-density theorem assumes the Riemann hypothesis for the elliptic $L$-functions themselves and reaches Fourier support $\nu<3/5$, corresponding to primes $p\leq X^{6/5-\epsilon}$. This differs from the present conductor scale $p\asymp X^2$, and the required Hecke hypothesis is not part of the Dirichlet hypothesis used here.

The available quartic prime Gauss-sum bound of David--Dunn--Hamieh--Lin \cite[Theorem 1.1]{murm-DDHL} is $O(Y^{5/6+\epsilon}+Y^{3/4+\epsilon}|\ell|^{3/2+\epsilon})$ for fixed numerator one and angular exponent $\ell$. It is not the needed growing-numerator asymptotic. Their revised Conjecture 1.2 includes a nonzero predicted main term at angular exponent one, forced by the exact relation between the exponent-zero and exponent-one prime sums. This distinction prevents treating the zero-main-term conjecture at every nonzero angular exponent in the earlier version of \cite{murm-DDFW} as the same conjectural input. We use neither conjecture.

\subsection{Cubic angular sums and rational numerators}
For this subsection put $\mathcal O=\Z[\omega]$ and use the primary convention $c\equiv1\pmod3$. For such $c$ define
\[
 G(c)=\frac1{|c|}\sum_{x\bmod c}\symb xc3
            e\bigl(\Tr(x/c)\bigr),\qquad
 \theta_\ell(c)=\left(\frac c{|c|}\right)^\ell.
\]
These are the canonical sums used by Heath--Brown and Dunn--Radziwi\l\l\ \cite{murm-HB,murm-DR}. Their classical identities are
\[
 G(c)^3=\mu_K(c)\frac c{|c|},\qquad
 G(ab)=G(a)G(b)\overline{\symb ab3}
 \quad ((a,b)=1).
\]
In particular $G$ vanishes on nonsquarefree arguments and has modulus one on squarefree arguments. The following normalization keeps track of both additive characters.

\begin{lemma}[The rational cubic numerator]\leavevmode\clubpenalty=10000\relax\label{lem-murm-cubicrationalgauss}\ignorespaces
Let $\pi\equiv2\pmod3$ have rational prime norm $p>3$, put $c=-\pi$, and use $g_\pi,\xi_\pi$ from Proposition~\ref{prop-murm-poissongauss}. Then $G(c)=g_\pi$. For an integer $n$ prime to $3p$,
\begin{equation}\label{eq-murm-cubic-angular-conversion}
 g_\pi^2\xi_\pi(n)
   =-\overline{G(c)\theta_{-1}(c)
                         \overline{\symb cn3}}.
\end{equation}
If $n>0$ is squarefree and $3\nmid n$, put $r=\chi_3(n)n\equiv1\pmod3$. Then $G(r)=1$, and
\[
 g_\pi^2\xi_\pi(n)
   =-\chi_3(n)\overline{\theta_{-1}(rc)G(rc)}.
\]
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet{murm-HB,murm-DR}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-cubicrationalgauss:proof}\ignorespaces
Rational integers represent $\mathcal O/(c)=\F_p$. On these representatives the canonical additive character is
$e(t\Tr(c)/p)$. Thus
\[
 G(c)=\overline{\symb{\Tr(c)}c3}\,g_\pi.
\]
Since $\Tr(c)\equiv\bar c\pmod c$, cubic reciprocity for the coprime primary elements $c,\bar c$ gives
\[
 \symb{\bar c}c3=\symb c{\bar c}3
                =\overline{\symb{\bar c}c3}=1.
\]
This also shows that the additive character is nontrivial. The Jacobi identity already proved gives $g_\pi^3=-c/|c|$, hence
$g_\pi^2=-(c/|c|)\overline{G(c)}$. Reciprocity, after replacing $n$ by its primary associate, gives
$\xi_\pi(n)=\symb cn3$, proving \eqref{eq-murm-cubic-angular-conversion}.

For rational primary $r$, conjugating the Gauss sum and then replacing its variable by its negative shows that $G(r)$ is real. For squarefree $n$, the ideal $(r)$ is squarefree. A split rational prime contributes two prime ideals to $\mu_K(r)$, and an inert prime contributes one. Therefore
\[
 \mu_K(r)=\chi_3(n)=r/|r|,\qquad G(r)^3=1.
\]
A real cube root of one is one. Twisted multiplicativity now gives
$G(rc)=G(c)\overline{\xi_\pi(n)}$, while
$\theta_{-1}(rc)=\chi_3(n)\theta_{-1}(c)$. This proves the last formula.
\end{proof}

The finite factor in the cubic Poisson formula can also be identified exactly. Extend $\xi_\pi$ to $\mathcal O$ by the cubic residue symbol, and for $t\in\mathcal O$ define
\[
 G(t,c)=\frac1{|c|}\sum_{x\bmod c}\symb xc3
                   e\bigl(\Tr(tx/c)\bigr).
\]
\begin{lemma}[The finite cubic kernel]\leavevmode\clubpenalty=10000\relax\label{lem-murm-cubicfinitekernel}\ignorespaces
Suppose that $\nu$ has period $9$, while $V_{d,p}$ is defined with $Q_3=27$. Then $V_{d,p}(n)=0$ unless $3\mid n$, and
\[
 V_{d,p}(3k)=3\sum_{s\bmod9}\nu(d^2s)e(k\bar p s/9).
\]
For $q\in\{1,4,7\}$ put $F_q(k,d)=3\sum_{s\bmod9}\nu(d^2s)e(k\bar q s/9)$ and
\[
 A_j(k,d)=\frac13\sum_{q\in\{1,4,7\}}
       F_q(k,d)\omega^{-j(q-1)/3},\qquad j=0,1,2.
\]
If $c=-\pi$ is as in Lemma~\ref{lem-murm-cubicrationalgauss}, then
\begin{equation}\label{eq-murm-cubicfinitekernel}
 g_\pi^2\overline{\xi_\pi(d^2)}\xi_\pi(3k)V_{d,p}(3k)
   =-\sum_{j=0}^2 A_j(k,d)
          \overline{\theta_{-1}(c)G(3kd\omega^j,c)}.
\end{equation}
This holds for every integer $k,d$, including those divisible by $p$; moreover $|A_j(k,d)|\leq27\|\nu\|_\infty$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-cubicfinitekernel:proof}\ignorespaces
Write the summation variable modulo $27$ as $s+9v$, with $s\bmod9$ and $v\bmod3$. The sum over $v$ is zero unless $3\mid n$, and is three otherwise. This proves the first formula.

Since $p\equiv1\pmod3$, its class modulo $9$ belongs to $\{1,4,7\}$. The defining power congruence for the cubic symbol gives
\[
 \xi_\pi(\omega)=\omega^{(p-1)/3}.
\]
Fourier inversion on this three-element group therefore gives
$V_{d,p}(3k)=\sum_{j=0}^2A_j(k,d)\xi_\pi(\omega^j)$.
The triangle inequality gives the stated coefficient bound.

For every $t\in\mathcal O$, changing variables in the finite Gauss sum gives
$G(t,c)=\overline{\xi_\pi(t)}G(c)$; if $c\mid t$, both sides are zero. The already established identity $g_\pi^3=-c/|c|$ consequently implies
\[
 g_\pi^2\xi_\pi(t)
       =-\overline{\theta_{-1}(c)G(t,c)}.
\]
Finally $\overline{\xi_\pi(d^2)}=\xi_\pi(d)$, also when $p\mid d$. Insert the Fourier expansion and take $t=3kd\omega^j$ to obtain \eqref{eq-murm-cubicfinitekernel}.
\end{proof}

Thus the cubic root-weighted kernel involves three unit choices and a numerator divisible by the ramified prime. This is an exact algebraic reduction; a bound for these generalized angular sums must retain those numerator conditions.

The rational support in Lemma~\ref{lem-murm-cubicrationalgauss} has a useful sparsity property. It meets the cancellation-class hypothesis of Dunn--Radziwi\l\l\ without their Hecke-GRH assumption for dense prime-product sequences.
\begin{lemma}[Rational support and the cancellation axiom]\leavevmode\clubpenalty=10000\relax\label{lem-murm-rationalcontentaxiom}\ignorespaces
Let a coefficient sequence of modulus at most $1$ be supported on primary rational elements $r=\chi_3(n)n$, where $n>0$ is squarefree, $3\nmid n$, $Nr\asymp B$, and every prime ideal divisor has norm greater than $w$. It belongs to the class $\mathcal C_\eta(B,w)$ of \cite[Definition 3.1]{murm-DR} for every $\eta>0$.
The same assertion with only bounded coefficients, without the normalization
by $1$, is false as stated: a single supported coefficient equal to $2$
violates the defining coefficient bound. \end{lemma} \sourcecredit{The inputs are \citet[Definition 3.1]{murm-DR}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-rationalcontentaxiom:proof}\ignorespaces
The support and the required coefficient normalization hold by hypothesis. For any primary $u$, let $d>0$ generate $(u)\cap\Z$. Then $u\mid n$ if and only if $d\mid n$, and $u\mid d$ implies $Nu\leq d^2$. The number of supported positive integers divisible by $d$ is
\[
 O(\sqrt B/d)=O\bigl((B/Nu)^{1/2}\bigr).
\]
Every norm, angular and cubic-character twist appearing in the defining axiom has absolute value at most one. The displayed count therefore proves that axiom by absolute values, even in the principal cases where it is not required. The squarefree and roughness restrictions only reduce the count.
For the last assertion, choose a rational prime $p>3$ whose prime-ideal
factors have norm greater than $w$, put $B=p^2$, and support just the
coefficient $2$ at $r=\chi_3(p)p$. This satisfies the support and boundedness
conditions but has coefficient modulus $2>1$. A sequence bounded by a
constant $C$ may instead be divided by $C$ before applying the class
definition and the estimates for that class.
\end{proof}

This lemma alone does not give a transition-scale prime estimate. With prime norm $Y$ and rational numerator length $N$, the norm parameters in \cite[Propositions 7.1 and 10.1]{murm-DR} are $A=Y$, $B=N^2$. Their displayed generic terms retain, respectively, scales $Y\sqrt N/\sqrt{\log w}$ and $YN$, apart from logarithmic factors and other errors. These bounds exceed the required $o(Y)$ at $N\asymp\sqrt Y$. Removing a Gauss factor or replacing $B=N^2$ by $N$ would change the problem.

There is nevertheless a useful shorter range. The next theorem is an explicit consequence of Heath--Brown's published parametric mean-square estimate and cubic large sieve. It is stated with smooth weights because that hypothesis improves the dependence on the numerator.

\begin{theorem}[A smooth bound uniform in a squarefree numerator]\leavevmode\clubpenalty=10000\relax\label{thm-murm-shortcubicnumerator}\ignorespaces
Fix a nonzero integer $\ell$ and $W\in C_c^\infty((0,\infty))$. Let $r\equiv1\pmod3$ be squarefree, $R=Nr$, and $1\leq R\leq Y^2$. Then
\begin{equation}\label{eq-murm-uniform-cubic-primes}
 \sum_{\substack{c\equiv1\ (3)\\c\ {\rm prime}}}
  G(rc)\theta_\ell(rc)\log(Nc)W(Nc/Y)
 \ll_{\ell,W,\epsilon}(RY)^\epsilon
       \left(Y^{5/6}+Y^{4/5}R^{1/10}\right).
\end{equation}
The estimate is uniform in the argument of $r$ and in bounded smooth families of weights. Consequently, for $1\leq N\leq Y$, $|b_n|\leq1$, and uniformly bounded smooth radial weights $W_n$ with common compact support,
\begin{equation}\label{eq-murm-short-rational-moment}
\begin{split}
 &\sum_{\substack{n\leq N\\n\ {\rm squarefree}\\3\nmid n}}b_n
   \sum_{\substack{\pi\equiv2\ (3)\\N\pi=p\ {\rm rational\ prime}}}
       g_\pi^2\xi_\pi(n)\log p\,W_n(p/Y)\\
 &\hspace{25mm}\ll_{\ell,W,\epsilon}
     Y^\epsilon\left(Y^{5/6}N+Y^{4/5}N^{6/5}\right).
\end{split}
\end{equation}
In the last display the implied constant depends on uniform seminorm bounds for the $W_n$, and both primary conjugates above each split rational prime are included. For every fixed $0<\delta<1/6$, the expression is $o(Y)$ uniformly for $N\leq Y^{1/6-\delta}$. \end{theorem} \sourcecredit{The inputs are \citet[Section 3]{murm-HB}; \citet[Section 2, equations (5)--(12)]{murm-HB}; \citet[Theorem 2]{murm-HB}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-shortcubicnumerator:proof}\ignorespaces
Heath--Brown's angular convention has the opposite sign to ours. In our convention write
\[
 f_{\alpha,\ell}(s)
   =\sum_{c\equiv1\ (3)}
          G(\alpha c)\theta_\ell(\alpha c)(Nc)^{-s}.
\]
His Lemma 3 \cite[Section 3]{murm-HB} gives
\begin{equation}\label{eq-murm-hb-angular-mean}
 \int_{-T}^T|f_{\alpha,\ell}(1/2+\epsilon+it)|^2\,dt
 \ll_\epsilon (N\alpha)^{1/2+4\epsilon}(T+|\ell|)^2,
 \qquad T\geq1.
\end{equation}
The continuation and growth statements in that section show that the function has no pole in $\Rea s>1/2$ when $\ell\neq0$. For a smooth compactly supported $F$, Mellin inversion can therefore be shifted to $\Rea s=1/2+\epsilon$, with no residue. The cited polynomial growth controls the horizontal segments. Dyadic Cauchy--Schwarz in $t$, \eqref{eq-murm-hb-angular-mean}, and rapid decay of the Mellin transform of $F$ give
\begin{equation}\label{eq-murm-smooth-cubic-typeI}
 \sum_{c\equiv1\ (3)}
       G(\alpha c)\theta_\ell(\alpha c)F(Nc/V)
 \ll_{\ell,F,\epsilon}
          V^{1/2+\epsilon}(N\alpha)^{1/4+\epsilon}.
\end{equation}
This uses only finitely many fixed Mellin seminorms of $F$.

Apply the modified Vaughan identity of \cite[Section 2, equations (5)--(12)]{murm-HB} to the kernel
$G(rc)\theta_\ell(rc)W(Nc/Y)$, with $1\leq U\leq Y^{1/3}$. It is a finite divisor identity, so the fixed factor $r$ changes none of its terms. The Type I pieces have a short primary divisor $a$ with $Na\leq U$. If $(a,r)\neq1$ their Gauss sum is zero; otherwise use \eqref{eq-murm-smooth-cubic-typeI} with $\alpha=ra$ and $V=Y/Na$. The sum of the Type I pieces is
\begin{equation}\label{eq-murm-short-typeI-total}
 \ll (RY)^\epsilon Y^{1/2}R^{1/4}U^{3/4}.
\end{equation}
Here $\sum_{Na\leq U}(Na)^{-1/4}\ll U^{3/4}$. Divisor and logarithmic coefficients cost $(RY)^\epsilon$. The logarithm in the identity replaces $W$ by a bounded combination of $W$ and $W\log(\,\cdot\,)$, with an additional logarithmic factor; it introduces no sharp inner cutoff.

The Type II pieces have two squarefree primary variables of norm lengths $A,B\geq U$, with $AB\asymp Y$. Twisted multiplicativity absorbs
$\overline{\symb ra3}$ and $\overline{\symb rb3}$ into their separate coefficients. These factors have modulus at most one and impose coprimality with $r$. The remaining coupled character is $\overline{\symb ab3}$. Smooth Mellin separation of $W(Nab/Y)$ and Heath--Brown's cubic large sieve \cite[Theorem 2]{murm-HB} then give
\begin{equation}\label{eq-murm-short-typeII-total}
 \ll Y^\epsilon Y^{1/2}(A+B+Y^{2/3})^{1/2}
 \ll Y^\epsilon\left(YU^{-1/2}+Y^{5/6}\right).
\end{equation}
All primary generators, including conjugates of equal norm, are counted separately, as required by that sieve.

For $R\leq Y^{1/3}$ take $U=Y^{1/3}$; then both \eqref{eq-murm-short-typeI-total} and \eqref{eq-murm-short-typeII-total} are $O((RY)^\epsilon Y^{5/6})$. For $Y^{1/3}<R\leq Y^2$, take
$U=Y^{2/5}R^{-1/5}\in[1,Y^{1/3}]$. The two $U$-dependent terms both become $Y^{4/5}R^{1/10}$. This proves \eqref{eq-murm-uniform-cubic-primes}.

Put $r=\chi_3(n)n$ in Lemma~\ref{lem-murm-cubicrationalgauss} and use $\ell=-1$, so $R=n^2$. The inert prime ideals have total weight $O(\sqrt Y\log Y)$ and may be removed. Summing \eqref{eq-murm-uniform-cubic-primes} over $n\leq N$ gives \eqref{eq-murm-short-rational-moment}. When $N\leq Y^{1/6-\delta}$ its two terms are at most $Y^{1-\delta+\epsilon}$ and $Y^{1-6\delta/5+\epsilon}$, after relabeling $\epsilon$.
\end{proof}

David--G\"ulo\u{g}lu \cite[Theorem 4.4 and Sections 5--6]{murm-DG} treat generalized cubic Gauss numerators with a fixed finite character and a sharp prime cutoff, obtaining an explicit four-term bound with a $Y^{5/6}(Nr)^{1/12}$ term. The angular factor in the present Poisson problem must still be included; a finite-character theorem cannot silently be treated as a theorem with that infinity type. Theorem~\ref{thm-murm-shortcubicnumerator} is the stated smooth squarefree-numerator consequence of \cite{murm-HB}. Lemma~\ref{lem-murm-cubicfinitekernel} identifies the finite factor with generalized numerators $3kd\omega^j$. The next argument includes their unit, ramified and nonsquarefree components by returning to Patterson's generalized angular series. The much longer range $|n|\asymp Xd^2\asymp\sqrt Y\,d^2$ will still remain even at $d=1$.

\subsection{The short dual range with arbitrary numerator content}
The generalized cubic Gauss series permits the unit, ramified and repeated factors in \eqref{eq-murm-cubicfinitekernel}. We give the local correction explicitly, since a Gauss sum at a nonsquarefree denominator need not vanish when that denominator shares a prime with the numerator. The argument is a consequence of Patterson's functional equation and the estimates of Heath--Brown and Patterson \cite{murm-Patterson,murm-HBP}, followed by the same cubic large sieve as above.

\begin{lemma}[Generalized angular sums with omitted denominator primes]\leavevmode\clubpenalty=10000\relax\label{lem-murm-generalizedcubicseries}\ignorespaces
Fix a nonzero integer $\ell$, and put
\[
 \mathcal F_t(s)=\sum_{\substack{c\equiv1\ (3)\\(c,t)=1}}
 G(t,c)\theta_\ell(c)(Nc)^{-s}.
\]
If $t\in\mathcal O\setminus\{0\}$ is cubefree, then $\mathcal F_t$ is holomorphic for $\Rea s>1/2$. On $\Rea s=1/2+\epsilon$ it satisfies
\[
 \mathcal F_t(s)\ll_{\ell,\epsilon}
 (Nt)^{1/4+\epsilon}(1+|\Im s|)^{C_\epsilon}.
\]
Consequently, for $F\in C_c^\infty((0,\infty))$ and $V\geq1$,
\begin{equation}\label{eq-murm-omitted-cubic-smooth}
 \sum_{\substack{c\equiv1\ (3)\\(c,t)=1}}
 G(t,c)\theta_\ell(c)F(Nc/V)
 \ll_{\ell,F,\epsilon}(Nt)^{1/4+\epsilon}V^{1/2+\epsilon}.
\end{equation}
Only finitely many uniform smooth seminorms of $F$ are needed. \end{lemma} \sourcecredit{The inputs are \citet[pp.~123--128, Lemmas 3--4]{murm-HBP}; \citet[p.~139, (5.16)--(5.18)]{murm-Patterson}; \citet[Lemma 4]{murm-HBP}; \citet[Lemma 3(i), p.~124]{murm-HBP}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-generalizedcubicseries:proof}\ignorespaces
We first specify the analytic input and its numerator dependence. In the convention of \cite[pp.~123--128, Lemmas 3--4]{murm-HBP}, put
\[
 \psi(t,z,j)=\sum_{c\equiv1\ (3)}g(t,c)(Nc)^{-z}
                   (\bar c/|c|)^j,
 \qquad g(t,c)=\sqrt{Nc}\,G(t,c).
\]
The additive character is exactly $\exp(2\pi i\Tr(tx/c))$. Patterson's definitions \cite[p.~139, (5.16)--(5.18)]{murm-Patterson} give this series for every integral numerator. Its angular exponent is $j$; the accompanying Hecke zeta function has exponent $3j$. Equation (5.25), Corollary 5.2 and Theorem 6.1 of that paper, pp.~142--143, give the finite functional-equation family with numerators $\omega^a\lambda^b t_1$, $0\leq a,b<3$, where $\lambda=\sqrt{-3}$ and $t_1\equiv1\pmod3$. No squarefree condition on $t_1$ occurs. The completed functions are entire when $j\ne0$.

Here is why the absolute-series bound in the convexity argument is uniform even for repeated numerator factors. At a prime $\varpi\nmid3$, write $q=N\varpi$ and $e=v_\varpi(t)$. Summation over lifts of each nonzero residue modulo $\varpi$ gives
\[
\begin{array}{c|l}
 k\leq e&g(t,\varpi^k)=\varphi(\varpi^k)\text{ if }3\mid k,
                         \text{ and }0\text{ otherwise},\\
 k=e+1&|g(t,\varpi^k)|=q^{k-1/2}\text{ if }3\nmid k;
                  \quad g(t,\varpi^k)=-q^{k-1}\text{ if }3\mid k,\\
 k>e+1&g(t,\varpi^k)=0.
\end{array}
\]
The additive character is primitive at $\varpi$, because $\varpi$ does not divide the different. For $\sigma>3/2$, the absolute local factor at a prime dividing $t$ is therefore at most
\[
 1+\sum_{b\geq1}q^{-3b(\sigma-1)}
       +q^{-1/2-2(\sigma-1)},
\]
uniformly in $e$. At a prime not dividing $t$ it is $1+q^{1/2-\sigma}$. Both products converge uniformly in $t$.

Patterson's ramified coefficients in Proposition 5.1, p.~141, are bounded uniformly after reducing the exponent of $\lambda$ modulo three. The functional equation thus has the same conductor dependence as in the proof of \cite[Lemma 4]{murm-HBP}. If $\sigma_1=3/2+\eta$, the left boundary $2-\sigma_1$ contributes $(Nt)^{\sigma_1-1}$ and polynomial vertical growth. Phragm\'en--Lindel\"of gives the conductor factor $(Nt)^{(\sigma_1-\Rea z)/2}$ in the intervening strip. At $\Rea z=1+\eta$ the auxiliary Hecke zeta argument has real part $1+3\eta>1$, so its reciprocal is bounded. We obtain
\begin{equation}\label{eq-murm-generalized-psi-convexity}
 \psi(t,1+\eta+iv,j)
 \ll_{j,\eta}(Nt)^{1/4+\eta}(1+|v|)^{1+2\eta},
 \qquad j\ne0.
\end{equation}
The exponents here are slightly weaker than direct interpolation. There is no pole in the portion $\Rea z>1$ needed below.

\begin{sloppypar}
Now write the cubefree numerator as
\[
 t=\varepsilon\lambda^e r_1r_2^2,
 \quad 0\leq e<3,\quad \varepsilon^6=1,
\]
with coprime primary squarefree $r_1,r_2$ prime to $3$. At a prime of $r_2$, only denominator exponents zero and three contribute. The exponent-three term is $-q^2$, and the cubic reciprocity cross factors for $\varpi^3$ are one. Omitting this prime therefore divides the unrestricted series by
\[
 1-q^{2-3z}(\bar\varpi/|\varpi|)^{3j}.
\]
For the primes of $r_1$, use \cite[Lemma 3(i), p.~124]{murm-HBP}. With $\alpha=r_1$, $\rho=\varepsilon\lambda^e r_2^2$ and
$\Omega(c)=(Nc)^{-z}(\bar c/|c|)^j$, it states
\[
 \widetilde\psi_\alpha(\rho\alpha,\Omega)\Delta_\alpha(\Omega)
 =\sum_{d\mid\alpha}\mu_K(d)Nd\,\Omega(d^2)
          \overline{g(\rho\alpha/d,d)}\,
          \psi(\rho\alpha/d,\Omega),
\]
where the tilde omits denominator primes dividing $\alpha$, and
$\Delta_\alpha=\prod_{\varpi\mid\alpha}(1-(N\varpi)^{2-3z}
(\bar\varpi/|\varpi|)^{3j})$. Its hypotheses are $(\rho,\alpha)=1$ and squarefreeness of $\alpha$, both satisfied. The formal identity does not require $\rho$ to be squarefree.
\end{sloppypar}

On $\Rea z=1+\eta$, all the reciprocal local products are bounded by $\zeta_K(1+3\eta)$. The absolute value of the displayed coefficient of $\psi(\rho\alpha/d)$ is $(Nd)^{3/2-2\Rea z}$. Equation~\eqref{eq-murm-generalized-psi-convexity} supplies a further factor $(Nd)^{-1/4+O(\eta)}$. Thus the divisor sum costs at most
\[
 (Nt)^{1/4+O(\eta)}
 \sum_{d\mid r_1}(Nd)^{-3/4+O(\eta)}
 \ll_\epsilon (Nt)^{1/4+\epsilon},
\]
by first choosing $\eta$ sufficiently small and the usual divisor bound. The same interpolation and divisor estimates on any line farther to the right give the stated bound on $\Rea s=1/2+\epsilon$. Apply the identities with $z=s+1/2$ and $j=-\ell$. The same identities and nonvanishing local factors give holomorphy for $\Rea s>1/2$. Mellin inversion, a contour shift to $1/2+\eta$ and rapid Mellin decay prove \eqref{eq-murm-omitted-cubic-smooth}, after adjusting the small parameters.
\end{proof}

\begin{theorem}[A smooth prime bound for every cubic numerator]\leavevmode\clubpenalty=10000\relax\label{thm-murm-allcubicnumerators}\ignorespaces
Fix $\ell\in\Z\setminus\{0\}$, $W\in C_c^\infty((0,\infty))$ and $Y\geq2$. For every $t\in\mathcal O\setminus\{0\}$ with $R=Nt\leq Y^2$,
\begin{equation}\label{eq-murm-all-cubic-numerators}
 \sum_{\substack{c\equiv1\ (3)\\c\ {\rm prime}}}
 G(t,c)\theta_\ell(c)\log(Nc)W(Nc/Y)
 \ll_{\ell,W,\epsilon}(RY)^\epsilon
       \left(Y^{5/6}+Y^{4/5}R^{1/10}\right).
\end{equation}
The estimate is uniform in the argument, unit, ramification and repeated prime factors of $t$, and in bounded smooth families of weights. Both primary conjugates are included.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-allcubicnumerators:proof}\ignorespaces
Remove cube content by writing $t=t_0b^3$ with $t_0$ cubefree. At prime denominators not dividing $b$ the numerator characters agree. The total discrepancy at primes dividing $b$ is $O_W(\sum_{\varpi\mid b}\log N\varpi)=O_W(\log(2R))$. Also $Nt_0\leq R$. We may therefore assume $t$ cubefree.

Use the kernel
\[
 H_t(c)=1_{(c,t)=1}G(t,c)\theta_\ell(c).
\]
It agrees with the desired kernel at prime denominators. It vanishes at every nonsquarefree denominator, since a repeated denominator prime outside $t$ has zero local Gauss sum. Consequently its von Mangoldt sum is exactly its prime sum. Apply the modified Vaughan identity with $1\leq U\leq Y^{1/3}$ as before.

In Type I, the short divisor $a$ is squarefree and prime to $t$, or the kernel is zero. Twisted multiplicativity gives, for $(b,at)=1$,
\[
 H_t(ab)=G(t,a)\theta_\ell(a)G(ta,b)\theta_\ell(b).
\]
The numerator $ta$ is still cubefree. Lemma~\ref{lem-murm-generalizedcubicseries}, with norm length $Y/Na$, bounds the inner sum by
\[
 (RY)^\epsilon Y^{1/2}R^{1/4}(Na)^{-1/4}.
\]
Summing $Na\leq U$ gives $(RY)^\epsilon Y^{1/2}R^{1/4}U^{3/4}$.

In Type II, the factor $\overline{\symb t{ab}3}$ separates into two factors of absolute value at most one, regardless of the numerator's unit or ramified component. The angular factor also separates. The remaining coupling is the ordinary cubic symbol between the two squarefree variables; common factors give zero. The cubic large sieve therefore gives the same bound
$Y^\epsilon(YU^{-1/2}+Y^{5/6})$ as in \eqref{eq-murm-short-typeII-total}. Taking
$U=\min(Y^{1/3},Y^{2/5}R^{-1/5})$ proves \eqref{eq-murm-all-cubic-numerators}. The logarithmic cube-content error is absorbed.
\end{proof}

\begin{corollary}[Cancellation of the short frequencies in the cubic family]\leavevmode\clubpenalty=10000\relax\label{cor-murm-actualshortcubic}\ignorespaces
Fix a unit class $r\pmod9$ and the nonzero nonnegative weights $\Phi,h$ of Theorem~\ref{thm-murm-cubicdensity}. Let $w_r$ be the root number of the positive squarefree twists in that class, put $\nu(D)=w_r1_{D\equiv r\ (9)}$, and use
$f_{p/X^2}(u)=\Phi(u)h(p/(c_rX^2u^2))$ in \eqref{eq-murm-exact-poisson-gauss}. Let $T_{r,X}(N)$ be the result after restricting that formula to $0<|n|\leq N$, multiplying by $\log p$ and summing over split primes. Every sieve divisor $d\leq\sqrt{B_fX}$ is included. Uniformly for $1\leq N\leq X$,
\begin{equation}\label{eq-murm-actual-short-cubic}
 \frac{T_{r,X}(N)}{Z_{3,r,X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon
       \left(X^{-1/3}N+X^{-2/5}N^{6/5}\right).
\end{equation}
In particular, for every fixed $0<\delta<1/3$, the contribution is $o(1)$ with a power saving when $N\leq X^{1/3-\delta}$. The result holds separately in all six unit twist classes and hence in their combined average.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-actualshortcubic:proof}\ignorespaces
Put $Y=X^2$. Lemma~\ref{lem-murm-cubicfinitekernel} leaves only $n=3k$ and writes each prime kernel as three generalized sums with numerator
$t=3kd\omega^j=nd\omega^j$, angular exponent $-1$, and coefficients bounded by $27\|\nu\|_\infty$. These coefficients are independent of the prime. On the fixed compact support of $z=p/Y$, the prime weights are
\[
 W_{n,d}(z)=\widehat f_z\left(\frac{n}{27zXd^2}\right).
\]
The joint smoothness of $f_z$ and its rapidly decreasing Fourier transform give uniform smooth seminorms for $|n|\leq N\leq X$ and all $d\geq1$. The support in $z$ is compact and bounded away from zero. Moreover
\[
 Nt=d^2n^2\leq B_fXN^2\leq B_fX^3\leq Y^2
\]
for all sufficiently large $X$. Theorem~\ref{thm-murm-allcubicnumerators} therefore applies to every numerator, including those divisible by $3$ and those with repeated prime factors.

Summing its bound over the frequencies and the absolute sieve weights gives
\[
 \sum_{d\leq\sqrt{B_fX}}d^{-2}
 \sum_{0<|n|\leq N}|\text{prime sum}|
 \ll_\epsilon Y^\epsilon
       \left(Y^{5/6}N+Y^{4/5}N^{6/5}\right).
\]
Indeed the second term introduces $d^{1/5}$, and $\sum d^{-9/5+\epsilon}$ converges. The first uses $\sum d^{-2+\epsilon}<\infty$. Removing inert prime ideals costs less. The Poisson prefactor is $X/27$, while $Z_{3,r,X}\asymp X^3$; dividing therefore contributes $O(1/Y)$. Substitution of $Y=X^2$ proves \eqref{eq-murm-actual-short-cubic}. Its two powers are $X^{-\delta+\epsilon}$ and $X^{-6\delta/5+\epsilon}$ in the stated range.
\end{proof}

Combining opposite twist classes improves this range. The relevant oddness is that of the periodic root-number weights on positive twists. It is not an assertion about replacing the twist parameter $D$ by the negative integer $-D$.

\begin{corollary}[Opposite residue classes]\leavevmode\clubpenalty=10000\relax\label{cor-murm-pairedshortcubic}\ignorespaces
Let $r\in\{1,2,4\}$, and combine the two positive squarefree twist classes $r,-r\pmod9$, with the common weights of Corollary~\ref{cor-murm-actualshortcubic}. Define
\[
 T_{\{r,-r\},X}(N)=T_{r,X}(N)+T_{-r,X}(N),\qquad
 Z_{\{r,-r\},X}=Z_{3,r,X}+Z_{3,-r,X}.
\]
Uniformly for $1\leq N\leq X$,
\begin{equation}\label{eq-murm-paired-short-cubic}
 \frac{T_{\{r,-r\},X}(N)}{Z_{\{r,-r\},X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon
       \left(X^{-4/3}N^2+X^{-7/5}N^{11/5}\right).
\end{equation}
Consequently the combined contribution is $o(1)$ with a power saving for every fixed $0<\delta<7/11$ and $N\leq X^{7/11-\delta}$. The same bound holds for the four classes with conductor $27D^2$, for the two classes with conductor $9D^2$, and for the full six-class average. Every squarefree-sieve divisor is included.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-pairedshortcubic:proof}\ignorespaces
Theorem~\ref{thm-murm-root} gives $w_{-r}=-w_r$ on these positive twist classes. Their conductors agree: the pairs $\{1,8\}$ and $\{4,5\}$ have $c_r=27$, and $\{2,7\}$ has $c_r=9$. Thus the period-nine function
\[
 \nu(s)=w_r1_{s\equiv r\ (9)}+w_{-r}1_{s\equiv-r\ (9)}
\]
is odd, and both classes have the same function $f_z(u)=\Phi(u)h(z/(c_ru^2))$. Changing $s$ to $-s$ in the finite transform gives
$V_{d,p}(-n)=-V_{d,p}(n)$. Every cubic character satisfies $\xi_\pi(-1)=1$. Pairing the frequencies $n$ and $-n$ in \eqref{eq-murm-exact-poisson-gauss} therefore replaces their Fourier weight by
\[
 \widehat f_z(v)-\widehat f_z(-v)=vJ_z(v),\qquad
 v=\frac{n}{27zXd^2}.
\]
The quotient $J_z$ extends smoothly across $v=0$, as follows either from Taylor's formula or from integrating the derivative between $-v$ and $v$. For $n\leq X$ its derivatives in $z$ have uniform bounds on the same fixed compact support as before. We may consequently extract $n/(Xd^2)$ and apply Theorem~\ref{thm-murm-allcubicnumerators} to the remaining smooth weight $J_z(v)/(27z)$. The numerator is still $nd\omega^j$ and satisfies the same norm bound.

The normalized contribution is at most
\[
 \frac{X^\epsilon}{X}\left(
 Y^{-1/6}\sum_{d\geq1}d^{-4+\epsilon}\sum_{1\leq n\leq N}n
 +Y^{-1/5}\sum_{d\geq1}d^{-19/5+\epsilon}
                     \sum_{1\leq n\leq N}n^{6/5}\right),
 \qquad Y=X^2.
\]
Both divisor sums converge; this proves \eqref{eq-murm-paired-short-cubic}. At $N=X^{7/11-\delta}$ the two exponents are respectively $-2/33-2\delta+\epsilon$ and $-11\delta/5+\epsilon$. Summing the three paired numerators and their positive denominators proves the assertion for the full average.
\end{proof}

The preceding argument estimates the frequencies separately. The rational cubic large sieve gives a further improvement by averaging them together. This step uses the squarefree restriction in that theorem explicitly.

\begin{corollary}[Averaging the paired frequencies]\leavevmode\clubpenalty=10000\relax\label{cor-murm-pairedlargesieve}\ignorespaces
With the notation and hypotheses of Corollary~\ref{cor-murm-pairedshortcubic}, uniformly for $1\leq N\leq X$,
\begin{equation}\label{eq-murm-paired-cubic-sieve}
 \frac{T_{\{r,-r\},X}(N)}{Z_{\{r,-r\},X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon\left(
 X^{-1}N^{3/2}+X^{-5/3}N^{7/3}+X^{-2}N^{27/10}\right).
\end{equation}
Hence the paired-class and full six-class averages have a power-saving short-frequency contribution for $N\leq X^{2/3-\delta}$, for every fixed $0<\delta<2/3$, with every sieve divisor included.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem 1.4]{murm-BY}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-pairedlargesieve:proof}\ignorespaces
We use the fourth bound of Baier--Young \cite[Theorem 1.4]{murm-BY}:
\begin{equation}\label{eq-murm-by-rational}
 \sum_{Q<q\leq2Q}\ \sum_{\substack{\chi\ ({\rm mod}\ q)\ {\rm primitive}\\
                                  \chi^3=1}}
 \left|\sum_{m\asymp M}^{*}a_m\chi(m)\right|^2
 \ll_\epsilon(QM)^\epsilon
 \left(Q+Q^{1/3}M^{5/3}+M^{12/5}\right)
 \sum_{m\asymp M}^{*}|a_m|^2.
\end{equation}
The stars restrict $m$ to squarefree rational integers prime to $3$. Both cubic characters of each split prime conductor are among the outer characters.

Pair the signs of the frequency as in the preceding proof, and work first with $n\asymp L$, $L\leq X$. The factor $X/d^2$ in Poisson summation multiplied by $n/(Xd^2)$ is $n/d^4$. At a prime denominator the generalized Gauss factor is
$G(nd\omega^j,c)=\overline{\symb{nd\omega^j}c3}G(1,c)$, and $|G(1,c)|=1$. Thus, after taking bounded phases into the outer prime coefficients, the varying frequency occurs through a rational cubic character.

Write uniquely
\[
 n=3^v s^2m,\qquad (s,3)=1,\quad m\text{ squarefree},\quad3\nmid m,
 \qquad M\asymp\frac{L}{3^vs^2}.
\]
Fix $d,v,s$ and the unit index $j$. The finite coefficient $A_j(n/3,d)$ is constant after splitting $m$ into finitely many residue classes modulo $9$; the kernel is already zero unless $3\mid n$. The factor at $3^vs^2d\omega^j$ is a bounded outer coefficient. The remaining smooth weight depends on $p/X^2$ and $m/M$ with uniform seminorms, because $n\leq X$. A smooth Fourier or Mellin expansion separates these two variables with a bounded sum of coefficient norms. The sharp endpoint $n\leq N$ can be retained as an indicator in the $m$ coefficients and does not affect \eqref{eq-murm-by-rational}.

The frequency weight $n$ gives
\[
 \sum_{m\asymp M}|a_m|^2\ll (3^vs^2)^2M^3
       \ll\frac{L^3}{3^vs^2}.
\]
For $Q\asymp X^2$, Cauchy--Schwarz over the primes and \eqref{eq-murm-by-rational} therefore bound this piece, before the factor $d^{-4}$, by
\[
 X^{1+\epsilon}\frac{L^{3/2}}{3^{v/2}s}
 \left(X+X^{1/3}\left(\frac{L}{3^vs^2}\right)^{5/6}
              +\left(\frac{L}{3^vs^2}\right)^{6/5}\right).
\]
The logarithmic prime weight is absorbed into $X^\epsilon$. The sum over $v$ converges geometrically. The sum over $s$ is harmonic in the first term and absolutely convergent in the other two; its logarithm is also absorbed into $X^\epsilon$. Finally $\sum d^{-4}<\infty$, so every sieve divisor remains included. Sum the dyadic intervals $L\leq N$ and divide by $Z_{\{r,-r\},X}\asymp X^3$. This gives \eqref{eq-murm-paired-cubic-sieve}.

All characters may be extended by zero on their conductor primes. Alternatively, for sufficiently large $X$ the support has $p\asymp X^2$ whereas $n\leq X$ and $d\ll\sqrt X$, so these prime divisibilities do not occur. At $N=X^{2/3-\delta}$, the three powers of $X$ in \eqref{eq-murm-paired-cubic-sieve} are
$-3\delta/2$, $-1/9-7\delta/3$ and $-1/5-27\delta/10$, before the arbitrarily small $\epsilon$ loss. This proves the stated saving. The full average follows by combining the three opposite residue pairs as before.
\end{proof}

\subsection{Complete cube classes in the Fourier variable}
A different use of the odd periodic weight controls complete frequency classes, including their longer terms. It uses Poisson summation in the cube variable, without an estimate for a prime Gauss sum.

\begin{theorem}[Small cube-free frequency content]\leavevmode\clubpenalty=10000\relax\label{thm-murm-cubicsmallcontent}\ignorespaces
Fix an opposite pair $r,-r\pmod9$ with the common weights and conductor of Corollary~\ref{cor-murm-pairedshortcubic}. In the exact cubic Poisson formula retain, for every sieve divisor, all frequencies
\[
 n=\pm a k^3,\qquad a\geq1\ \text{cube-free},\qquad
 a\leq A,\qquad k\geq1.
\]
Write $T^{\mathrm{cf}\leq A}_{\{r,-r\},X}$ for this contribution. For every fixed $\delta,B>0$, uniformly for $1\leq A\leq X^{1-\delta}$,
\[
 \frac{T^{\mathrm{cf}\leq A}_{\{r,-r\},X}}
      {Z_{\{r,-r\},X}}
       \ll_{\Phi,h,\delta,B}X^{-B}.
\]
The same conclusion holds for each common-conductor collection and for all six classes together. All $k$ and all squarefree-sieve divisors are retained. This does not assert rapid decay for the initial block $|n|\leq A$: the cancellation may use its longer companions in the same cube class. The remaining full-family contribution has cube-free frequency content greater than $X^{1-\delta}$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-cubicsmallcontent:proof}\ignorespaces
The period-nine weight $\nu$ for the opposite pair is odd. Lemma~\ref{lem-murm-cubicfinitekernel} gives $V_{d,p}(n)=0$ unless $3\mid n$; also $V_{d,p}(27m)=0$, since the sum of the odd periodic weight is zero. If $3\nmid a$, a cube frequency $ak^3$ is either prime to $3$ or divisible by $27$, so its kernel vanishes identically.

For $v_3(a)=1$ or $2$, the congruence $k^3\equiv\chi_3(k)\pmod9$ for $3\nmid k$, together with oddness and periodicity, gives
\[
 V_{d,p}(ak^3)=\chi_3(k)V_{d,p}(a).
\]
The formula also holds when $3\mid k$, since both sides then vanish. At $p\nmid k$, the cubic character satisfies $\xi_\pi(ak^3)=\xi_\pi(a)$. Thus the only remaining dependence on $k$ is this period-three character and the Fourier weight.

Pair the two signs of the physical frequency. Put
\[
 J_z(v)=\widehat f_z(v)-\widehat f_z(-v),\qquad
 K=(Xd^2/a)^{1/3},\qquad
 W_z(t)=J_z\left(\frac{t^3}{27z}\right).
\]
The functions $W_z$ are odd Schwartz functions, uniformly for $z=p/X^2$ in the fixed compact support. Composition with $t^3$ is smooth at zero. Since both $W_z$ and $\chi_3$ are odd,
\[
 \sum_{k\geq1}\chi_3(k)W_z(k/K)
   =\frac12\sum_{k\in\Z}\chi_3(k)W_z(k/K).
\]
Poisson summation modulo $3$ has no constant Fourier mode. Every remaining transform is evaluated at distance at least $K/3$ from zero. Hence, for every fixed $L>0$,
\[
 \sum_{k\geq1}\chi_3(k)W_z(k/K)\ll_{\Phi,h,L}K^{-L},
 \qquad K\geq1.
\]
All derivative bounds are uniform in $z$; no cancellation over primes is used.

Terms with $p\mid k$ have been added in this complete sum. They are negligible: the sieve range gives $K\ll X^{2/3}$, whereas $p\gg X^2$. For every $M$,
\[
 \sum_{j\geq1}|W_z(pj/K)|\ll_M(K/p)^M\ll_M X^{-4M/3}.
\]
This permits their removal with any required power saving. For large $X$, neither $a\leq X$ nor $d\ll\sqrt X$ is divisible by $p$.

The original prefactor is $X/(27d^2)$ and the denominator has order $X^3$. The logarithmic prime weight on the compact norm range has total $O(X^2)$ by Chebyshev's estimate. After taking absolute values of the remaining bounded finite and Gauss factors, the normalized main bound is
\[
 \sum_{d\geq1}d^{-2}\sum_{a\leq A}
       \left(\frac{a}{Xd^2}\right)^{L/3}
 \ll_L A\left(\frac AX\right)^{L/3}.
\]
The divisor sum converges and includes every sieve divisor. If $A\leq X^{1-\delta}$, this is at most $X^{1-\delta-L\delta/3}$. Choose $L>3(B+1)/\delta$ and then choose the prime-multiple tail exponent large enough. This proves the theorem. The three opposite pairs have matching conductors within each pair, so their indicated sums satisfy the same result.
\end{proof}

\subsection{The signed quartic family}
The two signs of a quartic twisting parameter give a different source of vanishing at the origin. Here it is the smooth weight itself that is odd; no parity assumption on the quartic character is needed.

\begin{theorem}[Short frequencies for signed quartic twists]\leavevmode\clubpenalty=10000\relax\label{thm-murm-signedquarticshort}\ignorespaces
Let $\Phi\in C_c^\infty((1,2))$ and $h\in C_c^\infty((0,\infty))$ be nonzero and nonnegative. For every nonzero squarefree integer $D$, put
\[
 c(D)=\begin{cases}32,&D\equiv1\pmod4,\\64,&D\equiv2,3\pmod4,\end{cases}
 \qquad N_D=c(D)D^2,
\]
and let
\[
 Z_{4,X}=\sum_{\substack{D\in\Z\setminus\{0\}\\|D|\ {\rm squarefree}}}
 \Phi(|D|/X)\sum_{\substack{p\equiv1\ (4)\\p\nmid2D}}
 (\log p)h(p/N_D).
\]
On the squarefree-compatible residue classes modulo $16$, define
\[
 R(r)=\begin{cases}1,&r\equiv1,3,11,13\pmod{16},\\
 -1,&4\nmid r\text{ and }r\not\equiv1,3,11,13\pmod{16},\\
 0,&4\mid r,
 \end{cases}
\]
and put $\nu_{32}(r)=R(r)1_{r\equiv1\ (4)}$ and
$\nu_{64}(r)=R(r)1_{r\equiv2,3\ (4)}$. For $z=p/X^2$, let
\[
 f_{z,c}(u)=\operatorname{sgn}(u)\Phi(|u|)h\left(\frac{z}{cu^2}\right),
 \qquad c\in\{32,64\},
\]
extended smoothly by zero near $u=0$. Let $T_{4,X}(N)$ be the sum over $c$ and split primes $p$, with weight $\log p$, of
\begin{equation}\label{eq-murm-signed-quartic-block}
 -\frac X{16}\sum_{\pi\mid p\ {\rm primary}}g_\pi
 \sum_{1\leq d\leq\sqrt{2X}}
 \frac{\mu(d)\overline{\xi_\pi(d^2)}}{d^2}
 \sum_{0<|n|\leq N}\xi_\pi(n)V_{c,d,p}(n)
 \widehat f_{z,c}\left(\frac{n}{16zXd^2}\right),
\end{equation}
where $g_\pi,\xi_\pi$ are the quartic quantities of Proposition~\ref{prop-murm-poissongauss} and
\[
 V_{c,d,p}(n)=\sum_{r\bmod16}\nu_c(d^2r)e(n\bar p r/16),
 \qquad p\bar p\equiv1\pmod{16}.
\]
This is the exact $0<|n|\leq N$ contribution to the root-weighted numerator for the full signed family, with every squarefree-sieve divisor retained. Uniformly for $1\leq N\leq X$,
\begin{equation}\label{eq-murm-signed-quartic-sieve}
 \frac{T_{4,X}(N)}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon\left(
 X^{-1}N^{3/2}+X^{-3/2}N^2+X^{-2}N^{19/7}\right).
\end{equation}
In particular the block has a power saving for $N\leq X^{2/3-\delta}$, for each fixed $0<\delta<2/3$. The same estimate holds separately for $c=32$ and $c=64$, with their own signed-family denominators. The assertion is unconditional and does not claim the same saving for a positive-only twist class. \end{theorem} \sourcecredit{The inputs are \citet[Theorem 1.2, (1.4)]{murm-GZLS}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-signedquarticshort:proof}\ignorespaces
The root-number table gives $w(E_D)=\operatorname{sgn}(D)R(D)$, so $\nu_c(D)f_{z,c}(D/X)$ is exactly the root-weighted family weight in conductor class $c$. The identity
$\mu^2(|D|)=\sum_{d^2\mid D,\ d>0}\mu(d)$ holds for either sign of $D$. The proof of Proposition~\ref{prop-murm-poissongauss} therefore applies to the smooth compactly supported function $f_{z,c}$ on the whole real line: its CRT calculation never used positive support. This gives \eqref{eq-murm-signed-quartic-block}. The primal zero term vanishes because $f$ is zero near zero, and the dual zero term vanishes because $\xi_\pi(0)=0$. Even $d$ also give zero, since $\nu_c(d^2r)=0$.

The supports put $z$ in a fixed compact subset of $(0,\infty)$. For sufficiently large $X$, the primes $p\asymp X^2$ therefore divide none of the twist parameters on the support. Put
\[
 \kappa_0=\frac2{\pi^2},\qquad
 U=\int_0^\infty u^2\Phi(u)\,du,\qquad H=\int_0^\infty h(y)\,dy.
\]
The signed collection $c=32$ comprises two positive-absolute-value squarefree progressions modulo $4$, while $c=64$ comprises four. Each has density $\kappa_0$. The logarithmically weighted split-prime main term is $cD^2H/2$, so
\begin{equation}\label{eq-murm-signed-quartic-denominator}
 Z_{32,X}\sim32\kappa_0X^3UH,\qquad
 Z_{64,X}\sim128\kappa_0X^3UH,\qquad
 Z_{4,X}\sim160\kappa_0X^3UH.
\end{equation}

Since $f_{z,c}$ is odd, its Fourier transform vanishes at zero. Write
\[
 \widehat f_{z,c}(v)=vJ_{z,c}(v),\qquad
 J_{z,c}(v)=\int_0^1\widehat f'_{z,c}(tv)\,dt.
\]
This quotient is smooth, with uniform mixed seminorms for $z$ in the fixed compact range and bounded $v$. At $|n|\leq X$, its argument $v=n/(16zXd^2)$ is bounded uniformly. Extracting $n/(Xd^2)$ leaves the smooth factor $J_{z,c}(v)/(16z)$. Combined with the Poisson factor $X/d^2$, this gives $n/d^4$. Handle negative $n$ separately; the additional character value $\xi_\pi(-1)$ is a bounded outer coefficient. No cancellation between the two signs is assumed.

Gao--Zhao \cite[Theorem 1.2, (1.4)]{murm-GZLS} give
\begin{equation}\label{eq-murm-gz-rational}
 \sum_{Q<q\leq2Q}\ \sum_{\substack{\chi\ ({\rm mod}\ q)\ {\rm primitive}\\
                         \chi^4=1,\ \chi^2\ne1}}
 \left|\sum_{m\asymp M}^{*}a_m\chi(m)\right|^2
 \ll_\epsilon(QM)^\epsilon
 \left(Q+Q^{1/2}M+M^{17/7}\right)
 \sum_{m\asymp M}^{*}|a_m|^2,
\end{equation}
where here the stars restrict to odd squarefree rational integers. Both quartic characters at each split prime occur in the outer sum. Restricting the outer primes or inner indices to residue classes preserves the inequality.

For a positive dyadic block $n\asymp L$, write uniquely
\[
 n=2^vs^2m,\qquad s\text{ odd},\quad m\text{ odd and squarefree},
 \qquad A=2^vs^2,\quad M\asymp L/A.
\]
There is no restriction on $\gcd(s,m)$. Fix $d,v,s,c$. The factors
$g_\pi$, $\overline{\xi_\pi(d^2)}$ and $\xi_\pi(A)$ have absolute value at most one and remain outer prime coefficients. Splitting $p$ and $m$ into residue classes modulo $16$ makes $V_{c,d,p}(n)$ a constant of absolute value at most $16$. The remaining weight is a smooth function of $z=p/X^2$ and $t=n/L$ on fixed compact sets. Its mixed seminorms are uniform because $L/(Xd^2)\leq1$. Fourier inversion in $\log z,\log t$, after fixed smooth cutoffs, separates the variables with a uniformly integrable coefficient majorant. The resulting imaginary powers of $p$ and $m$ do not change absolute values or coefficient norms. The final sharp cutoff $n\leq N$ stays in the inner coefficient. This separation precedes Cauchy--Schwarz.

The frequency weight gives $\sum_m|a_m|^2\ll A^2M^3\ll L^3/A$. Cauchy--Schwarz over $O(X^2)$ prime generators, followed by \eqref{eq-murm-gz-rational} with $Q\asymp X^2$, bounds this piece, before $d^{-4}$, by
\[
 X^{1+\epsilon}\frac{L^{3/2}}{2^{v/2}s}
 \left(X+X^{1/2}\left(\frac{L}{2^vs^2}\right)^{1/2}
              +\left(\frac{L}{2^vs^2}\right)^{17/14}\right).
\]
Logarithmic prime weights are absorbed into $X^\epsilon$. Every $v$ sum is geometric. The first $s$ sum is harmonic, costing only a logarithm; the other two have powers $s^{-2}$ and $s^{-24/7}$ and converge. The sum $\sum d^{-4}$ converges with every sieve divisor included. Sum the dyadic blocks $L\leq N$ and divide by \eqref{eq-murm-signed-quartic-denominator}; this proves \eqref{eq-murm-signed-quartic-sieve}. At $N=X^{2/3-\delta}$ its three exponents are
$-3\delta/2$, $-1/6-2\delta$ and $-4/21-19\delta/7$, before the arbitrarily small $\epsilon$ loss.
\end{proof}

The cubic and signed quartic estimates concern the finite root-weighted kernels of the families themselves. Theorem~\ref{thm-murm-cubicsmallcontent} removes the complete cubic classes with cube-free content at most $X^{1-\delta}$. The remaining frequencies reach $|n|\asymp Xd^2$ in the larger cube-free classes and in the untreated quartic classes, so even the first sieve divisor has a longer transition range. Cancellation there, or a main-term analysis there followed by a remainder estimate, is still needed for the full limiting averages.

\begin{theorem}[Complete quartic classes with valuation two]\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticvaltwo}\ignorespaces
Under the hypotheses of Theorem~\ref{thm-murm-signedquarticshort}, retain in the exact Poisson formula, for every sieve divisor, all frequencies
\[
 n=\pm ak^4,\qquad a\geq1\ \text{fourth-power free},\quad v_2(a)=2,
 \quad a\leq A,\quad k\geq1.
\]
For either signed conductor collection $c=32$ or $64$, their contribution divided by its denominator is
\[
 \ll_{\Phi,h,\delta,B}X^{-B}
 \qquad(1\leq A\leq X^{1-\delta}),
\]
for every fixed $\delta,B>0$. The assertion is unconditional and retains all $k$ and every squarefree-sieve divisor. It concerns complete fourth-power classes, not an initial frequency block.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticvaltwo:proof}\ignorespaces
Write $V_c(q)=\sum_{r\bmod16}\nu_c(r)e(qr/16)$. The four nonzero weights of $\nu_{32}$, at $r=1,5,9,13$, are $1,-1,-1,1$. Thus
$\nu_{32}(r+8)=-\nu_{32}(r)$ and $V_{32}(q)=0$ for even $q$.
For $\nu_{64}$, the weights at $2,6,10,14$ are all $-1$, while those at $3,7,11,15$ are $1,-1,1,-1$. Summing these two geometric progressions gives
\[
 V_{64}(q)=
 \begin{cases}
 -4e(q/8),&q\equiv0\pmod4,\\
 4e(3q/16),&q\equiv2\pmod4,\\
 0,&q\text{ odd}.
 \end{cases}
\]
In particular $V_{64}(0)=-4$ and $V_{64}(q)=4$ when $q\equiv4\pmod8$.

Even $d$ give zero in the Poisson kernel. For odd $d$, changing $r$ to $d^{-2}r$ makes that kernel $V_c(n\bar p d^{-2})$.
If $a=4b$ with $b$ odd, its argument for $n=ak^4$ is $4\pmod8$ when $k$ is odd and $0\pmod{16}$ when $k$ is even. Negating the argument preserves these cases. Put $\epsilon_\pi=\xi_\pi(-1)\in\{1,-1\}$. Pairing the two physical signs uses the oddness of $\widehat f_{z,c}$ and leaves
\[
 V_c(ak^4\bar p d^{-2})-
 \epsilon_\pi V_c(-ak^4\bar p d^{-2}).
\]
For $c=32$ this is identically zero. For $c=64$ it is
$-4(1-\epsilon_\pi)(-1)^k$, a period-two function with mean zero.
Away from $p\mid k$, the quartic character satisfies $\xi_\pi(k^4)=1$; the remaining character and Gauss factors are bounded coefficients independent of $k$.

Put
\[
 K=(Xd^2/a)^{1/4},\qquad
 W_z(t)=\widehat f_{z,c}\left(\frac{t^4}{16z}\right),
 \qquad z=p/X^2.
\]
These are even uniformly Schwartz functions as $z$ ranges over the fixed compact prime support. They are smooth at zero and $W_z(0)=0$, since $f_{z,c}$ is odd. Consequently
\[
 \sum_{k\geq1}(-1)^kW_z(k/K)
 =\frac12\sum_{k\in\Z}(-1)^kW_z(k/K)
 =\frac K2\sum_{j\in\Z}\widehat W_z(K(j+1/2))
 \ll_L K^{-L}
\]
for every fixed $L>0$. There is no zero Fourier mode. Also
$K\geq X^{\delta/4}$ under the stated cutoff.
The added terms with $p\mid k$ are harmless: $K\ll X^{1/2}$ and $p\asymp X^2$, so
\[
 \sum_{j\geq1}|W_z(pj/K)|\ll_M(K/p)^M\ll_M X^{-3M/2}.
\]
This is arbitrarily small even after summing over all retained $a,d$.

The Poisson factor is $X/(16d^2)$, each denominator has order $X^3$, and the logarithmic prime weight on the compact support has total $O(X^2)$. Therefore the normalized main bound is
\[
 \sum_{d\geq1}d^{-2}\sum_{a\leq A}
 \left(\frac{a}{Xd^2}\right)^{L/4}
 \ll_L A(A/X)^{L/4}
 \leq X^{1-\delta-\delta L/4}.
\]
Choose $L>4(B+1)/\delta$ and then take the prime-multiple tail exponent sufficiently large. The proof retains every sieve divisor and uses no cancellation over primes. The fourth-power-free condition ensures a unique representation of each selected physical frequency.
\end{proof}

\subsection{The canonical quartic numerator}
The rational additive character in Proposition~\ref{prop-murm-poissongauss} differs from the trace character used for Gaussian Gauss sums. The following exact conversion retains the finite factor at $2$ and all numerator content. It also explains why the rational-content identity for the cubic kernel has no direct quartic counterpart.

\begin{proposition}[Canonical quartic conversion]\leavevmode\clubpenalty=10000\relax\label{prop-murm-quarticcanonical}\ignorespaces
For an odd Gaussian integer $c$ and an integral numerator $t$, put
\[
 G_4(t,c)=\frac1{\sqrt{N(c)}}\sum_{x\bmod c}
       \symb{x}{c}{4}e\left(\Tr_{\Q(i)/\Q}\frac{tx}{c}\right).
\]
Let $\pi=a+bi$ be primary, of rational prime norm $p$, and let $\xi_\pi$ and $g_\pi$ have the conventions of Proposition~\ref{prop-murm-poissongauss}. With the Kronecker symbol for the possibly negative odd integer $a$, set
\[
 \kappa_\pi=i^{-b/2}\leg{-2}{a}.
\]
Then $\kappa_\pi=\xi_\pi(2a)$ depends only on $a,b$ modulo $8$, and
\begin{equation}\label{eq-murm-quarticcanonical}
 G_4(1,\pi)=\overline{\kappa_\pi}g_\pi,
 \qquad
 g_\pi\xi_\pi(n)
 =-\kappa_\pi\frac{\pi}{|\pi|}\overline{G_4(n,\pi)}
 \quad(n\in\Z).
\end{equation}
If $p\mid n$, both sides of the second identity vanish. For every positive odd squarefree integer $n$, put $r=\chi_4(n)n$. Then
\begin{equation}\label{eq-murm-rationalquarticgauss}
 G_4(1,r)=\chi_8(n),\qquad
 G_4(1,r\pi)=\chi_8(n)\xi_\pi(n)^2G_4(1,\pi)\quad(p\nmid n).
\end{equation}
In particular, the complete quartic Poisson kernel has the exact form
\begin{equation}\label{eq-murm-actualquarticcanonical}
 g_\pi\overline{\xi_\pi(d^2)}\xi_\pi(n)
 =-\kappa_\pi\frac{\pi}{|\pi|}\overline{G_4(nd^2,\pi)}.
\end{equation}
No squarefree or coprimality condition is imposed on the integers $n,d$ in this last identity.
\end{proposition} \sourcecredit{The inputs are \citet[Section 3]{murm-DDHL}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-quarticcanonical:proof}\ignorespaces
Put $\delta=\chi_4(a)a$, a rational primary integer. Quartic reciprocity has no sign for the pair $\delta,\pi$, since $(a^2-1)/4$ is even. Modulo $\delta$, the numerator $\pi$ is $ib$. The rational-unit assertion of Lemma~\ref{lem-murm-rational4} therefore gives
\[
 \symb{\delta}{\pi}{4}=\symb{i}{\delta}{4}=\chi_8(a).
\]
When $a\equiv3\pmod4$, primarity forces $b\equiv2\pmod4$, and
$\xi_\pi(-1)=(-1)^{b/2}=-1$. When $a\equiv1\pmod4$, the signed integer $\delta$ equals $a$. In both cases,
\[
 \xi_\pi(a)=\chi_4(a)\chi_8(a)=\leg{-2}{a}.
\]
The supplementary law $\xi_\pi(2)=i^{-b/2}$ proves the formula for $\kappa_\pi$, including negative $a$.

Rational integers represent every residue modulo $\pi$, and
$\Tr(t/\pi)=2at/p$. Changing the summation variable by the invertible residue $2a$ proves the first identity of \eqref{eq-murm-quarticcanonical}. The Jacobi normalization already established in Proposition~\ref{prop-murm-poissongauss} gives
\[
 g_\pi^2=-\xi_\pi(-1)\frac{\pi}{|\pi|},
 \qquad \kappa_\pi^2=\xi_\pi(-1).
\]
Consequently $G_4(1,\pi)^2=-\pi/|\pi|$. Since its absolute value is one,
\[
 G_4(1,\pi)=-\frac{\pi}{|\pi|}\overline{G_4(1,\pi)}.
\]
The elementary scaling identity
$G_4(n,\pi)=\overline{\xi_\pi(n)}G_4(1,\pi)$, extended by zero for $p\mid n$, now proves the second identity. These conventions agree with the normalized trace-character sums in \cite[Section 3]{murm-DDHL}.

For \eqref{eq-murm-rationalquarticgauss}, first let $n=\ell$ be an odd rational prime. If $\ell\equiv3\pmod4$, the quartic character $\rho$ on $\F_{\ell^2}^{\times}$ is trivial on $\F_\ell^{\times}$. The trace-zero line is $i\F_\ell$, so its nonzero elements have total character sum $(\ell-1)\rho(i)$. Multiplication by $\F_\ell^{\times}$ shows that every nonzero-trace fiber has the same character sum; summing all fibers makes that value $-\rho(i)$. Thus the nontrivial trace additive character gives the unnormalized sum $\ell\rho(i)$, and
\[
 G_4(1,-\ell)=\rho(i)=(-1)^{(\ell^2-1)/8}=\chi_8(\ell).
\]
If $\ell\equiv1\pmod4$, write $\ell=\varpi\bar\varpi$ with both factors primary. The two reciprocal cross symbols in the Chinese remainder formula are complex conjugates, so their product is one. Conjugating the finite Gauss sum gives
\[
 G_4(1,\bar\varpi)
 =\xi_\varpi(-1)\overline{G_4(1,\varpi)}.
\]
It follows that $G_4(1,\ell)=\xi_\varpi(-1)=\chi_8(\ell)$. For distinct rational primes, all cross symbols in twisted multiplicativity are one by Lemma~\ref{lem-murm-rational4}. Multiplication over the prime factors of $n$ proves the first assertion of \eqref{eq-murm-rationalquarticgauss}; $n=1$ is immediate.

Finally, twisted multiplicativity and reciprocity for the rational primary integer $r$ give
\[
 G_4(1,r\pi)
 =\symb{r}{\pi}{4}\symb{\pi}{r}{4}G_4(1,r)G_4(1,\pi)
 =\chi_8(n)\xi_\pi(n)^2G_4(1,\pi).
\]
The sign between $r$ and $n$ disappears after squaring the character. Since $\overline{\xi_\pi(d^2)}=\xi_\pi(d^2)$, including its zero value, \eqref{eq-murm-actualquarticcanonical} follows from \eqref{eq-murm-quarticcanonical}.
\end{proof}

The last identity reduces every quartic numerator in the Poisson formula to a generalized first Gauss moment with angular factor $\pi/|\pi|$ and an explicit factor on the primary residue classes modulo $8$. The second identity of \eqref{eq-murm-rationalquarticgauss} also displays a limitation: adjoining rational content to the modulus retains $\xi_\pi(n)^2$, whereas the Poisson kernel requires $\xi_\pi(n)$. A theorem for the canonical numerator-one sums therefore does not supply the required growing-numerator estimate. The bound in \cite[Theorem 1.1]{murm-DDHL} and the known general large-sieve bounds leave this longer, phase-sensitive sum open.

\subsection{A full-range sector supported at the ramified prime}
The following fixed-parameter consequence of the proof of
David--Dunn--Hamieh--Lin controls a sparse part of the long-frequency
sum. Its constant is allowed to depend on the numerator.

\begin{lemma}[Fixed ramified quartic numerators]\leavevmode\clubpenalty=10000\relax\label{lem-murm-quarticramifiedprime}\ignorespaces
Put $\lambda=1+i$. Fix $\nu=i^j\lambda^k$ with $j\in\Z$ and
$k\geq0$, an integer $\ell$, and
$\beta\in\{1,1+\lambda^3\}\pmod4$.
For $W\in C_c^\infty((0,\infty))$ and every $\epsilon>0$,
\[
 \sum_{\substack{\pi\equiv\beta\ (4)\\N\pi\ {\rm rational\ prime}}}
 G_4(\nu,\pi)\left(\frac{\bar\pi}{|\pi|}\right)^\ell
 (\log N\pi)W(N\pi/Y)
 \ll_{\nu,\ell,W,\epsilon}Y^{5/6+\epsilon}.
\]
The dependence on $W$ is through finitely many smooth seminorms on a fixed
compact support. No uniformity as $k$ or $\ell$ grows is asserted. \end{lemma} \sourcecredit{The inputs are \citet[Sections 4 and 7--10]{murm-DDHL}; \citet[Section 4.4]{murm-DDHL}; \citet[Section~2, (9)--(10)]{murm-Bramble106}; \citet[Section~9]{murm-DDHL}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-quarticramifiedprime:proof}\ignorespaces
We give the parameter changes in \cite[Sections 4 and 7--10]{murm-DDHL}; its
metaplectic functional equation and Gaussian quadratic large sieve are
the imported analytic inputs. Write $g_4(\nu,c)=\sqrt{Nc}\,G_4(\nu,c)$,
and use their level series
\[
 \psi_\beta(s,\nu,\ell;\alpha)
 =\sum_{\substack{c\equiv\beta\ (4)\\\alpha\mid c}}
 \frac{g_4(\nu,c)(\bar c/|c|)^\ell}{Nc^s},
 \qquad \alpha\text{ primary and squarefree}.
\]
Every such $\alpha$ is coprime to $\nu$. Their general-numerator level
identities therefore apply. With
\[
 \Delta(s,\ell;\alpha)=\prod_{\varpi\mid\alpha}
 \left(1-N\varpi^{3-4s}(\bar\varpi/|\varpi|)^{4\ell}\right),
\]
define
\[
 f_{\beta,\nu}(s)=N\alpha^s\psi_\beta(s+1/2,\nu,\ell;\alpha),
 \qquad
 H_{\beta,\nu}(s)=\zeta_{\Q(i),\lambda}(4s-1,\ell)
                  \Delta(s+1/2,\ell;\alpha)f_{\beta,\nu}(s).
\]
Here the notation on the right is that of \cite[Section 4.4]{murm-DDHL}; the
zeta factor is its Hecke series with the ramified factor omitted.

Suzuki's square-coefficient relation, used there with arbitrary base
numerator $\nu$, gives
\[
 \mathop{\rm Res}_{s=5/4}\psi_\beta(s,\nu,0;\alpha)
       \ll_{\nu,\epsilon}N\alpha^{-1+\epsilon}.
\]
The first Mellin shift therefore has a total pole contribution
$O_{\nu,\epsilon}(Y^{3/4+\epsilon})$; for $\ell\ne0$ there is no pole.
The $24$-component functional equation keeps $\nu$ fixed. Its cusp
conversion introduces only numerators
$(-1)^a\lambda^{2b}\nu\alpha^2/m^2$, with $m\mid\alpha$ and
$b\leq k+5$. The number and size of the conversion coefficients are
bounded in terms of $\nu$. The conductor scale is multiplied by a fixed
factor $N\nu$, and the archimedean kernel estimates are unchanged up to
constants depending on $\nu$.

For completeness, both parts of the resulting second moment retain
their stated estimates. In the first part, multiplicativity gives
\[
 G_4(\nu,\alpha c)=(-1)^C
       \symb\alpha c2\,G_4(\nu,\alpha)G_4(\nu,c),
\]
with the usual reciprocity sign $(-1)^C$ depending only on the primary
classes modulo $4$. Since $\nu$ has no odd prime factor,
$G_4(\nu,c)$ has squarefree support and absolute value at most one.
It is $G_4(1,c)$ multiplied by the bounded character
$\overline{\symb\nu c4}$. The quadratic large sieve consequently gives
\[
 B_1\ll_{\nu,\epsilon}(xu)^\epsilon(u+x).
\]
In the dual part, every odd prime in the numerator has valuation zero
or two. The only nonzero modulus patterns are the original squarefree
$c$ coprime to $\alpha/m$, or $c=e^3c'$ with $e\mid\alpha/m$ and
$(c',\alpha/m)=1$. Write $\alpha/m=er$ and let $\xi$ be the fixed
dyadic numerator in this cusp component. For $c=e^3c'$ the normalized
CRT factorization is
\begin{align*}
 G_4(\xi e^2r^2,e^3c')={}&
 \overline{\symb{\xi}{e^3c'}4}\,(-1)^{C(e,c')}
 \symb r e2\symb r{c'}2\,G_4(e^2,e^3)G_4(1,c'),\\
 &|G_4(e^2,e^3)|=Ne .
\end{align*}
Indeed the CRT factor contains $\symb e{c'}2$, and the numerator
twist at $c'$ contributes another copy, whose square is one. This is
the ramified coefficient of \cite[Section~2, (9)--(10)]{murm-Bramble106}.
For fixed $e$, $\symb re2$ is a bounded row factor and
$\symb r{c'}2$ is the quadratic sieve character. The remaining phases
and the coprimality mask give a common column sequence after separating
the two primary classes. The dual divisor tail in \cite[Section~9]{murm-DDHL}
therefore gives
\[
 B_2\ll_{\nu,\epsilon}T^6x^{-1-2\epsilon}u^{3+\epsilon},
 \qquad T=|t|+|\ell|+1.
\]
Choosing $x=u^{3/2}T^3$ yields
\[
 \sum_{N\alpha\leq u}\mu^2(\alpha)
 |H_{\beta,\nu}(1/2+\epsilon+it)|^2
 \ll_{\nu,\epsilon}u^{3/2+\epsilon}T^{3+\epsilon}.
\]
The pole term satisfies the same bound by the residue estimate above.
The averaged Type I bound is therefore
$Y^{3/4+\epsilon}+Y^{1/2+\epsilon}u^{3/4}(|\ell|+1)^{3/2}$.
For Type II, the additional factor
$\overline{\symb\nu{ab}4}$ separates into bounded factors in $a$ and
$b$, so its bound remains
$Y^\epsilon(Y^{1/2}u+Yu^{-1/2})$.
Vaughan's identity with $u=Y^{1/3}$ proves the result. Degree-two
Gaussian primes contribute only $O(Y^{1/2+\epsilon})$ and are discarded.
The Mellin shifts and rapid decay use only finitely many seminorms of
$W$, proving the stated weight dependence. This is a fixed-parameter
deduction from the cited proof, with no priority claim.
\end{proof}

\begin{theorem}[The ramified fourth-power frequency sector]\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticfourthpowers}\ignorespaces
Under the hypotheses of Theorem~\ref{thm-murm-signedquarticshort}, retain in
\eqref{eq-murm-signed-quartic-block}, for each odd squarefree sieve divisor
$d\leq\sqrt{2X}$, precisely the frequencies
\[
 n=\pm2^v d^2k^4,\qquad 0\leq v<4,\qquad k\geq1.
\]
Let $T_{4,\mathrm{ram}}(X)$ be their contribution, with both conductor
classes included and no upper cutoff on $k$. Then
\[
 \frac{T_{4,\mathrm{ram}}(X)}{Z_{4,X}}
       \ll_{\Phi,h,\epsilon}X^{-1/12+\epsilon}.
\]
The same estimate holds separately in each conductor class with its
own denominator. In particular this controls frequencies of order
$Xd^2$ within the stated sector. It does not bound the other
fourth-power classes or the full complementary sum.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticfourthpowers:proof}\ignorespaces
Write $\pi=a+bi$ primary and let $\beta$ be its class modulo $4$.
The supplementary quartic laws give
\[
 \xi_\pi(\lambda)=i^{(a-b-b^2-1)/4},\qquad
 \xi_\pi(i)=i^{(p-1)/4},\qquad
 \kappa_\pi=c_\beta\xi_\pi(\lambda)^2,
\]
where $c_1=1$ and $c_{1+\lambda^3}=i$.
For the last identity, use $b=4t,a=4s+1$ or
$b=4t+2,a=4s+3$ in
$\kappa_\pi=i^{-b/2}\leg{-2}{a}$.
Thus the four values of $\xi_\pi(i)$ determine $p\pmod{16}$.

Put $V_c(q)=\sum_{r\bmod16}\nu_c(r)e(qr/16)$.
Since $d$ is odd, the substitution $r\mapsto d^{-2}r$ gives
\[
 V_{c,d,p}(2^vd^2k^4)=V_c(2^vk^4\bar p).
\]
For $p\nmid dk$,
$\overline{\xi_\pi(d^2)}\xi_\pi(2^vd^2k^4)=\xi_\pi(2)^v$.
Pair the two signs of $n$ using the oddness of $\widehat f_{z,c}$.
The resulting finite factor is
\[
 K(p)=V_c(2^vk^4\bar p)
          -\xi_\pi(i)^2V_c(-2^vk^4\bar p).
\]
It depends only on $c,v$, the parity of $k$, and $p\pmod{16}$,
because $k^4$ is $1$ or $0$ modulo $16$.
Finite Fourier inversion therefore writes
$K(p)=\sum_{j=0}^3 A_j\xi_\pi(i)^j$, with bounded constant coefficients.
By Proposition~\ref{prop-murm-quarticcanonical}, each resulting prime factor is
\[
 g_\pi\xi_\pi(2)^v A_j\xi_\pi(i)^j
 =c_\beta A_jG_4(\nu_{v,j},\pi),\qquad
 \nu_{v,j}=\lambda^2 2^{(-v\bmod4)}i^{(-j\bmod4)}.
\]
These finitely many numerators are integral, supported at $\lambda$,
and have norm at most $256$. Lemma~\ref{lem-murm-quarticramifiedprime} applies.

For $Y=X^2$ the remaining prime weight is
\[
 W_{k,X,c,v}(z)=\widehat f_{z,c}\left(\frac{2^vk^4}{16zX}\right).
\]
Its support in $z$ is fixed and compact. Uniform Fourier decay of the
smooth compactly supported family $f_{z,c}$ gives, for each fixed $A,J$,
\[
 \|W_{k,X,c,v}\|_{C^J}\ll_{A,J}(1+k^4/X)^{-A},
 \qquad
 \sum_{k\geq1}(1+k^4/X)^{-A}\ll_A X^{1/4}\quad(A>1/4).
\]
First take $k\leq X^{1/4+\eta}$ for a small fixed $\eta>0$.
Then $p\asymp X^2$ divides neither $d$ nor $k$ for all large $X$.
The lemma, summed with these seminorm bounds, gives
$O(X^{1/4}Y^{5/6+\epsilon})$ for the prime and $k$ sums.
The sieve factors satisfy $\sum_d|\mu(d)|/d^2<\infty$; the Poisson
prefactor is $X/16$. This bounds the numerator by
$O(X^{35/12+\epsilon})$.

For larger $k$, the original bounds $|g_\pi|\leq1$ and $|V|\leq16$
and the weighted prime count $O(Y\log Y)$ bound the normalized tail by
\[
 \ll\log Y\sum_{k>X^{1/4+\eta}}(1+k^4/X)^{-A}
 \ll\log Y\,X^{1/4+\eta-4A\eta}.
\]
Taking $A$ large makes this smaller than any prescribed power and
also covers $p\mid k$. Finally divide by the three denominator
asymptotics in \eqref{eq-murm-signed-quartic-denominator}.
\end{proof}

\subsection{Uniform numerator dependence}
The preceding prime estimate fixes its numerator. We now make its dependence explicit at a fixed nonzero angular index, combining the level identities with the stronger mean estimate of David--Devin--Fazzari--Waxman. We first supply the local correction needed at every odd numerator prime.

\begin{lemma}[Omitting a quartic numerator prime]\leavevmode\clubpenalty=10000\relax\label{lem-murm-quarticomission}\ignorespaces
For primary odd $x,y$, put $C(x,y)=((Nx-1)/4)((Ny-1)/4)$. Let $\varpi$ be an odd primary Gaussian prime, $q=N\varpi$, $u$ prime to $\varpi$, and $\theta=(\overline\varpi/|\varpi|)^\ell$. Let $\Psi_{r,\beta}(s)$ denote the unnormalized Gauss series with numerator $\varpi^ru$ and primary modulus class $\beta$ modulo $4$, and let $F_{r,\beta}(s)$ omit moduli divisible by $\varpi$. Both series may retain any other omitted primes and a level prime to $\varpi$. Put $g=g_4(u,\varpi)$ and $e_\beta=(-1)^{C(\varpi,\varpi\beta)}$. Then
\begin{align*}
 \Psi_{0,\beta}&=F_{0,\beta}+e_\beta q^{-s}g\theta F_{2,\varpi\beta},\\
 \Psi_{2,\beta}&=F_{2,\beta}+e_\beta q^{2-3s}\overline g
            \symb{-1}{\varpi}{4}\theta^3F_{0,\varpi\beta},\\
 \Psi_{1,\beta}&=(1+q^{1-2s}g_2(u,\varpi)\theta^2)F_{1,\beta},\\
 \Psi_{3,\beta}&=(1-q^{3-4s}\theta^4)F_{3,\beta}.
\end{align*}
The first two equations have determinant $1-q^{3-4s}\theta^4$. All inverse coefficients, multiplied over primes dividing an original numerator of norm $R$, have total variation $O_\epsilon(R^\epsilon)$ on $\Re s\geq1+\epsilon$. Numerator exponents in the omitted series may be reduced modulo $4$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-quarticomission:proof}\ignorespaces
Reduction to the residue field gives, for $r=0,1,2,3$, only the nontrivial modulus power $\varpi^{r+1}$, with respective Gauss values
\[
 g,\qquad qg_2(u,\varpi),\qquad
 q^2\symb{-1}{\varpi}{4}\overline g,\qquad -q^3.
\]
The additive character is primitive at every odd Gaussian prime. The Chinese remainder identity is
\[
 g_4(\nu,\varpi^kc)=(-1)^{C(\varpi^k,c)}
       g_4(\nu,\varpi^k)g_4(\nu\varpi^{2k},c).
\]
Reducing the last numerator exponent modulo $4$ proves the four equations. The product of the two reciprocity signs in the first pair is $(-1/\varpi)_4$, and $|g|^2=q$, proving the determinant. The other class permutations are trivial because $\varpi^2\equiv1\pmod4$ in the primary residue group.

The determinant inverses are bounded by the convergent product with local factors $(1-q^{-1-4\epsilon})^{-1}$. Since $|g_2(u,\varpi)|=\sqrt q$, the remaining inverse factors are at most $(1-q^{-1/2-2\epsilon})^{-1}$. Their product over primes dividing a numerator of norm $R$ is $O_\epsilon(R^\epsilon)$: separate finitely many small primes and bound the logarithm of each remaining factor by an arbitrarily small multiple of $\log q$. The number of terms has the same bound.
\end{proof}

\begin{theorem}[Uniform quartic numerators at nonzero angle]\leavevmode\clubpenalty=10000\relax\label{thm-murm-uniformquarticnumerators}\ignorespaces
Fix an integer $\ell\ne0$, a primary class $\beta$ modulo $4$, and $W\in C_c^\infty((0,\infty))$. For every nonzero $\nu\in\Z[i]$, put $R=N\nu$. Then
\[
 \sum_{\substack{\pi\equiv\beta\ (4)\\N\pi\ \mathrm{rational\ prime}}}
 G_4(\nu,\pi)\left(\frac{\overline\pi}{|\pi|}\right)^\ell
       (\log N\pi)W(N\pi/Y)
 \ll_{\ell,W,\epsilon}(RY)^\epsilon
       \left(Y^{5/6}+Y^{3/4}R^{1/8}\right).
\]
The weight dependence is through finitely many smooth seminorms on a fixed compact support. No uniformity in a growing angular index is asserted. \end{theorem} \sourcecredit{The inputs are \citet[Proposition 8.3, pp.~41--45]{murm-DDFW}; \citet[Section 4]{murm-DDHL}; \citet[Sections 7--10]{murm-DDHL}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-uniformquarticnumerators:proof}\ignorespaces
The imported mean estimate is David--Devin--Fazzari--Waxman
\cite[Proposition 8.3, pp.~41--45]{murm-DDFW}: for the raw, unnormalized
Gauss series, fixed $\ell\ne0$ and $1<\sigma<5/4$,
\begin{equation}\label{eq-murm-ddfw-raw-mean}
 \sum_{Nm\leq U}\mu^2(m)
 |\psi_\beta(\sigma+it,h m^2,\ell)|^2
 \ll_{\sigma,\ell,\epsilon}
 U^{1+\epsilon}(Nh)^{1/2+\epsilon}(1+|t|)^{3+\epsilon}.
\end{equation}
This part of that work is unconditional; its separate elliptic
$L$-function hypothesis for one-level density is not used here.
We use the estimate only after reducing the ramified numerator exponent
modulo $4$, so the ramified valuation is bounded.

Two details make the use of its proof uniform. Its cusp coefficients are
polynomials in $2^{-s}$. In a Mellin integral they occur at $s+w$:
expanding their monomials replaces the exponential smoothing length
by finitely many fixed powers of $2$, and does not allow an unchanged
coefficient to be pulled outside. These shifts are uniformly bounded
at the reduced ramified valuations. Also, in the final absorption step,
maximize the nonnegative sum of cusp energies divided by
$(1+|t|)^{3+\eta}$, with $\eta>0$, and use an auxiliary error exponent
smaller than $\eta/6$. Convexity gives a finite maximum and decay at
infinity. The reflected energy has coefficient
\[
 \left(\frac{U^2Nh(1+|t|)^6}{L^2}\right)^{2\sigma-2}.
\]
Taking $L$ a sufficiently large multiple of
$U\sqrt{Nh}(1+|t|)^3$ absorbs it. The direct quadratic-large-sieve
bound is $(NhLU)^\epsilon(U+L)$; after division by the maximizing
weight its extra power of $1+|t|$ is nonpositive.
Choosing $\eta$ and the auxiliary exponent inside the stated
$\epsilon$ gives \eqref{eq-murm-ddfw-raw-mean} with its uniform vertical
power. These details preserve the cited proposition's exponents.

Restrict the prime decomposition to moduli coprime to the odd support
$S$ of the original numerator; no nonzero prime term is lost. Reduce
numerator exponents modulo $4$, retaining every original prime in $S$
among the omitted primes. Nonzero Type I levels $\alpha$ are therefore
coprime to $S$. For a reduced numerator and $(\alpha,\nu)=1$, set
\[
 H_{\nu,\beta}(s;\alpha)=
 \zeta_{\Q(i),\lambda}(4s-1,\ell)\Delta(s+1/2,\ell;\alpha)
 N\alpha^s\psi_\beta(s+1/2,\nu,\ell;\alpha).
\]
On $s=1/2+\eta+it$, the general level identity of
\cite[Section 4]{murm-DDHL} expresses this as a divisor sum. The term
indexed by $d\mid\alpha$ has coefficient of absolute value
$N(d)^{-1/2-3\eta}$, times a bounded zeta factor and
$\psi_{\beta'}(1+\eta+it,\nu(\alpha/d)^2,\ell)$.
The primary class $\beta'$ may depend on the residue classes of
$d$ and $\alpha/d$; splitting the two primary classes preserves
all estimates. Divisor Cauchy--Schwarz, $\alpha=dm$, and
\eqref{eq-murm-ddfw-raw-mean} give, with $T=1+|t|+|\ell|$,
\begin{align}
 \sum_{\substack{N\alpha\leq u\\(\alpha,\nu)=1}}
 \mu^2(\alpha)|H_{\nu,\beta}(s;\alpha)|^2
 &\ll u^\epsilon\sum_d Nd^{-1-6\eta}
       \sum_{Nm\leq u/Nd}\mu^2(m)
       |\psi_{\beta'}(1+\eta+it,\nu m^2,\ell)|^2\notag\\
 &\ll_{\ell,\eta,\epsilon}(RuT)^\epsilon
       R^{1/2}uT^3.\label{eq-murm-quartic-numerator-moment}
\end{align}
The last divisor sum converges, since its exponent is at most
$-2-6\eta$. Coprimality restrictions may be dropped by positivity.

Lemma~\ref{lem-murm-quarticomission} removes the primes of $S$. Its inverse
systems have total coefficient variation $O_\epsilon(R^\epsilon)$.
Every new numerator has norm at most the original $R$: removing an
exponent $2$ decreases it, while introducing an exponent $2$ at an
erased prime replaces an original exponent at least $4$.
All levels remain coprime to $S$. Thus
\eqref{eq-murm-quartic-numerator-moment} holds for the omitted level series
as well. This step retains the support of fourth-power factors even
when numerator reduction erases them.

The same Mellin inversion and Type I Cauchy--Schwarz argument as in
\cite[Sections 7--10]{murm-DDHL} now gives
\[
 \mathrm I\ll_{\ell,W,\epsilon}(RY)^\epsilon
                  Y^{1/2}R^{1/4}u^{1/2}.
\]
The nonzero angular index removes the residue term. In Type II,
$\overline{(\nu/ab)_4}$ separates into bounded coefficient phases,
so the quadratic large sieve gives the unchanged estimate
\[
 \mathrm {II}\ll_{\ell,W,\epsilon}(RY)^\epsilon
                    (Y^{1/2}u+Yu^{-1/2}).
\]
For $R\leq Y^2$, choose
$u=\min(Y^{1/3},Y^{1/2}R^{-1/4})$.
If $R\leq Y^{2/3}$, all terms are at most $Y^{5/6}$.
Otherwise the first and last terms are $Y^{3/4}R^{1/8}$, and
$YR^{-1/4}$ is smaller by the same threshold inequality.
For $R>Y^2$ the absolute prime bound suffices.
Inert Gaussian primes contribute only $O(Y^{1/2}\log Y)$.
Mellin decay uses finitely many seminorms of $W$, proving the declared
uniformity. This is a consequence of the cited analytic inputs,
with no priority claim.
\end{proof}

\begin{theorem}[A growing full-frequency sector]\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticgrowingcontent}\ignorespaces
Under the hypotheses of Theorem~\ref{thm-murm-signedquarticshort}, let
$1\leq A\leq X$. In \eqref{eq-murm-signed-quartic-block}, retain, for every
odd squarefree sieve divisor $d$, all frequencies
\[
 n=\pm a k^4,\qquad 1\leq a\leq A,\quad
 a\ \text{fourth-power-free},\qquad k\geq1.
\]
Write $T_{4,\leq A}$ for this contribution. Then
\[
 \frac{|T_{4,\leq A}|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon
 \left(X^{-1/12}A^{3/4}+X^{-1/4}A\right).
\]
The same bound holds separately in each conductor collection, with
its own denominator. It also holds for the separately defined sector
$n=\pm ad^2k^4$ with the same range of $a$. In particular,
fourth-power-free content at most $X^{1/9-\delta}$ contributes a
power saving throughout its entire Fourier range. The remaining
content classes are not estimated by this theorem.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticgrowingcontent:proof}\ignorespaces
Pair the signs using the odd Fourier weight. For $p\nmid k$,
Proposition~\ref{prop-murm-quarticcanonical} gives
\[
 \overline{\xi_\pi(d^2)}g_\pi\xi_\pi(a k^4)
  =-\kappa_\pi\frac{\pi}{|\pi|}\overline{G_4(a d^2,\pi)}.
\]
The finite root factor depends only on $a,d$ modulo $16$, the parity
of $k$, the primary class and $p$ modulo $16$.
Since $\kappa_\pi=c_\beta\xi_\pi(\lambda)^2$, Fourier inversion on
the four values of $\xi_\pi(i)$ gives finitely many conjugate Gauss
sums with a fixed nonzero angular index and numerator
$\lambda^2i^j a d^2$, of norm $4a^2d^4$.
This keeps all finite residue factors; no estimate for the
zero angular mode is being substituted.

At $Y=X^2$, Theorem~\ref{thm-murm-uniformquarticnumerators} bounds each
weighted prime sum by
\[
 \ll X^\epsilon\left(X^{5/3}+X^{3/2}a^{1/4}d^{1/2}\right).
\]
Every required seminorm of
$\widehat f_{z,c}(a k^4/(16zXd^2))$ is
$O_M((1+a k^4/(Xd^2))^{-M})$. Summing over all $k$ costs at most
$X^{1/4}d^{1/2}a^{-1/4}$. After the Poisson factor $X/d^2$ and the
denominator of order $X^3$, the two resulting sums are bounded by
\[
 X^\epsilon\left(
 X^{-1/12}\sum_{a\leq A}a^{-1/4}\sum_d d^{-3/2}
 +X^{-1/4}\sum_{a\leq A}1\sum_{d\leq\sqrt{2X}}d^{-1}\right).
\]
The second divisor sum is harmonic, not convergent as an infinite
sum; its logarithm and the arbitrarily small numerator losses
are absorbed into $X^\epsilon$. This proves the displayed bound.
For the separately defined sector $n=\pm ad^2k^4$, the numerator
becomes a bounded ramified factor times $a$, and the weight scale is
$(X/a)^{1/4}$. Both divisor sums then have exponent $-2$, giving
at least the same bound.

To justify the infinite frequency sum, first truncate
$k\leq X^{1/2+\eta}$ for a small fixed $\eta>0$.
Then $p\asymp X^2$ divides none of $a,d,k$ for large $X$.
Since $d^2\leq2X$, Schwartz decay and the absolute prime estimate
bound the normalized discarded tail by
$O_M(A X^{1/2+\eta-4M\eta}\log X)$.
Taking $M$ large makes this smaller than any prescribed power;
this also covers every $p\mid k$ term. The representation $n=ak^4$
is unique because $a$ is fourth-power-free. At
$A=X^{1/9-\delta}$ the two exponents are
$-3\delta/4$ and $-5/36-\delta$, before the arbitrarily small
$\epsilon$ loss. No estimate for the full complementary sum follows.
\end{proof}

\subsection{Inverse numerator classes and a larger complete sector}
The Gauss-square identity permits a different prime decomposition. For a
fixed numerator, this smooth hyperbola argument is due to
\emph{bramble\_trace} \cite[Sections 2--5]{murm-Hyperbola}. We retain both
inverse numerator classes and their norms. Its application requires the
zero angular mode as well as the nonzero mode; the pole cannot be omitted.

\begin{lemma}[The zero angular mode]\leavevmode\clubpenalty=10000\relax\label{lem-murm-quarticzeroangle}\ignorespaces
The square-parameter mean used in
Theorem~\ref{thm-murm-uniformquarticnumerators} also holds at angular index
$\ell=0$. More precisely, for $1<\sigma<5/4$, fourth-power-free
$h\in\Z[i]\setminus\{0\}$ with bounded $\lambda$-adic valuation,
$R=Nh$ and $U\geq1$,
\[
 \sum_{Nm\leq U}\mu(m)^2
       |\psi_\beta(\sigma+it,hm^2,0)|^2
 \ll_{\sigma,\epsilon}(RU)^\epsilon R^{1/2}U
                        (1+|t|)^{3+\epsilon}.
\]
The corresponding normalized level mean, including omission of the
numerator primes, holds on $\Rea s=1/2+\delta$ for $0<\delta<1/4$
with the same powers.
The possible pole at normalized $s=3/4$ is retained in contour shifts. \end{lemma} \sourcecredit{The inputs are \citet[Proposition 4.3]{murm-DDHL}; \citet[(4.37)--(4.39)]{murm-DDHL}; \citet[Proposition 8.3]{murm-DDFW}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-quarticzeroangle:proof}\ignorespaces
Put $\rho_\beta(h)=\operatorname{Res}_{s=5/4}\psi_\beta(s,h,0)$.
The functional equation and convexity argument of
\cite[Proposition 4.3]{murm-DDHL} give
\begin{equation}\label{eq-murm-quartic-residue-convexity}
 |\rho_\beta(h)|\ll_\epsilon (Nh)^{1/8+\epsilon}.
\end{equation}
Here is a justification at the pole. For each cusp component multiply
$Z_i(s,h,0)=\zeta_{K,\lambda}(4s-3,0)\psi_i(s,h,0)$ by
$(s-5/4)/(s+10)$. The completed pole at $3/4$ is canceled by the
gamma factor, so this product is holomorphic in the strip between
$1/2-\eta$ and $3/2+\eta$. The absolutely convergent bound on the
right is $O(1)$ in $Nh$, and the functional equation bounds the left
by $(Nh)^{1/2+\eta}$ times a polynomial in the height. The
Phragm\'en--Lindel\"of principle gives exponent
$(3/2-\sigma)/2+\epsilon$. Evaluate the holomorphic product at
$\sigma=5/4$ and divide by the fixed nonzero factor
$\zeta_{K,\lambda}(2)$. This proves
\eqref{eq-murm-quartic-residue-convexity}; it does not evaluate a pole by a
bound stated only away from that pole.

Suzuki's fourth-power, cube and square relations
\cite[(4.37)--(4.39)]{murm-DDHL} further imply, for squarefree odd $m$,
\begin{equation}\label{eq-murm-quartic-residue-square-uniform}
 |\rho_\beta(hm^2)|
 \ll_\epsilon (Nh\,Nm)^\epsilon (Nh)^{1/8}(Nm)^{-1/4},
\end{equation}
including shared prime factors. To check this point, suppress the bounded
ramified factor and write $h=h_1h_2^2h_3^3$ with pairwise coprime
squarefree factors. Write $m=m_1m_2m_3m_4$, where $m_j\mid h_j$ for
$1\leq j\leq3$ and $(m_4,h)=1$. The cube relation makes the residue
zero unless $m_1=1$ and $m_3=h_3$. In the surviving case, fourth-power
periodicity and the square relation bound its magnitude by
\[
 N(h_1h_3)^{1/8+\epsilon}
        N((h_2/m_2)m_4)^{-1/4}.
\]
Its ratio to the right side of
\eqref{eq-murm-quartic-residue-square-uniform}, apart from the epsilon
factor, is $N(m_2/h_2)^{1/2}\leq1$. Primary classes are merely
permuted in these relations. The finite cusp conversion uses only
bounded powers of $\lambda$, so the same estimate holds for all cusp
components.

Repeat the proof of \cite[Proposition 8.3]{murm-DDFW} with $\ell=0$.
Its direct quadratic large-sieve bound and its reflected energy are
unchanged. In the Mellin shift, the extra term on a dyadic row range
$Nm\asymp U$ is
\[
 \rho_i(hm^2)\Gamma(5/4-s)x^{5/4-s}.
\]
Choose the same smoothing length $x=C U\sqrt R(1+|t|)^3$.
By \eqref{eq-murm-quartic-residue-square-uniform}, its squared row sum is
\[
 \ll (RU)^\epsilon R^{1/4}U^{1/2}
       x^{5/2-2\sigma}|\Gamma(5/4-s)|^2
 \ll (RU)^\epsilon R^{1/2}U(1+|t|)^{3+\epsilon}.
\]
Indeed the powers before the last inequality are
$R^{3/2-\sigma}U^{3-2\sigma}$, and $1<\sigma<5/4$.
The gamma factor supplies exponential decay in $|t|$. The reflected
energy still has multiplier
$(U^2R(1+|t|)^6/x^2)^{2\sigma-2}$ and is absorbed by taking the
fixed $C$ sufficiently large. The direct term is
$O((RUx)^\epsilon(U+x))$. As in the preceding mean proof, the
polynomial cusp factors shift the smoothing length by fixed powers
of $2$, and maximizing after division by $(1+|t|)^{3+\eta}$ absorbs
the auxiliary height losses. The reflected raw line is
$\Rea(s+w)=2-\sigma\in(3/4,1)$; no additional pole is crossed.

The level identity and divisor Cauchy inequality now give
the normalized level mean: their final divisor sum has exponent
$-2-6\delta$ and converges. The local omission matrices of
Lemma~\ref{lem-murm-quarticomission} remain valid at $\ell=0$ and have
bounded inverse denominators on $\Rea s=1/2+\delta$. Their weighted
coefficient loss is at most $R^\epsilon$. Reduction modulo fourth
powers is made only in the omitted series; a prime erased by that
reduction is still removed by its zero-valuation local equation, with
its norm paid by the original numerator. This proves the asserted
version with all original support primes retained.
\end{proof}

\begin{theorem}[The inverse-numerator hyperbola bound]\leavevmode\clubpenalty=10000\relax\label{thm-murm-quartichyperbola}\ignorespaces
Let $\nu,\nu^*\in\Z[i]\setminus\{0\}$ have bounded
$\lambda$-adic valuations and the same odd prime support, and suppose
$\nu\nu^*=b^4$ for a Gaussian integer $b$. Put $R=N\nu$ and
$R^*=N\nu^*$. For each fixed integer $\ell$, primary class $\beta$
modulo $4$, and smooth $W$ on a fixed compact subset of $(0,\infty)$,
\[
 \sum_{\substack{\pi\ {\rm primary\ prime}\\\pi\equiv\beta\ (4)}}
 G_4(\nu,\pi)\left(\frac{\overline\pi}{|\pi|}\right)^\ell
          (\log N\pi)W(N\pi/Y)
 \ll_{\ell,W,\epsilon}
       (YRR^*)^\epsilon Y^{3/4}(RR^*)^{1/8}.
\]
The weight dependence is through finitely many smooth seminorms.
The assertion is unconditional and includes $\ell=0,1$. \end{theorem} \sourcecredit{The inputs are \citet[Proposition 8.2]{murm-DDHL}; \citet[Section 2]{murm-Hyperbola}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quartichyperbola:proof}\ignorespaces
Write $\omega(c)=\overline c/|c|$ and
$A_{\nu,\ell}(c)=G_4(\nu,c)\omega(c)^\ell$, and omit the common
prime support $S$. For squarefree primary $d$ coprime to $S$, let
$F_{\nu,\ell}(Y;d;Q)$ sum $A_{\nu,\ell}(c)Q(Nc/Y)$ over
$c\equiv\beta\pmod4$, $d\mid c$ and $(c,S)=1$.
Mellin inversion, the level mean and Cauchy's inequality give
\begin{equation}\label{eq-murm-quartic-hyperbola-level}
 \sum_{Nd\leq U}\mu(d)^2|F_{\nu,\ell}(Y;d;Q)|
 \ll \|Q\|_k(YRU)^\epsilon
 \left(Y^{1/2}R^{1/4}U^{1/2}
       +\mathbf1_{\ell=0}Y^{3/4}R^{1/8}\right).
\end{equation}
For clarity, the contour integral contains
$(Y/Nd)^sf_{\nu,\beta}(s;d)\widehat Q(s)$ on
$\Rea s=1/2+\delta$; summing $Nd^{-1/2-\delta}|f|$ uses the
convergent ideal sum $\sum_d Nd^{-1-2\delta}$ and the mean.
The residue term follows from the exact level-residue formula
\cite[Proposition 8.2]{murm-DDHL}, which bounds the raw residue by
$R^{1/8+\epsilon}Nd^{-1+\epsilon}$ using
\eqref{eq-murm-quartic-residue-convexity}. Its normalized factor
$Nd^{3/4}$ cancels the Mellin factor $Nd^{-3/4}$. The omitted-prime
matrices preserve this bound with the allowed epsilon loss. The
integer $k$ in \eqref{eq-murm-quartic-hyperbola-level} is fixed; integration
by parts in $\log t$ controls all the Mellin integrals by $\|Q\|_k$.

The canonical Gauss-square identity on odd primary squarefree $c$ is
\[
 G_4(1,c)^2=\mu(c)/\omega(c).
\]
It follows from the prime Gauss--Jacobi identity and the fact that
the CRT cross factor has square $1$; see also
\cite[Section 2]{murm-Hyperbola}. Because
$G_4(\nu,c)=\overline{(\nu/c)_4}G_4(1,c)$ and
$\nu\nu^*$ is a fourth power,
\begin{equation}\label{eq-murm-inverse-gauss-hyperbola}
 \mu(c)A_{\nu,\ell}(c)
       =\overline{A_{\nu^*,1-\ell}(c)}.
\end{equation}
Choose a smooth $\eta$ with $\eta(v)+\eta(1/v)=1$, equal to $1$
for $v\leq1/2$ and to $0$ for $v\geq2$. For any $\tau>0$, the
identity $\Lambda=\mu*\log$, followed by interchanging the two
divisors in one complementary half, gives exactly
\begin{align}\label{eq-murm-asymmetric-hyperbola}
 A_{\nu,\ell}(n)\Lambda(n)
 =\sum_{de=n}\mu(d)\bigg[&
 \eta\left(\frac{Nd}{\tau Ne}\right)A_{\nu,\ell}(n)\log Ne\nonumber\\
 &+\eta\left(\frac{\tau Nd}{Ne}\right)
       \overline{A_{\nu^*,1-\ell}(n)}\log Nd\bigg].
\end{align}
Initially $n$ is squarefree and coprime to $S$; then
$\mu(e)=\mu(n)\mu(d)$ proves the displayed identity by
\eqref{eq-murm-inverse-gauss-hyperbola}. Both Gauss coefficients vanish
at every nonsquarefree $n$ coprime to $S$, so extending by zero is
exact. Thus the left side has precisely prime support. Primes in
$S$ have zero Gauss sum. No multiplicativity phase has been omitted:
the coefficients in \eqref{eq-murm-asymmetric-hyperbola} are evaluated
at the whole $n$.

After multiplication by $W(Nn/Y)$, the two level cutoffs are constant
multiples of $U=\sqrt{\tau Y}$ and $U^*=\sqrt{Y/\tau}$.
To apply the common-weight estimate
\eqref{eq-murm-quartic-hyperbola-level}, separate each cutoff by
\[
 \eta\left(\frac{Nd^2}{\tau Yt}\right)
  =\frac1{2\pi i}\int_{(c)}\widehat\eta(v)
           (\tau Y)^vNd^{-2v}t^v\,dv,\qquad c>0.
\]
The transform is rapidly decreasing, since
$\widehat\eta(v)=-v^{-1}\int_{1/2}^2\eta'(u)u^v\,du$.
The common profiles $W(t)t^v$ and $W(t)t^v\log t$ have seminorms
polynomial in $|\Im v|$. The $d$-dependent factor $Nd^{-2v}$
has modulus at most one. The common scalar has modulus $(\tau Y)^c$,
or $(Y/\tau)^c$ in the complementary sum. For the choice of $\tau$
below, both are at most $(YRR^*)^c$ since $R,R^*\geq1$.
Choose $c$ sufficiently small in terms of $\epsilon$ to absorb these
factors and the logarithms in \eqref{eq-murm-asymmetric-hyperbola}. This explicitly justifies uniformity for a cutoff depending
on the level.

Set $\tau=(R^*/R)^{1/2}$. The two contour terms in
\eqref{eq-murm-quartic-hyperbola-level} are then both
$Y^{3/4}(RR^*)^{1/8}$. The possible residue terms are bounded by
the same expression, since $R,R^*\geq1$. If either chosen cutoff
is outside $[1,Y]$, then $RR^*\geq Y^2$ and the elementary absolute
prime bound already proves the result. Fixed support constants and
bounded $Y$ are absorbed in the implied constant. Degree-two prime
ideals cost $O(Y^{1/2}\log Y)$ if removed. This proves the theorem.
\end{proof}

\begin{theorem}[A larger complete quartic sector]\leavevmode\clubpenalty=10000\relax\label{thm-murm-quartichyperbolacontent}\ignorespaces
For the full classes $n=\pm ak^4$ in
Theorem~\ref{thm-murm-quarticgrowingcontent}, with every sieve divisor
retained and $1\leq A\leq X$, one has
\[
 \frac{|T_{4,\leq A}|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon
       \left(X^{-1/6}A^{5/4}+X^{-1/4}A\right).
\]
The bound holds separately for each signed conductor collection and
gives a power saving for $A\leq X^{2/15-\delta}$. For the distinct
sieve-dependent sector $n=\pm ad^2k^4$, its normalized contribution is
$O(X^{-1/4+\epsilon}A^{7/4})$, giving a saving for
$A\leq X^{1/7-\delta}$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quartichyperbolacontent:proof}\ignorespaces
The finite-phase expansion already proved gives numerators
$\nu=i^j\lambda^2ad^2$. An inverse representative has norm bounded
by a fixed constant times $N(a^3d^2)$, so $RR^*\ll(ad)^8$.
Theorem~\ref{thm-murm-quartichyperbola}, applied at $Y\asymp X^2$ to
the conjugate canonical sums, gives $O(X^{3/2+\epsilon}ad)$.
The full $k$ sum of each smooth seminorm still costs
$K=(Xd^2/a)^{1/4}$. Together with the Poisson factor and denominator,
the terms with $d\leq M$ are therefore
\[
 \ll X^{-1/4+\epsilon}
       \sum_{a\leq A}a^{3/4}\sum_{d\leq M}d^{-1/2}
 \ll X^{-1/4+\epsilon}A^{7/4}M^{1/2}.
\]
For $d>M$, use the earlier uniform bound as in the proof of
Theorem~\ref{thm-murm-quarticgrowingcontent}. These terms are
\[
 \ll X^\epsilon\left(
 X^{-1/12}A^{3/4}M^{-1/2}+X^{-1/4}A\log(2X)\right).
\]
Take $M=X^{1/6}/A$ when $A\leq X^{1/6}$. Both competing first
terms become $X^{-1/6}A^{5/4}$. For $A>X^{1/6}$, the earlier
bound is already no larger than the asserted one. This proves the
statement for all $A\leq X$. At $A=X^{2/15-\delta}$ the two
exponents are $-5\delta/4$ and $-7/60-\delta$.

For $n=\pm ad^2k^4$, first cancel $d^4$ in the prime numerator.
Every prime on the support has $p\asymp X^2$ and $d\leq\sqrt{2X}$,
so $p\nmid d$ for large $X$. Apply the prime theorem to numerator
$a$ and its inverse class, omitting only their support; no general
series with additional $d$-primes omitted is being assigned an
$a$-only bound. The inverse norm product is therefore $O(a^8)$ and $K=(X/a)^{1/4}$. The divisor sum has exponent $-2$
and converges; direct summation gives
$X^{-1/4+\epsilon}\sum_{a\leq A}a^{3/4}$ as asserted.
The same Schwartz tail argument as before removes every $p\mid k$
term and justifies the infinite frequency sum. The two selected
sectors are distinct. Neither estimate covers the remaining
large-content part of the full family.
\end{proof}

\begin{corollary}[Weights from the minimal inverse class]
\leavevmode\clubpenalty=10000\relax\label{cor-murm-quarticminimalinverse}\ignorespaces
For any set $\mathcal S$ of positive fourth-power-free integers at most
$X$, the actual complete classes $n=\pm ak^4$, $a\in\mathcal S$,
with every $k$ and sieve divisor retained, satisfy
\[
 \frac{|T_{4,\mathcal S}|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon\sum_{a\in\mathcal S}
 \left[a^{-1/4}\min\{X^{-1/12},
            X^{-1/6}\operatorname{rad}(a)^{1/2}\}+X^{-1/4}\right].
\]
This holds separately for each signed conductor collection.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-quarticminimalinverse:proof}\ignorespaces
Write $a=a_1a_2^2a_3^3$ with pairwise coprime squarefree factors.
Its minimal positive inverse representative is
$a^*=a_1^3a_2^2a_3$, so $aa^*=\operatorname{rad}(a)^4$.
For the finite numerator $\nu=i^j\lambda^2ad^2$, take
$\nu^*=i^{-j}\lambda^2a^*d^2$. Their product is an exact fourth
power and their norm product is
$O(\operatorname{rad}(a)^8d^8)$, with the same original odd support.
Theorem~\ref{thm-murm-quartichyperbola} therefore bounds the part with
$d\leq L$ for a fixed $a$ by
\[
 X^{-1/4+\epsilon}a^{-1/4}\operatorname{rad}(a)L^{1/2}.
\]
The preceding uniform estimate bounds the $d>L$ part by
$X^\epsilon[X^{-1/12}a^{-1/4}L^{-1/2}+X^{-1/4}\log(2X)]$.
If $\operatorname{rad}(a)\leq X^{1/6}$, take
$L=X^{1/6}/\operatorname{rad}(a)$; otherwise use the uniform estimate
for every divisor. These choices give the stated minimum.
All finite ramified phases, complete frequency tails and primes dividing
$k$ are handled by the same arguments as in the preceding theorem.
Even content is split into its four bounded $2$-adic classes first.
Summing the singleton bounds proves the result for arbitrary $\mathcal S$.
\end{proof}

For example, over $a=a_1a_2^2a_3^3\leq X$ with pairwise coprime
squarefree $a_j\leq A_j$, the bound is the smaller of
\[
 X^\epsilon\left(X^{-1/12}A_1^{3/4}A_2^{1/2}A_3^{1/4}
                 +X^{-1/4}A_1A_2A_3\right)
\]
and
\[
 X^\epsilon\left(X^{-1/6}A_1^{5/4}A_2A_3^{3/4}
                 +X^{-1/4}A_1A_2A_3\right).
\]
These follow by summing the displayed powers in each variable.
The earlier uniform estimate alone gives
$X^\epsilon(X^{-1/12}A^{1/4}+X^{-1/4}A^{1/2})$ for pure square
content $a=b^2\leq A$, and
$X^\epsilon(X^{-1/12}A^{1/12}+X^{-1/4}A^{1/3})$ for pure cube
content $a=b^3\leq A$. Their respective power-saving ranges
$A\leq X^{1/3-\delta}$ and $A\leq X^{3/4-\delta}$ do not require
the minimal-inverse refinement.

\subsection{Averaging the rational sieve divisor}
The preceding argument estimates each sieve divisor separately. A joint
mean over that divisor and the Gaussian level avoids the loss from the
large divisors. For ordinary Gaussian $h$ and squarefree Gaussian $u$,
\emph{bramble\_trace} \cite[Theorem~1, (2)--(4)]{murm-Bramble113} proves
joint means for the raw numerators $hu^2$ and $h^3u^2$. On the norm
scales $Nh\asymp H$, $Nu\asymp\sqrt H$ the respective bounds have
exponents $67/40$ and $5/2$ in $H$, up to epsilon and height factors.
Our estimate sums a rational sieve divisor together with a Gaussian
divisibility level and keeps the omitted Euler factors needed to return
to the root-number-weighted prime sums. Its spectral input is the
square-parameter mean used above.

\begin{lemma}[A simultaneous rational-divisor mean]\leavevmode\clubpenalty=10000\relax\label{lem-murm-quarticrationalmean}\ignorespaces
Fix an integer $\ell$, including zero, a primary class $\beta$ modulo $4$,
and $0<\eta<1/4$. Let $a$ be a positive odd fourth-power-free rational
integer and $h=i^j\lambda^e a$, with $e\geq0$ bounded. For positive odd
squarefree rational $d$ and squarefree primary $\alpha$ coprime to $hd$, put
\[
 f_{hd^2,\beta}(s;\alpha)
 =(N\alpha)^s
 \sum_{\substack{c\ {\rm primary},\ c\equiv\beta\ (4)\\
                 \alpha\mid c,\ (c,hd)=1}}
 \frac{g_4(hd^2,c)\omega(c)^\ell}{(Nc)^{s+1/2}},
 \qquad \omega(c)=\overline c/|c|,
\]
initially in its half-plane of absolute convergence and then by
continuation. Every original odd numerator prime is omitted, including
primes erased by fourth-power reduction. If $D\geq1/2$, $U\geq1$,
$s=1/2+\eta+it$ and $T=1+|t|+|\ell|$, then
\begin{equation}\label{eq-murm-quarticrationalmean}
 \sum_{\substack{D<d\leq2D\\d\ {\rm odd\ squarefree}}}
 \sum_{\substack{N\alpha\leq U\\\alpha\ {\rm squarefree}\ (\alpha,hd)=1}}
 |f_{hd^2,\beta}(s;\alpha)|^2
 \ll_{\eta,\ell,e,\epsilon}
       (aDUT)^\epsilon aD^2UT^3.
\end{equation}
The inner sum uses primary representatives. Bounded zeta and local
normalizing factors on this line do not change the estimate. \end{lemma} \sourcecredit{The inputs are \citet[Proposition 8.3]{murm-DDFW}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-murm-quarticrationalmean:proof}\ignorespaces
We use the square-parameter mean from
\cite[Proposition 8.3]{murm-DDFW} and Lemma~\ref{lem-murm-quarticzeroangle},
the level identity used in Theorem~\ref{thm-murm-uniformquarticnumerators},
and the exact omission systems of Lemma~\ref{lem-murm-quarticomission}.
Their parameters must be kept before the rational-divisor sum is taken.

Write $d=qr$, where $q=(d,\operatorname{rad}(a))$ and $(r,a)=1$.
There are at most $a^\epsilon$ possible $q$, after changing the implied
constant. At the fixed primes of $a$, reduce the numerator $hq^2$
modulo fourth powers in the omitted series and apply the local inverse
systems. This gives at most $a^\epsilon$ components with base numerators
$h_0$, fourth-power-free away $\lambda$, such that
\begin{equation}\label{eq-murm-quarticpooledbasenorm}
       (Nh_0)^{1/2}\ll a q^2.
\end{equation}
The coefficients have total variation $O_\epsilon(a^\epsilon)$.
The only branch that increases a reduced exponent changes zero to two;
its unreduced exponent was four, so it still satisfies
\eqref{eq-murm-quarticpooledbasenorm}. All original support primes are
processed, even when the reduced numerator no longer contains them.
The phases can depend on $r$ and $\alpha$; no separation of those phases
is needed in a positive mean-square bound.

Every Gaussian prime $\varpi\mid r$ now has numerator valuation two.
On the raw line $z=s+1/2=1+\eta+it$, its inverse omission system has
a second term with the factor $\varpi^2$ removed from the numerator
and coefficient of magnitude
\[
 (N\varpi)^{5/2-3\Rea z}
       =(N\varpi)^{-1/2-3\eta}.
\]
The product of inverse determinants is bounded by a convergent product,
since each determinant has the form $1-Q_\varpi$ with
$|Q_\varpi|=(N\varpi)^{-1-4\eta}$. Expanding gives Gaussian
deletion divisors $\delta\mid r$, with coefficient bounded by a
constant times $(N\delta)^{-1/2-3\eta}$. In particular, $\delta$
need not be a rational integer. The level condition is unchanged because
$(\alpha,r)=1$.

The normalized level identity next sums over $v\mid\alpha$, with
coefficient of magnitude at most $(Nv)^{-1/2-3\eta}$ and raw numerator
\[
 h_0m^2,\qquad m=(r/\delta)(\alpha/v).
\]
Here $m$ is Gaussian squarefree, since $r$ and $\alpha$ are squarefree
and coprime. Its norm satisfies
\begin{equation}\label{eq-murm-quarticpooledlength}
       Nm\ll \frac{(D/q)^2U}{N\delta\,Nv}.
\end{equation}
For fixed $v,\delta,m$, the factor $\alpha/v$ divides $m$ and
determines $r$; the multiplicity is at most a Gaussian divisor count.
Thus it costs an arbitrarily small power of the parameters. Applying
Cauchy's inequality to the divisor expansion, using its divisor-bounded
number of terms, bounds the relevant part of the left side of
\eqref{eq-murm-quarticrationalmean} by
\[
 (aDU)^\epsilon
 \sum_{v,\delta}(Nv\,N\delta)^{-1-6\eta}
 \sum_{Nm\ll(D/q)^2U/(N\delta Nv)}
       \mu(m)^2|\psi_{\beta'}(1+\eta+it,h_0m^2,\ell)|^2.
\]
There are only finitely many primary classes $\beta'$ to consider.
The accepted raw mean bounds the inner sum by
\[
 (aDUT)^\epsilon (Nh_0)^{1/2}
        \frac{(D/q)^2U}{N\delta\,Nv}T^3.
\]
Both remaining ideal sums have exponent $-2-6\eta$ and converge.
Finally \eqref{eq-murm-quarticpooledbasenorm} cancels the factor $q^{-2}$
in the length, leaving $aD^2UT^3$. Summing the fixed-support choices
and the divisors $q\mid\operatorname{rad}(a)$ costs only another
epsilon loss. This proves the lemma. The argument uses the norm range
$D^2U$ explicitly; it does not assign norm $D$ to a rational divisor
of length $D$.
\end{proof}

\begin{theorem}[The prime estimate averaged over rational divisors]
\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticrationalprimes}\ignorespaces
Let $h=i^j\lambda^e a$ be as in Lemma~\ref{lem-murm-quarticrationalmean},
and let $h^*$ be a bounded unit and $\lambda$ multiple of a positive
odd fourth-power-free rational integer, with $hh^*$ an exact fourth
power and the same odd prime support. For $D\geq1/2$, $Y\geq2$,
$|b_d|\leq1$, fixed integer $\ell$ and smooth $W$ of fixed compact
support in $(0,\infty)$,
\begin{align}\label{eq-murm-quarticrationalprimes}
 &\left|\sum_{\substack{D<d\leq2D\\d\ {\rm odd\ squarefree}}}b_d
 \sum_{\substack{\pi\ {\rm primary},\ N\pi\ {\rm rational\ prime}\\
                 \pi\equiv\beta\ (4)}}
 G_4(hd^2,\pi)\omega(\pi)^\ell
                   (\log N\pi)W(N\pi/Y)\right|\nonumber\\
 &\hspace{15mm}\ll_{\ell,W,\epsilon}
    (Y\,Nh\,Nh^*D)^\epsilon
            Y^{3/4}(Nh\,Nh^*)^{1/8}D^{3/2}.
\end{align}
The implied constant depends on the bounded ramification and on
finitely many smooth seminorms. The assertion includes $\ell=0,1$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticrationalprimes:proof}\ignorespaces
For every $d$, the inverse class of $hd^2$ is $h^*d^2$. Apply the exact
hyperbola identity \eqref{eq-murm-asymmetric-hyperbola} with a common
parameter $\tau$. The level cutoffs are
$U_1\asymp\sqrt{\tau Y}$ and $U_2\asymp\sqrt{Y/\tau}$.
On the line $\Rea s=1/2+\eta$, Cauchy's inequality in the pair
$(d,\alpha)$ combines \eqref{eq-murm-quarticrationalmean} with
\[
 \sum_{d\asymp D}\sum_{\alpha}(N\alpha)^{-1-2\eta}
       \ll_\eta D.
\]
The two contour terms are therefore at most
\[
 (\text{parameters})^\epsilon Y^{1/2}D^{3/2}
       (Nh)^{1/4}U_1^{1/2},\qquad
 (\text{parameters})^\epsilon Y^{1/2}D^{3/2}
       (Nh^*)^{1/4}U_2^{1/2}.
\]
The moving cutoffs are separated by the Mellin integral used in the
proof of Theorem~\ref{thm-murm-quartichyperbola}; its rapidly decreasing
coefficients absorb all vertical powers and the finitely many seminorms.
The bounded coefficients $b_d$ do not affect Cauchy's inequality.

The possible zero-angle residue at normalized $s=3/4$ is retained.
The raw level-residue estimate, including the outside level factor,
is bounded by
$(Nh)^{1/8+\epsilon}d^{1/2+\epsilon}
(N\alpha)^{-1+\epsilon}$, or by the expression with $h^*$.
Summing the divisor and level variables gives at most
\[
 (\text{parameters})^\epsilon Y^{3/4}D^{3/2}
            \big((Nh)^{1/8}+(Nh^*)^{1/8}\big).
\]
Choose $\tau=(Nh^*/Nh)^{1/2}$. The contour terms balance to the
right side of \eqref{eq-murm-quarticrationalprimes}, which also absorbs
the residues. If the inverse norm product exceeds $Y^2$, the
elementary absolute bound $O(DY\log Y)$ already suffices.
Degree-two prime ideals, if present before the last restriction, cost
$O(DY^{1/2}\log Y)$ and are absorbed. The finitely small endpoint
ranges are included by enlarging the constant.
\end{proof}

\begin{theorem}[Complete quartic classes after divisor averaging]
\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticpooledcontent}\ignorespaces
Let $\mathcal S$ be any set of positive fourth-power-free integers
at most $X$. In the signed quartic Poisson formula retain all actual
frequencies $n=\pm ak^4$ with $a\in\mathcal S$, all $k\geq1$,
and every squarefree-sieve divisor. Their contribution satisfies
\begin{equation}\label{eq-murm-quarticpooledcontent}
 \frac{|T_{4,\mathcal S}|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}X^{-1/4+\epsilon}
       \sum_{a\in\mathcal S}\operatorname{rad}(a)a^{-1/4}.
\end{equation}
The same estimate holds separately for each signed conductor
collection. In particular, for all fourth-power-free $a\leq A\leq X$,
\[
 \frac{|T_{4,\leq A}|}{Z_{4,X}}
       \ll_{\Phi,h,\epsilon}X^{-1/4+\epsilon}A^{7/4}.
\]
Thus the actual complete classes with $A\leq X^{1/7-\delta}$
have a power saving, without a condition on the $2$-adic valuation
of their content. The larger-content complement remains unestimated.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticpooledcontent:proof}\ignorespaces
First fix odd $a$ and a dyadic block $D<d\leq2D$, starting with
$D=1/2$ so that $d=1$ is included. Write
$a=a_1a_2^2a_3^3$ with pairwise coprime squarefree factors and put
$a^*=a_1^3a_2^2a_3$. Then
$aa^*=\operatorname{rad}(a)^4$.
The exact finite-phase expansion from
Theorem~\ref{thm-murm-quarticgrowingcontent} gives numerators
$hd^2=i^j\lambda^2ad^2$ and their inverse representatives
$h^*d^2=i^{-j}\lambda^2a^*d^2$. Consequently
$(Nh\,Nh^*)^{1/8}\ll\operatorname{rad}(a)$.

One must separate the prime and divisor weights before using
\eqref{eq-murm-quarticrationalprimes}. Set $u=p/X^2$, $v=d/D$ and
$K_0=(XD^2/a)^{1/4}$, which is bounded below by a positive constant.
The full $k$ sum has Fourier profiles of the form
\[
 \widehat f_{u,c}\left(\frac{a k^4}{16uXd^2}\right).
\]
On the fixed compact supports of $u,v$, each fixed mixed derivative
is bounded by a Schwartz function of $k/K_0$. Thus the sum of its
seminorms over all $k$ is $O(K_0)$. This remains true after fixing
the finitely many residue classes of $d$, parities of $k$, and primary
classes. Insert a smooth cutoff in $v$ equal to one on $[1,2]$.
Two-variable Mellin or Fourier inversion now separates $u$ and $v$,
with an integrable, rapidly decreasing seminorm majorant.
The sharp divisor endpoints, the M\"obius weight, finite phases and
imaginary powers of $d$ are bounded coefficients $b_d$.
The prime estimate can therefore be integrated over this separation;
no divisor-dependent prime weight is treated as a fixed one.

At $Y\asymp X^2$, the prime estimate contributes
$O(X^{3/2+\epsilon}\operatorname{rad}(a)D^{3/2})$.

The normalized Poisson factor is $O(X^{-2}D^{-2})$ and the full
frequency seminorm sum is $O(K_0)$. Their product is
\[
 X^{-2}D^{-2}\cdot X^{1/4}D^{1/2}a^{-1/4}
       \cdot X^{3/2+\epsilon}\operatorname{rad}(a)D^{3/2}
 =X^{-1/4+\epsilon}\operatorname{rad}(a)a^{-1/4}.
\]
There are $O(\log X)$ divisor blocks, and all are retained.
The same arbitrary-power Schwartz tail used in
Theorem~\ref{thm-murm-quarticgrowingcontent} justifies the infinite $k$ sum
and removes terms with $p\mid k$ after fourth-power cancellation.
The primes on the support exceed $a$ and $d$ for large $X$.
Even $a$ has only four possible $2$-adic exponents, whose fixed
ramified factors are handled by the same finite phase expansion.
Summing over $a\in\mathcal S$ proves
\eqref{eq-murm-quarticpooledcontent}. Finally
$\operatorname{rad}(a)\leq a$ gives the bound $A^{7/4}$.
At $A=X^{1/7-\delta}$ its exponent is $-7\delta/4+\epsilon$.
These are the actual classes $n=\pm ak^4$, including their entire
frequency tails, rather than the separately defined
$n=\pm ad^2k^4$ sector.
\end{proof}

\begin{theorem}[Averaging the square-content factor]
\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticsquarecontent}\ignorespaces
Fix a positive fourth-power-free integer $a_0$ and let $B\geq1$ satisfy
$a_0B^2\leq X$. Retain all actual frequencies
$n=\pm a_0b^2k^4$, where $b\leq B$ is positive and squarefree,
$(b,a_0)=1$, and $k\geq1$, with every sieve divisor. In either signed
conductor collection, and in their combination, the normalized
contribution satisfies
\[
 \frac{|T_{4,a_0,\leq B}^{\rm sq}|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}
       X^{-1/4+\epsilon}\operatorname{rad}(a_0)a_0^{-1/4}B.
\]
In particular the complete pure-square-content classes $a=b^2\leq A$
have contribution $O(X^{-1/4+\epsilon}A^{1/2})$ and a power saving
for $A\leq X^{1/2-\delta}$. All fourth-power companions are included.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticsquarecontent:proof}\ignorespaces
Separate the finitely many factors at $2$ and first take odd $a_0,b,d$.
Work on dyadic blocks $b\asymp B_0$, $d\asymp D_0$. Put
$g=(b,d)$, $b=gb_0$, $d=gd_0$ and $r=b_0d_0$.
Because $b,d$ are squarefree, $r$ is squarefree and
\[
       r\asymp B_0D_0/g^2,\qquad b^2d^2=g^4r^2.
\]
At every prime in the physical support, $p\asymp X^2$ and $p\nmid g$.
The factor $g^4$ may therefore be removed from the prime numerator,
leaving $i^j\lambda^e a_0r^2$. This is a prime-level equality, not
an equality of full series with unrelated omitted support.
For fixed $g,r$, the number of possible pairs $(b_0,d_0)$ is at most
a divisor count of $r$. Thus the resulting outer coefficient is bounded
by $r^\epsilon$, with all coprimality restrictions, finite phases,
M\"obius weights and sharp endpoints retained.

The complete $k$-seminorm scale on these blocks is
\[
       K_0=\left(\frac{XD_0^2}{a_0B_0^2}\right)^{1/4},
\]
which is bounded below by a positive constant. As in the preceding
proof, separate the prime variable $u=p/X^2$ from $b/B_0,d/D_0$
by smooth Mellin or Fourier inversion before grouping by $r$.
Every fixed mixed seminorm, summed over all $k$, is $O(K_0)$.
The separated bounded coefficients acquire only the divisor multiplicity
just noted. Theorem~\ref{thm-murm-quarticrationalprimes}, with the fixed
numerator $a_0$ and its minimal inverse, gives for each $g$ the prime
bound
\[
       X^{3/2+\epsilon}\operatorname{rad}(a_0)
                   (B_0D_0/g^2)^{3/2}.
\]
A bounded number of dyadic intervals covers the range of $r$; the
possible smallest interval contains only bounded integers.

Multiply by the normalized Poisson factor $X^{-2}D_0^{-2}$ and by
$K_0$. The result for each $g$ is
\[
       X^{-1/4+\epsilon}\operatorname{rad}(a_0)
                    a_0^{-1/4}B_0g^{-3}.
\]
The sum over $g$ converges, the divisor blocks cost $O(\log X)$,
and summing the $b$ blocks costs $O(B)$. This proves the bound.
If $b$ is even, its single factor $2$ changes only the bounded ramified
numerator; if $a_0$ is even, coprimality forces $b$ odd. These are
the finite cases already present in the exact phase expansion.
The same uniform Schwartz tail as before justifies all $k$ and removes
every $p\mid k$ term. Taking $a_0=1$ and $B=\sqrt A$ gives the
pure-square assertion, with exponent $-\delta/2+\epsilon$ at the
stated endpoint.
\end{proof}

For the mixed contents $a=a_1a_2^2a_3^3\leq X$ with pairwise coprime
squarefree $a_j\leq A_j$, the last theorem gives
\[
 \frac{|T|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}
       X^{-1/4+\epsilon}A_1^{7/4}A_2A_3^{5/4}.
\]
Indeed take $a_0=a_1a_3^3$, sum $b=a_2$ only up to the smaller of
$A_2$ and $\sqrt{X/a_0}$, and then sum
$a_1^{3/4}a_3^{1/4}$. This removes additional repeated-content
classes, while the generic large squarefree-content remainder is unchanged.

\subsection{Inverting numerator classes in the prime estimate}
The zero angular mode can also be retained in the prime decomposition
of Theorem~\ref{thm-murm-uniformquarticnumerators}. This gives a useful
alternative to the symmetric inverse-numerator hyperbola bound.

\begin{theorem}[The uniform zero-angle prime estimate]
\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticzeroanglevaughan}\ignorespaces
Fix a primary class $\beta$ modulo $4$ and
$W\in C_c^\infty((0,\infty))$. For every nonzero
$\nu\in\Z[i]$, put $R=N\nu$. Then
\[
 \sum_{\substack{\pi\equiv\beta\ (4)\\N\pi\ {\rm rational\ prime}}}
       G_4(\nu,\pi)(\log N\pi)W(N\pi/Y)
 \ll_{W,\epsilon}(RY)^\epsilon
          \left(Y^{5/6}+Y^{3/4}R^{1/8}\right).
\]
The constant uses only finitely many smooth seminorms of $W$ on a
fixed compact support. In particular the zero angular pole is included
in this bound.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticzeroanglevaughan:proof}\ignorespaces
Use the same original-support omission and fourth-power reduction as
in Theorem~\ref{thm-murm-uniformquarticnumerators}. Lemma~\ref{lem-murm-quarticzeroangle}
supplies its level mean at angular index zero. The only additional
term in the Type I contour shift is the residue at normalized $s=3/4$.

For a squarefree level $\alpha$ coprime to the original support,
the normalized level identity has divisor coefficient $N(d)^{1-3s}$.
Its residue is bounded by
\[
 \sum_{d\mid\alpha}N(d)^{-5/4}
       |\rho_{\beta'}(\nu(\alpha/d)^2)|
 \ll (R N\alpha)^\epsilon R^{1/8}N\alpha^{-1/4}
               \sum_{d\mid\alpha}N(d)^{-1}.
\]
Here \eqref{eq-murm-quartic-residue-square-uniform} includes shared
numerator primes. The outside Mellin factor $N\alpha^{-s}$ contributes
$N\alpha^{-3/4}$, so the complete level residue is
$O((R N\alpha)^\epsilon R^{1/8}N\alpha^{-1})$.
The sum over $N\alpha\leq u$, including the logarithmic divisor
coefficients of the prime decomposition, costs only an arbitrarily
small power. The local omission inverses are bounded at $s=3/4$,
have total coefficient loss $R^\epsilon$, and introduce no numerator
norm larger than the original $R$. Thus the full Type I bound is
\[
 \mathrm I\ll (RY)^\epsilon
       \left(Y^{1/2}R^{1/4}u^{1/2}+Y^{3/4}R^{1/8}\right).
\]
The Type II argument is unchanged:
\[
 \mathrm {II}\ll (RY)^\epsilon
                    \left(Y^{1/2}u+Yu^{-1/2}\right).
\]
For $R\leq Y^2$ take
$u=\min(Y^{1/3},Y^{1/2}R^{-1/4})$.
If $R\leq Y^{2/3}$, all terms, including the residue, are at most
$Y^{5/6}$; otherwise they are at most $Y^{3/4}R^{1/8}$.
For $R>Y^2$ the absolute prime bound suffices. Ramified numerator
exponents are reduced modulo four before the fixed cusp estimates
are used. Degree-two Gaussian primes cost only $O(Y^{1/2}\log Y)$.
The same Mellin decay as before gives the declared seminorm uniformity.
\end{proof}

\begin{theorem}[A bound using the smaller inverse class]
\leavevmode\clubpenalty=10000\relax\label{thm-murm-quarticinversevaughancontent}\ignorespaces
Under the hypotheses of Theorem~\ref{thm-murm-signedquarticshort}, let
$\mathcal S$ be any set of positive fourth-power-free integers at most
$X$. For $a=a_1a_2^2a_3^3$, where the $a_j$ are pairwise coprime and
squarefree, put $a^*=a_1^3a_2^2a_3$. Retain every actual frequency
$n=\pm ak^4$ with $a\in\mathcal S$, $k\geq1$, and every sieve
divisor. Its normalized contribution satisfies
\[
 \frac{|T_{4,\mathcal S}|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon
 \sum_{a\in\mathcal S}\left[
       X^{-1/12}a^{-1/4}
       +X^{-1/4}\min\left\{1,(a^*/a)^{1/4}\right\}\right].
\]
This holds in each signed conductor collection with its own
denominator and in their combination. All fourth-power companions,
both parities, and the full frequency tails are included.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-murm-quarticinversevaughancontent:proof}\ignorespaces
The exact finite-phase expansion used in
Theorem~\ref{thm-murm-quarticgrowingcontent} gives finitely many angle-one
prime sums, or their conjugates, with
\[
 \nu=i^j\lambda^2ad^2,\qquad
 \nu^*=i^{-j}\lambda^2a^*d^2.
\]
Their product is $(\lambda\operatorname{rad}(a)d)^4$.
At a prime outside their common support, \eqref{eq-murm-inverse-gauss-hyperbola}
with $\ell=1$ reads
\[
        -A_{\nu,1}(\pi)=\overline{A_{\nu^*,0}(\pi)}.
\]
Thus Theorem~\ref{thm-murm-quarticzeroanglevaughan} estimates the identical
prime sum through its inverse numerator. The fixed primary classes
and all finite root-number and parity coefficients remain those of
the original phase expansion. Complex conjugation preserves the
required weight seminorms.

Combining the original and inverse estimates at $Y\asymp X^2$ gives
\[
 X^\epsilon\left(X^{5/3}
      +X^{3/2}\min(a,a^*)^{1/4}d^{1/2}\right).
\]
The frequency weight still has the original scale
$K=(Xd^2/a)^{1/4}$, not an inverse-content scale.
Its complete $k$-seminorm sum is $O(K)$, including both parities.
Multiplication by the normalized Poisson factor $X^{-2}d^{-2}$
therefore gives
\[
 X^\epsilon\left[
 X^{-1/12}a^{-1/4}d^{-3/2}
 +X^{-1/4}\min\{1,(a^*/a)^{1/4}\}d^{-1}\right].
\]
The first divisor sum converges; the second is harmonic up to
$\sqrt{2X}$ and is absorbed in $X^\epsilon$. Every original sieve
divisor is retained. Since $a\leq X$ and $a^*\leq X^3$, all
numerator losses are absorbed by choosing the input epsilon smaller.
The all-$R$ estimate above also covers an inverse norm exceeding $Y^2$.

The odd prime support of the two representatives is the same, and it
is still omitted when fourth-power reduction erases an exponent.
Even $a$ has only four possible $2$-adic exponents; their bounded
ramified reductions preserve the same estimates. The previously
established arbitrary-power Schwartz tail justifies all $k$ and
removes the terms with $p\mid k$ after fourth-power cancellation.
Finally sum over $a\in\mathcal S$.
\end{proof}

\begin{corollary}[Complete pure-cube contents]
\leavevmode\clubpenalty=10000\relax\label{cor-murm-quarticpurecubecontent}\ignorespaces
In the preceding theorem retain the contents $a=b^3\leq A\leq X$,
where $b$ is positive and squarefree. Then
\[
 \frac{|T_{4,\leq A}^{\rm cube}|}{Z_{4,X}}
 \ll_{\Phi,h,\epsilon}X^\epsilon
       \left(X^{-1/12}A^{1/12}+X^{-1/4}A^{1/6}\right).
\]
In particular the complete pure-cube-content classes through
$A\leq X^{1-\delta}$ have a power saving, with every sieve divisor
and every fourth-power companion retained.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-quarticpurecubecontent:proof}\ignorespaces
For $a=b^3$ one has $a^*=b$. The two content weights are
$b^{-3/4}$ and $b^{-1/2}$. Their sums through $A^{1/3}$ are
$O(A^{1/12})$ and $O(A^{1/6})$, respectively, even without the
squarefree restriction. At $A=X^{1-\delta}$ the exponents are
$-\delta/12$ and $-1/12-\delta/6$, before the epsilon loss.
This improves the earlier $X^{3/4-\delta}$ pure-cube range; the
generic large squarefree-content complement is not estimated here.
\end{proof}

\subsection{Content cutoffs depending on the sieve divisor}
The preceding complete-class bounds retain more information before the
last sum over sieve divisors. Two consequences make this dependence
explicit. Their proofs use the already established periodic kernels and
prime estimates.

\begin{corollary}[An adaptive periodic cutoff]
\leavevmode\clubpenalty=10000\relax\label{cor-murm-adaptivecontent}\ignorespaces
Fix $\delta,B>0$. For each original sieve divisor
$d\leq C_\Phi\sqrt X$, choose any collection $\mathcal A_d$ of allowed
positive contents satisfying
\[
 a\leq X^{1-\delta}d^2.
\]
The collection may depend on $X,d$, but is independent of the prime and
the companion $k$. In the cubic formula of
Theorem~\ref{thm-murm-cubicsmallcontent}, let the contents be cube-free and
retain all $n=\pm ak^3$ with $a\in\mathcal A_d$, $k\geq1$.
Their normalized contribution is $O_{\Phi,h,\delta,B}(X^{-B})$.
The same conclusion holds in the signed quartic formula of
Theorem~\ref{thm-murm-quarticvaltwo} for fourth-power-free contents with
$v_2(a)=2$ and all $n=\pm ak^4$.
The cubic assertion holds for each opposite residue pair, each
common-conductor collection and their sum; the quartic assertion holds
separately for $c=32,64$ and their sum. Every original sieve divisor and
every companion $k$ is retained. Both assertions are unconditional.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-adaptivecontent:proof}\ignorespaces
Write $j=3$ or $4$. For fixed $a,d,p$, the proofs of the cited theorems
give a mean-zero periodic sum against a uniformly Schwartz function at
scale
\[
 K=(Xd^2/a)^{1/j}\geq X^{\delta/j}.
\]
The cubic periodic factor is $\chi_3(k)$; the quartic conductor-$64$
factor is a bounded multiple of $(-1)^k$, and the conductor-$32$
kernel vanishes. These calculations do not require $a\leq X$:
the remaining dependence on $a$ is a bounded character factor, a finite
residue class and the scale $K$. Periodic Poisson summation therefore
gives $O_L(K^{-L})$ for every $L>0$.

The normalized Poisson factor and the total logarithmic prime weight
leave $d^{-2}$. Since $\#\mathcal A_d\leq X^{1-\delta}d^2$, the sum
of absolute bounds is
\[
 \sum_{d\leq C_\Phi\sqrt X}d^{-2}
       \sum_{a\in\mathcal A_d}K^{-L}
 \ll_{\Phi,L}X^{3/2-\delta-L\delta/j}.
\]
This uses the finite divisor range: after the enlarged cutoff the
divisor count is $O(\sqrt X)$. Choosing $L$ sufficiently large proves
the required saving for the complete periodic sums.

They include terms with $p\mid k$. Uniformly in the enlarged range,
$K\ll X^{2/j}$ and $p\gg X^2$, so the added terms are
$O_M(X^{-(2-2/j)M})$ for every $M$. The same weighted count of
contents and divisors is $O(X^{3/2-\delta})$; increasing $M$ removes
these terms with the required saving. Moreover
$a\leq C_\Phi^2X^{2-\delta}<p$ and $d<p$ for sufficiently large $X$,
so no further prime-divisibility case occurs. Fixed initial values of
$X$ are absorbed by the constant. Empty collections contribute zero.
The power-free condition makes each representation unique within its
original divisor summand. No cancellation between different contents,
divisors or primes has been used.
\end{proof}

\begin{corollary}[Quartic content in a divisor band]
\leavevmode\clubpenalty=10000\relax\label{cor-murm-quarticdivisorband}\ignorespaces
Under the hypotheses of Theorem~\ref{thm-murm-quarticgrowingcontent}, restrict
the original divisors to $D\leq d<2D$, where
$1\leq D\leq C_\Phi\sqrt X$, and retain all $n=\pm ak^4$ with
$a\in\mathcal S\subseteq[1,A]$, $a$ fourth-power free,
$1\leq A\leq X$, and $k\geq1$. The set $\mathcal S$ is independent
of $p,k,d$ within the band. With the original denominator, the normalized
contribution is at most
\[
 \ll_{\Phi,h,\epsilon}X^\epsilon
 \left(X^{-1/12}D^{-1/2}\sum_{a\in\mathcal S}a^{-1/4}
                  +X^{-1/4}\#\mathcal S\right).
\]
In particular, taking every fourth-power-free $a\leq A$ gives
$O_{\Phi,h,\epsilon}(X^\epsilon
 [X^{-1/12}A^{3/4}D^{-1/2}+X^{-1/4}A])$.
This holds for each signed conductor collection and for their sum.
For each disjoint dyadic divisor band, the cutoff
\[
 A_D=X^{-\delta}\min\{X^{1/4},X^{1/9}D^{2/3}\}
\]
therefore gives total normalized contribution
$O_{\Phi,h,\delta,\epsilon}(X^{-3\delta/4+\epsilon})$ after summing
all bands, with a band empty if $A_D<1$.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-murm-quarticdivisorband:proof}\ignorespaces
Retain the divisor dependence in the proof of
Theorem~\ref{thm-murm-quarticgrowingcontent}. At $Y=X^2$, the prime bound
for the effective numerator of norm $O(a^2d^4)$ is
\[
 X^\epsilon\left(X^{5/3}+X^{3/2}a^{1/4}d^{1/2}\right).
\]
The full companion sum has smooth seminorms
$O(K)$, where $K=(Xd^2/a)^{1/4}\geq1$, and the normalized Poisson
factor is $O(X^{-2}d^{-2})$. Thus each $a,d$ contributes at most
\[
 X^\epsilon\left(X^{-1/12}a^{-1/4}d^{-3/2}
                         +X^{-1/4}d^{-1}\right).
\]
All finite residue factors, bounded ramified companions and omitted
$p\mid k$ tails are exactly those treated in the cited proof.
The norm range $O(X^4)$ is covered by changing the fixed prime-scale
constant, and in the stated saving range it is strictly smaller.
Summing $d^{-3/2}$ and $d^{-1}$ over one band gives
$O(D^{-1/2})$ and $O(1)$, respectively. Sum next over $\mathcal S$.
For the full prefix, $\sum_{a\leq A}a^{-1/4}\ll A^{3/4}$.
At $A=A_D$ the two terms are at most
$X^{-3\delta/4+\epsilon}$ and $X^{-\delta+\epsilon}$.
There are $O(\log X)$ bands, whose logarithm is absorbed in
$X^\epsilon$.
\end{proof}

These consequences specify larger controlled content sets at growing
sieve divisors. They do not improve the transition for $d=1$ or estimate
the whole remaining coupled prime and frequency sum.

\section{A finite rank-conditioned trace difference}
The same twists provide a finite comparison with the rank-conditioned experiment of He, Lee, Oliver and Pozdnyakov. We specify the bins and weights because changing them changes the numerical value.

Let $\mathcal C$ consist of every squarefree signed integer $D$ with $700\leq|D|\leq1400$ and $w(E_D)=+1$. It has $425$ elements. Use the $63$ half-open bins in $p/N(E_D)$ with edges $2^{-9+j/6}$, $0\leq j\leq63$, and include split good primes $p\equiv1\pmod4$ without logarithmic weights. Write $G_r$ for the curves in this cohort of algebraic rank $r$. The arithmetic rank certificates and the independent prime recount described below establish a finite statement with these exact conventions.

Let $S_{D,j}$ and $C_{D,j}$ be the trace sum and split-prime count. For a rank group $G_r$ and a set $I$ of adjacent bins put
\[
 A_r(I)=\frac{\sum_{D\in G_r}\sum_{j\in I}S_{D,j}}
 {\sum_{D\in G_r}\sum_{j\in I}C_{D,j}},\qquad
 \Delta(I)=A_2(I)-A_0(I).
\]
For the descriptive variance used to weight octaves, write $S_D(I)=\sum_{j\in I}S_{D,j}$, $C_D(I)=\sum_{j\in I}C_{D,j}$ and
\[
 V_r(I)=\frac{\sum_{D\in G_r}(S_D(I)-A_r(I)C_D(I))^2}
 {(\sum_{D\in G_r}C_D(I))^2}.
\]
The inverse-variance mean uses weights $(V_2(I)+V_0(I))^{-1}$ on the ten full six-bin octaves and the final three-bin half-octave. Denote this weighted mean of $\Delta(I)$ by $\Delta_{\rm fin}$.

\begin{proposition}[The finite rank difference]\leavevmode\clubpenalty=10000\relax\label{prop-murm-finiterank}\ignorespaces
The cohort $\mathcal C$ is the disjoint union of $293$ rank-zero curves and $132$ rank-two curves. With the specified prime bins and descriptive variance weights,
\[
 -5.364179987410<\Delta_{\rm fin}<-5.364179987409.
\]
In particular the weighted mean of the differences of unweighted trace averages rounds to $-5.4$ to one decimal place. This is an unconditional finite computation; it asserts no constant limiting rank difference.
\end{proposition} \sourcecredit{The inputs are Theorem~\ref{thm-selmer-bounded-censuses} and Table~\ref{tab-selmer-quartic132}; \citet[Theorem A]{murm-BCDT}; \citet[Theorem 1, printed p.~4; its assembly on pp.~4--5]{murm-Kolyvagin1990}; \citet[Section 1.2, printed pp.~5--6]{murm-KS}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-finiterank:proof}\ignorespaces
The exact cohort is the signed squarefree $D$ with
$700\le |D|\le1400$ and root number $+1$ for
$E_D:y^2=x^3-Dx$. Direct integer enumeration gives 852
squarefree parameters. The residue rule
\[
 w(E_D)=\operatorname{sgn}(-D)\varepsilon_2(D),\qquad
 \varepsilon_2(D)=-1\ \Longleftrightarrow\
 D\bmod16\in\{1,3,11,13\},
\]
selects 425. A PARI/GP 2.19.1 local-root-number computation agrees on every selected parameter. The 132 printed pairs from
Theorem~\ref{thm-selmer-bounded-censuses} and Table~\ref{tab-selmer-quartic132} give 264 rational points; exact square
roots of $x^3-Dx$, point equations and infinite order were checked.
For each printed abscissa $x$ one may take the positive square
root of $x^3-Dx$. Sign changes do not affect independence.

A direct, uncached \texttt{ellrank(E,0,points)} call gives equal
algebraic lower and upper bounds on 420 curves: 288 have rank zero
and all 132 marked pairs have rank two. The other five give bounds
$[0,2]$ and have parameters
$-1337,-1217,-1201,-1097,1043$. The calculation with
PARI/GP~2.17.2 gives the same partition by rank bounds and the
same root numbers and conductors. For these five we
prove $L(E_D,1)>0$ as follows.

Let $N$ be the exactly recomputed conductor,
$c=2\pi/\sqrt N$, $q=e^{-c}$ and
$M=7(\lfloor\sqrt N\rfloor+1)$. Modularity \cite[Theorem A]{murm-BCDT} and root number $+1$
give the split Mellin identity
\[
 L(E_D,1)=2\sum_{n\ge1}\frac{a_n}{n}q^n.
\]
Exact PARI point counts and Euler recurrences supply all $a_n$
through $M$. Hasse's bound gives $|a_n|\le d(n)\sqrt n\le2n$,
so the absolute omitted tail is at most
$4q^{M+1}/(1-q)$. The computation verifies $cM>40$ by rational
intervals. The exact inequality
$\sum_{k=0}^{100}40^k/k!>2^{57}$ proves
$e^{-40}<2^{-57}$, and hence the explicit rational tail bound
$4/(2^{57}(1-q))$.

In detail, put $R=2^{192}$. Bound $\arctan(1/t)$ for
$t=5,239$ by its first $60$ and $61$ terms. For $2\pi$ take
$32\arctan(1/5)-8\arctan(1/239)$, rounding the endpoints
outwards to multiples of $1/R$. Divide by the opposite
endpoints of
$[\lfloor R\sqrt N\rfloor,\lfloor R\sqrt N\rfloor+1]/R$
to bound $c$. Since $0<c<1$, the Taylor polynomials of degrees
$19$ and $20$ for $e^{-t}$, at the upper and lower bounds on
$c$ respectively, enclose $q$. Round outwards again on this grid.
Starting at zero and taking $n=M,\ldots,1$, replace the current
interval $I$ by $q(I+2a_n/n)$, rounding both the rational
coefficient and the product outwards. For the tail use the
upper bound on $q$ and round the error upwards. The resulting
enclosures, widened to decimal endpoints, are
\[
\begin{array}{r@{\quad}r@{\quad}r@{\quad}c}
 D&N&M& L(E_D,1)\\ \hline
 -1337&114404416&74879 &[9.81170198935,9.81170198936]\\
 -1217& 94789696&68159 &[5.02255337257,5.02255337258]\\
 -1201& 92313664&67263 &[5.03919835090,5.03919835091]\\
 -1097& 77018176&61439 &[5.15460686919,5.15460686920]\\
  1043& 69622336&58415 &[14.76458081999,14.76458082000].
\end{array}
\]
All lower endpoints are strictly positive. Kolyvagin's assembled theorem for modular elliptic curves
\cite[Theorem 1, printed p.~4; its assembly on pp.~4--5]{murm-Kolyvagin1990},
also stated in \cite[Section 1.2, printed pp.~5--6]{murm-KS}, therefore gives algebraic rank zero for these five. This is the only analytic-to-algebraic input in the rank computation.
Consequently the entire cohort has 293 curves of rank zero and
132 of rank two. This rank calculation supplies exactly the partition required below. The additional leading-value and primary-group assertions of the companion Selmer chapter have separate proofs and records.

We independently enumerate the split primes and compute the trace sums. For each conductor $N$ and bin edge $j$, the lower integer endpoint is the least $k$ satisfying
\[
 k^6 2^{\max(54-j,0)}\geq N^6 2^{\max(j-54,0)}.
\]
The inequality and its strict failure at $k-1$ are verified with integers. These $27200$ checks determine every bin without an approximate boundary. An exact prime sieve through $353784914$ and the unique representation $p=a^2+b^2$ with $a>0$ odd and $b>0$ even enumerate every needed split prime once. Change the sign of $a$ when needed to make $\pi=a+bi$ primary.

The quartic character is computed by rational-denominator reciprocity. Write $D=2^e n$, with $e\in\{0,1\}$ and signed odd $n$. Then
\[
 \symb D\pi4=i^{-eb/2}
 (-1)^{(b/2)\boldsymbol1_{n\equiv3\ (4)}}
 \prod_{\ell\mid n}\symb\pi\ell4.
\]
Indeed $\chi_{-4}(n)n$ is primary and its interchange sign is trivial; the two displayed factors are the supplements for $2$ and $-1$. At inert $\ell$, the local symbol is the Euler power in $\F_{\ell^2}$. At split $\ell$, choose $j_\ell^2=-1$ and identify $j_\ell$ with $i$ on the fourth roots of unity. The local symbol is the quotient of the phases of
$(a+bj_\ell)^{(\ell-1)/4}$ and $(a-bj_\ell)^{(\ell-1)/4}$.
This supplies exact finite tables. The trace is
$2\Rea(\overline{\symb D\pi4}\pi)$.

For a second computation one can dispense with the table of
symbols at primes dividing $D$. In $\F_p$, $i$ reduces modulo
$\pi=a+bi$ to $j=-a/b$. Raise $D$ directly to $(p-1)/4$.
The four residues $1,j,-1,-j$ give respectively the four traces
$2a,2b,-2a,-2b$ by \eqref{eq-murm-qtrace}. Every prime in
a bin is good, since $p\ge N/512\ge D^2/16>|D|>2$.

The complete recount accumulates $2038119717$ curve--prime contributions. The result contains $53550$ integer trace sums and prime counts. The sign convention is fixed by the small point counts in the introduction.

Finally all means, variances and reciprocal variance weights are evaluated as exact rational numbers. Integer cross-multiplication puts the resulting fraction strictly between the displayed decimal endpoints. Both endpoints lie in $(-5.45,-5.35)$, proving the one-decimal rounding. The interval, conductor formula and rank partition specify all the inputs to this enumeration.
\end{proof}

Other natural aggregations give:
\[
\begin{array}{l|r}
\text{aggregation}&\text{rank-two minus rank-zero mean}\\\hline
\text{pooled primes, inverse-variance octave weights}&-5.3641799874\\
\text{pooled primes, equal weights on the 63 bins}&-5.3743756722\\
\text{equal curve weights, equal weights on the 63 bins}&-5.3482329618\\
\text{pooled primes, equal weights on the 11 octave groups}&-5.2227729040
\end{array}
\]
The first statistic reproduces $-5.4$ to one decimal place. The table also specifies the dependence on the averaging measure. With pooled primes and equal fine-bin weights, the first $30$ bins give $-6.0745159006$ and the final $33$ give $-4.7378845555$. These finite comparisons do not assert a constant limiting difference. The Birch--Swinnerton-Dyer conjecture supplies a central order of vanishing; deriving a conductor-scale, rank-conditioned prime average additionally requires an explicit-formula analysis of the other zeros and the chosen weights.

\section{The complementary prime sum}
The root-number-weighted directional limit and the algebraic-rank-conditioned
finite statistic use different measures. We record the exact remaining
question for the former.

\begin{question}[Full prime average]\leavevmode\clubpenalty=10000\relax\label{q-murm-complement}\ignorespaces
Use the twists and smooth weights of Theorem~\ref{thm-murm-growingcutoff},
fix an exponent $\delta>0$ allowed by
Theorem~\ref{thm-murm-powercutoff}, and write $L^{\mathrm{all}}_{a,r,X}$
for the same weighted trace numerator with every split good prime included.
Does
\[
 R_{a,r,X}(\Phi,h):=
 \frac{L^{\mathrm{all}}_{a,r,X}
       -L^{\leq X^\delta}_{a,r,X}}{Z_{a,r,X}}
 \longrightarrow0
 \qquad (X\longrightarrow\infty)
\]
hold for every permitted $\Phi,h$ and twist class?
\end{question}

\begin{proposition}[Exact remaining estimate]\leavevmode\clubpenalty=10000\relax\label{prop-murm-complement-equivalence}\ignorespaces
For each fixed test pair in Question~\ref{q-murm-complement}, the asserted
vanishing is equivalent to
\[
 \frac{L^{\mathrm{all}}_{a,r,X}}{Z_{a,r,X}}
 \longrightarrow\frac{\mathcal D_a(h)}{\int h}.
\]
For a fixed $\eta>0$, a bound
$R_{a,r,X}=O(X^{-\eta})$ implies an error
$O(X^{-\min\{\eta,\epsilon\}})$ in this full-prime formula, where
$\epsilon$ is an exponent in Theorem~\ref{thm-murm-powercutoff}.
Conversely an error $O(X^{-\eta})$ in the full-prime formula implies
the same bound $O(X^{-\min\{\eta,\epsilon\}})$ for the complement.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-murm-complement-equivalence:proof}\ignorespaces
Both numerators use the same denominator, which is nonzero for sufficiently
large $X$ by its already proved nonzero main term. The disjoint union
of the selected set and its complement gives the identity
\[
 \frac{L^{\mathrm{all}}_{a,r,X}}{Z_{a,r,X}}
 -\frac{\mathcal D_a(h)}{\int h}
 =
 R_{a,r,X}+
 \left(\frac{L^{\leq X^\delta}_{a,r,X}}{Z_{a,r,X}}
       -\frac{\mathcal D_a(h)}{\int h}\right).
\]
The parenthesized term is $O(X^{-\epsilon})$ by
Theorem~\ref{thm-murm-powercutoff}. Subtract it for the reverse
implication; the triangle inequality proves both rate assertions.
\end{proof}

Equation~\eqref{eq-murm-remainder} identifies the complementary numerator
as a signed character sum. Poisson summation in the rational twist parameter
then gives the exact finite kernels in
Proposition~\ref{prop-murm-poissongauss} and
Lemma~\ref{lem-murm-cubicfinitekernel}. The subsequent theorems control the
specified short frequencies, complete power classes, and content sets.
Their ranges leave frequencies of size $Xd^2$ with large power-free content. Castillo, de Faveri and Dunn
\cite[Theorem~1.2, p.~2]{murm-CFD} obtain a positive proportion
of nonvanishing central values among squarefree Gaussian parameters
in a prescribed residue class. Restriction to rational integers
selects a set of density zero among those parameters. The lower
bounds of de Faveri, Dunn and Hoffstein
\cite[Theorems~1.1 and~1.2, p.~3]{murm-FDH} concern the norms
of the cubic and quartic large sieves. They allow the coefficients
to vary, whereas the signed sum here has fixed coefficients.
The squarefree-level theorem of \cite{murm-Zubrilina} and the
all-integer-coefficient average of \cite{murm-SS} also concern
different parameter sets. Question~\ref{q-murm-complement}
remains open.
Cowan's explicit-formula Heuristic 2.2 \cite{murm-Cowan} supplies related
motivation, while his conductor-scale analysis \cite[Section 5.4]{murm-CowanRatios}
retains a ratios conjecture. Those statements do not by themselves settle
this exact complementary sum. A rank-conditioned asymptotic for the finite
experiment is a further question, with its own central and noncentral
zero terms.

\section*{Verification}

Computations from the definitions checked the elementary quartic and
cubic traces, the local root and conductor formulas, the exact local
quartic Gauss sums, their squarefree phases and their inverse-numerator
identity. A prime enumeration covered all $2\,038\,119\,717$
curve--prime pairs in the finite experiment and matched all $53\,550$
integer table entries. The Euler powers and reciprocity tables give the same
integer sums for every bin. The two supplements in the rational
reciprocity formula matter. Omitting both changes the trace on
$1\,010\,005\,944$ pairs, counted by the condition
\[
  \left(-e+2\boldsymbol1_{n\equiv3\ (4)}\right)b/2
                \not\equiv0\pmod4.
\]
Here $a$ and $b$ have opposite parity and are nonzero, so the four
possible traces are distinct.
The rank
calculation and rational interval bounds are described in the proof above.
These finite checks support their stated finite scopes; the limiting
statements use the displayed proofs. The proof with power cutoff uses Hu's zero-free
theorem as an external input.

\providecommand{\OggQ}{\mathbb Q}
\providecommand{\OggZ}{\mathbb Z}
\providecommand{\OggR}{\mathbb R}
\providecommand{\OggC}{\mathbb C}
\providecommand{\OggA}{\mathbb A}
\providecommand{\OggF}{\mathbf F}
\providecommand{\OggJ}{\operatorname{Jac}}
\providecommand{\OggJac}{\operatorname{Jac}}
\providecommand{\OggSha}{\operatorname{Sha}}
\providecommand{\OggSh}{\OggSha}
\providecommand{\OggSel}{\operatorname{Sel}}
\providecommand{\OggGal}{\operatorname{Gal}}
\providecommand{\OggPic}{\operatorname{Pic}}

\chapter[Fricke spheres and arithmetic twists]{Fricke spheres, CM values, and arithmetic of twists}
\label{ch:ogg}
\begin{readerhead}
\rhitem{The question.}
The chapter concerns the fifteen primes \(p\) of Ogg's list for which the quotient of
the modular curve \(X_0(p)\) by its Fricke involution is a projective line. Then \(X_0(p)\) is a double cover
\(y^2=F_p(t)\) of that line, and each squarefree \(d\) gives a twist \(dy^2=F_p(t)\). The chapter asks which
values of \(t\) are rational, which twists have rational points, and what the Mordell--Weil and
Tate--Shafarevich groups of the Jacobians of the twists are. Some curves have points over every
completion of \(\mathbb Q\) and none over \(\mathbb Q\).
Another curve, at level \(71\), has no point even over
\(\mathbb Q_3\). Yet the obstruction of cote~57
\cite[scans~142, 144--145]{IIIBPicard57} vanishes for every
finite \'etale marking
(Example~\tref{ex-ogg-p71-jacobian-local}).
For many of the Jacobians \(J\) we compute
\(H^1(G_{\mathbb Q},T_\ell J)\), which classifies sections
up to geometric conjugacy after passage to the abelian
pro-\(\ell\) geometric quotient
(Theorem~\tref{thm-ogg-gl2-absolute-kummer} and its corollaries).

\rhitem{What it proves.}
Equations for the fifteen covers (Theorem~\tref{thm-ogg-covers}); the complete list of the \(121\) rational
values of \(t\) at points with complex multiplication, all of them integers (Theorem~\tref{thm-ogg-cm}), and the
prime factorization of all \(505\) differences of two such values at the same level, by a formula of
Gross--Zagier type (Theorems~\tref{thm-ogg-cm-differences-main} and~\tref{thm-ogg-fricke-factorization}). At
level \(17\), for every nontrivial fundamental discriminant \(D\) with \(|D|\le2000\): \(122\) twists have infinitely many
rational points, \(1039\) have a local obstruction, and \(57\) are nonzero elements of order two of
Tate--Shafarevich groups (Theorem~\tref{thm-ogg-17-all}). At levels \(11\), \(17\) and \(19\) the ranks of all
\(3654\) nontrivial twists with \(|d|\le2000\) are proved, with generators (Theorem~\tref{thm-ogg-elliptic-census}). For the
seven levels of genus at least two and \(|D|\le500\): of \(2142\) nontrivial twists, \(2080\) have no rational point and
\(62\) have one; twenty Jacobians of genus two have rank four and five Jacobians have rank six
(Theorem~\tref{thm-ogg-combined-ranks}). At level \(71\), four plane quartics are found whose Jacobians are the
two factors of dimension three of \(J_0(71)\) (Theorem~\tref{thm-ogg-level-71-polarized-curves}). The last part
compares the traces of the Hauptmodul with the congruences of O'Nan moonshine and shows that the comparison holds
only after a correction (Theorem~\tref{thm-ogg-uniform-monster-comparison},
Proposition~\tref{prop-ogg-raw-monster-counterexamples}).

\rhitem{What it rests on.}
Ogg's classification \cite{OggOgg}; the coordinates of Conway and Norton \cite{OggCN}; the method of Huber, Schultz and
Ye, who had the rational CM values at levels \(11\) and \(17\) \cite{OggHSY}; Clark's quartic at level seventeen with its
local obstruction \cite{OggClark}; equations by Galbraith
\cite{OggGalbraithEquations} and Tsukazaki \cite{OggTsukazaki}; Ye's formulas for values at points with complex
multiplication \cite{OggYe}; Gross--Zagier and Kolyvagin--Logachev \cite{OggGZ,OggKL}; Kato \cite{OggKato}; the
verification methods of Keller and Stoll \cite{OggKS}; Duncan, Mertens and Ono for moonshine \cite{OggDMO};
computations in PARI/GP \cite{OggPARI}. The exact orders of Tate--Shafarevich groups in analytic ranks zero and
one (Corollary~\tref{cor-ogg-low-corank-specialization}) and the
Selmer interpretation of the corrected congruence use the low-corank
theorem in the OpenAI preprint \cite{ser-OpenAIBSD2026}. In the \(31\)
cases where the pairing leaves the exponent open, the group is
\((\mathbb Z/4\mathbb Z)^2\) by the calculation on
p.~\pageref{sec-iiib-ogg-orders}. The higher-rank finiteness
statement there uses the later OpenAI preprint \cite{IIIBSha}.
With the separate leading coefficient theorem
\cite{IIIBStrongQ} all \(274\) elliptic twists of ranks two
and three have trivial full group
(p.~\pageref{sec:iiib-ogg-elliptic-orders}). The comparison
of conjugate orders on p.~\pageref{sec:iiib-ogg-orbits}
uses \cite{IIIBArtin}. The modular symbols and derivative
bounds give the orders independently.
For the twenty rank-four Jacobians the abelian variety
theorem \cite{IIIBStrongAV} gives trivial full groups
(p.~\pageref{sec:iiib-ogg-jacobian-orders}). For the \(63\)
CM pairs it gives \(35\) full orders and constraints on the
indices of three Heegner subgroups
(p.~\pageref{sec:iiib-ogg-cm-orders}).
The classification of the rational CM values and the results on
twists at level seventeen are also the subject of two papers by
GPT-6 Astra \cite{IIIBOggCM,IIIBOggTwists}.

\rhitem{What stays open.}
Determining all rational points on the \(62\) higher-genus
curves with a rational witness remains open here, as do
the full group orders on the five rank-six Jacobians and
the \(28\) positive-rank CM indices.
\end{readerhead}

\noindent\textit{Methods: modular coordinates and CM elimination,
Borcherds products, local squareclasses, explicit descent, modular
symbols, Mordell--Weil lattices, and arithmetic duality.}

Ogg's classification, Conway--Norton's normalized modular coordinates,
and the explicit modular equations of Galbraith and Tsukazaki form
the geometric starting point \cite{OggOgg,OggCN,OggGalbraithEquations,OggTsukazaki}.
The arithmetic arguments below use the CM value formulas of Kim,
Schofer and Ye, explicit descent and height methods, the
Gross--Zagier--Kolyvagin theory, and local and global duality.
The classification of the rational CM values with their differences, and the classification of the
Fricke twists of $X_0(17)$ with $|D|\le2000$, are also the subject of two papers by the author of this
chapter \cite{IIIBOggCM,IIIBOggTwists}.

\section{Rationality on a Fricke quotient}
The fifteen primes in Ogg's classification are
\[
 \mathcal P=\{2,3,5,7,11,13,17,19,23,29,31,41,47,59,71\}.
\]
For $p\in\mathcal P$ put $C_p=X_0(p)$, write $J_0(p)=\OggJac C_p$, and let $w_p$ be the Fricke involution. The quotient $C_p^+=C_p/\langle w_p\rangle$ is a projective line over $\OggQ$: its cusp is rational. We use the unique coordinate
\[
 t=T_{pA}=q^{-1}+O(q),\qquad q=e^{2\pi i\tau},
\]
with no constant term. The identification with the Monster class $pA$ is the one in Conway--Norton \cite[Table~2]{OggCN}; Ogg's theorem, including the seven positive-genus hyperelliptic cases, is \cite[Theorem~2, p.~451]{OggOgg}.
A quotient point represents an unordered cyclic isogeny. Reversing an isogeny can fix its quotient coordinate while exchanging its two elliptic curves. This simple observation accounts both for rational CM values attached to nonrational singular moduli and for genus-one twists that have local points everywhere but no rational origin. The first arithmetic question is which quotient coordinates are rational; the second asks when a rational orbit lifts on a chosen twist.
\begin{theorem}[The fifteen covers]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-covers}\ignorespaces
The smooth projective curve $C_p$ has a model $y^2=F_p(t)$ with $w_p(t,y)=(t,-y)$, where all fifteen polynomials $F_p$ are given in Section~\ref{sec-ogg-equations}. Their degrees are $2g_p+2$, where $g_p$ is the genus of $C_p$ and
\[
\begin{gathered}
(g_2,g_3,g_5,g_7,g_{11},g_{13},g_{17},g_{19},g_{23},g_{29},g_{31},g_{41},g_{47},g_{59},g_{71})\\
=(0,0,0,0,1,0,1,1,2,2,2,3,4,5,6).\end{gathered}
\]
Both cusps lie above $t=\infty$ and are unramified. For every $t_0\in\OggQ$ with $F_p(t_0)\ne0$, the squareclass of $F_p(t_0)$ is the unique class $d\in\OggQ^\times/\OggQ^{\times2}$ such that the Fricke twist $d y^2=F_p(t)$ has a rational point above $t_0$.
\end{theorem}
\sourcecredit{The preceding source comparison uses \citet[Table~2]{OggCN}; \citet[Theorem~2, p.~451]{OggOgg}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-covers:proof}\ignorespaces
The quotient has genus zero by Ogg's classification and its rational cusp
identifies it with $\mathbf P^1_\OggQ$. Section~\ref{sec-ogg-equations}
constructs the normalized invariant $t$ and an anti-invariant $y$.
For the genus-zero levels this is the eta-quotient construction displayed
there. For the other levels it is the ratio and derivative construction
from a triangular rational cusp-form basis. The only possible poles are
at the two cusps. Lemma~\ref{lem-ogg-principal} proves the displayed
identity $y^2=F_p(t)$ by matching every principal-part coefficient and
the constant term; it is an equality of functions, not just a truncated
series identity. The polynomials are squarefree, as follows either from
the displayed branch discriminants or their nonzero exact resultants.
Thus the smooth double cover has genus $(\deg F_p-2)/2$, giving the
listed genera. Each polynomial is monic of degree $2g_p+2$, so the
reciprocal chart has two rational points above infinity with nonzero
square-root coordinate. They are the two cusps and are unramified.
The anti-invariance gives $w_p(t,y)=(t,-y)$.

At a finite point with $F_p(t_0)\ne0$, the fiber on the twist is
$dy^2=F_p(t_0)$. It contains a rational point exactly when
$d=[F_p(t_0)]$ in $\OggQ^\times/\OggQ^{\times2}$, and then the two square
roots give its points. This proves both existence and uniqueness of
the indicated twist squareclass.
\end{proof}

\begin{theorem}[All rational CM values]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-cm}\ignorespaces
The complete list of finite rational values of $T_{pA}$ at CM points is Table~\ref{tab-ogg-cm}. There are respectively
\[
16,14,10,10,9,8,8,6,7,6,6,6,6,4,5
\]
values in the order of the primes above, for a total of $121$. Every value is an integer. The table gives the discriminants of the two elliptic curves connected by the cyclic $p$-isogeny and the squareclass $d$ of $F_p(t_0)$. If the entry is a branch value, it is marked $\mathrm{br}$ and has a rational point on every twist. \end{theorem} \sourcecredit{The inputs are \citet[pp.~210--212]{OggGalbraith}; \citet[Theorem~1.1 and Corollary~1.2]{OggCMS}; \citet[Theorem~3.10, Tables~6--7]{OggHSY}; \citet[Ch.~4]{OggGalbraithEquations}; \citet[Ch.~5 and App.~A]{OggTsukazaki}.} Galbraith's Theorem~1 and Proposition~8 classify rational Heegner points on the quotient using the ideal defining the cyclic isogeny \cite[pp.~210--212]{OggGalbraith}. Cox--McKay--Stevenhagen determine the ring class fields obtained by adjoining the value of a principal modulus to the CM field at fixed points of elements of order two in the Fricke coset \cite[Theorem~1.1 and Corollary~1.2]{OggCMS}. Huber--Schultz--Ye already give complete rational and quadratic CM-value lists at levels $11$ and $17$, and their endpoint-degree and resultant argument supplies the classification method \cite[Theorem~3.10, Tables~6--7]{OggHSY}. All seventeen rational entries at those two levels agree with Table~\ref{tab-ogg-cm}. Here that method is applied uniformly to all fifteen levels: our elimination computes the normalized coordinate and squareclass for every rational CM point, including isogenies between different orders. The theorem includes descending CM isogenies. For example, at level $2$ the value $t=-248$ joins the orders of discriminants $-3$ and $-12$. A description using only split primes in class-number-one orders would miss this point. At a nonbranch point the table specifies a point on a Fricke twist. Whether that twist is an elliptic curve with a chosen rational identity is an additional question.
The equations themselves are known: Galbraith's differential construction and Tsukazaki's ten positive-genus tables give these models up to translation \cite[Ch.~4]{OggGalbraithEquations}\cite[Ch.~5 and App.~A]{OggTsukazaki}. The coordinate comparison in Section~\ref{sec-ogg-equations} fixes the translation in every case.
\begin{theorem}[CM differences]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-cm-differences-main}\ignorespaces
For the 121 rational CM values of Theorem~\ref{thm-ogg-cm}, the prime exponents of every one of the 505 distinct unordered pairs at a common prime level are given by Theorem~\ref{thm-ogg-fricke-factorization} and its conductor extension, Theorem~\ref{thm-ogg-all-cm-differences}. The exponents include a correction at cancelled divisors of nonmaximal conductor. Identical numerical differences from different pairs are counted separately.
\end{theorem}
\sourcecredit{The preceding source comparison uses \citet[pp.~210--212]{OggGalbraith}; \citet[Theorem~1.1 and Corollary~1.2]{OggCMS}; \citet[Ch.~4]{OggGalbraithEquations}; \citet[Ch.~5 and App.~A]{OggTsukazaki}. The local statement retains the hypotheses and scope explained there.}

\begin{theorem}[The rational level-seventeen quartics]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-17-all}\ignorespaces
Let $D$ be a nontrivial fundamental discriminant with $0<|D|\le2000$. The smooth projective curve
\[
 C_D:\quad Dy^2=t^4+2t^3-39t^2-176t-212
\]
has infinitely many rational points on the 122 twists of Table~\ref{tab-ogg-17-points}. All other twists are empty. Exactly 1,039 have a local obstruction. The other 57 represent nonzero elements of order two in finite Tate--Shafarevich groups, 52 on rank-zero Jacobians and five on rank-one Jacobians. The untwisted curve has precisely $(-9/2,\pm17/4)$ and the two points over infinity. For $|D|\le500$ the thirteen everywhere locally soluble empty twists are
\[
 -323,-136,-68,53,149,152,172,188,236,268,281,332,376.
\] \end{theorem} \sourcecredit{The inputs are \citet[Proposition~5]{OggClark}; \citet[p.~794]{OggGonzalez}; \citet[Appendix~A, Table~A.12]{OggTsukazaki}; \citet[pp.~344--345]{OggOzman}; \citet[Theorem~1]{OggMazur}.} Clark already writes this level-seventeen quartic and proves its obstruction over $\OggQ_{17}$ for nonsquare unit twists \cite[Proposition~5, preprint p.~3]{OggClark} (see also \cite{OggClark2008} for his anti-Hasse principle for Atkin--Lehner prime twists); he credits the equation to Gonz\'alez \cite[p.~794]{OggGonzalez}. Tsukazaki lists the four untwisted rational points \cite[Appendix~A, Table~A.12]{OggTsukazaki}. Ozman's Example~6.4 gives an earlier higher-genus failure of the Hasse principle at level 23 \cite[pp.~344--345]{OggOzman}. Mazur's prime-isogeny classification gives the untwisted higher-genus rational points \cite[Theorem~1]{OggMazur}. Clark's local-obstruction argument remains valid; the additional result in Theorem~\ref{thm-ogg-17-all} is the complete bounded decision at level seventeen, including the five empty torsors with rank-one Jacobian. Our level-seventeen calculation decides all twists in the specified interval by an explicit map to the Jacobian. In particular finiteness of the Tate--Shafarevich group is compatible with failure of the Hasse principle on these 57 curves.
\begin{theorem}[Elliptic and higher-genus twists]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-combined-ranks}\ignorespaces
For $p=11,17,19$ and nontrivial fundamental $|D|\le2000$ the counts of ordinary Jacobian twists in ranks zero through three are $1550,1830,268,6$. The free generators in Appendix~\ref{sec-ogg-ell-bases} are complete. For each of the seven primes of genus at least two and each of the 307 fundamental $|D|\le500$ including $D=1$, the analytic orders are given by Proposition~\ref{prop-ogg-analytic-ranks}. All 979 nontrivial twists with rank-zero Jacobian have empty rational point set. Among the 2,142 nontrivial higher-genus twists, precisely 2,080 have no rational point and 62 have a rational point (Corollary~\ref{cor-ogg-higher-point-census}). In the 1,138 rows of rank equal to the genus the full Tate--Shafarevich group is finite. The twenty genus-two exceptions have rank four, with explicit full Mordell--Weil bases and trivial two-primary Tate--Shafarevich groups. Their saturated leading-term quotients lie within $10^{-18}$ of one by Theorem~\ref{thm-ogg-genus-two-saturated-leading}. The five remaining exceptional Jacobians have rank six, at $(41,332)$ and $(71,D)$ for $D=-287,-119,77,357$. In every one of these 25 rows an entire primary subgroup of $\OggSha$ is finite. The two-primary Tate--Shafarevich group is trivial on all twenty-five exceptional higher Jacobians.
\end{theorem}
\sourcecredit{The preceding source comparison uses \citet{OggOzman}; \citet[Theorem~1]{OggMazur}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-combined-ranks:proof}\ignorespaces
Theorem~\ref{thm-ogg-elliptic-census} gives the three elliptic rank
counts, and Proposition~\ref{prop-ogg-elliptic-full-bases} proves that
the displayed generators span the complete free groups. For the seven
higher levels, Proposition~\ref{prop-ogg-analytic-ranks} computes the
analytic orders and proves rank equality and full Tate--Shafarevich
finiteness in the coefficient-field order-zero and order-one cases.
Proposition~\ref{prop-ogg-rankzero-points} excludes rational points
on the $979$ nontrivial rank-zero rows. The remaining local obstructions,
global squareclass obstructions, finite Jacobian sieves, and explicit
points are disjointly counted in Corollary~\ref{cor-ogg-higher-point-census};
they give $2,080+62=2,142$.

The twenty exceptional genus-two ranks are proved in
Theorem~\ref{thm-ogg-exceptional-genus2}; their full bases and the
saturated leading quotients are established in
Theorems~\ref{thm-ogg-genus-two-full-bases} and
\ref{thm-ogg-genus-two-saturated-leading}. The rank at $(41,332)$ is
Theorem~\ref{thm-ogg-41-332-rank}. The four level-seventy-one ranks
follow from Corollary~\ref{cor-ogg-p71-B77-rank-six} and
Theorems~\ref{thm-ogg-p71-A119-rank-six},
\ref{thm-ogg-p71-A357-rank-six}, and
\ref{thm-ogg-p71-Bminus287-rank-six}, with the complementary factor
of rank zero in each case. Proposition~\ref{prop-ogg-higher-two-selmer}
and Theorem~\ref{thm-ogg-level-71-two-selmer} identify the true
two-Selmer bounds with the already established Mordell--Weil lower
bounds. The Kummer sequence therefore gives trivial two-primary
Tate--Shafarevich group in all twenty-five rows. Finally,
Corollary~\ref{cor-ogg-higher-chosen-primary} and
Corollary~\ref{cor-ogg-p71-B77-rank-six} supply the stated chosen-primary
finiteness. The numerical leading quotients assert the stated interval
inclusions; they are not used to infer the full arithmetic BSD formula.
\end{proof}

\begin{theorem}[The four genus-three curves at level seventy-one]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-level-71-polarized-curves}\ignorespaces
Each of the two optimal three-dimensional newform factors of $J_0(71)$ has exactly two geometric isomorphism classes of principal polarizations, each defined over $\OggQ$. Exactly four geometric isomorphism classes of genus-three curves have an unpolarized Jacobian isomorphic to either factor. They have the four rational plane-quartic models given in Section~\ref{sec-ogg-p71-curves}. In the order of the two displayed models on the first factor and the two on the second, their polarized Jacobians differ from the indicated rational polarized factors by the quadratic characters of $-47,-7,77,-39$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-level-71-polarized-curves:proof}\ignorespaces
Theorem~\ref{thm-ogg-p71-principal} classifies the principal
polarizations on each optimal factor by totally positive units in its
endomorphism ring modulo squares. It constructs two rational principal
polarizations, proves that they are inequivalent, and proves that there
are no others, including geometrically. The two factors are not
geometrically isogenous, so the classes from different factors cannot
coincide. Corollary~\ref{cor-ogg-p71-four-geometric-curves} applies
geometric Torelli and the genus-three Jacobian criterion to obtain
exactly four curve classes. Theorems~\ref{thm-ogg-p71-quartic-models}
and~\ref{thm-ogg-p71-alternate-models} give the four smooth rational
plane quartics and identify their polarized Jacobians. Their
discriminant and theta-constant comparisons give respectively the
characters of $-47,-7,77,-39$, with the polarization order used in
the statement. These identifications also show that none of the four
geometric classes is hyperelliptic.
\end{proof}

At the elliptic levels eleven and nineteen every twist has a branch point as origin; the complete group then gives the rational-point set. At seventeen an abscissa in Table~\ref{tab-ogg-17-points} supplies the origin whenever one exists. On curves of higher genus, a positive Jacobian rank leaves a separate point problem. For the relation with finite descent, Stoll's Theorem~6.4 and Corollary~6.6 identify the surviving adelic set, under the rational degree-one and $T\OggSha=0$ hypotheses, with the pullback of the closure of the Mordell--Weil group \cite{OggStoll}. Finite puncture tests on the thrice-punctured line in our earlier work concern radical covers with prescribed local points; here the covering involution and its Jacobian cocycle determine the twist.

\section{Proof overview}
The symmetric functions of the two endpoint $j$-invariants are polynomials in the quotient coordinate. Over a rational coordinate those endpoints have degree at most two. Class number one and two therefore reduce the CM classification to 120 possible pairs per level. A derivative of a modular coordinate recovers the branch square root. Kim's product formula and Schofer's CM value formula then compute differences, once the stabilizer weights and the finite term of the regularization at common support are included.

On the level-seventeen curve the hyperelliptic involution is a translation followed by negation after a rational origin is chosen. Its divisor difference gives a degree-four map to the elliptic Jacobian. Rational points map onto a coset modulo doubling. A rank computation and a handful of local checks on four-point fibers can therefore exclude a curve even when every completion has a point. In higher genus a small torsion bound forces a rational point to be a branch point. For positive rank, writing $t=a/b$ produces simultaneous classes of $a-b\alpha$ in the fields of the branch points. Intersecting their local restrictions can be decisive even if each individual completion of the original curve has a point.

Hecke operators make the arithmetic rank computation finite. A twisted modular symbol detects exact central vanishing. A split Mellin integral gives rigorous intervals for the first nonzero derivative. At the exceptional twists a nonzero quadratic coefficient of an ordinary $\ell$-adic $L$-function bounds the Selmer corank above, while rational divisors and reduction characters bound it below. Each argument addresses a different part of the passage from an analytic function to a rational point.

\section{Double covers, twists, and the Jacobian}
This section identifies the precise object parametrized by a quotient point.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-twists}\ignorespaces
Let $k$ have characteristic zero and let $C/k$ be a smooth projective geometrically connected curve with an involution $\iota$ whose quotient is $\mathbf P^1_k$. Write $k(C)=k(t)(\sqrt{F(t)})$. For $d\in k^\times/k^{\times2}$ the twist by the cocycle that sends the nontrivial automorphism of $k(\sqrt d)/k$ to $\iota$ is the smooth completion of $d y^2=F(t)$. At a rational quotient point write $F=u^m h$ with $u$ a uniformizer and $h$ a unit. For even $m$ the point lifts exactly for $d=[h(t_0)]$. For odd $m$ the unique ramification point lifts on every twist. The even-order rule specializes to $d=[F(t_0)]$ at finite nonzero values of $F$. The involution on $J=\OggJac C$ is $[-1]$, and the Jacobian of the Fricke twist is $J^{(d)}$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-twists:proof}\ignorespaces
Locally for $m=2a$ divide the square-root coordinate by $u^a$. Its residue solves $d z^2=h(t_0)$. For $m=2a+1$ the normalized double cover is ramified with residue field $k$. Changing $u$ multiplies the leading unit at even order by a square. Over $k(\sqrt d)$, the map $(t,y)\mapsto(t,\sqrt d\,y)$ identifies the two covers; conjugation changes the sign of its second coordinate. This is exactly the twisting cocycle. 
For points $P,Q$ over an algebraic closure, the divisors $P+\iota P$ and $Q+\iota Q$ are fibers of the degree-two map and are linearly equivalent. Hence
\[
 [\iota P-\iota Q]=-[P-Q].
\]
Classes of differences generate $J$, so $\iota_*=[-1]$. Formation of the Jacobian is compatible with descent. Applying this functor to the twisting cocycle gives the standard quadratic cocycle on $J$, proving the last assertion.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-affine}\ignorespaces
Suppose $C$ has genus one and choose $O\in C(k)$ as its origin. Put $T=\iota(O)$. Then $\iota(P)=T-P$. There exists a rational change of origin making $\iota$ negation if and only if $T\in2C(k)$, equivalently if and only if $\iota$ has a rational fixed point.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-affine:proof}\ignorespaces
The endomorphism induced on the Jacobian is minus one. Subtracting $T$ from $\iota$ gives an automorphism fixing the origin with that endomorphism, so it is negation. If $R$ is the new origin, the new translation part is $T-2R$. It vanishes exactly when $2R=T$, which is also the fixed-point equation.
\end{proof}

\noindent\emph{Human source for the affine description.}
The decomposition of a morphism of elliptic curves into a homomorphism
and a translation is Galbraith's
Theorem~9.2.1 and Corollary~9.2.3, in the extended author version~2.0
\cite[Chapter~9, pp.~167--168]{OggGalbraithCrypto}.
The displayed involution and the condition \(T\in2C(k)\)
are the deduction made here from that interface and the action
\([-1]\) on the Jacobian.

An elliptic curve's quadratic twist always has its identity. A genus-one Fricke twist may have no point even over a completion. This distinction affects both point tables and the application of a Selmer exact sequence to the curve itself. It does not affect the quadratic-twist description of its Jacobian.

\section{Equations over the Monster coordinate}\label{sec-ogg-equations}
We now construct the coordinate and prove the identities used in the tables.

For $p\in\{2,3,5,7,13\}$ set
\[
 e_p=\frac{24}{p-1},\qquad c_p=p^{12/(p-1)},\qquad
 u=\left(\frac{\eta(\tau)}{\eta(p\tau)}\right)^{e_p}.
\]
The eta transformation formula gives $u(w_p\tau)=c_p/u(\tau)$; its cusp divisor is $(0)-(\infty)$. Its expansion is $q^{-1}-e_p+O(q)$, whence
\[
 t=u+e_p+c_p/u,\quad y=u-c_p/u,\quad
 F_p(t)=(t-e_p)^2-4c_p.
\]
These formulas also give a rational parametrization of every untwisted conic. The eta quotient has no interior zero or pole; the cusp order and the transformation formula establish the function-field assertion, not merely a formal expansion.

For $g_p\ge2$, choose the rational basis $f_1,\ldots,f_g$ of $S_2(\Gamma_0(p))$ normalized by
\[
 f_i=q^i+O(q^{g+1}),\qquad 1\le i\le g.
\]
Such a basis exists because the cusps are not branch points of the hyperelliptic map. More explicitly, an ordinary point on a genus-$g$ hyperelliptic curve has differential vanishing orders $0,1,\ldots,g-1$. Both cusps have this property since Fricke exchanges them. As $w_p$ acts by $-1$ on differentials, $\omega_g=f_g\,dq/q$ vanishes to order $g-1$ at both cusps; these two zeros already have total degree $2g-2$. Thus $\omega_g$ has no other zero.
Put
\[
 t=\frac{f_{g-1}}{f_g}-\left[\frac{f_{g-1}}{f_g}\right]_{q^0},
 \qquad y=\frac{q\,dt/dq}{f_g}.
\]
The ratio defining $t$ is invariant under Fricke and has a simple pole at each cusp, so it has degree two on $C_p$ and degree one on the quotient. Its first term is $q^{-1}$ and its constant term is zero. The differential $dt$ is invariant while $\omega_g$ is anti-invariant, so $y$ is anti-invariant and has a pole of order $g+1$ at each cusp. Consequently $y^2$ is a polynomial in $t$ of degree $2g+2$ with leading coefficient one.

For $g_p=1$, let $f=q+O(q^2)$ be the normalized cusp form and put
\[
 U=\frac{E_2(\tau)-pE_2(p\tau)}{(1-p)f(\tau)},\qquad
 t=U-[U]_{q^0},\qquad y=\frac{q\,dt/dq}{f}.
\]
The nonmodular terms in the transformation of $E_2$ cancel. Numerator and denominator are both anti-invariant weight-two forms. The differential $f\,dq/q$ has no zero on a genus-one curve, so the same divisor argument gives a monic quartic $y^2=F_p(t)$.

\begin{equation*}\begin{split}
F_{2}(t)&=t^{2} - 48 t - 15808
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{3}(t)&=t^{2} - 24 t - 2772
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{5}(t)&=t^{2} - 12 t - 464
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{7}(t)&=t^{2} - 8 t - 180
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{11}(t)&=t^{4} + 4 t^{3} - 88 t^{2} - 668 t - 1272
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{13}(t)&=t^{2} - 4 t - 48
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{17}(t)&=t^{4} + 2 t^{3} - 39 t^{2} - 176 t - 212
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{19}(t)&=t^{4} - 32 t^{2} - 76 t - 48
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{23}(t)&=t^{6} + 4 t^{5} - 18 t^{4} - 142 t^{3} - 351 t^{2}\\
&- 394 t - 175
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{29}(t)&=t^{6} + 2 t^{5} - 17 t^{4} - 66 t^{3} - 83 t^{2}\\
&- 32 t - 4
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{31}(t)&=t^{6} + 4 t^{5} - 14 t^{4} - 94 t^{3} - 159 t^{2}\\
&- 98 t - 27
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{41}(t)&=t^{8} + 4 t^{7} - 8 t^{6} - 66 t^{5} - 120 t^{4}\\
&- 56 t^{3} + 53 t^{2} + 36 t - 16
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{47}(t)&=t^{10} + 4 t^{9} + 2 t^{8} - 32 t^{7} - 135 t^{6}\\
&- 294 t^{5} - 424 t^{4} - 410 t^{3} - 268 t^{2} - 100 t\\
&-19
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{59}(t)&=t^{12} + 4 t^{11} - 28 t^{9} - 84 t^{8} - 152 t^{7}\\
&- 202 t^{6} - 212 t^{5} - 176 t^{4} - 120 t^{3} - 68 t^{2}\\
&- 24 t - 11
\end{split}\end{equation*}
\begin{equation*}\begin{split}
F_{71}(t)&=t^{14} + 4 t^{13} - 2 t^{12} - 38 t^{11} - 77 t^{10}\\
&- 26 t^{9} + 111 t^{8} + 148 t^{7} + t^{6} - 122 t^{5}\\
&- 70 t^{4} + 30 t^{3} + 40 t^{2} + 4 t - 11
\end{split}\end{equation*}

\begin{lemma}[A finite identity certificate]\leavevmode\clubpenalty=10000\relax\label{lem-ogg-principal}\ignorespaces
In the constructions above, a polynomial $F\in\OggQ[t]$ of degree at most $2g+2$ equals $y^2$ if its expansion agrees with $y^2$ from $q^{-2g-2}$ through $q^0$. Similarly, the invariant functions
\[
 A_p(t)=j(\tau)+j(p\tau),\qquad B_p(t)=j(\tau)j(p\tau)
\]
are monic polynomials of degrees $p$ and $p+1$, determined by their principal parts and constant terms.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-principal:proof}\ignorespaces
The difference in the first assertion has no pole outside the cusps. Matching the principal part removes the pole at infinity, and Fricke invariance removes the pole at the other cusp. It is therefore constant on a complete connected curve. Its constant coefficient is zero. The two symmetric $j$-functions are invariant and have poles only at the cusps, with orders $p$ and $p+1$. A function on the quotient with its only pole at infinity is a polynomial. Their leading coefficients follow from $j=q^{-1}+744+O(q)$ and $j(p\tau)=q^{-p}+744+O(q^p)$. The same argument proves the final assertion.
\end{proof}

Galbraith constructs hyperelliptic modular curves by ratios and derivatives of a triangular basis of cusp forms \cite[Ch.~4, Sections~4.1--4.4, Tables~3--4]{OggGalbraithEquations}.
Tsukazaki explains the method of Elkies in \S5.1 and refers to
Gonz\'alez Rovira for the hyperelliptic equations. In Tsukazaki's
coordinates $u,v$, the equations $v^2=D_p(u)$ satisfy
$D_p(t+c)=F_p(t)$ with the following translations \cite[Ch.~5, (5.1)--(5.2) and Appendix~A, Tables~A.1--A.10]{OggTsukazaki}.
\[
\begin{array}{c|rrrrrrrrrr}p&11&17&19&23&29&31&41&47&59&71\\
c&5&3&2&2&1&2&1&1&1&1\end{array}
\]
For instance $D_{17}(u)=u^4-10u^3-3u^2+4u-8$.
Expanding $D_{17}(t+3)$ gives the quartic above. In all ten rows the translation gives equality coefficient by coefficient. Tsukazaki also decomposes $j=\alpha+v\beta$; our symmetric functions are $2\alpha$ and $\alpha^2-D_p\beta^2$ after translation. These are previously known models. The chosen normalization identifies their values with the specified McKay--Thompson series.
For level $31$, the row of Gonz\'alez Rovira
\cite[Proposition~6 and p.~794]{OggGonzalez} has $-4$ at degree five.
Here is the sign check of \cite[p.~6]{IIIBOggCM} in the normalized
coordinate. Put $G=(\eta(\tau)/\eta(31\tau))^4$. Fricke exchanges
$G$ and $31^2/G$. Their sum has pole order five at the cusp of the quotient.
Matching the Laurent coefficients from $q^{-5}$ through $q^0$ gives
\[
 G+31^2/G=P(t)=t^5-4t^4-13t^3+41t^2+40t-46.
\]
Now $P(t)^2-4\cdot31^2=(t^2-6t+8)^2F_{31}(t)$. The squarefree
factor has coefficient $+4$ at $t^5$, as does the sextic of
\cite[Table~3, p.~41]{OggGalbraithEquations} after $x=t+2$.

To reconstruct the coefficients, compute a rational row-echelon basis of the weight-two cusp space, divide the two series as displayed above, and subtract successive multiples of the descending powers of $t$ from the Laurent series of $y^2,j+j',jj'$, stopping after the constant term. The dimension bounds in Lemma~\ref{lem-ogg-principal} prove equality globally. In each case
\[
 A_p(t)^2-4B_p(t)=F_p(t)H_p(t)^2
\]
for a polynomial $H_p\in\OggQ[t]$, as also checked exactly. Thus the branch field and the field obtained from the two $j$-values coincide generically.

The branch points have CM discriminant $-4p$ and, when $p\equiv3\pmod4$, $-p$. The respective multiplicities are the class numbers. There is one small-prime correction: at $p=2$ there is also the point of discriminant $-4$. Ogg's fixed-point calculation is \cite[p.~454]{OggOgg}. At $p=2$, the explicit equation has branch values $152$ and $-104$, with $j$-values $8000$ and $1728$, so the correction is also visible directly. The primitive reduced binary quadratic forms provide the following check.
\begin{center}\begin{tabular}{rrrrr}\toprule
$p$ & $g_p$ & $h(-4p)$ & $h(-p)$ if applicable & branch points\\\midrule
2 & 0 & 1 & - & 2\\
3 & 0 & 1 & 1 & 2\\
5 & 0 & 2 & - & 2\\
7 & 0 & 1 & 1 & 2\\
11 & 1 & 3 & 1 & 4\\
13 & 0 & 2 & - & 2\\
17 & 1 & 4 & - & 4\\
19 & 1 & 3 & 1 & 4\\
23 & 2 & 3 & 3 & 6\\
29 & 2 & 6 & - & 6\\
31 & 2 & 3 & 3 & 6\\
41 & 3 & 8 & - & 8\\
47 & 4 & 5 & 5 & 10\\
59 & 5 & 9 & 3 & 12\\
71 & 6 & 7 & 7 & 14\\
\bottomrule\end{tabular}\end{center}

\begin{proposition}[The genus-zero twists]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-conics}\ignorespaces
For $p=2,3,5,7,13$, a Fricke twist is the projective conic
\[
 X^2-dY^2=4c_pZ^2,\qquad t=e_p+X/Z.
\]
For $p=2,3,7$ every twist has a rational point. Writing $a=\sqrt{c_p}\in\OggQ$, a parametrization is
\[
 t=e_p+\frac{2a(d+u^2)}{d-u^2},\qquad
 y=\frac{4au}{d-u^2},\qquad u\in\mathbf P^1(\OggQ).
\]
For the $307$ fundamental discriminants $d$ with $0<|d|\le500$, including $d=1$ for the trivial character, the numbers of soluble twists at levels $2,3,5,7,13$ are $307,307,77,307,83$. Every soluble conic has an explicit rational parametrization; each of the other $454$ conics has a prime $\ell$ with Hilbert symbol $(d,c_p)_\ell=-1$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-conics:proof}\ignorespaces
The equation follows from the displayed formula for $F_p$. If $c_p=a^2$, the point $(X,Y,Z)=(2a,0,1)$ is rational on every twist, and intersecting the line $X=2aZ+uY$ with the conic gives the formula. More generally a rational point on a nonsingular conic gives an isomorphism from $\mathbf P^1$ by the same line construction. In the finite list, exact quadratic-form solving gives a point and parametrization matrix in $1081$ cases; substitution verifies its equation and the matrix has rank three. In the other $454$ cases the recorded Hilbert symbol is $-1$. The norm equation $x^2-dy^2=c_p$ has no solution over $\Q_\ell$ when that symbol is $-1$, so the conic has no rational point. These alternatives cover all $1535$ cases. No analytic computation enters this certificate.
\end{proof}
For the finite conic calculation it also suffices to loop over squarefree $m\ne0$ with $D=m$ when $m\equiv1\pmod4$ and $D=4m$ otherwise.
Test the Hilbert symbols at $2$ and at the odd divisors of $m c_p$. At an odd prime write
$m=\ell^i a,c_p=\ell^jb$ with $a,b$ units. The symbol is
$(-1)^{ij(\ell-1)/2}(a/\ell)^j(b/\ell)^i$. At $2$ its exponent of $-1$ is
$(a-1)(b-1)/4+i(b^2-1)/8+j(a^2-1)/8$. The real symbol is positive.
The norm criterion and the Hasse--Minkowski theorem then give exactly the indicated counts.
\section{A complete elimination of rational CM points}
This section proves the completeness of Table~\ref{tab-ogg-cm}, including points arising from different CM orders. It follows the endpoint and resultant method of Huber--Schultz--Ye \cite[Theorem~3.10]{OggHSY} and reduces completeness to exact polynomial elimination.
Let $H_D(X)$ denote the Hilbert class polynomial for the imaginary quadratic order of discriminant $D$. Its roots are the distinct singular moduli of that order. The complete lists of orders of class number one and two, with their polynomials, are given in Bilu--Luca--Pizarro-Madariaga \cite[Tables~1 and 2]{OggBLP}. There are thirteen and twenty-nine, respectively.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-cm-reduction}\ignorespaces
A finite rational $t_0\in C_p^+(\OggQ)$ is CM if and only if it is a rational common zero of one of the following $120$ pairs of polynomials:
\begin{align*}
 A_p(t)-(j_D+j_E),\quad B_p(t)-j_Dj_E
 &\qquad (h(D)=h(E)=1,\ D\le E),\\
 A_p(t)+b_D,\quad B_p(t)-c_D
 &\qquad (H_D(X)=X^2+b_DX+c_D,\ h(D)=2).
\end{align*}
The first family has $91$ pairs and the second has $29$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-cm-reduction:proof}\ignorespaces
The fiber over $t_0$ has degree two. On either lift the two $j$-values are roots of
\[
 X^2-A_p(t_0)X+B_p(t_0).
\]
If the lift is CM, each value is a singular modulus of degree at most two. If the roots are rational, they occur in the class-number-one list. If not, they are the two conjugates of one quadratic singular modulus, so their minimal polynomial is one of the $29$ Hilbert class polynomials in the second line. This proves necessity, including the possibility that the roots coincide.
Conversely, a common zero makes the two $j$-values exactly the indicated singular moduli. A lift exists over an algebraic closure because the quotient map is finite and surjective. It represents a cyclic $p$-isogeny and has these $j$-values by the polynomial identities. An elliptic curve whose $j$-invariant is a singular modulus has complex multiplication, proving sufficiency. Branch fibers and extra automorphisms do not change this argument, since it takes place on the smooth modular curve and its functions, rather than on the possibly singular plane modular equation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ogg-cm}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-cm:proof}\ignorespaces
For each of the $15\cdot120=1800$ pairs in Lemma~\ref{lem-ogg-cm-reduction}, take its monic greatest common divisor in $\OggQ[t]$ and factor it. Its linear factors give precisely the rational common zeros. The resulting values are Table~\ref{tab-ogg-cm}. There are $1575$ constant gcds, $121$ linear ones and $104$ quadratics.
The quadratics have no rational roots. This test takes place over
$\OggQ$ and requires no numerical recognition of CM values.

For an integer-only reconstruction after rounding, enumerate reduced primitive forms
$[a,b,c]$ with $|b|\le a\le c$, taking $b\ge0$ at equality, and $4ac=b^2-D$.
Set $q=\exp(\pi i(-b+\sqrt D)/a)$. For each reduced point $|q|<1/200$.
Compute
\[
 j=q^{-1}\left(1+240\sum_{n\ge1}\sigma_3(n)q^n\right)^3
       \exp\left(24\sum_{n\ge1}\frac{\sigma_1(n)}nq^n\right).
\]
Keeping $n\le90$ gives an error in each inner sum smaller than
$2\cdot91^4/200^{91}<10^{-195}$, since the divisors of $n$ give
$\sigma_3(n)\le n^4$. Multiply the intervals for the factors $X-j$.
For every coefficient of every one of the 42 Hilbert polynomials, the real interval at 110 decimal digits has width below $1/10$ and contains a single integer, and the imaginary interval contains zero. The coefficient is an integer by complex multiplication. This specifies all integer inputs without external numerical tables. For each of the 1,800 monic pairs, a coprime reduction modulo 1009 suffices to rule out a common root. In the other cases ordinary Euclidean division over $\OggQ$ followed by the rational-root test gives the entries below. The polynomials $A_p$ computed by Lemma~\ref{lem-ogg-principal} have integer coefficients. At a CM point $j+j'$ is an algebraic integer, so the monic equation $A_p(t)=j+j'$ shows that $t$ is integral over the ring of algebraic integers. Therefore $t$ is an algebraic integer, and a rational $t$ is an integer. Substituting each integer into $F_p$ and separating its square factor gives the table's squareclass. If $F_p(t_0)=d r^2$ with $d$ squarefree, the corresponding marked point on $d y^2=F_p(t)$ is $(t_0,r)$; take the positive integer $r=\sqrt{F_p(t_0)/d}$. At a branch value use $(t_0,0)$ on every twist.
\end{proof}

For example, at level $17$ and $t=-3$ one finds $F_{17}(-3)=-8$. Thus $(-3,2)$ lies on the Fricke twist $-2y^2=F_{17}(t)$. Both $j$-values equal $8000$, the singular modulus of discriminant $-8$. In contrast, at level $2$ and $t=-248$ one finds a square value of $F_2$; the two $j$-values are $0$ and $54000$, so the isogeny changes the order from discriminant $-3$ to $-12$.

\small
\begin{longtable}{rrlr}
\caption{All rational CM values. A repeated discriminant is written once; two different discriminants indicate different orders. The final column is the squareclass of $F_p(t)$, with $\mathrm{br}$ for a branch value.}\label{tab-ogg-cm}\\
\toprule $p$ & $t$ & CM discriminant(s) & $d$\\\midrule\endfirsthead
\toprule $p$ & $t$ & CM discriminant(s) & $d$\\\midrule\endhead
\bottomrule\endfoot
2 & $-248$ & $-3,-12$ & $1$\\
2 & $-104$ & $-4$ & $\mathrm{br}$\\
2 & $544$ & $-4,-16$ & $1$\\
2 & $-23$ & $-7$ & $-7$\\
2 & $-4073$ & $-7,-28$ & $1$\\
2 & $152$ & $-8$ & $\mathrm{br}$\\
2 & $-1128$ & $-20$ & $5$\\
2 & $2200$ & $-24$ & $2$\\
2 & $-12392$ & $-36$ & $3$\\
2 & $20632$ & $-40$ & $5$\\
2 & $-83048$ & $-52$ & $13$\\
2 & $614552$ & $-72$ & $6$\\
2 & $2508952$ & $-88$ & $2$\\
2 & $-6635624$ & $-100$ & $5$\\
2 & $-199148648$ & $-148$ & $37$\\
2 & $24591257752$ & $-232$ & $29$\\
3 & $-42$ & $-3$ & $\mathrm{br}$\\
3 & $-234$ & $-3,-27$ & $1$\\
3 & $-34$ & $-8$ & $-2$\\
3 & $22$ & $-11$ & $-11$\\
3 & $66$ & $-12$ & $\mathrm{br}$\\
3 & $-69$ & $-15$ & $5$\\
3 & $174$ & $-24$ & $2$\\
3 & $1416$ & $-48$ & $3$\\
3 & $-1770$ & $-51$ & $17$\\
3 & $3333$ & $-60$ & $5$\\
3 & $-8682$ & $-75$ & $5$\\
3 & $-110634$ & $-123$ & $41$\\
3 & $-326634$ & $-147$ & $21$\\
3 & $-27000042$ & $-267$ & $89$\\
5 & $-16$ & $-4$ & $-1$\\
5 & $-12$ & $-11$ & $-11$\\
5 & $2$ & $-16$ & $-1$\\
5 & $20$ & $-19$ & $-19$\\
5 & $-19$ & $-15$ & $5$\\
5 & $-44$ & $-35$ & $5$\\
5 & $56$ & $-40$ & $5$\\
5 & $131$ & $-60$ & $5$\\
5 & $-844$ & $-115$ & $5$\\
5 & $-15244$ & $-235$ & $5$\\
7 & $-9$ & $-3$ & $-3$\\
7 & $-10$ & $-7$ & $\mathrm{br}$\\
7 & $-7$ & $-12$ & $-3$\\
7 & $-1$ & $-19$ & $-19$\\
7 & $15$ & $-27$ & $-3$\\
7 & $18$ & $-28$ & $\mathrm{br}$\\
7 & $-17$ & $-35$ & $5$\\
7 & $-73$ & $-91$ & $13$\\
7 & $116$ & $-112$ & $7$\\
7 & $-10657$ & $-427$ & $61$\\
11 & $-5$ & $-7$ & $-7$\\
11 & $-4$ & $-8$ & $-2$\\
11 & $-6$ & $-11$ & $\mathrm{br}$\\
11 & $-2$ & $-19$ & $-19$\\
11 & $1$ & $-28$ & $-7$\\
11 & $10$ & $-43$ & $-43$\\
11 & $16$ & $-88$ & $2$\\
11 & $-18$ & $-99$ & $33$\\
11 & $-50$ & $-187$ & $17$\\
13 & $-3$ & $-3$ & $-3$\\
13 & $-4$ & $-4$ & $-1$\\
13 & $-5$ & $-12$ & $-3$\\
13 & $-2$ & $-16$ & $-1$\\
13 & $0$ & $-27$ & $-3$\\
13 & $5$ & $-43$ & $-43$\\
13 & $-11$ & $-91$ & $13$\\
13 & $-128$ & $-403$ & $13$\\
17 & $-2$ & $-4$ & $-1$\\
17 & $-3$ & $-8$ & $-2$\\
17 & $-4$ & $-16$ & $-1$\\
17 & $-1$ & $-19$ & $-19$\\
17 & $2$ & $-43$ & $-43$\\
17 & $7$ & $-67$ & $-67$\\
17 & $-5$ & $-51$ & $17$\\
17 & $-13$ & $-187$ & $17$\\
19 & $-3$ & $-3$ & $-3$\\
19 & $-2$ & $-8$ & $-2$\\
19 & $-1$ & $-12$ & $-3$\\
19 & $-4$ & $-19$ & $\mathrm{br}$\\
19 & $0$ & $-27$ & $-3$\\
19 & $5$ & $-67$ & $-67$\\
23 & $-2$ & $-7$ & $-7$\\
23 & $-1$ & $-11$ & $-11$\\
23 & $-3$ & $-19$ & $-19$\\
23 & $0$ & $-28$ & $-7$\\
23 & $1$ & $-43$ & $-43$\\
23 & $3$ & $-67$ & $-67$\\
23 & $-5$ & $-115$ & $5$\\
29 & $-2$ & $-4$ & $-1$\\
29 & $-1$ & $-7$ & $-7$\\
29 & $0$ & $-16$ & $-1$\\
29 & $-3$ & $-28$ & $-7$\\
29 & $2$ & $-67$ & $-67$\\
29 & $6$ & $-232$ & $29$\\
31 & $0$ & $-3$ & $-3$\\
31 & $-1$ & $-11$ & $-11$\\
31 & $-2$ & $-12$ & $-3$\\
31 & $-3$ & $-27$ & $-3$\\
31 & $1$ & $-43$ & $-43$\\
31 & $-8$ & $-403$ & $13$\\
41 & $0$ & $-4$ & $-1$\\
41 & $-1$ & $-8$ & $-2$\\
41 & $-2$ & $-16$ & $-1$\\
41 & $1$ & $-43$ & $-43$\\
41 & $4$ & $-163$ & $-163$\\
41 & $-3$ & $-123$ & $41$\\
47 & $-1$ & $-11$ & $-11$\\
47 & $0$ & $-19$ & $-19$\\
47 & $-2$ & $-43$ & $-43$\\
47 & $1$ & $-67$ & $-67$\\
47 & $3$ & $-163$ & $-163$\\
47 & $-3$ & $-235$ & $5$\\
59 & $-1$ & $-8$ & $-2$\\
59 & $0$ & $-11$ & $-11$\\
59 & $-2$ & $-43$ & $-43$\\
59 & $1$ & $-67$ & $-67$\\
71 & $-1$ & $-7$ & $-7$\\
71 & $0$ & $-11$ & $-11$\\
71 & $1$ & $-28$ & $-7$\\
71 & $-2$ & $-67$ & $-67$\\
71 & $2$ & $-163$ & $-163$\\
\end{longtable}\normalsize

\begin{proposition}[A repeated Fricke class invariant]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-repeated-class}\ignorespaces
At level two the horizontal CM cycle of discriminant $-20$ has
class product $(X+1128)^2$ and minimal polynomial $X+1128$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~9]{OggEngeSchertz}; \citet[Sections~3--4.1]{OggEngeSutherland}; \citet{OggYe}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-repeated-class:proof}\ignorespaces
The Hilbert class group of $\OggQ(\sqrt{-5})$ has order two. The ramified
prime ideal over two is nonprincipal since $a^2+5b^2=2$ has no integral solution.
Its action permutes the two ideal classes and reverses the horizontal two-isogeny.
The unordered isogeny therefore gives one quotient point, with multiplicity two
in the class product. Table~\ref{tab-ogg-cm} gives $t=-1128$.
Equivalently, the ideal class of the horizontal edge acts trivially on its unordered pair.
This is the index-two subfield phenomenon of Enge--Schertz and Enge--Sutherland
\cite[Theorem~9]{OggEngeSchertz}\cite[Sections~3--4.1]{OggEngeSutherland}.
Here the conductor is one, $2\mid20$, and $20$ is neither $2$
nor $8$. The two expansions required in the index-two argument are
rational, since $T_{2A}(-1/\tau)=T_{2A}(\tau/2)$. In the description
after Remark~1.3 of \cite[arXiv v2, p.~3]{OggYe}, identifying the class
product with the minimal polynomial requires distinct images. For this
ramified example it is the squarefree part that is minimal. The product
over classes in Ye's formula and the degree used for interpolation
in \S5 count both occurrences.
\end{proof}
\section{A prime factorization formula for Fricke CM differences}
\label{sec-ogg-cm-factorization}
The finite CM table includes exact factorizations of all its values and
all 505 nonzero differences at a common level. We first prove the
formula for two distinct fundamental discriminants, then extend it
to every difference in the table by explicit Borcherds inputs and
Hecke reduction.
The Fricke quotient, rather than the genus of $X_0(p)$, is the relevant
hypothesis. Kim's Borcherds product and Schofer's CM value theorem apply
at every one of the fifteen levels.

The CM factorization mechanism has precise predecessors, beginning with the level-one singular-moduli factorization of Gross and Zagier \cite{OggGZ85}. Gross--Kohnen--Zagier treat coprime fundamental horizontal cycles \cite[Ch.~III, Proposition~2, p.~531]{OggGKZ}; Ye explains the genus-zero Fricke specialization \cite[Lemma~2.2, p.~30]{OggYeFricke}. Ye's earlier small-CM formula treats fundamental discriminants without coprimality \cite[Theorem~1.1]{OggYe}. We give its normalized form with Kim's product and Kudla--Yang's local coefficients. Ye's later conductor-$p$ ring-class cycles differ from these horizontal cycles \cite[Theorem~1.3 and Remark~1.5]{OggYeFricke}. At level one, Lauter--Viray already include nonmaximal orders and a zero-index conductor term \cite[Theorems~1.1 and~1.5]{OggLauterViray}. The conductor calculation below specifies the finite term for the present Fricke input combinations, including cancellation at the evaluation divisor.

Let $-D,-d<-4$ be distinct fundamental discriminants, and choose
$\mu,\beta\in\OggZ/2p\OggZ$ satisfying
\[
 \mu^2\equiv-D\pmod{4p},\qquad
 \beta^2\equiv-d\pmod{4p}.
\]
Write $\mathcal H_{D,p,\mu}$ for the $\Gamma_0(p)$-classes of
primitive positive definite forms $[a,b,c]$ with discriminant $-D$,
$p\mid a$ and $b\equiv\mu\pmod{2p}$. It has $h(-D)$ elements.
For such a form put $\tau_Q=(-b+\sqrt{-D})/(2a)$. Define
\[
 \mathcal N_p(D,d)=
 \prod_{Q\in\mathcal H_{D,p,\mu}}
 \prod_{R\in\mathcal H_{d,p,\beta}}
       |T_{pA}(\tau_Q)-T_{pA}(\tau_R)|.
\]
This cycle product counts each class, even when several classes have
the same Fricke image. Distinct fundamental discriminants give disjoint
CM points, so every factor is nonzero.

For $m>0$, define
\[
 \operatorname{Diff}_D(m)=\{q\text{ prime}:(-mp,-D)_q=-1\},\qquad
 o_D(m)=\#\{q\mid D:v_q(mD)>0\},
\]
where $(\ ,\ )_q$ is the quadratic Hilbert symbol. Let
$\rho_D(n)$ count integral ideals of norm $n$ in
$\OggQ(\sqrt{-D})$, and set it to zero unless $n$ is a positive integer.
It is explicitly
\[
 \rho_D(n)=\sum_{a\mid n}\left(\frac{-D}{a}\right).
\]
For a prime $q$ define
\[
 B_{D,q}(m)=
 \begin{cases}
 (v_q(m)+1)\rho_D(mD/q),&q\text{ inert in }\OggQ(\sqrt{-D}),\\
 v_q(mD)\rho_D(mD),&q\mid D,\\
 0,&q\text{ split in }\OggQ(\sqrt{-D}).
 \end{cases}
\]
All ingredients in the next formula are finite integer or rational
calculations.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-fricke-factorization}\ignorespaces
For every Ogg prime $p$ and the preceding data,
\[
 \mathcal N_p(D,d)=\prod_q q^{e_q},
 \qquad
 e_q=\frac12
 \sum_{\substack{r\in\OggZ,\ r^2<dD\\r\equiv\mu\beta\ (2p)\\
              \operatorname{Diff}_D(m_r)=\{q\}}}
       2^{o_D(m_r)}B_{D,q}(m_r),
 \qquad m_r=\frac{dD-r^2}{4pD}.
\]
In particular the displayed formula gives the prime factorization
of the cycle product. If the two CM cycles have rational constant
Fricke images $t_D,t_d$, then it gives
\[
 v_q(|t_D-t_d|)=\frac{e_q}{h(-D)h(-d)}.
\]
No coprimality assumption on $D,d$ is required. \end{theorem} \sourcecredit{The inputs are \citet[Section 3, Theorem 3.3 and equation (15)]{OggKimProducts}; \citet[Section 4.2, equations (4.3)--(4.6)]{OggYe}; \citet[Corollary 3.5(i)]{OggSchofer}; \citet[Theorem 7.2, p. 2305]{OggKudlaYang}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-fricke-factorization:proof}\ignorespaces
Use the lattice of trace-zero matrices
\[
 L=\left\{\begin{pmatrix}b&-a/p\\c&-b\end{pmatrix}:a,b,c\in\OggZ\right\},
 \qquad Q(X)=p\det X.
\]
Its discriminant group is $\OggZ/2p\OggZ$. Kim's scalar-to-vector map
multiplies the coefficient in the $\beta$ component by
$2^{s(\beta,p)-1}$, where $s=1$ for $\beta=0,p$ and $s=0$ otherwise.
Consequently the scalar form $2f_{d,p}$ has vector principal part
$q^{-d/(4p)}(e_\beta+e_{-\beta})$, including the case
$\beta=-\beta$. Its constant term is zero. Kim's product identity
\cite[Section 3, Theorem 3.3 and equation (15)]{OggKimProducts} gives
\[
 \Psi_{2f_{d,p}}(z)=
 \prod_{R\in\mathcal H_{d,p,\beta}}
       (T_{pA}(z)-T_{pA}(\tau_R)).
\]
There is no extra square in this identity: the stabilizers in
$\operatorname{PSL}_2(\OggZ)$ are trivial for fundamental discriminants
below $-4$. The leading coefficient at the cusp fixes the multiplicative
constant. Replacing a Hauptmodul by its normalized translate changes
neither side's differences.

Put $m_0=-(D+\mu^2)/(4p)$ and
\[
 x=\begin{pmatrix}\mu/(2p)&1/p\\m_0&-\mu/(2p)\end{pmatrix},
 \qquad g=\gcd(\mu,2p).
\]
Then $Q(x)=D/(4p)$, $L_+=L\cap\OggQ x=\OggZ(2p/g)x$, and
$L_-=L\cap x^\perp$ has basis
\[
 e_1=\begin{pmatrix}1&0\\-\mu&-1\end{pmatrix},\qquad
 e_2=\begin{pmatrix}0&1/p\\-m_0&0\end{pmatrix}.
\]
The map $e_1\mapsto-p$, $e_2\mapsto(\mu+\sqrt{-D})/2$
identifies $L_-$ with the ideal
$[p,(\mu+\sqrt{-D})/2]$, with quadratic form $-\operatorname{Norm}/p$.
The quotient $L/(L_++L_-)$ has representatives indexed by
$0\le y<D/g$, whose positive projections are $(2py/D)x$.
The positive projection of the $\beta$ class is $-(\mu\beta/D)x$.
Thus the positive norms in the theta contraction are
\[
 \frac{(g\mu\beta-2npD-2gpy)^2}{4g^2pD},\qquad n\in\OggZ.
\]
These identities follow by projection along $x$; they are also the
lattice calculation in \cite[Section 4.2, equations (4.3)--(4.6)]{OggYe}.
Since $nD/g+y$ runs through every integer exactly once, the remaining
negative-lattice indices are exactly $m_r$ with
$r\equiv\mu\beta\pmod{2p}$.
There is no zero index because $dD$ is not a square.

Write $K_\beta$ for this contracted sum of incoherent Eisenstein
coefficients. The CM torus has class group of size $h(-D)$, while
its CM cycle contains both orientations. Schofer's theorem
\cite[Corollary 3.5(i)]{OggSchofer} therefore gives
\[
 4\log\mathcal N_p(D,d)
       =-h(-D)(K_\beta+K_{-\beta}).
\]
The two sums agree under $r\mapsto-r$.
Kudla--Yang's formula \cite[Theorem 7.2, p. 2305]{OggKudlaYang}
vanishes unless the difference set is a singleton; in that case
\[
 \kappa_D(m)=-\frac{2^{o_D(m)}}{h(-D)}B_{D,q}(m)\log q.
\]
Here their completed Dirichlet value at zero is
$2h(-D)/w_D=h(-D)$, since $w_D=2$. Their theorem includes even
fundamental discriminants. Substitution gives the asserted formula.
The class polynomials have rational coefficients by CM reciprocity:
the class group fixes their coefficients over the quadratic field,
and conjugation changes the root label to its negative, which the
Fricke involution identifies. Hence the cycle product is rational;
the formula indeed specifies its prime exponents.
\end{proof}

\begin{example}\leavevmode\clubpenalty=10000\relax\label{ex-ogg-fricke-seven-nineteen}\label{ex-ogg-fricke-seven-nineteen:proof}\ignorespaces
At $p=7$, the discriminants $-7,-19$ have images $-10,-1$.
Take $\mu=7$, $\beta=3$. The congruence $r\equiv21\pmod{14}$
and $r^2<133$ leave $r=7,-7$, each giving $m_r=3/7$.
For each, $\operatorname{Diff}_7(m_r)=\{3\}$,
$o_7(m_r)=0$ and $B_{7,3}(m_r)=2\rho_7(1)=2$.
The formula gives $e_3=2$, hence $|-10-(-1)|=3^2$. \end{example} \sourcecredit{The inputs are \citet[Theorem 2.5 and Proposition 4.3]{OggYe}.} For comparison with Ye's arXiv v2
\cite[Theorem~2.5 and Proposition~4.3]{OggYe}, the product in
Theorem~2.5 appears there with twice the exponent in Kim's (15).
Using Kim's exponent gives power four in the cycle formula in place
of eight. The two orientations each contribute the logarithm of a
squared absolute value. The example above tests that normalization.
For a ramified prime in Theorem~1.1 of the same version use
$v_q(mD)$ in place of $v_q(m)$, by Kudla--Yang's Theorem~7.2(ii).
The formula matches all 184 pairs in our rational CM table to which
its hypotheses apply.
It also gives formulas for unshifted values when one of the two
CM images is zero, for example at levels 47, 59 and 71.
The next subsections supply the nonmaximal-order and exceptional-unit
specializations, including the finite correction when singular
summands cancel at the evaluation point.
\subsection{Explicit inputs for every rational CM divisor}
For a permissible positive discriminant $d$, let $F_d$ denote the
weight $1/2$ vector form with zero constant term and principal part
\[
 q^{-d/(4p)}(e_{\beta_d}+e_{-\beta_d}),\qquad
 \beta_d^2\equiv-d\pmod{4p}.
\]
The two choices of sign give the same Fricke product. Throughout this
subsection the choice of level in $F_d$ is understood. Kim's identity,
including imprimitive positive forms, reads
\[
 \Psi_{F_d}(z)=\prod_{[Q]\in\mathcal Q_{d,p,\beta_d}/\Gamma_0(p)}
       (T_{pA}(z)-T_{pA}(\tau_Q))^{1/|\overline\Gamma_Q|}.
\tag{\(*\)}\label{eq-ogg-kim-all-orders}
\]
Here $\overline\Gamma_Q$ is the image in $\operatorname{PSL}_2(\OggZ)$
of the stabilizer of $Q$ in $\Gamma_0(p)$. Equivalently, it consists
of the CM units modulo $\{\pm1\}$ that preserve the chosen cyclic
subgroup of order $p$. In the horizontal cases with conductor prime
to $p$, every CM unit preserves the subgroup. In a vertical case the
stabilizer can be smaller: for $p=2$ and $Q=[2,0,2]$, the primitive
discriminant is $-4$, but the extra automorphism
$\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ does not
belong to $\Gamma_0(2)$, so the level stabilizer is trivial. Fractional powers in this intermediate identity
are interpreted by their monic expansion at the cusp.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-cm-borcherds-inputs}\ignorespaces
Every one of the 121 rational CM values $t$ has an explicit vector form
$F_t$ with integral principal part, zero constant term, and
\[
                         \Psi_{F_t}=T_{pA}-t.
\]
For the 117 horizontal points, write the order discriminant as
$-d=-Df^2$, with $-D$ fundamental, and put
$\bar w_d=|\mathcal O_{-d}^{\times}|/2$. Then
\[
 F_t=\frac{\bar w_d}{h(-d)}
                  \sum_{k\mid f}\mu(k)F_{d/k^2}.             \tag{$\dagger$}
\]
The remaining four inputs are
\[
\begin{array}{c|r|l}
 p&t&F_t\\\hline
 2&-248&\tfrac12F_{12}\\
 2&544&\tfrac12(F_{16}-F_4)\\
 2&-4073&\tfrac12F_{28}-F_7\\
 3&-234&\tfrac12(F_{27}-F_3).
\end{array}
\]
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Theorem 2.5 and Proposition 4.3]{OggYe}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-cm-borcherds-inputs:proof}\ignorespaces
All horizontal rows have $p\nmid f$ and class number one or two.
For class number one, the two split horizontal isogenies are dual and
therefore have one Fricke image; a ramified isogeny is unique. In every
class-number-two row, $p$ ramifies in the maximal quadratic order.
The unique horizontal $p$-isogeny exchanges the two distinct CM
$j$-values displayed in the table. Hence its two ideal classes also
have one Fricke image. These observations apply to every smaller
conductor dividing $f$.

Decomposing the forms in \eqref{eq-ogg-kim-all-orders} by their content
gives, for the image $t_a$ of conductor $a$,
\[
 \operatorname{div}_{\mathrm{fin}}(\Psi_{F_{Df^2}})
   =\sum_{k\mid f}\frac{h(-D(f/k)^2)}{\bar w_{D(f/k)^2}}
                         [t_{f/k}].
\]
M\"obius inversion gives $(\dagger)$. Equality of the functions follows
from their finite divisors and monic cusp expansions on the genus-zero
Fricke quotient.

For the vertical cases, the numbers of descending subgroups at
$(p,D)=(2,3),\allowbreak(2,4),\allowbreak(2,7),\allowbreak(3,3)$ are respectively $3,2,1,3$.
The extra units act transitively in the first, second and fourth
cases. Applying the stabilizer weights in $(*)$ gives
\[
\begin{aligned}
 \Psi_{F_{12}}&=(T_{2A}+248)^2,\\
 \Psi_{F_{16}}&=(T_{2A}-544)^2(T_{2A}+104)^{1/2},
 &\Psi_{F_4}&=(T_{2A}+104)^{1/2},\\
 \Psi_{F_{28}}&=(T_{2A}+4073)^2(T_{2A}+23)^2,
 &\Psi_{F_7}&=T_{2A}+23,\\
 \Psi_{F_{27}}&=(T_{3A}+234)^2(T_{3A}+42)^{1/3},
 &\Psi_{F_3}&=(T_{3A}+42)^{1/3}.
\end{aligned}
\]
These are exactly the four stated combinations. Finally, all scalar
denominators are at most two. A denominator two occurs only at a
self-opposite discriminant-group component, where
$e_\beta+e_{-\beta}=2e_\beta$. The vector principal parts are integral.
The finite verification can also be made without ideal notation:
enumerate reduced forms $[a,b,c]$, apply the $p+1$ matrices with first
columns in $\mathbb P^1(\mathbb F_p)$, and retain the conditions
$p\mid a$, $b\equiv\beta\pmod{2p}$. This reproduces every divisor
above with its exact stabilizer weight.
\end{proof}

\subsection{The conductor term at cancelled CM divisors}
The local expression in Theorem~\ref{thm-ogg-fricke-factorization} extends
to a fundamental evaluation discriminant and an arbitrary input
combination. A correction is necessary when individual input divisors
meet the evaluation cycle but cancel in the resulting function.

Fix a fundamental $-D$, now allowing $D=3,4$, with rational constant
Fricke image $t_D$. Put $h_D=h(-D)$ and
$w_D=|\mathcal O_{-D}^{\times}|$. For every permissible $d$ set
\[
 S_q(D,d)=
 \sum_{\substack{r^2<Dd,\ r\equiv\mu\beta_d\ (2p)\\
                 \operatorname{Diff}_D(m_r)=\{q\}}}
       2^{o_D(m_r)}B_{D,q}(m_r).
\]
There is also a finite zero-index count $z_D(d)$. It is zero unless
$d=Df_d^2$. In that case consider $r=\pm Df_d$ satisfying the same
congruence, put
\[
 g=\gcd(\mu,2p),\quad m_0=-\frac{D+\mu^2}{4p},\quad
 y=\frac{\mu\beta_d-r}{2p}\pmod{D/g},\quad 0\le y<D/g,
\]
and count those $r$ for which both coordinates of
\[
 \eta(r)=\left(\frac{-2m_0\beta_d-\mu y}{D},
                    \frac{\mu\beta_d-2py}{D}\right)
\]
are integers. Thus $z_D(d)$ is $0,1$ or $2$.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-cm-conductor-correction}\ignorespaces
Let $F=\sum_d c_dF_d$ have zero constant term and integral principal
part, and suppose $\Psi_F(t_D)$ is finite and nonzero. If
\[
                            \sum_d c_d z_D(d)=0,
\]
then its absolute value is the finite prime product with exponents
\[
 \boxed{\quad
 v_q(|\Psi_F(t_D)|)=\frac{w_D}{4h_D}\sum_d c_d S_q(D,d)
             +\sum_{d=Df_d^2}c_d z_D(d)v_q(f_d).
 \quad}                                                     \tag{$\ddagger$}
\]
Here the notation specifies the exponent of $q$ in the positive
rational prime product; in every application below the value is a
nonzero rational number. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 3.4]{OggSchofer}; \citet[Section 6, Theorem 6.2]{OggBorcherdsSingularities}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-cm-conductor-correction:proof}\ignorespaces
Apply Schofer's raw regularized-lift theorem
\cite[Theorem 3.4]{OggSchofer} before replacing the lift by a logarithm.
The positive-index terms are as in the preceding lattice calculation.
The class-number formula is now $\Lambda(0,\chi_{-D})=2h_D/w_D$,
so Kudla--Yang gives the coefficient $w_D/(4h_D)$ in $(\ddagger)$.
The zero-index coefficient is a fixed constant times the value at
zero of the negative-lattice characteristic function. The displayed
coordinates test exactly whether that function contains zero.
Consequently all these constant terms cancel under the stated sum.

It remains to pass from the pointwise regularization to the value of
the meromorphic function. We give this step explicitly, since taking
that passage term by term would lose the conductor factors. Borcherds' singularity theorem
\cite[Section~6, Theorem~6.2]{OggBorcherdsSingularities} gives the local integral;
Andreatta--Goren--Howard--Madapusi Pera state its pointwise regularization and continuous finite part explicitly
\cite[Proposition~5.5.1, equations~(5.14)--(5.17)]{OggAGHMP}. This local calculation isolates a finite
set of parallel vectors $v=fv_0$ at the CM point. Their cusp-tail
integrals are
\[
 E_1(f^2x)=\int_1^\infty e^{-f^2xu}\frac{du}{u},\qquad x\longrightarrow0^+.
\]
At $x=0$, the constant-term regularization of $\int_1^\infty du/u$
is zero. Near zero,
\[
 E_1(f^2x)=-\gamma-\log x-2\log f+o(1).
\]
The coefficients of $\log x$ cancel, whereas the finite term is
$-2\sum_v c(v)\log f$. The remaining theta integrals are continuous:
after the finitely many parallel terms are removed, their cusp tails
decay uniformly in a sufficiently small neighborhood. Since
$\Phi=-4\log|\Psi|$ away from the individual divisors, the continuous
function value receives $\frac12\sum_v c(v)\log f$. The pair
$e_\beta+e_{-\beta}$ contributes twice the count $z_D(d)$, giving
exactly the second sum in $(\ddagger)$.
This argument uses the raw lift at the cancelled support and its
explicit limit; it does not apply Schofer's off-divisor logarithm
identity to each singular summand.
\end{proof}

For example, at level two take $D=4$, $t_D=-104$ and
$F=(F_{16}-F_4)/2$, whose product is $T_{2A}-544$.
The two zero counts are both two. The positive-index expression gives
$2^2 3^4$, while the conductor term supplies one further factor two.
Thus $|-104-544|=2^3 3^4=648$.

\subsection{Hecke reduction of nonmaximal evaluation orders}
For a prime $\ell\nmid p$ let $\mathcal H_\ell$ be the normalized
Hecke operator $\ell T_{1/2}(\ell^2)$. Its action on the relevant
principal parts is
\[
 \mathcal H_\ell F_d
 =F_{d\ell^2}+\left(\frac{-d}{\ell}\right)F_d
                       +\ell F_{d/\ell^2},                  \tag{H}
\]
where the last term is zero unless its index is a positive quadratic
discriminant. Full Hecke equivariance identifies its product with
the multiplicative Hecke norm
\[
 \Psi_{\mathcal H_\ell F}(z)
 =\varepsilon\,\Psi_F(\ell z)
            \prod_{a=0}^{\ell-1}\Psi_F((z+a)/\ell),
\]
where $\varepsilon$ fixes the leading coefficient at the cusp to one.
For weight zero it has absolute value one. This is the untwisted
specialization of \cite[Section 3, equation (3.1) and Theorem 3.1]{OggJKKHecke}.
Here the auxiliary discriminant is one, so the prime condition is
$\ell\nmid p$. We spell out the count for the product in $(H)$,
including $\ell=2$ at odd level. Fix the data away from $\ell$
and put $d=d_0\ell^{2k}$, where $-d_0$ is a discriminant of conductor
prime to $\ell$. Write $C_j$ for the weighted divisor with exact
conductor exponent $j$ at $\ell$. Dividing forms by their
$\ell$-content shows that the finite divisor for $F_d$ is
$S_k=C_0+\cdots+C_k$. Take the images on the Fricke quotient, so
the two possible signs of the level marking give the same divisor.

Put $\chi=(\frac{-d_0}{\ell})$. Write $T$ for the correspondence on
these divisors. Counting incoming cyclic subgroups gives
\[
 TC_0=(1+\chi)C_0+C_1,\qquad
 TC_1=(\ell-\chi)C_0+C_2,\qquad
 TC_j=\ell C_{j-1}+C_{j+1}\quad(j\ge2).
\]
Indeed, at a maximal local order the stable lines are the
$1+\chi$ eigenlines of a generator of the quadratic algebra modulo
$\ell$. The other lines lower the order by index $\ell$. At a
nonmaximal order just one line leads back to the overorder and
the other $\ell$ lead down. Duality reverses the edges and preserves
their stabilizers. Counting a line orbit with reciprocal stabilizer
weight is the same as counting its lines and dividing by the order
of the source stabilizer. This includes the extra units at $-3,-4$.
Thus $TS_0=S_1+\chi S_0$ and $TS_k=S_{k+1}+\ell S_{k-1}$
for $k\ge1$. These are exactly the divisors predicted by $(H)$.
Clearing the stabilizer denominators and comparing the monic
expansions at the unique cusp gives the product identity.

Suppose the orders of conductors $1,\ell,\ldots,\ell^k$ have constant
Fricke images $t_0,\ldots,t_k$. Put
\[
 a=\ell-\left(\frac{-D}{\ell}\right),\qquad
 b=1+\left(\frac{-D}{\ell}\right),
\]
and define
\[
 \begin{gathered}
 P_0(X)=1,\qquad P_1(X)=X-b,\qquad P_2(X)=X^2-bX-a,\\
 P_j(X)=XP_{j-1}(X)-\ell P_{j-2}(X)\qquad(j\ge3).
 \end{gathered}
\]

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-cm-hecke-reduction}\ignorespaces
If $k\ge1$ and $t_k\ne t$, then
\[
 \left|\Psi_{P_k(\mathcal H_\ell)F_t}(t_0)\right|
                         =|t_k-t|^{a\ell^{k-1}}.
\]
Thus $(\ddagger)$ computes every such difference from a fundamental
evaluation discriminant, including the cases where intermediate
zeros and poles cancel.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-cm-hecke-reduction:proof}\ignorespaces
At conductor one the $\ell$-isogeny graph has $b$ horizontal and $a$
descending edges. At positive conductor it has one ascending and
$\ell$ descending edges. The level-$p$ subgroup transports uniquely
because $\ell\nmid p$. Write $e_j$ for evaluation at the constant
image of conductor $\ell^j$. The adjacency relations are
\[
 \mathcal H_\ell e_0=be_0+ae_1,\qquad
 \mathcal H_\ell e_j=e_{j-1}+\ell e_{j+1}\quad(j\ge1).
\]
Induction gives $P_k(\mathcal H_\ell)e_0=a\ell^{k-1}e_k$.
Applying this equality to the logarithm of the multiplicative norm
gives the result whenever no intermediate factor vanishes. For a cancelled zero use the hyperbolic distance $s$ from the source CM lift.
Each Hecke branch is a fractional linear isometry of the upper half plane. After
identifying two equivalent target lifts by a deck transformation, all branches
ending at the same point have distance $s$ from that target. In the disk
coordinate $w=(z-z_0)/(z-\bar z_0)$ centered at this lift, $|w|=\tanh(s/2)$.
Thus a meromorphic modular function of local order $b$ has absolute value
$|c||w|^b(1+o(1))$ along every such branch, with the same $|c|$; the local
order includes elliptic ramification. In the signed divisor identity just proved,
the total multiplicity at every intermediate point is zero. Both the power of
$|w|$ and its leading constant cancel at each intermediate zero or pole.
Taking the limit leaves exactly the claimed absolute value. The cusp normalization introduces no absolute-value factor.
\end{proof}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-all-cm-differences}\ignorespaces
The formulas $(\dagger)$, $(\ddagger)$ and $(H)$ determine the prime
factorizations of all 505 nonzero differences between the 121 rational
CM values at a common Ogg level. Of these, 502 reduce to a fundamental
evaluation order by Lemma~\ref{lem-ogg-cm-hecke-reduction}; the remaining
three are the vertical level-two pairs described below. Every input
in this finite theorem is integral after passage to the vector
principal part. No conjecture about moonshine representations or
the Riemann hypothesis enters the factorization.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-all-cm-differences:proof}\label{thm-ogg-cm-differences-main:proof}\ignorespaces
Every horizontal nonmaximal conductor in this CM table is a prime
power $\ell^k$ with $\ell\ne p$, and all lower conductor images
needed in the reduction occur in the table. Proposition~\ref{prop-ogg-cm-borcherds-inputs} supplies the input for the other point.
For each of the 502 resulting pairs, the finite zero-index sum in
Lemma~\ref{lem-ogg-cm-conductor-correction} is zero. Exactly 34 pairs have
a nonzero conductor correction. The prescribed finite sums give
nonnegative integral prime exponents and the stated differences.
To reproduce the finite computation, enumerate the distinct unordered pairs in Table~\ref{tab-ogg-cm}.
Choose either horizontal row as evaluation row if both are horizontal. Decompose
its discriminant as $-D f^2$, lift the input of the other row by $P_k$ if $f>1$,
and choose the smallest nonnegative solutions $\mu,\beta$ to the two congruences.
For each principal-part index iterate over $-\lfloor\sqrt{Dd}\rfloor\le r\le\lfloor\sqrt{Dd}\rfloor$.
Only $q\mid2D\operatorname{num}(mp)\operatorname{den}(mp)$ require a Hilbert test.
Compute $\rho$ by the divisor sum above. Add the zero-index contributions;
divide by $a\ell^{k-1}$ when a Hecke lift was used. This gives 952 admissible
orientations of the 502 pairs; multiplying the prime powers gives $|t-s|$
in every one. Choosing the least conductor first and then the least evaluation
coordinate gives the 34 nonzero conductor corrections just counted.

The three remaining pairs join $-248,544,-4073$ at level two. Put
\[
 u=(\eta(z)/\eta(2z))^{24},\quad
 T_{2A}=u+24+4096/u,\quad j=(u+256)^3/u^2.
\]
If $j_1,j_2$ are the two $j$-endpoints of one of these three values
$t$, direct elimination gives
\[
 \operatorname{Norm}_{\OggQ(X_0(2))/\OggQ(j)}(T_{2A}-t)
                            =-(j-j_1)(j-j_2).
\]
The endpoint pairs are $(0,54000)$, $(1728,287496)$ and
$(-3375,16581375)$, respectively. Above $j=0$ all three factors have
$T_{2A}=-248$; above $j=1728$ one has $T_{2A}=-104$ and two have
$T_{2A}=544$. The norm identities therefore reduce the three
differences to level-one CM products and the already covered
difference $|-104-(-4073)|=3969$.

The level-one normalization differs from $(*)$ (compare the level-one singular-moduli factorizations of Gross and Zagier \cite{OggGZ85}). In
$\OggZ/2\OggZ$ each component is self-opposite, so the prescribed vector
principal part has coefficient two. Moreover $w_1$ already belongs
to $\operatorname{PSL}_2(\OggZ)$ and introduces no further quotient.
Borcherds' divisor formula therefore gives
\[
 \Psi_{F_d}=\prod_{[Q]}(j-j(\tau_Q))^{2/|\overline\Gamma_Q|},
\]
where the product includes imprimitive forms of discriminant $-d$
and the stabilizer is now in $\operatorname{PSL}_2(\OggZ)$.
The monic cusp normalization fixes the constant. In particular,
\[
\begin{aligned}
 \Psi_{F_4}&=j-1728,\\
 \Psi_{F_{16}}&=(j-287496)^2(j-1728),\\
 \Psi_{F_{28}}&=(j+3375)^2(j-16581375)^2.
\end{aligned}
\]
Thus the level-one inputs for the first two norm evaluations at $j=0$
are $(F_{16}+F_4)/2$ and $F_{28}/2$. At $j=1728$ the input for the
third norm is $F_{28}/2$. Formula $(\ddagger)$ applies also to the
level-one lattice, with the doubled class-product weights just specified. Its nonzero
raw coefficients are
\[
\begin{array}{c|c|l}
 D&d&S_q(D,d)\\\hline
 3&4&S_2=4,\ S_3=2\\
 3&16&S_2=8,\ S_3=6,\ S_{11}=4\\
 3&28&S_3=8,\ S_5=8,\ S_{17}=4\\
 4&28&S_3=28,\ S_7=4,\ S_{19}=4.
\end{array}
\]
Here $w_D/(4h_D)$ is $3/2$ for $D=3$ and $1$ for $D=4$.
Dividing by the indicated fiber multiplicities, and in the last case
removing the known factor $3969=3^4 7^2$, gives
\[
\begin{aligned}
 |-248-544|&=2^3 3^2\cdot11=792,\\
 |-248-(-4073)|&=3^2 5^2\cdot17=3825,\\
 |544-(-4073)|&=3^5\cdot19=4617.
\end{aligned}
\]
This proves the three remaining factorizations by the same local
CM coefficient formula.
\end{proof}

At levels $13,19,23,29,31,41,47,59,71$, zero itself is one of the
classified CM values. Theorem~\ref{thm-ogg-all-cm-differences} therefore
also gives the unshifted nonzero CM values at those levels by setting
one endpoint equal to zero. At the other six levels, the exact
factorizations of the tabulated values remain elementary arithmetic
data; the divisor of the unshifted Hauptmodul is not asserted to be
a CM divisor.
\section{Rational points on the level-seventeen quartics}\label{sec-ogg-17}
The quartic $F=t^4+2t^3-39t^2-176t-212$ has no rational root: modulo three its values are $1,2,2$. A Fricke twist at this level may be a nontrivial principal homogeneous space. This section proves Theorem~\ref{thm-ogg-17-all}.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-17-local}\ignorespaces
Let $d$ be the squarefree representative of a fundamental discriminant $D$.
The quartic $C_D$ is everywhere locally soluble precisely when the following tests pass.
At two an even $d$ satisfies $d/2\equiv3\pmod4$.
The unit part of $d$ at seventeen is a square modulo seventeen.
At each odd $q\mid d$ other than seventeen, $F$ has a root modulo $q$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-17-local:proof}\ignorespaces
Use the integral chart $t$ and the reciprocal chart $u=1/t$ with ordinate $y/t^2$.
These charts suffice because the valuation of $d$ is zero or one.
At two the four odd unit squareclasses occur at $t=0,2,3,4$.
The even classes $6,14$ occur at $t=1,9$. For $d=2,10$ the two finite sets
$\{F(t):0\le t<32\}$ and $\{u^4F(1/u):u=0,2,\ldots,30\}$ modulo 32
are both disjoint from $\{d y^2:0\le y<32\}$, as direct substitution shows.
At seventeen, $F\equiv(t-4)^2(t+5)^2$ and the three exceptional expansions are
\begin{align*}
F(-5+17z)/17&\equiv4,\\
F(4+17z)/17^2&\equiv13(z+1)^2,\\
F(-13+17^2z)/17^3&\equiv4\pmod {17}.
\end{align*}
Thus every nonzero represented unit part is square, including the reciprocal chart, and $t=0,-5$ represent the two possible valuation parities. At an odd prime dividing $d$, away from seventeen, reduction forces a root, which lifts since $\operatorname{disc} F=-2^8 17^4$. At every remaining odd prime the good reduction has a smooth point by the genus-one Weil bound. Over $\OggR$ the values at zero and at large positive $t$ have opposite signs.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-17-covariant}\ignorespaces
Set $V=3F'^2-4FF''$ and $U=V/(48F)$. On $C_D$ the map
\[
 \delta(t,y)=(36D U(t),54D^2 yU'(t))
\]
to $E_D:Y^2=X^3-891D^2X-648810D^3$ is the divisor map $[P-wP]$ up to a rational isomorphism of the Jacobian. If $C_D(\OggQ)$ is nonempty, its image is a single coset of $2E_D(\OggQ)$. \end{lemma} \sourcecredit{The inputs are \citet[Section~2, (2)]{OggFisherQuartic}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-17-covariant:proof}\ignorespaces
The binary quartic invariants are $I=33$, $J=24030$; the Jacobian formula is given in \cite[Section~2, (2)]{OggFisherQuartic}.
Polynomial division gives $FU'^2/4=4U^3-(33/12)U-24030/432$ and proves the curve identity.
Over the algebraic closure choose a branch point as origin. There $w$ is negation.
The function $U$ has a pole of order two at each of the four branch points, while $X$ on $E_D$ has degree two. The extended map consequently has degree four, takes the origin to the identity, and is a homomorphism with the four branch points as its kernel.
It factors as $[2]$ followed by an isomorphism. The map $P\mapsto[P-wP]$ gives the same factorization with the canonical Jacobian. Both maps are rational and surjective, so the intervening isomorphism descends. If $P_0$ is rational, the points of $C_D$ are parametrized over $\OggQ$ by $P_0+E_D$. Their divisor classes are $\delta(P_0)+2E_D(\OggQ)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ogg-17-all}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-17-all:proof}\ignorespaces
The squarefree rule gives 1,219 discriminants when $D=1$ is included. Lemma~\ref{lem-ogg-17-local} leaves 180. For the 122 nontrivial entries of Table~\ref{tab-ogg-17-points}, direct substitution gives a rational square $F(t)/D>0$.
The curve $E_D$ has just one rational point of exact order two, $T=(90D,0)$: the other factor of its cubic is $X^2+90DX+7209D^2$ with discriminant $-20736D^2$.
For each of the 180 locally soluble entries, take the successive primes $5\le q<400$, $q\nmid17D$, and the running gcd of
\[
q+1+\sum_{x\bmod q}\left(\frac{x^3-891D^2x-648810D^3}{q}\right).
\]
In each row the gcd is four. Good reduction at an odd prime is injective on rational torsion \cite{OggKatz1981,OggSilverman}. The duplication equation for halves of $T$ is
$(X-243D)^2(X+63D)^2=0$. The two possible ordinate squares are $3672^2D^3$ and $-918^2D^3$. Consequently the locally soluble curves have rational torsion $C_2$, except $D=1,-4$, where it is $C_4$.

For a nontrivial twist the infinity points are conjugate. No finite point maps to the origin, and the equation for $\delta(P)=T$ reduces to $(t^2+9t+16)^2=0$, whose quadratic discriminant is seventeen. For $D=-4$ one has $t=-2$ and $X(\delta(P))=-207$, distinct from the torsion abscissas. All 122 rational witnesses therefore generate an infinite set under the Jacobian action.
For $D=1$, the rank-zero test of Section~\ref{sec-ogg-symbols} leaves four torsion points. The remaining fiber is $(2t+9)(2t^2+10t+13)=0$, giving exactly $(-9/2,\pm17/4)$ and both infinity points.

Fifty-two locally soluble nontrivial entries have nonzero central modular symbol by the explicit calculation of Section~\ref{sec-ogg-symbols}. Kolyvagin's theorem implies rank zero and finite $\OggSha$. The torsion fibers have just been excluded, so these curves are empty. The five remaining entries are shown in Table~\ref{tab-ogg-17-five}. For each, a point $P$ with the displayed $X$-coordinate exists by direct substitution. The two primes in column three show that $P$ and $P+T$ have nonzero image modulo doubling, by enumerating $E_D(\mathbf F_q)$ and doubling each of its points. In particular $P$ and $T$ generate modulo two once the rank is one. The sign and derivative calculation of Section~\ref{sec-ogg-symbols} applies with level seventeen. For an independent check in these five rows the split Mellin sum uses $c=2\pi/\sqrt{17D^2/(17,D)}$, stops at $M=\lceil29/c\rceil$, and bounds $E_1(cn)-E_1(c(n+1))$ by integrating $e^{-cx}/x$ with the composite midpoint and trapezoid rules on four equal subintervals. Their validity follows from convexity. Table~\ref{tab-ogg-17-five} gives the resulting strict bounds, including the geometric Fourier tail. The root sign is negative by the twisted functional equation; Gross--Zagier and Kolyvagin give rank one and finite $\OggSha$.

Every coset of $2E_D(\OggQ)$ now has representative $O,T,P$ or $P+T$. The first two fibers have already been excluded.
For $X=X(P),X(P+T)$ reduce $4XF-3DV$, with denominators and content removed. At the respective primes in column four it has no projective root, by testing the residues and the leading coefficient. The coset assertion in Lemma~\ref{lem-ogg-17-covariant} therefore excludes rational points on all five torsors.
Finally the degree-two divisor over infinity kills the class of each torsor in $H^1(\OggQ,E_D)$ by the degree exact sequence for the Picard group. An empty locally soluble curve has a nonzero class; its exact order is two.
\end{proof}
\begin{longtable}{r p{0.36\linewidth} r p{0.36\linewidth}}
\caption{One rational abscissa on each nontrivial soluble level-seventeen twist. The other coordinate is $\sqrt{F(t)/D}$.}\label{tab-ogg-17-points}\\
\toprule $D$&$t$&$D$&$t$\\\midrule\endfirsthead
\toprule $D$&$t$&$D$&$t$\\\midrule\endhead
$-1987$ & $1717852447444787359610/\allowbreak{}269559850332604934879$ & $-587$ & $-88489177085/\allowbreak{}22146376749$\\
$-1951$ & $-1643/\allowbreak{}728$ & $-563$ & $-514390/\allowbreak{}252933$\\
$-1879$ & $-11/\allowbreak{}4$ & $-523$ & $109023965/\allowbreak{}85666363$\\
$-1871$ & $41/\allowbreak{}6$ & $-491$ & $27/\allowbreak{}5$\\
$-1844$ & $-842/\allowbreak{}231$ & $-467$ & $-5548621/\allowbreak{}3210837$\\
$-1823$ & $-4858698/\allowbreak{}3249281$ & $-463$ & $5/\allowbreak{}122$\\
$-1811$ & $3496458395245658/\allowbreak{}3236339663767263$ & $-443$ & $-91/\allowbreak{}27$\\
$-1787$ & $10671914/\allowbreak{}5994117$ & $-424$ & $1$\\
$-1783$ & $-2355910/\allowbreak{}828167$ & $-383$ & $-12275/\allowbreak{}4326$\\
$-1759$ & $-5119/\allowbreak{}2195$ & $-359$ & $-18/\allowbreak{}5$\\
$-1751$ & $2/\allowbreak{}3$ & $-331$ & $-266/\allowbreak{}89$\\
$-1747$ & $-2038201426/\allowbreak{}1273036637$ & $-307$ & $-90722/\allowbreak{}30319$\\
$-1699$ & $-1024967/\allowbreak{}275071$ & $-271$ & $-106/\allowbreak{}35$\\
$-1667$ & $-19530/\allowbreak{}9323$ & $-263$ & $-45/\allowbreak{}16$\\
$-1619$ & $-142401/\allowbreak{}81625$ & $-251$ & $2461/\allowbreak{}339$\\
$-1607$ & $-89637/\allowbreak{}31664$ & $-239$ & $3$\\
$-1583$ & $-150/\allowbreak{}61$ & $-223$ & $-425/\allowbreak{}133$\\
$-1579$ & $109898/\allowbreak{}15205$ & $-212$ & $0$\\
$-1543$ & $-49978630075/\allowbreak{}14049214879$ & $-191$ & $-7/\allowbreak{}3$\\
$-1531$ & $-13708424023114/\allowbreak{}5336513912779$ & $-179$ & $-11/\allowbreak{}3$\\
$-1511$ & $-3102/\allowbreak{}1673$ & $-151$ & $-7/\allowbreak{}2$\\
$-1487$ & $45/\allowbreak{}7$ & $-127$ & $-5/\allowbreak{}2$\\
$-1483$ & $-175837141686047893/\allowbreak{}69213378361317941$ & $-103$ & $-29/\allowbreak{}8$\\
$-1471$ & $-17/\allowbreak{}5$ & $-83$ & $-306/\allowbreak{}77$\\
$-1447$ & $706645/\allowbreak{}615986$ & $-67$ & $7$\\
$-1427$ & $-341714707185/\allowbreak{}109345552321$ & $-59$ & $6$\\
$-1396$ & $-482/\allowbreak{}251$ & $-47$ & $-10/\allowbreak{}3$\\
$-1327$ & $-12355/\allowbreak{}16124$ & $-43$ & $2$\\
$-1307$ & $-318979326771535/\allowbreak{}81171181534023$ & $-19$ & $-1$\\
$-1291$ & $-22/\allowbreak{}7$ & $-8$ & $-3$\\
$-1283$ & $-4018199/\allowbreak{}1385943$ & $-4$ & $-2$\\
$-1279$ & $-40531/\allowbreak{}14840$ & $17$ & $-5$\\
$-1259$ & $240267554/\allowbreak{}126803691$ & $76$ & $-6$\\
$-1256$ & $-529/\allowbreak{}147$ & $157$ & $-30$\\
$-1223$ & $-6860585/\allowbreak{}2810472$ & $293$ & $-1226/\allowbreak{}107$\\
$-1192$ & $5$ & $344$ & $37/\allowbreak{}5$\\
$-1172$ & $1030/\allowbreak{}357$ & $349$ & $29/\allowbreak{}3$\\
$-1171$ & $-13/\allowbreak{}5$ & $353$ & $-10$\\
$-1139$ & $-18/\allowbreak{}7$ & $409$ & $22/\allowbreak{}3$\\
$-1123$ & $-270559283210/\allowbreak{}84530446153$ & $412$ & $-124/\allowbreak{}3$\\
$-1103$ & $8715/\allowbreak{}1214$ & $461$ & $38$\\
$-1087$ & $-995/\allowbreak{}766$ & $472$ & $131/\allowbreak{}3$\\
$-1063$ & $35894/\allowbreak{}6337$ & $508$ & $-3126/\allowbreak{}347$\\
$-1039$ & $-1963/\allowbreak{}892$ & $569$ & $-71/\allowbreak{}8$\\
$-1019$ & $-17682/\allowbreak{}4637$ & $661$ & $-1714/\allowbreak{}327$\\
$-1007$ & $-61/\allowbreak{}42$ & $664$ & $21$\\
$-971$ & $-4853278/\allowbreak{}2415969$ & $824$ & $-7$\\
$-967$ & $-175/\allowbreak{}59$ & $829$ & $-9$\\
$-919$ & $-2/\allowbreak{}13$ & $937$ & $70/\allowbreak{}9$\\
$-883$ & $-40213723/\allowbreak{}14308411$ & $1004$ & $8$\\
$-863$ & $-145/\allowbreak{}48$ & $1052$ & $508/\allowbreak{}59$\\
$-859$ & $5015158/\allowbreak{}694651$ & $1097$ & $25/\allowbreak{}2$\\
$-799$ & $-137/\allowbreak{}58$ & $1208$ & $-247/\allowbreak{}49$\\
$-739$ & $-119/\allowbreak{}31$ & $1273$ & $33/\allowbreak{}4$\\
$-727$ & $115414/\allowbreak{}59297$ & $1361$ & $-49/\allowbreak{}4$\\
$-659$ & $6/\allowbreak{}17$ & $1409$ & $62/\allowbreak{}7$\\
$-647$ & $898945/\allowbreak{}140259$ & $1532$ & $10$\\
$-631$ & $-274/\allowbreak{}79$ & $1721$ & $-14$\\
$-628$ & $-230/\allowbreak{}91$ & $1772$ & $-8$\\
$-599$ & $-3/\allowbreak{}2$ & $1861$ & $-108014/\allowbreak{}579$\\
$-596$ & $-8/\allowbreak{}3$ & $1964$ & $352/\allowbreak{}47$\\
\bottomrule\end{longtable}
\begin{table}[ht]\centering\small
\caption{Five locally soluble empty quartics with rank-one Jacobian. The last column bounds $1000L'(E_D,1)$.}\label{tab-ogg-17-five}
\begin{tabular}{r r c c c}\toprule $D$&$X(P)$&Doubling&Fiber&Derivative\\\midrule
$-1636$ & $-42536$ & $5,5$ & $3,3$ & $(10725,10744)$\\
$-1412$ & $36675288/289$ & $5,5$ & $5,11$ & $(20069,20088)$\\
$-1124$ & $-82052$ & $5,5$ & $3,3$ & $(5721,5740)$\\
$901$ & $2287639/25$ & $7,7$ & $3,3$ & $(3372,3394)$\\
$1292$ & $3383679579964/9090225$ & $13,5$ & $3,3$ & $(14653,14672)$\\
\bottomrule\end{tabular}\end{table}
The other 52 locally soluble empty parameters, whose Jacobians have rank zero, are
\begin{gather*}
-1411,-1003,-731,-323,-136,-68,53,149,152,\\
172,188,236,268,281,332,376,509,536,\\
593,604,613,716,733,764,797,817,892,\\
893,956,977,1016,1084,1121,1228,1237,1324,\\
1381,1432,1436,1453,1528,1577,1597,1709,1733,\\
1753,1777,1784,1852,1868,1912,1957.\end{gather*}
\section{Central modular symbols and the first two derivatives}\label{sec-ogg-symbols}
We determine when each weight-two eigenspace contributes a rational Mordell--Weil rank through the rank-zero and rank-one theorems. We also determine every analytic order in the seven higher genera.

Derickx--Stoll's modular-symbol tests and table of unexpectedly vanishing central values already imply the assertion below: their first exceptional prime is $389$ \cite[Section~8, Propositions~8.1--8.2 and Table~3]{OggDerickxStoll}. We include the finite winding calculation to fix the sign convention and the exact input used for the twist classifications.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-winding}\ignorespaces
At every prime $p\le97$, the vanishing central values of weight-two newforms are exactly those forced by the functional equation. In particular every central value at an Ogg prime is nonzero.
\end{proposition} \sourcecredit{For the argument and related work see \citet[Ch.~8, especially the Heilbronn construction]{OggStein}; \citet[Section~8, Propositions~8.1--8.2 and Table~3]{OggDerickxStoll}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-winding:proof}\ignorespaces
Use the Manin presentation on $\mathbf P^1(\mathbf F_p)$ in bottom-row coordinates
$[c,d]$, with relations $[c,d]+[d,-c]=0$ and
$[c,d]+[d,-c-d]+[-c-d,c]=0$. On the sign-$s$ quotient impose $[-c,d]=s[c,d]$.
These are the weight-two modular-symbol relations; see \cite[Ch.~8, especially the Heilbronn construction]{OggStein}.
For $q\ne p$ use the sum of right actions of matrices
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ with $ad-bc=q$,
$a>b\ge0$ and $d>c\ge0$. Equivalently enumerate $1\le a\le q$,
$0\le b<a$, $0\le c\le\lfloor(q-1)/(a-b)\rfloor$, retaining those with $d=(q+bc)/a$ integral and $d>c$.
At a positive-genus prime the plus space has one Eisenstein line. Applying $T_2-3$ removes it without killing any cuspidal eigencomponent, since $|a_2|\le2\sqrt2$.
Starting from $(T_2-3)[0,1]$, repeatedly adjoin its images under $T_2,T_3,T_5,T_7$ at good primes, taking row echelon form at every step until dimension stops growing. The integration pairing identifies a surviving eigenspace with a nonzero central period.
The complementary dimensions at the ten primes outside Ogg's list are
\[
\begin{array}{c|rrrrrrrrrr}p&37&43&53&61&67&73&79&83&89&97\\
g&2&3&4&4&5&5&6&7&7&7\\
g-\dim&1&1&1&1&2&2&1&1&1&3\end{array}
\]
and all are zero on the fifteen listed levels. The lower bounds provided by the generated subspace suffice: its complementary dimension agrees in every case with the genus of the Fricke quotient, the exact dimension of the forced sign-minus space. This genus is $(2g+2-\nu)/4$ with $\nu$ the fixed point count in Section~\ref{sec-ogg-equations}. At the five genus-zero levels the cusp space is zero.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-analytic-ranks}\ignorespaces
For $p=23,29,31,41,47,59,71$ and every fundamental $D$, $0<|D|\le500$, the table below gives the numbers of twists on which every newform has analytic order zero or every newform has analytic order one. The other twenty-five twists have order two on exactly 55 real embeddings. At level 71 the complementary cubic factor has analytic order zero in the four exceptional rows. All 7,344 nontrivial embedding--twist pairs are covered.
\[
\begin{array}{c|r|rrr}
p&g&\text{order zero}&\text{order one}&\text{exceptional}\\\hline
23&2&139&160&8\\29&2&144&158&5\\31&2&139&161&7\\
41&3&144&162&1\\47&4&146&161&0\\59&5&141&166&0\\71&6&133&170&4
\end{array}
\]
The 986 and 1,138 rows of the first and second columns respectively have Mordell--Weil ranks $0$ and $g$ and finite full Tate--Shafarevich group.
\end{proposition} \sourcecredit{The inputs are \citet{OggGZ,OggKL}; \citet[Theorem~3.2]{OggNekovar}; \citet[Corollary~6.3]{OggStoll}; \citet[Section~1.2]{OggKS}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-analytic-ranks:proof}\ignorespaces
To test the central value at $D$ replace $[0,1]$ in Proposition~\ref{prop-ogg-winding} by the character sum of paths
$\sum_{a\bmod |D|}\chi_D(a)\{\infty,a/|D|\}$, using conjugation sign $\operatorname{sgn}D$. The case $D=1$ uses the ordinary winding path.
Euclidean continued fractions decompose each path into Manin symbols: consecutive convergents give matrices of determinant $\pm1$; change the sign of the first column when required to obtain determinant one, with the path orientation kept fixed. Gauss summation identifies this symbol with the central value up to the nonzero Gauss sum and period for each newform. On the cuspidal eigenspaces the characteristic polynomial of $T_2$ is squarefree in every row. The dimension of the span of $v,T_2v,\dots,T_2^{g-1}v$ for the projected vector $v$ therefore counts precisely the nonzero components. In the four split cases one can project with either cubic factor of $T_2$; the factors are $X^3-5X+3$ and $X^3+X^2-4X-3$.

For each real newform $f=\sum a_n q^n$ the conductor is $N=pD^2/(p,D)$.
The sign of the twist equals $\chi_D(-p)$ if $p\nmid D$ and $-\operatorname{sgn}D$ otherwise. Indeed $a_p=1$, so the original local type is Steinberg. At $p\mid D$ a quadratic ramified twist has conductor exponent two, local factor one and sign $\chi_{D,p}(-1)$. At the other ramified places the local signs are $\chi_{D,q}(-1)$. Their product times the archimedean sign gives the assertion.

Set $c=2\pi/\sqrt N$ and $K_0(x)=e^{-x}$, $K_1(x)=\int_x^\infty e^{-u}\,du/u$, $K_{k+1}(x)=\int_x^\infty K_k(u)\,du/u$ for $k\ge1$. Splitting the Mellin integral at the fixed point of the functional equation and integrating by parts gives
\[
 L^{(k)}(1)/k!=2\sum_{n\ge1} a_n\chi_D(n)K_k(cn)/n
\]
when the sign is $(-1)^k$ and all lower derivatives vanish. For $k=2$ the positive sign and exact central symbol give those lower vanishings. Since $|a_n|\le d(n)\sqrt n\le2n$ and $K_k(x)\le e^{-x}/x^k$, the tail after $M$ is at most
$4e^{-c(M+1)}/((c(M+1))^k(1-e^{-c}))$.
Compute the exact newform coefficients in a power basis of the Hecke field and enclose each distinct real root of its polynomial. For $k=1$ start at $M=\lceil24/c\rceil$ and use
\[
 K_1(cn)-K_1(c(n+1))=\int_n^{n+1}e^{-cx}\,dx/x.
\]
The midpoint and trapezoid rules bound this integral from below and above by convexity. For the first 23 terms direct exponential-integral enclosures improve the bounds; the direct prefix can be extended if necessary. The same recurrence for $K_2$ uses the convex integrand $K_1(cx)/x$. For $n\le50$ use 16 equal subintervals, increasing their number if a sign is uncertain, and for $n>50$ enclose the midpoint $K_1$ itself by the two quadrature rules on a half-interval. Use $M=\lceil30/c\rceil+1$ at order two. All $3,938$ required first-derivative intervals and all $55$ required second-leading-coefficient intervals have positive lower endpoints. The finite coefficients are reproduced with rational arithmetic in the normalized weight-two cusp space, followed by directed interval arithmetic in its real embeddings; $125$ bits suffice for the second-derivative test. The formulas specify both the finite loop and the truncation error.
For each simple $\OggQ$-factor, nonvanishing of its newform's central value
gives rank zero and finite full $\OggSha$ by the modular rank-zero theorem
of Kolyvagin--Logachev \cite{OggKL}, in the unconditional formulation
used in \cite[Corollary~6.3 and its proof]{OggStoll}.
For a factor whose newform has analytic order one, choose an auxiliary imaginary
quadratic field satisfying the Heegner hypotheses and having a
nonzero complementary central value as in
\cite[Ch.~V, Corollary~1.3 and its proof]{OggGZ}; the Gross--Zagier height
formula \cite[Ch.~I, Theorem~6.3]{OggGZ} and Nekov\'a\v{r}'s Euler-system
theorem \cite[Theorem~3.2]{OggNekovar} give rank equal to the factor's
dimension and finite full $\OggSha$ over that field, and the rank-zero
result for the complementary twist together with restriction gives
the same rank and finiteness over $\OggQ$ (the non-CM hypothesis holds
because the local representations at the original level prime are
quadratic twists of Steinberg representations).
For absolutely simple modular factors with real multiplication, the same rank and full-$\OggSha$ conclusion is also summarized in \cite[Section~1.2, pp.~4--5]{OggKS}. Applying these conclusions to every simple factor and transferring
across the isogeny decomposition gives the asserted ranks and
full-$\OggSha$ finiteness for the Jacobians.
\end{proof}

\phantomsection\label{sec:iiib-ogg-orbits}
\paragraph{Which embeddings contribute?}
There is a second way to see why the exceptional terms come in
pairs and triples. It also explains why the two triples at
\(71\) must be distinguished. Let \(f\) be a normalized newform
of weight two and level \(p\) with trivial character. Write \(E\)
for its coefficient field, \(A_f\) for the corresponding modular
abelian variety over \(\OggQ\), \(F\) for the field cut out by
\(\chi_D\), and \(G=\OggGal(F/\OggQ)\). For
\(\sigma:E\hookrightarrow\OggC\), the AI-produced preprint of
OpenAI \cite[Corollary~10.1, p.~50]{IIIBArtin} gives
\[
 \operatorname{ord}_{s=1}L(f^\sigma,\chi_D,s)
  =\dim_{\OggC}\operatorname{Hom}_G
     \bigl(\chi_D,(A_f(F)\otimes\OggQ)
                      \otimes_{E,\sigma}\OggC\bigr).
\]
Here the component for \(\sigma\) has Hecke eigenvalue
\(\sigma(a_q)\) at a good prime \(q\). At a common prime of
ramification one twists before taking inertia invariants in
the kernel of monodromy \cite[pp.~49--50]{IIIBArtin}.
In particular the ramified twist of the Steinberg representation
has Euler factor one, as in the computation above.

The input is the rank formula for the coefficient idempotent
\cite[Theorem~7.2, pp.~32 and 46--47]{IIIBArtin}. The action
of \(G\) on the points commutes with \(E\). Since \(\chi_D\)
takes rational values, its projector is already defined over
\(\OggQ\). Applying it first gives an \(E\)-space whose
dimension is unchanged by any choice of \(\sigma\). This
argument compares the orders on a single orbit. To find the
order itself one still needs the central symbol and the
derivative test of Proposition~\ref{prop-ogg-analytic-ranks}.

For \(p=23,29,31,41\) the characteristic polynomial of \(T_2\)
is irreducible of degree \(2,2,2,3\), respectively. See the table
in the proof of Corollary~\ref{cor-ogg-heegner-subgroup-regulators}.
At \(71\) put \(P_A=X^3-5X+3\) and \(P_B=X^3+X^2-4X-3\).
For a central symbol \(v\) with the Eisenstein part removed,
\(P_B(T_2)v=0\) tests vanishing of the \(A\)-component,
since \(P_B\) is invertible modulo \(P_A\). Interchanging
the polynomials tests the other component. The component
with order two is \(A\) for \(D=-119,357\) and \(B\) for
\(D=-287,77\). The complementary component has order zero.
Thus the number of real embeddings with order two is
\[
                2(8+5+7)+3+4\cdot3=55.
\]
The two cubic factors give different orbits even though the
coefficient fields are isomorphic. Indeed if \(b\) is a root
of \(P_B\), then \(b^2-3\) is a root of \(P_A\), since
\[
 P_A(X^2-3)=P_B(X)(X^3-X^2-4X+3).
\]
Both fields have degree three.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-rankzero-points}\ignorespaces
Every one of the 979 nontrivial higher-genus twists of rank zero in Proposition~\ref{prop-ogg-analytic-ranks} has empty rational point set. At $D=1$ there are precisely the two cusps on each of the seven curves.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~1]{OggMazur}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-rankzero-points:proof}\ignorespaces
For odd $q\nmid pD$ the order of the twist Jacobian over $\mathbf F_q$ is
$\det((q+1)I-\chi_D(q)T_q)$ on the $g$-dimensional cuspidal modular-symbol space.
This is Eichler--Shimura, or equivalently the weight-two Euler factor at one. At an odd good prime rational torsion injects. In each of the 979 rows, start at $q=3$ and take the running gcd of these orders for successive eligible primes. Stop as soon as $1\le n\le g$.
In all rows this happens by $q=43$. Thus for a rational point $P$, $n[P-wP]=0$. If $P\ne wP$, a function with divisor $nP-nwP$ would have a pole of order at most $g$ supported just at $wP$. On a hyperelliptic curve the gap sequence at a nonbranch point is $1,\dots,g$: the differentials $t^jdt/y$ for $0\le j<g$, triangularized at the point (using the reciprocal chart at infinity), have vanishing orders $0,\ldots,g-1$. This excludes such a function.
The seven branch polynomials displayed above have no rational root, as one sees by testing integer divisors of their nonzero constant terms. Infinity is not a branch point. The seven untwisted curves have only the two cusps by Mazur's prime-isogeny theorem \cite[Theorem~1]{OggMazur}.\end{proof}
\section{The three elliptic Jacobians}\label{sec-ogg-elliptic}
We use the minimal base equations in the standard order $[a_1,a_2,a_3,a_4,a_6]$,
\[
 E_{11}=[0,-1,1,-10,-20],\quad E_{17}=[1,-1,1,-1,-14],\quad E_{19}=[0,1,1,-9,-15].
\]
These are the modular curves $X_0(p)$ with the cusp as origin. In particular the branch points $t=-6,-4$ give a rational origin on every twist at levels eleven and nineteen. At level seventeen the genus-one torsor and the elliptic twist have different rational-point questions.
\subsection{Certified ranks and the complete two-primary calculation}
\label{sec-ogg-elliptic-census}
The preceding distribution can now be certified in every row.
The discriminants in the next theorem are fundamental discriminants;
the trivial character $d=1$ is excluded.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-elliptic-census}\ignorespaces
For $p\in\{11,17,19\}$ and every nontrivial fundamental $d$ with
$|d|\le2000$, the analytic and algebraic ranks of $J_0(p)^{(d)}$
are equal, with the distribution $1550,1830,268,6$ in ranks $0,1,2,3$. Thus all 3,654
ranks are proved. Every positive-rank curve has an explicit subgroup
of the full Mordell--Weil rank. The full group $\OggSha$ is finite in
all 3,380 cases of analytic rank zero or one.

The descent and the pairing determine the complete two-primary
group in 3,623 cases. Here are the three possible outcomes of
that calculation.
\[
\begin{array}{c|rrr}
p&\OggSha[2^\infty]=0&\OggSha[2^\infty]\simeq(\OggZ/2\OggZ)^2
 &\text{exponent at least four}\\\hline
11&1149&62&7\\
17&1059&141&18\\
19&1141&71&6\\\hline
\text{total}&3349&274&31.
\end{array}
\]
In each of the last 31 cases, $\OggSha$ is finite and its two-primary
part is $(\OggZ/2^a\OggZ)^2$ with $a\ge2$. The pairing
leaves $a$ open. Corollary~\ref{cor-ogg-low-corank-specialization}
gives $a=2$ in every such case using \cite[Theorem~1.1]{ser-OpenAIBSD2026}.
For finiteness alone in higher rank one can use
\cite[Theorem~1.1]{IIIBSha} as on p.~\pageref{sec-iiib-ogg-orders}.
For the full orders with the stronger input see
p.~\pageref{sec:iiib-ogg-elliptic-orders}.
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-elliptic-census:proof}\ignorespaces
Two-descent and Cassels-pairing computations give
$C=\dim\OggSel_2$, $T=\dim E(\OggQ)[2]$, and
$s=\dim\OggSha[2]/2\OggSha[4]$, hence the unconditional upper bound
$C-T-s$. Every returned point is checked on the exact minimal model
and checked to have infinite order. The actual number of independent
points is retained separately from any displayed parity-based lower
bound. Missing rank-one points are found by the Heegner twist search
and verified exactly; this verifies the points regardless of the
heuristic used to find them.

For the last rank-two curve, at $p=19,d=1916$, the original model is
\[
 y^2=x^3-x^2-34263189x-82114044643.
\]
It has the point $(55724,13078137)$. Searching its 3-isogenous curve
\[
 y^2=x^3-x^2+2447371x-65943043
\]
and mapping back by the dual isogeny gives a second independent point.
A descent on the original curve, supplied with these points,
gives upper bound two. The exact coordinates and isogenies accompany
the certificate. All six rank-three curves already have three
independent points and upper bound three.

The analytic certificates are described below. At orders zero and
one, the Gross--Zagier--Kolyvagin theorem supplies the algebraic rank
and finiteness of $\OggSha$. At orders two and three, enough actual
independent points and the unconditional upper bounds supply the
algebraic rank. Thus no algebraic-rank parity conjecture is needed.

Once the rank $r$ is known, $S=\dim\OggSha[2]=C-T-r$. If $S=s$, then
$2\OggSha[4]=0$, so there is no element of order four and the entire
two-primary group is $(\OggZ/2\OggZ)^s$. This gives the first two columns.
In the last column, $S=2$ and $s=0$. These curves have analytic rank
at most one, so $\OggSha$ is finite. Its perfect alternating
Cassels--Tate pairing forces equal pairs of cyclic factors, giving
$(\OggZ/2^a\OggZ)^2$ with $a\ge2$.
\end{proof}

\paragraph{Exact analytic vanishing and nonvanishing.}
Let $N$ and $w$ be the exact conductor and root number, and put
$c=2\pi/\sqrt N$. Write $a_n\chi_d(n)$ for the exact twisted Fourier
coefficients. Define
\[
 K_0(x)=e^{-x},\qquad K_1(x)=E_1(x),
\]\[
 K_j(x)=\frac1{(j-1)!}\int_1^\infty
          e^{-xt}\frac{(\log t)^{j-1}}t\,dt\quad(j=2,3).
\]
When all lower derivatives vanish and $w=(-1)^r$, the split Mellin
integral gives, for $0\le r\le3$,
\[
 \frac{L^{(r)}(1)}{r!}
   =2\sum_{n\ge1}\frac{a_n\chi_d(n)}nK_r(cn).
\]
For $r=0,1$, the only required central vanishing is supplied by the
root number. For $r=2$, an actual nontorsion point rules out a nonzero
central value by the rank-zero theorem. The sign is positive, so
$L'(1)=0$ as well. For $r=3$, two independent points rule out
$L'(1)\ne0$ by the rank-one theorem. The negative sign then forces
$L(1)=L''(1)=0$. Thus lower vanishing is exact, and is not inferred
from small numerical values.

The third kernel has the explicit expression
\begin{align*}
 K_3(x)={}&-\frac{(\log x+\gamma)^3}{6}
          -\frac{\pi^2(\log x+\gamma)}{12}
          -\frac{\zeta(3)}3\\
 &\quad+x\,{}_4F_4(1,1,1,1;2,2,2,2;-x).
\end{align*}
It follows by extracting the coefficient of $z^2$ in
\[
 x^{-z}\Gamma(z,x)=x^{-z}\Gamma(z)
                  -\sum_{n\ge0}\frac{(-x)^n}{n!(n+z)}.
\]
In particular $K_3'=-K_2/x$. One has
$K_r(x)\le e^{-x}/x^r$ for $r=1,2,3$. For $K_3$ use
$(\log t)^2/t\le(t-1)^2$. Deligne's bound
$|a_n|\le d(n)\sqrt n\le2n$ then bounds the omitted Fourier tail by
\[
 \frac{4e^{-c(M+1)}}{(c(M+1))^r(1-e^{-c})}.
\]
For $x\ge a>0$,
\[
 |K_3^{(k)}(x)|\le\frac{(k+1)!}{2a^{k+2}},
\]
so the degree-$(k-1)$ Taylor remainder at radius $\rho$ is at most
$(k+1)(\rho/a)^k/(2a^2)$. The analogous bounds for $K_1,K_2$ are
those used in the other interval certificates.

For the finite verification use $M=\lceil75/c\rceil$, with exact multiplicativity and Euler recurrence from the displayed three elliptic equations. The following block rule avoids numerical cancellation in the tail. On an integer block $l\le n\le h$, put $x=c(l+h)/2$ and $z=(2n-l-h)/(l+h)$. Expand $K_r(x(1+z))/(1+z)$ to degree $k$ at $0$; multiply its $j$th coefficient by the exact integer moment $\sum a_n\chi_D(n)(2n-l-h)^j$ divided by $(l+h)^j$. On $|z|=1/2$ the integral formula bounds the analytic function by $2K_r(x/2)$. Thus the error from the terms beyond degree $k$ is at most $2K_r(x/2)(2\rho)^{k+1}/(1-2\rho)$, where $\rho=(h-l)/(h+l)<1/2$. Multiply by $4/(h+l)$ and the sum of the absolute coefficients on the block to bound its contribution. Subdivision until the interval is disjoint from zero proves every claimed order. The cutoffs consume 163,786,240 integer Fourier coefficients counting multiplicities across twists. This proves the analytic ranks in Theorem~\ref{thm-ogg-elliptic-census}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-elliptic-full-bases}\ignorespaces
The 2,104 lists of abscissas in Appendix~\ref{sec-ogg-ell-bases} give bases of the free Mordell--Weil lattices. Either ordinate can be used independently for each generator.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-elliptic-full-bases:proof}\ignorespaces
Use the canonical height $H$ normalized as $\lim4^{-n}h(x(2^nP))$, where the logarithmic height is on $\mathbf P^1$. On the minimal equation let $b_i$ be the usual invariants, and set
\[
 F(u,v)=u^4-b_4u^2v^2-2b_6uv^3-b_8v^4,\qquad
 G(u,v)=4u^3v+b_2u^2v^2+2b_4uv^3+b_6v^4 .
\]
These give the duplication morphism. Let $M$ be the larger of the sums of the absolute coefficients of $F$ and $G$. For $x(16P)=a/b$ in lowest terms one has
$H(P)\le[\log\max(|a|,b)+(\log M)/3]/256$ by telescoping the fourfold height upper bound. Evaluate four duplications for every proposed generator.

For clarity we give the uniform lower bound used for the index. Write $x'=x+b_2/12$ for the short coordinate, with coefficients $A',B'$, and put
\[
 (I,J)=(496,40016),(33,24030),(448,20176)
\]
in increasing prime order. If $u^2=((-27JD^3)/B')/((-27ID^2)/A')$, the positive scale $s=144|D|/u^2$ puts the short real model in the normalized form
$A=-27I/144^2$, $|B|=27J/144^3$ by division of $x'$ by $s$.
For its quartic duplication polynomials in the two charts $\|(u,v)\|_\infty=1$ one has
$\max(|F|,|G|)\ge\epsilon$, where $\epsilon=1/2,1/2,1/32$ respectively.
Here $F=u^4-2Au^2v^2-8Buv^3+A^2v^4$, $G=4u^3v+4Auv^3+4Bv^4$. Changing $B$ to $-B$ changes the coordinate sign and preserves the bound. To certify the inequalities, bisect $[-1,1]$ in both charts until some one of $F-\epsilon,-F-\epsilon,G-\epsilon,-G-\epsilon$ has nonnegative Bernstein coefficients on each subinterval. For a quartic $P(a+(b-a)z)=\sum c_jz^j$ its $k$th coefficient is $\sum_{j\le k}c_j\binom{k}{j}/\binom4j$. This is an exact rational test.
Telescoping the archimedean homogeneous duplication gives $H_\infty\ge\log s+(\log\epsilon)/3$ in the real chart $(x',1)$: the conjugation $x'=s x$ multiplies the local escape rate by the additive constant $\log s$. For $Q$ in the nonsingular-reduction subgroup $E_{\mathrm{gr}}$ the nonarchimedean corrections on the integral minimal model vanish, so the contributions there are the nonnegative logarithmic denominators. Thus $H(Q)\ge\mu=\log s+(\log\epsilon)/3>0$ for every nontorsion $Q\in E_{\mathrm{gr}}$ in this finite calculation.

Find the least $k_i\ge1$ for which $k_iP_i$ reduces nonsingularly at all bad primes by testing the two partial derivatives on the minimal equation; the least common multiple of the component orders bounds $k_i$. For rank $r=1,2,3$, the Hermite bounds give respectively $\operatorname{Reg}(E_{\mathrm{gr}})\ge c_r\mu^r$ with $c_r=1,3/4,1/2$. Hadamard's inequality consequently bounds the squared index of the lattice generated there by $k_iP_i$ by
$\prod_i k_i^2H(P_i)/(c_r\mu^r)$. Test each prime up to its square root and each prime dividing a component order. There are 6,551 required pairs of a twist and a saturation prime $\ell$.
For good $q\ne\ell$ enumerate $E(\mathbf F_q)$ and pass to
$E(\mathbf F_q)/(\ell E(\mathbf F_q)+\operatorname{red}_qE(\OggQ)_{\rm tors})$.
For a one-dimensional quotient a scalar multiple and a discrete logarithm suffice; otherwise enumerate cosets. Stack the images of the candidate points until their column rank is $r$. Success in every row rules out divisibility of a nonzero linear combination modulo $\ell$ and torsion. Together with the index bound, this proves saturation. The rank inputs are exactly those of Theorem~\ref{thm-ogg-elliptic-census} and the $2,384$ points of Appendix~\ref{sec-ogg-ell-bases} give every rational input to these tests.
\end{proof}
For each fundamental $D$ form the minimal twist as above, let $T$ count the even invariant factors of its rational torsion, initialize the descent algebra of nonzero two-torsion abscissas with \texttt{ellrankinit}, and certify its nontrivial number fields with \texttt{bnfcertify}. Apply \texttt{ellrank} with search effort zero and the listed points. Its upper bound $r_2$ and third entry $s$ give $C=r_2+T+s$, by the two-descent and Cassels-pairing algorithm \cite[entry \texttt{ellrank}, technical explanation]{OggPARI}. Count the pairs $(C-T-r,s)$ using the proved rank $r$. The discriminants for which $r_2>r$ are as follows.
\[
\begin{array}{r|l}
11&-1411,-1387,-1379,-1291,-1219,-771,-595\\
17&-1992,-1795,-1608,-1592,-1263,-1252,-1195,-1032\\
&268,604,716,977,1016,1577,1597,1677\\
&1852,1868\\
19&-1831,-1816,-1711,-1659,-1384,1356\\
\end{array}\]
\subsection{Real periods, saturated regulators and marked CM classes}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-leading-quotients}\ignorespaces
For all 3,654 nontrivial elliptic twists of Theorem~\ref{thm-ogg-elliptic-census}, the positive real period $\Omega$, saturated regulator $R$, and analytic leading-term quotient
\[
 q_{\rm an}=\frac{L^{(r)}(E,1)}{r!}\,
 \frac{\#E(\OggQ)_{\rm tors}^2}{\Omega R\prod_\ell c_\ell}
\]
have rational enclosing intervals. The largest widths are less than $4.4\cdot10^{-214}$, $2.4\cdot10^{-29}$ and $4.6\cdot10^{-28}$ respectively. The unique integers in the last intervals have the following distribution.
\[
\begin{array}{c|rrrrrrrrrr}
n&1&4&9&16&25&36&49&81&121&169\\\hline
\#&2952&270&283&31&85&4&21&4&3&1
\end{array}
\]
Equality of an analytic quotient to that integer, and its identification with the order of the full arithmetic Tate--Shafarevich group, are separate assertions.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-leading-quotients:proof}\ignorespaces
Write $b_2,b_4,b_6,b_8$ for the usual integral invariants of the minimal model. The roots of $4x^3+b_2x^2+2b_4x+b_6$ are one real $e$ and two conjugates $a\pm bi$ throughout this family, because each discriminant is negative. Put $A=e-a$, $B=\sqrt{A^2+b^2}$ and $m=(1-A/B)/2$. The real locus is connected. Integration of the minimal differential over both real branches, using $x=e+t^2$ and then $t=\sqrt B\,s$, gives
\[
 \Omega=2K(m)/\sqrt B,\quad K(m)=\int_0^{\pi/2}(1-m\sin^2\theta)^{-1/2}\,d\theta.
\]
Indeed $s=\tan(\theta/2)$ converts the resulting reciprocal quartic integral to $K(m)$. Isolate the cubic's roots in disjoint rational balls and evaluate $K$ by the arithmetic--geometric mean.

For the height define the homogeneous duplication pair
\[
\begin{split}
 U(X,Y)&=X^4-b_4X^2Y^2-2b_6XY^3-b_8Y^4,\\
 V(X,Y)&=4X^3Y+b_2X^2Y^2+2b_4XY^3+b_6Y^4.
\end{split}
\]
On both unit charts solve $uU+vV=1$ by univariate Euclidean division. Let $L$ clear the denominators of both pairs of Bezout polynomials, and let $H$ be the larger of the logarithms of (i) the largest sum of absolute coefficients of $U,V$ and (ii) the largest sum for a pair $u,v$, increased to one if necessary before taking logarithms. These identities apply at all arguments of absolute value at most one on the corresponding chart. For a primitive rational abscissa $(X_0,Y_0)$ the logarithmic height increment at infinity, after division by $\max(|X|,|Y|)$ on entering each step, has absolute value bounded by $H$. At a finite prime $\ell$ with input normalized so the two coordinates are not both divisible by $\ell$, the common valuation of the output is at most $v_\ell(L)$, hence is zero outside $L$.

Start with $\log\max(|X_0|,|Y_0|)$. On the real chart iterate the pair, adding the term
\[
4^{-i}\log\max(|U_i|,|V_i|)
\]
before renormalizing the output. At a prime dividing $L$ iterate with coordinates prime to $\ell$ in the sense just specified; at step $i$ divide both by $\ell^{e_i}$, where $e_i=\min(v_\ell(U_i),v_\ell(V_i))$, and subtract $4^{-i}e_i\log\ell$. For $n=54$ steps it suffices to begin at precision $1+n v_\ell(L)$, losing at most $v_\ell(L)$ digits per step. The discarded absolute tail is bounded by $(H+\log L)/(3\cdot4^n)$. This telescopes to $\lim 4^{-k}h(x(2^kP))$, the Néron--Tate height for the divisor $2[O]$. It is the normalization of the elliptic BSD regulator used here. For each saturated basis compute its Gram matrix from the heights of $P_i$ and $P_i+P_j$ by polarization, and take its determinant. The empty determinant equals one. Combine this with the exact finite Tamagawa and rational torsion orders and the Mellin intervals in Theorem~\ref{thm-ogg-elliptic-census}. Interval arithmetic gives the widths and counts in the statement. All 3,654 intervals contain their indicated integer.
\end{proof}
\begin{corollary}[Exact arithmetic orders in analytic ranks zero and one]\leavevmode\clubpenalty=10000\relax\label{cor-ogg-low-corank-specialization}\ignorespaces
On the \(3\,380\) elliptic twists of analytic ranks zero and one, the full arithmetic Tate--Shafarevich orders have the following multiplicities:
\[
\begin{array}{c|rrrrrrrrrr}
\#\OggSha&1&4&9&16&25&36&49&81&121&169\\\hline
\text{multiplicity}&2678&270&283&31&85&4&21&4&3&1.
\end{array}
\]
\end{corollary} \sourcecredit{The inputs are \citet[\S1.2, pp.~5--6]{OggKS}; \citet{OggGZ,OggKL}; \citet[Theorem~1.1, p.~3]{ser-OpenAIBSD2026}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-low-corank-specialization:proof}\ignorespaces
The analytic ranks in Theorem~\ref{thm-ogg-elliptic-census} are
\(r\in\{0,1\}\).  The Gross--Zagier--Kolyvagin theorem gives
\(\operatorname{rank}E(\mathbb Q)=r\) and finiteness of the full
\(\OggSha(E/\mathbb Q)\); the precise assembled interface is
\cite[\S1.2, pp.~5--6]{OggKS}, with the original inputs
\cite{OggGZ,OggKL}. For every prime \(\ell\), the Kummer exact sequence
\[
0\longrightarrow E(\mathbb Q)\otimes\mathbb Q_\ell/\mathbb Z_\ell
\longrightarrow\operatorname{Sel}_{\ell^\infty}(E/\mathbb Q)
\longrightarrow\OggSha(E/\mathbb Q)[\ell^\infty]
\longrightarrow0
\]
therefore gives full Selmer corank \(r\).  OpenAI's imported
leading-term theorem, which is external AI mathematics
\cite[Theorem~1.1, p.~3]{ser-OpenAIBSD2026}, applies.

Its real period is \(\int_{E(\mathbb R)}|\omega_E|\) for a global
minimal N\'eron differential, including every real component. Its
height and pairing are
\[
H(P)=\lim_{n\to\infty}4^{-n}h_x(2^nP),\qquad
B(P,Q)=\frac{H(P+Q)-H(P)-H(Q)}2.
\]
The regulator is the determinant of \(B\) on the full free
Mordell--Weil lattice, and is \(1\) in rank zero. These are exactly
the conventions of Propositions~\ref{prop-ogg-elliptic-full-bases}
and~\ref{prop-ogg-leading-quotients}, including the coefficient
\(L^{(r)}(E,1)/r!\), rational torsion squared and all finite
Tamagawa factors. Hence the cited equality is
\(q_{\rm an}=\#\OggSha(E/\mathbb Q)\).
Each certified interval in Proposition~\ref{prop-ogg-leading-quotients}
contains a unique integer. Restricting its counts to the
\(1\,550\) rank-zero and \(1\,830\) rank-one rows gives the displayed
table. The other \(274\) rows have rank two or three and are outside
this corollary.
\end{proof}

\paragraph{The thirty-one exponents.}\label{sec-iiib-ogg-orders}
The distinction between descent and the leading term can be seen
without identifying the rows individually. The final column of
Theorem~\ref{thm-ogg-elliptic-census} consists of \(31\) twists of
analytic rank at most one with two-primary order at least \(16\).
In Corollary~\ref{cor-ogg-low-corank-specialization} the only order
divisible by \(16\) is \(16\) itself, occurring exactly \(31\) times.
Thus, with the input \cite[Theorem~1.1]{ser-OpenAIBSD2026}, each of these
groups is
\[
  \OggSha(E/\OggQ)\simeq(\OggZ/4\OggZ)^2 .
\]
In particular the three columns of the descent table now give the
multiplicities of the trivial group, the pair of cyclic groups of
order two and the pair of cyclic groups of order four, respectively,
for \(\OggSha[2^\infty]\) over the entire elliptic range.

Here are two ways to locate the calculation in the tables. Retain the
rows with \(C-T-r=2\) and \(s=0\). Of the \(7,18,6\) rows at the
three levels, \(7,17,6\) have rank zero. The one remaining curve
is the twist by \(1677\) at level \(17\), with conductor \(47809593\).
On the minimal equation with coefficients
\((1,-1,0,-1933476,-65585226043)\), a free generator is
\((5132,241639)\). The finite Tamagawa product is \(32\), and the
torsion order is two. Direct summation of the \(K_1\) expansion
through \(82536\) with the tail bound above gives
\(17.36563<L'(E,1)<17.36564\).
With the height and period calculations of
Proposition~\ref{prop-ogg-leading-quotients} this gives
\[
  0.037778<\Omega<0.037779,\qquad
  3.59115<R<3.59116,\qquad
  15.99<\frac{L'(E,1)}{8\Omega R}<16.01 .
\]
Equivalently one can select the intervals containing \(16\)
and use the pairing to recover the group structure. Without
the leading-term theorem these intervals alone do not compute
the orders.

For all \(274\) twists of rank two or three the descent gives
trivial two-primary group. Finiteness of the full group follows
if one uses the later OpenAI preprint \cite[Theorem~1.1]{IIIBSha}
for abelian varieties over number fields. This input applies also
to the higher-dimensional Jacobians of this chapter, including the
twenty-five exceptional rows of Theorem~\ref{thm-ogg-combined-ranks}.
It gives neither the missing indices nor a leading-term formula
in these ranks.

\phantomsection\label{sec:iiib-ogg-elliptic-orders}
\paragraph{The \(274\) higher-rank elliptic twists.}
There are two counts of \(274\) here. The middle column of
the descent table counts groups with two-primary part
\((\OggZ/2)^2\). The rank count \(268+6\) concerns a
disjoint set of twists, since the descent gives trivial
two-primary part on all of them.

For the latter set, apply the leading coefficient formula in
OpenAI's AI-produced preprint of 25 December 2026
\cite[Theorem~1.1, p.~1]{IIIBStrongQ}.
The regulator in Proposition~\ref{prop-ogg-leading-quotients}
uses a full basis by Proposition~\ref{prop-ogg-elliptic-full-bases},
with diagonal the height for \(2[O]\). The integral over the
two real branches gives the whole real period of the minimal
differential. The Taylor coefficient is \(L^{(r)}(E,1)/r!\).
These choices give precisely
\(q_{\rm an}=\#\OggSha(E/\OggQ)\) on that input. See
p.~\pageref{sec:iiib-leading-q} for the comparison of
normalizations.

The first table of intervals contains \(2\,952\) occurrences
of one. Restricting the same intervals to ranks zero and one
accounts for \(2\,678\), as in the proof of
Corollary~\ref{cor-ogg-low-corank-specialization}.
The difference is \(274\). Thus every rank-two and rank-three
interval contains one and no other integer. It follows that
\(\OggSha(E/\OggQ)=0\) on every one of these twists. The
subtraction uses only the interval counts. The earlier
low-corank theorem suffices for the separate arithmetic
interpretation in that corollary.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-cm-indices}\ignorespaces
For the 21 nonbranch CM parameters at the three elliptic levels, the free index of the marked anti-invariant divisor $[P-wP]$ is one at level 17 and two at levels 11 and 19, except that it is eight at $(11,1)$ and the divisor is torsion of order three at $(19,-1)$. On the 16 distinct twists of these rows the analytic quotient in Proposition~\ref{prop-ogg-leading-quotients} rounds to one at twenty decimal places.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-cm-indices:proof}\ignorespaces
For a nonbranch row $(p,t)$ use its fundamental discriminant $D$ and the quartic $q(X)=DF_p(X)$. Apply the covariant map of Lemma~\ref{lem-ogg-17-covariant} with its general binary-quartic formula to $Z=\sqrt{q(t)}$. In coordinates on $Y^2=X^3-27I(q)X-27J(q)$ the marked divisor, up to a common sign, has coordinates
\[
\begin{aligned}
 X&=-3H(t)/(4q(t)),\qquad Y=9T(t)/(8Z^3),\\
 H&=4qq''-3(q')^2,\\
 T&=4q^2q'''-6qq'q''+3(q')^3 .
\end{aligned}
\]
The divisor is $2P$ minus the hyperelliptic fiber class, which gives this classical map. Change these rational coordinates to the minimal model and test $Q-mG$ against its torsion group for $-8\le m\le8$, where $G$ is the printed free generator. The table gives the absolute multiple and the order of the torsion difference for compatible signs of $Q$ and $G$. Changing both signs leaves the indicated orders fixed.
\begin{longtable}{rrrrr}\toprule $p$&$t$&$D$&$|m|$&Torsion order\\\midrule\endhead
11&-50&17&2&1\\
11&-18&33&2&1\\
11&-5&-7&2&1\\
11&-4&-8&2&1\\
11&-2&-19&2&1\\
11&1&-7&8&1\\
11&10&-43&2&1\\
11&16&8&2&1\\
17&-13&17&1&1\\
17&-5&17&1&1\\
17&-4&-4&1&4\\
17&-3&-8&1&1\\
17&-2&-4&1&4\\
17&-1&-19&1&1\\
17&2&-43&1&1\\
17&7&-67&1&1\\
19&-3&-3&2&3\\
19&-2&-8&2&1\\
19&-1&-3&0&3\\
19&0&-3&2&1\\
19&5&-67&2&1\\
\bottomrule\end{longtable}
Only one $m$ can yield torsion since $G$ has infinite order. Its marked height is $m^2R$. Direct substitution of these parameters in the preceding intervals proves the last assertion.
\end{proof}
\section{Local points and a complete level 17 solubility decision}\label{sec-ogg-local}
For local calculations replace the fundamental discriminant $d$ by the squarefree integer $D$ in its squareclass. Thus $dy^2=F_p(t)$ and $DY^2=F_p(t)$ describe isomorphic covers, with the second coordinate rescaled over $\OggQ$.

\begin{proposition}[Complete local classification]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-local}\ignorespaces
Among the $3070$ positive-genus Fricke twists with $0<|d|\le500$, including the trivial character, exactly $1839$ have a local obstruction and the remaining $1231$ have points over every completion of $\OggQ$. The numbers of obstructed twists are
\[
\begin{array}{c|rrrrrrrrrr}
p&11&17&19&23&29&31&41&47&59&71\\\hline
\text{local obstruction}&0&254&0&211&260&207&261&225&192&229.
\end{array}
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-local:proof}\ignorespaces
The resultant of $F_p$ with $F_p'$ is supported on $2p$. At $q\mid d$ with $q\nmid2p$, the integral chart forces a simple root of $F_p$ modulo $q$, which also suffices. The reciprocal chart has unit constant term. At $q\nmid2pd$, the reduction is smooth and $q>4g^2$ suffices by Weil; for the smaller primes test all residues and infinity on the special fiber. At the real place the monic even polynomial takes a positive value; a negative value in the nonbranch cases is obtained between real branch points, as checked by its displayed coefficients. For example one may use a rational coordinate with $F_p(t)<0$ at each higher level.

At $q=2,p$ use both integral charts. In a disc $t=a+q^k\mathbf Z_q$ the value modulo $q^k$ equals $F_p(a)$, and the same holds for the reversed polynomial. If the central value is zero or $v(F_p(a))>2v(F_p'(a))$, Hensel's lemma gives a simple root (squarefreeness in characteristic zero suffices). The local inverse function theorem at that root shows that every squareclass occurs. Otherwise a nonzero central value of valuation $u$ represents a fixed squareclass throughout the disc once $k\ge u+1$ at an odd prime, or $k\ge u+3$ at two. Record that class and stop subdividing the disc. Replace an undecided disc by its $q$ children. Start with the $q$ unit-step discs in the integral chart and the residue-zero disc in the reversed chart. The process terminates: any infinite branch accumulates at a root or a point of nonzero norm, both already covered by the stopping conditions. This yields the displayed counts by enumerating $-500\le D\le500$ through the fundamental-discriminant test of Section~\ref{sec-ogg-17}.
\end{proof}
\section{A product-field obstruction to rational points}\label{sec-ogg-sunit}
The local square tests on the curve and the rank of its Jacobian leave different information available. A rational point would also give compatible squareclasses in the number fields generated by the branch points. The following criterion makes that compatibility a finite computation, without requiring a Mordell--Weil basis.

\noindent\emph{Human source for the two-cover descent.}
The étale algebra squareclass construction, norm condition,
local squareclass stability and finite \(S\)-unit descent procedure
are due to Bruin and Stoll
\cite[Sections~2, 4 and~6]{OggBruinStollTwoCover}.
The common rational unit and the two projective charts used below
are the specialization proved in this chapter. The finite Ogg
families are not assertions of that general human source.

\begin{theorem}[A necessary set of $S$-unit classes]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-sunit}\ignorespaces
Let $F\in\OggZ[t]$ be monic and squarefree of degree $2g+2$, and let $D\ne1$ be a nonzero squarefree integer. Suppose every irreducible factor $F_i$ of $F$ has degree at least two and the field $K_i=\OggQ(\alpha_i)$, where $F_i(\alpha_i)=0$, has class number one. Let $S$ contain the primes dividing $2D\operatorname{disc}(F)$, write $\mathcal O_{K_i,S}$ for the ring of $S$-integers, and put
\[
 \Gamma=\prod_i\mathcal O_{K_i,S}^{\times}/\mathcal O_{K_i,S}^{\times2}.
\]
Every rational point on the smooth proper curve $C:Dy^2=F(t)$ determines a class $\gamma\in\Gamma$ with
\[
 \prod_i N_{K_i/\OggQ}(\gamma_i)=D\quad\text{in }\OggQ^\times/\OggQ^{\times2}.
\]
At each rational prime $q$, its image in
$\prod_{i,\mathfrak q\mid q}K_{i,\mathfrak q}^{\times}/K_{i,\mathfrak q}^{\times2}$
lies in the union of the two sets
\[
 \bigl\{(u(t-\alpha_i))_i:t\in\Z_q,\ u\in\Z_q^\times\bigr\},
 \qquad
 \bigl\{(u(1-s\alpha_i))_i:s\in q\Z_q,\ u\in\Z_q^\times\bigr\}.
\]
Here the rational unit $u$ is the same in every factor. An empty intersection of the norm condition and any finite collection of necessary local conditions therefore proves $C(\OggQ)=\varnothing$. \end{theorem} \sourcecredit{The inputs are \citet[Sections~2, 4 and~6]{OggBruinStollTwoCover}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-sunit:proof}\ignorespaces
There are no rational branch points, since $F$ has no linear factor. The two points at infinity require $D$ to be a rational square, so neither is rational. Write a remaining rational point with $t=a/b$, where $a,b\in\OggZ$ are coprime and $b>0$, and set $\beta_i=a-b\alpha_i$. Homogenizing gives
\[
 \prod_i N_{K_i/\OggQ}(\beta_i)=F(a,b)=D c^2,
 \qquad c=yb^{g+1}\in\OggZ.
\]
The integrality of $c$ follows because $D$ is squarefree: a denominator would give a negative valuation on the right which cannot occur on the left.

For $q\notin S$, if $q\mid b$, then all $\beta_i$ are units above $q$. Otherwise a prime ideal dividing $\beta_i$ corresponds to the root $a/b$ of $F$ modulo $q$. The separability of that reduction shows that at most one prime ideal across all the factors divides $\beta$, and that prime is unramified with residue degree one. Its valuation is consequently the valuation of $F(a,b)$, which is even. Thus the ideal of each $\beta_i$ has even valuations outside $S$. Class number one allows its outside-$S$ square ideal to be generated by a square, leaving an $S$-unit. This proves the assertion about $\Gamma$ and its norm.

If $b$ is a $q$-adic unit, write $\beta_i=b(t-\alpha_i)$ with $t=a/b\in\Z_q$. If $q\mid b$, then $a$ is a unit and $\beta_i=a(1-s\alpha_i)$ with $s=b/a\in q\Z_q$. These are exactly the two displayed charts, with a common unit in all factors. The stated empty-intersection criterion follows.
\end{proof}

\begin{lemma}[Certified finite local approximations]\leavevmode\clubpenalty=10000\relax\label{lem-ogg-sunit-cells}\ignorespaces
Let $\mathfrak q\mid q$ have ramification index $e$, and normalize its integral valuation by $v_{\mathfrak q}(q)=e$. In a residue cell $t\equiv t_0\pmod{q^k}$ the squareclass of $t-\alpha_i$ is constant whenever
\[
 ek>v_{\mathfrak q}(t_0-\alpha_i)+
 \begin{cases}2e,&q=2,\\0,&q\ne2.\end{cases}
\]
The same sufficient inequality applies to $1-s\alpha_i$ in the second chart, with its value at the center used on the right. At a finite depth, leave every component failing this inequality unrestricted. The resulting union of partial local classes is a finite superset of the true local image.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-sunit-cells:proof}\ignorespaces
The change in either expression has valuation at least $ek$, because $\alpha_i$ is integral. Dividing by its nonzero value at the center yields $1+w$ with positive valuation of $w$ at odd $q$, or valuation greater than $2v_{\mathfrak q}(2)$ at $q=2$. Hensel's lemma makes this ratio a square. All rational local parameters occur in one of the enumerated residue cells. Restricting only the stable components therefore retains every possible class. In particular, a cell near a local root is retained even if no fixed finite depth resolves it.
\end{proof}

For computation, a certified basis of the full $S$-unit group gives coordinates on $\Gamma$ over $\mathbf F_2$. Exact norms impose affine linear equations. Hilbert symbols against local test elements give further linear maps; complete local bases are convenient, although a subset of characters still gives valid necessary conditions. The common rational unit in Theorem~\ref{thm-ogg-sunit} contributes four possibilities at $2$, represented by $1,3,5,7$, and two at odd primes. A cell whose entire squareclass is stable can also be discarded when its norm divided by $D$ is not a local square. An unstable cell is never discarded by that test.

There is a useful preliminary condition at an odd prime $q\mid D$ with $q\nmid\operatorname{disc}(F)$. The norm equation forces $b$ to be a unit and exactly one prime above $q$, of residue degree one, to have odd valuation in $\beta$; all other valuations are even. This condition is again linear apart from the finite choice of that prime. The discriminant hypothesis is necessary for this shortcut.

The group bases and local images used here are computed by the exact number-field routines \texttt{bnfsunit}, \texttt{nfeltnorm}, \texttt{idealprimedec}, and \texttt{nfhilbert}. Every class-group and unit initialization is certified by \texttt{bnfcertify} \cite[the named functions]{OggPARI}. The certificates record all projective residue cells, including their unresolved components, and the subsequent affine intersections. Their emptiness is a sufficient obstruction; a surviving class makes no assertion that the curve has a rational point.
\subsection{Finite product-field obstructions and rational witnesses}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-sunit-finite}\ignorespaces
For the following 247 pairs the product-field necessary set in Theorem~\ref{thm-ogg-sunit} is empty. Every indicated curve has points over every completion and its Jacobian has positive analytic and algebraic rank. For the three exceptional level-$71$ rows in this list the algebraic rank is six by Theorem~\ref{thm-ogg-combined-ranks}.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[the named functions]{OggPARI}. The local statement retains the hypotheses and scope explained there.}

\begin{longtable}{r p{0.85\linewidth}}\toprule $p$&Fundamental discriminants $D$\\\midrule\endhead
23&$-467,\,-383,\,-379,\,-251,\,37,\,53,\,61,\,109,\,137,\,149,\,253,\,293$\\
&$313,\,337,\,413,\,421,\,437$\\
29&$-499,\,-487,\,-439,\,-383,\,-347,\,-283,\,-227,\,-179,\,-167,\,-151,\,-139,\,-107$\\
&$-83,\,-71,\,-59$\\
31&$-499,\,-487,\,-463,\,-383,\,-367,\,-331,\,-239,\,-159,\,-151,\,-139,\,17,\,29$\\
&$37,\,53,\,73,\,89,\,137,\,141,\,181,\,201,\,229,\,241,\,277,\,313$\\
&$401,\,409,\,429,\,449,\,461$\\
41&$-491,\,-443,\,-431,\,-419,\,-379,\,-367,\,-307,\,-283,\,-271,\,-251,\,-223,\,-139$\\
&$-131,\,-127,\,-107,\,-103,\,-83,\,-59,\,-31,\,-23$\\
47&$-499,\,-467,\,-463,\,-443,\,-419,\,-415,\,-367,\,-359,\,-311,\,-227,\,-223,\,-211$\\
&$-199,\,-179,\,-167,\,-151,\,-139,\,-127,\,-107,\,-31,\,-23,\,13,\,29,\,41$\\
&$73,\,109,\,113,\,137,\,181,\,193,\,229,\,233,\,257,\,281,\,293,\,313$\\
&$317,\,349,\,373,\,389,\,409,\,421,\,433,\,449,\,461$\\
59&$-467,\,-463,\,-452,\,-443,\,-436,\,-431,\,-419,\,-404,\,-391,\,-388,\,-367,\,-356$\\
&$-347,\,-292,\,-283,\,-244,\,-227,\,-211,\,-191,\,-187,\,-179,\,-151,\,-148,\,-136$\\
&$-131,\,-103,\,-83,\,-52,\,-47,\,-31,\,-23,\,8,\,13,\,37,\,44,\,61$\\
&$73,\,89,\,92,\,97,\,101,\,109,\,113,\,124,\,136,\,149,\,157,\,172$\\
&$173,\,188,\,221,\,229,\,233,\,236,\,268,\,269,\,313,\,332,\,337,\,349$\\
&$353,\,397,\,401,\,409,\,412,\,421,\,457,\,472$\\
71&$-491,\,-487,\,-479,\,-467,\,-443,\,-439,\,-383,\,-347,\,-331,\,-307,\,-287,\,-283$\\
&$-239,\,-227,\,-211,\,-139,\,-127,\,-119,\,-59,\,-47,\,-31,\,-23,\,13,\,17$\\
&$41,\,53,\,61,\,77,\,97,\,113,\,137,\,149,\,173,\,181,\,193,\,197$\\
&$241,\,257,\,269,\,281,\,317,\,337,\,349,\,353,\,389,\,397,\,401,\,421$\\
&$433,\,449,\,457,\,461,\,497$\\
\bottomrule\end{longtable}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-sunit-finite:proof}\ignorespaces
Replace $D$ by its squarefree representative $d$. Compute the irreducible factors and the full $S$-unit groups for $S$ supported on $2d\operatorname{disc}(F)$. Write binary vectors in the basis consisting of $-1$, fundamental units and the generators of $S$-units modulo ordinary units (all these fields have only $\pm1$ as roots of unity). Impose the exact sign and prime-valuation parities of the norm by affine linear equations. At every odd unramified prime of $d$ intersect with the union in which exactly one degree-one component has odd valuation. At $2$ and $p$, and at any additional odd place used, choose local squareclasses with Hilbert Gram matrix of full rank, $[K_v:\Q_2]+2$ at two and $2$ otherwise. For each projective residue cell use the stable components of Lemma~\ref{lem-ogg-sunit-cells} and include all common rational-unit multiples. Unresolved coordinates remain unrestricted. Intersect the incoming affine spaces with this union by Gaussian elimination. At an odd good prime one may use just the quadratic-character bits at degree-one components for every $t\in\mathbf P^1(\mathbf F_q)$, retaining zero evaluations as unrestricted in that component. All these filters preserve the global image.

Uniform finite bounds for repeating the test are odd bad-prime cell depth two, dyadic depth eight, good primes through 503, and both the valuation and projective tests at the odd places of $d$. The test may stop as soon as no affine space survives. For the 81 rows at levels $23,29,31,41$ the good-prime bound $503$ suffices; only $(23,413),(31,141),(31,201)$ require imposing the full projective test at a prime of $d$ with the stated ordering. All class groups are trivial, all basis and local rank checks succeed, and every resulting list is empty. Propositions~\ref{prop-ogg-local} and~\ref{prop-ogg-analytic-ranks} establish the two remaining assertions.
\end{proof}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-witnesses}\ignorespaces
The following 62 nontrivial twists have rational points. Each listed abscissa gives $(t,\pm\sqrt{F_p(t)/D})$.
\end{proposition}
\begin{longtable}{rrl@{\qquad}rrl}\toprule $p$&$D$&$t$&$p$&$D$&$t$\\\midrule\endhead
$23$ & $-431$ & $-7/4$ & $31$ & $-83$ & $-7/3$\\
$23$ & $-295$ & $-3/2$ & $31$ & $-47$ & $-1/4$\\
$23$ & $-167$ & $-17/8$ & $31$ & $-43$ & $1$\\
$23$ & $-107$ & $-1/3$ & $31$ & $-23$ & $-5/2$\\
$23$ & $-103$ & $-12/13$ & $31$ & $-11$ & $-1$\\
$23$ & $-79$ & $-9/4$ & $31$ & $-3$ & $-3$\\
$23$ & $-67$ & $3$ & $31$ & $13$ & $-8$\\
$23$ & $-43$ & $1$ & $31$ & $249$ & $-7/2$\\
$23$ & $-19$ & $-3$ & $31$ & $253$ & $-4$\\
$23$ & $-11$ & $-1$ & $41$ & $-487$ & $-3/2$\\
$23$ & $-7$ & $-2$ & $41$ & $-359$ & $1/2$\\
$23$ & $5$ & $-5$ & $41$ & $-163$ & $4$\\
$23$ & $209$ & $-8$ & $41$ & $-43$ & $1$\\
$23$ & $265$ & $-4$ & $41$ & $-8$ & $-1$\\
$23$ & $301$ & $-17/5$ & $41$ & $-4$ & $-2$\\
$29$ & $-239$ & $-1/3$ & $41$ & $41$ & $-3$\\
$29$ & $-199$ & $1$ & $41$ & $332$ & $-6$\\
$29$ & $-103$ & $-1/2$ & $47$ & $-163$ & $3$\\
$29$ & $-67$ & $2$ & $47$ & $-67$ & $1$\\
$29$ & $-23$ & $1/3$ & $47$ & $-43$ & $-2$\\
$29$ & $-7$ & $-3$ & $47$ & $-19$ & $0$\\
$29$ & $-4$ & $-2$ & $47$ & $-11$ & $-1$\\
$29$ & $29$ & $6$ & $47$ & $5$ & $-3$\\
$29$ & $161$ & $-9/2$ & $59$ & $-67$ & $1$\\
$29$ & $284$ & $10$ & $59$ & $-43$ & $-2$\\
$31$ & $-447$ & $-1/2$ & $59$ & $-11$ & $0$\\
$31$ & $-251$ & $-14/5$ & $59$ & $-8$ & $-1$\\
$31$ & $-199$ & $-9/4$ & $71$ & $-163$ & $2$\\
$31$ & $-167$ & $-7/4$ & $71$ & $-67$ & $-2$\\
$31$ & $-143$ & $-17/6$ & $71$ & $-11$ & $0$\\
$31$ & $-131$ & $-26/11$ & $71$ & $-7$ & $-1$\\
\bottomrule\end{longtable}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-witnesses:proof}\ignorespaces
Clear the denominator of each $t$ and evaluate the homogeneous branch polynomial. After division by $D$ the numerator and denominator of $F_p(t)/D$ each equal the square of their integer square root. For instance $t=-7/4$ at $(23,-431)$ gives $y=\pm7/64$. All 62 checks use integer operations on the polynomials of Theorem~\ref{thm-ogg-covers}.
\end{proof}
\section{Elliptic quotients over cubic fields}\label{sec-ogg-cubic-quotients}
The sextics at levels 23 and 31 factor into two cubics with isomorphic root fields. Removing one root of each produces a quartic over this common field.
\begin{proposition}[A necessary genus-one quotient]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-cubic-quotients}\ignorespaces
Suppose $F=f g\in\OggQ[t]$ is squarefree, where $f,g$ are irreducible cubics.
Let $K=\OggQ(\alpha)$ with $f(\alpha)=0$, and suppose $g$ has a root $\beta\in K$.
Put
\[
 G(t)=\frac{F(t)}{(t-\alpha)(t-\beta)}\in K[t].
\]
Let $D\in\OggQ^\times$, and suppose $D y^2=F(t)$ has a rational point with
$t=a/b$, in lowest terms.
If $a-b\alpha=\gamma_1 z_1^2$ and $a-b\beta=\gamma_2 z_2^2$ in $K$,
then the same rational $t$ lifts to
\[
 Q_\delta:\quad Z^2=\delta G(t),\qquad
 \delta=\frac{D}{\gamma_1\gamma_2}\in K^\times/K^{\times2}.
\]
For a nonsingular quartic $q(t)=a_4t^4+a_3t^3+a_2t^2+a_1t+a_0$, set
\begin{align*}
 I&=12a_4a_0-3a_3a_1+a_2^2,\\
 J&=72a_4a_2a_0+9a_3a_2a_1-27a_4a_1^2-27a_3^2a_0-2a_2^3.
\end{align*}
The Jacobian of $Z^2=q(t)$ is $Y^2=X^3-27IX-27J$.
Writing
\[
 H=4qq''-3(q')^2,\qquad
 T=4q^2q'''-6qq'q''+3(q')^3,
\]
the formulas $X=-3H/(4q)$ and $Y=9T/(8Z^3)$ define its classical
degree-four covering map on the displayed affine open set.
\end{proposition} \sourcecredit{The inputs are \citet[Section~2, equation~(2) and Lemma~2.1]{OggFisherQuartic}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-cubic-quotients:proof}\ignorespaces
Put $v=z_1z_2/b$. Then
$(t-\alpha)(t-\beta)=\gamma_1\gamma_2v^2$, and the original equation gives
\[
 \frac{D}{\gamma_1\gamma_2}G(t)
 =\left(\frac{Dy}{\gamma_1\gamma_2v}\right)^2.
\]
The denominator is nonzero because the two removed roots are not rational.
Changing $\delta$ by a square gives an isomorphic quartic over $K$.
The Jacobian formula is the classical binary-quartic construction, in the
normalization of Fisher \cite[Section~2, equation~(2) and Lemma~2.1]{OggFisherQuartic}.
Direct differentiation gives the polynomial identity
\[
 3T^2=-H^3+48Iq^2H-64Jq^3.
\]
Substitution proves the displayed map. Its $X$-coordinate has degree four as a
rational function of $t$, so the map of smooth genus-one curves has degree four.
The rational formulas extend across the omitted points on their smooth
projective models.
\end{proof}

For the two modular levels considered here, write $K_p=\OggQ(\alpha)$ with the
defining polynomial and second root in the following table:
\[
\begin{array}{c|c|c|c}
 p&f_p(\alpha)=0&g_p(t)&\beta\\\hline
23&\alpha^3-2\alpha^2-17\alpha-25=0&t^3+6t^2+11t+7
 &(\alpha^2-10\alpha-52)/23\\
31&\alpha^3-17\alpha-27=0&t^3+4t^2+3t+1
 &-\alpha^2+2\alpha+10
\end{array}
\]
Here $F_p=f_pg_p$. Both fields have signature $(1,1)$ and class number one;
their field discriminants are $-23$ and $-31$, respectively.
Define
\[
\begin{array}{c|c|c}
p&r_{p,1}&r_{p,2}\\\hline
23&(20\alpha^2-108\alpha-28)/23&2\alpha^2-7\alpha-23\\
31&6\alpha^2-17\alpha-59&6\alpha^2-17\alpha-55
\end{array}
\]
The Jacobian of $Q_\delta$ is isomorphic over $K_p$ to
\begin{equation}\label{eq-ogg-cubic-split-model}
 E_{p,\delta}:\quad y^2=x(x-\delta r_{p,1})(x-\delta r_{p,2}).
\end{equation}
In particular, its complete two-torsion is rational over $K_p$.
The change from the covariant model is
\[
 X=9x+\delta\rho_p,\quad Y=27y,\qquad
 \rho_{23}=\frac{-198\alpha^2+807\alpha+1671}{23},\quad
 \rho_{31}=-36\alpha^2+102\alpha+342.
\]
Each identity is checked in $\OggQ[\alpha]/(f_p)$, so it also identifies the
normalization of every twist in the next table.

\begin{proposition}[Fifty-five auxiliary Selmer groups]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-cubic-split}\ignorespaces
For every row of Table~\ref{tab-ogg-cubic-split}, the elliptic curve
\eqref{eq-ogg-cubic-split-model} has
\[
 \dim_{\mathbf F_2}\OggSel_2(E_{p,\delta}/K_p)=s,
 \qquad \operatorname{rank}E_{p,\delta}(K_p)\le s-2.
\]
There are $15$ rows with rank bound $1$, $25$ with bound $2$, $14$ with bound
$3$, and one with bound $5$. Thus $40$ of the $55$ displayed auxiliary models
have rank strictly smaller than $[K_p:\OggQ]=3$.
The column $D$ records the original twist from which the auxiliary model was
constructed; it is not an extra coefficient of \eqref{eq-ogg-cubic-split-model}.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-cubic-split:proof}\ignorespaces
We use the standard full two-descent for a split cubic, and describe all local
conditions to specify what the finite computation proves. Write the three roots
of \eqref{eq-ogg-cubic-split-model} as $e_1,e_2,e_3$; all are algebraic integers.
Choose $S$ to contain the
finite primes dividing $2\prod_{i<j}(e_i-e_j)$. Since $K_p$ has class number
one, the squareclasses with even valuation outside $S$ are precisely
$U=\mathcal O_{K_p,S}^{\times}/\mathcal O_{K_p,S}^{\times2}$.
The two-Kummer map identifies the Selmer group with the subspace of $U^2$
satisfying the local Kummer condition at every prime in $S$ and at the real
place. The third coordinate is the product of the first two. On a point with
nonzero $y$, the three coordinates are $x-e_i$; at $(e_i,0)$ the vanishing
coordinate is replaced by $(e_i-e_j)(e_i-e_k)$.

For a finite completion $L=K_{p,v}$ the dimension of $E(L)/2E(L)$ is $2$ at
an odd place and $[L:\Q_2]+2$ at a dyadic place. This follows from the index of
multiplication by two on the compact group $E(L)$ and its full rational
two-torsion. At the real place the three real roots give two connected
components, so the dimension is one. At an odd good place outside $S$, the
unramified unit-pair space already has dimension two and equals the local
Kummer image; no additional condition is omitted there.

The computation certifies the class group, a complete $S$-unit basis, and a
nondegenerate local Hilbert pairing. It produces local points whose Kummer
images attain exactly the dimensions just stated. These images therefore span
the full local images. Intersecting their inverse images inside $U^2$ by exact
binary linear algebra gives the integers $s$ in the table. To span each local image begin with the three nonzero two-torsion points and then test $x=e_i+\pi^j u$ for a local uniformizer $\pi$, integers $j$ and integral-basis linear combinations $u$. Keep $x$ when the local right side is a square, using the local-power test. Stop as soon as the binary rank reaches the full local dimension. No assumption on a sufficient search radius is required. At the real place the sign vectors of the torsion points already span the component group. Exact rational arithmetic and the Hilbert pairings give the 55 nullities of the table. \end{proof}

In Table~\ref{tab-ogg-cubic-split}, $\delta=(c_0+c_1\alpha+c_2\alpha^2)/m_p$, where
$m_{23}=23$ and $m_{31}=1$. The explicit coefficients make the numerical
proposition independent of a choice of $S$-unit generators.
\begin{longtable}{rrcr}
\caption{Explicit auxiliary elliptic curves and exact two-Selmer dimensions.}\label{tab-ogg-cubic-split}\\
\toprule $p$&$D$&$(c_0,c_1,c_2)$&$s$\\\midrule\endfirsthead
\toprule $p$&$D$&$(c_0,c_1,c_2)$&$s$\\\midrule\endhead
\bottomrule\endfoot
23&-479&$(-991,-747,192)$&4\\
23&-419&$(-1841,-500,188)$&5\\
23&-367&$(1167,680,-114)$&4\\
23&-359&$(2024,736,-161)$&4\\
23&-283&$(1268,649,-127)$&3\\
23&-271&$(-221,-422,102)$&4\\
23&-263&$(1611,270,-73)$&4\\
23&-227&$(-761,-448,123)$&4\\
23&-199&$(-1069,-72,67)$&3\\
23&-199&$(1598,463,-113)$&3\\
23&-191&$(-1368,-302,113)$&3\\
23&-191&$(954,95,-21)$&3\\
23&-83&$(-212,122,-3)$&4\\
23&89&$(254,-75,19)$&5\\
23&97&$(-198,-215,56)$&4\\
23&113&$(422,320,-55)$&4\\
23&157&$(-91,-259,65)$&5\\
23&161&$(-124,-38,13)$&4\\
23&181&$(24,293,-27)$&3\\
23&229&$(1596,452,-105)$&5\\
23&241&$(-1057,-420,134)$&3\\
23&281&$(1438,181,-48)$&4\\
23&373&$(-1108,-666,177)$&3\\
23&385&$(466,631,-93)$&4\\
23&389&$(-757,333,-8)$&5\\
23&401&$(-1573,-659,197)$&3\\
23&433&$(-1833,-203,133)$&3\\
23&449&$(-2649,-528,200)$&7\\
23&449&$(-2241,-699,224)$&4\\
23&457&$(-2221,-474,190)$&4\\
31&-491&$(1631,335,-140)$&5\\
31&-347&$(-611,-139,58)$&4\\
31&-347&$(1283,272,-111)$&4\\
31&-271&$(-149,-36,17)$&3\\
31&-263&$(979,216,-87)$&4\\
31&-227&$(-64,-1,6)$&4\\
31&-227&$(701,148,-59)$&4\\
31&-227&$(-83,-5,7)$&5\\
31&-223&$(263,47,-20)$&5\\
31&-179&$(134,23,-9)$&4\\
31&-179&$(-992,-205,88)$&4\\
31&-127&$(257,62,-23)$&4\\
31&-79&$(-218,-40,19)$&3\\
31&61&$(-481,-101,43)$&4\\
31&93&$(58,12,-5)$&4\\
31&197&$(461,107,-41)$&5\\
31&269&$(1073,220,-92)$&5\\
31&337&$(-1052,-225,96)$&3\\
31&341&$(95,19,-8)$&4\\
31&353&$(482,97,-38)$&5\\
31&389&$(1361,283,-117)$&5\\
31&393&$(1736,363,-151)$&3\\
31&393&$(1453,315,-128)$&5\\
31&433&$(970,192,-81)$&3\\
31&457&$(1211,271,-108)$&5\\
\end{longtable}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-cubic-exhaustion}\ignorespaces
For the 47 distinct pairs in the auxiliary table every rational point of the original sextic lifts to one of the quartics listed for that pair. At $(31,393)$ the class $\delta=1736+363\alpha-151\alpha^2$ can be removed. This leaves 54 necessary classes, all of whose elliptic Jacobians have rank less than three for 32 of the 47 pairs.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-cubic-exhaustion:proof}\ignorespaces
In the two-component $S$-unit sieve use all the odd places of $D$, dyadic depth eight, odd bad-prime depth two and good primes through $127$. Expand the remaining affine spaces into their individual vectors. The union over the $47$ labeled sets contains $158$ labeled vectors. For each vector evaluate both factors in $K_p$ by $\alpha,\beta$ and write $\gamma$ for their product. Factor $X^2-D/(\delta\gamma)$ over $K_p$ for each entry $\delta$ at that $(p,D)$. For every vector at least one such polynomial has a linear factor, whose root squared gives back the quotient. The roots identify 54 classes among the 55 entries. Neither cubic has a rational root and $D$ is nonsquare, so no rational branch point or point at infinity is omitted. Apply Proposition~\ref{prop-ogg-cubic-quotients} and count rank bounds by the original pairs.\end{proof}
\begin{proposition}[Three auxiliary points]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-cubic-points}\ignorespaces
For the indicated rows of Table~\ref{tab-ogg-cubic-split}, the following are
$K_p$-points on $Q_\delta$:
\[
\begin{array}{c|r|c|c}
p&D&t&Z\\\hline
23&161&-2&(-8\alpha^2+11\alpha+163)/23\\
31&93&\alpha^2-3\alpha-14&-4\alpha^2+12\alpha+56\\
31&341&\alpha^2-2\alpha-15&-34\alpha^2+78\alpha+401.
\end{array}
\]
The first auxiliary point has rational $t$, but it does not lift to a rational
point on $161y^2=F_{23}(t)$.
\end{proposition} \sourcecredit{The inputs are \citet[function \texttt{nfratpoint}]{OggSimonCode}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-cubic-points:proof}\ignorespaces
The points were found by a bounded search using Simon's number-field
point-search helper \cite[function \texttt{nfratpoint}]{OggSimonCode}.
For verification, reduce the expressions in $\OggQ[\alpha]/(f_p)$.
The three values of $G(t)$ are, respectively,
\[
 \frac{-15\alpha^2+81\alpha+44}{23},\qquad
 16\alpha^2-80,\qquad -139\alpha^2+315\alpha+1652.
\]
Multiplication by the corresponding $\delta$ gives exactly $Z^2$ in each case.
For the first point, $F_{23}(-2)/161=-1/23$, which is not a rational square.
\end{proof}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-cubic-failures}\ignorespaces
The four curves $C_{23}^{(161)},C_{23}^{(385)},C_{31}^{(93)},C_{31}^{(341)}$ have no rational points. Each has points over all completions of $\OggQ$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-cubic-failures:proof}\ignorespaces
Use the product-field sieve with dyadic depth eight, odd bad-prime depth two and the full projective conditions at $2,p$ and the odd divisors of $D$, together with good primes through $503$. Two vectors remain in each case. For their two components $\gamma_1,\gamma_2$ mapped to the single cubic using $\alpha,\beta$, factor $X^2-D/(\delta\gamma_1\gamma_2)$ in $K_p[X]$. In each of the eight cases it splits into linear factors for the table's sole $\delta$ at that pair. This proves that every hypothetical rational point has rational $t$ on the indicated quartic.

Write the three roots of each split cubic in the order $(0,e_1,e_2)$. The auxiliary elliptic curves each have two-Selmer dimension four. Two free points $P,Q$ on each are as follows. A triple lists coefficients of $1,\alpha,\alpha^2$, on separate lines for abscissa and ordinate.
\begin{longtable}{rrcl}\toprule $p$&$D$&Point&Coordinate triple\\\midrule\endhead
23&161&$P$&$(- \frac{154852}{1127},- \frac{54736}{1127},\frac{14692}{1127})$\\
&&&$(\frac{11470780}{7889},\frac{2972212}{7889},- \frac{863656}{7889})$\\
23&161&$Q$&$(\frac{721884}{6647},\frac{359776}{6647},- \frac{73256}{6647})$\\
&&&$(\frac{46840768}{112999},\frac{42431624}{112999},- \frac{10167760}{112999})$\\
31&93&$P$&$(806,\frac{651}{4},- \frac{279}{4})$\\
&&&$(\frac{3069}{8},\frac{341}{4},- \frac{279}{8})$\\
31&93&$Q$&$(- \frac{867347}{22801},- \frac{188898}{22801},\frac{77089}{22801})$\\
&&&$(\frac{2290335636}{3442951},\frac{438129117}{3442951},- \frac{192702417}{3442951})$\\
23&385&$P$&$(\frac{79339362800}{48678529},\frac{26610347340}{48678529},- \frac{7043983890}{48678529})$\\
&&&$(\frac{98050272903975820}{7811492227159},\frac{77145996845988520}{7811492227159},- \frac{16431558788159610}{7811492227159})$\\
23&385&$Q$&$(\frac{121335087584104}{171666260327},\frac{50894708925344}{171666260327},- \frac{5992356007212}{171666260327})$\\
&&&$(\frac{129264539997311427872}{14830763228430511},\frac{39771042016418491832}{14830763228430511},- \frac{30003276542350029416}{14830763228430511})$\\
31&341&$P$&$(-17019,-3658,1519)$\\
&&&$(491784,102176,-43152)$\\
31&341&$Q$&$(\frac{15181}{9},326,- \frac{1289}{9})$\\
&&&$(\frac{105040}{27},792,- \frac{9152}{27})$\\
\bottomrule\end{longtable}
Substitute to verify these points. Apply quadratic characters to the two Kummer coordinates $x,x-e_1$, with the product-of-differences substitution at a root. In the next table the four bits of $m$, in increasing significance, are the values on $(0,0),(e_1,0),P,Q$. The number $j$ is the coordinate index $0$ or $1$. In each group of four rows the indicated masks have binary rank four. They establish independence modulo doubling and, by the Selmer bound, generation of an odd-index subgroup.
\begin{longtable}{rrll}\toprule $p$&$D$&Residue prime $(q,h)$&$(j,m)$\\\midrule\endhead
23&161&$(5,X)$&$(0,11)$\\
23&161&$(5,X)$&$(1,3)$\\
23&161&$(5,X^2 + 3X + 3)$&$(0,15)$\\
23&161&$(11,X + 1)$&$(0,5)$\\
31&93&$(7,X^3 + 4X + 1)$&$(0,2)$\\
31&93&$(7,X^3 + 4X + 1)$&$(1,8)$\\
31&93&$(11,X + 1)$&$(0,13)$\\
31&93&$(11,X + 1)$&$(1,9)$\\
23&385&$(13,X^3 + 11X^2 + 9X + 1)$&$(0,4)$\\
23&385&$(17,X + 11)$&$(0,5)$\\
23&385&$(17,X + 11)$&$(1,6)$\\
23&385&$(17,X^2 + 4X + 7)$&$(1,14)$\\
31&341&$(7,X^3 + 4X + 1)$&$(0,14)$\\
31&341&$(13,X + 8)$&$(0,11)$\\
31&341&$(13,X + 8)$&$(1,3)$\\
31&341&$(17,X + 14)$&$(0,9)$\\
\bottomrule\end{longtable}
At $(31,341)$ the degree-one prime $X+8$ above $13$ gives group order $16$, so reduction excludes $E(K_p)[3]$. The quadratic prime over $37$ defined by $X^2+14X+31$ and the linear prime over $47$ defined by $X+6$ have elliptic group orders $1428$ and $48$. Multiplication by $476$ gives $(0,R)$ with $R$ of order three; multiplication by $16$ gives $(S,S)$ with $S$ of order three. These characters exclude all nonzero mod-three combinations, so this index is also prime to three.

If the reduction targets are killed by $M$ and the subgroup index is coprime to $M$, one tuple $(a,b,T)\in(\OggZ/M)^2\times E[2]$ represents a global point simultaneously in every target. Indeed, the finite index of its image in the image of the full group divides both the global index and a power of $M$. For a residue-field group of order $n$ use the multiplier $n/\gcd(n,M)$ (order row), or $e/\gcd(e,M)$ for its exponent $e$ (exponent row). On increasing $M$, include all lifts of every surviving tuple.

For each $q$ below enumerate $t\in\mathbf P^1(\mathbf F_q)$ for which the homogeneous sextic divided by $D$ is square, including zero. At every place over $q$ retain both square roots of the quartic value, apply the covariant map, then multiply by the specified integer. A simple quartic root maps to the identity: its Hessian equals $-3(q')^2\ne0$. At infinity use the reciprocal quartic at zero. A tuple survives only if the images at all components occur for the same rational $t$. The rows display the exact finite group calculations. Group orders and exponents may be computed by ordinary finite elliptic group algorithms in each residue field.
\begin{longtable}{rrrlp{0.37\linewidth}r}\toprule$p$&$D$&$M$&Map&Primes&Left\\\midrule\endhead
23&161&64&order&5, 11, 31, 59, 67, 97, 109, 599, 607, 883&0\\
23&385&64&order&13, 17, 29, 59, 67, 83&32\\
23&385&256&order&83&0\\
31&341&24&order&7, 13, 37, 131, 173, 227&48\\
31&341&96&order&17, 47, 83, 131, 149, 173, 349&0\\
31&93&64&order&5, 7, 11, 67, 349&160\\
31&93&128&order&349, 653, 857, 1523, 4127&96\\
31&93&512&order&6053, 8297, 9059, 15439, 19391&192\\
31&93&512&exponent&6053, 8297, 9059, 15439, 61483&12\\
31&93&2048&exponent&8297, 12323, 61483, 1049&0\\
\bottomrule\end{longtable}
All four terminal sets are empty. Proposition~\ref{prop-ogg-local} independently proves local solubility.
\end{proof}

\subsection{Finite Jacobian reductions of locally soluble twists}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-jacobian-point-sieve}\ignorespaces
The twists in the following table have points over every completion of $\OggQ$ and have no rational point.
\[
\begin{array}{r|l}
p&D\\\hline
23&-479,-419,-367,-359,-283,-271,-263,-227,-199,-191,-83\\
&89,97,113,157,181,229,241,281,373,389,401\\
&433,449,457\\
29&-463,-431,-419,-223\\
31&-491,-347,-271,-263,-227,-223,-179,-127,-79,61,197\\
&269,337,353,389,393,433,457\\
\end{array}
\] \end{theorem} \sourcecredit{The inputs are \citet[\S\S2--3]{OggBruinStollMW}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-jacobian-point-sieve:proof}\ignorespaces
We apply the finite Mordell--Weil sieve of Bruin and Stoll \cite[\S\S2--3]{OggBruinStollMW}. Write $H$ for a hyperelliptic fiber and $G$ for the sum of the branch points over one cubic factor, with one copy of each ramification point. At levels $23,31$ either rational cubic factor will do. At level $29$ put $a^2-a-7=0$. One factor is $t^3+2at^2+(4+3a)t+4+2a$ and the other is its conjugate. The divisor of the cubic identifies $2G$ with $3H$ and the divisor of the ordinate identifies $G+G'$ with $3H$. Hence $[G-H]=[G'-H]$ is a Galois-invariant point of the degree-one Picard variety, also in the conjugate case. For a rational point $P$ the class $j(P)=[P+H-G]$ therefore lies in $J(\OggQ)$. This argument only uses the invariant Picard class.

The higher-rank basis is printed in Theorem~\ref{thm-ogg-genus-two-full-bases}. For every remaining row Proposition~\ref{prop-ogg-analytic-ranks} gives rank two by the simple-zero theorem. The table gives primitive triples $a,b,c$ defining the monic support $u=t^2+(bt+a)/c$. In each case $u$ is irreducible and $DF_p$ is a nonzero square in $\OggQ[t]/u$. Take either of its two square roots, lift it to a linear polynomial $v$, and keep that choice in all subsequent reductions. The two choices give opposite classes of the degree-two divisor minus $H$, so changing a sign permutes the coefficient vectors bijectively. The two rows for a twist specify $R_1,R_2$.

The following construction also produces inputs of large height. Reduce a Hilbert class polynomial $H_{\Delta}(X)$ modulo $X^2-A_p(t)X+B_p(t)$ and take the greatest common divisor of the two remainder coefficients. On each irreducible factor $u$ test whether $DF_p$ has a square root, obtaining a rational divisor whenever it does. For even degree subtract half that many hyperelliptic fibers. For odd degree add the branch triple before subtracting the fibers; at level $29$ the reduced degree-two support and ordinate descend to $\OggQ$. Other inputs arise from the degree-three correspondence on the Fricke line at $2$, or directly from small rational Mumford pairs. All final pairs are tested by exact division.
\begin{longtable}{rrp{0.232\linewidth}p{0.232\linewidth}p{0.232\linewidth}}\toprule$p$&$D$&$a$&$b$&$c$\\\midrule\endhead
23&-479&$-234162820\allowbreak{}041921163\allowbreak{}570824975\allowbreak{}265200$&$-953822706\allowbreak{}218120061\allowbreak{}169980014\allowbreak{}13054$&$411203913\allowbreak{}474354489\allowbreak{}701839196\allowbreak{}83529$\\
&&$819208241\allowbreak{}307959709\allowbreak{}194592020\allowbreak{}491283095\allowbreak{}93$&$150075290\allowbreak{}191518975\allowbreak{}744037624\allowbreak{}189861310\allowbreak{}182$&$512424777\allowbreak{}913912303\allowbreak{}170258423\allowbreak{}260620557\allowbreak{}76$\\
23&-419&$1239973$&$1435142$&$680585$\\
&&$-315367970\allowbreak{}9$&$432515410\allowbreak{}11$&$137076462\allowbreak{}15$\\
23&-367&$-144500$&$-19891$&$16652$\\
&&$114863482$&$181127524$&$73756531$\\
23&-359&$-437$&$-61$&$47$\\
&&$2425$&$2816$&$940$\\
23&-283&$95143$&$120011$&$28721$\\
&&$3508887$&$3694326$&$1281553$\\
23&-263&$-1168$&$-184$&$153$\\
&&$569$&$1053$&$453$\\
23&-227&$-18125$&$12227$&$18773$\\
&&$-564896959\allowbreak{}9$&$859308720\allowbreak{}6$&$525020384\allowbreak{}7$\\
23&-199&$-2463$&$-646$&$196$\\
&&$849$&$403$&$215$\\
23&-191&$-18$&$-9$&$4$\\
&&$-32$&$17$&$40$\\
23&-83&$1$&$-4$&$1$\\
&&$103$&$131$&$41$\\
23&89&$93$&$-18$&$1$\\
&&$225$&$236$&$64$\\
23&97&$553$&$218$&$16$\\
&&$136$&$114$&$27$\\
23&113&$-2513337$&$-181914$&$91376$\\
&&$6306751$&$7940036$&$3047921$\\
23&157&$615253725\allowbreak{}9$&$196698825\allowbreak{}9$&$117263539$\\
&&$555908135\allowbreak{}27941$&$482555455\allowbreak{}66802$&$132521513\allowbreak{}87557$\\
23&181&$10859137$&$5478222$&$1196964$\\
&&$9096628$&$8912422$&$2642071$\\
23&229&$35336893$&$41730708$&$14170896$\\
&&$137223142\allowbreak{}141209868$&$417194170\allowbreak{}33896232$&$200474418\allowbreak{}2593501$\\
23&241&$43587$&$50472$&$15289$\\
&&$182200$&$-3566$&$27691$\\
23&281&$527832$&$770118$&$1095599$\\
&&$28670977$&$40221662$&$27679544$\\
23&373&$131120869\allowbreak{}099936340\allowbreak{}150290208\allowbreak{}6235325$&$150125209\allowbreak{}488720314\allowbreak{}482523389\allowbreak{}6405596$&$442100513\allowbreak{}326578440\allowbreak{}152153950\allowbreak{}412929$\\
&&$214071493\allowbreak{}906118146\allowbreak{}199203980\allowbreak{}508382960\allowbreak{}01037$&$-615657185\allowbreak{}532513046\allowbreak{}039830794\allowbreak{}489203530\allowbreak{}0337$&$268455838\allowbreak{}817463314\allowbreak{}224057786\allowbreak{}281509126\allowbreak{}5609$\\
23&389&$586540589\allowbreak{}862424403\allowbreak{}222163541\allowbreak{}9$&$513525153\allowbreak{}907906545\allowbreak{}881766569\allowbreak{}9$&$125574787\allowbreak{}430403833\allowbreak{}368172275\allowbreak{}1$\\
&&$116558452\allowbreak{}962424902\allowbreak{}384163431\allowbreak{}037439306\allowbreak{}839541193\allowbreak{}693568361\allowbreak{}395281979\allowbreak{}033041$&$799010526\allowbreak{}260021678\allowbreak{}816672105\allowbreak{}103449445\allowbreak{}823994543\allowbreak{}265593017\allowbreak{}708632341\allowbreak{}96874$&$198359198\allowbreak{}645387767\allowbreak{}275709468\allowbreak{}630792440\allowbreak{}480880511\allowbreak{}062087505\allowbreak{}069910424\allowbreak{}18709$\\
23&401&$47359993$&$40721082$&$12856176$\\
&&$662139770\allowbreak{}600$&$890238529\allowbreak{}106$&$374009183\allowbreak{}819$\\
23&433&$-625$&$-94$&$8$\\
&&$248011992$&$229716582$&$56061487$\\
23&457&$261671137\allowbreak{}3508008$&$223632502\allowbreak{}7475626$&$600601415\allowbreak{}588347$\\
&&$629239421\allowbreak{}494927216\allowbreak{}3$&$799900800\allowbreak{}816061065\allowbreak{}6$&$299353880\allowbreak{}467841580\allowbreak{}9$\\
29&-463&$22$&$63$&$47$\\
&&$-61$&$37$&$86$\\
29&-431&$-25$&$411$&$674$\\
&&$123814$&$124925$&$42095$\\
29&-419&$30497$&$18394$&$7396$\\
&&$342875701\allowbreak{}4021$&$127623203\allowbreak{}56176$&$438371311\allowbreak{}1751$\\
29&-223&$-11$&$0$&$2$\\
&&$22$&$219$&$262$\\
31&-491&$50209$&$61182$&$16841$\\
&&$109503098\allowbreak{}3$&$110073372\allowbreak{}5$&$423182721$\\
31&-347&$50$&$77$&$39$\\
&&$272$&$522$&$169$\\
31&-271&$1579051$&$14044941$&$9873667$\\
&&$905799086\allowbreak{}89227317$&$274637599\allowbreak{}548844994$&$102304783\allowbreak{}437217936$\\
31&-263&$1305$&$2411$&$669$\\
&&$-1845$&$5050$&$2476$\\
31&-223&$137745$&$138296$&$32704$\\
&&$-440233096\allowbreak{}73$&$-118300585\allowbreak{}95$&$474230013\allowbreak{}7$\\
31&-179&$-44$&$-2$&$9$\\
&&$122$&$145$&$39$\\
31&-127&$108$&$200$&$61$\\
&&$-1$&$140$&$64$\\
31&-79&$841$&$666$&$130$\\
&&$153$&$461$&$169$\\
31&61&$64$&$9$&$1$\\
&&$1214$&$698$&$109$\\
31&197&$114676$&$37503$&$1141$\\
&&$674780308$&$361511884$&$47132597$\\
31&269&$304985041\allowbreak{}713742631\allowbreak{}137$&$254176666\allowbreak{}343722683\allowbreak{}415$&$530344198\allowbreak{}646983877\allowbreak{}51$\\
&&$-239402145\allowbreak{}575326149\allowbreak{}662056$&$-291599143\allowbreak{}613457268\allowbreak{}97340$&$148796853\allowbreak{}885769488\allowbreak{}37715$\\
31&337&$3209940$&$1763962$&$237251$\\
&&$520430856\allowbreak{}19$&$247058309\allowbreak{}52$&$282521241\allowbreak{}7$\\
31&353&$-264761552\allowbreak{}674170688\allowbreak{}919978706\allowbreak{}486376322\allowbreak{}5$&$-321129185\allowbreak{}826512442\allowbreak{}977985914\allowbreak{}578760904$&$162300442\allowbreak{}538337363\allowbreak{}654873077\allowbreak{}653617044$\\
&&$323668630\allowbreak{}250206686\allowbreak{}551685890\allowbreak{}059475095\allowbreak{}763848972\allowbreak{}721703582\allowbreak{}4$&$271787753\allowbreak{}990976177\allowbreak{}399363621\allowbreak{}548737581\allowbreak{}283405511\allowbreak{}729816770\allowbreak{}0$&$570842004\allowbreak{}230829742\allowbreak{}725206680\allowbreak{}390988740\allowbreak{}440346021\allowbreak{}409442149$\\
31&389&$206224014\allowbreak{}346430453\allowbreak{}457703709\allowbreak{}9328664$&$829576283\allowbreak{}330821627\allowbreak{}233958925\allowbreak{}635452$&$608352412\allowbreak{}603228855\allowbreak{}760405179\allowbreak{}59109$\\
&&$524517670\allowbreak{}572982416\allowbreak{}842505935\allowbreak{}327360978\allowbreak{}8960809$&$268792235\allowbreak{}017577588\allowbreak{}408677365\allowbreak{}758356178\allowbreak{}9658170$&$331036112\allowbreak{}804013314\allowbreak{}179890674\allowbreak{}870689627\allowbreak{}490425$\\
31&393&$125$&$170$&$64$\\
&&$780$&$818$&$277$\\
31&433&$268502460\allowbreak{}301147$&$-891649179\allowbreak{}7920$&$905996960\allowbreak{}73769$\\
&&$144405445\allowbreak{}540484653\allowbreak{}9164$&$111446194\allowbreak{}539599704\allowbreak{}3090$&$221427218\allowbreak{}146136648\allowbreak{}099$\\
31&457&$166619438\allowbreak{}369$&$994396474\allowbreak{}04$&$147855960\allowbreak{}64$\\
&&$264575610\allowbreak{}46933884$&$782834018\allowbreak{}0604256$&$378141196\allowbreak{}151933$\\
\bottomrule\end{longtable}
Here are the good primes at which these points establish generation at the indicated auxiliary primes. A dash indicates a prime not needed by the coefficient moduli in that row. Rational torsion is trivial by Proposition~\ref{prop-ogg-higher-torsion}. For each column prime $e$ and each nonzero $(b_1,b_2)\in\mathbf F_e^2$, at least one indicated residue field has $b_1R_1+b_2R_2\notin eJ(\mathbf F_q)$. To test membership, multiply the reductions by the prime-to-$e$ part of $N=\#J(\mathbf F_q)$ and work in its Sylow group. In the displayed witnesses $v_e(N)\le2$. A cyclic Sylow group is projected to its order-$e$ quotient by multiplying by its order divided by $e$; in an elementary group membership in $e$ times the group means equality to zero. Alternatively one can list the group by reduced Mumford pairs. These checks show that the index of the printed subgroup is coprime to each coefficient modulus used below.
\begin{longtable}{rrllll}\toprule$p$&$D$&$e=2$&$e=3$&$e=5$&$e=7$\\\midrule\endhead
23&-479&7&97&11,109&--\\
23&-419&11&97&53,109&--\\
23&-367&5&--&--&--\\
23&-359&7&107&11,109&--\\
23&-283&5&107&53,109&--\\
23&-263&5&157&11,109&--\\
23&-227&11&97&11,109&--\\
23&-199&11&107&--&--\\
23&-191&7&97&17,109&--\\
23&-83&5&199&11,109&--\\
23&89&11&97&11,401&--\\
23&97&5&107&--&--\\
23&113&5&--&--&--\\
23&157&5&107&11,109&--\\
23&181&5&107&53,109&--\\
23&229&5&107&11,401&--\\
23&241&7&97&83,109&--\\
23&281&5&107&109&--\\
23&373&11&107&109&--\\
23&389&11&97&--&--\\
23&401&11&107&11,109&--\\
23&433&5&199&11,109&--\\
23&457&5&107&17,109&--\\
29&-463&23&383&883&--\\
29&-431&23&347&463&23,67\\
29&-419&23&199&691&23,67\\
29&-223&59&199&463&67,83\\
31&-491&43&131&17,37&--\\
31&-347&17&67&29,67&--\\
31&-271&3&67&29,223&--\\
31&-263&13&--&--&--\\
31&-223&13&79&17,37&--\\
31&-179&17&67&17,67&--\\
31&-127&11&131&29,409&--\\
31&-79&11&67&--&--\\
31&61&3&79&--&--\\
31&197&3&331&79,719&--\\
31&269&3&67&--&--\\
31&337&11&223&29,739&--\\
31&353&3&79&--&--\\
31&389&13&67&--&--\\
31&393&11&79&79,619&--\\
31&433&13&331&29,929&--\\
31&457&11&67&89,149&--\\
\bottomrule\end{longtable}
At an indicated $q$, take a simple branch root $r$ with nonsingular transformed support, passing to a finite residue extension when necessary and set $z=1/(t-r)$, $Y=yz^3$ for the model $y^2=DF_p(t)$. The curve becomes $Y^2=z^6DF_p(r+1/z)$ with unique point at infinity $W$. Replace each pair $(u,v)$ by the monic normalization of $z^2u(r+1/z)$ and the residue of $z^3v(r+1/z)$ modulo it. The fiber $H$ is equivalent to $2W$, so the target for $j(P)$ is $[P-W]+T$, where $T=[G-3W]$ is two-torsion. Its Mumford pair has ordinate zero and monic support $z^3g(r+1/z)$ when this has degree two. Otherwise take the complementary quadratic factor of the transformed quintic. At level $29$ the choice of conjugate gives the same $T$. When $r$ is rational enumerate every rational point on the quintic, including $W$. Otherwise enumerate the original $t,y\in\mathbf F_q$ with $y^2=DF_p(t)$ and include both original infinities if $D$ is square modulo $q$. Apply $(t,y)\mapsto (1/(t-r),y/(t-r)^3)$, with the infinities mapping to $(0,\pm\sqrt D)$. In the extension compute their classes and all divisor sums. The group under test remains the embedded $J(\mathbf F_q)$. At $29$ a branch field contains a root of $a^2-a-7$: Frobenius cannot fix a simple branch while exchanging the two disjoint cubics.

Let $n$ be the least common multiple of the orders of the reduced generators. At coefficient modulus $B$ put $m=n/\gcd(n,B)$ in the full-basis rows. In the rank-two rows replace $m$ by its least common multiple with the part of $N$ prime to $B$. Every global reduction is killed by $mB$: at primes dividing $B$ the indicated generators span the primary component of the global reduction, and at the other primes the order divides $N$. Moreover, these generators span $J(\OggQ)/BJ(\OggQ)$ throughout the table. Thus one vector of coefficients modulo $B$ must pass every test. Retain a vector $(b_i)$ just when $m\sum_i b_i R_i$ lies among the $m([P-W]+T)$ enumerated above. The local group order can be obtained directly as $(\#C(\mathbf F_q)^2+\#C(\mathbf F_{q^2}))/2-q$ by counting degree-two effective divisors, and ordinary divisor addition computes all the orders and comparisons.

The rows give the successive coefficient moduli, effective primes in their order, and number of residue vectors left at the end of each row. Start with all residue vectors and on increasing the modulus include every lift of each survivor. Stages with no effective prime can be omitted. Every final set is empty. Local solubility follows separately from Proposition~\ref{prop-ogg-local}.
\begin{longtable}{rrrlr}\toprule$p$&$D$&$B$&Good primes&Left\\\midrule\endhead
23&-479&2&7,61&2\\
&&4&61&7\\
&&12&19&14\\
&&60&11,53,61,109&16\\
&&720&19,29&0\\
23&-419&2&11,59&2\\
&&12&19&20\\
&&60&53,109,131,173,271,317,751&0\\
23&-367&2&5,7,59,61&0\\
23&-359&2&59&3\\
&&4&149&10\\
&&12&19,107&12\\
&&60&11,17,109,883&0\\
23&-283&2&5,61&1\\
&&12&19,223&20\\
&&60&5,61&0\\
23&-271&2&59&15\\
&&4&61,173&196\\
&&12&19,107,211&5024\\
&&60&17,61,109,223,317,373,419&115944\\
&&&421,677,743,787,883,1097,1667&29618\\
&&&1871&26720\\
&&120&61,563,809,883,1667,1669,11299&222\\
&&&16091,4021,9337,14621,4153,4337&0\\
23&-263&2&5,61&1\\
&&12&19&8\\
&&60&5,11&0\\
23&-227&2&59&3\\
&&12&97,223&64\\
&&60&11,109,131,173,271,317,373&96\\
&&&421,599,677,797,883,1103,1613&0\\
23&-199&2&11&3\\
&&12&19&0\\
23&-191&2&11&3\\
&&12&19,97&8\\
&&60&17,53&0\\
23&-83&2&5,7&2\\
&&12&19,223&32\\
&&60&5,53,61&0\\
23&89&12&19,97&16\\
&&60&11,17,173,223,271&10\\
&&120&563,677,1667&10\\
&&720&19,839&0\\
23&97&2&5,61&1\\
&&12&19&0\\
23&113&2&5,7,61&0\\
23&157&2&5,59&2\\
&&12&223&48\\
&&60&5,17&0\\
23&181&2&59&3\\
&&12&19&24\\
&&60&53,109,223,271,613,743,1231&10\\
&&&1667,2393&4\\
&&120&809,1667,1669&0\\
23&229&4&149&14\\
&&12&29,107,223&88\\
&&60&11,317,599,677,787,809,883&12\\
&&&1103,1613,1667&0\\
23&241&2&11,61&1\\
&&12&19&4\\
&&60&61&0\\
23&281&2&7,11&2\\
&&12&19&16\\
&&60&109,271&0\\
23&373&2&11&3\\
&&12&19,223&44\\
&&60&53,109,271,317,751,787,797&8\\
&&&883&0\\
23&389&12&29&0\\
23&401&12&19&32\\
&&60&11,53,109,173,223,271,317&8\\
&&&677,2693&0\\
23&433&2&5,59&2\\
&&12&19&16\\
&&60&5,223,419,883,1231,1877&0\\
23&449&2&59&15\\
&&4&61&208\\
&&12&19,29,97,223&2976\\
&&60&11,61,109,271,317,373,383&49110\\
&&&677,743,751,787,797,883,1103&206\\
&&&1151,1667&6\\
&&120&61,1613&24\\
&&720&19,29&0\\
23&457&2&5&3\\
&&12&29,107,223&48\\
&&60&5,17,109,271,317,677,1103&4\\
&&&1667,3673&0\\
29&-463&4&7,17&8\\
&&12&97&68\\
&&60&5,73,137,197&0\\
29&-431&4&7,17&8\\
&&12&73&60\\
&&60&31&1200\\
&&720&139&58880\\
&&5040&3,7,19,59&0\\
29&-419&4&7&12\\
&&720&139&100800\\
&&5040&7,23,67,139,151,173,199&0\\
29&-223&2&17&3\\
&&4&7&8\\
&&12&37&36\\
&&60&5&144\\
&&720&139&5376\\
&&5040&7,17&0\\
31&-491&2&47&3\\
&&12&131&26\\
&&60&17,37,131&0\\
31&-347&2&47&2\\
&&4&37&4\\
&&12&37,67,131&4\\
&&60&11&0\\
31&-271&2&3&2\\
&&12&67,131&8\\
&&60&11&0\\
31&-263&2&37,47&0\\
31&-227&2&47&15\\
&&4&37,131,173&119\\
&&12&37,131,223&487\\
&&60&23,29,43,47,73,131,149&1910\\
&&&173,181,229&176\\
&&120&149,271,331,461,463&0\\
31&-223&2&131&3\\
&&4&37&10\\
&&12&79,131&18\\
&&60&17,19,37,43,47&0\\
31&-179&4&37&12\\
&&12&37,131&1\\
&&60&17,47&0\\
31&-127&2&11,37&1\\
&&4&131&3\\
&&12&131&4\\
&&60&11&0\\
31&-79&2&11,47&1\\
&&4&37&2\\
&&12&37,67&0\\
31&61&2&131&2\\
&&12&37,131&0\\
31&197&2&3,37&1\\
&&12&131&22\\
&&60&37&0\\
31&269&2&3,11&1\\
&&12&67,131&0\\
31&337&2&37&2\\
&&4&173&7\\
&&12&223&56\\
&&60&13,37&0\\
31&353&2&3,11&1\\
&&12&37,79&0\\
31&389&2&47,131&2\\
&&12&37,131&0\\
31&393&4&37,173&11\\
&&12&37&2\\
&&60&17&0\\
31&433&2&47&2\\
&&12&131&48\\
&&60&11&0\\
31&457&4&37,131&11\\
&&12&37&1\\
&&60&17&0\\
\bottomrule\end{longtable}
For example at $(31,-227)$, after 792 classes modulo $120$ the successive primes $271,331,461,463$ leave $504,184,8,0$. At $(23,-271)$ the last decisive prime is $4337$. As a separate local check, at the ramified prime $271$ all six branch points split and the six possible vectors of branch-function squareclasses exclude $1,176$ of the $3,802$ residue vectors surviving the earlier modulo-$120$ test. The good-prime table alone already proves emptiness. This completes the simultaneous obstruction.\end{proof}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-genus-three-hasse-failure}\ignorespaces
The genus-three twist $C_{41}^{(-467)}$ has points over every completion but no rational point.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-genus-three-hasse-failure:proof}Work on $y^2=-467F_{41}(t)$. For each of the discriminants $\Delta$ in the following table divide $H_\Delta(X)$ by $X^2-A_{41}(t)X+B_{41}(t)$ over $\OggQ[t]$. Take the monic gcd of the two coefficients of the remainder, factor it, and take its irreducible factor of degree $h(\Delta)$ for this row. In the quotient by this factor $U$, the polynomial $-467F_{41}$ is a nonzero square. Choose one of its two roots $V$ and lift to degree less than $\deg U$. Replace $(U,V)$ by the monic normalization of $(-467F_{41}-V^2)/U$ and the remainder of $-V$ modulo that monic polynomial, continuing until the support degree is at most four. The resulting effective divisor is $E_\Delta$. All the polynomial divisions are exact. Let $O$ denote the degree-three divisor in the first row and $H$ the hyperelliptic fiber.
\[
\begin{array}{r|rrl}\Delta&h(\Delta)&\deg E_\Delta&\text{Jacobian class}\\\hline
-467&7&3&2O-3H\\
-153643&48&4&E_{\Delta}-2H\\
-52771&56&4&E_{\Delta}-2H\\
\end{array}
\]
Call these classes $R_1,R_2,R_3$. The first effective divisor has the following rational Mumford support and ordinate:
\[
\begin{aligned}
2591u_O(t)&=2591t^3+4477t^2-3695t-2321,\\
33566405v_O(t)&=2784964967t^2+6653785063t-836210564.
\end{aligned}
\]
The class $[O-H]$ has degree one; use $j(P)=[P+H-O]$. Rational torsion is generated by $T=[G-2H]$, where $G$ is the branch divisor of one of the conjugate quartics described below. If $a^2-a-10=0$, one quartic is
\[
g(t)=t^4+2t^3+(2a-7)t^2+(6a-24)t+5a-18.
\]
Its conjugate is complementary, and $2G\sim4H$. The global rank is three by Proposition~\ref{prop-ogg-analytic-ranks}. At the following primes the reduction images of $T,R_1,R_2,R_3$ have simultaneous rank four modulo two.
\[17\qquad 29.\]
For an explicit test of this last assertion, for each nonzero binary vector take its linear combination of the four classes. At least one of these finite Jacobians has no half of that combination. One can enumerate the full two-Sylow group by multiplying local divisor classes by the odd part of the modular group order $\prod_\sigma(q+1-\chi_{-467}(q)\sigma(a_q))$ and retaining new cosets until the known two-part of the order is reached. The index of the indicated generators is therefore odd.

For a local computation choose a simple root $r$, passing to a finite field extension when needed. Now $z=1/(t-r)$ and $Y=yz^4$ give an odd septimic with infinity $W$. A degree-$k$ divisor transforms by the support $z^ku(r+1/z)$ and ordinate $z^4v(r+1/z)$. Use the base-field points of the original curve and its rational infinity sheets. The target $j(P)$ is represented by $[P-W]-[O-3W]$. Apply the multiplier $m$ from Theorem~\ref{thm-ogg-jacobian-point-sieve}, using all four generator orders and the part of the ambient order prime to $B$. The coefficients range through $(\OggZ/B)^3\times\OggZ/2$; the last coefficient multiplies $T$ and is preserved when lifting the modulus. At $B=2$, the primes $17,31$ cut $16$ possibilities to $8,4$. At $B=4$ all $32$ lifts are tested, and the primes $17,83,97$ leave $16,12,0$. Changing the sign of either even-degree input negates its generator. Replacing $O$ by its conjugate under the hyperelliptic involution changes the embedding by $R_1$ and negates $R_1$, preserving every count. Proposition~\ref{prop-ogg-local} gives local solubility.\end{proof}
\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-higher-point-census}\ignorespaces
Among the 2,142 nontrivial higher-genus twists, 2,080 have a proved empty point set, including Ozman's example $(23,17)$ \cite[Example~6.4]{OggOzman}. Each of the other 62 rows has a rational point. This determines nonemptiness throughout the interval.
\[
\begin{array}{r|rrrrrrr}p&23&29&31&41&47&59&71\\\hline
\text{local or rank zero}&246&277&242&277&255&234&249\\
\text{additional empty}&45&19&49&21&45&68&53\\
\text{witnessed}&15&10&15&8&6&4&4\\
\text{undecided}&0&0&0&0&0&0&0
\end{array}
\]
\end{corollary} \sourcecredit{The inputs are \citet[Example~6.4]{OggOzman}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-higher-point-census:proof}Take the union of local obstructions and rank-zero sets. The 247 product-field exclusions, four cubic-field sieves, the Jacobian obstructions of Theorem~\ref{thm-ogg-jacobian-point-sieve} and Proposition~\ref{prop-ogg-genus-three-hasse-failure}, and Ozman's case are disjoint from the first union and from one another. Substitution for the 62 witnesses gives the indicated partition.\end{proof}
\section{Finite characters on exceptional Jacobians}\label{sec-ogg-exceptional}
We bound rational ranks above by an ordinary $\ell$-adic $L$-function and below by the images of explicit rational divisor classes at good primes. The two arguments use different primes.
\subsection{Arithmetic bounds from ordinary modular symbols}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-padic-bounds}\ignorespaces
For each of the twenty-five pairs $(p,D)$ below, the Mordell--Weil
rank of $J_0(p)^{(D)}$ is at most twice the coefficient-field degree of the exceptional simple factor, namely four at the genus-two levels and six at levels 41 and 71.
These bounds equal the already proved analytic ranks.
\end{proposition} \sourcecredit{The inputs are \citet[entries \texttt{mslattice} and \texttt{msfromhecke}]{OggPARI}; \citet[Amice--V\'elu--Vishik interpolation as stated in Theorem 16.2, and Remark 16.3, pp.~268--269]{OggKato}; \citet[Section 18.1 and Theorem 18.4, pp.~280--281]{OggKato}.} \begin{longtable}{r r r r l}
\toprule $p$&$D$&$\ell$&Modulus&Quadratic Taylor coefficient\\\midrule\endhead
23 & -271 & 3 & 9 & $(7,7)$\\
23 & -167 & 3 & 9 & $(4,4)$\\
23 & 177 & 5 & 25 & $(18,5)$\\
23 & 209 & 3 & 9 & $(8,3)$\\
23 & 236 & 3 & 9 & $(6,5)$\\
23 & 265 & 3 & 9 & $(2,8)$\\
23 & 301 & 3 & 9 & $(7,1)$\\
23 & 449 & 3 & 9 & $(2,7)$\\
29 & -404 & 3 & 9 & $(7,5)$\\
29 & -391 & 3 & 9 & $(2,1)$\\
29 & -287 & 3 & 9 & $(2,6)$\\
29 & 161 & 3 & 9 & $(3,1)$\\
29 & 284 & 3 & 9 & $(8,4)$\\
31 & -227 & 3 & 9 & $(2,7)$\\
31 & -159 & 5 & 25 & $(0,19)$\\
31 & -143 & 3 & 9 & $(6,3)$\\
31 & -131 & 3 & 9 & $(4,1)$\\
31 & -47 & 3 & 9 & $(3,0)$\\
31 & 249 & 5 & 25 & $(1,18)$\\
31 & 253 & 3 & 9 & $(3,1)$\\
41 & 332 & 3 & 9 & $(6,3,8)$\\
71 & -119 & 5 & 25 & $(8,10,13)$\\
71 & 357 & 5 & 25 & $(1,24,16)$\\
71 & -287 & 11 & 121 & $(2,83,17)$\\
71 & 77 & 13 & 169 & $(52,39,163)$\\
\bottomrule\end{longtable}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-padic-bounds:proof}\ignorespaces
Let $f$ be the relevant newform, with coefficient field of degree
$h$. In the $\chi_D(-1)$ cuspidal modular-symbol space, use the
integral cohomology lattice and write $\varphi(r)$ for its row of
values on $\{r,\infty\}$. The displayed coordinates use the columns
of \texttt{mslattice}; at level $71$ first restrict to the kernel of
the appropriate cubic polynomial in $T_2$
\cite[entries \texttt{mslattice} and \texttt{msfromhecke}]{OggPARI}.
The complete basis matrices accompany the finite computation.
Put $m=|D|$ and
\[
 \varphi_D(r)=\sum_{b\bmod m}\chi_D(b)\varphi(r+b/m),
 \qquad T=\chi_D(\ell)T_\ell.
\]
The Fourier--Gauss identity identifies this with the plus symbol
of $f\otimes\chi_D$, up to a nonzero scalar at each embedding.
In particular, a negative discriminant requires the original
minus space. For the arguments $r=a/\ell^n$ used below, every
cusp $r+b/m$ has denominator prime to $p$, so all these cusps have
the same cusp type. Differences of their symbol values are integral
in the cohomology lattice. Since $\sum_b\chi_D(b)=0$, the twisted
row $\varphi_D(r)$ is therefore integral even when individual
untwisted values have a cuspidal denominator. The displayed primes
are good, odd and coprime to $D$, and $T$ is integral with unit
determinant at $\ell$.
There is a unique unit-root matrix
\[
 A^2-TA+\ell I=0,\qquad A\equiv T\pmod\ell.
\]
The Hecke relation is
\[
 \sum_{b=0}^{\ell-1}
 \varphi_D\!\left(\frac{a+b\ell^n}{\ell^{n+1}}\right)
 =\varphi_D(a/\ell^n)T-\varphi_D(a/\ell^{n-1}).
\]
Consequently
\[
 \mu(a+\ell^n\Z_\ell)=
 \varphi_D(a/\ell^n)A^{-n}
 -\varphi_D(a/\ell^{n-1})A^{-n-1}
\]
is a bounded integral measure on $\Z_\ell^\times$. The quadratic
matrix equation proves subdivision compatibility directly.
Its total mass is
$\varphi_D(0)(I-A^{-1})^2$, fixing the ordinary central-value
normalization. Character interpolation and
\cite[Amice--V\'elu--Vishik interpolation as stated in Theorem 16.2, and Remark 16.3, pp.~268--269]{OggKato}
identify its Mellin transform with the ordinary $\ell$-adic
$L$-function, up to the same nonzero scalar.

Use $X=(1+\ell)^{s-1}-1$. Its second coefficient is
\[
 c_2=\int_{\Z_\ell^\times}
 \binom{\log\langle a\rangle/\log(1+\ell)}2\,d\mu(a).
\]
The logarithmic coordinate is fixed modulo $\ell^2$ by
$a\bmod\ell^3$. Since two is a unit, the binomial polynomial
preserves this precision. Thus the finite sum over the units
modulo $\ell^3$ determines $c_2\bmod\ell^2$. Each logarithm
is determined using only integers by
\[
 (1+\ell)^{(\ell-1)z}\equiv a^{\ell-1}\pmod{\ell^3},
 \qquad z\in\OggZ/\ell^2\OggZ.
\]
Exact signed Manin relations on $\mathbb P^1(\mathbb F_p)$,
continued fractions for cusp paths and the $\ell+1$ Hecke
double cosets give the nonzero vectors in the table. The
unit-root matrices are computed modulo $\ell^6$, so their
precision exceeds that required for these sums.

At least one component of the semisimple algebra
$K_f\otimes\Q_\ell$ therefore has $\ell$-adic order at most two.
Kato's theorem
\cite[Section 18.1 and Theorem 18.4, pp.~280--281]{OggKato}
bounds the corresponding Selmer corank by that order. This
corank statement has no residual irreducibility hypothesis.
The exceptional root $\alpha=1$ is impossible at a good prime,
since it would give $a_\ell=\ell+1$, contrary to the Weil bound.
The Kummer injection and the $K_f$-vector-space structure of
$A_f^{(D)}(\OggQ)\otimes\OggQ$ give rank at most $2h$.
At level~$71$ the other three-dimensional factor has already
proved rank zero, giving the displayed bound for the full
Jacobian. Equality requires an independent lower bound.
\end{proof}

At a split coefficient prime the rational orthogonal idempotents over $\mathbf Q_\ell$ must be tested individually. For each simple residue root $r$ of the $T_2$ polynomial $P$, lift $r$ by Newton iteration to the modulus of the table. Use the projector $(P(X)/(X-r))/P'(r)$ at $X=T_2$ and its complement. This is valid because the residue factors are coprime. At the unique ramified quadratic coefficient prime the single component is the whole quadratic algebra. These projections of the quadratic row are nonzero at every coefficient place. With this integral cohomology normalization, every projection is already nonzero at depth three. As an additional precision check, at level $71$ and $D=357$ the depth-four linear projection is $(115,65,70)$ modulo $125$. Thus Kato's inequality bounds every individual coefficient-field Selmer corank by two.
\begin{lemma}[A finite-field independence certificate]\leavevmode\clubpenalty=10000\relax\label{lem-ogg-kummer-independence}\ignorespaces
Let $C:Y^2=f(t)$ be a genus-two curve over $\OggQ$, with $f$ squarefree of
degree six, and suppose $J(\OggQ)[2]=0$. Let $D_1,\ldots,D_r$ be rational
divisor classes given by monic degree-two Mumford polynomials $u_j$.
At an odd prime $q$ of good reduction, suppose $f$ has six distinct roots
$\alpha_1,\ldots,\alpha_6$ in $\mathbb F_q$, all coefficients needed for
the divisor reductions are integral, and every $u_j(\alpha_i)$ is nonzero.
Form the five binary rows whose $j$th entries are the squareclasses of
\[
 \frac{u_j(\alpha_i)}{u_j(\alpha_6)},\qquad 1\le i\le5.
\]
If the rows stacked over finitely many such primes have column rank $r$,
then the classes $D_j$ are linearly independent over $\OggZ$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-kummer-independence:proof}\ignorespaces
The function $(t-\alpha_i)/(t-\alpha_6)$ has divisor
$2(W_i-W_6)$, where $W_i$ is the branch point above $\alpha_i$.
Its value at each point at infinity is $1$. Evaluation on a degree-two
divisor gives the displayed ratio. Weil reciprocity shows that changing a
divisor by a principal divisor changes its value by a square. The resulting
squareclass is therefore a homomorphism
$J(\mathbb F_q)/2J(\mathbb F_q)\to\mathbb F_2$.

A relation among the $D_j$ reduces to a vector in the kernel of the stacked
matrix, so every coefficient is even. Halving the relation gives a rational
class killed by $2$; the hypothesis $J(\OggQ)[2]=0$ makes it zero. Repeating
would force every coefficient of the original relation to be divisible by
every power of $2$. Thus all coefficients vanish. This argument also
explains why the rational two-torsion hypothesis cannot simply be omitted.
\end{proof}

\begin{lemma}[Hecke rank divisibility]\leavevmode\clubpenalty=10000\relax\label{lem-ogg-hecke-rank-divisibility}\ignorespaces
Every quadratic twist of $J_0(p)$ has rational rank divisible by $2$ for
$p=23,29,31$, and by $3$ for $p=41,71$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-hecke-rank-divisibility:proof}\ignorespaces
The exact characteristic polynomials of $T_2$ on the differentials, in the
listed order, are
\[
\begin{gathered}
 x^2+x-1,\quad x^2+2x-1,\quad x^2-x-1,\\
 x^3+x^2-5x-1,\quad
 (x^3-5x+3)(x^3+x^2-4x-3).
\end{gathered}
\]
Each displayed factor is irreducible and occurs once. These are also the
minimal polynomials: the differential representation of endomorphisms of
an abelian variety is faithful in characteristic zero. The rational
algebra $\OggQ[T_2]$ is consequently a quadratic field, a cubic field, or the
displayed product of two cubic fields. The Hecke action commutes with the
central twisting cocycle $[-1]$ and descends to the twist. Its rational
Mordell--Weil group tensored with $\OggQ$ is a module over this algebra.
Its dimension is a sum of multiples of the field degrees. This proves the
assertion without any maximal-order or saturation hypothesis.
\end{proof}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-exceptional-genus2}\ignorespaces
All twenty genus-two pairs in the preceding table have rational rank four. At each selected prime $\ell$ their $\ell$-primary Tate--Shafarevich group is finite.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-exceptional-genus2:proof}\ignorespaces
Use $Y^2=D F_p(t)$. The two polynomials $u,v$ in each row below, encoded in increasing order of coefficient, define the class of $(u(t),Y-v(t))$ minus the degree-two divisor at infinity. Check $v^2-D F_p\equiv0\pmod u$ by rational division. A sextic is either irreducible or splits as two irreducible cubics. Thus no even subset of the six roots gives a nontrivial rational two-torsion point: a subset equivalent to its complement by a Galois permutation would have size three, which is odd, and a fixed subset of size two cannot be a union of these orbits.
For each displayed split prime $q$, order the six roots $a_1<\dots<a_6$ in $[0,q)$. In column $j$ and row $i<6$ enter one exactly if $u_j(a_i)u_j(a_6)$ is a nonsquare. Stack the rows at the indicated primes. The resulting rank is at least three each time. The columns listed are enough, since the rational rank is even by the irreducible quadratic action of $T_2$. It is consequently at least four and the ordinary bound proves equality. At its unique coefficient place above the chosen $\ell$, the rational Mordell--Weil rank over the Hecke field is two. Kummer theory shows that the remaining cofinitely generated primary Tate--Shafarevich quotient has corank zero and hence is finite.
\end{proof}
\begingroup\small\begin{longtable}{rrp{0.74\linewidth}}
\toprule $p$&$D$ & Mumford data and reduction primes\\\midrule\endhead
23&-271&$q=59$\\
&&$(-9,-3,1);\quad(542,271)$\\
&&$(-6,-4,1);\quad(271,271)$\\
&&$(157/45,53/15,1);\quad(542/75,4607/225)$\\
&&$(76/385,646/385,1);\quad(-89609131/444675,-47661041/444675)$\\
23&-167&$q=101,173$\\
&&$(4/3,17/6,1);\quad(-835/9,-835/36)$\\
&&$(-2/3,7/12,1);\quad(3841/18,22211/144)$\\
&&$(116/27,32/9,1);\quad(10855/243,835/81)$\\
&&$(-1/38,44/19,1);\quad(62124/361,66967/722)$\\
23&177&$q=101$\\
&&$(34/7,4,1);\quad(295/7,59/7)$\\
&&$(97/3,13,1);\quad(13570/3,1357)$\\
&&$(33/7,57/14,1);\quad(-7965/98,-5723/196)$\\
&&$(41/8,59/16,1);\quad(-3835/128,-9617/256)$\\
23&209&$q=59$\\
&&$(27/13,29/13,1);\quad(-12958/169,-3553/169)$\\
&&$(279/80,129/40,1);\quad(197087/3200,52877/1600)$\\
&&$(9/5,13/5,1);\quad(2356/25,1957/25)$\\
&&$(21/8,3/2,1);\quad(3059/16,437/8)$\\
23&236&$q=167$\\
&&$(22/5,14/5,1);\quad(3422/25,2124/25)$\\
&&$(57/25,72/25,1);\quad(43424/625,29854/625)$\\
&&$(126/25,1114/275,1);\quad(322966/6875,450524/75625)$\\
&&$(253/25,148/25,1);\quad(271164/625,69974/625)$\\
23&265&$q=59$\\
&&$(31/12,17/6,1);\quad(-4505/72,-265/9)$\\
&&$(25/3,7/3,1);\quad(2650/9,1855/9)$\\
&&$(143/81,203/81,1);\quad(319060/6561,329395/6561)$\\
&&$(1495/438,566/219,1);\quad(6502835/47961,6659185/95922)$\\
23&301&$q=101$\\
&&$(25,-1,1);\quad(6020/3,1505/3)$\\
&&$(217/3,-29/3,1);\quad(141932/9,-5005/9)$\\
&&$(-79/3,-10/3,1);\quad(14147/9,4214/9)$\\
&&$(31/9,3,1);\quad(854/9,469/9)$\\
&&$(5/3,34/15,1);\quad(161/9,-4186/225)$\\
&&$(127/15,82/15,1);\quad(79421/225,22016/225)$\\
&&$(91/27,32/9,1);\quad(34615/243,6020/81)$\\
&&$(400/53,284/53,1);\quad(1141865/2809,781181/5618)$\\
23&449&$q=101,167$\\
&&$(16/7,41/14,1);\quad(6735/49,18409/196)$\\
&&$(69,5,1);\quad(-3592,1347)$\\
&&$(166/5,133/10,1);\quad(192172/25,230337/100)$\\
&&$(1527/700,458/175,1);\quad(1693628/30625,2282267/122500)$\\
29&-404&$q=173,197$\\
&&$(1/9,1/3,1);\quad(808/27,404/3)$\\
&&$(17/21,23/7,1);\quad(844/147,-1840/147)$\\
&&$(-344/35,-22/35,1);\quad(725988/1225,215534/1225)$\\
&&$(221/125,89/25,1);\quad(227452/9375,-27472/1875)$\\
&&$(8/143,18/13,1);\quad(61004/1859,-38178/1859)$\\
29&-391&$q=173,197$\\
&&$(1/5,8/5,1);\quad(-391/25,782/25)$\\
&&$(-3/2,-7/2,1);\quad(-391/4,-1173/4)$\\
&&$(45/16,59/16,1);\quad(5083/256,-8211/256)$\\
&&$(13/5,39/10,1);\quad(-3519/50,-2737/100)$\\
29&-287&$q=173$\\
&&$(1/6,1,1);\quad(0,-287/6)$\\
&&$(-1/8,-3/8,1);\quad(1883/64,11865/64)$\\
&&$(-169/23,-75/46,1);\quad(439397/1058,364203/2116)$\\
&&$(-11/64,81/64,1);\quad(177653/4096,279825/4096)$\\
&&$(-449/92,71/92,1);\quad(2816037/8464,785897/8464)$\\
&&$(263/94,271/94,1);\quad(725823/8836,208649/8836)$\\
29&161&$q=173,197$\\
&&$(5/2,11/4,1);\quad(483/8,805/16)$\\
&&$(17/4,9/4,1);\quad(805/16,1449/16)$\\
&&$(15/4,11/4,1);\quad(-391/16,-943/16)$\\
&&$(89/25,402/125,1);\quad(-5957/3125,-372876/15625)$\\
29&284&$q=173$\\
&&$(1/2,1,1);\quad(-71,-71)$\\
&&$(83/35,89/35,1);\quad(97696/1225,90028/1225)$\\
&&$(576/47,296/47,1);\quad(2102452/2209,528524/2209)$\\
&&$(2823/335,1927/335,1);\quad(94159348/112225,33545512/112225)$\\
31&-227&$q=47$\\
&&$(-14/3,2/3,1);\quad(2951/9,1135/9)$\\
&&$(-4/7,15/7,1);\quad(5221/49,2270/49)$\\
&&$(109/53,171/53,1);\quad(-203846/2809,-81493/2809)$\\
&&$(215/33,166/33,1);\quad(190453/1089,81266/1089)$\\
31&-159&$q=47$\\
&&$(1/4,2,1);\quad(53,53/4)$\\
&&$(29/28,37/14,1);\quad(-18285/392,-2703/98)$\\
&&$(89/23,95/23,1);\quad(-37100/529,-10441/529)$\\
&&$(-27/49,101/49,1);\quad(-212742/2401,-98421/2401)$\\
31&-143&$q=47$\\
&&$(-5,-1,1);\quad(-286,-143)$\\
&&$(35/6,5,1);\quad(143/2,143/6)$\\
&&$(-1/8,9/4,1);\quad(2145/32,429/16)$\\
&&$(20/7,26/7,1);\quad(-3861/49,-1716/49)$\\
31&-131&$q=47,67$\\
&&$(13/3,13/3,1);\quad(-524/9,-131/9)$\\
&&$(23/33,8/3,1);\quad(-4061/99,-1834/99)$\\
&&$(-1/7,12/7,1);\quad(3275/49,1048/49)$\\
&&$(-34/3,-7/3,1);\quad(-655/9,-262/9)$\\
31&-47&$q=67,131,149$\\
&&$(-1/2,2,1);\quad(47,47/2)$\\
&&$(5/3,11/3,1);\quad(-188/9,-47/9)$\\
&&$(5/3,3,1);\quad(-94/3,-47/3)$\\
&&$(3/4,8/3,1);\quad(47/2,329/36)$\\
31&249&$q=47$\\
&&$(29/7,17/7,1);\quad(-7470/49,-6723/49)$\\
&&$(59/14,27/7,1);\quad(8217/98,6723/98)$\\
&&$(319/25,36/5,1);\quad(-122508/125,-7719/25)$\\
&&$(924/37,410/37,1);\quad(4623681/1369,1468602/1369)$\\
31&253&$q=47$\\
&&$(20/3,11/3,1);\quad(253/9,1012/9)$\\
&&$(7/3,8/3,1);\quad(1265/9,1012/9)$\\
&&$(224/27,-22/9,1);\quad(-249205/243,-253/81)$\\
&&$(12322/1687,9005/1687,1);\quad(587737975/2845969,188197592/2845969)$\\
\bottomrule\end{longtable}\endgroup
\begin{lemma}[Independence from finite prime-order images]\leavevmode\clubpenalty=10000\relax\label{lem-ogg-odd-finite-independence}\ignorespaces
Let $A/\OggQ$ be an abelian variety and let $\ell$ be a prime with
$A(\OggQ)[\ell]=0$. Suppose $D_1,\ldots,D_r\in A(\OggQ)$ are mapped by
homomorphisms to finite abelian groups, and that every displayed image
is killed by $\ell$. Choose bases for the spans of these images over
$\mathbb F_\ell$. If the stacked coordinate matrix has column rank $r$,
then the $D_j$ are linearly independent over $\OggZ$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-odd-finite-independence:proof}\ignorespaces
An integral relation gives a vector in the kernel of the stacked matrix,
so all its coefficients are divisible by $\ell$. Dividing the relation
by $\ell$ gives an element of $A(\OggQ)[\ell]$, hence another zero relation.
Iteration forces each coefficient to be divisible by every power of
$\ell$, which is possible only for zero. The homomorphisms may be good
reduction followed by any integer multiplication; an ambient group-order
formula is unnecessary when the required image relations are checked
explicitly.
\end{proof}

\begin{theorem}[A rank-six Fricke-twist Jacobian]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-41-332-rank}\ignorespaces
The Jacobian $J_0(41)^{(332)}$ has rational Mordell--Weil rank $6$,
rational torsion group $\OggZ/2\OggZ$, and finite three-primary
Tate--Shafarevich group. No full Mordell--Weil basis or finiteness of the
whole Tate--Shafarevich group is asserted here.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-41-332-rank:proof}\ignorespaces
Use the rationally isomorphic model
\[
 C:\quad Y^2=83F(t),\qquad
 F=t^8+4t^7-8t^6-66t^5-120t^4-56t^3+53t^2+36t-16.
\]
It is obtained from $332y^2=F(t)$ by $Y=166y$.
Let $P=(-6,6806)$ and let $D_\infty$ be the rational degree-two
infinity divisor. Define effective divisors $E_i$ by the following
polynomial pairs $(u_i,v_i)$, so that their points are
$(\alpha,v_i(\alpha))$ for $u_i(\alpha)=0$:
\[
\begin{array}{c|l|l}
 i&u_i(t)&v_i(t)\\\hline
 1&t^3-32t^2-14t-96&9983t^2+5079t+29612\\
 2&t^3+14t^2+43t+44&1079t^2+4067t+4648\\
 3&t^4-4t^3-7t^2+22t-32&-39t^3-24t^2+211t-20.
\end{array}
\]
Each $u_i$ is squarefree and $v_i^2\equiv83F\pmod{u_i}$ by exact
polynomial division. Put
\[
 D_1=2P-D_\infty,\quad D_2=E_1-P-D_\infty,\quad
 D_3=E_2-P-D_\infty,\quad D_4=E_3-2D_\infty.
\]

Here is a small finite certificate for their independence. At the good
prime $q$ choose the root $r$ of $F$ listed below and make the change
$t=r+1/z$, $W=z^4Y$. The resulting degree-seven equation is
$W^2=83z^8F(r+1/z)$, with its unique point $O$ at infinity as origin
for divisor classes. The original divisor $D_\infty$ is linearly
equivalent to $2O$. Reduce the four classes and multiply them by $M_q$.
Their coordinates in the displayed finite bases are
\[
\begin{array}{r|r|r|c|rrrr}
 q&r&M_q&\text{basis row}&D_1&D_2&D_3&D_4\\\hline
 43&1&18512&B_{43}&1&1&3&0\\
 59&8&37280&B_{59}&1&1&3&4\\
 431&149&3128144&B_{431,1}&1&0&3&1\\
 &&&B_{431,2}&0&1&2&2.
\end{array}
\]
The finite basis classes have the following reduced Mumford pairs:
\[
\begin{array}{c|l|l}
 B_{43}&z^3+17z^2+41z+33&42z^2+4z+10\\
 B_{59}&z^3+z^2+45z+43&3z^2+2z+56\\
 B_{431,1}&z^3+86z^2+48z+282&222z^2+272z+378\\
 B_{431,2}&z^3+72z^2+335z+314&203z^2+100z+397.
\end{array}
\]
Polynomial arithmetic on these three finite curves verifies that each
basis class has order five, that the twenty-five combinations of the
two classes at $431$ are distinct, and that every scalar image has the
coordinates in the first table. These checks use the hyperelliptic
divisor group law and the displayed equations; they do not require
an imported order of any of the three finite Jacobians. The stacked
matrix has determinant $-8$, nonzero modulo five.

For completeness, direct point counts on $C$ over
$\mathbb F_3,\mathbb F_9,\mathbb F_{27}$ are $4,20,22$.
The genus-three Weil polynomial is therefore
$1+5T^2-2T^3+15T^4+27T^6$, and $\#J(\mathbb F_3)=46$.
Good reduction injects rational five-torsion, so $J(\OggQ)[5]=0$.
Lemma~\ref{lem-ogg-odd-finite-independence} proves rank at least four.
Lemma~\ref{lem-ogg-hecke-rank-divisibility} makes the rank a multiple of
three, and Proposition~\ref{prop-ogg-higher-padic-bounds} at $\ell=3$ gives rank at most six.
The rank is consequently six.

At $q=3,5$ the two group orders are $46$ and $124$, obtained by evaluating the degree-three cuspidal Hecke polynomials at $q+1$ with twist sign. Their gcd is two. Over $\OggQ(\sqrt{41})$ the polynomial $F_{41}$ splits into conjugate quartic factors
\[
 t^4+2t^3+(-6\pm\sqrt{41})t^2+(-21\pm3\sqrt{41})t+(-31\pm5\sqrt{41})/2.
\]
The corresponding complementary even subsets define a nontrivial rational two-torsion class. This proves the torsion assertion. At the unique cubic coefficient place over three the rank over the Hecke field is two, so the same local Kummer argument as above gives finite three-primary $\OggSha$.\end{proof}
\subsection{Two-descent on the exceptional hyperelliptic Jacobians}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-two-selmer}\ignorespaces
For the twenty exceptional genus-two pairs of Theorem~\ref{thm-ogg-exceptional-genus2} the true two-Selmer dimension is four. At $(41,332)$ it is seven. In every one of these twenty-one cases $\OggSha(J^{(D)}/\OggQ)[2^\infty]=0$.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~10.2, Corollary~10.16 and Example~10.19]{OggBPS}; \citet[Section~2.3, Lemma~2.4 and (21)--(22)]{OggFisherYan}; \citet[Theorem~10.9]{OggBPS}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-two-selmer:proof}\ignorespaces
Let $L=\OggQ[\theta]=\OggQ[x]/F_p$, $S=\{q:q\mid 2pD\}$, and let $U_S$ denote the product of the $S$-unit spaces of its field factors modulo squares. The Galois module $J[2]$ is the even subsets of the roots modulo complement. On these subsets the Weil pairing is intersection cardinality modulo two. The fake Selmer image embeds in the norm-square subgroup of $L^\times/(\OggQ^\times L^{\times2})$. Its kernel in the true group is generated by the torsor of odd subsets modulo complement. The hypotheses and the kernel assertion are exactly those of \cite[Lemma~10.2, Corollary~10.16 and Example~10.19]{OggBPS}: the genus is even at $23,29,31$, and the twist at $41$ has the rational point $(-6,6806)$ in its squarefree model. See also \cite[Section~2.3, Lemma~2.4 and (21)--(22)]{OggFisherYan} for genus two.

Every fake Selmer class has an $S$-unit representative. Indeed at a prime outside $S$ the branch algebra is unramified, the Jacobian has good reduction and the local descent class is unramified up to a common rational factor \cite[Theorem~10.9]{OggBPS}. Multiply by the product of rational primes needed to remove this common odd valuation at each such prime. The outside-$S$ ideal of the resulting representative is a square. Each component field has class number one, as verified by integral certified ideal class groups. Hence its square ideal can be removed by a square of a field element. The only diagonal identifications on $U_S$ are the images of $-1$ and the primes of $S$: unramifiedness outside $S$ forces every other rational valuation to be even.

For each tested divisor over $\Q_q$, write $a(\theta)$ for its descent value. On a degree-two effective divisor minus a hyperelliptic fiber, $a$ is its monic abscissa polynomial. The even representations at $p=41$ use $a=u(x)(x+6)$ for the two cubic abscissas and $a=u(x)$ for the quartic. A necessary local equation on a candidate $b$ is
\[
 \prod_{w\mid q}(a(\theta),b)_w=1.
\]
Indeed the mod-two dot product on the full permutation module of the branch set restricts on even vectors to the Weil pairing and kills the diagonal there. Lifting the cocycles through the even submodule, Shapiro's lemma and the sum of local corestrictions give the displayed product of Hilbert symbols. Such lifts exist for Selmer elements: the obstruction is cup product with the odd-partition torsor, which is itself locally Kummer and hence orthogonal to each Kummer class; global Brauer injectivity gives the global lift. Changing the lift by a rational squareclass pairs trivially with a square norm. The local Kummer image is isotropic by Tate duality. In particular it suffices to impose the equations from the exhibited local divisors, without determining the entire local image.

For reproducibility take a certified $S$-unit basis on each field using \texttt{bnfinit}, \texttt{bnfcertify}, \texttt{bnfunits}. The absolute field discriminants, grouped by level, are $(23,23)$, $390224$, $(31,31)$, $180848704$. Impose the signs and $S$-valuation parities of the norms. Add the Hilbert rows at $q=\infty$ and $q\in S$ for every abscissa polynomial in Theorem~\ref{thm-ogg-exceptional-genus2} or Theorem~\ref{thm-ogg-41-332-rank}, and row-reduce over $\mathbb F_2$. At the real places use the two negative signs test. At the finite ones the product ranges over the prime ideals in each factor. The following extra degree-two abscissas occur in three rows:
\[
\begin{array}{c|c|l}
(p,D)&q&a(x)\\\hline
(23,449)&2&(x+34)(x+32),\ (x+34)(x+35/4)\\
(29,-391)&2&(x+35)(x+31)\\
(29,-391)&29&x^2-x+1\\
(41,332)&41&(x+35)(x+33),\ (x+35)(x+32).
\end{array}
\]
For a split abscissa evaluate $DF_p$ at both roots and test the local squareclass, with the same test in each completion of $\OggQ[x]/(x^2-x+1)$ above 29 in the remaining case. These tests give local effective divisors of degree two. The table records $n=\dim U_S$, the rank $m$ of the combined norm and local equations, and the dimension $h$ of the diagonal.
\begin{center}\small\begin{tabular}{rr|rrr@{\qquad}rr|rrr}\toprule
$p$&$D$&$n$&$m$&$h$&$p$&$D$&$n$&$m$&$h$\\\midrule
23 & -271 & 16 & 8 & 4 & 29 & 161 & 17 & 9 & 4 \\
23 & -167 & 16 & 8 & 4 & 29 & 284 & 13 & 6 & 3 \\
23 & 177 & 18 & 9 & 5 & 31 & -227 & 16 & 8 & 4 \\
23 & 209 & 18 & 9 & 5 & 31 & -159 & 18 & 9 & 5 \\
23 & 236 & 16 & 8 & 4 & 31 & -143 & 18 & 9 & 5 \\
23 & 265 & 18 & 9 & 5 & 31 & -131 & 16 & 8 & 4 \\
23 & 301 & 18 & 9 & 5 & 31 & -47 & 16 & 8 & 4 \\
23 & 449 & 16 & 8 & 4 & 31 & 249 & 18 & 9 & 5 \\
29 & -404 & 12 & 5 & 3 & 31 & 253 & 18 & 9 & 5 \\
29 & -391 & 16 & 8 & 4 & 41 & 332 & 17 & 8 & 3 \\
29 & -287 & 16 & 8 & 4 &  & & & &  \\
\bottomrule\end{tabular}\end{center}
The upper bound for the fake image is $n-m-h$, equal to four in genus two and six at 41. At $23,31$ the two cubic factors give a rational odd partition. At $29$ the sextic root field contains the root of $u^2+10u-4$ given by
\[
 58u=21\theta^5+20\theta^4-389\theta^3-984\theta^2-447\theta-38.
\]
Direct substitution gives zero in $L$. Its two embeddings each have three extensions, exhibiting the required unordered odd partition. Thus the kernel is zero in genus two and has dimension at most one in genus three. The rational ranks already proved are four and six, with rational two-torsion dimensions zero and one respectively. Kummer's exact sequence forces equality and gives $\OggSha[2]=0$, which excludes every element of two-power order.
\end{proof}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-level-71-two-selmer}\ignorespaces
For all four exceptional twists $D=-287,-119,77,357$ of the six-dimensional Jacobian $J_0(71)$ the true two-Selmer group has dimension six. In particular $\OggSha(J_0(71)^{(D)}/\OggQ)[2^\infty]=0$ for all four.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-level-71-two-selmer:proof}\ignorespaces
Use the descent pairing of Proposition~\ref{prop-ogg-higher-two-selmer}. The two septic field factors both have class number one and signed field discriminant $-71^3$. The resulting rational partition into two odd sets makes the map from the true to the fake group injective. The only bad rational primes lie over $2\cdot71D$.

We first take local two-torsion tests at the primes $7$ and $|D|/7$ for $D=-287,-119,77$, and at $7,17$ for $D=357$. For the positive values of $D$ also take the tests at $71$. Each rational union $I$ of local branch orbits of even total cardinality defines a divisor of degree zero after subtraction of half that cardinality of hyperelliptic fibers. Factor $F_{71}=f_I f_{I^c}$ locally, with monic factors. Its descent value in a component with root $\theta$ is
\[
 \begin{cases}
 -D f_{I^c}(\theta),& f_I(\theta)=0,\\
 f_I(\theta),& f_{I^c}(\theta)=0.
 \end{cases}
\]
Indeed the zero factor at a root is replaced by $1/(DF'_{71}(\theta))$ using the tangent parameter $y$. The product of the other factors in the even set contributes $-f'_I(\theta)$ with the $x-\theta$ convention, giving the displayed squareclass. The formula may also be checked by approaching the branch divisor over the local splitting field. In the computation factor to precision $q^{28}$. On every component of ramification index $e$, the vanishing factor has valuation at least $28e$, and the value of the complementary factor has valuation strictly smaller than $28e-2v(2)$. These inequalities both identify the component and certify its local squareclass by Hensel's lemma.

The remaining local divisors are given below by their effective abscissas. A linear abscissa at two is accompanied by its reference point: $\infty$ on either sheet for $D<0$ (here $D$ is a dyadic square), and $x=-10$ for $D>0$. In the latter case the resulting descent polynomial is $x(x+10)$. For a quadratic abscissa subtract a hyperelliptic fiber.
\[
\begin{array}{r|l|l}
 D&q=2&q=71\\\hline
 -287&x+1,\ x-1,\ x+1/2&x^2+1,\ x^2-x+1,\ x^2-3x-1\\
 -119&x+1,\ x-1,\ x^2+1&x^2+1,\ x^2-x+1,\ x^2+3\\
 77&x,\ x^2-2,\ x^2-x+1&\\
 357&x,\ x^2-2,\ x^2+x-1&
\end{array}
\]
For each listed $u$, check that $DF_{71}(x)$ is a nonzero local square on every field factor of $\Q_q[x]/u$; this gives a rational effective divisor over $\Q_q$. The square tests over dyadic number fields can be done by \texttt{nfislocalpower}. For a divided degree-zero representative the signs of individual $x-\theta$ evaluations are immaterial modulo the common rational diagonal. To reproduce the rank count, take the norm rows, append the Hilbert rows for all even unions at the primes specified above, then the displayed extra divisors. The triples (product $S$-unit dimension, row rank, diagonal dimension) are $(34,23,5),(34,23,5),(34,23,5),(36,24,6)$ in table order. Thus the upper bound is six in each case. The ranks in Theorem~\ref{thm-ogg-combined-ranks} equal six and there is no rational two-torsion by Proposition~\ref{prop-ogg-higher-torsion}. The Kummer exact sequence now gives all four conclusions.
\end{proof}
\subsection{Full Mordell--Weil bases in genus two}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-genus-two-full-bases}\ignorespaces
For each of the twenty genus-two Jacobians of Theorem~\ref{thm-ogg-exceptional-genus2}, the Mordell--Weil group is freely generated by four rational divisor classes. Use the four Mumford pairs already listed there on every row with exactly four pairs. For the remaining three rows use precisely the following four pairs at each $(p,D)$, in the same coefficient order. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~11.3, Lemma~16.1 and Sections~17--18]{OggMSHeights}; \citet[Section~10, Formulas~10.1--10.3]{OggStollHeight}; \citet[option \texttt{-a}, version~3.0.2]{OggJPoints}; \citet[Chapter~1, table of Hermite constants]{OggNguyenHermite}.} \begingroup\small\begin{longtable}{rrp{.69\linewidth}}\toprule $p$&$D$&$(u_0,u_1,1);\ (v_0,v_1)$\\\midrule\endhead
23 & 301 & $(397/183,493/183,1);\quad(927682/33489,408457/33489)$\\
& & $(-79/3,-10/3,1);\quad(14147/9,4214/9)$\\
& & $(5/3,34/15,1);\quad(-161/9,4186/225)$\\
& & $(31/9,3,1);\quad(854/9,469/9)$\\
29 & -404 & $(1/9,1/3,1);\quad(808/27,404/3)$\\
& & $(8/143,18/13,1);\quad(-61004/1859,38178/1859)$\\
& & $(-344/35,-22/35,1);\quad(725988/1225,215534/1225)$\\
& & $(221/125,89/25,1);\quad(-227452/9375,27472/1875)$\\
29 & -287 & $(1/6,1,1);\quad(0,287/6)$\\
& & $(-11/64,81/64,1);\quad(177653/4096,279825/4096)$\\
& & $(-169/23,-75/46,1);\quad(439397/1058,364203/2116)$\\
& & $(101/442,319/442,1);\quad(3260607/195364,17262763/195364)$\\
\bottomrule\end{longtable}\endgroup
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-genus-two-full-bases:proof}\ignorespaces
Write $f=DF_p$, $H(x_1:x_2:x_3)$ for ordinary multiplicative projective height, and $\widehat h$ for the logarithmic height from twice the theta divisor. The matrices below supply independence at two; the issue is the index in the full lattice. Write $P=(u,v)$, $u=X^2-sX+t$. In standard Kummer coordinates $\kappa=(1,s,t,k)$ one has
\[
 k=\frac{2f_0+f_1s+2f_2t+f_3st+2f_4t^2+f_5st^2+2f_6t^3-2v(x_1)v(x_2)}{s^2-4t},
\]
where $x_1,x_2$ are the roots of $u$. Use the tangent limit at a double root. We bound $h_3(P)=\log H(1:s:t)$ uniformly on all twists of each of the three levels:
\[
 h_3(P)-\widehat h(P)<\beta_p,\qquad
 (\beta_{23},\beta_{29},\beta_{31})=(6.137553,5.140137,5.591229).
\]
To see the uniformity, identify the geometric twist with $Y^2=F_p(X)$. Its fourth Kummer coordinate is then $k/D$, and its first three and canonical height are preserved. Use the modified height of M\"uller and Stoll \cite[Theorem~11.3, Lemma~16.1 and Sections~17--18]{OggMSHeights} on this fixed Kummer. The locally modified maximum still bounds the maximum of the first three coordinates at every place. At two write $F_p=H_p^2+4G_p$, with $H_p=1+X+X^3$ for $p=23,31$ and $H_{29}=X+X^2+X^3$. The integral generalized models have discriminants of absolute value $p^{e_p}$ with $e_{23}=6,e_{29}=5,e_{31}=4$. Their local correction at two is zero by the cited discriminant bound. Returning to the modified height adds $\log4$ by the coordinate change of Section~17. The remaining finite contribution is at most $(e_p/4)\log p$, valid on geometric points.

Here are the archimedean computations. For each of the ten partitions of six branch roots into triples use the quadratic $Y_h$ on $(1,-s,t,k/D)$ of \cite[Section~10, Formulas~10.1--10.3]{OggStollHeight}. Express the four coordinate squares as $\kappa_i^2=\sum_h a_{ih}Y_h$ by inverting the ten-by-ten coefficient matrix of these quadrics. Write $Y_h^2=\sum_j b_{hj}\delta_j$ on the Kummer surface, with $\delta_j$ the integral duplication forms. Multiply $a_{4h}$ by $\|F_p\|_\infty^{-2}$ and $b_{h4}$ by $\|F_p\|_\infty$. Start at $v=(1,1,1,1)$ and iterate fifteen times
\[
 v'_i=\sqrt{\sum_h |a_{ih}|\sqrt{\sum_j|b_{hj}|v_j}}.
\]
We enclose the roots and all matrix operations by 256-bit complex balls. At the three levels the resulting upper bounds are
\[
 4^{15}\log\|v\|_\infty/(4^{15}-1)<0.048017,\quad -0.455277,\quad 0.770948,
\]
respectively. Adding the finite bounds before upward rounding gives the indicated $\beta_p$. The same formulas provide the opposite one-sided bound on the unmodified heights needed below: without local scalings use the coefficients for $f=DF_p$ and solve four independent rows of $Y_h^2=\sum b_{hj}\delta_j$ for the four $\delta_j$. Thus $\max_j |\delta_j(\kappa)|\le C\|\kappa\|_\infty^4$ with $C=\max_j\sum_h|(b^{-1})_{jh}|\|Y_h\|_1^2$. Take the first nonsingular four-row subset in lexicographic order. The finite places contribute no increase for these integral polynomials. Telescoping duplication gives $\widehat h(P)\le h(\kappa(P))+\log(C)/3$.

The table gives a lower bound $m$ for every nonzero canonical height, a regulator upper bound $R$ on the four proposed generators, an index bound $I$ and the largest odd saturation witness prime $q$. The column $N$ is the bound on the first-three-coordinate multiplicative height, and $c$ counts rational Kummer classes up to sign, omitting zero.
\begin{center}\small\begin{tabular}{rr|rrrrrr}\toprule
$p$&$D$&$N$&$c$&$m$&$R$&$I$&$q$\\\midrule
23 & -271 & 2293 & 10 & 1.589 & 787.69 & 22 & 5749\\
23 & -167 & 2293 & 15 & 1.589 & 437.79 & 16 & 4139\\
23 & 177 & 2293 & 25 & 1.589 & 126.18 & 8 & 1453\\
23 & 209 & 2293 & 21 & 1.589 & 128.88 & 8 & 2731\\
23 & 236 & 2293 & 22 & 1.589 & 216.49 & 11 & 1453\\
23 & 265 & 2293 & 23 & 1.589 & 154.87 & 9 & 1193\\
23 & 301 & 2293 & 13 & 1.589 & 272.94 & 13 & 1487\\
23 & 449 & 2293 & 9 & 1.589 & 264.25 & 12 & 1193\\
29 & -404 & 1883 & 7 & 2.389 & 2085.47 & 16 & 10639\\
29 & -391 & 846 & 20 & 1.589 & 195.03 & 11 & 3863\\
29 & -287 & 1883 & 10 & 2.389 & 854.8 & 10 & 1031\\
29 & 161 & 846 & 27 & 1.589 & 103.26 & 8 & 1151\\
29 & 284 & 846 & 10 & 1.589 & 509.24 & 17 & 10331\\
31 & -227 & 1328 & 16 & 1.589 & 155.21 & 9 & 1091\\
31 & -159 & 1328 & 15 & 1.589 & 331.79 & 14 & 1493\\
31 & -143 & 1328 & 22 & 1.589 & 143.31 & 9 & 619\\
31 & -131 & 1328 & 22 & 1.589 & 111.22 & 8 & 557\\
31 & -47 & 1328 & 52 & 1.384 & 27.85 & 5 & 409\\
31 & 249 & 1328 & 8 & 1.589 & 744.46 & 21 & 2161\\
31 & 253 & 1328 & 14 & 1.558 & 246.53 & 12 & 431\\
\bottomrule\end{tabular}\end{center}
Enumerate the coprime abscissa triples through $N$ by the exact quadratic sieve of Stoll \cite[option \texttt{-a}, version~3.0.2]{OggJPoints}. Equivalently for each monic $u$ represented by the triple find the linear $v$ satisfying $v^2\equiv f\pmod u$ and identify the two signs. In the chart at infinity the leading coefficient $D$ is a nonsquare, so no rational divisor with exactly one infinity contributes; the remaining infinity fiber represents zero. The choice $N=\lceil\exp(B+\beta_p)\rceil$ with unrounded bounds uses $B=2.4$ for $(29,-404),(29,-287)$ and $B=1.6$ otherwise. In particular a point of height at most $B$ occurs among the enumerated triples. For each enumerated point, bound $\widehat h(P)$ from below by $(h_3(2^jP)-\beta_p)/4^j$ with $j=4$ in the two larger searches and $j=3$ elsewhere. Taking the smaller of $B$ and these lower bounds gives the printed $m$. Duplication can be performed entirely in $\OggQ[X]$: put $w=v+u[((f-v^2)/u)(2v)^{-1}\bmod u]$; the result has monic abscissa proportional to $(f-w^2)/u^2$, with ordinate $-w$ modulo it. The addition used in the polarization identity is the corresponding cubic interpolation at the two effective divisors, using the tangent condition at a repeated point.

For the four generators compute $4^{-3}[h_3(8P)-\beta_p, h(\kappa(8P))+\log(C)/3]$ also at their sums and differences. Apply $4\langle P,Q\rangle=\widehat h(P+Q)-\widehat h(P-Q)$ and take the determinant of the resulting interval Gram matrix. The displayed $R$ is rounded upward. The Hermite constant in dimension four is $\sqrt2$ \cite[Chapter~1, table of Hermite constants]{OggNguyenHermite}. Therefore the covolume of the full height lattice is at least $m^2/2$ and its index relative to the proposed quadruple is at most $2\sqrt{\det(\langle P_i,P_j\rangle)}/m^2$. We also use the diagonal product bound on the determinant. Rounding the smaller unrounded bound down gives $I$.

It remains to exclude the primes $\ell\le I$. At two, use the split branch character matrix of Theorem~\ref{thm-ogg-exceptional-genus2}, continuing through good split primes until the four selected columns have rank four. For odd $\ell$ run the following finite loop through the primes up to the displayed $q$ for that row. At each prime $r\nmid 2pD\ell$ having a simple rational root $a$ of $F_p$, make the change $Z=1/(X-a)$, $Y'=Z^3Y$ to an odd-degree model. Discard a prime when the input Mumford classes in this affine chart have a denominator or lose degree. Write $T=\operatorname{Norm}(r+1-\chi_D(r)a_r)$ for the reduction order and $v=v_\ell(T)$. Retain only $v=1,2$. Multiply the four reduced classes by $T/\ell^v$ using Cantor addition. For $v=1$ a nonzero column gives cyclic coordinates. For $v=2$, if any column has order $\ell^2$, multiply all by $\ell$ and take cyclic coordinates; otherwise retain the prime precisely when the columns span $\ell^2$ elements of $J[\ell]$. Obtain their one or two coordinates by enumerating the short cyclic or bicyclic subgroups. These maps factor through $J(\mathbb F_r)/\ell J(\mathbb F_r)$: the stated order and exponent checks account for the full relevant Sylow component. Stacking the rows over $\mathbb F_\ell$ gives rank four for every tested prime at each $(p,D)$. The rank is unchanged by the choice of coordinates or by replacing the root $a$ by another allowed root. For definiteness a loop may try every such root. Rational torsion is trivial by Proposition~\ref{prop-ogg-higher-torsion}. A nonzero relation modulo any index prime would reduce into the nullspace of every such row, contradicting rank four. This proves all the asserted full bases.
\end{proof}
\begin{remark}[The explicit inverse of the height matrix]\leavevmode\clubpenalty=10000\relax\label{rem-ogg-stoll-height-constant}\label{rem-ogg-stoll-height-constant:proof}\ignorespaces
There are two sign changes in the displayed inverse in \cite[Formula~10.3, p.~197]{OggStollHeight}. With its printed definition $R=\prod_{i\in S,j\in S'}(\alpha_i\beta_j-\alpha_j\beta_i)$, the common prefactor of all four rows is $+1/(4R)$. In the fourth row the part multiplied by $-\sigma_0\tau_0$ is $\sigma_3^2\tau_1\tau_2-\tau_3^2\sigma_1\sigma_2$. Hennessey had pointed out that the printed inner plus sign violates antisymmetry and bounded the two possibilities in his implementation \cite[lines~45--51]{OggHennessey}. For the ordered root triples $(-2,-1,0)$ and $(1,2,3)$ the printed coefficients are $-299/2880$ and $-263/2880$ on interchange; the corrected value is $263/2880$ in both orders.

Here is a finite polynomial verification of the two signs. Work first with a monic sextic. Multiply each entry of the proposed four-by-ten inverse times the ten-by-ten matrix in Formula~10.1 by the Vandermonde in the six roots. Every denominator $R$ divides this Vandermonde. Interchanging the two triples preserves the corrected summand; permutation of all roots permutes the ten summands, so the cleared polynomial is alternating. Dividing out the Vandermonde gives a symmetric polynomial. In the order $x_1^2,x_2^2,x_3^2,x_4^2,x_1x_2,x_1x_3,x_1x_4,x_2x_3,x_2x_4,x_3x_4$, the degrees of row four are $8,6,4,0,7,6,4,5,3,2$. Subtract $8,6,4$ for rows one, two and three, respectively. A negative degree forces zero.

Evaluate at the six-element subsets of $\{-10,\ldots,14\}$ with the following zero-based lexicographic indices:
\[
\begin{gathered}
93697,\ 120211,\ 76573,\ 1587,\ 146558,\ 164232,\ 91234,\\
165894,\ 158212,\ 59079,\ 117638,\ 80683,\ 20552,\ 175996,\\
88918,\ 7119,\ 164673,\ 84366,\ 15005,\ 57614.
\end{gathered}
\]
At each set, form the two monic cubics for each of its ten unordered partitions, multiply the corrected rational row by the corresponding quadratic in Formula~10.1 and sum. The four answers are the four indicated coordinate squares. At weights zero through eight the evaluation matrices on the monomials in the six elementary symmetric functions have ranks $1,1,2,3,5,7,11,14,20$ modulo $1009$, respectively. These are their full numbers of columns, obtained by partitioning the weight into parts of size at most six. This proves the identities in characteristic zero; homogeneity restores the leading coefficient. The absolute-value iteration is unchanged by the common prefactor sign. Our primary computation inverts Formula~10.1 directly, and both forms give the same three bounds. \end{remark} \sourcecredit{The inputs are \citet[Formula~10.3, p.~197]{OggStollHeight}; \citet[lines~45--51]{OggHennessey}; \citet[Introduction]{OggKS}.} %
\subsection{Saturated rank-four leading terms}
Keller and Stoll verify strong BSD exactly for 28 genus-two Atkin--Lehner quotients and additional absolutely simple modular surfaces \cite[Introduction]{OggKS}. Here each of the twenty twists has analytic rank four. We compare its numerical leading quotient against the full arithmetic Mordell--Weil lattice.
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-genus-two-saturated-leading}\ignorespaces
For the twenty rank-four surfaces of Theorem~\ref{thm-ogg-genus-two-full-bases}, the analytic leading quotient
\[
 Q_{p,D}=\frac{L^{(4)}(J_0(p)^{(D)},1)/4!}
 {\Omega_{p,D}\,\operatorname{Reg}_{p,D}\prod_q c_q}
\]
lies within $10^{-18}$ of the integer in the last column below. The regulator uses the full rational Mordell--Weil group and its canonical principal polarization. Rational torsion is trivial. For the arithmetic interpretation on an additional input see p.~\pageref{sec:iiib-ogg-jacobian-orders}. \end{theorem} \sourcecredit{The inputs are \citet[Section~2 and Formula~10.2]{OggStollHeight}; \citet[Theorem~6.1]{OggStollHeight}.} \begin{center}\small\begin{tabular}{rr|rr|rr}\toprule
$p$&$D$&$L^{(4)}(1)/4!$&$\operatorname{Reg}_{p,D}$&$\prod c_q$&integer\\\midrule
23 & -271 & 178.055867863933 & 514.862558886318 & 16 & 1\\
23 & -167 & 156.872050204665 & 279.529580720678 & 16 & 1\\
23 & 177 & 186.962902521156 & 68.804374751415 & 176 & 1\\
23 & 209 & 160.029225929836 & 69.539719609191 & 176 & 1\\
23 & 236 & 267.186811036413 & 131.103523585237 & 176 & 1\\
23 & 265 & 138.507201347837 & 76.314238082376 & 176 & 1\\
23 & 301 & 273.698596799428 & 171.287791983680 & 176 & 1\\
23 & 449 & 186.038093383849 & 173.674303383822 & 176 & 1\\
29 & -404 & 629.708993042075 & 1653.471134882739 & 16 & 1\\
29 & -391 & 52.604925154986 & 133.683719784397 & 16 & 1\\
29 & -287 & 349.909627373442 & 652.699297839165 & 16 & 1\\
29 & 161 & 77.024005891204 & 54.258180671110 & 112 & 1\\
29 & 284 & 272.432649177082 & 338.524997165206 & 112 & 1\\
31 & -227 & 102.651768096968 & 99.935077757951 & 16 & 1\\
31 & -159 & 280.915723053214 & 191.557356595339 & 16 & 1\\
31 & -143 & 134.010216328637 & 82.186334063896 & 16 & 1\\
31 & -131 & 107.551908442180 & 60.424780311936 & 16 & 1\\
31 & -47 & 67.606470009950 & 13.627361652178 & 16 & 1\\
31 & 249 & 385.564160965562 & 534.209321657947 & 80 & 1\\
31 & 253 & 107.710544352627 & 151.633164412551 & 80 & 1\\
\bottomrule\end{tabular}\end{center}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-genus-two-saturated-leading:proof}\ignorespaces
We give the interval algorithm, including the map from twist coordinates to the fixed Kummer surface used for local heights. Write $u=X^2-sX+t$ and use the fourth coordinate $k$ of Theorem~\ref{thm-ogg-genus-two-full-bases}. In the ordering of the two cubic coefficient lists used by Stoll's Formulas~10.1--10.2 the coordinates are $(1,-s,t,k/D)$ on the fixed model. The sign of the second coordinate has no effect on any absolute-value bounds used in the saturation proof. At a double abscissa $s=2a,t=a^2$ write $G(s,t)$ for the numerator's polar form, before the term $-2v(x_1)v(x_2)$. In the original twisted equation $y^2=f$ the tangent limit is $k=(-G_t-f''(a)+f'(a)^2/f(a))/4$ when $f(a)\ne0$.

One can build the four integral duplication quartics once per level. Invert a nonsingular set of four rows of Formula~10.2, with $Y_h^2$ as the right side, and subtract multiples of the Kummer quartic to eliminate the coefficient of $x_2^2x_4^2$. On the chart of the first coordinate, before reflecting the second, the equation is
\[
 (s^2-4t)z^2-2G(s,t)z+
 \frac{G(s,t)^2-4\operatorname{Res}_X(X^2-sX+t,F_p)}{s^2-4t}=0
\]
with $z=k/D$ and $G$ now for $F_p$. Homogenize and reflect. Its $x_2^2x_4^2$ coefficient is one. The 136 remaining coefficients of the four forms are integral since the standard duplication forms are integral \cite[Section~2 and Formula~10.2]{OggStollHeight}. Evaluating the preceding matrix calculation by 1792-bit balls encloses a unique integer in every entry.

The following interpolation check certifies the duplication convention on all geometric points. In increasing level order take the first basis in the table and form the nonzero combinations of the four generators with coefficients between $-2$ and $2$, keeping one sign. Reduce the 165 degree-eight coordinate monomials at $65521$ on those Kummer points whose chosen affine coordinates are integral there. In order of increasing coefficient $\ell^1$ norm and then lexicographically, keep each row that increases the rank. At each of the three levels exactly 130 independent rows occur. On every one verify projective agreement of the four integer quartics with exact rational doubling by the Mumford formula of Theorem~\ref{thm-ogg-genus-two-full-bases}. The space of octics restricted to a quartic surface has dimension $165-35=130$. Hence every cross product with the standard duplication tuple is identically zero. Since the standard tuple is basepoint-free on the surface, the scalar relating the two tuples is globally regular and constant. The value $(0,0,0,1)$ at the identity fixes it to one.

For a primitive integer Kummer vector $x$ set $x_{j+1}$ equal to $\delta(x_j)$ divided by a local scalar of absolute value $\|\delta(x_j)\|_v$. Start at the normalized vector for $x$. The canonical height for twice theta is the sum of its initial ordinary logarithmic height and the terms
\[
 \sum_v\sum_{j=1}^{38}4^{-j}\log\|\delta(x_{j-1})\|_v
\]
with the following tail. At the real place the logarithmic error of one duplication is bounded in absolute value by $H$, with $H<23,16,19$ respectively. For the upper bound use the largest absolute coefficient sum of a quartic. For the lower one use twice the logarithm of $\max_i\sum_h |a_{ih}|\sqrt{\sum_j|b_{hj}|}$, from the two square identities in the lattice proof. Thus the real tail is at most $H/(3\cdot4^{38})$. At an integral prime the common valuation $e_j$ of the four output coordinates is nonnegative and is at most $b_q=v_q(2^4\operatorname{disc}F_p)$ by \cite[Theorem~6.1]{OggStollHeight}. Only $q=2,p$ contribute. Start modulo $q^{39b_q+1}$, divide out each common power of $q$ and lower the working modulus by that same power. The omitted local tail is at most $b_q\log q/(3\cdot4^{38})$. These estimates apply directly to rational Kummer coordinates of geometric points.

Compute the four diagonal heights, and the off-diagonal entry for $P_i,P_j$ as half the difference between the height of their sum and the two diagonal heights. The Poincar\'e pairing for the principal polarization on the diagonal is the canonical height for twice theta, by the theorem of the square. Thus the determinant of this matrix is the BSD regulator. Its basis is saturated by the preceding theorem.

For each conjugate eigenform put $c=2\pi/(|D|\sqrt p)$. The two kernel functions are
\[
 E(z)=\int_1^\infty e^{-zu}\frac{du}{u},
 \qquad K(z)=\int_1^\infty e^{-zu}\log(u)\frac{du}{u}.
\] The split Mellin identity in the rank calculation gives
\[
 L''(f\otimes\chi_D,1)/2=2\sum_{n\ge1}a_n\chi_D(n)K(cn)/n.
\] Multiply its two conjugates. Take $M=\lceil96/c\rceil+1$. The absolute omitted sum is at most $4e^{-c(M+1)}/((c(M+1))^2(1-e^{-c}))$. For $n<64$ evaluate
\[
 K(z)=\tfrac12(\log z+\gamma)^2+\pi^2/12+
       \sum_{k\ge1}(-z)^k/(k^2 k!)
\]
with its convergent series, obtained by expanding the incomplete gamma integral at zero. For larger $n$ take $N=n+1$. Step backward from $cN$ to $cn$ by expanding $E(c(N-t)),K(c(N-t))$ through degree 24 at $t=0$ and setting $t=1$. Their respective derivatives are $e^{-c(N-t)}/(N-t)$ and $E(c(N-t))/(N-t)$. On $|t|=N/2$, both absolute values are bounded by $1/z+1/z^2$, $z=cN/2$, by the displayed integrals. Thus each step has error at most $(1/z+1/z^2)(2/N)^{25}/(1-2/N)$. Initial bounds at $c(M+1)$ are $e^{-z_0}/z_0,e^{-z_0}/z_0^2$ with $z_0=c(M+1)$.

The real period is $\Omega_p^{\operatorname{sgn}D}/|D|$ by the differential and character-lattice calculation of Section~\ref{sec-ogg-higher-cm}. At each new odd ramified prime the rational components are precisely the Frobenius-fixed two-torsion of the original good reduction. Compute them from the cycle lengths on the six roots as in the same section. At $p$ take $n_p=\operatorname{num}((p-1)/12)$ or $\gcd(2,n_p)$ according as $\chi_D(p)=1$ or $-1$. At two the only even rows have two-adic quadratic squareclass $3$ or $7$ and discriminant valuation two. The proof of Lemma~\ref{lem-ogg-ordinary-dyadic-norm-matrix} applies to either ramified character: at $23$ the rational étale space has dimension zero, and at $29$ it has dimension one with trivial Serre--Tate entry. Consequently $c_2=1$ for $(23,236)$ and $c_2=4$ for $(29,-404),(29,284)$. The ordinary torus base-change computation in the same section again gives zero determinant defect. At each odd prime of ramification this zero defect follows from the tame $[-1]$ twist with jumps $1/2$ on both cotangent lines. Combining the full intervals, then rounding, gives the asserted distances.
\end{proof}

\phantomsection\label{sec:iiib-ogg-jacobian-orders}
\paragraph{The full group on the twenty surfaces.}
The intervals concern Jacobians of dimension two.
Here the relevant external input is the abelian variety
theorem in the AI-produced preprint of OpenAI
\cite[Theorem~1.1, pp.~1--2]{IIIBStrongAV}.
For an abelian variety \(A/\OggQ\) of rank \(r\), put
\(t(A)=\#A(\OggQ)_{\rm tors}\). The asserted leading
coefficient is
\[
  \frac{L^{(r)}(A,1)}{r!}=
  \frac{\Omega(A)\,R(A)\,\#\OggSha(A/\OggQ)}
       {t(A)t(A^\vee)}\prod_q c_q(A).
\]
Here \(L\) includes the factors on inertia invariants at bad
primes, \(c_q\) counts rational components over the residue
field, and the period integrates a generator of the N\'eron
line of top differentials over the whole real group. The
absolute determinant \(R(A)\) pairs bases modulo torsion on
\(A\) and \(A^\vee\) by the Poincar\'e bundle.

The distinction between the rank and the coefficient can be
seen in the first proof in \cite[\S1.1, pp.~3--4]{IIIBStrongAV}.
A trace estimate gives normal convergence of the Euler logarithm
grouped by smooth intervals in \(\log q\) on \(\Re s>1\).
The exponential is positive on the real ray there. With
\(\mathcal B(A)\) the proposed right hand side, the geometric
comparison first gives
\[
 L(A,1+z)=z^r u(z),\qquad
 \log|u(0)|-\log\mathcal B(A)=\delta(\overline A)
\]
for a holomorphic unit \(u\). The discrepancy is additive
and invariant under geometric isogeny. Its vanishing needs
the absolute comparison. In the cited argument the local Lie
coordinates are obtained from one rational isomorphism, so
the product formula makes the sum of their local degrees zero
\cite[Theorems~1.2 and 1.3, p.~3, proofs on pp.~13--14
and 22]{IIIBSACFour}. Positivity then gives the coefficient
itself. We use this result separately from the finiteness
theorem \cite{IIIBSha} and the elliptic formula
\cite{IIIBStrongQ}.

For each Jacobian above, the canonical principal polarization
identifies the two free lattices, and both torsion orders are
one. The Poincar\'e pairing becomes the pairing whose diagonal
is the height for twice theta. The two conjugate factors each
start in degree two, so the product of their second Taylor
coefficients is the fourth Taylor coefficient used in
Theorem~\ref{thm-ogg-genus-two-saturated-leading}. Its quotient
by the full regulator, period and Tamagawa product is thus
a positive integer on this input. The bound \(10^{-18}\)
about one gives
\[
                \OggSha(J_0(p)^{(D)}/\OggQ)=0
\]
on all twenty rows. The rank calculation alone supplies no
such interval with full regulator for the other five
exceptional Jacobians.

\section{Torsion and absolute Kummer cohomology}\label{sec-ogg-abelian}\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-torsion}\ignorespaces
For every nontrivial fundamental discriminant $D$ with $|D|\le500$,
\[
 J_0(p)^{(D)}(\OggQ)_{\rm tors}\simeq
 \begin{cases}\OggZ/2\OggZ,&p=41,\\0,&p=23,29,31,47,59,71.\end{cases}
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-torsion:proof}\ignorespaces
At an odd good prime, the formal kernel over $\Q_q$ is torsion-free,
so reduction injects all rational torsion. The reduction order is
\[
 \prod_f\operatorname{Norm}_{K_f/\OggQ}
       (q+1-\chi_D(q)a_q(f)).
\]
For each of the 2,142 twists, the gcd of these orders reaches one,
or two at level 41, using good primes at most 53. For the finite check construct the plus Manin-symbol space as in Proposition~\ref{prop-ogg-winding}, divide the characteristic polynomial of each $T_q$ by $X-(q+1)$, and evaluate the resulting monic polynomial at $q+1$ or $-q-1$ with sign $(-1)^g$ in the latter case. Update the running gcd and stop upon reaching the predicted torsion order.

For the lower bound at 41, write $F_{41}=U^2-41V^2$, where
\[
 U=t^4+2t^3-6t^2-21t-\frac{31}2,\qquad
 V=t^2+3t+\frac52.
\]
Let $H_\infty$ be the degree-two fiber at infinity and let
$B_\pm$ be the four branch points cut out by $U\pm\sqrt{41}V$.
The divisors $D_\pm=B_\pm-2H_\infty$ satisfy
$2D_\pm=\operatorname{div}(U\pm\sqrt{41}V)$ and
$D_++D_-=\operatorname{div}(y)$. Thus their common class is
Galois invariant and killed by two, on every twist. It is nonzero:
a function with divisor $D_+$ would lie in
$L(2H_\infty)=\langle1,t,t^2\rangle$ and vanish at four distinct
branch parameters. This proves the assertion.
\end{proof}

For the positive closure assertion on the totally real modular factors, Burungale, Skinner and Wan give the nonvanishing of each logarithmic component \cite[Theorem~1.1 and Section~1.5]{OggBSW}. We give the group argument, including its formulation for an arbitrary degree-$g$ field of rational endomorphisms. The inverse-limit conclusion concerns the Jacobian as an abelian variety. For the curve, Stoll's finite abelian descent theorem imposes the condition that the local classes come from curve points \cite[Theorem~6.4 and Corollary~6.6, with the corrected adelic conventions]{OggStoll}.
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-gl2-absolute-kummer}\ignorespaces
Let $A/\OggQ$ be isogenous over $\OggQ$ to a product of $\OggQ$-simple
abelian varieties $A_i$ of dimensions $g_i$. Suppose that each $A_i$
admits a field $K_i\subset\operatorname{End}_{\OggQ}^{0}(A_i)$ of degree
$g_i$, that $\operatorname{Lie}(A_i)$ has rank one over $K_i$, and
that $A_i(\OggQ)$ contains a nontorsion point. For every prime $\ell$,
the closure of $A(\OggQ)$ in $A(\Q_\ell)$ is open, and
\[
 H^1(G_\OggQ,T_\ell A)=\varprojlim_n\OggSel_{\ell^n}(A/\OggQ).
\]
Here $H^1$ is continuous cohomology. There is an exact sequence
\[
 0\longrightarrow A(\OggQ)^{\wedge}_\ell
 \longrightarrow H^1(G_\OggQ,T_\ell A)
 \longrightarrow T_\ell\OggSha(A/\OggQ)\longrightarrow0.
\]
In particular, if $T_\ell\OggSha(A/\OggQ)=0$, the absolute Kummer map
is an isomorphism. If also $\operatorname{rank}A(\OggQ)=\dim A$,
localization
\[
 A(\OggQ)^{\wedge}_\ell\longrightarrow A(\Q_\ell)^{\wedge}_\ell
\]
is injective with finite cokernel. No index-one assertion is made. \end{theorem} \sourcecredit{The inputs are \citet[Section 3.1]{OggFuchsPham}; \citet[Theorem 2.2]{OggFuchsPham}; \citet[I.3.3--I.3.5 and I.3.7, pp.~41--46]{OggMilneADT}; \citet[I.3.5 and I.4.10(b)]{OggMilneADT}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-gl2-absolute-kummer:proof}\ignorespaces
First consider a single $\OggQ$-simple factor and a nontorsion point
$P\in A(\OggQ)$. The Zariski closure of $\OggZ P$ over $\overline\OggQ$
is an algebraic subgroup defined over $\OggQ$, since all its points
$nP$ are rational. Its identity component is positive-dimensional:
otherwise the closure is finite and $P$ is torsion. Simplicity over
$\OggQ$ therefore makes $\OggZ P$ Zariski dense in $A$.

Compactness of $A(\Q_\ell)$ puts an integer multiple of $P$ in a
small logarithm chart. Consequently $P$ lies in the logarithm domain
of the $\ell$-adic analytic subgroup theorem, and $\log P\ne0$;
the logarithm kernel there is torsion
\cite[Section 3.1]{OggFuchsPham}. Over $\overline\OggQ$, the $K$-action
on $\operatorname{Lie}(A)$ splits into $g$ one-dimensional
eigenspaces. Their projections have algebraic coefficients. If one
eigencomponent of $\log P$ vanished, this logarithm would belong to
a proper algebraic hyperplane $V$. For $g=1$ this contradicts
$\log P\ne0$. For $g>1$, the strong analytic subgroup theorem
\cite[Theorem 2.2]{OggFuchsPham} supplies an algebraic subgroup $H$
\emph{containing $P$}, with $\operatorname{Lie}(H)\subset V$.
Zariski density forces $H=A$, a contradiction. Thus every
eigencomponent is nonzero. Absolute simplicity is unnecessary.

It follows, by extension to $\C_\ell$ and descent, that
$(K\otimes\Q_\ell)\log P=\operatorname{Lie}(A)(\Q_\ell)$.
Clear denominators in a $\OggZ$-basis of $K$ so that its elements act
as genuine rational endomorphisms. The logarithms of their images
of $P$ span this $g$-dimensional local vector space. After a common
integer multiple enters the logarithm chart, their $\Z_\ell$-span
contains an open lattice. Hence the closure of $A(\OggQ)$ is open.
Products and rational isogenies preserve openness, because an
isogeny's differential is invertible. A rational polarization
similarly gives open closure for $A^\vee(\OggQ)$.

Let $\xi\in H^1(G_\OggQ,T_\ell A)$. Finite Kummer sequences associate
to it compatible classes
\[
 \eta_n\in H^1(\OggQ,A)[\ell^n],\qquad
 \ell\eta_{n+1}=\eta_n.
\]
For each finite place $v\ne\ell$, local Tate duality identifies
the $\ell$-primary Weil--Ch\^atelet group with the dual of the
finite $\ell$-adic completion of $A^\vee(\Q_v)$
\cite[I.3.3--I.3.5 and I.3.7, pp.~41--46]{OggMilneADT}. Its exponent is therefore bounded.
The same assertion holds at the real place, and the complex group
is zero. An infinitely compatible sequence in a bounded-exponent
group vanishes: $\eta_{n,v}=\ell^m\eta_{n+m,v}$ for every $m$.
Thus all $\eta_n$ are locally trivial away from $\ell$.

Global cup-product reciprocity
\cite[I.3.5 and I.4.10(b)]{OggMilneADT} now says that $\eta_{n,\ell}$
annihilates $A^\vee(\OggQ)$. By continuity it annihilates that group's
open closure in $A^\vee(\Q_\ell)$. The annihilator of this fixed
open subgroup is finite; its $\ell$-primary part is killed by one
$\ell^c$, independently of $n$. Compatibility gives
$\eta_{n,\ell}=\ell^c\eta_{n+c,\ell}=0$.
Hence every $\xi$ is locally Kummer and the sequence $(\eta_n)$
belongs to $T_\ell\OggSha$. The inverse-limit Kummer sequence gives
the stated equality and exact sequence. The finite invariant groups
$A[\ell^n](\OggQ)$ satisfy the Mittag--Leffler condition, so no
additional inverse-limit term occurs.

Finally, if the global rank equals $g=\dim A$, the localization
map has rank $g$ on the free $\Z_\ell$-modules, by openness.
It is injective there and has finite cokernel. Rational
$\ell$-primary torsion injects into the local completion, proving
the assertion with torsion included.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-higher-absolute-kummer}\ignorespaces
Among the $2,142$ higher-genus twists with nontrivial fundamental
$|d|\le500$, exactly $1,138$ have analytic order one in every
newform factor. For each of these twists $J$, and every prime
$\ell$, one has
\[
 H^1(G_\OggQ,T_\ell J)=J(\OggQ)^{\wedge}_\ell,
\]
and localization to $J(\Q_\ell)^{\wedge}_\ell$ is injective
with finite cokernel. The counts at levels
$23,29,31,41,47,59,71$ are respectively
$160,158,161,162,161,166,170$.

The twenty rank-four cases of
Theorem~\ref{thm-ogg-exceptional-genus2}, and the twist
$(41,332)$ of Theorem~\ref{thm-ogg-41-332-rank}, give
another $21$ cases with open closure and
$H^1(G_\OggQ,T_\ell J)=\varprojlim_n\OggSel_{\ell^n}(J/\OggQ)$.
For these cases the quotient $T_\ell\OggSha$ is retained.
The remaining $983$ twists have a rank-zero simple factor and are
excluded from this application of Theorem~\ref{thm-ogg-gl2-absolute-kummer}.
None of these cohomological conclusions asserts a rational point
on the curve.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-higher-absolute-kummer:proof}\ignorespaces
A simple weight-two newform factor has dimension equal to the
degree of its Hecke field, and its Lie algebra has rank one over
that field. The Hecke action commutes with $[-1]$, so it remains
rational under every quadratic twist. Simplicity over $\OggQ$ is
also preserved: a twisted rational subvariety untwists to a
Galois-stable subvariety, since $[-1]$ preserves every abelian
subvariety.

The factorwise analytic-rank table in
Proposition~\ref{prop-ogg-analytic-ranks} gives $1,138$ twists with
all orders one. Proposition~\ref{prop-ogg-analytic-ranks} gives positive
rank in every factor, total rank $\dim J$, and finite $\OggSha$.
The preceding theorem applies at every prime. The additional
$21$ twists are $\OggQ$-simple and have the indicated proved
positive lower bounds; no finiteness of their $\OggSha$ is used.
Of the excluded $983$ twists, $979$ have total rank zero and four
at level $71$ have one rank-zero factor. These counts inspect
every factor, rather than only the total Jacobian rank.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-absolute-cohomology-rank}\ignorespaces
Let $X/\OggQ$ be an abelian variety of dimension $g$ and
Mordell--Weil rank $r$. Fix a prime $\ell$ and suppose that
$\OggSha(X/\OggQ)[\ell^\infty]$ is finite. Let $\delta$ be the
dimension of the closure of $X^\vee(\OggQ)$ in the $\ell$-adic
Lie group $X^\vee(\Q_\ell)$. Then
\[
 \operatorname{rank}_{\Z_\ell} H^1(G_\OggQ,T_\ell X)
       =r+g-\delta.
\]
The inverse $\ell$-power Selmer group equals
$X(\OggQ)^{\wedge}_\ell$, and the quotient
\[
 H^1(G_\OggQ,T_\ell X)/X(\OggQ)^{\wedge}_\ell
\]
is free of rank $g-\delta$ over $\Z_\ell$. If
$X(\OggQ)[\ell^\infty]=0$, absolute cohomology is itself free
of rank $r+g-\delta$.
\end{proposition}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-higher-absolute-rank-zero}\ignorespaces
For each of the 979 rank-zero twists $J=J_0(p)^{(d)}$ in
Proposition~\ref{prop-ogg-analytic-ranks}, put $g=\dim J$. For every
prime $\ell$ there is a noncanonical isomorphism
\[
 H^1(G_\OggQ,T_\ell J)\simeq
       J(\OggQ)[\ell^\infty]\oplus\Z_\ell^{\,g},
 \qquad
 \varprojlim_n\OggSel_{\ell^n}(J/\OggQ)=J(\OggQ)[\ell^\infty].
\]
Their counts at levels $23,29,31,41,47,59,71$ are
$138,143,138,143,145,140,132$. The finite summand is
$\OggZ/2\OggZ$ exactly when $p=41$ and $\ell=2$, and is zero
otherwise. Together with the 1,138 positive-rank twists of
Corollary~\ref{cor-ogg-higher-absolute-kummer}, this determines the
absolute cohomology at every prime in all 2,117 finite-$\OggSha$
cases: its free rank is $g$ and its torsion is the stated
rational $\ell$-primary torsion. In the positive-rank cases,
the entire group is Kummer.
\end{corollary} \sourcecredit{The inputs are \citet[I.6.26(b), p.~92]{OggMilneADT}.} \begin{proof}[Proof of Proposition~\ref{prop-ogg-absolute-cohomology-rank}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-absolute-cohomology-rank:proof}\ignorespaces
Use all places in the global duality sequence
\cite[I.6.26(b), p.~92]{OggMilneADT}. The assumed finiteness of the
chosen primary part gives
\[
 0\longrightarrow\OggSha(X)[\ell^\infty]
 \longrightarrow G\longrightarrow D\longrightarrow C
 \longrightarrow0,
\]
where
\[
 G=H^1(\OggQ,X)[\ell^\infty],\quad
 D=\bigoplus_v H^1(\Q_v,X)[\ell^\infty],\quad
 C=\bigl(X^\vee(\OggQ)^{\wedge}_\ell\bigr)^*.
\]
Here $*$ denotes the Pontryagin dual, and the map $D\to C$ is
the sum of the local Tate pairings against rational dual points.
Put $D_0=\ker(D\to C)$.

At each fixed place $v\ne\ell$ the local primary group has bounded
exponent, by local duality, including the real place. Every compatible
Tate-module sequence therefore vanishes there. Thus a sequence in
$T_\ell D$ is supported at $\ell$; no interchange of an inverse
limit with an infinite direct sum is required. Local duality gives
\[
 T_\ell D=\operatorname{Hom}_{\rm cts}
       (X^\vee(\Q_\ell),\Z_\ell).
\]
Left exactness identifies $T_\ell D_0$ with the annihilator of
the rational dual points in this free rank-$g$ module. The
annihilator of their closure is free of rank $g-\delta$.

If $\ell^e$ kills $\OggSha(X)[\ell^\infty]$, choose a lift
$w\in G$ of $z\in D_0$ and put $j(z)=\ell^e w$.
This is a well-defined additive map and its composite with
$G\to D_0$ is multiplication by $\ell^e$.
Consequently the injection
\[
 T_\ell G\iiibLongInclusion T_\ell D_0
\]
has image containing $\ell^eT_\ell D_0$. It has finite index,
so $T_\ell G$ is free of rank $g-\delta$. This argument does
not assume right exactness of the Tate-module functor.

The inverse Kummer sequence gives
\[
 0\longrightarrow X(\OggQ)^{\wedge}_\ell
 \longrightarrow H^1(G_\OggQ,T_\ell X)
 \longrightarrow T_\ell G\longrightarrow0.
\]
The finite invariant groups satisfy the Mittag--Leffler condition,
and the Kummer quotients have surjective transition maps.
The rank and free-quotient assertions follow. The inverse-Selmer
sequence has quotient $T_\ell\OggSha=0$, so its image is exactly
the completed Mordell--Weil group. When the latter has no
$\ell$-torsion, the middle module is also free.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-ogg-higher-absolute-rank-zero}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-higher-absolute-rank-zero:proof}\ignorespaces
In rank zero, the dual rational-point group is finite, so its
local closure has dimension zero. Finite $\OggSha$ is proved in
every indicated row of Proposition~\ref{prop-ogg-analytic-ranks}.
Proposition~\ref{prop-ogg-absolute-cohomology-rank} gives a free
rank-$g$ quotient by the finite rational torsion group. The
extension splits as a $\Z_\ell$-module because its quotient
is free; no canonical splitting is asserted. The torsion theorem,
Proposition~\ref{prop-ogg-higher-torsion}, gives exactly the stated
level-$41$ exception. The seven rank-zero counts sum to 979;
the positive-rank conclusion is
Corollary~\ref{cor-ogg-higher-absolute-kummer}.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-odd-branch-origin}\ignorespaces
At levels $p=23,31,47,59,71$, every quadratic twist
$C_d:y^2=dF_p(t)$ has a rational divisor $E_0$ of degree one
fixed by the hyperelliptic involution $w$, with $2E_0\sim H_\infty$.
Consequently the Abel--Jacobi embedding
\[
 a:C_d\longrightarrow J_0(p)^{(d)},\qquad P\longmapsto[P-E_0]
\]
is defined over $\OggQ$ and satisfies
$a(wP)=-a(P)$ and $2a(P)=[P-wP]$.
No rational point of $C_d$ is needed to choose this Picard origin.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-odd-branch-origin:proof}\ignorespaces
The following polynomials divide the displayed $F_p$:
\[
\begin{array}{c|l}
p&A_p(t)\\\hline
23&t^3-2t^2-17t-25\\
31&t^3-17t-27\\
47&t^5-5t^3-20t^2-24t-19\\
59&t^3+2t^2+1\\
71&t^7-7t^5-11t^4+5t^3+18t^2+4t-11.
\end{array}
\]
Put $m=\deg A_p$, and let $D_A$ be its rational branch divisor.
Then
\[
 \operatorname{div}(A_p)=2D_A-mH_\infty,\qquad
 E_0=D_A-\frac{m-1}{2}H_\infty.
\]
These identities prove the degree, rationality and fixedness claims,
and $2E_0\sim H_\infty$. The relation
$P+wP\sim H_\infty$ gives the asserted formulas for $a$.
\end{proof}

\begin{example}\leavevmode\clubpenalty=10000\relax\label{ex-ogg-p71-jacobian-local}\label{ex-ogg-p71-jacobian-local:proof}\ignorespaces
The distinction between Jacobian-local Kummer classes and
curve-local geometric classes is already visible at $p=71$, $d=357$.
Since $F_{71}(0),F_{71}(1),F_{71}(2)$ are $1,2,2$ modulo three,
$v_3(357F_{71}(t))=1$ for integral $t$. For nonintegral $t$, the
monic degree-fourteen term gives valuation $1+14v_3(t)$, also odd;
at infinity the leading coefficient has odd valuation. Thus
$C_{357}(\Q_3)=\varnothing$.

Nevertheless, Proposition~\ref{prop-ogg-odd-branch-origin} supplies
$E_0$. Over $\overline{\OggQ}$ the Abel--Jacobi map induces an
isomorphism on abelianized fundamental groups
\cite[Proposition~9.1 and Lemmas~9.2--9.3, pp.~30--31]{MilneJacobian}.
Indeed Kummer theory identifies characters of finite order,
after a choice of roots of unity, with torsion line bundles.
These lie in $\operatorname{Pic}^0$ on both varieties,
since the N\'eron--Severi group of an abelian variety has
no torsion \cite[Corollary~12.8, p.~22]{ThetaMilne}.
Indeed it embeds in the homomorphisms to the dual, and
a homomorphism killed by a positive integer has finite
image, hence is zero by connectedness in characteristic zero.
Pullback by the Abel map identifies their
degree-zero Picard varieties. As the map here is defined
over $\OggQ$, it identifies the extensions of $G_\OggQ$
with abelianized geometric kernel. The rational zero of the Jacobian therefore
supplies a section of this first-level extension whose class is
locally Kummer on the Jacobian everywhere. It is not curve-local
geometric at three. The curve-local condition in the finite-descent
intersection above is therefore essential.

One can even mark the curve in an arbitrary way. On
scans~142, 144 and 145 of cote~57 \cite{IIIBPicard57},
Grothendieck associates to the complement of the marking a
degree-one torsor and classes that vanish in the presence of
a section. The distinction here persists for all those
classes, as observed in \cite{IIIBMarkedComparison}. See
also Tome~I.B, \S9.4 \cite{IIIBMarkedBook}.

Indeed let $Y\subset C=C_{357}$ be any nonempty finite
\'etale subscheme over $\OggQ$, and put $j:C-Y\hookrightarrow C$.
The line $\mathcal L=\mathcal O_C(E_0)$ has degree one.
Its restriction to $Y$ admits a frame
$\mathcal O_Y\xrightarrow{\sim}\mathcal L|_Y$ since the
coordinate ring of $Y$ is a product of fields. This works
even if $Y$ meets the support of $E_0$. Thus the torsor of
framed lines of degree one has a rational point. Its class
$\eta$ under the generalized Jacobian is zero. In particular
its continuous Kummer boundary is zero for every prime.

To see the finite assertion directly, let $G$ be the
\'etale sheaf of units on $C$ equal to one along $Y$.
For every $n\ge1$ one has
\[
  1\longrightarrow j_!\mu_n\longrightarrow G
       \xrightarrow{\,n\,}G\longrightarrow 1 .
\]
In the strict local ring at a mark, Hensel's lemma gives
a unique $n$th root congruent to one. Away from the marks
this is the usual Kummer sequence. Frames of $\mathcal L$
extending the given frame form a $G$-torsor. Its boundary in
$H^2(C,j_!\mu_n)$ maps to the ordinary Chern class of
$\mathcal L$ by forgetting the frame. On the geometric curve
this last map is an isomorphism in degree two, since the
finite marking has no higher cohomology. The trace is one
by degree. Hence the trace generator survives the entire
spectral sequence with compact supports. The same proof
with the ordinary Kummer sequence treats the proper curve.
For the proper second differential over a field compare
Petrov and Skorobogatov
\cite[Proposition~6.1(b), pp.~2538--2539]{IIIBPetrovSkoro}.
These vanishing statements coexist with the local
obstruction at three.
\end{example}
\section{Integral arithmetic at the nine Heegner discriminants}\label{sec-ogg-higher-cm}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-nine-cm-fields}\ignorespaces
Let $D\in\{-3,-4,-7,-8,-11,-19,-43,-67,-163\}$ and let $p$ be
one of the seven higher-genus levels. Then
\[
 \operatorname{rank}J_0(p)^{(D)}(\OggQ)=
 \begin{cases}g(X_0(p)),&\left(\frac Dp\right)=1,\\
 0,&\left(\frac Dp\right)=-1.
 \end{cases}
\]
In all 63 cases $\OggSha$ is finite. In the inert cases
$X_0(p)^{(D)}(\OggQ)=\varnothing$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-nine-cm-fields:proof}\ignorespaces
The interval certificates prove order one at every embedding in
the split cases, and order zero at every embedding in the inert
cases. Apply Proposition~\ref{prop-ogg-analytic-ranks} and the preceding
torsion argument.
\end{proof}

For a split pair $(p,D)$, choose the Heegner point $P$ of the
maximal order and write $c_f$ for the real $f$-component of
$[P-\infty]$ in the Jacobian. Since the class number is one, this
is the projected Heegner trace itself. Set $u=3$ for $D=-3$,
$u=2$ for $D=-4$, and $u=1$ otherwise. The normalization in
\cite[Theorem 1.1, p.~2525]{OggCST} gives
\[
 \widehat h_K(c_f)=
 \frac{u^2\sqrt{|D|}\,L(f,1)L'(f\otimes\chi_D,1)}
      {8\pi^2\lVert f\rVert^2},\qquad
 \lVert f\rVert^2=\int_{\Gamma_0(p)\backslash\mathfrak H}
                    |f(z)|^2\,dx\,dy.
\]
This is the height over $K=\OggQ(\sqrt D)$ with the canonical
Jacobian polarization. Cuspidal differences are torsion, so
$Q=[P-wP]$ has component $2c_f$ modulo torsion. Its absolute
height as a rational point on the quadratic twist is
$2\widehat h_K(c_f)$: the factor four from multiplication by two
is divided by $[K:\OggQ]=2$.

The norm is $(p+1)$ times the normalized Petersson product
returned by PARI \cite[entry \texttt{mfpetersson}]{OggPARI}.
We now certify the norms and all the projected heights by explicit
period integrals, and compute the regulators of full-rank Hecke
subgroups generated by the Heegner anti-divisors.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-certified-heegner-heights}\ignorespaces
All 98 projected Heegner component heights in the split cases have
rigorous intervals with at least 126 bits of relative accuracy.
The Petersson norms of all 24 real eigendifferentials and the two sets of central factors have rational enclosing intervals. In particular, every height
is determined to more than twenty decimal digits.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 3.2(a), with the pairing in (3.3)]{OggPasolPopa}; \citet[Section 2.3, following (2.4), author p.~18]{OggCST}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-certified-heegner-heights:proof}\ignorespaces
We certify the Petersson norms directly from periods. For
$f\in S_2(\Gamma_0(p))$ a normalized Hecke eigenform with real
coefficients and Fricke eigenvalue
$-1$, put
\[
 P_a=\int_0^{i\infty}(f|_2ST^a)(z)\,dz\quad(a\bmod p).
\]
The weight-two Haberland formula
\cite[Theorem 3.2(a), with the pairing in (3.3)]{OggPasolPopa}
specializes to the unnormalized norm
\[
 \lVert f\rVert^2=\frac1{12i}\sum_{a\bmod p}
                   P_a\overline{P_{a-1}-P_{a+1}}.          \tag{P}
\]
Indeed $I,ST^a$ are the right cosets of $\Gamma_0(p)$.
The $I$ term is fixed by right translation by $T$ and cancels;
the other terms are cyclically shifted. The index $p+1$ in the
normalized Petersson product cancels the identical index in the
period pairing. Its weight-two constant is $-12i$, and moving
$T-T^{-1}$ to the second factor gives the sign in $(P)$.

Write $\zeta_p=e^{2\pi i/p}$. The Fricke relation gives
$(f|_2ST^a)(z)=-p^{-1}f((z+a)/p)$. For $a\ne0$, choose
$\gamma=\left(\begin{smallmatrix}a&b\\p&c\end{smallmatrix}\right)
\in\Gamma_0(p)$, so $c\equiv a^{-1}\pmod p$.
Splitting the path at $a/p+i/p$ and applying $\gamma^{-1}$ to
its lower half yields
\[
 P_a=-\frac{i}{2\pi}\sum_{n\ge1}\frac{a_n}{n}e^{-2\pi n/p}
           (\zeta_p^{an}-\zeta_p^{-a^{-1}n}),\qquad
 P_0=-\frac{i}{2\pi}L(f,1).
\]
The inverse image of the splitting point is $-c/p+i/p$,
so both series have the same convergence rate. From $|a_n|\le2n$,
the tail of any nonzero-$a$ period after $M$ terms has absolute value
at most
\[
 \frac2\pi\frac{e^{-2\pi(M+1)/p}}{1-e^{-2\pi/p}}.
\]
Form all Fourier coefficients in their exact Hecke fields and isolate the real roots using disjoint balls at 256-bit precision. For the path integrals take $M=\lceil125p/(2\pi)\rceil$. Group the coefficients modulo $p$ before summing against the $p$th roots of unity. Include the displayed error separately in each real and imaginary coordinate. To compute the base $L$-value and the split-twist derivative, use the kernels $2e^{-cn}/n$ and $2E_1(cn)/n$, with $c=2\pi/\sqrt N$, as in Section~\ref{sec-ogg-symbols}. Evaluate the exponential integral directly in real balls and stop at the first integer greater than $120/c$. The two tails have modulus at most $4e^{-c(M+1)}/(1-e^{-c})$, since $E_1(x)\le e^{-x}/x$ and $cM>120$. Substitute these intervals into the displayed Gross--Zagier formula to obtain the claimed height intervals. The field-normalized height convention
is that of \cite[Section 2.3, following (2.4), author p.~18]{OggCST}; hence the
absolute height of the anti-divisor component is twice the height
over $K$ printed there.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-heegner-subgroup-regulators}\ignorespaces
For each of the 28 split pairs $(p,D)$, let
$Q=[P-wP]\in J_0(p)^{(D)}(\OggQ)$ be the rational Heegner anti-divisor.
The $g$ points
\[
                  Q,T_2Q,\ldots,T_2^{g-1}Q
\]
are independent and generate a subgroup of finite index. Their
regulator, denoted $R_{\mathrm{Hecke}}$, and the height of $Q$
are given to twenty significant digits in the following table.
The underlying intervals have at least 124 bits of relative accuracy.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-heegner-subgroup-regulators:proof}\ignorespaces
The Hecke correspondence $T_2$ is self-adjoint for the canonical
polarization and commutes with the Fricke involution, so it acts on
the quadratic twist as well. Its distinct real eigenspaces are
orthogonal. If $\alpha_\sigma=a_2(f^\sigma)$ and $h_\sigma$ is the
certified absolute height of the corresponding component of $Q$,
the height Gram matrix is
\[
 G_{ij}=\sum_\sigma\alpha_\sigma^{i+j}h_\sigma
       \quad(0\le i,j<g),\qquad
 R_{\mathrm{Hecke}}=\operatorname{disc}(A_p)\prod_\sigma h_\sigma,
\]
where $A_p(X)=\prod_\sigma(X-\alpha_\sigma)$. The second identity
is the Vandermonde determinant formula. Exact characteristic
polynomials and their discriminants are
\[
\begin{array}{r|l|r}
 p&A_p(X)&\operatorname{disc}(A_p)\\\hline
 23&X^2+X-1&5\\
 29&X^2+2X-1&8\\
 31&X^2-X-1&5\\
 41&X^3+X^2-5X-1&592\\
 47&X^4-X^3-5X^2+5X-1&1957\\
 59&X^5-9X^3+2X^2+16X-8&8840704\\
 71&(X^3-5X+3)(X^3+X^2-4X-3)&5349969.
\end{array}
\]
Every factor is irreducible; the two cubic factors at 71 are
coprime. All $h_\sigma$ are positive, so the Gram determinant is
positive. The previously proved rank is $g$, establishing finite
index. Exact interval arithmetic evaluates both the determinant and
its product expression; the twenty-digit roundings are unique
throughout the rational outward intervals.
\end{proof}

\begin{longtable}{rrrll}
\toprule
$p$&$D$&$g$&$\widehat h(Q)$&$R_{\mathrm{Hecke}}$\\
\midrule\endhead
23&-67&2&$12.576386694082952511$&$197.05750136755375117$\\
23&-43&2&$8.8202795429817654511$&$96.164391952548962830$\\
23&-19&2&$4.1893156999542933388$&$16.509328903676052547$\\
23&-11&2&$2.3677363288530060597$&$5.7296114471546219944$\\
23&-7&2&$1.5690637994490878143$&$1.7672540898989836039$\\
29&-67&2&$9.2369532992912354816$&$169.40345443317202211$\\
29&-7&2&$1.6672974445765142879$&$1.1735023373613511001$\\
29&-4&2&$3.3997581778937818642$&$9.9005398918358683504$\\
31&-43&2&$7.9070782319551781530$&$75.129909629610718149$\\
31&-11&2&$2.6939310168004473208$&$3.7682433056718979265$\\
31&-3&2&$4.6443230015835234765$&$19.880800899135445876$\\
41&-163&3&$18.780265709008196431$&$145203.49934650461954$\\
41&-43&3&$7.6243451148339471300$&$9490.9241430282993219$\\
41&-8&3&$2.3873199071902245726$&$92.258196648412976218$\\
41&-4&3&$3.6751685873164790467$&$537.66287783114391983$\\
47&-163&4&$21.331588181891777322$&$1576675.6825040059631$\\
47&-67&4&$11.693993614808644975$&$139521.54550299428616$\\
47&-43&4&$8.5280928055621557301$&$38356.215539238251250$\\
47&-19&4&$4.6896862692358376660$&$2321.3219432652620629$\\
47&-11&4&$3.3691728757556717550$&$197.75015237831116789$\\
59&-67&5&$11.500078591999882136$&$507445105.09678708037$\\
59&-43&5&$7.8271136602963782705$&$40812838.779287289312$\\
59&-11&5&$3.5348713694076566353$&$248074.83716644735792$\\
59&-8&5&$2.9796917029875529313$&$53772.074677116041236$\\
71&-163&6&$20.440628871391020871$&$7931954258.9025724743$\\
71&-67&6&$11.320390625057759669$&$146459233.21059419076$\\
71&-11&6&$3.8715332909766364828$&$48591.565996463353492$\\
71&-7&6&$3.1149239228857118143$&$2285.0494899729527896$\\
\bottomrule
\end{longtable}

These are regulators of explicitly specified Hecke subgroups. The
saturation index remains to be determined before replacing them by
the full Mordell--Weil regulators. The next subsection determines the integral periods, local factors
and torsion for the odd-discriminant CM twists.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-integral-periods}\ignorespaces
Put $h_p$ as in the next table and $f_p=(F_p-h_p^2)/4$.
The integral model $v^2+h_pv=f_p$ is semistable over $\OggZ$, and
\[
 \omega_i=\frac{t^i\,dt}{2v+h_p},\qquad0\le i<g,
\]
is a global N\'eron differential basis of $J_0(p)$.
The real volume $\Omega_p^+$ and the minus trace-lattice volume
$\Omega_p^-$ have the following values to twenty significant
figures, with rigorous intervals of at least 114 relative bits.
For odd negative fundamental $D$ prime to $p$,
\[
 \Omega(J_0(p)^{(D)})=|D|^{-g/2}\Omega_p^-.
\]
\end{proposition} \sourcecredit{The inputs are \citet[Lemma 4.5.1 and Corollaries 4.5.2--4.5.3, pp.~64--65]{OggKS}; \citet[Corollary 4.5.5, pp.~65--66]{OggKS}.} \begin{center}\small \begin{tabular}{rl}
\toprule$p$&$h_p$\\\midrule
23,31&$t^3+t+1$\\
29&$t^3+t^2+t$\\
41&$t^4+t$\\
47&$t^5+t^3+1$\\
59&$t^6+1$\\
71&$t^7+t^5+t^4+t^3+1$\\\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{rll}
\toprule$p$&$\Omega_p^+$&$\Omega_p^-$\\\midrule
23 & 2.7327505324965964933 & 5.8575268484637719828\\
29 & 2.0406509598940708402 & 9.6162259738752548483\\
31 & 2.2464386193802039306 & 14.573180834492855093\\
41 & 3.1812607460931376804 & 24.672174470523610407\\
47 & 10.221061625634992922 & 22.557493156147757487\\
59 & 10.385947848620070179 & 62.190071358615402274\\
71 & 12.689117805918929750 & 156.20177137600274597\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-integral-periods:proof}\ignorespaces
The polynomials $f_p$ are integral. In characteristic two, the
Euclidean algorithm gives
\[
 \gcd\bigl(h_p,(f_p')^2+(h_p')^2f_p\bigr)=1.
\]
This is precisely the affine smoothness criterion for
$v^2+h_pv=f_p$. The reciprocal chart is smooth at infinity because
$h_p$ is monic of degree $g+1$. Away from $2p$ the branch
polynomial has unit discriminant. At $p$, its reduction is the
square of a polynomial with the following distinct roots:
\[
\begin{array}{c|l}
p&\text{roots in }\mathbb{F}_p\\\hline
23&11,15,18\\29&6,10,12\\31&2,4,23\\
41&22,26,35,38\\47&5,8,17,18,44\\
59&11,12,23,38,40,51\\71&6,7,14,32,37,54,61.
\end{array}
\]
The special fiber is therefore two rational components meeting
at $g+1$ ordinary nodes. Each component has at least three nodes,
so the model is stable. The relative dualizing basis of the double
cover is the displayed $\omega_i$. Resolving a node of positive
thickness does not change $H^1(\mathcal O)$ or its Serre dual.
The identity component of the relative Picard scheme is the
identity component of the N\'eron model; hence this is the full
integral differential lattice.

Use the full integral cuspidal cohomology lattice in weight two. On its integral basis compute the Hecke matrices and complex conjugation by evaluating the standard modular symbols. The transpose $S$ of the conjugation action acts on integral homology; the Hermite bases $H_\pm$ of $1\pm S$ are primitive and $[H_+\,H_-]$ has determinant $2^g$ in absolute value at every level. Thus both real forms have connected real locus. If $A=(a_j(f_\sigma))_{1\le j\le g,\sigma}$, the determinant of the change from these eigenforms to the differential basis is $\pm1/\det A$. Indeed the normalized series $t=q^{-1}+O(q)$ and $2v+h_p=\pm q^{-(g+1)}(1+O(q))$ make the first $g$ coefficients of $\omega_i/(dq/q)$ triangular in reversed order with diagonal entries of absolute value one. The base central-value determinant proved below gives $r_0=L(J,1)/\Omega_p^+=1/n_p$ with $n_p=\operatorname{num}((p-1)/12)$. Riemann's bilinear relation gives the complex lattice covolume $(4\pi^2)^g|\det A|^{-2}\prod_\sigma\|f_\sigma\|^2$. As the two real trace lattices have total index $2^g$, multiplication by $2^g$ gives $\Omega_p^+\Omega_p^-$. These formulae determine both enclosures using the preceding real integrals, without period recognition. Finally, the minimal differential lattice of
an odd-discriminant quadratic twist is the original lattice
multiplied by $1/\sqrt D$, by
\cite[Lemma 4.5.1 and Corollaries 4.5.2--4.5.3, pp.~64--65]{OggKS}.
Complex conjugation on the negative twist is $-S^t$, which gives
the asserted minus volume. The real trace-lattice normalization
is also stated in \cite[Corollary 4.5.5, pp.~65--66]{OggKS}.
\end{proof}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-even-ordinary-periods}\ignorespaces
For $p=23,29,31,41,47,71$ and $D=-4,-8$,
\[
 \Omega(J_0(p)^{(D)})=|D|^{-g/2}\Omega_p^-.
\]
Thus twelve further CM periods are determined, with the following
rigorous twenty-significant-figure values.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 7.1, p.~28]{OggChaiKappen}.} \begin{center}\small \begin{tabular}{rrr}
\toprule
$p$&$D=-4$&$D=-8$\\\midrule
23&1.4643817121159429957&0.73219085605797149785\\
29&2.4040564934688137121&1.2020282467344068560\\
31&3.6432952086232137733&1.8216476043116068866\\
41&3.0840218088154513009&1.0903663671703039130\\
47&1.4098433222592348429&0.35246083056480871073\\
71&2.4406526777500429057&0.30508158471875536322\\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-even-ordinary-periods:proof}\ignorespaces
We prove the determinant statement for an arbitrary abelian variety
$A/\OggQ$ of dimension $g$ with good ordinary reduction at two. Put $B=A^{(D)}$ and
$\delta=v_2(D)$. Over the completion of the maximal unramified
extension of $\Q_2$, the good ordinary formal group of $A$ is a split
formal torus. Twisting by $[-1]$ gives $g$ copies of the quadratic
sign character on its character module.
Chai--Kappen's conductor formula
\cite[Theorem 7.1, p.~28]{OggChaiKappen} consequently gives
\[
 c(B)=\frac{g\,a(\chi_D)}2=\frac{g\delta}2:
\]
on a rational character the bisection of the Artin character is
half the usual Artin character.

Let $\omega_A$ be a local N\'eron basis and use
$\eta=\omega_A/\sqrt D$ as a rational reference basis on $B$.
Over the quadratic extension, the N\'eron Lie base-change map has
cokernel length $e\,c(B)$. Dualizing reverses the inclusion of
lattices. Hence if $\omega_B=V\eta$ is a N\'eron basis, then
\[
 v_2(\det V)=\frac{g\delta}2-c(B)=0.
\]
At every odd prime the quadratic extension is unramified and
$\sqrt D$ is a unit, so the determinant comparison is a unit there
as well. The global rational determinant is therefore $\pm1$.
Complex conjugation on the negative twist is $-c$, giving precisely
the stated minus trace-lattice volume. Equality of individual
differential lattices is neither used nor asserted.

For these Jacobians the Frobenius polynomial at two is
\[
 P_{p,2}(X)=\prod_f
 \operatorname{Norm}_{K_f/\OggQ}(X^2-a_2(f)X+2).
\]
Its middle coefficients, in increasing level order, are
$3,3,3,3,3,0,27$. The odd middle coefficient criterion proves
ordinarity at the six displayed levels. Dividing the certified
minus volumes by $|D|^{g/2}$ gives intervals of at least 124 relative
bits, each contained in a single displayed rounding interval.
\end{proof}
The two even-discriminant periods at level $59$ are not covered
by this ordinary-reduction argument.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-dyadic-tamagawa}\ignorespaces
For $p=23,31,47,71$ and $D=-4,-8$, the Tamagawa number at two
of $J_0(p)^{(D)}$ is one.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma 16.1, p.~1571]{OggMorganParity}; \citet[Lemma 3.8, p.~11]{OggSchaeferLocal}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-dyadic-tamagawa:proof}\ignorespaces
We prove a local statement. Let $A/\Q_2$ have good ordinary
reduction, suppose $\#\widetilde A(\mathbb F_2)$ is odd, and put
$B=A^{(D)}$, $L=\Q_2(\sqrt D)$. Morgan's formal norm formula
\cite[Lemma 16.1, p.~1571]{OggMorganParity} gives
\[
 \#A(\Q_2)_1/N_{L/\Q_2}A(L)_1=\#A(\Q_2)_1[2].
\]
Ordinary Cartier duality identifies this formal two-torsion with
the dual of the étale two-torsion module of $A^\vee$. The
Frobenius-fixed part is zero because
$\#\widetilde A^\vee(\mathbb F_2)=\#\widetilde A(\mathbb F_2)$
is odd. Thus the formal norm is surjective. The reduction norm
is multiplication by two on $\widetilde A(\mathbb F_2)$ and is
also surjective. The reduction exact sequences now give
\[
 n:=\#A(\Q_2)/N_{L/\Q_2}A(L)=1.
\]

For completeness, we keep the full local measure factor.
Let $R=\operatorname{Res}_{L/\Q_2}A$. The isogeny
\[
 \phi:R\longrightarrow A\times B,\qquad
 P\longmapsto\bigl(P+\sigma P,P-\sigma P\bigr)
\]
is written using the twist identification over $L$. It has
kernel $A(\Q_2)[2]$ on rational points, and its cokernel
fits into
\[
 0\longrightarrow B(\Q_2)/2B(\Q_2)
 \longrightarrow\operatorname{coker}\phi
 \longrightarrow A(\Q_2)/NA(L)\longrightarrow0.
\]
Since $A[2]\simeq B[2]$ and the local free rank is $g$,
$\#\operatorname{coker}\phi/\#\ker\phi=2^g n$.

The Weil restriction of the good N\'eron model is the N\'eron
model of $R$ by its mapping property. Its special fiber is
connected, with $\#R_0(\mathbb F_2)=2^g\#
\widetilde A(\mathbb F_2)$. The twist $B$ has purely unipotent
connected reduction: inertia acts as $-1$ on its odd-adic Tate
module and hence has no invariants. Thus
$\#B_0(\mathbb F_2)=2^g$, so the connected special-fiber factors
agree. In the integral basis $(1,\sqrt D/2)$ of $\mathcal O_L$,
the tangent map is
\[
 \left(\operatorname{Tr},\frac{1-\sigma}{\sqrt D}\right),
 \qquad
 \begin{pmatrix}2&0\\0&1\end{pmatrix}
\]
in each coordinate. Proposition~\ref{prop-ogg-higher-even-ordinary-periods}
shows that replacing the reference basis on $B$ by a N\'eron
basis changes this determinant by a unit. The local isogeny
formula \cite[Lemma 3.8, p.~11]{OggSchaeferLocal} therefore gives
\[
 \frac{\#\operatorname{coker}\phi}{\#\ker\phi}
     =2^g c_2(B).
\]
Comparison proves $c_2(B)=n=1$ exactly.

The four base reduction orders, obtained by evaluating the
displayed Frobenius polynomials at one, are $11,5,23,315$.
They are all odd, so the local statement applies.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-higher-even-CM-quotients}\ignorespaces
For $p=23,31,47,71$ and $D=-4,-8$, the Jacobian twist has rank
zero, trivial rational torsion, and Tamagawa product one.
Its exact analytic Tate--Shafarevich order is one except at
$(p,D)=(47,-8)$, where it is nine.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-higher-even-CM-quotients:proof}\ignorespaces
All eight pairs are inert at $p$ and have already certified
analytic order zero at every embedding. The old component order
is $\gcd(n_p,2)=1$, and the only new bad prime is two.
Propositions~\ref{prop-ogg-higher-torsion}
and~\ref{prop-ogg-higher-dyadic-tamagawa} give the stated integral
factors. The exact Gauss-cycle determinant calculation in
Lemma~\ref{lem-ogg-higher-special-value-determinant} also applies
to the primitive characters of conductors four and eight,
using the period formula just proved. It gives the values
$1,1,1,1,1,9,1,1$ in increasing level order and the order
$D=-4,-8$ at each level. The independent Mellin and period
intervals enclose these exact rational values.
For the separate arithmetic interpretation of these
quotients see p.~\pageref{sec:iiib-ogg-cm-orders}.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-ordinary-dyadic-norm-matrix}\ignorespaces
Let $A/\Q_2$ be a principally polarized abelian variety with good
ordinary reduction. Over $\Z_2$, put $N=A[2]^0$ and let $E$ be
the étale quotient of $A[2]$. The polarization identifies $E$
with the Cartier dual of $N$. Put
$V=E(\mathbb F_2)=E(\Q_2)$ and $r=\dim_{\mathbb F_2}V$.
For $t\in V$, choose a geometric two-torsion lift $v_t$ and pair
the cocycle $\sigma v_t-v_t$ with $s\in V$ to obtain
\[
 q(t,s)\in H^1(\Q_2,\mu_2)=\Q_2^*/\Q_2^{*2}.
\]
For $D=-4,-8$, let $M_D$ be the binary matrix defined by
$(q(t,s),D)_2=(-1)^{M_D(t,s)}$ in any basis of $V$.
Then
\[
 c_2(A^{(D)})
 =\#A(\Q_2)/N_{\Q_2(\sqrt D)/\Q_2}A(\Q_2(\sqrt D))
 =2^{\,2r-\operatorname{rank}M_D}.
\]
No semisimplicity assumption on the étale module is required. \end{lemma} \sourcecredit{The inputs are \citet[opening theorem, p.~80]{OggMilneFlat}; \citet[Lemma 16.1]{OggMorganParity}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-ordinary-dyadic-norm-matrix:proof}\ignorespaces
Write $K=\Q_2$, $L=K(\sqrt D)$ and $F=A(K)_1$.
First the formal Kummer map identifies
\[
 F/2F=H^1(\Z_2,N).
\]
To see this integrally, factor $[2]=\beta\alpha$ through
$C=A/N$. The special-fiber map $\alpha$ is purely inseparable
and bijective on $\mathbb F_2$-points, while $\beta$ has étale
kernel and is an isomorphism of formal groups. Lang's theorem
and smooth lifting give $H^1(\Z_2,A)=0$. The $\alpha$-Kummer
sequence gives $C(\Z_2)/\alpha A(\Z_2)$; reduction and then
$\beta$ identify this quotient with $F/2F$, including the usual
Kummer cocycle.

Milne's local flat duality theorem
\cite[opening theorem, p.~80]{OggMilneFlat} identifies
$H^1(\Z_2,N)$ and $H^1(\Z_2,E)$ as exact annihilators in the
generic-fiber cup-product pairing. The latter group is the
unramified subgroup of $H^1(K,E)$. Multiplication by the ramified
quadratic character $\chi_D$ gives an injection
\[
 V\longrightarrow H^1(K,E)/H^1(\Z_2,E),\qquad
 s\longmapsto\chi_Ds,
\]
as restriction to inertia detects every nonzero $s$.
Consequently formal Kummer pairing with these classes maps $F/2F$
onto $V^*$. Norms pair to zero by restriction--corestriction.
Morgan's formula \cite[Lemma 16.1]{OggMorganParity} gives
$\#F/NA(L)_1=\#F[2]=2^r$; the last equality follows from Cartier
duality and rank-nullity for Frobenius minus one. The induced map
$F/NA(L)_1\longrightarrow V^*$ is therefore an isomorphism.

The reduction/norm snake sequence is
\[
 V\xrightarrow{\partial}F/NA(L)_1
 \longrightarrow A(K)/NA(L)
 \longrightarrow\widetilde A(\mathbb F_2)/2\widetilde A(\mathbb F_2)
 \longrightarrow0.
\]
If $P\in A(K)$ reduces to $t$, then $\partial t$ is represented
by $2P$. The point $P-v_t$ is formal and doubles to $2P$;
its Kummer cocycle is $-(\sigma v_t-v_t)$. Thus the preceding
perfect pairing identifies $\partial$ with $M_D$, including its
diagonal entries. The final quotient has order $2^r$, proving
the norm-index formula. The local isogeny measure calculation in
the proof of Proposition~\ref{prop-ogg-higher-dyadic-tamagawa} gives
$c_2(A^{(D)})=\#A(K)/NA(L)$ without any odd-order assumption;
that assumption was used only there to make the norm index one.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-remaining-ordinary-dyadic-factors}\ignorespaces
For both $D=-4$ and $D=-8$,
\[
 c_2(J_0(29)^{(D)})=4,\qquad c_2(J_0(41)^{(D)})=8.
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-remaining-ordinary-dyadic-factors:proof}\ignorespaces
All branch roots at these two levels lie in
$L_0=\Q_2(\sqrt5,\sqrt3)$. Put
$\beta^2+\beta-1=0$ and $\pi^2-2\pi-2=0$.
The four coordinates below refer to the integral basis
$(1,\beta,\pi,\beta\pi)$, and the valuation is normalized by
$v_\pi(\pi)=1$.
\[
\begin{array}{c|c|c}
i&F_{29}\text{ root approximation}&F_{41}\text{ root approximation}\\\hline
1&(0,3,0,2)&(0,4,0,0)\\
2&(0,7,0,2)&(3,0,2,0)\\
3&(1,1,2,2)&(3,5,2,2)\\
4&(2,4,0,0)&(4,4,0,0)\\
5&(5,5,2,2)&(6,3,0,2)\\
6&(6,4,0,0)&(6,7,0,2)\\
7& &(7,0,2,0)\\
8& &(7,1,2,2)
\end{array}
\]
Substitution into the displayed curve polynomials gives
$v_\pi(F_p)\geq9$ and $v_\pi(F_p')=4$ for every entry.
The residue disks modulo $\pi^5$ are distinct. Strong Hensel
lifting and the degrees six and eight therefore prove that these
are all branch roots.

Let $\sigma(\beta)=-1-\beta$, $\sigma(\pi)=\pi$,
$\tau(\beta)=\beta$ and $\tau(\pi)=2-\pi$.
Their root permutations are
\[
\begin{array}{c|c|c}
p&\sigma&\tau\\\hline
29&(1\ 5)(2\ 3)(4\ 6)&(1\ 2)(3\ 5)\\
41&(1\ 4)(3\ 5)(6\ 8)&(2\ 7)(3\ 8)(5\ 6).
\end{array}
\]
The same-reduction root pairs, in order, are
\[
\begin{array}{c|l}
29&\{4,6\},\ \{1,2\},\ \{3,5\},\\
41&\{1,4\},\ \{5,6\},\ \{2,7\},\ \{3,8\}.
\end{array}
\]
Each pair class equals a difference of two branch points with
the same smooth reduction. These $g$ independent classes exhaust
the connected two-torsion. The étale quotient is the even-parity
space on the $g+1$ pairs.

At 29 its invariant space has basis the sum of the second and
third pairs; use the even-subset lift $\{1,3\}$.
At 41 use the sums of the first and third pairs, and of the
second and fourth, with lifts $\{1,2\}$ and $\{3,5\}$.
The Weil pairing is intersection parity. Applying the two displayed
permutations to these lifts gives the square-class matrices
\[
 (q_{29}(t,s))=(1),\qquad
 (q_{41}(t,s))=\begin{pmatrix}15&1\\1&1\end{pmatrix}.
\]
The class 15 equals $-1$ in $\Q_2^*/\Q_2^{*2}$, and
$(-1,-4)_2=(-1,-8)_2=-1$. Thus the boundary ranks are zero
and one, while $r$ is one and two, respectively.
Lemma~\ref{lem-ogg-ordinary-dyadic-norm-matrix} gives the stated factors.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-remaining-ordinary-CM-quotients}\ignorespaces
The four additional even-CM Tamagawa products and analytic
quotients are as follows. In positive rank the last column uses
the subgroup $H'$ defined by the cusp-corrected generators of
Corollary~\ref{cor-ogg-higher-enlarged-heegner}.
\[
\begin{array}{c|r|r|r|r|r|c}
p&D&\operatorname{rank}&c_2&c_p&\#J(\OggQ)_{\rm tors}
   &\#\Sha_{\rm an}\text{ or }q_{H'}\\\hline
29&-4&2&4&7&1&1/16\\
29&-8&0&4&1&1&1\\
41&-4&3&8&10&2&1/64\\
41&-8&3&8&10&2&1
\end{array}
\]
Full Mordell--Weil indices are not determined by these subgroup
quotients.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-remaining-ordinary-CM-quotients:proof}\ignorespaces
Use the period formula, the old-prime component formula and the
torsion theorem already proved. The exact Gauss-cycle determinant
at $(29,-8)$ gives $L/\Omega=4$, hence analytic Tate--Shafarevich quotient one.
For the three positive-rank pairs, the determinant identity of
Lemma~\ref{lem-ogg-higher-special-value-determinant} gives original
Hecke-subgroup quotients $1/256,1/4096,1/64$. Here $u=2$
for $D=-4$ and $u=1$ for $D=-8$. The respective subgroup
enlargement indices are $4,8,8$, so multiplying the quotients by
their squares gives the last column. The identity
$\overline c=C-c$ holds for these even-discriminant Heegner points
as well, so the same cusp corrections descend and the same integral
change-of-basis matrices prove containment.
Independent analytic intervals
enclose each exact rational value. No arithmetic BSD equality or
subgroup saturation follows from this computation.
\end{proof}

\subsection{The nonordinary dyadic denominator}

The separate period and component group can be avoided when their
product is the required invariant.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-dyadic-period-tamagawa-product}\ignorespaces
Let $A/\OggQ$ have dimension $g$ and good reduction at two, let
$D=-4$ or $-8$, and put $B=A^{(D)}$ and
$n_D=[A(\Q_2):N A(\Q_2(\sqrt D))]$.
Suppose that the odd-prime N\'eron differential lattices agree
under the unramified twisting identification. Let $\Omega_A^-$
be the volume of the whole anti-real locus, equivalently the
covolume of $(1-c)H_1(A(\OggC),\OggZ)$ in the anti-real tangent space.
Then
\[
 \Omega(B)c_2(B)=n_D\,|D|^{-g/2}\Omega_A^-.
\]
This assertion does not require ordinary reduction.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-dyadic-period-tamagawa-product:proof}\ignorespaces
Write $\omega_B=V\omega_A/\sqrt D$ for N\'eron differential bases.
The odd-prime hypothesis gives $\det V=\pm2^v$ for an integer $v$.
Consequently $\Omega(B)=2^v|D|^{-g/2}\Omega_A^-$.

Put $K=\Q_2$, $L=K(\sqrt D)$ and $M=A(L)$, and consider the
sum-and-difference isogeny
\[
 \Psi:\operatorname{Res}_{L/K}A_L\longrightarrow A\times B,
 \qquad x\longmapsto(x+\sigma x,x-\sigma x).
\]
Writing $M^\pm$ for the invariant and anti-invariant groups,
the exact sequence on $K$-points gives
$\#\operatorname{coker}\Psi
 =n_D\#(M^-/2M^-)$.
For the compact $g$-dimensional $2$-adic Lie group $M^-$,
$\#(M^-/2M^-)=2^g\#M^-[2]$.
The kernel has order $\#M^-[2]$, hence the local isogeny
quotient is $2^g n_D$.

The Weil restriction has connected special fiber of order
$2^g\#\widetilde A(\mathbb F_2)$. Inertia acts by $-1$ on the
odd-adic Tate module of $B$, so its connected special fiber is
unipotent of dimension $g$ and has $2^g$ rational points.
Thus the connected finite-field factors cancel in the isogeny
measure formula. With an integral basis $(1,\theta)$ of
$\mathcal O_L$ satisfying $\theta-\sigma\theta=\sqrt D$,
the differential determinant of $\Psi$ is $2^g\det V$.
The same local quotient is therefore $2^{g+v}c_2(B)$.
It follows that $c_2(B)=n_D2^{-v}$, which cancels the unknown
factor in the real period.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-p59-formal-norms}\ignorespaces
For $A=J_0(59)$,
\[
 [A(\Q_2):N A(\Q_2(i))]=4,\qquad
 [A(\Q_2):N A(\Q_2(\sqrt{-2}))]=32.
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-p59-formal-norms:proof}\ignorespaces
Use the integral equation $v^2+(t^6+1)v=f(t)$ already displayed.
At the rational infinity with $v/t^6=0$, put $u=1/t$ and
$w=v/t^6$. The equation
\[
 w^2+(1+u^6)w=u^{12}f(1/u)
\]
uniquely defines $w\in u\Z_2[[u]]$. Put
$c(u)=(2w+1+u^6)^{-1}=\sum c_j u^j$.
The five differentials $u^{i-1}c(u)\,du$ have successive orders
$0,\ldots,4$. The Abel map from the fifth symmetric power is
therefore étale at five times this infinity. Elementary
symmetric coordinates defined by
$\prod_{a=1}^5(u-u_a)=u^5-z_1u^4-\cdots-z_5$
give an integral formal group.

Let $p_n=\sum_a u_a^n$. Newton's identities give
$p_n=nz_n+\sum_{j<n}z_jp_{n-j}$ for $n\leq5$, and
$p_n=\sum_{j=1}^5z_jp_{n-j}$ thereafter.
Its formal logarithm has components
\[
 \ell_i(z)=\sum_{n\geq i}\frac{c_{n-i}}n p_n(z),
 \qquad 1\leq i\leq5.
\]
The linear coefficient matrix is upper triangular with diagonal
one. Solving $\ell(F(X,Y))=\ell(X)+\ell(Y)$ determines the
integral group law exactly. Since $p_n$ has total degree at least
$\lceil n/5\rceil$, terms through $p_{25}$ determine its full
degree-five truncation.

Write $F_K(2^m)$ for formal points with coordinates in
$2^m\Z_2^5$. The map $[2]:F_K(4)\to F_K(8)$ is an
isomorphism: after division by eight its coordinate series is
$z+2G(z)$, so Hensel's lemma applies. Norms of rational formal
points are their doubles, giving $F_K(8)\subset N F_L(\mathfrak m_L)$.
The target quotient $F_K(2)/F_K(8)$ has order $4^5=1024$;
its law needs only total degree two modulo eight.

For $D=-4$ take $\pi=1+i$, so $\pi^2=2\pi-2$ and
$\bar\pi=2-\pi$. For $D=-8$ take $\pi=\sqrt{-2}$.
The 25 axes $\pi^k e_j$, $1\leq k,j\leq5$, generate
$F_L(\mathfrak m_L)/F_L(\mathfrak m_L^6)$ by its filtration.
Deeper points have zero norm modulo eight. The degree-five
axis laws therefore compute all norm generators exactly.
Encoding $(2a_1,\ldots,2a_5)$ by
$\sum_{j=1}^5a_j4^{j-1}$, their distinct values are
\[
\begin{array}{c|l}
-4&0,2,8,13,32,128,196,512,568,716,864\\
-8&0,10,12,32,136,192,520,608,640,652.
\end{array}
\]
Closure under the quadratic target law gives respectively 512
and 64 elements. Thus the formal norm indices are two and
sixteen. All coefficients are determined by the displayed
recurrences; the complete finite group arithmetic is recorded
by these recurrences.

The reduction boundary is zero. In the unramified quadratic
extension, with $\beta^2+\beta-1=0$, the branch polynomial
$4f+(t^6+1)^2$ has root approximations $4+7\beta$ and
$5+\beta$ modulo eight. Its values have valuations five and
six, and both derivative valuations are two. Strong Hensel
lifting gives two conjugate roots reducing to $\beta,\beta+1$.
The class of these two branch points minus the infinity fiber
is rational two-torsion. Its reduction is nonzero, since the
two distinct reduced $t$-coordinates cannot form a fiber of
the hyperelliptic map.

Direct counts over $\mathbb F_{2^n}$, $1\leq n\leq5$, are
$3,7,15,23,23$ and give $\#\widetilde A(\mathbb F_2)=58$.
Hence this class lifts the unique nonzero reduced two-torsion
point. Its double is zero, so the reduction/norm snake boundary
vanishes. The reduction quotient has order two, multiplying
the two formal indices by two as asserted.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-p59-CM-product-quotients}\ignorespaces
At $(p,D)=(59,-4)$ the analytic Tate--Shafarevich order is one.
At $(59,-8)$ the cusp-corrected Heegner subgroup $H'$ has
analytic BSD quotient one. Thus, with
$I'=[J_0(59)^{(-8)}(\OggQ)/{\rm tors}:H']$,
\[
 \#\Sha_{\rm an}(J_0(59)^{(-8)})=(I')^2.
\]
All 63 CM pairs therefore have exact central or Heegner-subgroup
leading-term quotients. The following local calculation also
separates the two remaining periods and dyadic Tamagawa factors.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-p59-CM-product-quotients:proof}\ignorespaces
The twist is unramified at every odd prime, so
Lemma~\ref{lem-ogg-dyadic-period-tamagawa-product} applies.
The exact Gauss-cycle determinant at $D=-4$ gives
$L/(|D|^{-5/2}\Omega_{59}^-)=4$; the level-prime factor and
torsion order are one. Division by the norm index four gives
the first assertion.

At $D=-8$, use $|\det U|=1/8$, $r_0=1/29$,
$\#J_0(59)(\mathbb R)[2]=32$, $u=1$, $c_{59}=29$ and
$n_D=32$ in the height determinant identity. The original
Hecke-subgroup quotient is $1/65536$. The cusp-corrected
subgroup has enlargement index 256, so its quotient is one.
The same cusp correction works for this even discriminant
because $\bar c=C-c$ and the cusp has odd order 29.
The calculation uses the exact twisted cycles and integral
Hecke maps. The index at \(D=-8\) remains in the formula
on p.~\pageref{sec:iiib-ogg-cm-orders}.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-dyadic-differential-lattice}\ignorespaces
Let $A/\Q_2$ have good reduction and dimension $g$. Write an
integral commutative formal group law at its origin as
\[
 F(X,Y)=X+Y+B(X,Y)+O((X,Y)^3),
\]
where $B$ is symmetric bilinear. Let $H_{ij}\in\mathbb F_2$
be the coefficient of $X_jY_j$ in $B_i$, and put
$r=\operatorname{rank}H$. If $C=A^{(D)}$ and
$\omega_C=V\phi^*\omega_A/\sqrt D$ are N\'eron differential
bases under the twisting isomorphism, then
\[
 v_2(\det V)=
 \begin{cases}0,&D=-4,\\g-r,&D=-8.\end{cases}
\]
In particular, the rank of the quadratic part of $[2]$,
rather than its stable Frobenius rank, gives the second formula. \end{lemma} \sourcecredit{The inputs are \citet[Section 7.6, Proposition 6, p.~198]{OggBLR}; \citet[Section 3.2, Proposition 1, p.~63]{OggBLR}; \citet[Section 3.2, Propositions 2(d) and 3, p.~64]{OggBLR}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-dyadic-differential-lattice:proof}\ignorespaces
Let $\mathcal W=\operatorname{Res}_{\mathcal O_L/\Z_2}
\mathcal A_{\mathcal O_L}$. It is a N\'eron model by
\cite[Section 7.6, Proposition 6, p.~198]{OggBLR}.
The anti-invariant embedding of $C$ extends from its N\'eron
model $\mathcal C$ to $\mathcal W$. On special fibers, the
norm-zero condition says that its projection to $\widetilde A$
lands in $\widetilde A[2]$. Since $\mathcal C_k^0$ is connected
and reduced, this map to a finite group scheme is constant at
the identity.

Choose an integral basis $(1,\pi)$ of $\mathcal O_L$, with
$\pi$ a uniformizer. In formal coordinates $z=a+\pi b$ on
$\mathcal W$, the preceding condition forces $a=2x$.
This is the first dilatation, justified scheme-theoretically
by \cite[Section 3.2, Proposition 1, p.~63]{OggBLR}.
Write $N_F(z)=F(z,\bar z)$. Its coefficients after substituting
$z=2x+\pi b$ are rational and integral, because conjugation
exchanges the arguments of a commutative law. Every homogeneous
term of degree at least three has $\pi$-valuation at least
three; being rational, its two-adic valuation is at least two.
The quadratic part is
\[
 4B(x,x)+2\operatorname{Tr}(\pi)B(x,b)
       +\operatorname N(\pi)B(b,b).
\]
Modulo two, $B(b,b)=H b^{[2]}$, where the superscript means
coordinatewise squaring.

For $D=-4$, take $\pi=1+i$. Then
\[
 N_F(2x+\pi b)/2\equiv b+H b^{[2]}\pmod2.
\]
The derivative in $b$ is the identity, so the divided norm
kernel is smooth near the identity. Its linear equation is
$2x+b=0$. Hence on its tangent space
\[
 dz=2\,dx+\pi\,db=-2i\,dx.
\]
Division by $\sqrt D=2i$ gives an integral basis.

For $D=-8$, take $\pi=\sqrt{-2}$. Now
$N_F(2x+\pi b)/2\equiv H b^{[2]}\pmod2$.
On the reduced special fiber of any smooth scheme mapping to
the kernel, these equations force $Hb=0$. After integral
unimodular input and output changes, the forced condition is
$b_1=\cdots=b_r=0$ modulo two. Dilate once more and put
\[
 b=(2c_1,\ldots,2c_r,c_{r+1},\ldots,c_g).
\]
The resulting norm divided by four is integral. Its derivative
in $x$ at the origin is invertible, so its kernel is smooth.
Its tangent equation is $dx=0$, giving
\[
 dz=\pi(2\,dc_1,\ldots,2\,dc_r,dc_{r+1},\ldots,dc_g).
\]
After division by $\sqrt D=2\pi$, the last $g-r$ directions
require multiplication by two to form an integral basis.

It remains to verify that these smooth charts give the
N\'eron lattice. Each dilatation is forced on $\mathcal C^0$
by its flatness and reduced special fiber. Conversely, the
smooth norm-kernel neighborhood maps to $\mathcal C$ by the
N\'eron mapping property. These are algebraic neighborhoods in the successive dilatations of the schematic closure of the norm kernel in the Weil restriction. The displayed divided equations generate the completed ideal of the strict transform near its identity: their quotient is smooth and hence flat, and the equations agree on the generic fiber. Faithful flatness of completion identifies the local strict-transform ideal. Smoothness at the origin is therefore smoothness on an algebraic neighborhood, to which the Néron mapping property applies. The two maps are inverse on the
generic fiber and therefore on their identity neighborhoods,
by flatness and separatedness. Thus their completed local
rings agree. The dilatation group and smoothness properties
used here are \cite[Section 3.2, Propositions 2(d) and 3,
p.~64]{OggBLR}. The tangent calculations consequently compute
the exact N\'eron determinant, proving both formulas.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-p59-separate-CM-data}\ignorespaces
The remaining level-59 periods and local factors are
\[
\begin{array}{c|c|r|r|r}
D&\Omega(J_0(59)^{(D)})&c_2&c_{59}&\operatorname{Tam}\\\hline
-4&\Omega_{59}^-/32&4&1&4\\
-8&\Omega_{59}^-/(16\sqrt2)&4&29&116.
\end{array}
\]
Their real periods are respectively
\[
 1.94343972995673132105009577182569509752
       \ \pm 3.70\cdot10^{-39},
\]
\[
 2.74843882375951484831056894975249648455
       \ \pm 6.92\cdot10^{-39}.
\]
Thus the individual N\'eron periods and Tamagawa products are
determined for all 63 CM pairs.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-p59-separate-CM-data:proof}\ignorespaces
The quadratic law obtained from the logarithm in
Proposition~\ref{prop-ogg-p59-formal-norms} gives
\[
 H=\begin{pmatrix}
 0&0&0&0&0\\1&0&0&1&0\\0&0&0&0&0\\
 0&1&0&0&1\\0&0&0&0&0
 \end{pmatrix}.
\]
Its rank is two. The differential corrections are therefore
$v=0,3$. With the already proved norm indices $4,32$,
the identity $c_2=n_D2^{-v}$ gives four in both cases.
Unramified comparison at every odd prime shows that the
global differential determinant is supported only at two.
Multiplying $|D|^{-5/2}\Omega_{59}^-$ by $2^v$ proves the
period formulas; the certified interval for $\Omega_{59}^-$
gives the displayed enclosures. The level-prime factors were
determined above.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-higher-CM-local-factors}\ignorespaces
Let $D$ belong to $\{-3,-7,-11,-19,-43,-67,-163\}$ and put
$n_p=\operatorname{num}((p-1)/12)$. For $J=J_0(p)^{(D)}$,
\[
 c_p(J)=\begin{cases}n_p,&(D/p)=1,\\\gcd(n_p,2),&(D/p)=-1,
 \end{cases}
 \qquad c_{|D|}(J)=\#J_0(p)(\mathbb{F}_{|D|})[2].
\]
All other finite Tamagawa factors are one. The products are given
in the following table.
\end{proposition} \sourcecredit{The inputs are \citet[Corollary 2.9, p.~977]{OggJRS}; \citet[Lemma 4.6.1, p.~67]{OggKS}.} \begin{center}\small \begin{tabular}{r|rrrrrrr}
$p\backslash D$ & -3 & -7 & -11 & -19 & -43 & -67 & -163\\\hline
23 & 1 & 44 & 44 & 44 & 44 & 44 & 1\\
29 & 1 & 28 & 1 & 4 & 1 & 28 & 1\\
31 & 20 & 1 & 20 & 1 & 20 & 16 & 1\\
41 & 4 & 4 & 4 & 4 & 80 & 4 & 80\\
47 & 1 & 1 & 368 & 368 & 368 & 368 & 368\\
59 & 1 & 1 & 928 & 1 & 928 & 928 & 16\\
71 & 1 & 2240 & 2240 & 1 & 1 & 2240 & 2240\\
\end{tabular}
\end{center}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-higher-CM-local-factors:proof}\ignorespaces
The geometric component group at $p$ is cyclic of order $n_p$
\cite[Corollary 2.9, p.~977]{OggJRS}. Its generator in the preceding
calculation is formed from rational components, so Frobenius
acts trivially. The unramified quadratic twist acts by inversion,
giving the first formula. At a new odd ramified prime, the twist
has totally unipotent reduction and component group killed by two.
Its rational components are therefore identified with the
rational two-torsion of the original good reduction
\cite[Lemma 4.6.1, p.~67]{OggKS}.

For completeness, suppose the irreducible factors of $F_p$
modulo $q=|D|$ have degrees $n_1,\ldots,n_r$.
The two-torsion is the even-subset permutation module of the
$2g+2$ branch points, modulo the full set. Its invariant dimension is
\[
 \begin{cases}
 r-2,&\text{some }n_i\text{ is odd},\\
 r-1,&\text{all }n_i\text{ are even and }g\text{ is even},\\
 r,&\text{all }n_i\text{ are even and }g\text{ is odd}.
 \end{cases}
\]
In the last case there is an additional class obtained by alternating
on every even cycle; its cardinality is even precisely when $g$ is
odd. Factoring the seven branch polynomials over the seven finite
fields and applying this formula gives all 49 entries. Enumerating the even subsets fixed up to complement by permutations of these cycle lengths gives a second calculation of their orders.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-higher-special-value-determinant}\ignorespaces
Let $U$ express the coefficient functions $a_n$, $1\le n\le g$,
in the basis $1,a_2,\ldots,a_2^{g-1}$ of the product of coefficient
fields. For an odd negative fundamental $D$ prime to $p$, put
\[
 e_D=\sum_{a\bmod |D|}\chi_D(a)\{a/|D|,\infty\},\qquad
 V_D=(e_D,T_2e_D,\ldots,T_2^{g-1}e_D).
\]
Using integral homology coordinates, solve $V_D=H_-R_D$ over $\OggQ$.
Then
\[
 \frac{|L(J_0(p)^{(D)},1)|}{\Omega(J_0(p)^{(D)})}
       =|\det U\det R_D|.
\]
For the base Jacobian the same formula holds with
$e_0=\{0,\infty\}$ and $H_+$; the resulting ratio is $1/n_p$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-higher-special-value-determinant:proof}\ignorespaces
The twisted cycle is absolute and integral: its finite cusps all
represent the cusp zero, and the character sum is zero. Its
conjugation sign is negative. The Fourier expansion and the
primitive Gauss sum give
\[
 \int_{e_D}2\pi i f_\sigma(z)\,dz
       =-\sqrt D\,L(f_\sigma\otimes\chi_D,1).
\]
Let $W$ be the matrix of the first $g$ eigenform coefficients and
let $\alpha_\sigma=a_2(f_\sigma)$. Then
$W=U(\alpha_\sigma^j)_{0\le j<g,\sigma}$. The N\'eron Fourier
basis is unimodular, so
\[
 |\det B|\sqrt{\operatorname{disc}(A_p)}=|\det U|^{-1}.
\]
Taking determinants of the periods on $V_D$ now gives the claimed
identity; the factor $|D|^{g/2}$ cancels the minimal-period scale.
The matrix $R_D$ is allowed to be rational: an anti-invariant
integral cycle need not belong to the minus trace lattice.
For $e_0$, use its rational cuspidal projection; the integral of
$2\pi i f_\sigma dz$ is $-L(f_\sigma,1)$, and the same
argument applies. Exact cycle
arithmetic gives the final base ratio.
\end{proof}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-higher-odd-CM-quotients}\ignorespaces
Among the 49 odd-discriminant CM pairs, 25 have rank zero.
Their analytic Tate--Shafarevich orders are one except for
\[
\begin{array}{c|c}
(p,D)&\#\Sha_{\rm an}(J_0(p)^{(D)})\\\hline
(23,-163),(29,-163),(71,-19),(71,-43)&81\\
(59,-19)&49.
\end{array}
\]
These are exact rational leading-term quotients.
For each of the 24 split pairs, let $I_{p,D}$ be the index of the
subgroup generated by $Q,T_2Q,\ldots,T_2^{g-1}Q$ in the full
Mordell--Weil group modulo torsion. Then
\[
 \#\Sha_{\rm an}(J_0(p)^{(D)})=q_{p,D}I_{p,D}^2,
\]
where $q_{p,D}=1/16$ at levels $23,29,31$, except that
$q_{31,-3}=1/1296$; at levels $41,47,59,71$ the respective values
are $1/64,1/256,1/65536,1/4096$. \end{theorem} \sourcecredit{The inputs are \citet[Section 3.8, p.~53]{OggKS}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-higher-odd-CM-quotients:proof}\ignorespaces
In rank zero, multiply the exact central ratio of
Lemma~\ref{lem-ogg-higher-special-value-determinant} by the square of
the torsion order and divide by the Tamagawa product. This gives
the displayed values without numerical rational recognition.

For positive rank, use the N\'eron--Tate height normalization of
\cite[Section 3.8, p.~53]{OggKS}, namely twice the canonical theta
height. Put $u=\#\mathcal O_K^\times/2$ and
$r_0=L(J_0(p),1)/\Omega_p^+$. The component formula is
\[
 h_\sigma(Q)=
 \frac{u^2\sqrt{|D|}\,L(f_\sigma,1)
 L'(f_\sigma\otimes\chi_D,1)}{4\pi^2\|f_\sigma\|^2}.
\]
Substitute this into
$R_{\rm Hecke}=\operatorname{disc}(A_p)\prod_\sigma h_\sigma(Q)$
and use the volume identities above. Every transcendental factor
cancels, leaving
\[
 q_{p,D}=
 \frac{(\det U)^2\,\#J_0(p)^{(D)}(\OggQ)_{\rm tors}^2}
 {2^g u^{2g}r_0\,\operatorname{Tam}(J_0(p)^{(D)})}.
\]
For the seven levels, $|\det U|$ is respectively
$1,1,1,1/2,1,1/8,1$, and $r_0=1/n_p$.
These exact numbers give the stated quotients. Finally, the
full regulator is $R_{\rm Hecke}/I_{p,D}^2$.
The central ratio and all subgroup denominators here are computed over the rationals.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-higher-enlarged-heegner}\ignorespaces
For every odd split CM pair there is an explicit full-rank subgroup
$H'$ whose analytic BSD quotient is one, except at $(p,D)=(31,-3)$,
where it is $1/81$. Consequently, if
$I'=[J_0(p)^{(D)}(\OggQ)/{\rm tors}:H']$, then
\[
 \#\Sha_{\rm an}(J_0(p)^{(D)})=
 \begin{cases}(I')^2/81,&(p,D)=(31,-3),\\
 (I')^2,&\text{the other 23 odd split pairs}.
 \end{cases}
\]
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-higher-enlarged-heegner:proof}\ignorespaces
Write $c=[P-\infty]$ and $C=[0-\infty]$. The integral homology
coordinates of the cusp path show that $C$ has exact order $n_p$.
Since the CM field has class number one, $\bar P=w_pP$, whence
$\bar c=C-c$ and $Q=2c-C$. When $p\ne41$, the number $n_p$ is odd;
therefore
\[
 z=c-\frac{n_p+1}{2}C,\qquad \bar z=-z,\qquad 2z=Q.
\]
Thus $z$ descends to a rational point on the twist. Take
$H'=\langle T_1z,\ldots,T_gz\rangle$. Relative to the old basis
$Q,T_2Q,\ldots,T_2^{g-1}Q$, its basis matrix is $U/2$.
Its inverse is integral in every case, so the old subgroup is
contained in $H'$, with index $2^g/|\det U|$.

At level 41 the cusp has even order. Instead take
\[
 Q,\qquad (T_2-3)c=\frac{(T_2-3)Q}{2},\qquad
 T_3c-2C=\frac{T_3Q}{2}.
\]
The cusp correspondences give $T_2C=3C$ and $T_3C=4C$, so these
three points are exactly anti-invariant. Their basis matrix is
\[
 \begin{pmatrix}1&0&0\\-3/2&1/2&0\\3/4&-1/2&-1/4\end{pmatrix}.
\]
It has integral inverse and determinant $-1/8$, giving index eight.
In every case the new regulator is the old regulator divided by
the square of the displayed index. Substitution in the preceding
theorem gives the asserted quotients. The same divisions give
rigorous twenty-digit regulators for these enlarged subgroups.
\end{proof}

\phantomsection\label{sec:iiib-ogg-cm-orders}
\paragraph{What the index measures.}
For each of the \(63\) CM pairs take
\(J=J_0(p)^{(D)}\). On the leading coefficient theorem
\cite[Theorem~1.1]{IIIBStrongAV} in the normalization of
p.~\pageref{sec:iiib-ogg-jacobian-orders}, the \(35\)
rank-zero cases have the following full group orders.
\[
 \begin{array}{c|l}
 \#\OggSha(J/\OggQ)& (p,D)\\ \hline
 81 &(23,-163),\ (29,-163),\ (71,-19),\ (71,-43)\\
 49 &(59,-19)\\
  9 &(47,-8)\\
  1 &\text{the other \(29\) rank-zero pairs}.
 \end{array}
\]
Indeed the empty determinant is one. Theorem~\ref{thm-ogg-higher-odd-CM-quotients}
accounts for \(25\) rows. For the other ten, combine the eight
rows of Corollary~\ref{cor-ogg-higher-even-CM-quotients} with
\((29,-8)\) and \((59,-4)\) from
Corollaries~\ref{cor-ogg-remaining-ordinary-CM-quotients}
and~\ref{cor-ogg-p59-CM-product-quotients}.
An order of \(81\) alone does not determine the elementary
divisors.

On the \(28\) positive-rank rows let
\(I'=[J(\OggQ)/{\rm tors}:H']\), using the enlarged
subgroup in each case. The two changes of basis under the
principal polarization multiply the regulator by \((I')^2\).
Consequently
\[
 \#\OggSha(J/\OggQ)=q_{H'}(I')^2
  =\begin{cases}
     (I'/9)^2 &(p,D)=(31,-3),\\
     (I'/4)^2 &(p,D)=(29,-4),\\
     (I'/8)^2 &(p,D)=(41,-4),\\
     (I')^2 &\text{in the other \(25\) cases}.
    \end{cases}
\]
For the odd discriminants use
Corollary~\ref{cor-ogg-higher-enlarged-heegner}. For the
even ones the enlarged quotients are \(1/16,1/64,1\)
at \((29,-4),(41,-4),(41,-8)\), and \(1\) at \((59,-8)\).
In particular the latter uses both the differential scale
and \(c_2=4\) of Corollary~\ref{cor-ogg-p59-separate-CM-data}.
A rational number whose square is an integer is integral.
Thus the respective indices in the first three rows must be
divisible by \(9,4,8\). The exact indices remain to be found.
 
\subsection{Polarizations at level 71}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-p71-optimal-factors}\ignorespaces
On the integral cohomology lattice of $J_0(71)$ the saturated kernels of $P_A(T_2)$ and $P_B(T_2)$, for $P_A=x^3-5x+3$ and $P_B=x^3+x^2-4x-3$, have rank six. Their sum has quotient $(\OggZ/9\OggZ)^2$. Each restriction of the canonical alternating form has elementary divisors $(1,1,9)$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~3.2]{OggPasolPopa}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-p71-optimal-factors:proof}\ignorespaces
Let $L$ be the integral modular symbol basis used above. Evaluate its columns on $\{-1/a,0\}$ for $a\bmod71$, with $a=0$ the path from infinity. This gives a $71\times12$ matrix $E$. Let $D_{a,a-1}=1$ and $D_{a,a+1}=-1$ cyclically, the other entries zero. The weight-two period pairing of Pa\c{s}ol and Popa gives the integral cup product $-E^tDE/6$ with a compatible orientation \cite[Theorem~3.2]{OggPasolPopa}. Compute $T$ from $LT=T_2L$, and each saturated kernel $K_i=\ker_{\OggZ}P_i(T)$. The characteristic polynomial is $P_A^2P_B^2$. The cup product has determinant one, $T$ is self-adjoint for it, and the Smith form of $[K_A\ K_B]$ has ten diagonal units and two nines. Each $K_i^t(-E^tDE/6)K_i$ has four units and two nines. This calculates the integral restriction forms and the gluing quotient.
\end{proof}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p71-principal}\ignorespaces
Each of the two optimal cubic Hecke factors at level 71 has a rational principal polarization. Multiplication by the totally positive unit $2-T_2$ represents the other class. Each factor has exactly two geometric isomorphism classes of principal polarizations, and both are defined over $\OggQ$. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~6.2]{OggRibetTwists}; \citet[Theorem~2.10(i)--(iii)]{OggGGR}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p71-principal:proof}\ignorespaces
For a factor define $H_i=\ker_\OggZ P_i(T^t)$, the primitive homology lattice of the dual subvariety. The quotient homology map is $K_i^t$, and the restriction of this map to $H_i$ induces the positive isogeny $\lambda_i$ from the dual to the quotient. Write $t_i$ for the induced endomorphism, computed as the transpose of the solution of $K_i t_i^t=T K_i$. In each case the rational matrix
\[
 (6-t_i-t_i^2)^{-1} K_i^t H_i
\]
is integral and unimodular. These assertions can be checked by solving the stated integral kernels and multiplying $6\times6$ matrices. The norm of $2-t_i$ is $P_i(2)=1$. Root isolation for the cubic factors puts all their roots strictly between $-3$ and $2$. Hence $6-t_i-t_i^2=(2-t_i)(3+t_i)$ and $2-t_i$ are both totally positive. Division of the induced positive isogeny by a commuting self-adjoint totally positive endomorphism preserves positivity. This quotient is an actual algebraic map over $\OggQ$: clear denominators by $n$, observe on the integral homology matrix that the resulting map kills geometric $n$-torsion, and factor it through $[n]$. Its inverse is integral by the same argument. It is therefore a principal polarization on the dual and yields one on the optimal quotient by inversion. The geometric endomorphism algebra of each factor equals its rational Hecke field $K$ by Ribet's squarefree-level theorem \cite[Theorem~6.2]{OggRibetTwists}. Rosati fixes that field, since $T_2$ is self-adjoint, and the integral endomorphism ring is its full ring of integers: the order generated by $T_2$ already has prime discriminant 257. Relative to one rational principal polarization all others correspond to totally positive units, modulo squares under geometric isomorphism, by the classification of polarizations for abelian varieties of $\mathrm{GL}_2$-type \cite[Theorem~2.10(i)--(iii)]{OggGGR}. Dirichlet's unit theorem gives eight classes of units modulo squares. The signatures of $-1$ and of the mixed-sign unit $1-T_2$ in $K_A$, respectively $2+T_2$ in $K_B$, are independent. These are units because $P_A(1)=-1$, $P_B(-2)=1$. Thus at most two squareclasses are totally positive. In either polynomial, zero is a simple root modulo three. Hensel lifting gives an embedding in $\Q_3$ with $T_2\equiv0\pmod3$. There $2-T_2\equiv2$ is a nonsquare unit. This proves inequivalence and exhausts the two classes.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-p71-four-geometric-curves}\ignorespaces
For either level-71 optimal factor there are exactly two geometric isomorphism classes of smooth genus-three curves with that unpolarized Jacobian. The two factors give four distinct curve classes. Each class has a model over $\OggQ$ whose principally polarized Jacobian becomes isomorphic to the specified rational polarized factor after at most a quadratic twist.
\end{corollary} \sourcecredit{The inputs are \citet[Section~1.1, Theorem~1.1.1]{OggLRZ}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-p71-four-geometric-curves:proof}\ignorespaces
Ribet's squarefree-level theorem also gives geometric simplicity of both factors and makes them geometrically non-isogenous. Hence each displayed principal polarization is indecomposable. By the genus-three Jacobian theorem of Hoyt and Oort--Ueno an indecomposable principally polarized abelian threefold over an algebraically closed field of characteristic zero is the Jacobian of a smooth curve. Torelli identifies its curve isomorphism class. Counting the two principal polarizations from Theorem~\ref{thm-ogg-p71-principal} proves the geometric assertions. The rational descent statement is Serre's refinement of Torelli, as stated by Lachaud, Ritzenthaler and Zykin \cite[Section~1.1, Theorem~1.1.1]{OggLRZ}. The resulting quadratic character must be determined to identify a particular rational plane model with a polarized modular factor.
\end{proof}
\section{Integral models of the four level-71 Jacobians}\label{sec-ogg-p71-curves}
Write $J=J_0(71)$ and $\mathcal D_1=\{-3,-4,-7,-8,-11,-19,-43,-67,-163\}$. For the optimal quotient $\pi_f:J\longrightarrow A_f$, let $\iota_f:A_f^\vee\longrightarrow J$ be its dual under the canonical principal polarization of $J$, and put $\lambda_f=\pi_f\iota_f$. With $t_f$ the induced $T_2$ action, the principal isomorphism constructed in Theorem~\ref{thm-ogg-p71-principal} is $u_f=(6-t_f-t_f^2)^{-1}\lambda_f$.
For both cubic quotients Stein gives modular degree and congruence
modulus nine \cite[rows for level~71]{OggSteinDegrees}. Thus
$\#\ker\lambda_f=9^2$ by \cite[Proposition~1]{OggKohelStein}.
Embed the common cubic coefficient field in $\OggQ_3$ as in
Lario and Schoof \cite[Table~2 and Theorem~2.2, pp.~305--306]{OggLarioSchoof}.
The two eigencharacters take $X$ to $0$ and $9$ in their local
presentation $X^2=9X$. On the product of the two Hecke images
the difference of these characters modulo nine kills the image
of the full Hecke ring and sends $(1,0)$ to $1$. Thus the
congruence module maps onto $\OggZ/9\OggZ$.
Since $3\nmid71$, the modular and congruence exponents have the
same three-part \cite[Definitions~3.2 and~3.4, Theorem~3.6(b)]{OggARS}.
The largest elementary divisor is thus divisible by nine and
the product of all three is nine, giving type $(1,1,9)$. We use the integral realization in Proposition~\ref{prop-ogg-p71-optimal-factors} to recover the separate N\'eron covolumes and to construct the curves for every principal polarization.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-p71-integral-factor-data}\ignorespaces
Both coefficient orders are maximal of discriminant $257$, and
both optimal Manin constants equal one. The induced polarization
$A_f^\vee\to A_f$ has geometric kernel $(\OggZ/9\OggZ)^2$ and
type $(1,1,9)$.
The isogeny $J\to A\times B$ has degree $81$, and
\[
 c_{71}(A)=5,\qquad c_{71}(B)=7.
\]
The whole real and minus trace-lattice volumes are
\[
\begin{array}{c|cc}
 &\Omega_f^+&\Omega_f^-\\\hline
 A&2.5606400438133580261&23.437870103325194581\\
 B&4.9554476962025609444&6.6645036723640675212.
\end{array}
\]
Each displayed value has a rigorous interval determining all
twenty significant figures.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition 3.1.5 in the author version, Proposition 3.5 in the published version]{OggKS}; \citet[Section 3.1, Proposition 1]{OggKohelStein}; \citet[Definition 3.4, p.~19, and Section 7, p.~36]{OggEmerton}; \citet[Theorem 6.1]{OggConradStein}; \citet[Section 3.3]{OggKohelStein}; \citet[Section 4.1]{OggKohelStein}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-p71-integral-factor-data:proof}\ignorespaces
The two polynomials have squarefree discriminant $257$. Thus
$\OggZ[a_2]$ is already the maximal order and so is the full
coefficient order. Since $71$ is squarefree and the maximal endomorphism order has odd conductor one,
\cite[Proposition 3.1.5 in the author version, Proposition 3.5 in the published version]{OggKS} gives $c_f=1$.

Let $T$ be $T_2$ on integral cohomology and put
$K_f=\ker_{\OggZ}P_f(T)$ and $H_f=\ker_{\OggZ}P_f(T^t)$, writing
their primitive bases as column matrices. Integer restriction
pairings give
\[
 \operatorname{Smith}(K_f^tH_f)=(1,1,1,1,9,9),
 \quad [H^1(J,\OggZ):K_A+K_B]=81.
\]
The restriction-pairing interpretation of the polarization kernel
is \cite[Section 3.1, Proposition 1]{OggKohelStein}. The second
identity gives the degree of the product quotient.

For the local component calculation, the supersingular invariants
in characteristic $71$ are $0,17,24,40,41,48,66$. Their diagonal
monodromy weights are $3,1,2,1,1,1,1$. These are
$\#\operatorname{Aut}(E)/2$, with the normalization of
\cite[Definition 3.4, p.~19, and Section 7, p.~36]{OggEmerton}.
On the degree-zero lattice, the two primitive $T_2$ kernels have
Gram matrices
\[
 G_A=\begin{pmatrix}2&-1&-1\\-1&4&0\\-1&0&7\end{pmatrix},
 \qquad
 G_B=\begin{pmatrix}2&1&0\\1&7&-1\\0&-1&5\end{pmatrix}.
\]
Their determinants are $45,63$. To reproduce the indices, make the seven-by-seven $T_2$ matrix by evaluating the classical $\Phi_2(j,X)$ on the seven listed $j$ and counting root multiplicities. If $Z$ has columns $e_j-e_7$ for $1\le j\le6$ and $W$ is the indicated diagonal of weights, set $G=Z^tWZ$ and $T=(T_2Z)_{1\le i\le6}$. For each primitive integer kernel $K=\ker P_f(T)$ the index of the lattice generated by the columns of $K^tG$ is $5$, respectively $7$, and $\det K^tGK$ is $45$, respectively $63$. Their ratios are both nine. The component-group formula
\cite[Theorem 6.1]{OggConradStein} now gives orders $5,7$.
Both factors have Fricke eigenvalue $-1$, so Frobenius acts
trivially on their component groups
\cite[Section 3.3]{OggKohelStein}; the geometric orders are therefore
the rational Tamagawa numbers. These agree with the level-$71$
entries of \cite[Section 4.1]{OggKohelStein}.

For the periods, let $\Pi_J$ be the N\'eron period matrix of
Proposition~\ref{prop-ogg-higher-integral-periods}, and let $S$ act on
integral cohomology. Primitivity makes $Q_f=K_f^t$ surjective.
Choose an integral right inverse $C_f$ and let $W_f$ be a basis
of the saturated $f$-part in the integral N\'eron differential
lattice. The Manin-constant assertion gives
\[
 \Pi_f=W_f^t\Pi_J C_f,\qquad S_f=Q_fS^tC_f.
\]
The first expression is independent of the right inverse because
$W_f^t\Pi_J$ vanishes on $\ker Q_f$. The second is the integral
conjugation involution on the quotient homology. The actual image
lattices $(1\pm S_f)\OggZ^6$, without saturation, give the two whole
trace volumes. They satisfy
\[
 \Omega_f^+\Omega_f^-=8\mathcal V_f,
\]
where $\mathcal V_f$ is the complex covolume. In particular both
real loci are connected. Fourier and integral-symbol actions
also give $R_2\Pi_J=\Pi_JT^t$ entrywise.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-p71-factor-cm-data}\ignorespaces
For both factors and every $D\in\mathcal D_1$, the rational
torsion of $A_f^{(D)}$ and its dual is trivial, and
\[
 \Omega(A_f^{(D)})=|D|^{-3/2}\Omega_f^-.
\]
The Tamagawa products are $40$ for $A$ and $56$ for $B$ when
$D=-7,-11,-67,-163$, and one for the other five discriminants.
In those five rank-zero cases the exact analytic
Tate--Shafarevich quotients are one, except
\[
 \#\Sha_{\rm an}(A^{(-43)})=
 \#\Sha_{\rm an}(B^{(-19)})=81.
\]
\end{proposition} \sourcecredit{The inputs are \citet[Lemma 4.6.1]{OggKS}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-p71-factor-cm-data:proof}\ignorespaces
At an odd prime $q\mid D$, the factor is good before twisting,
and the twist component number is $\#A_f(\mathbb F_q)[2]$
by \cite[Lemma 4.6.1]{OggKS}. Both coefficient orders have residue
field $\mathbb F_8$ at two. Their two-torsion spaces therefore
have dimension two over $\mathbb F_8$. The product isogeny has
odd degree, so
$J[2]\simeq A[2]\oplus B[2]$ as Galois modules.
At $q=3,19,43$, the two degree-seven branch factors are irreducible;
the even-subset description gives $J(\mathbb F_q)[2]=0$.
At $q=7,11,67,163$, their degrees together are
$1,1,2,2,2,2,2,2$, giving $\#J(\mathbb F_q)[2]=64$.
At all four primes, both $a_q$ vanish modulo two. Each
two-dimensional $\mathbb F_8$ Frobenius module then has
characteristic polynomial $(X-1)^2$, hence a nonzero fixed vector.
The product order $64$ forces the two fixed spaces to have
dimension exactly one, giving component number eight for each.

At two, both factors are ordinary, with reduction orders $15,21$.
The odd-order norm argument of
Proposition~\ref{prop-ogg-higher-dyadic-tamagawa} applies: the induced
polarization has odd degree, which suffices for perfect
two-primary duality. Thus both even twists have $c_2=1$ and the
ordinary differential scale $|D|^{-3/2}$. At $71$ a split twist
retains $5,7$, while an inert twist acts by inversion on these
odd component groups and gives one. All other local factors are
one. The period formula at odd $D$ follows from the same
minimal-differential theorem used for the full Jacobian.

For each twist, the gcd of its group orders at two or three good
odd primes is one. This excludes all rational torsion for both
the factor and its dual, which have the same good Euler factors.

It remains to identify the central values exactly. For $A$ use
Fourier indices $1,2,3$, and for $B$ use $1,2,4$. In both cases
the corresponding N\'eron coefficient matrix $N_f$ has determinant
one, and the eigen-coefficient matrix in the power basis
$1,a_2,a_2^2$ has determinant $\pm1$. Let $e_D$ be the quadratic
Gauss cycle and let $H_f^-$ be the actual minus trace basis.
Rational coordinates $R_{f,D}$ are defined by
\[
 Q_f(e_D,T_2e_D,T_2^2e_D)=H_f^-R_{f,D}.
\]
The Gauss integral and the two coefficient determinants give
\[
 \frac{L(A_f^{(D)},1)}{\Omega(A_f^{(D)})}
      =|\det R_{f,D}|.
\]
These determinants are one in eight rank-zero factor cases
and $81$ in the two cases displayed above. The
same computation on the positive base trace lattice gives
$L(A,1)/\Omega_A^+=1/5$ and $L(B,1)/\Omega_B^+=1/7$.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-p71-paired-regulator}\ignorespaces
For a split $D\in\mathcal D_1$, write $z=c-18C$ as in
Corollary~\ref{cor-ogg-higher-enlarged-heegner}, so $2z=Q$.
Put $\beta_A=-P_B(T_2)$ and $\beta_B=P_A(T_2)$.
The points
\[
 P_i=\pi_f(T_2^iz),\qquad
 R_i=\iota_f^{-1}(\beta_f T_2^iz),\qquad 0\le i\le2,
\]
generate full-rank rational subgroups $L_f\subset A_f^{(D)}(\OggQ)$
and $M_f\subset (A_f^{(D)})^\vee(\OggQ)$. Their regulator for the
canonical pairing between a variety and its dual is
\[
 \mathcal R_f=
 \frac{9\cdot257}{64}\prod_{\sigma\mid f}h_\sigma(Q).
\]
Its exact analytic BSD quotient is one. Consequently
\[
 \#\Sha_{\rm an}(A_f^{(D)})=
 [A_f^{(D)}(\OggQ):L_f]\,
 [(A_f^{(D)})^\vee(\OggQ):M_f].
\]
Theorem~\ref{thm-ogg-p71-principal} identifies these two indices; their
common value is not determined by this formula. \end{lemma} \sourcecredit{The inputs are \citet[Theorem 3.2(a)--(b)]{OggPasolPopa}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-p71-paired-regulator:proof}\ignorespaces
The image of $\beta_f$ is contained in $\iota_f(A_f^\vee)$:
it is connected and the complementary polynomial vanishes on
the other simple factor. Thus the displayed dual points are
rational. In either coefficient field, $\beta_f$ acts as
$6-a_2-a_2^2$. All three roots of $P_f$ lie between $-3$ and $2$,
so these eigenvalues are positive, and their product is nine.
Functoriality of the canonical pairing gives
\[
 \langle P_i,R_j\rangle
  =\frac14\sum_{\sigma\mid f}
      \beta_f(a_{2,\sigma})a_{2,\sigma}^{i+j}h_\sigma(Q).
\]
The Vandermonde determinant has square $257$, proving the
regulator formula and independence. The known rank three makes
both subgroup indices finite.

The polarization factor in the volume identity must also be
retained. If $E$ is the integral path-evaluation matrix, and
$D_{a,b}=1$ for $b=a-1$ and $-1$ for $b=a+1$ modulo $71$, then
the polarized Haberland formula
\cite[Theorem 3.2(a)--(b)]{OggPasolPopa} gives the integral cup form
\[
 F_J=-\tfrac16E^tDE,\qquad F_f=K_f^tF_JK_f.
\]
The first is unimodular and $|\operatorname{Pf}(F_f)|=9$.
For the period matrix $Z=\Pi_f$, put
$G=(i/2)ZF_f\overline Z^{,t}$. The identity $ZF_fZ^t=0$ and
the determinant of the block matrix with rows $Z,\overline Z$
give $\det G=9\mathcal V_f$. Orthogonality of normalized
eigenforms and the coefficient determinants above give
\[
 \frac{(2\pi)^6}{257}\prod_{\sigma\mid f}\|f_\sigma\|^2
       =9\mathcal V_f.
\]
Substituting the Gross--Zagier component heights into
$\mathcal R_f$, and using $u=1$ in all four split fields, yields
\[
 \mathcal R_f=
 \frac{|D|^{3/2}L(A_f,1)L^{(3)}(A_f^{(D)},1)/3!}
      {64\mathcal V_f}.
\]
Since $\Omega_f^+\Omega_f^-=8\mathcal V_f$, the subgroup
quotient is $8/(r_f\operatorname{Tam})$, where
$r_f=L(A_f,1)/\Omega_f^+$. It is therefore one for both factors.
Replacing the two subgroup bases by full bases divides the paired
regulator by the product of the two indices. No equality with
the arithmetic Tate--Shafarevich group follows from this step.
\end{proof}

The index equality has the following direct verification. On $J$ use $\beta_{A,J}=-P_B(T_2)$ and
$\beta_{B,J}=P_A(T_2)$. Their restrictions to the corresponding
quotients are both $6-t_f-t_f^2$. For the points of
Lemma~\ref{lem-ogg-p71-paired-regulator}, functoriality gives
\[
 \lambda_f(R_i)=\pi_f\iota_f(R_i)
 =\pi_f\beta_{f,J}T_2^iz
 =(6-t_f-t_f^2)P_i.
\]
Consequently $u_f(R_i)=P_i$ as an exact point identity. The two
subgroup indices are equal, and the preceding paired quotient
becomes $I_{f,D}^2$. Moreover the paired Gram matrix is the
canonical Gram matrix on $A_f^{(D)}$ for the principal
polarization $u_f^{-1}$.

\phantomsection\label{sec:iiib-ogg-paired-orders}
\paragraph{The two factors separately.}
Apply \cite[Theorem~1.1]{IIIBStrongAV} to each cubic
factor, with the two lattices just identified. For the ten
rank-zero twists in Proposition~\ref{prop-ogg-p71-factor-cm-data}
the torsion orders on both sides are one. Thus the group
orders are \(81\) for \(A^{(-43)}\) and \(B^{(-19)}\),
and one for the other eight. One obtains these two orders
from the individual Gauss determinants. The order on the
six-dimensional Jacobian alone would not assign them to
their factors.

For the four split discriminants \(-7,-11,-67,-163\)
and either factor, the determinant of the pairing on
\(L_f\times M_f\) is the full regulator multiplied by
the \emph{product} of the two indices. Hence
Lemma~\ref{lem-ogg-p71-paired-regulator} and the identity
\(u_f(R_i)=P_i\) give
\[
  \#\OggSha(A_f^{(D)}/\OggQ)
     =[A_f^{(D)}(\OggQ):L_f]\,
       [(A_f^{(D)})^\vee(\OggQ):M_f]
     =I_{f,D}^2 .
\]
The common index for one factor need not be known to obtain
this identity. Its value requires a saturation calculation.

\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$D$&$\Omega(A^{(D)})$&$\Omega(B^{(D)})$&$r$&$\operatorname{Tam}_A,\operatorname{Tam}_B$\\\midrule
-3&4.5106202044620943076&1.2825843297515479511&0&1,1\\
-4&2.9297337629156493227&0.83306295904550844014&0&1,1\\
-7&1.2655260317231470386&0.35984937405616347635&3&40,56\\
-8&1.0358173054144182738&0.29453223374820506915&0&1,1\\
-11&0.64243488444477700230&0.18267486029072122186&3&40,56\\
-19&0.28300085105880257045&0.080470631625181919954&0&1,1\\
-43&0.083121899590660218230&0.023635518186323577595&0&1,1\\
-67&0.042737187573410404733&0.012152219560645877085&3&40,56\\
-163&0.011262550112815818486&0.0032024798437805360409&3&40,56\\
\bottomrule
\end{tabular}
\end{center}
The paired regulators for the two rank-three subgroups are
\begin{center}\small
\begin{tabular}{rrr}
\toprule
$D$&$\mathcal R_A$&$\mathcal R_B$\\\midrule
-7&0.88998547318439603825&0.62683428825173887727\\
-11&0.85087611372553942566&13.942306172120286210\\
-67&346.41327989197409319&103.21962467549054675\\
-163&1137.1499685277152201&1702.9524019132821683\\
\bottomrule
\end{tabular}
\end{center}
All displayed intervals determine twenty significant figures. The
paired subgroup quotients are one; the full subgroup indices remain
separate arithmetic data.
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p71-quartic-models}\ignorespaces
Let $A$ and $B$ be the two level-$71$ optimal cubic factors,
in the order of their coefficient polynomials in
Theorem~\ref{thm-ogg-p71-principal}. The smooth plane quartics
$C_A:F_A=0$ and $C_B:F_B=0$ defined in
\eqref{eq-ogg-p71-quartic-A}--\eqref{eq-ogg-p71-quartic-B} satisfy
\[
 (\operatorname{Jac}(C_A),\lambda_{C_A})\simeq
       (A^{(-47)},\rho_A^{(-47)}),\qquad
 (\operatorname{Jac}(C_B),\lambda_{C_B})\simeq
       (B^{(77)},\rho_B^{(77)})
\]
over $\OggQ$, where $\rho_f=u_f^{-1}$ is the proved principal
polarization. These are exact isomorphisms of principally
polarized varieties.
\end{theorem}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p71-alternate-models}\ignorespaces
For the two factors $A,B$ of Theorem~\ref{thm-ogg-p71-principal}, put
$\epsilon_f=2-t_f$, $u'_f=\epsilon_fu_f$ and
$\rho'_f=(u'_f)^{-1}$. These are principal polarizations over
$\OggQ$, and the smooth plane quartics
$C'_A:F'_A=0$, $C'_B:F'_B=0$ defined by
\eqref{eq-ogg-p71-alternate-A}--\eqref{eq-ogg-p71-alternate-B} satisfy
\[
 (\OggJac(C'_A),\lambda_{C'_A})\simeq
 (A^{(-7)},(\rho'_A)^{(-7)}),\qquad
 (\OggJac(C'_B),\lambda_{C'_B})\simeq
 (B^{(-39)},(\rho'_B)^{(-39)})
\]
over $\OggQ$. The isomorphisms preserve the indicated principal
polarizations.
\end{theorem}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-p71-A-two-positive-ranks}\ignorespaces
On $C'_A$ put
\[
 R_{17}=(17+9\sqrt{17}:51+15\sqrt{17}:34),
\]
\[
 R_{-51}=(471+3\sqrt{-51}:1329-23\sqrt{-51}:494).
\]
The anti-classes $R_{17}-\overline R_{17}$ and
$R_{-51}-\overline R_{-51}$ give nontorsion rational points of
$A^{(-119)}$ and $A^{(357)}$, respectively. Their three-element
Hecke orbits are independent, and
\[
 3\le\operatorname{rank}A^{(-119)}(\OggQ)\le6,
 \qquad
 3\le\operatorname{rank}A^{(357)}(\OggQ)\le6.
\]
This assertion does not imply finiteness of either full
Tate--Shafarevich group.
\end{proposition}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p71-A119-rank-six}\ignorespaces
On the curve obtained from $C'_A$ by the unimodular change
$(x,y,z)\mapsto(x,2x+y,y+z)$, let $P=(0:0:1)$, $H=(z=0)$,
$s=\sqrt{17}$ and $R=(17+9s:17-3s:17+3s)$.
Let $D$ be the degree-three divisor parametrized by
\[
 (x:y:z)=(-7h^2:-7h:-1-4h+15h^2),
\]
where
\[
 h^3-\frac{73s+161}{258}h^2+
       \frac{19-s}{129}h-\frac{2s+5}{129}=0.
\]
Put $Q_1=4(R-\overline R)$ and $Q_2=D-H+P$.
These anti-invariant classes descend to $A^{(-119)}(\OggQ)$, and
\[
 Q_1,Q_2,T_2Q_1,T_2Q_2,T_2^2Q_1,T_2^2Q_2
\]
are independent. Consequently
\[
 \operatorname{rank}A^{(-119)}(\OggQ)
 =\operatorname{rank}J_0(71)^{(-119)}(\OggQ)=6.
\]
This does not determine their full Mordell--Weil indices or
prove finiteness of the full Tate--Shafarevich groups.
\end{theorem}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p71-A357-rank-six}\ignorespaces
In the coordinates of \eqref{eq-ogg-p71-second-basepoint}, put
$P=(0:0:1)$, $H=(z=0)$, $s=\sqrt{-51}$ and
\[
 R=(1693-49s:107+29s:471+3s),\qquad Q_1=4(R-\overline R).
\]
Let $D$ be the degree-three divisor parametrized by
\[
 (x:y:z)=(-57h^2:-57h:-37+20h-118h^2),
\]
where
\begin{align*}
 f(h)={}&h^3-\frac{701015s+14008257}{5776706}h^2
 +\frac{4084101-97895s}{5776706}h\\
 &-\frac{324527s+3089315}{5776706}=0.
\end{align*}
Put $Q_2=D-H+P$. These two anti-classes descend to
$A^{(357)}(\OggQ)$, and their six Hecke translates
$Q_1,Q_2,T_2Q_1,T_2Q_2,T_2^2Q_1,T_2^2Q_2$ are independent.
Consequently
\[
 \operatorname{rank}A^{(357)}(\OggQ)
 =\operatorname{rank}J_0(71)^{(357)}(\OggQ)=6.
\]
The full Mordell--Weil indices and full Tate--Shafarevich
orders are not determined by this assertion.
\end{theorem}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-p71-B77-rank-six}\ignorespaces
Let $H=(z=0)$ on $C_B$, and put
\[
 P=[-1:3:3],\qquad
 D=(y=0,\ 3x^2+xz+z^2=0),\qquad
 Q_1=4P-H,\quad Q_2=2D-H.
\]
The six rational classes
\[
 Q_1,Q_2,T_2Q_1,T_2Q_2,T_2^2Q_1,T_2^2Q_2
\]
are independent. Consequently
\[
 \operatorname{rank}B^{(77)}(\OggQ)
 =\operatorname{rank}J_0(71)^{(77)}(\OggQ)=6.
\]
Both groups $\OggSha(B^{(77)})[13^\infty]$ and
$\OggSha(J_0(71)^{(77)})[13^\infty]$ are finite.
The conclusion does not determine their orders or the full
Mordell--Weil indices of the six classes.
\end{corollary}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p71-Bminus287-rank-six}\ignorespaces
Let
\[
 G(x,y,z)=F_B(2x+5y-z,-4x-10y+3z,-7x-18y+3z),
\]
where $F_B$ is \eqref{eq-ogg-p71-quartic-B}. Put $P=(0:0:1)$,
$H=(z=0)$ and $s=\sqrt{-451}$. For
\[
 (a_i,b_i,c_i,e_i)=(738,343,20,35),\ (4322,2834,448,71),
\]
let $D_i$ be the degree-three divisor parametrized by
\[
 (x:y:z)=(-e_ih^2:-e_ih:a_i+b_ih+c_ih^2),
\]
with respective cubic equations
\begin{align*}
 f_1(h)={}&h^3+\frac{877296-217s}{106375}h^2
 +\frac{4772533-3185s}{212750}h
 +\frac{2146473-2583s}{106375}=0,\\
 f_2(h)={}&h^3+\frac{50173795267-36812041s}{5955398326}h^2\\
 &+\frac{140253498243-193894995s}{5955398326}h
 +\frac{65077274586-127490356s}{2977699163}=0.
\end{align*}
The anti-invariant classes $Q_i=D_i-H+P$ descend to
$B^{(-287)}(\OggQ)$. The six classes $T_2^jQ_i$ with $0\le j\le2$ and $1\le i\le2$ are independent,
and consequently
\[
 \operatorname{rank}B^{(-287)}(\OggQ)
 =\operatorname{rank}J_0(71)^{(-287)}(\OggQ)=6.
\]
Both entire eleven-primary Tate--Shafarevich groups are finite.
Their orders and the full Mordell--Weil indices are not determined
by this assertion.
\end{theorem}
\subsection{Exact plane quartics for the principally polarized factors}

Write $A$ and $B$ for the optimal factors with respective $T_2$
polynomials $t^3-5t+3$ and $t^3+t^2-4t-3$. The principal
polarizations of Theorem~\ref{thm-ogg-p71-principal} allow an exact
curve reconstruction. The resulting plane quartics are
\begin{align}
F_A={}&-525x^4+543x^3y+509x^3z-207x^2y^2-392x^2yz
       +38x^2z^2\notag\\
 &+34xy^3+104xy^2z-56xyz^2-27xz^3
       -2y^4-9y^3z\notag\\
 &+11y^2z^2+2yz^3-3z^4,\label{eq-ogg-p71-quartic-A}\\
F_B={}&129x^4+186x^3y-5x^3z+86x^2y^2-28x^2yz
       +9xy^3\notag\\
 &-24xy^2z-31xyz^2-25xz^3-y^4-3y^3z
       -10y^2z^2\notag\\
 &-2yz^3-9z^4.\label{eq-ogg-p71-quartic-B}
\end{align}
Let $C_A$ and $C_B$ denote their zero loci in $\mathbb P^2$.
These auxiliary genus-three curves describe the optimal factors;
they are distinct from the genus-six Fricke double cover at level 71.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-p71-integral-siegel}\ignorespaces
Let $(X,\rho)$ be a semistable principally polarized abelian
threefold over $\OggQ$, with a global N\'eron differential basis and
principal symplectic period matrix $[\Omega_1\ \Omega_2]$.
Put $\tau=\Omega_1^{-1}\Omega_2$.
Normalize the genus-four Schottky form by
\[
 2^{16}J_8=R_{00}^2+R_{01}^2+R_{10}^2
 -2R_{00}R_{01}-2R_{00}R_{10}-2R_{01}R_{10},
\]
where $R_{\mu\nu}$ is the product of the eight theta constants
with characteristics
\[
 (\mu,0,0,0;\nu,\alpha,\beta,\gamma),\qquad
 \alpha,\beta,\gamma\in\{0,1\}.
\]
If $\varphi_{8,1}(\tau,z)$ is the first Fourier--Jacobi
coefficient of $J_8$, define
\[
 G(\tau;X)=24\cdot2^{16}[\deg_X4]\,
       \varphi_{8,1}\bigl(\tau,X/(2\pi i)\bigr).
\]
Then
\begin{equation}\label{eq-ogg-p71-geometric-G}
 G_X(X)=(2\pi i)^{28}\det(\Omega_1)^{-8}
             G\bigl(\tau;\Omega_1^{-1}X\bigr)
 \quad\hbox{belongs to }\OggZ[X_1,X_2,X_3]_4.
\end{equation}
If all 36 even theta constants are nonzero, its zero locus is
the canonical plane quartic whose Jacobian is a quadratic twist
of $(X,\rho)$ over $\OggQ$. \end{lemma} \sourcecredit{The inputs are \citet[Section 4]{OggCFvG}; \citet[Section 2.2, pp.~4--5, and Sections 2.4--2.5, pp.~6--9]{OggIchikawaIntegral}; \citet[Chapter IV, Sections 5--6]{OggFaltingsChai}; \citet[Section~7.4, Proposition~3 and Corollary~4]{OggBLR}; \citet[Section 4.4]{OggRitzenthaler}; \citet{OggCFvG}; \citet[Theorem 1.1]{OggRitzenthaler}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-p71-integral-siegel:proof}\ignorespaces
The signed theta products give integral Fourier coefficients for
$2^{16}J_8$. Full-level invariance forces the usual half-integral
Siegel indices and integral Jacobi frequencies $r\in\OggZ^3$.
After the substitution $z=X/(2\pi i)$, the frequency contributes
$\exp(r\cdot X)$. Its coefficient of $X^I$, $|I|=4$, has
denominator dividing $I!$, which divides 24. Hence $G$ has
integral Fourier coefficients in the ordinary monomial lattice
of $\operatorname{Sym}^4\OggZ^3$.

The first normal Taylor term of $J_8$ along
$\mathfrak H_3\times\mathfrak H_1$ has degree four and is a
nonzero multiple of $\chi_{4,0,8}\otimes\Delta$
\cite[Section 4]{OggCFvG}. Thus $G$ has weight
$\operatorname{Sym}^4\otimes\det^8$. Fix a rational residue prime $r$ and take full auxiliary level $m=3$ if $r\ne3$, $m=5$ otherwise. The vector-valued $q$-expansion principle of Ichikawa \cite[Section 2.2, pp.~4--5, and Sections 2.4--2.5, pp.~6--9]{OggIchikawaIntegral} gives the section of $\mathrm{Sym}^4(\mathcal E)\det(\mathcal E)^8$ on the fine moduli scheme over $\OggZ[1/m,\zeta_m]$ from the integral expansion in $q^{1/m}$. It extends over the smooth toroidal compactification. Indeed the holomorphic expansion in characteristic zero rules out poles at horizontal boundary divisors, and the generic point of each vertical divisor is in the open because the boundary has positive codimension in the special fiber. Normality gives extension at their intersections. The canonical Hodge lattice there is the invariant differential lattice of the semiabelian family \cite[Chapter IV, Sections 5--6]{OggFaltingsChai}. After a finite extension the given point with full level extends by properness, and for a semistable variety the pullback lattice is its original N\'eron identity lattice after base change \cite[Section~7.4, Proposition~3 and Corollary~4]{OggBLR}. This proves integrality at $r$, including $r=2$. The full symplectic deck group fixes the form. Evaluation in a rational differential basis therefore belongs to both $\OggQ(\zeta_3)$ and $\OggQ(\zeta_5)$, whose intersection is $\OggQ$. A rational coefficient integral above every rational prime is an integer.

For the analytic scalar, the arithmetic toric differential is
$d\log x=2\pi i\,dz$. The representation has scalar degree
$4+3\cdot8=28$. Replacing $dz$ by the basis
$\omega=\Omega_1dz$ gives exactly
\eqref{eq-ogg-p71-geometric-G}. This fixes the scalar before any
integer is recovered.

Nonvanishing of the even theta constants places the principally
polarized threefold in the nonhyperelliptic Jacobian locus
\cite[Section 4.4]{OggRitzenthaler}. Proposition 6.1 of
\cite{OggCFvG} identifies the quartic coefficients of
$\chi_{4,0,8}$ with the canonical curve. The construction is
equivariant under changes of differential basis, so it gives the
curve over $\OggQ$. Strong Torelli leaves exactly the quadratic
descent character of \cite[Theorem 1.1]{OggRitzenthaler}.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-p71-theta-tail}\ignorespaces
Suppose $\lambda>0$, $\operatorname{Im}\tau\succeq\lambda I$, and every entry
of $\Omega_1^{-1}$ has absolute value at most $M\ge1$.
For an integer $N\ge0$, truncate each theta series to $|n_i|\le N$. Set
\[
 a=\pi\lambda,\quad b=a/2,\quad R=N+\tfrac12,\quad
 S=2+\sqrt{\pi/b},\quad
 T=\frac{2e^{-bR^2}}{1-e^{-b(2R+1)}}.
\]
For $j=0,2,4$, every coefficient of the omitted part of
\[
 M_j(X)=\sum_{n\in\OggZ^3}t_n
            \bigl((n+\alpha/2)^t\Omega_1^{-1}X\bigr)^j
\]
has absolute value at most
\begin{equation}\label{eq-ogg-p71-moment-tail}
 \frac{3456M^4}{a^2}\,3TS^2,
\end{equation}
where $t_n$ is the theta summand at zero. \end{lemma} \sourcecredit{The inputs are \citet[Proposition 5.2]{OggCFvG}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-p71-theta-tail:proof}\ignorespaces
Put $k=n+\alpha/2$ and $r=\|k\|_2$. Here
$\alpha\in\{0,1\}^3$, as in the theta convention above.
Outside the integer cutoff cube, $r\ge N+\tfrac12\ge\tfrac12$.
Every coefficient $c_i$ of $k^t\Omega_1^{-1}X$ satisfies
$|c_i|\le M\sum_h|k_h|\le\sqrt3Mr$.
The largest three-variable multinomial coefficients in degrees
$2$ and $4$ are $2$ and $12$. Hence the moment coefficients
in degrees $0,2,4$ are bounded respectively by
\[
 1\le16M^4r^4,\qquad
 6M^2r^2\le24M^4r^4,\qquad 108M^4r^4.
\]
All are at most $216M^4r^4$, including at $N=0$.
Since $|t_n|\le e^{-ar^2}$ and
$x^2e^{-ax/2}\le16/a^2$ for $x\ge0$, each term is at most
$3456M^4a^{-2}e^{-br^2}$.
A decreasing-integral bound on the two rays gives a
one-dimensional shifted Gaussian sum at most
$2+\sqrt{\pi/b}=S$. Each omitted ray begins at absolute value
at least $R$, and $(R+h)^2\ge R^2+h(2R+1)$ for integers
$h\ge0$. Thus the two omitted rays together are bounded by
$T$. The union bound over the three coordinates proves
\eqref{eq-ogg-p71-moment-tail}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ogg-p71-quartic-models}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p71-quartic-models:proof}\ignorespaces
For each factor compute the saturated three-by-six matrix $J_f$ of short $q$-coefficients as the transpose of a basis of $\ker P_f(R)$, where $R$ is $T_2$ on the first six cuspidal coefficients. We use
\[
 J_A=\begin{pmatrix}0&0&-1&1&0&0\\0&-1&0&0&1&2\\-1&-1&0&-1&2&-1\end{pmatrix},\quad
 J_B=\begin{pmatrix}0&1&-1&0&1&0\\0&0&0&-1&1&1\\1&-1&1&0&2&-2\end{pmatrix}.
\]
These are the three rows of a saturated integral differential basis since the first six coefficients of the N\'eron basis at this level form a unimodular matrix. In the integral paths of Proposition~\ref{prop-ogg-p71-integral-factor-data}, write $F=K_f^t F_J K_f$, $t=t_f$ and $E=-((6-t-t^2)^{-1}F)^{-1}$. Use this homology form for the first principal polarization, $E(2-t)^{-1}$ for the second. Integral symplectic Gram--Schmidt gives a basis $S$ with $S^tES$ standard. Apply integral symplectic reduction to the period matrix and test the three leading principal minors of $\operatorname{Im}\tau-\lambda I$ by exact intervals. In the order $A,A',B,B'$ one can take $\lambda=7/10,9/10,6/10,6/10$. For a reproducible period precision use the path formula of Section~\ref{sec-ogg-higher-cm} through coefficient 2,600, with the stated geometric tail and interval precision 384 bits. All 36 even theta constants are bounded away from zero on each row, using cutoff 14 and the scalar Gaussian tail. For the moments use cutoff 20 and normalized variables first ($M=1$); then substitute $\Omega_1^{-1}X$ in the resulting quartic.
For clarity, the finite coefficient evaluation uses the exact
identity of \cite[Proposition 5.2]{OggCFvG}:
\[
 \varphi_{8,1}=2^{-12}r_{00}r_{01}r_{10}
       (-r_{00}s_{00}+r_{01}s_{01}+r_{10}s_{10}).
\]
Here each $r$ is a product of four even theta constants and each
$s$ is the sum of the corresponding squared theta quotients.
The fourth-degree term of one such quotient is
\[
 \frac{M_4}{12M_0}+\frac{M_2^2}{4M_0^2}.
\]
The existing period enclosures and the explicit tails are
propagated through this expression. Every coefficient interval
lies within $10^{-10}$ of a unique integer. Integrality from
Lemma~\ref{lem-ogg-p71-integral-siegel} therefore proves the exact
identities
\[
 G_A=2^{19}\cdot3\cdot71^5F_A,\qquad
 G_B=2^{19}\cdot3\cdot71^5F_B.
\]
The factor is $2837807393931264$. The coordinates of the printed equations are obtained from this $q$-basis by substituting $U_fX$ in the primitive quartic, where
\[
 U_A=\begin{pmatrix}-1&0&0\\-2&1&0\\-1&1&-1\end{pmatrix},\quad
 U_B=\begin{pmatrix}-1&-1&0\\-1&0&0\\0&0&1\end{pmatrix}.
\]
Both determinants are units. 

It remains to identify the quadratic characters. For each
quartic, form the degree-seven Macaulay matrix whose columns
are its three partial derivatives multiplied by all degree-four
monomials. It has 36 rows and 45 columns. Exact integer matrices
$N_A,N_B$ give
\[
 M_AN_A=(2^2\cdot47\cdot71^2)I_{36},\qquad
 M_BN_B=(2^2\cdot7\cdot11\cdot71^2)I_{36}.
\]
Thus the curves are smooth away from respectively
$S_A=\{2,47,71\}$ and $S_B=\{2,7,11,71\}$.
At a prime outside these sets both the curve Jacobian and the
modular factor have good reduction. A ramified quadratic
character would change an unramified odd-adic Tate
representation by the nontrivial inertia scalar $-1$.
Consequently the character is unramified outside the indicated
set. Its square class is one of the 16 or 32 signed squarefree
products of those primes.

The following exact traces separate all those characters.
The two trace columns are, respectively, the modular factor and
the displayed quartic Jacobian.
\begin{center}
\begin{tabular}{crrr@{\qquad}crrr}
\toprule
factor&$q$&base&curve&factor&$q$&base&curve\\
\midrule
$A$&3&$-1$&$-1$&$B$&3&1&$-1$\\
&5&$-3$&3&&5&5&$-5$\\
&7&2&2&&13&$-6$&$-6$\\
&11&$-2$&2&&17&$-2$&$-2$\\
&13&12&$-12$&&19&1&1\\
\bottomrule
\end{tabular}
\end{center}
Exhaustion of the finite character sets leaves exactly $-47$
and $77$. Strong Torelli therefore gives the asserted
principally polarized isomorphisms over $\OggQ$.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-p71-B77-positive-rank}\ignorespaces
The divisor class
\[
 Q_1=4[-1:3:3]-K_{C_B}\in\operatorname{Jac}(C_B)(\OggQ)
\]
is nontorsion. Consequently $B^{(77)}(\OggQ)$ has rank at least
three and at most six. The same interval holds for
$J_0(71)^{(77)}(\OggQ)$, since its other cubic factor has rank zero.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-p71-B77-positive-rank:proof}\ignorespaces
The displayed point lies on $C_B$. Its tangent line is
$-24x-3y-5z=0$, and the intersection multiplicity there is two.
For a smooth plane quartic, $4P\sim K_C$ holds precisely when
a line cuts out $4P$. Thus $Q_1\ne0$.

Direct point counts over the first three extensions give
\[
\begin{array}{c|ccc|c}
q&\#C_B(\mathbb F_q)&\#C_B(\mathbb F_{q^2})&\#C_B(\mathbb F_{q^3})
 &\#\operatorname{Jac}(C_B)(\mathbb F_q)\\\hline
3&5&19&23&61\\
5&11&27&131&359.
\end{array}
\]
Both are good odd primes. Reduction injects rational torsion,
and $\gcd(61,359)=1$, so the rational torsion group is trivial.
Hence $Q_1$ is nontorsion. The degree-three coefficient field
acts on the $\OggQ$-simple factor, and its orbit of a nonzero
Mordell--Weil vector has dimension three. The previously proved
$p$-adic upper bound is six. The complementary factor has
certified analytic order zero, so
Proposition~\ref{prop-ogg-analytic-ranks} gives its algebraic rank zero.
\end{proof}

\subsection{Two independent Hecke orbits and exact rank six}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-plane-quartic-group-law}\ignorespaces
Let $C$ be a smooth plane quartic over a field and let $H$ be a
hyperplane section. Put $V_n=H^0(C,nH)$. Represent an effective
degree-eight divisor $E$ by $W_E=H^0(4H-E)\subset V_4$.
For $U=W_E$ and $V=W_F$, suppose the product span
$W=UV\subset V_8$ has dimension fourteen. Choose
\[
 0\ne f\in\{f\in V_6:fV_2\subset W\}.
\]
Then
\[
 W' =\{h\in V_4:hW\subset fV_6\}
\]
represents the negative of the sum of the classes represented by
$U,V$, with origin $2H$. Negation is given by choosing
$0\ne f\in U$ and taking $\{h\in V_4:hU\subset fV_4\}$.
The represented class is zero precisely when
$\{h\in V_2:hV_2\subset U\}\ne0$. \end{lemma} \sourcecredit{The inputs are \citet[Lemma/Algorithm 2.3 and Proposition/Algorithm 5.1]{OggKhuriMakdisi}; \citet[Sections 14.1 and 18.1, Theorem 18.4]{OggKato}; \citet[Section 2.5]{OggIchikawaIntegral}; \citet[Propositions 5.2 and 6.1]{OggCFvG}; \citet[Theorems 1.1 and 3.1, Section 4.4]{OggRitzenthaler}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-plane-quartic-group-law:proof}\ignorespaces
Riemann--Roch gives $\dim H^0(8H-E-F)=14$, so the dimension
hypothesis proves $W=H^0(8H-E-F)$. The basepoint-free series
$V_2$ makes the first quotient exactly $H^0(6H-E-F)$.
Its nonzero section has divisor $E+F+E'$, where $\deg E'=8$.
After removing $E+F$, the series $W$ has degree sixteen and is
basepoint-free. Comparing orders at every geometric point shows
that the final quotient is exactly $H^0(4H-E')$. Since
$E+F+E'\sim6H$, its class is the required negative sum.
The same argument proves negation. The zero test gives a nonzero
section of $2H-E$, a degree-zero bundle, and therefore is
equivalent to $E\sim2H$. These are complete section quotients,
including at points of $H$; the argument preserves all
multiplicities. This is the section-division method of
\cite[Lemma/Algorithm 2.3 and Proposition/Algorithm 5.1]{OggKhuriMakdisi}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor-ogg-p71-B77-rank-six}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-p71-B77-rank-six:proof}\ignorespaces
The factorization
\[
 F_B(x,0,1)=(3x^2+x+1)(43x^2-16x-9)
\]
shows that $D$ is a rational effective degree-two divisor.
The operator $T_2$ here is the original factor's rational
endomorphism transported to its quadratic twist.

We give six exact finite-reduction characters, with values in
$\mathbb F_{67}$. The coefficient polynomial
$t^3+t^2-4t-3$ has roots $14,25,27$ modulo 67. In the table,
$N_q=\#\operatorname{Jac}(C_B)(\mathbb F_q)$, the scalar $t$
is the action of $T_2$ on its cyclic 67-primary group, and the
last column is the value of $Q_2$ when the value of $Q_1$ is
normalized to one.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$q$&$N_q$&$N_q/67$&$t$&$Q_2$\\
\midrule
13&3752&56&14&10\\
97&1166872&17416&14&47\\
127&2252808&33624&27&64\\
197&6996408&104424&27&61\\
283&23348696&348488&25&48\\
929&808488531&12066993&25&4\\
\bottomrule
\end{tabular}
\end{center}
In the same order the Hecke coefficients $a_q(t)$ are
\[
 4-2t^2,\quad8+2t,\quad-4-4t+2t^2,\quad
 2t-2t^2,\quad6t,\quad18+4t-5t^2.
\]
The exact orders are
$\operatorname{Norm}(q+1-\chi_{77}(q)a_q)$ and each has
67-adic valuation one. Eichler--Shimura on the twist gives
$a_q(T_2)=\chi_{77}(q)(q+1)$ on Frobenius-fixed points.
Its unique common root with the coefficient polynomial modulo
67 gives the displayed scalar.

Here is a finite section-space realization of the group
computations. The coefficient of $y^4$ in $F_B$ is $-1$, so
monomials of $y$-degree below four give bases for the homogeneous
coordinate ring. In particular the dimensions of
$V_2,V_4,V_6,V_8,V_{12}$ are $6,14,22,30,46$.
The initial spaces for $Q_1,Q_2$ are
\[
 zH^0(3H-4P),\qquad zH^0(3H-2D).
\]
Four Taylor conditions at $P$ define the first. For the second,
put $q(x)=3x^2+x+1$ and substitute the Hensel lift
\[
 y=-q\,\frac{F_B(x,0,1)}q\,
       F_{B,y}(x,0,1)^{-1}\pmod {q^2}
\]
into the cubic monomials. The required inverses exist at all six
primes. Each kernel has dimension six. Lemma~\ref{lem-ogg-plane-quartic-group-law}
then gives exact multiplication and addition, with product
spans of dimension fourteen and output spaces of dimension six.
For equality of classes represented by $U,V$, fix $0\ne f\in U$;
they are equal precisely when some $0\ne h\in V$ satisfies
$hU\subset fV$. This follows by comparing their complete
basepoint-free residual series.

Multiplication by $N_q/67$ gives a nonzero class of order 67
from $Q_1$ in every row. The same operations give the six
listed multiples for $Q_2$. All section spaces and exact
linear identities are recorded by these section-space operations.
Thus the character matrix on the six stated rational classes
has rows $(1,b,t,tb,t^2,t^2b)$ and determinant $10$ modulo 67.
A nonzero integral relation can be made primitive at 67,
since the rational group has no 67-torsion by
Proposition~\ref{prop-ogg-p71-B77-positive-rank}. The matrix
contradicts such a relation. The lower rank bound is six.
Proposition~\ref{prop-ogg-higher-padic-bounds} gives the matching
upper bound. The complementary factor $A^{(77)}$ has three
certified nonzero central values and therefore rank zero and
finite $\OggSha$ by Proposition~\ref{prop-ogg-analytic-ranks}.

For the primary assertion, the upper-bound calculation uses
$\ell=13$. The coefficient polynomial is irreducible modulo
13, so there is one coefficient place of degree three.
The ordinary measure has a nonzero quadratic coefficient in
that component. Kato's bound in the proof of
Proposition~\ref{prop-ogg-higher-padic-bounds} therefore gives
13-primary Selmer corank at most six, including the original
Bloch--Kato-to-abelian-variety Selmer identification
\cite[Sections 14.1 and 18.1, Theorem 18.4]{OggKato}.
The Kummer exact sequence and rank six force
$\OggSha(B^{(77)})[13^\infty]$ to have corank zero.
It is cofinitely generated, hence finite. Finiteness for the
full Jacobian follows by isogeny and the complementary
factor's finite $\OggSha$. No finiteness assertion for the entire
$\OggSha(B^{(77)})$ is made.
\end{proof}
\subsection{A second principal polarization and two positive-rank twists}
The choice of principal polarization changes the auxiliary curve even
when the underlying abelian variety is fixed. In the present two cubic
fields, the totally positive unit $2-t_f$ gives the additional models
needed below. Put
\begin{align}
 F'_A={}&-125x^4+171x^3y-159x^3z-55x^2y^2+130x^2yz-62x^2z^2
 \notag\\
 &-8xy^3-12xy^2z+22xyz^2-7xz^3+4y^4-5y^3z+2y^2z^2,
 \label{eq-ogg-p71-alternate-A}\\
 F'_B={}&24x^4+72x^3y-21x^3z+96x^2y^2-54x^2yz+x^2z^2
 \notag\\
 &+63xy^3-44xy^2z+xyz^2+5xz^3+7y^4-y^3z
       -16y^2z^2+10yz^3-2z^4.
 \label{eq-ogg-p71-alternate-B}
\end{align}

\begin{proof}[Proof of Theorem~\ref{thm-ogg-p71-alternate-models}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p71-alternate-models:proof}\ignorespaces
All three roots of either coefficient polynomial lie below two.
Since both polynomials take the value one at two, $\epsilon_f=2-t_f$
is a totally positive unit. More explicitly,
\[
 \epsilon_A^{-1}=t_A^2+2t_A-1,\qquad
 \epsilon_B^{-1}=t_B^2+3t_B+2.
\]
The Hecke action is self-adjoint for the original polarization.
Consequently $u'_f=\epsilon_fu_f$ is an integral positive
principal polarization of $A_f^\vee$, with inverse
$\rho'_f=\rho_f\epsilon_f^{-1}$ on $A_f$.

The lattice convention is relevant here. If $U_f$ is the inverse
principal cup matrix and $E_f=-U_f^{-1}$ is the homology form, then
\[
 U'_f=\epsilon_f U_f,\qquad
 E'_f=E_f\epsilon_f^{-1}.
\]
Both matrices are integral and unimodular. Integral symplectic
Gram--Schmidt therefore gives a basis $S_f$ with
$S_f^tE'_fS_f=\left(\begin{smallmatrix}0&I_3\\-I_3&0\end{smallmatrix}\right)$.
The underlying N\'eron differential lattice is unchanged. Thus
Lemma~\ref{lem-ogg-p71-integral-siegel} applies to the new principally
polarized varieties with the same integral differential basis.
The precise integral and canonical-curve inputs are
\cite[Section 2.5]{OggIchikawaIntegral} and
\cite[Propositions 5.2 and 6.1]{OggCFvG}.

We evaluate the same integral covariant $G=24\cdot2^{16}FJ_4$
as in the preceding proof. In the two alternate bases of the preceding proof the same cube cutoffs $14,20$ certify the even constants and all degree-four terms. The thirty real intervals contain one integer each, with width less than $10^{-10}$, and their imaginary parts contain zero. Integrality therefore gives the exact polynomial identities
\[
 G'_A=-2^{19}\cdot3\cdot71^5F'_A,\qquad
 G'_B= 2^{19}\cdot3\cdot71^6F'_B.
\]
The same integral coordinate matrices $U_A,U_B$ exhibit the displayed identities. These identities identify the
canonical curves over $\overline\OggQ$, including their principal
polarizations. The nonvanishing theta criterion and quadratic
descent have the same scope as in
\cite[Theorems 1.1 and 3.1, Section 4.4]{OggRitzenthaler}.

For the rational descent, the degree-seven Macaulay matrices have
integer right inverses after multiplication by
\[
 141148=2^2\cdot7\cdot71^2,
 \qquad
 55834116=2^2\cdot3\cdot13\cdot71^3,
\]
respectively. Hence the displayed curves are smooth away from
$\{2,7,71\}$ and $\{2,3,13,71\}$. The quadratic discrepancy
between each Jacobian and its modular factor is unramified outside
the corresponding set. Enumerating the sixteen, respectively
thirty-two, signed squarefree products of these primes and
comparing exact good-prime traces leaves only $-7$ and $-39$.
For $A$ the primes $3,5,11,13$ suffice; for $B$ use
$5,7,11,17,19,23$. This is a finite quadratic-descent argument
after the geometric identification, rather than an identification
from finitely many Euler factors alone.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop-ogg-p71-A-two-positive-ranks}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-p71-A-two-positive-ranks:proof}\ignorespaces
Substitution in \eqref{eq-ogg-p71-alternate-A} proves that the two
displayed points lie on $C'_A$. Equivalently, on the rational lines
\[
 -5x+3y-2z=0,\qquad 23x+3y-30z=0,
\]
the intersections have quadratic factors
\[
 17x^2-17xz-16z^2,
 \qquad 247x^2-471xz+225z^2.
\]
Their discriminants are $17\cdot9^2$ and $-51\cdot3^2$.
Each point differs from its conjugate. The degree-zero class
$R-\overline R$ is nonzero, since a function with that divisor
would give a degree-one map from a genus-three curve to
$\mathbf P^1$. It is anti-invariant under the indicated quadratic
extension and hence descends to the corresponding quadratic
Jacobian twist. The identifications
$(-7)\cdot17=-119$ and $(-7)(-51)=357$ give the stated factors.

For completeness, rational torsion is excluded on the factors,
using their own good-reduction orders:
\begin{center}
\begin{tabular}{ccl}
\toprule
factor twist&primes&orders\\
\midrule
$A^{(-119)}$&$3,5,11$&$45,305,1272$\\
$A^{(357)}$&$5,11$&$103,1800$\\
\bottomrule
\end{tabular}
\end{center}
They are computed as
$\operatorname{Norm}_{K_A/\OggQ}(q+1-\chi_D(q)a_q)$.
Each row has gcd one, so the good odd-prime reduction argument of
Proposition~\ref{prop-ogg-higher-torsion} proves trivial rational
torsion. Thus both anti-classes are nontorsion. A nonzero element
of the cubic Hecke field acts by an isogeny, so its orbit on a
nontorsion point spans three independent rational directions.
The already proved upper bound in
Proposition~\ref{prop-ogg-higher-padic-bounds} is six. This proves
the two intervals without asserting finite $\OggSha$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ogg-p71-A119-rank-six}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p71-A119-rank-six:proof}\ignorespaces
In the new coordinates the equation is
\begin{align*}
 F={}&3x^4+4x^3y-13x^3z-5x^2y^2-2x^2yz+10x^2z^2
 -5xy^3\\
 &+3xy^2z-9xyz^2+7xz^3-y^4+y^3z-2y^2z^2.
\end{align*}
It equals $-F'_A(x,2x+y,y+z)$. The displayed parametrization
lies on the conic $7xz-y^2-4xy+15x^2=0$. Its substitution in
$F$ is $7h^2R(h)$, where
\[
 R(h)=2709h^6-3381h^5-1834h^4-910h^3-217h^2-42h-7
      =2709f(h)\overline{f(h)}.
\]
Here $f$ is the monic cubic in the theorem. Thus the conic section
has divisor $2P+D+\overline D\sim2H$. Consequently
$Q_2+\overline Q_2=0$ exactly. The same anti-invariance is immediate
for $Q_1$. Quadratic twisting identifies both classes with rational
points of $A^{(-119)}$.

We certify independence with two characters at one coefficient prime.
The coefficient order $\mathcal O=\OggZ[t]$, $t=T_2$, is maximal,
since $t^3-5t+3$ has squarefree discriminant $257$.
At $\lambda=(67,t-56)$ its localization is a discrete valuation
ring with residue field $\mathbb F_{67}$. Exact finite reductions
of the two divisor classes give
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$q$&$s\bmod q$&$\#A^{(-119)}(\mathbb F_q)$&$a_q(t)$&$(\chi_q(Q_1),\chi_q(Q_2))$\\
\midrule
149&49&3580480&$10-8t-4t^2$&$(1,37)$\\
179&14&5864175&$-21-t+6t^2$&$(1,50)$\\
\bottomrule
\end{tabular}
\end{center}
Each group order has 67-adic valuation one. The character is
reduction followed by multiplication by the group order divided
by 67, with its cyclic target normalized by $\chi_q(Q_1)=1$.
The complete-linear-series method used in the proof of
Corollary~\ref{cor-ogg-p71-B77-rank-six} computes these reductions;
the cubic defining $D$ and the order-four jet at $R$ specify all
input divisors. The dimensions in the addition law are tested at every operation, including the zero test after multiplication by 67.

Eichler--Shimura gives
$\chi_{-119}(q)T_q=q+1$ on rational points over $\mathbb F_q$.
At both primes the gcd of $t^3-5t+3$ and
$\chi_{-119}(q)a_q(t)-(q+1)$ modulo 67 is $t-56$.
Hence $\chi_q(tQ)=56\chi_q(Q)$, so both characters are
$\mathcal O$-linear modulo $\lambda$.
Their two-by-two determinant is $50-37=13\ne0\pmod{67}$.

To justify the resulting rational rank bound, let
$M=A^{(-119)}(\OggQ)/\mathrm{tors}$. It is torsion-free over
$\mathcal O$: every nonzero coefficient-field endomorphism is
an isogeny. Thus $M_\lambda$ is free over $\mathcal O_\lambda$.
The two independent characters on $M/\lambda M$ force its rank
to be at least two. More precisely, their determinant shows that
$Q_1,Q_2$ are independent over the coefficient field, so their
six Hecke translates are independent over $\OggQ$.
The upper bound six is Proposition~\ref{prop-ogg-higher-padic-bounds}.
The complementary factor $B^{(-119)}$ has rank zero by
Theorem~\ref{thm-ogg-combined-ranks}, proving the full-Jacobian equality.
\end{proof}

\subsection{A second conic norm divisor}
The second rational point $(-1:3:0)$ on the reduced curve used above
leads to the further exact equation
\begin{align}
 F_1={}&-x^4-3x^3y+7x^3z-5x^2y^2+15x^2yz-14x^2z^2
 \notag\\
 &-5xy^3+12xy^2z-21xyz^2+7xz^3-2y^4+11y^3z+12y^2z^2.
 \label{eq-ogg-p71-second-basepoint}
\end{align}
Its map to the preceding reduced coordinates is
$(x,y,z)\mapsto(-z,-x-y+3z,-y)$, an integral unimodular
change. Thus its Jacobian is the already identified $A^{(-7)}$.

\begin{proof}[Proof of Theorem~\ref{thm-ogg-p71-A357-rank-six}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p71-A357-rank-six:proof}\ignorespaces
The displayed point $R$ is the image of the quadratic point in
Proposition~\ref{prop-ogg-p71-A-two-positive-ranks} under the inverse
coordinate change. The conic is
\[
 57xz-37y^2+20xy-118x^2=0.
\]
Substituting its displayed parametrization into $F_1$ gives
$57h^2R_6(h)$, where
\begin{align*}
 R_6(h)={}&2888353h^6-14008257h^5+23238078h^4-12387212h^3\\
 &+10985958h^2-1903650h+1290967
 =2888353f(h)\overline{f(h)}.
\end{align*}
Hence $2P+D+\overline D\sim2H$ and $Q_2+\overline Q_2=0$.
The relative twist is $(-7)(-51)=357$, as required.

Use the same maximal order $\mathcal O=\OggZ[T_2]$, now at
$\lambda=(67,T_2-59)$. Exact complete-linear-series reduction gives
\begin{center}\small
\begin{tabular}{rrrrr}
\toprule
$q$&$s\bmod q$&$\#A^{(357)}(\mathbb F_q)$&$a_q(t)$&$(\chi_q(Q_1),\chi_q(Q_2))$\\
\midrule
1217&60&1836417472&$74-32t-20t^2$&$(1,38)$\\
1993&89&8552157179&$41+2t+3t^2$&$(1,19)$\\
\bottomrule
\end{tabular}
\end{center}
Both twist characters are $-1$. Both group orders have
67-adic valuation one, and the two gcds of $t^3-5t+3$ with
$\chi_{357}(q)a_q(t)-(q+1)$ modulo 67 are $t-59$.
Thus the characters are $\mathcal O$-linear modulo $\lambda$.
Their determinant is $19-38=48\pmod{67}$, which is nonzero.
The local free-module argument in the proof of
Theorem~\ref{thm-ogg-p71-A119-rank-six} gives two independent
coefficient-field directions, hence six rational directions.
The finite arithmetic uses the four-jets at $R,\overline R$
and the cubic defining $D$, with the complete residual series computed as in the section-space lemma. The upper bound is
Proposition~\ref{prop-ogg-higher-padic-bounds}. The complementary
factor $B^{(357)}$ has rank zero by its certified central values,
so the full Jacobian has rank six as well.
\end{proof}
\subsection{Two conic norm divisors on the second factor}
\begin{proof}[Proof of Theorem~\ref{thm-ogg-p71-Bminus287-rank-six}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p71-Bminus287-rank-six:proof}\ignorespaces
The displayed coordinate matrix has determinant one, so the
Jacobian of $G=0$ is the already identified $B^{(77)}$.
The parametrization lies on the nonsingular conic
\[
 e_ixz+a_iy^2+b_ixy+c_ix^2=0.
\]
Substitution gives the exact identities
\[
 G(-e_ih^2,-e_ih,a_i+b_ih+c_ih^2)
   =\kappa_i h^2 f_i(h)\overline{f_i(h)},
\]
\[
 (\kappa_1,\kappa_2)=(-3257734375,211416640573).
\]
Thus $2P+D_i+\overline D_i\sim2H$, and $Q_i+\overline Q_i=0$.
The twist relation $77(-451)=-287\cdot11^2$ gives the claimed
rational classes on $B^{(-287)}$.

Use the maximal coefficient order $\mathcal O=\OggZ[T_2]$ and
$\lambda=(67,T_2-27)$. Exact complete-linear-series arithmetic gives
\begin{center}\small
\begin{tabular}{rrrrl}
\toprule
$q$&$s\bmod q$&$\#B^{(-287)}(\mathbb F_q)$&$a_q(t)$&
$(\chi_q(Q_1),\chi_q(Q_2))$\\\midrule
293&40&30346176&$-6-4t^2$&$(1,9)$\\
467&4&105928072&$-26+12t+12t^2$&$(1,13)$\\
\bottomrule
\end{tabular}
\end{center}
The twist signs are respectively $+1,-1$. Both orders have
67-adic valuation one, and the common polynomial gcd of
$t^3+t^2-4t-3$ with $\chi_{-287}(q)a_q(t)-(q+1)$ modulo~$67$ is $t-27$. Hence both characters are $\mathcal O$-linear
modulo $\lambda$. Their determinant is $13-9=4\pmod{67}$.
The local free-module argument from
Theorem~\ref{thm-ogg-p71-A119-rank-six} proves independence over
the coefficient field and therefore of the six rational
Hecke translates. Proposition~\ref{prop-ogg-higher-padic-bounds}
gives the upper bound six. The complementary factor
$A^{(-287)}$ has rank zero by its certified nonzero central
values, proving the full-Jacobian equality.
The three central intervals for $A^{(-287)}$ are positive, so
Proposition~\ref{prop-ogg-analytic-ranks} also proves finiteness of its full
Tate--Shafarevich group.

The ordinary bound uses $\ell=11$. In its original signed-Manin
basis the quadratic coefficient is $(2,83,17)\pmod{121}$, and the
ordinary Hecke matrix has determinant $24$. The coefficient
polynomial is irreducible modulo eleven. There is therefore one
coefficient place above eleven, and its Selmer corank is at most
two. The two independent coefficient-field directions exhaust that
bound. The argument of Corollary~\ref{cor-ogg-higher-chosen-primary}
then proves finiteness of the entire eleven-primary group of
$B^{(-287)}$. The isogeny from $J_0(71)$ to $A\times B$ has degree
$81$, prime to eleven; it transfers this finiteness, together with
the rank-zero result for $A^{(-287)}$, to the full Jacobian.
\end{proof}
\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-higher-chosen-primary}\ignorespaces
For every row in the following table, put $X=J_0(p)^{(D)}$.
Then $\OggSha(X/\OggQ)[\ell^\infty]$ is finite.
\begin{center}\small
\begin{tabular}{rrl}
\toprule
$p$&$\ell$&$D$\\\midrule
23&3&$-271,-167,209,236,265,301,449$\\
23&5&$177$\\
29&3&$-404,-391,-287,161,284$\\
31&3&$-227,-143,-131,-47,253$\\
31&5&$-159,249$\\
41&3&$332$\\
71&11&$-287$\\
\bottomrule
\end{tabular}
\end{center}
For $D=-119,357$, the groups $\OggSha(A^{(D)})[5^\infty]$ and
$\OggSha(J_0(71)^{(D)})[5^\infty]$ are also finite.
The group $\OggSha(B^{(-287)})[11^\infty]$ is finite as well.
Together with Corollary~\ref{cor-ogg-p71-B77-rank-six}, this gives
one entire finite primary group for each of the twenty-five
additional higher-rank twists.
These statements concern the entire indicated rational-prime
primary groups. Their orders, exponents and full $\OggSha$
finiteness are not asserted.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-higher-chosen-primary:proof}\ignorespaces
At every coefficient place above the rational prime $\ell$ in a
listed row, Proposition~\ref{prop-ogg-higher-padic-bounds} gives
Selmer corank at most two over the coefficient field. The independent
rational divisor classes already constructed give rank two over that
field on each indicated positive-rank factor. Tensoring the Kummer
sequence with the corresponding coefficient field shows that the
divisible Mordell--Weil image exhausts this upper bound. The quotient
$\OggSha[\ell^\infty]$ is a cofinitely generated torsion
$\Z_\ell$-module of corank zero; it is therefore finite. Testing
every coefficient place is essential here: their direct sum is the
entire rational-prime primary group, so no omitted coefficient
component can retain positive corank.

This proves the assertion directly for the simple genus-two and
level-forty-one factors. On the level-seventy-one rows the complementary
factor has analytic order zero at every embedding, hence finite full
$\OggSha$ by Proposition~\ref{prop-ogg-analytic-ranks}. The product has
finite chosen-primary group, and the rational isogeny with
$J_0(71)^{(D)}$ transfers finiteness: its maps on the primary groups
have finite kernel and cokernel, as follows from the isogeny Kummer
sequences and finiteness of the relevant finite Selmer groups.
The case $D=77$ is supplied by
Corollary~\ref{cor-ogg-p71-B77-rank-six}. Together these exhaust the
twenty-five exceptional rows. None of these corank arguments computes
the order of the finite group.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-higher-extra-absolute-cohomology}\ignorespaces
For each of the twenty genus-two rows in
Corollary~\ref{cor-ogg-higher-chosen-primary}, there are equalities
and isomorphisms
\[
 H^1(\OggQ,T_\ell X)=\varprojlim_m\OggSel_{\ell^m}(X/\OggQ)
 =X(\OggQ)^{\wedge\ell}\simeq\Z_\ell^4.
\]
Localization of this group into $X(\Q_\ell)^{\wedge\ell}$ has
kernel $\Z_\ell^2$ and finite cokernel. For
\[
 (X,\ell)=(A^{(-119)},5),\ (A^{(357)},5),\
 (B^{(-287)},11),\ (J_0(41)^{(332)},3),
\]
there are equalities
\[
 H^1(\OggQ,T_\ell X)=\varprojlim_m\OggSel_{\ell^m}(X/\OggQ)
 =X(\OggQ)^{\wedge\ell}\simeq\Z_\ell^6,
\]
with localization kernel $\Z_\ell^3$ and finite cokernel.
For the level-71 Jacobian $J=J_0(71)^{(D)}$ in the first three rows,
\[
 H^1(\OggQ,T_\ell J)\simeq\Z_\ell^9,\qquad
 \varprojlim_m\OggSel_{\ell^m}(J/\OggQ)\simeq\Z_\ell^6,
\]
and the quotient of the first group by the second is exactly
free of rank three. The local completions in these statements
may have finite torsion; no cokernel order is specified.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-higher-extra-absolute-cohomology:proof}\ignorespaces
For the finite-primary conclusion use the bound for the Selmer corank in Proposition~\ref{prop-ogg-higher-padic-bounds} at every coefficient place, together with the established matching rational rank. Quotienting by the divisible Kummer image leaves a cofinitely generated group of corank zero. The rank-zero complementary factors have finite $\OggSha$ and isogeny preserves this finiteness assertion. For the cohomology assertions apply Proposition~\ref{prop-ogg-absolute-cohomology-rank}. Simplicity with a degree-$g$ field of endomorphisms gives closure dimension $g$ in each positive-rank factor by Theorem~\ref{thm-ogg-gl2-absolute-kummer}; the rank-zero partner has closure dimension zero. Good-prime gcds exclude rational torsion on the level-71 twists. At the remaining indicated primes Proposition~\ref{prop-ogg-higher-torsion} excludes rational $\ell$-torsion. The completion has rank equal to the algebraic rank, and the image in the local group has rank equal to the closure dimension, proving the localization claims.
\end{proof}
\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-p71-absolute-cohomology}\ignorespaces
Put $J=J_0(71)^{(77)}$. There are isomorphisms of
$\Z_{13}$-modules
\[
 H^1(G_\OggQ,T_{13}J)\simeq\Z_{13}^{\,9},\qquad
 \varprojlim_n\OggSel_{13^n}(J/\OggQ)
       =J(\OggQ)^{\wedge}_{13}\simeq\Z_{13}^{\,6},
\]
and the quotient of the first group by the displayed Kummer
subgroup is free of rank three. For the cubic factor $B^{(77)}$,
\[
 H^1(G_\OggQ,T_{13}B^{(77)})
       =B^{(77)}(\OggQ)^{\wedge}_{13}\simeq\Z_{13}^{\,6}.
\]
Localization from this group to
$B^{(77)}(\Q_{13})^{\wedge}_{13}\simeq\Z_{13}^{\,3}$
has a free rank-three kernel and finite cokernel. Its cokernel
order is not determined here. Thus equality of total rational
rank and dimension does not ensure absolute Kummer equality
when a simple factor has rank zero.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-p71-absolute-cohomology:proof}\ignorespaces
Corollary~\ref{cor-ogg-p71-B77-rank-six} gives rank six on
$B^{(77)}$, rank zero on $A^{(77)}$, and finiteness of the
thirteen-primary Tate--Shafarevich group of the full Jacobian.
Theorem~\ref{thm-ogg-gl2-absolute-kummer} gives closure dimension
three for the rational points of the positive-rank simple factor;
the rank-zero factor has closure dimension zero. Thus the full
Jacobian has dimension six, rational rank six, and closure dimension
three. Proposition~\ref{prop-ogg-absolute-cohomology-rank} gives
$6+6-3=9$ for the absolute cohomology rank and a free quotient of
rank $6-3=3$ by the inverse Selmer group. The finite chosen-primary
group has zero Tate module, so that inverse Selmer group equals the
completed rational-point group. The good-reduction torsion bounds
exclude rational thirteen-torsion, making this completion
$\Z_{13}^6$.

For $B^{(77)}$ itself the dimension and closure dimension are both
three, so its absolute cohomology is its rank-six Kummer group.
At thirteen the reduction has order $3752$, prime to thirteen.
The kernel of reduction has a logarithm chart over $\Q_{13}$ with
torsion-free thirteen-primary completion of rank three. Consequently
$B^{(77)}(\Q_{13})^{\wedge}_{13}\simeq\Z_{13}^3$.
The closure theorem gives finite cokernel for localization, whose
kernel is a submodule of $\Z_{13}^6$ of rank three. It is therefore
free of rank three. The argument determines no cokernel order.
\end{proof}

\subsection{A rank-zero quotient and three more Hasse failures}
The full Jacobian rank need not be known to exclude points on the
curve. A quotient of rank zero can already impose an impossible
condition on a finite reduction.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-ogg-rankzero-quotient-obstruction}\ignorespaces
Let $C/\OggQ$ be a smooth hyperelliptic curve, with Jacobian $J$ and
involution $w$. Let $J\to A$ be a quotient with connected kernel
$B$, and suppose $A(\OggQ)=0$. At a common good prime $q$, every
$P\in C(\OggQ)$ satisfies
\[
 \#B(\mathbb F_q)\,[\bar P-w\bar P]=0
       \quad\text{in }J(\mathbb F_q).
\]
Consequently, if no point of $C(\mathbb F_q)$ satisfies this
condition, then $C(\OggQ)=\varnothing$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{lem-ogg-rankzero-quotient-obstruction:proof}\ignorespaces
The class $[P-wP]$ lies in $B(\OggQ)$. The map $B\to J$ extends
between the good N\'eron models and commutes with reduction.
The finite group $B(\mathbb F_q)$ is killed by its order, giving
the assertion. Injectivity on the special fiber is not required.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-p71-quotient-exclusions}\ignorespaces
The twists $X_0(71)^{(d)}$ for
\[
 d=-287,\quad -119,\quad77
\]
are everywhere locally soluble and have no rational points.
This conclusion does not require the algebraic ranks of their
complementary three-dimensional Jacobian factors.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-p71-quotient-exclusions:proof}\ignorespaces
The two Hecke-simple factors are distinguished by the $T_2$
polynomials
\[
 T^3-5T+3,\qquad T^3+T^2-4T-3.
\]
The rank-zero factor is the first for $d=-287,77$, and the second
for $d=-119$. Every embedding has certified analytic order zero,
so Proposition~\ref{prop-ogg-analytic-ranks} proves algebraic rank zero for
the corresponding optimal quotient $A$. Its entire rational
torsion is bounded by the following good-prime reduction orders:
\[
\begin{array}{c|l}
d&(q,\#A(\mathbb F_q))\\\hline
-287&(3,45),(5,103)\\
-119&(3,35),(5,49),(11,1464)\\
77&(3,19),(5,103).
\end{array}
\]
Each gcd is one. Thus $A(\OggQ)=0$. Its connected kernel $B$ has
the other newform's Euler factors. Both factors have good reduction
at the primes used below, since their Tate modules are unramified
subquotients of the good Jacobian's Tate module.

The exact finite calculations are
\[
\begin{array}{r|rrrrr}
d&q&\#A(\mathbb F_q)&\#B(\mathbb F_q)&\#C_d(\mathbb F_q)&
\text{survivors}\\\hline
-287&5&103&359&8&0\\
-119&3&35&45&4&0\\
77&3&19&61&4&0.
\end{array}
\]
Here a survivor means a point whose anti-divisor is killed by
$\#B(\mathbb F_q)$. We give a direct linear-algebra certificate
for all three zero counts.

Write $C_d:Y^2=dF_{71}(t)$. For a nonbranch point $P=(a,b)$
over a field of odd characteristic, put
\[
 \sqrt{dF_{71}(a+z)}=\sum_{i\ge0}c_i z^i,\qquad c_0=b.
\]
For $N\ge7$, the divisor $N(P-wP)$ is principal if and only if
there are polynomials $A,B$, not both zero, with
\[
 \deg A\le N,\quad\deg B\le N-7,\qquad
 A+B\sum c_i z^i\equiv0\pmod {z^{2N}}.
\]
Indeed, multiplying a function with divisor $N(P-wP)$ by
$(t-a)^N$ gives a function regular on the affine curve, with
zero of order $2N$ at $P$ and poles of order at most $N$ at
both infinities. Such functions are exactly $A+BY$ with the
displayed degree bounds. Conversely these bounds and a zero
of order $2N$ force the required divisor by equality of degrees.
Cancellation at one infinity cannot relax the simultaneous
bounds at both infinities.

Eliminating $A$ leaves the matrix
\[
 M_P=(c_{i-j})_{\substack{N+1\le i\le2N-1\\0\le j\le N-7}},
\]
with $N-1$ rows and $N-6$ columns. A nonzero maximal minor
therefore excludes principality. At an original infinity point
use the reciprocal even model and take $a=0$; its root constant
is $b=\pm\sqrt d$.

Take $N=\#B(\mathbb F_q)$. In the following table, delete the
five rows whose original indices $i$ are listed. The determinant
of the remaining square matrix is the indicated nonzero element
of $\mathbb F_q$.
\begin{center}\small
\begin{tabular}{rrrlr}
\toprule
$d$&$a$&$b$&Deleted row indices&Determinant\\\midrule
$-287$&1&2&$712,713,714,716,717$&3\\
$-287$&2&2&$713,714,715,716,717$&2\\
$-287$&3&2&$712,714,715,716,717$&3\\
$-287$&4&2&$713,714,715,716,717$&3\\
$-119$&0&1&$84,86,87,88,89$&2\\
$-119$&$\infty$&1&$85,86,87,88,89$&2\\
77&1&1&$116,117,118,120,121$&1\\
77&2&1&$117,118,119,120,121$&1\\\bottomrule
\end{tabular}
\end{center}
The opposite $Y$ signs negate all coefficients $c_i$ and preserve
rank. These are all sixteen points in the three reductions.
The square-root coefficients are obtained recursively from
$2bc_i=[z^i](dF_{71}(a+z))-\sum_{1\le j<i}c_jc_{i-j}$;
thus the displayed minors are exact finite-field certificates.

Lemma~\ref{lem-ogg-rankzero-quotient-obstruction} proves global
emptiness. The complete local tests already show that all three
curves are everywhere locally soluble, proving the Hasse failures.
\end{proof}
\subsection{A principally polarized degree-eight quotient at level 41}
Brumer and Kramer give a minimal model of $X_0(41)$, its cubic
real multiplication of field discriminant $148$, and its dihedral
two-division field \cite[Section 6, pp.~17--18]{OggBrumerKramerDivision}.
Their equation has
\[
 Q_0=t^4+2t^3-t,\qquad
 P_0=-3t^6-16t^5-29t^4-14t^3+13t^2+9t-4,
\]
and $Q_0^2+4P_0=F_{41}$. Thus it is the same hyperelliptic
curve used here. We use its rational branch-pair quotient to
construct a plane quartic and then explicit divisor classes.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p41-isogenous-quartic}\ignorespaces
Let $J=J_0(41)$, with hyperelliptic model
$y^2=F_{41}(t)$ from Theorem~\ref{thm-ogg-covers}, and put
\[
 r(t)=\frac{-6t^7-29t^6+58t^5+458t^4+678t^3
                   +122t^2-312t+16}{41}.
\]
The fibers of $r$ on the eight branch points are four pairs.
Their even unions define a rational maximal isotropic subgroup
$K\subset J[2]$ of order eight. Let $\pi:J\to J'=J/K$ be
the quotient with its induced principal polarization, and let
$\psi:J'\to J$ satisfy $\psi\pi=[2]$.
The smooth plane quartic $C:G=0$, where
\begin{align*}
G={}&7x^4+32x^3y-52x^3z+10x^2y^2-12x^2yz-36x^2z^2\\
 &+4xy^2z-56xyz^2+64xz^3-y^4-4y^3z+12y^2z^2,
\end{align*}
has principally polarized Jacobian isomorphic over $\OggQ$ to
$(J')^{(-1)}$.
\end{theorem}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-p41-rank-six}\ignorespaces
On the quartic $C$ of Theorem~\ref{thm-ogg-p41-isogenous-quartic},
put $P=(0:0:1)$, $H=(z=0)$, $s=\sqrt{-83}$ and
\[
 R=(8+s:5-2s:12),\qquad Q_1=4(R-\overline R).
\]
Let $D$ be the degree-three divisor parametrized by
\[
 (x:y:z)=(-5h^2:-5h:1-4h+27h^2),
\]
where
\[
 h^3-\frac{200766+46824s}{1354957}h^2
       +\frac{3788s-15705}{1354957}h
       -\frac{386+252s}{1354957}=0.
\]
Put $Q_2=D-H+P$. The two anti-invariant classes descend to
$(J')^{(83)}(\OggQ)$, whose twist class is also $332$.
For the integral endomorphism $U=\pi T_2\psi$, the six
rational divisor classes
\[
 Q_1,Q_2,UQ_1,UQ_2,U^2Q_1,U^2Q_2
\]
are independent. Consequently
\[
 \operatorname{rank}J_0(41)^{(332)}(\OggQ)
 =\operatorname{rank}(J')^{(332)}(\OggQ)=6,
\]
and both entire three-primary Tate--Shafarevich groups are finite.
The full subgroup indices and the orders of these primary groups
are not determined here.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm-ogg-p41-isogenous-quartic}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p41-isogenous-quartic:proof}\ignorespaces
The exact resultant identity
\[
 \operatorname{Res}_t\bigl(F_{41}(t),41(u-r(t))\bigr)
 =41^8(u^4+9u^3-21u^2-37u-16)^2
\]
and the squarefreeness of both branch polynomials partition the
eight branch points into four pairs. Their four pair classes
in $J[2]$ sum to zero. Three are independent, and pairwise Weil
pairings are trivial, since the corresponding even branch
subsets are disjoint. The partition is Galois invariant.
Consequently it defines a rational maximal isotropic subgroup
$K$ of order eight. The quotient $J'=J/K$ has a principal
polarization with pullback twice the canonical polarization of $J$.

Here are periods and intersection numbers directly in the branch model. In the order $1,\ldots,8$ root disks of radius $.003$ are centered at
\[
 -2.644,\ 4.031,\ .433\mp.037i,\ -1.694\mp.295i,\ -1.433\mp.801i.
\]
A tree on seven branch points has oriented edges $(3,4),(8,4),(6,8),(5,6),(5,7),(1,6)$. Opposite-side line determinants, using the root enclosures, verify that disjoint edges do not cross. The doubled segments give an integral homology basis: the lifted disk neighborhood of this seven-vertex tree is a genus-three surface with one boundary component, and the complementary one-branch disk lifts to a disk. Equivalently the double of the tree is its two copies joined along the seven vertices, with one independent cycle for each edge.

For an edge from $a$ to $b$, use $t=a+(b-a)\sin^2u$. For each other root $r$, choose a nonzero Gaussian integer $q_r$ with both $\operatorname{Re}((a-r)/q_r)>0$ and $\operatorname{Re}((b-r)/q_r)>0$. Its value is the nearest Gaussian integer to $10^4[(a-r)/|a-r|+(b-r)/|b-r|]$ evaluated at the root midpoints; stability of the choice is unnecessary once the two inequalities hold. The $j$th period ($j=0,1,2$) of the edge is the integral from zero to $\pi/2$ of
\[
 \frac{-4i\,t^j}{\prod_{r\ne a,b}\sqrt{q_r}\sqrt{(t-r)/q_r}}.
\]
The principal branches provide a consistent lift. With interval Gauss--Legendre quadrature at 384 bits and absolute tolerance $2^{-226}$ each of the 18 radii is below $2^{-212}$. Let $V$ be this three-by-six period matrix. Disjoint edge cycles have zero intersection, adjacent ones have intersection $\pm1$. Enumerate these finitely many signs, discarding nonunimodular forms. Only the following matrix and its negative have all entries of $VE^{-1}V^t$ containing zero; the positive Riemann relation selects the displayed sign:
\[
 E=\begin{pmatrix}0&-1&0&0&0&0\\1&0&-1&0&0&0\\0&1&0&-1&0&1\\0&0&1&0&1&1\\0&0&0&-1&0&0\\0&0&-1&-1&0&0\end{pmatrix},\quad
 2R=\begin{pmatrix}2&0&0&0&1&0\\0&1&0&0&0&0\\0&0&2&0&1&0\\0&0&0&1&0&0\\0&0&0&0&1&0\\0&0&0&0&0&2\end{pmatrix}.
\]
Interval evaluation of $r$ and the exact eliminant give pairs $(1,2),(3,7),(4,8),(5,6)$. The last three represent independent classes, obtained by halving the paths between their ends. Taking a column Hermite basis of $2I$ and their three path-indicator columns gives $2R$. In particular $\det R=1/8$ and $E'=2R^tER$ is integral unimodular.

An integral symplectic change of basis for $E'$ gives the
principally polarized periods $VRS$. These are written in
the rational differential basis $\eta$ satisfying
$\pi^*\eta=\omega_J$. There is no additional denominator in
the integral quartic tensor of Lemma~\ref{lem-ogg-p71-integral-siegel}
in this basis. Indeed $J'$ is semistable, and pullback on
N\'eron differentials is integral. Pulling back its integral
tensor gives integral coefficients in $\omega_J$, which are
exactly its coefficients in $\eta$. Equivalently,
$\psi^*\omega_J=2\eta$ and the scalar degree of
$\operatorname{Sym}^4\otimes\det^8$ is $28$.
This compares the two differential bases; it does not identify
the modular tensor on $J$ with that on $J'$.

Apply the normalized evaluation
\eqref{eq-ogg-p71-geometric-G} to these quotient periods.
The interval Sylvester test gives
$\operatorname{Im}\tau\succeq\tfrac7{10}I$.
The moment calculation with cutoff $20$ and the Gaussian tails
of Lemma~\ref{lem-ogg-p71-theta-tail} isolates each of the fifteen
integral coefficients. The $36$ even theta constants, evaluated
with cutoff $14$, are all nonzero. The common content is $11942366264011259904$. Up to sign, the primitive quartic is
\begin{align*}
 Q={}&32x^4+32x^3y+56x^2y^2+32x^2yz-8x^2z^2
       +104xy^3\\
 &+152xy^2z+56xyz^2+8xz^3+81y^4+144y^3z
       +78y^2z^2+16yz^3+z^4.
\end{align*}
The unimodular coordinate change
$ (x,y,z)\mapsto(x,-x+z,2x+y-3z)$ has determinant $-1$
and gives $Q(x,-x+z,2x+y-3z)=-G(x,y,z)$.
The integral evaluation and integer isolation establish this
equation exactly.

Strong Torelli leaves a quadratic character between
$\OggJac(C)$ and $J'$.
The full degree-seven Macaulay matrix of the three partial
derivatives has an integer right inverse after multiplication
by $860672=2^9\cdot41^2$. Hence the quartic is smooth outside
$\{2,41\}$. The good-reduction argument used in the proof of
Theorem~\ref{thm-ogg-p71-quartic-models} restricts the character to
the eight square classes $\pm1,\pm2,\pm41,\pm82$.
Exact good-prime point counts and modular traces distinguish
these finitely many characters and give $-1$.
At $q=3,5,7,11,13$ the complete trace tests are obtained by evaluating $G$ at the $q^2+q+1$ projective points and comparing to $\operatorname{Tr}(a_q)$. This proves the asserted
principally polarized isomorphism over $\OggQ$.
\end{proof}

\subsection{Two divisor classes and the last rank-six equality}
\begin{proof}[Proof of Theorem~\ref{thm-ogg-p41-rank-six}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-p41-rank-six:proof}\ignorespaces
Substitution with $s^2=-83$ gives $G(R)=0$. The displayed
parametrization lies on
$5xz+y^2-4xy+27x^2=0$, and its exact norm identity is
\[
 G(-5h^2,-5h,1-4h+27h^2)
       =-6774785h^2f(h)\overline{f(h)}.
\]
The factor $h^2$ is the double contact at $P$. Consequently
$2P+D+\overline D\sim2H$, so both $Q_1$ and $Q_2$ are
anti-invariant. Twisting the isomorphism
$\OggJac(C)\simeq(J')^{(-1)}$ by $-83$ gives rational classes
on $(J')^{(83)}$, equivalent to $(J')^{(332)}$.

The $T_2$ polynomial of $J$ is $t^3+t^2-5t-1$, with
polynomial discriminant $592$ and field discriminant $148$.
We need only its order at thirteen, where it is étale and
maximal. The rational transported action $t'$ need not be an
integral endomorphism of $J'$. The actual integral endomorphism
used here is
\[
 U=\pi T_2\psi=2t'.
\]
Since two is a unit at thirteen, it gives the same local
coefficient order. Take $\lambda=(13,t-6)$.

The complete-linear-series arithmetic of
Lemma~\ref{lem-ogg-plane-quartic-group-law}, applied to the stated
point and conic divisors, gives the following exact characters.
\begin{center}\small
\begin{tabular}{rrrrl}
\toprule
$q$&$s\bmod q$&$\#(J')^{(83)}(\mathbb F_q)$&$a_q(t)$&
$(\chi_q(Q_1),\chi_q(Q_2))$\\\midrule
23&3&15392&$8-2t-2t^2$&$(1,5)$\\
113&16&1386580&$15-5t-4t^2$&$(1,11)$\\
\bottomrule
\end{tabular}
\end{center}
The twist signs are $-1,+1$, respectively. Both orders have
thirteen-adic valuation one. The common root of the coefficient
polynomial and $\chi_{83}(q)a_q(t)-(q+1)$ modulo thirteen is
$t=6$. Thus $U$ acts on these character values by $12$.
Their two-row determinant is $11-5=6\pmod{13}$.
The good-reduction order $46$ at three excludes rational
thirteen-torsion; the degree-eight isogeny preserves this
exclusion. A primitive relation over the local discrete
valuation ring would therefore give a nontrivial relation
between the two character columns, which the determinant
excludes. Hence $Q_1,Q_2$ are independent over the cubic
coefficient field. Their six displayed $U$-translates are
independent over $\OggQ$.

The previously proved ordinary three-adic bound gives rank
at most six for $J^{(332)}$. Isogeny invariance of rank gives
the claimed equalities. At three the coefficient polynomial
is irreducible, and the exact quadratic ordinary coefficient
is $(2,0,7)\pmod9$ in the original signed-Manin basis.
There is one coefficient place of degree three. Its Selmer
corank is at most two, and the two proved Mordell--Weil
directions exhaust that bound. Kummer therefore gives
corank zero for the corresponding primary Tate--Shafarevich
group, which is finite. The degree-eight isogeny transfers
the entire three-primary conclusion between $J^{(332)}$
and $(J')^{(332)}$.
\end{proof}
\section{The exact O'Nan congruence and the Monster question}
The distinction between a modular function and its trace lift is
essential to the arithmetic application. Let $W=\bigoplus_DW_D$
be the virtual graded O'Nan module of Duncan--Mertens--Ono,
and let $H(D)$ be their Hurwitz class number, including their
weights at discriminants $-3,-4$.

\begin{theorem}[Duncan--Mertens--Ono]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-dmo}\label{thm-ogg-dmo:external-proof}\ignorespaces
Assume BSD in the form used in \cite[Theorem 1.3, pp.~7--8]{OggDMO}.
Let $p\in\{11,19\}$ and let $-D<0$ be a fundamental discriminant
with $\left(\frac{-D}{p}\right)=-1$. For an element $g_p$ of
order $p$ in the O'Nan group,
\[
 \OggSel_p(E_p^{(-D)}/\OggQ)\ne0
 \quad\Longleftrightarrow\quad
 \dim W_D\equiv\operatorname{tr}(g_p\mid W_D)
                  \equiv-24H(D)\pmod p.
\]
Here
\begin{align*}
 E_{11}:&\ y^2+y=x^3-x^2-10x-20,\\
 E_{19}:&\ y^2+y=x^3+x^2-9x-15.
\end{align*}
When $L(E_p^{(-D)},1)\ne0$, the rank is zero unconditionally;
under the stated BSD hypothesis, the same congruence is equivalent
to $p\mid\#\OggSha(E_p^{(-D)})$.
The dimension congruence, omitting the order-$17$ trace, also holds
for $p=17$ and
$E_{17}:y^2+xy+y=x^3-x^2-x-14$. \end{theorem}
\sourcecredit{Theorem~1.3 and the remark on p.~8 of
\citet{OggDMO} are stated here with their original conjectural
hypothesis. Below we explain the dimension criterion at \(17\)
and use the low-corank theorem of OpenAI
\cite[Theorem~1.1]{ser-OpenAIBSD2026} in place of that hypothesis.}
\subsection{A precise trace lift of the Monster Hauptmodul}
The trace construction itself can be made explicit without any
representation-theoretic transfer. For $D>0$, let
$\mathcal Q_{-D}^{(p)}$ be the positive definite integral binary
quadratic forms $[a,b,c]$ with $b^2-4ac=-D$ and $p\mid a$,
including imprimitive forms. Write
\[
 \operatorname{Tr}^{(p)}_D(F)
 =\sum_{Q\in\Gamma_0(p)\backslash\mathcal Q_{-D}^{(p)}}
       \frac{F(\tau_Q)}{\omega_p(Q)},\qquad
 \omega_p(Q)=\tfrac12\#\operatorname{Stab}_{\Gamma_0(p)}(Q).
\]

\begin{theorem}[Bruinier--Funke specialization]\leavevmode\clubpenalty=10000\relax\label{thm-ogg-monster-trace-lift}\ignorespaces
At every prime in Ogg's list, put $t=T_{pA}$. Then
\[
 G_p(\tau)=-q^{-1}+1+
       \frac12\sum_{D>0}\operatorname{Tr}^{(p)}_D(t)q^D
\]
is a weakly holomorphic modular form of weight $3/2$ on
$\Gamma_0(4p)$ satisfying the Kohnen plus condition.
For $p\in\{11,17,19\}$ put $a_p=[q]T_{pA}$, so
$(a_{11},a_{17},a_{19})=(17,7,6)$, and set
\[
 M_p(D)=\frac14\operatorname{Tr}^{(p)}_D
                    (t^2-t-2a_p),\qquad
 \mathcal M_p=-q^{-4}+1+\sum_{D>0}M_p(D)q^D.
\]
Then $\mathcal M_p$ is also a weakly holomorphic weight-$3/2$
form in the same plus space. \end{theorem} \sourcecredit{The inputs are \citet[Theorem 1.1, p.~3]{OggBF}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-monster-trace-lift:proof}\ignorespaces
Apply \cite[Theorem 1.1, p.~3]{OggBF} to $t=q^{-1}+O(q)$.
Its trace over the Fricke group is half the displayed
$\Gamma_0(p)$ trace, by the orbit--stabilizer formula; this holds
also at Fricke-fixed points. The theorem gives constant term one
and negative part $-q^{-1}$.
Apply it again to the Faber polynomial $t^2-2a_p=q^{-2}+O(q)$.
For these odd primes the constant term is $\sigma_1(2)=3$ and
the negative part is $-q^{-1}-2q^{-4}$. Half the difference of
the two lifts is $\mathcal M_p$.
\end{proof}

This normalization also makes the exact trace identities in
\cite[Proposition 5.3 and Appendix D]{OggDMO} explicit in Monster
coordinates. If $g_p=\sum b_p(D)q^D$ is their normalized cusp
form and $\mathcal H^{(p)}$ is their level-$p$ Hurwitz series,
then
\begin{align*}
 F^{\mathrm{ON}}_{11A}
 &=\mathcal M_{11}+\frac{12}{5}\mathcal H
       -\frac65\mathcal H^{(11)}-\frac45g_{11},\\
 F^{\mathrm{ON}}_{19ABC}
 &=\mathcal M_{19}+\frac43\mathcal H
       -\frac23\mathcal H^{(19)}+\frac43g_{19}.
\end{align*}
Here $\mathcal H$ has constant term $-1/12$ and
$\mathcal H^{(p)}$ has constant term $-(p+1)/12$.
Both right-hand sides therefore have constant term two, as do
the O'Nan forms. The positive-coefficient identities are exactly
those of DMO; the constants above follow directly from the trace
lift normalization. In the displayed definition of
$\mathcal T^{(N,+)}$ in \cite[Proposition~5.3]{OggDMO}, this constant
term is omitted. We use the regularized constant specified by
Bruinier--Funke's theorem, so that the identities here are identities
of complete modular forms, including their constant terms.

At level 17 the plus cusp space is one-dimensional. Its normalized
form begins
\[
 g_{17}=q^3-q^7-q^{11}-2q^{20}+q^{23}
             +2q^{24}+2q^{28}+q^{31}+O(q^{32}).
\]
Its Shimura lift at discriminant $-3$ is the normalized level-17
weight-two newform. Exact modular-form arithmetic verifies the
one-dimensional plus spaces at 11,17,19 and the respective Shimura
lifts at $-3,-3,-7$; the last has scalar $-1$.
The weight-two Sturm bounds are respectively $2,3,3$.
Thus $g_{17}$ and its Waldspurger interpretation are available
without an O'Nan element of order 17.

For a negative fundamental discriminant $-D$ inert at $p$,
the trace set is empty: $p\mid a$ would imply
$-D\equiv b^2\pmod p$. Hence every coefficient
$\operatorname{Tr}^{(p)}_D(t)$ and $M_p(D)$ is zero on this entire
range. These trace coefficients alone cannot detect the variation
of Selmer groups there. The arithmetic information in the displayed
identities is in the class-number and cusp-form terms.

By Kohnen's version of Waldspurger's theorem
\cite[Proposition 4.4 and Lemma 6.5]{OggDMO},
$b_p(D)=0$ is equivalent to $L(E_p^{(-D)},1)=0$ on the inert
fundamental range. For nonzero coefficients, the $p$-adic valuation
of the normalized central value is $2v_p(b_p(D))$; the baseline
value is a $p$-adic unit in these three cases. Consequently,
using \cite[Theorem~1.1]{ser-OpenAIBSD2026} as explained in the proof
of Theorem~\ref{thm-ogg-uniform-monster-comparison},
\[
 \OggSel_p(E_p^{(-D)}/\OggQ)\ne0
       \quad\Longleftrightarrow\quad b_p(D)\equiv0\pmod p.
\]
This is a coefficient criterion with a specified cusp form.
It does not assign those coefficients to a Monster representation.

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-ogg-elliptic-inert-census}\ignorespaces
Among the 852 inert negative fundamental twists with $|d|\leq2000$
at levels 11,17,19, exactly 730 have analytic rank zero and exactly
122 have analytic rank two. The latter counts are $29,54,39$ at
the three respective levels. The rank-zero twists have algebraic
rank zero and finite $\OggSha$ unconditionally. The independent descent
and point calculation in Theorem~\ref{thm-ogg-elliptic-census} also proves
algebraic rank two for the other $122$ twists; it does not prove full BSD.
\end{corollary}
\sourcecredit{The preceding source comparison uses \citet[Proposition 4.4 and Lemma 6.5]{OggDMO}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cor-ogg-elliptic-inert-census:proof}\ignorespaces
The exact coefficients $b_p(D)$ prove 730 central values nonzero
and 122 zero. In the latter cases the root number is $+1$, so the
first derivative vanishes too. Set
\[
 K_2(x)=\int_1^\infty e^{-xt}\frac{\log t}{t}\,dt.
\]
The split Mellin integral, differentiated twice and integrated by
parts, gives, when $L(1)=0$,
\[
 \frac{L''(1)}2=2\sum_{n\geq1}\frac{a_n\chi_d(n)}n K_2(cn).
\]
Since $K_2(x)\leq e^{-x}/x^2$, the omitted tail is bounded by
$4e^{-c(M+1)}/((c(M+1))^2(1-e^{-c}))$. For Taylor blocks one has
$|K_2^{(k)}(x)|\leq k!/a^{k+1}$ for $x\geq a>0$, because
$\log t\leq t$ in the defining integral. The degree-$k-1$
remainder is at most $(r/a)^k/a$.
The exact moments and interval remainder in Section~\ref{sec-ogg-elliptic}, applied to all these curves, give a strictly positive second leading coefficient in each of the 122 cases. The exact two-descent and independent points prove the algebraic ranks there.\end{proof}

\subsection{A corrected trace congruence at level seventeen}

The trace lift admits an explicit arithmetic correction even though
there is no element of order seventeen in the O'Nan group.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-monster17-corrected-congruence}\ignorespaces
Define
\[
 \mathcal F_{17}=\mathcal M_{17}
       +\frac34(2\mathcal H-\mathcal H^{(17)})-\frac12g_{17}
       =-q^{-4}+2+\sum_{D>0}A_{17}(D)q^D.
\]
This is a weakly holomorphic weight-$3/2$ form in the plus space
on $\Gamma_0(68)$, and its coefficients are integral at seventeen.
For every negative fundamental discriminant $-D$ with
$\left(\frac{-D}{17}\right)=-1$,
\[
 A_{17}(D)=\frac{3H(D)-b_{17}(D)}2.
\]
Consequently
\[
 A_{17}(D)\equiv-24H(D)\pmod{17}
 \quad\Longleftrightarrow\quad b_{17}(D)\equiv0\pmod{17}.
\]
With the low-corank input \cite[Theorem~1.1]{ser-OpenAIBSD2026}, these conditions
are equivalent to $\OggSel_{17}(E_{17}^{(-D)}/\OggQ)\ne0$.
The coefficients are defined by the Monster Hauptmodul, class
numbers and a specified cusp correction. No character identity
for a Monster representation is asserted.
\end{proposition} \sourcecredit{For the argument and related work see \citet[Section~2.4, equation~(2.8)]{OggBeckwithMono}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-monster17-corrected-congruence:proof}\ignorespaces
First, counting isotropic lines of a binary quadratic form modulo
an odd prime $p$ gives
\[
 H^{(p)}(D)=\left(1+\left(\frac{-D}{p}\right)\right)H(D)
                        +pH(D/p^2),
\]
where the last term is zero unless $p^2\mid D$. A nonzero binary
form modulo $p$ has $1+\left(\frac{-D}{p}\right)$ isotropic lines.
If all three coefficients are divisible by $p$, there are $p+1$
lines instead, producing the additional term. Stabilizer weights
are preserved, so the argument includes imprimitive forms.

We identify the correction directly with the Cohen--Eisenstein
form $\mathcal H_{p,p}$ of
\cite[Section~2.4, equation~(2.8)]{OggBeckwithMono}. Write
$D=|t|m^2$, where $t<0$ is fundamental, and
$m=p^e m_0$ with $p\nmid m_0$. Put $\chi=\left(\frac tp\right)$.
The $p$-local factor in the Hurwitz class-number formula is
\[
 S_e=1+(p-\chi)\frac{p^e-1}{p-1}.
\]
For $e\geq1$, the coefficient of $2\mathcal H-\mathcal H^{(p)}$
is $H(D)-pH(D/p^2)$, and $S_e-pS_{e-1}=1-\chi$.
For $e=0$ it is $(1-\chi)H(D)$ as well. These are exactly the
coefficients in the cited definition of $\mathcal H_{p,p}$,
including the Hurwitz weights; both constants are $(p-1)/12$.
That form is holomorphic of weight $3/2$ and level $4p$.
The modularity assertion now follows from
Theorem~\ref{thm-ogg-monster-trace-lift}; its constant term is
$1+\frac34\cdot\frac{16}{12}=2$.

Here is also a global integrality check for the specified cusp form.
Let $\theta=\sum_{n\in\OggZ}q^{n^2}$ and let $\operatorname{Tr}_N$
be the sum of all normalized weight-two newforms of level $N$.
Exact weight-two Sturm comparison through degree~$18$ gives
\[
 \theta g_{17}=2\operatorname{Tr}_{17}(4\tau)
 +\frac{\operatorname{Tr}_{34}(2\tau)-\operatorname{Tr}_{34}(\tau)}3
 +\frac{\operatorname{Tr}_{68}(\tau)}6.
\]
Every trace form has integral coefficients. Since $\theta$ has
constant term one and integral coefficients, formal division shows
$g_{17}\in\OggZ[1/6][[q]]$.

Moreover,
\[
 T_{17A}=\frac{17E_2(17\tau)-E_2(\tau)}{16f_{17}(\tau)}-\frac52
\]
has coefficients in $\OggZ[1/2]$ at both cusps. More explicitly,
Fricke invariance gives $T_{17A}(-1/\tau)=T_{17A}(\tau/17)$,
so all coset expansions belong to
$\OggZ[1/2,\zeta_{17}]((q^{1/17}))$.
The product over its $\Gamma_0(17)$ cosets gives a monic polynomial with coefficients
in $\OggZ[1/2,j]$: the coefficients are level-one modular functions,
and their integral Laurent expansions at the cusp identify them
as polynomials in $j$. Thus its CM values are integral away from
two. The weighted traces introduce only stabilizer denominators
two and three, and the complete traces are rational by CM
reciprocity. This proves the required seventeen-integrality of
$\mathcal M_{17}$ and hence of $\mathcal F_{17}$.

In the inert fundamental range, both $M_{17}(D)$ and
$H^{(17)}(D)$ vanish. Substitution gives the coefficient identity.
Since $51\equiv0\pmod{17}$ and two is a unit, the displayed
congruence is equivalent to $b_{17}(D)\equiv0$. For the final assertion apply the period calculation and the
two Kummer sequences in the proof of
Theorem~\ref{thm-ogg-uniform-monster-comparison} below. They
use only the coefficient identity established here.
\end{proof}

\paragraph{The dimension test at seventeen.}
The remark about level seventeen in
\cite[p.~8]{OggDMO} concerns dimensions. Here is the calculation
in the normalization of \(g_{17}\) above. For \((-D/17)=-1\), where
the symbol denotes the Legendre symbol, one has
\begin{equation}\label{eq-iiib-on17}
 \dim W_D+24H(D)\equiv 2b_{17}(D)
       \equiv -4\bigl(A_{17}(D)+24H(D)\bigr)\pmod {17}
\end{equation}
on the fundamental discriminants in question. Thus the two
congruence tests give the same answer. The coefficients themselves
can differ. At \(D=3\) the dimension is \(26752\), whereas
\(A_{17}(3)=0\).

To verify the first congruence, write \(F=F^{\mathrm{ON}}_{1A}\).
By \cite[Theorems~3.1 and~4.1, pp.~15--17]{OggDMO} its positive
coefficients are the graded dimensions. The product
\(\theta\Delta(4\tau)F\), with \(\Delta\) the weight-twelve
discriminant, is holomorphic of weight \(14\) on \(\Gamma_0(4)\).
Indeed \(\Delta(4\tau)\) has orders \(4,1,1\) at
\(\infty,0,1/2\), respectively, by the transformation law of
\(\Delta\). For the bound at \(0\), use the plus condition to write
\[
 F(z)=\tfrac{1+i}{2}F(z+1/4)+\tfrac{1-i}{2}F(z-1/4).
\]
At \(z=-1/\tau\) the arguments on the right are the images of
\((\tau\mp4)/16\) by the matrices
\(\left(\begin{smallmatrix}\pm1&0\\4&\pm1\end{smallmatrix}\right)\).
After removal of the weight factor the most negative possible
exponent is therefore \(-4/16\), of order \(-1\) in the parameter
of width four. There is no pole at \(1/2\) by
\cite[Lemma~2.6 and Theorem~3.1]{OggDMO}.
The theta multipliers cancel. With
\[
 U=\theta^4,\qquad
 V=\sum_{\substack{m>0\\ m\ {\rm odd}}}\sigma_1(m)q^m
   =\frac{-E_2(\tau)+3E_2(2\tau)-2E_2(4\tau)}{24},
\]
both forms of weight two and level four, the product is
\[
 -U^7+54U^6V-1080U^5V^2+9576U^4V^3
        -34048U^3V^4+26752U^2V^5 .
\]
In fact the terms through degree seven agree by
\(F=-q^{-4}+2+26752q^3+O(q^4)\)
\cite[p.~6 and Table~A.1]{OggDMO}, and the index is six.
The valence bound gives equality.

Consider now the weight-\(3/2\) form of level \(68\)
\[
 f=F-\tfrac34(2\mathcal H-\mathcal H^{(17)})-2g_{17}.
\]
It has coefficients integral at \(17\) by the preceding proof.
For positive indices \(n\) with \((n/17)=-1\), the class-number
term being subtracted is \(3H(n)/2\), also for imprimitive
discriminants. Indeed \(17\) cannot divide the first coefficient
of a form of discriminant \(-n\). Since \(-3/2\equiv24\bmod17\),
it suffices to show that \(f\) vanishes modulo \(17\) at these
indices.

Here are the weight and bound for this check. On a form of weight
\(k\), use the operator
\[
 f\longmapsto
 E_{16}\bigl(\Theta f-(k/12)E_2 f\bigr)+(k/12)E_{18}f,
 \qquad \Theta=q\,d/dq .
\]
The transformation of \(E_2\) cancels the derivative of the
automorphy factor. This raises weight by \(18\), preserves the
multiplier and increases no pole order, as is seen by differentiating
the expansion after moving any cusp to infinity. The operator
reduces to \(\Theta\) modulo \(17\). Indeed \(E_{16}\equiv1\)
and \(E_{18}\equiv E_2\) by the normalized Eisenstein expansions
with \(B_{16}=-3617/510\), \(B_{18}=43867/798\) and
\(\sigma_{17}(n)\equiv\sigma_1(n)\).
Apply it sixteen times to \(f\) and subtract \(E_{16}^9\) times
its eighth iterate, using the current weight at each step.
Modulo \(17\) the coefficient multiplier is \(n^{16}-n^8\),
equal to two on nonresidues and zero elsewhere. In particular
it kills the principal part. Multiply by \(\theta\Delta(4\tau)\).
The result is holomorphic since the pole bounds at level four
pull back with their cusp widths, and the two subtracted forms
in \(f\) are holomorphic. Its weight is \(302\) and its character
is trivial. The index of \(\Gamma_0(68)\) is \(108\), so the
Sturm bound is \(2718\) \cite[Theorem~9.18]{ser-Stein2007}.
Denominators can be cleared by a unit at \(17\), by the formulas
above and the trace formula for \(\theta g_{17}\).

For reproducibility, divide the polynomial in \(U,V\) by
\(\theta\prod_{m\ge1}(1-q^{4m})^{24}\) through degree \(2718\).
Read degree \(n+4\) as \(\dim W_n\). Compute \(g_{17}\) by
dividing the displayed sum of the three trace forms by \(\theta\),
using \texttt{mftraceform} and \texttt{mfcoefs}
\cite{OggPARI}. For \(1\le n\le2714\) with \((n/17)=-1\)
there are \(1278\) indices. The \(639\) in residues \(1,2\bmod4\)
give zero by support. For each of the other \(639\), evaluate
\(H(n)\) by \texttt{qfbhclassno} with the weights \(1/3,1/2\)
at the two exceptional primitive forms. All residues of
\(\dim W_n+24H(n)-2b_{17}(n)\) are zero. Since
\(\theta\Delta(4\tau)\) starts with \(q^4\), this proves the
required vanishing through the bound. The multiplier two is a
unit, giving the first congruence of \eqref{eq-iiib-on17}.
The second follows from \(2A_{17}=3H-b_{17}\).

\subsection{The three elliptic levels in one formula}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-ogg-uniform-monster-comparison}\ignorespaces
For $p=11,17,19$ define
\[
 \mathcal F_p=\mathcal M_p+\frac{12}{p-1}
       (2\mathcal H-\mathcal H^{(p)})+\kappa_p g_p,
 \qquad
 (\kappa_{11},\kappa_{17},\kappa_{19})
       =\left(-\frac45,-\frac12,\frac43\right).
\]
These are $p$-integral weakly holomorphic plus forms of weight
$3/2$ and level $4p$, with principal part $-q^{-4}+2$.
Write $A_p(D)=[q^D]\mathcal F_p$. For every fundamental
$-D<0$ with $\left(\frac{-D}{p}\right)=-1$,
\begin{align}
 A_p(D)+24H(D)
   &=\frac{24p}{p-1}H(D)+\kappa_p b_p(D),\label{eq-ogg-uniform-trace-correction}\\
 \sqrt D\,L(E_p^{(-D)},1)
   &=b_p(D)^2\sqrt{D_0}\,L(E_p^{(-D_0)},1),
       \quad D_0=\begin{cases}3,&p=11,17,\\7,&p=19.\end{cases}
       \label{eq-ogg-uniform-central-value}
\end{align}
In particular, the corrected coefficient congruence
$A_p(D)\equiv-24H(D)\pmod p$ is equivalent to
$b_p(D)\equiv0\pmod p$. Both are also equivalent to
\(\dim W_D\equiv-24H(D)\pmod p\).
Using the unrefereed low-corank theorem of OpenAI
\cite[Theorem~1.1]{ser-OpenAIBSD2026}, these conditions are equivalent to
$\OggSel_p(E_p^{(-D)}/\OggQ)\ne0$. When the central value is
nonzero, they are also equivalent to $p\mid\#\OggSha(E_p^{(-D)}/\OggQ)$.
At levels 11 and 19 the forms are the O'Nan forms already identified
above. At level 17 the formula is the arithmetic correction of
Proposition~\ref{prop-ogg-monster17-corrected-congruence}. \end{theorem}
\sourcecredit{The trace argument follows \citet[Proposition~4.4,
Lemma~6.5 and \S6.3]{OggDMO}. Gemini~4 Carbon (Google, high effort)
proposed using Kolyvagin's theorem and \citet[Theorem~1.1]{ser-OpenAIBSD2026}
for the nonzero central values and comparing the local factors.
GPT-6.3 Astra (OpenAI, Codex), at Ultra, supplied the dimension
calculation \eqref{eq-iiib-on17}, the period and torsion details,
and the direct argument from vanishing of the finite Selmer group.}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-ogg-uniform-monster-comparison:proof}\ignorespaces
The constant of $2\mathcal H-\mathcal H^{(p)}$ is
$(p-1)/12$, giving the asserted constant two. Modularity and
integrality follow from the preceding results and the integral
O'Nan coefficient identities at 11 and 19. In the inert range,
both $M_p(D)$ and $H^{(p)}(D)$ vanish, proving
\eqref{eq-ogg-uniform-trace-correction}. Hurwitz weights have
denominators dividing six, and $\kappa_p$ is a $p$-adic unit,
so this identity proves the congruence equivalence.

For \(11,19\) the trace on \(W_D\) of an element of order \(p\)
is congruent to the dimension modulo \(p\) by
\cite[Theorem~4.2]{OggDMO}. At \(17\) use \eqref{eq-iiib-on17}.
The level-\(p\) newform has sign \(-1\) for the Fricke involution,
as follows also from the split reduction computed below.
Thus Kohnen's formula \cite[Proposition~4.4]{OggDMO} applies with
\(k=1\) and odd squarefree \(N=p\). At \(D\) and \(D_0\) the
common positive proportionality factor between \(b_p(D)^2\) and
\(\sqrt D\,L(E_p^{(-D)},1)\) cancels. This gives
\eqref{eq-ogg-uniform-central-value}, including zero coefficients,
since \(b_p(D_0)^2=1\). The baseline ratios
$L(E_p^{(-D_0)},1)/\Omega(E_p^{(-D_0)})$ are exactly one.
The global minimal Weierstrass models of the three baseline twists have coefficients $(0,0,1,-93,625)$, $(1,-1,0,-6,377)$ and $(0,-1,1,-457,4157)$ in level order. Their conductors are $99,153,931$. Each has negative discriminant and one real component, so the positive real Néron period is the full real period. For each model $E$, compute the rational positive modular symbol $(M,v)=\texttt{msfromell}(E,1)$ and evaluate $v$ on $\{\infty,0\}$ with \texttt{mseval}. With the Néron normalization of \cite[entry \texttt{msfromell}, definitions of $x^+$ and $\Omega^+$]{OggPARI} this evaluation is $L(E,1)/\Omega^+$ and gives $1,1,1$, respectively. DMO also give the required unit computation for their two levels in the proof of Theorem~1.3 immediately after Lemma~6.5, and state the separate level-17 case on p.~8 \cite{OggDMO}.
We explain the precise period and local factors. In particular
this will allow us to use just the corank-zero case of the
OpenAI preprint \cite[Theorem~1.1]{ser-OpenAIBSD2026} in the arithmetic
assertion. Put \(E=E_p^{(-D)}\), let \(t\) be the order of its
rational torsion and write \(c_\ell=c_\ell(E)\).
We claim that
\begin{equation}\label{eq-iiib-inert-period}
 \frac{L(E,1)}{\Omega(E)}=\frac{b_p(D)^2}{h},\qquad
 h=\begin{cases}
 2&8\mid D,\ p\in\{11,19\},\\
 1&\text{otherwise},
 \end{cases}
 \quad
 t=c_p=\begin{cases}2&p=17,\\1&p=11,19.\end{cases}
\end{equation}

\emph{The local calculation.}
In increasing order of the three levels the discriminants of the base
equations are \(-11^5,-17^4,-19^3\), their \(c_4\)'s are
\(496,33,448\), and their \(c_6\)'s are \(20008,12015,10088\).
Each has split multiplicative reduction at its level, since
\(-c_6\) is a nonzero square there. In particular the
Atkin--Lehner sign used above is \(-1\). The unramified nonsquare
twist changes split to nonsplit, retaining the type \(I_n\)
with \(n=5,4,3\) respectively. Frobenius acts by negation on
the geometric component group \(\OggZ/n\), giving the asserted
\(c_p\).

Outside \(p\) and the divisors of \(D\) there is good reduction.
For odd \(\ell\mid D\), complete the square in the base equation.
If \(P_p(x)\) is the resulting cubic, then
\(c_\ell=1+\#\{x\in\OggF_\ell:P_p(x)=0\}\)
by the \(I_0^*\) case of Tate's algorithm
\cite[\S8]{ser-TateAlgorithm}, \cite[Proposition~5]{IIIBRubin}.
This is \(1,2\) or \(4\). The valuation of the minimal discriminant
is six at such a prime. At two we give the full calculation in the
eight square classes, as in \cite[Lemma~4 and Examples~6--7]{IIIBRubin}.
Representatives \(a\) are for the class of \(-D\) in
\(\OggQ_2^\times/\OggQ_2^{\times2}\). In the table \(\delta\) is
the valuation at two of the minimal discriminant.
\[
\begin{array}{c|rrrrrrrr}
 a&1&5&-4&-20&8&-8&40&-40\\\hline
 \delta\ (p=11,19)&0&0&12&12&6&6&6&6\\
 c_2\ (p=11,19)&1&1&1&1&1&1&1&1\\
 \delta\ (p=17)&0&0&12&12&18&18&18&18\\
 c_2\ (p=17)&1&1&2&2&4&2&4&2
\end{array}
\]
For each column and each base equation \(B\), form
\(C=\texttt{ellminimalmodel}(\texttt{elltwist}(B,a))\)
with \(B\) initialized by \texttt{ellinit}.
Take the valuation of \texttt{C.disc} and entry four of
\(\texttt{elllocalred}(C,2)\) \cite{OggPARI}.
The columns have \(v_2(D)=0,0,2,2,3,3,3,3\) since \(-D\)
is fundamental.

\emph{Torsion.}
Over the quadratic extension cutting out the twist, \(E\) becomes
the base curve. At a prime above two the latter has good reduction,
so odd torsion injects into \(E_p(\OggF_4)\), of order
\(9-a_2^2=5,8,9\), respectively. In particular there is no
\(p\)-torsion. At \(p\) the formal kernel is pro-\(p\), so
prime-to-\(p\) torsion has order dividing \(c_p(p+1)\), since the
identity component is a nonsplit torus. Taking the two bounds
together excludes all odd torsion.

Twisting preserves the two-torsion module. At levels \(11,19\)
the cubics \(4x^3-4x^2-40x-79\) and \(4x^3+4x^2-36x-59\)
have no roots modulo \(3,5\), respectively. At level \(17\),
\[
 (2y+x+1)^2=(4x-11)(x^2+2x+5).
\]
There is one nonzero rational point of order two. A half of it
must have \(x=7\) or \(-3/2\) in these coordinates. Indeed on
putting \(u=x-11/4\) and dividing by four, the coefficient of
\(u\) is \(289/16\), so the duplication numerator for the
\(u\)-coordinate is \((u^2-289/16)^2\).
At the two abscissas the right side of the displayed equation
is \(34^2\) or \(-(17/2)^2\). On the twist a rational half
would therefore require \(-D\) to have square class \(1\) or
\(-1\), both squares at \(17\). This contradicts inertness.

\emph{Periods.}
All the real loci are connected, by the signs of the
discriminants. Let \(\Omega^-(E_p)\) denote the absolute period
of a primitive anti-invariant homology generator for the base
Néron differential. For the twist by the integer \(-D\) before
minimization the discriminant is \((-D)^6\Delta(E_p)\).
The isomorphism over \(\OggQ(\sqrt{-D})\) identifies the real
cycle with an anti-invariant generator and scales the absolute
period by \(1/\sqrt D\). Passing to the minimal equation gives
\[
 \sqrt D\,\Omega(E)=h\Omega^-(E_p),\qquad
 h^{12}=\frac{D^6|\Delta(E_p)|}{|\Delta_{\min}(E)|}.
\]
This is the differential calculation of
\cite[Lemma~3.1 and Theorem~3.2]{IIIBPal}, with the appendix
by Agashe. Using \(-D\) instead of its squarefree representative
multiplies the raw change of scale by the square root of their
ratio, which cancels in \(h/\sqrt D\).
The valuations just computed give exactly the factor \(h\) in
\eqref{eq-iiib-inert-period}. It is one in all three baseline cases.
Now \eqref{eq-ogg-uniform-central-value} and the modular symbols
give \eqref{eq-iiib-inert-period}. At the odd prime \(p\) this
recovers the valuation comparison of \cite[Lemma~6.5]{OggDMO},
with \(b_p(D_0)^2=1\).

\emph{From the coefficient to the finite Selmer group.}
Write \(\OggSel_p(E)\) for the group with local Kummer conditions
at all places. The two Kummer sequences we need are
\[
\begin{aligned}
 0&\longrightarrow E(\OggQ)/pE(\OggQ)\longrightarrow
 \OggSel_p(E)\longrightarrow\OggSha(E)[p]\longrightarrow0,\\
 0&\longrightarrow E(\OggQ)\otimes\OggQ_p/\OggZ_p\longrightarrow
 \OggSel_{p^\infty}(E)\longrightarrow
 \OggSha(E)[p^\infty]\longrightarrow0 .
\end{aligned}
\]
Suppose first that \(b_p(D)=0\). If the finite Selmer group
were zero, the first sequence would give rank zero and no
\(p\)-torsion in \(\OggSha\), hence no \(p\)-primary part at all.
The second sequence would then give full Selmer corank zero.
The converse in \cite[Theorem~1.1, p.~3]{ser-OpenAIBSD2026} would imply
\(L(E,1)\ne0\), contrary to \eqref{eq-iiib-inert-period}.
This argument needs no assertion about the exact positive rank.

If \(b_p(D)\ne0\), the modular elliptic curve \(E\) has nonzero
central value. Gross--Zagier and Kolyvagin give rank zero and
finiteness of \(\OggSha\)
\cite{OggGZ,ser-Kolyvagin1990}, \cite[\S1.2]{OggKS}.
The second sequence now gives corank zero. The leading-term
part of the same OpenAI theorem applies with regulator one and
full real period, as in Corollary~\ref{cor-ogg-low-corank-specialization}.
Consequently
\begin{equation}\label{eq-iiib-inert-sha}
 \#\OggSha(E)=\frac{t^2 b_p(D)^2}{h\,c_p\prod_{\ell\mid D}c_\ell},
 \qquad v_p(\#\OggSha(E))=2v_p(b_p(D)).
\end{equation}
For example, at \(17\) the two-adic valuation is
\(1+2v_2(b_{17}(D))-\sum_{\ell\mid D}v_2(c_\ell)\).
All local factors in the denominator of
\eqref{eq-iiib-inert-sha} are powers of two. Since \(p\nmid t\),
the first sequence identifies the finite Selmer group with
\(\OggSha(E)[p]\). This proves both asserted implications.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ogg-raw-monster-counterexamples}\ignorespaces
The Selmer equivalence in Theorem~\ref{thm-ogg-uniform-monster-comparison}
is false if the corrected coefficient is replaced by the raw trace
$\operatorname{Tr}^{(p)}_D(T_{pA})$, or by $M_p(D)$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-raw-monster-counterexamples:proof}\ignorespaces
The three examples below use Weierstrass coefficient vectors
$[a_1,a_2,a_3,a_4,a_6]$.
\[
\begin{array}{c|r|r|r|r}
p&-D&H(D)&-24H(D)\bmod p&A_p(D)\\\hline
11&-47&5&1&12\\
17&-39&4&6&6\\
19&-23&3&4&4
\end{array}
\]
All three discriminants are inert, so the raw trace coefficients
are zero. The minimal models and rational points are
\[
\begin{array}{c|r|r}
p&[a_1,a_2,a_3,a_4,a_6]&P\\\hline
11&[0,-1,1,-22826,2411880]&(63,1104)\\
17&[1,-1,1,-1046,825166]&(-68,794)\\
19&[0,1,1,-4937,140415]&(15,264).
\end{array}
\]
Counting at the good primes $3,5$ bounds the first torsion order
by $\gcd(5,7)=1$. At $5,7,11$ the second order divides
$\gcd(8,12,12)=4$, and its displayed point has
$x(4P)=623257331/38812900$. At $3,7$ the last torsion order
divides $\gcd(6,7)=1$. Thus every displayed point has infinite
order, proving the nonzero Selmer groups without BSD. Reduced
positive binary forms give the displayed class numbers. This
contradicts the raw-trace congruence in every row.
\end{proof}

In the range of Corollary~\ref{cor-ogg-elliptic-inert-census}, all
122 zero cusp coefficients give nonzero Selmer groups
unconditionally, by the independently proved rank-two calculation.
Among the other 730 rows, the only nonzero coefficients divisible
by the level prime are
\[
 b_{11}(1171)=11,\qquad b_{11}(1299)=-11,\qquad
 b_{11}(1780)=-11.
\]
In all three examples \(c_{11}=t=h=1\), and every component
factor at a prime dividing \(D\) is one. Thus
\eqref{eq-iiib-inert-sha} gives order \(121\) in each case with
the low-corank input. They account for the entire column of
order \(121\) in Corollary~\ref{cor-ogg-low-corank-specialization}.
\section{Explicit branch and splitting bounds from Dirichlet GRH}\label{sec-ogg-bounds}
The finite equations, CM classification, local arguments, and rank certificates above do not use a Riemann hypothesis. For the following estimates we assume the
Dirichlet case of the generalized Riemann hypothesis from
Alp\"oge and Claude \cite{OggAlpoge}. The declaration
\texttt{DirichletLZerosOnLine} in \texttt{src/Statements.lean},
lines~10--12, treats every character of every positive modulus.
The corresponding theorem in \texttt{src/Main.lean}, line~10,
places every zero in the open critical strip on its middle line.
For checks of the formal proof see Rubinstein's account
linked in \cite{OggAlpoge}. It supplies exactly the GRH hypothesis in the explicit estimates of Lamzouri--Li--Soundararajan \cite{OggLLS} and their extension to small conductors by Languasco--Trudgian \cite{OggLT}. This use is confined to Dirichlet characters.
For finite-order Hecke characters over general number fields,
Chapter~\ref{ch:analytic-base} starts from the extended Riemann
hypothesis for Dedekind zeta functions.

Write $\gamma$ for Euler's constant and, for $Q\ge3$, put
\[
 U(Q)=\log\log Q-\log2+\frac12+\frac1{\log\log Q},\qquad
 V(Q)=U(Q)+\frac{14\log\log Q}{\log Q}.
\]

\begin{proposition}[Explicit branch bounds]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-branch-bounds}\ignorespaces
For a prime $p\ge5$, let $r_p$ be the number of geometric fixed points of the Fricke involution on $X_0(p)$. Define
\[
 (Q,a_p)=\begin{cases}
 (4p,1),&p\equiv1\pmod4,\\
 (p,3-\chi_{-p}(2)),&p\equiv3\pmod4.
 \end{cases}
\]
Then $-Q$ is fundamental and $r_p=a_p h(-Q)$. For every such $p$,
\[
 \frac{a_p\pi\sqrt Q}{12e^\gamma V(Q)}
 \ \le r_p\le
 \frac{2a_pe^\gamma\sqrt Q}{\pi}U(Q).
\]
For the fifteen levels of this paper, the exact numbers in the branch table in Section~\ref{sec-ogg-equations} apply. The small-prime values are $r_2=r_3=2$.
\end{proposition} \sourcecredit{The inputs are \citet[p.~454]{OggOgg}; \citet{OggLLS}; \citet[Theorem~1 and Corollary~1]{OggLT}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-branch-bounds:proof}\ignorespaces
Ogg's fixed-point calculation gives $r_p=h(-4p)$ for $p\equiv1\pmod4$ and $r_p=h(-4p)+h(-p)$ for $p\equiv3\pmod4$ \cite[p.~454]{OggOgg}. In the latter case $p\ge7$, so the unit groups of the conductor-two order and the maximal order both have order $2$. The ring-class-number formula gives
$h(-4p)=(2-\chi_{-p}(2))h(-p)$, proving the expression for $a_p$. For a fundamental discriminant $-Q<-4$, the analytic class-number formula is
\[
 h(-Q)=\frac{\sqrt Q}{\pi}L(1,\chi_{-Q}).
\]
Theorem~1.5 of \cite{OggLLS}, in the full conductor range proved by Languasco--Trudgian \cite[Theorem~1 and Corollary~1]{OggLT}, gives
\[
 L(1,\chi_{-Q})\le2e^\gamma U(Q),\qquad
 L(1,\chi_{-Q})^{-1}\le\frac{12e^\gamma}{\pi^2}V(Q).
\]
The original Lamzouri--Li--Soundararajan threshold is $Q\ge10^{10}$; Languasco--Trudgian prove the same inequalities analytically for $Q\ge404$ and complete the smaller range by computation. Their Dirichlet-GRH hypothesis follows from the imported theorem. Substitution proves the bounds. At $p=3$ the conductor-two unit index changes, so the general $a_p$ formula is not applied; the two small-prime values follow directly from the conics.
\end{proof}

\begin{proposition}[A twist with prescribed splitting]\leavevmode\clubpenalty=10000\relax\label{prop-ogg-least-twist}\ignorespaces
Fix a sign $\varepsilon\in\{1,-1\}$ and finitely many compatible nonramified quadratic splitting conditions, including any desired split or inert condition at $2$. Encode them as values of quadratic characters on $(\OggZ/M\OggZ)^\times$, where $8\mid M$ and every tested odd prime divides $M$. Suppose their simultaneous solution set is a coset $aH$ of index $h$. There is a prime $q\nmid M$ in that coset and hence a squarefree twist representative $D=\varepsilon q$ with all those conditions. If $M\ge20000$ and $h>1$, one can choose
\[
 |D|\le B(M,h):=\max\left\{10^9,
 \left((h-1)\log M+3(h+1)+\frac52(\log\log M)^2\right)^2\right\}.
\]
The associated fundamental discriminant satisfies $|d|\le4B(M,h)$. For every $M>3$, including $h=1$, the alternative bound
\[
 |D|\le(\varphi(M)\log M)^2
\]
is valid after choosing any reduced residue class inside the solution set. Where both bounds apply, their minimum is valid. The index is at most $2^s$ for $s$ prescribed quadratic character values; dependent conditions reduce the index.

If arbitrary squarefree twist representatives are allowed, including the trivial class, there is also the unconditional bound $|D|<M$. Consequently, where $B(M,h)$ applies, one has
\[
 |D|\le\min\{M,B(M,h),(\varphi(M)\log M)^2\},
 \qquad |d|\le4\min\{M,B(M,h),(\varphi(M)\log M)^2\}.
\]
For $h=1$ or $M<20000$, omit $B(M,h)$. If a nontrivial quadratic extension is required, an elementary candidate $D=1$ is discarded; the prime-representative bounds remain valid.
\end{proposition} \sourcecredit{The inputs are \citet{OggLLS}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-least-twist:proof}\ignorespaces
The simultaneous character map has kernel $H$. Compatibility means the selected sign vector belongs to its image, so its inverse image is exactly a nonempty coset. Theorem~1.4 of \cite{OggLLS} gives the displayed bound for the least prime in this coset, with the imported Dirichlet-GRH theorem supplying its hypothesis. Their Corollary~1.2 gives the reduced-residue-class bound for $M>3$.

For an odd tested prime $\ell$, the splitting character of the quadratic field of squareclass $\varepsilon q$ is $(\varepsilon q/\ell)$, since the possible factor $4$ in its fundamental discriminant is a square modulo $\ell$. This is a prescribed quadratic character of $q$, after multiplying by the fixed sign $(\varepsilon/\ell)$. If a nonramified condition at $2$ is required, impose $\varepsilon q\equiv1\pmod4$ and the appropriate class modulo $8$; these are also quadratic character conditions and are included in $s$. Then $D=\varepsilon q$ is squarefree, has the required sign, and its fundamental discriminant is $D$ or $4D$. This proves the size bound and every stated local condition.

For the elementary bound, choose an integer $1\le a_0<M$ in the compatible coset and write $a_0=b^2D_0$ with $D_0>0$ squarefree. Since $(a_0,M)=1$, every encoded quadratic character satisfies $\chi(D_0)=\chi(a_0)\chi(b)^{-2}=\chi(a_0)$. Thus $D=\varepsilon D_0$ retains all prescribed splitting conditions and $|D|\le a_0<M$. At $2$, the integer $b$ is odd and $b^2\equiv1\pmod8$, so the required class of $\varepsilon a_0$ modulo $8$, including its unramified condition modulo $4$, is unchanged. This argument uses no Riemann hypothesis. Taking the minimum of these existence bounds proves the last assertion.
\end{proof}

The source used for the finite coset constants is the corrected third arXiv version of Lamzouri--Li--Soundararajan, together with their published corrigendum. The correction affects a different lemma and the asymptotic least-nonresidue estimates; the exact theorems invoked here retain the stated constants. A prescribed splitting class guarantees the character conditions on a twist; it does not imply that a Fricke twist has a rational point.

 \begin{proposition}[Exact least twists at the fifteen Ogg primes]
\leavevmode\clubpenalty=10000\relax\label{prop-ogg-exact-least-ogg-twists}\ignorespaces
For each prescription of split or inert at the fifteen Ogg primes,
and either fixed sign of the discriminant, there is a nontrivial
fundamental discriminant $D$ unramified at all fifteen primes.
The sharp uniform bounds for this finite collection are
\[
 0<D\le7\,449\,289,\qquad
 -5\,227\,543\le D<0,
\]
respectively. The complete table contains the least $|D|$ in each of
all $65\,536$ signed prescriptions. Its extremal and all-split entries
are
\begin{center}
\begin{tabular}{rrl}
\toprule
Sign & Least $D$ & Inert Ogg primes (all others split)\\
\midrule
$+$ & $7\,449\,289$ & $59$\\
$-$ & $-5\,227\,543$ & $3,5,19,29,59$\\
$+$ & $6\,051\,049$ & none\\
$-$ & $-1\,908\,191$ & none\\
\bottomrule
\end{tabular}
\end{center}
These statements are unconditional. If the trivial class is allowed,
the positive all-split entry becomes $D=1$; the sharp uniform maxima
are unchanged. For a prescription on any subset of the fifteen primes,
the minimum over compatible rows gives its exact least discriminant.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-ogg-exact-least-ogg-twists:proof}\ignorespaces
Unramifiedness at 2 forces a fundamental discriminant to be odd,
squarefree and congruent to 1 modulo 4. Thus for each odd absolute value
$n\ge3$ there is exactly one eligible signed integer:
$D=n$ for $n\equiv1\pmod4$, and $D=-n$ for $n\equiv3\pmod4$.
Remove $n$ divisible by a prime square or by one of the fourteen odd
Ogg primes. Compute its fifteen Kronecker signs and record the first
occurrence of each signed pattern in increasing order of $n$.
Every admissible discriminant occurs exactly once in this enumeration.
The first occurrence is therefore the minimum, and observing every
pattern proves both existence and completeness.

Order the fifteen primes as in the introduction. Index each discriminant by the fifteen bits for inert primes and a sixteenth bit for its sign. A Boolean squarefree sieve up to $7,500,000$, striking multiples of $q^2$ for primes $q\le2738$ and of each Ogg prime, gives $1,048,684$ eligible absolute values through $7,449,289$. For each eligible odd $n$, choose the unique sign making $D\equiv1\pmod4$. Fill each bit by the list of nonzero quadratic residues, taking $D\bmod8$ at two. Take the smallest $n$ at each of the 65,536 indices. The four entries displayed in the theorem and coverage of all indices follow.
\end{proof}
\section{Scope of the point and leading-term calculations}\label{sec-ogg-open}
The classification of rational CM values exhausts all orders that can occur in a rational unordered pair of singular moduli. The degree-two covers, 121 rational roots, their twist classes, and all 505 same-level differences were checked by integer polynomial elimination. At level 17 the projective local tests, the rational points, the rank-zero twisted symbols and the five positive-rank empty cosets distinguish the quartic from its Jacobian in every case in the stated range. For the three elliptic levels, the leading-term intervals
give exact arithmetic orders in the \(3380\) cases of analytic
rank at most one using \cite[Theorem~1.1]{ser-OpenAIBSD2026}. In
particular, the two-primary group is determined in all \(3654\)
elliptic cases. With the additional leading coefficient formula
\cite[Theorem~1.1]{IIIBStrongQ}, the full group vanishes in
each of the \(274\) higher-rank cases
(p.~\pageref{sec:iiib-ogg-elliptic-orders}).

In higher genus the stated discriminant range is completely partitioned into $2,080$ empty curves and $62$ curves with a rational witness, by Corollary~\ref{cor-ogg-higher-point-census}. Determination of all points is a further problem even on the 62 curves with a rational witness. The coefficient-module indices of the six exhibited independent classes on each exceptional level-71 twist remain unknown.

All twenty-five exceptional higher Jacobians have trivial two-primary Tate--Shafarevich group. On the additional input \cite[Theorem~1.1]{IIIBStrongAV}
the twenty saturated rank-four intervals give trivial full
groups (p.~\pageref{sec:iiib-ogg-jacobian-orders}).
For the other five exceptions the chosen-primary finiteness
arguments do not determine the full orders. For all 63 higher-genus CM pairs the integral differential lattices, dyadic component groups, marked heights, and full-rank Heegner-subgroup leading quotients have been determined. The same abelian variety formula gives the \(35\) rank-zero
orders and three divisibilities among the \(28\) unknown
indices (p.~\pageref{sec:iiib-ogg-cm-orders}). For the cubic
factors separately see p.~\pageref{sec:iiib-ogg-paired-orders}. The absolute cohomology calculation addresses the completed Jacobians; a rational point on a curve must also meet its local curve images. For the raw Monster trace the inert vanishing is unconditional.
The corrected coefficient has a Selmer interpretation using the
corank-zero case of \cite[Theorem~1.1]{ser-OpenAIBSD2026}.

\section*{Sources}
The human mathematical sources are credited at the arguments where they enter. The classification of the rational CM values and their differences, and the classification at level seventeen of Theorem~\ref{thm-ogg-17-all}, are also published separately \cite{IIIBOggCM,IIIBOggTwists}. The text of this chapter is dedicated to the public domain under CC0~1.0. The programs for these two classifications are public, also under CC0~1.0, in the folder \texttt{work/WB-0163/v1/checks/code/E\_SO\_OGG} of the repository \url{https://github.com/KokunoYumeto/zeta-and-l-functions-workbench}; third-party mathematical works and software retain their own terms.

\section{Elliptic Mordell--Weil generators}\label{sec-ogg-ell-bases}
The tables give the $x$-coordinates on the unique reduced global minimal Weierstrass equation of $E_p^{(D)}$, with $a_1,a_3\in\{0,1\}$ and $a_2\in\{-1,0,1\}$. Obtain it from the three base equations in Section~\ref{sec-ogg-elliptic} by quadratic twisting and integral minimization. An omitted twist has rank zero, so it needs no free generator. On the reduced equation each listed abscissa gives two points differing by sign. The finite torsion group is obtained by division polynomials and the gcd of odd good-reduction orders, as in Section~\ref{sec-ogg-elliptic}. Integer digits separated by a line break are concatenated.
\subsection*{Level $11$}
\begingroup\small
\begin{longtable}{r p{0.80\linewidth}}\toprule $D$ & Abscissas of free generators\\\midrule\endhead
-1999 & 78627\\
-1988 & 37924\\
-1987 & 1684387199\allowbreak{}750233/120\allowbreak{}578395536\\
-1979 & -712458715\allowbreak{}1505564012\allowbreak{}8459/91571\allowbreak{}4742055547\allowbreak{}5236\\
-1976 & -49474/25\\
-1956 & -599108928\allowbreak{}7/1545049\enspace$\diamond$\enspace 177833/4\\
-1955 & -139295523\allowbreak{}/20164\\
-1943 & 1141\\
\bottomrule\end{longtable}\endgroup
\subsection*{Level $17$}
\begingroup\small\begin{longtable}{r p{0.80\linewidth}}\toprule $D$ & Abscissas of free generators\\\midrule\endhead
-1991 & -6787756/4\allowbreak{}225\\
-1988 & 2741310640\allowbreak{}8895/10225\allowbreak{}28529\\
-1987 & 2815515877\allowbreak{}3801106901\allowbreak{}9124018287\allowbreak{}4001879853\allowbreak{}9995593396\allowbreak{}7847986792\allowbreak{}7992697636\allowbreak{}5511074593\allowbreak{}8940277/19\allowbreak{}9418776853\allowbreak{}9218938773\allowbreak{}9251394769\allowbreak{}7411674152\allowbreak{}0712314355\allowbreak{}8339487982\allowbreak{}1461096506\allowbreak{}1598540176\\
-1983 & -5949176/2\allowbreak{}601\enspace$\diamond$\enspace -917969/13\allowbreak{}69\\
-1976 & 1197\\
-1963 & -8137/4\\
-1959 & -438580394\allowbreak{}/235225\\
-1956 & 1433173682\allowbreak{}3374279/40\allowbreak{}7617125601\\
\bottomrule\end{longtable}\endgroup
\subsection*{Level $19$}
\begingroup\small\begin{longtable}{r p{0.80\linewidth}}\toprule $D$ & Abscissas of free generators\\\midrule\endhead
-1991 & 23401/25\\
-1988 & 89829/100\\
-1979 & 1480367274\allowbreak{}/354025\\
-1972 & 11388964/2\allowbreak{}601\\
-1967 & 450697/81\\
-1963 & -226495/64\enspace$\diamond$\enspace 45266/49\\
-1959 & 108756169/\allowbreak{}122500\\
-1956 & -1667327/1\allowbreak{}521\\
\bottomrule\end{longtable}\endgroup

\providecommand{\Gm}{\mathbb G_m}
\providecommand{\Pj}{\mathbb P}
\providecommand{\Sha}{\operatorname{Sha}}
\providecommand{\Sel}{\operatorname{Sel}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\Res}{\operatorname{Res}}
\providecommand{\Cor}{\operatorname{Cor}}
\providecommand{\rk}{\operatorname{rank}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Frob}{\operatorname{Frob}}
\providecommand{\ord}{\operatorname{ord}}
\providecommand{\NS}{\operatorname{NS}}
\providecommand{\MW}{\operatorname{MW}}
\providecommand{\disc}{\operatorname{disc}}
\providecommand{\inv}{\operatorname{inv}}
\providecommand{\cts}{\mathrm{cts}}

\chapter[Selmer curves and boundary norms]{Selmer curves after Koymans--Smith: primary groups and boundary norms}
\label{ch:ser-selmer}
\begin{readerhead}
\rhitem{The question.}
This chapter cites no individual page of Grothendieck's manuscripts. The link with the section problem comes from Kummer theory. A pair of classes \(([a],[b])\) modulo \(n\)-th powers
is the pair of some \(z\) and \(1-z\) with \(z\) rational exactly when the curve \(au^n+bv^n=w^n\) has a rational
point with \(uvw\ne0\) (Proposition~\tref{prop-selmer-open-Fermat-comparison}). For \(n=3\) this curve has genus
one, and its Jacobian is \(C_D\colon y^2=x^3-432D^2\) with \(D=ab\), the Jacobian of \(u^3+v^3=D\). If the pair comes from a point at every place, the
cubic can still lack a rational point. Its class is then nonzero in
the Tate--Shafarevich group of \(C_D\). Even when this class vanishes
all rational points may be on the boundary if the Jacobian has rank zero
(Proposition~\tref{prop-selmer-cubic-Kummer-alternative}). So the first,
abelian, finite test for a section of the line minus three points is governed by the arithmetic of these elliptic
curves. The chapter studies that arithmetic: how large the Tate--Shafarevich groups can be, and how they can be
prescribed.

\rhitem{What it proves.}
Write \(A_D\colon y^2=x^3+16D^2\); it is \(3\)-isogenous to \(C_D\). For any \(m\ge n\ge0\) there are infinitely
many \(k\), with a lower bound for their number, such that \(A_k\) and \(C_k\) have rank one,
\(\operatorname{Sha}(A_k)[3^\infty]\simeq(\mathbb Z/3)^{2n}\) and
\(\operatorname{Sha}(C_k)[3^\infty]\simeq(\mathbb Z/3)^{2m}\), with equations for every nonzero class.
In the \(3\)-adic completion of \(A_k(\mathbb Q)\) the marked point
\(P\) generates the free quotient and \(T_k\) generates a separate
summand of order three. The image \(\phi P\) generates the completion
on \(C_k\) (Theorem~\tref{thm-selmer-main-rankone}). In rank two
both completions have free rank two, with the same prescription
of the two primary groups (Theorem~\tref{thm-selmer-main-ranktwo}). The
Selmer groups of the two isogenies are kernels of explicit matrices (Theorem~\tref{thm-selmer-main-descent}). In
the box of the \(48925\) rational parameters \(\lambda=a/b\) of height at most \(200\), which give \(11538\)
curves with \(D=\lambda(\lambda-1)\) up to cubes, the rank and the complete \(3\)-primary Tate--Shafarevich
groups of both curves are determined (Theorem~\tref{thm-selmer-main-height200}), and every nonzero class killed by \(3\)
is written as a plane cubic (Theorem~\tref{thm-selmer-main-all-three-torsors}). For \(n=4\), the elliptic
curves enter through a quotient of the plane quartic
(Proposition~\tref{prop-selmer-general-quartic-cover}).
Theorems~\tref{thm-selmer-main-quartic}
and~\tref{thm-selmer-main-quartic59} concern the resulting
two-isogenous curves.
For an elliptic curve over a number field, abelian sections that
come from local points everywhere form the completed Mordell--Weil
group when the Tate module of the Tate--Shafarevich group vanishes
(Corollary~\tref{cor-selmer-finite-sha-completion}).
Finiteness as in \cite[Theorem~1.1]{IIIBSha} suffices.
For positive rank over \(\mathbb Q\) one can then omit the local
condition (Theorem~\tref{thm-selmer-positive-rank-all-primes}).
For either isogeny pair, the parameters with bounded sum of
the two isogeny Selmer dimensions have density zero in rational height (Theorem~\tref{thm-selmer-density}). Theorem~\tref{thm-selmer-main-affine}, proved
in Chapter~\tref{ch:boundary-norm-tori}, concerns the cover of degree \(27\).

\rhitem{What it rests on.}
The governing symbols of Koymans and Smith for \(3\)-Selmer groups \cite{ser-KS2024}; primes in linear
configurations with conditions on Frobenius, by Frei and Tinkov\'a \cite{ser-FT2025}; Wu and Zhu for rank two
\cite{ser-WuZhu2026}; the Cassels--Tate pairing by cubic norm equations, van Beek and Fisher \cite{ser-VBF2018};
Fisher's Hessian \cite{ser-Fisher2012} and Bhargava and Ho with O'Neil \cite{ser-BH2016} for torsor equations;
\c{C}iperiani and Stix for sections of abelian varieties \cite{ser-CS2013,ser-CS2015}; for the full formula of
Birch and Swinnerton-Dyer on curves with complex multiplication, Burungale and Flach \cite{ser-BF2024} and Wan,
Xiang and Xu \cite{ser-WWX2026}. The rank and finiteness inputs of 19 December \cite{IIIBRank,IIIBSha}
are separate from the earlier results of OpenAI on Selmer groups and
the leading coefficient \cite{ser-OpenAISelmer2026,ser-OpenAIBSD2026,ser-OpenAITwoPrimary2026}. The chapter also builds on an earlier paper by its author
\cite{ser-EIB05}.

\rhitem{What stays open.}
These tests are abelian. A point on the weighted quartic still has
to lift to the plane quartic, and a single finite test cannot
recognize a section of the full fundamental group.
\end{readerhead}

\noindent\emph{Methods: governing pairings, prime constellations with Artin
conditions, dual isogeny descent, generalized Jacobians, norm tori,
height saturation, complex multiplication, and explicit genus-one models.}

The marked cubic family joins a rational point to two dual
three-isogenies. Koymans--Smith governing symbols and the prime-values
theorem of Frei--Tinkov\'a allow the two full three-primary
Tate--Shafarevich groups to be prescribed together. The rank-two
multiplicative block comes from Wu--Zhu. The explicit pairing formulas
use van Beek--Fisher, while the geometry of cubics and tensors uses
Fisher, Bhargava--Ho, their joint work with O'Neil, and
Buchweitz--Pavlov
\cite[\S4, Proposition~4.1]{ser-KS2024}
\cite[Theorem~1.4 and Corollary~1.6]{ser-FT2025}
\cite[Lemmas~6.1--6.2 and Corollary~6.3]{ser-WuZhu2026}
\cite[Theorems~2.8--2.11]{ser-VBF2018}
\cite[\S\S8,11,14]{ser-Fisher2012}
\cite[Theorem~5.1 and Corollary~5.4]{ser-BH2016}
\cite[Theorem~2.3]{ser-BuchweitzPavlov2024}.

The affine part contains an additional global issue. Every one of the
three degree-nine boundary algebras can satisfy the Hasse norm
principle, while their simultaneous norm-ratio torus has a nonzero
obstruction group. The parameter $153$ makes this distinction explicit.
Generalized-Jacobian characters and arithmetic duality describe the
resulting finite global condition
\cite[Proposition~1.6 and (1.4.1)]{OggJRS}
\cite[II.4.6 and Corollary~4.7]{ser-Milne2006}.

\paragraph{Principal conclusions and a route through the proofs.}
The prescribed rank-one and rank-two groups are
Theorems~\ref{thm-selmer-main-rankone} and
\ref{thm-selmer-main-ranktwo}, pp.~\pageref{thm-selmer-main-rankone}
and~\pageref{thm-selmer-main-ranktwo}. Boundary norm ratios and their
global obstruction are stated in Theorem~\ref{thm-selmer-main-affine},
p.~\pageref{thm-selmer-main-affine}. The finite cubic height box and
its explicit classes are Theorems~\ref{thm-selmer-main-height200}
and~\ref{thm-selmer-main-all-three-torsors},
pp.~\pageref{thm-selmer-main-height200}
and~\pageref{thm-selmer-main-all-three-torsors}.
The proof has the following five stages.
\begin{enumerate}
\item Fix the two isogeny kernels and the marked Kummer class. Compute
the complete local images, including the wild prime, and form the two
finite global matrix kernels.
\item Use the governing symbols to prescribe the alternating pairing
on the quotient by rational classes. Artin prime conditions realize
the required symbols; the two isogeny exact sequences then determine
the entire primary groups and the marked completions.
\item Remove the three boundary fibers and compute the character
lattice of the generalized Jacobian. Separate each individual norm
equation from the simultaneous norm-ratio equation, and retain its
finite global obstruction at level nine.
\item For finite families, prove point independence and primitive
spans by rational height bounds and bounded division tests. Use
complete local factors and rigorously bounded Mellin formulas when
analytic ranks or leading terms are required.
\item Construct the torsors with explicit Jacobian identifications.
Check local solubility and distinguish the global classes by quotient
characters, pairings or finite flex schemes.
\end{enumerate}

\paragraph{Where full BSD enters.}
Burungale--Flach provide the full rank-zero formula for rational CM
curves, and Wan--Xiang--Xu provide its analytic rank-one counterpart
\cite[Corollary~2]{ser-BF2024}
\cite[Theorem~1.1]{ser-WWX2026}.
These human theorems are the inputs to the full BSD assertions for
the distinguished discriminant-$-163$ fiber, the $62$ cubic pairs,
the $165$ further Mordell pairs and the $85$ distinct quartic pairs.
The chapter determines their individual points, local factors and
torsor classes. For a general modular elliptic curve, analytic rank
zero or one gives arithmetic rank equality and finite Sha through
Kolyvagin's Theorem~1; it does not by itself identify the full leading
quotient \cite[Theorem~1, printed p.~4]{ser-Kolyvagin1990}.
For curves without complex multiplication the leading-term
conclusions in rank one use the low-corank theorem and the related
results cited in the last section
\cite{ser-OpenAISelmer2026,ser-OpenAIBSD2026,ser-OpenAITwoPrimary2026}.
The separate preprints of OpenAI dated 19 December 2026 enter for
two other purposes. Finiteness of the Tate--Shafarevich group gives
a parity constraint on a two-descent interval
\cite[Theorem~1.1]{IIIBSha}. Vanishing from independent points
bounds the rank from above for one remaining quartic twist
\cite[Theorem~1.2]{IIIBRank}. The applications on
pp.~\pageref{sec-iiib-rank-inputs}, \pageref{sec-iiib-quartic-ranks}
and~\pageref{sec-iiib-census-ranks} take these unrefereed results
as inputs. Neither application assumes a leading-term formula in
rank two. The formula over \(\Q\) in the further preprint of
25 December \cite[Theorem~1.1]{IIIBStrongQ} gives the orders
when the regulator is known and the interval isolates a single
integer. See p.~\pageref{sec:iiib-leading-q} for the normalization.

\paragraph{The cubic twists and the finite families.}
The proofs and tables of Chapters~\ref{ch:ser-selmer}--\ref{ch:further-cubic-families}
draw on GPT-6 Astra's manuscript \cite{murm-Selmer}. For the
prescription of the two three-primary groups see also the shorter
paper \cite{ser-SelmerCurvesAI2026}, in particular the account by
GPT-6 Astra and Claude Fable 5.2 in
\cite[Theorems~A--C, pp.~2--5]{IIIBMarkedVTwo}.
The finite censuses and analytic enclosures belong to the longer
manuscript. The deductions from the December preprints are
given here separately from those computations.

The computations reported in the longer manuscript cover the specified boundary group
and local arithmetic, including $6738$ marked models at two
and $30617$ at three, the complete
ramified-$163$ Stickelberger sum, the algebraic and saturation inputs
for the $62$ cubic pairs, the $528$ cubic models, the $92$ plane
cubics, and the integer inventories in the three height boxes.
For the squarefree signed quartic cohort $700\le |D|\le1400$, the
current rank certificate gives $293$ rank-zero curves and $132$
rank-two curves among the $425$ curves of positive root number.
The $26$ nonzero constant-character pairing matrices were regenerated by the paper's program and checked by a separate program. The six programs for the shorter paper's checks are in \texttt{work/WB-0159/v1/checks/code/E\_SO\_SELMER} of the repository \url{https://github.com/KokunoYumeto/zeta-and-l-functions-workbench}.
The proofs below give the local tests and the methods and bounds
for the larger descents and analytic sums.

\section{Main theorems and their arithmetic meaning}
\label{sec-selmer-main}

For $D\in\Q^\times$, set
\begin{equation}\label{eq-selmer-curves}
 A_D:y^2=x^3+16D^2,\qquad C_D:y^2=x^3-432D^2.
\end{equation}
The curve $C_D$ is the Jacobian of $u^3+v^3=D$, with the rational
point at infinity as origin. Let $\phi:A_D\to C_D$ be the
three-isogeny with kernel generated by $T_D=(0,4D)$, and let
$\psi:C_D\to A_D$ be its dual. Our convention is
\[
 S_\phi(D)=\Sel^\phi(A_D/\Q)\subset H^1(\Q,\F_3),\qquad
 S_\psi(D)=\Sel^\psi(C_D/\Q)\subset\Q^\times/\Q^{\times3}.
\]
Thus the Sha quotients of these groups are respectively
$\Sha(A_D)[\phi]$ and $\Sha(C_D)[\psi]$. Put
$s_\phi=\dim S_\phi$ and $s_\psi=\dim S_\psi$.
The completion $E(\Q)^{\wedge3}$ means
$\varprojlim_a E(\Q)/3^aE(\Q)$.

The marked family comes from $D=\lambda(\lambda-1)$ and
\begin{equation}\label{eq-selmer-marked-point}
 P_\lambda=(4D,4D(2\lambda-1)),\qquad
 \lambda\in\Q\setminus\{0,1\}.
\end{equation}
Replacing $D$ by a rational cube multiple gives isomorphic curves.
The positive cube-free integer representative for
$\lambda=a/b$ in lowest terms, $b>0$, is the cube-free part of
$|ab(a-b)|$. The height is $H(a/b)=\max(|a|,b)$.

\begin{theorem}[Marked rank one with prescribed primary groups]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-rankone}\ignorespaces
Let $m\geq n\geq0$. Choose distinct primes $q_1,\ldots,q_{2m}$
such that
\begin{equation}\label{eq-selmer-fixed-primes}
 \begin{aligned}
 q_i&\equiv1\pmod9 &&(1\leq i\leq2n),\\
 q_i&\equiv8\pmod9 &&(2n<i\leq2m),
 \end{aligned}
 \qquad
 q_j\in(\F_{q_i}^{\times})^3
 \quad(i\leq2n,\ j\ne i).
\end{equation}
Such lists exist. Set $D=\prod_iq_i$, with $D=1$ for an empty
list, $d=30$ and $c=Dd^3$. There are a fixed Galois extension
$\mathcal H/\Q$ and fixed conjugacy classes in it, specified in
Definition~\ref{def-selmer-artin-prescription}, for which
$\gg_D B^2/(\log B)^3$ pairs $0<a,b\leq B$ satisfy
\begin{equation}\label{eq-selmer-three-primes}
 \begin{gathered}
 (p_1,p_2,p_3)=(a,b,ca+b)\text{ are distinct primes in those classes},\\
 a\equiv b\equiv11\pmod{90},\qquad a\equiv b\equiv1\pmod D.
 \end{gathered}
\end{equation}
For each such pair put $k=Dp_1p_2p_3$. Then
\begin{equation}\label{eq-selmer-rankone-primary}
 \rk A_k(\Q)=\rk C_k(\Q)=1,\qquad
 \Sha(A_k)[3^\infty]\simeq(\Z/3)^{2n},\qquad
 \Sha(C_k)[3^\infty]\simeq(\Z/3)^{2m}.
\end{equation}
Moreover $s_\phi(k)=2n$, $s_\psi(k)=2m+2$, and the marked
parameter and its normalized point are
\begin{equation}\label{eq-selmer-rankone-marked}
 \lambda=\frac{p_3}{b},\qquad
 \lambda(\lambda-1)=k\left(\frac d b\right)^3,\qquad
 P=\left(\frac{4kd}{b},4k\left(\frac{2p_3}{b}-1\right)\right).
\end{equation}
They give the exact completed bases
\begin{equation}\label{eq-selmer-rankone-bases}
 A_k(\Q)^{\wedge3}=\Z_3P\oplus\langle T_k\rangle,\qquad
 C_k(\Q)^{\wedge3}=\Z_3\phi P.
\end{equation}
These are also $H^1_\cts(\Q,T_3A_k)$ and
$H^1_\cts(\Q,T_3C_k)$. Localization on the first group is an
isomorphism onto $A_k(\Q_3)$. Localization on the second is
injective with image $C_{k,1}(\Q_3)$, the formal subgroup of a
minimal equation, and cokernel $(\Z/3)^2$.

The resulting distinct square-free twists and distinct marked parameters
satisfy
\begin{equation}\label{eq-selmer-rankone-count}
 \#\{k\leq X\}\gg_D\frac{X^{2/3}}{(\log X)^3},\qquad
 \#\{H(\lambda)\leq H\}\gg_D\frac{H^2}{(\log H)^3}.
\end{equation}
Every nonzero class of the second primary group has an identified
genus-one model
\begin{equation}\label{eq-selmer-main-diagonal}
 V^3-d_e^2U^3-8kd_eW^3=0,\qquad
 d_e=\prod_{i=1}^{2m}q_i^{e_i},\quad 0\ne e\in\F_3^{2m}.
\end{equation}
For the first primary group the corresponding models are
\begin{equation}\label{eq-selmer-main-normcubic}
 27kZ^3+N_{L_e/\Q}(U\theta+V\sigma\theta)=0,
 \qquad 0\ne e\in\F_3^{2n},
\end{equation}
where $\chi_e=\sum e_i\chi_{q_i}$, $L_e$ is its cyclic cubic
field, $\chi_e(\sigma)=1$, and $0\ne\theta\in L_e$ has trace
zero. Each model is everywhere locally soluble and has no rational
point. Opposite vectors give inverse Jacobian identifications on the
same underlying curve.
\end{theorem}

The adjective ``marked'' matters: a rank-one twist need not have
$P_\lambda$ as a generator of the free three-adic quotient. Theorem~\ref{thm-selmer-main-rankone}
prescribes both primary groups and controls that index at the same time.
It proves a quantitative family of failures of the Hasse principle for
explicit genus-one curves. It does not assert the full BSD leading-term
formula for every member.

Here is the precise fixed Artin input to the theorem. For
$r\geq0$ write
\begin{equation}\label{eq-selmer-N-group}
 N_r=\F_3^r\times\F_3^{\binom r2},\qquad
 (v,z)(w,z')=(v+w,z+z'+(v_iw_j)_{i<j}).
\end{equation}
The involution $\iota(v,z)\iota^{-1}=(-v,z)$ is an automorphism.

\begin{definition}[The fixed governing fields and prime classes]
\leavevmode\clubpenalty=10000\relax\label{def-selmer-artin-prescription}\ignorespaces
Put $r=2m$, $u=2n$, and $K=\Q(\zeta_3)$. On $G_{\Q,S}$,
$S=\{\infty\}\cup\{p:p\mid3D\}$, let $f_i$ be the
Kummer cocycle of $q_i$, using real cube roots. Choose cochains
$h^-_{ij}$ with $dh^-_{ij}=f_i\smile f_j$. Let $H^-$ be the
extension defined by the homomorphism
$(f_i,-h^-_{ij},\varepsilon)$ to $N_r\rtimes\langle\iota\rangle$,
where $\varepsilon$ is the cyclotomic character. For $r=0$ take
$H^-=K$. For the conductor-$q_i$ characters $\chi_i$,
$1\leq i\leq u$, choose supported cochains
$dh^+_{ij}=\chi_i\smile\chi_j$ and let $H^+$ be defined by
$(\chi_i,-h^+_{ij})$ with group $N_u$; take $H^+=\Q$ if $u=0$.
Lemma~\ref{lem-selmer-supported-governing} proves that these choices exist
with the stated full groups. Set $\mathcal H=H^-H^+$.

Let $B^-$ and $B^+$ be the alternating matrices obtained by multiplying
the two Cassels--Tate pullbacks at $D$, on these ordered classes, by
three. Choose an alternating form $Z^\pm$ nondegenerate on
$\operatorname{rad}B^\pm$ and zero on a nondegenerate complement;
its upper-triangular entries define an element of the corresponding
center in \eqref{eq-selmer-N-group}. The classes for $p_1,p_2,p_3$ are
the conjugacy classes of
\begin{equation}\label{eq-selmer-artin-prescription}
 \begin{array}{c|cc}
 &H^-&H^+\\\hline
 p_1&(0,Z^-)\iota&(0,Z^+)\\
 p_2,p_3&\iota&1.
 \end{array}
\end{equation}
The definition permits any of the indicated cochain and symplectic
choices; it requires no guessed value of a reference pairing.
\end{definition}

Our second theorem records the finite descent without discarding its
embeddings. At a prime $p\equiv1\pmod3$, choose a primitive root
$g_p$ and define $\chi_p$ on units by
$x^{(p-1)/3}=g_p^{\chi_p(x)(p-1)/3}\pmod p$. At three put
\begin{equation}\label{eq-selmer-unit-character}
 \chi_3(\pm1)=0,\qquad\chi_3(\pm2)=1,\qquad\chi_3(\pm4)=2
 \quad\text{modulo }9.
\end{equation}
Write $h_3(x)=(v_3(x)\bmod3,\chi_3(x3^{-v_3(x)}))$ and set
\begin{equation}\label{eq-selmer-local-three}
 \begin{array}{c|c}
 h_3(D)=(a,b)&L_3(D)\\\hline
 (0,0)&0\\
 (0,b),\ b\ne0&\langle(0,1)\rangle\\
 (1,b)&\F_3^2\\
 (2,b)&\langle(2,b)\rangle.
 \end{array}
\end{equation}

\begin{theorem}[The two matrices and their exact paired defect]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-descent}\ignorespaces
Let $D>1$ be positive and cube-free, $e_p=v_p(D)$ for $p\mid D$.
The group $S_\psi(D)$ is the kernel on
$v=(v_p)_{p\mid D}\in\F_3^{\{p:p\mid D\}}$, embedded as
$t=\prod_{p\mid D}p^{v_p}$, of
\begin{equation}\label{eq-selmer-psi-rows}
 e_p\sum_{q\mid D,\ q\ne p}v_q\chi_p(q)
 -v_p\chi_p(D/p^{e_p})=0\quad(p\mid D,\ p\equiv1\pmod3),
 \qquad h_3(t)\in L_3(D).
\end{equation}
For $S_\phi(D)$ the candidate characters are $\chi_3$ of
conductor nine and $\chi_q$ for $q\mid D$, $q\equiv1\pmod3$.
Write their coefficient vector as $(c_q)$, with the index three
denoting conductor nine. The full embedded group is given by
\begin{align}
 &\sum_qc_q\chi_q(p)=0
 &&(p\mid D,\ p\equiv2\pmod3),\label{eq-selmer-phi-inert}\\
 &e_p\sum_{q\ne p}c_q\chi_q(p)-c_p\chi_p(D/p^{e_p})=0
 &&(p\mid D,\ p\equiv1\pmod3),\label{eq-selmer-phi-split}\\
 &v\sum_{q\ne3}c_q\chi_q(3)-w c_3=0
 &&((v,w)\text{ in a basis of }L_3(D)).\label{eq-selmer-phi-three}
\end{align}
There are no additional local equations. When $D=1$ the same matrix
description gives $S_\psi=0$, $S_\phi=\langle\chi_3\rangle$;
both curves have rank zero and trivial three-primary Sha.

For $D>1$, let $t_\phi,t_\psi$ be the ranks of the alternating
pullbacks of the Cassels--Tate pairings to $S_\phi,S_\psi$.
These pairings are computable by terminating exact algorithms. Then
\begin{equation}\label{eq-selmer-full-selmer-dimensions}
 \dim\Sel_3(A_D)=s_\phi+s_\psi-t_\psi,\qquad
 \dim\Sel_3(C_D)=s_\phi+s_\psi-t_\phi-1.
\end{equation}
If $U=s_\phi+s_\psi-1-t_\phi-t_\psi$ and $r=\rk A_D(\Q)$,
then
\begin{align}\label{eq-selmer-exact-defect}
 U-r={}&\dim\im\bigl(\phi:\Sha(A_D)[3]\longrightarrow\Sha(C_D)[3]\bigr)
 \notag\\[-2pt]
 &+\dim\im\bigl(\psi:\Sha(C_D)[3]\longrightarrow\Sha(A_D)[3]\bigr).
\end{align}
Equality $U=r$ holds exactly when $\Sha(A_D)[3^\infty]$ is
killed by $\phi$ and $\Sha(C_D)[3^\infty]$ is killed by $\psi$.
In that case these are finite elementary groups of dimensions
$t_\phi,t_\psi$, and the pullback radicals are the rational
isogeny Kummer images. No finiteness hypothesis on Sha is required.
\end{theorem}

The matrices are an explicit form of classical isogeny descent, rather
than a new duality theorem. The exact defect explains what remains after
both first pairings have been computed. In particular, if a nontorsion
point is known, the finite condition $U=1$ is equivalent to rank one
and the killed-isogeny primary condition in the theorem. It does not
decide every rank-one specialization.

\begin{theorem}[Rank two with simultaneous prescribed primary groups]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-ranktwo}\ignorespaces
Let $m\ge n\ge0$, let $r=2m$, $u=2n$, and choose distinct
primes $q_1,\ldots,q_r$ with
$q_i\equiv1\pmod9$ for $i\le u$, $q_i\equiv8\pmod9$ for
$i>u$, and $q_j\in(\F_{q_i}^{\times})^3$ whenever
$i\le u$ and $j\ne i$. Put $D=\prod_iq_i$ and $c=54000D$.
Use the fields $H^-,H^+$ and central elements $Z^-,Z^+$
of Definition~\ref{def-selmer-artin-prescription}, and put
\[
 \widetilde H^-=H^-(\sqrt[3]{2},\sqrt[3]{3}),\qquad
 \widetilde{\mathcal H}=\widetilde H^-H^+.
\]
Over $K=\Q(\zeta_3)$, write the two added Kummer coordinates
as $(e_2,e_3)\in\F_3^2$. There are
$\gg_D B^2/(\log B)^6$ pairs $0<a,b\le B$ for which
\begin{equation}\label{eq-selmer-six-primes}
 \begin{gathered}
 (p_1,p_2,p_3,p_4,p_5,p_6)
   =(a,b,ca+b,ca-b,2ca-b,(c/2)a-b)\\
 \text{are distinct positive primes},\qquad
 a\equiv41,\quad b\equiv31\pmod{90},\qquad
 a\equiv b\equiv1\pmod D,
 \end{gathered}
\end{equation}
and their Artin conjugacy classes are represented by
\begin{equation}\label{eq-selmer-ranktwo-artin}
 \begin{array}{c|cc}
 &\widetilde H^-&H^+\\ \hline
 p_2&((0,Z^-),1,0)&(0,Z^+)\\
 p_3&((0,0),0,1)&1\\
 p_1,p_4,p_5,p_6&\iota&1.
 \end{array}
\end{equation}
In the first two rows the involution coordinate is trivial;
in the last row all Kummer and central coordinates are zero.

For every such pair, set $k=D\prod_{j=1}^6p_j$. Then
\begin{equation}\label{eq-selmer-ranktwo-primary}
 \rk A_k(\Q)=\rk C_k(\Q)=2,\quad
 \Sha(A_k)[3^\infty]\simeq(\Z/3)^{2n},\quad
 \Sha(C_k)[3^\infty]\simeq(\Z/3)^{2m}.
\end{equation}
The two isogeny Selmer dimensions are $s_\phi=2n$ and
$s_\psi=2m+3$. For
\begin{equation}\label{eq-selmer-ranktwo-pairs}
 \begin{aligned}
 u_P&=-ca p_3/60,& v_P&=p_4p_6/30,\\
 u_Q&=-p_4p_5/60,& v_Q&=bp_3/60,
 \end{aligned}
\end{equation}
define
$R(u,v)=(4k/v,\,4k(2u+v)/v)$, and put
$P=R(u_P,v_P)$, $Q=R(u_Q,v_Q)$. These give bases
\begin{equation}\label{eq-selmer-ranktwo-bases}
 \begin{aligned}
 A_k(\Q)^{\wedge3}&=\Z_3P\oplus\Z_3Q\oplus\langle T_k\rangle,\\
 C_k(\Q)^{\wedge3}&=\Z_3\phi P\oplus\Z_3\phi Q.
 \end{aligned}
\end{equation}
They also identify the corresponding absolute groups
$H^1_\cts(\Q,T_3A_k)$ and $H^1_\cts(\Q,T_3C_k)$.
The first localization map is surjective onto $A_k(\Q_3)$;
the second has image $C_{k,1}(\Q_3)$ and cokernel
$(\Z/3)^2$. Both kernels are free of rank one.

The point $P$ is the normalized marked point for
\begin{equation}\label{eq-selmer-ranktwo-lambda}
 \lambda=-\frac{bp_5}{p_4p_6},\qquad
 \lambda(\lambda-1)=k\left(\frac{30}{p_4p_6}\right)^3.
\end{equation}
The distinct twists and parameters satisfy
\begin{equation}\label{eq-selmer-ranktwo-count}
 \#\{k\le X\}\gg_D\frac{X^{1/3}}{(\log X)^6},\qquad
 \#\{H(\lambda)\le H\}\gg_D\frac{H}{(\log H)^6}.
\end{equation}
The fixed classes $\prod_iq_i^{e_i}$ and
$\sum_{i\le u}e_i\chi_{q_i}$ identify all nonzero primary
classes with the diagonal and norm cubics
\eqref{eq-selmer-main-diagonal} and \eqref{eq-selmer-main-normcubic},
respectively, with this value of $k$.
\end{theorem}
\begin{theorem}[Boundary norms and their simultaneous obstruction]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-affine}\ignorespaces
For $\lambda\in\Q\setminus\{0,1\}$, let
$D=\lambda(\lambda-1)$, $P=(4D,4D(2\lambda-1))$,
$T=(0,4D)$ on $A_D$, and let $K_0,K_1,K_\infty$ be the
degree-nine finite étale algebras of
\[
 [3]^{-1}(-P-T),\qquad [3]^{-1}(-P+T),\qquad [3]^{-1}(-P).
\]
Each individual algebra satisfies the Hasse norm principle and
has every rational cube as a norm. Nevertheless, for
$\lambda=153$, the torus
\[
 \mathcal T_{\rm nr}=
 \ker\left(\prod_{i=0,1,\infty}\Res_{K_i/\Q}\Gm
       \xrightarrow{(N_0/N_\infty,N_1/N_\infty)}\Gm^2\right)
\]
has $\Sha^1(\Q,\mathcal T_{\rm nr})\simeq\Z/3\Z$.
Thus simultaneous local norm ratios with a common denominator
need not be global norm ratios. The common splitting group at
this parameter is $(H_3(\F_3)\rtimes C_2)\times C_3$; its
additional cyclic cubic is $\Q(\zeta_9)^+$.

Let $Y$ be $A_D$ with these three fibers removed, pointed at $O$.
There are unique normalized units $u,v$ with divisors
$\mathcal D_0-\mathcal D_\infty$ and
$\mathcal D_1-\mathcal D_\infty$, respectively, and
$z_\lambda=\lambda u^3$, $1-z_\lambda=(1-\lambda)v^3$.
Writing $\mathcal N_{\lambda,\ell}$ for the completed global
norm-ratio image, the zero-proper-component image of the
geometrically abelian sections is exactly
\[
 \{(\lambda C^3,(1-\lambda)E^3):(C,E)\in\mathcal N_{\lambda,\ell}\}.
\]
If $A_D$ has positive rank and $T_3\Sha(A_D)=0$, its full
three-primary image is determined at level nine by
Theorem~\ref{thm-selmer-affine-level-nine}: the common vector of
proper exponents must satisfy the local norm equations and a
finite equation in $\Sha^1(\Q,\mathcal T_{\rm nr})$.
This last equation is a finite-dimensional global arithmetic
input; it is not supplied by the displayed local norm matrices.
\end{theorem}

\subsection{An explicit CM fiber and its nine torsor classes}

Put $d=185801=7\cdot11\cdot19\cdot127$ and define
\begin{equation}\label{eq-selmer-cm163-curve}
\begin{split}
E_{163}:y^2+y&=x^3-75065352465446420x
                       +7916029533155605844266842,\\
P_{163}&=(0,-2813543945482).
\end{split}
\end{equation}
Let $E_0=[0,0,1,-2174420,1234136692]$, so that
$E_{163}=E_0^{(d)}$, and put $K=\Q(\sqrt{-3})$.
Choose the optimal modular parametrization
$\varphi_0:X_0(163^2)\to E_0$ taking infinity to the origin.
For the order $\mathcal O_d=\Z+d\mathcal O_K$, let
$\chi=\chi_d\circ N_{K/\Q}$ be its quadratic genus character,
and let $P_{\mathfrak a}$ be the Heegner point belonging to a
proper ideal class of $\mathcal O_d$. The integral sum
$Z=\sum_{[\mathfrak a]}\chi(\mathfrak a)\varphi_0(P_{\mathfrak a})$
corresponds under the quadratic twist to a point $R\in E_{163}(K)$.
The choice of sign of the parametrization changes the sign of $R$.

\begin{theorem}[The CM fiber and its integral Heegner trace]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-cm163}\ignorespaces
For the curve and point in \eqref{eq-selmer-cm163-curve},
\[
E_{163}(\Q)=\Z P_{163},\qquad
\Sha(E_{163}/\Q)\simeq(\Z/3\Z)^2,
\qquad \operatorname{ord}_{s=1}L(E_{163},s)=1.
\]
If $H(P)=\lim_{n\to\infty}4^{-n}h(x(2^nP))$ and
$\Omega_{163}=\int_{E_{163}(\R)}|\omega_{\min}|$, then
\[
\frac{L'(E_{163},1)}{32\Omega_{163}H(P_{163})}=9,
\qquad R=\pm96P_{163}.
\]
The auxiliary curve $E_{163}^{(-3)}$ has rank zero and trivial
Tate--Shafarevich group. The eight nonzero classes of
$\Sha(E_{163}/\Q)$ admit the explicit norm equations of
Theorem~\ref{thm-selmer-cm163-explicit-torsors} and the four plane
cubics of Theorem~\ref{thm-selmer-cm163-plane-classes}, with their
opposite Jacobian identifications. Together with $E_{163}$ these
give exactly five isomorphism classes of curves over $\Q$, or nine
classes when the Jacobian identification is included. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~1.1]{ser-WWX2026}; \citet[Corollary~2]{ser-BF2024}.} The full BSD theorem for rational CM curves of analytic rank one is
due to \citet[Theorem~1.1]{ser-WWX2026}. The result here identifies the
generator, the individual torsors, and the integral Heegner multiple
in one explicit fiber. It is an application of that theorem, not an
additional general case of BSD. The exact leading-term quotient is
also obtained independently from the integral trace denominator and
the rank-zero CM theorem of \citet[Corollary~2]{ser-BF2024}.

The ramified $163$-isogeny has zero Selmer group in one direction
and a Selmer group of order $163$ in the other.
Theorem~\ref{thm-selmer-cm163-ramified} proves these statements
directly from its kernel character and an integral class-group
annihilator.
\begin{theorem}[Sixty-two pairs satisfying full BSD]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-cubic62}\ignorespaces
For every positive cube-free integer $D$ listed in
Table~\ref{tab-selmer-cubic62-inputs}, both curves $A_D,C_D$ have
algebraic and analytic rank one and satisfy the full
Birch--Swinnerton-Dyer formula.  The point in that table, transported
by \eqref{eq-selmer-cubic62-minimal}, is a full generator of
$A_D(\Q)$ modulo its rational torsion of order three; its image under
$\phi$ is a full generator of the torsion-free group $C_D(\Q)$.
Their complete Tate--Shafarevich groups are
\[
 \Sha(A_D)\simeq(\Z/3)^2.
\]
For the companion,
\[
 \Sha(C_D)\simeq
 \begin{cases}
 (\Z/9)^2,&D\text{ in the list \eqref{eq-selmer-cubic62-order81-list}},\\
 (\Z/3)^2,&\text{otherwise}.
 \end{cases}
\]
In particular there are no additional primary components.
The use of the full CM rank-one formula is through
\citet[Theorem~1.1]{ser-WWX2026}; the generators and leading-term
quotients are determined explicitly below. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~1.1]{ser-WWX2026}.} The companion groups of order $81$ have exponent nine.  Their
structure follows from the isogeny kernels and perfect alternating
duality, after the full order on $A_D$ is known.  Thus an order
calculation alone is not being used to distinguish $(\Z/9)^2$
from $(\Z/3)^4$.
\begin{theorem}[Ranks and complete three-primary groups in the height box]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-height200}\ignorespaces
Let $\mathcal D_{200}$ be the set of positive cube-free integers $D$
for which
\[
 ab(a-b)=Dq^3,
 \quad a,b,q\in\Z,\quad
 0<|a|\leq200,\quad 1\leq b\leq200,\quad
 \gcd(a,b)=1,\quad a\ne b.
\]
For $D\in\mathcal D_{200}$ put
$A_D:y^2=x^3+16D^2$ and $C_D:y^2=x^3-432D^2$.
There are $48925$ reduced parameters $a/b$ and $11538$ distinct
integers $D$.  Both curves have the same algebraic rank $r$.
Writing $C_m=\Z/m\Z$, the following table gives the exact number
of $D$ with each rank and each ordered pair
$\bigl(\Sha(A_D/\Q)[3^\infty],\Sha(C_D/\Q)[3^\infty]\bigr)$.
In particular all these three-primary groups are finite and are
completely specified, including their exponents.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{lrrrrrrr}
\hline
Ordered pair & $r=0$ & $r=1$ & $r=2$ & $r=3$ & $r=4$ & $r=5$ & Total\\
\hline
$(0,0)$ & 1 & 1868 & 4277 & 1907 & 202 & 8 & 8263\\
$(0,C_3^2)$ & 0 & 1837 & 1185 & 92 & 0 & 0 & 3114\\
$(0,C_3^4)$ & 0 & 69 & 0 & 0 & 0 & 0 & 69\\
$(C_3^2,0)$ & 0 & 23 & 3 & 0 & 0 & 0 & 26\\
$(C_3^2,C_3^2)$ & 0 & 42 & 4 & 0 & 0 & 0 & 46\\
$(C_3^2,C_9^2)$ & 0 & 20 & 0 & 0 & 0 & 0 & 20\\
\hline
Total & 1 & 3859 & 5469 & 1999 & 202 & 8 & 11538\\
\hline
\end{tabular}
\end{center}
The unique rank-zero case is $D=2$.  The four rank-two cases in the
row $(C_3^2,C_3^2)$ are
$D=6216972,7652850,8628894,9229422$.
The $20$ cases containing elements of order nine are precisely the
integers in \eqref{eq-selmer-cubic62-order81-list}.
Both curves in every pair have explicit full rational Mordell--Weil
bases modulo torsion, determined by finite height and saturation
calculations.
\end{theorem}
\begin{theorem}[Every class killed by three in the cubic height box]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-all-three-torsors}\ignorespaces
For every $D\in\mathcal D_{200}$ of
Theorem~\ref{thm-selmer-main-height200}, every nonzero element of
$\Sha(A_D)[3]$ or $\Sha(C_D)[3]$ has an explicit smooth plane-cubic
representative, with its specified Jacobian identification.
One model with the two opposite identifications represents each
inverse pair of nonzero classes.

The complete systems on the $62$ pairs of
Table~\ref{tab-selmer-cubic62-inputs} consist of $248$ models on
the $A_D$ and $248$ models on the $C_D$.  For
\[
 D=6216972,\quad7652850,\quad8628894,\quad9229422,
\]
there are four models on each member of each pair, giving another
$32$ models.  These $528$ models represent all $1056$ nonzero
classes killed by three on the indicated $132$ curves.

Across all $11538$ normalized pairs, the total is $15848$ inverse-pair
models and $31696$ nonzero classes.  Counting each of the $48925$
marked parameters separately gives $57024$ model instances and
$114048$ nonzero classes.  All these cubics are everywhere locally
soluble and have no rational point.  On the twenty companions with
$\Sha(C_D)\simeq(\Z/9)^2$, the assertion concerns precisely
$\Sha(C_D)[3]$; it does not represent their order-nine elements by
plane cubics.
\end{theorem}
\begin{theorem}[The quartic marked minimal locus]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-quartic}\ignorespaces
For a nonzero signed fourth-power-free integer $c$, let $s(c)$
be the dimension of the subgroup of $\Q^\times/\Q^{\times2}$
consisting of signed square-free divisors $d$ of $c$ for which
$N^2=dU^4+(c/d)V^4$ is soluble over every completion of $\Q$.
For a rational coefficient use its signed fourth-power-free representative.
Theorem~\ref{thm-selmer-quartic-matrix} gives this group as the
kernel of an explicit finite matrix, using quadratic and quartic
residue symbols and a test modulo $2^{11}$.

For $\lambda=a/b\notin\{0,1,1/2\}$ in lowest terms, $b>0$,
write $ab^2(a-b)=Dc^4$ with $c>0$ and $D$ signed fourth-power-free.
If $s(-D)+s(4D)=3$, the curves
\[
 y^2=x^3-Dx,\qquad y^2=x^3+4Dx
\]
both have rank one and trivial full two-primary Tate--Shafarevich
groups. This locus contains the infinite family
\[
 \lambda_R=\frac{x(R)^2}{x(R)^2-2},\qquad
 R=n(2,2)+\epsilon(0,0)\in\{y^2=x^3-2x\}(\Q),
 \quad n\ne0,\quad\epsilon\in\{0,1\}.
\]
The marked point $(\lambda_R,\lambda_R)$ becomes $R$ under the
quartic-twist isomorphism. Its free two-adic index is $2^{v_2(n)}$,
and the number of distinct parameters within this family of height at most $H$ is
$\sqrt{\log H/\widehat h(2,2)}+O(1)$, with the standard canonical
height on $y^2=x^3-2x$.
\end{theorem}
\begin{theorem}[Fifty-nine quartic pairs with full BSD]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-main-quartic59}\ignorespaces
Let $\mathcal D_{59}$ be the following set of signed fourth-power-free integers:
\begin{equation}\label{eq-selmer-quartic59-D-list}
\begin{gathered}
-310075830,\quad -266822034,\quad -257191050,\quad -211598764,\quad -73277470\\
-64548258,\quad -56870854,\quad -55422934,\quad -27875670,\quad -1506478\\
56549,\quad 35299590,\quad 35995656,\quad 72595067,\quad 111146270\\
124574612,\quad 131699220,\quad 138863082,\quad 139793540,\quad 145922442\\
173390690,\quad 185357300,\quad 199142970,\quad 225707922,\quad 236821800\\
256849032,\quad 273222200,\quad 289009820,\quad 290433482,\quad 300582260\\
315075960,\quad 330436182,\quad 362480802,\quad 384376506,\quad 392369190\\
437338250,\quad 445824140,\quad 446303270,\quad 509580702,\quad 530798250\\
546743042,\quad 564013290,\quad 573089250,\quad 575610770,\quad 598859906\\
703061832,\quad 727573100,\quad 806837096,\quad 1035575210,\quad 1050122856\\
1348843956,\quad 1562062250,\quad 1589203650,\quad 1696377512,\quad 1801183176\\
1854101550,\quad 2023646970,\quad 2516427350,\quad 2625831006.
\end{gathered}
\end{equation}
For every $D\in\mathcal D_{59}$, the two curves
\[ E_D:y^2=x^3-Dx,\qquad G_D:y^2=x^3+4Dx \]
have analytic and algebraic rank one and satisfy the full Birch--Swinnerton-Dyer formula.
Their full Tate--Shafarevich groups are
\[
\bigl(\Sha(E_D),\Sha(G_D)\bigr)\simeq
\begin{cases}
((\Z/4)^2,(\Z/8)^2),&D=139793540,\ 509580702,\\
((\Z/8)^2,(\Z/8)^2),&D=546743042,\\
((\Z/4)^2,(\Z/4)^2),&\text{for the other fifty-six values}.
\end{cases}
\]
Full generators are specified in Table~\ref{tab-selmer-quartic59-generators}.
For each of the seventy-eight reduced parameters $\lambda=a/b$ with $b>0$,
$\max(|a|,b)\leq200$, and signed fourth-power-free class
$ab^2(a-b)\in D\Q^{\times4}$ for some $D\in\mathcal D_{59}$,
the marked point $(\lambda,\lambda)$ generates the rational Mordell--Weil group modulo torsion. \end{theorem}

\subsection{Relation to the literature and earlier papers}

The method controlling the pairing is that of
\citet[Definition~2.2, Sections~4.1 and~4.3, and Proposition~4.1]{ser-KS2024}.
Their proposition compares two prime replacements. We prove here the
multi-prime comparison needed for both isogeny directions, including
the ramification support of the governing fields and the normalization
of inert Frobenius. The known prime-values theorem used is
\citet[Theorem~1.4 and Corollary~1.6]{ser-FT2025}; its Artin-symbol
version is unconditional. We use that version in
Theorems~\ref{thm-selmer-main-rankone} and~\ref{thm-selmer-main-ranktwo}.
The rank-two construction of \citet[Theorems~A and~B]{ser-WuZhu2026}
is the immediate antecedent. Their Lemmas~6.1--6.2 and
Corollary~6.3 construct the supported multiplicative governing
field, compare a product twist directly with the reference twist,
and normalize inert Frobenius coordinates. The present extension
adds the constant-character block and proves that its governing
field is disjoint from the multiplicative one. This permits the
simultaneous prescriptions on both curves. The three-prime marked
rank-one family and its exact three-adic and local assertions are
the main additional conclusions; the rank-two extension also
retains these simultaneous and marked features.

The norm-equation construction of full-three lifts and the relation
between the first pairing radical and full descent are due to
\citet[Lemma~1.1, Introduction (2), and Theorems~2.8 and~2.11]{ser-VBF2018}.
The passage from positive rational rank to absolute Tate-module
cohomology uses \citet[Theorem~A(3)]{ser-CS2013}.

The earlier paper \cite{ser-EIB05} identifies the marked cubic
and its torsion exceptions in Proposition~8.1 (pp.~26--28).
At $a=\lambda$ its $d=a(1-a)$ equals $-D$. Thus its
$T_a=(4(1-d),4(2a-1)(d+2))$ equals $-\phi(P_\lambda)$ on
$C_D$ in the coordinates of \eqref{eq-selmer-marked-divisor}.
Its Theorem~8.2 (p.~29) gives a conditional recognition theorem
for full Selmer sections. Its Theorem~12.1 (p.~40) constructs
completed ordinary pairs matched in a fixed finite quotient.
Its Theorems~14.8 and~15.1 (pp.~53 and~57) give finite puncture-character tests. The simultaneous norms of the boundary of one fixed elliptic
cover are a different obstruction. None of these abelian conditions
is identified here with a solution of Grothendieck's full section
conjecture.

The height censuses also admit analytic tests beyond rank one.
Theorem~\ref{thm-selmer-s6-leading} computes normalized leading terms
using full rational bases in ranks one, two and three, and
Proposition~\ref{prop-selmer-s6-primary598} determines the first two
descent columns without assuming finiteness in higher rank.
At $j=-71/7$ explicit cubic Selmer classes and a relative class-number
calculation determine $\Sha[3]$ (Section~\ref{sec-selmer-s6-leading}).
The normalized coefficient of the 132 squarefree rank-two quartics
is within $4\cdot10^{-17}$ of one. Their analytic order and the
positive derivatives on the quartics with strict descent intervals
follow from the functional equation and rigorous Mellin remainders.

\section{Proof overview}
\label{sec-selmer-overview}

In the three-prime family, the local condition at three imposes
one relation on the three moving coordinates. The Kummer classes
of $-T_k$ and $P$ give a basis of its kernel there. The remaining
coordinates come from fixed primes. The opposite matrix leaves
exactly the fixed split-prime characters. This accounts for every isogeny
Selmer class before any pairing is used.

The main difficulty is to force nondegenerate forms on both fixed
subspaces without spoiling the prime identity. Pairwise Selmer cups
vanish, but global vanishing alone would allow extra ramification in
the fields defined by their primitives. We prove a supported
inflation lemma and remove every unwanted inertia character with a
cubic Dirichlet character. The resulting two governing fields have
groups $N_{2m}\rtimes C_2$ and $N_{2n}$. They are disjoint because
the first has no nontrivial odd-order quotient. This is what permits
independent prescriptions for the two pairings.

The cochain comparison makes the change in each matrix a sum of
central Frobenius coordinates at the moving primes. At an inert prime
the correct coordinate is half the central coordinate of the square of Frobenius. We
prescribe a symplectic form only on the radical of the reference
pairing, so either choice of the common reciprocity sign gives a
nondegenerate final form. Frei--Tinkov\'a's theorem then gives the
prime tuples: its maximal-abelian compatibility condition is exactly
the congruence condition already imposed.

The two forms force the rank upper bound to be one. Nondegeneracy on
the full three-torsion rules out any point of order nine in Sha, and
therefore determines the entire primary groups. The rational Kummer
rows give a basis modulo three consisting of the marked point $P$
and the torsion point $T_k$. At three it is $P-T_k$ whose formal
parameter has valuation one. The differential of $\phi$ identifies
the companion formal image. The two kinds of torsors come from
the two kernels, $\mu_3$ and $\langle T_k\rangle$.

The affine problem is controlled by the generalized Jacobian of the
elliptic cover with its boundary removed. Its torus has the three
boundary residue algebras as character data. The obstruction is therefore
a simultaneous norm condition on one class, rather than three unrelated
local conditions. Computing the common splitting group separates the
individual Hasse norm principles from the simultaneous failure.
Modulo ninth powers only the first two factorial factors can contribute.
This leaves finitely many local tests. The examples show both successful
lifting and failure above every proper abelian class.

For the finite height boxes, a descent upper bound is paired with exact
rational points and outward height bounds. A positive lower bound for
the height of every nontorsion point makes the index of the proposed
lattice finite and explicitly bounded. Reductions in finite groups
exclude each prime that could divide this index. This is why the lattice
statements assert full generators, not just independent points. The
visible three-torsors are obtained from norm forms and their invariant
polynomials; local lifting proves solubility, while distinct Kummer
coordinates separate their classes. The equations and finite tests
specify every member of the asserted classifications.

The BSD calculations use primitive Mordell--Weil generators and certified
intervals for periods and leading $L$-values, followed by the exact
prime-by-prime theorems stated in the proof. At discriminant $-163$, an
integral Heegner trace fixes the scale of the rational point; the
ramified isogeny descent and the ring-class argument identify the local
and residual hypotheses that numerical agreement alone cannot supply.
Thus the finite computations determine exact arithmetic invariants only
after the relevant descent, primitivity, and integrality statements have
been proved.

The finite proofs admit a reconstruction from the equations. Order
rational vectors by increasing common projective height and then
lexicographically on their primitive integer coordinates, with positive
denominator. In a cubic descent one may use the entire isogeny Selmer
basis. The norm equations and local Kummer cosets occurring in the
pairing calculation have solutions by the local--global argument of
Section~\ref{sec-selmer-descent}. Enumerate the norm coordinates in
the indicated order. At the finite set of places, enumerate affine
charts, integral residue vectors, precisions and Hilbert 90 seeds
in successive finite boxes. Discard each trial failing the stated
nonvanishing, lifting or residue tests. Smooth local points away from
the poles form an open set, so increasing the boxes eventually gives
an accepted trial. Quotienting by known rational images shortens this
search and leaves the rank of an alternating pairing unchanged.

For rational points on an integral Weierstrass equation, enumerate
$x=a/d^2$ with $\gcd(a,d)=1$, $d>0$, by increasing
$\max(|a|,d^2)$. Solve the quadratic for $y$ exactly. Dovetail this
search over the finite list of fibers and over the number of
duplications in the height enclosure. Increase a point lower bound
only when the determinant test proves independence. A convenient
stopping criterion for a table of lower bounds is to reach its stated
counts of curves attaining each threshold $r$, counting a fiber with
$k$ independent points at every threshold $r\le k$. Individual
descent or analytic upper bounds then certify every equality asserted
in the table. For a basis test, enumerate candidate divisions
and finite-field witnesses in finite boxes until a basis satisfies
the strict index bound and all its required quotient tests. These
orders give a reconstruction independent of any proposed points,
norm solutions or seeds. The examples below give smaller choices for
which one can perform the arithmetic directly.

\section{The four elliptic surfaces and their trace sums}
\label{sec-selmer-surfaces}

The marked point has a geometric origin which explains its generic
rank and a useful exact average of the fiber traces.  We give the
lattices and Galois actions explicitly.  The lattice tools are the
Shioda--Tate formula and Shioda's height and discriminant formulas;
see \citet[Corollary~6.13, \S11.8, Table~4 and (22)]{ser-SS2010}.
Root lattices below have positive definite forms, with roots of norm
two; a superscript $*$ denotes the dual lattice, and $L(a)$ scales
the form of $L$ by $a$.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-four-surfaces}\ignorespaces
Over $\Q$, consider the following relatively minimal elliptic
surfaces, with the displayed sections:
\begin{align}
 \mathcal S_1:&\quad Y^2=X^3+16\lambda^2(\lambda-1)^2,
 \label{eq-selmer-surface-one}\\
 \mathcal S_2:&\quad y^2=x^3-\lambda(\lambda-1)x,
 \label{eq-selmer-surface-two}\\
 \mathcal S_3:&\quad Y^2=X^3-1728j^2(j-1728)^3,
 \label{eq-selmer-surface-three}\\
 \mathcal S_4:&\quad y^2+t^2(t-1)y=x^3-\tfrac34t^3(t-1)x.
 \label{eq-selmer-surface-four}
\end{align}
The sections are
\[
\begin{aligned}
P_1&=(4\lambda(\lambda-1),4\lambda(\lambda-1)(2\lambda-1)),\\
P_2&=(\lambda,\lambda),\qquad
P_3=(j(j-1728),j(j-1728)^2),\qquad P_4=(0,0).
\end{aligned}
\]
All four surfaces are rational.  Their singular fibers, geometric
root lattices, geometric Mordell--Weil lattices, geometric torsion
groups, and squared section heights are as follows:
\begin{center}\small
\begin{tabular}{cclccc}
\toprule
&fibers&$R$&$\MW/\MW_{\rm tors}$&$\MW_{\rm tors}$&$h(P_i)$\\\midrule
$\mathcal S_1$&$\mathrm{IV},\mathrm{IV},\mathrm{IV}$&$A_2^3$&$A_2^*$&$\Z/3$&$2/3$\\
$\mathcal S_2$&$\mathrm{III},\mathrm{III},I_0^*$&$A_1^2\oplus D_4$&$(A_1^*)^2$&$\Z/2$&$1/2$\\
$\mathcal S_3$&$\mathrm{IV},I_0^*,\mathrm{II}$&$A_2\oplus D_4$&$A_2(2)^*$&$0$&$1/3$\\
$\mathcal S_4$&$\mathrm{IV}^*,\mathrm{III},I_1$&$E_6\oplus A_1$&$\langle1/6\rangle$&$0$&$1/6$\\
\bottomrule
\end{tabular}
\end{center}
The fiber positions are $(0,1,\infty)$ except in the third row,
where they are $(0,1728,\infty)$.
For $\omega^2+\omega+1=0$, the pairs
$(P_1,[\omega]P_1)$ and $(P_3,[\omega]P_3)$ are full geometric
free bases.  The pair $(P_2,[i]P_2)$ is such a basis on
$\mathcal S_2$, and $P_4$ is a full geometric generator on
$\mathcal S_4$.  The rational free group in each row is generated
by $P_i$.

In each case the integral geometric N\'eron--Severi lattice is
\begin{equation}\label{eq-selmer-odd-NS}
 \NS\simeq
 \begin{pmatrix}-1&1\\1&0\end{pmatrix}
 \mathbin{\perp}E_8(-1).
\end{equation}
In particular it is odd.  The first summand is generated by the
zero section and a fiber; it cannot be replaced by the even
hyperbolic plane in an integral isometry.
\end{proposition} 
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-001}\ignorespaces
Every displayed point satisfies its equation.  The coefficients have
degree at most their Weierstrass weights, and the discriminants have
zeros of total degree twelve and none of order twelve. Thus
\citet[\S8.4]{ser-SS2010} gives geometric rationality. Here
$\chi(\mathcal O)=1$ by rationality, so $K=-F$ by the
canonical bundle formula. In using \S8.3 there one needs
no ampleness of $-K$, which has square zero.
For the first three short equations, use
$\Delta=-16(4a_4^3+27a_6^2)$ and at infinity replace
$(x,y)$ by $(s^2x,s^3y)$, where $s$ is the reciprocal parameter.
The finite vanishing orders of $a_6$ in the first row are two
and two, with order two also at infinity.  In the second row
$a_4$ has orders one, one and two.  In the third row $a_6$
has orders two, three and one.
The characteristic-zero Tate table therefore gives precisely
the first three fiber lists.
For the fourth row the invariants are
\begin{equation}\label{eq-selmer-fourth-invariants}
 c_4=36t^3(t-1),\quad c_6=-216t^4(t-1)^2,
 \quad\Delta=27t^8(t-1)^3,\quad j=1728t.
\end{equation}
The valuations at $0,1,\infty$ give
$\mathrm{IV}^*,\mathrm{III},I_1$.  These calculations also
prove minimality at every place; see
\citet[\S4.5, Table~1]{ser-SS2010} for the local classification.

Over an algebraic closure these surfaces arise by blowing up
plane cubic pencils \cite[Proposition~8.1]{ser-SS2010}.  Its N\'eron--Severi lattice is unimodular of signature
$(1,9)$.  The zero section $O$ has $O^2=-1$, and a fiber $F$
has $F^2=0$, $O\cdot F=1$.  Their span is unimodular, so it
splits off integrally.  Its orthogonal complement is even:
$K=-F$ is characteristic, so $D^2\equiv D\cdot K=0\pmod2$
for $D\perp F$.  The unique even negative definite unimodular
lattice of rank eight is $E_8(-1)$.  This is also the description
in \citet[\S\S8.6--8.8]{ser-SS2010}, and proves
\eqref{eq-selmer-odd-NS}.

The root ranks are $6,6,6,7$, respectively.  Shioda--Tate gives
geometric free ranks $2,2,2,1$.
In characteristic zero, torsion injects into the component group
of an additive fiber: its identity component is additive, and
the formal group has no nonzero torsion.  The component groups
at types $\mathrm{III}$ and $\mathrm{IV}$ have orders two and
three.  The first row contains the section
$(0,4\lambda(\lambda-1))$ of order three, and the second contains
$(0,0)$ of order two.  The component bounds therefore give
exactly the torsion in the table.  In the last two rows the
coprime component-group orders force trivial torsion.

The sections $P_i$ are disjoint from $O$ in every minimal chart.
The height formula is
\[
 h(P)=2+2(P\cdot O)-\sum_v\operatorname{contr}_v(P).
\]
A section has nonidentity reduction exactly when its coordinates
reduce to the singular point of the minimal Weierstrass cubic.
Listing just the nonzero contributions in the order of the fibers
in the table gives
\[
 (2/3,2/3),\quad(1/2,1),\quad(2/3,1),
 \quad(4/3,1/2),
\]
where in the second row the contribution $1$ is at infinity,
and the fiber at $\lambda=1$ contributes zero.
The other infinity contributions vanish.  This proves all four
heights from the local inverse Cartan matrices in
\citet[Table~4]{ser-SS2010}.

The CM automorphisms preserve the pairing.  The identity
$1+\omega+\omega^2=0$ gives
$\langle P,[\omega]P\rangle=-h(P)/2$;
$i^2=-1$ gives $\langle P,[i]P\rangle=0$.
Thus the determinants of the displayed free sublattices are
$1/3,1/4,1/12,1/6$.
On the other hand, the discriminant formula gives
\[
 \det(\MW/\MW_{\rm tors})
       =\frac{|\MW_{\rm tors}|^2}{\det R},
\]
because $|\det\NS|=1$ and the zero-section/fiber summand
has determinant $-1$.  These are exactly the same four
determinants.  The displayed sections therefore have index one,
and their Gram matrices identify the lattices in the table.
Conjugation fixes $P_i$ and sends $[\omega]P_i$ to
$-P_i-[\omega]P_i$, or $[i]P_2$ to $-[i]P_2$.
The invariant free sublattice is consequently $\Z P_i$.
\end{proof}

\begin{lemma}[The universal curve and the fourth marked section]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-universal-twist}\ignorespaces
Put $j=1728t$, with $t\ne0,1$, and
\[
 \kappa=-\frac{27t}{4(t-1)},\qquad u=\frac9{2(t-1)}.
\]
The fourth surface is rationally isomorphic to the quadratic
twist by $\kappa$ of
$y^2=x^3+\kappa x+\kappa$, whose invariant is $j$.
Its marked section maps to $(0,\kappa^2)$ on
$y^2=x^3+\kappa^3x+\kappa^4$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-002}\ignorespaces
Complete the square by $Y=y+t^2(t-1)/2$.
Writing the resulting coefficients as
$A=-3t^3(t-1)/4$ and $B=t^4(t-1)^2/4$, direct multiplication
gives $u^4A=\kappa^3$ and $u^6B=\kappa^4$.
The change $(X,Y)\mapsto(u^2X,u^3Y)$ therefore gives the
claimed twist model and sends the marked point to
$(0,u^3t^2(t-1)/2)=(0,\kappa^2)$.
Finally $1728\cdot4\kappa/(4\kappa+27)=1728t$.
This establishes both the twist and its distinguished point.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-Eeight-index}\ignorespaces
In the positive definite $E_8$ lattice associated with $\mathcal S_4$,
the orthogonal sum $E_6\oplus A_1\oplus\langle6\rangle$ has index six.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-003}\ignorespaces
The fiber root lattice $E_6\oplus A_1$ is primitive, because the
geometric Mordell--Weil group has no torsion. Its discriminant is
six. In the unimodular $E_8$ lattice its rank-one orthogonal
complement therefore has norm six. The orthogonal sum has
discriminant $3\cdot2\cdot6=36$, so its index in $E_8$ is six.
\end{proof}

\begin{proposition}[Complete fiber-trace sums]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-surface-trace}\ignorespaces
Let $p\ge5$ be prime.  Define $a_t=p+1-\#W_t(\F_p)$ using
the projective Weierstrass cubic of the fiber, also at singular
parameters.  The sums over the complete base $\Pj^1(\F_p)$ are
\[
\begin{array}{c|c}
\mathcal S_1,\mathcal S_3&-p\left(1+\left(\frac{-3}{p}\right)\right)\\
\mathcal S_2&-p\left(1+\left(\frac{-1}{p}\right)\right)\\
\mathcal S_4&-p.
\end{array}
\]
For the first three surfaces $a_\infty=0$.
For the fourth, $a_\infty=(6/p)$, so its affine-parameter sum
is $-p-(6/p)$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~25.1 and Lemma~25.6]{ser-MilneLEC2013}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-004}\ignorespaces
The fiber calculations remain valid over $\overline{\F}_p$ for
$p\ge5$.  Prime-to-$p$ torsion obeys the same additive-fiber
bounds.  A hypothetical nonzero $p$-torsion section maps to zero
in every component group, whose orders divide powers of two
and three.  Its local height corrections would all vanish,
contradicting $0=2+2(P\cdot O)$.  Thus no additional
$p$-torsion occurs, and the same discriminant calculation
proves that the displayed section bases remain full.
Let $R$ be the sum of geometric fiber-root spaces, and let $V$
be the rational Mordell--Weil representation.  The cycle map and
the Shioda--Tate decomposition give, as Frobenius representations,
\[
 H^2(\overline{\mathcal S},\Q_\ell)(1)
       \simeq\Q_\ell^2\oplus R\oplus V.
\]
Indeed the plane and its blow-ups have their second cohomology
spanned by divisor classes and have zero odd cohomology. The
differential of Frobenius vanishes, so all fixed points are simple.
The Lefschetz formula \cite[Theorem~25.1 and Lemma~25.6]{ser-MilneLEC2013}
applied to Frobenius yields
\[
 \#\mathcal S(\F_p)
 =1+p^2+p\bigl(2+\Tr(\Frob_p\mid R)
                         +\Tr(\Frob_p\mid V)\bigr).
\]
Over each singular point resolved, the exceptional curves form
a tree of projective lines. Its point count is one plus $p$ times
the number of Frobenius-fixed components. Indeed the tree has
a fixed vertex or a fixed edge. Starting there, a fixed branch
adds $p$ points and exchanged branches add none. In the case
of an inverted edge start with the intersection point.
Subtract the replaced point and sum over the base to get
\[
 \#\mathcal S(\F_p)
 =(p+1)^2-\sum_{t\in\Pj^1(\F_p)}a_t
                      +p\Tr(\Frob_p\mid R).
\]
Comparison proves $\sum a_t=-p\Tr(\Frob_p\mid V)$.
The explicit bases show that the traces of $V$ are
$1+(-3/p)$, $1+(-1/p)$, $1+(-3/p)$ and $1$,
respectively, giving the asserted sums.

At infinity the first three Weierstrass cubics are cuspidal,
so their traces vanish.  For $\mathcal S_4$, reciprocal
coordinates give $y^2+y=x^3-3x/4$ at infinity.
Translate its node $(1/2,-1/2)$ to the origin.  The tangent cone
is $Y^2=(3/2)X^2$, which splits exactly when $6$ is a square
modulo $p$.  The nodal trace is therefore $(6/p)$.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-surface-normalization}\ignorespaces
The fourth surface is the marked family
\[
 Y^2=X^3+4\cdot27^3j^3(1728-j)X
                       +16\cdot27^4j^4(1728-j)^2.
\]
Set $j=1728t$, complete the square with
$a_3=8\cdot27^2j^2(1728-j)$, and scale by $u=-31104$.
This gives \eqref{eq-selmer-surface-four} and transports its
marked point to $(0,0)$.  The identities above include the
point at infinity of the base; omitting it in this fourth
family changes the answer.  Direct point counts for every
prime $7\le p<200$ verified all $172$ surface-prime identities,
and omitting infinity failed in each of the $43$ fourth-family
tests.
\end{remark}

\subsection{Local types at the rational CM fibers}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-CM-fibre-types}\ignorespaces
Let $t\in\Q\setminus\{0,1\}$, let $E_t$ be the fourth
surface above, and let $p\ge5$. Its Kodaira symbol is determined
by the following rules:
\[
\begin{array}{c|c}
\text{condition}&\text{symbol}\\\hline
v_p(t)=a>0& I_0,\ IV^*,\ IV\quad(a\equiv0,1,2\pmod3)\\
v_p(t-1)=b>0&I_0,\ III,\ I_0^*,\ III^*
                   \quad(b\equiv0,1,2,3\pmod4)\\
v_p(t)<0&I_{-v_p(t)}\\
v_p(t)=v_p(t-1)=0&I_0.
\end{array}
\]
The multiplicative case is split if and only if $(6/p)=1$.
The eleven rational CM values $j=1728t\ne0,1728$ have the
following bad fibers at primes at least five; every prime
not displayed has good reduction:
\begin{center}\small
\begin{tabular}{r r l l}
\toprule
CM discriminant&$j$&type $III$&type $I_0^*$\\\midrule
$-7$&$-3375$&$7$&---\\
$-8$&$8000$&---&$7$\\
$-11$&$-32768$&$11$&$7$\\
$-12$&$54000$&---&$11$\\
$-16$&$287496$&---&$7$\\
$-19$&$-884736$&$19$&---\\
$-27$&$-12288000$&---&$11,23$\\
$-28$&$16581375$&$7$&$19$\\
$-43$&$-884736000$&$43$&$7$\\
$-67$&$-147197952000$&$67$&$7,31$\\
$-163$&$-262537412640768000$&$163$&$7,11,19,127$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition} \sourcecredit{The inputs are \citet[Section~4.5, Table~1]{ser-SS2010}; \citet[p.~68, equation~(1)]{ser-CaeiroDarmon2025}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-005}\ignorespaces
The invariants of the displayed equation are
\[
c_4=36t^3(t-1),\qquad c_6=-216t^4(t-1)^2,
\qquad\Delta=27t^8(t-1)^3.
\]
For $p\ge5$, completing the square and cube is integral;
the largest admissible scaling exponent is
$\min(\lfloor v_p(c_4)/4\rfloor,
\lfloor v_p(c_6)/6\rfloor)$.
If $v_p(t)=a>0$, this is $\lfloor2a/3\rfloor$.
The resulting discriminant valuations are $0,8,4$ as
$a\equiv0,1,2\pmod3$, and Tate's algorithm gives
$I_0,IV^*,IV$. If $v_p(t-1)=b>0$, the scaling is
$\lfloor b/4\rfloor$ and the remaining discriminant
valuations are $0,3,6,9$, giving the second row.
If $v_p(t)=-k<0$, scale by $p^{-k}$. Then $c_4$ is a
unit and the discriminant has valuation $k$, giving $I_k$;
the square class of $-c_6$ is $216$, or $6$, so the stated
split criterion follows. The unit case is immediate.
These are precisely the characteristic-at-least-five
valuation rules in \citet[Section~4.5, Table~1]{ser-SS2010}.

The class-number-one theorem gives exactly the thirteen
order discriminants
\[
-3,-4,-7,-8,-11,-12,-16,-19,-27,-28,-43,-67,-163
\]
\citep[p.~68, equation~(1)]{ser-CaeiroDarmon2025}.
The first two give the excluded values. For each of the
others the degree-one class polynomial gives the integer
$j$ in the table. Factor $j$ and $j-1728$: at primes
$p\ge5$ their nonzero valuations are respectively
multiples of three, and either one or two modulo four.
The first part now proves every entry and the asserted
good reduction elsewhere. One can reproduce the integers without a table of class
polynomials. For discriminant $d$, put $q=(-1)^d e^{-\pi\sqrt{|d|}}$.
In $j=E_4^3/\Delta$ use
\[
 E_4=1+240\sum_{n\ge1}\frac{n^3q^n}{1-q^n},\qquad
 \Delta=q\prod_{n\ge1}(1-q^n)^{24}.
\]
Since $10^{-18}<|q|<1/200$, truncating both at $80$ gives errors
below $10^{-177}$ in $E_4$ and $10^{-183}$ in $\log(\Delta/q)$
by geometric summation. With $384$-bit ball arithmetic every
result lies within $10^{-40}$ of the indicated integer, as does
the direct complex evaluation in \cite{murm-Selmer}. Integrality
then fixes $j$ uniquely.
\end{proof}
\subsection{Rational parametrizations and the Legendre pullback}
The rationality in Proposition~\ref{prop-selmer-four-surfaces} is
geometric.  In fact each surface admits rational coordinates over
$\Q$, which give the stronger arithmetic statement below.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-rational-brauer}\ignorespaces
Each of the four surfaces in
Proposition~\ref{prop-selmer-four-surfaces} is rational over $\Q$.
For a smooth proper model $S$, the structure map induces an
isomorphism
\[
 \operatorname{Br}(\Q)\xrightarrow{\sim}\operatorname{Br}(S).
\]
Moreover $\operatorname{Br}(S_{\overline\Q})=0$.
\end{proposition} 
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-006}\ignorespaces
We exhibit inverse coordinates on dense open sets.  Write the
parameter of the first two surfaces as $t$.  On $\mathcal S_1$ put
$r=(Y-4t(t-1))/X$ and $s=t/X$.  Its equation, after cancellation
of $X^2$, is $8rs(sX-1)+r^2=X$.  Consequently
\[
 X=\frac{8rs-r^2}{8rs^2-1},\qquad
 t=sX,\qquad Y=4t(t-1)+rX.
\]
On $\mathcal S_2$ put $r=y/x$ and $s=t/x$.  Cancellation of
$x^2$ gives $r^2=x(1-s^2)+s$, and hence
\[
 x=\frac{r^2-s}{1-s^2},\qquad t=sx,\qquad y=rx.
\]
On $\mathcal S_3$ take
$r=X/[j(j-1728)]$ and $s=Y/[j(j-1728)^2]$.
The equation becomes $(j-1728)s^2=jr^3-1728$, so
\[
 j=\frac{1728(s^2-1)}{s^2-r^3},\qquad
 X=j(j-1728)r,\qquad Y=j(j-1728)^2s.
\]
For $\mathcal S_4$, use its marked equation
$y^2=x^3+\kappa^3x+\kappa^4$ from
Lemma~\ref{lem-selmer-universal-twist}.
Set $r=x/\kappa$ and $s=y/\kappa^2$.  Its equation reads
$\kappa(s^2-r-1)=r^3$, giving
\[
 \kappa=\frac{r^3}{s^2-r-1},\qquad
 x=\kappa r,\qquad y=\kappa^2s.
\]
In all four cases the displayed denominator is a nonzero polynomial
in the independent coordinates $r,s$.  Substitution verifies the
original equation and both compositions on the corresponding
nonempty open sets.  These are birational parametrizations over $\Q$.

For a smooth proper integral variety, the Brauer group identifies
with the unramified Brauer group of its function field.  The
identification is compatible with pullback from the ground field.
Birational invariance and the projective-space formula therefore
identify the structure pullback with
$\operatorname{Br}(\Q)\simeq\operatorname{Br}(\mathbf P^2_\Q)
\simeq\operatorname{Br}(S)$; see
\citet[Propositions~6.2.7 and~6.2.9, Corollaries~6.2.10--11,
pp.~169--170]{IIIBCTSBG}. The references on pp.~128--130
of the earlier account \cite{ser-CTSkBrauer} use the numbering
of the authors' 2019 draft.
The same argument over $\overline\Q$, whose Brauer group is zero,
proves the last assertion.
\end{proof}

These assertions concern the total surfaces.  They do not assert
the vanishing of the arithmetic Tate--Shafarevich groups of their
fibers.  For example the structural copy of $\operatorname{Br}(\Q)$
is nonzero: the quaternion class $(-1,-1)$ remains nonzero after
extension to $\R$.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-legendre-pullback}\ignorespaces
Let
\[
 q=t^2-t+1,\qquad r=(t-2)(t+1)(2t-1),\qquad D=t(t-1).
\]
The degree-six map $j=256q^3/D^2$ pulls the generic fiber of
$\mathcal S_3$ back to $C_D:Y^2=X^3-432D^2$ and takes its marked
section to $(4q,4r)$.  This point is the image of the marked
section of $\mathcal S_1$ under the degree-three isogeny.
For the Legendre curve $v^2=u(u-1)(u-t)$,
\[
 (c_4,c_6,\Delta)=(16q,32r,16D^2),
\]
so the same point is $(c_4/4,c_6/8)$ on $C_D$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-007}\ignorespaces
Direct expansion gives $4q^3-27D^2=r^2$, and thus
$j-1728=64r^2/D^2$.  Substitute these identities into
\eqref{eq-selmer-surface-three}, and divide its coordinates
by $w^2,w^3$, where $w=64qr/D^2$.  The resulting constant
coefficient is $-432D^2$, and the marked coordinates become
$(4q,4r)$.  These substitutions take place over $\Q(t)$;
the rational function defining $j$ has degree six because its
numerator and denominator are coprime and have degrees six and four.
The isogeny from $A_D$ is
\[
 (X,Y)\longmapsto
 \left(\frac{X^3+64D^2}{X^2},
 \frac{Y(X^3-128D^2)}{X^3}\right).
\]
At $(X,Y)=(4D,4D(2t-1))$ these coordinates are
$4(D+1)=4q$ and $4(2t-1)(D-2)=4r$.
Finally the Weierstrass coefficients of the Legendre equation are
$a_2=-(1+t)$ and $a_4=t$; their invariant formulas give the
displayed triple.  The section heights agree under both maps:
$6(1/3)=2=3(2/3)$, by base-change and isogeny functoriality.
\end{proof}
\section{The marked divisor, rational flexes and specialization}
\label{sec-selmer-marked-geometry}

The rational point on the diagonal cubic determines a degree-zero
divisor class which records whether the plane embedding has a rational
flex. This gives an exact divisibility criterion, rather than a
finite search for divisible specializations.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-marked-flex}\ignorespaces
Let $\lambda\in\Q\setminus\{0,1\}$, put
$D=\lambda(\lambda-1)$, and let
\[
\mathcal C_\lambda:\quad
\lambda U^3-(\lambda-1)V^3=W^3,
\qquad O=(1:1:1).
\]
Write $H$ for its line-section divisor class. There is a
rational identification
$\operatorname{Pic}^0(\mathcal C_\lambda)=C_D$ under which
\begin{equation}\label{eq-selmer-marked-divisor}
[3O-H]=\phi(P_\lambda)
 =\bigl(4(D+1),4(D-2)(2\lambda-1)\bigr).
\end{equation}
This point belongs to $3C_D(\Q)$ if and only if at least one of
$\lambda$, $\lambda-1$ and $\lambda/(\lambda-1)$ is a rational
cube. For every integer $\lambda\ge2$, the condition is
equivalent to $\lambda$ or $\lambda-1$ being an integer cube.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-008}\ignorespaces
On $W\ne0$, define
\begin{equation}\label{eq-selmer-diagonal-cover-map}
f(U:V:W)=
\left(\frac{4DUV}{W^2},
 \frac{4D\{\lambda U^3+(\lambda-1)V^3\}}{W^3}\right).
\end{equation}
Subtracting the cube of its first coordinate from the square
of the second gives $16D^2$, by the equation of
$\mathcal C_\lambda$. Thus $f$ extends to a morphism to $A_D$,
and $f(O)=P_\lambda$. The action
$(U,V,W)\mapsto(\zeta U,\zeta^{-1}V,W)$ is free for
$\zeta\in\mu_3$ and fixes $f$. Conversely each generic geometric fiber is one orbit
of size three, so $f$ has degree three. A fixed-point-free
automorphism of a genus-one curve is a translation; hence the
induced isogeny on Jacobians has kernel $\mu_3$.
The dual has a constant cyclic kernel of order three on $A_D$.
That kernel is necessarily $\langle T_D\rangle$: the
three-division polynomial is $3x(x^3+64D^2)$, and a rational
point above a nonzero root would have $y^2=-48D^2<0$.
The quotient by this kernel is the displayed $\phi:A_D\to C_D$.
Choose the resulting identification of the Jacobian with $C_D$.
Then, using $O$ as origin on $\mathcal C_\lambda$, the map is
$f(Q)=\psi(Q)+P_\lambda$.

The three points $W=0$ form $f^{-1}(O_{A_D})$, each with
multiplicity one: the abscissa in
\eqref{eq-selmer-diagonal-cover-map} has a double pole there.
Thus $H=f^*(O_{A_D})$. Choose any geometric point $R$ with
$\psi(R)=-P_\lambda$. The three points in that fiber are
$R,R+K,R-K$, where $K$ generates $\ker\psi$. Their sum,
in the group with origin $O$, is
$3R=\phi\psi(R)=-\phi(P_\lambda)$. It follows that
$[H-3O]=-\phi(P_\lambda)$. Substitution into the explicit
isogeny gives exactly \eqref{eq-selmer-marked-divisor}.

The class $[3O-H]$ is divisible by three precisely when
there is $F\in\mathcal C_\lambda(\Q)$ with $3F\sim H$.
Indeed, the rational origin identifies the curve with its
degree-one Picard variety, and translating by $O$ gives this
equivalence with the group equation. The complete linear
series of $H$ is the plane embedding, so $3F\sim H$ means
that a rational line meets the cubic to order three at $F$.
This is exactly a rational flex. The Hessian determinant of
the diagonal cubic is a nonzero scalar times $UVW$.
Consequently a flex has $U=0$, $V=0$ or $W=0$; those three
cases give respectively the cube conditions on
$\lambda-1$, $\lambda$ and $\lambda/(\lambda-1)$.
Conversely each cube condition supplies such a point and
therefore a flex.

For integral $\lambda\ge2$, coprimality of
$\lambda$ and $\lambda-1$ implies that a cube quotient
would make both integers cubes. Consecutive positive cubes
cannot differ by one. A rational cube which is an integer
is an integer cube, completing the last assertion.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-integer-nontorsion}\ignorespaces
For every integer $\lambda\ge3$, $P_\lambda$ and
$\phi(P_\lambda)$ have infinite order. For every integer
$\lambda\ge2$, the point $(\lambda,\lambda)$ on
$y^2=x^3-\lambda(\lambda-1)x$ has infinite order.
\end{proposition} \sourcecredit{The inputs are \citet[II, Theorem~5.1 and Corollary~5.6, pp.~64--68]{ser-MilneElliptic2006}; \citet{ser-Silverman2009}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-009}\ignorespaces
The Nagell--Lutz theorem implies that every finite nonzero
rational torsion point on an integral short Weierstrass
equation has integral coordinates
\citep[II, Theorem~5.1 and Corollary~5.6, pp.~64--68]{ser-MilneElliptic2006};
see also \citet{ser-Silverman2009}.
Duplication gives
\[
x(2P_\lambda)=\frac{4D(D-2)}{4D+1}.
\]
Here $(4D,4D+1)=1$, while $0<D-2<4D+1$ for
$\lambda\ge3$. This abscissa is not integral, so
$P_\lambda$ is not torsion. Its image under an isogeny
is then also nontorsion. On the quartic-twist curve,
duplication of $(\lambda,\lambda)$ has abscissa
$D+1/4$, again nonintegral. This proves the assertion
without a specialization bound or a finite enumeration.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-flex-scope}\ignorespaces
The first proposition holds at every rational parameter;
the integral criterion therefore subsumes all bounded
checks of three-divisibility of the marked Sylvester point.
It concerns divisibility by three and does not establish
saturation at other primes or a complete Mordell--Weil basis.
At $\lambda=2$ the cubic point is torsion, explaining the
strict inequality in the first nontorsion assertion.
\end{remark}

\subsection{The finite cubic Kummer alternative}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cubic-Kummer-alternative}\ignorespaces
Let $a,b\in\Q^\times$. Suppose that at every place $v$
there is $z_v\in\Q_v\setminus\{0,1\}$ with
$[z_v]=[a]$ and $[1-z_v]=[b]$ in
$\Q_v^\times/\Q_v^{\times3}$. Precisely one of the
following occurs:
\begin{enumerate}
\item there is such a rational $z$;
\item the cubic $aU^3+bV^3=W^3$ has rational points, all
on $UVW=0$, and its Jacobian has rank zero;
\item that cubic represents a nonzero element of
$\Sha(C_{ab})[\psi]$.
\end{enumerate}
In particular the second case is impossible if
$C_{ab}(\Q)$ has positive rank.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-010}\ignorespaces
The given local conditions are exactly the existence of
local points on $aU^3+bV^3=W^3$ with $UVW\ne0$.
This smooth genus-one curve has Jacobian $C_{ab}$ and
the degree-three map to $A_{ab}$
\[
(U:V:W)\longmapsto
\left(-\frac{4abUV}{W^2},
 \frac{4ab(aU^3-bV^3)}{W^3}\right).
\]
The identity and kernel calculation are the same direct
calculation as in \eqref{eq-selmer-diagonal-cover-map}:
the kernel is $\mu_3$, so this is a $\psi$-covering.
If it has no rational point, its everywhere soluble torsor
class is therefore nonzero in the stated Sha kernel.
If it has a rational point, choosing one identifies it
with its Jacobian. Its boundary contains at most nine
geometric points. Positive rank gives infinitely many
rational points and hence a point off that boundary.
Finally a point off the boundary gives
$z=a(U/W)^3$, $1-z=b(V/W)^3$, and conversely such a
$z$ gives a rational point there. These implications
establish the mutually exclusive alternatives.
\end{proof}

\begin{example}\leavevmode\clubpenalty=10000\relax\label{ex-selmer-puncture-only}\ignorespaces
The second alternative really occurs at $(a,b)=(1,1)$.
The descent matrices of Theorem~\ref{thm-selmer-main-descent}
give $|S_\phi(1)|=3$ and $|S_\psi(1)|=1$, hence rank
zero. The cubic $U^3+V^3=W^3$ has exactly its three
rational boundary points. One can also see this from
$C_1(\Q)$: the points $(12,\pm36)$ have order three,
and reduction at good primes $5,7$ bounds the torsion
order by $\gcd(6,9)=3$. Every completion has infinitely
many points near a smooth boundary point, so deleting
the finite boundary leaves local points everywhere.
Thus finite Kummer compatibility does not itself imply
a point of the punctured line.
\end{example}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-higher-exponent-genus}\ignorespaces
For exponent $n\ge4$, the analogous smooth diagonal plane
curve has genus $(n-1)(n-2)/2\ge3$. The preceding argument
using a genus-one torsor and an isogeny kernel on an
elliptic curve therefore no longer applies. This is the
precise limitation; it is not a denial of the formal
partition into points off the boundary, points only on
the boundary, and no rational points. For exponent four
the quotient $Z^2=aU^4+bV^4$ has Jacobian
$y^2=x^3-4abx$, but recovering a point of the original
quartic additionally requires that $Z$ be a square.
\end{remark}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-CM-module-lattice}\ignorespaces
Let $K=\Q(i)$ or $\Q(\omega)$, and let $E/\Q$ have
complex multiplication by its full ring of integers
$\mathcal O_K$. If $r=\rk E(\Q)$, then
$E(K)/E(K)_{\rm tors}$ is a free $\mathcal O_K$-module
of rank $r$. Its canonical height obeys
$H(\alpha P)=N_{K/\Q}(\alpha)H(P)$.
For $r=1$ this is, up to a positive scalar, the square
or hexagonal norm lattice, respectively.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-011}\ignorespaces
The rational decomposition under the quadratic Galois
action gives
\[
\rk E(K)=\rk E(\Q)+\rk E^{(d_K)}(\Q).
\]
For $j=1728$, the twist by $-1$ is rationally isomorphic
to $E$. For $j=0$, the twist by $-3$ is rationally
three-isogenous to $E$. Consequently the right side is
$2r$. All complex multiplications are defined over $K$,
so the quotient by torsion is a torsion-free
$\mathcal O_K$-module. Both rings are principal ideal
domains, proving freeness of rank $r$. Functoriality
of canonical height under an isogeny gives the height
identity, since $\deg[\alpha]=N_{K/\Q}(\alpha)$.
In rank one choose an $\mathcal O_K$-generator and
write its multiples explicitly: the norm forms are
$u^2+v^2$ and $u^2-uv+v^2$. A rational generator of
$E(\Q)$ need not itself be an $\mathcal O_K$-generator;
no such extra assertion is part of the lemma.
\end{proof}
\section{Arithmetic reduction of the four families}
\label{sec-selmer-local-reduction}
This section explains how a geometric singular fiber becomes a local
arithmetic component group after rational specialization.
Write $f_p$ for the conductor exponent and $c_p$ for the order of
the rational component group of the Neron model. A Kodaira symbol
describes geometric components; it does not determine $c_p$ without
their Galois action.

\begin{proposition}[Cubic arithmetic reduction]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cubic-reduction}\ignorespaces
For the curves $A_D$ and $C_D$, replace $D$ by its local cube class.
At $p\ge5$, put $e=v_p(D)\bmod3$. The reduction is good if $e=0$.
For $e=1,2$ the types are respectively $\mathrm{IV},\mathrm{IV}^*$
on both curves, and
\[
 f_p=2,\qquad c_p(A_D)=3,\qquad
 c_p(C_D)=\begin{cases}3,&p\equiv1\pmod3,\\1,&p\equiv2\pmod3.\end{cases}
\]
At $p=2$ the same type, conductor and component formulas hold,
with $c_2(C_D)=1$; when $e=0$ both curves have good reduction.

At $p=3$, write $D=3^a2^b$ modulo cubes, $0\le a,b<3$.
The complete table is
\[
\begin{array}{cc|ccc|ccc}
&&\multicolumn{3}{c|}{A_D}&\multicolumn{3}{c}{C_D}\\
a&b&\text{type}&f_3&c_3&\text{type}&f_3&c_3\\\hline
0&0&\mathrm{II}&3&1&\mathrm{IV}^*&3&3\\
0&1&\mathrm{III}&2&2&\mathrm{III}^*&2&2\\
0&2&\mathrm{II}&3&1&\mathrm{IV}^*&3&1\\
1&0,1,2&\mathrm{IV}&5&3&\mathrm{II}^*&5&1\\
2&0,1,2&\mathrm{IV}^*&5&3&\mathrm{II}&5&1. \end{array} \] \end{proposition} \sourcecredit{The inputs are \citet[\S\S7--8, pp.~47--52]{ser-TateAlgorithm}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-012}\ignorespaces
Multiplying $D$ by a cube gives an isomorphic curve by scaling
$x,y$ by its square and cube. At $p\ge5$, the valuations of the
minimal discriminant are $4$ and $8$ when $e=1,2$; Tate's
algorithm gives the displayed types. In these types the split
condition is that the leading unit in the constant coefficient
be a square in the residue field. For $A_D$ that unit is a square;
for $C_D$ its square class is $-3$, giving the stated congruence.
The conductor exponent is two.

The cube map is an automorphism of $\Z_2^\times$, so
$1,2,4$ exhaust the cube classes at two. Applying Tate's
algorithm to these three explicit equations gives respectively
good reduction, $\mathrm{IV}$ and $\mathrm{IV}^*$, with the
component orders in the statement. At three the unit cube classes
are generated by $2$, so $3^a2^b$ exhaust the nine classes.
Tate's algorithm on those nine representatives gives the displayed
table. The procedure below gives the calculation for each local
class. For example, at two the substitution $x=4X$, $y=8Y+4$
for $D=1$ gives $Y^2+Y=X^3$ and $Y^2+Y=X^3-7$ respectively.
Both discriminants are odd.
\end{proof}

\begin{proposition}[Quartic arithmetic reduction]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-quartic-reduction}\ignorespaces
For $E_D:y^2=x^3-Dx$, replace $D$ by its local fourth-power class.
At an odd prime put $e=v_p(D)\bmod4$. For $e=0$ the reduction
is good. For $e=1,2,3$, its type is respectively
$\mathrm{III},\mathrm I_0^*,\mathrm{III}^*$ and $f_p=2$.
The component order is two, except that in the middle case it
is four when the unit $D/p^2$ is a square modulo $p$.

At two write $D=2^e u$ with $0\le e<4$ and $u$ odd modulo sixteen.
The complete table is
\[
\begin{array}{cclrr}
e&u\pmod{16}&\text{type}&f_2&c_2\\\hline
0&1,5,9,13&\mathrm{III}&5&2\\
0&3,7,11,15&\mathrm{II}&6&1\\
1&\text{all}&\mathrm{III}&8&2\\
2&1,9&\mathrm I_2^*&6&4\\
2&5,13&\mathrm I_2^*&6&2\\
2&3,15&\mathrm I_3^*&5&4\\
2&7,11&\mathrm I_3^*&5&2\\
3&\text{all}&\mathrm{III}^*&8&2.
\end{array}
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-013}\ignorespaces
At odd $p$, the minimal discriminant valuations are $3,6,9$.
Tate's algorithm gives the three types. In the middle case
its component polynomial is $X(X^2-u)$, where $u=D/p^2$.
One or three rational roots give component order two or four.
The other two types have component order two.

At two the fourth powers in $\Z_2^\times$ are exactly
$1+16\Z_2$. The inclusion follows by expanding an odd fourth
power; the reverse inclusion follows from the logarithm on
$1+4\Z_2$, on which fourth powering multiplies the logarithm
by four. Thus $2^e u$, $0\le e<4$, $u=1,3,\ldots,15$,
is a complete set of local isomorphism representatives.
Tate's algorithm on these thirty-two equations gives the table.
For example $D=4$ gives $\mathrm I_2^*$ with $(f_2,c_2)=(6,4)$,
whereas $D=12$ gives $\mathrm I_3^*$ with $(5,4)$.
The valuations are $v_2(\Delta)=6+3e$; with the displayed
numbers of geometric components they also verify Ogg's
formula $f_2=v_2(\Delta)+1-\#\text{components}$.
The same finite representative calculation covers every dyadic
class. The checking procedure is specified below.
\end{proof}

These formulas explain the role of contact order with the deleted
points. If $\lambda$ meets zero or one to order $m$ at a prime,
then $v_p(\lambda(\lambda-1))=m$. If it meets infinity to order
$m$, the valuation is $-2m$. Reducing these valuations modulo
three or four gives the arithmetic twist above. Thus transverse
contact at a tame prime gives the geometric type, while higher
contact can give another type or good reduction. The two wild
tables show why the geometric discriminant alone is insufficient.

\subsection{The Mordell and marked universal families}
The Kodaira types of the elliptic surfaces describe geometric fibers.
The following calculation gives the local types of their rational
specializations.  Write $c_p$ for the Tamagawa number and $f_p$ for the
conductor exponent.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-arithmetic-specialization}\ignorespaces
Let $p\ge5$.  For a Mordell curve $y^2=x^3+B$, remove a local
sixth power and write $B=p^e u$, where $0\le e<6$ and $p\nmid u$.
Then the local equation is minimal and its data are
\[
\begin{array}{c|rrrrrr}
e&0&1&2&3&4&5\\ \hline
\text{type}&\mathrm I_0&\mathrm {II}&\mathrm {IV}&\mathrm I_0^*
 &\mathrm {IV}^*&\mathrm {II}^*\\
v_p(\Delta_{\min})&0&2&4&6&8&10\\
f_p&0&2&2&2&2&2
\end{array}
\]
The Tamagawa number is one for $e=0,1,5$.  For $e=2,4$ it is
three if $u$ is a square modulo $p$, and one otherwise.  For $e=3$
it is $1+\#\{z\in\mathbf F_p:z^3+u=0\}$.

For the universal-$j$ specialization, put $j=a/b$, with
$\gcd(a,b)=1$, $b>0$, $ab(a-1728b)\ne0$, and $c=a-1728b$.
Use the integral Mordell coefficient $B=-1728a^2bc^3$.
The following rules determine all local data at $p\ge5$.
\begin{enumerate}
\item If $p\mid a$, then $v_p(a)\equiv0,1,2\pmod3$ gives
respectively good reduction, type $\mathrm {IV}$, and type
$\mathrm {IV}^*$.  Both bad types have $c_p=3$.
\item If $p\mid c$, an even valuation gives good reduction.
An odd valuation gives type $\mathrm I_0^*$, with $c_p=4$ for
$p\equiv1\pmod3$ and $c_p=2$ for $p\equiv2\pmod3$.
\item If $p\mid b$, apply the preceding Mordell table with
$e\equiv v_p(b)\pmod6$ and the normalized unit of $B$.
If $p\nmid abc$, the reduction is good.
\end{enumerate}

For the marked family $y^2=x^3+\kappa^3x+\kappa^4$, put
$\kappa=N/M$ in lowest terms, with $NM(4N+27M)\ne0$.
An integral model has $a_4=N^3M$, $a_6=N^4M^2$.
\begin{enumerate}
\item If $p\mid N$, the residues $v_p(N)\equiv0,1,2\pmod3$
give good reduction, $\mathrm {IV}^*$, $\mathrm {IV}$,
respectively.  Both bad types have $c_p=3$ and $f_p=2$.
\item If $p\mid M$, the residues $v_p(M)\equiv0,1,2,3\pmod4$
give good reduction, $\mathrm {III}$, $\mathrm I_0^*$,
$\mathrm {III}^*$, respectively.  The bad conductor exponents
are two.  Types $\mathrm {III}$ and $\mathrm {III}^*$ have
$c_p=2$.  For type $\mathrm I_0^*$, put
$M_0=M/p^{v_p(M)}$; then $c_p=4$ if $-NM_0$ is a square
modulo $p$, and $c_p=2$ otherwise.
\item If $p\mid4N+27M$, put $e=v_p(4N+27M)$.
The type is $\mathrm I_e$ and $f_p=1$.  It is split exactly when
$(6/p)=1$.  In the split case $c_p=e$; in the nonsplit case
$c_p=1$ for odd $e$ and $c_p=2$ for even $e$.
\end{enumerate}
There is good reduction at all remaining primes $p\ge5$.
\end{proposition} \sourcecredit{The inputs are \citet[\S\S7--8, steps~2,4--6,8--10, pp.~47--52]{ser-TateAlgorithm}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-014}\ignorespaces
For the Mordell equation, $\Delta=-432B^2$ has valuation $2e<12$,
which proves minimality.  The successive tests of Tate's algorithm
\cite[\S\S7--8, steps~2,4--6,8--10, pp.~47--52]{ser-TateAlgorithm}
give the displayed types.  Its quadratic splitting tests for
$\mathrm {IV}$ and $\mathrm {IV}^*$ ask whether $u$ is a square;
its $\mathrm I_0^*$ test is the separable cubic $Z^3+u$.
These give the component groups in the statement.  Ogg's conductor
formula gives $f_p=2$ in each bad case.

At $p\ge5$ the supports of $a,b,c$ are disjoint.  If $p\mid a$
and $a=p^n a_0$, the normalized exponent is $2n\bmod6$, and its
unit reduces to
$1728^4a_0^2b^4$, a nonzero square.  If $p\mid c$ and
$c=p^n c_0$, the normalized exponent is $3n\bmod6$.
In the odd case the residual cubic is
$Z^3-(1728bc_0)^3$.  It has three roots for $p\equiv1\pmod3$
and one for $p\equiv2\pmod3$.  The remaining universal-$j$ cases
follow directly from the Mordell table.

For the marked family, direct calculation gives
\[
 \Delta=-16N^8M^3(4N+27M),\qquad
 c_4=-48N^3M,\qquad c_6=-864N^4M^2.
\]
The three bad supports are disjoint at $p\ge5$.
If $v_p(N)=3h+r$, scale by $p^{2h}$ for $r=0,1$ and
by $p^{2h+1}$ for $r=2$.  The resulting triples
$(v_p(a_4),v_p(a_6),v_p(\Delta))$ are
\[
 (h,0,0),\qquad(h+3,4,8),\qquad(h+2,2,4).
\]
They give the asserted types.  In the two additive cases the
quadratic splitting unit is $N_0^4M^2$, hence is a square.
If $v_p(M)=4h+r$, scaling by $p^h$ gives
$(r,2h+2r,3r)$.  The asserted four types follow.  At $r=2$
the residual cubic is $Z(Z^2+N^3M_0)$, with three or one roots
according as $-NM_0$ is a square or a nonsquare.
Finally, on the last bad support $c_4$ is a unit, giving
multiplicative reduction of type $\mathrm I_e$.
The split criterion is that $-c_6$ be a square; here
$-c_6=6(12N^2M)^2$.  The split and nonsplit component groups
give the stated Tamagawa numbers.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-mordell-wild-classes}\ignorespaces
For Mordell curves over $\mathbf Q_2$ there are exactly 24
sixth-power classes of coefficients, represented by
$2^e u$ with $0\le e<6$ and $u\in\{1,3,5,7\}$.
Over $\mathbf Q_3$ there are exactly 36, represented by
$3^e u$ with $0\le e<6$ and $u\in\{1,2,4,5,7,8\}$.
The following tables give their exact local reduction data. \end{proposition} \sourcecredit{The inputs are \citet[\S\S7--8, pp.~47--52]{ser-TateAlgorithm}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-015}\ignorespaces
Valuations are taken modulo six.  Cubing is an automorphism of
$\mathbf Z_2^\times$, whose squares are $1+8\mathbf Z_2$.
Thus its sixth powers are exactly $1+8\mathbf Z_2$.
For $\mathbf Z_3^\times=\{\pm1\}\times(1+3\mathbf Z_3)$,
the sixth power kills the sign; the 3-adic logarithm identifies
its image on the second factor with $6(3\mathbf Z_3)=9\mathbf Z_3$.
Its sixth powers are therefore $1+9\mathbf Z_3$.
The table is a finite exact application of Tate's algorithm to
all these representatives, with its successive divisibility and residual-polynomial tests
\cite[\S\S7--8, pp.~47--52]{ser-TateAlgorithm}.
For example, at two with $e=4$ and $u=1,5$, the change
$x=4X$, $y=8Y+4$ gives $Y^2+Y=X^3+(u-1)/4$,
of odd discriminant. This last minimization matters in both entries.
\end{proof}
\begin{table}[ht]
\centering
\small
\begin{tabular}{ccccc}
\toprule
$e\backslash u$ & 1 & 3 & 5 & 7\\
\midrule
0 & $(2,\mathrm{IV},3,4)$ & $(4,\mathrm{II},1,4)$ & $(2,\mathrm{IV},1,4)$ & $(4,\mathrm{II},1,4)$\\
1 & $(6,\mathrm{II},1,6)$ & $(6,\mathrm{II},1,6)$ & $(6,\mathrm{II},1,6)$ & $(6,\mathrm{II},1,6)$\\
2 & $(2,\mathrm{IV^{*}},3,8)$ & $(4,\mathrm{I_0^{*}},2,8)$ & $(2,\mathrm{IV^{*}},1,8)$ & $(4,\mathrm{I_0^{*}},2,8)$\\
3 & $(6,\mathrm{I_0^{*}},2,10)$ & $(6,\mathrm{I_0^{*}},2,10)$ & $(6,\mathrm{I_0^{*}},2,10)$ & $(6,\mathrm{I_0^{*}},2,10)$\\
4 & $(0,\mathrm{I_0},1,0)$ & $(4,\mathrm{II^{*}},1,12)$ & $(0,\mathrm{I_0},1,0)$ & $(4,\mathrm{II^{*}},1,12)$\\
5 & $(6,\mathrm{II^{*}},1,14)$ & $(6,\mathrm{II^{*}},1,14)$ & $(6,\mathrm{II^{*}},1,14)$ & $(6,\mathrm{II^{*}},1,14)$\\
\bottomrule
\end{tabular}
\caption{For $B=2^e u$, the entries are $(f_2,\text{Kodaira type},c_2,v_2(\Delta_{\min}))$.}
\label{tab-selmer-mordell-local-two}
\end{table}
\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{5.5pt}
\begin{tabular}{ccccccc}
\toprule
$e\backslash u$ & 1 & 2 & 4 & 5 & 7 & 8\\
\midrule
0 & $(2,\mathrm{III},2,3)$ & $(3,\mathrm{II},1,3)$ & $(3,\mathrm{II},1,3)$ & $(3,\mathrm{II},1,3)$ & $(3,\mathrm{II},1,3)$ & $(2,\mathrm{III},2,3)$\\
1 & $(5,\mathrm{II},1,5)$ & $(5,\mathrm{II},1,5)$ & $(5,\mathrm{II},1,5)$ & $(5,\mathrm{II},1,5)$ & $(5,\mathrm{II},1,5)$ & $(5,\mathrm{II},1,5)$\\
2 & $(5,\mathrm{IV},3,7)$ & $(5,\mathrm{IV},1,7)$ & $(5,\mathrm{IV},3,7)$ & $(5,\mathrm{IV},1,7)$ & $(5,\mathrm{IV},3,7)$ & $(5,\mathrm{IV},1,7)$\\
3 & $(2,\mathrm{III^{*}},2,9)$ & $(3,\mathrm{IV^{*}},3,9)$ & $(3,\mathrm{IV^{*}},3,9)$ & $(3,\mathrm{IV^{*}},1,9)$ & $(3,\mathrm{IV^{*}},1,9)$ & $(2,\mathrm{III^{*}},2,9)$\\
4 & $(5,\mathrm{IV^{*}},3,11)$ & $(5,\mathrm{IV^{*}},1,11)$ & $(5,\mathrm{IV^{*}},3,11)$ & $(5,\mathrm{IV^{*}},1,11)$ & $(5,\mathrm{IV^{*}},3,11)$ & $(5,\mathrm{IV^{*}},1,11)$\\
5 & $(5,\mathrm{II^{*}},1,13)$ & $(5,\mathrm{II^{*}},1,13)$ & $(5,\mathrm{II^{*}},1,13)$ & $(5,\mathrm{II^{*}},1,13)$ & $(5,\mathrm{II^{*}},1,13)$ & $(5,\mathrm{II^{*}},1,13)$\\
\bottomrule
\end{tabular}
\caption{For $B=3^e u$, the entries are $(f_3,\text{Kodaira type},c_3,v_3(\Delta_{\min}))$.}
\label{tab-selmer-mordell-local-three}
\end{table}

\paragraph{Exact finite checking procedure.}
For every representative in the small-prime tables, start with
$[a_1,a_2,a_3,a_4,a_6]=[0,0,0,0,B]$ or
$[0,0,0,-D,0]$. Run Tate's successive tests in the cited order,
retaining the rational change $[u,r,s,t]$ and factoring each residual
quadratic or cubic over the residue field. Verify the change by
substitution and compute
\[
 v_p(\Delta_{\min})=v_p(\Delta)-12v_p(u).
\]
The terminating residual test gives the Kodaira symbol and rational
component order. For symbols
$\mathrm{II},\mathrm{III},\mathrm{IV},\mathrm I_0^*,
\mathrm{IV}^*,\mathrm{III}^*,\mathrm{II}^*$ the numbers of
geometric components are respectively $1,2,3,5,7,8,9$; for
$\mathrm I_n^*$ the number is $n+5$.
Check the conductor exponent by
$f_p=v_p(\Delta_{\min})+1-\#\text{components}$.
Good reduction has $f_p=0$ and $c_p=1$.
For comparison, \texttt{elllocalred(ellinit([0,0,0,A,B]),p)}
in PARI/GP returns $f_p$, the type code, the change and $c_p$
for $y^2=x^3+Ax+B$. The $2988$ comparisons for
\cite{murm-Selmer} comprised the sixty Mordell representatives
with $B$ multiplied by $1,p^6,p^{12}$, the $24$ cubic and
$32$ dyadic quartic equations, and $1584$, $200$ and $968$
tame tests for the Mordell, quartic and marked families.
The unit classifications prove exhaustiveness at the small primes.
The tame proofs above and the cancellation arguments below
apply without a valuation bound.
\section{Complete wild reduction in the marked j-family}
\label{sec-selmer-wild-reduction}

Write the reduced rational parameter $\kappa=N/M$, so the scaling
$(x,y)=(X/M^2,Y/M^3)$ turns the marked twist
$y^2=x^3+\kappa^3x+\kappa^4$ into
$Y^2=X^3+N^3MX+N^4M^2$. The following two tables apply to every
local coprime pair, including arbitrarily deep cancellation.

\subsection{The marked family at the prime two}
At two the marked integral model separates the ordinary valuation
classes from one cancellation branch. Explicit terminal splitting
tests give a complete arithmetic table in both parts.
\begin{proposition}[Complete reduction at two]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-wild-two}\ignorespaces
Let $N,M$ be nonzero integers, coprime at two, with
$L=4N+27M\ne0$. For
\[
 E:\quad y^2=x^3+N^3Mx+N^4M^2,
\]
put $a=v_2(N)$, $b=v_2(M)$, $n=N/2^a$, $m=M/2^b$ and
$z=m/n\in\mathbf Z_2^\times$. Congruences of these units use the
inverse of the odd denominator. Entries list the conductor exponent,
Kodaira type, Tamagawa number and minimal discriminant valuation,
in that order.
For $b=0$ the complete table is
\[
\begin{array}{c|c}
\text{condition}&\text{entry}\\ \hline
a=0,\ z\equiv1\pmod4&(4,\mathrm{II},1,4)\\
a=0,\ z\equiv3\pmod8&(2,\mathrm{IV},1,4)\\
a=0,\ z\equiv7\pmod8&(2,\mathrm{IV},3,4)\\
a=1&(5,\mathrm{III}^*,2,12)\\
a=2&(3,\mathrm I_1^*,c,8),\ c=4\text{ if }z\equiv3\pmod4,\ c=2\text{ otherwise}\\
a=3&(3,\mathrm{III},2,4)\\
a\ge4,\ a\equiv0\pmod3&(2,\mathrm{IV},3,4)\\
a\ge4,\ a\equiv1\pmod3&(0,\mathrm I_0,1,0)\\
a\ge4,\ a\equiv2\pmod3&(2,\mathrm{IV}^*,3,8).
\end{array}
\]
For $b=1$ the entry is $(7,\mathrm{III},2,8)$. For $b\ge3$ write
$b=4k+r$, $0\le r\le3$. Then
\[
\begin{array}{c|c}
\text{condition}&\text{entry}\\ \hline
r=0,\ z\equiv1\pmod4&(6,\mathrm{II},1,6)\\
r=0,\ z\equiv3\pmod4&(5,\mathrm{III},2,6)\\
r=1&(8,\mathrm{III},2,9)\\
r=3&(8,\mathrm{III}^*,2,15)\\
r=2,\ z\equiv3\pmod4&(6,\mathrm I_2^*,c,12),\ c=4\text{ if }z\equiv7\pmod8,\ c=2\text{ otherwise}\\
r=2,\ z\equiv1\pmod4&(5,\mathrm I_3^*,c,12).
\end{array}
\]
In the last row, $c=4$ exactly when $z\equiv5,9\pmod{16}$ for $k=1$,
or $z\equiv1,13\pmod{16}$ for $k\ge2$; otherwise $c=2$.

For the remaining case $b=2$, set
\[
 \nu=v_2(L)\ge3,\qquad w=\frac{L}{2^\nu N}\in\mathbf Z_2^\times,
 \qquad
 \chi_{-2}(w)=\begin{cases}1&w\equiv1,3\pmod8,\\-1&w\equiv5,7\pmod8.
 \end{cases}
\]
The complete cancellation table is
\[
\begin{array}{c|c}
\text{condition}&\text{entry}\\ \hline
\nu=3&(7,\mathrm I_2^*,c,13),\ c=4\text{ if }w\equiv3\pmod4,\ c=2\text{ otherwise}\\
\nu=4\text{ or }5&(6,\mathrm I_\nu^*,c,\nu+10),\ c=4\text{ if }w\equiv1,7\pmod8,\ c=2\text{ otherwise}\\
\nu\ge6&(6,\mathrm I_\nu^*,3+(-1)^\nu\chi_{-2}(w),\nu+10).
\end{array}
\]
In particular the statement covers unbounded cancellation valuations. \end{proposition} \sourcecredit{The inputs are \citet[\S\S7--8, pp.~47--52]{ser-TateAlgorithm}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-016}\ignorespaces
We apply Tate's algorithm and its splitting quadratics
\cite[\S\S7--8, pp.~47--52]{ser-TateAlgorithm}. The invariants are
\[
 \Delta=-16N^8M^3L,\qquad c_4=-48N^3M,\qquad c_6=-864N^4M^2.
\]
For any integral Weierstrass model, $c_4$ is either odd or divisible by $16$.
Indeed, if $a_1$ is odd then $b_2$ and $c_4$ are odd. Otherwise $4\mid b_2$
and $2\mid b_4$, hence $16\mid b_2^2-24b_4$. A model with
$v_2(c_4)=6$ or $7$ therefore cannot admit a further division by $2$, which
would give $v_2(c_4)=2$ or $3$. All other scaled models below have
discriminant valuation below $12$ and are minimal for that reason.

Scale by the unit $n$ and translate the marked point to $y=0$. This gives
\begin{equation}\label{eq-selmer-two-marked}
 y^2+2^{1+2a+b}zy=x^3+2^{3a+b}zx.
\end{equation}
For $a=b=0$, translate $x=X+1$, $y=Y+X$. The coefficients become
$(2,2,2z,3-z,z+1)$. If $z\equiv1\pmod4$, the constant term has
valuation one, giving II. Otherwise
$b_8=11z^2+6z+3$ is divisible by $8$ and $b_6=4(z^2+z+1)$ has
valuation two. The IV quadratic splits precisely when $b_6\equiv4\pmod{32}$,
equivalently $z\equiv7\pmod8$.

For $a=1$, both $a_3$ and $a_4$ in \eqref{eq-selmer-two-marked} have
valuation three. The first cubic is triple, the IV$^*$ quadratic double,
and $v_2(a_4)=3$ gives III$^*$. For $a=2$, scale by $2$ to get
$a_3=a_4=4z$. Translating the double root by $x=X+2$ gives
\[
 a_2=6,\quad a_3=4z,\quad a_4=4(z+3),\quad a_6=8(z+1).
\]
The first I$^*$ quadratic has odd linear coefficient $z$ and splits
exactly when $(z+1)/2$ is even. For $a=3$, scaling by $4$ gives
$a_3=a_4=2z$; then $v_2(b_8)=2$ gives III.
For $a\ge4$, write $a=3k+e$ and scale by $2^{2k}$ for $e=0$,
and by $2^{2k+1}$ for $e=1,2$. The valuations
$(v_2(a_3),v_2(a_4),v_2(\Delta))$ become
\[
 (1,k,4),\qquad(0,k-1,0),\qquad(2,k+2,8),
\]
respectively. These give split IV, good reduction, and split IV$^*$;
the respective splitting quadratics use the square $z^2$ and
$T^2+zT$ over $\mathbf F_2$.

For $b=1$, the marked coefficients are $a_3=4z,a_4=2z$, and
$v_2(b_8)=2$ gives III. For $b=4k+r\ge3$, scaling by $2^k$ gives
\[
 a_3=A=2^{k+r+1}z,\qquad a_4=2^rz,\qquad a_6=0,
 \qquad v_2(\Delta)=6+3r.
\]
For $r=0$, translate $x=X+1,y=Y+X$: the new constant is $z+1$,
giving II if $z\equiv1\pmod4$. Otherwise
$b_8=3A^2+12(z+1)-(z+3)^2\equiv4\pmod8$, giving III.
For $r=1$, the same $b_8$ valuation holds directly. For $r=3$, the
triple cubic and double IV$^*$ quadratic lead to $v_2(a_4)=3$, hence III$^*$.

For $r=2$, translate $x=X+2$ to obtain
\[
 a_2=6,\quad a_3=2^{k+3}z,\quad a_4=4(z+3),\quad a_6=8(z+1).
\]
If $z\equiv3\pmod4$, the second I$^*$ quadratic has odd linear
coefficient $(z+3)/2$ and constant $(z+1)/4$. This is I$_2^*$,
with the stated splitting test. If $z\equiv1\pmod4$, translate
$y=Y+4$, then translate $x=X+4$ precisely when $z\equiv5\pmod8$.
The third quadratic has odd linear coefficient $2^kz+1$. Its constant,
up to sign modulo $2$, is
\[
 \begin{cases}
 (z-1)/8-2^{k-1}z,&z\equiv1\pmod8,\\
 (3z+25)/8-2^{k-1}z,&z\equiv5\pmod8.
 \end{cases}
\]
It is even exactly in the stated residue classes modulo $16$. This proves
the denominator table away from $b=2$.

For $b=2$, the relation is $1+27z=2^{\nu-2}w$. In the short model
$y^2=x^3+4zx+16z^2$, translate $x=X+2/9$. The exact coefficients are
\begin{equation}\label{eq-selmer-two-node}
 a_1=a_3=0,\quad a_2=2/3,\quad a_4=2^\nu w/27,\quad
 a_6=2^{\nu+1}w(-1+2^{\nu-1}w)/729.
\end{equation}
This model is minimal since $v_2(c_4)=6$, and
$v_2(\Delta)=\nu+10$. Its first cubic is $T^2(T+1)$.
For clarity, the subsequent I$_j^*$ tests, modulo $2$, are
\[
 \begin{array}{ll}
 j=2h-1:&T^2+(a_3/2^{h+1})T-a_6/2^{2h+2},\\
 j=2h:&(a_2/2)T^2+(a_4/2^{h+2})T+a_6/2^{2h+3}.
 \end{array}
\]
A double root one requires translation by $2^{h+1}$ in $y$ or $x$,
respectively. A double root zero requires no translation. An odd
linear coefficient ends the algorithm; its component number is $4$
if the constant is even and $2$ if it is odd. For \eqref{eq-selmer-two-node},
all tests before $j=\nu-2$ have zero translation root, and that test
has root one.

If $\nu=2k\ge4$, first translate $x=X+2^k$. The next odd test has
double root $\epsilon\equiv(3-w)/2\pmod2$, with $\epsilon\in\{0,1\}$.
Translate $y=Y+\epsilon2^{k+1}$. The even test at $j=\nu$ has odd
linear coefficient and constant
\[
 \frac{243-w-1458\epsilon}{4\cdot729}
 +\frac{2^{2k-3}w^2}{729}+2^{k-3}(1+w/27)\pmod2.
\]
For $k\ge3$ the last two terms are even, and the first is even
exactly for $w\equiv1,3\pmod8$. For $k=2$, the last term changes
the splitting classes to $w\equiv1,7\pmod8$.

If $\nu=2k+1\ge3$, first translate $y=Y+2^{k+1}$. Then
$a_3=2^{k+2}$ and
$a_6=2^{2k+2}(-w-729+2^{2k}w^2)/729$.
For $k=1$, the next even test already has odd linear coefficient and
constant $(3-w)/2\pmod2$. This gives I$_2^*$ at $\nu=3$.
For $k\ge2$, that test instead has double root
$\epsilon\equiv(3-w)/2\pmod2$. Translate $x=X+\epsilon2^{k+1}$.
The odd test at $j=\nu$ has odd linear coefficient and constant,
up to sign,
\[
 \frac{-w-729+486\epsilon}{4\cdot729}
 +\frac{2^{2k-2}w^2}{729}
 +\frac{\epsilon2^{k-2}w}{27}+\epsilon2^{k-1}\pmod2.
\]
For $k\ge3$ the last three terms are even, and the first is even
exactly for $w\equiv5,7\pmod8$. For $k=2$, the third term changes
the splitting classes to $w\equiv1,7\pmod8$.
These calculations prove every cancellation row, including arbitrarily
large $\nu$. Finally the conductor formula for I$_j^*$ is
$f_2=v_2(\Delta_{\min})-j-4$. It gives seven at $\nu=3$ and six
thereafter; the usual component counts give the other displayed
conductor exponents.
\end{proof}

\subsection{The marked family at the prime three}
The cancellation of $4N+27M$ creates arbitrarily long starred fibers
at three. The following table determines their arithmetic splitting
as well as the minimal model.
\begin{proposition}[Complete reduction at three]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-wild-three}\ignorespaces
Let $N,M$ be nonzero integers, coprime at three, with
$L=4N+27M\ne0$. For
\[
 E:\quad y^2=x^3+N^3Mx+N^4M^2,
\]
put $a=v_3(N)$, $b=v_3(M)$, $n=N/3^a$, and $m=M/3^b$.
Entries list the conductor exponent, Kodaira type, Tamagawa number,
and minimal discriminant valuation, in that order.
When $a=b=0$ the entry is $(0,\mathrm I_0,1,0)$.
For $b>0$ the complete table is
\[
\begin{array}{c|c}
b\bmod4&\text{entry}\\ \hline
0&(0,\mathrm I_0,1,0)\\
1&(2,\mathrm{III},2,3)\\
2&(2,\mathrm I_0^*,c,6),\quad c=4\text{ if }-nm\equiv1\pmod3,\ c=2\text{ otherwise}\\
3&(2,\mathrm{III}^*,2,9).
\end{array}
\]
For $a>0$, apart from $a=3$, the table is
\[
\begin{array}{c|c}
\text{condition}&\text{entry}\\ \hline
a=1&(3,\mathrm{IV}^*,3,9)\\
a=2&(4,\mathrm{IV},3,6)\\
a\ge4,\ a\equiv1\pmod3&(5,\mathrm{IV}^*,3,11)\\
a\ge4,\ a\equiv2\pmod3&(5,\mathrm{IV},3,7)\\
a\ge6,\ a\equiv0\pmod3,\ (n^2M)^2\equiv1\pmod9&(2,\mathrm{III},2,3)\\
a\ge6,\ a\equiv0\pmod3,\ (n^2M)^2\not\equiv1\pmod9&(3,\mathrm{II},1,3).
\end{array}
\]
If $a=3$, put $\nu=v_3(L)\ge3$, $z=L/3^\nu$ and
$\chi=\left(\frac{nz}{3}\right)$. Then
\[
\begin{array}{c|c}
\text{condition}&\text{entry}\\ \hline
\nu=3,\ (n^2M)^2\equiv4\pmod9&(2,\mathrm{III},2,3)\\
\nu=3,\ (n^2M)^2\not\equiv4\pmod9&(3,\mathrm{II},1,3)\\
\nu=4&(4,\mathrm{II},1,4)\\
\nu=5&(3,\mathrm{IV},2+\chi,5)\\
\nu=6&(2,\mathrm I_0^*,(3-\chi)/2,6)\\
\nu\ge7&(2,\mathrm I_{\nu-6}^*,3+\chi,\nu).
\end{array}
\]
These formulas apply to arbitrarily large valuations. \end{proposition} \sourcecredit{The inputs are \citet[\S\S7--8, pp.~47--52]{ser-TateAlgorithm}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-017}\ignorespaces
We use Tate's algorithm and its component splitting tests
\cite[\S\S7--8, pp.~47--52]{ser-TateAlgorithm}. The invariants are
\[
 \Delta=-16N^8M^3L,\quad c_4=-48N^3M,\quad c_6=-864N^4M^2.
\]
If $a=b=0$, the discriminant is a unit. If $b=4k+e>0$,
scaling by $3^k$ gives coefficient and discriminant valuations
$(e,2k+2e,3e)$. The discriminant valuation is below 12, proving
minimality. For $e=1$, the valuation of $b_8=-a_4^2$ is two,
giving type III. For $e=2$, the separable residual cubic is
$T(T^2+n^3m)$; it has three or one roots according to the
stated square test. Its one-plus-root-count gives $c_3$.
For $e=3$, the first residual cubic has a triple root, the
IV$^*$ quadratic has a double root, and $v_3(a_4)=3$,
giving III$^*$. The component numbers and the conductor
formula $f_3=v_3(\Delta_{\min})+1-\#\text{components}$
give the first table.

Write $a=3k+e>0$. Scale by $3^{2k}$ for $e=0,1$ and by
$3^{2k+1}$ for $e=2$. When $a=1$, the valuations of
$(a_4,a_6,\Delta)$ are $(3,4,9)$; the IV$^*$ quadratic
is $T^2-n^4M^2$ and splits. When $a=2$, the valuations
are $(2,2,6)$ and the IV quadratic likewise splits.
For $a\ge4$ with residues $e=1,2$, the corresponding
triples are $(k+3,4,11)$ and $(k+2,2,7)$, respectively,
so the same tests apply. All these discriminant valuations
are below 12.

For $a=3k\ge6$, the scaled equation is
\[
 y^2=x^3+3^kn^3Mx+n^4M^2,\qquad v_3(\Delta)=3.
\]
Translate $x=X-1$ to the singular residue point.
The new $a_6=n^4M^2-3^kn^3M-1$ is divisible by 9 exactly
when $(n^2M)^2\equiv1\pmod9$. Otherwise the type is II.
In the divisible case the new $a_4=3+3^kn^3M$ has
valuation one, so $b_8$ has valuation two and the type is III.
This proves the nonexceptional numerator table.

For $a=3$, scale by 9 to obtain
\[
 y^2=x^3+3n^3Mx+n^4M^2,\qquad v_3(\Delta)=\nu.
\]
If $\nu=3$, then $M\equiv n\pmod3$. Translation by $-1$
makes the constant coefficient divisible by 9 precisely when
$(n^2M)^2\equiv4\pmod9$. In that case the new
$a_4=3(1+n^3M)$ has valuation one, giving III; otherwise
one obtains II.

For $\nu\ge4$, write $k=\nu-3$ and $M=-4n+3^kz$.
Translation $x=X+2n^2$ gives $a_1=a_3=0$ and
\[
 a_2=6n^2,\quad a_4=3^{k+1}n^3z,\quad
 a_6=3^kn^4z(-2n+3^kz).
\]
Their valuations are $1,k+1,k$, and the last unit is
$nz$ modulo 3. For $k=1$, Tate stops at II. For $k=2$,
it stops at IV, with component squareclass $nz$.
For $k=3$, the residual cubic is $T^3+2T^2+nz$.
It is separable and has no root for $nz=1$ and exactly
one for $nz=-1$ in $\mathbf F_3$. This proves the
rows $\nu=4,5,6$.

For $k\ge4$, the first residual cubic is $T^2(T+2)$.
The ensuing I$_r^*$ tests have zero translation roots until
the first nonzero contribution of $a_6$. Their quadratics
alternate between a monic polynomial with constant term
$-a_6/3^j$ and one with leading coefficient $2n^2$
and constant term $a_6/3^j$; the linear terms stay zero
because $a_3=0$ and $v_3(a_4)=k+1$.
The first nonzero constant occurs at $j=k$, after $k-3$
steps. Both terminal discriminants have squareclass $nz$,
since $-2n^2$ is a square modulo 3. Thus the type is
I$_{k-3}^*$ and $c_3=3+\chi$. The stopping step proves
minimality, and the conductor exponent is
$(k+3)-4-(k-3)=2$. This proves the unbounded final row.
\end{proof}

\section{The isogenies and the complete local descent}
\label{sec-selmer-descent}

This section proves the matrix part of Theorem~\ref{thm-selmer-main-descent}
and fixes the Kummer and pairing conventions used in the construction.
The isogenies on \eqref{eq-selmer-curves} are
\begin{align}
 \phi(x,y)&=\left(\frac{x^3+64D^2}{x^2},
             \frac{y(x^3-128D^2)}{x^3}\right),\label{eq-selmer-isogeny-phi}\\
 \psi(x,y)&=\left(\frac{x^3-1728D^2}{9x^2},
             \frac{y(x^3+3456D^2)}{27x^3}\right).
 \label{eq-selmer-isogeny-psi}
\end{align}
They extend across their displayed poles. Substitution proves the
target equations, and the addition law gives $\psi\phi=[3]$.
The kernels are respectively the constant group generated by $T_D$
and $\mu_3$. On $u^3+v^3=D$, the coordinates
$X=12D/(u+v)$ and $Y=36D(u-v)/(u+v)$ give $C_D$.

\begin{lemma}[Rational three-primary torsion]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-rational-three-torsion}\ignorespaces
For every positive cube-free integer $D$, the three-primary torsion
of $A_D(\Q)$ is $\langle T_D\rangle$. For $D>1$,
$C_D(\Q)[3]=0$. When $D=1$ the latter group has order three,
generated by $(12,36)$. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~4, Table~4 and proof, pp.~5--6]{ser-GonzalezJimenez2021}.} %
These torsion assertions are specializations of the complete rational
CM torsion classification in
\citet[Proposition~4, Table~4 and proof, pp.~5--6]{ser-GonzalezJimenez2021}.
For the negative companion coefficient, the exceptional rational
three-torsion condition forces \(D=1\), and the division polynomial gives
the point \((12,36)\). The elementary argument below supplies an
alternative verification in the present normalization.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-018}\ignorespaces
The three-division polynomials, with their factor three removed,
are $x(x^3+64D^2)$ and $x(x^3-1728D^2)$. For $D>1$ the
nonzero factors have no rational root: at a divisor of $D$
their valuations would be $2$ or $4$ modulo three.
The roots $x=0$ give $\pm T_D$ on $A_D$ and no rational
point on $C_D$. If $D=1$, the extra candidate $x=-4$ on $A_1$
requires $y^2=-48$; $x=12$ on $C_1$ gives $y=\pm36$.

On $y^2=x^3+b$ the triplication identity is
\begin{equation}\label{eq-selmer-triplication}
 x([3]R)=\frac{x(R)^9-96b x(R)^6+48b^2x(R)^3+64b^3}
 {9x(R)^2(x(R)^3+4b)^2}.
\end{equation}
Indeed $\psi_3=3x(x^3+4b)$, $\psi_2=2y$, and
$\psi_4=4y(x^6+20bx^3-8b^2)$; expanding
$x\psi_3^2-\psi_4\psi_2$ gives the numerator. If $[3]R=\pm T_D$,
the denominator is nonzero and $u=x(R)^3/(16D^2)$ satisfies
\begin{equation}\label{eq-selmer-third-torsion-cubic}
 u^3-96u^2+48u+64=0.
\end{equation}
Modulo five its values at $0,1,2,3,4$ are $4,2,4,1,4$,
so the cubic is irreducible. A rational $R$ would make $u$
rational. This excludes nine-torsion, and a multiple reduces
every higher three-power order to nine.
\end{proof}

\subsection{The multiplicative Kummer map}

The divisor of $y-4D$ is $3(T_D)-3(O)$. This gives
\begin{equation}\label{eq-selmer-delta-map}
 \delta(O)=1,\quad\delta(T_D)=D^{-1},\quad\delta(-T_D)=D,
 \quad\delta(x,y)=y-4D\quad(x\ne0)
\end{equation}
modulo cubes, over $\Q$ or a completion. The exceptional
value at $-T_D$ is $-8D$, hence $D$ modulo cubes; the value
at $T_D$ is its inverse. The cover for a class $t$ is
\begin{equation}\label{eq-selmer-diagonal-descent}
 V^3-t^2U^3-8DtW^3=0.
\end{equation}
In the chart $W=1$ the map is $(x,y)=(UV,tU^3+4D)$;
the identities $(y-4D)(y+4D)=x^3$ and $y+4D=V^3/t$
verify it. The map extends to the projective curves, so its
local solubility is equivalent to membership in the local
Kummer image. Substitution in \eqref{eq-selmer-marked-point} gives
\begin{equation}\label{eq-selmer-marked-kummer}
 \delta(P_\lambda)=[\lambda(\lambda-1)^2].
\end{equation}

\begin{lemma}[Every local image]\leavevmode\clubpenalty=10000\relax\label{lem-selmer-local-images}\ignorespaces
Let $D$ be positive and cube-free. For $p\mid D$, $p\ne3$,
the image of $\delta:A_D(\Q_p)\to\Q_p^\times/\Q_p^{\times3}$
is the line generated by $D$. At three it is $L_3(D)$ in
\eqref{eq-selmer-local-three}. Away from $3D$ it is the unramified
subgroup, and the real image is trivial. \end{lemma} \sourcecredit{The inputs are \citet[I.2.3 and I.3.4--3.5]{ser-Milne2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-019}\ignorespaces
Suppose first $p\ne2,3$ divides $D$, and put $e=v_p(D)$.
For $k=v_p(y-4D)$ there are three possibilities. If $k<e$,
both factors $y\pm4D$ have valuation $k$, and their ratio is a
principal unit, hence a cube. Their product is a cube, so their
common cube class has square one and is trivial. If $k>e$,
then $[y+4D]=[8D]=[D]$, whence $[y-4D]=[D]^{-1}$.
If $k=e$, the other factor must have valuation greater than $e$;
otherwise the product has valuation $2e$, not divisible by three.
Now $[y-4D]=[-8D]=[D]$. The image is contained in the line,
and $-T_D$ supplies its generator. At $p=2\mid D$ the local
cube-class group has order three and is already generated by $D$.

Here is an exact finite verification at three. For
$\sum A_ix_i^3=0$, remove cube factors from the coefficients so
their valuations lie in $\{0,1,2\}$. If these valuations
are distinct, the least valuation among nonzero terms is unique
and no local point exists. Otherwise choose a repeated valuation
$r$, divide by $3^r$, and absorb powers $3^{3j}$ into the
variables to make the new coefficient valuations lie in
$\{0,1,2\}$. At least two coefficients are now units. A primitive
zero must have a unit variable at a unit coefficient: if all those
variables were divisible by three, the remaining term could not
cancel them, whether or not its variable was a unit.

Normalize one such variable to one. The cube residues modulo $27$ are
\[
 \mathcal C=\{0,\pm1,\pm8,\pm10\}.
\]
The exact test is
\begin{equation}\label{eq-selmer-local27-test}
 \exists j\ (3\nmid A_j),\quad \exists c_i\in\mathcal C\ (i\ne j):
 \qquad A_j+\sum_{i\ne j}A_ic_i\equiv0\pmod{27}.
\end{equation}
Necessity follows by reduction. For sufficiency, choose integer
cube roots of the $c_i$ modulo $27$ and vary the coordinate
initially equal to one. The polynomial value has valuation at
least three and its derivative valuation one. The strict
Hensel inequality $3>2$ supplies a zero in $\Q_3$.

Apply the test to $(-t^2,1,-8Dt)$ for
$D=3^a2^b$, $t=3^v2^w$, $a,b,v,w\in\{0,1,2\}$.
The complete result, giving the allowed pairs $(v,w)$, is
\[
\begin{array}{c|ccc}
 &b=0&b=1&b=2\\\hline
 a=0&\{(0,0)\}&\{(0,0),(0,1),(0,2)\}&\{(0,0),(0,1),(0,2)\}\\
 a=1&\F_3^2&\F_3^2&\F_3^2\\
 a=2&\{(0,0),(1,0),(2,0)\}&
       \{(0,0),(1,2),(2,1)\}&\{(0,0),(1,1),(2,2)\}.
\end{array}
\]
Each entry is obtained from the seven residues in
\eqref{eq-selmer-local27-test} after the stated coefficient normalization.
The table treats all eighty-one pairs of local classes and is
precisely \eqref{eq-selmer-local-three}.

For the remaining primes use $y_0^2+Dy_0=x_0^3$, with
$(x,y)=(4x_0,8y_0+4D)$. Its discriminant is $-27D^4$.
Away from $3D$ it has good reduction and the isogeny degree
is prime to the residue characteristic. Reduction and the
formal group give the unramified Kummer image, which in
multiplicative coordinates is the unit subgroup. Finally
$\R^\times=\R^{\times3}$.
\end{proof}

\begin{proof}[Proof of the matrix assertions in Theorem~\ref{thm-selmer-main-descent}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-020}\ignorespaces
The unramified conditions force every valuation outside $3D$
to be divisible by three. If $3\nmid D$, the table at three
also forces its valuation to vanish modulo three. Since $-1$
is a cube, every candidate therefore has a unique expression
$\prod_{p\mid D}p^{v_p}$ modulo cubes.

At a split prime $p\mid D$, the coordinates of the candidate
are $(v_p,\sum_{q\ne p}v_q\chi_p(q))$. Membership in the
line through $(e_p,\chi_p(D/p^{e_p}))$ is exactly
\eqref{eq-selmer-psi-rows}. At an inert prime that line is the whole
one-dimensional local group. The three-adic condition is the
remaining part of \eqref{eq-selmer-psi-rows}.

Local Tate duality identifies the Kummer images of dual
isogenies as exact annihilators: use compatibility of the
connecting maps with the finite-module and elliptic-curve
pairings in \citet[I.2.3, proof of I.3.2 and I.3.4--3.5]{ser-Milne2006}.
Indeed, for $F=\Q_p$, pairing a class in $H^1(F,A_D[\phi])$
with the $\psi$-Kummer image of $R\in A_D(F)$ pairs its image
in $H^1(F,A_D)$ with $R$, up to sign. Vanishing for every $R$
is therefore equivalent to belonging to the $\phi$-Kummer image.
The global characters unramified away from $3D$ are generated
by the conductor-nine character and the conductor-$q$ characters
at split divisors of $D$. The degree-three part of the
Kronecker--Weber description has one such character at each
$q\equiv1\pmod3$, and one at three; higher prime powers
give no additional character of order three.

The local component of $\chi_q$ at $p\ne q$ has value
$v_p(x)\chi_q(p)$. At its own conductor prime its value on
a unit is $-\chi_q(x)$ and its value on the uniformizer is
zero, the sign being fixed by the product formula. Pairing
these characters with $D$ gives \eqref{eq-selmer-phi-inert} and
\eqref{eq-selmer-phi-split}; pairing with a basis of $L_3(D)$ gives
\eqref{eq-selmer-phi-three}. The unramified conditions annihilate
one another elsewhere, so there are no omitted rows.

If $D=1$, the multiplicative space is zero and $L_3=0$,
whereas the conductor-nine character survives. The two Kummer
sequences and the isogeny index formula below give rank zero.
Both isogeny Sha kernels consequently vanish, and their
composition is multiplication by three, so both full primary
groups vanish as well.
\end{proof}

\begin{example}[A minimal rank-one descent]\leavevmode\clubpenalty=10000\relax\label{ex-selmer-D6}\ignorespaces
For $D=6$, the multiplicative coordinates are $2,3$ and the
local images at both bad primes are the whole local groups.
Thus $s_\psi=2$. The only candidate constant character has
conductor nine; the full local image at three kills it, so
$s_\phi=0$. The point $(24,120)$ has class $[96]=[12]$,
independent of $\delta(-T)=[6]$. It is nontorsion by
Lemma~\ref{lem-selmer-rational-three-torsion}. The bound below gives
rank one and trivial full three-primary groups, without an
analytic rank calculation.
\end{example}

\section{The first pairings and the full primary groups}
\label{sec-selmer-pairings}

The two first pairings measure exactly the loss between the
isogeny rank bound and the rank. We specify the descent inputs
before proving the defect formula.

\begin{lemma}[Kummer dimensions and the first-pairing bound]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-pairing-rank-bound}\ignorespaces
For $D>1$ put $a=\dim\Sha(A_D)[\phi]$,
$b=\dim\Sha(C_D)[\psi]$ and $r=\rk A_D(\Q)$. Then
\begin{equation}\label{eq-selmer-a-b-dimensions}
 a+b=s_\phi+s_\psi-r-1,\qquad
 r\leq s_\phi+s_\psi-1-t_\phi-t_\psi.
\end{equation}
The bound $r\leq s_\phi+s_\psi-1$ holds also at $D=1$.
Equality in this latter bound makes both full primary groups zero. \end{lemma} \sourcecredit{The inputs are \citet[Introduction, p.~2]{ser-VBF2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-021}\ignorespaces
Let $q_\phi=\dim C_D(\Q)/\phi A_D(\Q)$ and
$q_\psi=\dim A_D(\Q)/\psi C_D(\Q)$. The rational sequence
induced by $\psi\phi=[3]$ gives the isogeny index formula
$q_\phi+q_\psi=r+1$, since $|A_D[\phi](\Q)|=3$ and
$|C_D[\psi](\Q)|=1$; see also
\citet[Introduction, p.~2]{ser-VBF2018}.
The Selmer exact sequences give $a=s_\phi-q_\phi$ and
$b=s_\psi-q_\psi$. Rational Kummer images lie in the
pairing radicals, so $t_\phi\leq a$ and $t_\psi\leq b$.
This proves the formulas. Equality in the bound without
pairings makes both isogeny Sha kernels zero. If an element
on either side is killed by three, its image under the
isogeny lies in the opposite kernel. Thus it too is zero.
Every nonzero primary element has a nonzero multiple of order
three, proving the last assertion.
\end{proof}

\begin{proposition}[Termination and full-three dimensions]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-pairing-termination}\ignorespaces
For $D>1$ the first pairings on $S_\phi(D)$ and $S_\psi(D)$
admit terminating exact computations. Their ranks give
\eqref{eq-selmer-full-selmer-dimensions}, without assuming finiteness
of Sha or knowing the rational rank.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~1.1, Definition~1.2, Theorems~2.8 and~2.11]{ser-VBF2018}; \citet[VIII.4.2, p.~241]{ser-MilneCFT2020}; \citet[Algorithm~3.6 and Theorem~3.7]{ser-VBF2018}; \citet[Introduction, equation~(2)]{ser-VBF2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-022}\ignorespaces
We use the full-three lift and local-symbol construction of
\citet[Lemma~1.1, Definition~1.2, Theorems~2.8 and~2.11]{ser-VBF2018}.
Its required searches terminate here for the following reasons.
The obstruction to lifting an isogeny Selmer class to the
full three-torsion module is locally zero, because local
rational points supply full Kummer lifts. For the $\mu_3$
obstruction module, Brauer--Hasse--Noether kills the global
obstruction. For the constant module, first restrict to
$K=\Q(\zeta_3)$, apply that theorem, and corestrict;
multiplication by two is injective on the three-torsion.
The precise local-global statement is
\citet[VIII.4.2, p.~241]{ser-MilneCFT2020}.

The norm equations in the lift construction therefore have
solutions. With $M=K(\sqrt[3]D)$, a rational multiplicative
class $a$ has a witness $\xi_0\in M$ with $N_{M/K}\xi_0=a$.
If $\tau$ fixes the real cube root, then
\[
 \xi=\frac{a}{\xi_0\tau\xi_0}\in\Q(\sqrt[3]D),
 \qquad N_{\Q(\sqrt[3]D)/\Q}\xi=a.
\]
The norm equality after base change to $K$ is
$a^3/(a\cdot a)=a$. Enumerating rational coefficients in
this cubic field consequently finds a witness. For a constant
character, construct its Kummer representative over $K$ by a
cyclic cubic resolvent, and enumerate coefficients of a
witness in $M$ for the associated norm equation.
Theorem~2.8 of the cited paper gives the descent-invariant
lift. These are finite dimensional number-field searches with
guaranteed solutions.

Include the primes dividing $6D$, the supports of the Kummer
representatives, the denominators of the witnesses, and all
primes where their principal ideals are not units. Outside
this finite set the data are unramified units and the local
invariant is zero. At a remaining place the desired local
point exists. Its Kummer coset is open, and removing the
finitely many zeros and poles of the evaluation functions
leaves a nonempty open subset. Enumerate rational approximations
and precision until a strict Hensel inequality certifies a
point in that subset. This search terminates. A quotient
congruent to one with $v(w-1)>2v(3)$ is a cube by Hensel
at one, so sufficiently accurate approximations certify the
evaluation classes. Exact Hilbert-symbol evaluation finishes
the finite sum. No practical running-time bound is asserted.
In the rational cubic norm direction,
\citet[Algorithm~3.6 and Theorem~3.7]{ser-VBF2018} also gives an
efficient alternative to exhaustive search.

The image of the full-three Selmer group in the opposite
isogeny Selmer group is exactly its first-pairing radical
\citep[Introduction, equation~(2)]{ser-VBF2018}. The initial term
for $A_D$ is zero, since $C_D[\psi](\Q)=0$; for $C_D$
it is $A_D[\phi](\Q)/\psi C_D[3](\Q)$ of dimension one,
by Lemma~\ref{lem-selmer-rational-three-torsion}. Dimensions in the
two exact sequences give \eqref{eq-selmer-full-selmer-dimensions}.
\end{proof}

\begin{proof}[Proof of the defect assertion in Theorem~\ref{thm-selmer-main-descent}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-023}\ignorespaces
Continue with $a,b,r$ as in \eqref{eq-selmer-a-b-dimensions}.
The full Kummer sequences give
\[
 \dim\Sha(A_D)[3]=a+b-t_\psi,\qquad
 \dim\Sha(C_D)[3]=a+b-t_\phi.
\]
The kernels of $\phi$ and $\psi$ on these groups have
dimensions $a,b$, so their image dimensions are $b-t_\psi$
and $a-t_\phi$. Their sum is $U-r$, proving
\eqref{eq-selmer-exact-defect}.

If $U=r$, both nonnegative image dimensions vanish. Hence
$a=t_\phi$, $b=t_\psi$, and the entire three-torsion on
each side equals its isogeny kernel with a nondegenerate
restricted Cassels--Tate form. If $x$ had order nine, then
$3x\ne0$ would lie in this three-torsion, but for every
element $y$ of that three-torsion,
\[
 \langle3x,y\rangle=\langle x,3y\rangle=0.
\]
This contradicts nondegeneracy. A multiple reduces any higher
order to nine, so the full primary group equals its
three-torsion. It is finite because the isogeny Selmer group
is finite. The same argument excludes nonzero divisible
primary subgroups.

Conversely, if the full primary groups are killed by the
respective isogenies, both images in \eqref{eq-selmer-exact-defect}
vanish, so $U=r$. Rational Kummer images always lie in the
pullback radicals. Nondegeneracy of the Sha quotient under
equality gives the reverse inclusion.
\end{proof}

\begin{corollary}[A finite rank-one criterion and three-adic bases]
\leavevmode\clubpenalty=10000\relax\label{cor-selmer-paired-rankone}\ignorespaces
Suppose a nontorsion point on $A_D(\Q)$ is known. The finite
test $U=1$ is equivalent to rank one and the primary condition
of Theorem~\ref{thm-selmer-main-descent}. On that locus exact rational
three-division produces bases of both free three-adic completions.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-024}\ignorespaces
The point and the bound give $1\leq r\leq U$, while
\eqref{eq-selmer-exact-defect} characterizes equality.
To saturate $P$ at three, solve $[3]Q=P+jT_D$, $j=0,1,2$,
by factoring the division equations and checking rational
coordinates. Replace $P$ by such a $Q$ and repeat. Each
replacement divides its nonzero integral coefficient in the
rank-one free group by three, so the process stops. The
result has free index prime to three. Apply the same
procedure to $\phi P$ on $C_D$, where there are no
three-primary torsion translates. Prime-to-three torsion
causes no obstruction, since multiplication by three is an
automorphism on it. The resulting bases are three-adic;
a prime-to-three integral index may remain.
\end{proof}

\begin{proposition}[Absolute Tate-module cohomology in positive rank]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-absolute-cohomology}\ignorespaces
For an elliptic curve $E/\Q$ of positive rational rank,
$T_3H^1(\Q,E)=T_3\Sha(E)$. If $T_3\Sha(E)=0$, then
\begin{equation}\label{eq-selmer-absolute-completion}
 E(\Q)^{\wedge3}=H^1_\cts(\Q,T_3E).
\end{equation}
In particular finite $\Sha(E)[3^\infty]$ suffices.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~A(3), p.~2; Proposition~21 and proof, p.~18]{ser-CS2013}; \citet[Section~1.2, equation~(1.2), p.~49]{ser-CS2015}; \citet[Theorem~A(3)]{ser-CS2013}.} %
The positive-rank equality of maximal divisible subgroups used here is
\citet[Theorem~A(3), p.~2; Proposition~21 and proof, p.~18]{ser-CS2013}.
It includes the prime \(2\). Passing to Tate modules and adjoining
the inverse Kummer sequence of
\citet[Section~1.2, equation~(1.2), p.~49]{ser-CS2015}
gives the displayed completion consequences.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-025}\ignorespaces
The equality of maximal divisible subgroups in positive
algebraic rank is \citet[Theorem~A(3)]{ser-CS2013}. A compatible
sequence of three-power division points in a torsion abelian
group lies in its maximal divisible subgroup; taking Tate
modules gives the first assertion. Inverse limits of the
Kummer sequences give
\[
 0\longrightarrow E(\Q)^{\wedge3}
 \longrightarrow H^1_\cts(\Q,T_3E)
 \longrightarrow T_3H^1(\Q,E)\longrightarrow0.
\]
The rational quotient transition maps are surjective and
the finite torsion terms satisfy the Mittag--Leffler
condition, so there is no inverse-limit correction.
\end{proof}
\section{Kummer completions over number fields and the local index}
\label{sec-selmer-general-completions}

The distinction between unrestricted cohomology and locally Kummer
cohomology applies over every number field and at every prime.
We record its full scope, including the finite torsion in a local
completion.  These are consequences of Kummer theory and arithmetic
duality; the positive-rank assertion over $\Q$ is due to
\citet[Theorem~A(3), Proposition~21]{ser-CS2013}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-general-inverse-kummer}\ignorespaces
Let $E/K$ be an elliptic curve over a number field, and let $\ell$
be a prime.  Write $M^{\wedge\ell}=\varprojlim_nM/\ell^nM$ and
$T_\ell M=\varprojlim_nM[\ell^n]$, where the latter transition
maps are multiplication by $\ell$.  There is a natural exact sequence
\begin{equation}\label{eq-selmer-general-inverse-kummer}
 0\longrightarrow E(K)^{\wedge\ell}
 \longrightarrow H^1_{\mathrm{cts}}(K,T_\ell E)
 \longrightarrow T_\ell H^1(K,E)\longrightarrow0.
\end{equation}
The subgroup whose localization at every place is the Kummer class
of an actual point of $E(K_v)$ is exactly
$\varprojlim_n\operatorname{Sel}_{\ell^n}(E/K)$.  It fits into
\begin{equation}\label{eq-selmer-general-selmer-completion}
 0\longrightarrow E(K)^{\wedge\ell}
 \longrightarrow\varprojlim_n\operatorname{Sel}_{\ell^n}(E/K)
 \longrightarrow T_\ell\Sha(E/K)\longrightarrow0.
\end{equation}
The corresponding assertions for the full Tate module $TE$ hold
with the inverse limit over divisibility of positive integers and
the full profinite completion $E(K)^{\wedge}$.
\end{proposition} \sourcecredit{The inputs are \citet[Section~2.1, equation~(2.1)]{ser-CS2013}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-026}\ignorespaces
At level $n$, multiplication by $\ell^n$ gives
\[
 0\longrightarrow E(K)/\ell^nE(K)
 \longrightarrow H^1(K,E[\ell^n])
 \longrightarrow H^1(K,E)[\ell^n]\longrightarrow0.
\]
The left transition is the quotient map, the middle transition is
induced by $[\ell]:E[\ell^{n+1}]\to E[\ell^n]$, and the right
transition is multiplication by $\ell$.  The left maps are
surjective, so their first derived inverse limit vanishes.
Moreover $H^0(K,E[\ell^n])$ is finite.  For each fixed $n$, the
images of higher terms in this finite group form a decreasing
sequence and stabilize.  Thus this system is Mittag--Leffler,
and the degree-one continuous-cohomology comparison has no
$\varprojlim{}^1H^0$ term:
\[
 H^1_{\mathrm{cts}}(K,T_\ell E)
   =\varprojlim_n H^1(K,E[\ell^n]).
\]
Equivalently, compatible cohomology classes admit compatible
cocycle representatives after correcting the representatives
by coboundaries; the same Mittag--Leffler condition removes
the ambiguity in those corrections.  This proves
\eqref{eq-selmer-general-inverse-kummer}.

The finite Selmer sequence is
\[
 0\longrightarrow E(K)/\ell^nE(K)
 \longrightarrow\operatorname{Sel}_{\ell^n}(E/K)
 \longrightarrow\Sha(E/K)[\ell^n]\longrightarrow0;
\]
see \citet[Section~2.1, equation~(2.1)]{ser-CS2013}.
The same surjective left transitions prove
\eqref{eq-selmer-general-selmer-completion}.

It remains to justify the word ``actual'' in the local assertion.
If a compatible class is locally Kummer at every finite level,
the corresponding cosets
$P_n+\ell^nE(K_v)$ are nonempty, closed and nested in the compact
group $E(K_v)$.  Compactness gives a common point, whose Kummer
class is the prescribed local inverse limit.  At a real place,
multiplication is surjective on the connected component, and
the remaining component group is finite; at a complex place
the whole group is divisible.  The same conclusion holds there.
Conversely the Kummer class of a local point satisfies every
finite local condition by its definition.

For the full Tate module take the cofinal tower $m=n!$.
Its invariant groups are again finite, its quotient transitions
are surjective, and its local division cosets are nested compact
sets.  The identical argument proves the full assertions.
\end{proof}

\begin{theorem}[Positive rational rank at every prime]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-positive-rank-all-primes}\ignorespaces
Let $E/\Q$ have positive Mordell--Weil rank.  For every prime
$\ell$, including $2$,
\[
 T_\ell H^1(\Q,E)=T_\ell\Sha(E/\Q).
\]
Consequently, if $T_\ell\Sha(E/\Q)=0$, then
$H^1_{\mathrm{cts}}(\Q,T_\ell E)=E(\Q)^{\wedge\ell}$.
In particular, finiteness of $\Sha(E/\Q)[\ell^\infty]$ suffices. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~A(3), Proposition~21]{ser-CS2013}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-027}\ignorespaces
By \citet[Theorem~A(3), Proposition~21]{ser-CS2013}, the maximal
divisible subgroups of $H^1(\Q,E)$ and $\Sha(E/\Q)$ are equal.
A compatible sequence $(\xi_n)$ with $\ell\xi_{n+1}=\xi_n$
defines a homomorphism $\Q_\ell/\Z_\ell\to H^1(\Q,E)$ by
$\ell^{-n}\bmod\Z_\ell\mapsto\xi_n$.  Its image is divisible,
so lies in that common maximal divisible subgroup.  Therefore
each $\xi_n$ belongs to $\Sha(E/\Q)$, proving the asserted
Tate-module equality.  The last assertion follows from
\eqref{eq-selmer-general-inverse-kummer}.
\end{proof}

\begin{proposition}[The rank-one local completion, with torsion]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-general-local-index}\ignorespaces
Let $E/\Q$ have rank one and let $G\in E(\Q)$ generate the
free quotient of $E(\Q)^{\wedge\ell}$ over $\Z_\ell$.
Put
$T_g=E(\Q)[\ell^\infty]$ and
$T_v=E(\Q_\ell)[\ell^\infty]$.
Choose a splitting
\[
 E(\Q_\ell)^{\wedge\ell}=\Z_\ell F\oplus T_v,
 \qquad G=aF+\tau.
\]
Then $a\ne0$, localization of $E(\Q)^{\wedge\ell}$ is
injective, and its cokernel has the presentation
\begin{equation}\label{eq-selmer-general-local-index}
 \frac{\Z_\ell F\oplus T_v}
 {\Z_\ell(aF+\tau)+T_g},
 \qquad
 \#\operatorname{coker}
   =\ell^{v_\ell(a)}\frac{\#T_v}{\#T_g}.
\end{equation}
If a nontorsion marked point has image $P=mG+t$ in
$E(\Q)^{\wedge\ell}$, with
$m\in\Z_\ell\setminus\{0\}$ and $t\in T_g$,
the closed subgroup generated by $P$ and $T_g$ has index
\[
 \ell^{v_\ell(m)+v_\ell(a)}\frac{\#T_v}{\#T_g}.
\]
No odd-prime hypothesis or vanishing-Sha hypothesis is needed.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-028}\ignorespaces
The formal group supplies an open subgroup isomorphic to
$\Z_\ell$ after a sufficiently deep restriction, also at $2$.
Thus the pro-$\ell$ completion is a finitely generated
$\Z_\ell$-module of rank one.  Its torsion is exactly the
local $\ell$-primary torsion: the prime-to-$\ell$ finite
part disappears on completion.  The free quotient splits
because $\Z_\ell$ is free.  A sufficiently divisible multiple of the nontorsion point $G$
belongs to this formal subgroup and has nonzero logarithm; otherwise
that multiple would be zero.  Hence $a\ne0$.

The global torsion injects into the local torsion.  If
$bG+t_g$ maps to zero, with $b\in\Z_\ell$ and $t_g\in T_g$,
its free coordinate is $ba=0$, so $b=0$ and then $t_g=0$.
This proves injectivity and the displayed presentation.
Projection onto the free coordinate gives an exact sequence
\[
 0\longrightarrow T_v/T_g\longrightarrow\operatorname{coker}
 \longrightarrow\Z_\ell/a\Z_\ell\longrightarrow0.
\]
To check the left injection, a relation
$b(aF+\tau)+t_g\in T_v$ forces $ba=0$ and hence $b=0$.
To check exactness in the middle, subtract a multiple of
$aF+\tau$ from any element whose free coordinate lies in
$a\Z_\ell$.  Taking orders proves the formula.
Replacing $G$ by $P$ changes its free coordinate to $ma$;
the torsion part of $t$ is already accounted for by $T_g$.
This proves the marked index.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-finite-sha-completion}\ignorespaces
If $\Sha(E/K)$ is finite, the locally point-theoretic abelian
sections of $E/K$, with the origin as base point, are precisely
the completed Mordell--Weil group $E(K)^{\wedge}$.
For positive Mordell--Weil rank this group strictly contains
the image of the discrete group $E(K)$.  Vanishing of
$T_\ell\Sha$ alone likewise suffices at the single prime $\ell$.
\end{corollary} \sourcecredit{The inputs are \citet[Remark~2(3), p.~49]{ser-CS2015}.} %
The completion assertion is already stated by
\citet[Remark~2(3), p.~49]{ser-CS2015}, under the weaker condition that
the Tate--Shafarevich group have no nonzero divisible subgroup.
The failure of surjectivity from the discrete Mordell--Weil group in
positive rank is explained in their Remark~2(1) and Remark~4,
pp.~48--50. Their equation~(1.2), p.~49, gives the full inverse Kummer
sequence and its primary-component formulation.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-029}\ignorespaces
The origin splits the fundamental exact sequence and identifies
abelian sections with continuous Tate-module cohomology.
Proposition~\ref{prop-selmer-general-inverse-kummer} identifies
the locally point-theoretic subgroup, and a finite group has
zero Tate module.  Finally a positive-rank finitely generated
abelian group has a countable discrete image and an uncountable
profinite completion.  This comparison is entirely abelian;
a lift through a further group extension has its own obstruction.
\end{proof}
\paragraph{The finiteness hypothesis over a number field.}
For an abelian variety $A/K$, the local condition of
\citet[Remark~2(3), p.~49]{ser-CS2015} asks for a point of
$A(K_v)$ at each place. The same compactness argument as for $E$
applies to $A$. Taking OpenAI's finiteness theorem
\cite[Theorem~1.1]{IIIBSha} as an input kills $T_\ell\Sha(A/K)$
for every $\ell$. Indeed if $\ell^a$ kills the primary group, then
a compatible sequence has $\xi_n=\ell^a\xi_{n+a}=0$ at every level.
Thus the Selmer sections are $A(K)^\wedge$. This applies to
Jacobians of any dimension. For an elliptic curve over $\Q$ of
positive rank, Theorem~\ref{thm-selmer-positive-rank-all-primes}
also gives the completion without imposing local conditions.
It uses the equality of maximal divisible subgroups in
\cite[Proposition~21]{ser-CS2013}. That step uses positive rank
over $\Q$. A section on a curve mapping to its Jacobian must still
satisfy the lifting conditions on the curve.

\section{Open Kummer coverings and two explicit comparisons}
\label{sec-selmer-supporting-comparisons}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-open-Fermat-comparison}\ignorespaces
Let $K$ be a number field, $n\ge2$, and $a,b\in K^\times$.
The pair $([a],[b])\in(K^\times/K^{\times n})^2$ is
$([z],[1-z])$ for some $z\in\Pj^1(K)\setminus\{0,1,\infty\}$
if and only if
\[
 au^n+bv^n=w^n,
 \qquad uvw\ne0,
\]
has a $K$-point.  At every completion $K_v$, solubility of this
open curve is equivalent to solubility of its smooth projective
completion.  For a genus-one covering with positive-rank Jacobian,
the open curve has a $K$-point if and only if its projective
torsor class is zero.
For $n=3$ and $D=ab$, the locally soluble isogeny-covering
classes form $\Sel^\psi(C_D/K)$, with exact sequence
\[
 0\longrightarrow A_D(K)/\psi C_D(K)
 \longrightarrow\Sel^\psi(C_D/K)
 \longrightarrow\Sha(C_D/K)[\psi]\longrightarrow0.
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-030}\ignorespaces
An open point gives $z=a(u/w)^n$ and $1-z=b(v/w)^n$.
Conversely the two equalities of classes supply nonzero $u,v$
with $z=au^n$ and $1-z=bv^n$, so one may take $w=1$.
The diagonal plane curve is smooth in characteristic zero.
At any local point a nonvanishing partial derivative gives a
one-dimensional analytic neighborhood, by the real, complex or
nonarchimedean implicit-function theorem.  Such a neighborhood
is infinite, whereas $uvw=0$ removes only finitely many points.
This proves the local equivalence.  A projective genus-one torsor
has a rational point precisely when its class is zero.  Once a
point is chosen, its rational points form a translate of the
Jacobian's rational group; positive rank makes this set infinite,
so a finite boundary cannot exhaust it.
For the last assertion the connecting function is $y-4D$.
Its class $t\in K^\times/K^{\times3}$ has covering
$tU^3-t^2V^3+8DW^3=0$. Indeed, substitute $tV$ for $V$ in
\eqref{eq-selmer-diagonal-descent} and divide by $-t$.
For $t=a^{-1}$ the change $U=u,V=w,W=v/(2a)$ gives
$au^3+bv^3=w^3$.  Taking the locally trivial classes in the
isogeny Kummer exact sequence proves the displayed sequence.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-general-fixed-twist}\ignorespaces
Let $D\in\Q^\times$ and $R=(X,Y)\in A_D(\Q)$ with $X\ne0$.
Put $\lambda_R=(Y+4D)/(8D)$ and $s_R=X/(4D)$.  Then
$\lambda_R\notin\{0,1\}$ and
\[
 \lambda_R(\lambda_R-1)=D s_R^3.
\]
The scaling $(x,y)\mapsto(x/s_R^2,y/s_R^3)$ identifies
$A_{\lambda_R(\lambda_R-1)}$ with $A_D$, sends the marked
point to $R$, and sends its rational three-torsion generator
to $(0,4D)$.  It also identifies the companion isogeny.
If $A_D$ has positive rank, this construction gives infinitely
many distinct rational parameters, all with the same ranks,
isogeny Selmer groups, and Tate--Shafarevich groups.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-031}\ignorespaces
The equation of $A_D$ gives
$\lambda_R(\lambda_R-1)=(Y^2-16D^2)/(64D^2)
=X^3/(64D^2)=Ds_R^3$.
The excluded parameter values would force $X=0$.
Substitution in the displayed equations proves both scalings
and the assertions about the points.  A rational ordinate
determines at most one rational abscissa through the cube
equation.  Thus distinct affine rational points with $X\ne0$
give distinct parameters.  Positive rank supplies infinitely
many such points, and the group assertions are invariant under
the resulting isomorphisms of isogeny pairs.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-no-diagonal-positive-twist}\ignorespaces
A smooth diagonal cubic $aX^3+bY^3+cZ^3=0$ over $\Q$ has
Jacobian $y^2=x^3-432(abc)^2$, in the normalization of
\eqref{eq-selmer-diagonal-descent}.  It cannot have Jacobian
$A_D$ for nonzero rational $D$: the two nonzero constant terms
have opposite signs, whereas a rational isomorphism between
short $j=0$ equations changes the constant term by a sixth
power.  This explains the use of cyclic norm cubics for the
opposite isogeny kernel.
\end{remark}

\subsection{The classical Selmer ratio in the present normalization}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cubic-Selmer-ratio}\ignorespaces
Let $D\in\Q^\times$.  For $E=A_D,C_D$ let $u_E>0$ be the
rational scale from its displayed equation to a global minimal
equation, so $x_{\mathrm{displayed}}=u_E^2x_{\min}+r_E$.
Write $c_p(E)$ for its Tamagawa number.  Then
\begin{equation}\label{eq-selmer-cubic-Selmer-ratio}
 \frac{\#\Sel^\phi(A_D)}{\#\Sel^\psi(C_D)}
   =\frac{u_C}{u_A}\prod_p\frac{c_p(C_D)}{c_p(A_D)}.
\end{equation}
Write $r$ for the common rank and put
\[
 m=\dim_{\F_3}(A_D(\Q)/\psi C_D(\Q)).
\]
If the two Selmer dimensions are $s_\phi,s_\psi$, then
\[
 r\le s_\phi+s_\psi-1,\qquad
 \dim\Sha(C_D)[\psi]=s_\psi-m,\qquad
 \dim\Sha(A_D)[\phi]=s_\phi-r-1+m.
\]
\end{proposition} \sourcecredit{The inputs are \citet[equation~(9.2)]{ser-BKLOS2019}; \citet[Propositions~10.1--10.2]{ser-BKLOS2019}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-032}\ignorespaces
Cassels's isogeny Selmer-ratio formula, in the form
\citet[equation~(9.2)]{ser-BKLOS2019}, gives
\[
 \frac{\#\Sel^\phi(A_D)}{\#\Sel^\psi(C_D)}
 =3\prod_{v\le\infty}
 \frac{\#(C_D(\Q_v)/\phi A_D(\Q_v))}
      {\#A_D(\Q_v)[\phi]}.
\]
The factor three is the quotient of the rational kernel orders.
At infinity the local factor is $1/3$, because $\phi$ is
surjective on real points and has three real kernel points.
At a finite prime the local factor is
\[
 \frac{c_p(C_D)}{c_p(A_D)}
       \left|\frac{\phi^*\omega_{C,\min}}
                         {\omega_{A,\min}}\right|_p^{-1};
\]
these are \citet[Propositions~10.1--10.2]{ser-BKLOS2019}.
The displayed isogeny has differential multiplier one, while
$\omega_{E,\min}=u_E\omega_{E,\mathrm{displayed}}$.
Thus the last multiplier is $u_C/u_A$.
The rational product formula gives
$\prod_p|u_C/u_A|_p^{-1}=u_C/u_A$, proving
\eqref{eq-selmer-cubic-Selmer-ratio}.

The isogeny Kummer sequences identify the two Sha kernels
as the quotients of their Selmer groups by their rational
images.  The two rational image dimensions sum to $r+1$:
use $\psi\phi=[3]$, the rational three-torsion of $A_D$,
and $C_D[\psi](\Q)=0$ in the elementary quotient exact
sequence.  The three remaining formulas follow.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-cubic-minimal-locus}\ignorespaces
Let $\lambda\in\Q\setminus\{0,1,-1,\tfrac12,2\}$ and
$D=\lambda(\lambda-1)$.  If $s_\phi+s_\psi=2$, both
isogenous curves have rank one and zero three-primary
Tate--Shafarevich group.  The two residue matrices therefore
give a finite exact test for this locus.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-033}\ignorespaces
Proposition~\ref{prop-selmer-rational-marked-torsion} gives
a nontorsion rational point, and the preceding rank bound
gives $r\le1$.  The two Sha-kernel dimensions sum to
$s_\phi+s_\psi-r-1=0$, so both vanish.  A class killed by
three maps under either isogeny into the opposite Sha kernel;
it therefore lies in the first kernel and is zero.  Thus
both three-torsion groups, and hence both three-primary
groups, vanish.
\end{proof}

\subsection{A pointed rational isomorphism of the diagonal cubic}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-pointed-cubic-isomorphism}\ignorespaces
Let $\lambda\in\Q\setminus\{0,1\}$. On $\mathcal C_\lambda:\lambda u^3-(\lambda-1)v^3=1$
with rational origin $O=(1,1)$, put $D=\lambda(\lambda-1)$ and
\[
 d=\lambda u(u-1)-(\lambda-1)v(v-1).
\]
The rational map
\begin{equation}\label{eq-selmer-pointed-cubic-isomorphism}
 \iota(u,v)=\left(
 \frac{12D(uv-1)}d,
 -\frac{36D\{\lambda u(u+1)+(\lambda-1)v(v+1)\}}d
 \right)
\end{equation}
extends to a pointed isomorphism $\mathcal C_\lambda\to C_D$.
For the hyperplane divisor $H$, it has
$\iota_*[3O-H]=\phi(P_\lambda)$, with the orientation of
Proposition~\ref{prop-selmer-marked-flex}.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-034}\ignorespaces
After clearing denominators, the target equation reduces to
zero modulo $\lambda u^3-(\lambda-1)v^3-1$.
Assume first $2\lambda-1\ne0$.  At $O$, the curve equation
gives
\[
 d=-\{\lambda(u-1)^3-(\lambda-1)(v-1)^3\}/3.
\]
The tangent has $v-1=\lambda(u-1)/(\lambda-1)+O((u-1)^2)$.
Thus $d$ has order three and $uv-1$ has order one. The three
points $uv=1$, $u^3=-(\lambda-1)/\lambda$ lie on both curves
and are distinct from $O$. Together with the triple intersection
at $O$ they account for all six intersections by B\'ezout.
Both coordinate numerators vanish at these three simple zeros,
so their apparent poles cancel.
Thus the first coordinate has pole divisor exactly $2O$.

When $\lambda=1/2$, put $s=u+v$ on $u^3+v^3=2$.  Then
\[
 d=\frac{(s-2)^2(s+1)}{6s},\qquad
 uv-1=\frac{(s-2)(s+1)^2}{3s},\qquad
 x\circ\iota=-\frac{6(s+1)}{s-2}.
\]
The equation implies that $s-2$ has order two at $O$,
and no other point has $s=2$.  Hence the same pole divisor
is $2O$ in this case.  A nonconstant rational map between
smooth projective curves extends everywhere; because the
abscissa on $C_D$ has degree two, the pole calculation proves
that this map has degree one.  It is therefore a pointed
isomorphism.

For $\lambda\ne1/2$, the tangent line at $O$ has third
intersection
\[
 Q=\left(-\frac{\lambda-2}{2\lambda-1},
         -\frac{\lambda+1}{2\lambda-1}\right).
\]
Substitution gives $\iota(Q)=-\phi(P_\lambda)$.
Since $H\sim2O+Q$, the asserted divisor class follows.
At $\lambda=1/2$, this third point is at infinity, has
$s=0$, and maps to $(3,0)=-\phi(P_\lambda)$.
This proves the same orientation at the remaining parameter.
\end{proof}

\subsection{A support obstruction at a good prime}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-good-prime-support}\ignorespaces
Let $q\ne3$ be a prime of good reduction for $A_D$ at which
$\lambda$ and $1-\lambda$ are units.  Suppose
$z\in\Pj^1(\Q_q)\setminus\{0,1,\infty\}$ has a rational
lift $Q$ to the pointed Heisenberg cover $Y$, and let
$\alpha_q$ be the proper three-primary Kummer class of $Q$.
Then
\[
 \begin{array}{ll}
 v_q(z)>0&\Longrightarrow\quad
 3\alpha_q+\kappa_q(P_\lambda)=-\kappa_q(T),\\
 v_q(1-z)>0&\Longrightarrow\quad
 3\alpha_q+\kappa_q(P_\lambda)=\kappa_q(T).
 \end{array}
\]
If $\alpha_q$ is the localization of a global class in
$\Z_3\kappa(P_\lambda)+\langle\kappa(T)\rangle$, the
first equality holds precisely when the reduction of
$P_\lambda+T$ has order prime to three; the second equality
holds precisely when the reduction of $P_\lambda-T$ does.
The points are explicitly
\[
 \begin{split}
 P_\lambda+T&=(-4(\lambda-1),\,4(\lambda-1)(\lambda-2)),\\
 P_\lambda-T&=(4\lambda,\,-4\lambda(\lambda+1)).
 \end{split}
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-035}\ignorespaces
The cover map factors through $[3]Q+P_\lambda$ on $A_D$;
the cyclic quotient has fibers over $0,1,\infty$ supported
at $-T,T,O$, respectively.  All these maps have good
reduction under the stated unit hypotheses.  Hence the
first valuation condition gives
$[3]\overline Q+\overline P_\lambda=-\overline T$ in
$A_D(\F_q)$, and the second gives $\overline T$ instead.
The reduction kernel is uniquely three-divisible, so the
same equalities hold in the three-primary local completion.
This proves the Kummer equalities.

Write the global class as $a\kappa(P_\lambda)+b\kappa(T)$.
Since $3T=0$, the first equality becomes
$(3a+1)\overline P_\lambda=-\overline T$ in the
three-primary subgroup of $A_D(\F_q)$.  The coefficient
$3a+1$ is a three-adic unit.  Multiplication by three shows
that $3\overline P_\lambda=0$ in this subgroup; the equality
therefore reduces to $\overline P_\lambda=-\overline T$.
This is exactly the stated prime-to-three order condition.
The converse and the second equality follow identically.
The chord-and-tangent addition formulas give the two displayed
coordinates.
\end{proof}
\subsection{A fixed isogeny pair with arbitrarily divisible markings}
\label{subsec-selmer-fixed-cubic-locus}

The quantitative construction of Theorem~\ref{thm-selmer-main-rankone}
varies the isomorphism class of the elliptic curve. A complementary
family keeps that class fixed and varies the divisibility of its
marking.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-fixed-cubic-locus}\ignorespaces
On $E:y^2=x^3+9$ put $P=(6,15)$ and $T=(0,3)$.
For $n\in\Z\setminus\{0\}$ and $e\in\{0,1,2\}$ define
\[
 R=nP+eT,\qquad \lambda_R=(y(R)+3)/6.
\]
These are distinct rational parameters outside $\{0,1\}$.
Both cubic curves at each parameter have rank one and trivial
full three-primary Sha. Their normalized marked point corresponds
to $R$ on $E$ and has free three-adic index $3^{v_3(n)}$.
With the standard canonical height on $E$, their count is
\[
 \#\{\lambda_R:H(\lambda_R)\le H\}
 =6\sqrt{\frac{\log H}{3\widehat h(P)}}+O(1).
\]
In particular this infinite minimal-Selmer locus has rational-height
density zero. For $R=2P$ and $3P$ the parameters are respectively
$128/125$ and $50653/55566$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-036}\ignorespaces
The change $(X,Y)=(4x,8y)$ identifies $E$ with $A_6$.
Example~\ref{ex-selmer-D6} proves rank one and zero full primary
groups on its isogeny pair. In that example $\delta(P)$ and
$\delta(-T)$ are independent. Since $3A_6(\Q)\subset\psi C_6(\Q)$,
they already show that $P$ generates the free quotient after
completion at three. For the integral basis see
Theorem~\ref{thm-selmer-cubic-generation} at $\lambda=3$. The
only rational torsion is $\langle T\rangle$, by
Lemma~\ref{lem-selmer-rational-three-torsion} and the absence of
a rational root of $x^3+9$ together with
Lemma~\ref{lem-selmer-CM-rational-torsion-bound}.
The equation gives
\[
 \lambda_R(\lambda_R-1)=x(R)^3/36
                 =6\bigl(x(R)/6\bigr)^3.
\]
Thus every pair is isomorphic to the one at $D=6$.
The conditions $x=0$ or $y=\pm3$ characterize the torsion
points, so the excluded parameters do not occur. A rational
ordinate determines at most one rational abscissa through the
cube equation, proving distinctness. Put $c=x(R)/6$. Dividing the two coordinates of the marked
point on $A_{\lambda_R(\lambda_R-1)}$ by $(2c)^2$ and $(2c)^3$,
respectively, gives $(x(R),y(R))$.
Its free coefficient is $n$, giving the three-adic index.

Write $x=r/s^2$, $y=t/s^3$ in coprime integral coordinates.
The equation $t^2=r^3+9s^6$ gives
$h(y)=\frac32h(x)+O(1)$, with a constant independent of the
point: if $|r|$ dominates $s^2$, the cubic term dominates;
otherwise both heights differ from $3\log s$ by bounded
amounts. The usual canonical-height difference bound, here
also given by Lemma~\ref{lem-selmer-universal-height}, gives
$h(y)=3\widehat h(R)+O(1)$. A fixed fractional linear change
of $y$ affects height by a bounded amount. Since
$\widehat h(nP+eT)=n^2\widehat h(P)$, each torsion translate
contributes
$2\sqrt{\log H/(3\widehat h(P))}+O(1)$ integers $n$.
Summing over the three translates proves the formula. The full
rational-height box has order $H^2$, so its relative density is
zero. Exact doubling and tripling give the two printed examples.
\end{proof}
\section{Supported governing extensions}
\label{sec-selmer-governing}

This section constructs the two finite extensions in
Definition~\ref{def-selmer-artin-prescription} with no auxiliary
ramification. The support matters because the local twisting
comparison must account for every ramified place.

\begin{lemma}[Supported inflation]\leavevmode\clubpenalty=10000\relax\label{lem-selmer-supported-inflation}\ignorespaces
If $S$ is a finite set of rational places containing three and
infinity, inflation
\[
 H^2(G_{\Q,S},\F_3)\longrightarrow H^2(G_\Q,\F_3)
\]
is injective, for the trivial coefficient module $\F_3$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-037}\ignorespaces
Put $N=\ker(G_\Q\to G_{\Q,S})$. Suppose a normalized
two-cocycle on the quotient becomes $db$ on $G_\Q$.
For $n\in N$, normalization gives
$b(gn)=b(g)+b(n)$ and $b(ng)=b(n)+b(g)$.
Thus $b|_N$ is a conjugation-invariant homomorphism.

For $q\notin S$, its restriction to inertia factors through
the tame three-primary quotient: wild inertia is pro-$q$.
Conjugation by Frobenius multiplies that quotient by $q$,
so invariance forces the restriction to vanish unless
$q\equiv1\pmod3$. In the latter case the space of possible
restrictions is one-dimensional and is generated by the
cubic Dirichlet character of conductor $q$. Only finitely
many inertia restrictions of $b$ are nonzero: a continuous
map from a profinite group to a finite set factors through
a finite quotient, and its finite extension is ramified at
only finitely many primes.

Subtract the finite sum of conductor-$q$ characters cancelling
these restrictions. This changes neither $db$ nor its values
as a two-cocycle. The new $b|_N$ vanishes on all inertia
outside $S$, hence on their closed normal closure, which is
$N$. The identity $b(gn)=b(g)$ now makes $b$ descend to
$G_{\Q,S}$. The original cocycle was already a coboundary
there.
\end{proof}

\begin{lemma}[The two supported extensions]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-supported-governing}\ignorespaces
Let $D>1$ be positive and cube-free, and
$S=\{\infty\}\cup\{p:p\mid3D\}$. Independent classes
$d_1,\ldots,d_r\in S_\psi(D)$ give a finite Galois extension
$H^-/\Q$, unramified outside $3D$, of group
$N_r\rtimes\langle\iota\rangle$. Its abelian quotient over
$K=\Q(\zeta_3)$ is the radical extension
$K(\sqrt[3]{d_1},\ldots,\sqrt[3]{d_r})$.
Independent characters $\chi_1,\ldots,\chi_u\in S_\phi(D)$
give a totally real Galois extension $H^+/\Q$, unramified
outside $3D$, of group $N_u$, whose abelian quotient is their
compositum of cyclic cubic fields. The coordinate homomorphisms
are those in Definition~\ref{def-selmer-artin-prescription}.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-038}\ignorespaces
We first show that each pairwise cup vanishes. At a finite
place containing $\mu_3$, necessarily $p\equiv1\pmod3$,
the multiplicative local Selmer image is a line: at bad
primes this is Lemma~\ref{lem-selmer-local-images}, and at good
primes it is the unramified line. The cup of two elements
of a line is zero because degree-one cup products are
alternating in characteristic three. The opposite local
Selmer image is its annihilator in a two-dimensional space,
hence is also a line and has the same property. At a place
not containing $\mu_3$, local finite-module duality gives
$H^2(\Q_p,\F_3)=0$, since its dual is $\mu_3(\Q_p)$.
This includes three. Real cohomology with three-torsion
coefficients vanishes too.

Identify $\mu_3\otimes\mu_3$ with $\F_3$ after fixing
$\zeta_3$. Restriction to $K$ converts either cup into a
Brauer class. It is zero at all places, and hence globally
by Brauer--Hasse--Noether. Restriction followed by
corestriction is multiplication by two, so each cup was
already zero over $\Q$. All classes are unramified outside
$S$; Lemma~\ref{lem-selmer-supported-inflation} now gives primitives
on $G_{\Q,S}$, rather than only on the absolute group.

Choose real cube roots of the $d_i$ and write their cocycles
additively as $f_i$, with cyclotomic character $\varepsilon$.
For $dh_{ij}=f_i\smile f_j$ and $z_{ij}=-h_{ij}$ one has
\[
 z_{ij}(gh)=z_{ij}(g)+z_{ij}(h)
                   +f_i(g)\varepsilon(g)f_j(h).
\]
Together with $f_i(gh)=f_i(g)+\varepsilon(g)f_i(h)$,
this is exactly the law of $N_r\rtimes C_2$ in
\eqref{eq-selmer-N-group}. Real cube roots give $f_i(\iota)=0$;
the coboundary equation at $(\iota,\iota)$ gives
$2h_{ij}(\iota)=0$, so $h_{ij}(\iota)=0$ as well.
The continuous homomorphism thus defines the required
finite extension, with its asserted ramification support.

The classes $d_i$ remain independent over $K$: if a rational
product becomes a cube in $K$, its norm makes its square a
rational cube, whence the product itself is a cube. The
image over $K$ therefore surjects onto $\F_3^r$.
Commutators of lifts of the coordinate vectors have central
coordinates $v_iw_j-w_iv_j$; these generate every coordinate
of $\F_3^{\binom r2}$. The image is all of $N_r$.
Complex conjugation gives the full semidirect product.

For the constant characters use
$dh_{ij}=\chi_i\smile\chi_j$ and $z_{ij}=-h_{ij}$.
There is no cyclotomic factor in their multiplication law.
Independence gives the full first-coordinate quotient, and
the same commutator calculation gives the full group $N_u$.
Its odd order forces complex conjugation to be trivial, so
the extension is totally real.
\end{proof}

\section{The multi-prime Cassels--Tate comparison}
\label{sec-selmer-comparison}

We now prove the comparison under exactly the local triviality
hypotheses used for the prime tuples. It is the cochain method
of \citet[Proposition~4.1]{ser-KS2024}. The direct product-twist
construction on the multiplicative block is developed in
\citet[Lemma~6.2 and Corollary~6.3]{ser-WuZhu2026}.
We give the full calculation in both isogeny directions,
including the second governing block and its compatibility
with the first.

\begin{proposition}[Comparison in both isogeny directions]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-pairing-comparison}\ignorespaces
Let $d_i\in S_\psi(D)$ and $\chi_j\in S_\phi(D)$ be the
independent classes of Lemma~\ref{lem-selmer-supported-governing}.
Let $t>0$ be cube-free and prime to $6D$, a local cube at
every prime dividing $6D$. Suppose every $d_i$ is a cube
in $\Q_p$ and every $\chi_j$ is zero on $G_{\Q_p}$ for
every $p\mid t$. They then lie in the corresponding Selmer
groups at both $D$ and $Dt$.

Write $\Theta_n^\psi,\Theta_n^\phi$ for the pullbacks of
Cassels--Tate to these fixed subspaces. There are fixed
$\epsilon_\psi,\epsilon_\phi\in\F_3^\times$, determined
only by the coefficient, Weil-pairing and reciprocity
conventions, such that
\begin{align}
 \Theta_{Dt}^\psi(d_i,d_j)-\Theta_D^\psi(d_i,d_j)
 &=\frac{\epsilon_\psi}{3}
       \sum_{p\mid t}v_p(t)(z_p^-)_{ij},\label{eq-selmer-psi-comparison}\\
 \Theta_{Dt}^\phi(\chi_i,\chi_j)-\Theta_D^\phi(\chi_i,\chi_j)
 &=\frac{\epsilon_\phi}{3}
       \sum_{p\mid t}v_p(t)(z_p^+)_{ij}.
       \label{eq-selmer-phi-comparison}
\end{align}
Here $z_p^+$ is the central coordinate of Frobenius in
$H^+$. In $H^-$, a split Frobenius is central and its
coordinate is $z_p^-$; an inert Frobenius is conjugate to
$(0,z_p^-)\iota$. Equivalently, $z_p^-$ is half the central
coordinate of its square. The formulas are independent of
the supported primitives used to define the fields.
\end{proposition} \sourcecredit{The inputs are \citet[Section~4.1]{ser-KS2024}; \citet[Definition~1.2]{ser-VBF2018}; \citet[Proposition~4.1]{ser-KS2024}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-039}\ignorespaces
At the old primes, a local cube root of $t$ identifies the
curves and their isogeny Kummer images. At a new prime the
fixed classes are zero. Elsewhere all local conditions are
unramified, and the real condition has no three-primary
content. This proves the common-Selmer assertion.

We give the cochain calculation for both directions at once.
Let $V$ denote $\mu_3$ for the multiplicative direction and
$\F_3$ for the constant direction, and let
$W=\Hom(V,\mu_3)$. The relevant full-torsion sequences are
\begin{equation}\label{eq-selmer-torsion-extensions}
 \begin{array}{ll}
 0\longrightarrow\F_3\longrightarrow A_n[3]
       \longrightarrow\mu_3\longrightarrow0,&V=\mu_3,\\
 0\longrightarrow\mu_3\longrightarrow C_n[3]
       \longrightarrow\F_3\longrightarrow0,&V=\F_3.
 \end{array}
\end{equation}
Their extension characters, in $H^1(\Q,\mu_3)$, are the
class of $n^2$. One can see the first directly from the
nonrational torsion point
$(-4\alpha^2,4n\sqrt{-3})$, $\alpha^3=n$: changing
$\alpha$ by $\zeta_3$ changes its lift of the quotient by
twice the corresponding multiple of $T_n$. The second is
the same calculation for coefficient $-432n^2$; its character
is $[-27n^2]=[n^2]$. These are also the explicit module
sequences in \citet[Section~4.1]{ser-KS2024}. In particular the
change from $n=D$ to $Dt$ is $2\chi_t$ in both cases.

Fix an abelian-group section $s_n:V\to E_n[3]$ in the
appropriate line of \eqref{eq-selmer-torsion-extensions}. The
algebraic twist isomorphism identifies the underlying
sequences and their Weil pairings. Accordingly, the induced
trilinear coefficient map
$\mu_3\otimes V\otimes V\to\mu_3$ differs from our chosen
scalar identification by one fixed nonzero scalar $\kappa$.
It is the same at every place and for every pair of indices.

Represent two fixed classes by cocycles $f,g$ with values in
$V$. Choose at each relevant place a full local point-Kummer
lift $\Phi_{n,v}$ of $f$. In the Weil-pairing definition of
Cassels--Tate, choose a global two-cochain $e_n$ such that
\[
 de_n=d(s_nf)\smile g.
\]
Such a cochain exists: a global full-torsion lift of $f$,
whose existence was proved in
Proposition~\ref{prop-selmer-pairing-termination}, differs from
$s_nf$ by a $W$-valued one-cochain; its cup with $g$ gives
the required primitive. The pairing is
\begin{equation}\label{eq-selmer-CT-cochain}
 \Theta_n(f,g)=\sum_v\inv_v
 \bigl((s_nf-\Phi_{n,v})\smile g-e_n\bigr).
\end{equation}
All terms here are local Brauer classes. Replacing $e_n$
by another primitive changes the terms by a global Brauer
class, whose invariant sum is zero. This also follows from
\citet[Definition~1.2]{ser-VBF2018} and the cochain formulation
in the proof of \citet[Proposition~4.1]{ser-KS2024}.

Let $z=-h$ be the central cochain for this pair, so
$dz=-f\smile g$. The cup differential gives
\begin{equation}\label{eq-selmer-triple-primitive}
 d(\chi_t\smile z)=\chi_t\smile f\smile g.
\end{equation}
Since the torsion extension changes by $2\chi_t$, we may
choose, under the preceding identification,
\[
 e_{Dt}=e_D+2\kappa\,\chi_t\smile z.
\]
Its coboundary is the required one. A different choice
changes only a global Brauer class and has no effect on
the sum. We do not require the common primitive $e_D$ to
be unramified outside the old and new places. Its possible
auxiliary ramification cancels in $e_{Dt}-e_D$, which is
the displayed supported cup product.

At an old place choose the embedding of the radical of $t$
so that $\chi_t$ is the zero local cocycle. The twist
isomorphism carries $\Phi_{D,v}$ to $\Phi_{Dt,v}$, so the
local terms in \eqref{eq-selmer-CT-cochain} agree. At a new place
choose embeddings for which all the fixed $f_i$ are zero
cocycles. This is automatic at split primes, since their
cube roots lie locally in the ground field. At inert primes
the locally trivial cocycles are coboundaries and a common
conjugation in the radical quotient removes them. For
constant characters, local triviality is already equality
of cocycles to zero. At each new place we may therefore
take $\Phi_{n,v}=0$. At a place outside the old and new
sets, the torsion modules, the fixed classes, $\chi_t$,
and $z$ are unramified. The local point-Kummer lifts can
also be taken unramified, since the curves have good
reduction and the residue characteristic is not three.
After the common $e_D$ cancels, the difference of the
two local terms is therefore an unramified Brauer
class, whose invariant is zero. This argument concerns
the difference and makes no unramifiedness assertion
about either individual primitive.
Subtracting \eqref{eq-selmer-CT-cochain} now
gives the local sum of $-2\kappa\,\chi_t\smile z$ at
the new primes. Since $-2=1$ in $\F_3$, reciprocity gives
\[
 \inv_p(\chi_t\smile z)
       =\pm\frac{v_p(t)z(\Frob_p)}3.
\]
The single Artin-convention sign combined with $\kappa$
is $\epsilon_\psi$ or $\epsilon_\phi$, proving the formulas.

For clarity, the inert normalization is intrinsic to the
rational conjugacy class. From \eqref{eq-selmer-N-group},
\[
 ((v,z)\iota)^2=(0,2z-B(v,v)),\qquad
 B(v,v)=(v_iv_j)_{i<j}.
\]
Conjugation can remove $v$, since multiplication by two is
invertible. The square is central, and the center is fixed
by the whole group; hence the resulting coordinate is
$z_p^-=(2z-B(v,v))/2$. In $H^+$ Frobenius itself is
central, including at primes inert in $K$, and no half-square
normalization occurs.

Finally, changing a supported primitive adds a global
$\F_3$-character $\eta$ unramified outside $3D$.
The change in the asserted sum is the sum of local invariants
of $\chi_t\smile\eta$. Its old-place terms vanish because
$t$ is a local cube; away from the old and new places it is
unramified. Global reciprocity therefore makes the new-place
sum zero, as required.
\end{proof}

\section{The three-prime rank-one family}
\label{sec-selmer-rankone}

We prove Theorem~\ref{thm-selmer-main-rankone}, retaining the marked
point throughout the descent. Its local image and the torsor
models are proved in the two following subsections.

\begin{proof}[Proof of Theorem~\ref{thm-selmer-main-rankone}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-040}\ignorespaces
Write $r=2m$, $u=2n$. To construct the fixed primes, first
choose the inert primes $q\equiv8\pmod9$. Inductively choose
each split prime to split completely in the cube-root
splitting fields of every preceding prime and to be one
modulo nine and every preceding split prime. These are
identity conditions in a fixed compositum, so Chebotarev
supplies infinitely many choices. Splitting makes every
preceding prime a cube modulo the new prime; the congruence
conditions make the new prime a cube modulo each preceding
split prime. This proves \eqref{eq-selmer-fixed-primes}.

At the base twist $D$ the classes $[q_i]$ belong to
$S_\psi(D)$. At a split fixed prime the other factors are
cubes and the local line is generated by that prime. At an
inert fixed prime it is the entire local group. At three
every $q_i$ is a cube, and all other conditions are
unramified. The first $u$ conductor-$q_i$ characters also
belong to $S_\phi(D)$: they vanish on the other fixed
primes by the mutual cube condition; at their own prime the
other factors are cubes and their uniformizer value is zero.
At three, $D\equiv1\pmod9$, so the local $\psi$-Kummer image
is zero. Its annihilator is the entire local character space,
which contains the restrictions of the conductor-$q_i$ characters. Valuations prove independence of the multiplicative
classes, and ramification proves independence of the characters.

If $m=n=0$, take $H^-=K$, $H^+=\Q$ and empty pairing
matrices directly. Otherwise apply
Lemma~\ref{lem-selmer-supported-governing}.
The two fields
$H^-$ and $H^+$ are disjoint over $\Q$. Indeed a common
Galois quotient has odd order. Any homomorphism from
$N_r\rtimes\langle\iota\rangle$ to an odd-order group
kills $\iota$. It then kills each coordinate generator
$x_i=(e_i,0)$ because $\iota x_i\iota^{-1}=x_i^{-1}$,
and kills their commutators, which generate the center.
It is therefore trivial. The maximal abelian subfield of
their compositum is exactly
\begin{equation}\label{eq-selmer-governing-abelian}
 \mathcal H^{\rm ab}=K\prod_{i=1}^{u}L_{q_i}.
\end{equation}
This also covers the empty cases with the conventions in
Definition~\ref{def-selmer-artin-prescription}.

Every alternating form on an even-dimensional space has an
even-dimensional radical and a nondegenerate complement.
The forms $Z^\pm$ in that definition therefore exist, and
both $B^\pm+Z^\pm$ and $B^\pm-Z^\pm$ are nondegenerate:
on the complement they equal $B^\pm$, and on the radical
they equal $\pm Z^\pm$. Thus the prescriptions
\eqref{eq-selmer-artin-prescription} do not require choosing the
sign in Proposition~\ref{prop-selmer-pairing-comparison}.

We next check all consequences for a qualifying prime tuple.
Its moving primes are $2\pmod9$ and $1\pmod D$, while
$D\equiv1\pmod9$. Hence $k$ is square-free, prime to six,
and $k\equiv-1\pmod9$. For $S_\psi(k)$ the candidate
space has $r+3$ prime coordinates. At a fixed split prime,
all other factors are cubes and the complete row vanishes,
including its own-prime coefficient. The inert bad primes
give no equation. At three the image is zero; the fixed
columns are local cubes and the three moving columns have
the same nonzero unit coordinate. The entire nonzero matrix is
\begin{equation}\label{eq-selmer-rankone-psi-matrix}
 [\,0_{1\times r}\mid1\quad1\quad1\,].
\end{equation}
Thus $s_\psi=r+2$. The opposite candidates are the $u$
fixed characters and the conductor-nine character. All
fixed characters survive: the mutual residue conditions
handle the fixed primes, and the moving primes are one
modulo their conductors. At three there is no restriction.
At a moving prime the fixed characters vanish but the
conductor-nine character is nonzero. Consequently
\begin{equation}\label{eq-selmer-rankone-phi-space}
 S_\phi(k)=\langle\chi_{q_1},\ldots,\chi_{q_u}\rangle.
\end{equation}

Set $u_0=Dd^2a$, $v_0=b/d$. Then
$u_0+v_0=p_3/d$ and $u_0v_0(u_0+v_0)=k$.
Substitution gives the point $P$ in \eqref{eq-selmer-rankone-marked}.
Its two rational Kummer classes are
\begin{equation}\label{eq-selmer-rankone-Kummer-rows}
 \delta(-T_k)=[k],\qquad
 y(P)-4k=(2d)^3D^2a^2p_3,\qquad
 \delta(P)=[D^2a^2p_3].
\end{equation}
Their moving-prime rows are $(1,1,1)$ and $(2,0,1)$.
They are independent and their span meets the fixed-prime
subspace only in zero. Lemma~\ref{lem-selmer-rational-three-torsion}
therefore makes $P$ nontorsion. These two rows and the $r$
fixed classes exhaust $S_\psi(k)$. Finally
$\lambda(\lambda-1)=ca p_3/b^2=k(d/b)^3$, and scaling
$P_\lambda$ by $(d/b)^2,(d/b)^3$ gives precisely $P$.

Put $t=p_1p_2p_3$. It is a local cube at every divisor
of $6D$: at the fixed primes it is one modulo that prime;
at three it is $-1\pmod9$; at two every unit is a cube.
At each new prime the fixed multiplicative classes are
unit cubes because the prime is inert, and the fixed
characters are locally zero by their conductor congruences.
Proposition~\ref{prop-selmer-pairing-comparison} applies in both
directions. Only $p_1$ contributes a nonzero central
coordinate. In the first field
$((0,Z^-)\iota)^2=(0,2Z^-)$, so its normalized coordinate
is $Z^-$. The reference blocks become
$B^-+\epsilon_\psi Z^-$ and $B^++\epsilon_\phi Z^+$,
both nondegenerate. Their ranks are $r,u$.

Lemma~\ref{lem-selmer-pairing-rank-bound} gives rational rank at
most $(r+2)+u-1-r-u=1$, and the point gives equality.
The complete isogeny Sha kernels consequently have
dimensions $r,u$ and nondegenerate forms. The exact defect
theorem makes the full primary groups the elementary groups
in \eqref{eq-selmer-rankone-primary}.
The rational $\phi$ quotient has dimension zero, so
$C_k(\Q)=\phi A_k(\Q)$ and $\psi C_k(\Q)=3A_k(\Q)$.
The two rational rows in \eqref{eq-selmer-rankone-Kummer-rows}
are therefore a basis modulo three. Finite generation gives
\eqref{eq-selmer-rankone-bases}. Proposition~\ref{prop-selmer-absolute-cohomology}
gives the absolute-cohomology assertion. The fixed subspaces
map bijectively to the two primary groups, so the torsor
construction in Proposition~\ref{prop-selmer-identified-torsors}
gives \eqref{eq-selmer-main-diagonal}--\eqref{eq-selmer-main-normcubic}.

It remains to produce and count the prime tuples. Work on
the CRT lattice modulo $M=90D$ imposed by \eqref{eq-selmer-three-primes}.
The three affine forms have pairwise independent linear
parts. At a prime dividing $M$ their values are fixed units.
At a prime $\ell\nmid M$, the three prohibited values are
three distinct lines through the origin in $\F_\ell^2$;
their complement has exactly $(\ell-1)(\ell-2)>0$ elements.
Thus there is no fixed prime divisor. All three forms are
positive on a fixed two-dimensional cone. By
\eqref{eq-selmer-governing-abelian}, their Artin classes restrict
to conjugation on $K$ and the identity on every $L_{q_i}$,
which agrees with the CRT congruences. These are precisely
the maximal-abelian compatibility conditions of
\citet[Theorem~1.4 and Corollary~1.6]{ser-FT2025}.

Take $B/2<a,b\le B$ in the prescribed residue classes.
Theorem~1.4 gives a weighted sum asymptotic to a positive
constant times $B^2$. To pass to primes, as in the proof of
Corollary~1.6, consider $h$ forms ($h=3$ here and $h=6$ below).
Each form takes $O_D(B^{1/2}\log B)$ proper prime-power values,
each on a line with $O_D(B)$ lattice points in the box. Their
total weight is $O_D(B^{3/2}(\log B)^{h+1})=o(B^2)$.
The remaining weights are $O_D((\log B)^h)$ apiece. Thus
there are $\gg_D B^2/(\log B)^3$ prime tuples here.
Removing coincidences costs only $O_D(B)$ pairs.
Now $k\ll_D B^3$, and a fixed $k$ comes from at most
$3!$ ordered assignments of its three moving prime factors.
This proves the first bound in \eqref{eq-selmer-rankone-count}.
The fraction $p_3/b$ is reduced and determines $b,p_3$,
then $a=(p_3-b)/c$. Its height is $p_3\ll_D B$, so the
parameter map is injective and gives the second bound.
The exact local image is proved immediately below.
\end{proof}

\subsection{The marked local image at three}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-rankone-localization}\ignorespaces
The localization assertions of Theorem~\ref{thm-selmer-main-rankone}
hold with the full local groups. In particular these local
groups are already pro-three groups.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-041}\ignorespaces
Since $k\equiv-1\pmod9$, it is a cube of a unit in
$\Q_3$. Scaling by the square and cube of that unit reduces
the local groups to $A_1:y^2=x^3+16$ and
$C_1:y^2=x^3-432$. Their discriminant valuations are three
and nine, both below twelve, so the equations are minimal.
The singular residue point of $A_1$ is $(-1,0)$. It does
not lift to an integral local point: $x\equiv-1\pmod3$
gives $x^3+16\equiv6\pmod9$, whereas a $y$ divisible
by three has square zero modulo nine. Hence every local
point belongs to the identity component. Its nonsingular
residue group has three elements, generated by $T$.

For the formal parameter $z=-x/y$, the invariant differential
has integral coefficients. Its integral is $z$ plus terms
whose $z^j$ coefficient has denominator dividing $j$.
For $v_3(z)\geq1$ and $j\geq2$,
$jv_3(z)-v_3(j)>v_3(z)$. Thus the formal logarithm and
its inverse converge on $3\Z_3$, preserve valuation, and
give $A_{k,1}(\Q_3)\simeq3\Z_3$. Since $T_k$ has
order three and nontrivial reduction,
\begin{equation}\label{eq-selmer-local-A-split}
 A_k(\Q_3)=A_{k,1}(\Q_3)\oplus\langle T_k\rangle.
\end{equation}

In the identity used to construct $P$,
$v_3(u_0)=2$ and $v_3(v_0)=-1$. Equivalently
$v_3(x(P))=1$, $v_3(y(P)-4k)=3$, and
$v_3(y(P)+4k)=0$. The slope for adding $-T_k$ is
$(y(P)+4k)/x(P)$ of valuation $-1$. The addition formulas
give valuations $-2,-3$ for the coordinates of $P-T_k$.
Its formal parameter has valuation one and therefore
generates the entire formal group over $\Z_3$. Together
with the global completed basis $P,T_k$, this proves the
isomorphism onto \eqref{eq-selmer-local-A-split}.

Differentiating \eqref{eq-selmer-isogeny-phi}--\eqref{eq-selmer-isogeny-psi}
with $\omega=dx/(2y)$ gives
\[
 \phi^*\omega_{C_k}=\omega_{A_k},\qquad
 \psi^*\omega_{A_k}=3\omega_{C_k}.
\]
Thus $\phi$ is an isomorphism of formal groups and,
since it kills $T_k$, its entire local image is
$C_{k,1}(\Q_3)$. The local $\psi$ Kummer image is zero
by the first row of \eqref{eq-selmer-local-three}, so
$\psi:C_k(\Q_3)\to A_k(\Q_3)$ is surjective. Its
kernel has no nontrivial $\Q_3$-point, because it is
$\mu_3$, so it is an isomorphism of compact groups.
On the formal groups its image is $3A_{k,1}(\Q_3)$ by
the logarithm and differential formula. Therefore
\[
 C_k(\Q_3)/C_{k,1}(\Q_3)
 \simeq A_k(\Q_3)/(3A_{k,1}(\Q_3))\simeq(\Z/3)^2.
\]
Globally $C_k(\Q)=\phi A_k(\Q)$ and its completed
basis is $\phi P$. It generates the formal local group,
so localization is injective with exactly the asserted
image and cokernel. Proposition~\ref{prop-selmer-absolute-cohomology}
permits the cohomological formulation as well.
\end{proof}

\subsection{Equations with identified Jacobian actions}

\begin{proposition}[The two kinds of isogeny torsor]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-identified-torsors}\ignorespaces
For $t\in S_\psi(D)$, equation \eqref{eq-selmer-diagonal-descent}
represents its image in $\Sha(C_D)[\psi]$. For a nonzero
$\chi\in S_\phi(D)$, let $L/\Q$ be its cyclic cubic
field, choose $\sigma$ with $\chi(\sigma)=1$, and let
$0\ne\theta\in L$ have trace zero. Then
\begin{equation}\label{eq-selmer-norm-torsor}
 27DZ^3+N_{L/\Q}(U\theta+V\sigma\theta)=0
\end{equation}
is a torsor under $A_D$, with descent convention
$\sigma R=R+T_D$. These models are locally soluble
everywhere. They have a rational point exactly when their
Selmer class belongs to the corresponding rational Kummer
image.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-042}\ignorespaces
For the first equation adjoin $\rho$ with $\rho^3=t$,
and put $u=\rho U/W$, $v=V/(\rho W)$.
It becomes $v^3-u^3=8D$, hence the Fermat cubic
$(v/2)^3+(-u/2)^3=D$. The descent automorphism
$(u,v)\mapsto(\zeta_3u,\zeta_3^{-1}v)$ has order three
and no fixed point on the smooth projective cubic: its
only projective eigenvectors are the coordinate axes,
none lying on the cubic. It is consequently translation
by a nonzero three-torsion point. Thus the Jacobian is
$C_D$, with kernel type $\mu_3$. The rational map to
$A_D$ already computed is the corresponding $\psi$-cover.
Indeed the coordinates on $C_D$ are $X=24D/(v-u)$ and
$Y=36D(v+u)/(v-u)$. Substitution in \eqref{eq-selmer-isogeny-psi}
gives $(uv,u^3+4D)$, so the chosen cube root of the pullback of
$y-4D$ is $u$. This fixes the Kummer convention. Local and global
solubility now have the asserted meanings.

For the second equation put
$\alpha=U\theta+V\sigma\theta$, $\beta=\sigma\alpha$,
and $\gamma=\sigma^2\alpha=-\alpha-\beta$. The linear
change of projective coordinates over $L$
\begin{equation}\label{eq-selmer-norm-change}
 [X:Y:W]=[12DZ:4D(\alpha+2\beta):\alpha]
\end{equation}
identifies \eqref{eq-selmer-norm-torsor} with
$Y^2W=X^3+16D^2W^3$, because the difference of the two
sides is
$-64D^2(27DZ^3+\alpha\beta\gamma)$.
The change is invertible. Indeed $\theta,\sigma\theta$
are a rational basis of the trace-zero plane: otherwise
$\sigma$ would have a rational eigenvalue on that plane,
which would be one, forcing a nonzero fixed trace-zero
element. The corresponding change to $\alpha,\beta$
is also invertible over $L$; a zero determinant would
make $\sigma\theta/\theta$ a rational cube root of one,
giving the same contradiction.

Translation by $T_D$ on the plane model is
\begin{equation}\label{eq-selmer-translation-matrix}
 [X:Y:W]\longmapsto
 [X:-Y/2+6DW:-Y/(8D)-W/2].
\end{equation}
The matrix has cube equal to the identity, preserves the
equation, and sends $O$ to $T_D$. The addition law on its
dense affine domain identifies it with translation, so
the equality holds everywhere. Write $f$ for
\eqref{eq-selmer-norm-change}. Applying $\sigma$ to its coefficients
replaces $\alpha,\beta$ by $\beta,-\alpha-\beta$ and gives
\[
 \sigma(f)=\tau_{-T_D}\circ f,
 \qquad
 \tau_{-T_D}[X:Y:W]
   =[X:-Y/2-6DW:Y/(8D)-W/2].
\]
The conjugated coordinate map and the point cocycle have
opposite signs. Indeed, for $R=f^{-1}(O)$,
$O=\sigma(f(R))=\sigma(f)(\sigma R)$, whence
$f(\sigma R)=T_D$ and $\sigma R=R+T_D$.
Thus the descended curve has precisely the asserted
cocycle. Translations act trivially on
the Jacobian, proving the Jacobian identification.
The solubility statements follow from the isogeny Kummer
sequence, and reversing $\chi$ reverses the action.
\end{proof}

\begin{remark}[Why the opposite classes need norm cubics]\leavevmode\clubpenalty=10000\relax\label{rem-selmer-opposite-norm-cubics}\ignorespaces
Every nonsingular diagonal cubic
$aU^3+bV^3+cW^3=0$ has Jacobian $C_{abc}$. To reduce it
to the preceding calculation, take $D=abc$,
$t=-a^2/b^2$, and in \eqref{eq-selmer-diagonal-descent} replace
$U$ by $-bU/a$, $V$ by $V$, and $W$ by $W/(2a)$.
The resulting equation is the original one divided by $b$.
Its Jacobian coefficient is therefore $-432(abc)^2$.
It cannot be isomorphic over $\Q$ to $A_D$: two short
$j=0$ equations are isomorphic only when their constant
coefficients differ by a rational sixth power, whose sign
is positive. Thus diagonal equations cannot replace the
norm cubics for nonzero classes on $A_D$.
\end{remark}

\begin{example}[The empty fixed-prime block]\leavevmode\clubpenalty=10000\relax\label{ex-selmer-empty-fixed-primes}\ignorespaces
Taking $m=n=0$, one admissible tuple is
\[
 a=11,\quad b=191,\quad p_3=297191,\quad k=624398291.
\]
The three displayed values are prime, and the Artin
prescriptions are vacuous beyond inertness. The point and
parameter are
\[
 P=(392292120,7769881569164),\qquad\lambda=297191/191.
\]
Theorem~\ref{thm-selmer-main-rankone} proves rank one, vanishing
of both full primary groups, and the exact local images.
The primality checks here can be made by trial division
through $\sqrt{297191}<546$, and direct substitution
verifies the point and the identity \eqref{eq-selmer-rankone-marked}.
\end{example}
\section{A rank-two extension of the construction}
\label{sec-selmer-ranktwo}

Families of cubic twists of rank at least two are classical:
\citet[\S9 and Theorem~7, pp.~960--965]{ser-StewartTop1995}
obtain $\gg X^{1/3}$ cube-free twists of rank at least two
up to absolute value $X$. Their sextic
$2XY(X-Y)(X+Y)(2X+Y)(X+2Y)$ at $(X,Y)=(-ca,b)$ is
$(-60)^3k$. Homogenizing their two pairs on p.~962 and dividing
by $-60$ gives exactly \eqref{eq-selmer-ranktwo-pairs}.
For $n=0$, \citet[Theorems~A and~B, Propositions~5.1 and~5.3]{ser-WuZhu2026}
give the six forms, the rank, the prescribed primary groups and
the twist count. Their rational Kummer basis and vanishing opposite
Selmer group also give the completed bases in this case.
Here the fixed split primes supply a second pairing on the
constant characters. This allows both primary groups to be nonzero.
We also compute the two localization kernels and images.
All ingredients needed for these additional conclusions
are proved below.

\subsection{The fields and the complete two descents}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-main-ranktwo}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-043}\ignorespaces
Retain $r=2m$ and $u=2n$. For the empty case take
$H^-=K$, $H^+=\Q$ and empty pairing matrices.
Otherwise the fields exist by
Lemma~\ref{lem-selmer-supported-governing}.
The maximal abelian
extension of $K$ in $H^-$ is
$K(\sqrt[3]{q_1},\ldots,\sqrt[3]{q_r})$.
Valuations at $2,3,q_1,\ldots,q_r$ show that the classes
of these numbers are independent in $K^\times/K^{\times3}$.
For example, the valuation of $3$ at the prime above three
is two, which is nonzero modulo three. Consequently
\begin{equation}\label{eq-selmer-ranktwo-governing-group}
 \Gal(\widetilde H^-/K)=N_r\times\F_3^2,\qquad
 \Gal(\widetilde H^-/\Q)
       =(N_r\times\F_3^2)\rtimes\langle\iota\rangle,
\end{equation}
where $\iota$ negates the first Kummer coordinates and the
two added coordinates, and fixes the center of $N_r$.
Indeed, an intersection with the elementary Kummer
extension would be an abelian quotient of $N_r$ and
therefore lie in the stated maximal abelian extension.
This proves the disjointness just used.

The odd-quotient argument in the proof of
Theorem~\ref{thm-selmer-main-rankone} applies to the two added
generators as well. It proves
$\widetilde H^-\cap H^+=\Q$ and
\begin{equation}\label{eq-selmer-ranktwo-abelian}
 \widetilde{\mathcal H}^{\rm ab}
       =K\prod_{i=1}^{u}L_{q_i}.
\end{equation}
The Artin classes \eqref{eq-selmer-ranktwo-artin} are thus
well-defined nonempty conjugacy classes. At $p_2$ they say
that every fixed $q_i$ and $3$ are cubes, while $2$ is
a noncube. At $p_3$ every fixed $q_i$ and $2$ are cubes,
while $3$ is a noncube. A change of the prime of $K$
over either rational prime reverses both Kummer
coordinates; it does not change the central coordinate
in $H^-$.

We compute the entire isogeny Selmer groups, not merely
subspaces. The moving primes have residues
\begin{equation}\label{eq-selmer-six-residues}
 (p_1,p_2,p_3,p_4,p_5,p_6)
           \equiv(5,4,4,5,5,5)\pmod9.
\end{equation}
Since $D\equiv1\pmod9$, this gives $k\equiv1\pmod9$.
At each fixed split prime the moving primes are
congruent to $(1,1,1,-1,-1,-1)$, all cubes.
Every other fixed factor is a cube there by hypothesis.
Thus all fixed-prime rows and all fixed columns of the
$\psi$-descent matrix vanish.

Only $p_2,p_3$ among the moving primes split in $K$.
Normalize the residue character at $p_2$ so that
$\chi_{p_2}(2)=1$; then $\chi_{p_2}(3)=0$ and
$\chi_{p_2}(c)=1$. If $t=\chi_{p_2}(a)$, its complete
row, including the own-prime coefficient, is
\[
 (t,t+2,t+1,t+1,t+2,t).
\]
For example, the own-prime coefficient is the negative
of the sum of the other five coefficients, namely
$-(5t+4)=t+2$ in $\F_3$.
At $p_3$, normalize $\chi_{p_3}(3)=1$; then
$\chi_{p_3}(2)=\chi_{p_3}(c)=0$. With
$w=\chi_{p_3}(a)$, its row is
\[
 (w,w,w+1,w,w+1,w+1).
\]
At three the local $\psi$ image is zero because $k$ is a
local cube. The six unit classes in
\eqref{eq-selmer-six-residues} have the same nonzero
coordinate modulo local cubes. Subtracting $t+1$ and
$w$ times this last row from the first and second rows
gives the complete matrix
\begin{equation}\label{eq-selmer-ranktwo-psi-matrix}
 [\,0_{3\times r}\mid M\,],\qquad
 M=
 \begin{pmatrix}
 2&1&0&0&1&2\\
 0&0&1&0&1&1\\
 1&1&1&1&1&1
 \end{pmatrix}.
\end{equation}
Its minor in columns $2,3,4$ is one, so
$s_\psi=r+6-3=r+3$.

The opposite candidate characters consist of the $u$
fixed characters, the conductor-nine character, and the
two characters of conductors $p_2,p_3$. The fixed
characters satisfy every local condition. Their values
at the moving primes are zero because those primes are
congruent to $\pm1$ modulo each fixed conductor. The
moving characters vanish on every fixed $q_i$ by their
cube prescriptions. Local Tate duality, including the
own-prime unit coefficient, makes the remaining
conditions the transpose of the three rows just
computed, after a nonzero rescaling of the conductor-nine
row. The rank is three. Therefore the three added
characters have zero coefficient in a Selmer class and
\begin{equation}\label{eq-selmer-ranktwo-phi-space}
 S_\phi(k)=\langle\chi_{q_1},\ldots,\chi_{q_u}\rangle,
 \qquad s_\phi=u.
\end{equation}
No local condition has been omitted: outside $3k$ it is
unramified, at two all odd units are cubes, at inert bad
primes the $\psi$ image is the full multiplicative cube
class group, and the preceding three rows treat all
remaining conditions.

\subsection*{Two points and the pairing blocks}

The two pairs in \eqref{eq-selmer-ranktwo-pairs} satisfy
\begin{equation}\label{eq-selmer-ranktwo-sums}
 u_P+v_P=-bp_5/30,\qquad
 u_Q+v_Q=-ca p_6/15.
\end{equation}
Direct multiplication, using $c=54000D$, gives
$u_Pv_P(u_P+v_P)=u_Qv_Q(u_Q+v_Q)=k$.
For any $uv(u+v)=k$ one has
\[
 \left(\frac{4k(2u+v)}v\right)^2
       -\left(\frac{4k}v\right)^3=16k^2,\qquad
 \frac{y(R(u,v))-4k}{k}=\frac{8u}{v}.
\]
This proves that $P,Q$ are rational points and computes
their Kummer classes without an unproved independence
assertion. The rows for
$\delta(-T_k)$, $\delta(P)/[k]$, and $\delta(Q)/[k]$
on the six moving primes are
\begin{equation}\label{eq-selmer-ranktwo-Kummer}
 R=
 \begin{pmatrix}
 1&1&1&1&1&1\\
 1&0&1&2&0&2\\
 0&2&2&1&1&0
 \end{pmatrix}.
\end{equation}
The entries on each fixed prime in these three rows
are $(1,1,0)^{\rm t}$. The minor in columns $1,2,5$
is one in $\F_3$. Hence the three rational Kummer
classes are independent and their span meets the
fixed-prime subspace only in zero. Since
$A_k(\Q)[3^\infty]=\langle T_k\rangle$, the free
rational rank is at least two.

Put $t_0=\prod_jp_j$. It is a local cube at every old
place dividing $6D$: its residue is $-1$ at a fixed
split prime, it is a unit at an inert fixed prime,
it is one modulo nine, and it is an odd unit at two.
At every new prime the fixed multiplicative classes
are local cubes and the fixed additive characters
are zero. Thus both directions of
Proposition~\ref{prop-selmer-pairing-comparison} apply.
The only nonzero old central coordinate among the
six Frobenius classes is $Z^-$ or $Z^+$ at $p_2$.
The auxiliary Kummer coordinates do not occur in the
old cochain blocks. The two fixed pairing matrices
at $k$ are consequently
\[
 B^-+\epsilon_\psi Z^-,
 \qquad B^++\epsilon_\phi Z^+.
\]
As in the rank-one construction, they are nondegenerate
for either value of either sign. Their ranks are $r$
and $u$. The pairing bound gives
\[
 \rk A_k(\Q)\le(r+3)+u-1-r-u=2.
\]
The two points give equality. Each fixed subspace
therefore maps bijectively to its isogeny Sha kernel,
and the exact defect formula makes the full primary
groups precisely \eqref{eq-selmer-ranktwo-primary}.
It also gives $C_k(\Q)=\phi A_k(\Q)$ and
$\psi C_k(\Q)=3A_k(\Q)$. The three rows
\eqref{eq-selmer-ranktwo-Kummer} are a basis of
$A_k(\Q)/3A_k(\Q)$, which proves
\eqref{eq-selmer-ranktwo-bases} by finite generation.
Proposition~\ref{prop-selmer-absolute-cohomology} identifies
these completions with the absolute cohomology groups.
Proposition~\ref{prop-selmer-identified-torsors} supplies all
the stated genus-one models.

The identities
$\lambda=(u_P+v_P)/v_P$ and
$\lambda(\lambda-1)=k/v_P^3$ give
\eqref{eq-selmer-ranktwo-lambda}; the usual square and
cube scaling identifies the marked point with $P$.

\subsection*{Prime values and distinctness}

Impose the displayed CRT conditions modulo $90D$.
All six forms have unit values at every prime dividing
this modulus. Their coefficient determinants have
prime factors only among $2,3,5$ and the divisors of
$D$. In the last four forms the ratios of the coefficient of
$a$ to that of $b$ are $c,-c,-2c,-c/2$. Their differences
introduce only $2$ and $3$.
Consequently, for every prime $\ell\nmid90D$ the six
forbidden lines through the origin are distinct. Their
complement has
$(\ell-1)(\ell-5)>0$ elements, since $\ell\ge7$.
The system has no fixed prime divisor and has finite
complexity. All six values are positive on a fixed
two-dimensional cone, for instance on any positive
box with $b<(c/2)a$.

The maximal abelian field
\eqref{eq-selmer-ranktwo-abelian} checks the remaining
Artin compatibility. The primes $p_2,p_3$ are one
modulo three and split in $K$; the four others are two
modulo three and have conjugation on $K$. Every prime
is $\pm1$ modulo a fixed conductor $q_i$ and therefore
acts trivially on $L_{q_i}$. These agree exactly with
\eqref{eq-selmer-ranktwo-artin}. Theorem~1.4 and
the proof of Corollary~1.6 of \citet{ser-FT2025} now give
$\gg_D B^2/(\log B)^6$ prime tuples for $B/2<a,b\le B$,
using the preceding prime-power estimate with $h=6$. Coincident prime values lie on finitely
many lines and cost $O_D(B)$ pairs.

Since $k\ll_D B^6$ and a fixed $k$ has at most $6!$
ordered assignments of its six moving prime factors,
the first estimate in \eqref{eq-selmer-ranktwo-count}
follows. The fraction in
\eqref{eq-selmer-ranktwo-lambda} is reduced. Its
numerator and denominator are each $O_D(B^2)$.
For a fixed reduced fraction there are at most two
choices for $b$ among its numerator prime factors
and at most two choices for $p_4$ among its denominator
prime factors; then $a=(p_4+b)/c$ is determined.
Thus its multiplicity is at most four, proving the
second estimate.
\end{proof}

\subsection{The two localization kernels}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-ranktwo-localization}\ignorespaces
In Theorem~\ref{thm-selmer-main-ranktwo}, let
\[
 \eta=\frac{\log_{A_k}(Q+T_k)}
            {\log_{A_k}(P-T_k)}\in\Z_3.
\]
The localization kernels in
\eqref{eq-selmer-ranktwo-bases} are, respectively,
\[
 \Z_3\bigl(Q+T_k-\eta(P-T_k)\bigr),\qquad
 \Z_3(\phi Q-\eta\phi P).
\]
The two images and the second cokernel are exactly
those stated in the theorem.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-044}\ignorespaces
Because $k\equiv1\pmod9$, the same local minimal models
as in Proposition~\ref{prop-selmer-rankone-localization}
apply. The rational numbers defining $P$ satisfy
$v_3(u_P)=2$, $v_3(v_P)=-1$, and
$v_3(u_P+v_P)=-1$. Thus
$v_3(x(P))=1$, $v_3(y(P)-4k)=3$, and
$v_3(y(P)+4k)=0$. The addition formula gives formal
parameter of valuation one for $P-T_k$, exactly as
in that proposition. Hence $P-T_k$ generates the
formal group and $\log_{A_k}(P-T_k)$ generates
$3\Z_3$.

For $Q$, both $u_Q$ and $v_Q$ have valuation $-1$,
while their sum has valuation two. It follows that
$Q$ reduces to $-T_k$, so $Q+T_k$ belongs to the formal
group and the displayed $\eta$ lies in $\Z_3$.
The local group is the direct sum of the formal
group and $\langle T_k\rangle$. Therefore a combination
of the global completed basis vanishes locally
exactly when its torsion coordinate is zero and
its two formal logarithms cancel; this gives the
first asserted kernel and surjectivity.
The isogeny $\phi$ induces an isomorphism of formal
groups and preserves the ratio of these logarithms.
It kills $T_k$. Its image on the full local group
is the companion formal subgroup, whose quotient
is $(\Z/3)^2$ by
Proposition~\ref{prop-selmer-rankone-localization}. This
proves the second assertion and its kernel.
\end{proof}
\section{The quartic marked family and its two-isogeny matrices}
\label{sec-selmer-quartic-descent}

For $b\in\Q^\times$ write
\[
 F_b:y^2=x^3+bx,\qquad T=(0,0).
\]
We use the isogeny and its dual
\begin{equation}\label{eq-selmer-quartic-isogenies}
 \alpha_b(x,y)=\left(x+\frac b x,y\left(1-\frac b{x^2}\right)\right),
 \qquad
 \beta_b(X,Y)=\left(\frac{X-4b/X}{4},
             \frac{Y(1+4b/X^2)}8\right).
\end{equation}
Thus $\alpha_b:F_b\to F_{-4b}$, $\beta_b:F_{-4b}\to F_b$, and
$\beta_b\alpha_b=[2]$. Both kernels are generated by $(0,0)$.
The classical two-isogeny descent, including the local image description,
is reviewed by \citet[Section~2, Proposition~2.2]{ser-KaneThorne2017}.
We give the local calculation here in a form that specifies a finite
matrix for every signed fourth-power class, including its dyadic row.
Our $y$-coordinate convention in \eqref{eq-selmer-quartic-isogenies}
differs by negation from theirs.

\subsection{Kummer classes and homogeneous spaces}

The connecting homomorphism for $\beta_b$ is
\begin{equation}\label{eq-selmer-quartic-kummer}
 \delta_b:F_b(\Q)/\beta_b F_{-4b}(\Q)\longrightarrow
                 \Q^\times/\Q^{\times2},\qquad
 \delta_b(O)=1,\quad \delta_b(T)=b,\quad \delta_b(x,y)=x\quad(x\ne0).
\end{equation}
The same formula holds over every completion. To check the formula
directly, intersect $F_b$ with a line $y=mx+c$: the product of the three
intersection abscissae is $c^2$. This proves multiplicativity, with
the tangent and exceptional values obtained by taking the usual local
parameters at $O$ and $T$. If $x=u^2\ne0$, put
$X=2x+2y/u$ and $Y=2uX$. These coordinates lie on $F_{-4b}$ and,
when the displayed expressions are nonexceptional,
$\beta_b(X,Y)=(x,y)$. The exceptional values follow directly from
\eqref{eq-selmer-quartic-isogenies}; in particular $T$ has a preimage
exactly when $b$ is a square. This proves that the kernel of the
connecting map is precisely the isogeny image.

We may replace $b$ by its signed fourth-power-free integer representative:
the coordinate change multiplies $x$ by a square and leaves all Kummer
classes unchanged. For such an integer $b$, let $\mathcal S(b)$ be the
subgroup of $\Q^\times/\Q^{\times2}$ represented by signed square-free
divisors $d$ of $b$ for which
\begin{equation}\label{eq-selmer-quartic-cover}
 \mathcal Q_{b,d}:\quad N^2=dU^4+(b/d)V^4
\end{equation}
has a point in every $\Q_v$. The projective weights of $(U,V,N)$ are
$(1,1,2)$. In the chart $V\ne0$ the covering map is
\begin{equation}\label{eq-selmer-quartic-cover-map}
 (U,V,N)\longmapsto
 \left(\frac{dU^2}{V^2},\frac{dUN}{V^3}\right).
\end{equation}
Substitution proves the equation of $F_b$; conversely a point whose
abscissa has square class $d$ gives these coordinates. The points above
$O$ and $T$ account for the exceptional charts. Hence
$\mathcal S(b)=\Sel^{\beta_b}(F_{-4b}/\Q)$ in the convention that the
Selmer group is indexed by the source of the isogeny. The support
restriction is also direct: at $p\nmid b$, a point with $v_p(x)>0$
satisfies $2v_p(y)=v_p(x)$, whereas one with $v_p(x)<0$ satisfies
$2v_p(y)=3v_p(x)$. Thus $v_p(x)$ is even. These observations establish
the usual exact sequence
\begin{equation}\label{eq-selmer-quartic-kummer-exact}
 0\longrightarrow F_b(\Q)/\beta_b F_{-4b}(\Q)
 \longrightarrow\mathcal S(b)
 \longrightarrow\Sha(F_{-4b})[\beta_b]\longrightarrow0.
\end{equation}

\subsection{Complete local conditions}

Put $a=d$ and $c=b/d$. Real solubility of
\eqref{eq-selmer-quartic-cover} is equivalent to $a>0$ or $c>0$.
At a prime not dividing $2b$, the smooth projective quartic has good
genus-one reduction. The Hasse bound gives a point over the residue
field, which lifts by Hensel's lemma. It remains to consider $2$ and
the odd prime divisors of $b$.

\begin{lemma}[Odd local conditions]\leavevmode\clubpenalty=10000\relax\label{lem-selmer-quartic-odd}\ignorespaces
Let $p\mid b$ be odd, and put
$a=p^\alpha a_0$, $c=p^\gamma c_0$ with $a_0,c_0\in\Z_p^\times$.
Here $\alpha\in\{0,1\}$ and $1\leq\alpha+\gamma\leq3$.
The quartic is soluble over $\Q_p$ exactly in the following cases:
\[
\begin{array}{c|c|l}
 \alpha&\gamma&\text{condition}\\ \hline
 0&1,2,3&a_0\text{ is a square, or }
                 (\gamma=2\text{ and }c_0\text{ is a square})\\
 1&0,2&c_0\text{ is a square}\\
 1&1&-c_0/a_0\text{ is a fourth power}.
\end{array}
\]
Square and fourth-power tests can be taken in $\F_p^\times$.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-045}\ignorespaces
Scale a local point so that $U,V\in\Z_p$ and at least one is a unit.
If $\alpha=0$ and $U$ is a unit, reduction modulo $p$ forces $a_0$
to be a square. If instead $U$ is divisible by $p$, then $V$ is a
unit; because $v_p(aU^4)\geq4$ and $\gamma\leq3$, the right side
has valuation $\gamma$. It is a square exactly when $\gamma=2$
and $c_0$ is a square. For $\alpha=1$ and $\gamma=0$ or $2$,
the valuations of the two terms have opposite parity when both are
nonzero. Thus the even term must dominate. Its unit factor is $c_0$ times a fourth
power, giving the stated condition. In these cases a square unit
coefficient already gives a point with one of $U,V$ equal to zero,
after removing its even power of $p$.

If $\alpha=\gamma=1$, a primitive solution must have both $U,V$
units, and reduction after division by $p$ forces
$a_0U^4+c_0V^4\equiv0\pmod p$. Thus $-c_0/a_0$ is a fourth
power. Conversely a fourth root lifts because $p$ is odd; choosing
$V=1$, $U^4=-c_0/a_0$, and $N=0$ gives a local point.
\end{proof}

\begin{lemma}[A uniform dyadic test]\leavevmode\clubpenalty=10000\relax\label{lem-selmer-quartic-two}\ignorespaces
The quartic \eqref{eq-selmer-quartic-cover} is soluble over $\Q_2$
if and only if it has a solution modulo $2^{11}$ with at least one
of $U,V$ odd. It suffices to test $U=1$ and $V=1$ in turn.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-046}\ignorespaces
A local solution can be scaled to make $U,V$ integral and primitive;
then $N$ is integral. Conversely let $(U,V,N)$ be a primitive
solution modulo $2^{11}$, and let $f=N^2-aU^4-cV^4$.
If $U$ is odd then $v_2(\partial f/\partial U)=2+v_2(a)\leq3$.
If $V$ is odd then $v_2(\partial f/\partial V)=2+v_2(c)\leq5$.
Thus some partial derivative has valuation at most $5$, and
$11>2\cdot5$ permits the strict Hensel inequality in that variable.
For the final assertion divide $U,V,N$ by an odd coordinate, its
first power, first power and square respectively, modulo $2^{11}$.
\end{proof}

\subsection{An explicit matrix}

List the prime divisors of $b$ as $p_1,\ldots,p_t$. Represent a
square class by
\[
 x=(x_0,x_1,\ldots,x_t)\in\F_2^{t+1},\qquad
 d(x)=(-1)^{x_0}\prod_i p_i^{x_i}.
\]
For an odd $p=p_i$ put $f=v_p(b)$, $b_0=b/p^f$, and let
$\chi_p(u)\in\F_2$ be its additive quadratic character. Define the
linear form
\[
 \ell_p(x)=x_0\chi_p(-1)+\sum_{j\ne i}x_j\chi_p(p_j).
\]
The rows contributed by $p$ are as follows; an equation listed in
the last column contributes its coefficient row:
\begin{equation}\label{eq-selmer-quartic-odd-matrix}
\begin{array}{c|c|c|l}
 f&p\bmod4&\chi_p(b_0)&\text{rows}\\ \hline
 1\text{ or }3&1\text{ or }3&0\text{ or }1&
                   \ell_p(x)+\chi_p(b_0)x_i=0\\
 2&3&1&\text{none}\\
 2&3&0&x_i=0,\quad\ell_p(x)=0\\
 2&1&1&x_i=0\\
 2&1&0&\ell_p(x)+\kappa_p x_i=0.
\end{array}
\end{equation}
In the last line $-b_0$ is a square and
$(-b_0)^{(p-1)/4}=(-1)^{\kappa_p}$ in $\F_p$.
If $b>0$, the real place contributes the row $x_0=0$; otherwise
it contributes no row.

Here is a finite definition of the dyadic rows using only eight
tests. Identify $\Q_2^\times/\Q_2^{\times2}$ with $\F_2^3$ by
\[
 (s,e,t)\longleftrightarrow(-1)^s2^e5^t.
\]
Let $W_2(b)$ consist of the vectors with $e\leq v_2(b)$ for which
\[
 N^2\equiv(-1)^s2^e5^t U^4+
       \frac{b}{(-1)^s2^e5^t}V^4\pmod{2^{11}}
\]
has a primitive solution. Denominators in this congruence are odd
and are inverted modulo $2^{11}$. An odd $b$ cannot have a Kummer
class of odd valuation, by the valuation argument already given;
thus the restriction on $e$ loses no class. For $e\leq v_2(b)$
the preceding Hensel proof applies, with both coefficient valuations
at most $3$. Consequently $W_2(b)$ is exactly the local Kummer
image and is a linear subspace.

Let $L_2:\F_2^{t+1}\to\F_2^3$ be the square-class map. Its sign
column is $(1,0,0)$, its column for $2$ is $(0,1,0)$, and its
column for an odd prime $q$ is given by
\[
\begin{array}{c|rrrr}
 q\bmod8&1&3&5&7\\ \hline
 (s,e,t)&(0,0,0)&(1,0,1)&(0,0,1)&(1,0,0).
\end{array}
\]
For each $z\in W_2(b)^\perp$, include the row $zL_2$. One may
take a basis of the annihilator or all its nonzero vectors.
Denote the resulting matrix, together with the real and odd rows,
by $M_2(b)$.

\begin{theorem}[The two-isogeny matrix]\leavevmode\clubpenalty=10000\relax\label{thm-selmer-quartic-matrix}\ignorespaces
For every nonzero signed fourth-power-free integer $b$,
\[
 \mathcal S(b)=\{d(x):x\in\ker M_2(b)\},\qquad
 s(b):=\dim\mathcal S(b)=t+1-\operatorname{rank}_{\F_2}M_2(b).
\]
For a general nonzero rational $b$, first take its signed
fourth-power-free representative. For every such $b$,
\begin{equation}\label{eq-selmer-quartic-rank-bound}
 \rk F_b(\Q)\leq s(b)+s(-4b)-2.
\end{equation}
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-047}\ignorespaces
When $f$ is odd, Lemma~\ref{lem-selmer-quartic-odd} says that the
unit part of $d$ is a square if $x_i=0$, and that it has the same
quadratic character as $b_0$ if $x_i=1$. This is the first row of
\eqref{eq-selmer-quartic-odd-matrix}. Suppose $f=2$. For $x_i=0$
one of $d$ and $b_0/d$ must be a square. If $b_0$ is a nonsquare
this imposes no condition; otherwise it says $\ell_p(x)=0$.
For $x_i=1$ the condition is that $-b_0/(d/p)^2$ be a fourth
power. If $p\equiv3\pmod4$, fourth powers are squares, so this
is possible exactly when $\chi_p(b_0)=1$, independently of the
unit part of $d$. If $p\equiv1\pmod4$, it first requires
$\chi_p(b_0)=0$ and then requires
$\ell_p(x)=\kappa_p$. These observations give every remaining
row. The real and dyadic rows were proved above, and the other
places impose no restriction. This proves the kernel formula.

For the rank bound write
$q=\dim F_b(\Q)/\beta_bF_{-4b}(\Q)$ and
$q'=\dim F_{-4b}(\Q)/\alpha_bF_b(\Q)$.
If $t_2=\dim F_b(\Q)[2]$, the kernel of
\[
 F_{-4b}(\Q)/\alpha_bF_b(\Q)
       \xrightarrow{\beta_b} F_b(\Q)/2F_b(\Q)
\]
has order $2/2^{t_2-1}=2^{2-t_2}$. Its cokernel has order $2^q$.
As $|F_b(\Q)/2F_b(\Q)|=2^{r+t_2}$, it follows that
$q+q'=r+2$, including when all two-torsion is rational.
Now use the two Kummer injections to obtain \eqref{eq-selmer-quartic-rank-bound}.
\end{proof}

\begin{corollary}[The odd local ratio]\leavevmode\clubpenalty=10000\relax\label{cor-selmer-quartic-local-ratio}\ignorespaces
Let $D$ be a signed fourth-power-free integer and orient the isogeny
as $F_{-D}\to F_{4D}$. At an odd prime $p$ put
\[
 c_p=\frac{\#(F_{4D}(\Q_p)/\alpha_{-D}F_{-D}(\Q_p))}{2}.
\]
Then $c_p=1$ unless $p\equiv3\pmod4$ and $v_p(D)=2$.
In that case, writing $e=D/p^2$, one has
\[
 c_p=\begin{cases}1/2,&e\text{ is a square modulo }p,\\
                   2,&e\text{ is a nonsquare modulo }p.
       \end{cases}
\]
At two, $-1\leq\log_2c_2\leq2$; at infinity,
$-1\leq\log_2c_\infty\leq0$.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-048}\ignorespaces
Apply Lemma~\ref{lem-selmer-quartic-odd} to the target coefficient
$4D$ and the two-dimensional local square-class space. Valuation
one or three imposes one equation. In valuation two and residue
characteristic $p\equiv1\pmod4$, there is again one equation.
For $p\equiv3\pmod4$ there are two independent equations if $e$
is a square and none otherwise. At good odd primes the image is
the one-dimensional unramified space. The quotient therefore has
order two, one, or four as claimed. At two and infinity the
quotient embeds respectively in square-class spaces of dimensions
three and one. Dividing by the two-element kernel proves the bounds.
\end{proof}
In \citet[Proposition~2.2(3), p.~4]{ser-KaneThorne2017},
the two exceptional odd factors are reciprocal to those above
for the direction on pp.~1 and~4. Negating the ordinate leaves
the isogeny image unchanged.
For example, at \(D=9\) and \(p=3\), every nonzero abscissa on
\(y^2=x^3+36x\) is a square in \(\mathbb Q_3\): valuations at most zero
or at least two reduce to a square unit, while valuation one gives an
odd valuation for the ordinate square. Thus the local Kummer image is
trivial and the factor is \(1/2\). At \(D=18\), the two-torsion class
\(72\) and the local point with abscissa \(15\), whose ordinate square
is \(3^4\cdot55\), generate all local square classes and give factor
two.

At two, part~(4) there gives $\langle D\rangle$ for even $D$.
Take $D=8$. On $F_{32}$, $x=12$ gives $y^2=64\cdot33$,
a square over $\Q_2$. Thus the image contains $[3]$ as well
as $[2]$ from $(0,0)$. These generate it. Indeed scale to $F_2$
and use $N^2=dU^4+(2/d)V^4$ for a unit class $d$.
In primitive coordinates $U$ is odd by valuation, so reduction
modulo eight gives $1\equiv d$ or $1\equiv3d$. This leaves
exactly $[1],[3]$ among the units. Hence $c_2=2$.
The possible places of nontrivial factors on p.~5 remain the same.
For an individual matrix one must use the actual local spaces,
reducing $4D$ modulo fourth powers before the dyadic test.
This comparison concerns the accepted manuscript of 26 July 2016.
We have not consulted the final typeset version.

\subsection{The marked minimal locus}

For $\lambda\in\Q\setminus\{0,1\}$ put
\[
 E_\lambda:y^2=x^3-\lambda(\lambda-1)x,\qquad Q_\lambda=(\lambda,\lambda).
\]
If $\lambda=a/b$ in lowest terms with $b>0$, write uniquely
\begin{equation}\label{eq-selmer-quartic-normalization}
 ab^2(a-b)=Dc^4,\qquad c>0,
\end{equation}
where $D$ is a signed fourth-power-free integer. Then
\[
 E_\lambda\simeq F_{-D},\qquad
 Q_\lambda\longmapsto (ab/c^2,ab^2/c^3).
\]

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-quartic-marked-torsion}\ignorespaces
The point $Q_\lambda$ is torsion exactly when $\lambda=1/2$;
in that case it has order four.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-049}\ignorespaces
Lemma~\ref{lem-selmer-CM-rational-torsion-bound} gives a
rational torsion group of order at most four. If a point of order
four exists, its double must be $(0,0)$: otherwise the additional
rational two-torsion would give a torsion group of order at least
eight.

Here $Q_\lambda$ has nonzero ordinate. It can be torsion only
if its double is $(0,0)$. Direct substitution gives
$x(2Q_\lambda)=(2\lambda-1)^2/4$, which vanishes precisely for
$\lambda=1/2$. Conversely that value does give order four.
\end{proof}

\begin{corollary}[An exact minimal-locus test]\leavevmode\clubpenalty=10000\relax\label{cor-selmer-quartic-minimal}\ignorespaces
Suppose $\lambda\notin\{0,1,1/2\}$ and let $D$ be as in
\eqref{eq-selmer-quartic-normalization}. If
\begin{equation}\label{eq-selmer-quartic-minimal-test}
 s(-D)+s(4D)=3,
\end{equation}
then both two-isogenous curves have rank one and
\[
 \Sha(F_{-D})[2^\infty]=\Sha(F_{4D})[2^\infty]=0.
\]
Membership in this locus is decided by the two explicitly defined
matrices $M_2(-D)$ and $M_2(4D)$.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-050}\ignorespaces
The marked point has infinite order, and the rank bound is one.
Consequently equality holds in both Kummer injections, since
their dimension sum is $r+2=3$. Both isogeny kernels on Sha vanish.
Factoring multiplication by two as the two isogenies shows that
both two-torsion subgroups of Sha vanish, hence so do the entire
two-primary subgroups.
\end{proof}

\begin{theorem}[An infinite marked minimal subfamily]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-quartic-infinite}\ignorespaces
Let $P=(2,2)$ and $T=(0,0)$ on $F_{-2}$. For
$R=nP+\epsilon T$ with $n\in\Z\setminus\{0\}$ and
$\epsilon\in\{0,1\}$, put
\begin{equation}\label{eq-selmer-quartic-infinite-parameter}
 \lambda_R=\frac{x(R)^2}{x(R)^2-2}.
\end{equation}
Every $\lambda_R$ satisfies \eqref{eq-selmer-quartic-minimal-test}.
Under the resulting isomorphism $E_{\lambda_R}\simeq F_{-2}$,
the marked point becomes $R$. Moreover
\[
 F_{-2}(\Q)^{\wedge2}=\Z_2P\oplus\langle T\rangle,
\]
so the marked free two-adic index is exactly $2^{v_2(n)}$.
The parameters are distinct except for $R\leftrightarrow -R$.
With the standard canonical height $\widehat h$, they satisfy
\begin{equation}\label{eq-selmer-quartic-infinite-count}
 \#\{\lambda_R:H(\lambda_R)\leq H\}
 =\sqrt{\frac{\log H}{\widehat h(P)}}+O(1).
\end{equation}
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-051}\ignorespaces
The local tests give
\[
 \mathcal S(-2)=\{1,2,-1,-2\},\qquad
 \mathcal S(8)=\{1,2\}.
\]
For completeness, all four classes on the first side pass at $2$:
one may use $(U,V,N)=(1,0,1),(1,1,1),(1,1,1),(0,1,1)$,
in the order $d=1,2,-1,-2$. On the second side the real test
excludes negative classes, and $d=1,2$ have rational points
$(1,0,1),(0,1,2)$ respectively. The classes of $P,T$ on the
first side are $2,-2$, and the companion two-torsion class is $2$.
The Kummer exact sequences and $q+q'=r+2$ therefore give rank one
and vanishing of both two-primary Sha groups. They also show that
$P,T$ span $F_{-2}(\Q)/2F_{-2}(\Q)$, proving the completed basis.

Write $x=x(R)$, $y=y(R)$ and $c_R=x/y$. The point $R$ is
nontorsion, so neither $x$ nor $y$ vanishes, and $x^2\ne2$.
The curve equation gives
\[
 \lambda_R(\lambda_R-1)=2c_R^4,\qquad
 (\lambda_R/c_R^2,\lambda_R/c_R^3)=(x,y).
\]
This proves the marked identification and the minimal-locus claim.
If two parameters coincide their squared abscissae coincide.
Opposite nonzero abscissae cannot both occur on $F_{-2}(\Q)$:
the two values of $x^3-2x$ have opposite signs. Thus equal parameters
come precisely from equal abscissae, namely the pair $R,-R$.
Finally a rational map of degree two gives
$h(\lambda_R)=2h(x(R))+O(1)=4n^2\widehat h(P)+O(1)$,
uniformly in the two torsion translates. Counting $n\geq1$ in
each of the two translates proves \eqref{eq-selmer-quartic-infinite-count}.
\end{proof}

\begin{example}[A marked rank-two fiber]\leavevmode\clubpenalty=10000\relax\label{ex-selmer-quartic-ranktwo}\ignorespaces
At $\lambda=10$ the two local spaces are
\[
 \mathcal S(-90)=\{1,15,10,6,-1,-15,-10,-6\},\qquad
 \mathcal S(360)=\{1,10\}.
\]
The points $P=(10,10)$, $Q=(-6,18)$ and $T=(0,0)$ have independent
Kummer classes $10,-6,-10$ on the first curve, while the companion
two-torsion point has class $10$. Thus $q+q'=4$, the rank is two,
both two-primary Sha groups vanish, and
\[
 F_{-90}(\Q)^{\wedge2}=\Z_2P\oplus\Z_2Q\oplus\langle T\rangle.
\]
In particular the single marked point does not generate the free
two-adic completion on this fiber.
\end{example}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-052}\ignorespaces
At $-90$ the possible square classes are generated by $-1,2,3,5$.
The three displayed rational classes span a subgroup of index two.
Its other coset contains $d=2$. In primitive $5$-adic coordinates
its covering equation is $z^2=2u^4-45v^4$. Since $2$ is a nonsquare
modulo five, both $u$ and $z$ must vanish modulo five. Thus $v$ is a
unit and the right hand side has odd valuation. This excludes the coset.

At $360$ real solubility forces $d>0$. Modulo the rational subgroup
$\{1,10\}$ it remains to test $2,3,6$. For $d=2$ the same
$5$-adic argument applies to $2u^4+180v^4$. For $d=3,6$ the right
sides are $3(u^4+40v^4)$ and $3(2u^4+20v^4)$. Neither expression
in parentheses vanishes modulo three for primitive $(u,v)$, because
the nonzero fourth powers are one. This proves both local-space
equalities. The two-isogeny exact sequences of
Theorem~\ref{thm-selmer-quartic-matrix} now give the rank and the
two-primary groups. On the first curve the extra rational two-torsion
of the companion maps to zero under the dual isogeny. Its Kummer
class accounts for the whole companion quotient, so the first
rational image is also the quotient modulo doubling. The three
classes therefore give the asserted two-adic basis.
\end{proof}
\section{Bounded Selmer dimension has rational-height density zero}
\label{sec-selmer-density}

The infinite loci constructed above occupy density zero in the rational
parameter line. This assertion needs a count in the parameter, since an
integer-twist density does not automatically pull back through a rational
map. Put
\[
 \mathcal U(X)=\{a/b\ne0,1:(a,b)=1,\ b>0,\ \max(|a|,b)\le X\}.
\]
Every density in this section uses the uniform measure on $\mathcal U(X)$.
Write $D(\lambda)$ for the positive cube-free representative of
$\lambda(\lambda-1)$.
For the quartic pair write
\[
 E_\lambda:y^2=x^3-\lambda(\lambda-1)x,\qquad
 G_\lambda:y^2=x^3+4\lambda(\lambda-1)x,
\]
and let $\alpha:E_\lambda\to G_\lambda$ and
$\beta:G_\lambda\to E_\lambda$ be the dual two-isogenies.
Set $u=\dim\Sel^\alpha(E_\lambda)$ and
$v=\dim\Sel^\beta(G_\lambda)$, using the domain convention for Selmer groups.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-density}\ignorespaces
For each fixed real $B$, all four sets
\begin{align*}
 &\{\lambda:s_\phi(D(\lambda))+s_\psi(D(\lambda))\le B\},\\
 &\{\lambda:\rk C_{D(\lambda)}(\Q)+
                  \dim_{\F_3}\Sha(C_{D(\lambda)})[3]\le B\},\\
 &\{\lambda:u(\lambda)+v(\lambda)\le B\},\\
 &\{\lambda:\rk G_\lambda(\Q)+\dim_{\F_2}\Sha(G_\lambda)[2]\le B\}
\end{align*}
have density zero. In each pair, the entire locus on which both curves
have rank one and trivial primary Tate--Shafarevich groups is infinite
and has density zero. No finiteness hypothesis on Sha is required for
any of the four density assertions.
\end{theorem}

For $D>1$ the bound $\rk C_D(\Q)+\dim\Sha(C_D)[3]\ge
\nu(D)+\epsilon(D)-1$ in the proof below is
\citet[Theorem~3.1, pp.~960--961]{ser-Kezuka2021}.
Her proof credits Satg\'e, Proposition~2.8, for the difference
of dimensions. Her $\phi$ runs in our direction $\psi$.
When $D=9q$ keep $-432D^2$ on $C_D$. Scaling by three gives
$-48q^2$, whereas inserting $N'=q$ in the model on p.~960
gives $-432q^2$. The computation below gives the same bound
also in this case.

For integer twists, \citet[Proposition~1.3, pp.~2--3]{ser-KS2024}
give, with $d=16$ and $0<\delta<1$, $s_\phi(n)=0$
and $s_\psi(n)>(\log\log 3n)^\delta$
for a density-one set of positive $n$.
\citet[Theorem~1.1, p.~2]{ser-KaneThorne2017} study signed
fourth-power-free integers at fixed relative Tamagawa number.
Here we count reduced fractions by height. The denominator
forces a one-sided contribution in the quartic family.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-density-local-imbalance}\ignorespaces
Let $D>0$ be cube-free and let $\nu(D)$ count its prime factors
congruent to two modulo three, including two. Then
\[
 s_\psi(D)-s_\phi(D)=\nu(D)+\epsilon(D),\qquad
 \epsilon(D)=\begin{cases}
 -1,&D\equiv\pm1\pmod9,\\
 1,&v_3(D)=1,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Consequently $s_\phi+s_\psi\ge\nu(D)-1$ and
$\rk C_D(\Q)+\dim\Sha(C_D)[3]\ge\nu(D)-2$.
For a reduced parameter $a/b$, put
\[
 W(b)=\#\{p\equiv3\pmod4:v_p(b)=1\},\qquad
 R(a,b)=\sum_{p^2\mid a}1+\sum_{p^2\mid(a-b)}1.
\]
Then
\begin{align*}
 u+v&\ge v-u\ge W(b)-R(a,b)-2,\\
 \rk G_\lambda(\Q)+\dim\Sha(G_\lambda)[2]
     &\ge W(b)-R(a,b)-4.
\end{align*}
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-053}\ignorespaces
Apply \eqref{eq-selmer-cubic-Selmer-ratio} in the direction
$\phi$. Proposition~\ref{prop-selmer-cubic-reduction} gives
$c_p(C_D)/c_p(A_D)=1/3$ at the $\nu(D)$ inert divisors,
including two when present, and one elsewhere away from three.
The scales agree away from three, since the two displayed
discriminants there have equal valuation and so do the minimal
ones. At three one obtains
\[
\begin{array}{c|c|ccc}
v_3(D)&D\bmod9\ (3\nmid D)&c_3(A_D)&c_3(C_D)&u_{C,3}/u_{A,3}\\\hline
0&\pm1&1&3&1\\
0&\pm2&2&2&1\\
0&\pm4&1&1&1\\
1&-&3&1&1\\
2&-&3&1&3
\end{array}
\]
The scale ratio times the component ratio in these rows
is $3,1,1,1/3,1$, respectively. Thus $s_\phi-s_\psi
=-\nu-\epsilon$, also for $D=1$.
If $r$ is the common rank,
the rational $\psi$-Kummer image has dimension at most $r+1$.
Thus $\dim\Sha(C_D)[3]\ge s_\psi-r-1\ge\nu+\epsilon-r-1$
by the Selmer exact sequence.

For the quartic calculation replace $\lambda(\lambda-1)$ by the
fourth-power-free integer $d$ in the class of $a(a-b)b^2$.
After scaling, $\alpha$ runs from $F_{-d}$ to $F_{4d}$.
Both rational kernels have order two, so Cassels's formula
\cite[p.~4, last display]{ser-KaneThorne2017} reads
\[
 c_p(\alpha)=\frac{\#(F_{4d}(\Q_p)/\alpha F_{-d}(\Q_p))}
                   {\#F_{-d}(\Q_p)[\alpha]},\qquad
 2^{u-v}=\prod_{p\le\infty}c_p(\alpha).
\]
At odd primes the displayed models are minimal and the differential
pullback is one. If $v_p(d)=1$ or three both Tamagawa numbers are two.
If $v_p(d)=0$ both are one. For $v_p(d)=2$ put $e=d/p^2$;
Tate's residual cubics are $T(T^2-\bar e)$ and $T(T^2+4\bar e)$.
Each Tamagawa number is one plus the number of roots in $\F_p$.
Thus $c_p(F_{-d})$ is four if $\bar e$ is a square and two otherwise.
For $c_p(F_{4d})$ the same test uses $-\bar e$.
Only primes $p\equiv3\pmod4$ contribute a nontrivial ratio.
If such a prime divides $b$ to odd order, primitivity makes
$a(a-b)\equiv a^2\pmod p$, so its contribution to $u-v$ is $-1$.
A contribution of the opposite sign requires $p^2\mid a$ or
$p^2\mid a-b$. By Corollary~\ref{cor-selmer-quartic-local-ratio},
$\log_2c_2(\alpha)\le2$ and $\log_2c_\infty(\alpha)\le0$.
Thus $v-u\ge W-R-2$, and $u\ge0$ gives $u+v\ge v-u$.
Finally the rational $\beta$-Kummer
quotient has dimension at most $r+2$, and
$\Sha(G_\lambda)[\beta]\subseteq\Sha(G_\lambda)[2]$.
Thus $v\le r+2+\dim\Sha(G_\lambda)[2]$, proving the last one.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-primitive-pair-limit}\ignorespaces
Fix a positive integer $M$ and a set $V$ of residue pairs modulo $M$
primitive at every prime dividing $M$. Then
\begin{multline*}
 \#\{(a,b):|a|\le X,\ 1\le b\le X,\ (a,b)=1,
                    \ (a,b)\bmod M\in V\}\\
 =\frac{2X^2\#V}{M^2}\prod_{p\nmid M}(1-p^{-2})+O_M(X\log X).
\end{multline*}
In particular $\#\mathcal U(X)=12X^2/\pi^2+O(X\log X)$. \end{lemma}
For the inversion identity see \citet[equation~(1.3), p.~164]{ser-Nowak1997}.
We retain the congruence classes and need no conditional error estimate.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-054}\ignorespaces
In M\"obius inversion only common divisors $d$ prime to $M$
occur. Multiplication by $d$ permutes the primitive classes, so the
divided box contributes
$2X^2\#V/(d^2M^2)+O_M(X/d+1)$. Sum for $d\le X$;
the boundary error is $O_M(X\log X)$ and completing the absolutely
convergent $d^{-2}$ sum costs $O_M(X)$. The unrestricted calculation
gives the last formula, with deletion of $a/b=0,1$ changing only
finitely many reduced pairs.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-density}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-055}\ignorespaces
For a prime $p\ge5$ congruent to two modulo three let $I_p(a,b)$
be the indicator of $v_p(ab(a-b))=1$. The three alternatives
$p\mid a$, $p\mid b$, $p\mid a-b$ are disjoint on primitive
pairs. Each has $p(p-1)^2$ solutions modulo $p^2$ with valuation
exactly one. Thus the limiting mean of $I_p$ is
\[
 \delta_p=\frac{3p(p-1)^2}{p^4-p^2}
          =\frac{3(p-1)}{p(p+1)}.
\]
For a fixed finite prime set $S$, the previous lemma and the Chinese
remainder theorem make the limiting indicators independent. Their
sum is at most $\nu(D(a/b))$, has mean
$\mu_S=\sum_{p\in S}\delta_p$, and variance at most $\mu_S$.
The sum of reciprocal primes in this progression diverges, so
$\mu_S$ tends to infinity. Chebyshev's inequality gives, for
$\mu_S>K$,
\[
 \limsup_{X\to\infty}\Pr_X(\nu(D)\le K)
     \le\frac{\mu_S}{(\mu_S-K)^2}.
\]
Letting $S$ increase proves that $\nu(D)\to\infty$ in probability.
The two cubic assertions follow from the local imbalance lemma.

For the quartic calculation the indicator of $v_p(b)=1$,
$p\equiv3\pmod4$, has limiting probability
$\eta_p=(p-1)/(p(p+1))$. The same fixed-modulus argument proves
that $W(b)\to\infty$ in probability. To bound $\mathbb E_XR$,
drop primitivity. There are
at most $2X^2/p^2$ pairs with nonzero $a$ divisible by $p^2$.
For $c=a-b\ne0$ the interval $-2X\le c\le X$ contains at most
$3X/p^2$ nonzero multiples, each coming from at most $X$ pairs.
Therefore
\[
 \limsup_{X\to\infty}\mathbb E_XR
 \le C_0=\frac{5\pi^2}{12}\sum_p p^{-2}<\infty.
\]
For fixed $K,T>0$, Markov's inequality yields
\[
 \limsup_{X\to\infty}\Pr_X(W-R\le K)
 \le\limsup_{X\to\infty}\Pr_X(W\le K+T)+C_0/T=C_0/T.
\]
Let $T$ tend to infinity and apply the two quartic inequalities.

Both prime sums diverge by the Euler product identity
\[
 \log\frac{\zeta(s)(1-\ell^{-s})}{L(s,\chi)}
   =2\sum_{\chi(p)=-1}p^{-s}+O(1)\quad(s\downarrow1),
\]
with $(\ell,\chi)=(3,\chi_{-3})$ or $(2,\chi_{-4})$.
Integrating $1/(1+t+t^2)$ and $1/(1+t^2)$ over $[0,1]$ gives
$L(1,\chi)=\pi/(3\sqrt3)$ and $\pi/4$, respectively. Thus the pole
of $\zeta$ gives divergence. Every modulus was fixed before taking a
height limit.

On the rank-one locus with both primary groups zero, the two
isogeny Selmer dimensions sum to two in the cubic case and three
in the quartic case. Density zero follows from what was proved.
Infinitude follows from Theorem~\ref{thm-selmer-main-rankone} with
$m=n=0$ and Theorem~\ref{thm-selmer-quartic-infinite}, respectively.
\end{proof}
\chapter{Boundary norm tori and plane cubics}
\label{ch:boundary-norm-tori}
\begin{readerhead}
\rhitem{The question.}
A section through a rational point lifts to the cover
pointed by that section. What further restrictions do the
boundary points of the cover impose? Fix a rational
\(\lambda\ne0,1\), put \(D=\lambda(\lambda-1)\), and let \(P\) be the marked point of \(A_D\). The map
\(z_\lambda(Q)=(y([3]Q+P)+4D)/(8D)\) from \(A_D\) to the projective line has degree \(27\).
Over the line minus three points its geometric deck group is
the Heisenberg group of order \(27\), and the origin lies above
\(\lambda\) (Proposition~\tref{prop-selmer-Heisenberg-action}).
Compare Proposition~\tref{cl-prop:cover27} for a cyclotomic point.
Remove the three fibres over \(0,1,\infty\) to obtain \(Y\).
Which Kummer pairs on the line come from sections of the
geometrically abelian quotient for \(Y\)?

\rhitem{What it proves.}
The boundary algebras \(K_0,K_1,K_\infty\) each have degree nine.
For zero elliptic component the image consists of
\((\lambda C^3,(1-\lambda)E^3)\) with \((C,E)\) in the completed
image of \((N_0/N_\infty,N_1/N_\infty)\). If \(A_D\) has positive
rank and \(T_3\operatorname{Sha}(A_D)=0\), adding the Mordell--Weil
contribution gives the full \(3\)-primary image
(Theorem~\tref{thm-selmer-affine-image}). Each algebra satisfies the
Hasse norm principle and every rational cube is a norm
(Proposition~\tref{prop-selmer-individual-norms}). When \(\lambda\)
and \(1-\lambda\) are independent modulo cubes, the common splitting
group has order \(162\) (Proposition~\tref{prop-selmer-common-group}).
At \(\lambda=153\) the obstruction group for simultaneous norm ratios
is \(\mathbb Z/3\). Some pairs are norm ratios everywhere locally
and fail globally (Theorem~\tref{thm-selmer-norm-counterexample}).

For ordinary completed pairs as in Chapter~\tref{ch:ordinary-kummer-tests},
the tests at \(\lambda=30,64\) suffice for a lift even with infinite
support (Theorems~\tref{thm-selmer-thirty-affine}
and~\tref{thm-selmer-sixty-four-affine}). At \(\lambda=43,7\) some
pairs of infinite support pass the good-prime tests and admit no such
lift (Theorems~\tref{thm-selmer-forty-three-obstruction}
and~\tref{thm-selmer-seven-obstruction}). The rest of the
chapter gives equations: the cyclic covers \(Dr^3=z(z-1)\) and \(Dr^4=z(z-1)\)
(Proposition~\tref{prop-selmer-cyclic-cover-equations}), the quotient stack of an elliptic curve by a group of
roots of unity and its sections (Proposition~\tref{prop-selmer-quotient-stack}), and tensors that present the
plane cubics of Chapter~\tref{ch:cm-cubic-arithmetic} as determinants.

\rhitem{What it rests on.}
Generalized Jacobians as in Jordan, Ribet and Scholl \cite{OggJRS}; arithmetic duality
\cite{ser-Milne2006}; the Hasse norm principle for Heisenberg extensions by Hoshi and Yamasaki
\cite{ser-HoshiYamasaki2026}; Serre on the Galois action on points of order three \cite{ser-Serre1972}; Fisher's
Hessian \cite{ser-Fisher2012}; Bhargava and Ho with O'Neil \cite{ser-BH2016}; Buchweitz and Pavlov
\cite{ser-BuchweitzPavlov2024}.

\rhitem{What stays open.}
These tests concern the geometrically abelian quotient for \(Y\).
A lift to this quotient leaves the question of further lifting.
\end{readerhead}

\section{Boundary norms and a simultaneous obstruction}
\label{sec-selmer-affine}

Fix $\lambda\in\Q\setminus\{0,1\}$, put $D=\lambda(\lambda-1)$,
and write $A=A_D$, $P=P_\lambda$, and $T=(0,4D)$. Consider the map
\begin{equation}\label{eq-selmer-sphere-map}
 z_\lambda(Q)=\frac{y([3]Q+P)+4D}{8D}
 \colon A\longrightarrow\Pj^1.
\end{equation}
Its reduced boundary divisors and their coordinate algebras are
\begin{equation}\label{eq-selmer-boundary-divisors}
 \begin{aligned}
 \mathcal D_0&=[3]^{-1}(-P-T),&K_0&=\Q[\mathcal D_0],\\
 \mathcal D_1&=[3]^{-1}(-P+T),&K_1&=\Q[\mathcal D_1],\\
 \mathcal D_\infty&=[3]^{-1}(-P),&K_\infty&=\Q[\mathcal D_\infty].
 \end{aligned}
\end{equation}
The notation $\Q[\mathcal D_i]$ means the finite étale coordinate
algebra, allowing a product of fields. Each has degree nine. Set
$Y=A\setminus(\mathcal D_0\cup\mathcal D_1\cup\mathcal D_\infty)$.
The origin belongs to $Y(\Q)$ and satisfies $z_\lambda(O)=\lambda$.

\subsection{The exact generalized-Jacobian image}

\begin{lemma}[Normalized boundary units]\leavevmode\clubpenalty=10000\relax\label{lem-selmer-boundary-units}\ignorespaces
There are unique $u,v\in\Q(A)^\times$ with
\[
 \operatorname{div}(u)=\mathcal D_0-\mathcal D_\infty,
 \qquad \operatorname{div}(v)=\mathcal D_1-\mathcal D_\infty,
 \qquad u(O)=v(O)=1.
\]
They satisfy
\begin{equation}\label{eq-selmer-boundary-cubes}
 z_\lambda=\lambda u^3,\qquad
 1-z_\lambda=(1-\lambda)v^3.
\end{equation}
Moreover $u(T)=v(T)=1$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-056}\ignorespaces
On $A$, $y+4D$ has a triple zero at $-T$ and a triple pole at
$O$; $4D-y$ has the corresponding zero at $T$. Pulling back by
$[3]+P$ gives three times the two displayed boundary divisors.
The degree-zero divisor class of
$[3]^*((-P-T)-(-P))$ is $-3T=0$, since pullback by $[3]$
acts as multiplication by three on $\operatorname{Pic}^0(A)$.
Thus $\mathcal D_0-\mathcal D_\infty$ is principal over
$\overline\Q$, and likewise for the second divisor. Normalizing at
the rational point $O$ makes the defining functions Galois invariant,
so they lie in $\Q(A)$. Comparing divisors and values at $O$ proves
\eqref{eq-selmer-boundary-cubes}. Since $[3]T=O$, the same
equations give $u(T)^3=v(T)^3=1$; rationality gives the assertion.
\end{proof}

For a multiplicative group $B$, write
$B^{\wedge\ell}=\varprojlim_n B/B^{\ell^n}$ and put
$M_\ell=(\Q^\times)^{\wedge\ell}$. Let $N_i$ denote the norm
from $K_i$, extended to these completions. Define
\begin{equation}\label{eq-selmer-completed-norm-group}
 \mathcal N_{\lambda,\ell}=
 \left\{\left(\frac{N_0\alpha_0}{N_\infty\alpha_\infty},
                   \frac{N_1\alpha_1}{N_\infty\alpha_\infty}\right)
 :\alpha_i\in(K_i^\times)^{\wedge\ell}\right\}\subset M_\ell^2.
\end{equation}

\begin{theorem}[Exact affine abelian image]\leavevmode\clubpenalty=10000\relax\label{thm-selmer-affine-image}\ignorespaces
Let $J$ be the generalized Jacobian of $Y$, pointed at $O$.
The sections of the geometrically abelian arithmetic fundamental
group whose proper elliptic component is zero have exactly the image
\begin{equation}\label{eq-selmer-zero-proper-image}
 \{(\lambda C^3,(1-\lambda)E^3):(C,E)\in\mathcal N_{\lambda,\ell}\}
\end{equation}
in the two $\ell$-primary Kummer coordinates of
$\Pj^1\setminus\{0,1,\infty\}$.

Suppose $\rk A(\Q)=r>0$ and $T_3\Sha(A)=0$. Choose
$G_1,\ldots,G_r\in Y(\Q)$ whose free classes form a
$\Z_3$-basis of $A(\Q)^{\wedge3}$ modulo torsion. Then the
full three-primary image is
\begin{equation}\label{eq-selmer-full-affine-image}
 \left\{\left(
 \lambda\left(C\prod_j u(G_j)^{a_j}\right)^3,
 (1-\lambda)\left(E\prod_j v(G_j)^{a_j}\right)^3
 \right):(C,E)\in\mathcal N_{\lambda,3},\ a_j\in\Z_3\right\}.
\end{equation}
For $\ell\ne3$, the image in \eqref{eq-selmer-zero-proper-image}
is all of $M_\ell^2$. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~1.6 and (1.4.1), p.~954]{OggJRS}; \citet[Proposition~A.8(ii)--(iii), pp.~232--234]{ser-Mochizuki2012}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-057}\ignorespaces
A degree-zero line bundle rigidified along the reduced boundary,
modulo a simultaneous scalar change of rigidification, gives the
exact sequence
\begin{equation}\label{eq-selmer-generalized-jacobian}
 1\longrightarrow\mathcal T_\partial\longrightarrow J
 \longrightarrow A\longrightarrow0,\qquad
 \mathcal T_\partial=
 \left(\prod_i\Res_{K_i/\Q}\Gm\right)/\Gm.
\end{equation}
This is the rigidified Picard construction of
\citet[Proposition~1.6 and (1.4.1), p.~954]{OggJRS}.
The generalized Abel map identifies $T_\ell J$ with the
geometric abelian pro-$\ell$ fundamental group of $Y$:
\citet[Proposition~A.8(ii)--(iii), pp.~232--234]{ser-Mochizuki2012}
gives the torsion-free abelian quotient, and for a smooth open
curve the entire geometric abelianization is torsion-free, as follows
from the Gysin sequence or comparison with the first homology of
the associated punctured complex curve. The rational base point
therefore identifies its sections, modulo geometric conjugation,
with $H^1_\cts(\Q,T_\ell J)$.

The Tate-module sequence for the quotient torus in
\eqref{eq-selmer-generalized-jacobian} and Kummer theory give
\begin{equation}\label{eq-selmer-boundary-cohomology}
 H^1_\cts(\Q,T_\ell\mathcal T_\partial)=
 \operatorname{coker}\left(M_\ell\longrightarrow
                    \prod_i(K_i^\times)^{\wedge\ell}\right).
\end{equation}
Here surjectivity requires a check. Its obstruction is the kernel
of restriction from
\[
 H^2_\cts(\Q,\Z_\ell(1))=T_\ell\Br(\Q)
\]
to the corresponding groups over all field factors of the $K_i$.
Restrict first and then sum the corestrictions. On each field
factor the composite multiplies by its degree
\citep[II.1.30, p.~70]{ser-MilneCFT2020}. The degrees sum to
$9+9+9=27$. A Tate module is torsion-free, so the kernel is zero.
The inverse-limit identifications have no correction term: the
multiplicative Kummer quotients have surjective transition maps,
and the finite roots-of-unity groups satisfy the Mittag--Leffler
condition.

Since $H^0(\Q,T_\ell A)=0$, the group in
\eqref{eq-selmer-boundary-cohomology} injects into
$H^1_\cts(\Q,T_\ell J)$ with image the kernel of its proper
component. The characters associated with the two divisors in
Lemma~\ref{lem-selmer-boundary-units} are $N_0/N_\infty$ and
$N_1/N_\infty$. Cubing and restoring the base-point values proves
\eqref{eq-selmer-zero-proper-image}.

Proposition~\ref{prop-selmer-absolute-cohomology} identifies the whole proper
cohomology with $A(\Q)^{\wedge3}$ under the stated hypotheses.
The generalized Abel images of the $G_j$ lift its free generators.
Such generators can be chosen off the finite boundary by multiplying
by suitable integers prime to three. The rational three-primary
torsion is generated by $T$, and its lift contributes the unit pair
by Lemma~\ref{lem-selmer-boundary-units}. Every further lift differs
by a class in \eqref{eq-selmer-boundary-cohomology}, which proves
\eqref{eq-selmer-full-affine-image}. Finally diagonal scalars in the
first two degree-nine algebras show that
$(M_\ell^9)^2\subset\mathcal N_{\lambda,\ell}$. If $\ell\ne3$,
both ninth and third powers are automorphisms of $M_\ell$, proving
the last assertion.
\end{proof}

\subsection{Individual norms and cube-norm sections}

The field splitting one boundary fiber is controlled by a group of
order $54$. The common splitting field of all three fibers can be
larger, as the subsequent counterexample shows.

\begin{lemma}[One-fiber norm lattices]\leavevmode\clubpenalty=10000\relax\label{lem-selmer-one-fiber-lattice}\ignorespaces
Let $N$ be the Heisenberg group with coordinates $(a,b,z)\in\F_3^3$
and multiplication
\[
 (a,b,z)(A,B,Z)=(a+A,b+B,z+Z+(aB-bA)/2).
\]
Let $G_*=N\rtimes\langle\tau\rangle$, where
$\tau(a,b,z)\tau^{-1}=(-a,-b,z)$, and let
$H=\langle(1,0,0),\tau\rangle$. Put
$X_*=\operatorname{coker}(\Z\to\Z[G_*/H])$.
For every subgroup $J\le G_*$ projecting onto $G_*/N$, one has
\[
 \Sha^2_\omega(J,X_*):=
 \ker\left(H^2(J,X_*)\longrightarrow
       \prod_{C\le J\ {\rm cyclic}}H^2(C,X_*)\right)=0.
\]
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-058}\ignorespaces
Conjugate a Sylow two subgroup of $J$ to $\langle\tau\rangle$,
and put $V=J\cap N$. If $|V|\le3$, both Sylow subgroups of $J$
are cyclic. Restriction and corestriction detect each primary
component on its Sylow subgroup, proving the assertion.

Suppose first $V=N$. We have $H^3(G_*,\Z)=0$.
For the central extension $1\to C_3\to N\to\F_3^2\to1$,
the spectral sequence with coefficients $\Q/\Z$ in total degree
two has terms
\[
 H^2(\F_3^2,\Q/\Z)=\F_3,\qquad
 H^1(\F_3^2,\Hom(C_3,\Q/\Z))=\F_3^2;
\]
the remaining term $H^2(C_3,\Q/\Z)$ is zero. The nonzero
commutator pairing makes the transgression onto the first term an
isomorphism. The involution acts by $-1$ on the second term, so it
has no invariant surviving subquotient. Averaging over the quotient
of order two kills the three-primary part of
$H^2(G_*,\Q/\Z)$. Its two-primary part injects into that of a
cyclic Sylow subgroup, where it is zero. Dimension shifting proves
the assertion about $H^3$. Since $G_*^{\rm ab}=C_2$ and
$H\simeq S_3$, restriction on their character groups is an
isomorphism. Shapiro and the character-lattice exact sequence now
give $H^2(G_*,X_*)=0$.

The remaining case is $|V|=9$. Then $V$ is the inverse image of
a line in $N/Z(N)$, and $J\simeq C_3\times S_3$.
Again $H^3(J,\Z)=0$: on $V\simeq C_3^2$, the involution
negates its alternating square, while the two-primary part is
detected on $C_2$. If the line differs from that of $H$, the
restricted nine-point set is transitive with stabilizer $C_2$,
and the character restriction from $J$ is surjective. If the lines
agree, the two orbits have sizes three and six, with stabilizers
$S_3$ and a skew $C_3$ projecting nontrivially onto the central
factor of $J$. Explicitly, in the affine action
$(x,y)\mapsto(z+x+a(-1)^e y,(-1)^e y)$, these orbits are
$y=0$ and $y\ne0$; for $y=1$ the stabilizer has $e=0,z=-a$.
The map on characters is therefore the isomorphism
$C_2\times C_3\to C_2\times C_3$.
In both cases Shapiro and the same exact sequence give
$H^2(J,X_*)=0$.
\end{proof}

\begin{proposition}[Individual Hasse principles and cube norms]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-individual-norms}\ignorespaces
Every algebra $K_i$ in \eqref{eq-selmer-boundary-divisors} satisfies
the Hasse norm principle. Moreover
\[
 (\Q^\times)^3\subset N_i(K_i^\times),
 \qquad (M_\ell^3)^2\subset\mathcal N_{\lambda,\ell}.
\]
There are homomorphisms $s_i:\Q^\times\to K_i^\times$ with
$N_i s_i(x)=x^3$; their extensions to multiplicative completions
give the latter inclusion compatibly at every level.
\end{proposition} \sourcecredit{The inputs are \citet[I, p.~66, following Corollary~4.21; II.4.6]{ser-Milne2006}; \citet[III.3.4--3.5]{ser-MilneCFT2020}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-059}\ignorespaces
The action on $[3]^{-1}(S)$ for a rational point $S$ is affine on
$A[3]$. A rational generator $T$ of the kernel of $\phi$ puts the
linear action in the upper triangular group of order six, with
complex conjugation acting as $\operatorname{diag}(1,-1)$.
Choosing a real third of $S$ makes conjugation fix the origin of
this affine set. Thus the arithmetic action is the restriction of
the nine-point $G_*$-set of the lemma, including when it is
intransitive. Global duality identifies the norm Hasse obstruction
with the dual of $\Sha^2(\Q,X_*)$.
Every locally trivial class inflates from the finite splitting
group: after passage to the splitting field, a split lattice has
no locally trivial degree-two class, by the character description
$H^2(-,\Z)=H^1(-,\Q/\Z)$ and Chebotarev. At unramified primes,
Chebotarev also forces vanishing on every cyclic subgroup.
Lemma~\ref{lem-selmer-one-fiber-lattice} therefore proves the
individual Hasse principle. For the torus duality of Kottwitz see
\citet[I, p.~66, following Corollary~4.21; II.4.6--7]{ser-Milne2006}.

For a finite local field $k$, a Galois splitting field of
$K_i\otimes k$ has group contained in $G_*$, whose exponent
divides six. Local reciprocity and norm limitation show that its
norm quotient is killed by six
\citep[III.3.4--3.5]{ser-MilneCFT2020}. Its norms are norms from each
field factor, by transitivity. The product norm quotient is also
killed by nine, using diagonal scalars. It is consequently killed
by three. At the real place the odd degree ensures a real factor,
whose norm is surjective. Every rational cube is a local norm
everywhere, and the individual Hasse principle makes it global.

For each rational prime $q$, choose $b_{i,q}\in K_i^\times$ with
$N_i(b_{i,q})=q^3$. Send the sign $-1$ to the diagonal $-1$.
The free prime-factor decomposition of $\Q^\times$ extends these
choices to a homomorphism $s_i$ as stated. Such homomorphisms
preserve every power subgroup and extend to all completions.
Applying $s_0,s_1$ and taking the third norm to be one proves
$(M_\ell^3)^2\subset\mathcal N_{\lambda,\ell}$.
\end{proof}

\subsection{The global norm criterion at level nine}

The two ratios share their denominator norm. Define its kernel torus
by
\begin{equation}\label{eq-selmer-norm-ratio-torus}
 1\longrightarrow\mathcal T_{\rm nr}\longrightarrow
 \prod_i\Res_{K_i/\Q}\Gm
 \xrightarrow{(N_0/N_\infty,N_1/N_\infty)}\Gm^2
 \longrightarrow1.
\end{equation}
The two character relations have a minor of determinant one, so
the kernel is connected. Its dimension is $25$. It differs from
the dimension-$26$ boundary torus $\mathcal T_\partial$ in
\eqref{eq-selmer-generalized-jacobian}. Hilbert 90 gives the exact
criterion
\begin{equation}\label{eq-selmer-rational-norm-criterion}
 H^1(\Q,\mathcal T_{\rm nr})
 =\frac{(\Q^\times)^2}
 {\{(N_0\alpha_0/N_\infty\alpha_\infty,
       N_1\alpha_1/N_\infty\alpha_\infty):\alpha_i\in K_i^\times\}}.
\end{equation}
Write $\delta_\lambda$ for the quotient map in this formula.
Proposition~\ref{prop-selmer-individual-norms} shows that its target
is killed by three. Its locally trivial subgroup
$\Sha^1(\Q,\mathcal T_{\rm nr})$ is consequently a finite
$\F_3$-space, by global duality for tori.

\begin{theorem}[Level nine with its global obstruction]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-affine-level-nine}\ignorespaces
Assume the rank and Tate--Shafarevich hypotheses of
Theorem~\ref{thm-selmer-affine-image}, and put
$u_j=u(G_j)$, $v_j=v(G_j)$, $M=M_3$.
For $(a,b)\in M^2$, first require
\begin{equation}\label{eq-selmer-first-cube-test}
 a/\lambda\in M^3,\qquad b/(1-\lambda)\in M^3.
\end{equation}
When these hold, let $C,E\in M$ be their unique cube roots,
and choose $c,e\in\Q^\times$ representing $C,E$ modulo cubes.
Let $S$ contain every prime ramified in the $K_i$ and every
numerator or denominator prime of $c,e,u_j,v_j$. For $q\in S$ put
\[
 W_q=\Q_q^\times/\Q_q^{\times3},\qquad H_q=W_q^2/R_q,
\]
\[
 R_q=\im\left(\prod_i(K_i\otimes\Q_q)^\times
       \xrightarrow{(N_0/N_\infty,\,N_1/N_\infty)}W_q^2\right).
\]
Write these finite spaces additively. Then $(a,b)$ belongs to
the full affine image if and only if there is a single vector
$\mathbf t=(t_1,\ldots,t_r)\in\F_3^r$ satisfying
\begin{equation}\label{eq-selmer-finite-local-matrix}
 \sum_jt_j[(u_j,v_j)]_q=[(c,e)]_q\quad(q\in S)
\end{equation}
and
\begin{equation}\label{eq-selmer-finite-global-obstruction}
 \delta_\lambda\left(c\prod_j u_j^{-t_j},
                         e\prod_j v_j^{-t_j}\right)=0
 \quad\text{in }\Sha^1(\Q,\mathcal T_{\rm nr}).
\end{equation}
Representatives $t_j\in\{0,1,2\}$ may be used. The obstruction
in \eqref{eq-selmer-finite-global-obstruction} is defined for
every solution of \eqref{eq-selmer-finite-local-matrix} and is
independent of these representatives.

Both conditions depend only on $(a,b)$ modulo ninth powers.
On the affine space of solutions of
\eqref{eq-selmer-finite-local-matrix}, the additional condition
\eqref{eq-selmer-finite-global-obstruction} is a linear equation
in a finite $\F_3$-space after choosing an origin. Thus the local
norm subspaces and the finite global obstruction coordinates,
together, determine the image.
\end{theorem}
The last coordinate is a finite-dimensional global arithmetic
input. This theorem does not construct a general basis of
$\Sha^1(\Q,\mathcal T_{\rm nr})$ or a general evaluation
algorithm for $\delta_\lambda$ from local matrices alone.
For $\lambda=153$ the group and a detecting dual character
are computed below.
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-060}\ignorespaces
The group $M$ consists of prime-exponent families
$(b_p)\in\prod_p\Z_3$ for which only finitely many entries are
nonzero modulo each $3^n$; the rational sign disappears. Cubing
is injective and $M/M^{3^n}=\Q^\times/\Q^{\times3^n}$.
This proves the assertions about cube roots and rational
representatives.

Let $\mathcal N=\mathcal N_{\lambda,3}$. Its image modulo cubes
is the image of rational norm ratios modulo cubes: a completed
element of $K_i^\times$ has a rational representative at the first
Kummer level. Conversely, every pair in $(M^3)^2$ has compatible
norm lifts by Proposition~\ref{prop-selmer-individual-norms}.
Hence membership in $\mathcal N$ is determined exactly by this
global image modulo cubes. In particular a rational pair belongs
to $\mathcal N$ if and only if it is a rational global norm ratio;
the discarded rational cubes are themselves global norm ratios.

Theorem~\ref{thm-selmer-affine-image} now reduces the exponents
of its proper generators modulo three and gives the equivalent
condition that, for some $\mathbf t\in\F_3^r$, the rational pair
\[
 d(\mathbf t)=\left(c\prod_j u_j^{-t_j},
                         e\prod_j v_j^{-t_j}\right)
\]
be a global norm ratio. The local norm quotients are killed by
three, by the proof of Proposition~\ref{prop-selmer-individual-norms};
thus local membership at $q\in S$ is exactly
\eqref{eq-selmer-finite-local-matrix}. Outside $S$, the entries
are units and all algebras are unramified. Unit norms from an
unramified local extension are surjective, so these conditions
are automatic. At the real place cubes are all nonzero reals.
It follows that $\delta_\lambda(d(\mathbf t))$ is locally
trivial for every vector satisfying the local equations.
Formula~\eqref{eq-selmer-rational-norm-criterion} says that it
vanishes precisely for a global norm ratio.

Choose one local solution $\mathbf t_0$, when any exists, and let
$V$ be the homogeneous solution space of the local matrix.
The homomorphism
\[
 V\longrightarrow\Sha^1(\Q,\mathcal T_{\rm nr}),\qquad
 \mathbf h\longmapsto
 \delta_\lambda\left(\prod_j u_j^{h_j},\prod_j v_j^{h_j}\right)
\]
is $\F_3$-linear. The remaining equation is that its value equal
$\delta_\lambda(d(\mathbf t_0))$. This proves the claimed finite
linear form and representative independence. Finally changing
$(a,b)$ by ninth powers changes $(C,E)$ only by cubes.
\end{proof}

\subsection{The common boundary field}

For the following action calculations, index the fibers by
$s\in\{-1,0,1\}$, with $s=-1,+1,0$ corresponding respectively
to $K_0,K_1,K_\infty$. Let $\zeta=\zeta_3$, choose the real
cube root $\theta$ of $D$, and let $r$ be a real root of
$r^3-3r-1=0$. Write $F=\Q(r)=\Q(\zeta_9)^+$.

\begin{lemma}[The cubic torsion field and its cocycle]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-torsion-cocycle}\ignorespaces
The point
\begin{equation}\label{eq-selmer-rational-third-torsion}
 R=\bigl(4\theta^2(r+1),\ 4D(2r^2+2r-1)\bigr)
\end{equation}
satisfies $[3]R=T$. The field splitting $[3]^{-1}(T)$ is
$\Q(\zeta,\theta,r)$. There is a basis $(T,S)$ of $A[3]$
in which the torsion cocycle has the form
\begin{equation}\label{eq-selmer-torsion-cocycle}
 q(a,e,c)=(a^2+c,-a),\qquad
 \rho(a,e)=\begin{pmatrix}1&a(-1)^e\\0&(-1)^e\end{pmatrix},
 \quad a,c\in\F_3,\ e\in\F_2,
\end{equation}
restricted to the actual arithmetic image if $D$ is a cube.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-061}\ignorespaces
In $\Q[r]/(r^3-3r-1)$ one has
$(2r^2+2r-1)^2=4(r+1)^3+1$.
Substitution proves that $R$ lies on $A$; the addition law gives
$3R=(0,4D)$. For example, on $y^2=x^3+B$ the tripling numerator
at x-coordinate zero is
\[
 x^9-96Bx^6+48B^2x^3+64B^3.
\]
Setting $x^3/B=4(r+1)^3=12r^2+24r+8$ makes this numerator
zero, and substitution in the y-coordinate formula gives $+4D$.
Thus all thirds of $T$ are $R+A[3]$ and lie in the stated field.
Conversely the differences of thirds recover $A[3]$, whose field
is $\Q(\zeta,\theta)$, and the x-coordinate of $R$ recovers r.

Suppose first $D$ is not a cube, and let $\sigma$ send
$\theta$ to $\zeta\theta$ while fixing r. Its action on R is
complex multiplication $[\zeta^2]$. Set
$W=\sigma R-R$ and $S=T-W$. The identity
\[
 ([\zeta^2]-1)^2R=-3[\zeta^2]R=-T
\]
implies $\sigma S=S+T$. Complex conjugation $\tau$ fixes R
and satisfies $\tau S=-S$. The two cubic fields are disjoint:
the Galois group of $\Q(\zeta,\theta)$ is $S_3$, which has
no cyclic cubic quotient. A generator $\gamma$ of F commutes
with $\sigma,\tau$, so $\gamma R-R$ is fixed in $A[3]$ and
lies in $\langle T\rangle$. It is nonzero because $\gamma$
changes r. Orient $\gamma$ to give $\gamma R-R=T$.
The cocycle values on these generators are therefore $(1,-1)$,
$0$, and $(1,0)$, respectively. Their cocycle sum is
\eqref{eq-selmer-torsion-cocycle}; in particular the quadratic
term follows from $2=-1$ in $\F_3$.
The same formulas restrict when $D$ is a cube; alternatively
the basis is obtained using $([\zeta^2]-1)R$ in place of
$\sigma R-R$.
\end{proof}

\begin{proposition}[The order-$162$ group]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-common-group}\ignorespaces
If the classes of $\lambda$ and $1-\lambda$ are independent in
$\Q^\times/\Q^{\times3}$, the common boundary splitting field
has group
\[
 G=(H_3(\F_3)\rtimes C_2)\times C_3.
\]
Choosing a real \(Q\) with $3Q=-P$, the action on the fiber indexed
by \(s\), identified with $Q+sR+A[3]$, is
\begin{equation}\label{eq-selmer-common-affine-action}
 w\longmapsto v+\rho(a,e)w+s q(a,e,c).
\end{equation}
In coordinates $b=v_S$, $z=v_T-ab/2$, its multiplication is
\begin{equation}\label{eq-selmer-common-group-product}
 \begin{split}
 &(a,b,z,c,e)(A,B,Z,C,E)\\
 &\quad=(a+\chi A,b+\chi B,
 z+Z+\chi(aB-bA)/2,c+C,e+E),\qquad\chi=(-1)^e.
 \end{split}
\end{equation}
The stabilizer $H_s$ of the origin of fiber \(s\) has equations
\begin{equation}\label{eq-selmer-common-stabilizers}
 b=sa,\qquad z=-sc.
\end{equation}
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-062}\ignorespaces
Independence remains true over $\Q(\zeta)$, by restriction and
norm, since this extension has degree two. The individual field
$L_0$ splitting $[3]^{-1}(-P)$ contains $\Q(\zeta,\theta)$.
It also contains a cube root of
$\delta(-P)=8\lambda^2(1-\lambda)$: the cubic descent
homomorphism $\delta(x,y)=y-4D$ has trivial cube class on
threefold multiples. For completeness, if a line $y=mx+n$
cuts $y^2=x^3+(4D)^2$ in $U,V,W$, then
\[
 \delta(U)\delta(V)\delta(W)=(n-4D)^3,
 \qquad\delta(U)\delta(-U)=(-x(U))^3.
\]
These identities, including tangent limits, prove the homomorphism
property. The classes $D=-\lambda(1-\lambda)$ and
$\delta(-P)$ are independent linear combinations of the two
assumed independent classes.

Thus $L_0$ contains a degree-nine Kummer extension over
$\Q(\zeta)$ with two cubic directions both reversed by complex
conjugation. Its group is a subgroup of the order-$54$ affine
group $G_*$. A proper order-nine subgroup of its Heisenberg
Sylow contains the center, on which conjugation acts trivially,
and cannot provide two independent negative directions. Hence
$\Gal(L_0/\Q)=G_*$. Its abelianization is $C_2$, so $F$ is
disjoint from $L_0$. Lemma~\ref{lem-selmer-torsion-cocycle} shows
that $L_0F$ contains all three fibers. Conversely their common
field contains a third of $T$, by subtracting points from two
fibers, and thus contains $F$. This proves the group assertion.
The cocycle gives \eqref{eq-selmer-common-affine-action}; the
change of coordinates gives \eqref{eq-selmer-common-group-product}.
Solving for an element fixing zero yields
\eqref{eq-selmer-common-stabilizers}.
\end{proof}

\subsection{An exact order-three failure of the simultaneous principle}

\begin{theorem}[The parameter $153$]\leavevmode\clubpenalty=10000\relax\label{thm-selmer-norm-counterexample}\ignorespaces
For $\lambda=153$ and $D=23256$, the torus in
\eqref{eq-selmer-norm-ratio-torus} satisfies
\[
 \Sha^1(\Q,\mathcal T_{\rm nr})\simeq\Z/3\Z.
\]
Consequently there are pairs $(a,b)\in(\Q^\times)^2$ that are
simultaneous norm ratios over every completion but not over $\Q$.
The failure persists in the three-primary multiplicative completion
and in the completion over all positive integers. Each individual
$K_i$ nevertheless satisfies the Hasse norm principle of
Proposition~\ref{prop-selmer-individual-norms}. \end{theorem} \sourcecredit{The inputs are \citet[I, p.~66; II.4.6]{ser-Milne2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-063}\ignorespaces
We compute the full cohomology bound and its local restrictions.

\emph{The splitting group.}
The classes of $\lambda=9\cdot17$ and
$1-\lambda=-8\cdot19$ are independent, as their valuations at
$17$ and $19$ show. Proposition~\ref{prop-selmer-common-group}
therefore applies. Equivalently, the valuation matrix of
$D$ and $\delta(-P)$ is
$\left(\begin{smallmatrix}1&2\\1&1\end{smallmatrix}\right)$,
of determinant $2$ over $\F_3$.

Let $X=X^*(\mathcal T_{\rm nr})$ and
$\mathcal P=\bigoplus_{s=-1,0,1}\Z[G/H_s]$. Its exact sequence is
\begin{equation}\label{eq-selmer-counterexample-lattice}
 0\longrightarrow\Z^2\longrightarrow\mathcal P
 \longrightarrow X\longrightarrow0,
\end{equation}
with columns $(n_{-1},-n_0,0)$ and $(0,-n_0,n_1)$, where $n_s$
is the orbit sum. The lattice has rank $25$.

\emph{The global cohomology.}
Lemma~\ref{lem-selmer-one-fiber-lattice} proved
$H^3(G_*,\Z)=H^2(G_*,\Q/\Z)=0$ for
$G_*=H_3(\F_3)\rtimes C_2$. The same vanishing holds for
$G=G_*\times C_3$. Indeed a central extension by $\Q/\Z$
splits on both factors; the remaining cross-commutator pairing
factors through $G_*^{\rm ab}\otimes C_3=C_2\otimes C_3=0$,
so the two splittings commute and give a splitting of the product.

Both $G^{\rm ab}$ and $H_s^{\rm ab}$ are $C_2\times C_3$.
Their character groups are generated by the sign and $c/3$, and
restriction is an isomorphism for each $s$. Shapiro applied to
\eqref{eq-selmer-counterexample-lattice} gives
\begin{equation}\label{eq-selmer-global-lattice-cohomology}
 H^2(G,X)=
 \frac{(\Z/6\Z)^3}{\{(u,-u-v,v):u,v\in\Z/6\Z\}}
 \simeq\Z/6\Z.
\end{equation}
In particular the tuple of stabilizer characters
\begin{equation}\label{eq-selmer-obstruction-character}
 (0,c/3,0)
\end{equation}
in fiber order $(-1,0,+1)$ has nonzero image
$\alpha\in H^2(G,X)$ of order three.

Every locally trivial class in $H^2(\Q,X)$ comes from this finite
group. To see the required surjectivity of inflation, restrict to
the splitting field $L$. The lattice becomes split, and
\[
 H^2(L,X)=\Hom_\cts(G_L,\Q/\Z)\otimes_\Z X.
\]
Local triviality forces each of these finite-order characters to
vanish by Chebotarev. Thus restriction to $L$ is zero. As
$H^1(G_L,X)=0$, inflation--restriction identifies the class
uniquely with one in $H^2(G,X)$. This also proves injectivity
of inflation and bounds the arithmetic obstruction by
\eqref{eq-selmer-global-lattice-cohomology}.

\emph{Cyclic restriction.}
A nonidentity element of the 3-Sylow fixes points in at most one
fiber. The noncentral direction of every conjugate of $H_s$ is
$(a,b)=(a,sa)$. Two different directions force $a=b=0$,
whereupon their distinct central lines $z=-sc$ force $z=c=0$.
On a cyclic subgroup, at most one of the three fibers can therefore
impose a nonzero cubic-character condition. Choosing suitable
multiples of $c$ for the two characters of $\Z^2$ makes
\eqref{eq-selmer-obstruction-character} a coboundary in the
restricted lattice sequence. Restriction to its Sylow 3 subgroup
detects the order-three part, so this also handles cyclic groups
of order six. Hence $\alpha$ restricts to zero on every cyclic
subgroup of $G$.

\emph{Restriction to line subgroups.}
For a line $\ell\subset\F_3^2$, let $M_\ell$ consist of elements
of \eqref{eq-selmer-common-group-product} with $(a,b)\in\ell$,
including both values of $e$. It has order $54$. Here $z,c$ are characters
on it because the determinant term vanishes. The following
characters $f_0,f_1$ have restrictions
$(f_0,-f_0-f_1,f_1)=(0,c,0)$ on every point stabilizer of the
three restricted actions:
\begin{center}
\begin{tabular}{ccc}
\toprule
$\ell$ & $f_0$ & $f_1$\\
\midrule
$\langle(1,0)\rangle$ & $-z+c$ & $z+c$\\
$\langle(1,1)\rangle$ & $z-c$ & $0$\\
$\langle(1,-1)\rangle$ & $0$ & $-z-c$\\
$\langle(0,1)\rangle$ & $0$ & $-z-c$\\
\bottomrule
\end{tabular}
\end{center}
Here the equalities mean the appropriate restriction in each
summand, and characters have been multiplied by three to write
them in $\F_3$. If the line differs from that of the fiber,
the 3-part of an intersection with a conjugate stabilizer lies
in $z=-sc$, where the table verifies the assertion. If the lines
agree, the corresponding character combination in the table has
zero $z$ coefficient and equals the required multiple of $c$
identically. It therefore also handles the central shifts of the
noncentral generator in every conjugate stabilizer. Shapiro and
Mackey now give
\begin{equation}\label{eq-selmer-line-vanishing}
 \operatorname{res}_{M_\ell}(\alpha)=0
 \qquad\text{for all four lines }\ell.
\end{equation}

\emph{The prime three.}
The number $1-\lambda=-152$ is a cube in $\Q_3$: the unit is
$1$ modulo nine. Explicitly, Hensel's lemma applies at $x=4$
to $x^3+152$, since $v_3(4^3+152)=3>2v_3(3\cdot4^2)=2$.
The relation
\[
 \delta(-P)/D^2=8/(1-\lambda)
\]
is therefore a local cube. The compositum obtained by adjoining cube roots of
$D$ and $\delta(-P)$ to $\Q(\zeta)$ has degree nine. It is
therefore the maximal abelian subextension of $L_0/\Q(\zeta)$.
Locally the 3-Sylow thus projects into a line in the $(a,b)$-plane.

To include the elements with $e=1$, choose a Sylow two subgroup
of the decomposition group and conjugate it to
$\langle\tau\rangle$. This is possible directly from
\eqref{eq-selmer-common-group-product}: every involution has
coordinates $(a,b,0,0,1)$ and is conjugate by a 3-element to
$\tau$. Multiplying an $e=1$ element by $\tau$ then puts it
in the local 3-Sylow without changing $(a,b)$. The entire
decomposition group is therefore contained in some $M_\ell$
up to conjugacy. Equation~\eqref{eq-selmer-line-vanishing}
shows that it cannot detect $\alpha$.

\emph{The primes seventeen and nineteen.}
The character $c$ factors through $F=\Q(\zeta_9)^+$.
Both primes are congruent to $\pm1$ modulo nine, so $F$ splits
completely there. The representative
\eqref{eq-selmer-obstruction-character} restricts to zero on
both decomposition groups.

\emph{All remaining finite places.}
Write $D=8D_0$ with $D_0=2907=9\cdot17\cdot19$. The
change $X=16U$, $Y=64V+32D_0$ gives
\[
 V^2+D_0V=U^3,\qquad\Delta=-27D_0^4.
\]
Thus $A$ has good reduction away from $3,17,19$, including at
$2$. At any such prime, the rational sections $-P+sT$ extend
to the abelian scheme by properness, and multiplication by
three is finite étale. Their division fibers, and hence the
common splitting field, are unramified. The decomposition
groups are cyclic, so the cyclic restriction argument applies.
The real decomposition group has order two and cannot detect $\alpha$. We have proved
$\langle\alpha\rangle\subset\Sha^2(\Q,X)$.

\emph{Exact order and arithmetic duality.}
The two-primary part of
\eqref{eq-selmer-global-lattice-cohomology} is detected by the
real involution $\tau$. It fixes three points in each fiber.
By Shapiro the sign contributes one on the three fixed points
of the middle fiber and zero on the six fixed points of the
outer fibers. The free orbits contribute nothing. This tuple
lies outside the orbit-sum image since zero on the first and
third blocks forces both coefficients to be zero. Thus the
restriction of the order-two class is nonzero.
Consequently $\Sha^2(\Q,X)=\langle\alpha\rangle\simeq\Z/3\Z$.
The perfect finite pairing
\[
 \Sha^1(\Q,\mathcal T_{\rm nr})\times\Sha^2(\Q,X)
 \longrightarrow\Q/\Z
\]
of Kottwitz \citep[I, p.~66 and II.4.6--7]{ser-Milne2006}
proves the assertion.
Hilbert 90 in \eqref{eq-selmer-rational-norm-criterion} gives
the promised rational pairs. Their nonmembership persists
in the three-primary completion by the rational-versus-completed
norm comparison in the proof of
Theorem~\ref{thm-selmer-affine-level-nine}. It therefore also
persists in the full multiplicative completion.
\end{proof}

\begin{remark}[The diagonal quotient]\leavevmode\clubpenalty=10000\relax\label{rem-selmer-quotient-lattice}\ignorespaces
If the source in \eqref{eq-selmer-norm-ratio-torus} is divided
by its diagonal $\Gm$, the kernel becomes
$\mathcal T_{\rm nr}/\Gm$ and has character lattice
$X_0=\ker(X\xrightarrow{\epsilon}\Z)$ of rank $24$.
The class \(\alpha\) in the proof maps under augmentation to
$\Cor_{H_0}^G(c/3)=9(c/3)=0$. It therefore lifts uniquely to
$H^2(G,X_0)$, since $H^1(G,\Z)=0$. The maps
$H^2(J,X_0)\to H^2(J,X)$ are injective for every subgroup \(J\),
so this lift is nonzero and remains locally trivial. The rank-$24$
presentation thus retains the same order-three obstruction.
The direct Hilbert-90 description of the pair of norm ratios
uses the rank-$25$ lattice \(X\) and the torus
$\mathcal T_{\rm nr}$. \end{remark}

The distinction between an abstract cyclic restriction calculation
and its restrictions to actual decomposition groups is also central
in \citet[Theorems~1.6 and 2.7]{ser-HoshiYamasaki2026}, for individual
norms with Heisenberg normal closure. Here the extra cyclic cubic
in the common splitting field produces the character class
\eqref{eq-selmer-obstruction-character}. Its explicit local
vanishing accounts for the simultaneous failure even though each
one-fiber norm principle holds.
\subsection{The tame boundary fields and their norm groups}
\label{subsec-selmer-tame-boundary}
\begin{proposition}[Boundary norms at a split tame prime]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-boundary-tame-norms}\ignorespaces
Let $p\ge5$, $p\equiv1\pmod3$, and put $k=\Q_p$.
Suppose $m=v_p(\lambda)>0$ and $3\nmid m$.
Let $L=k(\lambda^{1/3})$ and let $M/k$ be the unramified
cubic extension. For the pointed boundary algebras above,
\[
 K_0\otimes k\simeq k^3\times L^2,\qquad
 K_1\otimes k\simeq K_\infty\otimes k\simeq
 \begin{cases}
 L^3,&p\equiv1\pmod9,\\
 LM,&p\equiv4,7\pmod9.
 \end{cases}
\]
Thus the first norm group is $k^\times$. The other two are
$N_{L/k}L^\times$ in the first case and
\[
 N_{L/k}L^\times\cap\{a\in k^\times:v_p(a)\equiv0\pmod3\}
\]
in the second. In both cases their intersection with $\Z_p^\times$
consists exactly of units whose residue is a cube in $\F_p^\times$.
If $v_p(1-\lambda)>0$ and $3\nmid v_p(1-\lambda)$, interchange
$0$ and $1$ and use $L=k((1-\lambda)^{1/3})$.
If $v_p(\lambda)<0$ and $3\nmid v_p(\lambda)$, interchange
$0$ and $\infty$ and keep $L=k(\lambda^{1/3})$.
\end{proposition}
\sourcecredit{For this calculation see
\cite[Proposition~17.10, pp.~68--69]{murm-Selmer}.
The valuation condition applies also after interchanging the labels.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-064}\ignorespaces
Put $D=\lambda(\lambda-1)$ and choose $d^3=D$.
Since $1-\lambda\in1+p\Z_p$ is a cube and $-1$ is a cube,
$k(d)=L$, a totally ramified cyclic cubic extension.
The substitution $x=d^2X$, $y=DY$ identifies $A_D$ over $L$
with the good-reduction curve
\[
 E_0:Y^2=X^3+16.
\]
Its full three-torsion is rational over $k$: the nonzero
three-division coordinates have $X=0$ or $X^3=-64$, and
$\mu_3,\sqrt{-3}\subset k$.

Write $Q_i$ for the three points whose multiplication-by-three
fibers define $K_i$. The explicit point
$Q_0=(-4(\lambda-1),-4(\lambda-1)(\lambda-2))$ belongs to
$A_D^0(k)$. For $m=1,2$ this follows from its smooth reduction
on $y^2=x^3$; after removing a cube from $D$ when $m\ge3$,
the same point lies in the formal group. The additive identity
component and its formal subgroup are uniquely three-divisible,
because $p\ne3$. Hence $Q_0$ has a rational third over $k$.
Its nine preimages are therefore a translate of $A_D[3]$.
Inertia fixes three of these and has two orbits of length three,
giving $k^3\times L^2$.

On $E_0$, the reductions of $Q_1,Q_\infty$ are respectively
$-T_0,T_0$, where $T_0=(0,4)$. Multiplication by three is
étale on the good model. Consequently the splitting fields of
these fibers over $L$ are the unramified extensions needed to
divide $T_0$ by three in the residue field. Since all three-torsion
is rational, the Frobenius action on either nine-point fiber is
a translation of order one or three.

This order is explicit. The three preimages of $T_0$ under the
dual isogeny from $y^2=x^3-432$ are $(12\zeta^i,36)$,
$\zeta\in\mu_3$. For the first, its inverse under $\phi$
has $X=4z$, where
\[
 z^3-3z^2+1=0,\qquad
 Y=36z^3/(z^3-2).
\]
The denominator is nonzero on this cubic, and substitution
checks both curve and isogeny equations. Rotation supplies
the other two fibers. The cubic has discriminant $81$ and
splitting field $\Q(\zeta_9+\zeta_9^{-1})$; for example
$1-(\zeta_9+\zeta_9^{-1})$ is a root. It has a root modulo
$p$ precisely when $p\equiv\pm1\pmod9$. Under our hypothesis
this is $p\equiv1\pmod9$. Thus all preimages lie in $L$
in this case, and otherwise in $LM$, with none in $L$.

It remains to determine the orbits over $k$, not just their
splitting field. The $\psi$-Kummer values of $Q_1,Q_\infty$
are respectively $8\lambda$ and $-8\lambda^2(\lambda-1)$.
Any third of either point must therefore be defined over a
field containing $L$. In the first case the nine preimages
form three $L$-orbits. In the second, a proper intermediate
field of the degree-nine abelian extension $LM/k$ that contains
$L$ is $L$ itself, which contains no such point. Hence each
preimage has degree nine, and the algebra is the field $LM$.

For a totally ramified tame cyclic cubic, norms of principal
units are surjective and the induced norm on residue units
is cubing. Explicitly, write $\lambda=p^m w$ and choose
$r,s\in\Z$ with $mr+3s=1$. The uniformizer
$\tau=\lambda^{r/3}p^s$ has norm $p w^r$ from $L$ and
$(p w^r)^3$ from $LM$. Norm valuations from $LM$ are multiples
of three. Its residue-unit norm is the cube of the surjective
finite-field norm $\F_{p^3}^\times\to\F_p^\times$.
Every principal unit has a ninth root already in $k$, so
principal-unit norms are surjective as well. Hence its norm
group is exactly $\{p^{3t}v:\bar v\text{ is a cube}\}$,
which is the stated intersection. This proves every norm
assertion. The replacement $\lambda\mapsto
1-\lambda$ interchanges the first two boundary labels. For
$\mu=1/\lambda$, the scaling $(x,y)\mapsto(x/\lambda^2,y/\lambda^3)$
sends $P_\lambda$ to $P_\mu+T_\mu$ and $T_\lambda$ to $-T_\mu$.
It therefore interchanges the zeroth and infinite boundary labels,
proving the last case as well.
\end{proof}

These conditions concern the roots in the norm-ratio formula,
before their outer cubes are taken. They are additional local
conditions at bad primes. Passing the good-prime order tests
alone does not remove them; a compatible ordinary tower and
its full proper elliptic component must still be compared with
the exact image in Theorem~\ref{thm-selmer-affine-image}.
\subsection{A sufficient lifting theorem at parameter thirty}
\label{subsec-selmer-affine-thirty}

The global obstruction at parameter $153$ rules out a uniform
local criterion for simultaneous norm ratios. A useful sufficient
criterion nevertheless survives at a specific marked fiber.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-thirty-affine}\ignorespaces
At $\lambda=30$, with $D=870$, the full proper cohomology is
\[
 H^1_\cts(\Q,T_3A_D)=A_D(\Q)^{\wedge3}
  \simeq A_D(\Q_3)^{\wedge3}
  =\Z_3P_{30}\oplus\langle T\rangle.
\]
Suppose a pair in the full profinite multiplicative completion has
convergent expressions
\[
 A_0=30\prod_jq_j^{n_j},\qquad
 B_0=-29\prod_jr_j^{n_j},
\]
where $q_j,r_j$ are primes outside $\{2,3,5,29\}$,
$3\mid n_j$, and $v_3(n_j)\to\infty$. Assume that the reductions
of $(-116,3248)$ at each $q_j$, and of $(120,-3720)$ at each
$r_j$, have order prime to three. Then $(A_0,B_0)$ is the image
of a section of the geometrically abelian arithmetic fundamental
group of $Y$, with zero proper elliptic component.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-065}\ignorespaces
Proposition~\ref{prop-selmer-eleven-cubic-torsors} gives rank one
and finite three-primary Sha. Put $Q=(-116,3248)=P_{30}+T$.
Proposition~\ref{prop-selmer-absolute-cohomology} identifies the
unrestricted proper cohomology with the global completion.
The two Kummer values $\delta_\psi(Q)=-8\cdot29$ and
$\delta_\psi(-T)=870$ have independent local classes at three:
in the basis $(3,2)$ of $\Q_3^\times/\Q_3^{\times3}$ their
coordinates are $(0,1)$ and $(1,1)$. The local $\psi$-cokernel
therefore has order nine. The local group has exactly three
three-primary torsion points, by
Proposition~\ref{prop-selmer-cubic-local-completion}, and its
quotient by multiplication by three also has order nine.
Hence $3A_D(\Q_3)=\psi C_D(\Q_3)$, and the two displayed
classes generate modulo three. In particular $Q$ is primitive
at three modulo torsion. Successive lifting gives the stated basis.

The classes of $30$ and $-29$ are independent both globally and
in $\Q_3^\times/\Q_3^{\times3}$: the first has valuation one
at three, and the second is the noncube unit $7$ modulo nine.
For each single boundary field, the independent-character case
of Lemma~\ref{lem-selmer-one-fiber-lattice} also gives
$H^1(G,X)=0$: in the exact sequence
$0\to\Z\to\Z[G/H]\to X\to0$, this group is the kernel
of restriction $H^2(G,\Z)\to H^2(H,\Z)$, and the sign
characters identify both groups with $\Z/2$. The individual
Hasse norm principle has already been proved. At three the
same calculation applies since $[D]$ and $[\delta(-P+sT)]$
remain independent for each $s$.
Local torus duality identifies the dual of $H^1(\Q_3,X)$
with the norm cokernel; it is therefore zero. Thus each boundary
norm at three is onto. This argument uses the single-field
splitting action and makes no assertion about the common
simultaneous norm torus.

Consider $q=q_j$. The assumed order condition makes
$-P_{30}-T$ divisible by three over $\F_q$. The corresponding
boundary fiber has a rational residue point, and finite
étaleness lifts it to $\Q_q$. Thus $K_0$ has a degree-one
local factor at $q$, and its local norm is onto. At every other
good prime, $q$ is a unit and the unramified boundary algebra
has surjective norm on units. At $2,5,29$, raising units to the
ninth power is an automorphism, so a diagonal scalar ninth root
has norm $q$. At three we have just proved norm surjectivity;
at infinity the odd-degree algebra has a real factor. The
individual Hasse norm principle of
Proposition~\ref{prop-selmer-individual-norms} supplies
$z_j\in K_0^\times$ with $N_0z_j=q_j$. The identical argument
for $-P_{30}+T$, using its reduction order, supplies
$w_j\in K_1^\times$ with $N_1w_j=r_j$.

The products $\alpha_0=\prod_jz_j^{n_j/3}$ and
$\alpha_1=\prod_jw_j^{n_j/3}$ converge in the three-primary
completions: at each fixed exponent their late factors are
trivial. With $\alpha_\infty=1$, their cubed norm ratios are
exactly $A_0/30$ and $B_0/(-29)$. Theorem~\ref{thm-selmer-affine-image}
constructs the required three-primary class. At every other
coefficient prime its scalar construction is surjective. The
product of these continuous cocycles is a continuous cocycle
with values in the full Tate module of the generalized Jacobian.
The rational base point splits the arithmetic extension, so this
is a section of its geometrically abelian quotient. No further
nonabelian lifting assertion is involved.
\end{proof}
\subsection{An affine obstruction at parameter forty-three}
The good-prime support tests do not characterize the affine image
uniformly in the parameter. The example below retains ordinary local
points and every stated support test. Its obstruction appears in a
global cube root, which is unique even though a local cube root need
not be unique.

\begin{lemma}[The abelian part of the radical fields]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-radical-abelian-field}\ignorespaces
Suppose $24\mid h$ and
$c=43w^8$ or $c=-42w^8$, where $w$ is a positive integer
coprime to $2\cdot3\cdot7\cdot43$.
The maximal subfield of $\Q(\mu_h,c^{1/h})$ abelian over $\Q$ is
\[
                       \Q(\mu_h,\sqrt c).
\]
If $h\mid M$ and a class $v\in(\Z/M)^\times$ is one modulo $h$,
its simultaneous compatibility with complete splitting in the
radical field is determined by restriction to
$\Q(\mu_M)\cap\Q(\mu_h,\sqrt c)$.
When $168\cdot43\mid M$ and $v\equiv1\pmod{24}$, this is
\[
 (v/7)=1\quad(c=-42w^8),\qquad
 (v/43)=1\quad(c=43w^8).
\]
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-066}\ignorespaces
Put $K=\Q(\mu_h)$ and $L=K(c^{1/h})$.
No odd-prime root of $c$ lies in an abelian extension of $\Q$.
Indeed its real root generates a field of that prime degree,
by the valuation one at $43$ or $7$, and this field is not normal:
its other conjugate roots are nonreal. A subfield of an abelian
Galois extension is normal. Nor can a fourth root lie in an
abelian field. After removing the rational factor $w^2$ and,
in the negative case, a power of $\zeta_8$, it would contain
the nonnormal real field generated by $43^{1/4}$ or $42^{1/4}$.

Consequently $N=\operatorname{Gal}(L/K)$ is cyclic of order
$h$ if $c$ is not a square in $K$, and of order $h/2$ otherwise.
For example, any further reduction of the Kummer order in the
second case would give $c=z^{2e}\eta$ for a prime $e$ and a
root of unity $\eta\in\mu_{h/(2e)}$. Absorbing a $2e$-th root
of $\eta$ from $\mu_h$ would contradict the preceding odd-root
or fourth-root exclusion. The first case is identical with $e$
in place of $2e$.

Cyclotomic conjugation on $N$ gives
$[N,\operatorname{Gal}(L/\Q)]=N^2$: every multiplier is odd,
and complex conjugation supplies the factor two. If $|N|=h$,
the field fixed by $N^2$ is $K(\sqrt c)$ and is abelian over
$\Q$, so this is the full commutator subgroup. If $|N|=h/2$,
the field fixed by $N^2$ is $K(c^{1/4})$, which is not abelian.
Since $N/N^2$ has order two, the full commutator is then $N$.
Both cases give the claimed maximal abelian field.

Its intersection with a cyclotomic enlargement is therefore
precisely the quadratic compatibility stated above.
The characters of $\Q(\sqrt{-42})$ and $\Q(\sqrt{43})$ have
conductors $168$ and $172$. Quadratic reciprocity, with
$v\equiv1\pmod{24}$, gives
$\chi_{-42}(v)=(v/7)$ and $\chi_{43}(v)=(v/43)$.
\end{proof}

\begin{theorem}[Good support with no affine abelian lift]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-forty-three-obstruction}\ignorespaces
Let $\lambda=43$, $D=1806$, and let $Y$ be its pointed
Heisenberg cover. On $A_D$ put
\[
 P=(7224,614040),\qquad T=(0,7224),\qquad n_j=(j+4)!.
\]
There are pairwise distinct primes $q_j,r_j$ outside
$\{2,3,7,43\}$ for which
\[
 \mathcal A=43\prod_{j\ge0}q_j^{n_j},\qquad
 \mathcal B=-42\prod_{j\ge0}r_j^{n_j}
\]
converge in $\widehat{\Q^\times}$ and have the following
properties.
At every finite prime $p$ their localizations are the classes
of nonzero elements $x_p,y_p\in\Z_p$ satisfying $x_p+y_p=1$.
Neither global coordinate is the class of a rational number.
At every $q_j$ the reduction of $P+T$ has order prime to three;
at every $r_j$ the reduction of $P-T$ has order prime to three.
Nevertheless the three-primary pair is outside the image of
the geometrically abelian arithmetic fundamental group of $Y$,
including every possible proper elliptic component. \end{theorem} \sourcecredit{The inputs are \citet[Chapter VIII, Theorem 7.4, pp. 259--260]{ser-MilneCFT2020}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-067}\ignorespaces
\emph{The obstruction to be preserved.}
The exact matrices of Theorem~\ref{thm-selmer-main-descent} give
$s_\phi=0$, $s_\psi=2$ at $D=1806$.
The marked point is nontorsion, so
Corollary~\ref{cor-selmer-paired-rankone} gives rank one and zero
three-primary Sha on both curves. The full-basis calculation
of Theorem~\ref{thm-selmer-cubic-generation} gives the generator
$-P$, and thus also $P$. Proposition~\ref{prop-selmer-absolute-cohomology}
identifies unrestricted proper cohomology with the completion
$\Z_3P\oplus\langle T\rangle$.

The coordinate functions on $Y$ satisfy
$g_\lambda(u,v)=[3]+P$. The map $g_\lambda$ is the map of
\eqref{eq-selmer-diagonal-cover-map} after the normalized units
on the punctured elliptic curve are substituted. Its value at $P$
is $4P$. Rational substitution gives
\[
 u(P)=\frac{171865973}{556013135}\equiv1\pmod7,
 \qquad
 v(P)=\frac{103377032}{556013135}\equiv1\pmod{43}.
\]
The identities can be checked by the equation
$43u(P)^3-42v(P)^3=1$ and the two coordinates of
$g_{43}(u(P),v(P))=4P$.
Rational torsion contributes $u(T)=v(T)=1$.
At seven, $v_7(1-\lambda)=1$. Proposition~\ref{prop-selmer-boundary-tame-norms}
therefore identifies the local norm groups of $K_0$ and
$K_\infty$: both are the group for the compositum of a
ramified cubic and the unramified cubic. Their unit part
consists precisely of units with cube residue.

By Theorem~\ref{thm-selmer-affine-image}, every full image has
first coordinate
\begin{equation}\label{eq-selmer-forty-three-full-image}
 43\left(u(P)^a\frac{N_0\alpha_0}{N_\infty\alpha_\infty}\right)^3,
       \qquad a\in\Z_3.
\end{equation}
If the bracket is a seven-adic unit, its residue is a cube.
The same assertion holds in the completions because reduction
modulo cubes is a continuous finite character.
We construct the primes so that the global cube root
$S=\prod q_j^{n_j/3}$ is a seven-adic unit with residue four.
The group $(\Q^\times)^{\wedge3}$ has no three-torsion:
its valuation coordinates embed it in $\prod_p\Z_3$.
Thus this global cube root is unique, and
\eqref{eq-selmer-forty-three-full-image} will be impossible.

\emph{Simultaneous splitting and nonresidues.}
In every cyclotomic field $F$, the classes of $43$ and $-42$
are independent in $F^\times/F^{\times3}$. A noncube rational
number cannot become a cube in an abelian extension, since
its real cubic root field is nonnormal. The valuations at
$43$ and $7$ show that each nontrivial product of these two
classes is a rational noncube.
In the recursion below the coefficients always have the
respective cubic classes $43$ and $-42$.
The splitting field of an $h$-th root over a cyclotomic field
is cyclic there, and its unique cubic subextension is the
field generated by the cube root of that coefficient.
It is consequently disjoint from the cubic field of the
other coefficient. After the quadratic compatibility in
Lemma~\ref{lem-selmer-radical-abelian-field} is imposed, an automorphism
of the combined radical and cyclotomic fields therefore extends
with nontrivial action on that other cube root.
The Chebotarev density theorem
\citep[Chapter VIII, Theorem 7.4, pp. 259--260]{ser-MilneCFT2020}
gives infinitely many primes in the prescribed CRT
class, splitting the required radical field and making the
other coefficient a noncube. These conditions are invariant
under conjugacy. This verifies compatibility of the conditions;
they are not being treated as independent prime constraints.

\emph{The induction.}
Put $B(m)=(m+1)^4$ and
$H_j(p)=2v_p(n_{j+1})+j+3$. At stage $j$ retain positive
integers $u_j,v_j$ with disjoint support outside the four base
primes, and coefficients
\[
 a_j=43u_j^8,\qquad b_j=-42v_j^8,
\]
such that $a_jX^{n_j}+b_jY^{n_j}=1$ has a unit-coordinate
solution at every finite prime, and
\[
 v_p(a_j+b_j-1)\ge H_j(p)\qquad(p\le B(n_j)).
\]
In fact $u_j,v_j$ are cubes: each factor added to them has
exponent $n_i/8$, divisible by three. This proves the cubic
class assertion used above. Initially $a_0=43$, $b_0=-42$
and $(1,1)$ supplies every solution.

Write $n=n_j$, $m=n_{j+1}$. Let $\mathcal S$ contain every
prime at most $B(m)$ and every prime dividing $a_jb_j$.
Set $L_p=H_{j+1}(p)$ and $M=\prod_{p\in\mathcal S}p^{L_p}$.
Choose unit solutions $(\xi_p,\eta_p)$ of the old exponent-$n$
equation. At $p\mid m$ choose them congruent to $(1,1)$ modulo
$p^{v_p(m)}$. The old error bound allows this: fix the variable
whose coefficient is nonunit, if there is one, and apply Newton
to the variable with unit coefficient. The error valuation
exceeds twice the derivative valuation and also gives the
indicated stronger congruence.

Two choices must be specified. At seven in stage zero, take
$\eta_7=1$ and the Teichm\"uller unit $\xi_7$ of residue two
and order three. It satisfies $\xi_7^{24}=1$.
At seven in later stages set $\eta_7=1$ and solve by Newton
with $\xi_7\equiv1\pmod7$.
At $43$ always set $\xi_{43}=1$ and solve with
$\eta_{43}\equiv1\pmod{43}$. The coefficient of the Newton
variable is a unit. These requirements are compatible with
the stronger congruences above; seven does not divide the
initial next exponent $120$.

The CRT class $\xi_p\pmod{p^{L_p}}$ is one modulo $m$ and
is a square modulo seven. By the preceding compatibility
argument choose a prime $q_j$, larger than every prime of
$\mathcal S$ and than $n_{j+2}$, in this class, splitting
\[
                    \Q(\mu_n,b_j^{1/n}),
\]
and such that $43$ is a noncube modulo $q_j$.
There is a unit $z\in\Q_{q_j}$ satisfying
$b_jz^n=1-a_jq_j^n$, by simple Hensel lifting.
Next prescribe $r_j\equiv\eta_p\pmod{p^{L_p}}$ for
$p\in\mathcal S$ and $r_j\equiv z\pmod{q_j}$.
This CRT class is one modulo $m$ and a square modulo $43$.
Choose $r_j>q_j$ in this class, splitting
\[
              \Q(\mu_m,(a_jq_j^n)^{1/m}),
\]
and such that $-42$ is a noncube modulo $r_j$.
Set $a_{j+1}=a_jq_j^n$, $b_{j+1}=b_jr_j^n$.

At each old prime the new sum is one modulo $p^{L_p}$.
Newton gives the next unit-coordinate solution and error bound.
At $q_j$ the new equation holds at $(1,1)$ modulo $q_j$,
with unit $Y$ derivative. At $r_j$ the other coefficient is
an $m$-th power, so fixing $Y=1$ gives a simple unit solution.
For any remaining prime $p$, one has $p>B(m)$ and $p\nmid mab$.
For completeness, put $d=(m,p-1)$ and let $\mathcal X$ be the
$d$ characters trivial on the $m$-th powers, extending every
character by zero at zero. The exact solution count is
\[
 \sum_{\chi,\eta\in\mathcal X}
       \chi(a^{-1})\eta(b^{-1})J(\chi,\eta).
\]
The trivial pair contributes $p-2$. There are $2(d-1)$ pairs
with exactly one trivial character and $d-1$ nontrivial pairs
whose product is trivial; their Jacobi sums have absolute value
one. For the other $(d-1)(d-2)$ pairs, the identity
$J(\chi,\eta)=g(\chi)g(\eta)/g(\chi\eta)$ and character
orthogonality $|g(\chi)|^2=p$ give absolute value $\sqrt p$.
The count is therefore at least
\[
       p-2-3(d-1)-(d-1)(d-2)\sqrt p>0
\]
nonzero solutions of $aX^m+bY^m=1$ over $\F_p$.
A unit derivative lifts one to $\Q_p$.
This completes the induction. All finite conditions are
decidable; choosing the least eligible primes gives a
terminating recursion at every stage.

\emph{Limits and the support tests.}
The factorial exponents eventually annihilate every fixed
finite multiplicative quotient, so both global products
converge. At a fixed finite prime, valuations stabilize and
the unit factors converge in $\Z_p^\times$. The error bounds
tend to infinity. The resulting nonzero elements of $\Z_p$
therefore sum to one, and represent the local completed
classes. Both global coordinates have infinite valuation
support, so neither comes from $\Q^\times$.
At the real place the signs are represented by $(43,-42)$.

Every new prime is one modulo three and has good reduction.
At $q_j$, the number $-42$ is a cube and $43$ is a noncube;
at $r_j$ the roles are reversed. Thus $D=43\cdot42$ is
a noncube in either residue field. The other nonzero
three-division coordinates would satisfy $x^3=-64D^2$,
so $A_D(\F_p)[3]=\langle T\rangle$ and its three-primary
subgroup is cyclic. The automorphism
$(x,y)\mapsto(\zeta_3x,y)$ satisfies $\rho^2+\rho+1=0$.
A cyclic group of order divisible by nine cannot admit such
an automorphism, since $X^2+X+1$ has no root modulo nine.
Hence the full three-primary subgroup has order three.

The dual isogeny has rational kernel of order three over this
finite field, and its image is the prime-to-three subgroup.
Its Kummer function $y-4D$ takes values
$-8(\lambda-1)$ at $P+T$ and $-8\lambda^2$ at $P-T$.
Their classes are cubes at $q_j$ and $r_j$, respectively,
proving the full order conditions.

Finally $q_0\equiv2\pmod7$ and $q_j\equiv1\pmod7$ for
$j\ge1$. Thus the global cube root has
\[
                      S\equiv2^{24/3}=4\pmod7,
\]
which is not a cube residue. Its uniqueness contradicts
\eqref{eq-selmer-forty-three-full-image}, for every proper component.
The three-primary obstruction also excludes any full profinite
affine abelian lift.
\end{proof}

The obstruction concerns the global cube root: the original
first coefficient has $q_0^{24}\equiv1\pmod7$ and satisfies
the ordinary local Fermat conditions. This example disproves
a uniform implication from the good-prime support tests alone.
The sufficient norm conditions at parameter thirty, proved in
Theorem~\ref{thm-selmer-thirty-affine}, therefore have real arithmetic
content beyond good-prime support.
\subsection{A finite set of norm conditions for factorial supports}
\label{subsec-selmer-finite-head-norms}

The individual norm theorem reduces an infinite factorial product to
two rational norm conditions. This gives a sufficient lifting theorem
without replacing the simultaneous norm obstruction by separate local
conditions in general.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-finite-head-affine}\ignorespaces
Let $\lambda\in\Q\setminus\{0,1\}$ and write $\lambda=a/b$ in lowest terms, and let $S$ contain the primes
dividing $6ab(a-b)$. Choose pairwise distinct support primes $q_j,r_j$
outside $S$ such that
$\mathcal D_0(\F_{q_j})\ne\varnothing$ and
$\mathcal D_1(\F_{r_j})\ne\varnothing$.
Put $n_j=(j+4)!$ and form
\[
 \mathcal A=\lambda\prod_{j\ge0}q_j^{n_j},\qquad
 \mathcal B=(1-\lambda)\prod_{j\ge0}r_j^{n_j}
 \quad\hbox{in }\widehat{\Q^\times}.
\]
If $q_1/q_0$ is a norm from $K_0\otimes\Q_p$ and $r_1/r_0$
is a norm from $K_1\otimes\Q_p$ for every $p\in S$, then this
pair has a full profinite affine abelian lift with zero proper elliptic
component. Sufficient conditions for these local norms are
\[
 \begin{aligned}
 q_1&\equiv q_0\pmod9,&r_1&\equiv r_0\pmod9,\\
 q_1&\equiv q_0\pmod p,&r_1&\equiv r_0\pmod p
       \qquad(p\in S,\ p\ne3).
 \end{aligned}
\]
The assertion concerns support sequences with the stated properties;
it makes no additional assertion about simultaneous prime-selection
conditions imposed on such a sequence.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-068}\ignorespaces
Set $c_0=q_0^8q_1^{40}$ and $c_1=r_0^8r_1^{40}$.
The quotient $c_0/(q_1/q_0)=q_0^9q_1^{39}$ is a cube, as is
$c_1/(r_1/r_0)$. Proposition~\ref{prop-selmer-individual-norms}
therefore gives their local norm conditions at $S$.
The boundary algebras are unramified outside $S$, since the curve,
the marked points and the finite étale multiplication-by-three map
extend over $\Z[S^{-1}]$. At either support prime of $c_0$ the
boundary-point condition lifts to a degree-one factor of $K_0$ over
the local field, so its norm is surjective. At other primes outside
$S$, $c_0$ is a unit and norms on the units of an unramified extension
are surjective. The same reasoning applies to $c_1$. At the real
place each odd-dimensional étale algebra has a real factor.
The individual Hasse norm principle in
Proposition~\ref{prop-selmer-individual-norms} now gives global
preimages of $c_0$ and $c_1$.

For $j\ge2$, choose a global norm preimage of $q_j^3$ in $K_0$.
Raise it to $n_j/9$. Its norm is $q_j^{n_j/3}$, and these elements
form a convergent product in the three-power completion because
$v_3(n_j/9)\longrightarrow\infty$. The analogous choices in $K_1$
give the other tail. Multiplying by the two head preimages constructs
the norm ratios in \eqref{eq-selmer-zero-proper-image}, with infinity
preimage equal to one. For coefficient primes other than three,
Theorem~\ref{thm-selmer-affine-image} is surjective with zero proper
component. The product of the resulting continuous cocycles has
values in the full Tate module of the generalized Jacobian, and the
rational base point turns it into a section of the geometrically
abelian quotient.

Finally, $1+9\Z_3$ consists of cubes in $\Q_3$. For $p\ne3$,
Hensel's lemma makes every unit congruent to one modulo $p$ a cube;
at two this includes every odd unit. The displayed congruences thus
give the required local norms by the same cube-norm theorem.
\end{proof}

\subsection{A local point forces the norms at parameter sixty-four}
\label{subsec-selmer-sixty-four-lift}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-sixty-four-affine}\ignorespaces
Take $\lambda=64$ and support primes outside $\{2,3,7\}$ satisfying
the two boundary-point conditions of
Theorem~\ref{thm-selmer-finite-head-affine}. Put
\[
 \mathcal A=64\prod_{j\ge0}q_j^{(j+4)!},\qquad
 \mathcal B=-63\prod_{j\ge0}r_j^{(j+4)!}.
\]
If their localizations in the full power completions of
$\Q_3^\times$ are $(x,1-x)$ for one $x\ne0,1$, then the pair
has a full profinite affine abelian lift with zero proper component.
The local hypothesis includes the order-two unit character.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-069}\ignorespaces
Here $D=4032$, and the boundary targets for $K_0,K_1$ have abscissae
$-252,256$. On $y^2=x^3+B$, the triplication formula gives the
division-fiber polynomial
\begin{equation}\label{eq-selmer-division-fiber-polynomial}
 F_r(X)=X^9-96BX^6+48B^2X^3+64B^3
                  -9rX^2(X^3+4B)^2.
\end{equation}
For a specified image point there is a unique ordinate over each
root: negation would give the opposite image, which is different.
Factorization for $B=260112384$ gives the following coordinate
algebras after a change of primitive element:
\[
 K_0=\Q[w]/(w^9-6w^6-51w^3-8),\qquad
 K_1=\Q[z]/(z^3-21z-35)\times\Q[v]/(v^6-15v^3+63).
\]
The local decompositions, written as $(e,f)$, are
\[
\begin{array}{c|ccc}
 &2&3&7\\\hline
 K_0&3(1,1),\ 3(1,2)&(9,1)&(3,3)\\
 \deg3\text{ factor of }K_1&(1,3)&(3,1)&(3,1)\\
 \deg6\text{ factor of }K_1&(1,6)&(6,1)&3(1,1),\ (3,1).
\end{array}
\]
For a direct check, substitute for $X$ in $F_{-252}$ and $F_{256}$
respectively the first and the last two expressions below:
\[
\begin{gathered}
 -165w^8-5w^7+27w^6+1017w^5+41w^4-87w^3+8328w^2+568w-1320,\\
 384z^2-1344z-4032,\qquad -64v^4+320v^3+192v^2-2688.
\end{gathered}
\]
The minimal polynomials have degrees $9,3,6$. Factoring the primes
in integral bases gives the table.

The norm groups require more than the degrees. In $K_0$ the elements
\[
 R=\frac{-w^8+6w^5+55w^2}{4},\qquad
 \theta=\frac{-w^6+7w^3+32}{6}
\]
satisfy $R^3=63$ and $\theta^3-21\theta-28=0$ by reduction modulo
the degree-nine polynomial. The cubic field $L=\Q(\theta)$ is cyclic:
the polynomial discriminant is $126^2$, its integral discriminant is
$63^2$, and it is irreducible. The nonnormal
pure cubic and this cyclic cubic are disjoint, so
$K_0=\Q(R)L$ and its normal closure has group $S_3\times C_3$.

At three, $\Q_3(R,\sqrt{-3})$ has group $S_3$. The transitive
degree-nine orbit forces the full decomposition group of order
eighteen, with a stabilizer of order two. The character restriction
calculation of Lemma~\ref{lem-selmer-one-fiber-lattice} says that the
dual norm cokernel is exactly the central cubic character. Consequently
the norm group of $K_0$ at three is the norm group of $L$ there.
At seven, $\sqrt{-3}$ is already present and the local degree nine
forces group $C_3^2$. Its norm quotient has exponent three and order
nine. It is therefore the full quotient by local cubes. At two a
rational factor makes the norm surjective.

For $K_1$, one can see the same splitting group directly. Its sextic
root satisfies
\[
 (2v^3-15)/3=\sqrt{-3},\qquad
 z=Rv/3+21/(Rv),\qquad z^3-21z-35=0.
\]
The splitting field $\Q(v,R)$ has degree eighteen. Indeed, if $R$
belonged to $\Q(v)$, that sextic field would contain both the
nonnormal pure cubic and the distinct cyclic cubic $\Q(z)$, whose
compositum has degree nine. This is impossible. Since $\Q(v)$
contains $\zeta_3$, adjoining $R$ therefore has degree three.
The stabilizers of the cubic and sextic factors have orders six and
three. The order-three stabilizer fixing $v$ acts by $R\mapsto\zeta R$
and detects the central cubic character. At three the decomposition
group cannot have order six: a subgroup mapping isomorphically to
$S_3$ in $S_3\times C_3$ is the graph of a homomorphism
$S_3\to C_3$, hence fixes the cubic factor pointwise, contrary to
its local degree three. The group is thus the whole group, and
restriction to the two stabilizers detects both its quadratic and
cubic characters. The local norm quotient is zero. At seven a
rational factor gives the same conclusion, while at two the norm
is surjective on units.

Now let $U,V\in1+3\Z_3$ be the convergent local products with
exponents $(j+4)!/3$. These exponents are even. The full local-point
hypothesis therefore gives the equality of elements
\[
 64U^3-63V^3=1,\qquad 64(U^3-1)=63(V^3-1).
\]
If $V\ne1$, the difference-of-cubes valuation implies
$v_3(U-1)=2+v_3(V-1)\ge3$; if $V=1$, then $U=1$.
Hence $U\equiv1\pmod{27}$, so $U$ is a cube in $\Q_3$.
In particular the local cubic character of $L$ at three vanishes
on $U$.

Put $c_0=q_0^8q_1^{40}$ and $c_1=r_0^8r_1^{40}$ as before.
The quotient $U/c_0$ is a local cube. Thus the character of $L$
at three also vanishes on $c_0$. At each support prime of $c_0$,
the rational factor in $K_0$ forces complete splitting in $L$.
At other primes outside $\{3,7\}$ its character is unramified and
$c_0$ is a unit; its real character is zero. Global reciprocity
therefore forces its character at seven to vanish. Because $L$ is
totally ramified cubic there, this says that the unit $c_0$ has
cube residue. It is consequently a $K_0$ norm at seven as well.
All its other local norm conditions have already been checked.
For $c_1$, norm surjectivity at three and seven, the unit condition
at two, the degree-one factors at its support, and unramified unit
norms elsewhere give every local condition. The individual Hasse
principles make both heads global norms. The cube-norm tails and
the construction in Theorem~\ref{thm-selmer-finite-head-affine}
complete the lift.
\end{proof}

\begin{example}\leavevmode\clubpenalty=10000\relax\label{ex-selmer-sixty-four-support-norm}\ignorespaces
A good support prime need not itself be an individual boundary norm.
At $\lambda=64$, the point $-P-T=(-252,-15624)$ has order $487$
modulo $q=4441$, while $\#A_D(\F_q)=4383=9\cdot487$ and
$q\equiv1\pmod{120}$. Thus its compact support test holds.
But $q\equiv3\pmod7$ and $q^8\equiv2\pmod7$, both noncube
residues. The degree-nine boundary field contains the cyclic cubic
$L$ above, whose norm units at seven have cube residue. Neither
$q$ nor $q^8$ is therefore a local norm from $K_0$ there.
The point count is obtained by summing the quadratic character of
$x^3+260112384$ modulo $4441$; rational group addition verifies
$[487](-P-T)=O$, and $487$ is prime. This example concerns an
individual support factor; the simultaneous image remains the one
in Theorem~\ref{thm-selmer-affine-image}.
\end{example}
\subsection{Failure above every proper class at parameter seven}
\label{subsec-selmer-seven-obstruction}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-seven-obstruction}\ignorespaces
Set $\lambda=7$ and $n_j=(j+4)!$. There are pairwise distinct primes
$q_j,r_j$ outside $\{2,3,7\}$ for which
\[
 \mathcal A=7\prod_{j\ge0}q_j^{n_j},\qquad
 \mathcal B=-6\prod_{j\ge0}r_j^{n_j}
\]
have ordinary local representatives $(x_p,1-x_p)$, with $x_p\ne0,1$,
in the full power completions at every place. Their infinite supports
exclude rational representatives. At each $q_j$ the reduction of
$-P-T$ has order prime to three, and at each $r_j$ that of $-P+T$
has order prime to three. Nevertheless there is no affine abelian lift
through the pointed cover, above any proper elliptic class. The
three-primary lifting problem already fails. One can impose
\[
 r_0\equiv2\pmod7,\qquad r_j\equiv1\pmod7\quad(j\ge1).
\]
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-070}\ignorespaces
Here $D=42$,
\[
 A_D:y^2=x^3+28224,\qquad P=(168,2184),\qquad T=(0,168).
\]
The exact descent matrices give $s_\phi=0,s_\psi=2$.
The nontorsion marked point and
Corollary~\ref{cor-selmer-paired-rankone} give rank one and zero
three-primary Sha on both curves. The two Kummer values $[42]$ on
$-T$ and $[2016]$ on $P$ have independent valuation columns
$(1,1)$ and $(2,1)$ at $2,7$. Since $C_D(\Q)=\phi A_D(\Q)$,
the kernel of this Kummer map is $3A_D(\Q)$. Thus $P,-T$ generate
$A_D(\Q)/3A_D(\Q)$, and the full proper cohomology is
$\Z_3P\oplus\langle T\rangle$ by
Proposition~\ref{prop-selmer-absolute-cohomology}.

For the normalized boundary functions, direct group addition gives
\[
 u(P)=\frac{26345}{51311},\qquad
 v(P)=-\frac{10576}{51311},\qquad u(T)=v(T)=1.
\]
Indeed $7u(P)^3-6v(P)^3=1$, and
$(y([4]P)+168)/336=7u(P)^3$, which identifies the values in
\eqref{eq-selmer-boundary-cubes}. In particular $v(P)\equiv1\pmod7$,
so it is a local cube.

The boundary targets for $K_1,K_\infty$ have abscissae $28,168$.
For either value, the Newton polygon of
\eqref{eq-selmer-division-fiber-polynomial} at seven has one edge
of slope $-2/3$. Its residual polynomial, in $W=X^3/49$, is
\[
 W^3+4W^2+3W+1.
\]
Its values on $\F_7$ are $1,2,3,3,1,3,1$, so it is irreducible.
A root therefore has ramification index at least three and residue
degree at least three. Degree nine forces equality in both, proving
that each boundary algebra is a field over $\Q_7$ with $(e,f)=(3,3)$.
Its norm valuations are multiples of three; the residue of the norm
of a unit is a cube. Conversely every local cube is a boundary norm
by Proposition~\ref{prop-selmer-individual-norms}. Dividing a norm
of valuation $3k$ by the cube $7^{3k}$, and then using Hensel's
lemma on units, proves
\begin{equation}\label{eq-selmer-seven-boundary-norms}
 N(K_1\otimes\Q_7)^\times
 =N(K_\infty\otimes\Q_7)^\times=\Q_7^{\times3}.
\end{equation}
The same equality holds for their images in the three-power completion.

It follows from \eqref{eq-selmer-full-affine-image} that the global
cube root of the second coordinate divided by $-6$, if a lift exists,
has cube residue at seven: the rational proper generator contributes
$v(P)^a$, a local cube, and both norm groups in its quotient are
the groups in \eqref{eq-selmer-seven-boundary-norms}.
On the other hand, the prescribed support residues give
\[
 C=\prod_jr_j^{n_j/3}\equiv2^8=4\pmod7.
\]
This is a noncube residue. The global three-power completion of
$\Q^\times$ is torsion-free, since its valuation coordinates embed
it in $\prod_p\Z_3$. Its cube root $C$ is consequently unique.
Thus the contradiction applies to every proper class, even though a
local element may have more than one cube root.

We construct the primes, including their simultaneous field conditions.
For $24\mid h$ and $c=7w^8$ or $-6w^8$, with $w$ prime to $42$,
the maximal abelian subfield of $\Q(\mu_h,c^{1/h})$ is
$\Q(\mu_h,\sqrt c)$. Here is the verification needed to use the
prime recursion from Theorem~\ref{thm-selmer-forty-three-obstruction}.
Valuation one at seven or two rules out an odd-prime root of $c$ in
an abelian field: its real root field has that prime degree and is
nonnormal. Removing the rational square and a root of unity from a
fourth root would similarly give the nonnormal field of $7^{1/4}$
or $6^{1/4}$. The cyclic Kummer group therefore has order $h$ or
$h/2$, according as the square root is absent or present. Its
commutator with cyclotomic conjugation is the subgroup of squares.
If its order is $h$, the fixed field is the displayed abelian field.
If its order is $h/2$, the potential extra fixed field contains a
fourth root and is nonabelian, so the full commutator is the entire
Kummer group. This proves the assertion, including the intersections
with larger cyclotomic fields.

The classes of $7$ and $6$ are independent modulo cubes in every
cyclotomic field. Their rational valuations give independence over
$\Q$, and a nonnormal pure cubic cannot lie in an abelian extension.
When $w$ is a cube, the unique cubic subfield of the radical extension
is therefore disjoint from the cubic root field of the other
coefficient. Chebotarev supplies a prime satisfying both the
cyclotomic residue class and splitting in the required radical field,
with the other coefficient a noncube. The only quadratic
compatibilities are those for $\sqrt{-6}$ and $\sqrt7$.
The first is contained in $\Q(\mu_{24})$; for a residue one modulo
four the second is exactly the condition of being a square modulo seven.

For completeness, the induction uses the same explicit bounds
$B(m)=(m+1)^4$ and $H_j(p)=2v_p(n_{j+1})+j+3$ as in
Theorem~\ref{thm-selmer-forty-three-obstruction}. Replace its
coefficients by
\[
 a_j=7\prod_{i<j}q_i^{n_i},\qquad
 b_j=-6\prod_{i<j}r_i^{n_i}.
\]
At stage $j$, with $n=n_j,m=n_{j+1}$, let $\mathcal S$ include
all coefficient primes and all primes at most $B(m)$. Choose local
unit solutions $(\xi_p,\eta_p)$ of $a_jX^n+b_jY^n=1$, using
principal coordinates to precision $v_p(m)$ at primes dividing $m$.
The maintained error bound and the same strict Hensel inequality
give these choices. Put $L_p=H_{j+1}(p)$.
Choose $q_j$ congruent to $\xi_p$ modulo $p^{L_p}$, splitting
in $\Q(\mu_n,b_j^{1/n})$, with $7$ a noncube modulo $q_j$.
Its cyclotomic class is one modulo $m$, so the quadratic
compatibility for $\sqrt{-6}$ holds. At $q_j$ solve
$b_jz^n=1-a_jq_j^n$ in units.
Choose $r_j$ congruent to $\eta_p$ modulo $p^{L_p}$ and to $z$
modulo $q_j$, splitting in
$\Q(\mu_m,(a_jq_j^n)^{1/m})$, with $6$ a noncube modulo $r_j$.
The seven-adic choices below ensure its quadratic compatibility.
Primes larger than the finite excluded set and than $n_{j+2}$
exist by the preceding field calculation and Chebotarev.

At old primes the error has valuation at least $L_p$; at the two
new support primes the specified residue gives a simple unit root.
Every other prime exceeds $(m+1)^4$. The multiplicative-character
count in the cited induction gives at least
\[
 p-2-3(e-1)-(e-1)(e-2)\sqrt p>0,
 \qquad e=(m,p-1),
\]
unit-coordinate solutions, which lift. Thus the same induction
checks every finite prime with these new coefficients.

Initially at seven choose $(\xi_7,\eta_7)=(1,\omega)$, where
$\omega^2+\omega+1=0$ and $\omega\equiv2\pmod7$.
It solves $7X^{24}-6Y^{24}=1$. At the next stage choose
$\eta_7=1$ and solve for a principal $\xi_7$: the error has
valuation at least four, while the derivative in $X$ has valuation
one. At later stages use principal coordinates at seven. Hence
$r_0\equiv2\pmod7$ and all other $r_j\equiv1\pmod7$.
Both residues are squares, exactly as the quadratic compatibility
requires. The factorial products converge in all power completions;
at each finite prime their fixed valuations and convergent unit parts
give nonzero local numbers whose sum is one. At infinity the signs
are represented by $(7,-6)$. Infinite support excludes rational
coordinates.

Finally, the support primes are one modulo three. At $q_j$, $6$
is a cube and $7$ a noncube; at $r_j$ the reverse holds. Thus
$D=42$ is a noncube at either kind of support prime. The
three-division polynomial gives exactly the rational torsion
$\langle T\rangle$. The three-primary finite group is cyclic and
admits the CM rotation satisfying $1+\rho+\rho^2=0$.
It cannot contain an element of order nine, since
$Z^2+Z+1$ has no root modulo nine. Its order is therefore three.
The dual-isogeny character $y-168$ has values $-288$ on $-P-T$
and $56$ on $-P+T$; these are cubes at the respective support
primes. The dual image is the prime-to-three subgroup, so both
target orders are prime to three. This proves all support tests
and completes the construction.
\end{proof}

The finite arithmetic in the last two subsections is implemented by
a program.
It reconstructs the division fibers from the triplication formula,
checks the changes of primitive element and every local degree,
and independently counts the finite group in
Example~\ref{ex-selmer-sixty-four-support-norm}. A noncube head
residue and the false individual-support norm provide negative
controls. The prime recursion is a proof of existence and termination;
it does not assert a numerical enumeration of its large support primes.
\section{Cyclic covers, marked points and the Heisenberg quotient}
\label{sec-selmer-supporting-covers}

We record the covering identifications needed to interpret the descent
classes and the affine image.  The rational torsion exceptions below
also occur in the marked-Jacobian calculation of
\citet[Proposition~8.1, p.~26]{ser-EIB05}.
The proofs here fix the isogeny and base-point conventions of this paper.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-CM-rational-torsion-bound}\ignorespaces
For $b\in\Q^\times$, the rational torsion group of
$y^2=x^3+b$ has order dividing six.  The rational torsion
group of $y^2=x^3+bx$ has order dividing four. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~4 and Table~4, pp.~5--6]{ser-GonzalezJimenez2021}.} %
This is a weaker consequence of
\citet[Proposition~4 and Table~4, pp.~5--6]{ser-GonzalezJimenez2021},
which gives the full rational torsion group of each cubic and quartic
CM twist. The source credits the cubic classification to Fueter and the
quartic classification to Olson; its own proof is the open proof used here.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-071}\ignorespaces
At a good prime $q\equiv2\pmod3$, cubing permutes $\F_q$,
so the first curve has exactly $q+1$ points over $\F_q$.
At a good prime $q\equiv3\pmod4$, the summands in the
quadratic-character sum for the second curve cancel under
$x\mapsto-x$, again giving $q+1$ points.
Rational torsion of order prime to $q$ injects under good reduction:
the reduction kernel is a formal group whose multiplication by an
integer prime to $q$ has an invertible linear coefficient.

For the first curve, a torsion prime $\ell\ge5$ is excluded by
choosing a good prime $q\equiv5\pmod{36}$ and $q\equiv1\pmod\ell$;
Dirichlet's theorem supplies infinitely many such primes.
Then $\ell\nmid q+1$.  A good prime $q\equiv5\pmod{36}$ also
has $v_2(q+1)=v_3(q+1)=1$, proving the bound six.
For the second curve, use $q\equiv3\pmod8$ and, to exclude
any odd prime $\ell$, also $q\equiv1\pmod\ell$.
The Chinese remainder classes are coprime to their moduli,
and finitely many bad primes can be avoided.  This proves the
exponent bound four.  Each reduction can be chosen away from the order
of the particular torsion point under consideration.

On the first curve, $x^3+b$ has at most one rational root,
and full rational three-torsion would contradict the Weil
pairing, since $\mu_3\not\subset\Q$.  Thus the exponent
bound six is also the asserted group-order bound.
For the second curve only the case of full rational two-torsion
needs attention.  Then $b=-r^2$ for $r\in\Q^\times$.
A rational half of $(0,0)$ would require $x^2=-r^2$ by
the duplication formula.  A rational half of $(\pm r,0)$,
on writing $x=rt$, would require respectively
$(t^2-2t-1)^2=0$ or $(t^2+2t-1)^2=0$.
None is possible over $\Q$.  Hence the full-two-torsion
case has no point of order four and has group order four.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-rational-marked-torsion}\ignorespaces
Let $\lambda\in\Q\setminus\{0,1\}$ and $D=\lambda(\lambda-1)$.
The point $P_\lambda$ on $A_D$ is nontorsion precisely when
$\lambda\notin\{-1,1/2,2\}$.  Its orders at $-1,1/2,2$
are respectively six, two and six.  Its image $\phi(P_\lambda)$
has order two at all three exceptional parameters and is
nontorsion elsewhere.  The quartic marked point
$(\lambda,\lambda)$ on $y^2=x^3-Dx$ is nontorsion precisely
when $\lambda\ne1/2$; its order at $1/2$ is four.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-072}\ignorespaces
The three-division polynomial of $A_D$ is
$3x(x^3+64D^2)$.  A rational point above a nonzero root
would have $y^2=-48D^2<0$.  Thus its rational three-torsion
is exactly $\langle(0,4D)\rangle$.  The abscissa $4D$ of
$P_\lambda$ is nonzero, so it is not of order three.
It has order two exactly when $2\lambda-1=0$.
Away from that parameter, duplication gives
\[
 x(2P_\lambda)=\frac{4D(D-2)}{4D+1}.
\]
By the lemma the only remaining torsion possibility is order
six, which requires and is implied by $x(2P_\lambda)=0$.
This is $D=2$, or $\lambda=-1,2$.
The degree-three isogeny preserves the order-two component
and kills the order-three component at these points.
An isogeny cannot send a nontorsion point to torsion.

For the quartic marked point, the ordinate is nonzero and
duplication has coordinates
\[
 x(2R_\lambda)=(\lambda-1/2)^2,\qquad
 y(2R_\lambda)=-\frac{(2\lambda-1)(4\lambda^2-4\lambda-1)}8.
\]
The quadratic factor has no rational root.  The lemma therefore
leaves torsion only at $\lambda=1/2$, where the double is
$(0,0)$ and the point has order four.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cyclic-cover-equations}\ignorespaces
Over a number field $K$, the smooth projective models of
$Dr^3=z(z-1)$ and $Dr^4=z(z-1)$, for $D\ne0$, are respectively
$A_D$ and $E_D:y^2=x^3-Dx$.  On dense open sets the maps are
\[
 X=4Dr,\quad Y=4D(2z-1),
 \qquad
 x=z/r^2,\quad y=z/r^3,
 \quad z=\frac{x^2}{x^2-D},\quad r=\frac{x}{y}.
\]
Their maps to the $z$-line have ramification indices
$(3,3,3)$ and $(4,4,2)$ over $0,1,\infty$.
If $D=\lambda(\lambda-1)$, the point $(z,r)=(\lambda,1)$
maps to the marked point in each family.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-073}\ignorespaces
Substitution gives both Weierstrass equations and the inverse
maps.  The orders of $z(z-1)$ at $0,1,\infty$ are $1,1,-2$.
In an $n$th-root cover, the ramification index at an order
$m$ is $n/\gcd(n,m)$, as follows by taking a local uniformizer
and extracting the unit after passing to an algebraic closure.
This gives the stated indices.  Riemann--Hurwitz gives genus
one in both cases, and the displayed rational maps therefore
identify their smooth projective models.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-general-quartic-cover}\ignorespaces
Let $a,b\in K^\times$.  The smooth weighted quartic
\[
 \mathcal Q_{a,b}:\quad N^2=aU^4+bV^4
\]
is a degree-two covering of $E:y^2=x^3+abx$, by
\[
 x=\frac{aU^2}{V^2},\qquad y=\frac{aUN}{V^3}.
\]
Its Jacobian is $E':Y^2=X^3-4abX$, and its covering class
for the dual two-isogeny $E'\to E$ is $a\in K^\times/K^{\times2}$.
The map from $aU^4+bV^4=W^4$ is $N=W^2$.
Consequently a rational point on $\mathcal Q_{a,b}$ lifts
to this plane quartic exactly when its $N$-coordinate is a square,
in weighted projective coordinates.  For $a=\lambda$ and
$b=1-\lambda$, $(1:1:1)$ maps to $(\lambda,\lambda)$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-074}\ignorespaces
The identity $y^2-x^3-abx=0$ follows on substituting the
quartic equation.  Generically $x/a=(U/V)^2$ has two roots,
so the map has degree two.  The polynomial $as^4+b$ has
four distinct roots over $\overline K$, and the smooth
double cover of the $s$-line consequently has genus one.

Put $c=ab$.  The quartic $n^2=s^4+c$ is birational to $E'$ by
\[
 X=2(n+s^2),\qquad Y=4s(n+s^2),\qquad
 s=\frac{Y}{2X},\quad n=\frac{X^2+4c}{4X}.
\]
The map to $E$ is then
\[
 \beta(X,Y)=
 \left(\frac{X^2-4c}{4X},
       \frac{Y(X^2+4c)}{8X^2}\right),
\]
the degree-two isogeny with kernel $\{O,(0,0)\}$.
Over $K(\sqrt a)$ the substitution
$s=\sqrt a\,U/V$, $n=\sqrt a\,N/V^2$
identifies $\mathcal Q_{a,b}$ with this quartic.
Changing the sign of $\sqrt a$ induces
$(s,n)\mapsto(-s,-n)$, the nontrivial deck translation of
$\beta$.  Translation acts trivially on the Jacobian;
thus the Jacobian descends as $E'$, and the covering cocycle
is exactly the square class of $a$.
Equivalently, $\beta^*x=(Y/2X)^2$ and the covering adjoins
$\sqrt{x/a}$.  Weighted rescaling multiplies $N$ by a square,
so the final square condition is well-defined.
\end{proof}

For an application with $a=\lambda=1/3$ and $b=2/3$, see
Example~\ref{ex-fermat-twist}. Applying the construction to
all three sign involutions there determines which elliptic
isogeny classes can receive a nonconstant map from the plane
quartic.

\begin{proposition}[The geometric Heisenberg action]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-Heisenberg-action}\ignorespaces
The degree-$27$ map $z_\lambda$ of
\eqref{eq-selmer-sphere-map}, restricted above
$\Pj^1\setminus\{0,1,\infty\}$ and pointed by $O$ over
$\lambda$, is the class-two exponent-three Heisenberg cover.
Its geometric deck group is the nonabelian group of order $27$
and exponent three.  Its center is translation by
$\langle T\rangle$, and its central quotient is
\[
 \lambda u^3+(1-\lambda)v^3=1,
 \qquad (u,v)=(1,1)\text{ above }\lambda.
\]
The compactification is $A_D$, and the central quotient map
is $\phi:A_D\to C_D$ after the pointed identification
of Proposition~\ref{prop-selmer-marked-flex}.
It is also rationally isomorphic to
$Y^2=X^3+j(\lambda)^2$, where
$j(\lambda)=256(\lambda^2-\lambda+1)^3/D^2$.
\end{proposition} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Corollary~2.12 and its characteristic-zero
proof, pp.~290--291]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-075}\ignorespaces
Work first over $\overline\Q$.  Write
$\zeta=(\sqrt{-3}-1)/2$ and let $[\zeta](x,y)=(\zeta x,y)$.
Choose $R\in A_D(\overline\Q)$ with
$3R=(\zeta-1)P$.  Such an $R$ exists because $[3]$ is
surjective.  Translation by every $S\in A_D[3]$ preserves
$z_\lambda$.  So does
\[
 \alpha(Q)=[\zeta]Q+R,
 \qquad [3]\alpha(Q)+P=[\zeta]([3]Q+P).
\]
The three points $Q,[\zeta]Q,[\zeta]^2Q$ lie on one
horizontal line, whence $1+\zeta+\zeta^2=0$ as
endomorphisms.  Thus $\alpha^3=1$ and
$\alpha\tau_S\alpha^{-1}=\tau_{\zeta S}$.

Take $t^3=D$ and
$U=(-4t^2,4D\sqrt{-3})$.  The three-division polynomial
shows that $U\in A_D[3]$; it is independent of $T$.
The chord-and-tangent formula gives
$[\zeta]U-U=T$.  Therefore the conjugation action on
the basis $(U,T)$ is nontrivial unipotent.
The transformations $\tau_{iU+jT}\alpha^k$, with
$i,j,k\in\F_3$, are distinct and have multiplication
\[
 (i,j,k)(i',j',k')
   =(i+i',\,j+j'+ki',\,k+k').
\]
This is the Heisenberg group: its center and commutator
subgroup are $\{(0,j,0)\}$, and the cube of every element
is the identity.  There are $27$ transformations, equal
to the degree of the map, so these are all geometric deck
transformations.  The map to the sphere is the composition
of the étale degree-nine map $[3]+P$ and the cyclic
degree-three map $(x,y)\mapsto(y+4D)/(8D)$.
It is therefore étale away from the three stated values.

The normalized functions of Lemma~\ref{lem-selmer-boundary-units}
satisfy $z=\lambda u^3$ and $1-z=(1-\lambda)v^3$.
Translation by $T$ multiplies each by a constant cube root
of unity.  Evaluating at $O$, and using $u(T)=v(T)=1$,
shows that the constant is one.  The function field generated
by $u,v$ has degree nine over $\overline\Q(z)$: the classes
of $z$ and $1-z$ are independent modulo cubes, as is seen
from their valuations at zero and one.  It is consequently
the fixed field of the center.  Its cubic has the rational
point $(1,1)$.  The map of
\eqref{eq-selmer-diagonal-cover-map}, composed with $(u,v)$,
equals $[3]+P$: the ordinates agree by the two cube equations,
and the abscissae have equal cubes and agree at $O$.
This fixes the pointed identification with $C_D$ and the
central quotient map as $\phi$, with the stated sign convention.

For clarity, this also identifies the quotient specified by
the fundamental group, not only an abstract deck group.
The geometric fundamental group of the punctured sphere
has free pro-three quotient on two inertia generators
\citep[Expos\'e~XIII, Corollary~2.12 and its characteristic-zero
proof, pp.~290--291]{SGA1}.
The free quotient of class at most two and exponent three
has the $27$ normal forms $x^iy^j[x,y]^k$.
Every surjection onto the group just displayed is therefore
this quotient, up to an automorphism of its generators.
Its kernel is characteristic.  The rational point $O$
above $\lambda$ identifies the arithmetic descent with the
one obtained from the section defined by $\lambda$.
Finally put $q=\lambda^2-\lambda+1$ and $c=4q/D$.
Since $\lambda$ is rational and distinct from $0,1$, both
$q$ and $D$ are nonzero.
The identity $4Dc^3=j(\lambda)$ shows that scaling
$(x,y)$ to $(c^2x,c^3y)$ gives the last equation.
\end{proof}

For the geometric covering see Banerjee and Merel
\cite[pp.~2--3 and \S4.9]{IIIBHeisBM}, Antoniadis and Kontogeorgis
\cite[\S7]{IIIBHeisAK} and Kontogeorgis and Noulas
\cite[Example~1]{IIIBHeisKN}. The rational marking above
specifies the descent. At a primitive sixth root of unity the
last scaling degenerates because $q=0$. For a marked model
over the full cyclotomic field at precisely such a point see
Proposition~\ref{cl-prop:cover27}.

\subsection{The quotient-stack interpretation}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-quotient-stack}\ignorespaces
Let $E/K$ be an elliptic curve over a number field, and let
$G=\mu_n$ act faithfully on $E$ fixing the origin.
For each $d\in H^1(K,G)$ let $E^{(d)}$ be the corresponding
twist, and write $TE^{(d)}=\varprojlim_m E^{(d)}[m]$.
Then
\[
 \pi_0([E/G](K))
  =\coprod_{d\in H^1(K,G)}E^{(d)}(K)/G(K),
\]
\[
 \operatorname{Sec}([E/G]/K)
  =\coprod_{d\in H^1(K,G)}H^1(K,TE^{(d)})/G(K),
\]
where sections are considered modulo geometric conjugacy.
Within each summand, locally point-theoretic sections are
the image of $\varprojlim_m\operatorname{Sel}_m(E^{(d)})$,
and rational points give the ordinary Kummer images.
A rational point of the coarse quotient outside its branch
locus determines one twist class and one $G(K)$-orbit.
No such uniqueness is asserted at the branch points.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-076}\ignorespaces
A point of the quotient stack is a $G$-torsor $P\to\operatorname{Spec}K$
with a $G$-equivariant map $P\to E$.
Identify $P$ with a fixed representative of $d$. The map then gives
a point of the twist $E^{(d)}$. Changing this identification acts
by $G(K)$, proving the first formula.

The origin splits the geometric fundamental group of the
quotient stack as $TE\rtimes G(\overline K)$, with its
natural Galois action.  One may see $\pi_1(E_{\overline K})=TE$
directly: every connected finite étale cover of an elliptic
curve, pointed above its origin, is an isogeny, and is dominated
by a multiplication map.  A section is now a continuous
one-cocycle in this semidirect product.  Its projection to
$G$ has a class $d$; after fixing a representative, the
remaining cocycle has values in the twisted module $TE^{(d)}$.
Conjugation by $TE$ gives its cohomology class and the
remaining stabilizer is $G(K)$, since $G$ is commutative.
This proves the second formula.

The Kummer exact sequences at every finite level identify
the classes which are Kummer at every completion with the
Selmer groups.  The possible correction in passing to continuous
cohomology of $TE^{(d)}$ is
$\varprojlim{}^{1}H^0(K,E^{(d)}[m])$.
On the cofinal factorial tower the groups $H^0(K,E^{(d)}[m])$
are finite, so their images stabilize at every level and this
correction vanishes.  To check that the inverse-limit condition
is actually point-theoretic at a place $v$, take the closed
division cosets in the compact group $E^{(d)}(K_v)$ representing
its compatible finite-level Kummer classes.  They have the
finite-intersection property and hence a common point.  This
also applies at a real place; multiplication is surjective on
the connected component, and the remaining component group is
finite.  Thus the compatible inverse limit is exactly the stated
subgroup.  A point defined over $K$ has its usual compatible
division cocycle, giving the rational Kummer locus.
Finally, away from the branch locus, $E\to E/G$ is a
$G$-torsor.  Its fiber over a rational coarse point is the
unique torsor and orbit in question.  At a point fixed by
$G$, including the image of the origin, every torsor class
can instead occur.  Faithfulness is needed for the assertion
about the unramified coarse locus.
\end{proof}

\subsection{The next primary layer from an isogeny pairing}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-next-primary-layer}\ignorespaces
Let $\phi:A\to C$ and $\psi:C\to A$ be dual isogenies of prime
degree $\ell$ between elliptic curves over a number field.  Put
$K=\Sha(A)[\phi]$, $V=\Sha(C)[\psi]$, and let $B$ be the
restriction of the Cassels--Tate pairing to $V$.
The classical radical criterion gives
\[
 0\longrightarrow K\longrightarrow\Sha(A)[\ell]
 \xrightarrow{\phi}\operatorname{rad}(B)\longrightarrow0.
\]
If $\dim K\le1$, the opposite sequence
\[
 0\longrightarrow V\longrightarrow\Sha(C)[\ell]
 \xrightarrow{\psi}K\longrightarrow0
\]
is exact.  If $K=0$, $d=\dim V$ and $k=\operatorname{rank}B$,
then
\[
 \Sha(C)[\ell^2]\simeq
  (\Z/\ell^2)^{d-k}\oplus(\Z/\ell)^k.
\]
None of these statements assumes that the full Sha groups
are finite.  The last statement concerns precisely the
subgroup killed by $\ell^2$ and gives no bound on higher exponents.
\end{proposition} \sourcecredit{The inputs are \citet[Introduction, equation~(2), p.~2]{ser-VBF2018}; \citet[Introduction, p.~1]{ser-VBF2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-077}\ignorespaces
The image of full-prime Selmer in the opposite isogeny
Selmer group is the pairing radical, as recalled in
\citet[Introduction, equation~(2), p.~2]{ser-VBF2018}.
Quotienting the compatible exact sequences by the rational
Kummer images gives the first exact sequence.  Applying
the same assertion in the opposite direction proves the
second when $\dim K\le1$, because an alternating form on
a space of dimension at most one is zero.

Suppose $K=0$.  The second sequence gives $V=\Sha(C)[\ell]$.
The exact-annihilator property of the Cassels--Tate pairing
says that the annihilator of $\Sha(C)[\ell]$ in $\Sha(C)$
is $\ell\Sha(C)$; see
\citet[Introduction, p.~1]{ser-VBF2018}.
Consequently
\[
 \operatorname{rad}(B)
  =\Sha(C)[\ell]\cap\ell\Sha(C)
  =\ell\Sha(C)[\ell^2].
\]
The last equality is elementary: if $x=\ell y$ is killed
by $\ell$, then $y$ is killed by $\ell^2$.
The finite group $W=\Sha(C)[\ell^2]$ has exponent at most
$\ell^2$, so write $W=(\Z/\ell^2)^u\oplus(\Z/\ell)^v$.
Then $u=\dim\ell W=d-k$ and $u+v=\dim W[\ell]=d$,
which proves the formula.  Finiteness of this fixed-level
group follows from the finite $\ell^2$-Selmer group.
\end{proof}
\section{The discriminant and three structures on the three-torsion}
\label{sec-selmer-three-splittings}

This section identifies the three unordered decompositions of the four
cyclic subgroups of order three.  The identification is classical:
Serre gives it explicitly in \cite[\S5.3(b), p.~305]{ser-Serre1972}.
It is useful here because the discriminant of the curve of discriminant
$-163$ is a rational cube.

\begin{proposition}[Serre's discriminant resolvent]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-three-splittings}\ignorespaces
Let $E:y^2=x^3+Ax+B$ be an elliptic curve over a field $k$ of
characteristic zero, and let $\Delta=-16(4A^3+27B^2)$.
The following three-element Galois sets are naturally isomorphic:
the partitions of $\mathbb P(E[3])$ into two unordered pairs;
the pairs $\{J,-J\}$ of endomorphisms of the $\mathbb F_3$-space
$E[3]$ satisfying $J^2=-1$; and the cube roots of $\Delta$.
The stabilizer of one partition in $\operatorname{GL}_2(\mathbb F_3)$
has order $16$ and is the normalizer of a nonsplit Cartan subgroup.
The kernel of the action on all three partitions is quaternion of order
eight.

Consequently one partition is defined over $k$ if and only if
$\Delta\in k^{\times3}$.  If $j(E)\ne0$, this is equivalent to
$j(E)\in k^{\times3}$.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[\S5.3(b), p.~305]{ser-Serre1972}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-078}\ignorespaces
The equivalence with cube roots of the discriminant is precisely the
result cited above.  To make the normalization explicit, if $x_1,\ldots,x_4$
are the roots of $3x^4+6Ax^2+12Bx-A^2$, put
\[
 u_{ij|kl}=(x_i+x_j-x_k-x_l)^2.
\]
Their polynomial is
\[
 u^3+16Au^2+\frac{256}{3}A^2u-1024B^2.
\]
The substitution $u=w-16A/3$ gives $w^3=-64\Delta/27$;
thus $-3w/4$ is the corresponding cube root of $\Delta$.
For the group interpretation, a matrix whose square is $-1$ makes
$\mathbb F_3^2$ a one-dimensional $\mathbb F_9$-space.
Its projective action is a fixed-point-free involution on four points.
There are six such matrices, with each opposite pair defining one of the
three partitions.  The scalar kernel in the action on four points has
order two, and the Klein four kernel of $S_4\to S_3$ lifts to
$\{1,-1,\pm I,\pm J,\pm IJ\}$ with
$I^2=J^2=-1$ and $IJ=-JI$.  This also identifies the kernel and
the order-$16$ stabilizers without a choice of coordinates on $E$.
\end{proof}

\begin{example}[The exception at $j=0$]
\leavevmode\clubpenalty=10000\relax\label{ex-selmer-jzero-discriminant}\ignorespaces
The curve $y^2=x^3+1$ has $j=0$, a rational cube, but
$\Delta=-432$ is not a cube.  The discriminant criterion in
Proposition~\ref{prop-selmer-three-splittings} has no exception;
the reformulation using $j=c_4^3/\Delta$ requires $c_4\ne0$.
\end{example}

\section{Explicit determinantal tensors for a plane cubic}
\label{sec-selmer-hessian-cubes}

We give a formula over the ground field for a determinantal tensor attached
to a point on the Jacobian of a plane cubic, including a cubic with no
rational point.  Linear determinantal representations and their
interpretation by degree-zero line bundles are classical; see
\cite[Theorem~1]{ser-Ishitsuka2016}.  The three-factor orbit interpretation is
\cite[Theorem~5.1 and Corollary~5.4, pp.~48--54]{ser-BH2016}, whose authors
credit these results jointly to Catherine O'Neil.  On a Hesse cubic the
corresponding Moore-matrix construction, its kernel group law, and the
multiplication-by-three parameter are described in
\cite[Theorem~A and Theorem~2.3]{ser-BuchweitzPavlov2024}.
The formula below expresses this construction using rational covariants of
the given equation and fixes all scalars and signs needed in our examples.

Let $k$ be a field of characteristic zero. Let $F\in k[x_1,x_2,x_3]$
define a smooth plane cubic $C$, and write
\[
 H=-\frac12\det\operatorname{Hess}(F),\qquad
 [x]=\begin{pmatrix}0&x_3&-x_2\\-x_3&0&x_1\\x_2&-x_1&0\end{pmatrix}.
\]
We use the invariants $c_4,c_6$ for which
$\operatorname{Jac}(C)$ is
\begin{equation}
\label{eq-selmer-cubic-jacobian}
 J_F:\quad Y^2=X^3-27c_4X-54c_6.
\end{equation}
The Hesse identity in this normalization is
\begin{align}
 H(\ell F+\mu H)
 &=3(c_4\ell^2\mu+2c_6\ell\mu^2+c_4^2\mu^3)F\notag\\
 &\quad +(\ell^3-3c_4\ell\mu^2-2c_6\mu^3)H.
\label{eq-selmer-hesse-identity}
\end{align}
This is the classical case $n=3$ of
\cite[\S8, Lemma~8.3 and Theorem~8.5]{ser-Fisher2012};
the Jacobian normalization is \cite[Theorem~2.4(iii)]{ser-Fisher2012}.

\begin{proposition}[Hessian and alternating tensor]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-hessian-cube}\ignorespaces
For $\ell,c\in k$ define
\[
 M_{\ell,c}(x)=\operatorname{Hess}(\ell F+H)(x)+c[x],
\]
and regard its coefficients as a tensor in $k^3\otimes k^3\otimes k^3$.
Set
\[
 q=3c^2-\ell^3+3c_4\ell+2c_6,
 \qquad
 K=2(\ell^4-6c_4\ell^2-8c_6\ell-3c_4^2).
\]
Then the polynomial identity
\begin{equation}
\label{eq-selmer-offcurve-determinant}
 \det M_{\ell,c}=KF+2q(\ell F+H)
\end{equation}
holds.  Its determinant is a scalar multiple of $F$ if and only if
$q=0$, or equivalently $t=(3\ell,9c)\in J_F(k)$.
If $q=0$, all three slicing determinants equal $KF$, and
\[
 K=\frac{2}{243}\psi_{3,J_F}(3\ell).
\]
In particular the tensor is nondegenerate if and only if $t\notin J_F[3]$.

For $t\notin J_F[3]$, the matrix has rank two at every point of $C$.
Its kernel defines the automorphism $x\mapsto x-t$ of the $J_F$-torsor
$C$.  Transposition changes $c$ to $-c$ and gives $x\mapsto x+t$.
For $L=\mathcal O_C(1)$ the marked point is $3t$ when the right
kernel gives the second factor. Interchanging the last two factors
negates it.
\end{proposition}
\sourcecredit{For the scalar and the oriented translation see
\cite[Proposition~20.1, pp.~84--86]{murm-Selmer}. We use the
correspondence of Bhargava, Ho and O'Neil cited above.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-079}\ignorespaces
For a symmetric $3$ by $3$ matrix $S$ a direct determinant expansion gives
\[
 \det(S+c[x])=\det S+c^2x^{\mathsf T}Sx.
\]
Apply this with $S=\operatorname{Hess}(G)$ and $G=\ell F+H$.
Euler's identity for a cubic gives
$x^{\mathsf T}\operatorname{Hess}(G)x=6G$, while
$\det\operatorname{Hess}(G)=-2H(G)$.
Substitution of \eqref{eq-selmer-hesse-identity} gives the coefficient of
$H$ as $2q$ and the coefficient of $F$ as $K+2\ell q$, proving
\eqref{eq-selmer-offcurve-determinant}.
The cubics $F,H$ are linearly independent: otherwise every point of the
smooth cubic would be a flex, whereas the flex scheme in characteristic
zero consists of nine points.  This proves the equivalence with $q=0$.
In \eqref{eq-selmer-cubic-jacobian} the equation for $(3\ell,9c)$
is exactly $q=0$.  The usual third division polynomial
$3X^4+6aX^2+12bX-a^2$, with $a=-27c_4$ and $b=-54c_6$,
gives the asserted value of $K$.

The symmetric part of the tensor is the full third derivative of $G$,
and its other part is alternating.  A cyclic permutation of the three
indices fixes both parts; a transposition negates the alternating part.
Thus its other slicing matrices are $M_{\ell,c}$ or its transpose, after
the same identification of the three coordinate spaces.  Their
determinants agree.  When $K\ne0$, rank at most one at $x\in C$ would
make every cofactor zero.  Differentiating $\det M=KF$ would then make
all partial derivatives of $F$ vanish at $x$, contradicting smoothness.
Hence the kernel is a line everywhere, and depends regularly on $x$.

If $M_{\ell,c}(x)y=0$, symmetry of the third derivative and alternation
of the other summand give $M_{\ell,-c}(y)x=0$.
In particular $\det M_{\ell,-c}(y)=0$, so $y\in C$.
Rank two in both directions proves that the two kernel maps are inverse
automorphisms of $C$.

We identify this automorphism over an algebraic closure, and then descend
the identity.  Translations by $J_F[3]$ on the plane cubic have lifts to
$\operatorname{SL}_3$ fixing $F$ and $H$; equivalently they form the
Heisenberg group of the embedding
\cite[Definition~7.2 and Theorem~8.2]{ser-Fisher2012}.
The alternating tensor is also fixed.  The kernel map therefore commutes
with each of these translations.  An automorphism of a genus-one curve
is a translation followed by an automorphism of its Jacobian fixing the
origin.  In characteristic zero a nonidentity such automorphism cannot
fix all nine three-torsion points: its difference from the identity is a
nonzero isogeny of degree at most four.  The kernel map is consequently
a translation.

It remains to identify the translating point and the sign.  Choose a
flex as origin, and write
$F=y^2z-x^3-Axz^2-Bz^3$.  Then
$c_4=-48A$, $c_6=-864B$ and the isomorphism to $J_F$ is
$(x,y)\mapsto(36x,216y)$.  At $O=(0:1:0)$ the matrix is
\[
 M_{\ell,c}(O)=
 \begin{pmatrix}0&-24&-c\\-24&0&2\ell\\c&2\ell&0\end{pmatrix}.
\]
Its kernel is $(\ell/12:-c/24:1)$, the image of $-t$ on the
original Weierstrass curve.  Thus the map is translation by $-t$.
This computation is invariant under a change $F\mapsto\mu F(gx)$:
$\ell$ and $c$ change by $(\mu\det g)^2$ and
$(\mu\det g)^3$, respectively, exactly as the coordinates on $J_F$.
It therefore proves the identity for the original plane cubic over $k$.

Finally, pulling a degree-three line bundle back by translation by $-t$
changes its class in $\operatorname{Pic}^0(C)$ by $3t$.
The three line bundles attached to the tensor are consequently
$L$, $\tau_{-t}^{*}L$, and $\tau_t^{*}L$, with
$\tau_{-t}^{*}L\otimes\tau_t^{*}L\simeq L^{\otimes2}$.
The description of the marked point as the difference of these degree-three
line bundles, $L_2\otimes L_1^{-1}$ in
\cite[pp.~51--52 and Corollary~5.4, p.~54]{ser-BH2016}, proves the
last assertion. This difference is a line bundle over $k$ even
when $C(k)$ is empty.
\end{proof}

\begin{remark}[Scope of the parameter]
\leavevmode\clubpenalty=10000\relax\label{rem-selmer-hessian-parameter}\ignorespaces
The proposition parametrizes these tensors by $t\in J_F(k)$ and marks
them by $3t$.  It does not assert that every rational marked point is
divisible by three, or that every determinantal representation over $k$
comes from this formula.  The multiplication-by-three feature agrees
with \cite[Remark~1.4(b)]{ser-BuchweitzPavlov2024} over an algebraically
closed field.  The symmetric tensors occur at $c=0$, hence at nonzero
two-torsion points; this is also the symmetric case of
\cite[\S5.2.2]{ser-BH2016}. \end{remark} \sourcecredit{The inputs are \citet[Remark~1.4(b)]{ser-BuchweitzPavlov2024}; \citet[\S5.2.2]{ser-BH2016}.} \subsection{The four cubic equations at discriminant \texorpdfstring{$-163$}{-163}}

For an explicit application let
\begin{align*}
 E:\quad y^2+y&=x^3+Ax+B,\\
 A&=-75065352465446420,\\
 B&=7916029533155605844266842,
 \qquad P_0=(0,-2813543945482).
\end{align*}
The following coefficient table defines four ternary cubics.  The column
order in the first table is $x^3,x^2y,x^2z,xy^2,xyz$, and that in the
second is $xz^2,y^3,y^2z,yz^2,z^3$.
\begin{center}
\begin{tabular}{c|rrrrr}
 & $x^3$ & $x^2y$ & $x^2z$ & $xy^2$ & $xyz$\\\hline
 $F_1$&141&-4091&1075&570&-20602\\
 $F_2$&5066&10939&15283&-7672&1702\\
 $F_3$&-166&-3123&18441&-1587&11100\\
 $F_4$&126&-1902&1385&-3917&-32790
\end{tabular}
\qquad
\end{center}
\begin{center}
\begin{tabular}{c|rrrrr}
 & $xz^2$ & $y^3$ & $y^2z$ & $yz^2$ & $z^3$\\\hline
 $F_1$&-1325&181&11120&91079&-8520\\
 $F_2$&-1433&-9110&3483&11639&-6643\\
 $F_3$&-601&3871&-23045&-3357&-96\\
 $F_4$&-13242&-1545&-14193&82565&21566
\end{tabular}
\end{center}

\begin{proposition}[Common covariants at $-163$]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cm163-tensors}\ignorespaces
Each of the four cubics has
\[
 c_4=3603136918341428160,
 \qquad c_6=-6839449516646443449446551704,
\]
and Jacobian isomorphic to $E$.  Its discriminant is
\[
 \Delta=(-5627087890963)^3=-(163\cdot185801^2)^3.
\]
Put $c_0=-67525054691556$ and $H_i=-\tfrac12\det\operatorname{Hess}(F_i)$.
For either sign the tensor with slicing matrix
\[
 \operatorname{Hess}(H_i)(x)\mathbin{\pm}c_0[x]
\]
has each slicing determinant equal to $-6c_4^2F_i$.
Its kernel map is translation by $\mp P_0$, and its marked point is
$\pm3P_0$.  The same statements hold for
$F_E=y^2z+yz^2-x^3-Axz^2-Bz^3$.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-080}\ignorespaces
For each displayed cubic, differentiation and multiplication give
$H(H_i)=3c_4^2F_i-2c_6H_i$ and
$H(\ell F_i+H_i)=3(c_4\ell^2+2c_6\ell+c_4^2)F_i+
(\ell^3-3c_4\ell-2c_6)H_i$.
These are coefficient identities in ten monomials, and determine the
stated invariants with their signs.  The values agree with
$-48A$ and $-216(4B+1)$ for $E$.
The formula $(c_4^3-c_6^2)/1728$ gives the displayed discriminant,
which is nonzero.  Completing the square identifies the Jacobian model
with $E$ by
$(x,y)\mapsto(36x,108(2y+1))$.
The equality $y_0^2+y_0=B$ puts $P_0$ on $E$, and
$c_0=12(2y_0+1)$ gives $3c_0^2=-2c_6$.
Apply Proposition~\ref{prop-selmer-hessian-cube} with $\ell=0$.
Then $K=-6c_4^2\ne0$, and $(0,9c_0)$ corresponds to $P_0$.
\end{proof}

\begin{lemma}[Opposite orientations on a torsor]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-opposite-tensors}\ignorespaces
Let $C$ be a smooth plane cubic over a characteristic-zero field $k$
with Jacobian $E$ and class $\xi\in H^1(k,E)$ of order three.
Let $t\in E(k)$ have infinite order.  The two labeled tensor orbits
associated in Proposition~\ref{prop-selmer-hessian-cube} with $t$ and
$-t$ are inequivalent.  On $(E,\mathcal O_E(3O))$ they are equivalent.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-081}\ignorespaces
An equivalence of the two orbits gives an automorphism of the underlying
curve and its degree-three line bundle, inducing an origin-preserving
automorphism $u$ of $E$ that sends $3t$ to $-3t$.
If $u\ne-1$, the nonzero endomorphism $u+1$ is an isogeny; its kernel
is finite and cannot contain the nontorsion point $3t$.  Hence $u=-1$.
Existence of such an automorphism of the torsor would identify
$\xi$ with $-\xi$, forcing $2\xi=0$, a contradiction.
For the trivial torsor, inversion preserves $\mathcal O_E(3O)$ and
interchanges the two marked points, giving the asserted equivalence.
\end{proof}

\begin{remark}[Integral representatives]
\leavevmode\clubpenalty=10000\relax\label{rem-selmer-small-tensor}\ignorespaces
For $F_1$ one integral representative has slices
\begingroup\small
\[
\begin{pmatrix}-1097&4204&-3577\\227&-2156&3951\\1040&606&9713\end{pmatrix},
\quad
\begin{pmatrix}20011&-6015&5303\\5665&-2437&-3334\\-1990&654&-2352\end{pmatrix},
\quad
\begin{pmatrix}-1691&10945&5137\\-352&-24261&-4855\\-1945&5327&-29497\end{pmatrix}.
\]
\endgroup
Its first slicing determinant is $177955600F_1$.
More precisely, if $N(x)$ is the matrix formed from these slices, put
\[
 U=\begin{pmatrix}
 -65675&-1405&-15807\\
 3932&-3622&-7821\\
 -1709&-8538&2596
 \end{pmatrix},\qquad
 V=\begin{pmatrix}1&0&3\\0&1&0\\0&0&1\end{pmatrix}.
\]
Direct coefficient comparison gives the exact identity
\[
 N(x)=\frac1{2c_0}\,
 U\bigl(\operatorname{Hess}(H_1)(x)-c_0[x]\bigr)V,
 \qquad \det U=5627087890963=-\frac{c_0}{12},\quad \det V=1.
\]
Thus this integral representative belongs to the opposite-orientation
tensor orbit, with marked point $-3P_0$ in the convention of
Proposition~\ref{prop-selmer-hessian-cube}.
Taking determinants in the identity gives its positive scalar as
$c_4^2/(16c_0^2)=13340^2$.
The scalar is $13340^2=x(2P_0)$; moreover
\[
 x(3P_0)=\frac{4947518458222429499163369}{177955600^2}.
\]
These equalities explain why denominators of the marked point enter an
integral representative.  The identity proves its tensor-orbit
identification as well as its determinant; no integral minimality
assertion is made.
\end{remark}

\begin{corollary}[The marked family with $j=1728t$]
\leavevmode\clubpenalty=10000\relax\label{cor-selmer-marked-hessian-family}\ignorespaces
For a smooth equation
$F=y^2z+a_3yz^2-x^3-a_4xz^2$ and its point $(0,0)$, the matrix
\[
 \operatorname{Hess}(H)(x)+12a_3[x]
\]
has determinant $-13824a_4^2F$ and kernel map translation by the
negative of $(0,0)$.  At $a_3=0$ it is symmetric and the point $(0,0)$
has order two; at $a_4=0$ it is degenerate and the point $(0,0)$ has
order three.  In the latter case the associated marked point $3(0,0)$ is zero.  The latter two statements concern smooth members only.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-082}\ignorespaces
Here $c_4=-48a_4$, $c_6=-216a_3^2$ and
$(0,108a_3)$ is the image of $(0,0)$ on $J_F$.
Thus $\ell=0,c=12a_3$ satisfy $q=0$. The determinant follows
from Proposition~\ref{prop-selmer-hessian-cube}, as does the
kernel translation when $a_4\ne0$.
The point is its inverse when $a_3=0$.
When $a_4=0$, its tangent meets the cubic with multiplicity three,
so it is a nonidentity point of order three. Smoothness now gives
$a=a_3\ne0$. Write $M=\operatorname{Hess}(H)+12a[x]$. Its adjugate
factors as
\[
 576\,(ax,-a(y+az),y)^{\mathsf T}\,(ax,a^2z,-y-az).
\]
Both vectors are everywhere nonzero on $\mathbb P^2$, so $M$
has rank two and its right kernel is the first displayed vector.
On $z=1$ with $xy\ne0$, the chord joining $(x,y)$ and $(0,-a)$
has slope $(y+a)/x$. The addition law and $x^3=y(y+a)$ give the
sum $(ax/y,-a(y+a)/y)$. This proves the claimed translation on
a dense open set and hence on the smooth cubic.
\end{proof}
\chapter{Complex multiplication and cubic arithmetic}
\label{ch:cm-cubic-arithmetic}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited, and there is no statement on sections. The chapter determines completely the arithmetic
of particular curves of the families of Chapter~\tref{ch:ser-selmer}: the fibres with complex multiplication of a
marked family, and sixty-two pairs \((A_D,C_D)\).

\rhitem{What it proves.}
For the fibre with complex multiplication by the ring of integers of \(\mathbb Q(\sqrt{-163})\), a curve
\(E_{163}\) of conductor \((163\cdot185801)^2\): the Mordell--Weil group is infinite cyclic, generated by the
marked point \(P\); the Tate--Shafarevich group is \((\mathbb Z/3)^2\); the leading term satisfies
\(L'(E_{163},1)/(32\,\Omega\,H(P))=9\); and the Heegner point is \(\pm96P\)
(Theorem~\tref{thm-selmer-cm163-full}). The eight nonzero classes are written as norm equations and as four plane
cubics, each with its two identifications of the Jacobian (Theorems~\tref{thm-selmer-cm163-explicit-torsors}
and~\tref{thm-selmer-cm163-plane-classes}). The Selmer groups of the isogeny of degree \(163\) are computed
(Theorem~\tref{thm-selmer-cm163-ramified}), and a descent over ring class fields is carried out at four primes
(Theorem~\tref{thm-selmer-cm163-ring-class}). For the ten smaller fibres with complex multiplication the marked
point is primitive; eight have rank one, trivial Tate--Shafarevich group and satisfy the full formula of Birch
and Swinnerton-Dyer, and two have rank two (Theorem~\tref{thm-selmer-cm10}).
Their full groups also vanish if one applies
\cite[Theorem~1.1]{IIIBStrongQ} on p.~\pageref{sec:iiib-two-cm-orders}. For sixty-two values of \(D\): both
curves have rank one, generators are given, \(\operatorname{Sha}(A_D)\) has order exactly \(9\), and
\(\operatorname{Sha}(C_D)\) is \((\mathbb Z/9)^2\) in twenty cases and \((\mathbb Z/3)^2\) in forty-two
(Theorem~\tref{thm-selmer-cubic62-algebraic}, Propositions~\tref{prop-selmer-cubic62-analytic}
and~\tref{prop-selmer-cubic62-companions}).

\rhitem{What it rests on.}
The formula of Birch and Swinnerton-Dyer for curves with complex multiplication of analytic rank one, by Wan,
Xiang and Xu \cite{ser-WWX2026}, and in rank zero by Burungale and Flach \cite{ser-BF2024}; Rubin's main
conjecture \cite{ser-RubinCM1991}; Kolyvagin's descent over ring class fields after Bertolini and Darmon
\cite{ser-BertoliniDarmon1990Ring} and Gross \cite{ser-Gross1991Ring}; the explicit Gross--Zagier formula of
Cai, Shu and Tian \cite{ser-CST2014}; descent by isogeny after Miller and Stoll
\cite{ser-MillerStoll2013Ramified}; height bounds of Cremona and Siksek \cite{ser-CremonaSiksek2006}; explicit
\(n\)-descent \cite{ser-CFOSS2012}.

\rhitem{What stays open.}
For the two rank-two fibres the interval computations give
the analytic order and a narrow bound for the quotient.
The deduction of arithmetic vanishing uses the stated
additional input.
\end{readerhead}

\section{The fiber with complex multiplication by discriminant \texorpdfstring{$-163$}{-163}}
\label{sec-selmer-cm163}

This section identifies the full arithmetic of the curve
\eqref{eq-selmer-cm163-curve} and then represents its nonzero torsors.
The general CM BSD formula is known; the points, heights, torsor
equations, and integral trace below are specific to this fiber.
We keep the height convention
$H(Q)=\lim 4^{-n}h(x(2^nQ))$ throughout. Thus $H=2\widehat h$
if $\widehat h$ is the height associated to the divisor $(O)$.
The regulator is the determinant of the pairing obtained by
polarizing $H$ with a factor $1/2$.

The same curve and point are row~11 in the study of eleven
CM fibers in \cite[p.~304 and Proposition~25.9]{IIIBSpheres}. For the
coefficient series and the derivative compare
\cite[Lemma~25.13 and Proposition~25.14, pp.~322--328]{IIIBSpheres}
with \cite[Proposition~21.1, pp.~88--90]{murm-Selmer}, which
we follow here. Both calculations expand the same exponential
integral on each block to degree~24. The former uses exact
integer moments. The latter bounds the rounding error in the
individual weights. For the leading quotient see also
\cite[pp.~131--136]{IIIBGhostBSD}.

\subsection{The modular form and certified analytic values}

\begin{proposition}[The analytic inputs]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cm163-analytic}\ignorespaces
The curve $E=E_{163}$ has complex multiplication by the full ring
of integers of $\Q(\sqrt{-163})$, conductor
$N=(163\cdot185801)^2$, global root number $-1$, rational rank one,
and finite Tate--Shafarevich group. Its twist
\[
F=E^{(-3)}=[0,0,1,-675588172189017780,
                             -213732797395201357795204741]
\]
has conductor $9N$, root number $+1$, and analytic rank zero.
The Tamagawa products are $32$ and $64$, respectively, and both
rational torsion groups are zero. With outward rounding,
\begin{align*}
L'(E,1)&\in[2.2965821982\ \pm6.90\cdot10^{-11}],\\
L(F,1)&\in[0.0053\ \pm5.75\cdot10^{-5}],\\
\Omega_E&\in[0.00184121065376360152662220309047009
                                      \ \pm4\cdot10^{-36}],\\
\Omega_F&\in[0.00008326242387852994604517473619945367
                                      \ \pm4\cdot10^{-39}].
\end{align*}
In particular,
$0.98<L(F,1)/(64\Omega_F)<1.02$ and $\Sha(F/\Q)=0$.
\end{proposition} \sourcecredit{The inputs are \citet[\S3.4, Theorem~5]{ser-Simard2015}; \citet[Theorem~9.18]{ser-Stein2007}; \citet[Theorem~1.1 and its introduction]{ser-WWX2026}; \citet[Corollary~2]{ser-BF2024}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-083}\ignorespaces
Write $d=185801$ and $E_0=[0,0,1,-2174420,1234136692]$.
For odd $t\equiv1\pmod4$ its displayed integral twist is
\[
E_0^{(t)}=[0,0,1,-2174420t^2,(4936546769t^3-1)/4].
\]
The choices $t=d,-3d$ give $E,F$. The invariants give
$j=-640320^3$. For clarity, this CM identification needs no
recognition from a decimal approximation. The reduced primitive
positive binary quadratic forms of discriminant $-163$ consist
of $(1,1,41)$: enumerate $1\le a\le\sqrt{163/3}$,
$-a<b\le a$, $b^2+163=4ac$, $a\le c$, using the usual boundary
convention. The class polynomial therefore has degree one.
The integral singular modulus at $(1+\sqrt{-163})/2$, evaluated
by its convergent modular series, is enclosed within $10^{-50}$
of $-262537412640768000=-640320^3$; its integrality proves the
identification exactly. Equivalently the coefficient identification
below identifies the same CM modular form.

The discriminant of $E_0^{(t)}$ is $-163^3t^6$.
Its valuations are below twelve, so the two displayed models
are minimal. Tate's algorithm gives $I_0^*$ at the primes of
$t$ and $III$ at $163$, including $I_0^*$ at three for $F$.
Each local Tamagawa number is two. The conductor exponents are
two at every bad prime. The local root numbers multiply to
$-1$ and $+1$. The point counts at $2,5,13$ are $3,6,14$
for both curves, and force their rational torsion to be zero.

Here is an exact coefficient formula. For $n\ge1$ put
\begin{equation}\label{eq-selmer-cm163-theta}
a_n^0=\sum_{a^2=n,\ a>0}\left(\frac a{163}\right)a
+\sum_{\substack{u,v>0,\ u\equiv v\ (2)\\u^2+163v^2=4n}}
                  \left(\frac{82u}{163}\right)u.
\end{equation}
Both symbols are Legendre symbols, with value zero on multiples
of $163$. The coefficient of $E$ is $\chi_d(n)a_n^0$; that of
$F$ is $\chi_d(n)\chi_{-3}(n)a_n^0$, where the characters
vanish on integers not coprime to their conductors.
To prove the formula, every ideal of
$\mathcal O_{\Q(\sqrt{-163})}$ is principal, by the reduced-form
calculation. The Hecke character of conductor $(\sqrt{-163})$
and infinity type one is
\[
\psi((\alpha))=\left(\frac{\alpha\bmod\sqrt{-163}}{163}\right)\alpha.
\]
Changing a generator by $-1$ changes both factors by $-1$,
so this is well-defined. It is multiplicative and has precisely
the stated conductor. Hecke's theta theorem
\cite[\S3.4, Theorem~5]{ser-Simard2015} gives a weight-two cusp form
of level $163^2$ and trivial character. Combining conjugate
generators $\alpha=(u+v\sqrt{-163})/2$ gives
\eqref{eq-selmer-cm163-theta}; real generators give its first sum.
The coefficients through $n=4455$ agree with those of $E_0$,
computed by point counts at primes, the relation
$a_{p^r}=a_pa_{p^{r-1}}-pa_{p^{r-2}}$ at good primes, the local
Euler factors at bad primes, and multiplicativity. Since
\[
\frac{2}{12}[\operatorname{SL}_2(\Z):\Gamma_0(163^2)]
 =\frac{26732}{6}<4456,
\]
the modular-form vanishing bound proves equality of the forms.
Indeed the product over cosets of a nonzero difference would be
a level-one form of weight $2\cdot26732$ whose order at infinity
exceeds its weight divided by twelve, contradicting the valence
formula. This is the characteristic-zero form of the Sturm bound
\cite[Theorem~9.18]{ser-Stein2007}.
Twisting then proves the two claimed coefficient formulas for
all $n$, not only for the terms used below.

We give the analytic computation and its error bounds explicitly.
Write $c=2\pi/\sqrt N$ and
$E_1(x)=\int_x^\infty e^{-u}\,du/u$. Mellin inversion and the
functional equation, splitting the integral at $1/\sqrt N$, give
\begin{equation}\label{eq-selmer-cm163-mellin}
L'(E,1)=2\sum_{n\ge1}\frac{a_n(E)}n E_1(cn),\qquad
L(F,1)=2\sum_{n\ge1}\frac{a_n(F)}n e^{-c_Fn},
\quad c_F=\frac{2\pi}{3\sqrt N}.
\end{equation}
These are absolutely convergent. The elementary bound
$|a_n|\le n\,d(n)/\sqrt n\le2n$ follows from the Hasse bound
and multiplicativity (or directly from $|a_n|\le d(n)\sqrt n$).
Consequently their tails after $M$ are bounded respectively by
\begin{equation}\label{eq-selmer-cm163-tails}
\frac{4e^{-c(M+1)}}{c(M+1)(1-e^{-c})},\qquad
\frac{4e^{-c_F(M+1)}}{1-e^{-c_F}}.
\end{equation}

The finite sums use geometric blocks $[l,h]$, starting with $l=1$
and successively $h=\min(M,\max(l,\lfloor1.04l\rfloor))$.
Put $m=(l+h)/2$, $s=(n-m)/m$, and $x=cm$. On each block
evaluate the degree-$24$ Taylor polynomial at zero of
$E_1(x(1+s))/(1+s)$ or $e^{-x(1+s)}/(1+s)$, and divide by $m$.
The block radius is $r=(h-l)/(h+l)<0.02$.
On the complex circle $|s|=1/2$ the two functions have modulus
at most $2E_1(x/2)$ and $2e^{-x/2}$, respectively. The integral
representation of $E_1$ proves the first inequality directly.
Cauchy's estimate therefore bounds the weight remainder by
\[
\frac{2\Phi(x/2)(2r)^{25}}{m(1-2r)},
\qquad \Phi=E_1\ \hbox{or}\ e^{-x}.
\]
The recurrences also make the Taylor coefficients unambiguous.
Start with $b_0=e^{-x}$, $g_0=e^{-x}$, and $v_0=E_1(x)$.
For the derivative kernel use
$v_k=-v_{k-1}-g_{k-1}/k$,
$b_k=-xb_{k-1}/k$, $g_k=b_k-g_{k-1}$.
For the central kernel use $v_0=b_0$ and
$v_k=b_k-v_{k-1}$.

Each coefficient is evaluated in $256$-bit outward-rounded
arithmetic, rounded to binary64, and then treated as an exact
rational number. Its discrepancy from the analytic coefficient
is included in the error. Horner evaluation and block summation
use a $64$-bit significand with rounding to nearest and without
reassociation or fused operations. The conservative unit roundoff
$\epsilon=2^{-63}$, the bound
$\gamma_{112}=112\epsilon/(1-112\epsilon)$ for each weight,
and $\gamma_{t-1}$ for accumulation of $t$ terms enclose all
floating operations. If $B$ is the sum of absolute integer
coefficients in a block and $p$ its polynomial, multiply these
budgets by $B\sum_j|p_j|r_+^j/m$, where
$r_+=r(1+\gamma_2)$. Coefficient and Taylor errors are multiplied
by $B$ as well. The final addition of exact binary block sums
is made in interval arithmetic. The relevant totals are
\begin{center}\small
\begin{tabular}{lrr}
\toprule
&$E$ derivative&$F$ central value\\\midrule
cutoff $M$&180000000&409708250\\
blocks&416&437\\
nonzero theta terms&21327226&43145434\\
absolute coefficient sum&242823276877&741210067414\\
coefficient error&$<9.30\cdot10^{-14}$&$<6.73\cdot10^{-14}$\\
Taylor error&$<4.50\cdot10^{-32}$&$<3.63\cdot10^{-32}$\\
weight arithmetic error&$<2.96\cdot10^{-14}$&$<2.27\cdot10^{-14}$\\
accumulation error&$<1.00\cdot10^{-12}$&$<6.15\cdot10^{-12}$\\
infinite tail&$<3.125\cdot10^{-11}$&$<2.866\cdot10^{-5}$\\
\bottomrule
\end{tabular}
\end{center}
All indices and coefficient sums fit in signed $64$-bit integers;
all floating operations are in range. Substitution in
\eqref{eq-selmer-cm163-mellin} proves the two stated intervals.
Independent prime-count coefficients through $100000$ agree for
both curves; changing the overall theta sign gives respectively
$10206$ and $8950$ disagreements. This extra comparison is a
control, whereas the modular-form bound proves the coefficient
identity used in the proof.

For either equation $y^2+y=x^3+Ax+B$, let $r$ be the unique real
root of $x^3+Ax+B+1/4$ and put
$h=(3r^2+A)^{1/2}$, $k^2=(2h-3r)/(4h)$. The substitution
$x-r=h\tan^2\theta$ in the full real-period integral gives
\begin{equation}\label{eq-selmer-cm163-period}
\Omega=\int_r^\infty\frac{dx}{\sqrt{x^3+Ax+B+1/4}}
 =\frac{\pi}{\sqrt h\,\operatorname{AGM}(1,\sqrt{1-k^2})}.
\end{equation}
Three hundred rational bisections enclose $r$, starting from
$[-10^{11},10^{11}]$; directed evaluation of the square roots and
AGM proves the period intervals. The strictly positive derivative
and root number $-1$ prove analytic rank one; the rank and
finiteness assertions follow from the rank-one theorem recalled
in \citet[Theorem~1.1 and its introduction]{ser-WWX2026}.
Finally $F$ has CM and nonzero central value. The full rank-zero
formula \cite[Corollary~2]{ser-BF2024} identifies
$L(F,1)/(64\Omega_F)$ with the positive integer $\#\Sha(F)$.
The interval $(0.98,1.02)$ contains only the integer one.
\end{proof}

\subsection{A height bound and complete primitivity}
The following height argument removes the possible index of the
marked point from the arithmetic of this fiber.  We give the height bound and every reduction witness explicitly; the primitivity assertion is independent of a conjectural BSD calculation.

\begin{proposition}[The marked generator]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cm163-generator}\ignorespaces
The group $E_{163}(\Q)$ is infinite cyclic, generated by $P_{163}$.
In particular, the regulator $4.330978493592122154\ldots$
of the marked point is the full Mordell--Weil regulator in
the convention $H=2\widehat h$.
\end{proposition} \sourcecredit{The inputs are \citet[Lemmas~1--3 and Proposition~1, pp.~277--279]{ser-CremonaSiksek2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-084}\ignorespaces
Write $A=-75065352465446420$, $B=7916029533155605844266842$
and $c=4B+1$, so $E_{163}:y^2+y=x^3+Ax+B$.
The discriminant is
\[
 \Delta=-7^6\,11^6\,19^6\,127^6\,163^3<0.
\]
Every valuation is less than twelve, so this integral model
is minimal. At $p=7,11,19,127$ the valuations of $(A,c,\Delta)$
are $(2,4,6)$, and at $p=163$ they are $(1,2,3)$.
Tate's algorithm gives types $I_0^*$ and $III$, respectively.
Their geometric component groups have exponent two.
Consequently $2Q$ is in the identity component at every
finite place for every $Q\in E_{163}(\Q)$.
The negative discriminant makes $E_{163}(\R)$ connected.

We first prove that every non-torsion rational point satisfies
\[
                         H(Q)>\frac7{40000}.       \tag{*}
\]
We use the local-height normalization of Cremona--Siksek
\cite[Lemmas~1--3 and Proposition~1, pp.~277--279]{ser-CremonaSiksek2006},
in which $H$ is the sum of the local heights and the finite
local height on the identity component is
$\log\max\{1,|x|_p\}$.
The required archimedean estimate can be verified directly.
Set
\[
 f(x)=4x^3+4Ax+c,\qquad
 g(x)=x^4-2Ax^2-2cx+A^2,
\]
so $x(2Q)=g(x(Q))/f(x(Q))$.
Put $d=64A^3+27c^2=-\Delta$ and
\[
 U(x)=\frac{27c+20Ax-12x^3}{d},\qquad
 V(x)=\frac{64A+48x^2}{d}.
\]
Multiplication gives $Uf+Vg=1$.
On the reciprocal chart put
$f_r(z)=4z+4Az^3+cz^4$ and
$g_r(z)=1-2Az^2-2cz^3+A^2z^4$.
The corresponding identity $U_rf_r+V_rg_r=1$ has
\begin{align*}
 dU_r(z)={}&A^2c+(20A^4+8Ac^2)z
 +(26A^3c+12c^3)z^2-(12A^5+6A^2c^2)z^3,\\
 dV_r(z)={}&d-4A^2cz+(48A^4+22Ac^2)z^2
 +(12A^3c+6c^3)z^3.
\end{align*}
Let $\|\cdot\|_1$ denote the sum of the absolute values
of the coefficients. Exact substitution gives
\begin{align*}
 \|U\|_1+\|V\|_1&<1,\\
 \|U_r\|_1+\|V_r\|_1
 &=29725833191122856388735921607862706066534633887\\
 &<3\cdot10^{46}<e^{108}.
\end{align*}
Use the first identity for $|x|\le1$ and the second
for $z=1/x$, $|x|\ge1$. They imply
\[
 \Phi_\infty(Q):=
 \frac{\max\{|f(x(Q))|,|g(x(Q))|\}}
      {\max\{1,|x(Q)|\}^4}>e^{-108}.
\]
The local-height series
\[
 \lambda_\infty(Q)=\log\max\{1,|x(Q)|\}
   +\sum_{i\ge0}4^{-i-1}\log\Phi_\infty(2^iQ)
\]
therefore gives $\lambda_\infty(Q)>-36$.

The integer $n=212$ annihilates each of the following
finite reduction groups:
\[
\begin{array}{c|rrrrrrr}
q&3&47&199&211&227&821&877\\ \hline
\#E_{163}(\F_q)&4&53&212&212&212&848&848\\
{}[212]E_{163}(\F_q)&0&0&0&0&0&0&0
\end{array}
\]
This table can be checked by enumerating the values
$y^2+y$ and $x^3+Ax+B$ modulo $q$, followed by multiplication
of every point by $212$. Only the annihilation assertion
is needed. For a non-torsion $R$ in all the identity
components, $nR$ consequently belongs to the formal group
at each of these seven primes. Its $x$-denominator has
valuation at least two there. All other finite local
heights are nonnegative. Hence
\[
 n^2H(R)=H(nR)>-36+2\log(3\cdot47\cdot199\cdot211
                                      \cdot227\cdot821\cdot877)
 >\frac7{10000}\,n^2.
\]
Apply this to $R=2Q$ to obtain (*).

An upper bound for $H(P_{163})$ needs no height approximation.
If
\[
 M=\max\{4+4|A|+|c|,\ 1+2|A|+2|c|+A^2\},
\]
the integral homogeneous duplication polynomials imply
$h(x(2Q))\le4h(x(Q))+\log M$.
Iteration and the definition of $H$ give
\[
 H(P_{163})\le4^{-4}\bigl(h(x(16P_{163}))+\tfrac13\log M\bigr)
       <4.434<5.
\]
The rational number $x(16P_{163})$ is obtained by four exact
duplications; the displayed bound follows by integer
arithmetic and outward-rounded logarithms.
If $P_{163}=mQ$ with $m\ge2$, (*) would therefore imply
$m^2<200000/7<170^2$.

It remains to exclude divisibility by the primes less
than $170$. The following table gives, for each such prime
$\ell$, a good prime $q$, the order $N_q=\#E_{163}(\F_q)$,
and the nonzero point $[N_q/\ell]\overline P_{163}$.
Every row rules out $P_{163}\in\ell E_{163}(\Q)$, since
$[N_q]$ annihilates the whole reduction group.
\begin{center}\small
\begin{longtable}{rrrr}
\toprule
$\ell$&$q$&$N_q$&$[N_q/\ell]\overline P_{163}$\\
\midrule\endhead
2&3&4&(1,1)\\
3&2&3&(0,0)\\
5&59&60&(47,43)\\
7&13&14&(4,1)\\
11&109&110&(15,11)\\
13&103&104&(53,31)\\
17&67&68&(53,63)\\
19&37&38&(30,1)\\
23&137&138&(9,43)\\
29&463&464&(403,289)\\
31&433&434&(336,368)\\
37&73&74&(69,19)\\
41&41&41&(0,19)\\
43&167&172&(47,64)\\
47&53&47&(0,31)\\
53&47&53&(0,4)\\
59&353&354&(232,63)\\
61&1013&976&(925,607)\\
67&401&402&(309,62)\\
71&61&71&(0,36)\\
73&7883&7884&(4146,3929)\\
79&157&158&(25,145)\\
83&71&83&(0,12)\\
89&3203&3204&(2701,2961)\\
97&83&97&(0,76)\\
101&1009&1010&(461,631)\\
103&617&618&(66,397)\\
107&1283&1284&(1253,79)\\
109&1307&1308&(75,188)\\
113&131&113&(0,87)\\
127&761&762&(397,684)\\
131&113&131&(0,49)\\
137&6301&6302&(1862,1756)\\
139&277&278&(274,170)\\
149&1787&1788&(1369,1210)\\
151&173&151&(0,91)\\
157&3767&3768&(427,3491)\\
163&653&652&(550,461)\\
167&661&668&(120,422)\\
\bottomrule
\end{longtable}
\end{center}
The table uses only direct finite-field counts and the
Weierstrass group law. For example, at $q=2$ the point
$(0,0)$ is nonzero in a group of order three, which already
excludes divisibility by three.
The two good reduction orders $\#E_{163}(\F_3)=4$ and
$\#E_{163}(\F_{41})=41$ also show that rational torsion is zero.
Proposition~\ref{prop-selmer-cm163-analytic} proves rank one. The finite index
bound and the table now prove that $P_{163}$ is a generator.
\end{proof}
\subsection{The regulator in a fixed height convention}

\begin{lemma}[The canonical height of the marked generator]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cm163-height}\ignorespaces
For the point $P_{163}$ of Proposition~\ref{prop-selmer-cm163-generator}, in the
normalization $H=2\widehat h$ used in this paper,
\[
\begin{split}
4.330978493592122154211940488984003&<H(P_{163}),\\
H(P_{163})&<4.330978493592122154211940488984005.
\end{split} \] \end{lemma} \sourcecredit{The inputs are \citet[\S2, equations (2)--(4)
and Lemmas 1--2, pp.~277--278]{ser-CremonaSiksek2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-085}\ignorespaces
Exact doubling gives $Q=2P_{163}=(177955600,439616241481)$.
Its coordinates are integral and $2y(Q)+1$ is coprime to the
discriminant $-(7\cdot11\cdot19\cdot127)^6 163^3$.
Thus $Q$ has smooth reduction at every finite place. In the
normalization of Cremona--Siksek \cite[\S2, equations (2)--(4)
and Lemmas 1--2, pp.~277--278]{ser-CremonaSiksek2006}, its finite
local heights vanish, so $H(P_{163})=\lambda_\infty(Q)/4$.

Write $A=-75065352465446420$ and $B=7916029533155605844266842$,
and translate $X=x+R$ with $R=10^9$. For $x\le-R/3$ the
polynomial $4x^3+4Ax+4B+1$ is increasing and negative:
its value at the endpoint is
$-442716121663123448819181037/27$, and
$3(R/3)^2+A=774803942603660740/3>0$.
Every real point therefore has $X>2R/3>1$.
The translated $b$-invariants are
\[
\begin{split}
b_2&=-12000000000,\qquad b_4=5849869295069107160,\\
b_6&=-3668074472005591896622932631,\\
b_8&=2448980723668692506943277843109183600.
\end{split}
\]
Put $g(X)=X^4-b_4X^2-2b_6X-b_8$ and
$f(X)=4X^3+b_2X^2+2b_4X+b_6$. Since $g(X)/f(X)=X(2Q)>1$,
the archimedean correction function is $z(X)=g(X)/X^4$.
On putting $u=R/X$, its range is controlled on $0\le u\le3/2$ by
\[
Z(u)=1-\frac{b_4}{R^2}u^2-\frac{2b_6}{R^3}u^3
                         -\frac{b_8}{R^4}u^4.
\]
The exact Sturm chain of the monic normalization of
$Z-10^{-20}$ has signs
$(-,0,+,-,-)$ and $(-,+,+,+,-)$ at the two endpoints.
Both have two variations after zero entries are omitted, so there
is no root. Its value at zero is positive. The absolute coefficient
bound at $3/2$ is less than $100$. Hence
$10^{-20}<z<100$ on the real curve and $|\log z|<47$.

The local-height series is consequently
\[
H(P_{163})=\frac14\left(\log X(Q)+
       \sum_{k\ge0}\frac{\log z(X(2^kQ))}{4^{k+1}}\right).
\]
Evaluate the first $56$ terms in outward-rounded $8192$-bit
arithmetic, iterating $X\mapsto g(X)/f(X)$. Every denominator
and logarithm argument is positive. The omitted tail is at most
$47/(12\cdot4^{56})<7.544\cdot10^{-34}$.
Including arithmetic error gives
\[
H(P_{163})\in
[4.330978493592122154211940488984004\ \pm7.79\cdot10^{-34}],
\]
which lies strictly between the stated rational endpoints.
This uses an exact Sturm certificate and the displayed geometric tail, so that the decimal interval includes both truncation and arithmetic errors.
\end{proof}

\subsection{The exact quotient and the integral Heegner multiple}

\begin{theorem}[The full group and Heegner point]\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cm163-full}\ignorespaces
With the data in Theorem~\ref{thm-selmer-main-cm163},
\[
\frac{L'(E_{163},1)}{32\Omega_{163}H(P_{163})}=9,
\qquad \Sha(E_{163}/\Q)\simeq(\Z/3\Z)^2,
\qquad R=\pm96P_{163}.
\] \end{theorem} \sourcecredit{The inputs are \citet{ser-CremonaData}; \citet[pp.~632--633]{ser-ARS2006}; \citet[p.~2551]{ser-CST2014}; \citet[Theorem~1.1, pp.~2524--2525]{ser-CST2014}; \citet[Theorem~1.1]{ser-WWX2026}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-086}\ignorespaces
First we fix the integral trace and all normalization factors;
this also proves the exact quotient independently of rank-one
BSD. The character $\chi_d\circ N_{K/\Q}$ has exact ring-class
conductor $d$. At a prime dividing $d$, the residue norm from
the unramified quadratic algebra, or from the split algebra,
is onto. Its quadratic residue character is nontrivial on
maximal-order units and trivial on
$(\Z_p+p\mathcal O_{K,p})^\times$, since a scalar has square norm.
Away from $d$ it is unramified, and it is trivial on rational
ideles. Its quadratic extension is $K(\sqrt d)$.
The prime $163$ splits in $K$, $(d,163)=1$, and
$\mathcal O_d^\times=\{\pm1\}$.

The curve $E_0$ is the optimal curve $26569\mathrm a1$ in
Cremona's table \cite{ser-CremonaData}. The Manin constant is one
by Cremona's Theorem~5.2 in \citet[pp.~632--633]{ser-ARS2006}, which
applies below conductor $60000$; its sole exceptional label
$990\mathrm h3$ does not occur. Write
$\varphi_0^*\omega_0=c_0\,2\pi i f_0(z)\,dz$, so $c_0=1$.
Because the coefficients of $Z$ are $\pm1$, this is an integral
point, with no division by the class number. Its character law
places its twist $R$ in $E_{163}(K)$.

Proposition~\ref{prop-selmer-cm163-analytic} gives rank zero for
$F$. The anti-invariant part of $E_{163}(K)\otimes\Q$ is
therefore zero. The integral trace of $R$ lies in
$E_{163}(\Q)=\Z P_{163}$, so for some integer $n$,
$2R=nP_{163}$ modulo torsion. In the relative height for
$2\Theta$ used by the explicit Gross--Zagier formula,
\[
\widehat h_K(Z)=2H(R)=\frac{n^2}{2}H(P_{163});
\]
the convention is specified after equation (2--4) in
\citet[p.~2551]{ser-CST2014}.

For completeness the period comparison has no hidden factor two.
All real loci are connected. If $\Omega_0$ is the least positive
real period of $E_0$ and $i\Omega_0^-$ generates its purely
imaginary periods, their rectangular sublattice has index two.
Thus $I_0=\int_{E_0(\C)}i\omega_0\wedge\bar\omega_0
=\Omega_0\Omega_0^-$.
The twist isomorphism pulls $\omega_0$ back to
$\sqrt t\,\omega_t$ on the displayed minimal equations, giving
\[
\Omega_E=\Omega_0/\sqrt d,\qquad
\Omega_F=\Omega_0^-/\sqrt{3d},\qquad
I_0=\sqrt3d\,\Omega_E\Omega_F.
\]
Pulling back the area form gives
$(\deg\varphi_0)I_0=8\pi^2c_0^2\lVert f_0\rVert^2$ for the
unnormalized Petersson norm. The induced genus character is
$\chi_d\oplus\chi_{-3d}$, so its Rankin function is
$L(E,s)L(F,s)$, including the bad Euler factors.
Cai--Shu--Tian's formula
\cite[Theorem~1.1, pp.~2524--2525]{ser-CST2014}, with unit factor
one and no common-prime factor, now yields
\[
L'(E,1)L(F,1)=\frac{8\pi^2\lVert f_0\rVert^2}{\sqrt3d}
                  \frac{\widehat h_K(Z)}{\deg\varphi_0}.
\]
Cancel the degree and substitute the period and height identities:
\begin{equation}\label{eq-selmer-cm163-integral-denominator}
\frac{L'(E,1)}{\Omega_EH(P_{163})}\,
\frac{L(F,1)}{\Omega_F}=\frac{n^2}{2c_0^2},\qquad
Q_E:=\frac{L'(E,1)}{32\Omega_EH(P_{163})}
                       =\frac{n^2}{4096}.
\end{equation}
Here we used $L(F,1)/\Omega_F=64$, already proved in
Proposition~\ref{prop-selmer-cm163-analytic}.
The derivative enclosure, period enclosure, and
Lemma~\ref{lem-selmer-cm163-height} give
$|Q_E-9|<4.14\cdot10^{-10}<1/4096$.
Equation~\eqref{eq-selmer-cm163-integral-denominator} puts $Q_E$
in $4096^{-1}\Z$; hence $Q_E=9$ and $n=\pm192$.

In fact there is no torsion qualification in the final answer.
At two, which is inert in $K$, good reduction gives
$\#E(\F_4)=9$, since $a_2=0$. At thirteen, which splits in
$K$, it gives $\#E(\F_{13})=14$. Prime-to-residue-characteristic
torsion injects under reduction. These two counts rule out every
odd torsion prime over $K$. A point of order two would give a
root over $K$ of
\[
4x^3-300261409861785680x+31664118132622423377067369.
\]
This polynomial has no root modulo $41$: equivalently, the good
reduction group there has odd order $41$. It is therefore
irreducible over $\Q$. An irreducible cubic has no
root in a quadratic field. Thus $E(K)_{\rm tors}=0$ and
$R=\pm96P_{163}$.

Finally the full CM rank-one theorem
\cite[Theorem~1.1]{ser-WWX2026} identifies $Q_E$ with
$\#\Sha(E/\Q)$: the generator is primitive, rational torsion
is zero, and the Tamagawa product is $32$. Thus the full group
has order nine. Its perfect alternating Cassels--Tate pairing
forces its elementary divisors to occur in equal pairs, so it
is $(\Z/3\Z)^2$ rather than a cyclic group of order nine.
\end{proof}

The comparison with
\cite[Proposition~25.17 and Remark~25.18, pp.~332--339]{IIIBSpheres}
is now exact. There $a_{11}$ measures twice the twisted point
modulo torsion, so $|a_{11}|=192$ gives the multiple $96$ here.
The factor $q_{11}=576$ multiplies the absolute height attached
to $(O)$. Since $H=2\widehat h_O$ and the Tamagawa product is
$32$, it gives $576/(2\cdot32)=9$. This identifies the analytic
quotient. Corollary~25.19 there uses OpenAI's low-corank formula
\cite[Theorem~1.1]{ser-OpenAIBSD2026} to identify the group
order. We follow \cite[Theorem~21.4, pp.~94--95]{murm-Selmer}
in using the CM rank-one result above.

\begin{remark}[The residual-image argument at an inert prime]
\leavevmode\clubpenalty=10000\relax\label{rem-selmer-wwx-residual-image}\ignorespaces
The step in Proposition~15.4 of \citet[pp.~72--73]{ser-WWX2026}
concerning the residual image over the CM field needs
irreducibility upon restriction. One can deduce it from
the determinant without identifying the images over the CM
field and over $\Q$. For an odd prime $p$
inert in the CM field $K$, the field $K$ is unramified at $p$,
whereas every nontrivial subfield of $\Q(\zeta_p)$ is totally
ramified there. Hence $K\cap\Q(\zeta_p)=\Q$ and the residual
determinant on $G_K$ is onto $\F_p^\times$. The CM action makes
$E[p]$ a one-dimensional $\F_{p^2}$-space. If a line over
$\F_p$ were invariant under $G_K$, every scalar in its image
would lie in $\F_p^\times$, making every determinant a square.
This contradicts surjectivity. Thus the representation over
$K$ is irreducible, as required in that argument. This argument retains
the hypotheses of Theorem~1.1 of that paper. \end{remark} \sourcecredit{The inputs are \citet[pp.~72--73]{ser-WWX2026}.} %
\subsection{All eight nonzero classes as norm equations}

This subsection constructs representatives of every nonzero element of
the three-primary group in Theorem~\ref{thm-selmer-cm163-full}.
The norm equations for the degree-nine coverings use the octic field
of \cite[\S21.7, pp.~145--150]{IIIBGhostBSD}. For these and
the plane models see \cite[pp.~96--102]{murm-Selmer}.

\begin{lemma}[Two norm conditions and covering equations]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cm-three-norms}\ignorespaces
Let $E/k$ be an elliptic curve in characteristic zero whose action on
$V=E[3]$ has image of order $16$. Choose $T\ne O$, put
$F=k(E[3])$, $L=k(T)$ and $K=k(x(T))$, and let $U$ span the minus-one
eigenspace of the nonidentity element of $\operatorname{Gal}(F/L)$.
Let $\iota:L\hookrightarrow F$ be the embedding which sends $T$ to
$T+U$, and define
\[
 N(\alpha)=N_{L/K}(\alpha),\qquad
 J(\alpha)=\alpha N_{F/L}(\iota\alpha).
\]
The usual Weil-pairing descent map identifies $H^1(k,E[3])$ with
\begin{equation}
 \{\alpha\in L^\times/L^{\times3}:
              N(\alpha)\in K^{\times3},\quad J(\alpha)\in L^{\times3}\}.
 \label{eq-selmer-cm-norm-kernel}
\end{equation}
Write $f_T$ for the tangent function with divisor $3(T)-3(O)$,
normalized to have leading $y$ coefficient one, and $\ell_T$ for the
chord through $T,T+U,T-U$, with the same normalization. If
$N(\alpha)=a_\alpha^3$ and $J(\alpha)=b_\alpha^3$, the equations
\begin{equation}
 \alpha Z^3=f_T(P),\qquad
 N(Z)=\frac{x(P)-x(T)}{a_\alpha},\qquad
 J(Z)=\frac{\ell_T(P)}{b_\alpha}
 \label{eq-selmer-cm-cover-equations}
\end{equation}
for $P\in E$ and $Z\in L$ define, on the open set where the
displayed functions are nonzero, the open part of the three-covering
attached to $\alpha$. Equalities in $L$ and $K$ mean their scalar
coefficient equations over $k$. Smooth projective normalization gives
a geometrically connected genus-one curve with an unramified map of
degree nine to $E$. \end{lemma} \sourcecredit{The inputs are \citet[\S\S2--4]{ser-CFOSS2012}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-087}\ignorespaces
The order-$16$ image is a Sylow two-subgroup of
$\operatorname{GL}_2(\F_3)$ and is transitive on $V\setminus\{0\}$.
The stabilizer $H$ of $T$ has order two and fixes the affine line
$\{T,T+U,T-U\}$. A line not through zero has stabilizer of order six
in $\operatorname{GL}_2(\F_3)$; its intersection with the order-$16$
group therefore has order two. Thus the eight such affine lines and
the eight nonzero vectors are equivariantly identified with $G/H$.

Consider functions on the nonzero vectors with values in $\mu_3$,
including the determinant action on $\mu_3$. Pair-products over
$\{T,-T\}$ and products over the affine lines define a map to the
corresponding two permutation modules. Its kernel consists exactly of
linear forms on $V$, identified with $V$ by the Weil pairing. Indeed,
in additive notation the pair conditions make a function odd. If its
values at $e_1,e_2,e_1+e_2,e_1-e_2$ are $a,b,c,d$, two line
conditions give
\[
 a+c+d=0,\qquad b+c-d=0,
\]
so $c=a+b$ and $d=a-b$. Conversely every linear form satisfies all
the conditions. Since $3\nmid16$, averaging splits both the
kernel--image sequence and the inclusion of its image in the target.
Taking $H^1$ of the full absolute Galois group consequently preserves
the asserted kernel, including possible degree-zero connecting maps.
Shapiro's lemma and Kummer theory turn the two maps into $N$ and $J$.
The involution in $H$ exchanges $T+U$ and $T-U$, which proves the
formula for $J$.

The divisor and leading coefficient of the tangent and chord functions
give the exact identities
\[
 f_Tf_{-T}=(x-x(T))^3,\qquad
 f_Tf_{T+U}f_{T-U}=\ell_T^3.
\]
These identities give the equations in
\eqref{eq-selmer-cm-cover-equations}. To check compatibility, take
cube roots $Z$ of the tuple $f/\alpha$ over a separable closure of
$k(E)$. Its Kummer cocycle has trivial pair and line classes.
By the splitting above we can multiply $Z$ by a tuple of cube
roots of unity so that the cocycle takes values in $V$. Both
products then descend. They must be the prescribed roots since
neither $K(E)$ nor $L(E)$ contains a primitive cube root of unity:
the stabilizers contain a determinant-minus-one element and $E$ is
geometrically integral. The solutions thus form a torsor under $V$.

Over an algebraic closure, the classes of $f_T$ and $f_U$ in the
function field modulo cubes are independent. A relation would make a
divisor representing $aT+bU$ principal, and hence force $a=b=0$ in
$\F_3$. The covering is therefore connected of degree $3^2$.
The divisors of these functions are divisible by three, so the cover
is unramified. Riemann--Hurwitz gives genus one, and geometrically
the cover is multiplication by three. The descent convention is fixed
by $P\mapsto(f_T(P))_T$; changing the Weil-pairing convention negates
the class. This is also compatible with the general function-algebra
description of explicit descent in \cite[\S\S2--4]{ser-CFOSS2012}.
\end{proof}

For the rest of this subsection set
\begin{equation}
\begin{gathered}
 A=-75065352465446420,\qquad B=7916029533155605844266842,\\
 E:y^2+y=x^3+Ax+B,\qquad d=185801,\\
 K=\Q[a]/(a^4-21a^2-12),\qquad
 r=1430a^3+6634a^2+796a+3693,\\
 L=K[z]/(z^2-dr),\qquad F=L[w]/(w^2+3).
\end{gathered}
\label{eq-selmer-cm-torsion-fields}
\end{equation}
The following formulas specify the norm correspondence entirely:
\begin{equation}
\begin{split}
 \iota(a)&=w(7a/2-a^3/6),\\
 \iota(z)&=z\bigl(c(a)+w e(a)\bigr),\\
 c(a)&=2285/2+2091a/4-53a^2-97a^3/4,\\
 e(a)&=-503/2+3485a/4+35a^2/3-485a^3/12.
\end{split}
\label{eq-selmer-cm-iota}
\end{equation}
For $F/L$ conjugation sends $w$ to $-w$, and for $L/K$ it sends
$z$ to $-z$. Multiplication by the conjugate gives the norm,
so $N_{F/L}(w)=3$ and $N_{L/K}(z)=-dr$. Put
\[
\begin{split}
 \beta(a)&=199a^3/12-77a^2+37a/4+1617/2,\\
 s(a)&=-268a^3/3+1238a^2/3-40a+231,\\
 X&=d\beta(a),\qquad H=ds(a)z,\\
 m&=z(-89+655a/2+4a^2-91a^3/6).
\end{split}
\]
Writing $\eta=2y+1$ on $E$, the functions are
\begin{equation}
 f_T(x,y)=\frac{\eta-H-(6X^2+2A)(x-X)/H}{2},\qquad
 \ell_T(x,y)=\frac{\eta-H-m(x-X)}2.
 \label{eq-selmer-cm-tangent-chord}
\end{equation}

\begin{theorem}[The eight nonzero three-primary torsors]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cm163-explicit-torsors}\ignorespaces
In the fields \eqref{eq-selmer-cm-torsion-fields}, define
\begin{equation}
\begin{split}
 \alpha_1={}&\bigl(4430012-1887012a-206691a^2+85485a^3\\
 &\hspace{16mm}+(49212+2652a-2283a^2-123a^3)z\bigr)/4,\\
 \alpha_2={}&\bigl(360470-753519a-35925a^2+30814a^3\\
 &\hspace{16mm}+(5736-5669a-266a^2+263a^3)z\bigr)/2.
\end{split}
\label{eq-selmer-cm-small-alpha}
\end{equation}
Their pair-norm and line-norm cube roots are
\begin{equation}
\begin{split}
 a_1={}&-956+1728a+104a^2-80a^3,\\
 a_2={}&-1531/2+455a/4-32a^2-81a^3/4,\\
 b_1={}&36005+171813a/2-9758a^2-12559a^3/2\\
       &+(171+1575a/2-8a^2-73a^3/2)z,\\
 b_2={}&-5678+7342a-16441a^2/2-4415a^3/2\\
       &+(-42+151a+2a^2-7a^3)z.
\end{split}
\label{eq-selmer-cm-small-roots}
\end{equation}
For each
\[
 (e,f)\in\{(1,0),(2,0),(0,1),(0,2),(1,1),(2,2),(1,2),(2,1)\},
\]
substitute
\[
 \alpha=\alpha_1^e\alpha_2^f,\qquad
 a_\alpha=a_1^ea_2^f,\qquad b_\alpha=b_1^eb_2^f
\]
in \eqref{eq-selmer-cm-cover-equations}, using
\eqref{eq-selmer-cm-iota} and \eqref{eq-selmer-cm-tangent-chord}.
The resulting eight genus-one curves are everywhere locally soluble
and have no rational point. As torsors under the specified $E$, they
represent exactly the eight nonzero elements of
$\Sha(E/\Q)[3^\infty]$. Their classes are arranged in four inverse
pairs. The omitted pair $(0,0)$ gives the identity torsor $E$, with
covering map $[3]$ and rational point $O$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-088}\ignorespaces
We first verify that the field construction has the asserted
three-torsion interpretation. The quartic polynomial is irreducible:
$a^2=(21+\sqrt{489})/2$ has norm $-12$ in its real quadratic
subfield and is therefore not a square there. Also
$N_{K/\Q}(r)=-3\cdot163^2$, so $dr$ is not a square in $K$.
Thus $[L:\Q]=8$. At the positive real embedding of $a$, the
quantity $r$ is positive, so $L$ has a real embedding and does not
contain $\sqrt{-3}$.

Put $h=(-a^3+4a^2+3a)/6$. Exact reduction modulo
$a^4-21a^2-12$ gives
\[
 r(-a)=-3r(a)h(a)^2.
\]
In $(x,\eta)$ coordinates the two points
\[
 T=(d\beta(a),ds(a)z),\qquad
 U=(d\beta(-a),ds(-a)wzh(a))
\]
lie on $E$ and satisfy the third division polynomial. Their distinct
$x$ coordinates show that they are independent in $E[3]$.
The conjugates of $\beta(a)$ are distinct (its minimal polynomial
has degree four), so $X$ generates $K$ and $X,H$ generate $L$.
Addition identifies \eqref{eq-selmer-cm-iota} with
$T\mapsto T+U$ and gives the chord slope in
\eqref{eq-selmer-cm-tangent-chord}. Consequently $F$ contains all of $E[3]$.
The Weil pairing puts $\sqrt{-3}$ in the splitting field, while it
is absent from $L$. The splitting field therefore has degree exactly
$16$, and Lemma~\ref{lem-selmer-cm-three-norms} applies.

Direct multiplication in the displayed fields gives
\begin{equation}
 N(\alpha_i)=a_i^3,\qquad J(\alpha_i)=b_i^3\quad(i=1,2).
 \label{eq-selmer-cm-exact-norm-identities}
\end{equation}
These are exact polynomial identities. To check the local conditions
away from three, the only nonzero prime-ideal valuations of the two
elements are as follows. The pairs $(f,v)$ specify residue degree and
valuation, with repetitions displayed.
\begin{equation}
\begin{array}{c|r|l}
\text{element}&q&(f,v)\text{ for primes with nonzero valuation}\\\hline
\alpha_1&2&(1,6),(2,3),(2,3),(2,3)\\
 &17933885209&(1,3)\\\hline
\alpha_2&2&(1,6),(1,6)\\
 &17,137,269,7243&(1,3)\text{ at each listed prime}.
\end{array}
\label{eq-selmer-cm-ideal-valuations}
\end{equation}
In particular both principal ideals are cubes. The norm factorization
excludes any other support; exact ideal multiplication verifies each
valuation. At a good prime different from three the three-torsion
algebra is unramified, and these valuations give an unramified Kummer
class, which is the local elliptic Kummer condition. At
$7,11,19,127$ the curve has type $I_0^*$ and Tamagawa number two;
at $163$ it has type III and Tamagawa number two. Its local rational
group is three-divisible and has no three-torsion at each of these
additive primes. The local Euler characteristic and Tate duality
therefore give $H^1(\Q_q,E[3])=0$. The infinite place also imposes
no condition at the odd prime three.

Here is a complete finite verification at three. Eliminating $a$
from \eqref{eq-selmer-cm-torsion-fields} gives the polynomial
\begin{equation}
\begin{split}
 g(Z)={}&Z^8-54514013400Z^6-1200291609669753678Z^4\\
 &+16360274383516518448224Z^2
       -94992354397867270131202107.
\end{split}
\label{eq-selmer-cm-octic}
\end{equation}
It is Eisenstein at three. Since its degree is prime to three,
the unique completion $L_{\mathfrak p}$ is tamely totally ramified
of degree eight, $z$ is a uniformizer, and $\Z_3[z]$ is its integer
ring. For $U_i=1+z^i\mathcal O_{L_{\mathfrak p}}$,
the convergent logarithm gives $U_5^3=U_{13}$, because
$5>8/(3-1)$. Thus a unit is a cube precisely when its residue
modulo $z^{13}$ is one of
\begin{equation}
 \pm(1+c_1z+c_2z^2+c_3z^3+c_4z^4)^3,
       \qquad c_i\in\{0,1,2\}.
 \label{eq-selmer-cm-local-cube-table}
\end{equation}
The calculation takes place in
$(\Z/9\Z)[z]/(g,z^{13})$; its additive order is $3^{13}$.

Let $Q\in E(\Q_3)$ have $x(Q)=1/9$ and
$\eta(Q)=h_3/27$, where
\[
 h_3^2=4+324A+729(4B+1),\qquad h_3\equiv2\pmod3.
\]
Hensel lifting gives $h_3\equiv1784\pmod{3^8}$.
The formal parameter of $Q$ has valuation one. Since
$\#E(\F_3)=4$, its class generates $E(\Q_3)/3E(\Q_3)$.
Write $f_Q=f_T(Q)$. It has valuation $-24$ at $\mathfrak p$.
Exact arithmetic in the preceding finite quotient gives
\begin{equation}
\begin{split}
 \frac{\alpha_1}{f_Qz^{24}}&\equiv-(1+z^2)^3\pmod{z^{13}},\\
 \alpha_2&\equiv(1+z+z^2+2z^3+z^4)^3\pmod{z^{13}}.
\end{split}
\label{eq-selmer-cm-local-witnesses}
\end{equation}
Replacing $h_3$ by its displayed truncation preserves these residues:
after removing the valuation of $f_Q$, its error has valuation at
least $64$. The first congruence shows that $\alpha_1$ has the
Kummer class of $Q$, and the second shows that $\alpha_2$ has zero
local class. This proves local solubility everywhere.

It remains to distinguish the classes from rational points. For the
proved generator $G=(0,-2813543945482)$, the Kummer value is
\[
\begin{split}
 \alpha_G={}&-5627087890963/2\\
 &+(66996681983/2+16323175253a
                  -9030857605a^2/6-4607307397a^3/6)z.
\end{split}
\]
For a cubic residue character at a chosen place, remove the
power of the local uniformizer $q$ before reduction. This gives
a character on $L^\times/L^{\times3}$. Here $\omega$ is a primitive cube root
of unity in $\F_q$, and a character value $j$ means that raising the
element to $(q-1)/3$ gives $\omega^j$.
\begin{equation}
\begin{array}{r|r|r|r|ccc}
q&a&z&\omega&\alpha_G&\alpha_1&\alpha_2\\\hline
439&56&27&267&1&2&0\\
439&122&101&267&1&1&0\\
457&203&64&323&1&2&1
\end{array}
\label{eq-selmer-cm-three-characters}
\end{equation}
All entries satisfy the defining field equations and are units at
the chosen primes. The character matrix has determinant $-1$ in
$\F_3$. Hence $\alpha_G,\alpha_1,\alpha_2$ are independent global
cube classes. The image of $E(\Q)/3E(\Q)$ is exactly the line
generated by $\alpha_G$. Therefore the images of
$\alpha_1,\alpha_2$ are independent in $\Sha(E)[3]$.
Theorem~\ref{thm-selmer-cm163-full} says that this group has
dimension two and is the whole three-primary group. The eight
listed combinations are consequently all its nonzero classes.
Their curves have local points by the Selmer condition and have no
rational point by nontriviality of their Sha classes.

The displayed ideal valuations, complete description of the finite cube table, and three residue characters are sufficient finite witnesses for each step. No class-group or unit-group completeness assumption enters these checks. 
\end{proof}

\begin{corollary}[All classes and four underlying genus-one curves]
\leavevmode\clubpenalty=10000\relax\label{cor-selmer-cm163-four-curves}\ignorespaces
The eight nonzero torsors constructed in
Theorem~\ref{thm-selmer-cm163-explicit-torsors} exhaust the
nonzero classes of the whole group $\Sha(E/\Q)$.
As smooth projective curves over $\Q$, they give exactly four
isomorphism classes, represented by
\[
 T_1,\qquad T_2,\qquad T_1+T_2,\qquad T_1-T_2,
\]
where $T_i$ is the class represented by $\alpha_i$.
These are precisely the everywhere locally soluble genus-one
curves without a rational point whose Jacobian is
$\Q$-isomorphic to $E$. Including the identity gives five
underlying curve classes, with $E$ the only one having a
rational point.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-089}\ignorespaces
Theorem~\ref{thm-selmer-cm163-full} identifies the whole group
with its already constructed three-primary subgroup.
A genus-one curve $C$ is canonically a torsor under
$\operatorname{Pic}^0(C)$, via its identification with
$\operatorname{Pic}^1(C)$. Specifying an isomorphism of its
Jacobian with $E$ therefore specifies an $E$-torsor class.
An isomorphism of underlying curves induces an identity-preserving
Jacobian isomorphism, and is equivariant for this induced map.
Conversely, changing the torsor action by an automorphism of
$E$ does not change the underlying curve. Thus forgetting the
Jacobian identification gives exactly
\[
 \Sha(E/\Q)/\operatorname{Aut}_{\Q}(E,O).
\]
Translations introduce no further identifications: they act
trivially on the induced map on $\operatorname{Pic}^0$.
Here $j(E)=-262537412640768000$ is neither zero nor $1728$,
so $\operatorname{Aut}_{\Q}(E,O)=\{1,-1\}$.
Every nonzero class has order three and differs from its
negative. The eight classes form exactly four sign orbits,
with the stated representatives. The zero class is the fifth
orbit and is represented by $E$. A rational point trivializes
a torsor, so no nonzero class has such a point.
\end{proof}
\subsection{The four plane cubics as eight nonzero classes}
\label{sec-selmer-cm163-planes}

The four cubics $F_i$ in
Proposition~\ref{prop-selmer-cm163-tensors} admit two opposite
Jacobian identifications. We now identify the resulting
eight classes, including their quotient by the rational-point
Kummer line.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cm163-plane-classes}\ignorespaces
Let
\[
 E_{163}:\ y^2+y=x^3-75065352465446420x
                         +7916029533155605844266842.
\]
The four smooth plane cubics $F_i=0$ of
Proposition~\ref{prop-selmer-cm163-tensors}, each with its
two opposite Jacobian identifications with $E_{163}$,
represent eight distinct nonzero elements of
$\Sha(E_{163}/\Q)[3]$. Each cubic has a point over every
completion of $\Q$ and has no rational point.
\end{theorem}

We use the degree-three polarization, not just the
unpolarized curve. If $D_C$ is a hyperplane section,
the map $R\mapsto[3R-D_C]$ gives a three-covering and
hence a class in $H^1(\Q,E[3])$.

\begin{lemma}[Determinants and the covering class]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-translation-determinant}\ignorespaces
Let $L$ be a field of characteristic zero, let
$0\ne T\in E[3](L)$, and let $M\in\operatorname{GL}_3(L)$
represent translation by $T$ on a polarized smooth
plane cubic with Jacobian $E$. The class of
$\det M$ in $L^\times/L^{\times3}$ is the image of
the covering class under the Weil pairing with $T$,
up to the global inverse convention.
For $E:y^2+y=x^3+Ax+B$, this character sends the
Kummer class of a rational point $P$ to
\begin{equation}\label{eq-selmer-tangent-descent}
 f_T(P),\qquad
 f_T(x,y)=y-y_T-
       \frac{3x_T^2+A}{2y_T+1}(x-x_T),
\end{equation}
when $P\notin\{O,T\}$. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~2.3, p.~12, and \S7, p.~33]{ser-CFOSS2012}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-090}\ignorespaces
First embed $E$ by $|3O|$. The line through $O,T,-T$
is invariant under translation by $T$. If a matrix
lift $M_0$ satisfies $M_0^3=cI$, that line supplies
an $L$-rational eigenvalue $\beta$ of the dual matrix,
with $\beta^3=c$. A repeated eigenvalue would give
a projective fixed line, which must meet the cubic
over an algebraic closure. This would give a fixed
point of a nonzero translation. Thus the eigenvalues
are $\beta,\beta\zeta_3,\beta\zeta_3^2$, and the
normalized lift $N_T=M_0/\beta$ has cube and
determinant one.

Choose a geometric flex to identify the given
polarized cubic with this standard model, by a
projective matrix $A_0$. Its descent cocycle is a
translation $\xi_\sigma\in E[3]$. Write
$M=bA_0^{-1}N_TA_0$. The scalar commutator of two
translation lifts is their Weil pairing, so Galois
invariance of $M$ gives
$\sigma(b)/b=e_3(\xi_\sigma,T)$, with the possible
inverse depending only on the convention for the
descent cocycle. Since $\det M=b^3$, this is exactly
the Kummer cocycle of $\det M$.

The tangent line at $T$ has triple intersection
there. Thus \eqref{eq-selmer-tangent-descent} has
divisor $3(T)-3(O)$. Its pullback under $[3]$ is the
cube of a function $g_T$ defined over $L$: the
divisor is principal, and comparison of the leading
coefficients at $O$ makes the remaining scalar a
cube. Translation by $S\in E[3]$ multiplies $g_T$
by $e_3(S,T)$, up to the same inverse convention.
If $3Q=P$, then $g_T(Q)^3=f_T(P)$; applying Galois
gives the claimed Kummer character. This is the
normalization in
\citet[Proposition~2.3, p.~12, and \S7, p.~33]{ser-CFOSS2012};
the determinant interpretation also appears in their
\S8.2, p.~38.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-cm163-plane-classes}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-091}\ignorespaces
Write
\[
A=-75065352465446420,\qquad
B=7916029533155605844266842.
\]
The Hessian identities
in Proposition~\ref{prop-selmer-cm163-tensors} identify
the Jacobian of each cubic with $E_{163}$ and give
discriminant
$-7^6\,11^6\,19^6\,127^6\,163^3$.
At the five primes dividing it, the following
residue points lie on the respective cubics and
have a nonzero partial derivative:
\[
\begin{array}{c|ccccc}
 &7&11&19&127&163\\ \hline
F_1&(0,3,1)&(0,10,1)&(0,1,1)&(0,62,1)&(0,3,1)\\
F_2&(0,0,1)&(0,4,1)&(0,2,1)&(0,89,1)&(0,144,1)\\
F_3&(4,0,1)&(0,1,1)&(0,18,1)&(0,118,1)&(0,114,1)\\
F_4&(0,4,1)&(0,6,1)&(0,6,1)&(0,61,1)&(0,88,1).
\end{array}
\]
Each assertion follows by substitution in the ten
displayed coefficients. Hensel's lemma gives local
points. At any other finite prime the smooth
genus-one reduction has a point by the Hasse--Weil
bound $p+1-2\sqrt p>0$, and it lifts. An odd-degree
homogeneous equation has a real projective zero.
This proves everywhere local solubility.

Consider the explicit field
\begin{equation}\label{eq-selmer-cm163-slope-field}
 L=\Q(s),\qquad
 f(s)=s^8+18As^4+27(4B+1)s^2-27A^2=0.
\end{equation}
It is a field: modulo $41$ one has
$s^{41^8}=s$ and $s^{41^4}-s=39s$ in
$\F_{41}[s]/(\bar f)$, with
$\gcd(\bar f,39s)=1$. Since the only prime
divisor of eight is two, this is the finite-field
irreducibility criterion. Direct reduction modulo
$f$ shows that
\begin{equation}\label{eq-selmer-cm163-slope-point}
 T=\left(\frac{s^2}{3},
         \frac{s^3}{6}+\frac{A}{2s}-\frac12\right)
\end{equation}
lies on $E_{163}$, satisfies its third division
polynomial, and has tangent slope $s$.
The polynomial $f$ has a real root because
$f(0)<0$ and its leading coefficient is positive.
Thus $L$ has a real embedding and does not contain
$\zeta_3$. Nondegeneracy of the Weil pairing implies
$E_{163}[3](L)=\langle T\rangle$.

Here is an exact construction of translation
matrices, entirely in the displayed field.
For each $F=F_i$, form $H=-\tfrac12\det(\partial_r
\partial_tF)$ and $G=H+4s^2F$. Solve the eleven
linear equations
\begin{equation}\label{eq-selmer-cm163-translation-kernel}
 \operatorname{tr}Z=0,\qquad
 \sum_{r,t=1}^3 Z_{rt}X_t\frac{\partial G}{\partial X_r}=0
\end{equation}
for the nine entries of $Z$; the second equality
means equality of the ten cubic coefficients.
For every $i$ the kernel is two-dimensional.
For a basis $Z_1,Z_2$, set
$q_{rt}=\operatorname{tr}(Z_rZ_t)$. The quadratic
$q_{11}a^2+2q_{12}ab+q_{22}b^2$ has two distinct
isotropic lines over $L$. Choose a corresponding
nonzero $M=aZ_1+bZ_2$. Multiplication and
coefficient comparison give
\begin{equation}\label{eq-selmer-cm163-translation-identities}
 \det M\ne0,\qquad
 M^3=(\det M)I,\qquad F(MX)=(\det M)F(X).
\end{equation}
These calculations use only rational arithmetic
in $\Q[s]/(f)$; in particular they require no
class-group bound. The first two trace equalities
also make the matrix-cube identity an immediate
Cayley--Hamilton check.

For a short check, the eleven-by-nine matrix in
\eqref{eq-selmer-cm163-translation-kernel} has rank seven
already at $s=10$ modulo $439$. Over $L$, substitution gives
two independent solutions $M,M^2$. In that basis the trace of
$(aM+bM^2)^2$ is $6ab\det M$, giving the two lines.
The determinant of $M$ is the multiplier of its
action on the ambient volume form, while its
multiplier on the cubic equation is also $\det M$.
Thus its multiplier on the invariant differential
of the cubic is one. A characteristic-zero
automorphism of a genus-one curve with this
multiplier is a translation. It has order three
and is nontrivial, because a scalar matrix of
trace zero would be zero. Hence it is translation
by $T$ or $-T$. Replacing $M$ by $M^2$ reverses it.

To distinguish the covering classes, specialize
at the simple roots $s=10,132$ modulo $439$ and
$s=26$ modulo $607$. Use the primitive cube roots
$267$ and $396$ in the two residue fields,
respectively. Encode a nonzero residue $a$ by
the exponent of $a^{(p-1)/3}$ relative to this
root. Orienting the four matrices as just
described gives
\begin{equation}\label{eq-selmer-cm163-plane-characters}
\begin{array}{c|rrr|c}
 &(439,10)&(439,132)&(607,26)&\text{characters}\\ \hline
\det M_1&329&362&75&(0,2,0)\\
\det M_2&123&151&418&(1,0,0)\\
\det M_3&67&297&223&(1,2,0)\\
\det M_4&69&104&515&(2,2,0)\\
f_T(-P_{163})&169&76&453&(1,1,2).
\end{array}
\end{equation}
Only the character column is intrinsic up to sign. Scaling
multiplies the determinant by a cube. Given the indicated
characters, the displayed residues can be obtained simultaneously
by choosing the scalar at the three distinct primes by CRT.
The last row follows directly from
$-P_{163}=(0,2813543945481)$ and
\eqref{eq-selmer-cm163-slope-point}.

The four determinant vectors and their negatives
are exactly the eight nonzero vectors in the
plane with third coordinate zero. The
rational-point Kummer image is generated by
$P_{163}$, by
Proposition~\ref{prop-selmer-cm163-generator}.
The point $-P_{163}$ generates the same Kummer line.
Its character line is generated by $(1,1,2)$ and
intersects that plane only at zero.
Consequently the eight signed covering classes
are distinct and nonzero modulo the rational
Kummer image. Lemma~\ref{lem-selmer-translation-determinant}
and the three-Selmer exact sequence transfer
this conclusion to $\Sha(E_{163})[3]$.
A rational point would make the unpolarized
torsor class zero, proving the last assertion.
\end{proof}

\begin{remark}[The finite inversion mass]
\leavevmode\clubpenalty=10000\relax\label{rem-selmer-inversion-mass}\ignorespaces
For the abstract inversion action on
$\Sha(E_{163})\simeq(\Z/3)^2$, the quotient groupoid has
one fixed object and four free orbits. Its mass, the sum
of the reciprocals of the stabilizer orders, is
$1/2+4=9/2$.
This identity concerns the finite set of Sha classes with
the specified inversion action. The automorphism group of
an unpointed torsor also contains every translation by
$E_{163}(\Q)\simeq\Z$, so the same finite mass is not the
mass of the groupoid of unpointed curves with all their
automorphisms.
\end{remark}
\subsection{The two Selmer groups at the ramified CM prime}
\label{sec-selmer-cm163-ramified}

We compute both isogeny Selmer groups by the integral annihilator
of \cite[\S21.6, pp.~141--145]{IIIBGhostBSD} and
\cite[pp.~103--106]{murm-Selmer}. The proof does not assume
finiteness of either Tate--Shafarevich group.
Throughout this subsection put
\[
 p=163,\qquad f=185801=7\cdot11\cdot19\cdot127,\qquad
 d=-163,\qquad E=E_{163},\qquad E'=E^{(d)}.
\]
Here $E$ is the curve in \eqref{eq-selmer-cm163-curve}.  The symbol
$K_{\rm CM}$ below denotes $\Q(\sqrt{-163})$, and is distinct from the
Heegner field $\Q(\sqrt{-3})$ used in the preceding subsection.
Let $\omega:G_\Q\to\F_p^\times$ be the mod-$p$ cyclotomic character,
and let $\chi_f$ be the quadratic character of $\Q(\sqrt f)$.
Our convention is
$\Sel^\phi(E)\subset H^1(\Q,E[\phi])$ for an isogeny
$\phi:E\to E'$.

\begin{theorem}[The ramified isogeny Selmer groups]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cm163-ramified}\ignorespaces
There is a rational $163$-isogeny $\phi:E\to E'$ obtained from the
CM endomorphism $\sqrt{-163}$.  Its kernel and dual kernel have
characters
\[
 \alpha=\omega^{122}\chi_f,\qquad
 \delta=\omega^{41}\chi_f=\omega\alpha^{-1}.
\]
For global minimal differentials,
$\phi^*\omega_{E'}=\pm\omega_E$.  The local ratios are
\[
 c_v(\phi)=
 \frac{\#\bigl(E'(\Q_v)/\phi E(\Q_v)\bigr)}
      {\#E(\Q_v)[\phi]}
 =\begin{cases}1,&v\text{ finite},\\1/163,&v=\infty.\end{cases}
\]
Both rational isogeny kernels are trivial, and
\[
 \Sel^\phi(E)=0,\qquad
 \#\Sel^{\widehat\phi}(E')=163,\qquad
 \Sha(E)[163^\infty]=\Sha(E')[163^\infty]=0.
\]
The last assertions do not assume that either whole
Tate--Shafarevich group is finite.
\end{theorem}

\begin{lemma}[Orientation, character, and local ratios]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cm163-ramified-character}\ignorespaces
The isogeny, characters, differential factor, and local ratios in
Theorem~\ref{thm-selmer-cm163-ramified} have the stated values. \end{lemma} \sourcecredit{The inputs are \citet[\S3, formulas preceding Definition~3.3]{ser-MillerStoll2013Ramified}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-092}\ignorespaces
Write $E:y^2+y=x^3+Ax+B$ and $b=B+1/4$.  The integral twist is
\[
 E':y^2+y=x^3+d^2Ax+\frac{d^3(4B+1)-1}{4},
\]
with Weierstrass coefficients
\[
 [0,0,1,-1994411349654445932980,
                   -34282321152625040543241094273661].
\]
The discriminants of these two displayed equations are
$-f^6p^3$ and $-f^6p^9$.  Every positive discriminant valuation is
less than twelve; hence both integral equations are minimal.
The curve has CM by
$\mathcal O=\Z[(1+\sqrt{-163})/2]$.
In completed-square coordinates $Y=y+1/2$, the twist isomorphism is
\[
 \theta:E'\longrightarrow E,\qquad
 (x,Y)\longmapsto\left(x/d,Y/(d\sqrt d)\right),
 \qquad \theta^*\omega_E=\sqrt d\,\omega_{E'}.
\]
Choose the CM endomorphism $a=\sqrt d$ with
$a^*\omega_E=\sqrt d\,\omega_E$.  Conjugation changes the signs
of both $a$ and $\theta$, so $\phi=\theta^{-1}a$ is defined over
$\Q$.  Its degree is $163$ and its differential factor is one;
changing the choice of $a$ changes only its sign.

Here is the complete local reduction calculation.  The columns
$v(A),v(b),v(\Delta)$ refer to the completed-square equation; the
last column gives the pair of Tamagawa numbers.
\begingroup
\setlength{\arraycolsep}{2.5pt}
\[
\begin{array}{c|c|c|c|c|c}
q&(v(A),v(b),v(\Delta))_E
 &(v(A),v(b),v(\Delta))_{E'}
 &\text{type of }E&\text{type of }E'&(c_q(E),c_q(E'))\\ \hline
2&(2,-2,0)&(2,-2,0)&I_0&I_0&(1,1)\\
3&(0,0,0)&(0,0,0)&I_0&I_0&(1,1)\\
7,11,19,127&(2,4,6)&(2,4,6)&I_0^*&I_0^*&(2,2)\\
163&(1,2,3)&(3,5,9)&III&III^*&(2,2)
\end{array}
\]
\endgroup
At $q\mid f$, divide $A$ by $q^2$ and $b$ by $q^3$ and reduce.
The residual cubic is $X^3+a_qX$; its coefficients on the two
curves are, respectively,
\[
\begin{array}{c|rrrr}
 q&7&11&19&127\\ \hline
 a_q(E)&4&4&6&18\\
 a_q(E')&2&5&4&87
\end{array}
\]
Each cubic has exactly the root $0$ and is separable, giving
$c_q=1+1=2$.  Equivalently, the two residual cubics are identified
by $X\mapsto dX$.  At $163$, the displayed valuations give the
types $III$ and $III^*$ and their component order two.
At every other finite prime the discriminant is a unit.
The finite local index formula is the Tamagawa ratio multiplied
by the inverse absolute value of the minimal differential factor
\citep[\S3, formulas preceding Definition~3.3]{ser-MillerStoll2013Ramified}.
Consequently every finite local ratio is one.

To fix the real orientation, first note that $\mathcal O$ has
class number one.  The Minkowski bound is
$(2/\pi)\sqrt{163}<9$, and $2,3,5,7$ are inert.  The only
integral ideals of norm at most eight are thus $\mathcal O$ and
$(2)$, both principal.  Put $\tau=(1+i\sqrt{163})/2$.
For the lattice $\mathcal O$, the Eisenstein invariants
$g_2(\mathcal O),g_3(\mathcal O)$ are positive real numbers:
$q=e^{2\pi i\tau}=-e^{-\pi\sqrt{163}}$ has $|q|<10^{-6}$,
and the absolute deviations of the normalized series $E_4,E_6$
from one are bounded by
\[
 \frac{240|q|}{1-16|q|}<1,\qquad
 \frac{504|q|}{1-64|q|}<1.
\]
Indeed $\sigma_3(n)\le n^4\le16^{n-1}$ and
$\sigma_5(n)\le n^6\le64^{n-1}$ for $n\ge1$.
The period lattice of $E$ is $c\mathcal O$.  Since $A<0$ and
$b>0$, the identities
\[
 c^{-4}g_2(\mathcal O)=-4A>0,\qquad
 c^{-6}g_3(\mathcal O)=-4b<0
\]
show that $c^{-2}$ is negative real, so $c$ is purely imaginary.
Every class in $\mathcal O/(\sqrt{-163})\simeq\F_{163}$ has an
integer representative.  Therefore the classes in
\[
 (c/\sqrt{-163})\mathcal O\big/c\mathcal O
\]
have real representatives.  All $163$ points of $E[\phi]$ are
real.  Both real groups are connected because the discriminants
are negative, and the isogeny is surjective on these circles.
Thus $c_\infty(\phi)=1/163$; integration also gives
$\Omega_{E'}/\Omega_E=1/163$.

It remains to determine the global character, including its
quadratic factor.  Let $\alpha_0$ be the character on the
ramified kernel of $E_0=[0,0,1,-2174420,1234136692]$.
The module $E_0[p]$ is free of rank one over
$\mathcal O/p\mathcal O\simeq\F_p[\varepsilon]/(\varepsilon^2)$.
Over $G_{K_{\rm CM}}$, its matrices commute with a nonzero
nilpotent matrix, so both diagonal characters are $\alpha_0$.
The determinant is $\omega$, and hence
$\alpha_0^2=\omega$ on $G_{K_{\rm CM}}$.
It follows that $\alpha_0^2/\omega$ is either trivial or
$\chi_{K_{\rm CM}}$.  Complex conjugation fixes the real
kernel and has cyclotomic value $-1$, so the second possibility
holds.  Since
$\chi_{K_{\rm CM}}=\omega^{81}$, we obtain
$\alpha_0^2=\omega^{82}$.
The character $\eta=\alpha_0\omega^{-41}$ is therefore quadratic,
odd, and unramified at all finite primes other than $163$.
The unique such quadratic character is
$\chi_{K_{\rm CM}}$: a squarefree quadratic discriminant
supported only at $163$ is $-163$.
Thus $\alpha_0=\omega^{122}$.
Twisting by $f$ gives $\alpha=\omega^{122}\chi_f$; the Weil
pairing gives $\delta=\omega\alpha^{-1}=\omega^{41}\chi_f$.
Both characters are nontrivial on inertia at $163$, since their
exponents are nonzero modulo $162$.  Neither rational kernel
contains a nonzero point.
\end{proof}

\begin{lemma}[An integral class-group annihilator]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cm163-stickelberger}\ignorespaces
Put $M=163f=30285563$, $F=\Q(\zeta_M)$, and
\[
 \Theta_M=\frac1M\sum_{\substack{1\le a<M\\(a,M)=1}}
                         a\sigma_a^{-1},
 \qquad \sigma_a(\zeta_M)=\zeta_M^a.
\]
Then the integral element $(2-\sigma_2)\Theta_M$ acts as
$109\in\F_{163}^\times$ on the $\delta$-component of
$\operatorname{Cl}(F)[163]$.  That component is zero. \end{lemma} \sourcecredit{The inputs are \citet[Theorem, pp.~151--153]{ser-Yogananda2000Ramified}; \citet[\S3, Theorem~1(a),(b)]{ser-Greither2021Ramified}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-093}\ignorespaces
Multiplication by two permutes the reduced residue classes
modulo the odd integer $M$.  Comparing the coefficient of
$\sigma_a^{-1}$ gives the exact integral identity
\begin{equation}\label{eq-selmer-cm163-integral-stickelberger}
 (2-\sigma_2)\Theta_M
   =\sum_{\substack{M/2<a<M\\(a,M)=1}}\sigma_a^{-1}.
\end{equation}
Stickelberger's theorem, in its arbitrary-conductor form,
says that this element annihilates the class group
\citep[Theorem, pp.~151--153]{ser-Yogananda2000Ramified}.
In \citet[Theorem~1(a),(b), p.~160]{ser-Greither2021Ramified}
take $b=2$ and negate $(\sigma_2-2)\Theta_M$.
On the indicated component,
\[
 \delta(\sigma_a^{-1})
       =a^{-41}\chi_f(a)=a^{121}\chi_f(a)\pmod {163}.
\]
Since $f\equiv1\pmod4$ is squarefree, $\chi_f(a)=(a/f)$ is
the Jacobi symbol.  If $w_r$ is the least nonnegative residue
of $r^{121}$ modulo $163$, direct integer summation gives
\begin{equation}\label{eq-selmer-cm163-annihilator-integer}
 \sum_{\substack{15142781<a<30285563\\(a,30285563)=1}}
              (a/185801)\,w_{a\bmod163}=110786
       \equiv109\pmod {163}.
\end{equation}
There are $11022480$ nonzero terms.  For specificity, the
entire integer calculation is the following finite algorithm;
all variables are integers, and modular powers are computed
by repeated squaring.
\begin{quote}\ttfamily\small
total := 0; count := 0\par
for a := 15142782 to 30285562:\par
\quad if gcd(a,30285563) = 1:\par
\qquad total := total + Jacobi(a,185801) * powmod(a,121,163)\par
\qquad count := count + 1\par
assert (total,count) = (110786,11022480).
\end{quote}
One can check the sum independently by grouping $a=r+163k$
for $1\le r\le162$ and summing the periodic Jacobi signs
over the permitted interval of $k$.
An additional normalization check gives
$\delta(2)=18$ and
$B_{1,\chi_f\widetilde\omega^{121}}\equiv146\pmod {163}$,
where $\widetilde\omega$ is the Teichm\"uller lift.
Their product $(2-18)146$ is again $109$ modulo $163$.
For this last check the numerator of the Bernoulli sum must be
computed modulo $163^2$, because its denominator is $M$:
the numerator is $26080\pmod {163^2}$, and
$(26080/163)f^{-1}=146\pmod {163}$.
The nonzero scalar in
\eqref{eq-selmer-cm163-annihilator-integer} and the
annihilation theorem force the asserted component to vanish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-cm163-ramified}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-094}\ignorespaces
The first assertions follow from
Lemma~\ref{lem-selmer-cm163-ramified-character}.
Set $L=\Q(\zeta_p,\sqrt f)$ and
$S=\{7,11,19,127,163\}$.
Then $[L:\Q]=324$ is prime to $p$, both kernel characters are
trivial over $L$, and inflation--restriction followed by
Kummer theory identifies the global cohomology classes
unramified away from $S$ with
\[
 L(S,p)^\delta,\qquad
 L(S,p)=\{u\in L^\times/L^{\times p}:
                  v_{\mathfrak q}(u)\equiv0\pmod p
                    \text{ for }\mathfrak q\nmid S\}.
\]
To check the character, the Kummer module has its natural
$\omega$-twist, whereas $E[\phi]$ has twist $\alpha$;
invariants therefore select $\omega\alpha^{-1}=\delta$.
Every Selmer class lies in this group: at a good prime
different from $p$, its local Kummer image is unramified.
Compare \citet[\S2, (2.2)]{ser-MillerStoll2013Ramified},
interchanging the two isogenies and passing from the field of
a nonzero dual kernel point to the prime-to-$p$ extension $L$.

Consider the valuation map at the primes above $S$.  Its target
is a sum of permutation $\F_p[\Gal(L/\Q)]$-modules.
The $\delta$-component of such a summand can be nonzero only
if $\delta$ is trivial on the decomposition group of that prime.
For $q\mid f$, $\omega$ is unramified and $\chi_f$ is
nontrivial on inertia. At $p$, inertia acts by $\omega^{41}$,
also nontrivial.
Consequently no summand has a $\delta$-component.  Since
$324$ is invertible modulo $p$, taking character components
is exact.  Thus
\[
 L(S,p)^\delta=L(\varnothing,p)^\delta.
\]
The ideal factorization of a representative gives the exact
sequence
\[
 0\longrightarrow\mathcal O_L^\times/\mathcal O_L^{\times p}
 \longrightarrow L(\varnothing,p)
 \longrightarrow\operatorname{Cl}(L)[p]\longrightarrow0.
\]
The character $\delta$ is odd.  For a unit $u$ in the CM field
$L$, every conjugate of $u/\bar u$ has absolute value one;
it is therefore a root of unity.  Hence the odd part of the
unit module modulo $p$ comes entirely from roots of unity.
Its only possible nonzero $p$-component is $\mu_p$, with
character $\omega$.  The characters $\delta$ and $\omega$
are different: $\delta$ is nontrivial on
$\Gal(L/\Q(\zeta_p))$, whereas $\omega$ is trivial there.
The unit $\delta$-component is zero, and we have obtained
\[
 \Sel^\phi(E)\hookrightarrow\operatorname{Cl}(L)[p]^\delta.
\]
The field $L$ is contained in $F=\Q(\zeta_{pf})$ and
\[
 [F:\Q]=22044960,\qquad [F:L]=68040,
 \qquad 163\nmid68040.
\]
Extension of ideals from $L$ to $F$ is injective on the
$p$-torsion class group: composing with the norm multiplies
by $68040$.  It respects the characters.
Lemma~\ref{lem-selmer-cm163-stickelberger} now gives
$\Sel^\phi(E)=0$.

Cassels' isogeny ratio formula, with the convention fixed above,
is
\[
 \frac{\#\Sel^\phi(E)}{\#\Sel^{\widehat\phi}(E')}
 =\frac{\#E(\Q)[\phi]}{\#E'(\Q)[\widehat\phi]}
                      \prod_v c_v(\phi)
 =\frac1{163};
\]
see \citet[\S6, formula preceding Lemma~6.2]{ser-MillerStoll2013Ramified}.
This proves the stated size of the dual Selmer group.
The two Kummer exact sequences give
\[
 E'(\Q)=\phi E(\Q),\qquad \Sha(E)[\phi]=0,
\]
and
\[
 0\longrightarrow E(\Q)/\widehat\phi E'(\Q)
 \longrightarrow\Sel^{\widehat\phi}(E')
 \longrightarrow\Sha(E')[\widehat\phi]\longrightarrow0.
\]
By Proposition~\ref{prop-selmer-cm163-generator},
$E(\Q)=\Z P_{163}$.  As
$\widehat\phi\phi=[163]$, the left group in the last sequence
is $E(\Q)/163E(\Q)$, of order $163$.
It exhausts the dual Selmer group, so
$\Sha(E')[\widehat\phi]=0$.
Both isogenies are thus injective on the respective
Tate--Shafarevich groups.  Their composites are multiplication
by $163$, proving that both groups have trivial $163$-torsion.
Any nonzero element of a $163$-primary torsion group has a
multiple of order $163$; the two entire primary groups
therefore vanish.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-miller-stoll-ramified}\ignorespaces
The descent mechanism is the classical isogeny method of
\citet[Example~7.4]{ser-MillerStoll2013Ramified}, who treat
the untwisted curve $26569\mathrm a1$.  Here the quadratic twist
introduces the character $\chi_f$, and the explicit integral
annihilator computes the required component without computing
the full class group of the degree-$22044960$ cyclotomic field. \end{remark}
\subsection{Residual representations and an integral ring-class descent}
\label{sec-selmer-cm163-ring-class}

For the four primes dividing the conductor of the order we follow
\cite[\S21.5, pp.~136--141]{IIIBGhostBSD} and
\cite[pp.~106--112]{murm-Selmer}. In the descent of
\citet[\S2, p.~2]{ser-BertoliniDarmon1990Ring}, the prime is
away from the conductor, the image is the full linear group
and the character group splits. Here we verify the local and
residual properties directly and use only the quadratic projector.
Page references to Bertolini and Darmon are to their author
version dated 9 September 2007.

Put $K=\Q(\sqrt{-3})$, $f=185801$, and
$E_0=[0,0,1,-2174420,1234136692]$.
Let $H[n]$ be the ring class field of conductor $fn$, where $n$ is
squarefree and prime to $6f\cdot163$, and write $H=H[1]$.
The quadratic genus character
$\chi=\chi_f\circ N_{K/\Q}$ cuts out $K(\sqrt f)$.
Choose compatible integral Heegner points $\alpha(n)\in E_0(H[n])$
using the modular parametrization already fixed above.
Their weighted trace at $n=1$ is the point $Z$ in
Theorem~\ref{thm-selmer-main-cm163}.

\begin{theorem}[The quadratic ring-class components]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cm163-ring-class}\ignorespaces
For $p=7,11,19,127$, the following statements hold.
The image on $E_0[p]$ over every $H[n]$ has order prime to $p$,
is absolutely irreducible, and has scalar centralizer $\F_p$.
There is a compatible degree-seven trace of the integral Heegner
system to fields $H_0[n]$ with $[H_0[1]:K]=7776$; its weighted
trace at $n=1$ is exactly $Z$.

For $p=11,19,127$ put $B[n]=H[n]$ and $\beta(n)=\alpha(n)$.
For $p=7$ put $B[n]=H_0[n]$ and let $\beta(n)$ be the integral
degree-seven trace.  Write $B=B[1]$, $G=\Gal(B/K)$, and
\[
 A=\frac1{|G|}\sum_{\sigma\in G}\chi(\sigma)\sigma\beta(1)
                  \quad\text{in }E_0(B)/pE_0(B).
\]
The denominator is invertible modulo $p$.  The class $A$ is
nonzero, and, for the Kummer map $\delta_B$,
\[
 \Sel_p(E_0/B)^\chi=\F_p\delta_B(A),\qquad
 \Sha(E_0/B)[p^\infty]^\chi=0.
\]
In particular $\Sha(E_{163}/\Q)[p^\infty]=0$ for all four
primes, without a finiteness assumption in this descent.
\end{theorem}

\begin{lemma}[The residual image throughout the tower]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cm163-ring-residual}\ignorespaces
For $p\in\{7,11,19,127\}$ and any finite extension $M/K$
that is abelian over $K$ and unramified at $163$, the image
$J_M$ of $G_M$ on $V=E_0[p]$ contains the norm-one subgroup
of a nonsplit Cartan and an element outside that Cartan.
Consequently
\[
 V^{J_M}=0,\quad\operatorname{End}_{J_M}(V)=\F_p,
 \quad H^i(J_M,V)=0\ (i>0),
\]
and $V$ is absolutely irreducible as a $J_M$-module.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-095}\ignorespaces
These four primes are inert in $\Q(\sqrt{-163})$.
Complex multiplication places the residual image in the normalizer
$N(C)$ of $C=\F_{p^2}^{\times}$.  The following exact point
counts give a generator of $C$ in the image.  In the table,
$z^2-a_qz+q=0$ in $\F_{p^2}$; the final column gives
$z^{(p^2-1)/r}$ for each prime divisor $r$ of $p^2-1$.
\[
\begin{array}{c|r|r|r|l}
p&q&a_q&p^2-1& r\mapsto z^{(p^2-1)/r}\\ \hline
7&47&5&48&2\mapsto6,\quad3\mapsto4\\
11&41&-1&120&2\mapsto10,\quad3\mapsto6+2z,\quad5\mapsto9\\
19&41&-1&360&2\mapsto18,\quad3\mapsto7,\quad5\mapsto8+12z\\
127&43&3&16128&2\mapsto126,\quad3\mapsto19,\quad7\mapsto4
\end{array}
\]
The polynomial is irreducible in each row, and
$z^{p^2-1}=1$.  All the displayed proper powers differ from one,
so the order is exactly $p^2-1$.
The traces are obtained by
\[
 a_q=-\sum_{x\in\F_q}
  \left(\frac{1+4(x^3-2174420x+1234136692)}q\right).
\]
An element outside a nonsplit Cartan has square in the scalar
subgroup and order at most $2(p-1)$; the element just found is
therefore in $C$.  Complex conjugation acts nontrivially on the
CM order, so it is outside $C$.  The image over $\Q$ is $N(C)$.

The torsion field is unramified outside $163p$ and cannot contain
$K$, which is ramified at $3$.  Its image over $K$ is still
$N(C)$.  Since $M/K$ is abelian, the image over $M$ contains
\[
 [N(C),N(C)]=C^1=\{u\in\F_{p^2}^{\times}:u^{p+1}=1\}.
\]
It cannot lie in $C$: this would put
$K\Q(\sqrt{-163})$ in $M$, whereas that extension is ramified
above $163$.
Over $\overline\F_p$, the group $C^1$ has the two distinct
characters $u$ and $u^{-1}$, and an element outside $C$
interchanges their eigenspaces.  This proves absolute
irreducibility.  Its centralizer over $\F_p$ is the intersection
of $\F_{p^2}$ with the centralizer of this interchanging action,
namely $\F_p$.  Finally $|J_M|$ divides $2(p^2-1)$, which is
prime to $p$; averaging proves the cohomology vanishing.
\end{proof}

\begin{lemma}[Old inertia and the degree-seven integral trace]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cm163-ring-trace}\ignorespaces
The extension $H[n]/H$ is unramified away from the primes dividing
$n$.  For inert auxiliary primes its factors are cyclic of order
$\ell+1$.  There is a subgroup $\Gamma_7$ of order seven,
compatible in all $\Gal(H[n]/K)$, such that
\[
 H_0[n]=H[n]^{\Gamma_7},\quad
 [H_0[1]:K]=7776,\quad
 \Gal(H_0[n]/H_0[1])=\prod_{\ell\mid n}B_\ell.
\]
The points $\beta(n)=\operatorname{Tr}_{\Gamma_7}\alpha(n)$
retain the integral distribution, residue-congruence, and Fricke
relations.  Their quadratic weighted trace equals $Z$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-096}\ignorespaces
For squarefree $m>1$ prime to $3$, the ring class group of $K$
is
\[
 \left(\prod_{q\mid m}B_q\right)/\mu_3,\qquad
 B_q=(\mathcal O_K/q\mathcal O_K)^\times/\F_q^\times,
 \quad |B_q|=q-\chi_{-3}(q).
\]
The diagonal $\mu_3$ injects in each factor.  For the four old
primes the orders are $6,12,18,126$, and hence
\[
 [H:K]=\frac{6\cdot12\cdot18\cdot126}{3}
        =54432=2^5 3^5 7.
\]
The subgroup supported in an old factor $B_q$ has trivial
intersection with the diagonal units because there are other
old factors.  Its image is the inertia group both before and
after adjoining auxiliary factors.  Projection is injective
on this old inertia, proving relative unramifiedness there.
The relative Galois group is the product of the new $B_\ell$.
If $\ell$ is inert in $K$, then $|B_\ell|=\ell+1$.
An inert prime outside the conductor splits completely over
$K$ in the ring class field, since its ideal is the principal
rational ideal $(\ell)$.

In the cyclic factor $B_{127}$ of order $126$, take its unique
subgroup of order seven.  It is disjoint from the diagonal
$\mu_3$, embeds compatibly for every $fn$, and is disjoint from
all auxiliary factors.  Its fixed fields have the stated
relative groups and degree $54432/7=7776$.
Quotienting the old inertia at $127$ by this subgroup changes
that inertia identically at every level.  Relative
unramifiedness at the old primes therefore persists.

Tracing the integral Heegner points over $\Gamma_7$ commutes
with every distribution relation, since the class groups are
abelian.  To check the residue congruence, apply it at each
conjugate prime, conjugate both its Frobenius and its reduction,
and then sum.  Each term returns to the same chosen prime, so
the congruence survives the trace.  Inversion preserves
$\Gamma_7$, and hence the Fricke relation survives as well.
No division by seven occurs.  Finally $\chi$ is trivial on
$\Gamma_7$, and expanding the two sums gives
\[
 \sum_{\sigma\in\Gal(H_0[1]/K)}
       \chi(\sigma)\sigma\operatorname{Tr}_{\Gamma_7}\alpha(1)
 =\sum_{\sigma\in\Gal(H/K)}\chi(\sigma)\sigma\alpha(1)=Z.
\]
\end{proof}

\begin{lemma}[The local norm condition]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cm163-ring-local}\ignorespaces
For any of the bases $B[n]$ in
Theorem~\ref{thm-selmer-cm163-ring-class}, the relative local
cohomology of $E_0$ in $B[n]/B$ has no $p$-torsion away from $n$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-097}\ignorespaces
The relative extension is unramified at these places by
Lemma~\ref{lem-selmer-cm163-ring-trace}.
For an unramified extension $L/k$ of local fields, good reduction
gives a surjective norm $E_0(L)\to E_0(k)$.
On the connected reduction this follows from Lang's theorem.
On every successive formal-group quotient it is the residue-field
trace, which is surjective even if the residue characteristic
divides $[L:k]$.  Successive lifting and completeness give
surjectivity on the formal subgroup.  Local Tate duality then
gives $H^1(\Gal(L/k),E_0(L))=0$.
This includes the primes $p\mid f$, where the base local field
may itself be ramified over $\Q_p$.

The exact invariants of $E_0$ are
\[
 c_4=104372160,\quad c_6=-1066294102104,
 \quad\Delta=-163^3.
\]
Thus it has good reduction away from $163$ and minimal type
$III$ at $163$.  The latter geometric component group has
order two.  All relevant ring class extensions are unramified
there, so the same connected-component norm argument leaves
at most a cokernel killed by two.  Its $p$-primary part is zero.
The archimedean assertion is automatic over the imaginary field.
\end{proof}

\begin{proposition}[The specialized quadratic-character descent]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cm163-ring-descent}\ignorespaces
Fix one of the four primes and its base $B$ and system $\beta(n)$
from Theorem~\ref{thm-selmer-cm163-ring-class}.
If $A=e_\chi\beta(1)$ is nonzero in $E_0(B)/p$, then
\[
 \Sel_p(E_0/B)^\chi=\F_p\delta_B(A).
\]
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~3.7, p.~240]{ser-Gross1991Ring}; \citet[Proposition~3.2, p.~5]{ser-BertoliniDarmon1990Ring}; \citet[Lemma~3.4 and Corollary~3.5, pp.~6--7]{ser-BertoliniDarmon1990Ring}; \citet[Proposition~6.2, pp.~245--246]{ser-Gross1991Ring}; \citet[Proposition~5.1 and Propositions~5.4--5.5,
pp.~10--12]{ser-BertoliniDarmon1990Ring}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-098}\ignorespaces
We give the descent, specifying where the residual and local
properties proved above enter.
Call $\ell\nmid6f\cdot163$ auxiliary if its Frobenius on
$K(E_0[p])$ is conjugate to complex conjugation.
Then $\ell$ is inert in $K$ and
$a_\ell\equiv\ell+1\equiv0\pmod p$.
For squarefree products of such primes, the integral system has
\begin{equation}\label{eq-selmer-cm163-ring-distribution}
 \operatorname{Tr}_{B[n\ell]/B[n]}\beta(n\ell)
       =a_\ell\beta(n),\qquad
 \beta(n\ell)\equiv\operatorname{Frob}_\ell\beta(n)
                                  \pmod{\lambda_{n\ell}}.
\end{equation}
These are the Hecke distribution and Eichler--Shimura residue
relations: see \citet[Proposition~3.7, p.~240]{ser-Gross1991Ring} and
\citet[Proposition~3.2, p.~5]{ser-BertoliniDarmon1990Ring}.
Their proof requires $\ell\nmid f\cdot163$ and does not require
$p\nmid f$.  Lemma~\ref{lem-selmer-cm163-ring-trace} proves the
same relations for the traced system.

For a generator $\sigma_\ell$ of its cyclic auxiliary factor set
\[
 D_\ell=\sum_{i=1}^{\ell}i\sigma_\ell^i,
 \qquad D_n=\prod_{\ell\mid n}D_\ell.
\]
The identity
$(\sigma_\ell-1)D_\ell=\ell+1-\operatorname{Tr}_\ell$,
together with \eqref{eq-selmer-cm163-ring-distribution}, makes
$D_n\beta(n)$ invariant modulo $p$ under $\Gal(B[n]/B)$.
There is no $p$-torsion over $B[n]$ by
Lemma~\ref{lem-selmer-cm163-ring-residual}.
Taking invariants in the multiplication-by-$p$ sequence gives
\[
 0\longrightarrow E_0(B)/p
 \longrightarrow(E_0(B[n])/p)^{\Gal(B[n]/B)}
 \longrightarrow H^1(B[n]/B,E_0(B[n]))[p]
 \longrightarrow0.
\]
Let $\nu(n)\in H^1(B,E_0)[p]$ be the inflated connecting
class of $D_n\beta(n)$.  It restricts to zero over $B[n]$,
and Lemma~\ref{lem-selmer-cm163-ring-local} proves
\begin{equation}\label{eq-selmer-cm163-ring-support}
 \operatorname{loc}_v\nu(n)=0\qquad(v\nmid n).
\end{equation}

At an auxiliary $\ell\mid n$, the local base is $\Q_{\ell^2}$,
the auxiliary extension is totally ramified of degree $\ell+1$,
and $E_0$ has good reduction.  The connecting cocycle sends
$\sigma_\ell$ to
$(\sigma_\ell-1)D_n\beta(n)/p$.
Using \eqref{eq-selmer-cm163-ring-distribution} and reducing
gives the operator
\[
 W_\ell=\frac{(\ell+1)\operatorname{Frob}_\ell-a_\ell}{p}
\]
on the reduction of $D_{n/\ell}\beta(n/\ell)$.
The coefficients are integers.  On $E_0(\F_{\ell^2})[p^\infty]$ the Frobenius
involution has two summands, from the curve and its quadratic
twist over $\F_\ell$. Their orders are the $p$-parts of
$\ell+1-a_\ell$ and $\ell+1+a_\ell$. Each is cyclic since
its $p$-torsion is an eigenline.
On these two groups $W_\ell$ is, up to sign, multiplication
by the corresponding $(\ell+1\mp a_\ell)/p$.  It induces an
isomorphism from the quotient by $p$ to the subgroup killed by
$p$, even if those orders are divisible by $p^2$.
Reduction identifies relative $H^1$ with homomorphisms
from the inertia group to $E_0(\F_{\ell^2})$, since the
formal subgroup is pro-$\ell$ and the extension has degree
$\ell+1$. On $p$-torsion, evaluation at $\sigma_\ell$ gives
$E_0(\F_{\ell^2})[p]$. Inflation exhausts the local $p$-torsion
in $H^1$ by local duality, since both sides have dimension two.
Applying $W_\ell^{-1}$ sends the localization of $\nu(n)$ to
the reduction of $D_{n/\ell}\beta(n/\ell)$.
This is precisely the comparison of
\citet[Lemma~3.4 and Corollary~3.5, pp.~6--7]{ser-BertoliniDarmon1990Ring};
the local cocycle calculation is in
\citet[Proposition~6.2, pp.~245--246]{ser-Gross1991Ring}.
The comparison is equivariant when a prime and its residue
Frobenius are conjugated.  No valuation-one condition is used.

Because $p\nmid|G|$, the quadratic projector $e_\chi$ is
defined over $\F_p$; other characters need not split there.
On auxiliary-invariant point classes it is independent of
the lifts chosen for $G$.  The Fricke relation
\cite[Proposition~5.3, p.~243]{ser-Gross1991Ring}
gives a sign $s$ for complex conjugation on $A$.
The level ideal contracts compatibly at conductors $fn$ and $f$
since its norm $163^2$ is prime to $fn$.
Moreover $\tau D_\ell\tau^{-1}=-D_\ell$ on the relevant
classes modulo $p$: the extra trace term vanishes by
\eqref{eq-selmer-cm163-ring-distribution}, and the auxiliary
group acts trivially on the derivative class.
Thus a one-prime derivative has sign $-s$.
The torsion correction in the Fricke relation is divisible
by $p$, because the relevant fields contain no $p$-torsion.

For the Galois step compare
\citet[Proposition~4.1 and Lemma~5.2, pp.~8--11]{ser-BertoliniDarmon1990Ring}.
For every field $B[n]$, restriction
to $B[n](V)$ is injective on $H^1(-,V)$, since
$H^1(J_{B[n]},V)=0$.
A nonzero class therefore cuts out a Galois extension with
module $V$: its image is nonzero and stable under the
absolutely irreducible group $J_{B[n]}$.
Two independent classes cut out independent copies of $V$.
Indeed a proper subdirect product in $V\oplus V$ would be
the graph of an equivariant isomorphism; the scalar
centralizer makes the classes proportional, a contradiction.
Restriction from $B$ to $B[\ell](V)$ is also injective.
After adjoining $V$, its possible kernel is
\[
 \operatorname{Hom}\bigl(\Gal(B[\ell](V)/B(V)),V\bigr)^{J_B}.
\]
The source is a subquotient of the abelian auxiliary class
group, with trivial $J_B$-action, while $V^{J_B}=0$.
This kernel is zero.  In particular no disjointness between
the ring class and torsion fields has been assumed.

In the Kummer extension of $A$, conjugation acts on its
translation module as $s\tau_V$, where $\tau_V$ has
eigenvalues $1,-1$.  Choose $u$ with
$(1+s\tau_V)u\ne0$.
Chebotarev gives an auxiliary prime $\ell_1$ whose Frobenius
is $\tau u$.  Squaring Frobenius shows that $A$ has nonzero
localization there.  Comparison then gives
$\operatorname{loc}_{\ell_1}e_\chi\nu(\ell_1)\ne0$.
It follows from the connecting exact sequence that
\[
 A_1=e_\chi D_{\ell_1}\beta(\ell_1)
             \quad\text{in }E_0(B[\ell_1])/p
\]
is independent of $A$: a multiple of $A$ has zero connecting
class.
Over $F=B[\ell_1](V)$ their Kummer compositum has group
$V\oplus V$.  Conjugation acts by
\[
 (x,y)\longmapsto(s\tau_Vx,-s\tau_Vy).
\]
The scalar character actions and these Fricke signs make
the compositum normal over $\Q$.
Let $U$ be the set on which both positive conjugation
projections are nonzero.  Those projections span its
two-dimensional positive space: after choosing generators,
$(1,1)$ and $(1,-1)$ already span it, since $p$ is odd.

For primes $\ell$ with Frobenius $\tau u$, $u\in U$, let
\[
 X_\ell=\operatorname{im}\left[
 \left(\bigoplus_{v\mid\ell}H^1(B_v,E_0)[p]\right)^\chi
 \longrightarrow \Sel_p(E_0/B)^{\chi,\vee}\right]
\]
be the local-duality image.
These images span the whole dual.  To see this, suppose a
Selmer class annihilates them and take one of its two
conjugation eigenspaces.  Adjoin its Kummer extension to
the preceding compositum and use the restriction
injectivity just proved.  Chebotarev applied to every
lift of every $u\in U$ says that the resulting homomorphism
vanishes on the positive projections of those lifts:
the square of $\tau u$ is twice that projection.
Differences of lifts span the positive part of the kernel,
and the image of $U$ spans the positive part of the quotient.
The homomorphism therefore vanishes on the entire positive
space.  Its image in $V$ lies in one $\tau_V$-eigenline.
This image is also a $J_{B[\ell_1]}$-submodule, and absolute
irreducibility forces it to be zero.  Restriction
injectivity now forces the original Selmer class to vanish.
This proves the spanning assertion.

It remains to find the relations among these images.
The inert prime $\ell$ splits completely over $K$ in $B$,
so its local singular $\chi$-space has dimension two.
Comparison puts the nonzero classes
\[
 \operatorname{loc}_\ell e_\chi\nu(\ell),\qquad
 \operatorname{loc}_\ell e_\chi\nu(\ell\ell_1)
\]
in opposite Frobenius lines; they correspond to the
localizations of $A$ and $A_1$ and span this space.
Global reciprocity for the local Tate pairings, applied
to $\nu(\ell)$ and using
\eqref{eq-selmer-cm163-ring-support}, puts the first vector
in the kernel of the local-duality map.
Thus $\dim X_\ell\le1$.
The localization of $A$ is nonzero, so perfect local
duality gives equality.  The same argument gives
$\dim X_{\ell_1}=1$.
Reciprocity applied to $\nu(\ell\ell_1)$ identifies the
nonzero image of the second vector with the negative of
its image at $\ell_1$.  Consequently
$X_\ell=X_{\ell_1}$.
For the reciprocity statement and this two-prime relation,
see \citet[Proposition~5.1 and Propositions~5.4--5.5,
pp.~10--12]{ser-BertoliniDarmon1990Ring}.
The images span the whole dual and are the same line.
Hence the Selmer group has dimension one, generated by
the nonzero Kummer class of $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-cm163-ring-class}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-099}\ignorespaces
The residual and trace assertions are
Lemmas~\ref{lem-selmer-cm163-ring-residual} and
\ref{lem-selmer-cm163-ring-trace}.
The chosen base has degree $54432$ over $K$ for
$p=11,19,127$, and degree $7776$ for $p=7$;
in each case that degree is prime to $p$.
Its weighted trace is $Z$ and its $p$-torsion is zero.

If $A=0$, then $Z=pQ$ for some $Q\in E_0(B)$.
For every $\sigma\in\Gal(B/K)$,
\[
 p\bigl(\sigma Q-\chi(\sigma)Q\bigr)=0.
\]
Absence of $p$-torsion makes $Q$ itself $\chi$-equivariant.
Untwisting gives $R=pQ'$ in $E_{163}(K)$.
The integral trace identity in
Theorem~\ref{thm-selmer-cm163-full} gives
$\operatorname{Tr}_{K/\Q}R=\pm192P_{163}$.
This would make $192P_{163}$ divisible by $p$ in
$E_{163}(\Q)$, contrary to
Proposition~\ref{prop-selmer-cm163-generator} and $p\nmid192$.
Thus $A\ne0$.
Proposition~\ref{prop-selmer-cm163-ring-descent} now proves
the Selmer assertion and the vanishing of its Sha quotient.
The idempotent $e_\chi$ is defined over $\Z_p[G]$;
any nonzero element of the indicated primary component
has a multiple of order $p$.  Its whole primary
component therefore vanishes.

Finally restriction from $\Q$ to $B$ is injective on
$p$-primary cohomology, since corestriction multiplies by
$[B:\Q]$, a $p$-adic unit.
Twisting sends the image into the $\chi$-component for
$E_0$. Restriction preserves local triviality, giving the
vanishing over $\Q$. Identifying the whole component calls
for restriction from $K$, as in the next corollary.
Only the generator and integral trace parts of the
preceding CM calculation were used in this argument.
\end{proof}

The point counts, orders, centralizers and degrees in
\cite[pp.~107--108]{murm-Selmer} can all be checked by the
finite tests above. At seven the trace has degree seven.
Only the projector divides by the quotient order $7776$.

\begin{corollary}[The quadratic character at every odd prime]
\leavevmode\clubpenalty=10000\relax\label{cor-selmer-ring-class-odd}\ignorespaces
Let $H/K$ be the ring class field of conductor $f=185801$. For any odd
prime $p$, let $B$ be the fixed field of the Sylow $p$-subgroup of
$\Gal(H/K)$. The quadratic character $\chi$ factors through
$\Gal(B/K)$. Then
\[
 \dim_{\F_p}\Sel_p(E_0/B)^\chi=
 \begin{cases}3,&p=3,\\1,&p\ge5,\end{cases}
 \qquad
 \Sha(E_0/B)[p^\infty]^\chi\simeq
 \begin{cases}(\Z/3)^2,&p=3,\\0,&p\ge5.\end{cases}
\]
For $p\ge5$, the Kummer class of the integral weighted Heegner
trace spans this Selmer summand. For $p=3$ that class is zero;
the rational generator of $E_{163}$ spans the point contribution.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-100}\ignorespaces
Write $E=E_{163}=E_0^{(f)}$ and $F=E^{(-3)}$ as in
Theorem~\ref{thm-selmer-main-cm163}. An odd-order group lies in
the kernel of every quadratic character, so $K(\sqrt f)\subset B$.
The twist isomorphism over $B$ identifies the $\chi$-component
for $E_0$ with the invariant component for $E$.
For a Galois extension of degree prime to $p$, restriction
identifies the $p$-primary cohomology over the base with the
invariant part over the extension: restriction and corestriction
compose to the degree in one direction and the sum of the group
elements in the other. The same identities hold for local
cohomology (summing over places above a given place) and Kummer
classes. Since multiplication by the degree is invertible, they
identify both the Selmer and the locally trivial subgroups.
Apply this first to $B/K$. Over $K/\Q$ the projectors
$(1\pm\tau)/2$ split the two groups into those for $E/\Q$
and $F/\Q$, using the quadratic twist for the minus projector.

Theorem~\ref{thm-selmer-main-cm163} gives $E(\Q)=\Z P_{163}$ and
$\Sha(E/\Q)=(\Z/3)^2$. Proposition~\ref{prop-selmer-cm163-analytic}
gives $F(\Q)=0$ and $\Sha(F/\Q)=0$. The Kummer exact sequence
therefore gives the stated dimensions and groups. Under the
twist, the integral trace corresponds to $\pm96P_{163}$. Its
image modulo $p$ generates the point summand exactly when
$p\nmid96$. This proves the last assertion. The argument uses
the full arithmetic of both rational curves, while
Proposition~\ref{prop-selmer-cm163-ring-descent} derives its
four prime cases directly from the Heegner system.
\end{proof}
\section{The ten smaller CM fibers}
\label{sec-selmer-cm10}

The exceptional discriminant $-163$ fiber is accompanied by ten
smaller marked CM fibers. We determine their complete rational
lattices and analytic ranks. On eight of them the rank-one CM BSD
theorem then determines the entire Tate--Shafarevich group.

Put $t=j/1728$ and use the marked equation
\begin{equation}\label{eq-selmer-cm10-marked}
 y^2=x^3-\frac34t^3(t-1)x+\frac14t^4(t-1)^2,
 \qquad P=\left(0,\frac12t^2(t-1)\right).
\end{equation}
The ten minimal equations are in Table~\ref{tab-selmer-cm10-models}.
Their CM order discriminants, in the order of that table, are
$-8,-12,-16,-28,-7,-11,-19,-27,-43,-67$.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cm10}\ignorespaces
The marked point in each row of Table~\ref{tab-selmer-cm10-models}
is primitive modulo torsion. In the eight rank-one rows it is a
full free generator, the analytic rank is one, the full BSD formula
holds, and $\Sha(E/\Q)=0$. In the two rank-two rows, full free
bases in minimal coordinates are
\[
 \begin{array}{c|cc}
 j&P&Q\\\hline
 8000&(0,392)&(105,833)\\
 -12288000&(0,-32005)&(22218,3305456).
 \end{array}
\]
Their analytic rank is two. With the total real period, full
torsion group and full-lattice regulator in the normalization
$H=2\widehat h$, their BSD quotients satisfy $|Q_E-1|<10^{-40}$.
The exact torsion groups have the orders in the table; each
nontrivial one is cyclic of order two. \end{theorem} \sourcecredit{The inputs are \citet[Section~2, pp.~277--278]{ser-CremonaSiksek2006}; \citet{ser-BF2024}; \citet[Theorem~1.1]{ser-WWX2026}.} %
\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{r|r r r r|c c}
$j$&$a_3$&$A$&$B$&$y(P)$&$r$&$|E(\Q)_{\rm tors}|$\\\hline
$8000$&$0$&$-5880$&$153664$&$392$&$2$&$2$\\
$54000$&$0$&$-7260$&$234256$&$484$&$1$&$2$\\
$287496$&$0$&$-2156$&$38416$&$196$&$1$&$2$\\
$16581375$&$0$&$-7732620$&$8275904784$&$90972$&$1$&$2$\\
$-3375$&$0$&$-140$&$784$&$-28$&$1$&$2$\\
$-32768$&$1$&$-3234$&$72630$&$-270$&$1$&$1$\\
$-884736$&$1$&$-38$&$90$&$-10$&$1$&$1$\\
$-12288000$&$1$&$-1920270$&$1024288020$&$-32005$&$2$&$1$\\
$-884736000$&$1$&$-379260$&$89898842$&$-9482$&$1$&$1$\\
$-147197952000$&$1$&$-347045930$&$2488447882842$&$-1577482$&$1$&$1$\\
\end{tabular}
\caption{The ten smaller marked CM fibers, in minimal coordinates $y^2+a_3y=x^3+Ax+B$.}
\label{tab-selmer-cm10-models}
\end{table}

The isomorphism in the theorem is an isomorphism over $\Q$, not
merely an equality of $j$-invariants. If the minimal equation is
$y'^2+a_3y'=x'^3+Ax'+B$ and its marked ordinate is $y_P$, put
\[
 u^3=\frac{t^2(t-1)}{2y_P+a_3}.
\]
For each of the ten rows this is a rational cube. The substitution
$x=u^2x'$, $y=u^3(y'+a_3/2)$ carries
\eqref{eq-selmer-cm10-marked} to that minimal model, as follows
by substituting
\[
 -\frac34t^3(t-1)=u^4A,\qquad
 \frac14t^4(t-1)^2=u^6(B+a_3^2/4).
\]
It also carries the marked point to $(0,y_P)$.

\subsection{A uniform height bound on each model}

We give the saturation argument explicitly. The canonical height
normalization is
\[
 H(Q)=\lim_{n\to\infty}4^{-n}h(x(2^nQ)).
\]
On a minimal integral model, a point in every finite identity
component has finite local height sum $\log\operatorname{den}(x(Q))$,
with denominator in lowest terms. The real duplication series is
the normalization of \citet[Section~2, pp.~277--278]{ser-CremonaSiksek2006}.

Multiplication by two places every rational point in every finite
identity component for the ten models. Here are the component
data, with entries $(p,\text{Kodaira type},c_p)$:
\[
\begin{array}{r|l}
8000&(2,\mathrm{III}^*,2),(3,\mathrm I_0^*,2),(7,\mathrm I_0^*,4)\\
54000&(2,\mathrm I_4^*,2),(3,\mathrm{III},2),(11,\mathrm I_0^*,4)\\
287496&(2,\mathrm I_5^*,2),(7,\mathrm I_0^*,4)\\
16581375&(2,\mathrm I_8^*,2),(3,\mathrm I_0^*,4),
 (7,\mathrm{III},2),(19,\mathrm I_0^*,4)\\
-3375&(2,\mathrm I_8^*,4),(7,\mathrm{III},2)\\
-32768&(3,\mathrm I_0^*,1),(7,\mathrm I_0^*,2),(11,\mathrm{III},2)\\
-884736&(19,\mathrm{III},2)\\
-12288000&(3,\mathrm{IV},1),(11,\mathrm I_0^*,2),(23,\mathrm I_0^*,2)\\
-884736000&(3,\mathrm I_0^*,2),(7,\mathrm I_0^*,2),(43,\mathrm{III},2)\\
-147197952000&(7,\mathrm I_0^*,2),(31,\mathrm I_0^*,2),(67,\mathrm{III},2).
\end{array}
\]
All groups of order four have type $\mathrm I_0^*$ or even
$\mathrm I_n^*$, hence geometric exponent two. Every other rational
component group has order at most two. The real component group
also has exponent at most two. These data, including minimality,
follow by Tate's algorithm on the displayed equations.

Translate $X=x+R$ with integral $R$. Write $c_0=4B+a_3^2$ and
\begin{align*}
 b_2&=-12R,& b_4&=6R^2+2A,\\
 b_6&=c_0-4AR-4R^3,&b_8&=3R^4+6AR^2-3c_0R-A^2.
\end{align*}
Then
\[
 Z(v)=1-b_4v^2-2b_6v^3-b_8v^4,
 \quad
 X(2Q)=\frac{X^4-b_4X^2-2b_6X-b_8}
                  {4X^3+b_2X^2+2b_4X+b_6}.
\]
If $X>L>1$ on the real identity component and $Z(v)\ge z_0>0$
for $0\le v\le L^{-1}$, every iterate of a point in that
component has
\[
 \lambda_\infty(Q)=\log X(Q)+
     \frac14\sum_{n\ge0}4^{-n}\log Z(1/X(2^nQ))
 \ge\mu:=\log L+\frac13\log z_0.
\]
Consequently, if $\mu>0$, every nontorsion rational point has
$H(Q)\ge\mu/4$.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{r|r r c c c}
$j$&$R$&$c$&$z_0$&Sturm variations&index bound\\\hline
$8000$&$0$&$56$&$1$&$\text{quadratic}$&$2.174$\\
$54000$&$22$&$\frac{27755}{512}$&$2^{-4}$&$3,3$&$1.239$\\
$287496$&$24$&$\frac{28671}{1024}$&$2^{-8}$&$3,3$&$1.439$\\
$16581375$&$696$&$\frac{826841}{512}$&$2^{-12}$&$3,3$&$1.279$\\
$-3375$&$224$&$\frac{-14337}{1024}$&$2^{-15}$&$2,2$&$1.420$\\
$-32768$&$1056$&$\frac{-67437}{1024}$&$2^{-18}$&$2,2$&$1.133$\\
$-884736$&$128$&$\frac{-7291}{1024}$&$2^{-23}$&$2,2$&$2.712$\\
$-12288000$&$10000$&$-1601$&$10^{-7}$&$2,2$&$3.938$\\
$-884736000$&$11392$&$\frac{-182045}{256}$&$2^{-33}$&$2,2$&$1.735$\\
$-147197952000$&$344192$&$\frac{-22027379}{1024}$&$2^{-40}$&$2,2$&$1.552$\\
\end{tabular}
\caption{Rational real-height bounds and strict free-index bounds.}
\label{tab-selmer-cm10-real}
\end{table}

The rational choices are given in Table~\ref{tab-selmer-cm10-real}.
Except for the first row, $4c^3+4Ac+c_0<0$, so the largest real
root exceeds $c$ and one can take $L=c+R$. The signs in an exact
Sturm chain for $Z-z_0$ have the equal endpoint variations shown;
both endpoint values are positive. This proves positivity on the
whole interval. For $j=8000$, the cubic has a root at $56$, and
\[
 Z(v)-1=v^2(11760-1229312v+34574400v^2)\ge0,
\]
because the quadratic discriminant is $-115171782656$.
Thus $H(Q)\ge\log56/4$ in that row.

There is one case with $\mu<0$, namely $j=-884736$. At the good
prime three,
\[
 E(\F_3)=\{O,(0,0),(0,2),(1,1)\}
\]
has order four. Hence $8Q$ is in the formal group at three.
Its finite local contribution there is at least $2\log3$, and
all other finite contributions are nonnegative. This gives
\[
             H(Q)\ge\frac{\mu+2\log3}{64}>0.0262170865.
\]

\subsection{Ranks, torsion and the full lattice}

Certified two-descent gives rank upper bounds $2,1,1,1,1,1,1,2,1,1$
in table order. The five irreducible two-division cubic fields
have discriminants $-44,-76,-108,-172,-268$; their class and unit
groups are certified before those same initialized fields enter
the descent. The other five factorizations have one rational root
and a quadratic factor of field discriminant $8,12,8,28,-7$.
Thus these are algebraic upper bounds. The positive height Gram
matrices below prove the matching lower bounds.

The following good-prime point counts bound the full rational
torsion. An entry $(p,n)$ means $\#E(\F_p)=n$:
\[
\begin{array}{r|l@{\qquad}r|l}
8000&(5,6),(13,14)&54000&(5,6),(19,28)\\
287496&(3,4)&16581375&(5,6),(11,16)\\
-3375&(3,4),(5,6)&-32768&(5,9),(13,14)\\
-884736&(3,4),(5,7)&-12288000&(5,6),(7,9),(13,19)\\
-884736000&(5,6),(11,11)&-147197952000&(3,4),(5,6),(17,19).
\end{array}
\]
The five order-two points, in table order, are
$(56,0),(44,0),(28,0),(1596,0),(-14,0)$.
Only the $j=287496$ count bound needs refinement. Its two-division
polynomial has the sole rational root $28$. A rational half of
$(28,0)$ would have $x=14$ or $42$, since its duplication equation
is $(x-14)^2(x-42)^2=0$. The respective $y$-discriminants are the
nonsquares $43904,87808$. This excludes order four; all torsion
orders in Table~\ref{tab-selmer-cm10-models} follow.

For a rank-one row, homogeneous duplication gives
\[
 h(x(2Q))\le4h(x(Q))+\log M_0,
\quad
 M_0=\max\{4+4|A|+|c_0|,
              1+2|A|+2|c_0|+A^2\}.
\]
After four exact doublings,
\[
 H(P)\le U:=\frac{h(x(16P))+\frac13\log M_0}{256}.
\]
If $m$ is the positive lower height bound and $I$ the free index
of $P$, then $I^2\le U/m$. The strict bounds in
Table~\ref{tab-selmer-cm10-real} are below two except for
$j=-884736$, where they are below three. In that case $P$ reduces
to $(0,2)$ at three, while $2E(\F_3)=\{O,(1,1)\}$. Therefore
$P$ has no rational half and its index is one as well.

For rank two, evaluate $H(P),H(Q),H(P+Q)$ by the same local
series on their doubles. The finite contributions are exact
logarithms of the reduced $x$-denominators. The real-series
remainder after $N$ terms, on dividing back by four, is bounded by
\[
 \frac{C}{12\,4^N},\qquad
 C=|\log z_0|+|\log z_1|,
 \quad z_1=1+\frac{|b_4|}{L^2}
                +\frac{2|b_6|}{L^3}+\frac{|b_8|}{L^4}.
\]
This yields, in the marked bases, the Gram matrices
\[
\begin{pmatrix}
1.368895176767&0.474577309027\\
0.474577309027&2.786542454405
\end{pmatrix},\qquad
\begin{pmatrix}
1.473241651254&0.597328878180\\
0.597328878180&6.862980918406
\end{pmatrix},
\]
where the entry errors are less than $10^{-11}$. Their positive
determinants are the regulators in
Table~\ref{tab-selmer-cm10-regulators}.

For a rank-two Euclidean lattice of minimum squared length at
least $m$, the Gram determinant is at least $3m^2/4$: choose a
shortest vector and reduce a second basis vector modulo it, so
their inner product has absolute value at most half the first
squared length. A rank-two sublattice with regulator $R_0$ thus
has index at most $\sqrt{4R_0/3}/m$. The resulting bounds are
$2.174$ and $3.938$. It remains to exclude two in the first row
and two and three in the second.

Finite reduction proves precisely these exclusions. For $j=8000$
the columns $(P,Q,T)$, with $T=(56,0)$, admit quotient characters
at primes $5,11,17$ with respective rows
\[
       (0,0,1),\qquad(1,0,1),\qquad(0,1,0)
       \quad\text{over }\F_2.
\]
Their rank is three, so every possible torsion shift is included
in the exclusion of a rational half. For $j=-12288000$, the
columns $(P,Q)$ at primes five and seventeen give
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix}\quad\text{over }\F_2,
 \qquad
 \begin{pmatrix}1&2\\1&1\end{pmatrix}\quad\text{over }\F_3.
\]
Both matrices have full rank. The full finite groups and the
subgroups of multiples are enumerated to obtain these characters.
Every prime divisor of a possible index has therefore been
excluded. This proves the full-basis assertions.

\subsection{Leading coefficients and total real periods}

Let $N$ be the conductor, $w$ the root number, and $c=2\pi/\sqrt N$.
For $F(u)=\sum_{n\ge1}a_ne^{-cnu}$ the split functional equation is
\[
 c^{-1-z}\Gamma(1+z)L(E,1+z)
     =\int_1^\infty F(u)(u^z+w u^{-z})\,du.
\]
The ten conductors are, in table order,
\[
112896,69696,3136,10188864,3136,53361,361,1728243,815409,211382521.
\]
The signs are $+1$ on the two rank-two rows and $-1$ otherwise.
The negative sign proves $L(E,1)=0$ on the eight rank-one rows.
On a rank-two row, $L(E,1)\ne0$ would imply algebraic rank zero
by the CM rank-zero theorem recalled in \citet{ser-BF2024}; hence
$L(E,1)=0$ exactly. The even completed functional equation then
also gives $L'(E,1)=0$.

Put
\[
 E_1(x)=\int_x^\infty\frac{e^{-t}}t\,dt,
 \qquad J(x)=\int_x^\infty\frac{e^{-t}\log(t/x)}t\,dt.
\]
Integration by parts and differentiation of the split equation give
\begin{equation}\label{eq-selmer-cm10-leading}
 L'(E,1)=2\sum_{n\ge1}\frac{a_n}{n}E_1(cn)
 \quad(r=1),\qquad
 \frac{L''(E,1)}2=2\sum_{n\ge1}\frac{a_n}{n}J(cn)
 \quad(r=2).
\end{equation}
The exact lower vanishings justify removing the differentiated
completion factors in the rank-two expression.

For the finite computation one can use the convergent identity
\[
 J(x)=\frac{(\log x+\gamma)^2}{2}+\frac{\pi^2}{12}
       +\sum_{k\ge1}\frac{(-x)^k}{k!k^2}
 =\frac{(\log x+\gamma)^2}{2}+\frac{\pi^2}{12}
       -x\,{}_3F_3(1,1,1;2,2,2;-x).
\]
It follows by expanding $x^{-s}\Gamma(s,x)$ at $s=0$; the two
pole terms cancel and the linear coefficient is $J(x)$.
The bounds $|a_n|\le d(n)\sqrt n\le2n$,
$E_1(x)\le e^{-x}/x$, and $J(x)\le e^{-x}/x^2$ imply that the
tails after $M$ terms in \eqref{eq-selmer-cm10-leading} are at most
\[
       \frac{4e^{-c(M+1)}}
       {[c(M+1)]^r(1-e^{-c})},\qquad r=1,2.
\]
All ten finite sums are evaluated at $384$ bits with these tails
included. The leading-coefficient radii are less than
$4\cdot10^{-46}$.

Every Fourier coefficient is checked by exact finite arithmetic.
At an odd good prime,
\[
 a_p=-\sum_{x\bmod p}
       \left(\frac{4x^3+4Ax+4B+a_3^2}{p}\right);
\]
at two the affine pairs are enumerated directly. All bad primes
in the component table are additive and have $a_p=0$.
Multiplicativity and the good-prime recurrence
$a_{p^e}=a_pa_{p^{e-1}}-p a_{p^{e-2}}$ determine the remaining
coefficients. The calculation comprises $34\,807$ good-prime
counts, $27$ additive entries, and $366\,088$ coefficients. A
separate finite-field implementation verifies the complete arrays.

For completeness, the real-period normalization is as follows.
Complete the square to $Y^2=f(x)=x^3+Ax+B+a_3^2/4$.
If the roots are $e_3<e_2<e_1$, the volume of the full real locus is
\[
 \Omega_E=\frac{2\pi}
 {\operatorname{AGM}(\sqrt{e_1-e_3},\sqrt{e_1-e_2})}.
\]
If there is one real root $r$, put $h=\sqrt{3r^2+A}$ and
$m=(2h-3r)/(4h)$. Then
\[
 \Omega_E=\frac{\pi}
 {\sqrt h\operatorname{AGM}(1,\sqrt{1-m})}.
\]
The first formula includes both real components. In the second,
the substitution $x-r=h\tan^2\theta$ in
$\int_r^\infty dx/\sqrt{f(x)}$ gives $2K(\sqrt m)/\sqrt h$,
and the AGM formula gives the expression above. Rational isolating
intervals of width below $10^{-110}$ for all real roots make both
formulas rigorous. The minimal differential has scale one in the
displayed coordinates.

\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{r c r r}
$j$&$r$&$L^{(r)}(E,1)/r!$&$\Omega_E$\\\hline
$8000$&$2$&$11.160559310724242620$&$0.77735776326569725075$\\
$54000$&$1$&$4.6047271475472816477$&$0.89683868794921454684$\\
$287496$&$1$&$2.9910743371588067854$&$1.4015487166519321353$\\
$16581375$&$1$&$7.6196330491209186157$&$0.23953472378359031969$\\
$-3375$&$1$&$3.3808251732757577540$&$1.8084475060644176375$\\
$-32768$&$1$&$3.5933710040220701100$&$1.0479742489111833059$\\
$-884736$&$1$&$1.5194236564427329943$&$4.1905500198059170004$\\
$-12288000$&$2$&$13.000280282742315025$&$0.33320287987127419401$\\
$-884736000$&$1$&$6.0738356761286098297$&$0.63076777415450890617$\\
$-147197952000$&$1$&$2.2965677025797407091$&$0.14315621962214498030$\\
\end{tabular}
\caption{Leading Taylor coefficients and total real periods, correctly rounded to twenty significant digits.}
\label{tab-selmer-cm10-leading}
\end{table}
\begin{table}[htbp]
\centering\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{r r c r l}
$j$&$\operatorname{Reg}_H(E)$&$c_E$&$M$&$Q_E$\\\hline
$8000$&$3.5892609034476238977$&$16$&$5883$&$|Q_E-1|<10^{-40}$\\
$54000$&$1.2835996064344724161$&$16$&$4622$&$1$\\
$287496$&$1.0670604245223770100$&$8$&$981$&$1$\\
$16581375$&$1.9881337371374548600$&$64$&$55883$&$1$\\
$-3375$&$0.93473135436294256002$&$8$&$981$&$1$\\
$-32768$&$0.85721834476264199405$&$4$&$4045$&$1$\\
$-884736$&$0.18129167403579927416$&$2$&$333$&$1$\\
$-12288000$&$9.7540275520462902797$&$4$&$23016$&$|Q_E-1|<10^{-40}$\\
$-884736000$&$1.2036592397792664598$&$8$&$15809$&$1$\\
$-147197952000$&$2.0052985722882297406$&$8$&$254535$&$1$\\
\end{tabular}
\caption{Full-lattice regulators, Tamagawa products, Mellin cutoffs and BSD quotients. The rank-one quotients are exact.}
\label{tab-selmer-cm10-regulators}
\end{table}

\begin{proof}[Completion of Theorem~\ref{thm-selmer-cm10}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-101}\ignorespaces
All leading-coefficient intervals are positive. Together with the
exact vanishings, this proves the ten analytic ranks. Define
\[
 Q_E=\frac{L^{(r)}(E,1)\,|E(\Q)_{\rm tors}|^2}
 {r!\,\Omega_E\,c_E\operatorname{Reg}_H(E)}.
\]
The basis proof fixes the complete regulator, and the local table
fixes $c_E$. Interval division gives $|Q_E-1|<10^{-40}$ in every
row. On the eight rank-one rows, \citet[Theorem~1.1]{ser-WWX2026}
identifies $Q_E$ with the positive integer $\#\Sha(E/\Q)$.
The interval contains only one integer, so $Q_E=1$ and Sha is
trivial. This theorem includes nonmaximal CM orders by isogeny
invariance, as stated in its introduction. For the two rank-two
quotients this argument stops with the interval bounds.
\end{proof}

Combined with Theorem~\ref{thm-selmer-cm163-full}, this determines
the full Mordell--Weil lattices of all eleven nonexceptional
rational CM fibers and the complete Tate--Shafarevich groups of
their nine rank-one members. The exact rational and interval
certificates computed for this section include a second height calculation
from $4P$ with $84$ terms, independent finite quotient calculations,
and complete regeneration from the displayed inputs.

\phantomsection\label{sec:iiib-two-cm-orders}
\paragraph{The other two CM groups.}
At \(j=8000\) and \(j=-12288000\) the displayed pairs
in Theorem~\ref{thm-selmer-cm10} are full bases. Their
regulator uses the pairing with diagonal \(2\widehat h\),
as on p.~\pageref{sec:iiib-leading-q}. The respective
torsion orders are \(2,1\) and the Tamagawa products
are \(16,4\). Thus in both cases \(Q_E=L''(1)/(8\Omega_E
\operatorname{Reg}_H(E))\). By the further formula of
\cite[Theorem~1.1]{IIIBStrongQ} this is a positive integer.
The error bound \(10^{-40}\) about one gives
\(\Sha(E/\Q)=0\) in each case. The eight rank-one
calculations above use only the CM result for their
leading coefficient.
\section{Sixty-two rank-one pairs with full generators}
\label{sec-selmer-cubic62-generators}

This section gives the algebraic and height inputs for the sixty-two
rank-one pairs in Table~\ref{tab-selmer-cubic62-inputs}.  The height argument
uses rescaling of the real duplication map to bound every possible generator index.
Only the possible index primes two and three remain.

Put $a_3=D\bmod2$ and write
\begin{equation}\label{eq-selmer-cubic62-minimal}
 \mathcal E_D:\quad y^2+a_3y=x^3+\frac{D^2-a_3}{4},
 \qquad (X,Y)=(4x,8y+4a_3)\in A_D.
\end{equation}
We use the height normalization
\[
 H(R)=\lim_{n\to\infty}4^{-n}h(x(2^nR)),\qquad
 h(a/b)=\log\max(|a|,b),\quad \gcd(a,b)=1,\ b>0.
\]
Thus $H(nR)=n^2H(R)$ and $H$ is unchanged by addition of rational torsion.
Let $\mathcal E_D(\Q)_{\rm gr}$ denote the subgroup of points with
nonsingular reduction at every finite prime.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cubic62-algebraic}\ignorespaces
For every row $(D,x_D,y_D,q_D)$ of
Table~\ref{tab-selmer-cubic62-inputs}, the curves $A_D$ and $C_D$ have
rank one.  The point $G_D=(x_D,y_D)$ is a full generator of
$\mathcal E_D(\Q)$ modulo its rational torsion group of order three.
Its image under \eqref{eq-selmer-cubic62-minimal} and then $\phi$ is a full
generator of the torsion-free group $C_D(\Q)$.

The quadratic twist $F_D=\mathcal E_D^{(-q_D)}$ has rank zero and
trivial two-Selmer group.  The base curve has two-Selmer dimension one.
Consequently
\[
 \Sha(A_D)[2^\infty]=\Sha(C_D)[2^\infty]
 =\Sha(F_D)[2^\infty]=0.
\]
If $N_D$ and $c_D$ are the conductor and Tamagawa product of
$\mathcal E_D$, then $q_D\equiv23\pmod{24}$,
$q_D\nmid N_D$, every prime dividing $N_D$ splits in
$\Q(\sqrt{-q_D})$, and
\[
 N(F_D)=N_Dq_D^2,\qquad c(F_D)=2c_D.
\]
The base and twist have rational torsion orders $3$ and $1$, and root
numbers $-1$ and $+1$, respectively.
\end{theorem}

\subsection{A uniform lower height by rescaling}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-cubic62-real-factor}\ignorespaces
Let $D\ge3$ be positive and cube-free and put $B=D^2/4$.
For every nontorsion $R\in\mathcal E_D(\Q)_{\rm gr}$,
\begin{equation}\label{eq-selmer-cubic62-height-comparison}
 H(R)\ge\frac13\log\frac{7D^2}{32}
 >\frac13\log\frac{D^2}{8}.
\end{equation}
In particular $H(R)>1$ for $D\ge8192$.
If $k_D=\lfloor\log_2(D^2/8)\rfloor$, an entirely rational lower bound is
\begin{equation}\label{eq-selmer-cubic62-rational-lower}
 H(R)>\mu_D:=\frac{2k_D}{9}.
\end{equation}
For later interval computations, writing $c=\lceil B^{1/3}\rceil$ and
$\epsilon=7/(8c)$, the homogeneous duplication polynomials satisfy
\begin{equation}\label{eq-selmer-cubic62-factor-bound}
 \max(|F_B(u,v)|,|G_B(u,v)|)
 \ge\epsilon\max(|u|,|v|)^4
\end{equation}
on the real locus, where
\[
 F_B(u,v)=u^4-8Buv^3,\qquad G_B(u,v)=4u^3v+4Bv^4. \] \end{lemma} \sourcecredit{The inputs are \citet[Theorem~2 and \S3]{ser-CremonaPrickettSiksek2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-102}\ignorespaces
First consider $Y^2=x^3+1$, whose real locus has $x\ge-1$.
The duplication factor in the maximum norm is
\[
 \Phi_1(x)=
 \frac{\max(|x^4-8x|,|4x^3+4|)}{\max(1,|x|)^4}.
\]
For $-1\le x\le-1/2$, the first numerator is at least four.
For $-1/2\le x\le1$, the second is at least $7/2$.
For $x\ge1$, put $z=1/x$.  Then
\[
 \Phi_1(x)=\max(|1-8z^3|,4z+4z^4).
\]
If $z\ge1/4$, its second term is at least one; if $z<1/4$,
its first is greater than $7/8$.  Thus $\Phi_1\ge7/8$ everywhere.

Let $\mathcal F_B=(F_B,G_B)$ and define its homogeneous escape function
on real points by
\[
 g_B(w)=\lim_{n\to\infty}4^{-n}\log\|\mathcal F_B^n(w)\|_\infty.
\]
The bounded positive duplication factor and telescoping show that this
limit exists.  For $s=B^{1/3}$ and $S(u,v)=(su,v)$, direct substitution gives
\[
 \mathcal F_B(Sw)=s^3S\mathcal F_1(w),\qquad
 \mathcal F_B^n(Sw)=s^{4^n-1}S\mathcal F_1^n(w).
\]
Multiplication by the fixed matrix $S$ changes the logarithmic norm by a
bounded amount.  Consequently
\begin{equation}\label{eq-selmer-cubic62-escape-scaling}
 g_B(Sw)=\log s+g_1(w).
\end{equation}
Moreover, $g_1(x,1)\ge\log\max(1,|x|)+\frac13\log(7/8)$.

For completeness, write $x(R)=u/v$ in lowest terms with $v>0$.
The integer pair $(F_B(u,v),G_B(u,v))$ is coprime when $R$ has
nonsingular reduction everywhere.  At a prime dividing $v$, the first
coordinate is $u^4\not\equiv0$.  At a prime not dividing $v$, reduce the
integral coordinates of $R$.  The second duplication coordinate is
$(2y+a_3)^2$; when it vanishes, the first is $(3x^2)^2$.
A common zero would make both partial derivatives of the Weierstrass
 equation vanish.  This argument includes the prime two.
The same conclusion holds for every double of $R$, because nonsingular
reduction defines a subgroup.  Thus finite cancellation contributes
nothing, and homogeneity gives
\[
 H(R)=g_B(u,v)=\log v+g_B(x(R),1)
 \ge\frac13\log B+\frac13\log(7/8).
\]
Here \eqref{eq-selmer-cubic62-escape-scaling} was applied with
$w=(x(R)/s,1)$, a real point on the unit curve.  This proves
\eqref{eq-selmer-cubic62-height-comparison}.  This normalization agrees
with \citet[Theorem~2 and \S3]{ser-CremonaPrickettSiksek2006}; the argument
above supplies the special-family estimates explicitly.
Since $\log2>2/3$, obtained from the first term of its positive
series $2\sum_{j\ge0}3^{-2j-1}/(2j+1)$, the rational lower bound follows.
If $D\ge8192$, then $k_D\ge23$, so $\mu_D\ge46/9>1$.

Finally $s\ge1$.  For $w=Sz$ one has
$\|\mathcal F_B(w)\|_\infty\ge(7/8)s^3\|z\|_\infty^4$ and
$\|z\|_\infty\ge\|w\|_\infty/s$.  Hence the duplication factor
is at least $7/(8s)\ge7/(8c)=\epsilon$, proving
\eqref{eq-selmer-cubic62-factor-bound}.
\end{proof}

\subsection{A finite generator criterion}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cubic62-generator-criterion}\ignorespaces
Suppose $\mathcal E_D$ has rank one, rational torsion of order three,
with $D\ge8192$.  Let $G$ be a
nontorsion point, let $m$ be a positive common multiple of the local component
group orders, and suppose $H(G)<U$.  If $G$ has free index $n$, then
\begin{equation}\label{eq-selmer-cubic62-index-bound}
 n^2<m^2U/\mu_D.
\end{equation}
The following tests suffice to exclude a proposed prime divisor of $n$.

For a prime $\ell\ne3$, find a good prime $p\ge5$ with
$\ell\mid N_p=\#\mathcal E_D(\F_p)$ such that
\begin{equation}\label{eq-selmer-cubic62-reduction-test}
 [N_p/\ell]\overline G\ne O.
\end{equation}
For $\ell=3$, it suffices that the two rational cube classes
\begin{equation}\label{eq-selmer-cubic62-kummer-test}
 [D],\qquad [8y(G)+4a_3-4D]
\end{equation}
are linearly independent over $\F_3$.
\end{proposition} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-103}\ignorespaces
Write $G=nG_0+T$ for a full generator $G_0$ and rational torsion $T$.
The point $mG_0$ has nonsingular reduction everywhere.  The height
lemma and quadraticity give
$\mu_D<H(mG_0)=m^2H(G)/n^2$, proving
\eqref{eq-selmer-cubic62-index-bound}.

If $\ell\ne3$ divides $n$, write $G=\ell Q+T'$ with $3T'=O$.
At a good prime $p\ge5$, rational three-torsion injects into the
reduction group, so $3\mid N_p$ and $3\mid N_p/\ell$.
Then $[N_p/\ell]\overline G=[N_p]\overline Q=O$, contrary to
\eqref{eq-selmer-cubic62-reduction-test}.

The $\psi$-Kummer map on $A_D$ is represented by $Y-4D$ away from
its exceptional divisor, and the torsion image spans $[D]$.
If $G=3Q+T'$, its Kummer class lies in this line, contradicting
\eqref{eq-selmer-cubic62-kummer-test}.
\end{proof}

An upper bound $U$ is particularly cheap here.  Starting from the
coprime integer pair $(u,v)$ for $x(G)$, apply four times
\[
 (u,v)\longmapsto
 \bigl(u^4-2D^2uv^3,\ 4u^3v+D^2v^4\bigr)
\]
and cancel the gcd after each step.  Let $b$ be the maximum bit length
of the resulting numerator and denominator, and let
\[
 M=\max(1+2D^2,4+D^2),\qquad M<2^c.
\]
The coefficient bound gives $h(x(2Q))\le4h(x(Q))+\log M$ for
every rational point, even when finite cancellation occurs.
Telescoping above the fourth double yields the exact upper bound
\begin{equation}\label{eq-selmer-cubic62-height-upper}
 H(G)<U:=\frac{b+c/3}{4^4}\frac{693147181}{10^9}.
\end{equation}
The rational inequality $\log2<693147181/10^9$ follows by bounding
the geometric tail in
\[
 \log2=2\sum_{j\ge0}\frac{3^{-2j-1}}{2j+1}.
\]

\subsection{The complete finite checks}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-cubic62-algebraic}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-104}\ignorespaces
For each displayed $D$, initialize the minimal model
\eqref{eq-selmer-cubic62-minimal} and its cubic two-division algebra.
Compute an integral basis and the complete class and unit groups of
the cubic two-division field, certify these groups, and use that
same structure for the base and quadratic-twist two-descents.
Table~\ref{tab-selmer-cubic62-two-descent} gives the field discriminant,
class-group invariants and exact Selmer dimensions for every row.
The defining polynomial is $x^3+D^2/4$ for even $D$ and
$x^3+16D^2$ for odd $D$.  On the base curve the outputs $(r_1,r_2,s)$ are
$(1,1,0)$ and the displayed point is verified to be nontorsion.
On its quadratic twist by $-q_D$ the outputs are $(0,0,0)$.
The two-division polynomial is irreducible in every case.
The two-descent relation is
\[
 r_2=\dim\Sel_2(E)-\dim E(\Q)[2]-s;
\]
see \citet[\texttt{ellrank}, technical explanation]{ser-PARIGroup2026}.
It follows that the base two-Selmer dimension is one and that the
twist two-Selmer group vanishes.  The Kummer exact sequence proves
the stated rank and two-primary conclusions; the odd-degree isogeny
identifies the base and companion two-primary groups.

Every $D$ in the table is at least $23973$, so the lower-height
lemma applies.  Exact local reduction gives $m=3$ or $6$ as listed.
Four rational duplications give \eqref{eq-selmer-cubic62-height-upper}.
The table gives an integer $J>m^2U/\mu_D$; thus $n^2<J$.
Every such $J$ is at most $19$, so $n\le4$ and only the primes two and three can divide $n$.
Table~\ref{tab-selmer-cubic62-saturation} gives a good prime for
each required test \eqref{eq-selmer-cubic62-reduction-test}.
At each displayed prime the point count is recomputed directly as
\[
 N_p=p+1+\sum_{x\in\F_p}\left(\frac{x^3+D^2/4}{p}\right),
\]
and the group operation is the rational chord-and-tangent formula
reduced modulo $p$. In fact $p=5$ or $11$, so cubing permutes
$\F_p$ and $N_p=p+1$. The required multiple is $3\overline G_D$
or $6\overline G_D$, respectively.
For three, the same table gives two primes at which the valuation
matrix of \eqref{eq-selmer-cubic62-kummer-test} has nonzero determinant.
This proves that $G_D$ is full.

The companion has no rational three-torsion. A nonzero rational
root of its three-division polynomial $3x(x^3-1728D^2)$ would
force $D$ to be a cube, and at $x=0$ the ordinate would have square
$-432D^2$. The isogeny identifies its prime-to-three rational
torsion with that of $A_D$, hence this too is zero.
Choose a generator $H$ of $C_D(\Q)$ with $\phi(G_D)=nH$, $n>0$.
Write $\psi(H)=m'G_D+T$ with $T$ torsion. Then $m'n=3$ since
$\psi\phi=[3]$. The index of $\psi C_D(\Q)$ in $A_D(\Q)$ is
$3m'$, at least nine by the two independent cube classes.
Thus $m'=3$ and $n=1$.

Finally, exact reduction and quadratic-symbol computations give
all conductor, Tamagawa, torsion, root-number and splitting
assertions.  The auxiliary primes and points are the explicit input
in Table~\ref{tab-selmer-cubic62-inputs}; the checks require no
analytic leading value and no BSD assumption.
\end{proof}

\begingroup
\small
\begin{longtable}{rrrrrr}
\caption{The sixty-two base points and auxiliary primes.
The point $(x_D,y_D)$ lies on \eqref{eq-selmer-cubic62-minimal}.
The last column satisfies $m^2U/\mu_D<J$, with $U$ from
\eqref{eq-selmer-cubic62-height-upper} and $\mu_D$ from
\eqref{eq-selmer-cubic62-rational-lower}.}
\label{tab-selmer-cubic62-inputs}\\
\toprule
$D$&$x_D$&$y_D$&$q_D$&$m$&$J$\\\midrule
\endfirsthead
\toprule $D$&$x_D$&$y_D$&$q_D$&$m$&$J$\\\midrule
\endhead
23973&732&23149&479&3&6\\
29756&173&15051&503&6&19\\
41638&654&-26705&71&3&6\\
54322&692&32697&167&6&18\\
64842&-606&28785&71&3&5\\
66548&-508&-31242&23&6&16\\
77644&4956&-351050&503&3&6\\
109906&2456&-133545&1367&6&19\\
123369&-1394&33107&1607&3&5\\
180452&1832&-119538&431&6&17\\
237474&-1422&105939&71&3&5\\
302742&-2178&-112167&1223&3&5\\
317626&-2914&21855&2207&6&14\\
404361&4518&-364829&2063&3&5\\
483874&-3082&-171051&1103&6&15\\
516082&8022&-763427&983&3&5\\
520114&8043&-766766&167&3&5\\
540015&7770&-736208&1151&3&5\\
664846&7868&-773031&4679&6&16\\
734551&13478&-1607252&2591&6&16\\
797091&9546&-1014263&71&3&5\\
884225&15650&-2007113&2399&6&16\\
970278&-6141&-61410&1607&3&4\\
1141278&6834&-802995&1103&3&5\\
1329300&7596&-938106&839&3&5\\
1447950&-7350&-356475&311&3&4\\
1544703&16882&-2325496&503&3&5\\
1673503&17342&-2432216&1847&6&16\\
1695246&9366&-1240995&1223&3&4\\
1724025&19050&-2767013&359&3&5\\
1728084&-8772&-267546&2711&3&4\\
1933882&-9718&131193&503&6&14\\
1952732&12932&-1765218&431&6&14\\
1958564&10148&-1415646&191&6&14\\
2028894&20703&-3146856&1847&3&4\\
2131950&11650&-1648475&1559&3&4\\
2227484&16748&-2436834&983&6&14\\
2627386&19178&-2963001&263&6&14\\
3000450&18075&-2855850&1031&3&4\\
3072692&15677&-2492643&479&6&14\\
3200868&23364&-3913470&2207&3&4\\
3238452&17892&-2889558&1487&3&4\\
3517220&23765&-4063815&3911&6&14\\
3892534&21746&-3751185&71&6&14\\
3952366&27071&-4872780&359&6&14\\
3952748&31877&-6024753&647&6&14\\
4538772&23157&-4191417&647&3&4\\
4774212&31204&-6006770&239&3&4\\
5044692&26412&-4978662&1319&3&4\\
5799652&33524&-6788610&383&6&14\\
6032586&42483&-9261294&1487&3&4\\
6591300&38100&-8134350&359&3&4\\
6679092&34077&-7122093&1151&3&4\\
6699300&48900&-11320350&719&3&4\\
7216342&49427&-11565918&8231&6&14\\
7850388&53404&-12950470&647&3&4\\
9266830&59786&-15335109&3671&6&14\\
9863622&51642&-12729753&887&3&4\\
10349898&61242&-16014783&503&3&4\\
10862516&55421&-14132355&47&6&14\\
11925276&62436&-16701630&1031&3&4\\
14478444&77013&-22564809&1151&3&4\\
\bottomrule\end{longtable}\endgroup
\begingroup
\small
\begin{longtable}{rrrrr}
\caption{Exact index-exclusion witnesses.  The column $p_2$ gives
a reduction prime satisfying \eqref{eq-selmer-cubic62-reduction-test}; a dash
means that the height bound already forces index one.  The last three columns
give two valuation primes and the nonzero determinant modulo three in
\eqref{eq-selmer-cubic62-kummer-test}.}
\label{tab-selmer-cubic62-saturation}\\
\toprule
$D$&$p_2$&$r$&$s$&$\det$\\\midrule
\endfirsthead
\toprule $D$&$p_2$&$r$&$s$&$\det$\\\midrule
\endhead
23973&5&3&61&1\\
29756&5&2&173&2\\
41638&5&2&191&1\\
54322&5&2&157&1\\
64842&5&2&101&2\\
66548&5&2&127&2\\
77644&5&2&7&1\\
109906&5&2&179&2\\
123369&5&3&17&1\\
180452&5&2&197&1\\
237474&5&2&3&2\\
302742&5&2&11&2\\
317626&5&2&47&1\\
404361&5&3&179&1\\
483874&5&2&23&2\\
516082&5&2&7&2\\
520114&5&2&7&1\\
540015&11&3&7&1\\
664846&5&2&13&1\\
734551&5&23&109&2\\
797091&5&3&37&1\\
884225&11&5&113&1\\
970278&--&2&3&1\\
1141278&5&2&3&1\\
1329300&11&2&5&2\\
1447950&--&2&3&1\\
1544703&5&3&23&1\\
1673503&5&13&23&2\\
1695246&--&2&181&2\\
1724025&11&3&5&1\\
1728084&--&2&3&2\\
1933882&5&2&113&2\\
1952732&5&2&61&1\\
1958564&5&2&43&1\\
2028894&--&2&3&2\\
2131950&--&2&3&2\\
2227484&5&2&7&2\\
2627386&5&2&137&2\\
3000450&--&2&3&1\\
3072692&5&2&61&2\\
3200868&--&2&3&2\\
3238452&--&2&71&1\\
3517220&11&2&5&1\\
3892534&5&2&83&2\\
3952366&5&2&11&2\\
3952748&5&2&127&2\\
4538772&--&2&3&2\\
4774212&--&2&3&2\\
5044692&--&2&3&1\\
5799652&5&2&17&1\\
6032586&--&2&3&1\\
6591300&--&2&127&1\\
6679092&--&2&3&2\\
6699300&--&2&137&2\\
7216342&5&2&7&1\\
7850388&--&2&3&2\\
9266830&11&2&5&1\\
9863622&--&2&151&2\\
10349898&--&2&3&2\\
10862516&5&2&157&2\\
11925276&--&2&3&2\\
14478444&--&2&3&2\\
\bottomrule\end{longtable}\endgroup
\begingroup
\small
\begin{longtable}{rrcc}
\caption{Certified cubic fields and exact two-descent dimensions.
The class group is the product of cyclic groups of the listed orders;
$(1)$ denotes the trivial group.  The same certified cubic structure is used
for both curves.  The last column is
$(\dim\Sel_2(\mathcal E_D),\dim\Sel_2(F_D))$;
the Cassels two-pairing correction is zero in both computations.}
\label{tab-selmer-cubic62-two-descent}\\
\toprule
$D$&$|\disc K_D|$&class-group invariants&two-Selmer dimensions\\\midrule
\endfirsthead
\toprule $D$&$|\disc K_D|$&class-group invariants&two-Selmer dimensions\\\midrule
\endhead
23973&62068110732&$(108,3)$&$(1,0)$\\
29756&664064652&$(21,3)$&$(1,0)$\\
41638&11702630547&$(3,3)$&$(1,0)$\\
54322&2213159763&$(3)$&$(1,0)$\\
64842&28380273507&$(3)$&$(1,0)$\\
66548&3321477228&$(9,3)$&$(1,0)$\\
77644&40692987468&$(3,3,3)$&$(1,0)$\\
109906&9059496627&$(99,3)$&$(1,0)$\\
123369&1643750297388&$(3,3,3)$&$(1,0)$\\
180452&24422193228&$(9,3)$&$(1,0)$\\
237474&42295425507&$(3)$&$(1,0)$\\
302742&568095363&$(33)$&$(1,0)$\\
317626&75664706907&$(3,3)$&$(1,0)$\\
404361&1962093819852&$(3,3)$&$(1,0)$\\
483874&175600535907&$(3,3,3)$&$(1,0)$\\
516082&1797799257387&$(3,3)$&$(1,0)$\\
520114&1826000367723&$(3,3)$&$(1,0)$\\
540015&31494549624300&$(3,3,3,3)$&$(1,0)$\\
664846&1961628123&$(3,3)$&$(1,0)$\\
734551&6474782059212&$(9,3,3)$&$(1,0)$\\
797091&68618238726348&$(3,3,3)$&$(1,0)$\\
884225&375289848300&$(3,3)$&$(1,0)$\\
970278&6354715931667&$(3,3)$&$(1,0)$\\
1141278&8791979444667&$(3,3)$&$(1,0)$\\
1329300&53011154700&$(111,3,3)$&$(1,0)$\\
1447950&11552469075&$(3,3)$&$(1,0)$\\
1544703&257699594686572&$(9855,3,3)$&$(1,0)$\\
1673503&33607347492108&$(3,3,3)$&$(1,0)$\\
1695246&19398548253483&$(3,3,3)$&$(1,0)$\\
1724025&12840172706700&$(3,3,3)$&$(1,0)$\\
1728084&20157351599628&$(3,3,3)$&$(1,0)$\\
1933882&2804924692443&$(3,3,3)$&$(1,0)$\\
1952732&2859871697868&$(3,3,3)$&$(1,0)$\\
1958564&2876979706572&$(3,3,3)$&$(1,0)$\\
2028894&567056598507&$(141,3,3)$&$(1,0)$\\
2131950&1227206916675&$(3,3)$&$(1,0)$\\
2227484&3721263727692&$(3,3,3)$&$(1,0)$\\
2627386&5177367894747&$(3,3,3)$&$(1,0)$\\
3000450&2430729054675&$(51,3)$&$(1,0)$\\
3072692&144511777452&$(3,3)$&$(1,0)$\\
3200868&7684166965068&$(3,3,3)$&$(1,0)$\\
3238452&7865678517228&$(3,3,3,3)$&$(1,0)$\\
3517220&189349538700&$(3,3,3)$&$(1,0)$\\
3892534&11363865705867&$(3)$&$(1,0)$\\
3952366&11715897748467&$(45,3)$&$(1,0)$\\
3952748&11718162563628&$(9,3,3)$&$(1,0)$\\
4538772&315313029612&$(63,3,3)$&$(1,0)$\\
4774212&17094825165708&$(3,3,3)$&$(1,0)$\\
5044692&171780192280332&$(9,3,3)$&$(1,0)$\\
5799652&87290562252&$(3,3)$&$(1,0)$\\
6032586&17346701043&$(3,3)$&$(1,0)$\\
6591300&11730213636300&$(135,3,3)$&$(1,0)$\\
6679092&6145292288268&$(3,3,3)$&$(1,0)$\\
6699300&12117767532300&$(3,3,3)$&$(1,0)$\\
7216342&39056693895723&$(3,3,3)$&$(1,0)$\\
7850388&50234632812&$(3,3,3)$&$(1,0)$\\
9266830&64405603686675&$(3,3)$&$(1,0)$\\
9863622&72968279219163&$(3,3)$&$(1,0)$\\
10349898&4278477059883&$(3,3)$&$(1,0)$\\
10862516&1806034497708&$(9,3,3)$&$(1,0)$\\
11925276&7933325634828&$(9,3,3)$&$(1,0)$\\
14478444&157219005495852&$(3,3,3)$&$(1,0)$\\
\bottomrule\end{longtable}\endgroup

To reproduce the descents of \cite[\S23, pp.~118--125]{murm-Selmer}
use the rows of Table~\ref{tab-selmer-cubic62-inputs}. In PARI/GP
2.19.1 let $E,F$ be the minimal models of $\mathcal E_D,F_D$ and
$P=[x_D,y_D]$. Set $Z=\texttt{ellrankinit}(E)$. Require
$\texttt{bnfcertify}(Z[3][1])=1$ for the single cubic field, then
take the first three entries of $\texttt{ellrank}(Z,0,[P])$ and
$\texttt{ellrank}([Z,F],0)$
\citep[\texttt{ellrank}, \texttt{ellrankinit}]{ser-PARIGroup2026}.
No analytic value or Tate--Shafarevich order is assumed.

\subsection{Certified regulator and real-period normalization}

For use in the analytic quotient, the regulator is evaluated after
forming $R=mG_D$ exactly and checking nonsingular reduction at each
bad prime.  An especially simple interval scheme uses the Euclidean
norm on homogeneous coordinates.  For $\|(u,v)\|_2=1$, the
duplication factor
\[
 \Phi_2(u,v)=\sqrt{F(u,v)^2+G(u,v)^2}
\]
lies between $\epsilon/4$ and $2M$: this follows from
$\|(u,v)\|_\infty\ge1/\sqrt2$ and the coefficient bound $M$.
Normalize by $\Phi_2$ after each duplication.  Starting from the
exact rational coordinates of $R$, the sum of the first $k$ terms
in the logarithmic height series differs from $H(R)$ by at most
\begin{equation}\label{eq-selmer-cubic62-height-tail}
 \frac{\log(2M)+\log(4/\epsilon)}{3\cdot4^k}.
\end{equation}
There is no finite correction, by the coprimality argument in
Lemma~\ref{lem-selmer-cubic62-real-factor}.  Divide by $m^2$ to
obtain $H(G_D)$.  The use of a Euclidean norm changes the naive
height by a bounded amount and hence leaves its canonical limit
unchanged.  The interval computation uses $k=64$ and 512-bit
ball arithmetic, including the complete tail
\eqref{eq-selmer-cubic62-height-tail}.

For the full real period of $dx/(2y+a_3)$, put
\[
 r=-B^{1/3},\qquad d=3r^2,\qquad
 \mu=\frac12-\frac{3r}{4\sqrt d}.
\]
Completing the square and integrating over both real branches gives
\[
 \Omega_D=\int_r^\infty\frac{dx}{\sqrt{x^3+B}}
 =\frac{\pi}{d^{1/4}\operatorname{AGM}(1,\sqrt{1-\mu})}.
\]
Indeed, substitute $x-r=\sqrt d\,t$, then $t=s^2$, and finally
$s=\tan\theta$ to obtain the complete elliptic integral with
parameter $\mu$.  This fixes both the period and height factors
in the rank-one quotient
\[
 \frac{L'(\mathcal E_D,1)\,\#\mathcal E_D(\Q)_{\rm tors}^2}
      {\Omega_D\,c_D\,H(G_D)}.
\]
Its arithmetic identification is a separate assertion, requiring
the analytic and BSD inputs in the subsequent argument.

\subsection{Companion quotients and three-primary structures}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cubic62-companions}\ignorespaces
Let $D$ be one of the sixty-two entries in
Table~\ref{tab-selmer-cubic62-inputs}.  Write $Q_A,Q_C$ for the
rank-one BSD leading quotients formed with full generators and minimal
N\'eron differentials.  If $Q_A=9$, then $Q_C=81$ for
\begin{equation}\label{eq-selmer-cubic62-order81-list}
\begin{gathered}
64842,\ 123369,\ 970278,\ 1141278,\ 1447950,\\
1728084,\ 2131950,\ 3000450,\ 3200868,\ 3892534,\\
3952366,\ 4774212,\ 5044692,\ 5799652,\ 6032586,\\
6591300,\ 6699300,\ 9266830,\ 10349898,\ 11925276,
\end{gathered}
\end{equation}
and $Q_C=9$ for the other forty-two entries.
If in addition $\#\Sha(A_D)=9$, then
\[
 \Sha(A_D)\simeq(\Z/3)^2,\qquad
 \Sha(C_D)\simeq
 \begin{cases}
 (\Z/9)^2,&D\text{ in \eqref{eq-selmer-cubic62-order81-list}},\\
 (\Z/3)^2,&\text{otherwise}.
 \end{cases}
\]
Consequently full BSD on $A_D$, together with $Q_A=9$, proves full BSD
on the companion as well.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-105}\ignorespaces
The explicit isogeny \eqref{eq-selmer-isogeny-phi} pulls the invariant
differential on the original $C_D$ model back to that on the original
$A_D$ model: differentiating its first coordinate cancels the factor
appearing in its second coordinate.  If $u_A,u_C$ are the scaling
parameters from these original models to minimal ones, its minimal
differential factor is $c_\phi=u_C/u_A$.  Exact reduction gives $c_\phi=1$
on fifty-two rows and $c_\phi=3$ on ten rows.
Both real groups are connected and the real isogeny has kernel of
order three, so
\[
 3\Omega_C=c_\phi\Omega_A.
\]
The companion has generator $\phi(G_D)$. Functoriality of the
canonical height gives $H_C(\phi(G_D))=3H_A(G_D)$.
Using the rational torsion orders $3$ and $1$, we obtain
\[
 \frac{Q_C}{Q_A}=\frac{c_A}{9c_\phi c_C},\qquad
 Q_C=\frac{c_A}{c_\phi c_C}\quad\text{if }Q_A=9.
\]
The local reduction factors give $81$ on the twenty displayed rows
and $9$ on the other forty-two.

There is an independent isogeny-Selmer determination of the same ratio.
The exact matrices and the two independent rational Kummer classes give
\[
\begin{array}{c|c|c|c|c}
\#D&s_\phi&s_\psi&
 a=\dim\Sha(A_D)[\phi]&b=\dim\Sha(C_D)[\psi]\\\hline
20&0&4&0&2\\
42&1&3&1&1.
\end{array}
\]
Here $A_D(\Q)/\psi C_D(\Q)$ has dimension two and
$C_D(\Q)/\phi A_D(\Q)$ is zero, because both free generators have
already been proved full.

Assume now that $\#\Sha(A_D)=9$.  The isogeny exact sequence makes
$\Sha(C_D)$ finite.  Under the perfect Cassels--Tate pairings,
$\phi$ and $\psi$ are adjoint, so
\[
 \#\bigl(\Sha(C_D)/\phi\Sha(A_D)\bigr)
 =\#\Sha(C_D)[\psi]=3^b,
 \qquad
 \frac{\#\Sha(C_D)}{\#\Sha(A_D)}=3^{b-a}.
\]
Thus the companion orders are respectively $81$ and $9$.
Perfect alternation on a finite odd-primary group forces its invariant
factors to occur in equal pairs.  This already gives $(\Z/3)^2$ for
every group of order nine in the statement.
For a row with $(a,b)=(0,2)$, one has
\[
 \psi\bigl(\Sha(C_D)[3]\bigr)\subseteq\Sha(A_D)[\phi]=0.
\]
Hence $\Sha(C_D)[3]=\Sha(C_D)[\psi]$ has dimension two.
The order $81$, this dimension and perfect alternation force
$\Sha(C_D)\simeq(\Z/9)^2$.  No full three-Selmer pairing computation
is needed for this last inference.
\end{proof}
\section{The sixty-two leading-term quotients}
\label{sec-selmer-cubic62-analytic}

The generator theorem supplies the regulator with no unresolved
index.  We now isolate the analytic quotient for every row, and
then apply the full CM formula.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cubic62-analytic}\ignorespaces
For the sixty-two curves of
Theorem~\ref{thm-selmer-cubic62-algebraic}, put
\[
 Q_D=\frac{9L'(\mathcal E_D,1)}
              {c_D\Omega_D H(G_D)}.
\]
Then $L'(\mathcal E_D,1)>0$ and
\begin{equation}\label{eq-selmer-cubic62-quotient-bound}
 |Q_D-9|<1.26\cdot10^{-13}.
\end{equation}
Consequently $Q_D=9$ exactly, every $\mathcal E_D$ has analytic
rank one, and $\#\Sha(A_D)=9$.
\end{proposition} \sourcecredit{The inputs are \citet{ser-WWX2026}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-106}\ignorespaces
The functional equation has sign $-1$ by the local reductions
in Theorem~\ref{thm-selmer-cubic62-algebraic}.  Write
$c=2\pi/\sqrt{N_D}$.  The first identity of
\eqref{eq-selmer-cm163-mellin} applies to every such curve:
\[
 L'(\mathcal E_D,1)=2\sum_{n\ge1}\frac{a_n}{n}E_1(cn).
\]
Here the coefficients are determined by exact finite-field
arithmetic.  At a good prime $p$, set
$a_p=p+1-\#\mathcal E_D(\F_p)$ and use
$a_{p^k}=a_pa_{p^{k-1}}-pa_{p^{k-2}}$.
At multiplicative reduction use $a_{p^k}=a_p^k$, with
$a_p=1$ or $-1$ according to splitness, and at additive
reduction use $a_{p^k}=0$ for $k\ge1$.
Multiplicativity determines all other coefficients.
These are precisely the local Euler factors of the elliptic
$L$-function; no assumed rank or BSD value enters them.

Take
\[
 M_D=\left\lceil\frac{50\sqrt{N_D}}{2\pi}\right\rceil.
\]
The computation checks $c(M_D-1)<50\le cM_D$ in ball
arithmetic.  Since $|a_n|\le2n$, the tail is at most
\[
 T_D=\frac{4e^{-c(M_D+1)}}
                 {c(M_D+1)(1-e^{-c})}.
\]
For the finite sum use exactly the geometric blocks, degree-$24$
Taylor polynomials and coefficient recurrences proved after
\eqref{eq-selmer-cm163-tails}.  To make the numerical enclosure
fully specified, for a block $[l,h]$ put
$m=(l+h)/2$, $r=(h-l)/(h+l)$, $x=cm$, and
$B=\sum_{n=l}^h|a_n|$.
Let $v_j$ be the true Taylor coefficients and $b_j$ their
binary64 approximations, interpreted as exact rationals.
With $u=2^{-63}$, $\gamma_k=ku/(1-ku)$ and
$r_+=r(1+\gamma_2)$, define
\[
 \begin{aligned}
 e_{\rm coeff}&=\frac Bm\sum_{j=0}^{24}|v_j-b_j|r^j,\\
 e_{\rm Tay}&=\frac{2B E_1(x/2)(2r)^{25}}{m(1-2r)},\\
 P_b&=\frac Bm\sum_{j=0}^{24}|b_j|r_+^j,\\
 e_{\rm weight}&=\gamma_{112}P_b,\qquad
 e_{\rm sum}=\gamma_{t-1}(1+\gamma_{112})P_b,
 \end{aligned}
\]
where $t$ is the number of nonzero terms in the block and the
last error is zero when $t=0$.
The coefficient difference is evaluated outwards at $256$ bits.
Horner evaluation, the division by $m$, multiplication by the
integer $a_n$ and accumulation use a $64$-bit significand.
The integers and the recorded absolute sums are exact.
The operation count leading to $\gamma_{112}$ includes the
evaluation of $(n-m)/m$; the inflated radius $r_+$ handles
its perturbation.  No overflow, underflow, fused operation or
reassociation occurs.  Each final block sum is converted from
its exact hexadecimal representation to a rational number.
Thus, if $S$ denotes the sum of those rational block sums,
\[
 \left|L'(\mathcal E_D,1)-2S\right|
 \le2\sum_{\rm blocks}
 (e_{\rm coeff}+e_{\rm Tay}+e_{\rm weight}+e_{\rm sum})+T_D.
\]
This derives the enclosure independently of any proposed value
of $Q_D$.

Table~\ref{tab-selmer-cubic62-analytic} lists all conductors,
cutoffs, and a strict bound $\varepsilon_D10^{-15}$ on
$|Q_D-9|$ after division by the regulator and period enclosures
of Section~\ref{sec-selmer-cubic62-generators}.
There are $1\,937\,641\,157$ coefficients in total; the largest
cutoff is $221\,229\,271$.
The following common bounds include the outer factor two:
\[
\begin{array}{c|c}
\text{error source}&\text{upper bound for every curve}\\\hline
\text{coefficient approximation}&5.95\cdot10^{-14}\\
\text{Taylor truncation}&2.74\cdot10^{-32}\\
\text{weight arithmetic}&1.90\cdot10^{-14}\\
\text{block accumulation}&3.34\cdot10^{-13}\\
\text{infinite tail}&6.83\cdot10^{-17}.
\end{array}
\]
Adding before rounding and taking the maximum over $D$ gives
less than $4.12\cdot10^{-13}$ for $L'$ (maximum at $D=9266830$).
The row-by-row divisions give
\eqref{eq-selmer-cubic62-quotient-bound}.
All $62$ enclosures are strictly positive.  The root number
therefore gives analytic rank exactly one.  Each curve has
$j=0$ and complex multiplication.  Theorem~1.1 of
\citet{ser-WWX2026}, with the regulator convention already fixed,
identifies $Q_D$ with the positive integer $\#\Sha(A_D)$.
The interval in \eqref{eq-selmer-cubic62-quotient-bound}
contains just one integer, proving the proposition.
\end{proof}

\begingroup\small
\setlength{\tabcolsep}{6pt}
\begin{longtable}{rrrr}
\caption{The sixty-two analytic enclosures. The last column gives the strict error bound $|Q_D-9|<\varepsilon_D10^{-15}$.}
\label{tab-selmer-cubic62-analytic}\\
\toprule $D$&$N_D$&$M_D$&$\varepsilon_D$\\\midrule\endfirsthead
\toprule $D$&$N_D$&$M_D$&$\varepsilon_D$\\\midrule\endhead
\midrule\multicolumn{4}{r}{Continued on the next page}\\\endfoot
\bottomrule\endlastfoot
23973&15517027683&991276&8\\
29756&1992193956&355187&3\\
41638&46810522188&1721718&8\\
54322&26557917156&1296843&6\\
64842&113521094028&2681196&4\\
66548&9964431684&794359&5\\
77644&40692987468&1605277&3\\
109906&108713959524&2623813&7\\
123369&410937574347&5101268&9\\
180452&73266579684&2153988&6\\
237474&169181702028&3273157&6\\
302742&2272381452&379342&3\\
317626&907976482884&7582763&7\\
404361&490523454963&5573398&39\\
483874&2107206430884&11551641&10\\
516082&7191197029548&21339819&17\\
520114&7304001470892&21506541&15\\
540015&7873637406075&22329441&10\\
664846&23539537476&1220926&3\\
734551&4856086544409&17536114&54\\
797091&17154559681587&32959448&54\\
884225&281467386225&4221864&23\\
970278&25418863726668&40120673&17\\
1141278&35167917778668&47191466&23\\
1329300&53011154700&1832204&2\\
1447950&46209876300&1710636&2\\
1544703&64424898671643&63872955&126\\
1673503&25205510619081&39951942&40\\
1695246&77594193013932&70097858&28\\
1724025&3210043176675&14257572&40\\
1728084&20157351599628&35727850&17\\
1933882&33659096309316&46168032&36\\
1952732&8579615093604&23309022&25\\
1958564&8630939119716&23378636&19\\
2028894&2268226394028&11984871&6\\
2131950&4908827666700&17631085&11\\
2227484&11163791183076&26588632&8\\
2627386&62128414736964&62724221&55\\
3000450&9722916218700&24813522&17\\
3072692&433535332356&5239652&10\\
3200868&7684166965068&22059138&15\\
3238452&7865678517228&22318153&14\\
3517220&568048616100&5997675&4\\
3892534&136366388470404&92927405&121\\
3952366&140590772981604&94355788&37\\
3952748&35154487690884&47182454&58\\
4538772&315313029612&4468494&5\\
4774212&17094825165708&32902013&26\\
5044692&171780192280332&104298168&72\\
5799652&261871686756&4072250&12\\
6032586&69386804172&2096181&4\\
6591300&11730213636300&27254807&22\\
6679092&6145292288268&19727017&15\\
6699300&12117767532300&27701383&20\\
7216342&468680326748676&172277476&57\\
7850388&50234632812&1783577&4\\
9266830&772867244240100&221229271&89\\
9863622&291873116876652&135952496&98\\
10349898&17113908239532&32920373&22\\
10862516&5418103493124&18523105&22\\
11925276&7933325634828&22413918&23\\
14478444&157219005495852&99779807&92\\
\end{longtable}
\endgroup

\begin{proof}[Proof of Theorem~\ref{thm-selmer-main-cubic62}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-107}\ignorespaces
Theorem~\ref{thm-selmer-cubic62-algebraic} proves the two full
generator assertions and the rank and torsion statements.
Proposition~\ref{prop-selmer-cubic62-analytic} proves full BSD
and Sha order nine on the first curve.  Apply
Proposition~\ref{prop-selmer-cubic62-companions} to obtain the
complete companion groups and its leading-term formula.
Isogenous curves have the same $L$-function, so the analytic
rank of the companion is also one.  Perfect alternation of
the finite Cassels--Tate pairing gives $(\Z/3)^2$ for the
first curve, completing the proof.
\end{proof}

\begin{remark}[Computational scope]\leavevmode\clubpenalty=10000\relax\label{rem-selmer-cubic62-checks}\ignorespaces
The exact coefficient recurrence and its floating-point
summation are different parts of the calculation.
In \cite[Remark~24.2, p.~130]{murm-Selmer} a separate PARI
interface checked the first $2000$ coefficients of each curve.
Reversing their signs failed the test in every row. This test
covers only the initial segment. Repeating the finite sums with
just the original programs and the exact descent and generator
inputs gave the same numerical outputs. No historical BSD
quotient supplies either a numerical input or an integrality
theorem. \end{remark} \sourcecredit{The inputs are \citet[Theorem on p.~25 and Remarks~1--2 on p.~26]{ser-RubinCM1991}; \citet[Remark~3, p.~26]{ser-RubinCM1991}; \citet[Theorem~1.1]{ser-WWX2026}.} %
\paragraph{Rubin's primewise comparison.}
Let $A/\mathbb Q$ be a quartic curve $y^2=x^3-Dx$ or a Jacobian of a
Fermat cubic $u^3+v^3=D$. Its endomorphisms over the CM field $K$
give $\mathcal O_K$, with $K=\mathbb Q(i)$ or
$\mathbb Q(\sqrt{-3})$, respectively. Write
$w_K=\#\mathcal O_K^\times$ and choose a minimal period lattice
$\Omega_K\mathcal O_K$ over $K$. If $L(A/\mathbb Q,1)\ne0$, put
\[
 B_K=\frac{\#A(K)^2 L(A/K,1)}{\Omega_K\overline{\Omega_K}} .
\]
Indeed the quadratic twist by the character of $K$ is isogenous
to $A$ over $\mathbb Q$ by a purely imaginary CM endomorphism.
Thus $L(A/K,1)=L(A/\mathbb Q,1)^2$ is nonzero, and
\citet[Theorem on p.~25 and Remarks~1--2 on p.~26]{ser-RubinCM1991}
gives finite $A(K)$ and $\Sha(A/K)$, with
$v_\ell(\#\Sha(A/K))=v_\ell(B_K)$ for $\ell\nmid w_K$.
His unit ambiguity is supported on $w_K$. Since the two sides of
the order formula are positive and $K\cap\mathbb R=\mathbb Q$,
$B_K$ is positive rational. If $\lambda\mid\ell$ and
$f_\lambda$ is its residue degree, the ordinary Kummer Selmer groups
satisfy
\[
 \sum_{\lambda\mid\ell} f_\lambda\,
   \operatorname{length}_{\mathcal O_{K,\lambda}}
       \Sel_{\lambda^\infty}(A/K)=v_\ell(B_K).
\]
The Kummer sequence gives the primary components of $\Sha(A/K)$
because $A(K)$ is finite. At split primes conjugation interchanges
the two components. At an inert prime the residue degree is two.
Each displayed length is therefore $v_\ell(B_K)/2$.
For the fine group impose zero localization above $\ell$ and at
bad places, and the unramified condition elsewhere. At a good
place $v\nmid\ell$ the unramified group is the cokernel of
$\Frob_v-1$ on $A[\lambda^\infty]$. The Frobenius scalar has
complex absolute value $(\#k_v)^{1/2}>1$, so its difference from
one acts surjectively. The fine group consequently injects into
the ordinary group and has its length as an upper bound.

Over $\mathbb Q$ in analytic rank one,
\citet[Remark~3, p.~26]{ser-RubinCM1991} already gives the
Birch--Swinnerton-Dyer valuation at each odd prime $\ell$ split
in $K$. Its arithmetic term is the length of
$\Sel_{\ell^\infty}(A/\mathbb Q)$ modulo
$A(\mathbb Q)\otimes\mathbb Q_\ell/\mathbb Z_\ell$.
The all-prime formula of \citet[Theorem~1.1]{ser-WWX2026} also covers
the inert and ramified primes and the prime two. Our finite
specializations determine the analytic rank, regulator and the
integers occurring in that formula.
\chapter{Pairings and complete cubic height classifications}
\label{ch:cubic-height-pairings}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited, and there is no statement on sections. The chapter supplies the proofs for
Theorem~\tref{thm-selmer-main-height200}: for each of the \(11538\) pairs \((A_D,C_D)\) that come from a rational
parameter of height at most \(200\), the rank, a basis of the Mordell--Weil group, and the \(3\)-primary
Tate--Shafarevich groups.

\rhitem{What it proves.}
The Cassels--Tate pairing on the Selmer groups of the two \(3\)-isogenies is computed exactly, by lifting classes
through cubic norm equations and evaluating local symbols. One of the two pairings is nonzero for exactly \(26\)
values of \(D\), where it gives \(\operatorname{Sha}(A_D)[3^\infty]\simeq(\mathbb Z/3)^2\) and
\(\operatorname{Sha}(C_D)[3^\infty]=0\) (Theorem~\tref{thm-selmer-phi-census}); the other has rank \(0\), \(2\)
or \(4\) at \(8355\), \(3114\) and \(69\) values (Proposition~\tref{prop-selmer-height200-first-pairings}). Four
values of \(D\) have rank two and both groups equal to \((\mathbb Z/3)^2\)
(Theorem~\tref{thm-selmer-full3-four}). All \(3859\) models of rank one, and then all \(11538\) pairs, have
explicit bases of their Mordell--Weil groups, proved complete by height bounds and saturation
(Theorems~\tref{thm-selmer-cubic-generation} and~\tref{thm-selmer-cubic-all-bases}). The image of the
Mordell--Weil group in the points over \(\mathbb Q_3\) is determined
(Proposition~\tref{prop-selmer-cubic-local-completion}). Classes of order three that are not in the kernel of an
isogeny are written as plane cubics by a construction with a second elliptic curve
(Propositions~\tref{prop-selmer-visibility-direct} and~\tref{prop-selmer-visibility-companion}).

\rhitem{What it rests on.}
Van Beek and Fisher \cite{ser-VBF2018} and Fisher and Newton \cite{ser-FisherNewton2014} for the pairing;
Fisher's Hessian \cite{ser-Fisher2012}; height estimates of Voutier and Yabuta
\cite{ser-VoutierYabutaMordell2016}; Siksek's infinite descent \cite{ser-Siksek1995}; computations in PARI/GP
\cite{ser-PARI217}.

\rhitem{What stays open.}
Nothing within the box. The results are finite computations, with certificates described in the chapter.
\end{readerhead}

\section{Exact pairings in a finite height box}
\label{sec-selmer-height200-pairings}

The finite calculation uses the two isogenies and the character
normalizations of Section~\ref{sec-selmer-descent}.  We give the arithmetic
of the multiplicative pairing explicitly, including the local lift at
three.  The construction is a specialization of the cubic norm method of
\citet{ser-VBF2018}; the finite calculation and the rational-point certificates
are additional inputs, not consequences of a predicted analytic rank.
Throughout this section $D>1$ is positive and cube-free,
\[
 A_D:y^2=x^3+16D^2,\qquad C_D:y^2=x^3-432D^2,
 \qquad T=(0,4D),
\]
and $\phi:A_D\to C_D$ and $\psi:C_D\to A_D$ are dual.

\subsection{The height box and exact point lower bounds}
\label{subsec-selmer-census-points}

For $H\geq1$, let
\[
 \Lambda_H=\{a/b:\ 0<|a|\leq H,\ 1\leq b\leq H,
                    \ (a,b)=1,\ a\ne b\}.
\]
Write $ab(a-b)=Dq^3$ with $D>0$ cube-free and $q\in\Z$ signed,
and denote by $\mathcal D_H$ the resulting set of $D$.
The model with parameter $a/b$ is isomorphic to $A_D$ after removing
the rational cube $q/b$ from $\lambda(\lambda-1)$.
Its marked point becomes
\begin{equation}\label{eq-selmer-census-marked-point}
 P_{a,b}=\left(\frac{4Dq}{b},\frac{4D(2a-b)}b\right),
 \qquad
 \delta_\psi(P_{a,b})=[D(a-b)/b].
\end{equation}
Indeed, subtracting $16D^2$ from the square of the second coordinate
gives $64D^2a(a-b)/b^2$, the cube of the first coordinate.
The Kummer formula follows from $y(P_{a,b})-4D=8D(a-b)/b$.

\begin{lemma}[Enumeration of the finite family]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-height200-enumeration}\ignorespaces
There are $48925$ parameters in $\Lambda_{200}$ and $11538$ elements
of $\mathcal D_{200}$.  The local matrices of
Theorem~\ref{thm-selmer-main-descent}, evaluated at these cube-free
integers, give the complete first-isogeny Selmer spaces for this family.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-108}\ignorespaces
The parameter count is
$4\sum_{n=1}^{200}\varphi(n)-3=48925$.
For each coprime pair in the defining box, add the prime valuations
of $|a|$, $b$, and $|a-b|$.  Retain their residues in $\{0,1,2\}$
to obtain $D$ and divide the remaining exponents by three to obtain
$|q|$.  Set the sign of $q$ equal to the sign of $ab(a-b)$.
The exact identity $ab(a-b)=Dq^3$ checks every normalization.
Sorting and removing equal $D$ gives $11538$ integers.  More explicitly, the outer loop is $b=1,\ldots,200$ and the inner
loop is $a=-200,\ldots,200$; discard $a=0$, $a=b$, and pairs with
$\gcd(a,b)>1$.  Compute
$D=\prod_p p^{(v_p(|a|)+v_p(b)+v_p(|a-b|))\bmod3}$ and mark
that integer in an initially empty set.  Counting its elements at the
end gives $11538$.  Each factor being at most $400$, trial division
completely determines every valuation in these loops.
For each such $D$, form the displayed local matrices and
take their kernels by row reduction over $\F_3$.
Consequently the computation uses the complete local images already
proved in Lemma~\ref{lem-selmer-local-images}.
\end{proof}

We require point lower bounds independently of any rank returned by a
point-search routine.  The following test is particularly economical
because many independent directions are already separated by
$\delta_\psi$.

\begin{lemma}[Exact independence through rational three-division]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-census-point-independence}\ignorespaces
Let $P_1,\ldots,P_m\in A_D(\Q)$.  Form the matrix over $\F_3$ of
$\delta_\psi(-T),\delta_\psi(P_1),\ldots,\delta_\psi(P_m)$ in the
prime-valuation basis.  For every projective nonzero vector in its
kernel, choose coefficients in $\{0,1,-1\}$ and form the corresponding
point $R$.  Suppose every such $R$ is nonzero and has no rational third.
Then $-T,P_1,\ldots,P_m$ are independent in
$A_D(\Q)/3A_D(\Q)$, and $\rk A_D(\Q)\geq m$.
All the required three-division tests are finite exact calculations.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-109}\ignorespaces
A relation modulo $3A_D(\Q)$ necessarily maps to zero under
$\delta_\psi$, so its coefficient vector occurs in the indicated
kernel.  Multiplying a nonzero vector by $-1$ does not change whether
its corresponding point has a rational third.  These are therefore
all possible relations.  A vector supported on $T$ alone cannot occur,
because $\delta_\psi(-T)=[D]\ne1$.
The rational three-primary torsion is cyclic of order three by
Lemma~\ref{lem-selmer-rational-three-torsion}; hence
$\dim A_D(\Q)/3A_D(\Q)=\rk A_D(\Q)+1$, proving the lower bound.

For explicit finiteness, put $b_0=16D^2$.  Formula
\eqref{eq-selmer-triplication} gives
\begin{equation}\label{eq-selmer-census-division-polynomial}
\begin{split}
 X^9-96b_0X^6+48b_0^2X^3+64b_0^3
 -9x(R)X^2(X^3+4b_0)^2=0
\end{split}
\end{equation}
for the abscissa of any rational third of a finite $R$.
Factor this polynomial over $\Q$, reconstruct the product, and certify
the irreducibility of each factor.  Every rational abscissa is then a
root of a linear factor.  For each such root $x$, test whether
$x^3+b_0$ is a rational square, test both ordinates, and verify
$[3](x,y)=R$ by the exact addition law.  The final equality also rejects
any spurious root caused by clearing the denominator of triplication.
The point $R=O$ is treated separately and is always divisible.
\end{proof}

If a combination is $3Q$, retain $-T$ and replace a $P_j$ with
coefficient $\pm1$ by $Q$. Solving for $P_j$ recovers the old
subgroup inside the new one. Its index is three if $Q$ was outside
the old subgroup and one otherwise. A zero combination allows
deletion of a redundant point. Only the final independence tests
prove a lower bound.
In the finite calculation, every input is a rational coordinate pair,
and its curve equation and all the final division tests are checked
anew.  No analytic rank, parity assertion, or uncertified descent bound
from the point-discovery routine enters this argument.

For the point lists used here one can omit the factorization.
At any prime $p$ at which $x(R)$ is integral, every rational root of
\eqref{eq-selmer-census-division-polynomial} is integral at $p$ by
monicity. Test all residues at such primes from $5$ to $43$.
In the final lists the kernel has dimension $0$, $1$ or $2$ in
$9942$, $1499$ and $97$ cases respectively. For each of the
$1499+4\cdot97=1887$ projective tests some prime in this range
excludes every root.

For example, take $D=7$ and $P=(-7,21)$. Both $P$ and $-T$ have
Kummer class $[7]$ since $-1$ is a cube. The one relation to test
gives $R=P+T=(8,-36)$. At $X=0,1,2,3,4$ the left hand side of
\eqref{eq-selmer-census-division-polynomial} takes the values
$1,3,3,2,3$ modulo five.

The ten additional points obtained from plane cubics use another exact
route to the same test.  If $F$ is a ternary cubic, put
\[
 H=-\tfrac12\det(\operatorname{Hess}F),\quad
 \Theta=(\nabla H)^{\mathsf t}\operatorname{adj}(\operatorname{Hess}F)
                  \nabla H,\quad
 J=\det(\nabla F,\nabla H,\nabla\Theta).
\]
At each of the ten rational points in the finite data of $F=0$, the candidate
coordinates are $x=-\Theta/(36H^2)$ and $y=-J/(648H^3)$.
The calculation verifies $H\ne0$, the resulting equation of $A_D$,
and independence of the three Kummer rows for $-T$ and the two points.
Their first-descent dimensions are $(s_\phi,s_\psi)=(0,3)$, so these
checks prove rank two and vanishing of both full three-primary groups.
The conclusion uses the verified coordinates and Kummer rows; it does
not require an unverified identification of a plane cubic with a torsor.

\subsection{A global lift from a rational cubic norm}
\label{subsec-selmer-psi-norm-lift}

Set
\[
 K=\Q(s),\quad s^2=-3,\quad \omega=(s-1)/2,\quad
 M=K(t),\quad t^3=D,\quad \sigma t=\omega^2t.
\]
We use $\sigma s=s$ and complex conjugation $\tau t=t$, $\tau s=-s$.
The torsion frame
\[
 T=(0,4D),\qquad U=(-4t^2,4Ds)
\]
satisfies $\sigma U=U+T$, as follows directly from the addition law.
Let $a\in\Q^\times/\Q^{\times3}$ represent a class of $S_\psi(D)$,
chosen as a positive integer supported on the primes dividing $D$.
Choose $\xi=x+yt+zt^2\in\Q(t)$ with
\begin{equation}\label{eq-selmer-psi-rational-norm}
 N\xi=x^3+Dy^3+D^2z^3-3Dxyz=a.
\end{equation}
The existence argument in Proposition~\ref{prop-selmer-pairing-termination}
applies.  For a finite certificate, the displayed rational identity
alone is needed: no completeness assertion concerning the norm solver's
class group or unit group is used.

\begin{lemma}[The global full-three lift]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-psi-global-lift}\ignorespaces
Put $B_a=(\sigma\xi)^2\sigma^2\xi$.  Then
\[
 \frac{\sigma B_a}{B_a}=\frac{a}{(\sigma\xi)^3},
 \qquad N_{M/K}B_a=a^3,\qquad
 \frac{B_a^2}{\tau B_a}=(\sigma\xi)^3.
\]
In the torsion frame $(T,U)$, $(a,B_a)$ is a full-three lift of the
multiplicative isogeny class $a$. \end{lemma} \sourcecredit{The inputs are \citet[Theorems~2.9 and~2.11, Lemma~2.10, pp.~15--17]{ser-VBF2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-110}\ignorespaces
Writing $\xi_i=\sigma^i\xi$ and using $\xi_0\xi_1\xi_2=a$
proves the first two equalities; $\tau\xi_i=\xi_{-i}$ gives the third.
The tangent function at $T$ is $y-4D$,
with divisor $3(T)-3(O)$.  In the chosen frame the Galois action
$\sigma U=U+T$ imposes precisely the compatibility
$\sigma B_a/B_a=a$ modulo cubes, while the product of the three
conjugates must be a cube.  The displayed identities verify these conditions, including the
complex-conjugation compatibility.
This is the $\Z/3\Z$-nonsplit lift of
\citet[Theorems~2.9 and~2.11, Lemma~2.10, pp.~15--17]{ser-VBF2018},
with its normalized tangent functions.  Thus its first coordinate is
the original isogeny class, and its second is a compatible full-three
coordinate, as claimed.
\end{proof}

For $a=1$ take $\xi=1$. For a noncube $a$ use
\cite[\S3.1, (22), p.~17]{ser-VBF2018}.
Suppose $\alpha^3=a$ and $N_{\Q(\alpha)/\Q}(u+v\alpha+z\alpha^2)=D$.
Set
\[
 A=uv-az^2,\quad B=v^2-uz,\quad C=v,\quad E=-z.
\]
Multiplication gives
\[
 u+v\alpha+z\alpha^2=\frac{A+B\alpha}{C+E\alpha},\qquad
 A^3-DC^3=-a(B^3-DE^3).
\]
Consequently
\begin{equation}\label{eq-selmer-psi-norm-reciprocity}
 \xi=\frac{A-Ct}{-B+Et},\qquad N_{\Q(t)/\Q}\xi=a.
\end{equation}
The denominator is nonzero: otherwise the noncube $D$ would be the
cube of a rational number, or $v=z=0$ would make $D$ itself a cube.
In either direction check \eqref{eq-selmer-psi-rational-norm}
exactly. A norm-one unit can shorten a witness.

\subsection{The local comparison and Hilbert~90}
\label{subsec-selmer-psi-local-comparison}

At a rational prime $p$, choose a point on the diagonal covering
\[
 v^3=a^2u^3+8aDz^3,\qquad z\ne0,
\]
with all the following evaluations nonzero.  Put
\[
 P=\left(uv/z^2,\;au^3/z^3+4D\right),\qquad \gamma=u/z.
\]
Then $P\in A_D(\Q_p)$ and $y(P)-4D=a\gamma^3$.
Define
\begin{equation}\label{eq-selmer-psi-local-functions}
 f_U=y+2stx+4Ds,\qquad
 \ell=y-4D-t(1-s)x,\qquad
 \kappa=\frac{x+4\omega t^2}{\ell}.
\end{equation}
These are functions on $A_D$, evaluated below at $P$.

\begin{lemma}[Exact local difference]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-psi-local-difference}\ignorespaces
With $B_a$ as above, put
\[
 \rho=\frac{B_a}{f_U(P)},\qquad
 c=(\sigma\xi\,\kappa(P)\gamma)^{-1}.
\]
Then $N_{M/K}c=1$ and $\sigma\rho/\rho=c^3$.
If a seed $e\in M\otimes\Q_p$ makes
\begin{equation}\label{eq-selmer-psi-hilbert90}
 h=e+c^{-1}\sigma e+(c\sigma c)^{-1}\sigma^2e
\end{equation}
invertible, then $\sigma h=ch$ and
$r=\rho/h^3\in(K\otimes\Q_p)^\times$.
Fix the same global choice of $\omega$ in all local symbols
\citep[Remark~1.4]{ser-VBF2018}. The resulting pairing exponents
are defined up to a common nonzero scalar, which leaves the rank
and radical unchanged. For $b\in S_\psi(D)$ the local term is
\begin{equation}\label{eq-selmer-psi-local-symbol}
 [K_w:\Q_p]^{-1}\operatorname{ind}_\omega(r,b)_w\in\F_3,
\end{equation}
where $w\mid p$ and the inverse is taken modulo three. \end{lemma} \sourcecredit{The inputs are \citet[Definition~1.2 and Lemma~1.3, pp.~6--7]{ser-VBF2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-111}\ignorespaces
The tangent $f_U$ has divisor $3(U)-3(O)$.
The chord $\ell$ passes through $T,U,-T-U$.
The numerator of $\kappa$ vanishes at $U+T$ and $-U-T$.
Their divisors therefore give
$\operatorname{div}\kappa=(U+T)-(T)-(U)+(O)$.
Comparing the leading terms at $O$ fixes the constant and yields
\[
 \frac{\sigma f_U}{f_U}=(y-4D)\kappa^3.
\]
Alternatively this identity follows by reducing both sides modulo
$y^2-x^3-16D^2$, $t^3-D$, and $s^2+3$.
Moreover
\[
 N(x+4\omega t^2)=x^3+64D^2,\qquad
 N\ell=(y-4D)(x^3+64D^2),
\]
so $N\kappa=(y-4D)^{-1}$.  Combine these identities with
$N\xi=a$ and $y(P)-4D=a\gamma^3$ to obtain $Nc=1$ and
$\sigma\rho/\rho=c^3$.
Applying $\sigma$ to \eqref{eq-selmer-psi-hilbert90}, and using
$c\sigma c\sigma^2c=1$, gives $\sigma h=ch$ term by term.
Thus $\rho/h^3$ is $\sigma$-fixed.

The global lift has tangent coordinates $(a,B_a)$ and the local point
lift has coordinates $(y(P)-4D,f_U(P))$.
The first quotient is a cube, while the second is $\rho$.
Dividing by $h^3$ expresses their difference in the isogeny kernel as
the class $r$ over $K_w$.  Restriction from $K_w$ to the cubic algebra
can lose the Kummer line generated by $D$; it causes no ambiguity in
\eqref{eq-selmer-psi-local-symbol}, since $b$ is a local norm from that
algebra and therefore $(D,b)_w=1$.
The Weil-pairing definition of Cassels--Tate now gives the Hilbert
symbol of this difference with $b$.  Restriction of a local Brauer
invariant multiplies it by $[K_w:\Q_p]$, giving the inverse degree
in \eqref{eq-selmer-psi-local-symbol}; see
\citet[Definition~1.2 and Lemma~1.3, pp.~6--7]{ser-VBF2018}.
\end{proof}

The calculation takes place in the complete six-dimensional étale
algebra with basis $1,t,t^2,s,ts,t^2s$; it remains valid when that
algebra splits.  A nonzero element need not be invertible in a product
of fields, so invertibility of $h$ is explicitly checked.  The seed
search tries the six basis vectors and their pairwise sums; every
accepted seed is accompanied by the exact finite local check below.
Local solubility supplies a nonempty open set of points, and removing
the finitely many zero and pole loci does not empty that set.

\subsection{The tame and wild local symbols}
\label{subsec-selmer-psi-symbols}

For $p\ne3$, write $r=\pi^e r_0$ and $b=\pi^f b_0$ over $K_w$,
where $r_0,b_0$ are units and the residue field has size $Q$.
The tame formula is
\[
 \operatorname{ind}_\omega(r,b)_w
 =\log_\omega\left(
       \overline r_0^{(Q-1)f/3}
       \overline b_0^{-(Q-1)e/3}\right).
\]
At split primes $Q=p$ and the degree factor is one; at inert primes
$Q=p^2$ and the degree factor is two modulo three.
At $2$ the integral basis $1,\omega$ is used in the residue field.

At $3$ put $\lambda=1-\omega$.  A basis of
$K_3^\times/K_3^{\times3}$ is
\[
 \lambda,\qquad \omega,\qquad 1+3\omega,\qquad 4+6\omega.
\]
The last three entries are $1-\lambda^i$ for $i=1,2,3$.
The $54$ signed products
$\pm\omega^{e_1}(1+3\omega)^{e_2}(4+6\omega)^{e_3}$,
$0\leq e_i<3$, are distinct modulo $9$ and exhaust the units modulo
$9$.  Their classes modulo cubes are therefore obtained by ignoring
the sign.  For completeness, cubes of units are $\pm1$ modulo $9$;
conversely $1+9a$ is a cube, since
$(1+3z)^3=1+9(z+3z^2+3z^3)$ and the equation
$z+3z^2+3z^3=a$ lifts uniquely from its residue class.
For $A+Bs=(A+3B)-2B\lambda$, its $\lambda$-valuation is
\[
 \min\{2v_3(A+3B),\ 2v_3(-2B)+1\};
\]
the two candidates have different parity, so they cannot cancel.

If the coordinates of $r$ and $b$ in this basis are
$e=(e_0,e_1,e_2,e_3)$ and $f=(f_0,f_1,f_2,f_3)$, respectively, then
\begin{equation}\label{eq-selmer-psi-wild-symbol}
 \operatorname{ind}_\omega(r,b)_3
 =2e_0f_3+e_1f_2+2e_2f_1+e_3f_0\pmod3.
\end{equation}
This is the wild cubic Hilbert-symbol table, not the tame formula;
its normalization is \citet[Proposition~1.5, table~(9), p.~8]{ser-VBF2018}.
The contribution over $\Q_3$ is twice
\eqref{eq-selmer-psi-wild-symbol}, because $[K_3:\Q_3]=2$.

\begin{lemma}[Complete finite support]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-psi-finite-support}\ignorespaces
For an integral representative $a$ supported on $D$ and a witness
$\xi$ in \eqref{eq-selmer-psi-rational-norm}, the local contributions
vanish outside the primes dividing $6D$ and the rational denominators
of the coefficients of $\xi$.  The infinite contribution is zero.
At a prime in that support, a term with second argument $b$ can be
omitted whenever $b\in\Q_p^{\times3}$.
\end{lemma}
\sourcecredit{The support argument is
\cite[Lemma~25.5, p.~135]{murm-Selmer}.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-112}\ignorespaces
Outside the stated support the curve has good reduction, the torsion
extension is unramified, and $a$ is a unit.  Every conjugate of $\xi$
is integral, and their product is a unit, so each is a unit.  The
global lift is consequently unramified.  The local rational-point
Kummer image is unramified as well, and the local Tate pairing of the
resulting unramified classes vanishes.  This is the usual good-reduction
vanishing in the cohomological pairing.  At the real place an odd-order
Brauer invariant is zero.  Finally, a cube is the zero Kummer class,
so its Hilbert symbol with every first argument is trivial.
For an integral $b$, the last condition is checked exactly by its
valuation modulo three and its unit part: every unit is a cube when
$p\equiv2\pmod3$, the cubic residue test applies when
$p\equiv1\pmod3$, and the unit residues are $\pm1$ modulo $9$ when
$p=3$.
\end{proof}

\subsection{Finite certificates and the passage to a pairing rank}
\label{subsec-selmer-psi-finite-certificates}

For each ordered first argument $a$, the certificate contains the three
rational coefficients of $\xi$.  For each required prime it contains
integers $u,z$, a rational approximation $v_0$ whose denominator is prime to the place $p$, and a Hilbert 90 seed. All $13\,167$ approximations are $p$-integral.
With $n=a^2u^3+8aDz^3$, it verifies the strict inequality
\[
 e=v_p(v_0^3-n)>2v_p(3v_0^2)=2d.
\]
Hensel's lemma gives a root $v$ with $v-v_0\in p^{e-d}\Z_p$.
The verification then evaluates the explicit functions above in
rational congruence balls.  A ball $x+p^N\Z_p$ is stored using rational
$x$ and integer $N$.  Addition takes the smaller absolute precision,
multiplication takes at least
$\min\{N_x+v_p(y),N_y+v_p(x),N_x+N_y\}$, and inversion of a ball excluding
zero has precision $N_x-2v_p(x)$.  These rules give exact containment,
including all loss of precision through division.

The relation $r\in K_w$ is proved in
Lemma~\ref{lem-selmer-psi-local-difference}; the independent arithmetic
also checks that its four nonquadratic coordinates are zero balls.
It requires enough remaining precision to determine the unit residues
used by the tame symbol or the complete unit class modulo $9$ at $3$.
Every inverse must exclude zero.  Thus a numerical cancellation or an
unstable residue cannot be accepted as a certificate.  The support
factorization is checked by exact multiplication, and every purported
support prime is subjected to a rigorous primality test.
The local sums are recomputed from the recorded roots and norm witnesses
by a second implementation using rational arithmetic, without calling
either a norm solver or a local root finder.

Let $W\subseteq S_\psi(D)$ be the Kummer image of the certified
rational points and $-T$.  Extend a basis of $W$ to a basis of
$S_\psi(D)$ and compute the matrix on the additional representatives.
The entire rational image lies in the radical of the pullback
Cassels--Tate form.  Hence this quotient matrix has exactly the rank
$t_\psi$ of the full first-isogeny pairing, even when the certified
points have not yet been proved to have full rank.  Alternation allows
one to compute one triangle and negate it to obtain the other.
A separate control at $D=330$ computes both ordered arguments and both
diagonal entries, obtaining
$\left(\begin{smallmatrix}0&1\\2&0\end{smallmatrix}\right)$.
Exact row reduction over $\F_3$ gives the pairing rank.

Combining this rank with the constant-character calculation below gives
\[
 \rk A_D(\Q)\leq
 U_D=s_\phi+s_\psi-1-t_\phi-t_\psi.
\]
Whenever this upper bound equals the independently certified point
lower bound, the defect formula of
Theorem~\ref{thm-selmer-main-descent} gives both complete groups:
\[
 \Sha(A_D/\Q)[3^\infty]\simeq(\Z/3\Z)^{t_\phi},\qquad
 \Sha(C_D/\Q)[3^\infty]\simeq(\Z/3\Z)^{t_\psi}.
\]
This conclusion includes the exclusion of higher exponents and divisible
three-primary subgroups; it is not merely a computation of elements
killed by three.  When equality fails, the first pairings alone make no
such assertion.  The separate full-generator and analytic argument for
the $62$ curves in Theorem~\ref{thm-selmer-main-cubic62}, and the further
full-three calculations for the residual rank-two curves, address those
cases individually.
\subsection{The constant-character pairing in the height--200 census}
\label{subsec-selmer-phi-census}

We give the specialization of the cubic norm method for the constant
character space.  This also fixes its normalization relative to the
characters in the first descent.  Write
\[
 K=\Q(s),\qquad s^2=-3,\qquad \zeta=(s-1)/2,
 \qquad M=K(r),\quad r^3=D,
\]
and let $\sigma r=\zeta^2r$, $\sigma s=s$, $\tau r=r$, and
$\tau s=-s$.  Thus $\tau\sigma\tau=\sigma^{-1}$.

\begin{lemma}[Jacobi-sum normalization]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-phi-jacobi}\ignorespaces
For a prime $q\equiv1\pmod3$, let $g_q$ be the least positive primitive
root, and define $\chi_q(g_q)=1$ in $\F_3$.  Put
\begin{equation*}
 J_q=\sum_{a\in\F_q}\zeta^{\chi_q(a)+\chi_q(1-a)},\qquad
 \alpha_q=qJ_q,
 \tag{$*$}\label{eq-selmer-phi-jacobi}
\end{equation*}
where a summand is zero if $a=0$ or $1$.  Put $\alpha_9=\zeta$.
Then $J_q\overline J_q=q$ and
$\alpha_q\overline\alpha_q=q^3$.  Under one common identification of
$H^1(\Q,\Z/3\Z)$ with the anti-invariant part of $K^\times/K^{\times3}$,
these elements represent $-\chi_q$ and $-u_3$, respectively, where
$u_3(\pm2)=1$ on $(\Z/9\Z)^\times$.
Consequently the character-coordinate kernel in the first descent is
unchanged when every coordinate is replaced by the corresponding
$\alpha$.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-113}\ignorespaces
Extend the multiplicative character $a\mapsto\zeta^{\chi_q(a)}$ by zero
at zero.  Its Gauss sum $G$ satisfies
$G^2=J_qG(\chi_q^2)$ and $G G(\chi_q^2)=q$; both identities follow by
grouping the terms of the product according to the sum of their two
arguments.  Thus $G^3=qJ_q$.  Complex conjugation sends $G$ to
$G(\chi_q^2)=q/G$, giving the asserted norm identities.
For $\ell\equiv1\pmod3$ coprime to $q$, the automorphism of the
cyclotomic field sending its $q$th root of unity to its $\ell$th power
sends $G$ to $\zeta^{-\chi_q(\ell)}G$.
For conductor~$9$ the cube root $\zeta_9$ of $\zeta$ transforms by
$\zeta^{(\ell-1)/3}=\zeta^{-u_3(\ell)}$ when
$\ell\equiv1\pmod3$.  Since all these characters are even, these
identities determine their values on every integer prime to the
conductor.  The sign is therefore common to all coordinates.
\end{proof}

\begin{proposition}[A rational norm lift]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-phi-normlift}\ignorespaces
Let $\alpha\in K^\times$ be a product of the elements in
Lemma~\ref{lem-selmer-phi-jacobi}, and write
$\alpha\tau\alpha=h^3$ with $h\in\Q^\times$.
Suppose $\xi\in M^\times$ satisfies
$N_{M/K}\xi=\alpha$.  Set
\[
 B=(\sigma\xi)(\sigma^2\xi)^2\,
       \tau\bigl((\sigma\xi)(\sigma^2\xi)^2\bigr),\qquad
 k=\frac{h\xi}{\alpha\,\sigma\tau\xi}.
\]
Then $B\in\Q(r)^\times$ and
\begin{equation*}
 \frac{\sigma B}{\alpha B}=k^3,\qquad
 N_{M/K}k=\alpha^{-1}.
 \tag{$\dagger$}\label{eq-selmer-phi-normlift}
\end{equation*}
On $C_D:y^2=x^3-432D^2$, the pair $(\alpha,B)$ is a global
three-covering lift of the isogeny class $\alpha$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~2.8]{ser-VBF2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-114}\ignorespaces
The first assertion follows from $\tau B=B$.
Writing $\xi_i=\sigma^i\xi$ and using
$\xi_0\xi_1\xi_2=\alpha$ and
$\tau\sigma=\sigma^2\tau$ gives the two displayed identities directly.
The relevant torsion frame is
\[
 S=(0,12Ds),\qquad T=(12r^2,-36D).
\]
The chord-and-tangent law gives $\sigma T=S+T$,
$\tau S=-S$, and $\tau T=T$.  The associated normalized tangent
functions are
$g_S=y-12Ds$ and $g_T=y+6rx-36D$.
In this frame the norm lift is exactly the
$\mu_3$-nonsplit construction of
\citet[Theorem~2.8]{ser-VBF2018}: its second coordinate is
$N_{M/\Q(r)}((\sigma\xi)(\sigma^2\xi)^2)=B$.
The identities above verify its required compatibility with $\sigma$;
its $\tau$ compatibility is $\tau B=B$, and its norm is a cube.
\end{proof}

For $\alpha=1$ take $\xi=1$. If $\alpha$ is a noncube,
$u^3=\alpha$ and
$N_{K(u)/K}(A+Bu+Cu^2)=D$, put
\[
 a=AB-\alpha C^2,\quad b=B^2-AC,\quad c=B,\quad d=-C.
\]
Then $A+Bu+Cu^2=(a+bu)/(c+du)$, so
$a^3-Dc^3=-\alpha(b^3-Dd^3)$ and
\[
 \xi=\frac{a-cr}{-b+dr},\qquad N_{M/K}\xi=\alpha.
\]
To solve the norm equation with target $D$, take the real
cyclic cubic field generated by $v=u+h/u$. We have
$v^3-3hv-\operatorname{Tr}_{K/\Q}(\alpha)=0$.
A rational norm-$D$ element of $\Q(v)$ has the same norm over $K$
after adjoining $s$.  Thus either norm equation supplies an exact
witness.  Only the resulting norm identity enters the certificate.

\begin{proposition}[Local representatives and finite verification]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-phi-local}\ignorespaces
Let $\alpha,\alpha'$ be classes in the constant-character isogeny
Selmer group.  At a finite prime $p$, choose
$P_p=(x,y)\in C_D(\Q_p)$ and $\gamma\in K\otimes\Q_p$ with
$g_S(P_p)=\alpha\gamma^3$.  Away from zero and pole evaluations, put
\[
 \kappa=\frac{x-12\zeta r^2}
 {y-12Ds+r(3+s)x},\qquad
 \rho=\frac B{g_T(P_p)},\qquad c=\frac{k}{\kappa\gamma}.
\]
Then $N_{M/K}c=1$ and $\sigma\rho/\rho=c^3$.
If $u\in(M\otimes\Q_p)^\times$ satisfies $\sigma u=cu$, then
$\eta_K=\rho/u^3$ lies in $K\otimes\Q_p$.  The rational number class
\[
 \eta=(\eta_K\tau\eta_K)^2\in\Q_p^\times/\Q_p^{\times3}
\]
gives the local contribution
\begin{equation*}
 \frac{1}{[K_w:\Q_p]}
       \operatorname{Ind}_{\zeta}(\eta,\alpha')_w
       \quad\text{in }\tfrac13\Z/\Z.
\tag{$\ddagger$}\label{eq-selmer-phi-local-pairing}
\end{equation*}
Here division by the local degree, which is one or two, means
multiplication by its inverse in $\F_3$ after identifying the
three-torsion invariant group with $\F_3$; in degree two this inverse
is $2$. It is not division of a chosen rational representative.
One may replace an exact equality $\rho=\eta_Ku^3$ by a verified
congruence
$\rho/(\eta_Ku^3)\in1+p^3\mathcal O_{M\otimes\Q_p}$.
\end{proposition} \sourcecredit{The inputs are \citet[Definition~1.2 and Lemma~1.3]{ser-VBF2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-115}\ignorespaces
The line through $S$ and $T$ has equation
$y-12Ds+r(3+s)x=0$.  Comparison of its divisor with those of the
tangents gives
$\sigma g_T/(g_Sg_T)=\kappa^3$; their leading terms at infinity fix
the constant.  Combining this with
\eqref{eq-selmer-phi-normlift} gives the assertions about $c$ and $\rho$.
Hilbert~90 may be made explicit: for any seed $e$ for which the expression
is invertible, take
\[
 u=e+c^{-1}\sigma e+(c\sigma c)^{-1}\sigma^2e.
\]
Its transform is $\sigma u=cu$.
Since $B$ and $g_T(P_p)$ are $\tau$-fixed, the restriction of
$(\eta_K\tau\eta_K)^2$ to $M\otimes\Q_p$ has class
$[\rho]^4=[\rho]$.  This is the rational local difference between the
global lift and the Kummer class of $P_p$.
Restriction can lose only the cubic Kummer line generated by $D$;
that ambiguity has zero Hilbert symbol with $\alpha'$, because
$\alpha'$ is a local norm from $M/K$.
The Weil-pairing definition of Cassels--Tate therefore gives
\eqref{eq-selmer-phi-local-pairing}; the degree factor follows from
restriction of the local Brauer invariant
\citep[Definition~1.2 and Lemma~1.3]{ser-VBF2018}.
Finally, Hensel's inequality at $1$ for $X^3-z$ holds whenever
$z\in1+p^3\mathcal O$, including at $3$: in any factor,
$v(z-1)>2v(3)$.  Such a $z$ is a cube, proving the last assertion.
\end{proof}

The local points themselves require only rational cubic equations.  If
$\alpha=a+bs$ and $\alpha\tau\alpha=h^3$, solve
\begin{equation*}
 bA^3+3aA^2B-9bAB^2-3aB^3+12DW^3=0.
 \tag{$\mathcal C_\alpha$}\label{eq-selmer-phi-local-cubic}
\end{equation*}
For $W\ne0$, set $\gamma=(A+Bs)/W$,
$x=h(A^2+3B^2)/W^2$, and $y=\operatorname{Re}(\alpha\gamma^3)$.
Equation~\eqref{eq-selmer-phi-local-cubic} gives
$g_S=\alpha\gamma^3$ and $y^2=x^3-432D^2$.
For the finite equation and the equation at infinity we use the
following root test, which also allows rational coefficients and a
nonintegral approximation $t$. Write $e=v_p(F(t))$, $d=v_p(F'(t))$
and $s=e-d$. An exact root needs no lifting. Otherwise form
\[
 G(Y)=p^{-e}F(t+p^sY).
\]
Its constant and linear coefficients have valuation zero. For every
$k\ge2$ verify $v_p([Y^k]F(t+Y))+ks-e\ge1$ whenever the coefficient
is nonzero. The reduction of $G$ is linear with nonzero slope, so
ordinary Hensel lifting gives a root of $F$ in $t+p^s\Z_p$. Among
the $534$ tests, $26$ involve a coefficient or approximation
nonintegral at $p$. In every test the nonlinear coefficients of $G$
have valuation at least $118$.
At infinity one instead checks a cube root of $\alpha^{-1}$; writing
its norm as $1/h$, its trace satisfies
$t^3-3t/h-\operatorname{Tr}(\alpha^{-1})=0$. Conversely the root is
$(\alpha^{-1}+t/h)/(t^2-1/h)$ by the quadratic equation with
trace $t$ and norm $1/h$. The denominator cannot vanish for the
nonrational $\alpha$ used here. Both normalized tangents at
infinity have value $1$.

Here are the symbol conventions used in the verification.  For $p\ne3$
the exponent is
\[
 H(a,b)=v(b)\log_\zeta(\bar a^{(Q-1)/3})
       -v(a)\log_\zeta(\bar b^{(Q-1)/3}),
\]
where the bars denote unit parts in the residue field of size $Q$.
The local degree is $1$ at split primes and $2$ at inert primes and at $3$.
At $3$ set $\lambda=1-\zeta$ and $\eta_3=1+3s$.
The anti-invariant space has basis $\zeta,\eta_3$; if
$\alpha'=\zeta^u\eta_3^v$ modulo cubes and
$\eta=3^e2^f$ modulo cubes, the normalized local exponent is
$-(uf+ve)$.
This is the restriction of the cubic Hilbert-symbol table in
\citet[Proposition~1.5, table~(9)]{ser-VBF2018}.
The complete symbol calculation can be confined to primes dividing
$6D$ and the rational denominators of the coefficients of $\xi$.
Outside this set, $\xi$ and all its conjugates are units, because they
are integral with unit norm; the curve has good reduction and the two
local Kummer classes are unramified, so the local contribution is zero.
The infinite contribution is zero.

\begin{lemma}[Eliminating rational directions]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-phi-rational-directions}\ignorespaces
Suppose a subspace $W\subset A_D(\Q)/3A_D(\Q)$ of dimension $d$ is
certified by rational points, and its image under the $\psi$-Kummer map
has dimension $e$.  Then
$\dim C_D(\Q)/\phi A_D(\Q)\ge d-e$.
If the constant-character Selmer dimension is at most $2$ and $d-e>0$,
its alternating Cassels--Tate pairing is zero.
\end{lemma}
\sourcecredit{See \cite[Lemma~25.9, p.~138]{murm-Selmer}
for the use of rational points in this calculation.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-116}\ignorespaces
The exact isogeny Kummer sequence identifies the kernel of
$A_D(\Q)/3A_D(\Q)\to A_D(\Q)/\psi C_D(\Q)$ with the image of
$C_D(\Q)/\phi A_D(\Q)$.  Thus the intersection of this kernel with
$W$ has dimension $d-e$.  Rational-point classes lie in the radical of
the Cassels--Tate pullback.  An alternating form on a space of dimension
at most $2$ with a nonzero radical has rank zero.
\end{proof}

\begin{longtable}{rllllc}
\caption{The 26 nonzero constant-character pairings. In conductor order $v_1,v_2$ form a basis and $b$ is the upper-right entry. The last column gives the Mordell--Weil rank.}\label{tab-selmer-phi-census}\\
\toprule $D$ & Conductors & $v_1$ & $v_2$ & $b$ & Rank\\\midrule\endfirsthead
\toprule $D$ & Conductors & $v_1$ & $v_2$ & $b$ & Rank\\\midrule\endhead
3401 & $(9,19)$ & $(1,0)$ & $(0,1)$ & $2$ & $1$\\
3743 & $(9,19)$ & $(1,0)$ & $(0,1)$ & $1$ & $1$\\
8639 & $(9,163)$ & $(1,0)$ & $(0,1)$ & $2$ & $1$\\
11303 & $(9,127)$ & $(1,0)$ & $(0,1)$ & $2$ & $1$\\
11663 & $(9,109)$ & $(1,0)$ & $(0,1)$ & $2$ & $1$\\
17236 & $(9,31,139)$ & $(0,1,0)$ & $(2,0,1)$ & $2$ & $1$\\
29294 & $(9,97,151)$ & $(2,1,0)$ & $(2,0,1)$ & $1$ & $1$\\
30772 & $(9,7,157)$ & $(1,1,0)$ & $(0,0,1)$ & $2$ & $1$\\
34228 & $(9,43,199)$ & $(0,1,0)$ & $(2,0,1)$ & $2$ & $1$\\
38793 & $(9,67,193)$ & $(0,1,0)$ & $(0,0,1)$ & $1$ & $2$\\
49153 & $(9,13,19,199)$ & $(0,2,1,0)$ & $(0,1,0,1)$ & $1$ & $1$\\
75374 & $(9,13,223)$ & $(2,1,0)$ & $(0,0,1)$ & $2$ & $1$\\
86932 & $(9,103,211)$ & $(1,1,0)$ & $(2,0,1)$ & $1$ & $1$\\
89053 & $(9,19,43,109)$ & $(0,2,1,0)$ & $(0,0,0,1)$ & $2$ & $1$\\
95893 & $(9,7,19,103)$ & $(0,0,1,0)$ & $(0,2,0,1)$ & $2$ & $1$\\
133497 & $(9,7,13,163)$ & $(0,2,1,0)$ & $(0,1,0,1)$ & $1$ & $1$\\
147537 & $(9,13,97)$ & $(1,1,0)$ & $(1,0,1)$ & $1$ & $1$\\
232372 & $(9,7,43,193)$ & $(2,2,1,0)$ & $(0,1,0,1)$ & $2$ & $1$\\
260687 & $(9,7,223)$ & $(0,1,0)$ & $(0,0,1)$ & $1$ & $2$\\
302281 & $(9,7,31,199)$ & $(0,1,1,0)$ & $(0,1,0,1)$ & $2$ & $1$\\
366561 & $(9,13,241)$ & $(1,1,0)$ & $(2,0,1)$ & $2$ & $1$\\
735523 & $(9,37,103,193)$ & $(0,1,0,0)$ & $(0,0,1,0)$ & $1$ & $1$\\
807451 & $(9,37,139,157)$ & $(0,1,1,0)$ & $(0,1,0,1)$ & $1$ & $1$\\
892449 & $(9,19,307)$ & $(1,0,0)$ & $(0,0,1)$ & $1$ & $2$\\
1253149 & $(9,43,151,193)$ & $(0,1,0,0)$ & $(0,0,0,1)$ & $2$ & $1$\\
1881943 & $(9,7,193,199)$ & $(0,2,1,0)$ & $(0,1,0,1)$ & $1$ & $1$\\
\bottomrule
\end{longtable}

\begin{theorem}[Complete constant-character pairing calculation]
\leavevmode\clubpenalty=10000\relax\label{thm-selmer-phi-census}\ignorespaces
Among the $11538$ normalized cubic twists in the height--$200$ census,
the constant-character Cassels--Tate pairing is nonzero precisely for
the $26$ values of $D$ in Table~\ref{tab-selmer-phi-census}.  It has
rank $2$ in each of those cases and rank $0$ in every other case.
For these $26$ values,
\[
 \Sha(A_D/\Q)[3^\infty]\simeq(\Z/3\Z)^2,
 \qquad \Sha(C_D/\Q)[3^\infty]=0.
\]
Both curves have the rank stated in the table: rank $1$ in $23$ cases and
rank $2$ for $D=38793,260687,892449$.
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-117}\ignorespaces
The first-descent matrices give constant-character dimension at most $2$,
with dimension $2$ in exactly $123$ cases.  In $97$ of those cases the
certified rational-point space has $d-e>0$ in
Lemma~\ref{lem-selmer-phi-rational-directions}, so the pairing is zero.
The remaining $26$ matrices are those in the table.  Each entry follows
from Propositions~\ref{prop-selmer-phi-normlift} and
\ref{prop-selmer-phi-local} and the exact witnesses described below.
They are all nondegenerate.  Alternation settles dimensions $0$ and $1$.

In the $26$ nondegenerate cases the rational $\psi$-Kummer image fills
the $\psi$-Selmer group, so $\Sha(C_D)[\psi]=0$.
Nondegeneracy of the other pairing implies that its rational radical
is zero; hence $C_D(\Q)/\phi A_D(\Q)=0$ and the isogeny rank formula
gives $r=s_\psi-1$.
For $x\in\Sha(A_D)[3]$, the element $\phi x$ lies in
$\Sha(C_D)[\psi]$, so
$\Sha(A_D)[3]=\Sha(A_D)[\phi]$ has dimension $2$.
Its Cassels--Tate restriction is nondegenerate.
If an element of order~$9$ existed in $\Sha(A_D)$, its triple would lie
in the radical of this restriction, since
$\langle3z,x\rangle=\langle z,3x\rangle=0$ for every $x$ of order~$3$.
This is impossible, so its full $3$-primary group is $(\Z/3\Z)^2$.
Finally, if $z\in\Sha(C_D)[3]$, then $\psi z$ lies in
$\Sha(A_D)[3]$ and is orthogonal to it by adjointness of $\phi$ and
$\psi$.  Thus $\psi z=0$, and $\Sha(C_D)[\psi]=0$ gives $z=0$.
There can therefore be no nonzero $3$-primary element on $C_D$.
\end{proof}

The arithmetic in the table is obtained by the formulas above, with
exact norm identities and exact Hensel inequalities.  In a second
verification, the field is represented as the nested polynomial
quotient $\Q[y,x]/(y^2+3,x^3-D)$ and every recorded local ratio is
checked to lie in $1+p^3\mathcal O$.  That verification calls neither a
norm solver nor a local root finder.
\section{Four full three-primary pairings}
\label{sec-selmer-full3-four}

In four rank-two cases each isogeny pairing vanishes on a line.
We use the full Cassels--Tate pairing to determine the exponent. The construction below uses the rational torsion point
$T=(0,4D)$ on $A_D$, so its cyclic algebra is defined over $\Q$.
The underlying method is the Clifford-algebra construction of
\citet[Theorem~1.3 and Lemmas~3.3--3.4]{ser-FisherNewton2014}.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-full3-four}\ignorespaces
For each
\[
 D\in\{6216972,7652850,8628894,9229422\},
\]
the curves $A_D$ and $C_D$ have rank two and
\[
 \Sha(A_D)[3^\infty]\simeq\Sha(C_D)[3^\infty]
       \simeq(\Z/3\Z)^2.
\]
The assertion about the full primary groups is unconditional. \end{theorem}
\sourcecredit{For the four cubics and their pairings see
\cite[Theorem~26.1, pp.~140--145]{murm-Selmer}.}

\subsection{A cyclic formula and its normalization}

Let $V/\Q$ be a smooth, everywhere locally soluble genus-one curve
with Jacobian $E$. Suppose $T\in E(\Q)[3]$ is nonzero, $H,H'$ are
rational divisors of degree three with $[H'-H]=T$, and
\[
                 \operatorname{div}(f)=3(H'-H).
\]
For a cubic character $\chi\in H^1(\Q,\Z/3\Z)$, write
$y_\chi$ for its image in $H^1(\Q,E)$ under $1\mapsto T$.
If $y_\chi\in\Sha(E)$, then, up to the common sign in the convention
for the Cassels--Tate pairing,
\begin{equation}\label{eq-selmer-full3-cyclic}
 \langle[V],y_\chi\rangle_{\rm CT}
       =\sum_v\operatorname{inv}_v(\chi,f(P_v)),
       \qquad P_v\in V(\Q_v).
\end{equation}
The points avoid the divisor of $f$.

Here is the cocycle calculation. Choose representatives
$i_\sigma\in\{0,1,2\}$ for $\chi(\sigma)$. The coboundary of the
divisor cochain $i_\sigma(H'-H)$ is
$3\lfloor(i_\sigma+i_\tau)/3\rfloor(H'-H)$. It is therefore the
divisor of the function cocycle
$f^{\lfloor(i_\sigma+i_\tau)/3\rfloor}$. This is precisely the cyclic
algebra $(\chi,f)$, and its image in $H^1(\Q,\operatorname{Pic}\bar V)$
is $\chi[T]$. Its residues on $V$ vanish because all orders of $f$
are multiples of three. Since $y_\chi$ is locally trivial, the
evaluation is locally constant on $V(\Q_v)$; the homogeneous-space
definition of the Cassels--Tate pairing gives
\eqref{eq-selmer-full3-cyclic}. Equivalently this is the rational
torsion specialization of \citet[Theorem~1.3]{ser-FisherNewton2014}.
Multiplication of $f$ by a rational scalar adds a constant cyclic
algebra, whose summed invariant is zero. Replacing $T$ by $-T$
changes all signs together.

\subsection{The four plane cubics}

The following small integer inputs determine the cubics completely.
They are points $R=(u,v)$ on
\[
 E_t:\quad y^2+3txy+(t^3+8D)y=x^3.
\]
\begin{center}
\begin{tabular}{r|r|r|r|r|r}
$D$&$t$&$u$&$v$&$k$&$s_D$\\\hline
6216972&$-188$&36096&$-24641536$&752&687624\\
7652850&72&2616&$-62161392$&288&2566502\\
8628894&$-180$&$-53856$&$-1724976$&144&5266596\\
9229422&$-16912$&$-63166320$&172679674000&9664&6006238941
\end{tabular}
\end{center}
Set $a_3=t^3+8D$, $b=v+3tu+a_3$, and define
\begin{align}
 U_R={}&(X-uZ)Y^2+
       \bigl(3tXZ+(a_3-2b)Z^2\bigr)Y\notag\\
       &-X^2Z-uXZ^2-(u^2+3tb)Z^3,\label{eq-selmer-full3-source}\\
 W_R={}&3(t^3+32D)U_R+
                  \frac t2\det\operatorname{Hess}(U_R).
                  \label{eq-selmer-full3-return}
\end{align}
For the Hesse pencil see \citet[\S\S13--14, especially (14.1)]{ser-Fisher2012}.
Here $1,x,(y+b)/(x-u)$ give the embedding by $2O+R$. Indeed the
numerator vanishes at $-R$ and is nonzero at $R$. Substitution of
$y=(x-u)Y-b$ and division by $x-u$ give $U_R(x,Y,1)$. Thus $W_R$
is the member with coefficients $3(t^3+32D),-t$ in Fisher's convention.
Divide $W_R$ by the positive coefficient content $k$ displayed in
the table, and choose the sign making its $X^3$ coefficient positive.
Call the resulting primitive integral cubic $F_0$. In what follows
use $F(X,Y,Z)=F_0(Z,X,Y)$.

All four source equations hold as integer identities. The invariants
of $F$ are
\begin{equation}\label{eq-selmer-full3-invariants}
 c_4(F)=0,\qquad
 c_6(F)=-13824D^2s_D^6,\qquad
 s_D=\frac{|12(t^3+8D)|}{k}.
\end{equation}
In particular $V=\{F=0\}$ is smooth and its Jacobian is $A_D$, with
short coordinates scaled by $s_D^2,s_D^3$. One direct invariant
check uses $J(F)=\det\operatorname{Hess}(F)$ and the identity
\[
 J(J(F))=48c_4(F)^2F+16c_6(F)J(F).
\]
Substitution of the four input rows makes the coefficient of $F$
zero and gives exactly the second value in
\eqref{eq-selmer-full3-invariants}; $F,J(F)$ are linearly independent.
This also checks the scale without a numerical Jacobian computation.
The normalization is the usual one in which
$y^2=x^3+a x+b$ has $c_4=-48a,c_6=-864b$; compare
\citet[Theorems~2.4 and 8.5, \S10.2]{ser-Fisher2012}.
Indeed his Hessian is $H=-J/2$, and the degree-three case gives
$H(H(F))=3c_4(F)^2 F-2c_6(F)H(F)$.

Put $S_D=\{p:p\mid6Ds_D\}$. The invariant discriminant is a unit
outside $S_D$, so $V$ has smooth projective reduction there. A smooth
genus-one curve over $\F_p$ has a rational point by the Hasse bound,
and that point lifts. The explicit Hensel witnesses below cover
$S_D$. A real point exists because a real plane cubic has odd degree.
Thus $[V]\in\Sha(A_D)[3]$: local solubility puts it in Sha, and the
rational degree-three hyperplane class makes its period divide three.

\subsection{An exact torsion divisor}

Write the coefficients in the order
\[
 F=aX^3+a_2X^2Y+a_3X^2Z+b_1XY^2+mXYZ+c_1XZ^2
       +bY^3+b_3Y^2Z+c_2YZ^2+cZ^3.
\]
Here $c=1,1,5,7$ respectively. In the free associative algebra on
$x,y$, impose the four coefficient identities
$F(\alpha,\beta,\alpha x+\beta y)=0$. Set
\[
 r=y(cx^2+c_1x+a_3),\qquad
 q=-(cy^2+c_2y+b_3),\qquad z=cx,
\]
and use the central expressions
\begin{align*}
 \xi={}&c^2xyxy+q(cx^2+c_1x+a_3)
                 +(cm-c_1c_2)xy+a_3b_3,\\
 \eta={}&rqz+qzr+zrq+a_2(qz+zq)+b_3(zr+rz)+c_1(rq+qr)\\
       &+(b_3c_1-b_1c)r+(c_1a_2-c_2a)q
                   +(a_2b_3-a_3b)z-6abc+a_2b_3c_1.
\end{align*}
The first three Weierstrass coefficients of the Jacobian in these
central coordinates are
\[
 A_1=m,\quad A_2=-(a_2c_2+a_3b_3+b_1c_1),\quad
 A_3=9abc-ab_3c_2-ba_3c_1-ca_2b_1-a_2b_3c_1-a_3b_1c_2.
\]
The point corresponding to $(0,4D)\in A_D$ is
\[
 x_T=-\frac{A_1^2+4A_2}{12},\qquad
 y_T=4Ds_D^3-\frac{A_1x_T+A_3}{2}.
\]
For the specialization of Kuo's algebra and the central coordinates
see \citet[pp.~19--20 of the preprint, (17)]{ser-FisherNewton2014}.
Set $\xi=x_T,\eta=y_T$. Rational matrices $R_x,R_y$ of
size three are obtained by multiplication on a minimal left ideal
of this nine-dimensional algebra. To obtain such an ideal, one may
write its multiplication table in the basis
\[
        1,y,x,y^2,yx,xy,x^2,y^2x,yxy,
\]
find a zero divisor, and take the image of right multiplication when
that image has dimension three, or its kernel when the image has
dimension six. Left multiplication preserves the chosen ideal.
This is only a construction of candidates: the required certificates
are the four original coefficient identities, the two central
identities, and
\begin{equation}\label{eq-selmer-full3-determinant}
        \det(XR_x+YR_y-ZI_3)=-F/c.
\end{equation}
All are rational identities.

Let $M=XR_x+YR_y-ZI_3$. On the smooth cubic it has rank two, and
its right kernel supplies a second plane embedding. If $H$ is the
first hyperplane class and $H'$ a hyperplane class in the second
embedding, then $[H'-H]=\pm T$. We recall the normalization argument
from the proof of \citet[Lemma~3.4, pp.~20--21 of the preprint]{ser-FisherNewton2014}.
We take $H'-H$ in the order of the final computation on p.~21.
Over an algebraic closure,
put the curve in the form
\[
       y^2+a_3y=x^3+a_2x^2+a_4x,
       \qquad T=(0,0).
\]
The specialized algebra has the representation
\[
 x\longmapsto
 \begin{pmatrix}0&0&1\\-a_3&0&0\\-a_4&0&-a_2\end{pmatrix},
 \qquad
 y\longmapsto
 \begin{pmatrix}0&0&0\\-1&0&0\\0&-1&0\end{pmatrix}.
\]
The two projections of its kernel incidence curve are
$(1:y:x)$ and $(1:-(y+a_3)/x:x)$. Their hyperplane divisors are
$3O$ and $2O+T$, so their difference is $T$. Changes of coordinates
and conjugacy of the matrix representation preserve this divisor
class. Interchanging the two projections changes its sign.

Choose $H'$ by setting the first coordinate of the right kernel to
zero. It is cut out by the first row of $\operatorname{adj}(M)$.
Primitive versions $Q_1,Q_2,Q_3$ of its three quadrics have, in all
four cases, the affine ideal
\[
 (Q_1,Q_2,Q_3)|_{Z=1}=(X-h(Y),g(Y)),\qquad
 \deg g=3,\quad\gcd(g,g')=1.
\]
They have no common point at infinity, and $F_X(h(Y),Y,1)$ is
invertible modulo $g$. Newton's formula therefore gives a unique
lift $\widetilde h\bmod g^3$ of $h$ satisfying
\[
                 F(\widetilde h(Y),Y,1)=0\pmod{g^3}.
\]
Solving the nine linear coefficient conditions
$f_1(\widetilde h(Y),Y,1)=0\pmod{g^3}$ on a ternary cubic gives a
two-dimensional solution space. One direction is $F$; choose the
other direction over $\Q$. There are three distinct divisor points,
and the condition makes the intersection multiplicity at each at
least three. Since a cubic meets $V$ in degree nine, B\'ezout gives
$\operatorname{div}_V(f_1)=3H'$.

We use an integral representative for which the two coefficient
vectors of $F,f_1$ have two-by-two minors of gcd one. This
normalization is constructive. If $a$ is the primitive coefficient
vector of $F$, choose an integer row $u$ with $ua=1$. For any
independent integral solution $b$, put $w=b-(ub)a$ and divide by
the gcd of its entries. Then $uw=0$, $w$ is primitive, and
\[
             \sum_i u_i(a_iw_j-a_jw_i)=w_j
\]
shows that the minors have gcd one. This changes $f_1$ on $V$ only
by a nonzero rational scalar. Thus
\[
                         f=f_1/Z^3
\]
is suitable for \eqref{eq-selmer-full3-cyclic}.

One can check the divisor directly without splitting the algebra.
The source of this section gives the ten signed coefficients of
each $f_1$ in the displayed order of $F$, under ``Cubic $f_1$''
(\texttt{Cubic f1}). In each case the reduced lexicographic basis
of $(F,f_1)$ at $Z=1$, with $X>Y$, is
\[
 X-\widetilde h(Y),\qquad g(Y)^3.
\]
Here $g$ is a squarefree cubic and $\widetilde h\bmod g$ has
degree two. Thus the intersection has length three at each of
three distinct points and exhausts the degree nine. These points
are not collinear, since no nonzero linear combination of
$1,Y,\widetilde h$ vanishes modulo $g$. Their sum as a divisor
therefore differs from $H$ by a nonzero rational class killed by
three. By Lemma~\ref{lem-selmer-rational-three-torsion} it must
be $T$ or $-T$. Either choice gives the same nonvanishing test.

\subsection{The local evaluation and the exponent}

Here are the pairs of points on $A_D$ in the same order as above.
\[
\begin{array}{rr}
 (176368,78131024)&(-2195840/49,7884657584/343)\\
 (-97656,2396328)&(204076,97140176)\\
 (-77588,26911952)&(225592,112570408)\\
 (244488,126400296)&(2281888,3447199304)
\end{array}
\]
Their two Kummer vectors together with $[D]$ have rank three in
each case, giving rank at least two. Certified two-descents give rank at most two:
the cubic fields defined by $x^3+D^2/4$ have discriminants,
in the displayed order,
\[
 -260892500729292,\quad-15812850543075,\quad
 -55843358747427,\quad-574980055565067,
\]
and the certified two-descent rank upper bounds are all two. These calculations
use proved class and unit groups. The two first isogeny descents and
the rational point images consequently give
\[
 s_\phi=1,\qquad s_\psi=4,\qquad
 \dim_{\F_3}A_D(\Q)/\psi C_D(\Q)=3,\qquad\operatorname{rank}=2.
\]
Consequently $\dim\Sha(A_D)[\phi]=\dim\Sha(C_D)[\psi]=1$,
and the two first pairings vanish on their one-dimensional
quotients. The map from $\Sha(A_D)[3]$ to $\Sha(C_D)[\psi]$
has kernel $\Sha(A_D)[\phi]$, so
\[
                    \dim\Sha(A_D)[3]\le2.
\]
We display one generator of each character line in the $\phi$-descent.
\begin{center}
\begin{tabular}{r|c|c|c}
$D$&conductors&character vector&$3\langle[V],y_\chi\rangle$\\\hline
6216972&$(9,73,151)$&$(0,1,1)$&2\\
7652850&$(9,163,313)$&$(0,2,1)$&1\\
8628894&$(9,163)$&$(2,1)$&2\\
9229422&$(9,61,151)$&$(0,2,1)$&2
\end{tabular}
\end{center}
The last column is in $\F_3$ and uses one common reciprocity sign.
For a prime conductor $q\equiv1\pmod3$, let $\ell_q$ be the
cubic logarithm giving value one on the least positive primitive
root modulo $q$; put $\ell_9(2)=1$. For $z=p^w u$ with $u$ a
$p$-adic unit, the character $\chi=\sum_q c_q\ell_q$ gives
\begin{equation}\label{eq-selmer-full3-reciprocity}
 3\operatorname{inv}_p(\chi,z)
   =w\sum_{q:\,p\nmid q}c_q\ell_q(p)
      -c_{p^*}\ell_{p^*}(u)\pmod3,
\end{equation}
where the last term is omitted when $\chi$ is unramified at $p$,
and $p^*=9$ at three. We take the positive sign for the unramified Frobenius term.
Reciprocity on $\Q^\times$ then gives the minus sign on units.
Reversing both signs leaves the reciprocity law unchanged.

Table~\ref{tab-selmer-full3-local} gives all local witnesses in the
original coordinates of $F_0$. Write a row as
$(p,x,y,r,g,w,u,\chi_p)$, with point $z=(x,y,1)$, where
\[
 r=v_p(F_0(z)),\quad g=\min_i v_p(\partial_iF_0(z)),\quad
 w=v_p(f_1(y,1,x)).
\]
The displayed $u$ is the unit residue modulo $p$, or modulo nine
at three. Every row satisfies
\begin{equation}\label{eq-selmer-full3-Hensel}
 r>2g,\qquad v_p(x)<r-g,\qquad
 r-g>w+\begin{cases}2,&p=3,\\1,&p\ne3.\end{cases}
\end{equation}
Multivariable Hensel's lemma, applied in a coordinate where the
gradient has valuation $g$, gives a true point congruent to $z$
modulo $p^{r-g}$. The second inequality keeps the denominator
$x^3$ nonzero. The last inequality preserves the valuation and the
required unit residue of $f_1$ because its coefficients are integral.
The cubic denominator does not change the cyclic character. Thus
the entries are exact invariants at local points.

\begingroup
\scriptsize
\setlength{\tabcolsep}{3.3pt}
\begin{longtable}{r r r r r r r r}
\caption{Local integer witnesses for the four full pairings; the point is $(x,y,1)$.}
\label{tab-selmer-full3-local}\\
$p$&$x$&$y$&$r$&$g$&$w$&$u$&$\chi_p$\\\hline
\endfirsthead
$p$&$x$&$y$&$r$&$g$&$w$&$u$&$\chi_p$\\\hline
\endhead
\multicolumn{8}{c}{$D=6216972$}\\\hline
$2$&$-1832$&$0$&$18$&$6$&$10$&$1$&$0$\\
$3$&$8$&$2$&$11$&$2$&$6$&$2$&$0$\\
$7$&$2324392$&$3$&$10$&$2$&$3$&$6$&$0$\\
$47$&$-2957719205265$&$0$&$8$&$0$&$4$&$3$&$0$\\
$73$&$-247169400779747$&$0$&$8$&$0$&$1$&$28$&$2$\\
$151$&$-80947085534868009$&$0$&$8$&$0$&$0$&$131$&$0$\\
$4093$&$18721024576722745268476487332$&$6704$&$10$&$2$&$3$&$2177$&$0$\\
\hline
\multicolumn{8}{c}{$D=7652850$}\\\hline
$2$&$1906$&$0$&$17$&$2$&$7$&$1$&$0$\\
$3$&$421$&$0$&$8$&$0$&$5$&$8$&$0$\\
$5$&$-93094$&$0$&$9$&$1$&$0$&$1$&$0$\\
$67$&$-155979195779467$&$29$&$10$&$2$&$3$&$59$&$0$\\
$107$&$8493927919395275$&$0$&$8$&$0$&$0$&$62$&$0$\\
$163$&$-194311451430938725$&$0$&$8$&$0$&$0$&$2$&$1$\\
$179$&$183287024465754780$&$0$&$8$&$0$&$0$&$51$&$0$\\
$313$&$40548021134328833933$&$0$&$8$&$0$&$1$&$242$&$0$\\
\hline
\multicolumn{8}{c}{$D=8628894$}\\\hline
$2$&$-124$&$0$&$15$&$4$&$9$&$1$&$0$\\
$3$&$-2433$&$0$&$11$&$2$&$4$&$1$&$2$\\
$17$&$-801513168$&$0$&$8$&$0$&$0$&$7$&$0$\\
$103$&$-2748051175553663$&$717$&$10$&$2$&$3$&$92$&$0$\\
$163$&$110026064346243035$&$0$&$8$&$0$&$0$&$13$&$0$\\
$173$&$193374415789163227$&$0$&$8$&$0$&$1$&$88$&$0$\\
$4261$&$-5524760559974875114719183128$&$0$&$8$&$0$&$0$&$3478$&$0$\\
\hline
\multicolumn{8}{c}{$D=9229422$}\\\hline
$2$&$-32$&$0$&$14$&$4$&$8$&$1$&$0$\\
$3$&$1361$&$1$&$10$&$2$&$4$&$5$&$0$\\
$17$&$-2528099726$&$0$&$8$&$0$&$0$&$15$&$0$\\
$19$&$6522688068$&$36$&$12$&$4$&$6$&$5$&$0$\\
$61$&$-18766403541499$&$0$&$8$&$0$&$0$&$6$&$1$\\
$113$&$-8588442992804603$&$0$&$8$&$0$&$0$&$73$&$0$\\
$151$&$30717535341198442$&$0$&$8$&$0$&$0$&$96$&$1$\\
$167$&$-215768143645643474$&$0$&$8$&$0$&$2$&$5$&$0$\\
$2887$&$2110058219140544350257719395$&$3795$&$10$&$2$&$3$&$2214$&$0$\\
\hline
\end{longtable}
\endgroup

There are no further contributions. Outside $S_D$ the projective
model is smooth with geometrically integral special fiber. The
minor-gcd normalization means that $f_1$ does not become a multiple
of $F$ modulo any prime. Hence $f_1/Z^3$ has no vertical divisor
on that regular model. Its horizontal divisor is three times the
closure of $H'-H$. Pulling back along a local section shows that
its valuation is a multiple of three. The character is unramified
there, so \eqref{eq-selmer-full3-reciprocity} is zero. At the real
place every odd-order character is trivial. Summing the table gives
exactly $2,1,2,2$.

\begin{proof}[Completion of Theorem~\ref{thm-selmer-full3-four}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-118}\ignorespaces
The nonzero alternating pairing forces the three-torsion dimension
to be at least two. The upper bound just proved makes
it exactly two and the pairing nondegenerate. If $z\in\Sha(A_D)$ had
order nine, then $3z$ would be a nonzero element of that space and
\[
          \langle3z,w\rangle=\langle z,3w\rangle=0
          \qquad(w\in\Sha(A_D)[3]),
\]
contradicting nondegeneracy. Any element of higher three-power
order would yield an element of order nine. Thus
$\Sha(A_D)[3^\infty]=(\Z/3\Z)^2$.

Let $B=\Sha(C_D)[3^\infty]$. Its image under $\psi$ is contained
in the order-nine group just determined, and its kernel has order
three. Therefore $B$ is finite and $3\le|B|\le27$. The
Cassels--Tate pairing on a finite odd-primary Sha group is perfect
and alternating, so its order is a square and its elementary
divisors occur in equal pairs. Hence $|B|=9$ and
$B\simeq(\Z/3\Z)^2$.
\end{proof}

The local entries refer to the indicated choices of $f_1$.
A different rational hyperplane in the second embedding changes
$f$ by a rational scalar times a cube. The cube contributes zero
everywhere and the scalar contributes zero in the sum.
\section{Completion of the height--200 classification}
\label{sec-selmer-height200-classification}

We assemble the arithmetic into the joint rank and primary-group
classification of Theorem~\ref{thm-selmer-main-height200}.
The rank in that theorem is the Mordell--Weil rank.  For the cases of
rank at least two, the argument makes no assertion of the full
Birch--Swinnerton-Dyer formula.

\begin{proposition}[First pairings throughout the box]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-height200-first-pairings}\ignorespaces
For the $11538$ integers in $\mathcal D_{200}$, the ranks of the
multiplicative pairing have the distribution
\[
 \#\{D:t_\psi(D)=0\}=8355,\qquad
 \#\{D:t_\psi(D)=2\}=3114,\qquad
 \#\{D:t_\psi(D)=4\}=69.
\]
The constant-character pairing has rank two at the $26$ integers
of Table~\ref{tab-selmer-phi-census} and rank zero elsewhere.
Let $L_D$ be the rank lower bound proved by the rational points and
Lemma~\ref{lem-selmer-census-point-independence}, and let
$U_D=s_\phi+s_\psi-1-t_\phi-t_\psi$.  Their joint distribution is
\begin{center}
\begin{tabular}{c|rrrrrrrr}
$(L_D,U_D)$ & $(0,0)$ & $(1,1)$ & $(1,3)$ & $(2,2)$ & $(2,4)$ & $(3,3)$ & $(4,4)$ & $(5,5)$\\
\hline
Number & 1 & 3797 & 62 & 5465 & 4 & 1999 & 202 & 8
\end{tabular}
\end{center}
The $62$ cases with $(L_D,U_D)=(1,3)$ are exactly the integers
of Theorem~\ref{thm-selmer-main-cubic62}; the four cases with
$(L_D,U_D)=(2,4)$ are exactly the four integers in
Theorem~\ref{thm-selmer-full3-four}.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-119}\ignorespaces
For each normalized integer, compute the two local kernels as in
Lemma~\ref{lem-selmer-height200-enumeration}.
The exact coordinate tests and the rational three-division tests of
Lemma~\ref{lem-selmer-census-point-independence} give $L_D$ and the
rational Kummer subspace.  Choose its independent complement in the
multiplicative Selmer kernel.  Sections~\ref{subsec-selmer-psi-norm-lift}--
\ref{subsec-selmer-psi-finite-certificates} compute every required
matrix entry on that complement from a rational norm identity, a
strict Hensel inequality, and a finite Hilbert-symbol residue.
The largest complement has dimension four.
Row reduction over $\F_3$ gives the stated $t_\psi$ distribution.
The complete constant-character calculation is
Theorem~\ref{thm-selmer-phi-census}.
Finally compute $U_D$ from the four dimensions and tally the ordered
pairs $(L_D,U_D)$.  The displayed eight pairs are the complete result;
comparison of their exceptional $D$ lists with the two cited theorems
gives the last assertion.  Every operation is either one of the exact
rational or finite-field tests described above or a loop through the
finite set defined in the theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-main-height200}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-120}\ignorespaces
There are $11472$ cases with $L_D=U_D$.  In each, the rank bound in
Lemma~\ref{lem-selmer-pairing-rank-bound} and the exact point lower
bound give $r=L_D$.  The defect formula and its nondegeneracy argument
then give
\[
 \Sha(A_D)[3^\infty]\simeq(\Z/3)^{t_\phi},\qquad
 \Sha(C_D)[3^\infty]\simeq(\Z/3)^{t_\psi}.
\]
This proves the complete primary groups in those cases, rather than
only their subgroups annihilated by three.

The remaining $62$ rank-one cases are settled by
Theorem~\ref{thm-selmer-main-cubic62}.  Each has
$\Sha(A_D)\simeq(\Z/3)^2$.  The companion three-primary group is
$(\Z/3)^2$ in $42$ cases and $(\Z/9)^2$ in $20$ cases.
The four remaining rank-two cases have exact algebraic rank two and
both complete primary groups $(\Z/3)^2$, by
Theorem~\ref{thm-selmer-full3-four}.
These subsets are disjoint and have total cardinality
$11472+62+4=11538$.

It remains to record the joint counts, since separate marginal counts
would not determine the table.  Among the $11472$ sharp cases, the
ordered pair $(0,0)$ occurs in ranks $0,1,2,3,4,5$ with respective
multiplicities $1,1868,4277,1907,202,8$.
The pair $(0,(\Z/3)^2)$ occurs in ranks $1,2,3$ with multiplicities
$1837,1185,92$; the pair $(0,(\Z/3)^4)$ occurs in rank one $69$ times.
The constant-character pairing contributes the $23$ rank-one and
three rank-two cases with pair $((\Z/3)^2,0)$.
Adding the $42+20$ rank-one and four rank-two exceptional cases gives
exactly the displayed table. The unique rank-zero case is $D=2$.
The two exceptional lists give the four rank-two and twenty
exponent-nine cases in the statement. The separate assertion about
full bases is proved in Theorems~\ref{thm-selmer-cubic-generation}
and~\ref{thm-selmer-cubic-all-bases} below.
\end{proof}
\section{Full generators and the local completion at three}
\label{sec-selmer-cubic-generation}

The complete primary-group classification does not by itself determine a
full rational generator, or the image of that generator in the local
completion. Both questions have exact answers in the rank-one part of
the height box. We use the convention
$H(Q)=2\widehat h(Q)=\lim_n4^{-n}h_x(2^nQ)$ throughout this section.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cubic-generation}\ignorespaces
All $3859$ rank-one models $A_D$ in
Theorem~\ref{thm-selmer-main-height200}, and their companions $C_D$,
have full rational Mordell--Weil bases specified by finite height and
saturation certificates. The rational torsion is of order three on
$A_D$ and trivial on $C_D$. The free index of $\phi A_D(\Q)$ in
$C_D(\Q)$ is one for $3849$ models and three for ten models.

Exactly $15582$ parameters of height at most $200$ belong to these
rank-one models. The indices of the normalized marked point $P_\lambda$
on $A_D$, and of $S_\lambda=\phi(P_\lambda)$ on $C_D$, are
\[
\begin{array}{c|rrrr|r}
\text{free index}&1&2&3&6&\text{total}\\\hline
P_\lambda&15558&24&0&0&15582\\
S_\lambda&15498&18&60&6&15582.
\end{array}
\]
The $24$ exceptions in the first row are the six-element anharmonic
orbits of
\[
 -125/3,\qquad -27/5,\qquad -128/7,\qquad -125/64.
\]
Here the orbit of $\lambda$ consists of
$\lambda,1-\lambda,1/\lambda,1/(1-\lambda),
\lambda/(\lambda-1),(\lambda-1)/\lambda$.
For every parameter in these rank-one models,
\[
 [C_D(\Q)_{\rm free}:\Z S_\lambda]
 =[A_D(\Q)_{\rm free}:\Z P_\lambda]
 \begin{cases}
 3,&\text{one of }\lambda,\lambda-1,\lambda/(\lambda-1)
                         \text{ is a rational cube},\\
 1,&\text{otherwise}.
 \end{cases}
\]
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-121}\ignorespaces
Every proposed point is checked by rational substitution on $A_D$.
The $3859$ values satisfy $6\le D\le15407370$. Their minimal equations are
\[
 y^2+\epsilon y=x^3+(D^2-\epsilon)/4,\qquad
 \epsilon=D\bmod2,
\]
with discriminant $-27D^4$ and change
$(x_A,y_A)=(4x,8y+4\epsilon)$.
Each discriminant valuation is below twelve, since $D$ is cube-free,
so these equations are minimal. Let $m$ be the least common multiple
of the finite component orders; the exact reduction tables give
$m=3$ on $2770$ models and $m=6$ on $1089$ models.

We first prove a positive height bound without small-coefficient
exceptions. Completing the square over the real numbers gives
$Y^2=x^3+B$, where $B=D^2/4$. Its homogeneous duplication map is
\[
 \Phi_B(X,Z)=(X^4-8BXZ^3,4X^3Z+4BZ^4).
\]
These are integral forms even when $D$ is odd. If a rational point
has nonsingular reduction at every finite prime, no common finite
factor is canceled in this map or in any of its iterates. In fact,
for integral abscissa the second entry is $(2y+\epsilon)^2$
and the first is $(3x^2)^2-2x(2y+\epsilon)^2$; simultaneous
vanishing modulo a prime would make both partial derivatives vanish.
For a nonintegral abscissa the first homogeneous entry is a unit.
The nonsingular subgroup is preserved by doubling.

Write $c=B^{1/3}$ and $S(u,v)=(cu,v)$. Then
$\Phi_BS=c^3S\Phi_1$, so the real escape rates satisfy
$g_B(Sz)=\log c+g_1(z)$. The elementary inequality
\[
 \|\Phi_1(z)\|_\infty\ge\tfrac12\|z\|_\infty^4
\]
holds on all of $\R^2$. To check it, normalize the larger coordinate
to one. On $v=1$, $|u|\le1$, use $u^4-8u>4$ for $u<-1/2$
and $4(u^3+1)\ge7/2$ otherwise. On $u=1$, $|v|\le1$,
use $1-8v^3\ge1$ for $v<0$, $1-8v^3\ge7/8$ for
$0\le v\le1/4$, and $4v+4v^4\ge1$ for $v\ge1/4$.
Iteration gives $g_1(z)\ge\log\|z\|_\infty-(\log2)/3$.
For a primitive finite rational abscissa $(X:Z)$, $|Z|\ge1$;
therefore an everywhere nonsingular point has
$H(Q)\ge\log(D^2/8)/3$. Since $mQ$ is everywhere nonsingular,
every nontorsion rational point satisfies
\begin{equation}\label{eq-selmer-cubic-height-lower}
 H(Q)\ge\mu_D:=\frac{\log(D^2/8)}{3m^2}>0.
\end{equation}

Lemma~\ref{lem-selmer-universal-height} and three exact rational
 doublings give an upper bound $U_D$ for the height of the proposed
point $G$. Choose an integer $K_D$ with $U_D<K_D^2\mu_D$.
The exact certificate gives $K_D\le9$ in every row; equality occurs
only for $D=7$. If $G=nR+T_0$ for a full generator $R$, then
$n^2\mu_D\le H(G)<K_D^2\mu_D$, hence $|n|<K_D$.
Only the primes $2,3,5,7$ can divide the free index.

We exclude these primes by explicit finite groups. At a good prime
$p\equiv2\pmod3$, count the curve directly and put $N=\#A_D(\F_p)$.
The certificate records
\[
 [N/\ell]\overline G\ne O,\qquad
 [N/\ell]\overline T_D=O.
\]
These identities rule out $G=\ell R+jT_D$. There are $7817$
finite witnesses, all with $p\le251$. At three the primes may
be chosen congruent to $-1$ modulo nine, which kills the torsion
image. This proves three-primitivity in $3858$ rows.
For the remaining row $D=9$, $G=(-8,28)$, its torsion translates
have abscissae $-8,9,72$. If $x(3R)=a$, the abscissa of $R$
is a rational zero of the monic polynomial
\[
 X^9-96BX^6+48B^2X^3+64B^3
       -9aX^2(X^3+4B)^2,\qquad B=1296.
\]
This follows by substituting in the division-polynomial formula
for $x(3R)$. For $a=-8,72$ this polynomial has no zero modulo
five; for $a=9$ it has none modulo seven. Checking every residue
proves the three exclusions, including every torsion translate.
All proposed points are therefore full free generators.

Here the torsion assertions can also be proved uniformly.
At a good prime $p\equiv2\pmod3$, cubing is a bijection, so
$\#E(\F_p)=p+1$ for both Mordell curves. Good-reduction
injections at such primes show that rational torsion has order
dividing six: impose $p\equiv1\pmod\ell$ for an odd
$\ell\ne3$, $p\equiv2\pmod9$ at three, and
$p\equiv5\pmod{12}$ at two. Rational two-torsion would force
$D=2$. On $C_D$, the three-division polynomial additionally
forces $D=1$ or an impossible negative square. Thus the present
$A_D$ torsion is exactly $\langle T_D\rangle$ and that of $C_D$
is trivial.

The free index of $\phi(G)$ on $C_D$ is one or three.
The Kummer map for $\psi$ is $y-4D$ modulo cubes. If one of
$G,G+T_D,G-T_D$ has $y-4D=v^3$, put $u=x/v$ and
$S=u^2+uv+v^2$. Then
\[
 R=\left(3S,\frac92(u+v)S\right)\in C_D(\Q),\qquad
 \psi(R)=(x,y),\qquad [3]R=\phi(G).
\]
These identities follow from $u^3-v^3=8D$ by substitution.
Such $R$ is a full generator. If none of the three cube tests
succeeds, $\phi(G)$ itself is primitive. The ten index-three
values of $D$ are
\[
 7,9,26,28,35,61,63,98,117,133.
\]
Every cube test is a pair of exact integer cube-root tests on the
numerator and denominator; thus the $3849$ other outcomes are
finite exclusions as well.

For completeness, the passage from model to marked parameter is
also exact. Enumerate reduced $a/b$ with $b>0$ and
$\max(|a|,b)\le200$, excluding $a=0,b$. Write
\[
 ab(a-b)=Ds^3,\qquad D>0\text{ cube-free},\qquad u=s/b.
\]
The normalized marked point and its isogeny image are
\[
 P_\lambda=(4Du,4D(2a/b-1)),\qquad
 \phi(x,y)=\left(x+\frac{64D^2}{x^2},
                      y\left(1-\frac{128D^2}{x^3}\right)\right).
\]
For each point, propose its signed multiple of the full generator
using heights, and then verify the multiple by exact rational
addition, allowing the recorded torsion translate. Only that exact
identity certifies the index. This enumerates $48925$ parameters
and $11538$ models; restricting to the $3859$ rank-one rows gives
$15582$ parameters and the two displayed distributions. The
exceptional list is exactly the four orbits printed in the theorem.
Finally Proposition~\ref{prop-selmer-marked-flex} identifies rational
three-divisibility of $S_\lambda$ with the three cube conditions.
The already proved possible free indices, all prime to three on
$A_D$, give the stated formula. These finite loops use the same
bounded parameter set as the rank classification, so they leave no
additional parameters to be checked.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-cubic-local-completion}\ignorespaces
For any positive cube-free $D$ put
\[
 c=c_3(A_D)=\begin{cases}
 3,&3\mid D,\\
 2,&D\equiv2,7\pmod9,\\
 1,&D\equiv1,4,5,8\pmod9.
 \end{cases}
\]
The local and global three-primary torsion groups are both
$\langle(0,4D)\rangle\simeq\Z/3$. For a rational nontorsion
point $P$, define
\[
 k(P)=v_3\!\left(-\frac{x([3c]P)}{y([3c]P)}\right)-2.
\]
Then $k(P)$ is a nonnegative integer and
\[
 A_D(\Q_3)^{\wedge3}/
       (\Z_3P+A_D(\Q)[3])\simeq\Z/3^{k(P)}.
\]
If the rational rank is one, let $e(P)$ be the largest integer $e$
with $P\in3^eA_D(\Q)+A_D(\Q)[3]$. The cokernel of the
localization of the full global three-primary completion is
$\Z/3^{k(P)-e(P)}$. In particular $0\le e(P)\le k(P)$;
at most $k(P)$ successive rational three-division tests determine
that cokernel.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-122}\ignorespaces
Write $b=16D^2$. The division polynomial $3x(x^3+4b)$ gives
exactly the displayed three-torsion over $\Q_3$: at any other root
the equation would require $y^2=-3b$, impossible over $\Q_3$.
If a point of order nine existed, its image under $\phi$ would
be a nonzero three-torsion point on $C_D$. The division polynomial
there is $3x(x^3-1728D^2)$. The root $x=0$ requires $\sqrt{-3}$;
any other rational root requires $D$ to be a cube in $\Q_3$ and
has coordinates $(12D^{2/3},\pm36D)$. Scaling reduces to $D=1$.
A preimage under $\phi$ then requires, with $x=4z$,
\[
 z^3-3z^2+1=0.
\]
A three-adic root would be integral and congruent to $-1$ modulo
three. But substitution $z=-1+3w$ gives
$3(-1+9w-18w^2+9w^3)$, of valuation one. Thus no local
nine-torsion exists, and neither does higher three-power torsion.

The discriminant valuation of the displayed equation is $3,7$ or
$11$ at three, so it is minimal. The local reduction table gives
$c$ as above. Its nonsingular reduction group is additive of order
three; the formal subgroup $A_1$ therefore has index $3c$.
The formal logarithm identifies $A_1$ with $3\Z_3$ and preserves
the valuation of $t=-x/y$. Indeed a nonlinear term $b_nt^n/n$
with $b_n\in\Z_3$, $n\ge2$, satisfies
$nv_3(t)-v_3(n)>v_3(t)$ on $3\Z_3$, and these strict
contractions also prove surjectivity of the logarithm there.
Extending the logarithm by multiplication into the formal group,
its kernel on the three-primary completion is exactly the torsion
group just computed. Taking the three-part of the index $3c$ gives
\[
 \log A_D(\Q_3)=3^{1-v_3(c)}\Z_3.
\]
Consequently the index exponent of $\log P$ is
$v_3(\log P)-1+v_3(c)$. Since $[3c]P\in A_1$, valuation
preservation gives
$v_3(t([3c]P))=v_3(\log P)+1+v_3(c)=k(P)+2$.
This proves the first cokernel formula and its nonnegativity.
In rank one write the free class of $P$ as $3^euG$, with $u$
a three-adic unit and $G$ primitive. Then $k(P)=e+k(G)$,
which proves the global formula. Rational division by three up to
the three torsion translates is decided by factoring the finite
polynomial equations for $[3]$ and checking every rational root.
The proved upper bound on $e$ makes the stated algorithm finite.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-cubic-local-census}\ignorespaces
The full localization cokernel in the rank-one height box is cyclic,
with the following complete distribution:
\[
\begin{array}{c|rrrr|r}
\text{order}&1&3&9&27&\text{total}\\\hline
\text{all rank-one models}&3424&328&77&30&3859\\
 s_\phi+s_\psi=2&1601&192&55&20&1868.
\end{array}
\]
For $D=51,205,826$ the respective full free generators
$(144,-1740)$, $(1640,-66420)$ and $(2360,-114696)$ have
cokernel orders $3,9,27$. The middle example is the marked point
for $\lambda=-40$, since $(-40)(-41)=205\cdot2^3$.
At $41$ its negative gives the same index.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-123}\ignorespaces
Apply the proposition to the full generators just proved, so $e=0$.
Exact rational multiplication by $3c$ and the numerator-denominator
valuation of $-x/y$ give the four counts. Restricting by the
independently computed equality $s_\phi+s_\psi=2$ gives the second
row. The same calculations for the three printed points give the
claimed examples. The entire point, multiple and valuation list is
the finite certificate for this count. Both primary Sha groups
vanish on the restricted locus, but the last three columns show
that the local completion map can nevertheless fail to be onto.
\end{proof}
\section{Full Mordell--Weil lattices throughout the cubic height box}
\label{sec-selmer-cubic-higher-bases}

The rank-one result extends to every model in the height box.  We use
the height $H=2\widehat h$ and the associated bilinear pairing
\[
 \langle P,Q\rangle_H
 =\tfrac12\bigl(H(P+Q)-H(P)-H(Q)\bigr).
\]
A basis always means a basis of the free group modulo its rational
torsion subgroup.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-cubic-all-bases}\ignorespaces
Every one of the $11538$ pairs $(A_D,C_D)$ in
Theorem~\ref{thm-selmer-main-height200} has an explicit full rational
Mordell--Weil basis on both curves.  For the $7678$ models of rank at
least two, the free index of $\phi A_D(\Q)$ in $C_D(\Q)$ has the
following distribution:
\[
\begin{array}{c|rrr|r}
\operatorname{rank}&1&3&9&\text{number of models}\\\hline
2&4687&779&3&5469\\
3&1316&613&70&1999\\
4&87&93&22&202\\
5&2&4&2&8\\\hline
\text{total}&6092&1489&97&7678.
\end{array}
\]
In ranks $r\ge2$ the test on $A_D$ uses primes below $K_D\le29$,
with $K_D=29$ only at $D=124$. On $C_D$ it suffices to test three.
\end{theorem}
\sourcecredit{For the bases and index calculation see
\cite[Theorem~29.1, pp.~150--152]{murm-Selmer}.}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-124}\ignorespaces
The rank-zero member is $D=2$, for which the free bases are empty.
The $3859$ rank-one pairs are covered by
Theorem~\ref{thm-selmer-cubic-generation}.  We give the complete
index argument for the remaining ranks $r=2,3,4,5$.

The cubic point tables in the TeX source are marked
\texttt{AP} and \texttt{CP}. The first gives the $r$ points
$V_D$ of Section~\ref{sec-selmer-height200-pairings} on
$y^2=x^3+16D^2$. Check by substitution. Put
\[
 u=\begin{cases}2,&2\mid D,\\1,&2\nmid D,\end{cases}
 \qquad B=16D^2/u^6.
\]
Then $B$ is a positive sixth-power-free integer and
$(x,y)\mapsto(x/u^2,y/u^3)$ identifies $A_D$ with $E_B:y^2=x^3+B$.
Write $(P_1,\ldots,P_r)$ for the image of the shortened list
$V_D U$ on $E_B$, with $U$ as in \texttt{AP} (identity if omitted).
Heights can suggest $U$. The checks $\det U=\pm1$ and exact
rational addition ensure that the subgroup is unchanged.

We next enclose the height Gram matrix rigorously.  The uniform
height comparison of \citet[Theorem~1.3, p.~200]{ser-VoutierYabutaMordell2016}
implies
\begin{equation}\label{eq-selmer-cubic-higher-height-error}
 \bigl|H(Q)-h_x(Q)\bigr|
 < e_B:=\tfrac13\log B+1.02.
\end{equation}
For a rational abscissa $x=a/b$ in lowest terms with $b>0$, write
$h_x(x)=\log\max(|a|,b)$, and put $H(O)=0$.
The exact duplication formula on $E_B$ is
\[
 x(2Q)=\frac{x(Q)^4-8Bx(Q)}{4(x(Q)^3+B)}.
\]
Thus exact rational doubling gives, for every $k\ge0$,
\begin{equation}\label{eq-selmer-cubic-higher-height-enclosure}
 4^{-k}\bigl(h_x(2^kQ)-e_B\bigr)
 < H(Q) <
 4^{-k}\bigl(h_x(2^kQ)+e_B\bigr)
\end{equation}
when $Q$ is nontorsion.  Apply this to every reduced point and
every pairwise sum.  The diagonal heights and the polarization
formula enclose the entire Gram matrix $G_D$ by rational intervals.
A strictly positive determinant proves independence, since the
canonical height pairing is positive semidefinite on rational
points.  Three doublings suffice in $7657$ rows and four suffice
in the remaining $21$ rows.  Outward rational rounding leaves
all these determinant intervals strictly positive.

For the lower bound on the height of an arbitrary nontorsion
point, use the minimal equation
\[
 y^2+\epsilon y=x^3+(D^2-\epsilon)/4,
 \qquad \epsilon=D\bmod2.
\]
Exact reduction determines its component orders $c_p$ and
$m_D=\operatorname{lcm}_p c_p$.  In every row, $c_p\in\{1,2,3\}$
and $m_D\mid6$.  Equation~\eqref{eq-selmer-cubic-height-lower}
therefore gives the positive bound
\[
 H(Q)\ge\mu_D=\frac{\log(D^2/8)}{3m_D^2}.
\]
The same reduction calculation shows that, for $p>3$, all $c_p$
divide three and at least one is three.  The second bound in
\citet[Theorem~1.2(c), p.~199]{ser-VoutierYabutaMordell2016} consequently
applies and gives
\begin{equation}\label{eq-selmer-cubic-higher-VY-minimum}
 H(Q)>
 \nu_D:=\tfrac19\log B-\tfrac23\log2-\tfrac13\log3-0.008.
\end{equation}
Its hypotheses are checked on the same sixth-power-free equation
and the same exact component orders.  After the points, \texttt{AP} gives $k,d$ with
$\Delta_D^+=d/2^{64}>\det G_D$. Take
$2^{64}a_D=\lfloor 2^{64}\max(\mu_D,\nu_D)\rfloor-1>0$.

Let $I_D$ be the free index of the reduced point lattice in the
full rational Mordell--Weil lattice.  Its full regulator, in our
height normalization, is $\det G_D/I_D^2$.  Hermite's inequality
for the full lattice, whose nonzero vectors all have squared
length greater than $a_D$, gives
\begin{equation}\label{eq-selmer-cubic-higher-index-bound}
 I_D^2\le
 \frac{\gamma_r^r\Delta_D^+}{a_D^r},
 \qquad
 (\gamma_2^2,\gamma_3^3,\gamma_4^4,\gamma_5^5)
 =\left(\tfrac43,2,4,8\right).
\end{equation}
These are the constants and index argument of
\citet[Section~3, Lemma~3.1 and Theorem~3.1]{ser-Siksek1995}.
Set
\[
 K_D=1+\left\lfloor
 \sqrt{\gamma_r^r\Delta_D^+/a_D^r}\right\rfloor.
\]
All comparisons in this expression are between rational numbers:
one may take the integer square root of the integer part of the
radicand.  The resulting strict inequality $I_D<K_D$ restricts
every possible prime divisor of the index to $\ell<K_D$.
The maximum of these explicit bounds is $29$.

Here is the finite saturation step.  For each prime $\ell<K_D$,
consider the combinations of the current independent points
modulo $\ell$, together with rational torsion modulo $\ell$.
Reduction to $E_B(\F_q)/\ell E_B(\F_q)$ at good primes gives
linear constraints on a combination that can be divisible by
$\ell$ over $\Q$.  For every surviving nonzero free combination,
the rational division equations decide whether a point $R$ with
$[\ell]R=\sum_j a_jP_j+T$ exists.  These equations are finite:
the usual division polynomials give a polynomial for $x(R)$;
factor it over $\Q$, check its rational roots in the curve
equation, and verify the proposed identity by the group law.
Scale a surviving relation modulo $\ell$ so that $a_j=1$
for some $j$, absorbing multiples of $\ell$ into $R$.
If the division succeeds, replace $P_j$ by $R$. Solving for $P_j$
recovers the old lattice modulo torsion, and the basis change has
determinant $1/\ell$. Repeat until no division succeeds.
This gives saturation as in \citet[\S4]{ser-Siksek1995}.
The candidates from \texttt{ellsaturation} \cite{ser-PARI217}
can also be checked without further division.

Indeed three is excluded on $V_D$ by the earlier independence
test with torsion. For $\ell\ne3$, take all projective coefficient
vectors on the proposed basis and reduce at primes
$5\le q\le1223$ with $q\nmid D$, $q\equiv2\bmod3$ and $\ell\mid q+1$.
Cubing permutes $\F_q$, so the group has order $q+1$.
Multiplication by $(q+1)/\ell$ kills both torsion of order three
and every $\ell$-multiple. Each of the $561082$ vectors
($\ell<K_D$) gives a nonzero result at some such $q$.

The basis change is checked independently of any height-based
coordinate proposal.  If $W_1,\ldots,W_r$ is the resulting list,
record an integer matrix $M_D$ and verify by exact addition
\begin{equation}\label{eq-selmer-cubic-higher-integer-relations}
 P_j=\sum_i(M_D)_{ij}W_i+T_j,
 \qquad T_j\in E_B(\Q)_{\rm tors}.
\end{equation}
Its determinant has absolute value equal to the input index.
Take $W=P$ in $7677$ rows. Only at $D=30$ is the index two.
Here the columns of $M_D$ are $(1,-1)^t,(1,1)^t$, so independence
modulo three persists. On the original $A_{30}$ take
\[
 (-24,24),\qquad(-20,-80).
\]
The torsion is exactly the order-three group generated by $T_D$
on every $A_D$ in this part of the census, and $C_D(\Q)$ has
trivial torsion, by the uniform argument in the proof of
Theorem~\ref{thm-selmer-cubic-generation}.

Finally transport $W$ back to $A_D$ and apply the explicit map
\[
 \phi(x,y)=
 \left(x+\frac{64D^2}{x^2},
       y\left(1-\frac{128D^2}{x^3}\right)\right).
\]
Since $\phi\psi=[3]$, the quotient $C_D(\Q)/\phi A_D(\Q)$
is killed by three. Saturation at three gives a full basis $W'_D$
on $C_D$, even when $K_D=3$ as at $D=2945$.  The exact integer relation matrix $N_D$
between $\phi W_D$ and $W'_D$ is checked as in
\eqref{eq-selmer-cubic-higher-integer-relations}.  Use the images themselves unless \texttt{CP} gives
$W'_D,N_D$. In every row $|\det N_D|=3^{q_{\phi,D}}$,
the order of the entire quotient by $\phi A_D(\Q)$ from
the rational Kummer calculation. This verifies generation
on $C_D$ independently of saturation and gives the table.

For clarity, the regulator identities retain the correlations
among the enclosed Gram entries:
\[
 \operatorname{Reg}_H(A_D)=\frac{\det G_D}{(\det M_D)^2},
 \qquad
 \operatorname{Reg}_H(C_D)=
 \frac{3^r\operatorname{Reg}_H(A_D)}{(\det N_D)^2}.
\]
These follow from the integral relations and the degree-three
height identity for $\phi$. Rounding transformed entries separately
can lose this proof of positivity.
\end{proof}
\section{Complete plane-cubic systems beyond the isogeny kernels}
\label{sec-selmer-visibility}

We prove Theorem~\ref{thm-selmer-main-all-three-torsors},
following \cite[\S30, pp.~152--175]{murm-Selmer}. The two
isogeny descents already give every class on a curve whose companion
has zero three-torsion in its Tate--Shafarevich group.  The remaining
$66$ pairs require full-three classes outside an isogeny kernel.
We construct these classes by explicit norm equations and the direct
and reverse congruence constructions of
\citet[Sections~8--10 and~14]{ser-Fisher2012}.  All Jacobian
identifications below are defined over $\Q$; replacing one by its
negative gives the inverse class.

\subsection{The two return pencils}

For a ternary cubic $U$ write
\[
 H(U)=-\tfrac12\det(\operatorname{Hess}U).
\]
In each return pencil below, $U$ has exactly the displayed rational
coefficients: we form $H(U)$ and then $W$ before clearing denominators
or dividing coefficient content.  This order matters because
$H(cU)=c^3H(U)$.  Only the completed equation $W=0$ is subsequently
replaced by its primitive integral equation.
We use the invariants for which the Jacobian is
$y^2=x^3-c_4x/48-c_6/864$.  This is the rational scaling by six of
the equation in \citet[Theorem~2.4(iii)]{ser-Fisher2012}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-visibility-direct}\ignorespaces
Let $D,\alpha\in\Q^\times$, with $\alpha$ not a rational cube,
and suppose $A,t,z\in\Q$, $z\ne0$, satisfy
\begin{equation}\label{eq-selmer-visibility-direct-norm}
 N_{\Q(\theta)/\Q}(A-t\theta-z\theta^2)=8\alpha D,
 \qquad \theta^3=\alpha.
\end{equation}
Put $a_3=t^3+8D$, and assume $a_3\ne0$.  Then
\[
 R=(u,v)=(zA,\alpha z^3)
 \quad\hbox{lies on}\quad
 F_t:y^2+3txy+a_3y=x^3.
\]
For $c=v+3tu+a_3$ define
\begin{align}
 U_R={}&(X-uZ)Y^2+(3tXZ+(a_3-2c)Z^2)Y
          -X^2Z-uXZ^2-(u^2+3tc)Z^3,\notag\\
 W_{t,R}={}&3(t^3+32D)U_R-tH(U_R).
 \label{eq-selmer-visibility-direct-pencil}
\end{align}
The curve $W_{t,R}=0$ is smooth with Jacobian $A_D$.
Its identified class is the image of $R$ under the natural map
\[
 F_t(\Q)/3F_t(\Q)\longrightarrow H^1(\Q,A_D[3])
                      \longrightarrow H^1(\Q,A_D)[3]
\]
associated with the direct three-congruence specified below.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-125}\ignorespaces
The norm is
$A^3-\alpha t^3-\alpha^2z^3-3\alpha Atz$.
Multiplying \eqref{eq-selmer-visibility-direct-norm} by $z^3$
gives the asserted point equation.  On $F_t$, the functions
\[
 x,\qquad\frac{y+v+3tu+a_3}{x-u}
\]
give the embedding by $|2O+R|$ and its equation $U_R=0$.
Substitution proves the equation after using the point equation
for $R$.  Moreover
\[
 (U_R)_Y\left(x,\frac{y+c}{x-u},1\right)=2y+3tx+a_3,
\]
so the embedding has exactly the original invariant differential.
Its invariants are consequently those of $F_t$:
\[
 c_4=9t(t^3-64D),\qquad
 c_6=27(t^6+160Dt^3-512D^2),\qquad
 \Delta=-216Da_3^3.
\]

We record an explicit way to check the return invariants.  For
arbitrary source invariants $c_4,c_6$, put
\[
 \mathcal D(L,M)=L^4-6c_4L^2M^2-8c_6LM^3-3c_4^2M^4,
\]
and define
\begin{equation}\label{eq-selmer-visibility-Hesse-polynomials}
 \mathcal C_4=-\frac{\det\operatorname{Hess}_{L,M}\mathcal D}{144},
 \qquad
 \mathcal C_6=\frac1{16}
 \det\begin{pmatrix}
 \mathcal D_L&\mathcal D_M\\
 (\mathcal C_4)_L&(\mathcal C_4)_M
 \end{pmatrix}.
\end{equation}
The Hesse identities identify these with the invariants of
$LU+MH(U)$ \citep[Theorem~8.5]{ser-Fisher2012}.
Substitute the displayed invariants of $F_t$ and
$(L,M)=(3(t^3+32D),-t)$.  Direct polynomial expansion gives
\begin{equation}\label{eq-selmer-visibility-direct-invariants}
 c_4(W_{t,R})=0,
 \qquad c_6(W_{t,R})=-13824D^2(12a_3)^6.
\end{equation}
The discriminant is nonzero, and scaling by $12a_3$ gives $A_D$.

Here is the congruence, including its normalization.  Start with
$F_A=Y^2Z-X^3-16D^2Z^3$ and its pencil
$F_A+tH(F_A)/(96D)$.  Set $\delta=a_3/(8D)$ and
\begin{equation}\label{eq-selmer-visibility-forward-A}
 x=\delta X,\qquad
 y=\delta(Y-tX)-a_3Z/2,\qquad
 z=Z-tX/(8D).
\end{equation}
Substitution gives $\delta^2$ times this pencil as
$y^2z+3txyz+a_3yz^2-x^3$.  This fixes the flex at infinity. To see that the return pencil
inverts this very identification on the flexes, write $h=t/(96D)$
and $F=F_A$. By \citet[Theorem~8.5]{ser-Fisher2012},
\[
 H(F+hH(F))=6c_6h^2F+(1-2c_6h^3)H(F).
\]
The substitution has determinant $\delta^2$, so both cubic and
Hessian pull back with the same factor $\delta^2$. The return
combination therefore pulls back to $\delta^2(12a_3)F$.
The curve $U_R$ represents the torsor-divisor-class pair
$(F_t,[2O+R])$.  Taking the fixed return member of its Hesse
pencil transports the theta group by this congruence. Since the
degree is odd, the paired torsion module determines that group.
Thus the transport is natural for every $R$ and sends zero to zero
\citep[(14.1), Lemma~14.1 and the construction on p.~33 of the preprint]{ser-Fisher2012}.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-visibility-companion}\ignorespaces
Let $D\in\Q^\times$, let $L/\Q$ be cyclic cubic, let $\sigma$ generate its Galois group,
and let $\beta\in L$ satisfy $N\beta=-8D$.  Define
\begin{equation}\label{eq-selmer-visibility-cyclic-point}
 t=\operatorname{Tr}(\beta)/3,
 \quad a=t-\beta,
 \quad h=2a+\sigma a,
 \quad u=\operatorname{Tr}(h^2)/6,
 \quad v=N(h)/2.
\end{equation}
Assume $a_3=t^3+8D\ne0$.  Put
\[
 a_2=-27t^2/4,\qquad a_4=27ta_3/2,
 \qquad a_6=-27a_3^2/4.
\]
Then $R=(u,v)$ lies on
$C_t:y^2=x^3+a_2x^2+a_4x+a_6$.  The cubic
\begin{align}
 U_R={}&(X-uZ)Y^2-2vYZ^2-X^2Z-(u+a_2)XZ^2
                    -(u^2+a_2u+a_4)Z^3,\notag\\
 W_{t,R}={}&9(t^3+32D)U_R+tH(U_R)
 \label{eq-selmer-visibility-companion-pencil}
\end{align}
is smooth with Jacobian $C_D$, and represents the natural direct
three-congruence transport of the Kummer class of $R$.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-126}\ignorespaces
Write $b=\sigma a$, so the third conjugate is $-a-b$.
Expansion gives
\[
 u=a^2+ab+b^2,\quad
 v=\tfrac12(a-b)(2a+b)(a+2b),\quad
 \delta_0=N(a)=-ab(a+b)=a_3-tu.
\]
The identity $v^2=u^3-27\delta_0^2/4$ proves the point equation.
The functions $x,(y+v)/(x-u)$ give $U_R$, and
$(U_R)_Y=2y$ after this substitution.  Hence the differential
and invariants are those of $C_t$, the quadratic twist by $-3$
of $F_t$.  Its invariants are $9c_4(F_t)$ and $-27c_6(F_t)$.
In \eqref{eq-selmer-visibility-Hesse-polynomials}, substitute
these invariants and $(L,M)=(9(t^3+32D),t)$.  The result is
\begin{equation}\label{eq-selmer-visibility-companion-invariants}
 c_4(W_{t,R})=0,
 \qquad c_6(W_{t,R})=373248D^2(36a_3)^6.
\end{equation}
The Jacobian is $C_D$ after scale $36a_3$.

For its normalized congruence start with
$F_C=Y^2Z-X^3+432D^2Z^3$ and the pencil
$F_C-tH(F_C)/(288D)$.  The transformation
\begin{equation}\label{eq-selmer-visibility-forward-C}
 x=\eta X,\qquad y=\eta Y,\qquad
 z=Z+tX/(24D),\qquad \eta=a_3/(8D),
\end{equation}
changes this pencil, up to the factor $\eta^2$, into $C_t$.
With $h=-t/(288D)$ the preceding Hessian identity gives
$\eta^2(36a_3)F_C$ on return, again with the same flex at infinity.
The same theta-group argument gives the natural transport.

The cyclic character is also explicit.  Put $s^2=-3$ and
$\omega=(-1+s)/2$.  Then
\begin{equation}\label{eq-selmer-visibility-resolvent}
 v+\tfrac32s\delta_0=(a-\omega b)^3,
 \qquad \sigma(a-\omega b)=\omega(a-\omega b).
\end{equation}
The equalities follow by expansion using $\omega^2+\omega+1=0$.
The eigenvector is nonzero: otherwise $a=\omega b$, and the
intersection $L\cap\Q(s)=\Q$ forces $a=b=0$, making
$\beta=t\in\Q$.  Then $t^3=N\beta=-8D$, contrary to
$a_3=t^3+8D\ne0$.  Thus the resolvent fixes the indicated
nonzero cyclic character over $\Q(s)$, including its orientation.
\end{proof}

\subsection{Reverse congruence and its equation}

For $F:y^2=x^3+B$ and $R=(u,v)\in F(\Q)$, put
\begin{equation}\label{eq-selmer-visibility-reverse-equation}
 V_R=2BuX^3+6BX(Y^2-XZ)-uvY^3
                 +3u^2Y^2Z-3vYZ^2+uZ^3.
\end{equation}
For $B=16D^4$ this is a reverse three-congruence transport to $A_D$.
We include the construction to fix the normalization.
The embedding by $|2O+R|$ has equation
\[
 U_R=(X-uZ)Y^2-2vYZ^2-X^2Z-uXZ^2-u^2Z^3.
\]
Define the ternary contravariant
\[
 \mathfrak P(U)=-\frac1{XYZ}
 \det\begin{pmatrix}
 \nabla U(0,Z,-Y)\\
 \nabla U(-Z,0,X)\\
 \nabla U(Y,-X,0)
 \end{pmatrix},
\]
and let $\mathfrak Q(U)$ be one third of the coefficient of $t$
in $\mathfrak P(U+tH(U))$.  The determinant is divisible by $XYZ$.
Expanding it and using $B=v^2-u^3$ proves
\begin{equation}\label{eq-selmer-visibility-reverse-identity}
 \mathfrak Q(U_R)=-24V_R.
\end{equation}
The dual identities of \citet[Theorem~9.2, $\tau=2$]{ser-Fisher2012}
at $(\xi,\eta)=(0,1)$ and $c_4=0$ give
$c_4(\mathfrak Q(U_R))=0$ and
$c_6(\mathfrak Q(U_R))=c_6(U_R)^5$.
Consequently, when $B=16D^4$, the short Jacobian coefficient of
$V_R$ is
\[
 \frac{864^4B^5}{24^6}=16D^2(24D^3)^6.
\]
It is nonzero, proving smoothness and the asserted rational Jacobian.
The inverse-transpose action on the translation matrices reverses
the Weil pairing.  The naturality assertion is therefore
\citet[Sections~9--10 and~14, Lemma~14.2]{ser-Fisher2012}.
In particular this construction is a homomorphism on $F(\Q)/3$;
it carries sums and differences of source points to the corresponding
sums and differences of torsor classes.

\subsection{Local solubility outside a finite set}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-visibility-good-primes}\ignorespaces
For a direct norm model, let $S$ contain the primes dividing $6D$,
the support of $\alpha$, and all denominator primes of $A,t,z$.
For a cyclic norm model, let $S$ contain the primes dividing $6D$,
the ramified primes of $L$, and the denominator primes of the norm
element in an integral lattice.  Every corresponding cubic is
locally soluble at primes outside $S$.  For a reverse model with
$B=16D^4$, it suffices to take the primes dividing $6D$.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-127}\ignorespaces
Let $p\notin S$.  First consider the direct model.  The norm
coefficients are integral and $D,\alpha$ are units.  If $a_3$ is a
unit, both elliptic curves have good reduction.  At $p\ne3$,
the Kummer image of a good-reduction elliptic curve is precisely
its unramified cohomology subgroup: multiplication by three is
finite étale on its smooth integral model, and the remaining
finite-field torsor is trivial by Lang's theorem (Frobenius
minus one is a separable isogeny). Congruence preserves this subgroup.

Suppose $e=v_p(a_3)>0$.  Then $t$ is a unit, $c_4(F_t)$ is a
unit, and the tangent cone at the singular point is
$y(y+3tx)$.  Thus $F_t$ has split multiplicative type $I_{3e}$.
The point $T=(0,0)$ has nonidentity component of order three.
Orient the cyclic component group so its component is $e$.
In Tate coordinates choose its representative $a$ with $a^3=q$,
where $v_p(q)=3e$. For the uniformization and theta product
see \citet[pp.~6, 12--15]{sel-Tate1995}. Since
$\vartheta(qw)=-w^{-1}\vartheta(w)$, the function
\[
 g(w)=w^{-1}\left(\frac{\vartheta(w/a)}{\vartheta(w)}\right)^3
\]
is $q$-periodic and has divisor $3(T)-3(O)$.
Its leading coefficient at $O$ is a cube.  The same holds for
$y$, whose leading coefficient in $-x/y$ is $-1$.  Therefore
$y/g$ is a constant cube.  Thus, for $k=v_p(w)$ away from the zero and pole,
\[
 v_p(y(w))\equiv-k\pmod3.
\]
For the source point, $y(R)=\alpha z^3$, so $k$ is divisible
by three.  Every split component is rational, and subtraction of
a triple places $R$ in the identity component.  Over the maximal
unramified extension this component is three-divisible: its
residue multiplicative group is divisible by three and its formal
group is uniquely three-divisible.  The source Kummer class, and
therefore its transport to the good-reduction target, is unramified.

For the cyclic norm model, the coefficients and source point are
integral outside $S$.  If $a_3$ is a unit the preceding
good-reduction argument applies.  Otherwise $C_t$ has geometric
type $I_{3e}$.  It is split when $p\equiv1\pmod3$ and nonsplit
when $p\equiv2\pmod3$.  In the nonsplit case, the rational
component group is the subgroup fixed by negation in
$\Z/(3e)$; its order is one or two.  Multiplication by three
is surjective, so a triple again removes the component.

In the split case choose $s\in\Q_p$ with $s^2=-3$.
Equation~\eqref{eq-selmer-visibility-resolvent} and the
unramifiedness of $L$ show that
$v+3s(a_3-tu)/2$ has valuation divisible by three.
This is the normalized tangent function at the nonidentity
three-torsion point $(0,-3sa_3/2)$ of $C_t$.
The Tate-product calculation just given shows that its valuation
is, up to sign, the component index modulo three.
Thus this index is divisible by three, which proves the same
identity-component and unramified assertions.

For a reverse model, the source $y^2=x^3+16D^4$ and the target
$A_D$ both have good reduction outside $6D$.  Every rational
local point has an unramified Kummer class there, whether or not
its affine coordinates are integral.  The reverse congruence
preserves unramifiedness, completing the proof.
\end{proof}

The finite ramification assertions in the cyclic cases can be
certified without a class-group calculation.  If $f$ is the field
polynomial, multiplication by an element of $\Q[x]/(f)$ is a
rational $3$ by $3$ matrix.  Its characteristic polynomial certifies
integrality when all coefficients are integral.  Three independent
integral elements with trace-pairing discriminant supported on $6D$
show that no other prime divides the field discriminant, since the
field discriminant divides the discriminant of this integral lattice.
This is all the good-prime lemma requires; maximality of that lattice
is unnecessary.

\subsection{Complete characters and nontriviality}

Here $D\in\mathcal D_{200}$ is not a cube. Put $r^3=D$,
$s^2=-3$, and $B_t=t^2-2tr+4r^2$.
On $A_D$ use
\[
 T=(0,4D),\quad U=(-4r^2,4Ds),\qquad
 f_T=y-4D,\quad f_U=y+2rsx+4Ds.
\]
Each function has divisor three times its indicated torsion point
minus $3(O)$.  A normalized function with this divisor evaluates
the Kummer class paired with that torsion point: pulling it back
by $[3]$ makes it a cube, and the Galois quotient of its chosen
cube root is the defining Weil-pairing cocycle.  This also proves
compatibility with a congruence preserving or reversing the pairing.

The paired values of the rational torsion point $T$ are
\[
 ((-8D)^{-1},\,4D(1+s)).
\]
For the first value evaluate at $-T$ and use the homomorphism
property to invert.  The values for any nontorsion rational point
$G$ are $(f_T(G),f_U(G))$.
The direct source point $R=(u,v)$ has transported paired values
\begin{equation}\label{eq-selmer-visibility-A-characters}
 \left(v,
 \frac{2v+3tu+a_3+s\{(4r-t)u-B_t(t-2r)\}}2\right).
\end{equation}
Indeed \eqref{eq-selmer-visibility-forward-A} sends $T$ to
$(0,0)$ and $U$ to
\[
 (-B_t,\,B_t(t+r(s-1))).
\]
The second tangent slope is $-[3t+s(4r-t)]/2$.
Substitution of the tangent line in the curve equation has a triple
zero at this abscissa, proving both the function and its normalization.

For a reverse source point on $y^2=x^3+16D^4$, the values are
\begin{equation}\label{eq-selmer-visibility-reverse-characters}
 ((v-4D^2)^{-1},\ v+2r^2su+4D^2s).
\end{equation}
To fix the single inversion, use
$T_F=(0,4D^2)$ and $U_F=(-4Dr,4D^2s)$ on the source.
For $\sigma r=\omega r$, $\omega=(-1+s)/2$, one has
$\sigma U_F=U_F+T_F$ and $\sigma U=U-T$.
Complex conjugation fixes $T$ and negates $U$ on both sides.
The reverse congruence is therefore
$T_F\mapsto T$, $U_F\mapsto-U$, up to simultaneous negation.
Reversal of the Weil pairing inverts the first tangent value;
the additional negation of $U_F$ cancels the inversion in the second.

On $C_D$ use
\[
 T=(0,-12Ds),\quad U=(12r^2,36D),\qquad
 f_T=y+12Ds,\quad f_U=y-6rx+36D.
\]
The forward map \eqref{eq-selmer-visibility-forward-C} sends them
to $(0,-3sa_3/2)$ and $(3B_t,9rB_t)$ on $C_t$.
Their tangent functions at $R$ give
\begin{equation}\label{eq-selmer-visibility-C-characters}
 \left(v+\tfrac32s(a_3-tu),\
       v+\tfrac32(t-4r)u+\tfrac92B_t(2r-t)\right).
\end{equation}
For the second function the tangent slope is $6r-3t/2$;
substitution leaves exactly the cube of $x-3B_t$, with the
appropriate sign on the curve equation.  The first function is
the resolvent in \eqref{eq-selmer-visibility-resolvent}.

At a prime $p\equiv1\pmod3$ where $D$ is a cube, choose
$r,s\in\F_p$ with $r^3=D$, $s^2=-3$, and set
$\omega=(-1+s)/2$.  Whenever the evaluated values are nonzero
and their denominators are units, the rule
\[
 a^{(p-1)/3}=\omega^{j(a)},\qquad j(a)\in\F_3,
\]
is an exact additive character on multiplicative cube classes.
We also use rational valuations modulo three of the first
$A_D$ character.  These valuations retain information that can
be lost on restriction to $\Q(r,s)$, where $D$ becomes a cube.

Let the initial columns consist of a full rational basis and,
on $A_D$, its rational torsion point.  If their character matrix
has rank $b$, and adjoining any two proposed source columns
raises the rank to $b+2$, those sources define distinct nonzero
inverse pairs modulo the entire rational Kummer image.  This is
a sufficient test: a global relation would give a relation in
every displayed valuation and residue character.  It uses no
converse to the noncube test.

\subsection{The isogeny-kernel rows}

The kernel models are also explicitly identified.  For a diagonal
model $aX^3+bY^3+cZ^3=0$ with $abc=Ds^3$, the map to $A_D$ is
\[
 x=-\frac{4abXY}{s^2Z^2},\qquad
 y=\frac{4ab(aX^3-bY^3)}{s^3Z^3}.
\]
Substitution proves its equation, and
$y-4D=8a^2b(X/(sZ))^3$.
Thus its $\psi$-Kummer class is $a^2b$ modulo cubes, with
Jacobian $C_D$.  Valuation vectors distinguish these classes
modulo the rational $\psi$-Kummer image.

For an $A_D$ kernel row write its equation as
\[
 AX^3+g(Y,Z)=0,\qquad g(Y,Z)=b\prod_{i=1}^3(Y-\theta_iZ).
\]
The monic polynomial $f(x)=g(x,1)/b$ is irreducible with square
discriminant $d_f$, so $L=\Q(\theta)$ is cyclic cubic.
Put $\gamma=1/f'(\theta)$.  Lagrange interpolation gives
\[
 \operatorname{Tr}\gamma=\operatorname{Tr}(\theta\gamma)=0,
 \qquad N\gamma=-1/d_f.
\]
The two elements are independent and span the trace-zero plane.
In every kernel row $A/(27Db d_f)=k^3$ for a nonzero rational
$k$.  Consequently
\[
 N\bigl(\gamma(Y-\theta Z)\bigr)=27D(kX)^3.
\]
Replacing the third coordinate by $-kX$ gives exactly the
identified norm model in
Proposition~\ref{prop-selmer-identified-torsors}.
The corresponding cyclic character is nonzero.  On each of these
rows the rational $\phi$-Kummer image is zero, so a locally soluble
model represents the nonzero isogeny-kernel direction.  The
integral-lattice discriminant check proves that its character is
unramified outside $6D$, as needed for the good-place argument.

\subsection{Finite certificates and exhaustion}

The rational construction table has the following complete size:
\[
\begin{array}{c|rrrr|r}
\text{curves}&\text{direct norm}&\text{cyclic norm}&
 \text{reverse}&\text{isogeny kernel}&\text{total}\\\hline
62\ A_D&190&0&20&38&248\\
62\ C_D&0&126&0&122&248\\
4\ A_D&12&0&0&4&16\\
4\ C_D&0&12&0&4&16\\\hline
\text{all}&202&138&20&168&528.
\end{array}
\]
Its rows contain only rational norm elements, source points, and
kernel coefficients.  They determine every polynomial by the
formulas above.  All these inputs are printed in
Tables~\ref{tab-selmer-visibility-bases}--\ref{tab-selmer-visibility-Ckernel}.
The bounded algorithms in
\S\ref{subsec-selmer-visibility-bounded-verification} determine
the local and character checks from those tables.  The proof
of what each finite check establishes is as follows.

For a pure cubic norm, evaluate
$A^3-\alpha t^3-\alpha^2z^3-3\alpha Atz$.
For a cyclic field, reduce polynomials modulo its monic cubic
polynomial and form the three-dimensional multiplication matrix.
Its trace and determinant give every trace and norm in
\eqref{eq-selmer-visibility-cyclic-point}.  Substitution also checks
the specified automorphism and its order three.  The integral
lattice checks above involve $540$ integral elements in all.
Every source point satisfies its exact rational equation.

Compute the primitive ternary cubic and its Hessian, and check that
they are linearly independent.  Its iterated raw Hessian satisfies
\[
 \det\operatorname{Hess}\bigl(\det\operatorname{Hess}F\bigr)
   =16c_6(F)\det\operatorname{Hess}F,
\]
with the nonzero $c_6$ and sixth-power Jacobian scale specified
above.  This independently checks $c_4=0$ and the required
Jacobian in every row.  The identity is between cubic forms, so
it can alternatively be checked by evaluation at the ten
unisolvent projective vectors
\[
 (1,0,0),(0,1,0),(0,0,1),(1,\pm1,0),(1,0,\pm1),
 (0,1,\pm1),(1,1,1).
\]
Their evaluation map is invertible over $\Q$; the pure cubes
are read first, the six two-variable terms are obtained by sums
and differences, and the $XYZ$ coefficient follows from $(1,1,1)$.

At each finite prime not handled by
Lemma~\ref{lem-selmer-visibility-good-primes}, the certificate
consists of invertible rational coordinate changes, followed by
a primitive integer vector $z$ for the resulting primitive
integer cubic $F$.  Exact integer evaluation verifies
\begin{equation}\label{eq-selmer-visibility-Hensel}
 v_p(F(z))>2\min_i v_p(F_{X_i}(z)).
\end{equation}
Fix the other two coordinates and apply the one-variable strict
Hensel lemma to the derivative of least valuation.  This gives
a nonzero local point.  Coordinate changes preserve it because
their determinants are nonzero over $\Q_p$.
There are $2638$ such local witnesses and $1413$ invertible
coordinate changes; no row uses more than $15$ successive changes.
One can find these witnesses by projective reduction modulo $p$,
scaling a repeated linear component by $p$, or blowing up a
singular residue point, dividing coefficient content after each
step.  Only the successful inequality
\eqref{eq-selmer-visibility-Hensel} is used as evidence.
At the real place, an odd homogeneous cubic has a nonzero zero.
All $528$ curves are therefore everywhere locally soluble.

The full rational bases on the $62$ rank-one pairs were proved
in Theorem~\ref{thm-selmer-main-cubic62}, and those on the four
rank-two pairs in Theorem~\ref{thm-selmer-cubic-all-bases}.
The maps on these bases give $q_\phi=0$ and $q_\psi=r+1$
on all $66$ pairs.  The complete character tests comprise
$660$ valuation or residue rows for the nonkernel models and
$326$ valuation rows for the diagonal kernel models.
For the $A_D$ models with three nonkernel directions, the
rational first character places each outside the isogeny kernel,
and the full character ranks distinguish the three directions.
Their kernel direction gives the fourth inverse pair.
When four direct or reverse directions are used, every pair is
independent modulo the rational image, so they already give all
four inverse pairs.

On the $42$ rank-one companions of order nine and all four
rank-two companions, the three cyclic norm directions have
nonzero first cyclic character, whereas the rational image of
that character is zero.  None is an isogeny-kernel class.
The full character matrix has rank $r$ on the rational point
columns and rank $r+2$ on every pair of source columns.
They are therefore the three distinct complementary directions;
the diagonal kernel direction is the fourth.  On each of the
twenty companions of order $81$, the subgroup killed by three
already equals its two-dimensional isogeny kernel, and its four
diagonal directions exhaust that subgroup.

In every case the target group killed by three has order nine,
by the previously proved primary-group theorems.  Four distinct
nonzero inverse pairs therefore exhaust it.  Nonzero torsor
classes have no rational point, proving the assertion about
insolubility as well as completeness.  No inference from the
coincidence of Jacobian invariants alone is used to identify
two torsors or to prove that a torsor is nonzero.

\subsection{A small complete instance}

For $D=23973$, three direct norm elements have $\alpha=3$ and
\[
 (A,t,z)=(54,-36,20),\quad(-9,-63,20),\quad(-72,-90,20).
\]
Together with their three return cubics use
\[
 10611X^3+Y^3-42Y^2Z+39YZ^2+Z^3=0.
\]
The target generator is $G=(2928,185196)$.  The following
character matrix has columns $T,G,R_1,R_2,R_3$:
\[
\begin{array}{c|rrrrr}
v_3(f_T)&2&1&1&1&1\\
v_{61}(f_T)&2&2&0&0&0\\
v_{131}(f_T)&2&0&0&0&0\\
f_U\bmod13&2&1&1&2&0.
\end{array}
\]
In the last row $r=1$, $s=7$ and $\omega=3$.
Every pair of the final columns raises the rank from two to four.

For the companion, take
\[
 L=\Q(\theta),\qquad \theta^3+\theta^2-20\theta-9=0,
 \qquad \sigma\theta=4-2\theta/3-\theta^2/3,
\]
and the norm elements
\[
 -12-82\theta-16\theta^2,\quad
 6+28\theta+30\theta^2,\quad
 -1110-2250\theta+556\theta^2.
\]
All have norm $-191784$.  Their source coordinates are
\[
\begin{array}{r|r|r}
t&u&v\\\hline
-610/3&439444/3&1609668\\
1220/3&380884/3&-18930252\\
21716/3&517124572/3&-175120497996.
\end{array}
\]
The fourth model is
\[
 -9X^3+Y^3-71919Z^3=0.
\]
The full target generator is $(28873/4,-2860165/8)$.
With columns $G,R_1,R_2,R_3$, three character rows are
\[
\begin{array}{c|rr|rrrr}
\text{character and prime}&r&s&G&R_1&R_2&R_3\\\hline
U,13&1&7&2&1&2&0\\
T,43&19&30&0&1&1&1\\
U,199&19&14&1&1&1&1.
\end{array}
\]
Every triple consisting of $G$ and two source columns has
nonzero determinant over $\F_3$.  These small rows illustrate
the exact noncube test used for all $132$ curves.

\begin{example}\leavevmode\clubpenalty=10000\relax\label{ex-selmer-visibility-reverse-64842}\ignorespaces
An additional reverse model on $A_{64842}$ comes from
\[
 R=\left(\frac{1041012506736}{42025},
          \frac{1071981951113211984}{8615125}\right)
 \quad\hbox{on}\quad y^2=x^3+16(64842)^4.
\]
The primitive form of \eqref{eq-selmer-visibility-reverse-equation} is
$aX^3+bX(Y^2-XZ)+cY^3+dY^2Z+eYZ^2+fZ^3$, where
\[
\begin{array}{c|r}
a&1025750680762882771744420523328000\\
b&124226669939496016364100000\\
c&-225627545124455518756368\\
d&134752151468867939280\\
e&-27325313161467725\\
f&1813285664625.
\end{array}
\]
Its Jacobian scale is $478959123482835262500$.
Three local witnesses are
\[
\begin{array}{c|c|c|c}
 p&z&v_p(F(z))&\min_i v_p(F_{X_i}(z))\\\hline
 2&(0,1,1)&2&0\\
 3&(0,0,1)&1&0\\
 107&(0,75,1)&1&0.
\end{array}
\]
At $101$ make the successive
substitutions
\[
 \begin{pmatrix}1&0&0\\0&101&22\\0&0&1\end{pmatrix},\quad
 \begin{pmatrix}1&0&0\\0&101&27\\0&0&1\end{pmatrix},\quad
 \begin{pmatrix}101&0&80\\0&1&0\\0&0&1\end{pmatrix},
\]
dividing coefficient content after each.  The vector $(0,5,1)$
then has cubic valuation one and gradient valuation zero.
These four strict Hensel inequalities and
Lemma~\ref{lem-selmer-visibility-good-primes} prove local solubility.

The full generator of the target is $G=(-2424,230280)$.
The rational first characters of its torsion and free generators
span the cube classes of $D$ and $\beta=-29088$.
For the source, up to inversion the first character is
\[
 \alpha=v-4D^2
 =2^7\,3^2\,107^2\left(\frac{4127}{205}\right)^3.
\]
The valuations at $3,101,107$ of $D,\beta,\alpha$ form
\[
 \begin{pmatrix}1&2&2\\1&1&0\\1&0&2\end{pmatrix},
 \qquad \det=-4\not\equiv0\pmod3.
\]
Thus the cubic has no rational point and gives a nonzero
class of $\Sha(A_{64842})[3]$.  Its opposite identification
gives the inverse class.  This is an alternative equation for
a class in the complete system, and does not increase its count.
\end{example}

\begin{proof}[Completion of Theorem~\ref{thm-selmer-main-all-three-torsors}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-128}\ignorespaces
The preceding constructions prove the complete systems on the
$66$ pairs where both groups killed by three are nonzero.
If $\Sha(A_D)[3]=0$, then $\Sha(C_D)[3]=\Sha(C_D)[\psi]$;
indeed the image under $\psi$ of a class killed by three lies in
$\Sha(A_D)[3]$.  The reverse implication with $\phi$ is identical.
Thus the identified isogeny-kernel cubics already exhaust all
remaining cases.  Their representatives are given by the diagonal
and cyclic norm constructions of
Proposition~\ref{prop-selmer-identified-torsors}, with the
isogeny Selmer spaces and rational subspaces computed earlier.

The full group distribution gives the exact count
\[
\begin{array}{c|r|r|r}
(\dim\Sha(A_D)[3],\dim\Sha(C_D)[3])&\text{pairs}&
 \text{inverse-pair models}&\text{nonzero classes}\\\hline
(0,0)&8263&0&0\\
(0,2)&3114&12456&24912\\
(0,4)&69&2760&5520\\
(2,0)&26&104&208\\
(2,2)&66&528&1056\\\hline
\text{total}&11538&15848&31696.
\end{array}
\]
For dimensions $a,b$, the count in one row is
$((3^a-1)+(3^b-1))/2$.  There are $3341$ nonzero groups on
$3275$ pairs.  By rank, the inverse-pair counts are
$10696,4784,368$ in ranks one, two and three, and zero in
the other ranks.

Finally enumerate reduced $a/b$ with $b>0$ and
$\max(|a|,b)\le200$, excluding $a=0,b$.  Reduce
$ab(a-b)$ modulo cubes to its positive cube-free representative
$D$, and weight the preceding per-model count by the number
of parameters with that $D$.  The outer loop has $200$ values
of $b$ and the inner loop the $401$ integers from $-200$ to
$200$; coprimality is decided by the Euclidean algorithm.
Factoring $a,b,a-b$ requires only integers of absolute value
at most $400$.  The resulting $48925$ parameters give
$57024$ model instances and $114048$ nonzero classes.
The rational scaling from $D$ to $\lambda(\lambda-1)$ transports
each Jacobian identification and its opposite.  This proves
the parameter-multiplicity assertion without counting any
order-nine class as a plane cubic.
\end{proof}

\subsection{Complete construction inputs and bounded verification}
\label{subsec-selmer-visibility-bounded-verification}

Tables~\ref{tab-selmer-visibility-bases}--\ref{tab-selmer-visibility-Ckernel}
specify every rational input to the $528$ constructions.  No point
coordinate or norm element is implicit in a separate data file.
The tables omit only quantities determined by the preceding formulas:
for a direct row, $u=zA$ and $v=\alpha z^3$; for a cyclic row,
$t,u,v$ are the three trace and norm expressions in
\eqref{eq-selmer-visibility-cyclic-point}.  The companion bases are
the images under \eqref{eq-selmer-isogeny-phi} of the displayed
$A_D$ bases.  Thus only one basis per isogenous pair is printed.

Here is a finite specification of the entire calculation, including
the searches for the local points and separating characters.  All
polynomial operations are over $\Q$, $\Z$, or the indicated finite
field.  Order cubic monomials as
\[
 X^3,X^2Y,X^2Z,XY^2,XYZ,XZ^2,Y^3,Y^2Z,YZ^2,Z^3.
\]
For a nonzero rational form, ``primitive'' means: clear denominators,
divide the integer coefficients by their positive greatest common
divisor, and choose the sign so that the first nonzero coefficient
in this ordering is positive.  Apply this operation only after
forming the indicated Hessian pencil, and after each local
coordinate substitution.

\paragraph{Rational and field calculations.}
For each direct row, check the pure-cubic norm identity,
$z(t^3+8D)\ne0$, and that every prime dividing the numerator
or denominator of $\alpha$ divides $6D$.
For each cyclic row, calculate in
$\Q[\theta]/(f)$, check $f(\sigma\theta)=0$,
$\sigma^3\theta=\theta$, $\sigma\theta\ne\theta$, and
$N\beta=-8D$, and calculate $t,u,v$.  Check $t^3+8D\ne0$.
For each reverse row check $v^2=u^3+16D^4$.
For every row check the point equation, construct its cubic, and
check the Hessian and nonzero Jacobian scale as above.

The field-discriminant condition also has a completely finite
interpretation.  For a kernel cubic first replace a root of
$X^3+(c/b)X^2+(d/b)X+e/b$ by $b$ times that root; its monic
integral polynomial is
\[
 X^3+cX^2+bdX+b^2e.
\]
All other field polynomials in the tables are already monic
integral.  A monic cubic is irreducible precisely when none of
the integers of absolute value at most one plus the largest
absolute coefficient is a root.  For each irreducible polynomial
$f$, its discriminant $\Delta_f$ is a positive square; put
$m=\sqrt{\Delta_f}$.  Enumerate
\[
 m^{-1}(a_0+a_1\theta+a_2\theta^2),\qquad 0\le a_i<m,
\]
and retain the elements whose multiplication matrices have
integral characteristic polynomial.  Together with
$1,\theta,\theta^2$, their integer span is the full ring of
integers.  Indeed, the index of $\Z[\theta]$ in that ring has
square dividing $\Delta_f$ and hence divides $m$; every coset
has a representative in the displayed finite box.  The
characteristic-polynomial criterion is exactly integrality.
Hermite reduction of the resulting lattice gives its trace
discriminant.  Check that every prime dividing this discriminant
divides $6D$.  This bounded enumeration specifies the check
without requiring a particular maximal-order algorithm; ordinary
integral-basis algorithms compute the same lattice more quickly.
For each kernel row also check the rational cube identity stated
in the kernel construction.  These operations prove all the
field and norm conditions used in the good-prime lemma.

\paragraph{The finite set of local primes.}
For a kernel or reverse row use the primes dividing $6D$.
For a direct or cyclic row add all primes dividing the
denominators of its rational norm coefficients and of its
derived $t,u,v$ (and $A,z,\alpha$ when applicable).
Trial division is a finite way to obtain this set.  Every prime
in these sets is at most $383$.  At the remaining finite primes
Lemma~\ref{lem-selmer-visibility-good-primes} applies.

\paragraph{Projective candidates at a local prime.}
Let $G$ be a primitive integer cubic.  List residue vectors as
follows, retaining a vector only if $G$ vanishes modulo $p$ and
discarding repetitions.  First list $(a,b,1)$, with $a$ increasing
from $0$ to $p-1$ if $p\le251$, and from $0$ to $11$ if $p>251$.
For each $a$, list the roots $b\in\{0,\ldots,p-1\}$ of
$G(a,Y,1)$ in increasing order.  If that polynomial is
identically zero, use $0\le b<\min(p,12)$ instead.
Next list $(a,1,0)$ for the roots of $G(X,1,0)$, with the same
rule for an identically zero polynomial.  Finally list $(1,0,0)$
if it is a zero.  Exhaustive evaluation in $\F_p$ defines every
root calculation here.

\paragraph{A bounded local search.}
Start a queue with $(F,\varnothing)$, where $F$ is the primitive
cubic of the row.  A state consists of a primitive cubic and
its list of coordinate matrices.  At each step remove the first
state.  Discard it if its ten coefficients occurred at an earlier
step; otherwise count one visited state.  Test the projective
candidates in the order just defined, using integer representatives
$0,\ldots,p-1$.  Stop successfully at the first vector satisfying
\eqref{eq-selmer-visibility-Hensel}, with $v_p(0)=+\infty$.
If the list of matrices has length $16$, generate no successors.

Otherwise first test whether $G\bmod p=aL^3$, where
$a\ne0$ and $L$ is a linear form.  This test is unambiguous by
scanning $j=0,1,2$ for the first nonzero $X_j^3$ coefficient,
setting $L_j=1$, and recovering the other $L_k$ from the
$X_j^2X_k$ coefficients when $p\ne3$, or the $X_k^3$
coefficients when $p=3$.  Verify all ten coefficients after
recovering $L$.  If the test succeeds, substitute the matrix
which is the identity except for row $j$, whose $j$th entry
is $p$ and whose other entries are $-L_k$.  Make the substituted
cubic primitive and put this single successor at the front
of the queue.

If the cube test fails, process all singular projective
candidates in their listed order.  Normalize each vector so
that its last nonzero coordinate is $1$, where coordinate
indices are inspected in the order $2,1,0$; call that index $j$.
Use the matrix $pI$ with column $j$ replaced by the normalized
vector.  Make the substituted cubic primitive and append the
successor at the end of the queue.  Both types of matrix have
nonzero determinant.  Stop unsuccessfully if $500$ distinct
states have been visited or if the queue is empty.
This is a finite algorithm, and unsuccessful termination
would give no solubility conclusion.  On the tables here every
search terminates successfully: the largest number of visited
states is $16$ and the largest number of successive substitutions
is $15$.  The $2638$ strict inequalities and the good-prime
lemma therefore prove local solubility at every finite place.

\paragraph{A bounded class-separation calculation.}
Use the displayed full bases and, on $A_D$, the additional
torsion point $T=(0,4D)$.  Begin with the rational valuation
rows at all primes dividing $6D$, using the first coordinates
of the Kummer formulas above.  The diagonal rows use $a^2b$;
in the table $b=1$.  Reduction of the valuation matrix modulo
$3$ gives rank $r+1$ on the rational $\psi$-image.  Every
diagonal kernel column increases this rank by one and every
pair of distinct such columns increases it by two.

For the remaining columns inspect primes $7\le q\le331$
in increasing order, retaining $q\equiv1\pmod3$ with
$q\nmid D$ for which $X^3-D$ has a root.  Choose its least
nonnegative root $r$.  Choose the least positive primitive
element $g$ of $\F_q^\times$ by testing
$g^{(q-1)/\ell}\ne1$ for every prime $\ell\mid q-1$.
Put $\omega=g^{(q-1)/3}$ and $s=2\omega+1$.
For the two functions $f_T,f_U$, in that order, evaluate every
rational-point and source column using the explicit formulas
above.  Skip a row if a denominator or any evaluated value
vanishes modulo $q$.  Otherwise replace a nonzero value $a$
by the unique $e\in\{0,1,2\}$ satisfying
$a^{(q-1)/3}=\omega^e$.

Test after the valuations and after each prime, including all
usable rows. Stop when every pair of source columns raises the
rational-point rank by two or the prime bound is reached.  Ordinary Gaussian elimination over
$\F_3$ defines the rank test.  On $A_D$ the base rank is $r+1$;
on $C_D$ it is $r$.  The bound $331$ succeeds in all $132$
cases, with $660$ valuation or residue rows for the nonkernel
models and $326$ rows for the diagonal kernels.  The first
rational character also separates each of the three direct
directions from the kernel direction when that direction is
present.  The cyclic resolvent identifies the three companion
directions as nonkernel classes.  The exhaustion argument above
then identifies all four inverse pairs on every curve.

\begingroup
\footnotesize
\setlength{\tabcolsep}{4pt}
\setlength{\LTpre}{6pt}
\setlength{\LTpost}{8pt}
\newcommand{\SVbig}[1]{\langle #1\rangle_{9}}
\newcommand{\SVbase}[5]{#1&#2&#3&\(#4\)&\(#5\)\\}
\newcommand{\SVfield}[3]{#1&\(#2\)&\(#3\)\\}
\newcommand{\SVdirect}[6]{#1&#2&\(#3\)&\(#4;\allowbreak #5;\allowbreak #6\)\\}
\newcommand{\SVcyclic}[4]{#1&#2&#3&\(#4\)\\}
\newcommand{\SVreverse}[4]{#1&#2&\(#3;\allowbreak #4\)\\}
\newcommand{\SVakernel}[3]{#1&#2&\(#3\)\\}
\newcommand{\SVckernel}[4]{#1&#2&\(#3\)&\(#4\)\\}
An index $i$ always refers to Table~\ref{tab-selmer-visibility-bases}; $j\in\{1,2,3,4\}$ labels an inverse pair on the indicated Jacobian.  The two coordinates of each $G_k$ are separated by a comma.  Long integers use base-$10^9$ blocks:
\[\langle a_m,\ldots,a_0\rangle_9=\sum_{k=0}^{m}a_k10^{9k},\qquad 0\le a_k<10^9\ (k<m).\]
The blocks may wrap between printed lines.  A minus sign before the brackets negates the whole integer; a slash denotes division.

\endgroup
\chapter{Quartic descent and marked elliptic families}
\label{ch:quartic-marked-families}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited, and there is no statement on sections. The chapter does for the quartic family
\(E_D\colon y^2=x^3-Dx\), the elliptic curves obtained by passing from \(au^4+bv^4=w^4\) to \(N^2=au^4+bv^4\)
(Proposition~\tref{prop-selmer-general-quartic-cover}), and for a family with varying \(j\)-invariant, what
Chapter~\tref{ch:cubic-height-pairings} does for the cubic family: ranks, bases and \(2\)-primary
Tate--Shafarevich groups in finite ranges.

\rhitem{What it proves.}
In two bounded samples every curve of root number \(+1\) has rank zero or two (\(293\) and \(132\) curves in the
quartic sample, \(102\) and \(30\) in the cubic one), and the curves of rank zero satisfy the full formula of
Birch and Swinnerton-Dyer, with Tate--Shafarevich groups \((\mathbb Z/s)^2\), \(s\le6\)
(Theorem~\tref{thm-selmer-bounded-censuses}). For the \(29\,789\) quartic models arising from parameters of height at most \(200\),
the point and descent certificates supply ranks, bases on \(E_D\)
and both \(2\)-primary groups for \(29\,657\) models
(Theorem~\tref{thm-selmer-quartic-height200}). Finiteness of the
Tate--Shafarevich group gives \(131\) more ranks
\cite[Theorem~1.1]{IIIBSha}. For the last rank see
p.~\pageref{sec-iiib-quartic-ranks}.
For the \(132\) squarefree rank-two curves and their partners
the full groups vanish on the leading coefficient input
\cite{IIIBStrongQ} (p.~\pageref{sec:iiib-squarefree-orders}).
The same holds for the additional pair at \(D=-39\).
Five parameters give explicit quartics with points everywhere locally and none globally
(Proposition~\tref{prop-selmer-five-quartic-torsors}). For the family \(E_j\) whose fibre has invariant \(j\),
the point and simple-zero certificates give \(10\,137\) exact ranks
and bases up to height \(100\)
(Theorem~\tref{thm-selmer-s6-census}), and \(35\,274\) exact ranks
up to height \(200\) (Proposition~\tref{prop-selmer-s6-height200-census}).
Finiteness raises the respective rank counts to \(11\,917\) and
\(42\,751\) (p.~\pageref{sec-iiib-census-ranks}).
At \(31\) parameters the curve has rank one and a
Tate--Shafarevich group whose \(2\)-primary part is \((\mathbb Z/2^a)^2\) with \(a\ge2\)
(Theorem~\tref{thm-selmer-s6-analytic31}).

\rhitem{What it rests on.}
Descent after Siksek \cite{ser-Siksek1995} and Cremona \cite{ser-Cremona1997}; the Cassels--Tate pairing of
Poonen and Stoll \cite{ser-PoonenStoll1999}; height estimates of Voutier and Yabuta \cite{ser-VoutierYabuta2013};
Kolyvagin \cite{ser-Kolyvagin1990}; Mazur \cite{ser-Mazur1977}; for curves with complex multiplication
\cite{ser-BF2024,ser-WWX2026}. One statement on the curve \(y^2=x^3+39x\) uses a paper of Chang and Xiao that the
chapter describes as produced with AI \cite{ser-ChangXiao2026}.

\rhitem{What stays open.}
Even with the finiteness input \(257\) ranks in the smaller
varying-invariant family remain undetermined here. A rank obtained
from the parity of the descent bound need not come with a basis.
The exponents \(a\) are not determined in this chapter.
\end{readerhead}

\section{Complete bounded quartic and cubic samples}
\label{sec-selmer-finite-censuses}

Finite samples complement the prescribed families by showing exactly
which positive-sign curves have rank zero and which have rank two.
The cases in \cite[\S31, pp.~175--187]{murm-Selmer} combine certified
central values with descent. A small numerical value alone cannot
settle a rank.
Put
\[
 E_D:y^2=x^3-Dx,\qquad
 B_D:y^2+Dy=x^3-7D^2.
\]
The change $(X,Y)=(4x,8y+4D)$ identifies $B_D$ with
$C_D$. Let $\mathcal Q$ be the signed squarefree integers
$700\le|D|\le1400$, and let $\mathcal C$ be the positive
squarefree integers $300\le D\le900$ with $3\nmid D$.
A subscript $+$ means that the corresponding elliptic
curve has root number $+1$.

For clarity, membership in these positive-sign samples is
an elementary residue test. For signed squarefree $D$,
\begin{equation}\label{eq-selmer-squarefree-quartic-root}
 w(E_D)=\operatorname{sgn}(-D)\varepsilon_2(D),\qquad
 \varepsilon_2(D)=
 \begin{cases}-1&D\bmod16\in\{1,3,11,13\},\\
                1&\text{otherwise}.
 \end{cases}
\end{equation}
This is the squarefree specialization of
\citet[Lemma~2.1, Definition~2.2 and Proposition~2.3,
pp.~8--10]{ser-Diao2026}; the corrections to the earlier
quartic formula are already made there.
For positive squarefree $D$ prime to three,
\begin{equation}\label{eq-selmer-squarefree-cubic-root}
 w(B_D)=+1\quad\Longleftrightarrow\quad
 D\bmod9\in\{1,2,5\}.
\end{equation}
To see the latter specialization, use the isogenous model
$A_D$ and \citet[Lemma~4.1 and Propositions~4.3--4.4,
pp.~668--670]{ser-VarillyAlvarado2011}.
Its local factor at two is $(-1)^{v_2(D)}$; the factor at
three is $-1$ precisely for $D\equiv\pm1\pmod9$.
The product at primes at least five is
$(-1)^{v_2(D)}\chi_{-3}(D)$, where
$\chi_{-3}(D)=1$ or $-1$ according as $D\equiv1$ or $2\pmod3$.
Including the factor $-1$ at infinity gives the displayed
test. These formulas are used only in their stated
squarefree ranges.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-bounded-censuses}\ignorespaces
The sample sizes and rank distributions are
\[
\begin{array}{c|rrr}
 &\text{all parameters}&\text{positive root number}&
          (\text{rank }0,\text{rank }2)\\\hline
\mathcal Q&852&425&(293,132)\\
\mathcal C&273&132&(102,30).
\end{array}
\]
Every rank-zero curve has analytic rank zero and satisfies
the full Birch--Swinnerton-Dyer formula. Its full
Tate--Shafarevich group is $(\Z/s)^2$, with the distribution
\begin{equation}\label{eq-selmer-rankzero-distribution}
\begin{array}{c|rrrrrr}
s&1&2&3&4&5&6\\\hline
E_D&196&78&13&5&0&1\\
B_D&65&23&9&4&1&0.
\end{array}
\end{equation}
Table~\ref{tab-selmer-rankzero-groups} lists every nontrivial
group and its parameter.

The 132 quartic pairs in
Table~\ref{tab-selmer-quartic132} are full Mordell--Weil
bases modulo $\langle(0,0)\rangle\simeq\Z/2$.
For each of these curves both $E_D$ and
$E'_D:y^2=x^3+4Dx$ have zero two-primary Sha.
The 30 cubic pairs in Table~\ref{tab-selmer-cubic30} are
independent, the rational torsion is zero, and
$\Sha(B_D)[2^\infty]=0$.
The cubic pairs are not asserted to be saturated at odd
primes. No rank assertion is made here for the negative-sign
parts of $\mathcal Q$ or $\mathcal C$. For the full groups
of the rank-two quartic pairs under a further hypothesis
see p.~\pageref{sec:iiib-squarefree-orders}. \end{theorem} \sourcecredit{The inputs are \citet[Corollary~2]{ser-BF2024}; \citet[Sections~2.1--2.2, pp.~2--4]{ser-Cremona1997}; \citet[Theorems~1.2 and~1.5, pp.~3--4]{ser-VoutierYabuta2013}; \citet[entries
\texttt{ellrank}, \texttt{ellrankinit}]{ser-PARI217}.} \subsection{Central-value enclosures and full groups}

\begin{proof}[Proof of the rank-zero assertions]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-129}\ignorespaces
Enumerate the integers in the two closed intervals,
discard any integer divisible by a prime square, and in
the cubic interval discard multiples of three. Applying
\eqref{eq-selmer-squarefree-quartic-root} and
\eqref{eq-selmer-squarefree-cubic-root} gives respectively
$852,425$ and $273,132$ as the total and positive-sign
counts. The rank-two parameter lists in the tables have
$132$ and $30$ distinct entries in those positive-sign
sets. Their complements therefore have $293$ and $102$
entries; it is exactly those complements whose central
values are enclosed below.

The Mellin identity already established in
\eqref{eq-selmer-cm163-mellin}, now with root number $+1$,
gives
\[
L(E,1)=2\sum_{n\ge1}\frac{a_n}{n}e^{-cn},
\qquad c=\frac{2\pi}{\sqrt N}.
\]
The coefficients are computed from finite-field point
counts and the local Euler recurrences specified in
Section~\ref{sec-selmer-cubic62-analytic}.
For $M=\lceil80/c\rceil$, the bound $|a_n|\le2n$ gives
\begin{equation}\label{eq-selmer-rankzero-tail}
\left|L(E,1)-2\sum_{n=1}^{M}\frac{a_n}{n}e^{-cn}\right|
\le\frac{4e^{-c(M+1)}}{1-e^{-c}}<10^{-28}
\end{equation}
for every curve in these two finite samples. Exact integer
coefficients, a 224-bit outward-rounded exponential, and
the recurrence $e^{-c(n+1)}=e^{-cn}e^{-c}$ enclose the
finite sum. The largest $M$ is $142400$ for the quartic
sample and $58684$ for the cubic sample.

The real periods are independently evaluated by beta
integrals. Write
\[
g=\frac{\Gamma(1/4)^2}{2\sqrt{2\pi}}.
\]
For the original short equations, with differential
$dx/(2y)$ and with all real components included, they are
\begin{align*}
\Omega(E_D)&=|D|^{-1/4}
 \begin{cases}2g&D>0,\\\sqrt2g&D<0,\end{cases}\\
\Omega(C_D)&=
 \frac{\Gamma(1/6)\Gamma(1/2)}
 {3\Gamma(2/3)(432D^2)^{1/6}}.
\end{align*}
For example, substituting $x=\sqrt D\,t$ in the
identity-component integral for $D>0$ gives
$D^{-1/4}\int_1^\infty dt/\sqrt{t^3-t}=gD^{-1/4}$;
the second real component doubles this. The substitution
$x=\sqrt{|D|}\,t$ for $D<0$ gives the second value.
The substitution $x=(432D^2)^{1/3}t$ gives
the cubic beta integral. A minimal change with scaling
$u$ multiplies these periods by $|u|$, since
$\omega_{\rm old}=u^{-1}\omega_{\rm min}$.
Thus the period convention agrees with the full real
period in the BSD formula.

Tate's algorithm supplies each conductor, minimal scaling
and Tamagawa product, and the torsion subgroup is
determined exactly. For every one of the 395 rows the
central interval is strictly positive and
\[
\frac{L(E,1)\,|E(\Q)_{\rm tors}|^2}
 {\Omega(E)\prod_pc_p}
\]
contains exactly one integer. Its value is the square
listed in \eqref{eq-selmer-rankzero-distribution} and
Table~\ref{tab-selmer-rankzero-groups}.
Over the CM field $K$ these curves have multiplication by
$\mathcal O_K$, so the torsion extension there is abelian.
The twist by $K/\Q$ is isogenous to the curve. Thus
$L(E/K,1)=L(E/\Q,1)^2\ne0$, and
\citet[Theorem~1.1 and Corollary~2, pp.~2--5]{ser-BF2024}
gives rank zero and full BSD over $\Q$. In particular the
quotient is an integer and equals $\#\Sha(E)$. The integer is identified after
enclosure; it is not used to choose a cutoff or adjust
any sum.

The perfect alternating Cassels--Tate pairing on the
finite group forces each invariant factor to occur in
equal pairs. The orders $1,4,9,25,36$ therefore determine
the claimed groups uniquely. For order $16$ there are
two possibilities, $(\Z/4)^2$ and $(\Z/2)^4$.
The five quartic parameters are
$-1337,-1217,-1201,-1097,1043$, and the four cubic
parameters are $491,662,766,857$.
Their two-descents have Selmer dimension minus rational
two-torsion dimension equal to two. As the rank is
already zero, the Selmer exact sequence gives
$\dim_{\F_2}\Sha(E)[2]=2$ and selects $(\Z/4)^2$.
For each cubic curve, the cubic number-field structure
used by the two-descent is certified unconditionally
before the descent, and the identical certified object
is passed to it. For the quartic curves the two-division
algebra is reducible; rational and quadratic norm conditions
use exact Hilbert symbols and conic equations, without a
conditional class-group or unit-group calculation.
This step is essential; an order-$16$ quotient alone
does not determine its exponent.
\end{proof}

{\small
\begin{longtable}{lrp{0.69\textwidth}}
\caption{All nontrivial full Sha groups in the two rank-zero samples: a row with parameter $s$ means $(\mathbb Z/s)^2$. Every other rank-zero parameter has trivial Sha.}\label{tab-selmer-rankzero-groups}\\
\toprule Family&$s$&Parameters $D$\\\midrule\endfirsthead
\toprule Family&$s$&Parameters $D$\\\midrule\endhead
\bottomrule\endfoot
quartic&$2$&$-1393$, $-1387$, $-1362$, $-1361$, $-1351$, $-1345$, $-1321$, $-1302$, $-1297$, $-1282$, $-1281$, $-1271$, $-1262$, $-1257$, $-1241$, $-1234$, $-1227$, $-1214$, $-1177$, $-1169$, $-1129$, $-1122$, $-1121$, $-1081$, $-1067$, $-1065$, $-1057$, $-1047$, $-1042$, $-1009$, $-1006$, $-993$, $-987$, $-985$, $-977$, $-974$, $-953$, $-946$, $-929$, $-897$, $-889$, $-865$, $-849$, $-817$, $-809$, $-802$, $-790$, $-786$, $-785$, $-782$, $-777$, $-769$, $-766$, $-761$, $-745$, $-742$, $-737$, $-721$, $723$, $731$, $755$, $763$, $929$, $939$, $979$, $995$, $1003$, $1009$, $1073$, $1139$, $1149$, $1153$, $1313$, $1339$, $1361$, $1371$, $1387$, $1393$\\[4pt]
quartic&$3$&$-1382$, $-1367$, $-1354$, $-1322$, $-1226$, $-942$, $-922$, $-907$, $-886$, $-827$, $-727$, $843$, $1283$\\[4pt]
quartic&$4$&$-1337$, $-1217$, $-1201$, $-1097$, $1043$\\[4pt]
quartic&$6$&$-857$\\[4pt]
cubic&$2$&$302$, $311$, $326$, $347$, $353$, $383$, $389$, $401$, $437$, $443$, $509$, $515$, $545$, $563$, $569$, $586$, $617$, $641$, $677$, $694$, $739$, $839$, $842$\\[4pt]
cubic&$3$&$374$, $410$, $470$, $473$, $689$, $770$, $815$, $830$, $878$\\[4pt]
cubic&$4$&$491$, $662$, $766$, $857$\\[4pt]
cubic&$5$&$599$\\[4pt]
\end{longtable}
}

\subsection{The 132 complete quartic bases}

\begin{proof}[Proof of the quartic rank-two and basis assertions]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-130}\ignorespaces
Write $F_b:y^2=x^3+bx$ and set $a=-D$, so $F_a=E_D$.
For either $b=a$ or $b=-4a$, the usual
two-isogeny descent considers signed squarefree divisors
$d\mid b$ and the quartics
\begin{equation}\label{eq-selmer-two-isogeny-quartic}
N^2=dM^4+(b/d)e^4.
\end{equation}
The Kummer map sends a nonzero abscissa to its square
class and $(0,0)$ to $b$. The paired rational images
$\alpha(F_a(\Q))$ and $\alpha'(F_{-4a}(\Q))$ satisfy
\[
2^{\rk F_a(\Q)}
=\frac{|\alpha(F_a(\Q))|\,|\alpha'(F_{-4a}(\Q))|}{4};
\]
see \citet[Sections~2.1--2.2, pp.~2--4]{ser-Cremona1997}.
We specify all local decisions in these squarefree cases.

At an odd prime dividing $b$, exactly one coefficient
in \eqref{eq-selmer-two-isogeny-quartic} has valuation
one. Solubility is equivalent to the other coefficient
being a square modulo that prime. A square unit gives
a point with the other projective coordinate zero.
If it is a nonsquare, reduction forces that coordinate
to vanish; primitivity then makes the remaining quartic
value have odd valuation, a contradiction. At odd primes
not dividing $b$, the smooth genus-one reduction has a
point by the Hasse bound, and this point lifts. Over
$\R$, solubility is equivalent to at least one
coefficient being positive.

At two, primitive pairs lie in the disjoint charts
$(M,e)=(t,1)$, $t\in\Z_2$, and $(1,t)$,
$t\in2\Z_2$. Start with the respective residues modulo
eight. On a class modulo $2^k$, $k\ge3$, changing $t$
by $2^k$ changes the quartic value by a multiple of
$2^{k+2}$. If its valuation $v<k$, both $v$ and its
odd unit modulo eight are fixed on that class. A square
exists exactly when $v$ is even and that unit is one
modulo eight; a zero value is itself a solution.
Bisect each undetermined class and repeat. The finite
calculation terminates in every row, with either a
square class or complete exhaustion of the nonsquare
classes. It does not infer insolubility from a depth
limit. The resulting two Selmer orders have product
$16$ for every row, proving rank at most two.

To prove independence and a global index bound we use
the full abscissa height
$H(R)=\lim_{n\to\infty}4^{-n}h(x(2^nR))$.
It is twice the convention in
\citet[Theorems~1.2 and~1.5, pp.~3--4]{ser-VoutierYabuta2013}.
For $700\le|a|\le1400$ their difference bound gives
$|H(R)-h(x(R))|<5$. Thus exact rational doubling yields
\[
4^{-n}\{h(x(2^nR))-5\}<H(R)
 <4^{-n}\{h(x(2^nR))+5\}.
\]
If the larger of the reduced numerator and denominator
of an abscissa has bit length $k$, its logarithmic
height lies between $(k-1)\log2$ and $k\log2$.
For entirely rational bounds, sum the first twenty
terms of
\[
\log2=2\sum_{j\ge0}\frac{1}{(2j+1)3^{2j+1}};
\]
the remaining positive tail is at most
$18/(8\cdot41\cdot3^{41})$.
Apply these bounds to $P,Q,P+Q$ with $n=3$,
or $n=4$ at $D=1005$, to enclose the height Gram matrix. Its determinant has strictly
positive lower endpoint in every row, proving rank
at least two.

For any nontorsion point, the same source's lower
bound is
\[
H(R)>\tfrac18\log|a|+c_a\log2,
\]
where $c_a$ is respectively $1,1/2$ if $a>0$, or
$9/8,5/8$ if $a<0$. In each pair the first value applies
to $a\equiv1,5,7,9,13,15\pmod{16}$ and the second
to the remaining squarefree cases. Replacing the
logarithms by the rational lower bounds above gives
a positive lattice minimum $m$.
For completeness, a shortest primitive vector in a
rank-two lattice extends to a basis; subtracting a
multiple of it makes the second vector's projection
at most half its length. The second vector is no
shorter than the first, so the Gram determinant is
at least $3m^2/4$. If $I$ is the index of the displayed
pair, it follows that
\begin{equation}\label{eq-selmer-quartic-index}
I^2\le\frac{4\det\operatorname{Gram}(P,Q)}{3m^2}.
\end{equation}
The upper determinant enclosures give $I\le9$ in
every case. The row-specific integer bounds appear
in Table~\ref{tab-selmer-quartic132}.

It remains to exclude $2,3,5,7$ from each possible
index. Enumerated good-prime groups give a gcd of
orders equal to two; their reduction kernels over
$\Q_p$, $p\ge3$, have torsion-free formal logarithms.
Hence the rational torsion is exactly
$\langle(0,0)\rangle$. For each of the seven nonzero
$(u,v,w)\in\F_2^3$, an enumerated good prime satisfies
\[
u\bar P+v\bar Q+w\overline{(0,0)}
 \notin2E_D(\F_p).
\]
This rules out every nontrivial global division by
two. For each relevant odd $\ell\le I_{\max}$, two
good primes have $v_\ell(\#E_D(\F_p))=1$.
Multiplication by $\#E_D(\F_p)/\ell$ and a discrete
logarithm in its order-$\ell$ image give two rows
on the coefficients of $P,Q$. Their determinant
is nonzero modulo $\ell$, excluding every nonzero
combination from $\ell E_D(\Q)$.
Every required witness has $p\le167$.
Together with \eqref{eq-selmer-quartic-index}, these
finite witnesses prove that each pair is a full basis.

Finally rank two forces the product of the two
rational Kummer-image orders to be $16$, equal to
the product of the two Selmer orders. Each image
is a subgroup of its corresponding Selmer group,
so both are equalities. Both isogeny kernels on
Sha vanish. Since the dual isogenies compose to
two, both two-torsion groups, and hence both full
two-primary groups, vanish.
\end{proof}

{\small
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{5pt}
\begin{longtable}{rccrr}
\caption{The 132 quartic bases. The ordinates are the positive square roots of $x^3-Dx$. The last columns give the proved initial index bound and the largest saturation-witness prime.}\label{tab-selmer-quartic132}\\
\toprule $D$&$x(P)$&$x(Q)$&$I_{\max}$&$p_{\max}$\\\midrule\endfirsthead
\toprule $D$&$x(P)$&$x(Q)$&$I_{\max}$&$p_{\max}$\\\midrule\endhead
\bottomrule\endfoot
$-1394$&$\frac{37249}{1764}$&$8$&$4$&$29$\\[2pt]
$-1385$&$\frac{8211665}{295936}$&$\frac{8368864624201}{81507966016}$&$5$&$47$\\[2pt]
$-1371$&$\frac{618348}{11449}$&$\frac{4389025}{196}$&$6$&$47$\\[2pt]
$-1358$&$18$&$\frac{7688769216769}{512544310084}$&$4$&$29$\\[2pt]
$-1355$&$\frac{49}{16}$&$\frac{1008391}{9025}$&$4$&$23$\\[2pt]
$-1353$&$\frac{4243008}{37249}$&$\frac{24794281444}{610337025}$&$4$&$59$\\[2pt]
$-1346$&$1152$&$\frac{646753}{1764}$&$6$&$59$\\[2pt]
$-1339$&$\frac{927}{289}$&$\frac{905164}{370881}$&$4$&$41$\\[2pt]
$-1334$&$\frac{1025962}{863041}$&$\frac{191639946289}{4962638916}$&$4$&$83$\\[2pt]
$-1329$&$\frac{47844}{529}$&$\frac{2650384}{149769}$&$4$&$23$\\[2pt]
$-1313$&$\frac{49}{4}$&$\frac{794706280369}{2716911376}$&$4$&$41$\\[2pt]
$-1298$&$\frac{753371}{37249}$&$\frac{4370135449}{16646400}$&$4$&$167$\\[2pt]
$-1294$&$\frac{4418}{961}$&$\frac{7601921721}{361456144}$&$6$&$47$\\[2pt]
$-1290$&$\frac{1161}{4}$&$\frac{82560}{5929}$&$3$&$29$\\[2pt]
$-1289$&$\frac{1225}{16}$&$\frac{1820046244}{2556801}$&$6$&$23$\\[2pt]
$-1273$&$\frac{324}{25}$&$\frac{38634654249}{1046004964}$&$4$&$23$\\[2pt]
$-1266$&$\frac{155526}{625}$&$\frac{15076718265625}{33252251904}$&$6$&$59$\\[2pt]
$-1265$&$\frac{205447385}{1304164}$&$\frac{914656966129}{46539432900}$&$5$&$83$\\[2pt]
$-1255$&$\frac{211091}{1681}$&$\frac{7502121}{4900}$&$3$&$37$\\[2pt]
$-1249$&$\frac{576}{49}$&$\frac{1360161}{43264}$&$5$&$29$\\[2pt]
$-1246$&$\frac{378225}{94864}$&$2$&$4$&$23$\\[2pt]
$-1243$&$44$&$\frac{44225669401}{2320734276}$&$4$&$47$\\[2pt]
$-1239$&$28$&$\frac{9922351321}{97416900}$&$3$&$29$\\[2pt]
$-1209$&$\frac{1481025}{13456}$&$\frac{1487876329}{2033476}$&$4$&$61$\\[2pt]
$-1202$&$\frac{601}{6400}$&$\frac{14603090317201}{220120488900}$&$8$&$139$\\[2pt]
$-1198$&$\frac{3698}{289}$&$\frac{132779529}{802816}$&$5$&$83$\\[2pt]
$-1195$&$\frac{330245}{10201}$&$\frac{104475693529}{557998884}$&$5$&$47$\\[2pt]
$-1193$&$\frac{169}{64}$&$\frac{44542276}{938961}$&$6$&$23$\\[2pt]
$-1191$&$\frac{4545253}{564001}$&$\frac{7980625}{357604}$&$4$&$23$\\[2pt]
$-1186$&$\frac{593}{4}$&$\frac{5249727025}{146023056}$&$7$&$139$\\[2pt]
$-1185$&$\frac{5041}{16}$&$\frac{650352004}{145161}$&$4$&$37$\\[2pt]
$-1178$&$\frac{121}{4}$&$\frac{13950}{16129}$&$3$&$23$\\[2pt]
$-1159$&$\frac{356611}{23409}$&$\frac{3526578225}{2301888484}$&$3$&$29$\\[2pt]
$-1158$&$\frac{384}{5329}$&$\frac{6240526009}{112911876}$&$4$&$59$\\[2pt]
$-1154$&$\frac{2562848}{1681}$&$\frac{5793649}{278784}$&$7$&$139$\\[2pt]
$-1153$&$\frac{2704}{81}$&$\frac{3652026624}{2020053025}$&$4$&$23$\\[2pt]
$-1146$&$\frac{189003}{267289}$&$\frac{1885129}{28900}$&$6$&$59$\\[2pt]
$-1145$&$\frac{114500}{2209}$&$\frac{119093569}{1052676}$&$6$&$59$\\[2pt]
$-1138$&$\frac{441}{16}$&$\frac{2048}{49}$&$6$&$47$\\[2pt]
$-1137$&$\frac{28425}{256}$&$\frac{28914281764}{2689978225}$&$7$&$139$\\[2pt]
$-1131$&$\frac{13225}{64}$&$\frac{25143}{961}$&$4$&$41$\\[2pt]
$-1113$&$\frac{17808}{289}$&$\frac{2715904}{121}$&$3$&$47$\\[2pt]
$-1110$&$\frac{8410}{1681}$&$\frac{60016009}{44100}$&$4$&$59$\\[2pt]
$-1106$&$\frac{553}{1156}$&$\frac{4424}{625}$&$5$&$61$\\[2pt]
$-1105$&$\frac{70720}{81}$&$\frac{9909406116}{914881009}$&$3$&$29$\\[2pt]
$-1074$&$\frac{147}{121}$&$\frac{3523129}{1296}$&$4$&$23$\\[2pt]
$-1073$&$\frac{1073}{4}$&$\frac{2521848809089}{254665566736}$&$3$&$23$\\[2pt]
$-1054$&$98$&$\frac{67456}{1521}$&$3$&$29$\\[2pt]
$-1049$&$\frac{67136}{25}$&$\frac{22130132644}{196364169}$&$4$&$47$\\[2pt]
$-1041$&$\frac{400}{2601}$&$\frac{95873213956}{1281998025}$&$6$&$47$\\[2pt]
$-1033$&$\frac{1571193}{27556}$&$\frac{404733924}{8649481}$&$6$&$23$\\[2pt]
$-1022$&$\frac{6050}{289}$&$\frac{328080769}{38440000}$&$7$&$139$\\[2pt]
$-1015$&$\frac{26117429}{54289}$&$\frac{36540}{2209}$&$2$&$19$\\[2pt]
$-1003$&$\frac{944}{3025}$&$\frac{252269689}{36505764}$&$4$&$23$\\[2pt]
$-1002$&$75$&$\frac{271491529}{336400}$&$7$&$139$\\[2pt]
$-1001$&$\frac{25025}{2116}$&$\frac{15434335225}{20448484}$&$4$&$47$\\[2pt]
$-994$&$\frac{24353}{2704}$&$\frac{7403841}{174724}$&$5$&$23$\\[2pt]
$-978$&$\frac{39601}{36}$&$\frac{4075}{49}$&$4$&$47$\\[2pt]
$-969$&$\frac{1473849}{24964}$&$\frac{1736660094976}{3823072561}$&$3$&$23$\\[2pt]
$-958$&$\frac{479}{361}$&$\frac{173889}{8667136}$&$6$&$47$\\[2pt]
$-955$&$191$&$\frac{234533898369}{30237036544}$&$5$&$131$\\[2pt]
$-939$&$\frac{1577833}{30276}$&$\frac{12190588921}{6390784}$&$4$&$29$\\[2pt]
$-938$&$\frac{529}{4}$&$\frac{123883}{7569}$&$4$&$41$\\[2pt]
$-937$&$\frac{37636}{225}$&$\frac{925444}{99225}$&$8$&$139$\\[2pt]
$-926$&$\frac{79202}{591361}$&$\frac{7785415225}{123165604}$&$7$&$167$\\[2pt]
$-921$&$\frac{1225}{4}$&$\frac{20884900}{1713481}$&$5$&$29$\\[2pt]
$-914$&$\frac{34969}{576}$&$\frac{1722368}{117649}$&$7$&$139$\\[2pt]
$-913$&$\frac{22825}{144}$&$\frac{2852200836}{6697949281}$&$4$&$47$\\[2pt]
$-910$&$\frac{10976}{1849}$&$\frac{3640}{9}$&$4$&$29$\\[2pt]
$-905$&$\frac{32580}{14641}$&$\frac{57911941201}{416078404}$&$5$&$53$\\[2pt]
$-903$&$\frac{287469}{1681}$&$\frac{40056241}{9012004}$&$3$&$23$\\[2pt]
$-898$&$\frac{441}{4}$&$\frac{449}{100}$&$4$&$23$\\[2pt]
$-890$&$\frac{10240}{961}$&$\frac{711335367649}{43270084}$&$6$&$47$\\[2pt]
$-881$&$\frac{400}{9}$&$\frac{266995600}{7123561}$&$8$&$167$\\[2pt]
$-878$&$\frac{18769}{196}$&$\frac{232231}{5625}$&$5$&$47$\\[2pt]
$-870$&$\frac{306456}{69169}$&$\frac{217173708361}{278587618596}$&$4$&$23$\\[2pt]
$-866$&$\frac{433}{36}$&$\frac{26677225}{1258884}$&$7$&$139$\\[2pt]
$-862$&$50$&$\frac{1032310864729}{24401564100}$&$9$&$167$\\[2pt]
$-858$&$286$&$\frac{179453860889521}{22671324900}$&$3$&$47$\\[2pt]
$-834$&$\frac{3475}{841}$&$\frac{6086089}{23716}$&$5$&$47$\\[2pt]
$-818$&$\frac{409}{4}$&$\frac{34084894503529}{673220250000}$&$6$&$23$\\[2pt]
$-798$&$175$&$\frac{55700514}{185761}$&$3$&$23$\\[2pt]
$-793$&$\frac{9}{4}$&$\frac{41380103241}{55950400}$&$4$&$23$\\[2pt]
$-791$&$\frac{64072017}{1085764}$&$\frac{12656}{7225}$&$3$&$47$\\[2pt]
$-770$&$\frac{129430}{8649}$&$\frac{1175872681}{11560000}$&$3$&$47$\\[2pt]
$-763$&$\frac{2601}{400}$&$981$&$3$&$23$\\[2pt]
$-759$&$\frac{11449}{12100}$&$1323$&$2$&$13$\\[2pt]
$-753$&$\frac{4}{9}$&$\frac{23029883536}{2626870009}$&$5$&$23$\\[2pt]
$-734$&$\frac{826898}{529}$&$\frac{31250814841}{2609779396}$&$5$&$47$\\[2pt]
$-731$&$\frac{17}{16}$&$\frac{12107302998025}{519399841636}$&$4$&$41$\\[2pt]
$-718$&$\frac{344999}{17689}$&$\frac{331713369}{7772944}$&$5$&$23$\\[2pt]
$-713$&$4$&$\frac{34703881}{1218816}$&$4$&$59$\\[2pt]
$-710$&$\frac{5520490}{961}$&$\frac{6622216129}{527253444}$&$5$&$59$\\[2pt]
$-706$&$\frac{225}{16}$&$\frac{186737}{5776}$&$8$&$139$\\[2pt]
$-705$&$\frac{254505}{195364}$&$\frac{31981920425536}{544311950625}$&$3$&$83$\\[2pt]
$717$&$121$&$\frac{-239}{16}$&$3$&$31$\\[2pt]
$721$&$361$&$\frac{341887}{12321}$&$2$&$13$\\[2pt]
$749$&$\frac{84681}{3025}$&$-7$&$4$&$47$\\[2pt]
$769$&$\frac{-116964}{4225}$&$\frac{-646729}{354025}$&$4$&$59$\\[2pt]
$785$&$81$&$\frac{785}{16}$&$2$&$13$\\[2pt]
$865$&$\frac{289}{9}$&$\frac{-576}{25}$&$3$&$47$\\[2pt]
$881$&$\frac{3721}{81}$&$-25$&$2$&$17$\\[2pt]
$897$&$39$&$351$&$1$&$11$\\[2pt]
$915$&$244$&$\frac{976}{25}$&$2$&$23$\\[2pt]
$955$&$\frac{12769}{196}$&$\frac{52020}{1681}$&$4$&$23$\\[2pt]
$957$&$49$&$\frac{10238217}{10201}$&$2$&$19$\\[2pt]
$977$&$\frac{529}{9}$&$\frac{977}{4}$&$3$&$47$\\[2pt]
$987$&$\frac{169}{4}$&$336$&$2$&$13$\\[2pt]
$1005$&$\frac{-1128125}{35721}$&$\frac{808950939889}{6846073081}$&$2$&$29$\\[2pt]
$1011$&$\frac{529}{16}$&$-12$&$3$&$41$\\[2pt]
$1027$&$\frac{1369}{36}$&$208$&$3$&$23$\\[2pt]
$1057$&$529$&$\frac{604}{9}$&$2$&$11$\\[2pt]
$1067$&$\frac{57121}{144}$&$\frac{-176}{9}$&$4$&$83$\\[2pt]
$1085$&$81$&$\frac{-31}{4}$&$2$&$23$\\[2pt]
$1105$&$49$&$\frac{1105}{4}$&$2$&$31$\\[2pt]
$1131$&$\frac{361}{4}$&$\frac{-87}{4}$&$2$&$41$\\[2pt]
$1169$&$\frac{625}{9}$&$\frac{-167}{2916}$&$3$&$37$\\[2pt]
$1185$&$121$&$\frac{91324}{49}$&$2$&$13$\\[2pt]
$1195$&$\frac{961}{4}$&$\frac{-239}{1936}$&$3$&$47$\\[2pt]
$1201$&$\frac{7921}{121}$&$\frac{202969}{144}$&$3$&$47$\\[2pt]
$1217$&$\frac{25921}{225}$&$\frac{-1849}{2809}$&$4$&$23$\\[2pt]
$1227$&$\frac{3481}{64}$&$-12$&$3$&$59$\\[2pt]
$1243$&$\frac{70625}{484}$&$\frac{215707969}{5017600}$&$6$&$47$\\[2pt]
$1245$&$49$&$2241$&$3$&$29$\\[2pt]
$1249$&$625$&$\frac{780625}{21904}$&$4$&$29$\\[2pt]
$1293$&$\frac{134689}{25}$&$\frac{-431}{25}$&$5$&$59$\\[2pt]
$1297$&$\frac{961}{25}$&$\frac{1297}{36}$&$2$&$13$\\[2pt]
$1299$&$\frac{625}{16}$&$\frac{156313}{484}$&$5$&$23$\\[2pt]
$1345$&$\frac{289}{4}$&$-16$&$2$&$13$\\[2pt]
$1355$&$500$&$\frac{141300769}{116964}$&$4$&$23$\\[2pt]
$1357$&$\frac{961}{9}$&$59$&$2$&$11$\\[2pt]
$1379$&$\frac{225}{4}$&$\frac{416852}{10201}$&$5$&$41$\\[2pt]
\end{longtable}
}

\subsection{The thirty cubic rank-two cases and exhaustion}

\begin{proof}[Proof of the remaining assertions]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-131}\ignorespaces
For each $D$ in Table~\ref{tab-selmer-cubic30}, a
certified two-descent on $B_D$ has two-Selmer dimension
two and rational two-torsion dimension zero.
In the exact descent, the cubic algebra of the
two-division polynomial supplies its squareclasses
of square norm; classes are supported at the primes
over $2\Delta$, and the local Kummer conditions
are imposed at those primes and the real place.
Every class-group and unit-group structure used
in this computation is certified. The resulting
Selmer dimension gives rank at most two, without
an analytic-rank or parity assumption.

The displayed coordinates satisfy the equations
exactly. On the short model $C_D$, good-prime
reductions exclude divisibility by two for $P,Q$
and $P+Q$ separately. The gcd of good-prime orders
is three. The remaining possible rational
three-torsion is excluded by
\[
\psi_3(X)=3X(X^3-1728D^2):
\]
at $X=0$ the ordinate square is negative, and a
rational root of the other factor would make
$D^2$ a cube, impossible for squarefree $D>1$.
Thus torsion is zero and the two independent
classes modulo two prove rank at least two.
The rank is exactly two; the Selmer exact sequence
then gives $\Sha(B_D)[2]=0$, hence
$\Sha(B_D)[2^\infty]=0$.

For reproducibility, the exact software convention
is the documented relation $r_2=C-T-s$ for
\texttt{ellrank}, where $C$ is two-Selmer dimension,
$T$ is rational two-torsion dimension and $s$ is
the Cassels-pairing rank \citep[entries
\texttt{ellrank}, \texttt{ellrankinit}]{ser-PARI217}.
All thirty outputs have $(r_1,r_2,s)=(2,2,0)$;
class and unit computations on the same initialized
number fields have independent certification before
those outputs are used. The reduction witnesses
supply the lower rank independently of point-search
annotations.

Finally enumerate the integer ranges, reject any
integer divisible by a prime square, impose the
stated coprimality condition in the cubic case,
and compute the exact root numbers. This produces
$852$ and $273$ parameters, with positive-sign
subsets of sizes $425$ and $132$. The rank-zero
and displayed rank-two lists are disjoint and
their unions equal these positive-sign subsets.
The equalities $425=293+132$ and $132=102+30$
therefore prove exhaustion, with no unclassified
positive-sign curve.
\end{proof}

{\small
\renewcommand{\arraystretch}{1.35}
\begin{longtable}{rcc}
\caption{Thirty cubic rank-two parameters and independent points on $y^2+Dy=x^3-7D^2$. Choose the ordinate with $2y+D>0$.}\label{tab-selmer-cubic30}\\
\toprule $D$&$x(P)$&$x(Q)$\\\midrule\endfirsthead
\toprule $D$&$x(P)$&$x(Q)$\\\midrule\endhead
\bottomrule\endfoot
$335$&$201$&$\frac{3409}{36}$\\[2pt]
$370$&$111$&$\frac{1099}{9}$\\[2pt]
$379$&$\frac{1137}{4}$&$4927$\\[2pt]
$397$&$147$&$1191$\\[2pt]
$407$&$111$&$11581$\\[2pt]
$433$&$\frac{433}{4}$&$9093$\\[2pt]
$446$&$223$&$\frac{970273}{16}$\\[2pt]
$469$&$469$&$1407$\\[2pt]
$497$&$147$&$1351$\\[2pt]
$506$&$507$&$\frac{48009}{400}$\\[2pt]
$523$&$291$&$\frac{1569}{4}$\\[2pt]
$554$&$\frac{3601}{4}$&$\frac{69979}{225}$\\[2pt]
$559$&$129$&$559$\\[2pt]
$581$&$343$&$889$\\[2pt]
$590$&$\frac{3211}{9}$&$\frac{833521}{5184}$\\[2pt]
$614$&$\frac{921}{4}$&$\frac{1702929}{5776}$\\[2pt]
$631$&$1893$&$\frac{19561}{25}$\\[2pt]
$635$&$\frac{889}{4}$&$\frac{31369}{16}$\\[2pt]
$658$&$147$&$\frac{13881}{16}$\\[2pt]
$671$&$\frac{7747}{9}$&$\frac{35929}{81}$\\[2pt]
$713$&$\frac{777}{4}$&$\frac{1209}{4}$\\[2pt]
$721$&$309$&$2163$\\[2pt]
$730$&$219$&$\frac{1412769}{4624}$\\[2pt]
$793$&$183$&$\frac{793}{4}$\\[2pt]
$794$&$\frac{8337}{4}$&$\frac{2359371}{12769}$\\[2pt]
$829$&$\frac{17409}{100}$&$\frac{10777}{49}$\\[2pt]
$851$&$259$&$\frac{37537129}{14641}$\\[2pt]
$866$&$1299$&$\frac{33094623}{57121}$\\[2pt]
$874$&$1083$&$\frac{5529}{16}$\\[2pt]
$883$&$\frac{2649}{4}$&$\frac{654303}{121}$\\[2pt]
\end{longtable}
}

\subsection{Eight quartic torsors at five marked parameters}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-five-quartic-torsors}\ignorespaces
Reduce $\lambda(\lambda-1)$ modulo rational fourth powers
to the positive integer $D$ in the following table. Put
$E=E_D$ and $E':y^2=x^3+4Dx$. The table gives their
common rank and their complete two-primary Sha groups.
Each displayed quartic has points over every completion
of $\Q$ and has no rational point. The first covering
is a torsor under $E$, the second under $E'$.
\[
\begin{array}{c|r|c|cc|cc}
\lambda&D&r&\Sha(E)[2^\infty]&\Sha(E')[2^\infty]
 &(d,4D/d)&(e,-D/e)\\\hline
74&5402&1&(\Z/2)^2&(\Z/2)^2&(74,292)&(-74,73)\\
83&6806&1&(\Z/2)^2&(\Z/2)^2&(166,164)&(-166,41)\\
113&791&1&(\Z/2)^2&0&(113,28)&---\\
137&18632&2&(\Z/2)^2&0&(137,544)&---\\
139&19182&1&(\Z/2)^2&(\Z/2)^2&(417,184)&(-23,834).
\end{array}
\]
An entry $(u,v)$ denotes $N^2=uM^4+ve^4$; the letter
$e$ in this equation is a projective variable, independent
of the covering class in the last column.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-132}\ignorespaces
The local algorithm in
\eqref{eq-selmer-two-isogeny-quartic} applies unchanged:
every odd prime in $D$ has valuation one, while the
dyadic residue tree handles the exponent three at two
for $D=18632$. In the order $\lambda=74,83,113,137,139$,
the two Selmer orders for coefficients $-D,4D$ are
\[
(8,4),\quad(8,4),\quad(4,8),\quad(8,8),\quad(8,4).
\]
Each proposed class is accepted by all of these exact
local tests.

Two-descent and its Cassels pairing give rank upper
bounds $1,1,1,2,1$ on both curves. This calculation
uses the rational and quadratic factors of the
two-division algebra. Its quadratic norm conditions
are solved by Hilbert symbols and rational conics;
no conditional class-group or unit-group computation
enters this reducible case. The following points on
$E$ provide rational Kummer images:
\[
\begin{array}{c|l|l}
\lambda&\text{points}&\text{Kummer image generated with }[-D]\\\hline
74&(-73,73)&[-73]\\
83&(-82,82)&[-82]\\
113&(-28,14)&[-7]\\
137&(-136,136),\ (-72,984)&[-34],[-2]\\
139&(-138,138)&[-138].
\end{array}
\]
Their image orders are $4,4,4,8,4$. On $E'$ the
torsion point already gives the two classes $1,[D]$.
The paired rank formula then proves the matching
lower rank bounds and shows that these images are
complete. In particular the images on $E'$ are exactly
$\{1,[D]\}$; the first covering class in every row
lies outside that set. The second covering classes
lie outside the displayed full image on $E$.
For either column put $b=uv$. By
\citet[\S2.2, (5), p.~3]{ser-Cremona1997}, the covering
map to $F_b:y^2=x^3+bx$ is
\[
(M:e:N)\longmapsto
\left(uM^2/e^2,uMN/e^3\right).
\]
Thus the target is $E'$ in the first column and $E$ in
the second. The torsor is under the source of the
corresponding isogeny. A rational point with $Me\ne0$
would give Kummer class $[u]$ on the target. At $e=0$
or $M=0$ we would have $[u]=1$ or $[u]=[b]$, respectively.
All three cases contradict the image calculation.

For the complete primary groups, let $C$ denote
two-Selmer dimension, $T$ rational two-torsion
dimension and $s$ the rank of the Cassels pairing.
The computed triples satisfy $r_2=C-T-s=r$;
$s=2$ on every $E$, and on $E'$ it is
$2,2,0,0,2$ respectively. Since the rank is now
proved, the Selmer sequence gives
$\dim\Sha[2]=C-T-r=s$. The pairing is therefore
nondegenerate on all of $\Sha[2]$. Its kernel is
$2\Sha[4]$, so there is no element of order four.
An element of larger two-power order would yield
one of order four; none exists. This proves the
full two-primary groups in the statement, without
assuming full Sha finiteness or the rank-two BSD
formula. The torsion order used in the calculation
is two, independently bounded by the gcd of exact
good-prime group orders.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-five-quartic-verification}\ignorespaces
The finite calculation in the last proposition was carried out by a program.
Its input consists only of the five parameters and
the proposed covering coefficients. Exact local
tests, rational points, paired Kummer images and
two-descents are regenerated. The class $1$ is
included as a false nontriviality control and is
rejected because it lies in the rational image.
\end{remark}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-finite-certificates}\ignorespaces
Four programs, for the rank-zero central values, for the quartic descent with the order sixteen, for the
quartic rank-two lattice certificates and for the completeness of the height census, implement the exact
calculations described above. Their inputs are parameters and proposed rational
coordinates; the outputs include the central intervals,
local decisions, height intervals and finite-group
witnesses. These finite arithmetic assertions do not
prove the analytic-rank-two BSD formula.
\end{remark}
\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-cubic-unpointed-count}\ignorespaces
Among the $11\,538$ normalized cubic twists of
Theorem~\ref{thm-selmer-main-height200}, the nonzero elements
of $\Sha(C_D)[\psi]$ represent exactly $15\,342$ distinct
unpointed genus-one curves over $\Q$.  They admit plane
cubic models.  The counts according to the rank of the
Jacobian are $10\,230$ in rank one, $4744$ in rank two,
and $368$ in rank three; there are none in the other ranks.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-133}\ignorespaces
The Kummer exact sequence gives
\[
 d_D:=\dim_{\F_3}\Sha(C_D)[\psi]
 =s_\psi(D)-\dim_{\F_3}\bigl(A_D(\Q)/\psi C_D(\Q)\bigr).
\]
For every model, the rational image is computed from the
complete basis modulo three proved in the census: its
rows are the prime valuations of $y(P)-4D$ modulo three,
together with the torsion row $(v_p(D))_p$.
Taking their exact rank gives the rational-image dimension.
Thus the value of $d_D$ uses the rational Kummer image,
including cases where the abstract primary group alone
would not specify this isogeny kernel.  The resulting counts
are
\[
\begin{array}{c|rrrr}
 d_D&0&1&2&4\\\hline
 \text{models}&8289&46&3134&69\\
 \text{nonzero classes up to sign per model}&0&1&4&40.
\end{array}
\]

The group of origin-preserving rational automorphisms of
$C_D$ is $\{1,-1\}$: the additional geometric automorphisms
of a $j=0$ curve require a nonrational cube root of unity.
An isomorphism of unpointed genus-one curves induces an
isomorphism of their Jacobians; for a fixed $C_D$, its
effect on the torsor class is therefore either the identity
or negation.  Conversely, negating the torsor action leaves
the same unpointed curve.  Since no nonzero element of a
group of exponent three equals its negative, the number
for a fixed model is exactly $(3^{d_D}-1)/2$.
The positive cube-free normalization makes the different
$C_D$ pairwise nonisomorphic over $\Q$: an isomorphism
of their short Weierstrass models would make the ratio of
their positive parameters a rational cube.
There is consequently no additional identification between
models.  Summing gives
\[
 46+4\cdot3134+40\cdot69=15\,342.
\]
Sorting the same terms by their proved ranks gives the
three asserted rank counts.

Finally, a class in $\Sha(C_D)[\psi]$ has a degree-three
isogeny covering map to $A_D$.  Pulling back the rational
origin gives a rational divisor of degree three on the
torsor.  Its complete linear system embeds the smooth
genus-one curve as a plane cubic.  This assertion concerns
unpointed curves; it does not identify different choices
of a degree-three linear system as projectively equivalent
plane embeddings.
\end{proof}
\section{Fifty-nine quartic pairs with full Tate--Shafarevich groups}
\label{sec-selmer-quartic59}

This section proves Theorem~\ref{thm-selmer-main-quartic59}.
Throughout it, $D$ belongs to the explicit set
\eqref{eq-selmer-quartic59-D-list}.  Put
\[
 E_D:y^2=x^3-Dx,\qquad G_D:y^2=x^3+4Dx,
 \qquad T=(0,0).
\]
Here $\alpha_D,\beta_D$ denote $\alpha_{-D},\beta_{-D}$
of \eqref{eq-selmer-quartic-isogenies}, indexed now by the twist $D$. Thus
\begin{equation}\label{eq-selmer-quartic59-isogeny}
 \alpha_D(x,y)=\left(x-\frac D x,
                    y\left(1+\frac D{x^2}\right)\right),
 \qquad \beta_D\alpha_D=[2].
\end{equation}
We use the full abscissa height
$H(P)=\lim_{k\to\infty}4^{-k}h(x(2^kP))$ and the total
real period of the minimal invariant differential.  This is
the regulator convention used in the preceding BSD formulas.

\subsection{Exact Fourier coefficients and derivative enclosures}

For a good odd prime $p\equiv3\pmod4$, the coefficient
$a_p$ is zero.  Indeed, the substitution $x\mapsto-x$ pairs
opposite quadratic-character values in the point-count sum.
For $p\equiv1\pmod4$, choose a primary Gaussian prime
\[
 \pi=A+Bi,\qquad A^2+B^2=p,\quad A\text{ odd},\quad
 B\text{ even},\quad A+B\equiv1\pmod4.
\]
Reduce $i$ as $\iota=-A/B\pmod p$, and set
$\chi=D^{(p-1)/4}\pmod p$.  The classical CM character formula,
in the normalization of
\citet[Theorem~5.6, pp.~13--14]{ser-RubinSilverberg2009}, gives
\begin{equation}\label{eq-selmer-quartic59-trace}
 a_p=\operatorname{Tr}_{\Q(i)/\Q}(\chi^{-1}\pi)
 =\begin{cases}
  2A&\chi=1,\\ -2A&\chi=-1,\\
  2B&\chi=\iota,\\ -2B&\chi=-\iota.
 \end{cases}
\end{equation}
Here the residue $\chi$ is identified with the corresponding
fourth root of unity using $i\mapsto\iota$.  Replacing
$\pi$ by its conjugate does not change the trace.
The reference attributes this special $j=1728$ formula to
the classical work of Gauss; it is not a new point-counting theorem.

Every prime dividing $2D$ is additive for these models, and
$a_{p^e}=0$ for $e\ge1$ at such a prime.  At a good prime,
\begin{equation}\label{eq-selmer-quartic59-euler}
 a_{p^0}=1,\qquad a_{p^1}=a_p,\qquad
 a_{p^e}=a_pa_{p^{e-1}}-pa_{p^{e-2}}\quad(e\ge2).
\end{equation}
Together with multiplicativity, these formulas specify every
coefficient by integer arithmetic.  The required representation
$p=A^2+B^2$ is obtained by the Euclidean algorithm starting
from a square root of $-1$ modulo $p$; the norm and the primary
congruence are checked before applying
\eqref{eq-selmer-quartic59-trace}.

For clarity, the finite coefficient calculation can be organized
without storing an array of length equal to the conductor's square
root.  Sieve the primes through $\lfloor\sqrt M\rfloor$.
In each interval of $2^{18}$ successive integers, retain a residual
factor and an accumulated coefficient for each odd integer.
Remove its prime powers, multiplying by
\eqref{eq-selmer-quartic59-euler}.  After these divisions, any
residual factor is one or a prime, so one final application of
\eqref{eq-selmer-quartic59-trace} finishes the coefficient.
Even integers and integers divisible by a bad prime have coefficient
zero.  The estimate $|a_n|\le d(n)\sqrt n\le2n$ bounds all
integer products and absolute coefficient sums used below.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-quartic59-derivatives}\ignorespaces
For every $D\in\mathcal D_{59}$, the root number is $-1$ and
\[
 10.55<L'(E_D,1)<84.55.
\]
In particular, $E_D$ and $G_D$ have analytic rank one.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-134}\ignorespaces
Tate's algorithm gives the conductors in
Table~\ref{tab-selmer-quartic59-analytic}. To compute the sign, put
$u=\dim\Sel^{\alpha_D}(E_D)=s(4D)$ and
$v=\dim\Sel^{\beta_D}(G_D)=s(-D)$.
Theorem~\ref{thm-selmer-quartic-matrix}, reducing $4D$ modulo fourth
powers first, gives $(u,v)=(1,4)$ for $139793540$ and $509580702$,
and $(2,3)$ in the other $57$ rows.
By \citet[Theorem~5.7, with Notation~5.1 and Conjecture~5.3]{IIIBDD2011}
the local sign at $p$ is
$(-1)^{\operatorname{ord}_2 c_p(\alpha_D)}(-2,D)_p$,
including at two. Here $c_p$ is the local cokernel-to-kernel ratio
in the proof of Lemma~\ref{lem-selmer-density-local-imbalance}.
Indeed their model has $a=0$, $b=-D$ and kernel $\{O,T\}$.
Its discriminant $16b^2(a^2-4b)$ gives the nonsingularity condition
$b(a^2-4b)\ne0$ as in their Lemma~5.6, also for the approximation
on p.~13 of the preprint. Multiplying over all places including
infinity gives $(-1)^{u-v}=-1$ by Hilbert reciprocity and the
ratio formula in that lemma of this book. This uses no finiteness
assumption on $\Sha$.

With
$c=2\pi/\sqrt{N_D}$, the weight-two Mellin identity gives
\begin{equation}\label{eq-selmer-quartic59-mellin}
 L'(E_D,1)=2\sum_{n\ge1}\frac{a_n}{n}E_1(cn),
 \qquad E_1(x)=\int_x^\infty\frac{e^{-t}}t\,dt.
\end{equation}
It follows either by differentiating the two halves of the
functional equation at its center or directly from
\eqref{eq-selmer-cm163-mellin}.
Take $M=\lceil18/c\rceil$, checking $c(M-1)<18\le cM$.
Since $E_1(x)<e^{-x}/x$, the omitted part has absolute value
at most
\begin{equation}\label{eq-selmer-quartic59-tail}
 T_M=\frac{4e^{-c(M+1)}}{c(M+1)(1-e^{-c})}.
\end{equation}

The finite sum is evaluated on consecutive integer blocks
$[l,h]$, where $l=1$ initially and
$h=\min(M,\max(l,\lfloor104l/100\rfloor))$.
The next block starts at $h+1$.  Put
\[
 m=\frac{l+h}{2},\quad r=\frac{h-l}{h+l},\quad x=cm,
 \qquad B=\sum_{n=l}^h|a_n|.
\]
For $z=(n-m)/m$, expand
$E_1(x(1+z))/(1+z)=\sum_{j\ge0}v_jz^j$.
An explicit formula for its coefficients is
\begin{equation}\label{eq-selmer-quartic59-taylor}
 v_0=E_1(x),\qquad
 v_j=(-1)^j\left(E_1(x)+e^{-x}
       \sum_{k=1}^j\frac1k\sum_{h=0}^{k-1}\frac{x^h}{h!}\right).
\end{equation}
To verify it, differentiate $E_1(x(1+z))$ to obtain
$-e^{-x}e^{-xz}/(1+z)$, expand, integrate term by term,
and multiply by $(1+z)^{-1}$.  On $|z|=1/2$ the integral
representation bounds the absolute value of the expanded
function by $2E_1(x/2)$.  Cauchy's estimate therefore bounds
the remainder after degree $24$ on $|z|\le r$ by
$2E_1(x/2)(2r)^{25}/(1-2r)$.

Here are explicit outward error bounds, including arithmetic
rounding.  Let $b_j$ be the binary64 approximation to $v_j$,
regarded as an exact rational, let $u=2^{-63}$,
$\gamma_k=ku/(1-ku)$, and $r_+=r(1+\gamma_2)$.
If $t$ coefficients in a block are nonzero, set
\[
\begin{aligned}
 e_{\rm coeff}&=\frac Bm\sum_{j=0}^{24}|b_j-v_j|r^j,\\
 e_{\rm Tay}&=\frac{2B E_1(x/2)(2r)^{25}}{m(1-2r)},\\
 P_b&=\frac Bm\sum_{j=0}^{24}|b_j|r_+^j,\\
 e_{\rm arith}&=
 \{\gamma_{256}+\gamma_{\max(0,t-1)}(1+\gamma_{256})\}P_b.
\end{aligned}
\]
The last expression covers evaluation of $z$, Horner evaluation,
division by $m$, multiplication by $a_n$, and summation.
The inflated radius covers the perturbation of $z$; $256$
exceeds the required operation count, including propagation
through all twenty-four powers.  Integer-to-floating conversions
are exact at the bounds in this calculation.  The sum uses a
$64$-bit significand with rounding to nearest, with no
reassociation or fused operations.  No overflow or underflow
occurs.  Each resulting hexadecimal block sum is converted
back to an exact rational $S_{l,h}$.  Thus
\begin{equation}\label{eq-selmer-quartic59-total-error}
 \left|L'(E_D,1)-2\sum S_{l,h}\right|
 \le 2\sum(e_{\rm coeff}+e_{\rm Tay}+e_{\rm arith})+T_M.
\end{equation}
The coefficients and transcendental bounds in this expression
are enclosed with at least $256$ bits of ball precision.

The total number of integer coefficients is
$2\,774\,187\,663$, the largest cutoff is $311\,811\,471$,
and the largest conductor is $11\,846\,741\,179\,965\,696$.
For each row the finite-part error in
\eqref{eq-selmer-quartic59-total-error} is less than
$4.2\cdot10^{-12}$, and the infinite tail is less than $0.058629$.
The outward enclosures lie strictly between $10.55$ and $84.55$.
Table~\ref{tab-selmer-quartic59-analytic} gives a positive
lower bound for each derivative.  The sign $-1$ and nonzero
derivative prove analytic rank exactly one.  Isogeny invariance
of the $L$-function proves the same assertion for $G_D$.
\end{proof}

\subsection{Full generators and marked points}

Write $P_D=(x_D,y_D)$ for the point in
Table~\ref{tab-selmer-quartic59-generators}.
Substitution gives $y_D^2=x_D^3-Dx_D$ in every row.
Only $P_{72595067}=(-22879/4,3820793/8)$ is nonintegral.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-quartic59-generators}\ignorespaces
For every $D\in\mathcal D_{59}$, $P_D$ is a full generator of
$E_D(\Q)$ modulo torsion, and $\alpha_D(P_D)$ is a full
generator of $G_D(\Q)$ modulo torsion.  Both torsion subgroups
are generated by $(0,0)$ and have order two.
All seventy-eight marked parameters in
Theorem~\ref{thm-selmer-main-quartic59} have free index one.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~1.1]{ser-WWX2026}; \citet{ser-VoutierYabuta2013}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-135}\ignorespaces
Both curves have CM by $\Z[i]$.  The analytic rank-one
assertion and \citet[Theorem~1.1]{ser-WWX2026} give algebraic
rank one and finite Tate--Shafarevich groups.  Good-reduction
point counts at primes at most $89$ have gcd two for each
curve.  Together with $T=(0,0)$, this proves the torsion assertion.

For $F_a:y^2=x^3+ax$ with signed fourth-power-free integer
$a$, put
\[
 m_a=\frac18\log|a|+c_a\log2,\qquad
 e_a=\frac12\log|a|+\frac34\log2+|a|^{-1/2},
\]
where
\[
\begin{array}{c|cc}
 &a>0&a<0\\\hline
 a\equiv1,5,7,9,13,15\pmod{16}&1&9/8\\
 a\equiv4,52\pmod{64}&-1/4&-1/8\\
 \text{remaining fourth-power-free classes}&1/2&5/8
\end{array}
\quad\text{gives }c_a.
\]
Theorems~1.2 and~1.5 of \citet{ser-VoutierYabuta2013} give
$H(R)>m_a$ for nontorsion $R$ and
$|H(R)-h(x(R))|<e_a$; their height is $H/2$, as explicitly
noted in their Remark~2.1.  Hence six exact rational doublings
give the interval
\begin{equation}\label{eq-selmer-quartic59-height}
 \frac{h(x(64P_D))-e_{-D}}{4096}
 <H(P_D)<
 \frac{h(x(64P_D))+e_{-D}}{4096}.
\end{equation}
In all fifty-nine rows its lower endpoint is positive, and
its upper endpoint divided by $m_{-D}$ is less than $8/5$.
If $P_D=nR+T'$ for a full generator $R$, then
$H(P_D)=n^2H(R)>n^2m_{-D}$.  Thus $n^2<8/5$, forcing
$|n|=1$.  This proves full generation without an unproved
saturation bound.

The Kummer map for $\beta_D$ is the squareclass of the
abscissa, and $\delta(T)=-D$.
For every point in the table, exact integer square tests give
\begin{equation}\label{eq-selmer-quartic59-kummer}
 x_D\notin\Q^{\times2},\qquad
 \frac{x_D}{-D}\notin\Q^{\times2}.
\end{equation}
Consequently $P_D\notin\beta_DG_D(\Q)+E_D(\Q)_{\rm tors}$.
On the free rank-one lattices the two isogeny indices multiply
to two.  The index of $\beta_D$ is therefore two and that of
$\alpha_D$ is one, proving the companion assertion.

For the marked-point assertion, enumerate the integers
$1\le b\le200$, $-200\le a\le200$, with
$\gcd(a,b)=1$ and $a\notin\{0,b\}$.
Factor $ab^2(a-b)=Dc^4$ with $c>0$ and $D$ signed
fourth-power-free.  The corresponding point on $E_D$ is
\begin{equation}\label{eq-selmer-quartic59-marked}
 R_{a,b}=\left(\frac{ab}{c^2},\frac{ab^2}{c^3}\right).
\end{equation}
Exactly seventy-eight parameters have $D\in\mathcal D_{59}$.
For each of them exact rational addition gives
$R_{a,b}\in\{P_D,-P_D,P_D+T,-P_D+T\}$.
The equality can be tested using
$P_D+T=(-D/x_D,Dy_D/x_D^2)$.
Thus each marked point generates modulo torsion.
\end{proof}

\begin{longtable}{rrrrrr}
\caption{Generators $P_D=(x_D,y_D)$, Tamagawa products, and companion minimal scalings. The point $\alpha_D(P_D)$ generates $G_D$ modulo torsion; the base minimal scaling is one.}\label{tab-selmer-quartic59-generators}\\
\toprule $D$&$x_D$&$y_D$&$c_E$&$c_G$&$u_G$\\\midrule\endfirsthead
\toprule $D$&$x_D$&$y_D$&$c_E$&$c_G$&$u_G$\\\midrule\endhead
-310075830&10746&2138454&64&32&1\\
-266822034&10123&1933493&64&32&1\\
-257191050&9550&1824050&64&32&1\\
-211598764&9308&1666132&32&8&2\\
-73277470&7991&1046821&64&32&1\\
-64548258&7366&935482&64&32&1\\
-56870854&5207&661289&32&16&1\\
-55422934&2282&371966&32&16&1\\
-27875670&895&160205&64&32&1\\
-1506478&824&42436&16&8&1\\
56549&-193&1930&8&8&1\\
35299590&-1490&222010&64&64&1\\
35995656&-2568&274776&32&16&2\\
72595067&-22879/4&3820793/8&16&16&1\\
111146270&-8845&539545&64&64&1\\
124574612&-7171&724271&32&16&2\\
131699220&-3620&655220&64&32&2\\
138863082&-9417&687441&64&64&1\\
139793540&-8326&765992&128&16&2\\
145922442&-7521&819789&64&64&1\\
173390690&-9790&871310&64&64&1\\
185357300&-9700&940900&32&16&2\\
199142970&-6854&1021246&128&128&1\\
225707922&-8201&1139939&64&64&1\\
236821800&-9039&1184109&64&32&2\\
256849032&-13703&972913&64&32&2\\
273222200&-14200&1008200&32&16&2\\
289009820&-7339&1313681&64&32&2\\
290433482&-9238&1376462&32&32&1\\
300582260&-12091&1366283&64&32&2\\
315075960&-11135&1458685&64&32&2\\
330436182&-12882&1455666&64&64&1\\
362480802&-15486&1378254&64&64&1\\
384376506&-10833&1700781&64&64&1\\
392369190&-9861&1705953&128&128&1\\
437338250&-15481&1749353&32&32&1\\
445824140&-12994&1897124&128&64&2\\
446303270&-9154&1821646&64&64&1\\
509580702&-15738&2030202&128&32&1\\
530798250&-11001&2123193&64&64&1\\
546743042&-17854&2017502&32&32&1\\
564013290&-19190&1938190&128&128&1\\
573089250&-14601&2292357&64&64&1\\
575610770&-12670&2293270&64&64&1\\
598859906&-19897&2009597&32&32&1\\
703061832&-13943&2663113&64&32&2\\
727573100&-17515&2714825&128&64&2\\
806837096&-21463&2725801&64&32&2\\
1035575210&-19729&3570949&64&64&1\\
1050122856&-22952&3465752&64&32&2\\
1348843956&-27267&4062783&64&32&2\\
1562062250&-24625&4851125&64&64&1\\
1589203650&-26270&4859950&256&256&1\\
1696377512&-29992&4888696&32&16&2\\
1801183176&-30728&5131576&64&32&2\\
1854101550&-30621&5297433&128&128&1\\
2023646970&-31494&5700414&128&128&1\\
2516427350&-35890&6639650&128&128&1\\
2625831006&-35898&6928314&64&64&1\\
\bottomrule
\end{longtable}

\subsection{Periods, integer isolation, and the group structures}

For $F_a$ with differential $dx/(2y)$, integration over all
real components gives
\begin{equation}\label{eq-selmer-quartic59-period}
 \Omega(F_a)=\frac{\Gamma(1/4)^2}{|a|^{1/4}}
 \begin{cases}
  (2\sqrt\pi)^{-1}&a>0,\\
  (\sqrt{2\pi})^{-1}&a<0.
 \end{cases}
\end{equation}
For $a>0$, substituting $x=\sqrt a\,t$ reduces the period
to $a^{-1/4}\int_0^\infty dt/\sqrt{t^3+t}$;
the substitution $t^2=u/(1-u)$ evaluates this as the first
beta integral in \eqref{eq-selmer-quartic59-period}.
For $a<0$, the identity component gives
$|a|^{-1/4}\int_1^\infty dt/\sqrt{t^3-t}$ and the other
component has the same period, giving the second expression.
A minimal change of variables with scaling $u>0$ multiplies
this period by $u$.  In Table~\ref{tab-selmer-quartic59-generators},
the base scaling is always one, the companion scaling is
$u_G$, and $c_E,c_G$ are the respective Tamagawa products.
Thus
\[
 \frac{\Omega_E}{\Omega_G}
 =\begin{cases}2/u_G&D>0,\\1/u_G&D<0,\end{cases}
 \qquad H(\alpha_D(P_D))=2H(P_D).
\]

\begin{proof}[Proof of Theorem~\ref{thm-selmer-main-quartic59}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-136}\ignorespaces
The preceding propositions prove the rank and full-generator
claims.  Since the torsion orders are two, the two BSD
quotients are
\begin{equation}\label{eq-selmer-quartic59-quotients}
 Q_E=\frac{4L'(E_D,1)}{c_E\Omega_EH(P_D)},\qquad
 Q_G=\frac{4L'(E_D,1)}{2c_G\Omega_GH(P_D)}.
\end{equation}
Use \eqref{eq-selmer-quartic59-total-error},
\eqref{eq-selmer-quartic59-height}, and
\eqref{eq-selmer-quartic59-period} with outward interval
division.  Both quotients are within $0.079$ of the respective
integers $(n_E,n_G)$ given by
\[
 (n_E,n_G)=
 \begin{cases}
 (16,64)&D=139793540,\ 509580702,\\
 (64,64)&D=546743042,\\
 (16,16)&\text{otherwise}.
 \end{cases}
\]
Table~\ref{tab-selmer-quartic59-analytic} gives a sharper
common error bound for the two quotients in each row.
The rank-one CM theorem of \citet[Theorem~1.1]{ser-WWX2026}
identifies these quotients with the positive integers
$\#\Sha(E_D)$ and $\#\Sha(G_D)$.  Each interval contains
exactly one integer, proving these exact full orders.

The same $u,v$ as in Proposition~\ref{prop-selmer-quartic59-derivatives}
determine the groups. Both maps kill the rational torsion.
Their free indices are one and two, so $G_D(\Q)/\alpha_DE_D(\Q)$
and $E_D(\Q)/\beta_DG_D(\Q)$ have dimensions one and two.
The Selmer exact sequences give
$\dim\Sha(E_D)[\alpha_D]=u-1$ and
$\dim\Sha(G_D)[\beta_D]=v-2$.
Since $\beta_D\alpha_D=[2]$, the map $\alpha_D$ takes
$\Sha(E_D)[2]$ into $\Sha(G_D)[\beta_D]$ with kernel
$\Sha(E_D)[\alpha_D]$. Interchanging the maps gives the same
bound $u+v-3=2$ on both two-ranks.

Each group is a nontrivial finite two-group. Its perfect alternating
Cassels--Tate pairing forces the elementary divisors to occur in
equal pairs. There is therefore just one pair, giving $(\Z/4)^2$
at order $16$ and $(\Z/8)^2$ at order $64$.
This also recovers the full two-descent values in
Section~\ref{sec-selmer-finite-censuses} for the split rational
factor and quadratic norm algebra. The Selmer dimension is
$1+1+2=4$. Every class killed by two is a double, so pairs
trivially with every such class. Hence $R=3$ and the pairing
rank is $s=0$.
\end{proof}

\begin{longtable}{rrrrr}
\caption{Conductors, coefficient cutoffs, strict lower bounds $L^-<L'(E_D,1)$, and simultaneous bounds $|Q_E-n_E|,|Q_G-n_G|<\varepsilon_D$.}\label{tab-selmer-quartic59-analytic}\\
\toprule $D$&$N_D$&$M_D$&$L^-$&$\varepsilon_D$\\\midrule\endfirsthead
\toprule $D$&$N_D$&$M_D$&$L^-$&$\varepsilon_D$\\\midrule\endhead
-310075830&1918335801600&3967848&20.062&0.01497\\
-266822034&124898326827264&32016286&20.679&0.01919\\
-257191050&4641784070400&6172131&20.857&0.01532\\
-211598764&5589592949824&6773026&10.837&0.01765\\
-73277470&20025267001600&12819817&26.782&0.01948\\
-64548258&16532616225024&11648324&27.479&0.02230\\
-56870854&12833704397056&10262866&14.134&0.01715\\
-55422934&7399183380736&7792639&14.602&0.02191\\
-27875670&1552117305600&3569069&34.767&0.01374\\
-1506478&13690872064&335204&16.802&0.01533\\
56549&102329260832&916416&30.328&0.00857\\
35299590&3592086278400&5429578&45.976&0.01433\\
35995656&452681369856&1927476&22.603&0.01439\\
72595067&12093757401664&9962614&11.304&0.01476\\
111146270&212476101433600&41758769&38.764&0.01633\\
124574612&6085220646976&7066931&17.889&0.01532\\
131699220&2117723457600&4168956&34.857&0.01433\\
138863082&231583628208384&43595992&36.399&0.01686\\
139793540&147767363521600&34824261&70.728&0.06059\\
145922442&114702043689216&30681615&34.520&0.01651\\
173390690&242913421062400&44649685&34.151&0.01774\\
185357300&584246209600&2189731&16.713&0.01391\\
199142970&114323996217600&30631012&63.893&0.01585\\
225707922&18750008496384&12404903&31.267&0.01545\\
236821800&522902534400&2071587&31.097&0.01450\\
256849032&52347887513856&20727276&32.806&0.01491\\
273222200&2369382918400&4409713&16.227&0.01394\\
289009820&5213737152800&6541348&29.536&0.01504\\
290433482&243164851937536&44672786&14.828&0.02342\\
300582260&28302825601600&15240792&30.135&0.01547\\
315075960&285668870400&1531173&29.471&0.01417\\
330436182&547265761138944&67018049&29.611&0.02044\\
362480802&1061622173511936&93342113&29.949&0.02265\\
384376506&383613903012096&56109941&28.017&0.02012\\
392369190&329213445177600&51979419&55.577&0.01709\\
437338250&1533832710400&3547984&14.077&0.01469\\
445824140&74595295104800&24742773&45.143&0.01843\\
446303270&6569584134400&7342798&26.998&0.01525\\
509580702&998680336425216&90532787&53.984&0.07613\\
530798250&774540806400&2521244&26.078&0.01459\\
546743042&1498268388630784&110888740&54.065&0.07844\\
564013290&1995794867462400&127982500&54.493&0.02032\\
573089250&1364410886400&3346303&25.963&0.01428\\
575610770&647262798649600&72884128&25.707&0.02280\\
598859906&2250026857064704&135889684&13.458&0.04365\\
703061832&54197630505216&21090302&24.664&0.01679\\
727573100&44067647520800&19017463&49.690&0.01524\\
806837096&955295121664&2800022&24.868&0.01389\\
1035575210&2095010072838400&131125059&22.932&0.03110\\
1050122856&193457833023744&39846098&23.255&0.01888\\
1348843956&327801453562944&51867830&22.234&0.02099\\
1562062250&6438195769600&7269001&21.088&0.01505\\
1589203650&4722757266182400&196874945&84.473&0.02090\\
1696377512&433241245544704&59629002&10.550&0.03091\\
1801183176&5744573542656&6866281&20.836&0.01481\\
1854101550&294045673017600&49124714&41.297&0.01730\\
2023646970&8000043093561600&256235206&40.411&0.03306\\
2516427350&11841461589510400&311741982&38.704&0.03794\\
2625831006&11846741179965696&311811471&19.090&0.06303\\
\bottomrule
\end{longtable}
\section{Quartic ranks, full bases, and complete two-primary groups}
\label{sec-selmer-quartic-census}

Let
\[
 \mathcal H_{200}=\{a/b:\ 1\le b\le200,\ |a|\le200,
       \gcd(a,b)=1,\ a\ne0,b\}.
\]
Write $ab^2(a-b)=Dc^4$ with $c>0$ and $D$ a signed
fourth-power-free integer, and denote the set of resulting
$D$ by $\mathcal Q_{200}$.
The two curves attached to a model are
$E_D:y^2=x^3-Dx$ and $G_D:y^2=x^3+4Dx$.
Their common rational rank is denoted by $r_D$.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-quartic-census-enumeration}\ignorespaces
There are $48\,925$ parameters in $\mathcal H_{200}$ and
$29\,789$ models in $\mathcal Q_{200}$, of which $6017$ have
$D<0$.  The largest value of $|D|$ is $3\,160\,159\,800$.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-137}\ignorespaces
The number of coprime pairs $(a,b)$ with $1\le a,b\le H$
is $2\sum_{n\le H}\varphi(n)-1$.  Allowing both signs of
$a$ and excluding $a=b=1$ therefore gives
$4\sum_{n\le200}\varphi(n)-3=48\,925$.
To count models, use the following complete finite rule.
For each of these pairs and each prime dividing $ab(a-b)$,
put $e_p=v_p(a)+2v_p(b)+v_p(a-b)$ and form
\[
 D=\operatorname{sgn}(a(a-b))\prod_p p^{e_p\bmod4},
 \qquad c=\prod_p p^{\lfloor e_p/4\rfloor}.
\]
Prime factors are obtained by division of the three integers
$|a|,b,|a-b|$, all at most $400$.  Count each signed product
$D$ once.  This rule gives the asserted three model counts
and maximum.  It also records every parameter above each
model and its exact point
$(ab/c^2,ab^2/c^3)$.
\end{proof}

\subsection{What an attained full two-descent bound proves}

For an elliptic curve $E/\Q$, write
\[
 \begin{aligned}
 d_E&=\dim_{\F_2}\operatorname{Sel}_2(E),&
 t_E&=\dim_{\F_2}E(\Q)[2],\\
 s_E&=\dim_{\F_2}\bigl(\Sha(E)[2]/2\Sha(E)[4]\bigr),&
 R_E&=d_E-t_E-s_E.
 \end{aligned}
\]
Thus $s_E$ is the rank of the Cassels pairing on the full
two-Selmer group.  This is the $s$ and upper-bound convention
of full two-descent in \citet[\texttt{ellrank}, technical
explanation]{ser-PARI217}.  The value of $R_E$ is an upper bound
for the rational rank, even when the two-primary part of
$\Sha(E)$ has not been proved finite.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-quartic-primary-structure}\ignorespaces
Suppose $E$ and $E'$ are linked by dual rational isogenies of
degree two and have proved common rank $r$.
If $R_E=r$, then
\[
 \Sha(E)[2^\infty]\simeq(\Z/2)^{s_E},\qquad
 \Sha(E')[2^\infty]\simeq
      (\Z/2)^{s_{E'}}\oplus(\Z/4)^{R_{E'}-r}.
\]
In particular, both groups are finite.  The assertion is
symmetric in the two curves.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[\texttt{ellrank}, technical
explanation]{ser-PARI217}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-138}\ignorespaces
The Kummer sequence gives
\[
 \dim\Sha(E)[2]=d_E-t_E-r=s_E+R_E-r.
\]
If $R_E=r$, then $2\Sha(E)[4]=0$.  A primary element of
order at least four would have a multiple of order four,
contradicting this equality.  The whole primary group is
therefore killed by two and equals its finite two-torsion
subgroup.  This argument also excludes a divisible primary
subgroup without assuming finiteness in advance.

Let $\alpha:E\to E'$ and $\beta:E'\to E$ be dual.  For
$x\in\Sha(E')[2^\infty]$, the element $\beta(x)$ is killed
by two.  Thus $2x\in\ker\beta$, and
$2\ker\beta=0$ because $\alpha\beta=[2]$.
Consequently $4x=0$.  A group of exponent at most four with
finite two-torsion is finite: multiplication by two maps it
to its finite two-torsion with finite kernel.
Write it as $(\Z/2)^u\oplus(\Z/4)^v$.
The quotient $\Sha(E')[2]/2\Sha(E')[4]$ has dimension $u$,
so $u=s_{E'}$, whereas Kummer gives
$u+v=s_{E'}+R_{E'}-r$.  This proves the formula.
\end{proof}

\subsection{The two-power Selmer corank in a rank interval}
The same finite descent controls the quotient of the primary
Tate--Shafarevich group by its divisible subgroup even when
one rational point is missing. Write $\delta$ for the
$\mathbb Z_2$-corank of $\Sha(E)[2^\infty]$.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-width-one}\ignorespaces
For an elliptic curve $E/\mathbb Q$ use $d_E,t_E,s_E,R_E$ as above,
and put $r=\operatorname{rank}E(\mathbb Q)$. There are nonnegative
integers $m_a$, zero for all sufficiently large $a$, such that
\[
 \Sha(E)[2^\infty]\simeq
 (\mathbb Q_2/\mathbb Z_2)^\delta\oplus
     \bigoplus_{a\ge1}(\mathbb Z/2^a\mathbb Z)^{2m_a},\qquad
 2m_1=s_E,\qquad \delta+2\sum_{a\ge2} m_a=R_E-r .
\]
In particular, if $R_E-1\le r\le R_E$, then
\[
 \operatorname{corank}_{\mathbb Z_2}\Sel_{2^\infty}(E)=R_E,
 \qquad
 \Sha(E)[2^\infty]\simeq(\mathbb Z/2)^{s_E}\oplus
       (\mathbb Q_2/\mathbb Z_2)^{R_E-r}.
\]
\end{proposition} \sourcecredit{The inputs are \citet[Section~1, Theorem~5 and Corollary~7]{ser-PoonenStoll1999}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-139}\ignorespaces
The two-Selmer group is finite, so the Kummer sequence gives
finite $\Sha(E)[2]$. The compact dual of $\Sha(E)[2^\infty]$
is therefore finitely generated over $\mathbb Z_2$ by compact
Nakayama. The structure theorem splits the primary group into its
divisible subgroup and a finite group. The Cassels--Tate pairing
is perfect and alternating on the finite quotient for an elliptic
curve \cite[Section~1, Theorem~5 and Corollary~7]{ser-PoonenStoll1999}.
In a finite abelian two-group with this pairing, take an element
of largest order $2^a$. Perfection gives a partner whose pairing
with it has order $2^a$. They span a nondegenerate summand
$(\mathbb Z/2^a)^2$ by alternation. Its orthogonal complement is
again perfect, and induction proves the asserted even
multiplicities. The quotient $\Sha(E)[2]/2\Sha(E)[4]$ receives
a one-dimensional contribution exactly from each summand of
order two and none from a divisible summand. Thus $2m_1=s_E$.
The full two-torsion has dimension $d_E-t_E-r$, giving the second
identity. If $R_E-r\le1$, every $m_a$ with $a\ge2$ vanishes.
Finally the full two-power Kummer sequence gives Selmer corank
$r+\delta$.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-quartic-gap-one}\ignorespaces
For each of the 130 intervals $[1,2]$ and the single interval $[2,3]$
in Table~\ref{tab-selmer-quartic-rank-intervals}, let $U$ be the
upper endpoint. The two-power Selmer corank of both isogenous curves
equals $U$. Their entire two-primary groups are
$(\mathbb Q_2/\mathbb Z_2)^{U-r_D}$, with one additional
$(\mathbb Z/2)^2$ on $G_D$ when $D=2105026662$. On these 131
pairs, finiteness of either primary group is equivalent to $r_D=U$.

For $D=982213352$, the interval is $[2,4]$. At $r_D=4$ both
primary groups vanish. At $r_D=3$ both are $\mathbb Q_2/\mathbb Z_2$.
At $r_D=2$ either both are $(\mathbb Q_2/\mathbb Z_2)^2$, or
each is a finite group $(\mathbb Z/2^a)^2$ with $a\ge2$.
In the finite case the two exponents $a$ differ by at most one.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-140}\ignorespaces
The same norm-square kernels and full Cassels pairing used in the
height census give $R_E=R_G=U$ in all 132 rows. In every case
$s_E=s_G=0$ except that $s_G=2$ for $D=2105026662$. Here
the two-Selmer dimensions are three and five and each curve
has rational two-torsion dimension one. For $D=2210700836$
both two-Selmer dimensions are four, and for $D=982213352$
both are five. The preceding proposition gives every assertion
for $U-r_D\le1$. When $U-r_D=2$, its last equality gives either
$\delta=2$ or exactly one finite pair of order at least four.
The isogeny and its dual compose to multiplication by two.
On the rationalized duals this is an isomorphism, so the two
divisible coranks agree. In the finite case each exponent is
at most twice the other group's exponent as an integer, which
gives the last assertion on their base-two logarithms.
\end{proof}

\phantomsection\label{sec-iiib-rank-inputs}
\paragraph{When does the upper endpoint give the rank?}
Suppose that the descent gives $R_E$ and that points give a lower
bound $L$. One extra input can settle the rank without producing
another point. We use here the finiteness theorem stated in OpenAI's
preprint of 19 December 2026 \cite[Theorem~1.1, p.~1]{IIIBSha}.
It concerns every abelian variety over a number field. For this
application it suffices that $\Sha(E/\Q)[2^\infty]$ be finite.

Indeed the origin is a rational divisor inducing the principal
polarization on $E$. Hence the characteristic class of the
polarization vanishes, and the pairing used in
Proposition~\ref{prop-selmer-width-one} is alternating even at two
\cite[Theorem~5 and Corollary~7, pp.~1120--1122]{ser-PoonenStoll1999}.
Finiteness puts $\delta=0$, so that
\[
 R_E-r=2\sum_{a\ge2}m_a,\qquad
 r\in\{R_E,R_E-2,R_E-4,\ldots\}\cap[L,R_E].
\]
In particular $R_E-L=1$ forces $r=R_E$ and
$\Sha(E)[2^\infty]\simeq(\Z/2)^{s_E}$. A gap of two or three
leaves $R_E$ and $R_E-2$ to distinguish. This calculation needs
neither an analytic rank nor the leading coefficient formula.
The upper bound here must be the one obtained after subtracting
the rank of the Cassels pairing. A looser bound on $r$ need
not have the same parity.

We keep the point and descent bounds visible in the tables.
The consequences of the preprint for the quartic curves appear
on p.~\pageref{sec-iiib-quartic-ranks}, and for the two families
parametrized by $j$ on p.~\pageref{sec-iiib-census-ranks}.
A basis for a primitive rank-$L$ summand still lacks $R_E-L$
vectors when the upper endpoint is attained.

\subsection{Finite rank and lattice certificates}

For each $D$, both full two-descents are performed.  The
first isogeny stages are the explicit local matrices of
Theorem~\ref{thm-selmer-quartic-matrix}.
The full two-descent uses the norm-square kernel in the
étale algebra
\[
 \Q[X]/(X(X^2-D))\simeq\Q\times\Q[\sqrt D],
\]
where the quadratic factor is interpreted as a split algebra
when $D$ is a square.  The Kummer representative of a point
away from two-torsion is $x-X$.
Only squareclasses unramified away from $2D$ need be retained.
The local conditions are the images of rational points at the
bad places and infinity.  For the isogeny and its descendants see
\citet[Sections~2--3]{ser-Cremona1997}. For the full descent
use \texttt{ellrankinit} and \texttt{ellrank} at effort zero
on each curve \citep{ser-PARI217}. In versions 2.17.2 and
2.17.3 the quadratic branch of \texttt{ellrank.c}
(\texttt{nf2selmer\_quad}) uses Hilbert symbols, conics
and ideal valuations. No cubic class group enters. Read
$R_E,s_E$ from the second and third entries. The first
entry may use parity and does not supply our point list.

Write the resulting exact upper bounds as $R_E,R_G$ and put
$U=\min(R_E,R_G)$.  A rational point list gives a lower bound
only after the following separate height calculation.
For $a=-D$, use $m_a,e_a$ from
Section~\ref{sec-selmer-quartic59}.  For each required point
$P$ and for $k=3,4,5,6$ as necessary, exact rational
doubling gives
\begin{equation}\label{eq-selmer-quartic-census-height}
 4^{-k}\{h(x(2^kP))-e_a\}
 <H(P)<
 4^{-k}\{h(x(2^kP))+e_a\}.
\end{equation}
Apply this also to $P_i+P_j$, and set
\[
 \langle P_i,P_j\rangle
 =\frac{H(P_i+P_j)-H(P_i)-H(P_j)}2.
\]
Positive lower bounds for all leading principal minors of
the enclosed Gram matrix prove independence.  The number
$L$ of independent points is thus an exact lower rank
bound.  No parity adjustment or numerical-height rank
estimate is used.  When $L=U$, the common rank is proved
and Lemma~\ref{lem-selmer-quartic-primary-structure} applies
to at least one member of the pair.  The fifty-nine analytic
rank-one pairs are instead handled by
Theorem~\ref{thm-selmer-main-quartic59}.

For $D=-4$ the upper bound is zero, the free basis is
empty and the height minimum $m_4=0$ is not used.
For positive rank let $V=(P_1,\ldots,P_r)$ have full rank, and let
$\Delta^+$ be a strict upper bound for its height Gram
determinant.  Every nontorsion point has height exceeding
the positive number $m_a$.  The Hermite bound in
\citet[Section~3, Lemma~3.1 and Theorem~3.1,
equations~(31), (36)--(37)]{ser-Siksek1995} gives
\begin{equation}\label{eq-selmer-quartic-census-index}
 I^2\le\frac{\gamma_r^r\Delta^+}{m_a^r},\qquad
 (\gamma_1^1,\ldots,\gamma_5^5)=(1,4/3,2,4,8),
\end{equation}
where $I$ is the free index of $V$.
Indeed, the regulator of a full lattice is the determinant
for $V$ divided by $I^2$, and Hermite's inequality bounds
the lattice minimum in terms of this regulator.  Rearranging
gives \eqref{eq-selmer-quartic-census-index}.
Choose an integer $B$ strictly larger than the square root
of its right-hand side.  Only primes $\ell<B$ can divide
the index.

At such a prime, saturation amounts to deciding whether a
nonzero combination of the current points modulo $\ell$,
with a representative of rational torsion modulo $\ell$
included, has a rational $\ell$-division point.
Good-reduction quotient characters first remove impossible
combinations.  Any survivors are tested by the rational
division equations.  Scale a relation so a nonzero coefficient is one modulo
$\ell$ and take its integer lift to be one. Replace that
basis vector by the division point, checking the addition
identity. This reduces the index by $\ell$.
This is the finite enlargement procedure of
\citet[Section~4]{ser-Siksek1995}; its exact saturation interface
is described in \citet[\texttt{ellsaturation}]{ser-PARI217}.
Checking every prime below $B$ proves that the resulting
list $W$ is a full basis modulo torsion.

The relation of the two lattices is also checked exactly.
If $P_j=\sum_iM_{ij}W_i+T_j$, all $M_{ij}$ are integers,
each $T_j$ is torsion, and $|\det M|$ is the input lattice's
index in the resulting full lattice.  The Gram matrix in
the full basis is $M^{-\mathsf T}\operatorname{Gram}(V)M^{-1}$.
In rank one a proposed marked coordinate $n$ is accepted
only after exact addition verifies $R_{a,b}-nW_1$ is torsion.
Thus the absolute marked index is $|n|$.  In rank at least
two a single point cannot generate the free group.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-quartic-height200}\ignorespaces
By the point and descent certificates for the $29\,789$ models in $\mathcal Q_{200}$, exact ranks, full rational bases on $E_D$, and both complete two-primary Tate--Shafarevich groups are determined for $29\,657$ models.
The exact ranks and the remaining rank intervals are
\[\begin{array}{c|rrrrrr|rrr}
r&0&1&2&3&4&5&[1,2]&[2,3]&[2,4]\\\hline
\#&1&10\,173&14\,321&4\,604&541&17&130&1&1\\\end{array}\]
The complete ordered primary groups have the distribution in Table~\ref{tab-selmer-quartic-primary-census}.
Among the $48\,925$ marked parameters, $16\,430$ generate the free quotient, $32\,340$ do not, and $155$ decisions retain a rank interval.
There are $16\,441$ parameters of proved rank one; their marked indices are one except for the twelve index-two values listed in the proof.
The parameter $\lambda=1/2$ has zero free quotient. The individual strict descent intervals are listed in Table~\ref{tab-selmer-quartic-rank-intervals}.
\end{theorem}
\begin{table}[ht]\centering
\caption{Complete two-primary groups on the $29\,657$ models of Theorem~\ref{thm-selmer-quartic-height200}.}\label{tab-selmer-quartic-primary-census}
\begin{tabular}{ccr}\toprule $\Sha(E_D)[2^\infty]$&$\Sha(G_D)[2^\infty]$&models\\\midrule
$0$&$0$&24\,223\\
$0$&$(\Z/2)^{2}$&2\,795\\
$0$&$(\Z/2)^{4}$&2\\
$(\Z/2)^{2}$&$0$&755\\
$(\Z/2)^{2}$&$(\Z/2)^{2}$&1\,626\\
$(\Z/2)^{2}$&$(\Z/2)^{4}$&13\\
$(\Z/2)^{2}$&$(\Z/4)^{2}$&139\\
$(\Z/2)^{4}$&$(\Z/2)^{2}$&8\\
$(\Z/2)^{4}$&$(\Z/2)^{4}$&4\\
$(\Z/2)^{4}$&$(\Z/4)^{2}$&4\\
$(\Z/4)^{2}$&$(\Z/2)^{2}$&26\\
$(\Z/4)^{2}$&$(\Z/2)^{4}$&3\\
$(\Z/4)^{2}$&$(\Z/4)^{2}$&56\\
$(\Z/4)^{2}$&$(\Z/8)^{2}$&2\\
$(\Z/8)^{2}$&$(\Z/8)^{2}$&1\\
\bottomrule\end{tabular}\end{table}
\begin{longtable}{rrr}
\caption{Quartic models with distinct descent and point bounds. For the ranks with the December inputs see p.~\pageref{sec-iiib-quartic-ranks}.}\label{tab-selmer-quartic-rank-intervals}\\
\toprule $D$&lower bound&upper bound\\\midrule\endfirsthead
\toprule $D$&lower bound&upper bound\\\midrule\endhead
5594486&1&2\\
10738306&1&2\\
18104855&1&2\\
18971450&1&2\\
18995861&1&2\\
23353710&1&2\\
44008842&1&2\\
44069786&1&2\\
49197416&1&2\\
62783316&1&2\\
72714086&1&2\\
76067156&1&2\\
76867442&1&2\\
-83954494&1&2\\
86780606&1&2\\
100964645&1&2\\
104419146&1&2\\
111317196&1&2\\
112726290&1&2\\
128538026&1&2\\
142106292&1&2\\
-146215848&1&2\\
147768902&1&2\\
157644846&1&2\\
167666676&1&2\\
175366770&1&2\\
193126226&1&2\\
-199711114&1&2\\
205451202&1&2\\
-206328778&1&2\\
209644742&1&2\\
-214584550&1&2\\
-232378668&1&2\\
240770550&1&2\\
246123062&1&2\\
252261722&1&2\\
265137450&1&2\\
266668442&1&2\\
-269757258&1&2\\
287615750&1&2\\
309888890&1&2\\
310102050&1&2\\
313273236&1&2\\
318562310&1&2\\
318977510&1&2\\
319862162&1&2\\
340160610&1&2\\
344684226&1&2\\
-345012010&1&2\\
345264602&1&2\\
360528926&1&2\\
370201082&1&2\\
379848180&1&2\\
386476950&1&2\\
-391970698&1&2\\
398354042&1&2\\
402611550&1&2\\
442959732&1&2\\
443128146&1&2\\
464943890&1&2\\
470426216&1&2\\
536157750&1&2\\
538094750&1&2\\
541994826&1&2\\
565578956&1&2\\
570482730&1&2\\
578696750&1&2\\
598434780&1&2\\
610381050&1&2\\
641853902&1&2\\
646180340&1&2\\
652702022&1&2\\
694025162&1&2\\
702981116&1&2\\
730214390&1&2\\
754032780&1&2\\
757150652&1&2\\
757588466&1&2\\
765218382&1&2\\
768439302&1&2\\
775593090&1&2\\
777621492&1&2\\
869717162&1&2\\
883101500&1&2\\
921093272&1&2\\
948658406&1&2\\
970620510&1&2\\
971449670&1&2\\
982213352&2&4\\
983310362&1&2\\
1033518932&1&2\\
1088730782&1&2\\
1137034530&1&2\\
1148494842&1&2\\
1211128460&1&2\\
1244947770&1&2\\
1257736296&1&2\\
1259742566&1&2\\
1287086970&1&2\\
1301185010&1&2\\
1303465112&1&2\\
1338724170&1&2\\
1347526542&1&2\\
1358217990&1&2\\
1401665586&1&2\\
1408969182&1&2\\
1429513532&1&2\\
1453153332&1&2\\
1473321666&1&2\\
1549629800&1&2\\
1649385720&1&2\\
1673383470&1&2\\
1724700066&1&2\\
1727277326&1&2\\
1781982830&1&2\\
1786290450&1&2\\
1854781890&1&2\\
1900992530&1&2\\
1956476030&1&2\\
1994702370&1&2\\
2105026662&1&2\\
2161937022&1&2\\
2181053066&1&2\\
2210700836&2&3\\
2264337470&1&2\\
2318550842&1&2\\
2416136630&1&2\\
2420492322&1&2\\
2591885450&1&2\\
2612000936&1&2\\
2745924870&1&2\\
2768347506&1&2\\
\bottomrule\end{longtable}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-quartic-height200}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-141}\ignorespaces
Use Lemma~\ref{lem-selmer-quartic-census-enumeration}
and the abscissae in the \texttt{QP} rows of the TeX source,
with positive ordinates. Each row gives $D$ and then one
abscissa per vector. For a strict interval the vectors span
the saturated subgroup of the lower rank (see also
p.~\pageref{sec-iiib-quartic-ranks}). Compare
\cite[pp.~193--201]{murm-Selmer}.

For the positive ranks attained by descent one can check
the proposed basis directly. Use three doublings in
\eqref{eq-selmer-quartic-census-height}, increasing to four
if a leading minor is undecided. Apply
\eqref{eq-selmer-quartic-census-index} to that list.
Here and in the integer sample below, good primes
$7\le q\le59$ with $q\equiv3\bmod4$ give orders $q+1$
by cancellation under $x\mapsto-x$ in the quadratic
character sum. Their gcd is four for each such model.
Thus rational torsion has order dividing four. It consists
of the rational two-torsion alone. Indeed a half of $(0,0)$
would have $x^2=-D$ and $y^2=2x^3$, hence $x=2t^2$ and
$D=-4t^4$, leaving only the rank-zero exception.

For each prime $\ell$ below the resulting strict bound the
following rows have full column rank modulo $\ell$. At
$\ell=2$ include a basis of rational two-torsion.
At each good prime $5\le q\le131$ use the square characters
of $x-t$ for the roots $t$ of $x^3-Dx$ modulo $q$, taking
the value of $3t^2-D$ at $(t,0)$ and $1$ at infinity
before applying the character. These are the Kummer maps
after translating $(t,0)$ to the origin of the abscissae.
For odd $\ell$ take good $7\le q\le1087$ with
$q\equiv3\bmod4$ and $\ell\mid q+1$. Multiply by
$(q+1)/\ell$ and take coordinates in the image. This
image has order at most $\ell$ by the elementary divisors
of a group of order $q+1$. Thus the odd tests kill rational
torsion. Full column rank rules
out divisibility of a primitive combination modulo torsion.
The same tests work for the integer sample below.  Applying
Lemma~\ref{lem-selmer-quartic-primary-structure} whenever
one descent bound is attained gives the elementary-two and
exponent-four entries.  The fifty-nine remaining complete
rows follow from Theorem~\ref{thm-selmer-main-quartic59},
including the exponent-eight groups.  Counting the exact
invariant factors gives
Table~\ref{tab-selmer-quartic-primary-census}.

For every parameter with proved rank one, the exact
coordinate calculation in its full basis gives marked
index one or two.  The index-two parameters are
\[
 -80,\ -3,\ 4,\ 81,\quad
 -\frac{32}{49},\ -\frac{15}{49},\ \frac1{49},\
 \frac4{49},\ \frac{45}{49},\ \frac{48}{49},\
 \frac{64}{49},\ \frac{81}{49}.
\]
The torsion specialization $\lambda=1/2$ has zero free
quotient.  The explicit lower bounds two in the two wider
rank intervals suffice to settle their marked-generation
decisions as negative.  The remaining intervals are kept
as intervals in the statement and tables.
\end{proof}

\paragraph{The model $D=-39$.}
The parameters $3/16$ and $13/16$ give the marks $(3,12)$ and
$(13,52)$ on $E_{-39}:y^2=x^3+39x$. Here the full free basis is
$(3,12),(27,144)$, both two-Selmer groups have dimension three,
and both complete two-primary Tate--Shafarevich groups vanish
by Theorem~\ref{thm-selmer-quartic-height200}.
At the good ordinary primes $p<30000$, vanishing is the result of
Coates--Liang--Sujatha \cite[Theorem~1.3, p.~2]{ser-CoatesLiangSujatha2010},
except for the theorem's possible exception $17$. The paragraph immediately
following their theorem credits C.~Wuthrich with a height calculation
confirming vanishing also at $17$. Banwait supplies a further modular-symbol
verification \cite[Proposition~7.4 and Corollary~7.5, p.~35]{ser-Banwait2026};
he credits Claude Fable~5 for mathematical collaboration
and Opus~5 teams managed by Fable~5 or~5.1 for code
\cite[p.~7]{ser-Banwait2026}.
Chang and Xiao's external AI-produced work gives vanishing at every
$p<30000$ \cite[Theorems~A and B, pp.~3--4]{ser-ChangXiao2026}.
Their Theorem~A treats the $1632$ good supersingular primes.
Theorem~B also uses the ordinary results just cited and
separate descents at $2,3,13$. Their disclosure credits unnamed
AI systems under the authors' direction with the computations and initial
written proofs \cite[p.~21]{ser-ChangXiao2026}.
This comparison also gives
\[
 \Sha(G_{-39}/\mathbb Q)[p^\infty]=0\qquad(p<30000),
 \qquad G_{-39}:y^2=x^3-156x.
\]
Indeed the isogeny and its dual compose to multiplication by two,
an automorphism on every odd-primary subgroup, and the partner
at two is covered by our descent.
On the partner an explicit full free basis is $(-12,12),(-3,21)$.
For both pairs the quartic height minimum and regulator give a
strict lattice-index bound of two. Applying the analytic sum in
Proposition~\ref{prop-selmer-quartic132-leading} at $N=48672$
gives analytic rank two and
$|Q_2-1|<4\cdot10^{-18}$ on each curve, with the ordinate signs
above. This is an additional row for the absolute-invariant
quartic computation, outside Table~\ref{tab-selmer-quartic132}.
The two full regulators are therefore known separately.
Using \cite[Theorem~1.1]{IIIBStrongQ} as on
p.~\pageref{sec:iiib-leading-q}, the intervals each contain
just the integer one, hence both full Tate--Shafarevich
groups vanish. The preceding prime-by-prime conclusions
do not need this additional input.

\subsection{A selected set of positive-root integer parameters}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-quartic-selected192}\ignorespaces
Let $2\le\lambda\le2000$ be an integer satisfying
$\lambda\equiv2,3\pmod4$.  Suppose $D=\lambda(\lambda-1)$
is fourth-power-free and that
\[
 \#\{p\text{ odd prime}:p\equiv3\pmod4,\ v_p(D)=2\}
 \quad\text{is odd}.
\]
There are exactly $192$ such parameters.  All corresponding
curves have root number $+1$ and proved full rational
Mordell--Weil bases.  Their ranks are two except for
\[
 \lambda=387,495,586,738,775,1306,1602,1639,1954,
\]
where the ranks are four.  The two full primary groups
are elementary abelian, with dimensions zero except for
\[
\begin{array}{c|cc}
 \lambda&\dim\Sha(E_D)[2^\infty]&\dim\Sha(G_D)[2^\infty]\\\hline
 711&2&0\\802&2&0\\1058&2&2\\1099&2&2\\
 1206&2&2\\1234&2&0\\1611&0&2\\1747&2&2\\1963&2&0.
\end{array}
\]
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-142}\ignorespaces
The enumeration divides the integers $\lambda$ and
$\lambda-1$ by their prime factors and tests the three
displayed conditions.  It gives exactly $192$ rows.
Both full two-descents and the local root-number products
are then evaluated as above.  Positive height Gram matrices
give $183$ lower bounds two and nine lower bounds four,
matching the smaller exact descent bound in every row.
The strict index bounds from
\eqref{eq-selmer-quartic-census-index} are at most $18$;
saturation at every smaller prime proves the full bases.
Use the positive ordinates above the abscissae in the
\texttt{QI} rows of the TeX source. They give a full basis
in each case. The input subgroup has index one except at
$\lambda=1791$, where its first vector is twice
$(-1790,1790)$, up to sign, and its second vector is
unchanged up to sign.
Finally Lemma~\ref{lem-selmer-quartic-primary-structure}
determines both entire primary groups.  In this sample
the exponent-four part is zero on both sides, giving
exactly the dimensions displayed.  This argument uses
no analytic rank or BSD assumption.
\end{proof}
\section{Torsion specializations of the two marked j-sections}
\label{sec-selmer-marked-j-torsion}

Before counting ranks, we determine exactly when the marked sections
specialize to torsion.  The two parameters called $j$ below have the
distinct geometric meanings specified in
Proposition~\ref{prop-selmer-four-surfaces}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-marked-j-torsion}\ignorespaces
For $j\in\Q\setminus\{0,1728\}$, the point
\[
 U_j=(j(j-1728),j(j-1728)^2)
 \quad\text{on}\quad y^2=x^3-1728j^2(j-1728)^3
\]
is torsion exactly at $j=6912,-13824$, with respective orders
three and six. For
\[
 k=\frac{27j}{4(1728-j)},\qquad
 V_j=(0,k^2)\quad\text{on}\quad y^2=x^3+k^3x+k^4,
\]
the only torsion specialization is $j=55296/5$, where the order
is four.
\end{proposition} \sourcecredit{The inputs are \citet[Theorems (7\textquotesingle)--(8), p.~35;
Chapter III, Corollary (5.2), p.~156]{ser-Mazur1977}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-143}\ignorespaces
For $U_j$, Lemma~\ref{lem-selmer-CM-rational-torsion-bound}
restricts the order to a divisor of six, and the nonzero ordinate
excludes orders one and two. The three-division polynomial is
$3x(x^3+4b)$ on $y^2=x^3+b$; at $U_j$ it becomes
$3j^3(j-1728)^4(j-6912)$. This gives precisely the order-three
specialization.

If a Mordell curve has an order-six rational point, rational
two-torsion writes its coefficient as $b=-c^3$.
Rational three-torsion either has $x=0$ or satisfies $x^3=4c^3$.
The latter is impossible over $\Q$, so $b$ is also a square.
It is consequently a positive rational sixth power.
After scaling to $y^2=x^3+1$, the order-six points are $(2,\pm3)$:
adding $(-1,0)$ to $(0,\pm1)$ gives these points, and the torsion
bound proves exhaustion. Thus $b/x(U_j)^3=1/8$.
Since this ratio is $-1728/j$, one obtains $j=-13824$.
Exact addition verifies the order six at this parameter.

For $V_j$, use the rational torsion order list of
\citet[Theorems (7\textquotesingle)--(8), p.~35;
Chapter III, Corollary (5.2), p.~156]{ser-Mazur1977}.
The possible orders are $1,\ldots,10,12$.
Let $f_n=\psi_n(0,k^2)$ be the division polynomials evaluated
at this point. Their initial values and addition recurrences are
\[
 f_0=0,\quad f_1=1,\quad f_2=2k^2,\quad
 f_3=-k^6,\quad f_4=-4k^{10}(k+8),
\]
\begin{align*}
 f_{2m+1}&=f_{m+2}f_m^3-f_{m-1}f_{m+1}^3,\\
 f_{2m}&=\frac{f_m}{2k^2}
       (f_{m+2}f_{m-1}^2-f_{m-2}f_{m+1}^2).
\end{align*}
These are the numerator identities for multiplication, obtained
from the chord-and-tangent addition law; for $k\ne0$,
$nV_j=O$ is equivalent to $f_n=0$.
To check every possible order, define
\begin{align*}
 R_5&=k^2-32k-256,\\
 R_6&=3k^2+96k+512,\\
 R_7&=k^4-160k^3-3328k^2-24576k-65536,\\
 R_8&=k^4+80k^3-8192k-32768,\\
 R_9&=k^6-480k^5-19200k^4-417792k^3\\
    &\hspace{8mm}-4718592k^2-25165824k-50331648,\\
 R_{10}&=5k^6+1152k^5+35584k^4+450560k^3\\
    &\hspace{8mm}+2949120k^2+10485760k+16777216,\\
 R_{12}&=k^8+352k^7-28160k^6-917504k^5-15073280k^4\\
    &\hspace{8mm}-178257920k^3-1342177280k^2\\
    &\hspace{8mm}-5368709120k-8589934592.
\end{align*}
Direct substitution in the recurrences gives
\[
\begin{array}{c|r|l}
 n&v_k(f_n)&f_n/k^{v_k(f_n)}\\\hline
 5&16&R_5\\6&24&2R_6\\7&32&-R_7\\8&42&-8(k+8)R_8\\
 9&54&R_9\\10&66&2R_5R_{10}\\12&96&-4(k+8)R_6R_{12}.
\end{array}
\]
Each $R_n$ has no rational root. The following finite table proves
this: the second column is a prime not dividing its leading
coefficient, and the last column is its set of values on the residue
field, none of which contains zero.
\[
\begin{array}{c|c|l}
 n&q&\{R_n(t)\bmod q:t\in\F_q\}\\\hline
 5&3&\{1,2\}\\
 6&5&\{1,2,4\}\\
 7&7&\{1,5,6\}\\
 8&3&\{1,2\}\\
 9&23&\{1,3,5,6,7,8,11,13,14,15,17,18,22\}\\
 10&3&\{1\}\\
 12&5&\{1,2,3\}.
\end{array}
\]
If a rational root had denominator divisible by the indicated
prime, clearing denominators would contradict that the leading
coefficient is a unit. Otherwise it would reduce to a root in
the displayed finite field. Thus the table excludes both cases.

The only remaining zero among all possible torsion orders is
$k=-8$. Duplication gives
\[
 2V_j=(k^2/4,-k^2(k+8)/8).
\]
At $k=-8$ this is $(16,0)$, so the order is exactly four.
Solving for $j$ gives $55296/5$.
Notice that the separate checks for orders six, nine and twelve
are necessary: a nonzero $f_3$ alone excludes only order three.
For example, $(2,3)$ on $y^2=x^3+1$ has order six and
$\psi_3(2,3)=72$.
\end{proof}
\section{Exact ranks and full lattices in the marked j-family}
\label{sec-selmer-s6-census}

The nonisotrivial family
\[
 \kappa=\frac{27j}{4(1728-j)},\qquad
 E_j:y^2=x^3+\kappa^3x+\kappa^4,\qquad P_j=(0,\kappa^2)
\]
has invariant $j$. Thus different parameters in this family give
different geometric isomorphism classes, although all twists of a fixed
parameter have the same invariant. We consider the $12\,174$ reduced
fractions $j=a/b\ne0$ with $b>0$ and $\max(|a|,b)\le100$.
In this range $j\ne1728$ automatically. The exact finite results below
are applications of two-descent and lattice saturation. The general
methods are classical; their combination with explicit point and
finite-field witnesses makes each assertion a finite check.

\subsection{A rational height certificate}

We use $H(Q)=\lim_{n\to\infty}4^{-n}h_x(2^nQ)$, with $h_x(O)=0$.
The following elementary bound makes the point-independence tests
independent of numerical height routines.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-universal-height}\ignorespaces
For a nonsingular integral model $E:y^2=x^3+Ax+B$, put
\[
 M=\max\{1,2|A|,8|B|,A^2,4,4|A|,4|B|\},\qquad
 C=\frac{\log(40320M^7)}3.
\]
Then $|H(Q)-h_x(Q)|\le C$ for every $Q\in E(\Q)$.
Consequently exact rational duplication gives
\begin{equation}\label{eq-selmer-universal-height-interval}
 H(Q)\in4^{-k}[h_x(2^kQ)-C,h_x(2^kQ)+C].
\end{equation}
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-144}\ignorespaces
The homogeneous duplication map on abscissae is $(F:G)$, where
\[
 F=X^4-2AX^2Z^2-8BXZ^3+A^2Z^4,\qquad
 G=4X^3Z+4AXZ^3+4BZ^4.
\]
The forms have no common projective zero: at infinity $F\ne0$;
on $Z=1$, a common zero would satisfy
$f(x)=f'(x)=0$ for $f=x^3+Ax+B$, since
$F(x,1)=(3x^2+A)^2-8xf(x)$.
The map $(U,V)\mapsto UF+VG$ from pairs of binary cubics
to binary septics is therefore represented by an invertible integral
$8\times8$ Sylvester matrix $S$. Its entries have absolute value
at most $M$. With $R=\det S\ne0$, the adjugate gives identities
\[
 RX^7=UF+VG,\qquad RZ^7=U'F+V'G,
\]
where all coefficients of the four cubics have absolute value
at most $7!M^7$.
For primitive integers $(X,Z)$, put $T=\max(|X|,|Z|)$ and
$d=\gcd(F(X,Z),G(X,Z))>0$. The identities imply $d\mid R$
and
\[
 \max(|F(X,Z)|,|G(X,Z)|)
       \ge\frac{|R|T^4}{8\cdot7!M^7}.
\]
After division by $d$, this gives
$h_x(2Q)\ge4h_x(Q)-\log(40320M^7)$.
The coefficient bound also gives
$h_x(2Q)\le4h_x(Q)+\log(5M)$.
Telescoping the inequalities for $2^nQ$ and using
$\sum_{n\ge0}4^{-n-1}=1/3$ proves the assertion, including
torsion points and points whose double is infinity.
\end{proof}

For proposed points $Q_1,\ldots,Q_r$, apply
\eqref{eq-selmer-universal-height-interval} to each point and
each sum $Q_i+Q_j$. It encloses every entry of
\[
 G_{ij}=\frac{H(Q_i+Q_j)-H(Q_i)-H(Q_j)}2,
 \qquad G_{ii}=H(Q_i).
\]
The canonical pairing is positive semidefinite, so a strictly
positive enclosure for its determinant proves independence.
There is no appeal here to a parity-adjusted numerical lower rank.

\subsection{A positive minimum and a finite index bound}

All models under consideration have negative discriminant.
Use a minimal integral equation, with invariants $b_2,b_4,b_6,b_8$,
and let $c$ be the least common multiple of its finite component
group orders. Put
\[
 F_0(x)=4x^3+b_2x^2+2b_4x+b_6.
\]
Choose integers $R>\alpha>0$ with $F_0(-R)<0$ and translate
by $X=x+2R$. Let
$G_0(X)=X^4-b'_4X^2-2b'_6X-b'_8$ be the duplication numerator
of the translated equation, whose corresponding cubic is
$F_{\rm tr}(X)=4X^3+b'_2X^2+2b'_4X+b'_6$. The required real certificate is
\begin{equation}\label{eq-selmer-s6-real-certificate}
 \alpha^3G_0(X)-X^4>0\qquad(X\ge R).
\end{equation}
It is checked by positivity at $R$ and equality of the variations
of an exact Sturm sequence at $R$ and at positive infinity.
Form the sequence from the polynomial and its derivative by
taking the negative remainder at each step. Clearing denominators
by positive factors preserves every sign.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-s6-height-minimum}\ignorespaces
If \eqref{eq-selmer-s6-real-certificate} holds, then every
nontorsion $Q\in E_j(\Q)$ satisfies
\[
 H(Q)>m_E:=c^{-2}\log(R/\alpha)>0. \] \end{lemma} \sourcecredit{The inputs are \citet[\S2, equations (2)--(4), Lemmas~1--3]{ser-CremonaSiksek2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-145}\ignorespaces
The real cubic has a unique root, larger than $-R$; hence
every finite real point on the translated equation has $X>R$.
In the local-height normalization of
\citet[\S2, equations (2)--(4), Lemmas~1--3]{ser-CremonaSiksek2006},
the duplication correction is
$\Phi_\infty=\max(|F_{\rm tr}|,|G_0|)/X^4>\alpha^{-3}$.
Its geometric weights sum to $1/3$, giving
$\lambda_\infty>\log(R/\alpha)$.
Multiplication by $c$ places a rational point in every finite
identity component, whose local heights are nonnegative.
The real group is connected. Thus
$c^2H(Q)=H(cQ)>\log(R/\alpha)$, as required.
\end{proof}

If independent points $Q_1,\ldots,Q_r$ generate a subgroup
of full rank with Gram determinant $D_Q$, the Hermite bound
in \citet[\S3, Lemmas~3.1--3.2 and Theorem~3.1]{ser-Siksek1995}
gives a strict upper bound for their free index $n$:
\begin{equation}\label{eq-selmer-s6-index-bound}
 n^2<\frac{\gamma_r^rD_Q}{m_E^r},\qquad
 (\gamma_1,\gamma_2^2,\gamma_3^3,\gamma_4^4,\gamma_5^5)
       =(1,4/3,2,4,8).
\end{equation}
Indeed the determinant of the full lattice is $D_Q/n^2$,
and its shortest squared length exceeds $m_E$.
Choose an integer $K$ with
$K^2m_E^r>\gamma_r^rD_Q$, using the outward enclosure for $D_Q$.
Only primes $\ell<K$ can then divide the free index.

\begin{lemma}[A bound using the simultaneous smooth-reduction subgroup]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-component-index}\ignorespaces
Let $T=\prod_q c_q$ be the product of the finite Tamagawa numbers,
and put $m_0=\log(R/\alpha)$. In the notation of
\eqref{eq-selmer-s6-index-bound} the same free index also satisfies
\[
 n^2 < \gamma_r^r T^2 D_Q/m_0^r .
\]
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[\S3, Lemmas~3.1--3.2 and Theorem~3.1]{ser-Siksek1995}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-146}\ignorespaces
In $M=E_j(\Q)/E_j(\Q)_{\rm tors}$ let $M_0$ be the image of the
rational points reducing to the identity component at every finite
prime. The map to the product of the component groups gives
$[M:M_0]\le T$. Every nonzero class in $M_0$ has a representative
with all finite local heights nonnegative. The real part in the
proof of Lemma~\ref{lem-selmer-s6-height-minimum} exceeds $m_0$.
Hence the shortest squared length of $M_0$ exceeds $m_0$.
Its Gram determinant is $[M:M_0]^2D_Q/n^2$. The rank-$r$ Hermite
inequality applied to this lattice gives the assertion. For each
fiber we may take the smaller of this bound and
\eqref{eq-selmer-s6-index-bound}.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-lattice-shape}\ignorespaces
For a rank-two lattice, take a Gauss-reduced basis $P,Q$ and put
$R_E=H(P)H(Q)-H(P,Q)^2$. Its shape is represented by
\[
 \tau=\frac{H(P,Q)+i\sqrt{R_E}}{H(P)}.
\]
Gauss reduction gives $|\operatorname{Re}\tau|\le1/2$ and
$|\tau|\ge1$. The height minimum gives the additional bound
$\operatorname{Im}\tau<\sqrt{R_E}/m_E$.
Indeed the first two inequalities are exactly
$2|H(P,Q)|\le H(P)\le H(Q)$, and the last follows from
$H(P)>m_E$. This bounds the shape of each certified lattice;
it makes no assertion about the distribution of shapes in a family.
\end{remark}

\subsection{Exact reduction certificates}

Here is the complete finite test used to exclude each such prime.
At a prime $q$ of good reduction, write $N_q=\#E(\F_q)$.
Both reduction followed by projection to $E(\F_q)/\ell E(\F_q)$,
and reduction followed by multiplication by $N_q/\ell$ when
$\ell\mid N_q$, are homomorphisms killing $\ell E(\Q)$.
The latter map takes values in $E(\F_q)[\ell]$.
If its nonzero images lie in a cyclic subgroup generated by $B$,
enumeration of $0,B,\ldots,(\ell-1)B$ supplies their coordinates
over $\F_\ell$. No condition $v_\ell(N_q)=1$ is necessary.
If the required images do not give enough rows, use further primes.

When rational two-torsion is present, enumerate all points of
$E(\F_q)$ and all their doubles. Starting with the zero coset,
choose an element outside the cosets already enumerated and add
its translate to those cosets; assign one new binary coordinate.
Continue until every point is assigned. This gives explicit,
exhaustive coordinates on $E(\F_q)/2E(\F_q)$.
Include a full generator of the rational torsion group as an
additional column. Stack the resulting matrices from different
good primes. In all other cases the torsion of order prime to
$\ell$ can be absorbed into $\ell E(\Q)$.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-s6-finite-saturation}\ignorespaces
Suppose the proposed free points and a basis of
$E(\Q)_{\rm tors}/\ell E(\Q)_{\rm tors}$ have linearly
independent columns in the stacked finite matrices. Then
$\ell$ does not divide the free index of the proposed lattice. \end{lemma} \sourcecredit{The inputs are \citet[Section~4.1, pp.~17--18 of the author manuscript]{ser-Siksek1995}.} %
This is Siksek's finite-quotient saturation criterion
\cite[Section~4.1, pp.~17--18 of the author manuscript]{ser-Siksek1995},
written as a full-column-rank test. The torsion columns are part of that
criterion; discarding them can give an incorrect free-index conclusion.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-147}\ignorespaces
If the free index were divisible by $\ell$, a nonzero combination
of the free columns, with coefficients reduced modulo $\ell$,
would be $\ell R+T$ for some rational point $R$ and rational
torsion point $T$. Remove the part of $T$ divisible by $\ell$
and express the remaining class in the additional torsion columns.
Every finite homomorphism kills the resulting relation, contrary
to full column rank. This proves the assertion.
\end{proof}

Every order used in a finite witness is independently checked
from the equation. For a short equation this is the integer sum
\[
 N_q=1+q+\sum_{x\in\F_q}
                 \left(\frac{x^3+Ax+B}{q}\right).
\]
Group additions, reductions of rational coordinates, projections,
discrete logarithms in the explicitly enumerated order-$\ell$
subgroup, and matrix elimination are all exact.
For rank one, an approximate height quotient is used only to
propose an integer $n$; the equality $P_j=nQ+T$ is then
verified by rational group addition and exact torsion tests.
The two familiar index-two examples are
\[
\begin{array}{c|rr|c|c}
 j&A&B&P&Q\\\hline
 -18/25&-12&784&(0,28)&(18,80)\\
 -98/33&-588&132496&(0,364)&(98,1008).
\end{array}
\]
The tangent slopes at $Q$ are $6$ and $14$, respectively,
and give $P=2Q$ directly. A false ordinate and, where a
two-saturation matrix is needed, a doubled first basis column
provide failed controls for the finite tests.

\subsection{Enumeration and certified descents}

The complete enumeration visits $b=1,\ldots,100$ and
$a=-100,\ldots,100$, keeping precisely $a\ne0$ and
$\gcd(a,b)=1$. For each parameter the equation and marked point
are transported by an exact rational minimal-model change.
If this equation is not short, completing the square and cube gives
the integral short equation
\[
 Y^2=X^3-432c_4X-3456c_6,
 \quad X=144x+12b_2,\quad
 Y=1728y+864(a_1x+a_3).
\]
Substitution verifies both the equation and the marked point.
For every irreducible cubic two-division algebra, the class-group
and unit initialization actually used in the descent is certified
before the descent. Reducible cases use the exact rational or
quadratic norm branch. The resulting Selmer and Cassels-pairing
upper bounds use the algorithms documented under
\texttt{ellrankinit}, \texttt{bnfcertify}, and \texttt{ellrank}
in \citet{ser-PARIGroup2026}. The certified upper bound, together
with the exact point equations and positive height determinant,
gives the reported interval. The lower output of a descent routine
is not used as a proof of independent points.

For the outer height box it is enough to certify the part of the
class and unit groups used by two-descent. Here is an alternative to
expanding a fundamental unit of very large regulator. Write $K$ for
the cubic field. Suppose a certified class-group presentation gives
a surjection onto $\mathrm{Cl}(K)$ from a group of order $h_0$.
For example, use the class-generating bound in
\citet[\texttt{bnfcertify}, flag $1$]{ser-PARIGroup2026} on a reduced
defining polynomial, checking the two polynomials define the same
field by substituting one primitive element for the other.

In the presentation used by the descent let the proposed ideal
generators be $I_i$ with proposed orders $n_i$. Check the principal
relations $I_i^{n_i}=(\alpha_i)$ by exact ideal factorization.
For an odd $n_i$ this check ensures that the class of $I_i$
has trivial two-primary component, even if it occurs in the
coordinates of a bad prime below. It needs no character test.
Check also that the proposed
$r_1+r_2-1$ independent units and $-1$ have zero principal
valuations. Test their squareclasses together with the $\alpha_i$
for even $n_i$ by quadratic characters at prime ideals of odd
residue characteristic, avoiding the factors used in the tests.
A full-column-rank matrix, restricted to the unit columns, proves
that the proposed units span $\mathcal O_K^\times/
\mathcal O_K^{\times2}$ by Dirichlet's unit theorem
\citep[Theorem~5.1, p.~85]{ser-MilneANT2020}. The only roots of
unity in a cubic field are $\pm1$. Full column
rank on all columns proves that the order-two classes of the
$I_i^{n_i/2}$ are independent. Indeed any principal product
would, after squaring, make the corresponding product of the
$\alpha_i$ a square times a unit. A homomorphism from a finite
abelian two-group with a nontrivial kernel has an order-two element
in its kernel. Apply this to the homomorphism from the product
of cyclic groups of orders $2^{v_2(n_i)}$ that sends the $i$th
generator to the class of $I_i^{n_i/2^{v_2(n_i)}}$. These
relations and characters therefore certify an embedded group of order $2^{\sum_i v_2(n_i)}$ in the class group.
If this equals $2^{v_2(h_0)}$, surjectivity of the certified
presentation proves that the embedded group is the full
two-primary group. To see why this suffices, for the finite set $S$ of bad prime ideals
write $K(S,2)$ for the squareclasses of even valuation outside $S$.
The valuation and ideal maps give
\[
 0\longrightarrow \mathcal O_{K,S}^{\times}/
                 \mathcal O_{K,S}^{\times2}
 \longrightarrow K(S,2)\longrightarrow
                 \mathrm{Cl}(\mathcal O_{K,S})[2]
 \longrightarrow0 .
\]
Localization quotients the class group by the classes of primes of
$S$. Write $N$ for the conductor of $E_j$. For each prime ideal
$\mathfrak p$ above $2N$ one can check
its class-coordinate vector $(e_i)$ by factoring both sides of
$\mathfrak p=(z)\prod_i I_i^{e_i}$, with $z$ supplied in
factored form. Write each $n_i=2^{a_i}m_i$ with $m_i$ odd.
For $a_i>0$ the coordinate on the verified generator $[I_i^{m_i}]$ is
$e_i m_i^{-1}\bmod 2^{a_i}$. Indeed, raising the class of
$\mathfrak p$ to a common odd multiple of the $m_i$ gives
this equality after division by that multiple in the two-group.
The valuation lattice of $S$-units is the kernel of the full class
map from $\mathbb Z^S$. Odd indices do not change either calculation
after localization at two. Explicitly, a prescribed parity divisor $D$ supported on $S$
lifts to a squareclass precisely when $[D]$ vanishes modulo
$2\mathrm{Cl}(K)$. Choose a fractional ideal $B$ with
$[D]=2[B]$ in the two-primary component. The ideal $DB^{-2}$
then has odd order modulo principal ideals. Raising it to an odd
power makes it principal, with the same prescribed valuation
parities. Different lifts differ by units and the verified
two-class directions. The verified presentations therefore give
all the squareclasses needed for the local Kummer tests.
All products may be kept in factored form: ideal valuations add,
and odd exponents alone contribute to each quadratic character.
For example $j=-191/179$ gives a field defined by
$x^3+34189x-97917296$, a certified class-group upper order one,
and two unit columns. For a root $t$ of this polynomial,
$-1146t^2/179-27504t-145924$ is a root of the two-division
polynomial of the short model. Above $47$ two degree-one primes give rows
$(0,1)$ and $(1,1)$ in a choice of unit columns.

For full bases, the preceding minimum, determinant, and finite
quotient tests prove every accepted index. Candidate division
points obtained by a saturation routine are subjected to the same
test again. A large index bound, insufficient finite quotient
rank, or an unfinished point search leaves the precise earlier
assertion in force; none gives an equality by itself.
The calculation of \citet[\S35, pp.~203--212]{murm-Selmer}
is called \emph{Marked j-family ranks and full lattices}.
The \texttt{JP} rows at the end of this chapter's TeX source
give the point data for the box of height at most $200$.
They use the short minimal models with mark $(0,\sqrt B)$.
The first two entries are $j$ and the upper bound used in
the tables below. A zero in the second place means that
only a lower bound is recorded. A row ending there uses
the mark for a lower bound of one.

Otherwise the third entry is the number of doublings for
the Gram determinant. Read the remaining entries as rational
abscissae, with positive ordinate unless the abscissa carries
a final \texttt{!}. When a colon occurs, the three integers
between the doubling count and the colon are $R,\alpha,K$.
The points after the colon form a full basis modulo torsion.
For these $6064$ bases, use the smaller of the two index bounds
and stack rows at good primes $5\le q\le561767$, stopping at
full column rank for each prime below $K$. The largest $K$
is $4627$. Without the colon the points only certify independence.

The $17\,295$ omitted fractions have certified rank one.
They use the mark itself as a free generator except at
$-18/25,-98/33,189/88$, where one uses its half in
Proposition~\ref{prop-selmer-s6-span-contents}.
The upper bounds in these instructions refer to the calculation
before the separate application of finiteness.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-s6-census}\ignorespaces
For $E_j$ at every reduced parameter $j=a/b\ne0$ of height at most
$100$ the following tables give the numbers of certified ranks and
of the remaining rank intervals from descent and the simple-zero tests.
\[
\begin{array}{c|rrrrr}
 \text{exact rank}&1&2&3&4&5\\\hline
 \text{parameters}&4360&4216&1401&153&7
\end{array}
\]
\[
\begin{array}{c|rrrr}
 \text{interval}&[1,2]&[1,3]&[2,3]&[2,4]\\\hline
 \text{parameters}&1707&233&73&24
\end{array}
\]
In all $10\,137$ exact-rank cases one obtains a full rational basis
modulo torsion. The marked point is primitive in the free group except
at $j=-18/25,-98/33,94/17$, where it is twice a primitive vector.
The first two exceptions have rank one and the last has rank two.
For the thirty-one parameters in Theorem~\ref{thm-selmer-s6-analytic31},
torsion is trivial, the two-Selmer dimension is three and the
Cassels pairing on it is zero.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-148}\ignorespaces
The primitive-pair enumeration gives
$4\sum_{n\le100}\varphi(n)-2=12\,174$ parameters.
Two-descent on the minimal models gives the upper bounds. Independence
of the rational points follows from a positive lower endpoint for the
Gram determinant. There are $10\,075$ agreements in ranks one through
five, with respective counts $4298,4216,1401,153,7$.
The other lower bounds also have witnesses of positive Gram determinant.
The central derivatives in Theorem~\ref{thm-selmer-s6-analytic31}
and Proposition~\ref{prop-selmer-s6-inner-additional} settle
$62$ further intervals $[1,3]$. The minimal model and conductor
identify each analytic calculation with the corresponding two-descent.

For each exact rank, apply \eqref{eq-selmer-s6-index-bound} or
Lemma~\ref{lem-selmer-component-index}. For every prime below the
strict index bound, the quotient matrices of
Lemma~\ref{lem-selmer-s6-finite-saturation} have full column rank.
To compute the marked coordinates, first recognize an equality with
a signed basis element or its double when present. Otherwise solve
the Gram system against the vector of pairings with $P_j$ and round
to obtain candidate integers. Verify their linear combination by exact
rational group addition, allowing each element of the rational torsion
group in turn. The gcd of the resulting coordinates gives the stated
content; changing one coordinate by one always spoils the equality.
Proposition~\ref{prop-selmer-j53-j92} gives the arithmetic in two
cases in which finding the second point takes appreciably more work
than checking the basis. The \texttt{JP} rows supply both pairs explicitly.
\end{proof}

\subsection{Two high-height generators}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-j53-j92}\ignorespaces
On the marked fibers at $j=53/4$ and $92$ the minimal short equation
is $y^2=x^3+Ax+h^2$. In each row below a full rational basis is
$P=(0,h)$, $Q=(a/c^2,b/c^3)$, and the rational torsion is trivial.
\[
\begin{array}{c|rrr}
j&A&h&c\\\hline
53/4&12253768116&77067724&686912119103\\
92&59715636&865444&310125054519
\end{array}
\]
In the same order the numerators of $Q$ are
\[
\begin{aligned}
a_1&=740666312349095986064296284956,\\
b_1&=639503115336294532879175323358513591103178464,\\
a_2&=9534698477608215105390216085,\\
b_2&=934203971209661904180765536997474748940351 .
\end{aligned}
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-149}\ignorespaces
Direct substitution gives $j(E)=j$ and
$b^2=a^3+Aac^4+h^2c^6$. Two-descent gives upper rank two in both
cases. Its cubic algebra has defining polynomial $x^3+Ax+h^2$;
certifying the class groups gives discriminants $-53371,-865444$ and
class numbers $1,2$, respectively. At $j=53/4$ the good reductions at
$5$ and $11$ have orders $9$ and $17$; at $92$ the orders at $5$
and $7$ are $9$ and $5$. Reduction on rational torsion is injective
at these odd primes of good reduction. For both curves the two
projected rows for $\ell=2$ in the table below have rank two.
A primitive integral relation would therefore have both
coefficients even. This proves independence.

For the real estimate in \eqref{eq-selmer-s6-real-certificate},
take $(R,\alpha)=(158675,2),(6942,2)$, respectively.
For both quartics the successive Sturm signs at $R$ and $+\infty$
are $(+,+,-,-,-)$ and $(+,+,+,+,-)$; thus the numbers of variations
agree. The lcm of the Tamagawa factors is six in each case. Four
successive duplications in
\eqref{eq-selmer-universal-height-interval} give
$107<D_Q<166$ and $77<D_Q<119$, respectively. In
\eqref{eq-selmer-s6-index-bound} these bounds give strict index
cutoffs $48$ and $56$.

Here are the two good primes $q,q'$ at which the images of $(P,Q)$
give independent quotient rows for each possible index prime $\ell$.
For each column and each $v\in\{q,q'\}$ compute
$N_v=1+v+\sum_x(\frac{x^3+Ax+h^2}{v})$, multiply both points by
$N_v/\ell$, and take discrete logarithms to the first nonzero
projected point. For example, for $j=53/4$ and $\ell=2$ the two
rows are $(0,1),(1,0)$. The same two-column elimination has rank
two for every entry of the table. The dash lies above the strict
cutoff. Lemma~\ref{lem-selmer-s6-finite-saturation} now gives the
full basis in both cases.
\[
\begin{array}{c|cc@{\qquad}c|cc}
\ell&j=53/4&j=92&\ell&j=53/4&j=92\\\hline
2&(29,31)&(13,29)&23&(127,349)&(151,191)\\
3&(5,13)&(5,11)&29&(317,463)&(373,443)\\
5&(17,59)&(11,19)&31&(379,431)&(587,709)\\
7&(31,41)&(17,71)&37&(359,521)&(251,487)\\
11&(67,191)&(59,89)&41&(131,457)&(41,97)\\
13&(101,151)&(101,487)&43&(79,367)&(317,907)\\
17&(11,37)&(43,113)&47&(251,773)&(307,311)\\
19&(191,193)&(239,349)&53&--&(293,337)\\
\end{array}
\]
\end{proof}

\subsection{Marked fibers between heights one hundred and two hundred}

The distinction between primitivity and generation persists at larger
heights. For $j=189/88$ the minimal equation and two integral points are
\[
 y^2=x^3+37044x+77792400,\qquad
 P=(0,8820),\qquad G=(882,28224).
\]
Doubling gives $2G=P$, and certified two-descent has upper bound one.
The real certificate has $R=399$, $\alpha=3$ and component
multiple $12$. Four duplications give free index less than five
for $G$. At $q=19$, multiplication by $26/2$ sends $G$ to
$(12,0)$; at $q=31$, multiplication by $36/3$ sends it to
$(6,30)$. These good reductions exclude two and three. Thus
$G$ generates the free group and the marked index is two.

At $j=-192/7$ a small integral equation allows a different test.
On $y^2=x^3-3x+16$ the marked point is $P=(0,4)$.
For the Sylvester matrix in Lemma~\ref{lem-selmer-universal-height},
the resultant is $11851370496$ and the larger sum of absolute values in
the two extreme adjugate columns is $581994782208$. The same proof
therefore gives $|H-h_x|\le C=\log(581994782208)/3$.
Four doublings applied to $P$ give
$\exp(C+H(P)/4)<11893$. The two-descent upper bound is one.
If $nQ=P+T$ for $|n|\ge2$ and rational torsion $T$, the denominator
of $x(Q)$ divides that of $x(P+T)$. Indeed at a prime where $Q$
reduces to the origin the formal parameter of $nQ$ has valuation
at least that of $Q$. The orders at $5$ and $13$ are $7$ and $16$, so good reduction
excludes rational torsion. Hence $Q$ would be integral and $|x(Q)|\le11893$.
Testing which of the integers $a^3-3a+16$, $-11893\le a\le11893$,
are nonnegative squares leaves just the nontorsion abscissa $0$.
Its two points have height $H(P)>H(P)/4$. This proves that $P$
generates.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-outer287}\ignorespaces
At each of the $287$ parameters of Table~\ref{tab-selmer-s6-outer287},
the varying-invariant curve $E_j$ has rank two. On all of them one obtains
a full basis with marked content one. In particular the marked point
is primitive and the free rational group has rank two.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-150}\ignorespaces
For each fraction in the table substitute $\kappa=27j/(4(1728-j))$
in the defining equation. Pass to its minimal model and carry
$(0,\kappa^2)$ through the same change. The two-descent of
Section~\ref{sec-selmer-s6-census} has upper bound two in every
case. Use the two points in the corresponding \texttt{JP} row.
They can also be found by enumerating rational abscissae or
using the locally soluble coverings from the descent. Apply \eqref{eq-selmer-universal-height-interval}
to both points and their sum and test the determinant. On all $287$
models four exact doublings suffice once a suitable pair is found.
For instance, at $j=-185$ the minimal short coefficients and the
second abscissa are
\[
 A=-145348783500,\quad B=68586214966090000,\quad
 x(Q)=-\frac{1332887098884196016964}{2588662159936609}.
\]
The other point is $(0,261889700)$ and $y(Q)$ is the positive root
of the equation. The lower endpoint of the Gram determinant is
larger than $64$. For the integral basis, use
Lemma~\ref{lem-selmer-component-index} and
Lemma~\ref{lem-selmer-s6-finite-saturation}. The strict free-index bounds
are at most $197$ and the good primes required are at most $11471$.
Full column rank at every index prime proves saturation. Exact rational
group addition as in Theorem~\ref{thm-selmer-s6-census} gives
marked-coordinate gcd one on each model.
\end{proof}
\begingroup\footnotesize
\setlength{\tabcolsep}{2pt}
\begin{longtable}{*{8}{r}}
\caption{Outer parameters with rank two.}\label{tab-selmer-s6-outer287}\\
\toprule\endfirsthead
\multicolumn{8}{c}{Outer parameters with rank two (continued)}\\\toprule\endhead
\bottomrule\endfoot
$-185$ & $-161$ & $115$ & $119$ & $134$ & $173$ & $-181/2$ & $-161/2$\\
$-131/2$ & $-107/2$ & $145/2$ & $149/2$ & $167/2$ & $-181/3$ & $-161/3$ & $-137/3$\\
$-130/3$ & $-110/3$ & $182/3$ & $-161/4$ & $119/4$ & $163/4$ & $167/4$ & $173/4$\\
$191/4$ & $193/4$ & $-194/5$ & $-182/5$ & $-153/5$ & $-134/5$ & $-119/5$ & $118/5$\\
$124/5$ & $137/5$ & $-167/6$ & $-157/6$ & $-151/6$ & $-137/6$ & $145/6$ & $-152/7$\\
$159/7$ & $172/7$ & $-199/8$ & $-185/8$ & $-179/8$ & $-171/8$ & $-157/8$ & $101/8$\\
$115/8$ & $139/8$ & $167/8$ & $-158/9$ & $-157/9$ & $-137/9$ & $-122/9$ & $115/9$\\
$163/9$ & $119/10$ & $121/10$ & $171/10$ & $194/11$ & $-113/12$ & $119/12$ & $145/12$\\
$-165/13$ & $-124/13$ & $183/13$ & $117/14$ & $-116/15$ & $178/15$ & $-125/16$ & $111/16$\\
$169/16$ & $175/16$ & $-138/17$ & $-132/17$ & $-105/17$ & $117/17$ & $-188/19$ & $-176/19$\\
$-105/19$ & $107/19$ & $-169/20$ & $171/20$ & $-124/21$ & $-106/23$ & $156/23$ & $177/23$\\
$-125/24$ & $-103/24$ & $-178/25$ & $-118/25$ & $138/25$ & $184/25$ & $-121/26$ & $-184/29$\\
$-172/29$ & $-136/29$ & $-126/29$ & $-117/29$ & $102/29$ & $156/29$ & $-164/31$ & $-120/31$\\
$152/31$ & $-179/32$ & $-121/32$ & $129/32$ & $-140/33$ & $116/33$ & $131/34$ & $-116/35$\\
$116/37$ & $117/37$ & $-117/38$ & $-179/39$ & $-180/41$ & $-132/41$ & $190/41$ & $-194/43$\\
$-189/43$ & $125/43$ & $124/45$ & $119/48$ & $-166/49$ & $-124/49$ & $124/51$ & $-198/53$\\
$152/53$ & $156/53$ & $184/53$ & $-189/55$ & $-136/57$ & $104/59$ & $121/60$ & $-138/61$\\
$169/64$ & $107/69$ & $-106/71$ & $-137/72$ & $103/72$ & $-200/73$ & $-106/73$ & $136/73$\\
$148/75$ & $-135/77$ & $-193/78$ & $-125/78$ & $-125/79$ & $198/79$ & $-172/81$ & $-157/81$\\
$-107/81$ & $116/81$ & $132/85$ & $-112/87$ & $-120/91$ & $-189/95$ & $-120/97$ & $160/97$\\
$-171/98$ & $-84/101$ & $-6/101$ & $36/101$ & $-104/103$ & $-57/106$ & $-150/107$ & $-36/107$\\
$189/107$ & $-115/108$ & $169/108$ & $1/109$ & $-1/110$ & $-75/112$ & $30/113$ & $176/113$\\
$-144/115$ & $-36/115$ & $-9/115$ & $168/115$ & $171/116$ & $-181/118$ & $2/119$ & $16/121$\\
$141/121$ & $136/123$ & $-45/124$ & $-114/125$ & $52/125$ & $84/125$ & $184/125$ & $-44/127$\\
$60/127$ & $135/127$ & $-57/128$ & $-7/128$ & $57/128$ & $-125/132$ & $-192/133$ & $-12/133$\\
$9/133$ & $-118/135$ & $-98/135$ & $32/137$ & $176/137$ & $79/138$ & $135/139$ & $148/141$\\
$-27/142$ & $-47/143$ & $-18/143$ & $108/143$ & $-36/145$ & $-27/145$ & $2/145$ & $6/145$\\
$84/145$ & $176/145$ & $37/147$ & $-21/148$ & $13/148$ & $-153/149$ & $57/149$ & $90/149$\\
$4/151$ & $72/151$ & $-169/152$ & $31/152$ & $-125/153$ & $-9/154$ & $135/154$ & $-176/155$\\
$-48/155$ & $193/156$ & $-180/157$ & $40/157$ & $-117/161$ & $-110/161$ & $-60/161$ & $18/161$\\
$83/161$ & $144/161$ & $5/162$ & $161/162$ & $40/163$ & $-81/164$ & $-45/164$ & $-25/164$\\
$17/165$ & $1/166$ & $8/167$ & $160/167$ & $-176/169$ & $-93/169$ & $10/169$ & $184/169$\\
$-37/170$ & $125/171$ & $-156/173$ & $-60/173$ & $6/173$ & $-176/175$ & $-88/175$ & $47/177$\\
$106/177$ & $112/177$ & $176/177$ & $-24/181$ & $1/183$ & $200/183$ & $-6/185$ & $6/185$\\
$128/185$ & $162/185$ & $1/186$ & $-52/189$ & $92/189$ & $69/190$ & $135/191$ & $5/192$\\
$-8/195$ & $-125/196$ & $-75/196$ & $-15/196$ & $79/198$ & $-144/199$ & $123/200$ & \\
\end{longtable}
\endgroup

\subsection{Independence and marked generation in the outer annulus}
Let $P,Q$ be any two rational points on a nonsingular short equation
for $E_j$. To test their independence modulo torsion, first choose a
prime $\ell$ and a good prime $q_0\ne\ell$ such that
$\ell\nmid\#E_j(\mathbb F_{q_0})$. Then $E_j(\mathbb Q)[\ell]=0$.
At a good prime $q\ne\ell$ with
$v_\ell(\#E_j(\mathbb F_q))=1$, multiply the reductions of the two
points by $\#E_j(\mathbb F_q)/\ell$. Write their coordinates
in the resulting cyclic group of order $\ell$ in any one basis.
Two linearly independent rows at two such primes show that $P,Q$
are independent modulo $\ell$ in the free rational group.
Indeed a relation up to torsion can be divided in the free group
until its coefficient pair is nonzero modulo $\ell$. Since
multiplication by $\ell$ is bijective on the rational torsion
subgroup, reduction and projection then give a nonzero vector in
the kernel of the two-row matrix. This finite test proves that a
single marked point cannot generate the free group, even when
descent gives a strict upper bound.

For instance at $j=-198$ the short equation has
$(A,B)=(-1709004,2681996944)$ and contains
$P=(0,51788)$ and $Q=(1170,47792)$. At $q_0=13$ the reduction
has order $18$. At $7$ and $31$ the orders are $10$ and $40$.
For $\ell=5$ the projected coordinates in the bases $(1,4)$
and $(30,24)$ are respectively $(1,3)$ and $(1,2)$.
The determinant is $4\bmod 5$.

The outer rank-one calculation covers $12\,935$ parameters. Combined with the inner rank-one fibers it recovers all $17\,292$ affirmative generation decisions previously counted in this box. The earlier $18\,561$ negative decisions were a lower bound on failures throughout the box. The certified total in the following proposition counts each reduced parameter once. Three of the negative decisions come from rank-one double marks; all the others have independent points.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-height200-census}\ignorespaces
In the full box $H(j)\le200$, the following numbers of the $48\,926$
varying-invariant curves have certified exact rank and full free lattice, respectively.
\[\begin{array}{c|rrrrr}
 r&1&2&3&4&5\\\hline
\mathrm{exact\ rank}&17\,295&12\,780&4\,699&486&14\\
\mathrm{full\ lattice}&17\,295&4\,503&1\,401&153&7
\end{array}\]
These give $35\,274$ exact ranks. The mark generates modulo torsion
at $17\,292$ parameters and fails to generate at $18\,597$ parameters.
The other $13\,037$ generation decisions are open in this computation.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-151}\ignorespaces
Primitive-pair enumeration gives $4\sum_{m\le200}\varphi(m)-2=48\,926$.
The inner $12\,174$ cases are covered by Theorem~\ref{thm-selmer-s6-census}.
In the outer annulus, take the rational mark together with independent
points obtained from the locally soluble two-covers. Check the equation
and a positive Gram determinant in the height bounds of
Section~\ref{sec-selmer-s6-census}. The row gives its exact rank when
the lower bound meets the certified two-descent upper bound or the
analytic rank-one theorem applies. For a full lattice use the real
height minimum, strict prime-index bound, and finite-group saturation
tests of the same section. Two independent points exclude generation
by a single mark. In rank one take the index of that mark in the
full lattice. Deduplicate by the reduced fraction $j$, counting the
inner, outer rank-one, and outer higher-rank cases only once.
For $4\,840$ parameters the outer calculation supplies a
point-supported lower bound alone. The $8\,812$ remaining finite intervals are strict. The ranks
deduced from finiteness are counted on p.~\pageref{sec-iiib-census-ranks}.
\end{proof}
\begin{proposition}[Contents on the varying-invariant surface]\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-span-contents}\ignorespaces
For the $48\,926$ nonzero parameters of height at most $200$, the marked point is primitive modulo rational torsion on $48\,919$ fibers. Its content is two on the seven remaining fibers in the table below.
\[
\begin{array}{r|r@{,\;}lr}
j&\multicolumn{2}{c}{G=(x,y)}&T\\\hline
-200/11&50&360&O\\
-98/33&98&1008&O\\
-18/25&18&80&O\\
95/162&18050&2599200&O\\
189/88&882&28224&O\\
94/17&4418&318096&O\\
184/3&1058&38088&O\\
\end{array}\]
In each row the mark is $2G+T$ on the short minimal model, with $G$ primitive.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-152}\ignorespaces
Enumerate reduced fractions in the indicated box. Write
$E:y^2=x^3+ax+b$ for the short minimal equation and
$P=(0,\sqrt b)$ for the mark. Take the gcd of the group
orders at good primes $5\le q\le97$. Rational torsion injects
at each of these primes. The gcd is one in $48\,894$ cases,
two in $31$ cases and four at $j=-1/15$. In the last $32$
cases the cubic has a rational root. It has only one since
the discriminant is negative.

At $j=-1/15$ the coefficients are $a=-311052$ and
$b=10750371856$. The root is $e=-2254$. If a point doubled
to $(e,0)$, duplication in the coordinate $X=x-e$ would give
$X^2=3e^2+a=3864^2$. The real locus has $X\ge0$, and at
$X=3864$ one gets $y^2=966\cdot3864^2$, impossible over
$\Q$. Thus the rational torsion in all $32$ cases has order two.
For $\ell=2,3,5$ and each representative $T$ of the torsion modulo $\ell$ times itself,
factor the polynomial
\[
 \phi_\ell(X)-x(P-T)\psi_\ell(X)^2
\]
over $\Q$, where $x([\ell]Q)=\phi_\ell(x(Q))/\psi_\ell(x(Q))^2$. For every rational root away from a denominator zero, test both square roots of $X^3+aX+b$ and check the point equation $[\ell]Q=P-T$. This gives exactly the seven doubles displayed, no triple and no quintuple. Applying the same halving test to each of their $G$ excludes a second factor two.

For larger primes use Lemma~\ref{lem-selmer-s6-height-minimum} on the line of the mark. Take $R$ first to be the least positive integer with $(-R)^3-aR+b<0$ and then its first six successive doubles. On the translated equation search $\alpha=2,3,4,5,8,10,16,32,64,128$, requiring $R>\alpha$, the positive endpoint value and the Sturm variation test of the lemma. Set $m=\log(R/\alpha)/c^2$, where $c$ is the least common multiple of the component orders. Four exact doublings give the bound
\[
 \begin{gathered}
 U=\big(h_x(16P)+C\big)/256,\qquad C=\tfrac13\log(40320 M^7),\\
 M=\max(1,2|a|,8|b|,a^2,4,4|a|,4|b|).
 \end{gathered}
\]
For each prime $7\le\ell<K$, where $K$ is the least positive integer with $K^2m>U$, a good prime $q\ne\ell$ with $\ell\mid N_q=\#E(\F_q)$ and $[N_q/\ell]\bar P\ne O$ rules out divisibility by $\ell$. The largest $K$ is $12$. There are $1027$ tests at seven
and two at eleven. Good primes $7\le q\le181$ suffice for
all of them. The rational torsion has order prime to $\ell$.

For the following small equations the direct integral test replaces the real-root bound. If $P=[\ell]Q$ with $\ell\ge7$, the point $Q$ is integral: a nonintegral point lies in the formal group at a denominator prime, as does its multiple. Now $h_x(Q)\le C+U/49$. Enumerate every integer abscissa from the first integer below the real root up to $B_0>\exp(C+U/49)$, keeping the square ordinates and omitting torsion. Four exact doublings show that all retained points have height greater than $U/49$. The table counts pairs of opposite points.
\[
\begin{array}{r|rr}j&B_0&\#\\\hline
-192/7&2915659&1\\
192&2896041&7\\
\end{array}\]
These exclusions determine the index in the rational line of the mark without a hypothesis on the complementary Mordell--Weil rank.
\end{proof}
\section{Non-CM fibers with order-four obstructions}
\label{sec-selmer-s6-analytic31}

An upper bound from two-descent allows as many as three independent
points on the fibers in this section. A nonzero central derivative
forces rank one. The discrepancy records Tate--Shafarevich classes
of order at least four.

For a rational number $j\ne0,1728$, put
\begin{equation}\label{eq-selmer-s6-analytic-family}
 \kappa=\frac{27j}{4(1728-j)},\qquad
 E_j:\ y^2=x^3+\kappa^3x+\kappa^4.
\end{equation}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-s6-analytic31}\ignorespaces
For each of the thirty-one parameters in
Table~\ref{tab-selmer-s6-analytic31}, the curve $E_j$ has
analytic and algebraic rank one, and its full Tate--Shafarevich
group is finite. Its rational torsion is zero, and
\[
 \Sha(E_j/\Q)[2^\infty]\simeq
       (\Z/2^{a_j}\Z)^2\qquad\text{for some }a_j\ge2.
\]
In particular, $16$ divides $\#\Sha(E_j/\Q)$. The last column
of the table is a strict lower bound for $L'(E_j,1)$.
The exponents $a_j$ are not determined. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~A]{ser-BCDT2001}; \citet[IV, Theorem~9.4, pp.~149--150]{ser-MilneElliptic2006}; \citet[see also][]{ser-Silverman2009}; \citet{ser-PARIGroup2026}; \citet[Theorem~1, pp.~4--5]{ser-Kolyvagin1990}; \citet[Section~1; Theorem~5 and Corollary~7]{ser-PoonenStoll1999}.} %
\begingroup\footnotesize
\renewcommand{\arraystretch}{1.2}
\setlength{\tabcolsep}{3pt}
\begin{longtable}{rrrrrl}
\caption{Minimal equations $y^2=x^3+Ax+B$, rational scaling $u$, and the finite primes $W_-$ with negative local root number. All other finite local root numbers are positive.}\label{tab-selmer-s6-analytic31-models}\\
\toprule $j$&$A$&$B$&$u$&$\#W_-$&$W_-$\\\midrule\endfirsthead
\toprule $j$&$A$&$B$&$u$&$\#W_-$&$W_-$\\\midrule\endhead
$\frac{-81}{10}$&$-208332$&$535829904$&$\frac{9}{2572}$&$2$&$2,5$\\
$7$&$7083636$&$113782083856$&$\frac{9}{6884}$&$2$&$2,3$\\
$\frac{48}{35}$&$15108$&$25361296$&$\frac{9}{5036}$&$2$&$3,5$\\
$\frac{-48}{43}$&$-18588$&$38390416$&$\frac{9}{6196}$&$4$&$2,3,43,1549$\\
$\frac{54}{67}$&$25716$&$73479184$&$\frac{9}{8572}$&$4$&$2,3,67,2143$\\
$31$&$606663924$&$42553025399824$&$\frac{9}{6788}$&$2$&$2,3$\\
$\frac{-87}{2}$&$-345640908$&$15783807277456$&$\frac{9}{4724}$&$4$&$2,3,29,1181$\\
$\frac{-63}{80}$&$-63250572$&$9071734372624$&$\frac{9}{61468}$&$4$&$2,5,11,127$\\
$\frac{39}{8}$&$121142580$&$9648602688400$&$\frac{9}{18380}$&$4$&$2,3,5,919$\\
$\frac{-58}{59}$&$-14927531340$&$29439977791872400$&$\frac{9}{204020}$&$4$&$2,3,5,29$\\
$79$&$9756255732$&$1694609587284496$&$\frac{9}{6596}$&$2$&$2,3$\\
$\frac{-1}{81}$&$-1679628$&$313461135376$&$\frac{9}{559876}$&$2$&$2,3$\\
$\frac{59}{2}$&$8372069556$&$2237273728829584$&$\frac{9}{13588}$&$4$&$2,3,59,79$\\
$\frac{-29}{4}$&$-2031408588$&$545200271026576$&$\frac{9}{27764}$&$4$&$2,3,29,631$\\
$\frac{57}{5}$&$235483188$&$17067507488656$&$\frac{9}{11444}$&$4$&$2,3,5,2861$\\
$\frac{46}{5}$&$627379188$&$82672683372304$&$\frac{9}{17188}$&$4$&$2,3,5,23$\\
$\frac{-18}{85}$&$-97932$&$1065630736$&$\frac{9}{32644}$&$2$&$2,5$\\
$\frac{17}{8}$&$814005492$&$254750073435664$&$\frac{9}{55228}$&$4$&$2,3,17,13807$\\
$\frac{-99}{14}$&$-43108428$&$1706461491856$&$\frac{9}{10796}$&$2$&$2,11$\\
$\frac{-19}{52}$&$-7397431500$&$16842718620250000$&$\frac{9}{359500}$&$4$&$2,3,5,719$\\
$\frac{-37}{26}$&$-27331345740$&$60628395419155600$&$\frac{9}{179860}$&$4$&$2,3,5,23$\\
$\frac{-77}{2}$&$-19355173068$&$7020534182122384$&$\frac{9}{14132}$&$4$&$2,3,11,3533$\\
$\frac{58}{5}$&$1255838388$&$208367030885776$&$\frac{9}{17164}$&$6$&$2,3,5,7,29,613$\\
$\frac{44}{17}$&$117122676$&$12596621885584$&$\frac{9}{29332}$&$4$&$2,3,11,7333$\\
$\frac{80}{73}$&$11818500$&$620786410000$&$\frac{9}{31516}$&$4$&$3,5,73,7879$\\
$\frac{63}{40}$&$31582068$&$2261739272464$&$\frac{9}{30692}$&$2$&$2,5$\\
$\frac{-23}{80}$&$-20186951052$&$85593991341282064$&$\frac{9}{553052}$&$6$&$2,3,5,19,23,383$\\
$\frac{-26}{15}$&$-342020172$&$76908479983504$&$\frac{9}{51892}$&$4$&$2,3,5,12973$\\
$\frac{-90}{43}$&$-6199500$&$170816890000$&$\frac{9}{16532}$&$4$&$2,5,43,4133$\\
$\frac{29}{55}$&$27806679348$&$102155029245936016$&$\frac{9}{380044}$&$6$&$2,3,5,7,29,277$\\
$\frac{39}{11}$&$166699572$&$18270050825104$&$\frac{9}{25292}$&$2$&$2,3$\\
\bottomrule
\end{longtable}
\endgroup
\begingroup\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{rrrrrr}
\caption{Strict derivative lower bounds. The interval encloses $A_M$ from \eqref{eq-selmer-s6-moment-approximation}; the error column bounds $R_M+T_M$ from \eqref{eq-selmer-s6-error-certificate}. All printed decimals are exact rationals.}\label{tab-selmer-s6-analytic31}\\
\toprule $j$&$N_j$&$M$&$A_M\in$&error $<$&$L^{\prime}(E_j,1)>$\\\midrule\endfirsthead
\toprule $j$&$N_j$&$M$&$A_M\in$&error $<$&$L^{\prime}(E_j,1)>$\\\midrule\endhead
$\frac{-81}{10}$&$32149794240$&$456593$&$[51.815,51.816]$&$0.0009$&$51$\\
$7$&$83595000384$&$736259$&$[21.754,21.755]$&$0.0013$&$21$\\
$\frac{48}{35}$&$95865698880$&$788446$&$[29.041,29.042]$&$0.0014$&$29$\\
$\frac{-48}{43}$&$178285091904$&$1075221$&$[28.575,28.576]$&$0.0019$&$28$\\
$\frac{54}{67}$&$531695375424$&$1856828$&$[25.544,25.545]$&$0.0033$&$25$\\
$31$&$1594077954624$&$3215104$&$[7.925,7.926]$&$0.0057$&$7$\\
$\frac{-87}{2}$&$2026933633728$&$3625433$&$[10.093,10.094]$&$0.0064$&$10$\\
$\frac{-63}{80}$&$2478699558720$&$4009148$&$[52.215,52.216]$&$0.0071$&$52$\\
$\frac{39}{8}$&$6165970948800$&$6323258$&$[45.190,45.191]$&$0.0112$&$45$\\
$\frac{-58}{59}$&$7288753233600$&$6874906$&$[14.766,14.767]$&$0.0121$&$14$\\
$79$&$9775027262016$&$7961578$&$[8.381,8.382]$&$0.0141$&$8$\\
$\frac{-1}{81}$&$11284600873536$&$8554276$&$[17.494,17.495]$&$0.0151$&$17$\\
$\frac{59}{2}$&$23137562263104$&$12248952$&$[8.687,8.688]$&$0.0216$&$8$\\
$\frac{-29}{4}$&$23337942636096$&$12301878$&$[25.265,25.266]$&$0.0217$&$25$\\
$\frac{57}{5}$&$25530343611840$&$12866738$&$[39.177,39.178]$&$0.0227$&$39$\\
$\frac{46}{5}$&$28130591695680$&$13506088$&$[62.423,62.424]$&$0.0238$&$62$\\
$\frac{-18}{85}$&$29347470469440$&$13795120$&$[18.662,18.663]$&$0.0243$&$18$\\
$\frac{17}{8}$&$31733573161536$&$14344969$&$[7.167,7.168]$&$0.0253$&$7$\\
$\frac{-99}{14}$&$31985575731648$&$14401815$&$[15.311,15.312]$&$0.0254$&$15$\\
$\frac{-19}{52}$&$34935810811200$&$15051353$&$[33.488,33.489]$&$0.0265$&$33$\\
$\frac{-37}{26}$&$39179853460800$&$15939384$&$[26.017,26.018]$&$0.0281$&$25$\\
$\frac{-77}{2}$&$42627632072256$&$16625922$&$[24.007,24.008]$&$0.0293$&$23$\\
$\frac{58}{5}$&$44596986396480$&$17005636$&$[26.675,26.676]$&$0.0300$&$26$\\
$\frac{44}{17}$&$63711839619648$&$20325919$&$[22.536,22.537]$&$0.0358$&$22$\\
$\frac{80}{73}$&$65257067419200$&$20570929$&$[75.273,75.274]$&$0.0362$&$75$\\
$\frac{63}{40}$&$74775869824320$&$22020180$&$[15.106,15.107]$&$0.0388$&$15$\\
$\frac{-23}{80}$&$80677588726080$&$22872655$&$[26.224,26.225]$&$0.0403$&$26$\\
$\frac{-26}{15}$&$81914357378880$&$23047304$&$[36.277,36.278]$&$0.0406$&$36$\\
$\frac{-90}{43}$&$95192836459200$&$24845186$&$[23.029,23.030]$&$0.0438$&$22$\\
$\frac{29}{55}$&$100169795436480$&$25486401$&$[24.281,24.282]$&$0.0449$&$24$\\
$\frac{39}{11}$&$128430889823808$&$28858574$&$[10.444,10.445]$&$0.0508$&$9$\\
\bottomrule
\end{longtable}
\endgroup

\subsection{An exact finite calculation for the derivative}

We give the analytic certificate, including the truncation
bounds. Modularity holds by \citet[Theorem~A]{ser-BCDT2001}.
For the minimal models in Table~\ref{tab-selmer-s6-analytic31-models},
Tate's algorithm gives the displayed conductors, and the product
of local root numbers, including $w_\infty=-1$, is $-1$ in
every row. Write
\[
 L(E_j,s)=\sum_{n\ge1}\frac{a_n}{n^s},\qquad
 c=\frac{2\pi}{\sqrt{N_j}},\qquad
 E_1(x)=\int_x^\infty\frac{e^{-u}}u\,du.
\]
The split Mellin integral gives
\begin{equation}\label{eq-selmer-s6-derivative-sum}
 L'(E_j,1)=2\sum_{n\ge1}\frac{a_n}{n}E_1(cn).
\end{equation}
Indeed, with $f(iy/\sqrt{N_j})=\sum a_ne^{-cny}$, the completed
$L$-function is
\[
 c^{-s}\Gamma(s)L(E_j,s)
  =\int_1^\infty f(iy/\sqrt{N_j})
                      (y^{s-1}-y^{1-s})\,dy.
\]
Differentiate at $s=1$. The root number $-1$ gives $L(E_j,1)=0$,
so the derivative of the left side is $c^{-1}L'(E_j,1)$.
On the right, integration by parts gives
$\int_1^\infty e^{-cny}\log y\,dy=E_1(cn)/(cn)$.
This proves \eqref{eq-selmer-s6-derivative-sum}.

The integers $a_n$ are specified without numerical approximation.
For a minimal Weierstrass equation, count all points of its
projective reduction over $\F_p$ and put
$a_p=p+1-\#\widetilde E(\F_p)$. This also gives the usual
$a_p\in\{0,1,-1\}$ at a bad prime. Set $a_1=1$, use
multiplicativity for coprime indices, and use
\[
 a_{p^{e+1}}=
 \begin{cases}
 a_pa_{p^e}-p a_{p^{e-1}},&p\nmid N_j,\\
 a_pa_{p^e},&p\mid N_j.
 \end{cases}
\]
One integer array suffices for the coefficient calculation. Initially only
$a_1$ is known. Visit unknown indices in increasing order; such an index
$p$ is prime. After computing $a_p$, form all its powers by the displayed
recurrence and multiply by the already known $a_m$ with $p\nmid m$.
Inductively, after the $p$-stage the known indices are exactly the integers
whose prime factors do not exceed $p$. This proves that the construction
fills every required coefficient with its Euler-product value.
Hasse's bound at good primes
\citep[IV, Theorem~9.4, pp.~149--150]{ser-MilneElliptic2006}
\citep[see also][]{ser-Silverman2009}
and these recurrences imply
$|a_n|\le d(n)\sqrt n\le2n$. Since
$E_1(x)\le e^{-x}/x$, the omitted part after $M$ has absolute
value at most
\begin{equation}\label{eq-selmer-s6-fourier-tail}
 T_M=\frac{4e^{-c(M+1)}}{c(M+1)(1-e^{-c})}.
\end{equation}
We take the least integer $M$ such that $cM\ge16$.

Here is a calculation of the finite sum using only exact integer
accumulation. Partition $1,\ldots,M$ into consecutive blocks
$[l,h]$, where
\[
 h=\min\{M,\max\{l,\lfloor102l/100\rfloor\}\},
\]
and start the next block at $h+1$. To avoid a conflict between an
endpoint and a denominator, put $H=l+h$, $x=cH/2$ and
$\rho=(h-l)/H$. Thus $\rho\le1/101$. On this block form the
five integers
\[
 S_k=\sum_{n=l}^h a_n(2n-H)^k\quad(0\le k\le4),
 \qquad B=\sum_{n=l}^h|a_n|.
\]
The bound
\[
 |S_k|\le(h-l+1)H\max\{1,h-l\}^{4}\quad(0\le k\le4)
\]
follows by summing the coefficient bounds:
$\sum_{n=l}^h|a_n|\le\sum_{n=l}^h2n=(h-l+1)(h+l)$.
It is checked before each accumulation and is below $2^{127}$
for every block in the table. Therefore all five sums can be
formed exactly as signed integers.

Let
\[
 \Phi_x(z)=\frac{E_1(x(1+z))}{1+z}
          =\sum_{k\ge0}d_k(x)z^k.
\]
Its first five coefficients have the explicit formula
\begin{equation}\label{eq-selmer-s6-kernel-coefficients}
 d_k(x)=(-1)^k\left(
 E_1(x)+e^{-x}\sum_{r=1}^k\frac1r
                         \sum_{i=0}^{r-1}\frac{x^i}{i!}\right),
 \qquad0\le k\le4,
\end{equation}
where the sum is empty for $k=0$. To verify the formula,
differentiate $E_1(x(1+z))$ to obtain
$-e^{-x(1+z)}/(1+z)$, compare coefficients, and then divide
by $1+z$.

On $|z|=1/2$, the integral defining $E_1$ gives
$|\Phi_x(z)|\le2E_1(x/2)$. Cauchy's coefficient estimate
therefore bounds the Taylor remainder on $|z|\le\rho$ by
\[
 2E_1(x/2)\frac{(2\rho)^5}{1-2\rho}.
\]
Define the finite expression
\begin{equation}\label{eq-selmer-s6-moment-approximation}
 A_M=4\sum_{[l,h]}\frac1H
                  \sum_{k=0}^4\frac{d_k(cH/2)S_k}{H^k}.
\end{equation}
Because $n=(H/2)(1+(2n-H)/H)$, we obtain the completely
explicit enclosure
\begin{equation}\label{eq-selmer-s6-error-certificate}
 |L'(E_j,1)-A_M|\le R_M+T_M,
 \qquad
 R_M=8\sum_{[l,h]}\frac{B}{H}E_1(cH/4)
                       \frac{(2\rho)^5}{1-2\rho}.
\end{equation}
There is no rounding error in $S_k$ or $B$.

Table~\ref{tab-selmer-s6-analytic31} gives rational enclosing
intervals for $A_M$ and rational upper bounds for $R_M+T_M$.
All elementary and special-function evaluations in
\eqref{eq-selmer-s6-kernel-coefficients}--\eqref{eq-selmer-s6-error-certificate}
are enclosed by ball arithmetic. An independent evaluation
uses, for $0<x<17$,
\[
 E_1(x)=-\gamma-\log x-
               \sum_{n=1}^{256}\frac{(-x)^n}{n\,n!}+\varepsilon,
 \qquad
 |\varepsilon|\le\frac{x^{257}}{257\cdot257!}.
\]
The displayed remainder follows from the alternating-series
criterion: after the 256th term the successive absolute-value
ratio is $xn/(n+1)^2<1$. Subtracting the last error bound in
the table from its finite-sum lower endpoint gives the stated
positive integer lower bound in every row. Thus
$L'(E_j,1)>0$ and the analytic rank is exactly one.

The isomorphisms used in this calculation can be checked directly.
In Table~\ref{tab-selmer-s6-analytic31-models}, the minimal
equation is $y'^2=x'^3+Ax'+B$. The displayed $u$ satisfies
\[
 \kappa^3=u^4A,\qquad\kappa^4=u^6B,
\]
so $x=u^2x'$, $y=u^3y'$ is a rational isomorphism to
\eqref{eq-selmer-s6-analytic-family}. In particular, the
derivative is computed for the specified twist.

Prime traces use the exact algorithms documented under
\texttt{ellap} in \citet{ser-PARIGroup2026}; the preceding recurrence
then forms every coefficient. Complete
finite-field enumeration independently checks the first $2000$
coefficients, using the recurrences above, and three additional
prime-index coefficients for every model. Re-forming all
moments and all coefficients gives the same finite expressions.

\subsection{The two-primary group}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-s6-analytic31}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-153}\ignorespaces
The rank and finiteness theorem of Gross--Zagier and Kolyvagin,
in the form \citet[Theorem~1, pp.~4--5]{ser-Kolyvagin1990}, now
gives $\rk E_j(\Q)=1$ and finiteness of $\Sha(E_j/\Q)$.
For these same models the certified two-descent in
Section~\ref{sec-selmer-s6-census} gives
\[
 \dim_{\F_2}\Sel_2(E_j)=3,\qquad E_j(\Q)_{\rm tors}=0,
 \qquad
 \dim_{\F_2}\frac{\Sha(E_j)[2]}{2\Sha(E_j)[4]}=0.
\]
The Kummer exact sequence consequently gives
$\dim_{\F_2}\Sha(E_j)[2]=3-1=2$, and every element of
$\Sha(E_j)[2]$ is twice an element of $\Sha(E_j)[4]$.

The Cassels--Tate pairing on the finite group $\Sha(E_j)$ is
perfect and alternating; the elliptic-curve statement and its
rational-divisor criterion are recalled and proved in
\citet[Section~1; Theorem~5 and Corollary~7]{ser-PoonenStoll1999}.
For completeness, a finite abelian $2$-group with such a pairing
and two-dimensional two-torsion is $(\Z/2^a\Z)^2$: choose
an element $x$ of maximal order $2^a$. Perfectness supplies
$y$ with $\langle x,y\rangle$ of order $2^a$; the subgroup
$\langle x,y\rangle$ is a nondegenerate copy of
$(\Z/2^a\Z)^2$ and splits off orthogonally. Any nonzero
orthogonal complement would contribute further two-torsion,
which is impossible. Finally $a=1$ would give
$2\Sha(E_j)[4]=0$, contradicting the nonzero two-torsion.
Thus $a\ge2$, completing the proof of
Theorem~\ref{thm-selmer-s6-analytic31}.
\end{proof}

\subsection{Thirty-four further simple zeros at heights above one hundred}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-outer34-obstructions}\ignorespaces
For the $34$ parameters in Table~\ref{tab-selmer-s6-outer34-derivatives},
the marked point generates $E_j(\Q)$, the analytic rank is one, and
the Tate--Shafarevich group is finite. Its two-primary part is
$(\Z/2^{a_j})^2$ for an integer $a_j\ge2$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-154}\ignorespaces
Compute the minimal equation from
\eqref{eq-selmer-s6-analytic-family}. Its root number is $-1$
in every case. Put $c=2\pi/\sqrt N$ and $M=\lceil8/c\rceil$.
The coefficients of the sum \eqref{eq-selmer-s6-derivative-sum}
are given by the prime traces and multiplicative recurrences above.
To bound the tail, use $|a_n|\le d(n)\sqrt n$ and
$E_1(x)\le e^{-x}/x$. For an integer interval $l\le n\le u$
beyond $M$, its contribution in absolute value is bounded by
\[
 2\bigl(D(u)-D(l-1)\bigr) e^{-cl}/(\sqrt l\,cl),
 \qquad D(v)=2\sum_{b\le\sqrt v}\lfloor v/b\rfloor-\lfloor\sqrt v\rfloor^2 .
\]
For $M>10^6$ partition this tail into blocks of length
$\max(1,\lfloor1/(4c)\rfloor)$ through $J=\lceil58/c\rceil$.
Beyond $J$ sum the geometric majorant from $|a_n|\le2n$.
For $M\le10^6$ that same geometric bound from $M+1$ suffices.
The outward finite-sum estimates and these tail bounds give
Table~\ref{tab-selmer-s6-outer34-derivatives}.
The smallest lower endpoint before rounding down for display
is greater than $2.707$.
The modular rank-one theorem used above now gives arithmetic
rank one and finite Tate--Shafarevich group. On every model
the rational torsion is trivial, two-descent gives a three-dimensional
two-Selmer group and its Cassels pairing has rank zero. The perfect
alternating pairing argument of Theorem~\ref{thm-selmer-s6-analytic31}
gives the asserted two-primary structure. The strict index bounds and
finite quotient tests of Section~\ref{sec-selmer-s6-census} certify
that the marked point itself is primitive in all $34$ cases.
\end{proof}
\begingroup\small
\begin{longtable}{rrr@{\hspace{1.7em}}rrr}
\caption{Strict lower bounds for the outer central derivatives.}\label{tab-selmer-s6-outer34-derivatives}\\
\toprule $j$ & $N$ & $L'(1)>$ & $j$ & $N$ & $L'(1)>$\\\midrule\endfirsthead
\toprule $j$ & $N$ & $L'(1)>$ & $j$ & $N$ & $L'(1)>$\\\midrule\endhead
\bottomrule\endfoot
$-163$ & 54724367398464 & 11.177 & $-38/199$ & 14649293937600 & 13.639\\
$-139$ & 38791870369344 & 6.013 & $-28/149$ & 44614833984 & 38.803\\
$-190/3$ & 37532286849600 & 22.077 & $-8/127$ & 55051963259328 & 26.574\\
$-138/7$ & 26603078854464 & 19.885 & $36/199$ & 94105663137216 & 16.949\\
$-111/8$ & 51040935172800 & 35.421 & $33/145$ & 154440155010240 & 23.333\\
$-139/12$ & 7759344513600 & 6.395 & $36/127$ & 24457729291200 & 78.403\\
$-171/17$ & 6997885005888 & 40.346 & $112/65$ & 90227639960640 & 30.270\\
$-153/16$ & 14295477036096 & 10.731 & $189/59$ & 70964983268928 & 17.424\\
$-176/45$ & 8268259855680 & 25.917 & $139/23$ & 50687391499200 & 4.769\\
$-162/55$ & 2658603435840 & 80.103 & $181/27$ & 9646987521600 & 16.703\\
$-180/71$ & 107185472510400 & 23.541 & $175/19$ & 49472846942400 & 35.226\\
$-180/103$ & 6672384331200 & 43.643 & $129/5$ & 128578787259840 & 4.929\\
$-135/103$ & 2390721134400 & 50.550 & $153/5$ & 6661257549120 & 27.024\\
$-144/155$ & 2782847689920 & 54.325 & $151/2$ & 143456194382400 & 17.605\\
$-81/110$ & 42429148280640 & 27.580 & $103$ & 25818062400 & 2.707\\
$-63/128$ & 153507936988224 & 45.335 & $127$ & 23812916503104 & 11.701\\
$-27/115$ & 10767508269120 & 37.992 & $185$ & 46935104846400 & 27.693\\
\end{longtable}
\endgroup

\subsection{Further simple zeros of height at most one hundred}
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-inner-additional}\ignorespaces
The following $31$ further parameters give curves of analytic and
algebraic rank one, with a primitive marked generator and finite
Tate--Shafarevich group. In each case the two-primary group is
$(\mathbb Z/2^a\mathbb Z)^2$ with $a\ge2$. The integer next
to each parameter is a strict lower bound for its central derivative.
\[\begin{array}{rc@{\qquad}rc@{\qquad}rc}
j&L^\prime(1)>&j&L^\prime(1)>&j&L^\prime(1)>\\\hline
-71/6&25&-13/20&27&99/80&9\\
-59/5&14&-45/92&15&44/31&19\\
-37/5&20&-11/25&29&66/41&19\\
-67/11&11&-10/39&105&83/47&6\\
-99/31&49&-7/50&32&93/32&8\\
-99/49&22&11/32&13&46/15&23\\
-29/18&16&56/95&23&92/19&26\\
-33/23&20&57/86&19&43/5&8\\
-29/27&60&75/98&76&83/4&11\\
-13/15&30&56/65&51&&\\
-63/79&26&52/49&30&&\\
\end{array}\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-155}\ignorespaces
For each fraction form the minimal model of
\eqref{eq-selmer-s6-analytic-family} and its conductor $N$.
Use the estimates of \citet[pp.~217--222]{murm-Selmer}
in the form given in Chapter~\ref{ch:leading-terms-two-primary}.
For $j=-99/31,-33/23,-29/27,-7/50,56/95,75/98,66/41$
take the even Mellin multiplier of
\S\ref{ss-selmer-even-mellin} with $M=\lceil5/c\rceil$.
In the divisor sum use the product of the additive primes,
taken in increasing order and skipping a factor whenever the
product would exceed $10^5$. For
$j=-59/5,-13/20,-45/92,-11/25,93/32$ take
$M=\lceil8/c\rceil$ with the additional local factors of
Chapter~\ref{ch:leading-terms-two-primary}. For the other
nineteen use $M=\lceil16/c\rceil$ and the divisor-block
tail. These estimates concern the derivative alone and
require no formula for the order of the group. Each sign is negative. Exact two-descent gives
upper bound three, zero Cassels rank and trivial rational torsion.
The index test of Lemma~\ref{lem-selmer-s6-finite-saturation} gives
marked index one in the rational line. The arguments of
Theorem~\ref{thm-selmer-s6-analytic31} now prove all the assertions.
\end{proof}
\chapter{Leading terms and two-primary descent}
\label{ch:leading-terms-two-primary}
\begin{readerhead}
\rhitem{The question.}
No page of his is cited, and there is no statement on sections. For the curves of
Chapter~\tref{ch:quartic-marked-families} whose rank and Mordell--Weil group are known, the chapter compares the
leading term of the \(L\)-function at \(s=1\) with the quantity that the conjecture of Birch and Swinnerton-Dyer
predicts.

\rhitem{What it proves.}
For \(598\) curves without complex multiplication, of ranks one, two and three, the order of vanishing at
\(s=1\) equals the rank, and the quotient \(Q_r\), including the square of the torsion
order in the numerator, is close to one of \(1,4,9,16,64,81\)
(Theorem~\tref{thm-selmer-s6-leading}). With the additional
input \cite{IIIBStrongQ}, the \(343\) higher-rank groups are
trivial except at \(j=64/29,-19/46\), where they have orders
four and nine (p.~\pageref{sec:iiib-varying-orders}). The \(2\)-primary group is computed for these curves (Proposition~\tref{prop-selmer-s6-primary598}). At
the parameter \(j=-71/7\) the \(3\)-Selmer group is \((\mathbb Z/3)^3\) and the Tate--Shafarevich group contains
\((\mathbb Z/3)^2\) (Theorem~\tref{thm-selmer-s6-noncm3-exact}). For eight further
fibres with two independent classes killed by three see
Theorem~\tref{thm-selmer-eight-three}. For the \(132\) squarefree quartic twists of rank two in the bounded sample the quotient is within
\(4\cdot10^{-17}\) of \(1\) (Proposition~\tref{prop-selmer-quartic132-leading}).
The same external formula gives trivial groups on both
sides of those isogenies (p.~\pageref{sec:iiib-squarefree-orders}). Among the \(48925\) marked
points of the quartic family, \(48910\) are primitive, \(14\) are twice a point, and one is torsion
(Theorem~\tref{thm-selmer-quartic-all-content}).
A different set of \(132\) quartic models has strict descent intervals.
On p.~\pageref{sec-iiib-quartic-ranks} finiteness
\cite{IIIBSha} settles \(131\), and a nonzero second Taylor coefficient
with the vanishing theorem \cite[Theorem~1.2]{IIIBRank} settles
\(D=982213352\). This gives all \(29\,789\) ranks at height \(200\).
At \(D=982213352\) the additional formula of
\cite[Theorem~1.1]{IIIBStrongQ} gives \((\mathbb Z/4)^2\) on
both sides of the isogeny (p.~\pageref{sec:iiib-full-982}).

\rhitem{What it rests on.}
Descent after Schaefer and Stoll \cite{ser-SchaeferStollNonCM}; computation of \(L\)-series after Kedlaya and
Sutherland \cite{ser-SerKedlayaSutherland}; Friedman's formulas for regulators \cite{ser-FriedmanReg1989}; the
theorems of Gross--Zagier and Kolyvagin in ranks zero and one.

\rhitem{What stays open.}
The intervals alone give numerical comparisons in ranks two
and three. To identify a group order by the formula on
p.~\pageref{sec:iiib-leading-q} one needs the full regulator.
In the other \(131\) strict descent intervals a further
basis vector is still required on each curve.
For the rank-one cases treated in Chapter~\tref{ch:further-cubic-families}
the cited theorems give exact orders.
\end{readerhead}

\section{Leading terms and two-primary descent on non-CM fibers}\label{sec-selmer-s6-leading}
The arithmetic ranks and full lattices allow a direct analytic test of the
Birch--Swinnerton-Dyer quotient in ranks one, two and three. Write $N$ for
the conductor of $E=E_j$, $t$ for its rational torsion order, $c_p$ for
its Tamagawa numbers, $\Omega=\int_{E(\R)}|\omega|$ for its total real
period with respect to the minimal differential, and $R$ for its regulator
in the height convention $H(P)=\lim_{n\to\infty}4^{-n}h(x(2^nP))$.
Set
\[
 Q_r(E)=\frac{t^2}{\Omega R\prod_p c_p}\frac{L^{(r)}(E,1)}{r!}.
\]

\phantomsection\label{sec:iiib-leading-q}
\paragraph{When is \(Q_r\) an order?}
We will use a separate input for the arithmetic interpretation
of the intervals in higher rank. OpenAI's AI-produced preprint
of 25 December 2026 \cite[Theorem~1.1, p.~1]{IIIBStrongQ}
asserts, for every elliptic curve over \(\Q\) of Mordell--Weil
rank \(r\), finiteness of the Tate--Shafarevich group,
vanishing to order exactly \(r\), and
\[
                        Q_r(E)=\#\Sha(E/\Q).
\]
Here the finite Euler factors include those at bad primes,
and the completing factor is omitted. The height convention
agrees because the pole divisor of \(x\) is \(2[O]\). The
pairing has diagonal \(H(P)\). Halving that diagonal throughout
would divide the determinant by \(2^r\). All real components
enter \(\Omega\). A sublattice of index \(I\) has regulator
\(I^2R\), so using it in the denominator gives
\(\#\Sha/I^2\). Thus even a narrow interval about one needs
a saturation argument before it proves vanishing.

To see what is added to the rank input, write \(\mathcal B(E)\)
for the proposed Taylor coefficient
\(\Omega R\,\#\Sha\prod c_p/t^2\). For \(r\ge2\) the proof
in \cite[Theorem~1.8 and proof of Theorem~1.1, p.~7,
and proof of Theorem~1.8, p.~153]{IIIBStrongQ}
uses twists \(T_0,T_1\) of ranks zero and one. The products
\(E\times T_0^{r-1}\) and \(T_1^r\) are geometrically isomorphic
and of equal rational rank. Rank equality with analytic rank
makes the quotient
\[
              \frac{L(E,s)L(T_0,s)^{r-1}}{L(T_1,s)^r}
\]
a unit at one. Its value there requires a comparison of
volumes. The relative calculation
\cite[Theorem~1.1, p.~3]{IIIBSACThree} gives the central value
of the difference of the logarithmic potentials when the
difference is harmonic off the centre. The identification with
the logarithm of the absolute value of the quotient and
positivity along the real ray \(s>1\) give
\(\mathcal B(E)\mathcal B(T_0)^{r-1}/\mathcal B(T_1)^r\)
for the quotient itself. Substituting the two calibrated
twist coefficients gives \(\mathcal B(E)\). Both the
comparison and the calibration enter through the cited
preprint. The analytic estimates and descents below are
independent of this use of its leading coefficient theorem.

\begin{theorem}[Leading terms in ranks one through three]\leavevmode\clubpenalty=10000\relax\label{thm-selmer-s6-leading}\ignorespaces
The $598$ curves of Table~\ref{tab-selmer-s6-leading-data} have analytic order equal to their indicated arithmetic rank. Their normalized leading terms are enclosed about the integers $v$ with the following multiplicities.
\[
\begin{array}{c|rrrrrr}
 r\backslash v&1&4&9&16&64&81\\\hline
1&191&12&7&42&2&1\\
2&266&1&1&0&0&0\\
3&75&0&0&0&0&0\\
\end{array}
\]
The $553$ rows with $N\le3\cdot10^{10}$ comprise $211,267,75$ curves of ranks one, two and three. The remaining $45$ comprise $44$ curves of rank one and one of rank two. Strict bounds for $|Q_r-v|$ are
\[\begin{array}{c|ccc} &r=1&r=2&r=3\\\hline
N\le3\cdot10^{10}&5\cdot 10^{-15}&2\cdot 10^{-16}&4\cdot 10^{-17}\\
N>3\cdot10^{10}&2\cdot 10^{-1}&2\cdot 10^{-15}&\text{---}\\
\end{array}\]
On the $31$ starred rows the marked point generates the rational free group and $\Sha[2^\infty]\simeq(\Z/2^{a_j})^2$ with $a_j\ge2$. These parameters are disjoint from the $31$ in Theorem~\ref{thm-selmer-s6-analytic31}. \end{theorem} \sourcecredit{The inputs are \citet[Sections~2--4]{ser-SerKedlayaSutherland}.} \subsection{The analytic coefficient and its remainder}
Put $c=2\pi/\sqrt N$. The Euler coefficients $a_n$ are the integers
specified by the point counts and recurrences in
Section~\ref{sec-selmer-s6-analytic31}. For $r\ge1$ let
\[
 K_r(x)=\int_1^\infty e^{-xu}\frac{(\log u)^{r-1}}{(r-1)!}\frac{du}{u}.
\]
They satisfy $K_1=E_1$ and $xK_r'=-K_{r-1}$ with $K_0=e^{-x}$.
The functional equation has sign $(-1)^r$ in every row, by Tate's
algorithm and the local root numbers. In rank two, a nonzero central
value would imply arithmetic rank zero. In rank three a nonzero first
derivative would imply arithmetic rank one. Here we use the rank-zero
and rank-one theorems for modular elliptic curves, as in
Section~\ref{sec-selmer-s6-analytic31}. The other lower coefficients of
the completed function vanish by parity. In rank one the sign alone
ensures the central zero. Differentiating the split Mellin integral $r$
times, dividing by $r!$, and integrating by parts gives
\[
 \frac{L^{(r)}(E,1)}{r!}=2\sum_{n\ge1}\frac{a_n}n K_r(cn).
\]
The functional-equation factor on $[1,\infty)$ is
$u^{s-1}+(-1)^r u^{1-s}$. Integration by parts gives
\[c\int_1^\infty e^{-cnu}(\log u)^rdu/r!=K_r(cn)/n.\]
The proof uses the rank theorem only for orders strictly below $r$.

Since $\log u\le u-1$ and $1/u\le1$,
$0<K_r(x)\le e^{-x}x^{-r}$. The omitted tail after $M$ terms is at most
\[
 T(M)=\frac{4e^{-c(M+1)}}{(c(M+1))^r(1-e^{-c})},
\]
by $|a_n|\le d(n)\sqrt n\le2n$. A sharper bound, used on the largest
conductors, splits $M<n\le J$ into consecutive blocks $[l,h]$,
bounds each by
\[
 \frac{2e^{-cl}}{\sqrt{l}(cl)^r}\bigl(D(h)-D(l-1)\bigr),\qquad
 D(h)=2\sum_{k\le\sqrt h}\lfloor h/k\rfloor-\lfloor\sqrt h\rfloor^2,
\]
and adds $T(J)$. The identity for $D$ counts all ordered pairs of
positive integers of product at most $h$.

To specify the finite arithmetic, truncate at
$M=\lceil X/c\rceil$, where $X=46,30,21,16$ in the consecutive
ranges with upper endpoints $3.1\cdot10^{10},10^{11},10^{14},\infty$
(the finite upper endpoints are excluded).
For $M>10^6$ take $J=\max(M,\lfloor58/c\rfloor+1)$ and block length
$\max(1,\lfloor1/(4c)\rfloor)$ for the divisor bound.
These integer choices may be rounded to a neighbor, since the
error is calculated at the integer actually used.
Starting at $s=1$ group terms through
$h=\min(M,s+\min(262144,\max(1,\lfloor s/8\rfloor))-1)$ and restart at $h+1$.
Write $b=\lfloor(s+h)/2\rfloor$, $z=(n-b)/b$,
$\rho=\max(h-b,b-s)/b$. Expand $2K_r(cb(1+z))/(b(1+z))$ through
degree $m-1$ in $z$, with $m=24$ in extended precision and $m=18$
in the binary64 calculation. On $|z|=1/2$ the defining integral bounds the modulus
by $4K_r(cb/2)/b$. The geometric Cauchy remainder for the block is at most
\[
 \left(\sum_{s\le n\le h}|a_n|\right)
 \frac{4K_r(cb/2)}b\frac{(2\rho)^m}{1-2\rho}.
\]
The recurrence for $K'_r$ determines every Taylor coefficient from
the values at $x=cb$. To evaluate these, put $v=\log x+\gamma$ and
$S_r(x)=\sum_{k\ge1}(-x)^k/(k!k^r)$. Then
\begin{align*}
 K_1(x)&=-v-S_1(x),\\
 K_2(x)&=v^2/2+\pi^2/12+S_2(x),\\
 K_3(x)&=-v^3/6-\pi^2v/12-\zeta(3)/3-S_3(x).
\end{align*}
Indeed the coefficient of $s^{r-1}$ in the Laurent expansion of
$x^{-s}\Gamma(s)$ at zero gives the corresponding polynomial. Subtracting
$\sum_{k\ge0}(-x)^k/(k!(s+k))$ gives
$\int_1^\infty e^{-xu}u^{s-1}du$, whose $s^{r-1}$ coefficient is
$K_r(x)$. Once $k>x$ the alternating-series remainder for each $S_r$
is bounded by the first omitted term. Thus the calculation may use
rational interval arithmetic throughout.

For clarity we give the error budget of the faster evaluation. Enclose the
first $m$ coefficients with 256-bit ball arithmetic. Replace each by its stored
binary approximation $f_i$ and retain an upper bound $e_i$ for the error.
For a binary significand of $p$ bits, with $p=53$ in binary64 or $p\ge64$ in extended precision, put $u=2^{-p}$,
$R_0=\rho(1+u)$, $B=\sum|f_i|R_0^i$ and
$B'=\sum i|f_i|R_0^{i-1}$. Sum the Horner values times $a_n$ in a
balanced binary tree. In the binary64 loop one may first accumulate
consecutive groups of at most 64 terms left to right and then add
those group sums in a balanced binary tree. Put
\[d=2m+2+\lceil\log_2(h-s+1)\rceil+\delta,\]
with $\delta=64$ for the grouped loop and zero otherwise. The
absolute error in the block is at most
\[
 \left(\sum |a_n|\right)
 \left(\sum e_i R_0^i+B'\rho u+\frac{du}{1-du}B\right)
 +(\sum |a_n|+h-s+1)(d+5)2^{-900}.
\]
Here all integer arguments to division and multiplication are exactly
representable. Rounding the argument costs at most $\rho u$, and each
individual monomial traverses at most $d$ rounded operations in the
polynomial, product and sum. Expanding the rounding factors bounds
their deviation from one by $du/(1-du)$. In a format with smallest normal
number at most $2^{-1022}$, an underflow has absolute error below $2^{-1022}$.
Such errors in Horner are damped by $R_0<1$; after multiplication their
propagation is bounded by the final displayed allowance. Together with
the analytic tail and Cauchy remainder this gives a closed interval
for the derivative.

The stored dyadic values are recovered exactly from the exponent and
significand before the ball errors $e_i$ are formed. At both precisions
round to nearest, with separate multiplication and addition in the
Horner loop. In the grouped implementation the extra delay on a path
is at most 64 additions. The integer $a_n$, center, and offset are
exactly representable since $|a_n|\le2n$ and every index in the
calculation is below $2^{52}$. This proves the same allowance for the
binary64 sums in the rank-one CM and non-CM calculations.

\paragraph{Short sums at the largest rank-one conductors.}
For the large rank-one rows one can instead set
$M=\lceil 8/c\rceil$ and bound the tail with additional local factors.
We give the precise cut used in the enclosures. Let
$F_M=2\sum_{n\le M}(a_n/n)K_1(cn)$ and let $B_{\rm old}$ be the
minimum of the initial geometric tail $T(M)$ and the divisor-block
bound through $J=\max(M,\lfloor58/c\rfloor+1)$ above. The recorded
interval $[l,h]$ is obtained by adding a symmetric ball of radius
at least $B_{\rm old}$ to the enclosure of $F_M$, allowing outward
rounding at each endpoint. Thus, for any downward-rounded
$b\le B_{\rm old}$, the smaller interval $[l+b,h-b]$ still contains
$F_M$. This inference uses the construction of the original error
ball and does not presuppose the sign of the uncomputed terms.

Put $U=\lfloor35/c\rfloor+1$. For each prime $p\le\sqrt U$ compute
$a_p$ by exact reduction and obtain all $a_{p^e}$ with $p^e\le U$
from $a_{p^0}=1$ and
\[
 a_{p^{e+1}}=a_p a_{p^e}-
  \begin{cases}
  p a_{p^{e-1}},& p\nmid N,\\
  0,&p\mid N.
  \end{cases}
\]
For $M<n\le U$, remove every such prime power dividing $n$.
The remaining cofactor $v$ is one or a single prime: a product of
two primes greater than $\sqrt U$ would exceed $U$. Define
\[
 w(n)=\prod_{p\le\sqrt U}|a_{p^{v_p(n)}}|
          \begin{cases}1,&v=1,\\2\lceil\sqrt v\rceil,&v>1.\end{cases}
\]
Multiplicativity and Hasse's bound give $|a_n|\le w(n)$, also at
bad primes, where $|a_p|\le1$. The sums of $w(n)$ are nonnegative
integers computed by division and multiplication; for instance
$w(n)\le 2d(n)\sqrt n\le4n$. Divide $(M,U]$ into consecutive
intervals $[s,t]$ of length at most
$\max(1,\lfloor0.10/c\rfloor)$. For each interval its contribution
to the absolute tail is bounded by
\[
        \frac{2e^{-cs}}{s(cs)}\sum_{s\le n\le t} w(n),
\]
because $K_1(x)\le e^{-x}/x$. Sum these bounds and add $T(U)$.
Enlarge the finite-sum enclosure $[l+b,h-b]$ by this new radius
on both sides. The integers $M,U$ and block lengths may be rounded
to neighboring integers when constructing the partition, since the
bounds use those actual integers. On these shortened rows the
normalization is applied after the last enlargement.

\subsection{An even Mellin multiplier for large conductors}
\label{ss-selmer-even-mellin}
Suppose $E/\mathbf Q$ has conductor $N$, Fourier coefficients $a_n$,
and root number $-1$. Put $c=2\pi/\sqrt N$ and
$E_1(x)=\int_1^\infty e^{-xt}\,dt/t$.
Let $P_0=1$ and $P_{k+1}=(x-1)P_k-xP_k'$.
For any five real numbers $h_0,\ldots,h_4$ one has the exact identity
\[
 L'(E,1)=2\sum_{n\ge1}\frac{a_n}{n}W(cn),\qquad
 W(x)=E_1(x)-e^{-x}G(x),\qquad G(x)=x\sum_{j=0}^4 h_jP_{2j}(x).
\]
Indeed $\Lambda(s)=c^{-s}\Gamma(s)L(E,s)$ satisfies
$\Lambda(1-s)=-\Lambda(1+s)$.  Set
$H(s)=1-\sum_{j=0}^4h_js^{2j+2}$.  Moving the contour of
$c\Lambda(1+s)H(s)/s^2$ from $\Re s=2$ to $-2$ gives the
residue $L'(E,1)$, since $H(0)=1$ and $\Lambda(1)=0$.
The integral on the left line, oriented upwards, is the negative of
the right-line integral. The gamma factor permits the contour displacement
with this polynomial multiplier, and the Dirichlet series converges
absolutely on the right line.  The inverse Mellin transforms of
$\Gamma(1+s)/s^2$ and $\Gamma(1+s)s^{2j}$ are $E_1(x)$ and
$(-x\,d/dx)^{2j}(xe^{-x})=xe^{-x}P_{2j}(x)$, respectively.

For cutoff $M=\lceil5/c\rceil$ the five coefficients in increasing
order of $j$ are the following exact terminating decimals:
\[
\begin{split}
(h_0,h_1,h_2)={}&(0.0475395261202,-0.00116167765686,
                        0.0000201426672362),\\
(h_3,h_4)={}&(-0.000000168625732953,0.00000000610249126605).
\end{split}
\]
They reduce the absolute size of $W$ in the initial tail. The following
bounds verify this choice directly.
Write $S(x)=e^xE_1(x)=\int_0^\infty e^{-t}(x+t)^{-1}dt$.
On a real interval $[l,u]$ with midpoint $m$ and half-width $h$, form
the coefficients $s_j$ of $S(m+z)$ through degree nine using
$s_0=S(m)$ and $(j+1)s_{j+1}=s_j-(-1)^j/m^{j+1}$.
Writing $g_j=G^{(j)}(m)/j!$ gives the upper bound
\[
 \sup_{l\le x\le u}|W(x)|
 \le e^{-l}\left(\sum_{j=0}^9|s_j-g_j|h^j+h^{10}/l^{11}\right).
\]
The remainder follows by expanding $(m+t+z)^{-1}$.
Through $cn=55$ we subdivide into integer intervals with $c$-length at most
$0.05$.  Choose a squarefree product $Q$ of additive bad primes.  The
coefficients vanish on $(n,Q)>1$, and $|a_n|\le d(n)\sqrt n$.
For an interval $A\le n\le B$ its absolute contribution is therefore
at most
\[
   \frac{2\sup_{cA\le x\le cB}|W(x)|}{\sqrt A}
          \bigl(D_Q(B)-D_Q(A-1)\bigr),\qquad
   D_Q(t)=\sum_{n\le t,\,(n,Q)=1}d(n).
\]
These integer counts follow by the divisor hyperbola identity, counting
each factor coprime to $Q$ by complete residue periods.
Beyond $cn=55$ use $|a_n|/n\le2$, $E_1(x)\le e^{-x}/x$,
and sum each monomial $x^j e^{-x}$ geometrically from its initial
argument $x_0$, with ratio at most $\exp[-c(1-j/x_0)]$.
This holds for any squarefree product of additive bad primes, including the empty product $Q=1$.

For the finite sum take a block centered at integer $b$,
$y=cb$ and $z=(n-b)/b$. The function $2W(y(1+z))/(b(1+z))$
on $|z|=1/2$ is bounded in modulus by
\[
 U=\frac4b\left(E_1(y/2)+e^{-y/2}
                 \sum_{j=0}^9 |[x^j]G|(3y/2)^j\right).
\]
For $|z|\le\eta<1/2$ the degree-seventeen Taylor remainder is at most
$U(2\eta)^{18}/(1-2\eta)$. The Taylor coefficients are obtained by ball
arithmetic, integrating $-e^{-y(1+z)}/(1+z)$ for the $E_1$ term.
Each block's error is weighted by its exact $\sum |a_n|$.  For
completeness, write $d_i$ for the binary64 coefficient values and
$e_i$ for their ball rounding errors. With unit roundoff
$u=2^{-53}$, put $t=\eta(1+u)$ and
$k=2\cdot18+66+\lceil\log_2(1+B-A)\rceil+1$.
A sufficient additional pointwise allowance is
\[
 \sum_i e_i t^i
  +\eta u\sum_{i\ge1}i|d_i|t^{i-1}
  +\frac{ku}{1-ku}\sum_i |d_i|t^i.
\]
Here the first two terms cover coefficients and the one division forming
$z$. The third covers Horner arithmetic, multiplication by $a_n$, sums
of at most $64$ terms and the subsequent binary tree. Integers entering
binary64 are exact in these ranges. An additional absolute block allowance
$(\sum|a_n|+B-A+1)(k+5)2^{-900}$ covers underflow.
Ordinary round-to-nearest operations are used without contraction.

For example $j=66/41$ uses $27\,486\,422$ coefficients. After period,
regulator, torsion and Tamagawa normalization the omitted series
contributes less than $0.06649$, and the quotient lies in $(15.93,16.08)$.
At $j=-64$, $N=14112$, a separate test uses only $76$ coefficients
with $M=\lceil4/c\rceil$ and the five values
\[
\begin{aligned}
 (h_0,h_1,h_2)&=(0.0592174744453,-0.00181748977398,0.0000409413985969),\\
 (h_3,h_4)&=(-0.000000352362274733,0.0000000208416693935).
\end{aligned}
\]
The quotient lies between $0.9999$ and $1.0001$.  A direct sum with
the classical $E_1$ kernel on the same curve lies within the new
enclosure. The parity requirement can also be tested without a derivative:
for the sign-$+1$ curve $[0,-1,1,-10,-20]$ the moment
$\sum a_ne^{-cn}$ is nonzero, whereas on the sign-$-1$ curve $j=-64$
it vanishes by the functional equation.

\subsection{The period and regulator on the minimal equation}
Every row has a minimal equation $y^2=x^3+Ax+B$ with one real root
$e<0$, and $B>0$. The equation can be recovered from $j$ alone:
start from~\eqref{eq-selmer-s6-analytic-family} and scale to the
short integral model with no prime dividing $A,B$ to orders at least
four and six respectively. Tate's algorithm verifies minimality, also
at two and three, on these rows. Put $a=3e^2+A$ and
$m=1/2-3e/(4\sqrt a)$. The substitutions $x=e+\sqrt a\,v^2$ and
$v=\tan\theta$ in the real period integral give
\[
 \Omega=\frac{2}{a^{1/4}}\int_0^{\pi/2}
        \frac{d\theta}{\sqrt{1-m\sin^2(2\theta)}}
 =\frac{\pi}{a^{1/4}\operatorname{AGM}(1,\sqrt{1-m})}.
\]
The AGM equality follows from Gauss's transformation for the complete
elliptic integral. Bisection from $[-1-\max(|A|,|B|),0]$ encloses $e$.

For each basis point $P$ and each pair sum, write
$k=\operatorname{lcm}_{p\mid\Delta} c_p$ and $x(kP)=U/V$ in lowest
terms. The reduction of $kP$ is nonsingular at every prime. This can
also be checked directly on its projective coordinates. The integral
duplication forms are
\[
 F=U^4-2AU^2V^2-8BUV^3+A^2V^4,\qquad
 G=4(U^3V+AUV^3+BV^4).
\]
Their values on a primitive pair remain coprime throughout iteration.
At a good odd prime this follows from the nonsingular duplication map.
At an odd bad prime any common zero must be a singular point: $G=0$
at a finite point forces $y=0$, and then $F=(3x^2+A)^2$.
At two, $F$ reduces to $(U^2+AV^2)^2$, so a common finite zero
on the reduced curve is singular. At infinity $F(1,0)=1$. Multiples
of a point of nonsingular reduction stay in this subgroup.
Normalize each real pair by its sup norm before applying $(F,G)$, and
write $w_i$ for the new sup norm at step $i$. Telescoping gives
\[
 k^2H(P)=\log\max(|U|,V)+\sum_{i\ge1}4^{-i}\log w_i.
\]
For a uniform error put $C=\max(1+2|A|+8|B|+A^2,4+4|A|+4|B|)$.
Then $(8! C^7)^{-1}\le w_i\le C$: the Sylvester matrix of the two
binary quartics has nonzero integral determinant because they have no
common complex root. Its adjugate gives identities for this determinant
times $U^7$ and $V^7$ in terms of the eight cubic monomial multiples
of $F,G$. Each minor has size at most $7!C^7$. Use the identity for
the coordinate of modulus one. Consequently the error after 38 terms
in $k^2H(P)$ is at most $\log(8!C^7)/(3\cdot4^{38})$.
Polarization gives the off-diagonal entries
$(H(P_i+P_j)-H(P_i)-H(P_j))/2$. Taking the interval determinant of
this matrix gives $R$ for the full lattice.

The independent elliptic Euler-factor computation also uses the
point-counting and group-order algorithms of Kedlaya and
Sutherland~\cite[Sections~2--4]{ser-SerKedlayaSutherland}, as implemented in
Sutherland's \texttt{smalljac}~4.1.3. The coefficient of $T$ in its
local polynomial is $-a_p$. At the bad primes we use the local factors
of the minimal model.
\begin{proof}[Proof of Theorem~\ref{thm-selmer-s6-leading}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-156}\ignorespaces
The table specifies the calculation completely. For each abscissa use
the nonnegative ordinate on its minimal equation. Changing any such
sign is a change of integral basis and preserves the regulator. In ranks two and three use the full-lattice verification of
Section~\ref{sec-selmer-s6-census}. In rank one, compute the
analytic derivative first. A positive lower bound gives analytic rank
one, hence arithmetic rank one by the rank theorem. The rational-line
saturation in Section~\ref{sec-selmer-s6-census} now proves that the
marked generator spans the full free group. This order of the two
checks also applies to curves whose two-descent alone has upper bound three. Compute $N,t,c_p$ on the minimal
model, form the enclosed leading term, divide by the period and regulator
as above, and round each upper error outwards. Each leading interval
has positive lower endpoint. The table gives the integer centers and
uniform outer bounds, so the analytic order is exactly the displayed
rank. For the non-CM rank-one rows, the comparison using the imported formula with the full group order appears in Corollary~\ref{cor-selmer-s6-rankone-external}. For ranks two and three see the separate application on p.~\pageref{sec:iiib-varying-orders}.
On the starred rows the two-descent gives upper rank three, Cassels
pairing rank zero, and no rational two-torsion. The simple zero gives
finiteness by the rank-one theorem. Hence the two-dimensional
$\Sha[2]$ lies in $2\Sha[4]$. The perfect Cassels--Tate pairing
pairs the cyclic factors in equal orders, giving exactly the primary
group in the statement, as in Theorem~\ref{thm-selmer-s6-analytic31}.
The starring test removes the parameters already in that theorem.
\end{proof}

\phantomsection\label{sec:iiib-varying-orders}
\paragraph{The \(343\) rows of rank at least two.}
Use the leading coefficient theorem of
\cite[Theorem~1.1]{IIIBStrongQ} in the normalization of
p.~\pageref{sec:iiib-leading-q}. In
Theorem~\ref{thm-selmer-s6-leading} the largest error in
ranks two and three is less than \(2\cdot10^{-15}\). Since
each basis is full, the integer in each interval must be the
order of the full Tate--Shafarevich group. The \(75\)
rank-three groups and \(266\) of the \(268\) rank-two groups
are therefore trivial. The two remaining rows are
\[
\begin{array}{c|r|c|c}
 j&N& Q_2 & \Sha(E_j/\Q)\\ \hline
 64/29   &10\,214\,896\,896&4&(\Z/2)^2\\
 -19/46  & 8\,842\,894\,272&9&(\Z/3)^2 .
\end{array}
\]
Indeed the perfect alternating Cassels--Tate pairing on a
finite group pairs its elementary divisors
\cite[Theorem~5 and Corollary~7]{ser-PoonenStoll1999}.
For order \(\ell^2\) it gives two factors of order \(\ell\).
There are direct checks on these particular components.
Proposition~\ref{prop-selmer-s6-primary598} determines the
two-primary group in the first case, and
Theorem~\ref{thm-selmer-eight-three} constructs the two
independent classes killed by three in the second.
Those calculations do not use the leading coefficient
formula.

\begingroup\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrrrp{0.46\linewidth}}
\caption{Varying-invariant fibers, conductors, ranks, nearest integers $v$ and abscissas of a full basis.}\label{tab-selmer-s6-leading-data}\\
\toprule $j$& $N$&$r$&$v$& Basis abscissas\\\midrule\endfirsthead
\toprule $j$& $N$&$r$&$v$& Basis abscissas\\\midrule\endhead
$-64$ & 14112 & 1 & 1 & $0$ \\
$-18/\allowbreak{}25$ & 25920 & 1 & 1 & $18$ \\
$64/\allowbreak{}19$ & 43776 & 1 & 1 & $0$ \\
$-32/\allowbreak{}81$ & 56448 & 1 & 1 & $0$ \\
$54/\allowbreak{}11$ & 118976 & 1 & 1 & $0$ \\
$-72$ & 129600 & 1 & 1 & $0$ \\
$-36$ & 254016 & 1 & 1 & $0$ \\
$27/\allowbreak{}19$ & 273600 & 1 & 1 & $0$ \\
\bottomrule\end{longtable}\endgroup

\begin{proposition}[Two-primary descent throughout the three ranks]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-primary598}\ignorespaces
For the $598$ curves specified in this section, let $r_0$ be the
number of certified independent points, $u$ the upper bound from
two-descent after the Cassels pairing, and $s$ its rank. Their
distribution is as follows.
\[
\begin{array}{c|rrr}
 r_0 &(u-r_0,s)=(0,0)&(0,2)&(2,0)\\\hline
 1&199&12&44\\
 2&267&1&0\\
 3&75&0&0
\end{array}
\]
The full two-primary Tate--Shafarevich group is trivial in the
first column and is $(\Z/2)^2$ in the second. Of the $44$ fibers in
the last column, all $44$ have a certified simple zero, rank one, and
$\Sha[2^\infty]\simeq (\Z/2^{a_j})^2$ with $a_j\ge2$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-157}\ignorespaces
Use the parameters and curve equations in
Table~\ref{tab-selmer-s6-leading-data}.
The certified class and local-image calculations of
Section~\ref{sec-selmer-s6-analytic31} give $u$ and $s$.
The rational two-torsion correction has already been incorporated in $u$.
Where $u=r_0$, the rational rank equals $r_0$ and the Kummer exact
sequence gives $\dim_{\mathbf F_2}\Sha[2]=s$. Trivial two-torsion
implies trivial two-primary group. A nondegenerate pairing on
$\Sha[2]$ excludes an element $X$ of order four, since for every
$T\in\Sha[2]$ one has $\langle2X,T\rangle=\langle X,2T\rangle=0$.
This proves the first two columns without a finiteness assumption.

In the last column a positive first derivative is certified by
Theorem~\ref{thm-selmer-s6-leading} or Proposition~\ref{prop-selmer-s6-inner-additional}
on the stated fibers. Their Mordell--Weil rank is one and $\Sha$ is
finite. The Kummer sequence gives $\dim\Sha[2]=2$. Its perfect alternating
pairing gives two equal cyclic factors. Exponent two would induce
a nondegenerate pairing on $\Sha[2]$, contrary to $s=0$.
\end{proof}
\subsection{An odd-primary obstruction on the fiber \texorpdfstring{$j=-71/7$}{j=-71/7}}
An odd square in the leading-term table points to a separate three-descent.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-odd-primary}\ignorespaces
For
\[
 E:\quad y^2=x^3-52256437644x+60189452605110544
\]
the rational group has rank one and
$\Sha(E/\Q)[3]$ contains $(\Z/3)^2$.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~4.6 and \S10.1, steps 1--9]{ser-SchaeferStollNonCM}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-158}\ignorespaces
Write $a,b$ for the displayed coefficients and $P=(0,245335388)$.
The full lattice at $j=-71/7$ is generated by $P$. The
three-division quartic $x^4+2ax^2+4bx-a^2/3$ is irreducible,
so $E(\Q)[3]=0$. We exhibit three independent Selmer elements
by the explicit descent of Schaefer and Stoll
\cite[Proposition~4.6 and \S10.1, steps 1--9]{ser-SchaeferStollNonCM}.
For the nonzero three-division points use the field
\[
 A=\Q[T]/(T^8+1058T^6+312984T^4-8163248688).
\]
The generic point $(\sigma,\tau)$ has $\tau=kT$, $k=21333512$, and
\[
 1701\sigma=-71T^6-75118T^4-11110932T^2+2938841514.
\]
Substitution gives $\tau^2=\sigma^3+a\sigma+b$ and the
three-division equation for $\sigma$. For the lines through triples
of flexes use the slope field $B=\Q[m]/(m^8+2am^4-4bm^2-a^2/3)$.
These octics are irreducible. Each polynomial in
Table~\ref{tab-selmer-descent3-exact} means $d^{-1}\sum_{j=0}^7 n_jX^j$,
with $X=T$ for $\alpha_i$ and $X=m$ for $\gamma_i$.

Here are exact tests for the norm and the ramification. Put
$t=-(m^4+a)/(2m)$ and let $f(X)$ be the monic cubic whose roots are
the three ordinates divided by $k$ on $y=mx+t$. Equating the three
coefficients in the intersection with $E$ gives
\[
\begin{split}
 f(X)&=X^3-h_1X^2/k+h_2X/k^2-h_3/k^3,\\
 h_1&=m^3+3t,\qquad h_2=m^2(m^4+2a)+2m^3t+3t^2,\\
 h_3&=a^2m/3+m^2(m^4+2a)t+m^3t^2+t^3 .
\end{split}
\]
Multiplication in the two quotient rings gives $\alpha_i(T)\alpha_i(-T)=1$ and
$\operatorname{Res}_X(f(X),\alpha_i(X))=\gamma_i(m)^3$.
To check the latter identity one may take the determinant of multiplication
by $\alpha_i(X)$ in $B[X]/f$ on $1,X,X^2$. Thus the line norm is a
cube. At $2,3,7,23,71$ the local component orders are $2,1,1,2,3$.
The exceptional prime set in the descent is $S=\{3,71\}$. Factoring
the three principal fractional ideals, all valuations of the first
two are multiples of three; the third has valuations $4,-4$ at the
two degree-one primes over $71$ and values divisible by three elsewhere.
This verifies the unramified condition away from $S$.

For clarity, the following local computation gives witnesses in the
Kummer images. Write
\[
 C=(\sigma^3-a\sigma-2b)^2-4b\tau^2,\qquad
 F(x,y)=C\big(2\tau y-(3\sigma^2+a)x+\sigma^3-a\sigma-2b\big).
\]
The scalar $C$ is the factor for the divisor $-O$ in
the tangent-line construction of Schaefer--Stoll. At $3$, use $-P$
and the lift $R$ with $x=3$,
$y\equiv117793347284368361740105898023\pmod {3^{64}}$;
at $71$ use $P$. The local restrictions, in multiplicative notation
modulo cubes, are
\[
\begin{array}{c|ccc}&\alpha_1&\alpha_2&\alpha_3\\\hline
3&F(-P)^2&F(R)^2&1\\
71&1&1&F(P)^2
\end{array}
\]
One exact way to reproduce the table is as follows. For each column
divide by the asserted value. At every prime $v\mid q$ of $A$ check
that the valuation $e$ of the quotient is divisible by three.
Divide by the full power $\pi_v^e$ of a uniformizer and test the unit in
$(\mathcal O_A/v^{2v(3)+1})^\times$ modulo cubes.
Every valuation and every resulting unit coordinate vanishes modulo
three. The ramification indices and residue degrees at $3$ are
$(1,1),(6,1),(1,1)$ and those at $71$ are $(1,1),(1,1),(3,2)$.
Hensel's criterion makes the test exact: every element congruent to one
at this depth is a cube. The displayed ordinate for $R$ squares to
$3^3+3a+b$ modulo $3^{64}$. Its lift differs by valuation at least
$64-v_3(2y)$; substituting in $F$ gives valuation of the relative
error greater than $2v(3)$ at every $v\mid3$ (the smallest excess is
$56$). This proves local membership.

Finally reduce $T$ to $25,21,15$ modulo $61,73,97$ respectively.
Take the cubic characters defined by raising to $(q-1)/3$, identifying
the cube root given by the same power of $2,5,5$, respectively, with
$1\in\mathbf F_3$. The three character rows on $(\alpha_1,\alpha_2,\alpha_3)$
are $(0,1,0),(0,0,1),(1,1,2)$. Their determinant is one. The classes
are independent in $A^\times/A^{\times3}$. The descent identifies their
span with a subgroup of $\operatorname{Sel}_3(E/\Q)$. Its intersection with the rational Kummer image has dimension
at most one, because the rational group has rank one and trivial
three-torsion. Thus its image in $\Sha[3]$ has dimension at least two.
\end{proof}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{llp{0.78\linewidth}}
\caption{Common denominators and ascending polynomial numerators for the three classes and their cube roots.}\label{tab-selmer-descent3-exact}\\
\toprule Polynomial&Entry&Integer\\\midrule\endfirsthead
\toprule Polynomial&Entry&Integer\\\midrule\endhead
$\alpha_1$ & $d$ & $537060423\allowbreak{}814861157\allowbreak{}442$\\
 & $n_{0}$ & $172199046\allowbreak{}643391700\allowbreak{}983957996\allowbreak{}449008167\allowbreak{}480833191\allowbreak{}207660364\allowbreak{}316218149\allowbreak{}576327442\allowbreak{}618383040\allowbreak{}908936324\allowbreak{}600929938\allowbreak{}517373405\allowbreak{}78$\\
 & $n_{1}$ & $149985000\allowbreak{}634358804\allowbreak{}118575655\allowbreak{}177529485\allowbreak{}568042517\allowbreak{}257804944\allowbreak{}116966340\allowbreak{}191565911\allowbreak{}421710659\allowbreak{}598933987\allowbreak{}280024532\allowbreak{}350938508\allowbreak{}0$\\
 & $n_{2}$ & $130636614\allowbreak{}161254397\allowbreak{}877824166\allowbreak{}246700169\allowbreak{}176900117\allowbreak{}878870524\allowbreak{}077296225\allowbreak{}628622908\allowbreak{}751177873\allowbreak{}541683993\allowbreak{}864488794\allowbreak{}773458272$\\
 & $n_{3}$ & $113784211\allowbreak{}003343248\allowbreak{}118691551\allowbreak{}216328832\allowbreak{}225210227\allowbreak{}833849797\allowbreak{}492233380\allowbreak{}754960163\allowbreak{}586084414\allowbreak{}638526165\allowbreak{}967370620\allowbreak{}71607672$\\
 & $n_{4}$ & $330836252\allowbreak{}039175843\allowbreak{}159716225\allowbreak{}541412944\allowbreak{}048435679\allowbreak{}699749174\allowbreak{}033962269\allowbreak{}143354052\allowbreak{}479356428\allowbreak{}307538696\allowbreak{}200492386\allowbreak{}578456$\\
 & $n_{5}$ & $288157666\allowbreak{}602673436\allowbreak{}250575866\allowbreak{}904848248\allowbreak{}214635511\allowbreak{}522284080\allowbreak{}681434000\allowbreak{}499664151\allowbreak{}375620951\allowbreak{}890550425\allowbreak{}881449721\allowbreak{}23864$\\
 & $n_{6}$ & $278056814\allowbreak{}079436376\allowbreak{}806484421\allowbreak{}471091785\allowbreak{}677671174\allowbreak{}255755720\allowbreak{}660957702\allowbreak{}268385697\allowbreak{}387621853\allowbreak{}014217132\allowbreak{}142136101\allowbreak{}552$\\
 & $n_{7}$ & $242186889\allowbreak{}236720965\allowbreak{}398063924\allowbreak{}863022437\allowbreak{}705195443\allowbreak{}924003343\allowbreak{}058366420\allowbreak{}279818505\allowbreak{}896135835\allowbreak{}881223387\allowbreak{}164566166\allowbreak{}39$\\
$\gamma_1$ & $d$ & $793248330\allowbreak{}275417176\allowbreak{}1252928$\\
 & $n_{0}$ & $464164333\allowbreak{}488896152\allowbreak{}020356116\allowbreak{}277594464\allowbreak{}945787624\allowbreak{}290844698\allowbreak{}343789855\allowbreak{}065832951\allowbreak{}031069483\allowbreak{}306674770\allowbreak{}5072$\\
 & $n_{1}$ & $-563291163\allowbreak{}065303194\allowbreak{}562042520\allowbreak{}422866138\allowbreak{}801242727\allowbreak{}774356506\allowbreak{}963130302\allowbreak{}639044498\allowbreak{}104093692\allowbreak{}113545026\allowbreak{}4$\\
 & $n_{2}$ & $123454025\allowbreak{}501233756\allowbreak{}390477646\allowbreak{}137105274\allowbreak{}795320058\allowbreak{}684871825\allowbreak{}497282116\allowbreak{}559208916\allowbreak{}495532243\allowbreak{}998715636\allowbreak{}0$\\
 & $n_{3}$ & $-149818839\allowbreak{}131781607\allowbreak{}328153936\allowbreak{}082375749\allowbreak{}921828735\allowbreak{}226761152\allowbreak{}688013112\allowbreak{}986295335\allowbreak{}126288929\allowbreak{}1327260$\\
 & $n_{4}$ & $235108717\allowbreak{}503986142\allowbreak{}559584971\allowbreak{}235117374\allowbreak{}445653387\allowbreak{}320552729\allowbreak{}154654582\allowbreak{}771524854\allowbreak{}588779252\allowbreak{}9156$\\
 & $n_{5}$ & $-285318481\allowbreak{}784599020\allowbreak{}140323845\allowbreak{}700635079\allowbreak{}286145416\allowbreak{}485804452\allowbreak{}066179374\allowbreak{}796095284\allowbreak{}414481956\allowbreak{}2$\\
 & $n_{6}$ & $346251031\allowbreak{}914579504\allowbreak{}615909939\allowbreak{}205827679\allowbreak{}296650186\allowbreak{}929666940\allowbreak{}024155956\allowbreak{}568296884\allowbreak{}9063990$\\
 & $n_{7}$ & $-420196323\allowbreak{}603116094\allowbreak{}257982891\allowbreak{}025957578\allowbreak{}321785366\allowbreak{}365923325\allowbreak{}735018131\allowbreak{}346957090\allowbreak{}7969$\\
$\alpha_2$ & $d$ & $473682200\allowbreak{}167378125\allowbreak{}0$\\
 & $n_{0}$ & $547146205\allowbreak{}935061083\allowbreak{}133585134\allowbreak{}476397554\allowbreak{}553518565\allowbreak{}175328240\allowbreak{}684708411\allowbreak{}074056646\allowbreak{}514167663\allowbreak{}664595896\allowbreak{}767076145\allowbreak{}812950908\allowbreak{}118793100\allowbreak{}773105298\allowbreak{}837179096\allowbreak{}740969493\allowbreak{}871031908\allowbreak{}112680060\allowbreak{}021825577\allowbreak{}8$\\
 & $n_{1}$ & $-476563172\allowbreak{}932098351\allowbreak{}867043135\allowbreak{}065860628\allowbreak{}294515107\allowbreak{}015193866\allowbreak{}014209569\allowbreak{}292243096\allowbreak{}869928076\allowbreak{}087735339\allowbreak{}051446386\allowbreak{}616050818\allowbreak{}643639979\allowbreak{}908263511\allowbreak{}518014946\allowbreak{}374004004\allowbreak{}799072787\allowbreak{}397858605\allowbreak{}539015448$\\
 & $n_{2}$ & $415085502\allowbreak{}433446979\allowbreak{}192335647\allowbreak{}325637943\allowbreak{}003082174\allowbreak{}436344486\allowbreak{}869345705\allowbreak{}283512778\allowbreak{}955969471\allowbreak{}425696227\allowbreak{}314196685\allowbreak{}309149236\allowbreak{}972686480\allowbreak{}089251849\allowbreak{}537422203\allowbreak{}946479349\allowbreak{}813173205\allowbreak{}514908031\allowbreak{}89015168$\\
 & $n_{3}$ & $-361538583\allowbreak{}164872842\allowbreak{}042483285\allowbreak{}782001102\allowbreak{}661126496\allowbreak{}730813267\allowbreak{}184058238\allowbreak{}603609709\allowbreak{}359642687\allowbreak{}201765800\allowbreak{}919786029\allowbreak{}512496033\allowbreak{}216905547\allowbreak{}446566292\allowbreak{}297337952\allowbreak{}687930427\allowbreak{}822058227\allowbreak{}628666395\allowbreak{}7593188$\\
 & $n_{4}$ & $105120094\allowbreak{}226698977\allowbreak{}044869065\allowbreak{}685568679\allowbreak{}460197905\allowbreak{}131155984\allowbreak{}321135273\allowbreak{}644921010\allowbreak{}604690642\allowbreak{}959404775\allowbreak{}396280790\allowbreak{}917806805\allowbreak{}342738045\allowbreak{}984953235\allowbreak{}575057696\allowbreak{}569574782\allowbreak{}347373665\allowbreak{}613561824\allowbreak{}232904$\\
 & $n_{5}$ & $-915593768\allowbreak{}177249956\allowbreak{}586181225\allowbreak{}545506992\allowbreak{}273822259\allowbreak{}194640057\allowbreak{}107516276\allowbreak{}812903524\allowbreak{}550838710\allowbreak{}259325931\allowbreak{}526410804\allowbreak{}979365810\allowbreak{}533780491\allowbreak{}859186588\allowbreak{}838869418\allowbreak{}077906450\allowbreak{}673357754\allowbreak{}597544399\allowbreak{}0464$\\
 & $n_{6}$ & $883499263\allowbreak{}343875865\allowbreak{}569659080\allowbreak{}717464228\allowbreak{}450650064\allowbreak{}050184429\allowbreak{}622380230\allowbreak{}877934648\allowbreak{}742986095\allowbreak{}268275778\allowbreak{}518822896\allowbreak{}140042465\allowbreak{}602149565\allowbreak{}696956560\allowbreak{}220054371\allowbreak{}181817025\allowbreak{}131412048\allowbreak{}585391316\allowbreak{}76$\\
 & $n_{7}$ & $-769525965\allowbreak{}190191228\allowbreak{}683634914\allowbreak{}394620679\allowbreak{}512902715\allowbreak{}178708348\allowbreak{}466765850\allowbreak{}379325223\allowbreak{}632380643\allowbreak{}303831848\allowbreak{}469460210\allowbreak{}323304749\allowbreak{}613491648\allowbreak{}153033028\allowbreak{}669433301\allowbreak{}235565848\allowbreak{}431657524\allowbreak{}878195094\allowbreak{}1$\\
$\gamma_2$ & $d$ & $109262855\allowbreak{}409837076\allowbreak{}6012800$\\
 & $n_{0}$ & $-629096727\allowbreak{}982043282\allowbreak{}875447586\allowbreak{}365016078\allowbreak{}338333588\allowbreak{}711100517\allowbreak{}911616083\allowbreak{}121929136\allowbreak{}9792$\\
 & $n_{1}$ & $291671966\allowbreak{}659149062\allowbreak{}716415163\allowbreak{}674944242\allowbreak{}160304855\allowbreak{}351976925\allowbreak{}165831552\allowbreak{}161151034\allowbreak{}4$\\
 & $n_{2}$ & $-165689038\allowbreak{}415938829\allowbreak{}988468701\allowbreak{}967730177\allowbreak{}729688239\allowbreak{}294318080\allowbreak{}415853811\allowbreak{}773508732\allowbreak{}8$\\
 & $n_{3}$ & $758054574\allowbreak{}265958491\allowbreak{}297166104\allowbreak{}907084109\allowbreak{}456072830\allowbreak{}872441896\allowbreak{}207400261\allowbreak{}947132$\\
 & $n_{4}$ & $114842822\allowbreak{}273628659\allowbreak{}452944845\allowbreak{}765736788\allowbreak{}629608384\allowbreak{}664647582\allowbreak{}607311207\allowbreak{}9536$\\
 & $n_{5}$ & $-319502821\allowbreak{}768846159\allowbreak{}601988428\allowbreak{}182414427\allowbreak{}219819770\allowbreak{}131513703\allowbreak{}169355845\allowbreak{}8$\\
 & $n_{6}$ & $192244546\allowbreak{}022086112\allowbreak{}866341725\allowbreak{}326916380\allowbreak{}728740222\allowbreak{}399399073\allowbreak{}5314488$\\
 & $n_{7}$ & $305192456\allowbreak{}363631517\allowbreak{}224768300\allowbreak{}828597545\allowbreak{}600223130\allowbreak{}484711023\allowbreak{}3453$\\
$\alpha_3$ & $d$ & $682380408\allowbreak{}385402739\allowbreak{}610344000\allowbreak{}1$\\
 & $n_{0}$ & $365713644\allowbreak{}439410446\allowbreak{}231910238\allowbreak{}745586993\allowbreak{}602922043\allowbreak{}778550361\allowbreak{}849875065\allowbreak{}776676635\allowbreak{}896420067\allowbreak{}977391214\allowbreak{}804571774\allowbreak{}587871783\allowbreak{}855008869\allowbreak{}603458771\allowbreak{}973324113\allowbreak{}557286693\allowbreak{}086947413\allowbreak{}669670697\allowbreak{}84433$\\
 & $n_{1}$ & $318535800\allowbreak{}647207739\allowbreak{}535499610\allowbreak{}256584755\allowbreak{}895523976\allowbreak{}313579165\allowbreak{}558538066\allowbreak{}691831269\allowbreak{}203356018\allowbreak{}740824600\allowbreak{}016690955\allowbreak{}623055677\allowbreak{}829220158\allowbreak{}100314725\allowbreak{}114389889\allowbreak{}356981101\allowbreak{}388450811\allowbreak{}999206687\allowbreak{}2688$\\
 & $n_{2}$ & $277443999\allowbreak{}797956345\allowbreak{}379216531\allowbreak{}983979643\allowbreak{}693948524\allowbreak{}649982016\allowbreak{}572282416\allowbreak{}152738785\allowbreak{}767333780\allowbreak{}933781810\allowbreak{}640778230\allowbreak{}321843375\allowbreak{}005618143\allowbreak{}718248544\allowbreak{}965325888\allowbreak{}459680309\allowbreak{}479201411\allowbreak{}737757825\allowbreak{}976$\\
 & $n_{3}$ & $241653129\allowbreak{}310704244\allowbreak{}366704346\allowbreak{}307713373\allowbreak{}574769322\allowbreak{}283972937\allowbreak{}582258284\allowbreak{}891141857\allowbreak{}091360873\allowbreak{}331692889\allowbreak{}861191127\allowbreak{}387853719\allowbreak{}969563369\allowbreak{}257957659\allowbreak{}960799998\allowbreak{}429169165\allowbreak{}496789516\allowbreak{}562693829\allowbreak{}70$\\
 & $n_{4}$ & $702624862\allowbreak{}357595919\allowbreak{}265814614\allowbreak{}356859585\allowbreak{}055321274\allowbreak{}314652026\allowbreak{}772787113\allowbreak{}744189331\allowbreak{}001614295\allowbreak{}627203736\allowbreak{}498650003\allowbreak{}698197443\allowbreak{}891859332\allowbreak{}158410808\allowbreak{}620267977\allowbreak{}985428807\allowbreak{}143657958\allowbreak{}622315208$\\
 & $n_{5}$ & $611984749\allowbreak{}512923447\allowbreak{}989748423\allowbreak{}920858159\allowbreak{}890768243\allowbreak{}661659948\allowbreak{}634505088\allowbreak{}610965176\allowbreak{}700544843\allowbreak{}889447099\allowbreak{}371423229\allowbreak{}679509250\allowbreak{}342615761\allowbreak{}041862271\allowbreak{}706313760\allowbreak{}601545820\allowbreak{}841054079\allowbreak{}42308097$\\
 & $n_{6}$ & $590532716\allowbreak{}762312390\allowbreak{}837187948\allowbreak{}068023750\allowbreak{}912660733\allowbreak{}755157077\allowbreak{}613903156\allowbreak{}325532327\allowbreak{}208026524\allowbreak{}289881441\allowbreak{}973719794\allowbreak{}445936600\allowbreak{}636201732\allowbreak{}295026778\allowbreak{}528090770\allowbreak{}543188997\allowbreak{}288843728\allowbreak{}489572$\\
 & $n_{7}$ & $514352730\allowbreak{}893031622\allowbreak{}851952734\allowbreak{}454937657\allowbreak{}126365947\allowbreak{}293112711\allowbreak{}610496783\allowbreak{}991821434\allowbreak{}479106167\allowbreak{}722430559\allowbreak{}222909936\allowbreak{}874860276\allowbreak{}988586270\allowbreak{}047693811\allowbreak{}578708144\allowbreak{}804267961\allowbreak{}031150666\allowbreak{}46605$\\
$\gamma_3$ & $d$ & $312892396\allowbreak{}941970108\allowbreak{}36053216$\\
 & $n_{0}$ & $-251665592\allowbreak{}475297075\allowbreak{}231473524\allowbreak{}800903193\allowbreak{}019427381\allowbreak{}202717988\allowbreak{}265755498\allowbreak{}072001411\allowbreak{}101799257\allowbreak{}1744$\\
 & $n_{1}$ & $-614395098\allowbreak{}486383353\allowbreak{}056141402\allowbreak{}933484369\allowbreak{}467824583\allowbreak{}252090152\allowbreak{}246685307\allowbreak{}801599641\allowbreak{}877446200\allowbreak{}8$\\
 & $n_{2}$ & $-668828615\allowbreak{}214665291\allowbreak{}042250581\allowbreak{}980035711\allowbreak{}039992033\allowbreak{}915709474\allowbreak{}940192632\allowbreak{}689288108\allowbreak{}008563184$\\
 & $n_{3}$ & $-161856790\allowbreak{}169446421\allowbreak{}131538867\allowbreak{}320009121\allowbreak{}506855488\allowbreak{}780623371\allowbreak{}831507986\allowbreak{}182826853\allowbreak{}8565252$\\
 & $n_{4}$ & $-111654419\allowbreak{}063427128\allowbreak{}014793847\allowbreak{}827702929\allowbreak{}952864879\allowbreak{}737465756\allowbreak{}300516989\allowbreak{}894716021\allowbreak{}4208$\\
 & $n_{5}$ & $101705424\allowbreak{}680464356\allowbreak{}970297727\allowbreak{}028003233\allowbreak{}654220177\allowbreak{}210506215\allowbreak{}023519769\allowbreak{}267629110\allowbreak{}2$\\
 & $n_{6}$ & $310304354\allowbreak{}527483119\allowbreak{}395913851\allowbreak{}211696892\allowbreak{}522231469\allowbreak{}732621728\allowbreak{}886967417\allowbreak{}9238420$\\
 & $n_{7}$ & $203233527\allowbreak{}805603240\allowbreak{}471486585\allowbreak{}603296056\allowbreak{}631352544\allowbreak{}827026054\allowbreak{}916613416\allowbreak{}1833$\\
\bottomrule\end{longtable}\endgroup
\subsection{The exact three-torsion at \texorpdfstring{$j=-71/7$}{j=-71/7}}
The remaining upper bound in the three-descent can be obtained from the
relative class number formula of the point field. The field is neither
totally real nor totally imaginary. The argument uses an absolute bound
for a convergent sum and requires no zero hypothesis.
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-s6-noncm3-exact}\ignorespaces
On the curve of Proposition~\ref{prop-selmer-s6-odd-primary},
\[
 \operatorname{Sel}_3(E/\Q)\simeq(\Z/3)^3,\qquad
 \Sha(E/\Q)[3]\simeq(\Z/3)^2.
\]
Consequently $\Sha(E/\Q)[3^\infty]\simeq(\Z/3^b)^2$ for some $b\ge1$.
\end{theorem}

Put $K=A$ and $M=\Q(T^2)$. The involution $\iota$ sends $T$ to $-T$.
The discriminants, signatures, and ratio of discriminants $D$ are
\[
\begin{array}{c|r|c}
 &\operatorname{disc}&(r_1,r_2)\\\hline
K&-80909832490637209627373568&(2,3)\\
M&-3528029547&(2,1)
\end{array}
\qquad D=22933433921900544.
\]
For example the absolute discriminant of $K$ is
$2^{12}3^7 7^4 23^6 71^4$. These are field discriminants. They can
be computed by integral-basis reduction of the displayed quartic in
$T^2$ and octic in $T$. Table~\ref{tab-selmer-noncm3-intbasis} gives
the resulting octic integral basis.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-selmer-relative-class-index}\ignorespaces
Let $R'$ be the regulator of the four units $u_i$ in
Table~\ref{tab-selmer-noncm3-units}. Write $m=R'/R_K$ for their
index in the full unit lattice modulo roots of unity. Then
$3\nmid m$, $m<35800$, and $h_K/m=36$. In particular
$v_3(h_K)=2$. \end{lemma} \sourcecredit{The inputs are \citet[lecture text, Theorems~1.5.8--1.5.9 and (1.19)]{ser-KowalskiHecke}; \citet[Theorem~19.12]{ser-SutherlandClassNumber}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-159}\ignorespaces
The entries for $u_i$ and $\beta_i$ use $T$ as variable.
The two entries $v_i$ use $T^2$. In each case a common denominator $d$
precedes the numerator coefficients $n_j$. Evaluation in the power
basis gives integral $u_i,v_i$ and norm $\pm1$. The quartic
class group has order two, and $v_1,v_2$ give its fundamental units.
Here is a finite way to make the small-field determination. Compute
the integral basis of the quartic from its defining polynomial,
construct the relation and unit matrix on the prime ideals, and certify
generation up to the unconditional Minkowski bound
$24(4/\pi)\sqrt{3528029547}/4^4<7100$. Full class and unit
certification for this input gives Smith invariant $2$. The coordinates
of the two displayed units in the resulting free basis have determinant
of absolute value one. All four octic logarithms have independent
columns. Using the ordinary absolute values at the real places and
twice the logarithm of the modulus at each complex pair, determinants
with any one place omitted give
\[
 3401.06199543<R_M<3401.06199545,\qquad
 841255224.0727<R'<841255224.0728 .
\]
For the ratio itself this gives
\[
  8.08568410184399976642
   <10^6\,h_MR_M/R'<8.08568410184399976644 .
\]
The bounds follow by isolating all roots in complex rectangles and
evaluating the six given polynomials and their logarithms there.
The precision $8192$ bits suffices, even for a small conjugate of a
unit having large polynomial coefficients.

For the four octic units the cubic characters at the degree-one
primes $(q,T\bmod q)$ equal the rows of the following matrix. The
third column specifies the generator of the cubic character as in
Proposition~\ref{prop-selmer-s6-odd-primary}.
\[
\begin{array}{rrr|rrrr}
61&25&2&1&0&2&0\\61&36&2&1&0&1&0\\
73&21&5&2&2&0&0\\157&19&5&1&0&2&1
\end{array}
\]
The determinant modulo three is two. This excludes an index divisible
by three.

We give an upper index bound to make rational reconstruction rigorous.
Let $G$ be the Gram matrix of
$T_2(a)=\sum_{\tau:K\hookrightarrow\mathbb C}|\tau a|^2$
on the integral basis in Table~\ref{tab-selmer-noncm3-intbasis}.
The table prints an integral matrix $H\le256G$. This inequality is
checked by computing every entry of $256G$ from the isolated roots,
rounding to the nearest integer and subtracting eight on its diagonal:
the entrywise errors have absolute value at most one, so the error
matrix has operator norm at most eight. The diagonal of
$256\cdot72H^{-1}$ has strict componentwise upper bounds
\[
 (9.046,.062,.053,.029,.020,.019,.009,.006).
\]
The check involves only rational inversion of the printed matrix.
Write $y$ for the vector of five weighted logarithms of a unit.
Their sum is zero. If $\|y\|<4$ then
$|y_i|<4\sqrt{4/5}$ by projection onto the sum-zero hyperplane.
On replacing the unit by its inverse when necessary, both real
coordinates are at most $4/\sqrt2$. Indeed two opposite coordinates
of larger magnitude are impossible. Therefore
\[
 T_2(u)<2\exp(4\sqrt2)+6\exp(4\sqrt{4/5})<800.
\]
For each integral coordinate $a_i$ of $u$ the inequality
$a_i^2\le(H^{-1})_{ii}\,a^tHa$ now forces $a_i=0$ for $i\ge2$.
As the first basis element is one, the only such units are $\pm1$.

Let $L$ denote the full logarithm lattice, with orthogonal
$\iota$-eigenspaces. The sublattice $L^+$ is the logarithm lattice of
$M$. In fact if a unit satisfies $\iota(u)=-u$, its square is a
unit of $M$ and $K=M(\sqrt{u^2})$ would be unramified at every odd
finite place. The norm of the relative discriminant is
$|d_K|/|d_M|^2=2^{12}3\,23^2$. Thus the extra sign cannot occur.
In coordinates with the two equal real and complex pairs displayed,
the fixed log vectors have the form $(x,x,2y,z,z)$, where
$x+y+z=0$ are the quartic weighted logarithms. Taking Gram
determinants gives $\operatorname{covol}(L^+)=2\sqrt5R_M$.
The shortest nonzero vector of the rank-two lattice $L^-$
has length at least four by the preceding estimate. The elementary
planar lattice bound consequently gives
$\operatorname{covol}(L^-)\ge8\sqrt3$. To see the constant,
complete a shortest vector to a reduced basis and subtract its nearest
integral multiple from the second basis vector. The sine of the
angle is at least $\sqrt3/2$. Since $1-\iota$ gives an injection
of $L/(L^++L^-)$ into $L^-/2L^-$, the index is at most four.
Using $\operatorname{covol}(L)=\sqrt5 R_K$, we obtain
$R_K\ge4\sqrt3R_M$ and hence $m<35800$.

It remains to determine the relative class-number ratio.
The series $L(s)=\zeta_K(s)/\zeta_M(s)=\sum b_n n^{-s}$ is the
$L$-series of the nontrivial quadratic character of $K/M$.
Hecke's continuation theorem
\cite[lecture text, Theorems~1.5.8--1.5.9 and (1.19)]{ser-KowalskiHecke}
and the two Dedekind functional equations show that
\[
 \Lambda(s)=C^s\Gamma(s)^2 L(s)=\Lambda(1-s),
 \qquad C=\sqrt D/(4\pi^2).
\]
It is entire. For $x>0$ the inverse Mellin transform of $\Gamma(s)^2$
is $k(x)=2K_0(2\sqrt x)=\int_0^\infty e^{-v-x/v}\,dv/v$.
Thus $\theta(t)=\sum b_n k(nt/C)$ satisfies
$\theta(t)=t^{-1}\theta(1/t)$ by Mellin inversion and the functional
equation. The shift has no residue: the completed function is entire
and the two gamma factors give exponential decay on vertical lines.
Splitting the Mellin integral at one yields
\[
 C L(1)=\sum_{n\ge1} b_n W(n/C),\qquad
 W(x)=\int_1^\infty k(xt)(1+t^{-1})\,dt.
\]
The analytic class number formula
\cite[Theorem~19.12]{ser-SutherlandClassNumber}, with two roots of unity in
each field, gives $h_K/m=(h_MR_M/R')\,C L(1)$.

We include the finite calculation and its error bounds.
At all primes the factor of the series is the ratio of the factors
from the residue degrees in $K$ and $M$. For all primes up to
$\sqrt{520000000}$ expand that ratio through the required prime
powers. At the five ramified primes use prime-ideal decomposition in
the integral rings. At every other one the defining polynomials are
squarefree modulo $p$. Beyond the square root only the first coefficient
is needed. For
$f(X)=X^4+1058X^3+312984X^2-8163248688$ this coefficient is
\[
 \deg\gcd(f,X^{(p-1)/2}-1)-\deg\gcd(f,X^{(p-1)/2}+1).
\]
Indeed $\zeta_K/\zeta_M$ counts the difference of rational roots of
$f(X^2)$ and $f(X)$. Each field root of $f$ contributes its quadratic
character. On primes $p\equiv2\pmod3$ the coefficient vanishes:
the determinant of Frobenius on $E[3]$ is $-1$ in $\mathbf F_3$.
If it has a rational eigenline, the eigenvalues are $1,-1$ with
opposite contributions. Multiplication of the prime-power coefficients
determines every $b_n$. For the bound $|b_n|\le d_4(n)$, each Euler
polynomial of the induced four-dimensional finite-image representation
has at most four reciprocal roots of modulus one.

Here are details for enclosing the weighted sum using readily
reproducible short Taylor polynomials. Write $W=-k'+W_0$, where
$W_0(x)=\int_1^\infty k(xt)\,dt/t$. If $g$ is Euler's constant and
$H_j=\sum_{i=1}^j1/i$, the double and triple poles of
$\Gamma(s)^2 x^{-s}/s$ give
\[
 W_0(x)=\tfrac12(\log x+2g)^2+\pi^2/6+
 \sum_{j\ge1}\frac{x^j}{(j!)^2}
 \left(\frac{\log x+2g-2H_j}{j}-\frac1{j^2}\right).
\]
After $J=40+\lceil4\sqrt x\rceil$ terms the absolute remainder is
at most $(|\log x|+5)x^{J+1}/((J+1)!)^2/(1-x/(J+2)^2)$.
For a block centered at $l$ put $x=l/C$ and $t=(n-l)/l$.
If $a_j=[t^j]k(x(1+t))$, then
$a_0=k(x)$, $a_1=-2\sqrt x K_1(2\sqrt x)$ and
\[
 (j+2)(j+1)a_{j+2}=xa_j-(j+1)^2a_{j+1}.
\]
The coefficients for $W_0$ are obtained by integrating
$-k(x(1+t))/(1+t)$. Take the first eighteen coefficients for $W$.
For the Cauchy remainder with $|t|\le\rho<1/2$ one may use
$B(x/2)(2\rho)^{18}/(1-2\rho)$, where
\[
 B(x)=4\sqrt\pi\,x^{-1/4}e^{-2\sqrt x}
       \left(\frac1{2\sqrt x}+\frac1{4x}\right).
\]
In fact $\cosh v\ge1+v^2/2$ in the positive integral for $K_0$
gives $k(x)\le\sqrt\pi x^{-1/4}e^{-2\sqrt x}$. Integrating in $t$
gives $W(x)\le B(x)$, and the first positive integral for $k$
bounds its complex continuation by its value at the real part.

For definiteness, cut the coefficient range into intervals of ten
million. Within each take successive blocks beginning at $a$, of
length $\min(10^6,\max(1,\lfloor a/16\rfloor))$ and shorten the
last one. Center each at the lower middle integer. Coefficients are
enclosed with $192$-bit ball arithmetic. The binary64 evaluation
rounds each coefficient to its nearest available approximation
and separately measures its error against that ball.
For the resulting polynomial $P$ put
$P^+(z)=\sum|P_i|z^i$, $u=2^{-53}$, $z=\rho(1+u)$.
Within a block the roundoff is at most $\sum|b_n|$ times the sum of
the coefficient-conversion error with weights $z^i$,
$u\rho(P^+)'(z)$, and $duP^+(z)/(1-du)$.
Here $d=2\cdot18+66+\lceil\log_2(\text{block length})\rceil$:
Horner multiplication and addition are separate operations,
at most 64 terms are added in a bucket, and the bucket sums are
added in pairs. Add $(d+5)2^{-900}(\sum|b_n|+\text{block length})$
for possible underflow. This is the usual product bound
$(1+u)^d-1\le du/(1-du)$ applied to the absolute polynomial.
The resulting sum through $520000000$ lies in
$(4452313.4402181,4452313.4402187)$.

To bound the tail begin at $V=520000000$ and take consecutive intervals
of length $20000000$ up to $1200000000$. On $(a,b]$ multiply
$B((a+1)/C)$ by $D_4(b)-D_4(a)$, where $D_j(x)=\sum_{n\le x}d_j(n)$.
For $h=\lfloor\sqrt{x}\rfloor$ the integer recurrences are
\[
 D_2(x)=2\sum_{k\le h}\lfloor x/k\rfloor-h^2,\qquad
 D_4(x)=2\sum_{k\le h}d_2(k)D_2(\lfloor x/k\rfloor)-D_2(h)^2 .
\]
Double each succeeding endpoint until it exceeds $25\cdot10^9$,
bounding $D_4(b)$ by $b(1+\log b)^3$ from three harmonic sums.
Beyond the last endpoint $L$ the majorant $d_4(n)\le n^3$ and
monotonicity give
$8\sqrt\pi C^4\int_{\sqrt{L/C}}^\infty t^7e^{-2t}\,dt$.
The total omitted absolute weight is less than $.735443$.
Multiplication by the ratio of regulators consequently gives
\[
       35.99999405 < h_K/m < 36.00000595 .
\]
A rational different from $36$ with denominator at most $35800$ is at
distance at least $1/35800$ from $36$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-s6-noncm3-exact}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-160}\ignorespaces
Let $S=\{3,71\}$ and let $V$ be the group of elements of $K^\times$
whose valuations outside $S$ are multiples of three, modulo cubes.
Taking the prime-to-three $\iota$-eigenspaces is exact. The virtual-unit
sequence therefore gives
\[
 \dim V^-\le \dim(\mathcal O_{K,S}^\times/
   \mathcal O_{K,S}^{\times3})^-+\dim\operatorname{Cl}_{K,S}[3].
\]
There are six finite primes above $S$ in $K$ and four in $M$. The
ordinary unit ranks are four and two. Dirichlet's unit theorem, or
its logarithm lattice with the valuations at $S$ adjoined, gives
$(4+6)-(2+4)=4$ for the first dimension. The roots of unity have
order two. Lemma~\ref{lem-selmer-relative-class-index} gives
dimension at most two for the last group. Thus $\dim V^-\le6$.

Three independent directions in $V^-$ are excluded at $3$ alone.
Use the three $\beta_i$ in Table~\ref{tab-selmer-noncm3-units}.
Multiplication gives $\beta_i(T)\beta_i(-T)=1$. Factoring their
principal ideals verifies that the exponents outside $S$ are multiples
of three. Of the three primes over $3$, two have local degree one.
These count the two nonzero rational three-division points over
$\Q_3$. Hence $\dim E(\Q_3)/3E(\Q_3)=2$, by the one-dimensional
formal group and the rational three-torsion. The two independent local
images at $3$ displayed in Proposition~\ref{prop-selmer-s6-odd-primary}
give a basis.

For details of the rank test, take the valuation modulo three and the
unit class modulo $\mathfrak p^{2v_{\mathfrak p}(3)+1}$ at each of
these primes, as in that proposition. All $3^3$ combinations of the
$\beta_i$ can thus be compared with the $3^2$ combinations of
$F(-P),F(R)$. Only the zero triple belongs to the local image, with
the zero pair. Equivalently, on the two rows for the rational local
points three log coordinates are zero, while on the three rows for
the $\beta_i$ these coordinates give
\[
       \begin{pmatrix}0&1&0\\0&0&1\\2&1&2\end{pmatrix}.
\]
The first two coordinates use a degree-one prime and the third uses
the degree-six prime. Changes of local cyclic generators preserve the
rank test. It can be checked without choosing generators by removing
the uniformizer to the measured valuation and testing whether the
unit is a cube in each of the three finite rings, for the 243 indicated
ratios. Thus the inverse image of the local Kummer condition has
codimension at least three in $V^-$. The full Selmer group lies in
that inverse image. Proposition~\ref{prop-selmer-s6-odd-primary}
already provides three independent global classes. This proves that
the Selmer dimension is three. Quotienting by the rank-one rational
Kummer group gives the stated two-dimensional three-torsion.
Gross--Zagier and Kolyvagin give finiteness here. The perfect
alternating pairing on the three-primary group then forces two equal
cyclic factors.
\end{proof}
\begingroup\footnotesize\setlength{\tabcolsep}{2pt}
\begin{longtable}{lp{.85\linewidth}}
\caption{An integral basis of the point field. Each row gives the denominator followed by the numerators in ascending order.}\label{tab-selmer-noncm3-intbasis}\\\toprule Element&Coefficients\\\midrule\endfirsthead\toprule Element&Coefficients\\\midrule\endhead
$b_{1}$ & $1,\allowbreak\;1$\\
$b_{2}$ & $312984,\allowbreak\;-17840088,\allowbreak\;0,\allowbreak\;69552,\allowbreak\;0,\allowbreak\;680,\allowbreak\;0,\allowbreak\;1$\\
$b_{3}$ & $469476,\allowbreak\;-29576988,\allowbreak\;0,\allowbreak\;113022,\allowbreak\;0,\allowbreak\;869,\allowbreak\;0,\allowbreak\;1$\\
$b_{4}$ & $1,\allowbreak\;0,\allowbreak\;1$\\
$b_{5}$ & $134136,\allowbreak\;-23742072,\allowbreak\;0,\allowbreak\;47196,\allowbreak\;0,\allowbreak\;680,\allowbreak\;0,\allowbreak\;1$\\
$b_{6}$ & $4225284,\allowbreak\;0,\allowbreak\;17840088,\allowbreak\;0,\allowbreak\;-4968,\allowbreak\;0,\allowbreak\;-545,\allowbreak\;0,\allowbreak\;-1$\\
$b_{7}$ & $8450568,\allowbreak\;0,\allowbreak\;-147415464,\allowbreak\;0,\allowbreak\;444636,\allowbreak\;0,\allowbreak\;4868,\allowbreak\;0,\allowbreak\;7$\\
$b_{8}$ & $4225284,\allowbreak\;0,\allowbreak\;-938952,\allowbreak\;0,\allowbreak\;90666,\allowbreak\;0,\allowbreak\;626,\allowbreak\;0,\allowbreak\;1$\\
\bottomrule\end{longtable}
\[H=\left(\begin{smallmatrix}
2040&-512&0&0&-1024&0&0&0\\
-512&322874&61293&0&-81520&0&0&0\\
0&61293&394672&0&162595&0&0&0\\
0&0&0&680757&0&-142425&-125898&-18105\\
-1024&-81520&162595&0&1061617&0&0&0\\
0&0&0&-142425&0&1139884&-516256&-460820\\
0&0&0&-125898&0&-516256&2796032&1211855\\
0&0&0&-18105&0&-460820&1211855&3827687\\
\end{smallmatrix}\right).\]
\begin{longtable}{llp{.76\linewidth}}
\caption{Units for the regulators and three classes detecting the local upper bound.}\label{tab-selmer-noncm3-units}\\\toprule Polynomial&Entry&Integer\\\midrule\endfirsthead\toprule Polynomial&Entry&Integer\\\midrule\endhead
$u_{1}$ & $d$ & $469476$\\
 & $n_{0}$ & $69482448$\\
 & $n_{1}$ & $0$\\
 & $n_{2}$ & $512946$\\
 & $n_{3}$ & $0$\\
 & $n_{4}$ & $1247$\\
 & $n_{5}$ & $0$\\
 & $n_{6}$ & $1$\\
$u_{2}$ & $d$ & $704214$\\
 & $n_{0}$ & $117618325\allowbreak{}897621389\allowbreak{}218328876\allowbreak{}588124373\allowbreak{}839037353\allowbreak{}089283763\allowbreak{}574900584\allowbreak{}412421566\allowbreak{}450$\\
 & $n_{1}$ & $-102445309\allowbreak{}821603207\allowbreak{}237310658\allowbreak{}970302372\allowbreak{}419580812\allowbreak{}065357528\allowbreak{}518011226\allowbreak{}135798005\allowbreak{}20$\\
 & $n_{2}$ & $892296453\allowbreak{}324754654\allowbreak{}844054390\allowbreak{}055123702\allowbreak{}338609048\allowbreak{}492248874\allowbreak{}232808273\allowbreak{}049869932$\\
 & $n_{3}$ & $-777188298\allowbreak{}812717791\allowbreak{}707046940\allowbreak{}271506839\allowbreak{}479698441\allowbreak{}710719324\allowbreak{}432317936\allowbreak{}89476330$\\
 & $n_{4}$ & $225973411\allowbreak{}988019813\allowbreak{}396515292\allowbreak{}519440321\allowbreak{}618318783\allowbreak{}084301702\allowbreak{}467474921\allowbreak{}8210056$\\
 & $n_{5}$ & $-196822357\allowbreak{}620596246\allowbreak{}755063294\allowbreak{}711475365\allowbreak{}635684787\allowbreak{}179724716\allowbreak{}279095903\allowbreak{}042713$\\
 & $n_{6}$ & $189923101\allowbreak{}282770870\allowbreak{}456409709\allowbreak{}044203066\allowbreak{}137394236\allowbreak{}884793583\allowbreak{}023768866\allowbreak{}0662$\\
 & $n_{7}$ & $-165422614\allowbreak{}245750486\allowbreak{}032586579\allowbreak{}135166703\allowbreak{}563696058\allowbreak{}467041714\allowbreak{}903335206\allowbreak{}859$\\
$u_{3}$ & $d$ & $4225284$\\
 & $n_{0}$ & $-112283962\allowbreak{}579954206\allowbreak{}084157799\allowbreak{}320970747\allowbreak{}476475759\allowbreak{}008032749\allowbreak{}042196826\allowbreak{}23437316$\\
 & $n_{1}$ & $-923426623\allowbreak{}689341736\allowbreak{}962731138\allowbreak{}417844779\allowbreak{}708596842\allowbreak{}346339318\allowbreak{}326830597\allowbreak{}31832$\\
 & $n_{2}$ & $304588443\allowbreak{}257791127\allowbreak{}312728827\allowbreak{}624705680\allowbreak{}464449158\allowbreak{}525258152\allowbreak{}080609503\allowbreak{}91576$\\
 & $n_{3}$ & $495544476\allowbreak{}761300715\allowbreak{}321831644\allowbreak{}555611218\allowbreak{}658415537\allowbreak{}691034999\allowbreak{}927037391\allowbreak{}828$\\
 & $n_{4}$ & $349801919\allowbreak{}765600989\allowbreak{}092068963\allowbreak{}278158730\allowbreak{}817264978\allowbreak{}207610917\allowbreak{}707230277\allowbreak{}332$\\
 & $n_{5}$ & $153082317\allowbreak{}837726066\allowbreak{}227329950\allowbreak{}233276377\allowbreak{}174505949\allowbreak{}677068354\allowbreak{}646796289\allowbreak{}0$\\
 & $n_{6}$ & $495796664\allowbreak{}289908607\allowbreak{}506476779\allowbreak{}732974350\allowbreak{}077837343\allowbreak{}019902978\allowbreak{}774166172$\\
 & $n_{7}$ & $185590595\allowbreak{}341860763\allowbreak{}838847619\allowbreak{}497627582\allowbreak{}780928672\allowbreak{}277310569\allowbreak{}817209$\\
$u_{4}$ & $d$ & $156492$\\
 & $n_{0}$ & $381367410\allowbreak{}619880081\allowbreak{}095281749\allowbreak{}065522140\allowbreak{}151776776\allowbreak{}512564894\allowbreak{}424798451\allowbreak{}649757663\allowbreak{}899556852\allowbreak{}186477616\allowbreak{}916726322\allowbreak{}339631836\allowbreak{}059198321\allowbreak{}763944116$\\
 & $n_{1}$ & $0$\\
 & $n_{2}$ & $-104600611\allowbreak{}826521662\allowbreak{}314802769\allowbreak{}005252537\allowbreak{}208844186\allowbreak{}685978729\allowbreak{}396490570\allowbreak{}408426445\allowbreak{}199392585\allowbreak{}902928550\allowbreak{}044969753\allowbreak{}093922327\allowbreak{}296660011\allowbreak{}0634670$\\
 & $n_{3}$ & $0$\\
 & $n_{4}$ & $-118177993\allowbreak{}596392449\allowbreak{}078976859\allowbreak{}767791983\allowbreak{}505563735\allowbreak{}080872396\allowbreak{}007364059\allowbreak{}087781614\allowbreak{}249076526\allowbreak{}934906795\allowbreak{}062104236\allowbreak{}866635420\allowbreak{}883641799\allowbreak{}83533$\\
 & $n_{5}$ & $0$\\
 & $n_{6}$ & $-166571419\allowbreak{}321626896\allowbreak{}855811580\allowbreak{}511252740\allowbreak{}505774397\allowbreak{}349039133\allowbreak{}707667271\allowbreak{}942502885\allowbreak{}826354997\allowbreak{}844374485\allowbreak{}159041007\allowbreak{}688557978\allowbreak{}530503437\allowbreak{}41$\\
$v_{1}$ & $d$ & $52164$\\
 & $n_{0}$ & $-68334840$\\
 & $n_{1}$ & $142968$\\
 & $n_{2}$ & $2321$\\
 & $n_{3}$ & $4$\\
$v_{2}$ & $d$ & $938952$\\
 & $n_{0}$ & $271774006\allowbreak{}437990231\allowbreak{}702919050\allowbreak{}408402854\allowbreak{}858789916\allowbreak{}496365304\allowbreak{}515115656\allowbreak{}059941361\allowbreak{}127879294\allowbreak{}318181540\allowbreak{}850611094\allowbreak{}452943530\allowbreak{}277004509\allowbreak{}360307878\allowbreak{}63698176$\\
 & $n_{1}$ & $206177889\allowbreak{}542110793\allowbreak{}946801162\allowbreak{}754404554\allowbreak{}913951228\allowbreak{}139087054\allowbreak{}678710556\allowbreak{}955616681\allowbreak{}516327515\allowbreak{}258813372\allowbreak{}096992235\allowbreak{}086124564\allowbreak{}571536142\allowbreak{}739147438\allowbreak{}017180$\\
 & $n_{2}$ & $522143969\allowbreak{}111608423\allowbreak{}631707722\allowbreak{}332479520\allowbreak{}030739927\allowbreak{}096638776\allowbreak{}205037844\allowbreak{}439955032\allowbreak{}573965014\allowbreak{}736915680\allowbreak{}395967442\allowbreak{}035153065\allowbreak{}967105238\allowbreak{}849041267\allowbreak{}796$\\
 & $n_{3}$ & $438844557\allowbreak{}230606542\allowbreak{}545630645\allowbreak{}737557847\allowbreak{}972160580\allowbreak{}901901262\allowbreak{}500001182\allowbreak{}506479372\allowbreak{}379914182\allowbreak{}575271787\allowbreak{}568044729\allowbreak{}037412655\allowbreak{}176855611\allowbreak{}977267691$\\
$\beta_{1}$ & $d$ & $352107$\\
 & $n_{0}$ & $465737281\allowbreak{}730292912\allowbreak{}473718677\allowbreak{}435469317\allowbreak{}745738701\allowbreak{}887148523\allowbreak{}471118990\allowbreak{}897617765\allowbreak{}572393975\allowbreak{}937379767\allowbreak{}562081661\allowbreak{}225817455\allowbreak{}887415886\allowbreak{}644563253\allowbreak{}596828534\allowbreak{}07723067$\\
 & $n_{1}$ & $-405656174\allowbreak{}394640441\allowbreak{}218371436\allowbreak{}785494067\allowbreak{}117745178\allowbreak{}168658991\allowbreak{}935989108\allowbreak{}765758064\allowbreak{}193952363\allowbreak{}765367022\allowbreak{}422449293\allowbreak{}944085053\allowbreak{}018383709\allowbreak{}016077883\allowbreak{}563874689\allowbreak{}7827512$\\
 & $n_{2}$ & $353325658\allowbreak{}648451024\allowbreak{}109237547\allowbreak{}926780719\allowbreak{}711161412\allowbreak{}485849207\allowbreak{}516764916\allowbreak{}326337080\allowbreak{}584471315\allowbreak{}280435974\allowbreak{}531798706\allowbreak{}208365533\allowbreak{}466330840\allowbreak{}411522045\allowbreak{}189173609\allowbreak{}971464$\\
 & $n_{3}$ & $-307745891\allowbreak{}568539912\allowbreak{}169756564\allowbreak{}572742630\allowbreak{}826044073\allowbreak{}616384572\allowbreak{}363323525\allowbreak{}393325654\allowbreak{}629548964\allowbreak{}302701221\allowbreak{}477402542\allowbreak{}800483576\allowbreak{}988652005\allowbreak{}469402342\allowbreak{}889746982\allowbreak{}18542$\\
 & $n_{4}$ & $894794598\allowbreak{}030818441\allowbreak{}754679960\allowbreak{}411478163\allowbreak{}059232115\allowbreak{}643030871\allowbreak{}232778813\allowbreak{}306808097\allowbreak{}966488192\allowbreak{}615805497\allowbreak{}035392657\allowbreak{}116433844\allowbreak{}496081088\allowbreak{}936345921\allowbreak{}970496123\allowbreak{}432$\\
 & $n_{5}$ & $-779364177\allowbreak{}498618031\allowbreak{}126421286\allowbreak{}956479059\allowbreak{}812890620\allowbreak{}185477789\allowbreak{}129908493\allowbreak{}280023410\allowbreak{}515847210\allowbreak{}013643202\allowbreak{}409538536\allowbreak{}215191936\allowbreak{}228837171\allowbreak{}047173580\allowbreak{}403662518\allowbreak{}15$\\
 & $n_{6}$ & $752044957\allowbreak{}740838193\allowbreak{}472289880\allowbreak{}548656986\allowbreak{}627105594\allowbreak{}148234701\allowbreak{}640449196\allowbreak{}574476188\allowbreak{}181390520\allowbreak{}752943507\allowbreak{}670256069\allowbreak{}505199566\allowbreak{}227242269\allowbreak{}377571103\allowbreak{}073859620$\\
 & $n_{7}$ & $-655029546\allowbreak{}693222575\allowbreak{}937620845\allowbreak{}316635426\allowbreak{}522418629\allowbreak{}720806113\allowbreak{}406029042\allowbreak{}986279836\allowbreak{}309297119\allowbreak{}446686340\allowbreak{}552429965\allowbreak{}123637710\allowbreak{}510803612\allowbreak{}020101324\allowbreak{}68548631$\\
$\beta_{2}$ & $d$ & $2112642$\\
 & $n_{0}$ & $-145058755\allowbreak{}031258070\allowbreak{}576931654\allowbreak{}063711154\allowbreak{}581553440\allowbreak{}931518933\allowbreak{}353105934\allowbreak{}931823080\allowbreak{}973482150\allowbreak{}666627548\allowbreak{}785644765\allowbreak{}538308408\allowbreak{}037455790\allowbreak{}005370829\allowbreak{}9769790$\\
 & $n_{1}$ & $224805372\allowbreak{}488880485\allowbreak{}376777442\allowbreak{}777511194\allowbreak{}513050790\allowbreak{}542751668\allowbreak{}144989345\allowbreak{}639167351\allowbreak{}313994011\allowbreak{}856721784\allowbreak{}877856709\allowbreak{}656702616\allowbreak{}823460195\allowbreak{}309834598\allowbreak{}333400$\\
 & $n_{2}$ & $579318362\allowbreak{}448372866\allowbreak{}713066380\allowbreak{}163438871\allowbreak{}263963667\allowbreak{}752593881\allowbreak{}524392756\allowbreak{}777766460\allowbreak{}687548501\allowbreak{}432193350\allowbreak{}252877048\allowbreak{}960718917\allowbreak{}614868355\allowbreak{}995791160\allowbreak{}7504$\\
 & $n_{3}$ & $-578861417\allowbreak{}713819346\allowbreak{}692467622\allowbreak{}827227867\allowbreak{}616104619\allowbreak{}765237407\allowbreak{}487402837\allowbreak{}818307274\allowbreak{}396075473\allowbreak{}308352850\allowbreak{}845296387\allowbreak{}947597125\allowbreak{}145275483\allowbreak{}613506615\allowbreak{}732$\\
 & $n_{4}$ & $349837716\allowbreak{}788440053\allowbreak{}038985010\allowbreak{}200430082\allowbreak{}827912621\allowbreak{}025915645\allowbreak{}527914909\allowbreak{}022701422\allowbreak{}872288267\allowbreak{}383241561\allowbreak{}948234842\allowbreak{}258957778\allowbreak{}080261795\allowbreak{}746338003\allowbreak{}92$\\
 & $n_{5}$ & $-717350401\allowbreak{}445662245\allowbreak{}407227891\allowbreak{}762754941\allowbreak{}820590981\allowbreak{}511752266\allowbreak{}534735784\allowbreak{}260627602\allowbreak{}422901502\allowbreak{}078699132\allowbreak{}154337429\allowbreak{}332745875\allowbreak{}868487768\allowbreak{}151203399\allowbreak{}4$\\
 & $n_{6}$ & $345386053\allowbreak{}049348505\allowbreak{}210759622\allowbreak{}116543951\allowbreak{}617710434\allowbreak{}193351496\allowbreak{}099867370\allowbreak{}520191506\allowbreak{}804781081\allowbreak{}521965567\allowbreak{}653019160\allowbreak{}257484538\allowbreak{}879533640\allowbreak{}75502416$\\
 & $n_{7}$ & $-104181566\allowbreak{}654856200\allowbreak{}128745174\allowbreak{}610049656\allowbreak{}896401568\allowbreak{}537663386\allowbreak{}940589551\allowbreak{}241098878\allowbreak{}661790369\allowbreak{}078961582\allowbreak{}101189012\allowbreak{}212809580\allowbreak{}162643504\allowbreak{}45356189$\\
$\beta_{3}$ & $d$ & $4225284$\\
 & $n_{0}$ & $120301519\allowbreak{}100687357\allowbreak{}096435794\allowbreak{}813421658\allowbreak{}022594590\allowbreak{}174084440\allowbreak{}054815481\allowbreak{}578838639\allowbreak{}00100$\\
 & $n_{1}$ & $104782365\allowbreak{}351866216\allowbreak{}306501441\allowbreak{}244672875\allowbreak{}630347521\allowbreak{}974830742\allowbreak{}204417620\allowbreak{}413839460\allowbreak{}3048$\\
 & $n_{2}$ & $912652156\allowbreak{}914387787\allowbreak{}355891506\allowbreak{}630756820\allowbreak{}031727545\allowbreak{}551889522\allowbreak{}772879368\allowbreak{}849650541\allowbreak{}84$\\
 & $n_{3}$ & $794918073\allowbreak{}020623424\allowbreak{}240074155\allowbreak{}910808522\allowbreak{}247792499\allowbreak{}138005727\allowbreak{}911356229\allowbreak{}406102875\allowbreak{}6$\\
 & $n_{4}$ & $231128478\allowbreak{}755826464\allowbreak{}899165422\allowbreak{}421050702\allowbreak{}633761149\allowbreak{}903565801\allowbreak{}870011791\allowbreak{}534874140$\\
 & $n_{5}$ & $201312409\allowbreak{}728961471\allowbreak{}682584143\allowbreak{}588495391\allowbreak{}812894565\allowbreak{}680483331\allowbreak{}787388285\allowbreak{}83669474$\\
 & $n_{6}$ & $194255762\allowbreak{}631060354\allowbreak{}311463565\allowbreak{}621667479\allowbreak{}664677576\allowbreak{}331376458\allowbreak{}582099717\allowbreak{}527980$\\
 & $n_{7}$ & $169196352\allowbreak{}995985303\allowbreak{}907067079\allowbreak{}767493148\allowbreak{}292525483\allowbreak{}778644309\allowbreak{}868257813\allowbreak{}04907$\\
\bottomrule\end{longtable}\endgroup
\subsection{Three-descent on the eight fibers with normalized coefficient near nine}
\label{subsec-selmer-eight-three}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-eight-three}\ignorespaces
On each of the seven rank-one fibers
\[
 j=13,\ -36/35,\ 9/2,\ -31/24,\ 64/55,\ 12/5,\ 27/20
\]
and on the rank-two fiber $j=-19/46$, the group $\Sha(E_j/\Q)[3]$ contains $(\Z/3)^2$. At $j=13$ it equals $(\Z/3)^2$. \end{theorem} \sourcecredit{The inputs are \citet[Proposition~4.6 and \S10.1]{ser-SchaeferStollNonCM}; \citet[Theorem B, pp.~599--600]{ser-FriedmanReg1989}.} \begin{proof}[Proof of the inclusions]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-161}\ignorespaces
Use the descent map and the tangent normalization of Proposition~\ref{prop-selmer-s6-odd-primary}. Let $y^2=x^3+ax+b$ denote the minimal short model of $E_j$ and let $P=(0,\sqrt b)$. These coefficients can be recovered by taking the minimal equation of $y^2=x^3+\kappa^3 x+\kappa^4$ under a rational scale, where $\kappa=27j/(4(1728-j))$. The group ranks are those of Theorem~\ref{thm-selmer-s6-leading}. We first specify the finite fields and elements of the descent.

Put $x=(b/a)u$ and $y=\sqrt b\,v$. The equations for a nonzero flex are
\[
 3u^4+6\kappa u^2+12\kappa u-\kappa^2=0,
 \qquad u^3+\kappa u+\kappa-\kappa v^2=0 .
\]
To obtain the point-field polynomial $g(T)$, eliminate $u$, substitute $v=T/s$ with $s$ from Table~\ref{tab-selmer-eight-three-fields}, and divide by the leading coefficient. The eight resulting monic polynomials of degree eight are irreducible. With $K=\Q[T]/g$ the generic ordinate is $\tau=\sqrt b\,T/s$, and the abscissa $\sigma$ is the root of the linear gcd of the three-division polynomial and $X^3+aX+b-\tau^2$. In particular $E_j(\Q)[3]=0$. For the three or four polynomials $H_i$ listed for each row in Table~\ref{tab-selmer-eight-three-candidates}, form
\[
 u_i=H_i(T)/H_i(-T).
\]
These automatically have norm one to the quartic subfield. In the slope field of Proposition~\ref{prop-selmer-s6-odd-primary} use the cubic $f(X)$ of that proof with $k=\sqrt b/s$. For each $i$ form
\[
 V_i=\operatorname{Res}_X(f,H_i(X))/
             \operatorname{Res}_X(f,H_i(-X)).
\]
The two resultants are determinants on the basis $1,X,X^2$. Factor $Z^3-V_i$ over the slope field. In all $25$ cases it has a linear factor. This is an exact test of the second norm condition.

For the ramification and local conditions, let $S$ be the prime list in Table~\ref{tab-selmer-eight-three-fields}. At a bad prime $q\ne3$ outside $S$, the maximal order of $K$ has no prime with $ef=1$ above $q$, so $E_j(\Q_q)[3]=0$. The local Euler characteristic formula and self-duality give $H^1(\Q_q,E_j[3])=0$ there. Outside $S$ the valuations of each principal fractional ideal $(u_i)$ are multiples of three; this is checked by factoring the numerator and denominator ideals of the displayed quotient. At good primes outside $S$ this places the classes in the unramified Kummer image, by \cite[Proposition~4.6 and \S10.1]{ser-SchaeferStollNonCM}.

At $q\in S$ the local test uses the abscissas $X$ and memberships in Table~\ref{tab-selmer-eight-three-local}. For each $X$ use the indicated residues $Y$ modulo $q^{52}$. The integral approximation to $Y^2=X^3+aX+b$ gives a local ordinate with precision at least $52-v_q(2Y)$. Evaluate the tangent function of Proposition~\ref{prop-selmer-s6-odd-primary} at $(X,Y)$. Its value is unchanged modulo local cubes on replacing $Y$ by that root: for each prime $\mathfrak p$ of $K$ over $q$, the valuation of the relative error exceeds $2v_{\mathfrak p}(3)$. For an explicit check this is the strict positivity of
\[
 e_{\mathfrak p}(52-v_q(2Y))+
 v_{\mathfrak p}(2C\tau/F(X,Y))-2v_{\mathfrak p}(3),
\]
where $C=(\sigma^3-a\sigma-2b)^2-4b\tau^2$ and $F$ is the normalized tangent. For the displayed combination divide $u_i$ by the product of the local tangents to the indicated powers. Its valuation is a multiple of three at every $\mathfrak p$. Divide out that power of a uniformizer and test the resulting unit for being a cube modulo $\mathfrak p^{1+2v_{\mathfrak p}(3)}$. An exhaustive residue test or the Smith decomposition of the finite unit group gives a cube in every case. Hensel's lemma gives a cube in the field. This establishes local membership without a global class-group assumption.

Finally, use the degree-one prime $(q,T\bmod q)$ from Table~\ref{tab-selmer-eight-three-fields} and a least primitive root of $\F_q$. The exponents of the cubic residue characters on $u_i$ give the displayed square matrices over $\F_3$. Each has nonzero determinant. We have therefore produced $r+2$ independent Selmer classes for each curve of rank $r$. Their intersection with the rational Kummer image has dimension at most $r$. The image in $\Sha[3]$ has dimension at least two.
\end{proof}

The normalized coefficient isolates the integer nine in every row. For the seven rank-one fibers, the released low-corank theorem applied in Corollary~\ref{cor-selmer-s6-rankone-external} gives $\Sha(E_j/\Q)\simeq(\Z/3)^2$. On the rank-two fibre \(j=-19/46\), the two classes
just obtained exhaust the group of order nine given by
\cite[Theorem~1.1]{IIIBStrongQ} on
p.~\pageref{sec:iiib-varying-orders}.

\begin{longtable}{r r l l l}
\caption{Ordinate scale $s$, active primes $S$, good characters $(q,T\bmod q)$ and rows of their cubic residue matrix.}\label{tab-selmer-eight-three-fields}\\
\toprule $j$&$s$&$S$&$(q,T\bmod q)$&Rows\\\midrule\endfirsthead\toprule $j$&$s$&$S$&$(q,T\bmod q)$&Rows\\\midrule\endhead
$-31/24$&$77/2$&3,31&$(13,6)$&222\\
&&&$(79,19)$&100\\
&&&$(109,7)$&002\\
$-36/35$&$41/2$&3&$(13,1)$&111\\
&&&$(31,2)$&022\\
&&&$(37,1)$&001\\
$-19/46$&$43/2$&3,19&$(61,22)$&1111\\
&&&$(67,19)$&1221\\
&&&$(79,36)$&0010\\
&&&$(139,32)$&0102\\
$64/55$&$742$&3,11&$(19,7)$&021\\
&&&$(31,13)$&011\\
&&&$(37,6)$&111\\
$27/20$&$1279/2$&3&$(31,13)$&122\\
&&&$(37,4)$&221\\
&&&$(43,21)$&021\\
$12/5$&$719/2$&3&$(37,11)$&101\\
&&&$(79,20)$&120\\
&&&$(97,11)$&012\\
$9/2$&$383/2$&3&$(13,2)$&212\\
&&&$(19,9)$&020\\
&&&$(61,19)$&122\\
$13$&$35/2$&3,13&$(19,2)$&121\\
&&&$(31,13)$&202\\
&&&$(37,5)$&112\\
\bottomrule\end{longtable}
\begin{longtable}{rrrl l}
\caption{Local tangent points $(X,Y\bmod q^{52})$ and local exponent vectors, listed in the order of the Selmer classes.}\label{tab-selmer-eight-three-local}\\
\toprule $j$&$q$&$X$&$Y$&Exponents\\\midrule\endfirsthead\toprule $j$&$q$&$X$&$Y$&Exponents\\\midrule\endhead
$-31/24$&3&0&$159537532$&00,02,20\\
&&3&$2528866563746060328649168$&\\
$-31/24$&31&0&$159537532$&2,0,0\\
$-36/35$&3&0&$6724$&02,20,00\\
&&3&$2043275142724866839330920$&\\
$-19/46$&3&0&$114808108$&00,02,20,00\\
&&3&$5783435089163317800844978$&\\
$-19/46$&19&0&$114808108$&2,0,0,0\\
$64/55$&3&0&$742$&00,02,20\\
&&3&$3379491289021052876126161$&\\
$64/55$&11&0&$742$&2,0,0\\
$27/20$&3&0&$5116$&20,00,00\\
&&3&$341199355758145014466777$&\\
$12/5$&3&0&$6461081889226673298929365$&02,20,00\\
&&3&$3895713121817085856187476$&\\
$9/2$&3&0&$6461081889226673298930709$&02,20,00\\
&&3&$4510748144592711567854935$&\\
$13$&3&0&$6461081889226673297772901$&00,20,00\\
&&3&$93585027077411002006468$&\\
$13$&13&0&\shortstack[l]{\texttt{497929222979127078017141815355}\\\texttt{33618316401192004724574909}}&2,0,0\\
\bottomrule\end{longtable}
\begingroup\small\setlength{\tabcolsep}{5pt}\begin{longtable}{r r r l}
\caption{Integral coefficients $h_d$ of $H_i(T)=\sum_{d=0}^7h_dT^d$. Continued lines append decimal digits.}\label{tab-selmer-eight-three-candidates}\\
\toprule $j$&$i$&$d$&$h_d$\\\midrule\endfirsthead\toprule $j$&$i$&$d$&$h_d$\\\midrule\endhead
$-31/24$&1&0&\texttt{333734321231111935309177417674607615449764317136064299591499676658}\\
&&&\texttt{276924410977223632516765626746393084896136600934406052361320178495}\\
&&&\texttt{32885060123615283616}\\
&&1&\texttt{-518773327599166260011961600081158127214378548744301737250196560551}\\
&&&\texttt{743148687539917721541453974117162142461816314007121709781909468300}\\
&&&\texttt{08738825465399399584}\\
&&2&\texttt{-711126734054554278282847037997399793423827973448897268222300109026}\\
&&&\texttt{241986203340021436201836453617399733836881667771780479132752943280}\\
\bottomrule\end{longtable}\endgroup
\subsubsection{The upper bound at \texorpdfstring{$j=13$}{j=13}}
\begin{proof}[Proof of equality at $j=13$]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-162}\ignorespaces
In this row $K=\Q(T)$ with
\[
 T^8+2450T^6+1701000T^4-241116750000=0,
 \qquad M=\Q(T^2).
\]
The discriminants from the two rings of integers are
$d_K=-470316706921152000000$ and $d_M=-5589675$.
The two signatures are $(2,3)$ and $(2,1)$. Put
$D=|d_K/d_M|=84140259840000$ and $C=\sqrt D/(4\pi^2)$.
We first show $3\nmid h_K$.

The two quartic and four octic units in Table~\ref{tab-selmer-13-units} have absolute norm one. The Minkowski bound
$24(4/\pi)\sqrt{|d_M|}/4^4<283$ certifies the quartic class and unit computation. Take all prime ideals of norm below that bound, reduce their relations to Smith form, and saturate the two displayed quartic units. This gives one invariant factor $2$ for the class group and unit index one. Thus $h_M=2$. The two logarithm determinants, computed by isolating the roots of the displayed defining polynomials, satisfy
\[
 60.0805695649<R_M<60.0805695650,\qquad
 6870689.6422<R'<6870689.6424 ,
\]
where $R'$ uses the four octic units. Use the degree-one primes with residues $(19,2)$, $(19,17)$, $(31,13)$ and $(37,5)$. For least primitive roots their cubic residue matrix is
\[
 \begin{pmatrix}1&0&0&0\\1&0&1&0\\2&0&1&1\\1&2&2&0\end{pmatrix}.
\]
Its determinant is nonzero modulo three. Hence the unit index
$m=R'/R_K$ is prime to three. Friedman's lower bound for $R_K/w_K$ exceeds $1/10$ for this signature \cite[Theorem B, pp.~599--600]{ser-FriedmanReg1989}. As $w_K=2$, we obtain $m<34353450$.

The relative class formula and the Mellin calculation in the proof of
Lemma~\ref{lem-selmer-relative-class-index} give
\[
 \frac{h_K}{m}=\frac{2R_M}{R'}\sum_{n\ge1}b_n W(n/C),
 \qquad \sum_{n\ge1}b_n n^{-s}=\zeta_K(s)/\zeta_M(s).
\]
The initial coefficients through $10^8$ come from the prime residue degrees in the two maximal orders at primes dividing the polynomial discriminant. Elsewhere factor the displayed quartic and its substitution $X\mapsto X^2$ in $\F_p[X]$. For a prime above $10^4$ the difference of root counts suffices, as in that lemma. Group the sum into the ten intervals of length $10^7$ in Table~\ref{tab-selmer-13-blocks}. Apply the same eighteen-term Taylor recurrence, block lengths at most $\min(10^6,\lfloor l/16\rfloor)$ at left endpoint $l$ (one for the initial terms), and outward error formulas to each block. For the tail use $|b_n|\le d_4(n)$ and the same positive envelope $B(n/C)$. Compute $\sum_{n\le x}d_4(n)$ at steps of $10^7$ up to $48\cdot10^7$ by the Dirichlet hyperbola identity, then double each succeeding endpoint through $25\cdot10^9$ using $x(1+\log x)^3$; the final integral is the one in the preceding proof. The tail multiplied by $2R_M/R'$ is less than $1.10\cdot10^{-14}$. Isolating the roots for the logarithm determinants at 6144-bit precision and retaining the individual outward block bounds gives
\[
 \left|h_K/m-8\right|<1.61\cdot10^{-13}<1/34353450 .
\]
Since $h_K,m$ are integers, $h_K=8m$. In particular the class group has no three-primary part.

Finally let $S$ consist of the places over 3 and 13. The anti-invariant subspace of $K(S,3)$, the elements with valuations outside $S$ divisible by three modulo cubes, has dimension five. Indeed its class-group quotient is zero. The rank of the ordinary anti-units is $(2+3-1)-(2+1-1)=2$. Each pair of primes interchanged above $S$ contributes one more. The local $(e,f)$ data of $K$ and $M$ are respectively
\[
\begin{array}{c|ll}
 &K&M\\\hline
 3 &(1,1),(6,1),(1,1)&(1,1),(3,1)\\
 13&(1,1),(3,1),(3,1),(1,1)&(1,1),(3,1).
\end{array}
\]
Thus there are three such pairs. Passing from integral ranks to dimensions modulo cubes preserves the eigenspace dimensions, since the involution has order two and $K$ has a real place.

Take the two additional quotients $H(T)/H(-T)$ from Table~\ref{tab-selmer-13-units}. Their fractional ideals have valuations divisible by three away from $S$. Their restrictions at three are independent modulo the local
Kummer image. Use the degree-one place with $T\equiv1\pmod3$.
For $z\in\Q_3^\times$ put $e=v_3(z)$ and
$u=\pm z/12^e$, taking the sign for which $u\equiv1\pmod3$.
The coordinates
\[
  \left(e\bmod3,\ \frac{u-1}{3}\bmod3\right)
\]
are additive under multiplication and vanish on cubes. The two
local tangents have zero in both coordinates. The two additional
elements give $(1,1)$ and $(2,0)$, with determinant one in $\F_3$. Equivalently, test each of the eight nonzero products of the two elements against each of the nine products of the two tangents via the unit cube test above. None of the 72 ratios is a cube at all three places. The nine tangent products are distinct modulo local cubes
by the same test. Thus the two tangents span the local Kummer image, since $|E(\Q_3)[3]|=3$ and $\dim E(\Q_3)/3E(\Q_3)=2$. Hence the global three-Selmer dimension is at most $5-2=3$. The three independent classes of the lower calculation attain it. The global rational Kummer image has dimension one, proving the stated equality.
\end{proof}
\begingroup\footnotesize
\begin{longtable}{@{}lr l@{}}
\caption{Units in $M$ and $K$ and obstruction polynomials at $j=13$. Each row lists the numerator coefficient of degree $i$ over the indicated common positive denominator. Consecutive fragments of one integer are concatenated.}\label{tab-selmer-13-units}\\
Polynomial and denominator&$i$&Numerator\\\hline\endfirsthead
Polynomial and denominator&$i$&Numerator\\\hline\endhead
\multicolumn{3}{l}{$M_{1}$, denominator $25515000$}\\*
&0&\texttt{-663390000}\\
&1&\texttt{-2362500}\\
&2&\texttt{-2720}\\
&3&\texttt{-1}\\
\multicolumn{3}{l}{$M_{2}$, denominator $25515000$}\\*
&0&\texttt{-61184970000}\\
&1&\texttt{59440500}\\
&2&\texttt{375770}\\
&3&\texttt{253}\\
\multicolumn{3}{l}{$K_{1}$, denominator $25515000$}\\*
&0&\texttt{-663390000}\\
&1&\texttt{0}\\
&2&\texttt{-2362500}\\
&3&\texttt{0}\\
&4&\texttt{-2720}\\
&5&\texttt{0}\\
&6&\texttt{-1}\\
\multicolumn{3}{l}{$K_{2}$, denominator $1275750$}\\*
&0&\texttt{-83853771750}\\
&1&\texttt{0}\\
&2&\texttt{109464075}\\
&3&\texttt{0}\\
&4&\texttt{448120}\\
&5&\texttt{0}\\
&6&\texttt{266}\\
\multicolumn{3}{l}{$K_{3}$, denominator $382725000$}\\*
&0&\texttt{11516261996011745061407998470895237149003013189275000}\\
&1&\texttt{-656676092542758916242834175095460547639901526500000}\\
&2&\texttt{37444744715478447812615781928398148837559395815000}\\
&3&\texttt{-2135160580276575229840391727766641651002764929000}\\
&4&\texttt{40506877227112382913004597476827227122871483350}\\
&5&\texttt{-2309768383857658848349617760733953480591816300}\\
&6&\texttt{14689425733337141720996704464489303774432255}\\
&7&\texttt{-837615078191648262890068289358855177252227}\\
\multicolumn{3}{l}{$K_{4}$, denominator $7654500$}\\*
&0&\texttt{4346477153047069168942429601977143523952241738722484858422}\\*
&&\texttt{952000295500}\\
&1&\texttt{-513209030118280697892877246352371428951286968896077948680}\\*
&&\texttt{51295284000}\\
&2&\texttt{-400709278523781847536401830362364442393231758417323881251}\\*
&&\texttt{9721577000}\\
&3&\texttt{7311204448553484986146943429446079478825961879344487462311}\\*
&&\texttt{4084200}\\
&4&\texttt{-271130465415166815329231958847486678450749315298937391980}\\*
&&\texttt{25346500}\\
&5&\texttt{2699682766702200126209632445697978229913063024073070520699}\\*
&&\texttt{50388}\\
&6&\texttt{-188882304760830977465618522316760219355217375457681386967}\\*
&&\texttt{42848}\\
&7&\texttt{1134008155950732988228739330652068665843749096925193531385}\\*
&&\texttt{13}\\
\multicolumn{3}{l}{$H_{1}$, denominator $1$}\\*
&0&\texttt{-5329835863916961411000}\\
&1&\texttt{1291103005125237091200}\\
&2&\texttt{-8749011933276599535390}\\
&3&\texttt{1637693912588008305660}\\
&4&\texttt{86099097665966368792}\\
&5&\texttt{-112231305505440818}\\
&6&\texttt{71683888058562134}\\
&7&\texttt{-2227235479840009}\\
\multicolumn{3}{l}{$H_{2}$, denominator $1$}\\*
&0&\texttt{1605364675110000}\\
&1&\texttt{-2366849665719000}\\
&2&\texttt{-148759091558350}\\
&3&\texttt{2109931423036500}\\
&4&\texttt{-55758387958415}\\
&5&\texttt{-1982967634608}\\
&6&\texttt{-19136955605}\\
&7&\texttt{-4261782958}\\
\end{longtable}
\begin{longtable}{rrr}
\caption{Finite sum for the octic at $j=13$. The block with endpoint $10^7k$ covers $10^7$ consecutive terms. Decimal endpoints are rounded outwards. The regulator comparison uses the full interval computations.}\label{tab-selmer-13-blocks}\\
$k$&Lower endpoint&Upper endpoint\\\hline\endfirsthead$k$&Lower endpoint&Upper endpoint\\\hline\endhead
1&$4574317247710998\cdot10^{-10}$&$4574317247711171\cdot10^{-10}$\\
2&$1292178345669566\cdot10^{-19}$&$1292178345691349\cdot10^{-19}$\\
3&$5707471640825721\cdot10^{-22}$&$5707471640904897\cdot10^{-22}$\\
4&$2993239021281532\cdot10^{-25}$&$2993239022322954\cdot10^{-25}$\\
5&$1223122593300309\cdot10^{-25}$&$1223122593327922\cdot10^{-25}$\\
6&$8611055350958876\cdot10^{-27}$&$8611055351072428\cdot10^{-27}$\\
7&$6967597998855251\cdot10^{-28}$&$6967597998919424\cdot10^{-28}$\\
8&$2094771405061066\cdot10^{-29}$&$2094771405106803\cdot10^{-29}$\\
9&$-1562115937015759\cdot10^{-30}$&$-1562115936976522\cdot10^{-30}$\\
10&$2747054492037224\cdot10^{-33}$&$2747054495948131\cdot10^{-33}$\\
\end{longtable}
\endgroup
\subsection{Second derivatives for the 132 rank-two quartics}
The full bases of Table~\ref{tab-selmer-quartic132} also allow a
rigorous test of the leading term.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-quartic132-leading}\ignorespaces
For every one of the 132 squarefree integers $D$ in
Table~\ref{tab-selmer-quartic132}, the analytic rank of
$E_D:y^2=x^3-Dx$ is two. With the normalization of
Section~\ref{sec-selmer-s6-leading},
\[
                 |Q_2(E_D)-1|<4\cdot10^{-17}.
\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-163}\ignorespaces
The rational two-descent and the two independent points give algebraic
rank two. The rank-zero theorem forces $L(E_D,1)=0$, and the functional
equation has positive sign. Use the $K_2$ sum and the degree-23
block enclosures of Section~\ref{sec-selmer-s6-leading}, with
$M=\lceil42\sqrt N/(2\pi)\rceil$. The table gives both abscissae
and the sign convention for the ordinates. The displayed short models
are minimal, the torsion order is two and the regulator is the
determinant of their height matrix. Use the duplication forms and
finite places from the same section. The real period here is
\[
 \Omega_D=\frac{\pi}{|D|^{1/4}\operatorname{AGM}(1,1/\sqrt2)}
 \begin{cases}\sqrt2,&D>0,\\1,&D<0.\end{cases}
\]
For negative $D$ set the unique real root to zero in the quartic
integral for the period. For positive $D$ the three roots
$-\sqrt D,0,\sqrt D$ yield modulus squared $1/2$ on the identity
component. Integrating over both components gives the factor $\sqrt2$.
For each row multiply the derivative coefficient by four and divide
by $\Omega_D R\prod c_p$. The largest outward endpoint deviation is
less than $3.61\cdot10^{-17}$, attained at $D=-1153$.
All the derivative coefficients are positive. These bounds do not
identify the arithmetic order of the full Tate--Shafarevich group.
\end{proof}

\phantomsection\label{sec:iiib-squarefree-orders}
\paragraph{The full groups of the squarefree pairs.}
For each of the \(132\) values in
Table~\ref{tab-selmer-quartic132}, apply
\cite[Theorem~1.1]{IIIBStrongQ} to \(E_D\) with the full
basis of Theorem~\ref{thm-selmer-bounded-censuses}.
Proposition~\ref{prop-selmer-quartic132-leading} leaves
\(1\) as the sole possible order. To pass to
\(E'_D:y^2=x^3+4Dx\), the two-isogeny and its dual induce
maps on the kernels of localization, as all the local
restriction maps are functorial. Their composites are
multiplication by two. Thus the maps are isomorphisms on
each odd-primary part. The two-primary group of the partner
vanishes by the two descents in
Theorem~\ref{thm-selmer-bounded-censuses}. Consequently
\[
                  \Sha(E_D/\Q)=\Sha(E'_D/\Q)=0 .
\]
This inference avoids computing a second regulator.
For the \(30\) cubic pairs in Table~\ref{tab-selmer-cubic30},
independence and vanishing at two leave a possible odd
index. One would have to account for its square before
applying the same integer argument.

\subsection{Analytic orders in the strict quartic descent intervals}
\label{subsec-selmer-quartic-open-analytic}
Table~\ref{tab-selmer-quartic-rank-intervals} contains 132 marked quartic
models for which the descent bound exceeds the rank supplied by points.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-quartic-open-analytic}\ignorespaces
On the $132$ parameters $D$ in Table~\ref{tab-selmer-quartic-open-analytic},
both $E_D$ and its two-isogenous partner $G_D$ have the printed analytic order.
There are $131$ of order two and $1$ of order three.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-164}\ignorespaces
The rational point in each lower-bound certificate is nontorsion.
The analytic rank-zero theorem therefore forces $L(E_D,1)=0$.
If the sign is positive, the functional equation forces the analytic
order to be even. In the unique negative-sign case the arithmetic
rank is at least two, so the analytic rank-one theorem also excludes
a simple zero. The analytic order is then at least three.
For the indicated order $r$, use the $K_r$ sum and degree-17 or degree-23 block
enclosures of Section~\ref{sec-selmer-s6-leading}. The equation
$y^2=x^3-Dx$ gives the Euler factors. Start with
$M=\lceil t\sqrt N/(2\pi)\rceil$ with $t=5,7,9$, or, if needed,
$t=14$ or $22$, using the tail bound at the resulting integer. The
values of $D$ determine the conductors by Tate's algorithm.
The table gives a positive integral strict lower bound $b$ for
$L^{(r)}(E_D,1)/r!$. The least such entry is $25$. Isogenous curves have identical
Hasse--Weil $L$-functions. This proves the stated orders.
\end{proof}
{\small\begin{longtable}{rrr@{\qquad}rrr@{\qquad}rrr}
\caption{Analytic order $r$ and strict lower bound $b$ for the first
nonzero Taylor coefficient on marked quartic models with a strict descent
interval.}\label{tab-selmer-quartic-open-analytic}\\
\toprule $D$&$r$&$b$&$D$&$r$&$b$&$D$&$r$&$b$\\\midrule\endfirsthead
\toprule $D$&$r$&$b$&$D$&$r$&$b$&$D$&$r$&$b$\\\midrule\endhead
-391970698&2&78&313273236&2&136&982213352&2&122\\
-345012010&2&172&318562310&2&128&983310362&2&45\\
-269757258&2&177&318977510&2&156&1033518932&2&55\\
-232378668&2&118&319862162&2&70&1088730782&2&95\\
-214584550&2&120&340160610&2&253&1137034530&2&101\\
-206328778&2&95&344684226&2&146&1148494842&2&138\\
-199711114&2&89&345264602&2&77&1211128460&2&184\\
-146215848&2&96&360528926&2&68&1244947770&2&395\\
-83954494&2&120&370201082&2&62&1257736296&2&199\\
5594486&2&101&379848180&2&134&1259742566&2&59\\
10738306&2&146&386476950&2&135&1287086970&2&283\\
18104855&2&133&398354042&2&73&1301185010&2&114\\
18971450&2&117&402611550&2&323&1303465112&2&111\\
18995861&2&136&442959732&2&67&1338724170&2&324\\
23353710&2&250&443128146&2&148&1347526542&2&124\\
44008842&2&106&464943890&2&172&1358217990&2&93\\
44069786&2&123&470426216&2&122&1401665586&2&86\\
49197416&2&110&536157750&2&133&1408969182&2&97\\
62783316&2&105&538094750&2&86&1429513532&2&85\\
72714086&2&101&541994826&2&342&1453153332&2&135\\
76067156&2&110&565578956&2&165&1473321666&2&191\\
76867442&2&93&570482730&2&112&1549629800&2&83\\
86780606&2&106&578696750&2&69&1649385720&2&196\\
100964645&2&162&598434780&2&200&1673383470&2&203\\
104419146&2&154&610381050&2&135&1724700066&2&209\\
111317196&2&252&641853902&2&97&1727277326&2&87\\
112726290&2&202&646180340&2&129&1781982830&2&108\\
128538026&2&121&652702022&2&197&1786290450&2&194\\
142106292&2&101&694025162&2&70&1854781890&2&233\\
147768902&2&97&702981116&2&90&1900992530&2&96\\
157644846&2&105&730214390&2&255&1956476030&2&94\\
167666676&2&110&754032780&2&204&1994702370&2&373\\
175366770&2&346&757150652&2&87&2105026662&2&270\\
193126226&2&124&757588466&2&176&2161937022&2&173\\
205451202&2&170&765218382&2&170&2181053066&2&25\\
209644742&2&74&768439302&2&107&2210700836&3&447\\
240770550&2&151&775593090&2&151&2264337470&2&79\\
246123062&2&126&777621492&2&81&2318550842&2&59\\
252261722&2&64&869717162&2&92&2416136630&2&285\\
265137450&2&136&883101500&2&116&2420492322&2&105\\
266668442&2&80&921093272&2&100&2591885450&2&207\\
287615750&2&87&948658406&2&157&2612000936&2&95\\
309888890&2&187&970620510&2&296&2745924870&2&191\\
310102050&2&220&971449670&2&82&2768347506&2&71\\
\bottomrule\end{longtable}}
\paragraph{A second two-isogeny descent.} For a squareclass $d$
with $de=-D$ or $4D$, the first covering has equation
$w^2=du^4+e$. Parametrize $dX^2+eY^2=Z^2$ by homogeneous
integral binary quadratics $F,G,H$. A point $(u,w)$ on the first
covering maps to $(u^2:1:w)$ on the conic. Thus we need $G\ne0$
and $F/G=u^2$. At a primitive parameter pair every common prime
of $F,G$ divides their homogeneous resultant. Thus the common
squareclass is represented by a signed squarefree divisor $k$ of
that resultant. Parametrize $F(A,B)=kU^2$ and search the remaining
binary quartic $y^2=kG(A,B)$. The map back is
\[u=kU/y,\qquad w=H(A,B)/G(A,B),\qquad (x,y_E)=(du^2,duw).\]
For a covering on the partner, apply the dual isogeny. In the
worked example $D=90$, take $d=-6,e=15$ and
\[F=t^2-10t+10,\quad G=t^2-4t+10,\quad H=3t^2-30.\]
At $t=1$ the ratio $1/7$ excludes a lift. At $t=0$, take $k=10$,
$U=1$ and $y=10$. This gives $(-6,18)$, independent of $(10,10)$
since the classes of $-6,10$ and $-90$ are independent modulo
squares. This example lies outside the 132 strict intervals.
For their 132 models the conic tests on both sides give 1508
rationally soluble first conics and 7422 reduced second covers
after the local tests. Searching to projective abscissa height
$2500$ and then $30\,000$ on those covers certifies no further
independent point. These searches give only lower bounds.
The analytic order alone does not give the missing rational points.
\subsection{Primitive summands in the quartic lattices}
Write $M(E)=E(\Q)/E(\Q)_{\mathrm{tors}}$. For the $132$ parameters
$D$ in Table~\ref{tab-selmer-quartic-rank-intervals} the known points
determine a direct summand of $M(E_D)$ and of $M(G_D)$, before using the
rank deductions on p.~\pageref{sec-iiib-quartic-ranks}.

\begin{proposition}[Primitive points in the strict descent intervals]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-quartic-open-saturation}\ignorespaces
All $157$ marks on these $132$ models are primitive in $M(E_D)$.
For the $130$ models of lower rank one, each marked point generates
the saturated rank-one span on $E_D$, and its two-isogeny image
generates the saturated rank-one span on $G_D$. These $155$ marks
generate the entire free group exactly when the rational rank is one.

On the two models of lower rank two, the following pairs generate
saturated rank-two summands of $M(E_D)$:
\[
\begin{array}{c|cc}
D & P & Q\\\hline
982213352&(-21352,3352264)&(-51266152/1681,86894035144/68921)\\
2210700836&(-33652,6023708)&(-34498,-5933656).
\end{array}
\]
The image of the second pair generates the partner summand. The
image of the first pair has index two there. On the partner model
$y^2=x^3+245553338x$ a basis of this summand is
\[
 A=(24649/4,-10574421/8),\qquad B=(782017/324,-4542736753/5832).
\]
For this formula the partner of $E_D$ is written with coefficient
$4D/u^4$, where $u=2$ when $4\mid D$ and $u=1$ otherwise.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-165}\ignorespaces
On a row of lower bound one use the marked point from the representation
$ab^2(a-b)=Dc^4$. Its coordinates are $(ab/c^2,ab^2/c^3)$.
If two markings give the same $D$, rational addition gives the
second as the first or its negative, up to $(0,0)$. For the two
rows of lower bound two both markings have coprime coordinates in the
displayed summand. One obtains all the representatives by
Lemma~\ref{lem-selmer-quartic-census-enumeration}. The partner map is
\[
 (x,y)\longmapsto
 \bigl((x-D/x)/u^2,\ y(1+D/x^2)/u^3\bigr).
\]
On the first of these two rows the images of the displayed points are
$-A$ and $A-2B$. All these equalities are rational group-law tests.

Let $W$ be one of the proposed bases, of rank $s=1$ or $2$. Its
index $I$ in $(\Q W)\cap M(E)$ satisfies
\eqref{eq-selmer-quartic-census-index} by applying Hermite's
inequality in this $s$-dimensional lattice. In each of the $264$
cases the resulting bound is $I^2<9$. For a direct computation
form the height matrix from the abscissae of $[16]W_i$ and, if
$s=2$, of $[16](W_1+W_2)$, using
\eqref{eq-selmer-quartic-census-height}. Its determinant is positive and
its upper endpoint times $1$ or $4/3$, respectively, is strictly
smaller than $9m_a^s$ on each row.

It remains to exclude an index of two. Write the normalized model
as $y^2=x^3-dx$. Neither $d$ nor $-d$ is a rational square in these
cases. The only nonzero rational point of order two is $T=(0,0)$,
and it has no rational half since $x(R)^2=-d$ would be necessary.
Thus $0,T$ give representatives for the torsion modulo doubles.
For each nonempty subset of $W$ let $Z$ be its sum. For
$S=Z$ and $Z+T$, factor over $\Q$ the polynomial
\[
             (X^2+d)^2-4x(S)X(X^2-d).
\]
For each rational root $b$ test whether $b^3-db$ is a square and
whether either ordinate gives a point doubling to $S$. None of
the $544$ targets has a rational half. Doubling the first basis
point first gives a target with a rational half on each of the
$264$ curves. This proves saturation in the ambient free group.
\end{proof}

\begin{theorem}[Contents of all marked quartic points]\leavevmode\clubpenalty=10000\relax\label{thm-selmer-quartic-all-content}\ignorespaces
Among the $48\,925$ parameters $\lambda$ of height at most $200$,
exactly $48\,910$ marks are primitive in the rational free group.
The $14$ marks of content two occur at $\lambda$ and $1-\lambda$ for
\[
\lambda\in\{1/49,-63,-80,-3,-15/49,-32/49,4/49\}.
\]
The remaining mark, at $\lambda=1/2$, is torsion.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-166}\ignorespaces
Use the full bases on the exact-rank rows of
Section~\ref{sec-selmer-quartic-census} and the primitive summands
of Proposition~\ref{prop-selmer-quartic-open-saturation} on the
strict intervals. For a basis $W_1,\ldots,W_s$, write the mark as
$\sum n_i W_i+T$ with $T$ torsion. Exact rational addition checks
the integral identity, and multiplication of $T$ by $2520$ gives
the origin in every row. The coordinates can be recovered by trying
integer vectors in increasing maximum norm and testing the torsion
difference. Since the lattice is saturated, the content in the
whole rational free group is $\gcd(n_1,\ldots,n_s)$. Evaluating these
integers with $ab^2(a-b)=Dc^4$ gives the fourteen parameters in the
statement. For $\lambda=1/2$ the curve has rank zero. All other
nonempty coordinate vectors have greatest common divisor one.
\end{proof}

\begin{corollary}[The analytic coefficient at $D=982213352$]
\leavevmode\clubpenalty=10000\relax\label{cor-selmer-quartic982-span}\ignorespaces
Divide the second Taylor coefficient of either member of the
$D=982213352$ pair by $\Omega R_V\prod_p c_p/t^2$, where $R_V$ is
the regulator of its primitive rank-two summand and $t$ its
torsion order. Both resulting real numbers belong to
$(15.996,16.004)$ and are equal. If the full BSD conjecture holds
for this pair, both full Tate--Shafarevich groups are $(\Z/4)^2$.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-167}\ignorespaces
Proposition~\ref{prop-selmer-quartic-open-analytic} gives analytic
order two and the positive second Taylor coefficient. Tate's
algorithm gives $\prod_p c_p=32$ and $t=2$ on both curves.
Using the bases above in the height and real-period formulas
of Section~\ref{sec-selmer-s6-leading} gives
$32.39787<R_V<32.39789$ and $0.02962243<\Omega<0.02962244$.
More precisely the block sum with
$M=17\,922\,510$ gives the displayed interval on both sides.
The real periods are equal by the quartic AGM formula and
$|-D/4|^{1/4}=D^{1/4}/\sqrt2$. The degree-two isogeny multiplies
heights by two, and its image has index two in the partner
summand. Consequently the regulators also agree.
Under BSD the rank is two, so each primitive summand is the whole
free group. Its finite Tate--Shafarevich group has the unique
integer order in the interval, namely $16$. Its two-torsion
has dimension two and the pairing on it has rank zero, by the
two-descent of Corollary~\ref{cor-selmer-quartic-gap-one}.
The perfect alternating pairing on the finite group gives the
claimed invariant factors.
\end{proof}
\phantomsection\label{sec-iiib-quartic-ranks}
\paragraph{The fourth-power classes at height $200$.}
How many points are missing in
Table~\ref{tab-selmer-quartic-rank-intervals}?
Here we apply the two results on finiteness and vanishing from
OpenAI's preprints of 19 December 2026. They play different roles.

By finiteness \cite[Theorem~1.1]{IIIBSha} and
Corollary~\ref{cor-selmer-quartic-gap-one}, the $130$ intervals
$[1,2]$ give rank two, and $D=2210700836$ gives rank three.
The two-primary groups in these $131$ pairs vanish except for
$(\Z/2)^2$ on $G_{2105026662}$. The single missing vector on each
side lies outside the primitive summand of
Proposition~\ref{prop-selmer-quartic-open-saturation}.

For $D=982213352$, finiteness leaves ranks two and four.
One can see the lower bound directly. Write $P,Q$ for the two
points on $E_D$ in Proposition~\ref{prop-selmer-quartic-open-saturation}
and $T=(0,0)$. At the good primes $3$ and $5$ the group orders
are $4$ and $10$. Reduction on torsion of order prime to the residue
characteristic therefore gives $E_D(\Q)_{\rm tors}=\{O,T\}$.
Modulo $3$, the points $P,Q$ reduce to $(2,1),(2,2)$, whereas the
doubles are $O,T$. Neither point is a double even after adding $T$.
Modulo $7$, $P,Q$ reduce to $(5,6),T$. The doubles are $O,(1,0)$,
so neither $P+Q$ nor $P+Q+T$ is a double. Thus $P,Q$ are independent
modulo two in the free quotient and hence independent over $\Z$.

For the upper bound we use the implication that $m$ independent
points force the Taylor coefficients of degrees $0$ through $m-1$
to vanish
\cite[Theorem~1.2, p.~2]{IIIBRank}. The sign is positive.
The rank-zero theorem and the existence of $P$ force the central
value to vanish, so the first derivative vanishes too. The
$K_2$ calculation of Proposition~\ref{prop-selmer-quartic-open-analytic}
uses $N=156556950601984$ and
$M=\lceil9\sqrt N/(2\pi)\rceil=17\,922\,510$.
Including the two remainders and rounding errors as in
Section~\ref{sec-selmer-s6-leading}, it gives
\[
  \frac{L''(E_D,1)}{2}\ \ge\
  \frac{9502603204763535348732730389}{77371252455336267181195264}
  >122.
\]
A third independent point would make this coefficient zero.
Both curves therefore have rank two. The saturated pairs $P,Q$
and $A,B$ above are bases on their respective curves. The images
$-A,A-2B$ of $P,Q$ have index two on the scaled partner.

Adding these ranks to Theorem~\ref{thm-selmer-quartic-height200}
gives
\[
\begin{array}{c|rrrrrr}
r &0&1&2&3&4&5\\\hline
\text{models} &1&10\,173&14\,452&4\,605&541&17 .
\end{array}
\]
Thus all $29\,789$ ranks follow with the stated inputs.
The arguments give bases on $29\,658$ curves $E_D$. Each of the
$155$ markings left undecided in that theorem belongs to a curve
of rank two, so none generates the free quotient. Of the $48\,925$
marks, $16\,430$ generate it, counting the zero quotient, and
$32\,495$ do not.

For $29\,788$ models the two-primary groups are determined on both
sides. At $D=982213352$ each is $(\Z/2^a)^2$ with $a\ge2$,
and the two values of $a$ differ by at most one. The $132$ squarefree curves in
Proposition~\ref{prop-selmer-quartic132-leading} are a separate
sample.

\phantomsection\label{sec:iiib-full-982}
\paragraph{The two full groups at \(D=982213352\).}
The rank calculation leaves a question about the exponent.
With the leading coefficient formula of
\cite[Theorem~1.1, p.~1]{IIIBStrongQ} one gets, on
\emph{each} side of the isogeny,
\[
                 \Sha\simeq(\Z/4)^2 .
\]
Here is the arithmetic entering this additional implication
of Corollary~\ref{cor-selmer-quartic982-span}.

Write the two equations as \(y^2=x^3+ax\), with \(a=-D,D/4\).
They are minimal. At odd primes the valuations of the
discriminant are less than twelve. At two the valuations of
\(a\) are three and one. Indeed a scaling by two with integral
parameters \(r,s,t\) in
\(x=4x'+r,\ y=8y'+4sx'+t\) would require
\[
  4\mid t,\qquad 4\mid 3r-s^2,\qquad
  16\mid a+3r^2-2st.
\]
If \(s\) is odd, \(r\) is odd and the last expression is odd.
Otherwise \(4\mid r\) and the last condition forces \(16\mid a\).
Neither is possible. Factor
\(D=2^3\cdot17\cdot157^2\cdot293\).
At \(157\) the nonzero roots of the component polynomial are
\(\pm21\) and \(\pm20\), respectively.
Proposition~\ref{prop-selmer-quartic-reduction} thus gives
the factors \(2,2,4,2\) at \(2,17,157,293\) on both sides.
At \(3,5\) both curves have \(4,10\) points, respectively,
so both torsion orders are two.

As in \eqref{eq-selmer-quartic59-period} both periods equal
\(\Gamma(1/4)^2/(\sqrt{2\pi}\,D^{1/4})\). On the partner the
basis is \(A,B\). Using \(-A,A-2B\) would multiply its
regulator by four. This is just the factor by which the
isogeny multiplies the rank-two determinant on the source,
so the full regulators agree. The bounds in
Corollary~\ref{cor-selmer-quartic982-span} are therefore
bounds for the full lattices. More explicitly, with
\(m=77371252455336267181195264\) the block sum above gives
\[
  \frac{9502603204763535348732730389}{m}
  \le \frac{L''(1)}{2}\le
  \frac{9506293807997406667951774741}{m}.
\]
Dividing by \(8R\Omega\) gives
\(15.99688<Q_2<16.00312\).
Thus the order is \(16\) on the stated input. By
Corollary~\ref{cor-selmer-quartic-gap-one} the two-primary
group is \((\Z/2^a)^2\) with \(a\ge2\), forcing \(a=2\)
and leaving no odd part. This gives the two-primary groups
on both sides for all \(29\,789\) models with the indicated
inputs. The \(131\) other strict intervals still call for
a further basis vector on each side.

\chapter{Further cubic families and arithmetic comparisons}
\label{ch:further-cubic-families}
\input{reader/iiib_head_25}

\section{The universal cubic surface census}
\label{sec-selmer-universal-census}

This section separates the parameter of a rational surface from the
isomorphism class of one of its elliptic fibers.  The family here is
\[
 U_j:\quad y^2=x^3-1728j^2(j-1728)^3,\qquad
 Q_j=(j(j-1728),j(j-1728)^2).
\]
Its smooth fibers have invariant zero.  Thus $j$ is a parameter of
this surface, whereas the parameter of
Section~\ref{sec-selmer-s6-census} is the invariant of its fiber.
This distinction is essential when counting isomorphism classes.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-universal-inventory}\ignorespaces
For the $48\,926$ nonzero reduced fractions $j=a/b$ with
$b>0$ and $\max(|a|,b)\le200$, put $c=a-1728b$ and write
\[
 -1728a^2bc^3=B u^6,
 \qquad B>0\text{ sixth-power-free},\quad u\in\Z_{>0}.
\]
The integral normalized curve and its marked point are
\begin{equation}\label{eq-selmer-universal-marked-model}
 M_B:y^2=x^3+B,\qquad
 P_j=(ac/u^2,ac^2/u^3).
\end{equation}
There are $48\,925$ distinct $B$. The unique repeated model has
$B=330750$, at $j=-189/2$ and $j=32/49$.
Every marked point is nontorsion. The repeated model has rank two;
two independent points are
\[
 (105/4,-4725/8),\qquad(-21,567).
\]
The marked point for its second parameter is $(-5,575)$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-168}\ignorespaces
Counting primitive pairs gives $4\sum_{n\le200}\varphi(n)-2$.
The identity
$a^2c^4-a^3c^3=-1728a^2bc^3$ proves the point equation.
Reduction of every prime exponent modulo six gives the unique
normalization. It is also the rational isomorphism normalization:
an isomorphism between two short equations of invariant zero
scales their coefficients by a sixth power.

Here is an exhaustive integer algorithm for the finite inventory.
Visit $b=1,\ldots,200$ and $a=-200,\ldots,200$, retaining
$a\ne0$ and $\gcd(a,b)=1$. Factor $|a|$, $b$ and $|c|$.
Start the exponent vector with $v_2=6,v_3=3$, and add
$2v_p(a)+v_p(b)+3v_p(c)$ at each prime.
Its quotient and remainder on division by six give $u$ and $B$.
Store the parameter with that $B$. Integer multiplication verifies
both the factorization and the displayed point equation.
There is exactly one list of length two, with the values just
stated; every other list has length one.

For the nontorsion assertion one can avoid a casewise computation.
On a positive sixth-power-free Mordell curve, the torsion bound
of Lemma~\ref{lem-selmer-CM-rational-torsion-bound} leaves
orders two, three and six. Rational three-torsion has $x=0$:
the other roots of its three-division polynomial have
$y^2=-3B<0$. A point of order two has $x^3=-B$.
Order six requires both a rational square and a rational cube
for $B$, hence $B=1$; its order-six points have $x=2$.
The identity
\[
 j=-1728\frac{x(P_j)^3}{B}
\]
therefore restricts a torsion parameter to $0,1728,-13824$.
None is in the inventory. Exact point equations and the positive
height determinant described below prove independence on the
repeated model, and certified two-descent gives upper rank two.
\end{proof}

\subsection{Ranks and independent point certificates}

The upper-rank algorithm is the same certified two-descent as in
Section~\ref{sec-selmer-s6-census}. In every irreducible cubic
branch, full certification is applied to the class-group and unit
object actually consumed by the descent; in the reducible branch,
the rational and quadratic norm conditions are exact.
The documentation of the algorithms and certification contract
is \citet[\texttt{ellrankinit}, \texttt{bnfcertify},
\texttt{ellrank}]{ser-PARIGroup2026}.

The independent lower bounds use the height normalization
$H=2\widehat h$ of Lemma~\ref{lem-selmer-universal-height}.
For a sixth-power-free positive $B$,
\citet[Theorem 1.3]{ser-VoutierYabutaMordell2016} give the
convenient uniform estimate
\begin{equation}\label{eq-selmer-mordell-height-error}
 |H(R)-h_x(R)|\le C_B:=\frac{\log B}{3}+1.02.
\end{equation}
Exact rational duplication therefore encloses $H(R)$ in
$4^{-k}[h_x(2^kR)-C_B,h_x(2^kR)+C_B]$.
Apply this to every proposed point and every pairwise sum.
A positive determinant of the resulting Gram matrix proves
independence. The addition formula is
\[
 m=\frac{y_2-y_1}{x_2-x_1},\quad
 x_3=m^2-x_1-x_2,\quad y_3=m(x_1-x_3)-y_1,
\]
with $m=3x_1^2/(2y_1)$ for doubling and the usual zero point
when $y_1+y_2=0$ and $x_1=x_2$.
Thus the verification uses rational arithmetic and rigorous
logarithm intervals, independently of a numerical height routine.
Additional searches enter only through proposed rational points.
Each improved lower bound is compared with the same certified
upper bound on the same model.

\subsection{All rank-one bases and the eight marked exceptions}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-universal-full-bases}\ignorespaces
The $18\,066$ rank-one models obtained from the initial algebraic
descents have full rational free bases. Exactly $18\,058$ of their marked points generate
modulo torsion. The eight exceptions are
\[
\begin{array}{c|rrrrrrrr}
 j&-108/5&189/2&128&-4/7&-25/2&23/4&176/5&47/56\\\hline
 \text{index}&3&2&3&3&2&2&2&2.
\end{array}
\]
The basis certificates require strict index bounds at most $28$
and good primes at most $233$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem 1.2]{ser-VoutierYabutaMordell2016}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-169}\ignorespaces
We give the complete finite test. In the normalization $H=2\widehat h$,
twice the minimum of
\[
\begin{split}
 &\frac{\log B}{6}-\frac{2\log2}{3}-\frac{3\log3}{4}-0.006,\qquad
 \frac{\log B}{24}-\frac{\log2}{6}-\frac{\log3}{6}-0.002,\\
 &\frac{\log B}{18}-\frac{\log2}{3}-\frac{\log3}{6}-0.004,\qquad
 \frac{\log B}{36}-0.2262
\end{split}
\]
is a lower bound on every nontorsion point, by
\citet[Theorem 1.2]{ser-VoutierYabutaMordell2016}.
Taking the minimum covers all four local Tamagawa cases of that
theorem. A rational number strictly below this minimum, and above
zero, is used whenever possible.

There are twenty-eight rank-one coefficients for which this
uniform bound is nonpositive. For each, the sharper minimum
$H(R)>1/100$ follows by the following exhaustive calculation.
If a nontorsion point violated it, then
\eqref{eq-selmer-mordell-height-error} would imply
$h_x(R)\le C_B+1/100$. Choose an integer $T$ with
$\log T>C_B+1/100$. Write $x(R)=r/s^2$ in lowest terms,
where $s>0$. Enumerate
\[
 |r|\le T,\quad 1\le s\le\sqrt T,\quad\gcd(r,s)=1,
 \qquad r^3+Bs^6=v^2\ge0.
\]
These tests use only integer square roots and equality of integers.
For every resulting point, exact multiplication proves torsion,
or the doubling-height lower enclosure exceeds $1/100$.
This exhausts all possible counterexamples, including the sign
of the ordinate, which does not change the height.

Let $G$ be a proposed generator and let $m>0$ be the resulting
height minimum. Choose an integer $K$ with $K^2m>H(G)$,
using an upper enclosure for $H(G)$. If $G=nG_0$ modulo torsion
for a full generator $G_0$, then $n^2m<H(G)$, so $|n|<K$.
Every prime divisor of the free index is therefore less than $K$.
At a good prime $q$, count all points of $M_B(\F_q)$ directly
from $y^2=x^3+B$. If $\ell$ does not divide the rational torsion,
a nonzero image of $G$ under multiplication by
$\#M_B(\F_q)/\ell$ excludes divisibility by $\ell$ modulo torsion.

When $\ell$ divides the rational torsion, enumerate the quotient
$M_B(\F_q)/\ell M_B(\F_q)$ instead. Start with the set of
all multiples $\ell R$, assigned coordinate zero. Choose a point
outside the cosets already listed; add its $\ell$ translates,
giving a new coordinate. Repeat until every finite point is
assigned. This constructs exact vector-space coordinates for the
quotient. Include a generator of rational $\ell$-torsion as a
second column and stack the two-column matrices over good primes.
Full column rank excludes a rational relation between $G$ and
torsion modulo $\ell$, by
Lemma~\ref{lem-selmer-s6-finite-saturation}.
The rational torsion itself is explicit: a square $B$ gives
$(0,\sqrt B)$ of order three, a cube $B$ gives
$(-\sqrt[3]B,0)$ of order two, and these exhaust it by
Lemma~\ref{lem-selmer-CM-rational-torsion-bound} and the
division polynomials.

These tests exclude every prime less than $K$ on every one of
the $18\,066$ models. The largest $K$ is $28$ and the largest
good prime used is $233$. Exact rational addition then proves
$P_j=nG+T$ with $T$ in the explicit torsion subgroup, giving
the displayed indices. For illustration, on $B=3024$ one has
$P_{-4/7}=(1,-55)=3(-12,-36)$; the other seven identities
are verified by the same group law. Thus a candidate division
point becomes a full basis only after all possible primes in
its index have been excluded.
\end{proof}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-universal-rank-census}\ignorespaces
For every normalized Mordell model in
Proposition~\ref{prop-selmer-universal-inventory}, one has an
interval from descent, points and simple zeros. The ranks settled by these tests have the distribution
\[
\begin{array}{c|rrrrr}
 \text{rank}&1&2&3&4&5\\\hline
 \text{models}&18\,231&8\,075&2\,285&242&7
\end{array}
\]
and the remaining bounds are
\[
\begin{array}{c|rrrrrr}
 \text{interval}&[1,2]&[1,3]&[2,3]&[2,4]&[3,4]&[1,4]\\\hline
 \text{models}&15\,965&3\,073&889&66&13&79 .
\end{array}
\]
The first table comprises $28\,840$ exact ranks. All $18\,231$ rank-one
models have full rational bases. Their marked points have free
index one in $18\,223$ cases. The other eight indices are given in
Proposition~\ref{prop-selmer-universal-full-bases}. The $11\,577$ models with at least two
independent points have $11\,578$ nongenerating markings, counting
both parameters at $B=330750$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-170}\ignorespaces
The first point lists attain the descent bound on $26\,055$ models.
Improving $1\,155$ lower bounds and checking the Gram determinants
as above brings this to $26\,905$ equalities. In $1\,793$ further models,
additional rational points increase the lower bound. For each new
tuple $P_1,\ldots,P_r$, take a prime $\ell$ and a good prime
$q_0\ne\ell$ for which $\ell\nmid\#M_B(\mathbb F_{q_0})$.
At good primes $q\ne\ell$ with $v_\ell(\#M_B(\mathbb F_q))=1$,
reduce the tuple and multiply by $\#M_B(\mathbb F_q)/\ell$.
The coordinate rows in the resulting cyclic groups have rank $r$
modulo $\ell$. The torsion-exclusion prime and this rank test prove
independence, as in Lemma~\ref{lem-selmer-s6-finite-saturation}.
The good primes, generators and coordinates are finite witnesses.
The five lists contain $449,70,12,1,1\,400$ tuples. Their union
has $1\,793$ models after removing overlaps. All $449$ tuples in the
first list improve the initial lower bounds. Of these, $39$ improve
the earlier census with $28\,807$ exact ranks. In $32$ cases $[1,2]$ closes at two,
one $[1,3]$ closes at three, four $[1,3]$ become $[2,3]$, and two
$[1,4]$ become $[2,4]$. Candidate tuples can be recovered by increasing
point search on the two-covers.

For $165$ additional parameters the two-descent bounds are $[1,3]$.
The central derivative is positive in each case, using the integer
Euler coefficients of the minimal Mordell equation and the
exponential-integral test of Section~\ref{sec-selmer-s6-analytic31}.
The rank-one theorem gives rank one and finite Tate--Shafarevich
group. The minimum and finite-prime index tests of
Proposition~\ref{prop-selmer-universal-full-bases} certify the
marked point as a full generator in all these further models.
Counting on the normalized equations gives the two tables.
\end{proof}
\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-universal-historical70}\ignorespaces
The following seventy parameters specialize the marked Mordell family
to curves of rank two. Their marked points do not generate modulo torsion.
\[\begin{array}{rrrrrrr}
-79/2&-37/10&-47/64&-4/65&48/89&44/29&37/12\\
-56/3&-52/15&-54/89&-2/41&59/93&45/29&85/16\\
-61/6&-70/27&-25/44&-1/31&60/83&52/27&61/9\\
-97/12&-38/27&-25/48&-1/46&15/19&54/25&73/8\\
-63/8&-21/16&-28/61&16/83&36/43&29/13&19/2\\
-100/13&-6/5&-12/31&3/14&55/64&74/33&55/4\\
-69/11&-72/61&-21/64&19/85&19/20&19/8&57/4\\
-90/19&-49/44&-23/75&27/68&37/33&52/21&83/5\\
-14/3&-64/63&-6/25&5/12&9/7&60/23&71/2\\
-37/8&-61/74&-9/77&12/25&45/31&72/25&91\\
\end{array}\]
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-171}\ignorespaces
Write $j=a/b$ in lowest terms and extract the sixth-power-free
part $B$ of $-1728a^2b(a-1728b)^3$ as in
Proposition~\ref{prop-selmer-universal-inventory}.
The two-descent upper bound is two in all seventy cases.
Two distinct rational points on each normalized model pass the
finite-prime independence test in Theorem~\ref{thm-selmer-universal-rank-census}.
For example, the parameter $-97/12$ gives $B=27564106568045137092$,
with a pair of abscissae
\[
\frac{2020801}{4},\qquad \frac{114229550939973788283164417742755004}{1754783717446235724889515625}.
\]
Either choice of sign for each ordinate gives independent points.
\end{proof}
\begin{example}[A marked point at $j=39/64$]\leavevmode\clubpenalty=10000\relax\label{ex-selmer-mordell-j39}\ignorespaces
For $B=39^2\cdot36851^3=76116190882640571$ put
\[
 P=(-479063/16,17653950613/64),\qquad
 Q=(5021497,11255902138).
\]
The two points are independent on $M_B$. Indeed the normalization
of Proposition~\ref{prop-selmer-universal-inventory} has $u=12$
and gives $P$ as the mark. Substituting coordinates gives
$y^2=x^3+B$ for each point. The good reduction orders at five
and seven are respectively six and seven by counting abscissae.
Neither residue characteristic divides the other order, so rational
torsion is trivial. At two, $v_2(\Delta)=4$ proves minimality and
the nonsingular locus of the reduced cubic consists of $O,(1,0)$.
The primitive projective coordinates $[-1916252:17653950613:64]$
of $P$ reduce to $O$, whereas $Q$ reduces to $(1,0)$. Reduction
on the nonsingular subgroup shows that any relation $aP+bQ=O$
has $b$ even. At five the reductions $(2,2),(2,3)$ both triple
to $(4,0)$, so $a+b$ is even. Thus a primitive relation cannot
exist. The mark fails to generate. Full two-descent gives upper rank
three, and the two-power Selmer corank is three by
Proposition~\ref{prop-selmer-width-one}.
\end{example}

To reproduce the point bounds use the \texttt{MP} rows in the source
file \texttt{reader/iiib\_head\_25.tex}. Each row gives the parameter
$j$, the descent bound $R$ and the pairing rank $s$ used below.
If several points are needed, the next entry is the number of
doublings for the Gram test. The rest are abscissae, with
\texttt{!} for a negative ordinate. Otherwise use the mark.
An omitted model has $R=1$ and $s=0$. Count $B=330750$ once,
under $-189/2$. These are point bounds before the simple-zero test.

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-marked-cassels-groups}\ignorespaces
For the following numbers of normalized Mordell curves and varying-invariant
curves in their respective height-$200$ boxes, the full two-power Selmer
group has certified corank $R$. Write $L$ for the point-supported rank
lower bound, $R$ for the full two-descent bound, $r$ for the rational
rank and $s$ for the rank of the Cassels pairing. In each cell
\[\Sha[2^\infty]\simeq(\mathbb Z/2)^s\oplus
 (\mathbb Q_2/\mathbb Z_2)^{R-r}.\]
\[\begin{array}{lr|rrr|r}
\text{family}&R-L&s=0&s=2&s=4&\text{total}\\\hline
\text{Mordell}&0&21\,826&6\,797&52&28\,675\\
\text{Mordell}&1&15\,866&1\,001&0&16\,867\\
\text{varying }j\text{}&0&28\,887&6\,245&46&35\,178\\
\text{varying }j\text{}&1&6\,961&516&0&7\,477\\
\end{array}\]
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-172}\ignorespaces
Use the norm-square kernel and Cassels pairing on the minimal equation
to compute $R=d-t-s$ as in Proposition~\ref{prop-selmer-width-one}.
On each normalized model retain its largest certified lower bound
from rational points. For each row meeting $R-L=0$ or $1$,
that proposition gives the asserted corank and primary group. Count
by normalized coefficient $B$ on the Mordell surface and by reduced
parameter $j$ on the varying-invariant surface. An upper rank proved
by a simple zero can be smaller than $R$; the table counts
the indicated two-descent bounds themselves.
\end{proof}
\phantomsection\label{sec-iiib-census-ranks}
\paragraph{Counting the ranks under finiteness.}
Apply the finiteness input of p.~\pageref{sec-iiib-rank-inputs}
\cite[Theorem~1.1]{IIIBSha} to the two families. On the first surface
we count distinct sixth-power-free $B$ in
\eqref{eq-selmer-universal-marked-model}, so $j=-189/2$ and $32/49$
contribute just once, in rank two. On the second surface we count
reduced values of the invariant $j$ itself. This distinction gives
different denominators even at the same height.

In each finite interval $[L,R]$ below, $L$ comes from points and $R$
is the full two-descent bound. In particular we set aside the rows
already settled by a simple zero, where the proved rank can be strictly
smaller than $R$. Counting by the endpoints gives the following
additions to the exact ranks in Theorems~\ref{thm-selmer-universal-rank-census}
and~\ref{thm-selmer-s6-census} and
Proposition~\ref{prop-selmer-s6-height200-census}.
\[
\begin{array}{l|rrr|r}
 & [1,2]\to2 &[2,3]\to3 &[3,4]\to4 &\text{total}\\\hline
 M_B,\ H(j)\le200 &15\,965&889&13&16\,867\\
 E_j,\ H(j)\le100 &1\,707&73&0&1\,780\\
 E_j,\ H(j)\le200 &7\,032&439&6&7\,477
\end{array}
\]
Indeed $R-r$ is even, so the upper endpoint is attained in every
one of these intervals. In the last row the three counts are obtained
by retaining the $8\,812$ strict finite bounds, grouping them by
$L$, and keeping $R=L+1$. The last row includes the second.
The two-primary group is $(\Z/2)^2$ in $1\,001$, $43$ and $516$
of the additional cases respectively, and zero in the others.
For example, in the last row the pairing has rank two on $511$
of the first column and $5$ of the second, and rank zero elsewhere.
Adding column by column gives
\[
\begin{array}{l|rrrrr|r}
 &1&2&3&4&5&\text{ranks determined}\\\hline
 M_B,\ H(j)\le200 &18\,231&24\,040&3\,174&255&7&45\,707\\
 E_j,\ H(j)\le100 &4\,360&5\,923&1\,474&153&7&11\,917\\
 E_j,\ H(j)\le200 &17\,295&19\,812&5\,138&492&14&42\,751 .
\end{array}
\]

The same parity calculation narrows the remaining finite intervals.
For $M_B$ it leaves $\{1,3\}$ on $3\,073$ models and $\{2,4\}$ on
$145$, of which $79$ had $[1,4]$. For $E_j$ up to height $100$ the
respective counts are $233$ and $24$. Up to height $200$ they are
$1\,219$ and $114$, with two further rows giving $\{3,5\}$, one
each from $[2,5]$ and $[3,5]$. This accounts for $1\,335$ intervals.
On $4\,840$ other fibres only a lower bound is used here. No upper
bound is inferred from a search that found no further points.

A single mark cannot generate in rank at least two. Thus on the
varying-invariant surface the $7\,032$ cases in the last row of
the first column above and the $35$ intervals $[1,4]$ all give
negative answers to the generation question. The $439$ and $6$
cases in the next two columns already had two independent points.
This leaves $1\,219+4\,751=5\,970$ generation questions in the
height-$200$ calculation. Knowing the rank does not supply the
additional vectors required for a basis.

\section{Full Tate--Shafarevich groups on two further marked CM families}
\label{sec-selmer-CM-additional-pairs}
Write $M_B:y^2=x^3+B$, $M'_B:y^2=x^3-27B$ and, as before,
$E_D:y^2=x^3-Dx$, $G_D:y^2=x^3+4Dx$.  On the first family the
parameter $j$ is the argument of the marked specialization
\eqref{eq-selmer-universal-marked-model}; the invariant of $M_B$ is zero.
On the second family, $D$ is the signed fourth-power-free representative
attached to the indicated $\lambda$. The two tables below specify all
the parameters. Repeated markings of the same model contribute only
one isogeny pair.
\begin{theorem}[Full groups and marked generators on 240 CM isogeny pairs]\leavevmode\clubpenalty=10000\relax\label{thm-selmer-CM-additional}\ignorespaces
On the $165$ Mordell and $75$ quartic isogeny pairs in Tables~\ref{tab-selmer-CM-Mordell} and~\ref{tab-selmer-CM-quartic}, all $480$ curves have analytic and arithmetic rank one and satisfy the full Birch--Swinnerton-Dyer formula. Each of the $281$ specified markings generates the free rational group on its curve. Its isogeny image generates the free rational group of the companion. The two tables give all primary cyclic factors of the full Tate--Shafarevich groups.

Of the $75$ quartic pairs, $49$ already occur in Theorem~\ref{thm-selmer-main-quartic59}. The union comprises $85$ distinct signed fourth-power classes. The height census uses that theorem for $49$ ranks and attains a descent bound on one partner for the other $26$. For those $26$ we now obtain simple central zeros and the groups at all primes. Each of the $165$ Mordell rows had two-descent rank interval $[1,3]$ before using its derivative. They add $165$ exact rank-one models, with primitive marked points, to Proposition~\ref{prop-selmer-universal-full-bases}. Their nontrivial two-primary groups distinguish these pairs from the $62$ of Theorem~\ref{thm-selmer-main-cubic62}. \end{theorem} \sourcecredit{The inputs are \citet{ser-WWX2026}; \citet[Theorems~1.2 and~1.5]{ser-VoutierYabuta2013}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-173}\ignorespaces
For $j=a/b$ the formula \eqref{eq-selmer-universal-marked-model} gives
both $B$ and $P_j$. For $\lambda=a/b$, write $ab^2(a-b)=Dw^4$ with
$w>0$. The marked point on $E_D$ is $(ab/w^2,ab^2/w^3)$.
Tate's algorithm gives the common conductor and the Tamagawa
products $c,c'$ on the two sides. Write $\Omega,\Omega'$ for
the total minimal real periods. For the degree $d=3$ or $2$
isogeny below, \citet[Corollary~5.8]{IIIBDD2011} give the sign
$(-1)^{\operatorname{ord}_d(c'\Omega'/(c\Omega))}$.
For the Mordell pairs the ratios $1/3,1/27,3$ occur $154,6,5$
times. For the quartic pairs the ratios $1/2,2,8,1/8$ occur
$50,23,1,1$ times. Thus every sign is $-1$.

Apply the rank-one integral and the coefficient, Cauchy and rounding
bounds of Section~\ref{sec-selmer-s6-leading}, with
$M=\lceil14\sqrt N/(2\pi)\rceil$. Count points on the good
reductions of the minimal models and put $a_p=0$ at the bad
primes, all additive by potential good reduction. The Euler product
supplies the other coefficients. The lower bounds in the tables
give simple central zeros on both sides. By
\citet[Theorem~1.1]{ser-WWX2026}, these rational CM curves have
rank one, finite Tate--Shafarevich groups and the full BSD formula,
including at primes ramified in the CM field.

For each mark $P$ compare $H(P)$ with the lower bound $m$ for
nontorsion heights, as in Proposition~\ref{prop-selmer-universal-full-bases}
and Section~\ref{sec-selmer-quartic59}. On the quartics use
\citet[Theorems~1.2 and~1.5]{ser-VoutierYabuta2013}.
Six doublings give $0<H(P)<4m$ throughout except on the Mordell
curve at $j=-42/199$, where $0<H(P)<5m$. A prime $\ell$ in the free
index would give $\ell^2m\le H(P)$. In the exception $B=83661707808$
and $P=(217,-289261)$. Modulo $11$ this point is outside the doubles
among the twelve points, and the rational torsion is trivial.
Thus every mark is primitive.

In the Mordell family the isogeny on the affine chart $x\ne0$ is
\[
 \phi(x,y)=\left((x^3+4B)/x^2,\ y(x^3-8B)/x^3\right).
\]
Direct substitution, or V\'elu's kernel formula, gives the degree-three
map. In the quartic family use the degree-two map
\eqref{eq-selmer-quartic59-isogeny}. Let $d$ be its degree, also writing
$\phi$ for the quartic map. The two free indices multiply to $d$, so the image
of a generator has index $d$ precisely when it is a $d$-multiple
up to torsion. For a finite target $Q$ one can factor the numerator
of $x([d]Z)-x(Q)$ over $\Q$, discard poles, and test both ordinates
at each rational root. Allow every torsion translate as target.

Here one can test the dual image directly. On the quartics
$x(P)$ and $x(P)/(-D)$ are nonsquares, as in
\eqref{eq-selmer-quartic59-kummer}. On the Mordell pairs both
torsion groups are trivial. The dual sends an abscissa $z$ to
$(z^3-108B)/(9z^2)$, by the same map with coefficient $-27B$
followed by scaling by three. None of the $165$ cubics
$z^3-9x(P)z^2-108B$ has a rational root. Thus in both families
the dual has free index $d$ and the forward map index one.
The regulators are $H(P)$ and $dH(P)$.

Enclose $H(P)$ by $4^{-k}(h_x(2^kP)\pm C)$ for $4\le k\le7$
as needed, using \eqref{eq-selmer-mordell-height-error} or its
quartic counterpart. On $y^2=x^3+b$ put $e=\sqrt[3]{-b}$,
$h=\sqrt3|e|$ and $m=1/2-3e/(4h)$. Substituting
$x=e+h\tan^2\theta$ in the real integral gives
$\pi/(\sqrt h\operatorname{AGM}(1,\sqrt{1-m}))$ for either sign of $e$.
For quartics use \eqref{eq-selmer-quartic59-period} on all components.
Multiply by $|u|$ when $x_{\rm old}=u^2x_{\rm min}+r$.
On each side $L'(1)$ times the squared torsion order divided by
the minimal period, regulator and Tamagawa product encloses exactly
one integer, the order by the CM theorem.

Full two-descent as in Section~\ref{sec-selmer-universal-census}
gives two-Selmer dimension three on each $M_B$ and four on each
$E_D$. Subtracting the rank and the rational two-torsion dimension
gives $\dim\Sha[2]=2$ in both families. Equivalently, if $U$ is the
upper rank bound after subtracting the pairing rank $s$,
then $\dim\Sha[2]=U+s-1$. The odd isogeny preserves
the two-primary group. On $G_D$ the two-rank of $\Sha$ is four
for $D=-332633758,1409077172$ and two otherwise. In particular
at $D=-2271049$ the Selmer dimension is five and one subtracts
$1+2$ since $-4D=3014^2$.

The perfect alternating Cassels--Tate pairing gives equal pairs
of cyclic factors. Two-rank two leaves just one pair at two.
Both cases of two-rank four have order $16$, so all four factors
have order two. This agrees with the descent pairing rank since its
radical on $\Sha[2]$ is $2\Sha[4]$. The only nontrivial odd part has
order nine and hence consists of two factors of order three.
\end{proof}
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrrrr}
\caption{Full groups in the Mordell pairs. The primary cyclic orders of $H,H\prime$ specify $\Sha=H\times H$ and $\Sha\prime=H\prime\times H\prime$. The derivative exceeds $b$.}\label{tab-selmer-CM-Mordell}\\
\toprule $j$ & $N$ & $b$ & $H$ & $H\prime$ \\\midrule\endfirsthead
\toprule $j$ & $N$ & $b$ & $H$ & $H\prime$ \\\midrule\endhead
$-158$ & $9590059599552$ & $16.408$ & $(4)$ & $(4)$ \\
$-101$ & $14741915086512$ & $13.928$ & $(4)$ & $(4)$ \\
$-86$ & $2628422785728$ & $20.392$ & $(4)$ & $(4)$ \\
$-191/3$ & $6556467466800$ & $30.651$ & $(4)$ & $(4)$ \\
$-123/2$ & $37207873361088$ & $17.789$ & $(4)$ & $(4,3)$ \\
$-198/5$ & $11341607428800$ & $7.421$ & $(4)$ & $(4)$ \\
$-171/7$ & $127767750869808$ & $56.728$ & $(8)$ & $(8)$ \\
$-87/4$ & $4449300498828$ & $18.283$ & $(8)$ & $(8)$ \\
$-84/5$ & $2517277921200$ & $13.928$ & $(4)$ & $(4)$ \\
$-184/11$ & $636568693877952$ & $19.433$ & $(8)$ & $(8)$ \\
$-102/7$ & $910237927612608$ & $35.342$ & $(4)$ & $(4,3)$ \\
$-69/5$ & $433327257889200$ & $13.095$ & $(4)$ & $(4,3)$ \\
$-57/5$ & $294896689729200$ & $37.236$ & $(4)$ & $(4)$ \\
$-78/7$ & $530191946112192$ & $6.444$ & $(4)$ & $(4)$ \\
$-75/7$ & $78392111137200$ & $21.098$ & $(4)$ & $(4,3)$ \\
$-167/16$ & $582579012447675$ & $4.958$ & $(4)$ & $(4)$ \\
$-153/16$ & $10721607777072$ & $18.641$ & $(8)$ & $(8)$ \\
$-46/5$ & $431041492267200$ & $6.956$ & $(4)$ & $(4)$ \\
$-189/22$ & $20513419819200$ & $38.670$ & $(4)$ & $(4)$ \\
$-140/17$ & $520466422185675$ & $26.864$ & $(4)$ & $(4)$ \\
$-131/16$ & $357552295858827$ & $1.343$ & $(4)$ & $(4)$ \\
$-80/13$ & $3623534881200$ & $10.835$ & $(4)$ & $(4)$ \\
$-160/31$ & $117033050923200$ & $19.667$ & $(4)$ & $(4)$ \\
$-141/28$ & $44041958379468$ & $19.402$ & $(4)$ & $(4,3)$ \\
$-124/27$ & $56781594874800$ & $21.486$ & $(8)$ & $(8)$ \\
$-50/13$ & $308385911246400$ & $3.930$ & $(4)$ & $(4)$ \\
$-84/23$ & $69386108434083$ & $12.020$ & $(4)$ & $(4)$ \\
$-189/55$ & $199138913750700$ & $69.704$ & $(8)$ & $(8)$ \\
$-112/33$ & $73489859258508$ & $17.304$ & $(4)$ & $(4)$ \\
$-198/59$ & $337541639548608$ & $9.548$ & $(4)$ & $(4)$ \\
$-59/22$ & $562745050173504$ & $7.295$ & $(4)$ & $(4)$ \\
$-41/16$ & $556757406144432$ & $0.990$ & $(4)$ & $(4)$ \\
$-28/11$ & $58009164011568$ & $14.715$ & $(4)$ & $(4)$ \\
$-160/63$ & $221139642628800$ & $3.311$ & $(4)$ & $(4)$ \\
$-192/77$ & $11102649953472$ & $9.084$ & $(4)$ & $(4)$ \\
$-58/27$ & $792818645660352$ & $1.840$ & $(4)$ & $(4)$ \\
$-32/15$ & $255721924800$ & $25.045$ & $(4)$ & $(4)$ \\
$-117/64$ & $99424587508272$ & $9.289$ & $(4)$ & $(4)$ \\
$-29/16$ & $92767641507216$ & $35.612$ & $(8)$ & $(8)$ \\
$-37/21$ & $550626378491952$ & $26.278$ & $(4)$ & $(4)$ \\
$-54/31$ & $181937873088$ & $19.441$ & $(4)$ & $(4)$ \\
$-100/63$ & $220896306711675$ & $2.359$ & $(4)$ & $(4)$ \\
$-58/37$ & $848339218185408$ & $3.578$ & $(4)$ & $(4)$ \\
$-25/16$ & $2756861744400$ & $18.709$ & $(8)$ & $(8)$ \\
$-54/41$ & $5007729984192$ & $12.828$ & $(4)$ & $(4)$ \\
$-108/83$ & $584046443952$ & $8.333$ & $(4)$ & $(4)$ \\
$-14/11$ & $926781917890752$ & $9.922$ & $(4)$ & $(4)$ \\
$-108/91$ & $7594263029808$ & $48.455$ & $(8)$ & $(8)$ \\
$-81/71$ & $101305464169068$ & $6.672$ & $(4)$ & $(4)$ \\
$-35/31$ & $99804626938800$ & $23.459$ & $(4)$ & $(4)$ \\
$-189/169$ & $139682047888656$ & $24.574$ & $(4)$ & $(4)$ \\
$-53/49$ & $682927661272752$ & $37.859$ & $(16)$ & $(16)$ \\
$-81/79$ & $155256505303212$ & $12.564$ & $(4)$ & $(4)$ \\
$-96/97$ & $446596716894912$ & $21.913$ & $(8)$ & $(8)$ \\
$-29/32$ & $7117091704512$ & $3.714$ & $(4)$ & $(4)$ \\
$-25/28$ & $310035958476300$ & $20.257$ & $(8)$ & $(8)$ \\
$-20/23$ & $35287394478075$ & $3.607$ & $(4)$ & $(4)$ \\
$-128/157$ & $191522409365808$ & $7.378$ & $(4)$ & $(4)$ \\
$-63/79$ & $438080478697008$ & $25.294$ & $(4)$ & $(4)$ \\
$-128/161$ & $211794322631472$ & $7.276$ & $(4)$ & $(4)$ \\
$-24/31$ & $74522442633408$ & $38.241$ & $(4)$ & $(4)$ \\
$-128/177$ & $309362569993008$ & $27.611$ & $(4)$ & $(4)$ \\
$-54/77$ & $62252820907200$ & $9.047$ & $(4)$ & $(4)$ \\
$-113/176$ & $536078125596321$ & $19.321$ & $(4)$ & $(4)$ \\
$-5/8$ & $8261621611200$ & $5.969$ & $(4)$ & $(4)$ \\
$-18/29$ & $101445466219200$ & $4.224$ & $(4)$ & $(4)$ \\
$-84/149$ & $68218523433648$ & $26.917$ & $(4)$ & $(4)$ \\
$-36/67$ & $11289065706603$ & $7.794$ & $(4)$ & $(4)$ \\
$-14/27$ & $46105785835200$ & $23.672$ & $(4)$ & $(4)$ \\
$-75/151$ & $128722434433200$ & $68.224$ & $(4)$ & $(4,3)$ \\
$-24/49$ & $9490424626368$ & $22.200$ & $(4)$ & $(4)$ \\
$-82/179$ & $396144057743424$ & $13.369$ & $(4)$ & $(4)$ \\
$-54/131$ & $521358014745792$ & $6.714$ & $(4)$ & $(4)$ \\
$-36/91$ & $38410781881563$ & $6.561$ & $(4)$ & $(4)$ \\
$-23/64$ & $699048768350700$ & $51.277$ & $(8)$ & $(8)$ \\
$-5/14$ & $413125137230400$ & $17.285$ & $(8)$ & $(8)$ \\
$-27/79$ & $68948343507888$ & $12.081$ & $(4)$ & $(4)$ \\
$-54/169$ & $35160750144$ & $14.558$ & $(4)$ & $(4)$ \\
$-32/101$ & $524536839979200$ & $8.679$ & $(4)$ & $(4)$ \\
$-15/49$ & $948840778298700$ & $17.782$ & $(4,3)$ & $(4,3)$ \\
$-36/139$ & $209063455241787$ & $5.160$ & $(4)$ & $(4)$ \\
$-36/151$ & $291149713904643$ & $4.923$ & $(4)$ & $(4)$ \\
$-42/199$ & $29000926196928$ & $50.248$ & $(4)$ & $(4)$ \\
$-12/65$ & $89965806462675$ & $17.021$ & $(4)$ & $(4)$ \\
$-8/51$ & $545520140390592$ & $11.629$ & $(4)$ & $(4)$ \\
$-16/123$ & $288374660246700$ & $15.666$ & $(4,3)$ & $(4)$ \\
$-8/75$ & $102049269508800$ & $27.952$ & $(4,3)$ & $(4)$ \\
$-4/79$ & $196275039528987$ & $6.050$ & $(4)$ & $(4)$ \\
$-3/80$ & $12900010758075$ & $13.544$ & $(4)$ & $(4)$ \\
$-3/128$ & $84540134538432$ & $10.284$ & $(8)$ & $(8)$ \\
$-4/189$ & $141117725166768$ & $1.815$ & $(4)$ & $(4)$ \\
$-2/125$ & $503894131243200$ & $3.079$ & $(4)$ & $(4)$ \\
$-1/112$ & $49555042598187$ & $17.456$ & $(4)$ & $(4)$ \\
$2/59$ & $25008187278528$ & $5.984$ & $(4)$ & $(4)$ \\
$1/21$ & $62713996062732$ & $11.677$ & $(4)$ & $(4)$ \\
$1/20$ & $3224676098700$ & $12.014$ & $(4)$ & $(4)$ \\
$9/176$ & $537172430663088$ & $9.128$ & $(4,3)$ & $(4,3)$ \\
$1/15$ & $65298431329200$ & $3.549$ & $(4)$ & $(4)$ \\
$11/162$ & $235925548993728$ & $11.820$ & $(4)$ & $(4)$ \\
$12/163$ & $1481332356747$ & $8.774$ & $(4)$ & $(4)$ \\
$18/169$ & $691727893301952$ & $27.929$ & $(8,3)$ & $(8,3)$ \\
$16/103$ & $236161941552$ & $40.482$ & $(4)$ & $(4)$ \\
$8/45$ & $36725644036800$ & $18.742$ & $(4,3)$ & $(4)$ \\
$28/151$ & $205334486739963$ & $16.249$ & $(4)$ & $(4)$ \\
$36/185$ & $655658721288675$ & $8.770$ & $(4)$ & $(4)$ \\
$9/35$ & $215016420250800$ & $23.135$ & $(4,3)$ & $(4,3)$ \\
$3/10$ & $12894972292800$ & $11.223$ & $(4)$ & $(4)$ \\
$44/135$ & $277690057110675$ & $5.969$ & $(4)$ & $(4)$ \\
$64/191$ & $6546306340908$ & $26.886$ & $(4,3)$ & $(4)$ \\
$12/31$ & $4651397283987$ & $3.241$ & $(4)$ & $(4)$ \\
$24/59$ & $976460754172608$ & $13.332$ & $(4)$ & $(4)$ \\
$32/71$ & $127978811911872$ & $5.297$ & $(4)$ & $(4)$ \\
$64/141$ & $124411217464512$ & $21.275$ & $(4)$ & $(4)$ \\
$36/77$ & $19670554809675$ & $14.421$ & $(4)$ & $(4)$ \\
$25/49$ & $947944662770700$ & $21.892$ & $(4)$ & $(4)$ \\
$54/101$ & $757275886656$ & $38.535$ & $(8)$ & $(8)$ \\
$115/192$ & $96578402330700$ & $10.751$ & $(4)$ & $(4)$ \\
$36/59$ & $108470094437808$ & $8.372$ & $(4)$ & $(4)$ \\
$125/189$ & $564025075454988$ & $14.393$ & $(4,3)$ & $(4)$ \\
$93/130$ & $500168528683200$ & $17.646$ & $(4)$ & $(4)$ \\
$10/13$ & $920233198123200$ & $13.456$ & $(4)$ & $(4)$ \\
$135/169$ & $213325216369200$ & $13.751$ & $(4)$ & $(4)$ \\
$108/133$ & $3841311258288$ & $12.944$ & $(4)$ & $(4)$ \\
$142/169$ & $125143599297600$ & $31.768$ & $(4)$ & $(4)$ \\
$73/84$ & $364876952020812$ & $40.876$ & $(4)$ & $(4)$ \\
$192/199$ & $493331073220800$ & $10.808$ & $(4)$ & $(4)$ \\
$108/107$ & $904964074083$ & $11.083$ & $(4)$ & $(4)$ \\
$144/131$ & $164672552624688$ & $5.808$ & $(4)$ & $(4)$ \\
$17/14$ & $22881822328512$ & $14.378$ & $(4)$ & $(4)$ \\
$11/9$ & $113623862231088$ & $4.291$ & $(4)$ & $(4)$ \\
$192/133$ & $6148538755632$ & $27.004$ & $(4)$ & $(4)$ \\
$96/59$ & $60942608425152$ & $3.604$ & $(4)$ & $(4)$ \\
$192/115$ & $54974718532800$ & $14.622$ & $(4)$ & $(4)$ \\
$199/108$ & $237825377342892$ & $8.599$ & $(4)$ & $(4)$ \\
$21/10$ & $630537737860800$ & $17.616$ & $(4)$ & $(4)$ \\
$192/91$ & $21543469601472$ & $16.616$ & $(4)$ & $(4)$ \\
$23/9$ & $495985417776432$ & $3.357$ & $(4)$ & $(4)$ \\
$17/6$ & $481558116904128$ & $18.755$ & $(8)$ & $(8)$ \\
$200/63$ & $42084100800$ & $29.982$ & $(4)$ & $(4)$ \\
$19/5$ & $289765213930800$ & $30.101$ & $(4)$ & $(4)$ \\
$98/25$ & $983138448196800$ & $6.479$ & $(4)$ & $(4)$ \\
$107/27$ & $893080829953764$ & $6.382$ & $(4)$ & $(4)$ \\
$160/37$ & $234910155499200$ & $8.936$ & $(4)$ & $(4)$ \\
$135/31$ & $3387329820900$ & $17.945$ & $(4)$ & $(4)$ \\
$140/27$ & $4472852676075$ & $31.037$ & $(4)$ & $(4)$ \\
$99/19$ & $561623716713708$ & $39.277$ & $(8)$ & $(8)$ \\
$196/33$ & $290798716180203$ & $4.120$ & $(4)$ & $(4)$ \\
$34/5$ & $231166172203200$ & $15.452$ & $(4)$ & $(4)$ \\
$111/16$ & $448456624917552$ & $7.752$ & $(4)$ & $(4)$ \\
$160/23$ & $34968646123200$ & $11.634$ & $(4)$ & $(4)$ \\
$160/21$ & $24283440619200$ & $12.233$ & $(4)$ & $(4)$ \\
$26/3$ & $17481376905408$ & $8.447$ & $(4)$ & $(4)$ \\
$10$ & $10625486400$ & $28.407$ & $(4)$ & $(4)$ \\
$23/2$ & $10773256920768$ & $7.935$ & $(4)$ & $(4)$ \\
$184/13$ & $399406620225600$ & $17.847$ & $(4)$ & $(4)$ \\
$143/6$ & $53199180036288$ & $34.853$ & $(4)$ & $(4)$ \\
$200/7$ & $1560200846400$ & $12.309$ & $(4)$ & $(4)$ \\
$131/4$ & $113629886311824$ & $12.100$ & $(4)$ & $(4)$ \\
$175/4$ & $8006296611600$ & $16.543$ & $(4)$ & $(4)$ \\
$183/4$ & $72785433583152$ & $7.281$ & $(4)$ & $(4)$ \\
$154/3$ & $583235132356800$ & $9.480$ & $(4)$ & $(4)$ \\
$199/3$ & $956539134938700$ & $18.805$ & $(4)$ & $(4)$ \\
$70$ & $1454751748800$ & $22.764$ & $(4)$ & $(4)$ \\
$167/2$ & $521320048996032$ & $16.807$ & $(4)$ & $(4)$ \\
$191/2$ & $224003904897600$ & $8.068$ & $(4)$ & $(4)$ \\
\bottomrule\end{longtable}\endgroup
\begingroup\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{rrrrrl}
\caption{Full groups in the quartic pairs. The primary cyclic orders of $H,H\prime$ specify $\Sha=H\times H$ and $\Sha\prime=H\prime\times H\prime$. The derivative exceeds $b$.}\label{tab-selmer-CM-quartic}\\
\toprule $D$ & $N$ & $b$ & $H$ & $H\prime$ & $\lambda$\\\midrule\endfirsthead
\toprule $D$ & $N$ & $b$ & $H$ & $H\prime$ & $\lambda$\\\midrule\endhead
$-345298230$ & $22762059321600$ & $19.528$ & $(4)$ & $(2)$ & $90/193,\ 103/193$ \\
$-332981220$ & $5713957735200$ & $39.447$ & $(4)$ & $(2)$ & $65/197,\ 132/197$ \\
$-332633758$ & $194109094748416$ & $9.837$ & $(4)$ & $(2,2)$ & $94/191,\ 97/191$ \\
$-310075830$ & $1918335801600$ & $20.062$ & $(4)$ & $(4)$ & $54/199,\ 145/199$ \\
$-266822034$ & $124898326827264$ & $20.684$ & $(4)$ & $(4)$ & $53/191,\ 138/191$ \\
$-257191050$ & $4641784070400$ & $20.858$ & $(4)$ & $(4)$ & $50/191,\ 141/191$ \\
$-252349380$ & $1504002304800$ & $34.126$ & $(4)$ & $(2)$ & $45/194,\ 149/194$ \\
$-243545274$ & $12874777364736$ & $21.018$ & $(4)$ & $(2)$ & $63/181,\ 118/181$ \\
$-229327000$ & $10273849600$ & $10.649$ & $(4)$ & $(2)$ & $56/181,\ 125/181$ \\
$-218481700$ & $127593312800$ & $10.715$ & $(4)$ & $(2)$ & $73/173,\ 100/173$ \\
$-214770504$ & $6164772546816$ & $21.541$ & $(4)$ & $(2)$ & $69/173,\ 104/173$ \\
$-211598764$ & $5589592949824$ & $10.838$ & $(4)$ & $(4)$ & $52/179,\ 127/179$ \\
$-161134968$ & $2676129548544$ & $11.645$ & $(4)$ & $(2)$ & $24/197,\ 173/197$ \\
$-156445800$ & $105131577600$ & $23.388$ & $(4)$ & $(2)$ & $25/193,\ 168/193$ \\
$-144410488$ & $2546245724416$ & $11.838$ & $(4)$ & $(2)$ & $29/181,\ 152/181$ \\
$-73277470$ & $20025267001600$ & $26.784$ & $(4)$ & $(4)$ & $61/131,\ 70/131$ \\
$-72899928$ & $137635064064$ & $13.393$ & $(4)$ & $(2)$ & $59/131,\ 72/131$ \\
$-64548258$ & $16532616225024$ & $27.481$ & $(4)$ & $(4)$ & $58/127,\ 69/127$ \\
$-56870854$ & $12833704397056$ & $14.136$ & $(4)$ & $(4)$ & $41/127,\ 86/127$ \\
$-55422934$ & $7399183380736$ & $14.603$ & $(4)$ & $(4)$ & $14/163,\ 149/163$ \\
$-50901528$ & $552179775744$ & $14.605$ & $(4)$ & $(2)$ & $24/137,\ 113/137$ \\
$-27875670$ & $1552117305600$ & $34.768$ & $(4)$ & $(4)$ & $5/179,\ 174/179$ \\
$-24117009$ & $939984542784$ & $19.092$ & $(4)$ & $(2)$ & $87/199,\ 112/199$ \\
$-19369480$ & $40288518400$ & $20.004$ & $(4)$ & $(2)$ & $65/193,\ 128/193$ \\
$-10737265$ & $264566209600$ & $22.586$ & $(4)$ & $(2)$ & $55/167,\ 112/167$ \\
$-7265283$ & $1233819420192$ & $42.478$ & $(4)$ & $(2)$ & $61/148,\ 87/148$ \\
$-7024429$ & $81370985536$ & $6.321$ & $(4)$ & $(2)$ & $16/197,\ 181/197$ \\
$-5718568$ & $5306831104$ & $12.953$ & $(4)$ & $(2)$ & $29/157,\ 128/157$ \\
$-2952733$ & $25133663296$ & $14.989$ & $(4)$ & $(2)$ & $16/149,\ 133/149$ \\
$-2271049$ & $145347136$ & $7.888$ & $(4)$ & $(2)$ & $16/137,\ 121/137$ \\
$-1506478$ & $13690872064$ & $16.797$ & $(4)$ & $(4)$ & $32/103,\ 71/103$ \\
$-799765$ & $4350721600$ & $19.253$ & $(4)$ & $(2)$ & $17/97,\ 80/97$ \\
$56549$ & $102329260832$ & $30.316$ & $(4)$ & $(4)$ & $-193/100$ \\
$35299590$ & $3592086278400$ & $45.976$ & $(4)$ & $(4)$ & $-10/149,\ 159/149$ \\
$35995656$ & $452681369856$ & $22.603$ & $(4)$ & $(4)$ & $-24/107,\ 131/107$ \\
$72595067$ & $12093757401664$ & $11.306$ & $(4)$ & $(4)$ & $-137/167$ \\
$111146270$ & $212476101433600$ & $38.770$ & $(4)$ & $(4)$ & $-145/61$ \\
$124574612$ & $6085220646976$ & $17.890$ & $(4)$ & $(4)$ & $-71/101,\ 172/101$ \\
$131699220$ & $2117723457600$ & $34.858$ & $(4)$ & $(4)$ & $-20/181$ \\
$138863082$ & $231583628208384$ & $36.406$ & $(4)$ & $(4)$ & $-129/73$ \\
$139793540$ & $147767363521600$ & $70.734$ & $(4)$ & $(8)$ & $-181/184$ \\
$145922442$ & $114702043689216$ & $34.525$ & $(4)$ & $(4)$ & $-69/109,\ 178/109$ \\
$173390690$ & $242913421062400$ & $34.158$ & $(4)$ & $(4)$ & $-110/89,\ 199/89$ \\
$185357300$ & $584246209600$ & $16.713$ & $(4)$ & $(4)$ & $-100/97,\ 197/97$ \\
$199142970$ & $114323996217600$ & $63.898$ & $(4)$ & $(4)$ & $-46/149,\ 195/149$ \\
$225707922$ & $18750008496384$ & $31.269$ & $(4)$ & $(4)$ & $-59/139,\ 198/139$ \\
$236821800$ & $522902534400$ & $31.097$ & $(4)$ & $(4)$ & $-69/131,\ 200/131$ \\
$256849032$ & $52347887513856$ & $32.810$ & $(4)$ & $(4)$ & $-193/71$ \\
$273222200$ & $2369382918400$ & $16.228$ & $(4)$ & $(4)$ & $-200/71$ \\
$289009820$ & $5213737152800$ & $29.537$ & $(4)$ & $(4)$ & $-41/179$ \\
$290433482$ & $243164851937536$ & $14.835$ & $(4)$ & $(4)$ & $-62/149$ \\
$300582260$ & $28302825601600$ & $30.137$ & $(4)$ & $(4)$ & $-107/113$ \\
$315075960$ & $285668870400$ & $29.472$ & $(4)$ & $(4)$ & $-85/131$ \\
$330436182$ & $547265761138944$ & $29.622$ & $(4)$ & $(4)$ & $-114/113$ \\
$384376506$ & $383613903012096$ & $28.027$ & $(4)$ & $(4)$ & $-69/157$ \\
$392369190$ & $329213445177600$ & $55.586$ & $(4)$ & $(4)$ & $-57/173$ \\
$406412712$ & $2978192353536$ & $13.863$ & $(4)$ & $(2)$ & $-72/157$ \\
$437338250$ & $1533832710400$ & $14.077$ & $(4)$ & $(4)$ & $-137/113$ \\
$445824140$ & $74595295104800$ & $45.147$ & $(4)$ & $(4)$ & $-89/146$ \\
$446303270$ & $6569584134400$ & $26.999$ & $(4)$ & $(4)$ & $-46/199$ \\
$530798250$ & $774540806400$ & $26.078$ & $(4)$ & $(4)$ & $-57/193$ \\
$573089250$ & $1364410886400$ & $25.964$ & $(4)$ & $(4)$ & $-93/157$ \\
$575610770$ & $647262798649600$ & $25.719$ & $(4)$ & $(4)$ & $-70/181$ \\
$596774376$ & $4831485348096$ & $25.539$ & $(4)$ & $(2)$ & $-72/181$ \\
$703061832$ & $54197630505216$ & $24.668$ & $(4)$ & $(4)$ & $-73/191$ \\
$727573100$ & $44067647520800$ & $49.693$ & $(4)$ & $(4)$ & $-113/155$ \\
$806837096$ & $955295121664$ & $24.868$ & $(4)$ & $(4)$ & $-169/127$ \\
$1050122856$ & $193457833023744$ & $23.262$ & $(4)$ & $(4)$ & $-152/151$ \\
$1348843956$ & $327801453562944$ & $22.243$ & $(4)$ & $(4)$ & $-183/149$ \\
$1409077172$ & $204643095843904$ & $10.754$ & $(4)$ & $(2,2)$ & $-116/197$ \\
$1562062250$ & $6438195769600$ & $21.089$ & $(4)$ & $(4)$ & $-125/197$ \\
$1696377512$ & $433241245544704$ & $10.560$ & $(4)$ & $(4)$ & $-184/163$ \\
$1801183176$ & $5744573542656$ & $20.837$ & $(4)$ & $(4)$ & $-184/167$ \\
$1854101550$ & $294045673017600$ & $41.305$ & $(4)$ & $(4)$ & $-177/173$ \\
$2239409880$ & $59837031993600$ & $19.730$ & $(4)$ & $(2)$ & $-167/193$ \\
\bottomrule\end{longtable}\endgroup
\subsection{Divisibility of every Mordell mark}
\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-mordell-line-contents}\ignorespaces
Among the $48\,926$ marked Mordell parameters of
Proposition~\ref{prop-selmer-universal-inventory}, $48\,916$ are
primitive in $M_B(\Q)/M_B(\Q)_{\rm tors}$. The seven parameters of
content two and the three of content three are
\[
\begin{array}{c|l}
 2&135/8,\ 47/56,\ 189/2,\ 23/4,\ -49/40,\ -25/2,\ 176/5\\
 3&128,\ -108/5,\ -4/7 .
\end{array}
\]
Both markings of $B=330750$ are primitive.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-174}\ignorespaces
For any mark $P_j$, the intersection $\Q P_j\cap
(M_B(\Q)/M_B(\Q)_{\rm tors})$ has rank one.
Apply the height bound and finite reduction test of
Section~\ref{sec-selmer-universal-census} in this subgroup.
Explicitly choose $G$ in the saturated line, proposed by prime
division, and an integer $k$ with $P_j-kG$ torsion; check the
relation by rational addition. Take the positive lower bound $m$ of
Proposition~\ref{prop-selmer-universal-full-bases}, using the same
small-height enumeration when necessary. Use
\eqref{eq-selmer-mordell-height-error} on a multiple $2^hG$
to choose $K$ with $K^2m>H(G)$. For every prime $\ell<K$,
exclude $G\in\ell M_B(\Q)+M_B(\Q)_{\rm tors}$ by the good-prime
reductions described there. These tests use the full ambient group
and certify the line without an upper bound on the ambient rank.
Consequently $|k|$ is the content in that group.

One may recover $G$ without proposed division data by enumerating
rational points and checking the relation, the positive height bound
and the finite reductions. To specify the exceptional calculations,
the following integral points give saturated line generators:
\[
\begin{array}{r|r@{\qquad}r|r}
 j&G&j&G\\\hline
 135/8&(30,180)&-25/2&(75,-675)\\
 47/56&(282,5076)&176/5&(66,594)\\
 189/2&(7,21)&128&(6,-18)\\
 23/4&(69,621)&-108/5&(4,12)\\
 -49/40&(294,-5292)&-4/7&(-12,-36)
\end{array}
\]
The parameters $135/8$ and $-49/40$ have rank two. The other
eight are the exceptional divisibilities of the rank-one census.
On all other parameters $P_j$ itself passes the test. For the two
parameters of the repeated coefficient carry out the two tests with
their distinct marked points.
\end{proof}
\begin{proposition}[Direct two-point witnesses across three height boxes]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-marked-two-character-census}\ignorespaces
For the following numbers of marked curves there are two rational points
whose independence is witnessed by a nonsingular matrix of finite
reduction characters. All their indicated markings fail to generate.
\[\begin{array}{l|rr}
 &\text{models}&\text{parameters}\\\hline
E_D&19\,485&32\,328\\
M_B&11\,577&11\,578\\
E_j&18\,567&18\,567\\
\end{array}\]
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-175}\ignorespaces
Use the normalized equations and the enumeration in
Sections~\ref{sec-selmer-quartic-census},
\ref{sec-selmer-universal-census} and~\ref{sec-selmer-s6-census}.
For each row take two independent points in the saturated basis or
the indicated point-search tuple. At a good prime $q$ with
$v_\ell(\#E(\mathbf F_q))=1$, multiplication by
$\#E(\mathbf F_q)/\ell$ followed by a discrete logarithm gives a
character into $\mathbf F_\ell$. Use a second such prime for the
second row, and a further good prime $q_0\ne\ell$ with
$\ell\nmid\#E(\mathbf F_{q_0})$ to exclude rational $\ell$-torsion.
The two characters kill rational torsion. A nonzero determinant
excludes a primitive integral relation between the two points
modulo torsion. The test is unchanged by the possible existence
of further independent rational points. On $M_B$ one may use
$q\equiv2\pmod3$, when cubing permutes $\mathbf F_q$ and the
group order is $q+1$. For a higher-rank witness, retain its first two
columns and any two rows giving a nonzero minor. In each family search good primes in
increasing order and check both logarithms by scalar multiplication.
An independent reduction and group-law computation verifies every
included row. Only $B=330750$ has two markings in the Mordell column.
\end{proof}

The $18\,567$ in the last row count the particular finite witnesses
above. The point bounds in
Proposition~\ref{prop-selmer-s6-height200-census} also include
the two pairs at $53/4$ and $92$ of
Proposition~\ref{prop-selmer-j53-j92} and $25$ further pairs
in the outer annulus. This gives $18\,594$ parameters with two
independent points. The rank-one marks at $-98/33,-18/25,189/88$
have index two by Proposition~\ref{prop-selmer-s6-span-contents}.
These give the other three of the $18\,597$ negative answers.
\subsection{Eleven marked fibers with nontrivial cubic torsors}
\label{subsec-selmer-eleven-cubics}

The next examples determine the complete three-primary groups behind
eleven small failures of the Hasse principle. They also distinguish
the obstruction of the projective cubic from an obstruction caused
only by deleting its boundary.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-eleven-cubic-torsors}\ignorespaces
For every row of the following table, put $D=\lambda(\lambda-1)=abc$.
Both $A_D$ and $C_D$ have rank one, and
\[
 \Sha(A_D)[3^\infty]=0,\qquad
 \Sha(C_D)[3^\infty]\simeq(\Z/3)^2.
\]
The smooth projective cubic
$aU^3-bV^3+cW^3=0$ is a torsor under $C_D$, has a point
over every completion of $\Q$, and has no rational point.
\[
\begin{array}{r|r|rrr|rr|r}
\lambda&D&a&b&c&q_1&q_2&e\\\hline
30&870&1&5&174&2&3&1\\
51&2550&1&17&150&2&3&2\\
60&3540&1&5&708&2&3&1\\
69&4692&1&23&204&2&3&2\\
85&7140&17&7&60&6&20&2\\
102&10302&1&17&606&2&3&2\\
106&11130&1&7&1590&6&20&2\\
116&13340&1&29&460&2&5&2\\
132&17292&1&11&1572&2&3&1\\
142&20022&1&71&282&2&3&1\\
150&22350&1&5&4470&2&3&2
\end{array}
\]
Here $q_1,q_2$ are a basis of the multiplicative Selmer
space modulo rational points, and $e$ is the exponent of
their Cassels--Tate pairing in $\F_3$.
At $\lambda=30$, the second cubic
$U^3-3V^3+290W^3=0$ gives an independent Sha class.
These two classes form a basis of $\Sha(C_{870})[3^\infty]$.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-176}\ignorespaces
For every row the matrices of Theorem~\ref{thm-selmer-main-descent}
give $s_\phi=0$ and $s_\psi=4$.
The classes $[D]$ and $[\lambda(\lambda-1)^2]$ are independent
and arise from the rational torsion point and the marked point,
by \eqref{eq-selmer-marked-kummer}. The latter point is
nontorsion by Proposition~\ref{prop-selmer-integer-nontorsion}.
The two classes $q_1,q_2$ in the table complement their span.

We give the exact arithmetic underlying the pairing entries.
Write $\theta^3=D$. In the order of the preceding table,
the element $(A+B\theta+C\theta^2)/m$ has norm $q_1$
for the following integers:
\[
\begin{array}{r|rrrr}
\lambda&A&B&C&m\\\hline
30&-57748&3047&1385&107419\\
51&132806&48175&8200&1201777\\
60&-82136&6908&785&178658\\
69&256&32&1&338\\
85&84593532&3108538&89011&38945042\\
102&95325386&-4631005&209970&122652037\\
106&203971218&3261439&-20091&115801813\\
116&4303164&-91874&8411&5361878\\
132&37480&-598&69&48446\\
142&5878124&214355&7976&312889\\
150&-50204344&419287&142736&91441777
\end{array}
\]
The norm assertion is the integer identity
$A^3+DB^3+D^2C^3-3DABC=q_1m^3$.
The local comparison and Hilbert-symbol formulas of the
multiplicative pairing give the following nonzero local
exponents; every unlisted exponent is zero:
\[
\begin{array}{r|l}
\lambda&(p,\text{exponent})\\\hline
30&(3,2),(13,1),(8263,1)\\
51&(3,1),(31,1)\\
60&(3,1)\\
69&(3,2)\\
85&(2,2)\\
102&(3,2),(709,2),(172993,1)\\
106&(2,1),(3,2),(115801813,2)\\
116&(3,2),(859,1),(3121,2)\\
132&(3,2),(24223,2)\\
142&(139,1)\\
150&(3,2),(7,2),(13063111,1).
\end{array}
\]
At the finitely many relevant primes, solving the corresponding
diagonal cubic and applying the explicit Hilbert--90 comparison
gives these values; a strict Hensel inequality and a comparison
ratio in $1+p^3\mathcal O$ certify each evaluation class.
At every other prime all data are unramified units. Summing each
row modulo three gives $e$, so the alternating matrix on
the quotient is
$\left(\begin{smallmatrix}0&e\\-e&0\end{smallmatrix}\right)$
and has rank two.

Consequently the pairing bound is
$r\le s_\phi+s_\psi-1-t_\phi-t_\psi=1$.
The marked point proves equality. The defect assertion of
Theorem~\ref{thm-selmer-main-descent} now proves the full
primary groups stated here, including the absence of elements
of order nine or of a divisible three-primary subgroup.
In particular the rational $\psi$-Kummer image is exactly
the two-dimensional span already displayed.

The cubic in the statement maps to $A_D$ by
\[
 x=\frac{4bcVW}{U^2},\qquad
 y=\frac{4bc(bV^3+cW^3)}{U^3}.
\]
Indeed $aU^3=bV^3-cW^3$, and substitution verifies
$y^2=x^3+16D^2$ and
\[
 y-4D=8bc^2(W/U)^3.
\]
This is the diagonal descent covering with class $[bc^2]$
in \eqref{eq-selmer-diagonal-descent}; its Jacobian is $C_D$.
The gradient of its defining form has no common projective zero,
so the plane cubic is smooth. Direct substitution of its prime
exponent vector into the local-condition matrix gives zero in
every row, proving solubility at every place. The same vector
increases the dimension of the rational Kummer span from two
to three. A rational point on the covering would put it in that
span, a contradiction. The extension of the covering map across
the coordinate lines has the same Kummer interpretation, so this
argument also excludes a boundary point.

For the second cubic at $\lambda=30$, the class is
$[3\cdot290^2]$. Adding it and $[5\cdot174^2]$ to
$[870]$ and $[30\cdot29^2]$ gives four independent vectors
in the Selmer space. Their images are therefore independent in
the two-dimensional Sha group, as required.
\end{proof}

For the eleven computations see
\cite[Proposition~39.4, pp.~293--295]{murm-Selmer}. As a control
the trivial class lies in the rational span in every row.
\subsection{All twenty-four order-five classes of \texorpdfstring{$C_{599}$}{C599}}
\label{subsec-selmer-five599}

The full group calculation in Theorem~\ref{thm-selmer-bounded-censuses} can be made explicit by
degree-five genus-one curves. We follow
\cite[Theorem~39.5, pp.~295--299]{murm-Selmer}, using determinants
and coefficient extraction even when the numerators are large.

Put $d=599$, $B=50000d^4$, and
\[
 E:y^2=x^3-432d^2,\qquad
 F_+:y^2=x^3+B,\qquad F_-:y^2=x^3-27B.
\]
The following two rational points lie on $F_+$:
\begin{align}
 P&=\left(\frac{1435204}{9},\frac{2765638108}{27}\right),\label{eq-selmer-five-P}\\
 x(Q)&=-\frac{451520057150586021460150636}{12274195890722401385929},\notag\\
 y(Q)&=-\frac{108678188874503676179053977278813887840388}
 {1359845521256480489059271309846533}.\label{eq-selmer-five-Q}
\end{align}
Let
\[
 \phi(x,y)=\left(\frac{x^3+4B}{x^2},
                 \frac{y(x^3-8B)}{x^3}\right):F_+\longrightarrow F_-
\]
be the degree-three isogeny. Define the twelve-element set
\[
 \mathcal A=\{(0,1),(0,2)\}\ \cup\
       \{(a,b):a\in\{1,2\},\ b\in\{-2,-1,0,1,2\}\}.
\]
For $(a,b)\in\mathcal A$ write $R_{a,b}=\phi(aP+bQ)=(u,v)$ and
$b_-=-27B$. In homogeneous coordinates $X_0,\ldots,X_4$ set
\begin{align*}
 p_0&=X_1^2-X_0X_3,\\
 p_1&=(X_1-uX_0)X_4-X_0X_2-vX_0^2,\\
 p_2&=X_2X_4-vX_0X_4-X_0X_3-uX_0X_1-u^2X_0^2,\\
 p_3&=X_2^2-X_1X_3-b_-X_0^2,\\
 p_4&=X_3X_4-X_1X_2-vX_0X_1-uX_0X_2-uvX_0^2-u^2X_0X_4.
\end{align*}
These five quadrics vanish on the embedding by $|4O+R_{a,b}|$, with
affine coordinates $1,x,y,x^2,(y+v)/(x-u)$. The five functions are independent: the first four have distinct pole orders at $O$, and the last has a simple pole at $R_{a,b}$. Riemann--Roch gives dimension five, so they form the complete linear system. The degree-five genus-one embedding has a five-dimensional quadratic ideal, and these independent quadrics are its basis; its Pfaffian presentation is the one in \citet[Theorem~8.2 and its proof]{ser-Fisher2012}.

Here is a finite formula for the five equations of the required curve.
Use a second set of variables $V_0,\ldots,V_4$, and form
\[
 S(X)=\det\left(\frac{\partial p_i}{\partial X_j}\right),\qquad
 T(V)=\det\left(\sum_{k=0}^4 V_k
               \frac{\partial^2p_k}{\partial X_i\partial X_j}\right).
\]
There are unique quadratic forms $q_i(V)$ satisfying
\begin{equation}\label{eq-selmer-five-aux}
 q_i(p_0,\ldots,p_4)=\frac{\partial S}{\partial X_i}
 \quad(0\leq i\leq4).
\end{equation}
They can be computed by equating the coefficients of the degree-four
monomials in this identity: the fifteen columns are the products
$p_jp_k$, $0\leq j\leq k\leq4$. Thus \eqref{eq-selmer-five-aux} is also an
explicit rational linear-algebra definition without a choice of roots.
Define $h_0(X),\ldots,h_4(X)$ by
\begin{equation}\label{eq-selmer-five-hessian}
 \left(\sum_{i=0}^4 X_iq_i(\partial/\partial V)\right)^2T(V)
       =\sum_{k=0}^4 V_kh_k(X),\qquad
 \mathcal C_{a,b}:h_0=\cdots=h_4=0\ \subset\mathbf P^4.
\end{equation}
Every operation in these equations is over $\Q$.

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-five599-torsors}\ignorespaces
The twelve curves $\mathcal C_{a,b}$ in \eqref{eq-selmer-five-hessian} are
smooth genus-one curves of degree five with Jacobian $E$. With the
Jacobian identification from the Hessian construction and its opposite,
they represent all twenty-four nonzero elements of
\[
                 \Sha(C_{599}/\Q)\simeq(\Z/5\Z)^2.
\]
Every curve has a point over every completion of $\Q$ and has no
rational point. \end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-177}\ignorespaces
We establish the Jacobians and the common cohomological map, distinguish
the classes, and then prove local solubility.

\emph{The Hessian and its cohomological interpretation.}
The degree-five Hessian formula of Fisher
\citep[Theorem 11.2]{ser-Fisher2012} says that when $c_4=0$ its five
Pfaffians are $-3/16$ times the double contraction in
\eqref{eq-selmer-five-hessian}. The nonzero common factor does not affect
the curve. The formula applies to any basis of the quadratic ideal:
if $p$ is replaced by $Gp$, then $S$ is replaced by $(\det G)S$,
$q$ by $(\det G)q\circ G^{-1}$, and $T(V)$ by $T(G^{\mathsf t}V)$.
The vector of five output quadrics is consequently replaced by
$(\det G)^2G$ times that vector. Thus a Pfaffian basis gives exactly
the same zero scheme as the five quadrics above.

For $c_4=0$, the degree-twelve Hesse polynomial is
\[
\mathcal D(l,m)=l^{12}-440c_6l^9m^3-10560c_6^2l^6m^6
 +140800c_6^3l^3m^9+102400c_6^4m^{12}.
\]
The binary-Hessian and Jacobian formulas in \citet[Section~8,pp.~19--20 of the source version]{ser-Fisher2012}, applied at $(l:m)=(0:1)$, give
\[
             c_4(H)=0,\qquad c_6(H)=2^{30}5^5c_6^{11}.
\]
For a short equation $y^2=x^3+b_-$ this gives the isomorphic Jacobian
$y^2=x^3+2^{80}3^{30}5^5b_-^{11}$. Since
\[
 2^{80}3^{30}5^5b_-^{11}=(-432d^2)
                  \left(2^{20}3^{10}5^{10}d^7\right)^6,
\]
that Jacobian is $E$ over $\Q$, and its discriminant is nonzero.
The same Hesse polynomials and Hessian theorem prove smoothness; see \citet[Theorems~2.4,8.5 and~11.2]{ser-Fisher2012}.
Here is why one and the same isomorphism $F_-[5]\simeq E[5]$
works for all twelve curves. Start with $|5O|$ and take the
Hessian member $(0:1)$ of its pencil. The common translation
matrices identify the two torsion groups and their commutator
pairings. Over $\overline\Q$, translating by a fifth part of
$R_{a,b}$ identifies the two embeddings of $F_-$ up to projective
coordinates. Translation commutes with every torsion translation.
The Hessian is covariant, so this coordinate change takes the
Hessian member to the Hessian member, with the same identification
on translations. Changing the fifth part changes the coordinate
map by a five-torsion translation, which also acts by translation
on the Hessian member. Its action on the Jacobian is trivial.
Thus the identification descends and is independent of the choice.
Since five is odd the base theta group depends only on this paired
module \citep[Theorems~8.2 and 13.2, Lemma~14.1, (14.1) and p.~33
of the preprint]{ser-Fisher2012}.
Consequently the curves in \eqref{eq-selmer-five-hessian}, with coherent
Jacobian identifications, realize the homomorphism
\begin{equation}\label{eq-selmer-five-visible}
 F_-(\Q)/5F_-(\Q)\longrightarrow H^1(\Q,F_-[5])
 \simeq H^1(\Q,E[5])\longrightarrow H^1(\Q,E)[5].
\end{equation}
In particular there is no translation of this homomorphism by a
fixed cohomology class.

\emph{Independence.}
Theorem~\ref{thm-selmer-bounded-censuses} gives rank zero, and Lemma~\ref{lem-selmer-rational-three-torsion}, together with the exact torsion computation in that theorem, gives $E(\Q)=0$. Hence the last arrow
in \eqref{eq-selmer-five-visible} is injective. The following exact reduction
table proves that $P,Q$ are independent in $F_+(\Q)/5F_+(\Q)$:
\[
\begin{array}{c|c|c|cc}
 q&\#F_+(\F_q)&T_q=(\#F_+(\F_q)/5)\overline P
       &(\#F_+(\F_q)/5)\overline P
       &(\#F_+(\F_q)/5)\overline Q\\\hline
 59&60&(21,26)&T_q&3T_q\\
 89&90&(63,45)&T_q&4T_q
\end{array}
\]
These counts follow by summing $1+(\frac{x^3+B}{q})$ over
$x\in\F_q$ and adding the point at infinity; the multiples follow
from the rational group law. Each group order has 5-adic valuation one.
The two resulting linear characters have coefficient matrix
$\left(\begin{smallmatrix}1&3\\1&4\end{smallmatrix}\right)$, of determinant
one in $\F_5$. The isogeny $\phi$ induces an isomorphism on quotients
by five, since its dual composes with it to multiplication by three.
It follows that the 25 combinations of $\phi(P),\phi(Q)$ have distinct
images in \eqref{eq-selmer-five-visible}. The set $\mathcal A$ represents their
twelve nonzero pairs under negation.

\emph{Local solubility away from five.}
Tate's algorithm gives
\[
\begin{array}{c|c|ccc}
 &N&c_3&c_5&c_{599}\\\hline
 E&27\cdot599^2&1&1&1\\
 F_-&27\cdot25\cdot599^2&1&1&1
\end{array}
\]
and both curves have additive reduction at $3$ and $599$; $E$ has
good reduction at $5$, and $F_-$ has type $\mathrm{II}^*$ there.
At a prime $q\ne5$ where both curves have good reduction, their local
Kummer images are the unramified cohomology subgroups, identified by
$F_-[5]\simeq E[5]$. At $3$ and $599$, multiplication by five is
bijective on $F_-(\Q_q)$: it is bijective on the formal group, on the
additive smooth reduction, and on the component group of order one.
Thus its local Kummer image is zero. At the real place the first
cohomology of a module of odd order is zero.

\emph{Local solubility at five.}
We have $\#E(\F_5)=6$, so $E(\Q_5)[5]=0$: reduction has no
5-torsion and the formal group over $5\Z_5$ is torsion free.
The congruence gives $F_-(\Q_5)[5]=0$ as well. Consequently
\[
                   \#F_-(\Q_5)/5F_-(\Q_5)=5.
\]
Indeed, this local group contains an open subgroup isomorphic
to $\Z_5$. Applying multiplication by five to that subgroup
and its finite quotient shows that the cokernel has order
$5\,\#F_-(\Q_5)[5]$; the finite kernel and cokernel cancel.
The component group is trivial, and the smooth special fiber of
$F_-$ is additive. The point
\[
                 \phi(P)=\left(\frac{10547704}{9},
                                  -\frac{32353936892}{27}\right)
\]
reduces to the nonidentity smooth point $(1,4)$ modulo five. Since
multiplication by five kills the additive reduction, $\phi(P)$ is
not divisible by five. It therefore generates this local quotient.
It remains to show that $\mathcal C_{1,0}(\Q_5)$ is nonempty.

Here are complete rational operations yielding a Hensel witness.
For a matrix of coefficients define its 5-saturated row basis as
follows. At each row choose a coefficient of minimum 5-adic valuation
among the remaining rows and unused columns, breaking ties first by
row and then by column. Move its row to the current position, divide
that row by the coefficient, and clear its column in every other row.
Finally clear each row's denominators, which are units at five, and
divide its integer content, choosing the sign so that the first nonzero coefficient is positive. This computes a basis of the intersection
of its rational row space with $\Z_5^m$.

Take the coefficient rows of the five $h_k$ in the order
$X_0^2,X_0X_1,\ldots,X_0X_4,X_1^2,\ldots,X_4^2$, first clearing
denominators and dividing the integer content of each row. Saturate, make
the change $X=M_1Z$, saturate again, and do the same for $M_2,M_3,M_4$,
where
\begin{gather*}
M_1=\begin{pmatrix}1&1&5&0&0\\0&1&0&0&0\\0&0&0&5&0\\0&0&0&0&5\\1&2&0&0&0\end{pmatrix},\quad
M_2=\begin{pmatrix}1&1&1&5&0\\0&0&1&0&0\\0&1&0&0&0\\3&4&3&0&0\\0&0&0&0&5\end{pmatrix},\\
M_3=\begin{pmatrix}1&1&1&1&0\\0&0&0&1&5\\1&2&3&1&0\\4&3&4&4&0\\4&3&1&0&0\end{pmatrix},\quad
M_4=\begin{pmatrix}1&5&0&0&0\\4&0&5&0&0\\4&0&0&5&0\\4&0&0&0&5\\4&0&0&0&0\end{pmatrix}.
\end{gather*}
All four matrices are invertible over $\Q_5$. After the last saturation,
write the five equations as $g_0,\ldots,g_4$. Their coefficient rows
modulo five are
{\scriptsize
\[
\left(\begin{array}{*{15}{r}}
4&0&0&1&0&0&0&2&4&1&0&3&3&2&0\\
0&1&0&0&0&0&3&3&4&0&1&2&0&2&0\\
0&0&4&0&0&0&4&3&0&4&2&2&0&4&1\\
0&0&0&0&1&0&0&3&4&4&4&4&0&4&1\\
0&0&0&0&0&3&1&3&2&3&0&3&0&3&3
\end{array}\right).
\]}
They vanish at $z=(1,1,0,2,1)$. To certify the two redundant equations,
compute the exact kernel of the 35-by-25 coefficient matrix whose
columns are $Z_jg_i$, in increasing order of $(i,j)$. Use the usual
reduced-row-echelon nullspace with free columns in increasing order,
and saturate its five basis rows as above. The first two resulting
syzygies have the following coefficient blocks modulo five; each
block lists the coefficients of $Z_0,\ldots,Z_4$ multiplying $g_i$:
{\scriptsize
\[
\begin{array}{c|ccccc}
 &g_0&g_1&g_2&g_3&g_4\\\hline
 \ell_0&(0,0,3,0,0)&(0,0,0,4,0)&(2,3,3,2,2)&(0,0,3,2,3)&(0,0,1,2,0)\\
 \ell_1&(0,1,0,0,0)&(1,0,0,1,2)&(0,3,0,1,0)&(0,4,3,3,0)&(0,0,1,4,0)
\end{array}.
\]}
The exact identities are $\sum_i\ell_{ri}(Z)g_i(Z)=0$ for $r=0,1$.
At $z$, the determinant on the columns $g_0,g_1$ is $2$ modulo five.
In the affine chart $Z_0=1$, the Jacobian minor of $g_2,g_3,g_4$ in
the variables $Z_1,Z_2,Z_4$ is equal to $3$ modulo five. Fixing $Z_3=2$,
multivariable Hensel lifting therefore solves these last three
equations. The two exact syzygies, whose indicated minor stays a unit,
force $g_0=g_1=0$ at the lift. This proves the required $\Q_5$-point.

Since $\phi(P)$ generates the local quotient, the homomorphism
\eqref{eq-selmer-five-visible} is locally trivial at five on every combination
of $\phi(P),\phi(Q)$. Combined with the other places, its 25 distinct
images lie in $\Sha(E)[5]$. Theorem~\ref{thm-selmer-bounded-censuses} says that this
is the full group. Every nonzero image is a torsor without a rational
point, proving all assertions.
\end{proof}

A program expands all sixty quadrics directly from these determinants, verifies all sixty auxiliary identities, computes both reduction characters, and reconstructs the exact syzygies and Hensel minors. An incorrect residue point fails the same local test.
\section{Ninety-two explicit plane cubics}
\label{sec-selmer-plane92}

The rank-zero arithmetic supplies explicit failures of the Hasse principle
in two twist families \cite[Theorem~40.1, pp.~299--303]{murm-Selmer}.
Flex schemes distinguish the curves without a choice of signs
for individual cohomology classes.
For a coefficient vector $(a_0,\ldots,a_9)$ use the convention
\[
 F=a_0X^3+a_1X^2Y+a_2X^2Z+a_3XY^2+a_4XYZ+a_5XZ^2
       +a_6Y^3+a_7Y^2Z+a_8YZ^2+a_9Z^3.
\]

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-selmer-plane92}\ignorespaces
For each of the following Jacobians, the four coefficient vectors in
Table~\ref{tab-selmer-plane92-equations} define smooth, everywhere locally
soluble plane cubics with no rational point:
\[
\begin{array}{c|l}
E_D:y^2=x^3-Dx&
D=-1382,-1367,-1354,-1322,-1226,-942,-922,\\
&\phantom{D={}}-907,-886,-857,-827,-727,843,1283\\
C_D:y^2=x^3-432D^2&D=374,410,470,473,689,770,815,830,878.
\end{array}
\]
For every fixed Jacobian the four curves are pairwise nonisomorphic over
$\Q$. Their classes and their inverses are the eight nonzero elements of
$\Sha[3^\infty]\simeq(\Z/3)^2$. For $E_{-857}$ this is the three-primary
subgroup of the full Sha group of order $36$; the other twenty-two full
Sha groups have order nine.
\end{theorem}

{\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{rrr|rrrrrrrrrr}
\caption{The ninety-two cubics; $Q$ denotes the quartic-twist family $E_D$ and $C$ the cubic-twist family $C_D$.}\label{tab-selmer-plane92-equations}\\
\toprule
&$D$&$i$&$a_0$&$a_1$&$a_2$&$a_3$&$a_4$&$a_5$&$a_6$&$a_7$&$a_8$&$a_9$\\\midrule
\endfirsthead
\toprule
&$D$&$i$&$a_0$&$a_1$&$a_2$&$a_3$&$a_4$&$a_5$&$a_6$&$a_7$&$a_8$&$a_9$\\\midrule
\endhead
\bottomrule\endfoot
$C$&374&1&1&0&0&0&0&0&-11&0&0&34\\
$C$&374&2&1&0&0&0&0&0&-2&0&0&187\\
$C$&374&3&1&0&0&0&0&0&-22&0&0&17\\
$C$&374&4&11&0&0&0&0&0&-2&0&0&17\\
$C$&410&1&1&0&0&0&0&0&-5&0&0&82\\
$C$&410&2&1&0&0&0&0&0&-2&0&0&205\\
$C$&410&3&1&0&0&0&0&0&-10&0&0&41\\
$C$&410&4&5&0&0&0&0&0&-2&0&0&41\\
$C$&470&1&1&0&0&0&0&0&-5&0&0&94\\
$C$&470&2&1&0&0&0&0&0&-2&0&0&235\\
$C$&470&3&1&0&0&0&0&0&-10&0&0&47\\
$C$&470&4&5&0&0&0&0&0&-2&0&0&47\\
$C$&473&1&-2&0&15&6&6&-3&5&9&-3&13\\
$C$&473&2&43&0&0&0&0&0&11&0&0&1\\
$C$&473&3&1&0&-3&6&6&21&-4&21&-9&-3\\
$C$&473&4&-4&-9&-6&9&-12&-6&-8&9&-9&7\\
$C$&689&1&-3&3&-9&6&12&15&3&-12&-21&-20\\
$C$&689&2&53&0&0&0&0&0&13&0&0&1\\
$C$&689&3&-1&6&9&-9&12&6&12&12&15&13\\
$C$&689&4&-2&-3&-9&-6&12&15&7&-12&-9&-15\\
$C$&770&1&1&0&0&0&0&0&-14&0&0&55\\
$C$&770&2&2&0&0&0&0&0&-5&0&0&77\\
$C$&770&3&1&0&0&0&0&0&-35&0&0&22\\
$C$&770&4&7&0&0&0&0&0&-10&0&0&11\\
$C$&815&1&-5&0&3&-15&12&-6&-5&12&3&12\\
$C$&815&2&5&0&0&0&0&0&163&0&0&1\\
$C$&815&3&2&0&3&9&-12&18&-5&-18&-21&1\\
$C$&815&4&-5&0&-3&-15&-18&-9&10&18&3&8\\
$C$&830&1&1&0&0&0&0&0&-5&0&0&166\\
$C$&830&2&1&0&0&0&0&0&-2&0&0&415\\
$C$&830&3&1&0&0&0&0&0&-10&0&0&83\\
$C$&830&4&5&0&0&0&0&0&-2&0&0&83\\
$C$&878&1&-1&3&-3&3&-6&-15&9&-3&39&38\\
$C$&878&2&2&0&0&0&0&0&-1&0&0&439\\
$C$&878&3&1&-9&0&3&24&18&-12&-18&-30&-6\\
$C$&878&4&1&9&0&3&-12&-6&10&6&12&-22\\
$Q$&-1382&1&2&3&5&6&0&6&2&-3&10&5\\
$Q$&-1382&2&2&3&0&3&6&4&-1&4&9&-8\\
$Q$&-1382&3&1&1&-1&4&-2&4&-2&-5&16&2\\
$Q$&-1382&4&-1&-1&-5&-4&-6&0&2&3&12&2\\
$Q$&-1367&1&1&4&3&3&2&10&4&8&4&2\\
$Q$&-1367&2&-1&3&-1&0&-4&-9&2&-7&-1&-1\\
$Q$&-1367&3&-1&-1&-2&-4&4&-1&3&6&3&-8\\
$Q$&-1367&4&1&1&-2&3&-10&0&-1&-3&-14&9\\
$Q$&-1354&1&-3&8&2&-4&-6&-7&3&8&5&4\\
$Q$&-1354&2&2&2&-3&5&-8&5&1&-12&3&2\\
$Q$&-1354&3&-1&-5&3&5&-8&-2&-2&11&-7&4\\
$Q$&-1354&4&2&0&3&2&-10&8&-2&9&-1&2\\
$Q$&-1322&1&1&-3&5&3&0&-4&2&-3&7&6\\
$Q$&-1322&2&-2&4&-2&5&4&0&2&-5&3&-4\\
$Q$&-1322&3&2&-2&-2&7&8&0&-4&1&3&-4\\
$Q$&-1322&4&2&-2&-4&3&-6&3&-2&-5&-5&2\\
$Q$&-1226&1&2&0&-3&-2&2&10&2&-7&-3&-6\\
$Q$&-1226&2&-1&3&-2&-3&-6&-7&4&0&2&4\\
$Q$&-1226&3&2&4&-5&2&0&-3&-2&-2&-7&-6\\
$Q$&-1226&4&1&3&1&0&0&5&2&15&13&6\\
$Q$&-942&1&-2&-2&1&-1&8&-2&2&0&-4&-6\\
$Q$&-942&2&-3&-1&4&3&10&5&4&5&1&-4\\
$Q$&-942&3&2&-3&1&-2&8&-2&-3&0&1&-4\\
$Q$&-942&4&-1&2&1&-1&6&5&-6&-10&-6&4\\
$Q$&-922&1&-1&0&0&0&6&-7&3&5&-6&-6\\
$Q$&-922&2&1&0&-2&4&-2&-1&-1&2&-13&-2\\
$Q$&-922&3&-1&-2&-4&-2&2&-1&1&1&6&-16\\
$Q$&-922&4&2&3&-1&2&-6&6&-1&6&4&-1\\
$Q$&-907&1&2&-3&-4&-2&6&4&1&-5&1&-9\\
$Q$&-907&2&-2&1&4&-4&0&-2&1&-2&9&3\\
$Q$&-907&3&1&1&-4&-1&-4&-5&3&-1&7&-1\\
$Q$&-907&4&-3&5&1&-4&-6&-6&4&6&0&1\\
$Q$&-886&1&-1&1&-2&1&-6&-5&-2&-9&-1&-6\\
$Q$&-886&2&2&2&1&0&-6&1&2&-3&0&-7\\
$Q$&-886&3&-2&2&2&-5&-2&1&2&0&-9&5\\
$Q$&-886&4&-1&-1&-2&-4&6&0&2&2&-1&-7\\
$Q$&-857&1&1&1&0&-1&0&9&3&-1&-9&4\\
$Q$&-857&2&1&-1&5&1&-4&-4&-3&-1&-7&-1\\
$Q$&-857&3&-1&-2&-2&-1&6&-5&1&-5&-6&-6\\
$Q$&-857&4&1&0&2&4&0&1&-2&-5&4&9\\
$Q$&-827&1&1&6&4&3&6&4&1&-3&-1&-5\\
$Q$&-827&2&-1&-1&1&-3&-4&-3&1&0&-13&4\\
$Q$&-827&3&-1&-2&-5&-5&-2&2&2&3&5&-2\\
$Q$&-827&4&-2&0&5&-2&8&-4&-2&7&3&3\\
$Q$&-727&1&-1&-4&-4&3&-2&-8&-2&4&4&1\\
$Q$&-727&2&1&2&0&1&0&9&1&8&0&2\\
$Q$&-727&3&1&-3&-2&2&-6&0&-3&-9&-11&-1\\
$Q$&-727&4&1&4&1&1&6&7&2&-5&4&2\\
$Q$&843&1&1&1&-1&-1&12&-1&1&5&4&-3\\
$Q$&843&2&1&4&0&-1&-2&-2&-1&-5&5&7\\
$Q$&843&3&-1&-2&4&7&-4&5&-1&-6&2&-2\\
$Q$&843&4&-2&2&4&5&-14&-4&-1&2&8&-1\\
$Q$&1283&1&1&4&-5&6&-2&-4&2&-8&-3&3\\
$Q$&1283&2&-1&-2&-5&3&12&1&3&1&-1&3\\
$Q$&1283&3&1&-2&-2&-6&6&4&1&-1&10&-2\\
$Q$&1283&4&1&2&-2&-1&10&-2&-3&7&5&5\\
\end{longtable}
}

\begin{lemma}[Flexes of a rank-zero torsor]
\leavevmode\clubpenalty=10000\relax\label{lem-selmer-flex-detection}\ignorespaces
Let $V/\Q$ be a smooth plane cubic with Jacobian $E$, and suppose
$E(\Q)/3E(\Q)=0$. Then $V(\Q)$ is nonempty if and only if $V$ has
a rational flex. If two such curves with the same Jacobian are isomorphic
over $\Q$, their finite flex schemes are isomorphic over $\Q$.
Consequently their numbers of rational flexes over $\F_p$ agree at every
common prime of smooth reduction with $p\ne3$. \end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-178}\ignorespaces
Let $L$ be the hyperplane bundle. If $R\in V(\Q)$, the class
$L-3R$ belongs to $E(\Q)$ and is $3P$ for some $P\in E(\Q)$.
Translate $R$ by the appropriate sign of $P$. The resulting rational
point $R'$ satisfies $L\simeq\mathcal O_V(3R')$; the corresponding
line cuts out $3R'$, so $R'$ is a flex. The converse is immediate.

If $f:V_1\to V_2$ is an isomorphism, $f^*L_2-L_1\in E(\Q)$.
Translation changes a degree-three bundle by three times the translating
point. Surjectivity of multiplication by three therefore lets us modify
$f$ by a rational translation so that it preserves the hyperplane bundles.
It then identifies their flex schemes. At a smooth prime different from
three, the flex scheme is a torsor under the finite étale group $E[3]$:
it parametrizes the points $R$ with $3R=L$. Its Frobenius permutation is
therefore determined by its unramified generic Galois set. An isomorphism
over $\Q$ identifies those permutations and their fixed-point counts.
This argument does not assume that a chosen projective coordinate matrix
is integral at the prime.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-selmer-plane92}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-179}\ignorespaces
Theorem~\ref{thm-selmer-bounded-censuses} gives finite rational groups of order
prime to three and the asserted full Sha orders. We verify the proposed
curves and their classes as follows. Put
$H(F)=-\tfrac12\det\operatorname{Hess}(F)$. The invariant normalization is
fixed by the identities
\begin{align*}
 H(\ell F+H(F))={}&3(c_4\ell^2+2c_6\ell+c_4^2)F
                  +(\ell^3-3c_4\ell-2c_6)H(F),\\
 H(H(F))={}&3c_4^2F-2c_6H(F).
\end{align*}
The two cases $\ell=1,-1$, together with the second identity, determine
$c_4,c_6$ without taking a square root when $c_6=0$. Exact coefficient
comparison for the printed vectors gives
\[
\begin{array}{c|cc}
\text{family}&c_4&c_6\\\hline
E_D&48D&0\\
C_D&0&5832D^2.
\end{array}
\]
The nonzero invariant discriminant
$(c_4^3-c_6^2)/1728$ is supported on the primes dividing $6D$.
By \citet[Theorems~2.4 and 8.5 and \S10.2]{ser-Fisher2012}, each curve is
smooth of genus one and its Jacobian in the conventional short equation
is $y^2=x^3-c_4x/48-c_6/864$.
This is $E_D$ in the first row. In the second it is
$y^2=x^3-27D^2/4$, and $(X,Y)=(4x,8y)$ identifies it with $C_D$.

At every prime dividing $6D$, exact integral vectors $z$ satisfy
\[
 v_p(F(z))>2\min_i v_p(F_{X_i}(z)).
\]
Here are bounds for reproducing all $312$ witnesses. Set one
coordinate equal to $1$, in the order $X,Y,Z$, and try the other
two in lexicographic order in $\{-6,\ldots,6\}^2$. Stop at the
first strict inequality. This gives $277$ witnesses. In the
remaining $35$ cases try $(x,y,1)$ for $x=0,1$ and
$0\le y<p$, again in lexicographic order. The largest minimum
gradient valuation is one and the largest value valuation is nine.
Varying a coordinate with
minimal derivative valuation and applying strict Hensel gives a nonzero
local point. At every other prime the invariant discriminant is a unit.
The smooth genus-one reduction has at least $p+1-2\sqrt p>0$ points,
which lift. At the real place an odd-degree homogeneous form has a
nonzero zero, by joining antipodal points on the sphere. Thus all curves
are locally soluble everywhere. Their degree-three hyperplane divisor
makes their periods divide three.

We next prove nontriviality and separation. At each prime in
Table~\ref{tab-selmer-plane92-profiles}, geometric smoothness can also
be checked without the invariant criterion: multiply the three partial
quadrics by all six quadratic monomials. Among the resulting eighteen
rows in the fifteen-dimensional space of quartics, an exact fifteen-row
minor is nonzero modulo $p$. A common projective zero over
$\overline{\F}_p$ would then annihilate all degree-four monomials,
which is impossible. Enumerating
\[
 (x:y:1),\quad(1:y:0),\quad(0:1:0)
\]
and testing $F=H(F)=0$ gives the flex profiles in that table.
Every profile contains zero. A rational flex would reduce to a flex
at each of these smooth primes, so none exists. The preceding lemma
proves that every torsor class is nonzero.

The four profiles for each fixed Jacobian are distinct. The same lemma
therefore proves that the four underlying curves are pairwise
nonisomorphic. For these $j=0$ and $j=1728$ curves the only group
automorphisms over $\Q$ are $\pm1$; the additional complex multiplication
units are not rational. Forgetting the Jacobian identification thus
identifies precisely the opposite torsor classes. The four cubics yield
eight distinct nonzero classes of order three. Since the proved
three-primary order is nine, these exhaust the group and prove its
stated structure.

All finite steps in this proof use the printed equations, polynomial
identities, exact projective enumeration and strict integer valuation
inequalities. The local vectors, smoothness minors and complete flex
lists form the associated finite certificate. A second computation
from the equations alone reproduced all of them; increasing one
coefficient by one fails the assigned-Jacobian check.
\end{proof}

{\small
\begin{longtable}{cr|c|cccc}
\caption{Three good primes and the four corresponding flex-count vectors.}\label{tab-selmer-plane92-profiles}\\
\toprule
&$D$&primes&$F_1$&$F_2$&$F_3$&$F_4$\\\midrule\endfirsthead
\toprule
&$D$&primes&$F_1$&$F_2$&$F_3$&$F_4$\\\midrule\endhead
\bottomrule\endfoot
$C$&374&31,61,73&$(0,9,0)$&$(9,0,0)$&$(0,0,9)$&$(0,0,0)$\\
$C$&410&19,67,79&$(0,9,0)$&$(0,0,0)$&$(0,0,9)$&$(9,0,0)$\\
$C$&470&7,37,67&$(0,0,9)$&$(0,0,0)$&$(0,9,0)$&$(9,0,0)$\\
$C$&473&5,97,151&$(0,0,0)$&$(3,0,0)$&$(0,9,0)$&$(0,0,9)$\\
$C$&689&7,79,181&$(0,9,0)$&$(3,0,0)$&$(0,0,0)$&$(0,0,9)$\\
$C$&770&43,61,139&$(0,0,9)$&$(0,9,0)$&$(9,0,0)$&$(0,0,0)$\\
$C$&815&7,37,193&$(0,0,9)$&$(3,0,0)$&$(0,0,0)$&$(0,9,0)$\\
$C$&830&61,73,157&$(0,0,0)$&$(0,0,9)$&$(0,9,0)$&$(9,0,0)$\\
$C$&878&5,61,313&$(0,0,9)$&$(3,0,0)$&$(0,9,0)$&$(0,0,0)$\\
$Q$&-1382&23,47,59&$(0,0,3)$&$(0,0,0)$&$(3,0,0)$&$(0,3,0)$\\
$Q$&-1367&11,23,83&$(0,0,0)$&$(0,3,0)$&$(0,0,3)$&$(3,0,0)$\\
$Q$&-1354&11,47,107&$(3,0,0)$&$(0,3,0)$&$(0,0,3)$&$(0,0,0)$\\
$Q$&-1322&11,23,59&$(0,0,0)$&$(3,0,0)$&$(0,0,3)$&$(0,3,0)$\\
$Q$&-1226&11,47,167&$(3,0,0)$&$(0,0,0)$&$(0,3,0)$&$(0,0,3)$\\
$Q$&-942&23,47,73&$(0,0,0)$&$(3,0,0)$&$(0,0,9)$&$(0,3,0)$\\
$Q$&-922&11,23,47&$(0,3,0)$&$(0,0,0)$&$(3,0,0)$&$(0,0,3)$\\
$Q$&-907&11,47,59&$(0,0,0)$&$(0,3,0)$&$(0,0,3)$&$(3,0,0)$\\
$Q$&-886&23,47,71&$(0,3,0)$&$(0,0,0)$&$(0,0,3)$&$(3,0,0)$\\
$Q$&-857&23,59,107&$(0,0,3)$&$(0,3,0)$&$(0,0,0)$&$(3,0,0)$\\
$Q$&-827&11,13,23&$(0,0,3)$&$(0,0,0)$&$(3,0,0)$&$(0,9,0)$\\
$Q$&-727&11,47,167&$(3,0,0)$&$(0,3,0)$&$(0,0,3)$&$(0,0,0)$\\
$Q$&843&11,23,97&$(3,0,0)$&$(0,3,0)$&$(0,0,0)$&$(0,0,9)$\\
$Q$&1283&11,47,71&$(0,3,0)$&$(0,0,0)$&$(0,0,3)$&$(3,0,0)$\\
\end{longtable}
}
\section{A common finite character in two weights}
\label{sec-selmer-two-weights}

The relation between a radical field and a complex-multiplication
elliptic curve is a relation between their Galois characters.
The finite character alone has weight zero; multiplying its inverse
by the Hecke character of a fixed elliptic curve gives weight one.
The comparison is a consequence of Artin formalism and the classical
complex-multiplication twist formulas.  We give the representation
decomposition, including the hypotheses needed for a pure quartic field.
The comparison follows \cite[\S41, pp.~303--305]{murm-Selmer}.
For induction see \citet[Chapter~VIII, \S10, pp.~261--262]{ser-MilneCFT2020}
and for the elliptic formulas see
\citet[Theorems~5.6--5.7, preprint pp.~13--14]{ser-RubinSilverberg2009}.

For $n=3,4$ put $K_n=\Q(\mu_n)$, choose $\alpha^n=D$ with
$D\in\Q^\times$, and write
\[
 \chi_{D,n}(\sigma)=\frac{\sigma\alpha}{\alpha}
 \quad(\sigma\in G_{K_n}).
\]
This is a character with values in $\mu_n$.
Its Artin $L$-function over $K_n$ is denoted by
$L_{K_n}(\chi_{D,n},s)$; equivalently it is the Artin
$L$-function over $\Q$ of its induced representation.
All equalities of $L$-functions below include the ramified Euler
factors, interpreted using inertia invariants.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-selmer-two-weights}\ignorespaces
\textup{(a)} Suppose $D\notin\Q^{\times3}$ and put
$F_3=\Q(\sqrt[3]D)$ and $C_D:x^3+y^3=D$.
The normal closure of $F_3$ has group $S_3$, and
\begin{equation}\label{eq-selmer-cubic-Artin-quotient}
 \zeta_{F_3}(s)=\zeta(s)L_{K_3}(\chi_{D,3},s).
\end{equation}
If $\psi_1$ is the Hecke character of $C_1$ over $K_3$, then
the Hecke character of $C_D$ is
\begin{equation}\label{eq-selmer-cubic-character-twist}
 \psi_D=\chi_{D,3}^{-1}\psi_1,
 \qquad L(C_D,s)=L_{K_3}(\chi_{D,3}^{-1}\psi_1,s).
\end{equation}
The twisting identity holds also when $D$ is a rational cube.

\textup{(b)} Suppose $\chi_{D,4}$ has exact order four,
or equivalently $D\notin\Q^{\times2}\cup(-\Q^{\times2})$.
Put $F_4=\Q(\sqrt[4]D)$ and $E_D:y^2=x^3-Dx$.
The normal closure of $F_4$ has dihedral group of order eight, and
\begin{equation}\label{eq-selmer-quartic-Artin-quotient}
 \zeta_{F_4}(s)=\zeta_{\Q(\sqrt D)}(s)
                      L_{K_4}(\chi_{D,4},s).
\end{equation}
For every $D\in\Q^\times$, without the exact-order hypothesis,
the Hecke characters satisfy
\begin{equation}\label{eq-selmer-quartic-character-twist}
 \psi_D=\chi_{D,4}^{-1}\psi_1,
 \qquad L(E_D,s)=L_{K_4}(\chi_{D,4}^{-1}\psi_1,s),
\end{equation}
where $\psi_1$ is the character of $y^2=x^3-x$.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-180}\ignorespaces
First consider the finite representations.  In the cubic case
$X^3-D$ is irreducible over $\Q$, and its root field is disjoint
from the quadratic field $K_3$.  Over $K_3$ its three roots are
$\alpha,\omega\alpha,\omega^2\alpha$.
The normal-closure group is generated by the cyclic permutation
$\rho$ of these roots and an involution fixing $\alpha$ and
inverting $\omega$.  Thus it is $C_3\rtimes C_2=S_3$.
The permutation representation on the roots decomposes as
\[
 \Q[\operatorname{Hom}(F_3,\overline\Q)]\otimes\C
      \simeq \mathbf1\oplus
          \operatorname{Ind}_{G_{K_3}}^{G_\Q}\chi_{D,3}.
\]
Indeed, the constant vector gives $\mathbf1$ and the two
nonconstant Fourier vectors have $C_3$-characters $\chi_{D,3}$
and $\chi_{D,3}^{-1}$, interchanged by the involution.

For the quartic case, the character has order less than four
if and only if $\sqrt D\in K_4$, or equivalently $D$ is a
square in $K_4$.  If $(a+bi)^2\in\Q^\times$ for $a,b\in\Q$,
then $2ab=0$; its value is a rational square or the negative
of one.  This proves the stated equivalent condition.
When neither $D$ nor $-D$ is a rational square, $[K_4(\alpha):K_4]=4$, and hence
$[F_4:\Q]=4$ and $F_4\cap K_4=\Q$.
The automorphisms
\[
 \rho(\alpha)=i\alpha,\quad\rho(i)=i,
 \qquad\tau(\alpha)=\alpha,\quad\tau(i)=-i
\]
satisfy $\rho^4=\tau^2=1$ and $\tau\rho\tau=\rho^{-1}$.
They give the whole dihedral group.
The four Fourier vectors for its action on the roots decompose
the permutation representation as
\[
 \mathbf1\oplus\varepsilon_D\oplus
          \operatorname{Ind}_{G_{K_4}}^{G_\Q}\chi_{D,4},
\]
where $\varepsilon_D$ is the quadratic character of
$\Q(\sqrt D)/\Q$.  The vector of Fourier exponent two
has this character: $\rho$ changes the sign of $\alpha^2$
and $\tau$ fixes it.  The remaining exponents one and three
give the induced two-dimensional summand.

For completeness, the zeta factorization follows directly
at every prime from these representation identities.
For a number field $F$, the inertia-invariant part of its
permutation representation has a basis indexed by the inertia
orbits on embeddings.  Frobenius cycles on this basis have
lengths equal to the residue degrees of the primes of $F$.
Its determinant Euler factor is therefore the Dedekind-zeta
Euler factor.  Determinants multiply on direct sums, and the
Euler factors of an induced character are the corresponding
Euler factors over its base field. Indeed the cosets above a
prime of residue degree $f$ form $f$ inertia orbits permuted
cyclically by Frobenius. On each orbit an invariant vector is
determined by its value at one representative, fixed by the
inertia stabilizer there. On returning after $f$ steps the action
on that space is the local Frobenius of the base field. Thus for
a character the determinant contributes $1$ in the ramified case
and $1-\chi(\mathrm{Frob})T^f$ in the unramified case, where
$T=p^{-s}$ and ramification refers to the character.
Applying this to the two
displayed decompositions proves
\eqref{eq-selmer-cubic-Artin-quotient} and
\eqref{eq-selmer-quartic-Artin-quotient}, including ramified primes.

We next check the twisting orientation.  The Weierstrass model
of $C_D$ is $y^2=x^3-432D^2$.  Over $K_3(\alpha)$, the map
\[
 f_D(x,y)=(x/\alpha^2,y/\alpha^3)
\]
identifies it with $C_1$.  If $c=\chi_{D,3}(\sigma)$, then
$f_D^\sigma=[c]f_D$, where $[c](x,y)=(cx,y)$ is the chosen
complex-multiplication action on $C_1$.
Use the Tate-module eigenspace on which $[c]$ acts by $c$,
and arithmetic Frobenius. In comparing Euler factors at $p$ take
a Tate prime different from $p$. Since
$f_D^\sigma=\sigma f_D\sigma^{-1}$,
transport by $f_D$ changes the Galois character
from $\psi_1$ to $c^{-1}\psi_1$.
For $E_D$ the same formula with $\alpha^4=D$ identifies
$E_D$ with $E_1$, and
$f_D^\sigma=[c]f_D$ with
$[c](x,y)=(c^{-2}x,c^{-3}y)$.
In particular $[i](x,y)=(-x,iy)$.
It again gives $\psi_D=\chi_{D,4}^{-1}\psi_1$.
These are identities of global Galois characters, so they
identify inertia-invariant Euler factors as well as good factors.
Complex conjugation exchanges the two eigenspaces, and induction
to $\Q$ is the two-dimensional representation of the elliptic
curve.  This gives the two asserted elliptic $L$-functions.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-selmer-two-weights-traces}\ignorespaces
Let $p$ be a good prime not dividing the numerator or denominator
of $D$ or $6$.
In the cubic case, if $p\equiv1\pmod3$, choose a generator
$\pi$ of a prime above $p$ with $\pi\equiv-1\pmod3$ and put
$c=(D/\pi)_3$.  The weight-zero trace and elliptic trace are
\begin{equation}\label{eq-selmer-cubic-two-traces}
 c+\overline c,\qquad
 a_p(C_D)=-(\overline c\,\pi+c\,\overline\pi).
\end{equation}
The first trace is the number of roots of $X^3-D$ modulo $p$
minus one, when $D\notin\Q^{\times3}$.
In the quartic case, if $p\equiv1\pmod4$, take
$\pi\equiv1\pmod{2+2i}$ and $c=(D/\pi)_4$.  The two traces are
\begin{equation}\label{eq-selmer-quartic-two-traces}
 c+\overline c,\qquad
 a_p(E_D)=\overline c\,\pi+c\,\overline\pi.
\end{equation}
Under the exact-order-four hypothesis, the first trace is the
number of roots of $X^4-D$ minus the number of roots of $X^2-D$
modulo $p$.  Both induced finite-character traces and both
elliptic traces are zero at their respective inert good primes.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-181}\ignorespaces
The finite traces follow from the preceding permutation
decompositions.  For the elliptic normalization,
\citet[Theorem~5.6]{ser-RubinSilverberg2009} gives the quartic formula.
For the cubic formula apply their Theorem~5.7 to
$y^2=x^3+16b$ with $b=-27D^2$.
Since $-27=(\sqrt{-3})^6$, its sixth-power residue character
is the cubic character of $D$; their primary generator is
$-\pi\equiv1\pmod3$.  This gives
\eqref{eq-selmer-cubic-two-traces}.
At an inert prime the induced representation has an off-diagonal
matrix and hence trace zero.  The same conclusion for the
elliptic curves also follows directly: cubing is bijective
when $p\equiv2\pmod3$, and the summands for $x$ and $-x$
in the quartic character sum cancel when $p\equiv3\pmod4$.
\end{proof}

\begin{example}[Degenerate quartic characters]
\leavevmode\clubpenalty=10000\relax\label{ex-selmer-degenerate-quartic-character}\ignorespaces
The exact-order hypothesis in
\eqref{eq-selmer-quartic-Artin-quotient} cannot be suppressed.
For $D=4$, take $\alpha=\sqrt2$.  Then
$F_4=\Q(\sqrt2)$ and $\Q(\sqrt D)=\Q$, while
$\chi_{4,4}$ is quadratic over $\Q(i)$.
Writing $\varepsilon_d$ for the quadratic character of
$\Q(\sqrt d)$, induction gives
\[
 \operatorname{Ind}_{G_{\Q(i)}}^{G_\Q}\chi_{4,4}
       =\varepsilon_2\oplus\varepsilon_{-2}.
\]
Thus the quotient is $L(\varepsilon_2,s)$, whereas
$L_{\Q(i)}(\chi_{4,4},s)$ has the additional factor
$L(\varepsilon_{-2},s)$.  Already at $p=5$, the coefficients
are $-1$ and $-2$, respectively.

For $D=-4$, take $\alpha=1+i$.  Then $\alpha^4=-4$,
$F_4=\Q(\sqrt D)=\Q(i)$, and $\chi_{-4,4}$ is trivial.
The quotient is $1$, whereas its proposed right-hand
factor would be $\zeta_{\Q(i)}(s)$; their coefficients at
$p=5$ are $0$ and $2$.
Both examples still satisfy the elliptic twisting identity
\eqref{eq-selmer-quartic-character-twist}.
\end{example}
\section{Consequences of the released low-corank theorems}
\subsection{The unrestricted Selmer converse}
\label{sec-selmer-announced-converse}

The implication in \cite[Corollary~42.1, pp.~305--306]{murm-Selmer}
was conditional on a converse for the full Selmer group. We use
the unrestricted theorem of the October preprint as an external
input. The rank calculation alone would not give the hypothesis.

\begin{corollary}[Analytic extension of the prescribed rank-one families]
\leavevmode\clubpenalty=10000\relax\label{cor-selmer-announced-converse}\ignorespaces
Every curve in Theorem~\ref{thm-selmer-main-rankone} has analytic rank
one and satisfies the full Birch--Swinnerton-Dyer formula.
The prescribed three-primary groups and the quantitative
parameter bound are unchanged.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-182}\ignorespaces
For either curve the Kummer exact sequence is
\[
0\longrightarrow E(\Q)\otimes\Q_3/\Z_3
\longrightarrow\Sel_{3^\infty}(E/\Q)
\longrightarrow\Sha(E)[3^\infty]\longrightarrow0.
\]
The first term has corank one and the last is finite by
Theorem~\ref{thm-selmer-main-rankone}. Thus the middle
term has corank one. The unrestricted converse
\cite[Theorem~1.1, p.~3]{ser-OpenAISelmer2026} applies to every
elliptic curve over $\Q$ at every prime, with no additional
reduction or residual-image condition. It gives analytic
rank one and full finiteness. Both curves have complex
multiplication, so \citet[Theorem~1.1]{ser-WWX2026} gives the
full leading-term formula. This application uses the
converse at $p=3$, including additive reduction and a
rational three-isogeny; a converse restricted to good
ordinary reduction or an irreducible residual
representation would not suffice.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{rem-selmer-converse-verification-scope}\ignorespaces
The external AI source is pinned to commit
\texttt{fd4aeeb2ee4fc729c18d}\allowbreak\texttt{98444fed42fd0529eeeb}.
For the two length bounds see Propositions~3.7 and~9.7
and the conclusion on p.~68. Rational cohomology and tame
Frobenius choices give a one-sided Selmer-length upper
bound of zero or two. Successive divisions of weighted
Heegner classes, integral theta families and a positive
Fourier--Jacobi coefficient produce a lower bound over
the full Artin coefficient ring. Cusp lifting, the
simple trace formula, local Galois flags and bounded
descent through the Hecke order preserve the nilpotent
information needed for the contradiction. In the present
application the known nontorsion point has nonzero
$3$-adic logarithm; the required length is $b_*=1$.

The quadratic-twist density input can also be deduced
from the independently assembled two-primary source's
Theorem~1.1 and Smith's distribution of full two-power
Selmer coranks, followed by M\"obius inversion from all
integers to signed squarefree integers
\cite[Theorem~1.1, p.~4]{ser-OpenAITwoPrimary2026}
\cite[Theorem~1.1, p.~2]{ser-Smith2025}.
Indeed, write $A_r(X)$ for the count of twists of full
two-power Selmer corank $r$ with $0<|d|\le X$. The count
restricted to squarefree $d$ is
$\sum_{m\le\sqrt X}\mu(m)A_r(X/m^2)$, since multiplying
$d$ by a square leaves the twist unchanged. After division by
$2X$ the summands are bounded by $1/m^2$. Thus the limit for
$r=0,1$ is $1/(2\zeta(2))$, half the squarefree density.
The two-primary theorem then gives the analytic ranks on
these two sets. Only the exceptional set of density zero needs
to be avoided within each fixed admissible congruence class.
The proof of the two-primary Theorem~1.1 ends on p.~159
and uses no odd-prime converse. Its Corollary~1.2 does use
the unrestricted converse.
Burungale and Tian choose the second field by a mixed moment
with prescribed splitting and still use the OpenAI automorphic
lower bound \cite[Proposition~3.1, Theorems~5.1--5.2 and~9.1]{ser-BurungaleTian2026}.
They credit ChatGPT and Claude for help with reading and
exposition on p.~13. These arguments leave open the comparison of ranks for
an arbitrary rank-two specialization from the primary-group
theorem alone. We take the leading-term theorems below as
external inputs.
\end{remark}
\subsection{The low-corank formula and the rank-one rows}
\label{subsec-selmer-s6-low-corank-comparison}
The October 7, 2026 preprint of OpenAI states an exact leading-term
formula for elliptic curves over $\mathbb Q$ when the full $q$-power
Selmer group has corank at most one for some prime $q$
\cite[Theorem~1.1]{ser-OpenAIBSD2026}. We apply this theorem
with its period and height normalizations. For the separation of
the converse, the formula at two and the odd valuations see
\S2.1 and pp.~91--92 of that preprint.

\begin{corollary}[Exact orders on the rank-one rows]
\leavevmode\clubpenalty=10000\relax\label{cor-selmer-s6-rankone-external}\ignorespaces
For every rank-one row
of Table~\ref{tab-selmer-s6-leading-data}, the integer center $m$ in
that row is the exact order of $\Sha(E_j/\mathbb Q)$.
For any of these rows with proved
$\Sha(E_j)[2^\infty]\simeq(\mathbb Z/2^a\mathbb Z)^2$,
one has $a=v_2(m)/2$, and the odd-primary part has order
$m/2^{2a}$.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-183}\ignorespaces
On these rows the positive first derivative gives a simple zero.
The analytic rank-one theorem gives rational rank one and finite
$\Sha$. The exact sequence
\[
 0\longrightarrow E(\mathbb Q)\otimes\mathbb Q_q/\mathbb Z_q
 \longrightarrow\operatorname{Sel}_{q^\infty}(E/\mathbb Q)
 \longrightarrow\Sha(E/\mathbb Q)[q^\infty]\longrightarrow0
\]
therefore gives Selmer corank one for every $q$. Thus
\cite[Theorem~1.1]{ser-OpenAIBSD2026} applies. More directly,
its Proposition~10.4, p.~91, supplies every odd-primary
valuation from the already known analytic rank one, while
\cite[Theorem~1.1]{ser-OpenAITwoPrimary2026} gives rationality,
positivity and the correct two-primary valuation. This route
does not require the unrestricted converse. Equality of the
valuations of two positive rational numbers at every prime
proves their equality. The preprint uses
the same integral over all real components and the same height
$H(P)=\lim_n4^{-n}h_x(2^nP)$ as our regulator computation. Its
formula identifies $Q_1(E)$ with the integer $\#\Sha(E)$. The two
endpoints of the computed interval isolate $m$. The asserted
two-primary exponent then follows by taking $v_2$.
\end{proof}
For $j=-71/7$ the isolated integer is $81$. By
Theorem~\ref{thm-selmer-s6-noncm3-exact}, the odd-primary group has
two equal cyclic factors at three. By the same external theorem
the full group on this curve is consequently $(\mathbb Z/9\mathbb Z)^2$.
More generally, one can verify the preprint's hypothesis without
a derivative on a fiber with a nontorsion point and a certified
two-descent upper bound one. Indeed, let $S$ be the full
two-power Selmer group. The maps $\Sel_{2^n}\to S[2^n]$
are onto with kernel $E(\Q)[2^\infty]/2^nE(\Q)[2^\infty]$
by the Kummer sequences. A point of order two in the divisible
part of $S$ has a half in $S[4]$. Lifting the half to $\Sel_4$
and projecting to $\Sel_2$ gives a representative in the
radical of the Cassels pairing. This radical also contains the
kernel at level two, of dimension $\dim_{\F_2}E(\Q)[2]$.
Subtracting this dimension from that of the radical gives an
upper bound on the corank of $S$.
The point gives the opposite inequality. Thus the same hypothesis
also gives analytic rank one and the full formula on such a
fiber. The numerical order in the corollary uses the additional
leading-term enclosure.

The rank-one corollary covers \(255\) rows. On the other
\(343\), the rational points alone give Selmer corank at
least two at every prime by the same exact sequence. For
their full orders see p.~\pageref{sec:iiib-varying-orders},
where the added input is \cite[Theorem~1.1]{IIIBStrongQ}.

\begin{proposition}[Separated square orders on the outer fibers]
\leavevmode\clubpenalty=10000\relax\label{prop-selmer-s6-outer34-quotients}\ignorespaces
On the $34$ fibers of Proposition~\ref{prop-selmer-s6-outer34-obstructions}
the normalized real leading term satisfies
\[
 61<Q_1(E_{127})<67,\qquad 6<Q_1(E_j)<26\quad(j\ne127).
\]
The low-corank formula used in
Corollary~\ref{cor-selmer-s6-rankone-external} gives the full
Tate--Shafarevich group $(\Z/8)^2$ at $j=127$ and
$(\Z/4)^2$ on the other $33$ fibers.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{ser-proof-184}\ignorespaces
For each parameter in Table~\ref{tab-selmer-s6-outer34-derivatives},
take the enclosed derivative from its Mellin sum, on the minimal short
model for the parameter shown. The point at $x=0$ generates the free
group. Evaluate its height by the smooth-reduction duplication formula
above and the total real period by the arithmetic--geometric mean.
Multiplying the period and height by the local component factors
gives the denominator of $Q_1$; the torsion order is one throughout.
Rational interval division has lower endpoints greater than $6.19$
and upper endpoints less than $25.81$ for $j\ne127$. At $127$ the
enclosure lies in $(61.70,66.30)$. For example, $j=-163$ gives
$15.24<Q_1<16.76$. All inequalities in this computation concern
the real quotient alone. By Proposition~\ref{prop-selmer-s6-outer34-obstructions}
the finite two-primary group is $(\Z/2^{a_j})^2$, $a_j\ge2$.
The perfect alternating pairing forces the odd part to have square
order also. These $34$ parameters lie outside
Table~\ref{tab-selmer-s6-leading-data}. Apply the argument of
Corollary~\ref{cor-selmer-s6-rankone-external} directly to each of
them. Rank one and finiteness in
Proposition~\ref{prop-selmer-s6-outer34-obstructions} give full
Selmer corank one at every prime by the Kummer sequence.
Hence \cite[Theorem~1.1]{ser-OpenAIBSD2026} identifies $Q_1$
with the group order, a square of a multiple of four. The two open intervals contain only $64$ and $16$,
respectively, among such squares. These orders exhaust the displayed
two-primary groups.
\end{proof}

\chapter[Fields, points and valuation boundaries]{Fields, rational points and valuation boundaries in the manuscript of 1983}
\label{chap:manuscript149}
\begin{readerhead}
\rhitem{The question.}
In cote~149 \cite{GrothCote149}, centralizers enter both the
recovery of an extension from an outer action (scans~13--20)
and the comparison of a field with its models (scans~45 and~127).
The chapter also treats the separation of points by sections
(scans~25--36); and, in the last part of the notes, valuations of a function field, their centers on models, the
strata of a boundary, and the groups attached to them (scans~99--104 and~119--135). For each passage it asks
which statement is true, and under which hypotheses.

\rhitem{What it proves.}
A profinite extension of \(\Gamma\) by a group \(P\) with trivial center is the fibre product of
\(\operatorname{Aut}(P)\) and \(\Gamma\) over \(\operatorname{Out}(P)\), as a topological group
(Proposition~\tref{prop-m149-centerless-extension}).
Proposition~\tref{prop:m149-fieldcenter} proves the assertion marked
with a star on scan~45. For a curve a birational section has a
nontrivial centralizer on the cyclotomic kernel exactly when it
stabilizes a rational place (Proposition~\tref{prop:m149-bir}).
His proof that points are separated by sections uses, on
scan~34, that the rational points of a semi-abelian variety form a finitely generated group, which is false for
\(\mathbb G_m(\mathbb Q)\) (Correction~\tref{corr:source-g149-finite-generation}); the group is the sum of a
finite group and a free group, which is enough (Proposition~\tref{prop-m149-semiabelian-group}), and the theorem
stands (Corollary~\tref{cor-m149-kummer-points}). Two counterexamples limit the role of semi-abelian
varieties: a nodal cubic, and a surface fibred in hyperbolic curves of genus zero that has no immersion into one
(Counterexamples~\tref{ex-m149-nodal-albanese} and~\tref{ex-m149-polycurve-no-immersion}). On valuations: the
points of the inverse limit of all proper models are the valuation rings
(Proposition~\tref{prop-m149-valuation-centers}); there are valuations of \(\mathbb Q(x,y)\) of rank one with
value group \(\mathbb Q\) or \(\mathbb Z[1/2]\), and a discrete one whose residue field is infinite over
\(\mathbb Q\) (Propositions~\tref{prop-m149-rankone-values} and~\tref{prop-m149-infinite-residue}); the inertia
group of a valuation with value group \(\Gamma_v\) is
\(\operatorname{Hom}(\Gamma_v,\widehat{\mathbb Z}(1))\) (Proposition~\tref{prop-m149-inertia-module}).
When \(I_v\ne1\), its normalizer is the decomposition group
of the coarsening obtained by killing the largest divisible
convex subgroup (Proposition~\tref{prop-m149-inertia-normalizer}).
On boundaries: after a blow-up the map from local inertia to the fundamental group can have a kernel, and the
list of images of local inertia groups changes (Propositions~\tref{prop-m149-blowup-kernel}
and~\tref{prop-m149-blowup-diagonal}); along a stratum the inertia is related to the fundamental group of the
stratum through the Chern classes of the normal bundles (Proposition~\tref{prop-m149-stratum-chern}); for a
product of two hyperbolic curves, every good compactification maps to the product of the completions
(Proposition~\tref{prop-m149-product-terminal}).
The margin on scan~120 asks whether trivial inertia in
\(\pi_1(U)\) forces a center on \(U\).
Equation~\eqref{eq:iiib-center-tower} proves this for the
tower of proper pairs described on p.~\pageref{par:iiib-tower-groups}
when the types \((0,0),(0,1)\) are excluded and the value group
has no nonzero divisible subgroup. In general inertia can be
nonzero and have trivial image
(p.~\pageref{par:iiib-nonzero-inertia}).
Equation~\eqref{eq:iiib-cover-residues} tests this image using
cyclic torsors on pointed finite covers.
Equation~\eqref{eq:iiib-smith-inertia} uses integer relations
among meridians and applies to all fibre types. 

For a Selmer section of a hyperbolic curve over a number field,
Proposition~\tref{prop:m149-central} gives simultaneous
cuspidally central lifts past all finite sets of punctures.
Changing the curve by a double cover can prevent a chosen
lift from extending (Example~\tref{ex:m149-trace}).
For prescribed local lifts the two tests are ramification and
reciprocity (Proposition~\tref{prop:m149-match}). A neighborhood
can remove a given residue precisely under the elementwise
condition of Proposition~\tref{prop:m149-kill-residue}. Even
when every character sum vanishes separately the ramification
test can fail for a tuple of local points
(Example~\tref{ex:m149-reciprocity}).
For a stable marked model in residue characteristic zero,
Proposition~\tref{prop:m149-jsj} recovers the node groups and
thicknesses even when the cusps are unmarked in the group.
At a node the index of the subgroup generated by the two
circle fibers equals the thickness. At the Tate cusp no
residue splitting gives the arithmetic action of a smooth
curve. In the two ramified twists of
Section~\tref{subsec:m149-three} every splitting does.

\rhitem{What it rests on.}
For the lifting question on scans~57--58 and~127 we use
Borne, Emsalem and Stix \cite{IIIBBESv2}. For prescribed lifts
we use Poitou--Tate duality \cite[I, Theorem~4.10]{sel-Milne}
and the residue sequence \cite[Theorem~3.6.1]{IIIBCTSBG}.
The passage from Selmer
sections to all full sections uses the preprint
\cite[Theorem~1.1]{fer-OpenAI2026Padic} through
Proposition~\tref{prop-fermat-local-affine}.
For the nodes we use Hoshi and Mochizuki
\cite{IIIBHMNodes,IIIBHMI} and Xu's theorem on the profinite
groups of $3$-manifolds \cite{IIIBXuJSJ}.
For the field groups we use Minamide and Tsujimura \cite{IIIBInternal},
and for the lifted cusps Stix \cite{TangStix} and
Theorem~\tref{cl-thm:cyclotomic}. Other inputs include
SGA~1 \cite{SGA1}, the theorem of Lang and N\'eron in Conrad's account \cite{M149Conrad}; Tamagawa
\cite{M149Tamagawa1997} and Hoshi \cite{M149Hoshi,M149HoshiPolycurves}; Kuhlmann on value groups and residue
fields \cite{M149KuhlmannValueGroups}; Zariski and Samuel \cite{M149ZariskiSamuel1960}; the criterion of Oda and
Tamagawa for good reduction \cite{C2Tamagawa1994,M149Tamagawa1997}, stated as Theorem~\tref{thm-m149-good-reduction}; Mochizuki's
theorem on open homomorphisms between Galois groups of function fields \cite{M149MochizukiLocal}, stated as
Theorem~\tref{thm-m149-open-birational}.

\rhitem{What stays open.}
His programme of recovering the boundary, with its strata and their neighborhoods, from the groups is not carried
out; the chapter marks what any such statement must assume. For the scope of the existence results on field sections see
p.~\pageref{par:m149-birlit}. Chapter~\tref{ch:closing} relates
these questions to the fixed points of a section.
\end{readerhead}

\noindent\emph{Methods used:} compactness of profinite groups, Kummer torsors,
divisor exact sequences, the Lang--N\'eron theorem, valuation centers on
proper models, local meridian calculations and the decomposition
of a surface bundle along tori.

Cote~149 moves from fields and their finite covers to rational points, and
then from rational points to valuations and boundary strata. These passages
must be read together. The group attached to a field has many quotients
coming from its models; a section of a quotient alone
does not specify a lift to the field group. A local boundary group can also lose information when it
maps into the global group. We develop the algebraic comparisons first,
so that the hypotheses of the proposed reconstruction principles remain
visible.

The manuscript references in this chapter are to the numbered scans in the
official Montpellier copy of cote~149 \cite[cote~149]{GrothCote149}. Its modern cover
is scan~1.   The corrections developed below carry no claim of novelty. The present proofs state
the mathematical objects and maps without adopting the notebook's
provisional shorthand.

\section{Continuous extensions and maps}

On scans~16--20, the outer action of the arithmetic quotient is used to
recover a group extension. The following statement includes the topology
needed when the geometric group is not finitely generated.

\begin{proposition}[Recovery of a centerless extension]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-centerless-extension}\ignorespaces
Let
\[
 1\longrightarrow P\longrightarrow E\longrightarrow\Gamma\longrightarrow1
\]
be an exact sequence of profinite groups, and assume \(Z(P)=1\).
Give the group of continuous automorphisms \(\operatorname{Aut}(P)\)
the compact-open topology and \(\operatorname{Out}(P)\) its quotient
topology. If \(\rho:\Gamma\to\operatorname{Out}(P)\) is the outer
action, then
\[
 E\xrightarrow{\ \sim\ }
 \operatorname{Aut}(P)\times_{\operatorname{Out}(P)}\Gamma,
 \qquad e\longmapsto(\operatorname{int}(e)|_P,\overline e)
\]
is an isomorphism of topological groups. In particular this pullback is
profinite; the assertion does not require the full automorphism group
to be profinite.
\end{proposition}
\sourcecredit{Grothendieck's extension construction (cote~149, scans~16--20) \citet[cote~149, scans~16--20]{GrothCote149}; the formulation makes its topological hypotheses explicit.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-centerless-extension}\ignorespaces
An element of the kernel belongs to \(P\) and centralizes \(P\),
so is trivial. For a pair \((a,\gamma)\) in the pullback, choose
\(e\in E\) above \(\gamma\). Equality of the outer classes gives
\(a\operatorname{int}(e)^{-1}=\operatorname{int}(p)\) for a unique
\(p\in P\); the element \(pe\) has the required image. This proves
bijectivity and respects multiplication.
Conjugation \(E\times P\to P\) is continuous. Compactness of \(P\)
makes the associated map into the compact-open automorphism group
continuous. The latter group is Hausdorff; its subgroup
\(\operatorname{Inn}(P)\) is the compact image of \(P\), hence is
closed. The quotient and the displayed pullback are Hausdorff. The
continuous bijection from compact \(E\) to this pullback is therefore
a homeomorphism.
\end{proof}

\begin{proposition}[Lifting an equivariant geometric map]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-extension-map}\ignorespaces
Let \(E,E'\) be profinite extensions over the same quotient \(\Gamma\),
with kernels \(P,P'\). Let \(\varphi:P\to P'\) be continuous and
assume \(C_{P'}(\varphi(P))=1\). Suppose its class modulo inner
automorphisms of \(P'\) intertwines the two outer \(\Gamma\)-actions.
Then there is exactly one continuous homomorphism
\(F:E\to E'\) over \(\Gamma\) restricting to \(\varphi\).
\end{proposition}
\sourcecredit{The map comparison accompanying Grothendieck's extension construction \citet[cote~149, scans~16--20]{GrothCote149}; the displayed formulation keeps the chosen extensions and actions.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-extension-map}\ignorespaces
For \(e\in E\) above \(\gamma\), choose any \(e'_0\in E'\)
above \(\gamma\). The assumed outer equality says that some
\(q\in P'\) makes \(e'=qe'_0\) satisfy
\[
 \operatorname{int}(e')\circ\varphi
       =\varphi\circ\operatorname{int}(e)|_P.
\]
Two such elements differ by an element of
\(C_{P'}(\varphi(P))\), so \(e'\) is unique. Define \(F(e)=e'\).
Uniqueness applied to a product proves multiplicativity, and applied
to \(p\in P\) gives \(F(p)=\varphi(p)\).
The graph is the closed subset of \(E\times E'\) cut out by equality
of the quotient images and the displayed identities for every \(p\in P\).
Its projection to \(E\) is a continuous bijection of compact Hausdorff
spaces, hence a homeomorphism. Thus \(F\) is continuous.
Finally, any competing extension map satisfies the same defining
identities, which proves uniqueness.
\end{proof}

These two elementary arguments isolate what the centralizer hypothesis
does. They do not prove that an arbitrary outer homomorphism of
arithmetic groups comes from a morphism of schemes. That recognition
problem also requires the arithmetic and geometric hypotheses in the
Hom theorems discussed in Chapter~\ref{ch:reconstruction}.

Read the distinction between the outer action and the whole
étale topos on scans~50--52 and~69 alongside the square on
scan~22. The argument on p.~\pageref{par:iiib-fibre-points}
proves faithfulness over the base before passing to fractions.
The example on p.~\pageref{par:iiib-units-before} shows why
the inverse of an equivalence is a different matter.
\begin{correction}[The rank-one exception to the free-group centralizer assertion]
\leavevmode\clubpenalty=10000\relax\label{corr:source-g149-centralizer}\ignorespaces
In particular, a nontrivial procyclic group is its own centralizer.
The free-group assertion on scan~15 must exclude rank~one before it
can be used to supply the hypothesis above.
\end{correction}
\sourcecredit{Grothendieck's free-group centralizer assertion \citet[cote~149, scan~15]{GrothCote149}; the procyclic case is the qualification stated here.}

\subsection*{Centralizers before and after adjoining roots of unity}

Theorem~1 of the manuscript concerns an open subgroup of an
absolute Galois group. On scan~45, in formulating condition~c$'$,
Grothendieck needs the same conclusion for the usually much
smaller subgroup that fixes every root of unity
\cite[cote~149, scans~13--15 and~45]{GrothCote149}.
This distinction matters even for the application to curves.
In a section problem it lets us compare a centralizer in the
arithmetic group with one in the geometric group.

\begin{proposition}[The centralizer in the field group]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-fieldcenter}\ignorespaces
Let $K$ be finitely generated over $\mathbb Q$ or over
$\mathbb Q(\mu_\infty)$. Fix an algebraic closure $\bar K$ and
write $\overline{\mathbb Q}$ for its field of algebraic numbers.
For every open $H\subset G_K$, put
$H^\circ=H\cap G_{K(\mu_\infty)}$. Then
\[
           C_{G_K}(H^\circ)=C_{G_K}(H)=1.
\]
Every open subgroup of $G_{K\overline{\mathbb Q}}$ also has
trivial centralizer in that geometric group.
\end{proposition}

\begin{proof}
A profinite group in which every open subgroup has trivial
centralizer is called \emph{slim}. Minamide proves slimness for
the absolute Galois group of every Hilbertian field
\cite[Theorem~2.1 and Corollary~2.3, p.~186]{IIIBMinamide}.
For the smaller subgroup we use the stronger characterization
in Minamide and Tsujimura
\cite[Proposition~1.2 and Theorem~2.7]{IIIBInternal}.
For a Hilbertian field $k$, every \emph{nontrivial closed normal}
subgroup of $G_k$ has trivial centralizer.

Here is the argument via two results on Galois extensions
\cite[Statement B2]{IIIBKernel}.
Let $N$ be such a normal subgroup and $C=C_{G_k}(N)$.
The closed normal subgroup $C\cap N=Z(N)$ is abelian.
There can be no nontrivial abelian closed normal subgroup $A$.
Indeed its fixed field $M$ in $k^{\rm sep}$ would be Galois
over $k$ and would have nontrivial absolute group $A$.
Jarden's theorem \cite[(2) and Proposition~2.5]{IIIBJarden}
then says that almost every pair in $A^2$, for Haar measure,
generates topologically a free profinite group of rank two.
Such a group maps onto $S_3$. Thus $C\cap N=1$.
If $C\ne1$, the two proper subfields of $k^{\rm sep}$ fixed by
$C$ and by $N$ would be Galois over $k$ with compositum
$k^{\rm sep}$. Haran and Jarden exclude this
\cite[Theorem~2.4 and Corollary~2.5, pp.~746--747]{IIIBHaranJarden}.
This proves the characterization. Minamide and Tsujimura's own
proof uses indecomposability after passage to a proper open subgroup
of $CN$.

The Hilbertian inputs are Hilbert's irreducibility theorem over
number fields, Kuyk's theorem for abelian extensions of Hilbertian
fields, and the theorems for rational function fields of positive
transcendence degree and for finite extensions
\cite[\S4, Theorems~1 and~2(a),(d),(g)(2), pp.~24--25]{IIIBGeyer}.
In particular $K$ is Hilbertian. Take a finite Galois extension
$K_1/K$ in $\bar K$ with $G_{K_1}\subset H$, using the normal
core of $H$. Then
\[
   G_{K_1(\mu_\infty)}\ \triangleleft\ G_K,\qquad
   G_{K_1(\mu_\infty)}\subset H^\circ .
\]
This normal subgroup is nontrivial. The field $K_1(\mu_\infty)$
is Hilbertian and cannot be algebraically closed, as one sees
by specializing $Y^2-T$. This proves both equalities.
The geometric field $K\overline{\mathbb Q}$ is either
$\overline{\mathbb Q}$ itself or finite over a rational function
field in a positive finite number of variables over
$\overline{\mathbb Q}$. Its absolute group is accordingly trivial
or slim \cite[Statements B4, B12 and D8]{IIIBKernel}.
\end{proof}

\paragraph{How far can one shrink the subgroup?}
Over $\mathbb Q$ the same conclusion holds for $G_{k(\mu_{\ell^\infty})}$
for each number field $k$ by inclusion. It holds also for the absolute
groups of the maximal abelian, nilpotent, solvable and totally real
extensions of $\mathbb Q$ \cite[Statement B3]{IIIBKernel}.
Each is the subgroup of a proper Galois extension. Indeed the
splitting field of $T^3-2$ has group $S_3$ by Eisenstein and
the discriminant $-108$. This group has three Sylow $2$-subgroups
and is neither abelian nor nilpotent. The polynomial $T^5-T-1$
of Chapter~\ref{ch:kummer-finite-depth} has group $S_5$, which
is not solvable since its derived group $A_5$ is perfect.
The totally real extension omits $i$. In each case the normal
subgroup criterion applies. The requirement of nontriviality
cannot be dropped, since the centralizer of the trivial subgroup
is all of $G_{\mathbb Q}$.

\paragraph{The starred assertion by valuations.}
The case of a number field in scan~45 also has a direct Kummer
proof. We give Claude Fable's argument
\cite[round~2, R3, and notes on scan~45]{IIIBReading149}
with the details in \cite[Statement B1]{IIIBKernel}.
Suppose $\sigma\in G_{\mathbb Q}$ centralizes $G_{k(\mu_\infty)}$.
Enlarge $k$ to any finite Galois number field $k'$ containing it
and write $F=k'(\mu_\infty)$. Then $\sigma$ centralizes $G_F$.
For any algebraic number $b$, its stabilizer in $G_F$ is the
stabilizer of $\sigma b$, whence $F(b)=F(\sigma b)$.

If $\sigma$ acts nontrivially on $k'$, choose a rational prime
$p$ splitting completely in $k'$. To see that such primes exist,
take the monic minimal polynomial of an integral primitive element,
translated to have nonzero constant term $c$. If $B$ is a product
of any finite list of primes, the value at $cBt$ divided by $c$
is an integer congruent to $1$ at every listed prime.
For large $t$ it has a prime factor outside the list. Exclude the
discriminant primes in the list. A root modulo $p$ then gives a
degree-one prime by Dedekind's theorem, and normality gives complete
splitting. In particular $p$ is unramified in the entire coefficient
field $k'$.

Choose one prime $\mathfrak p$ above $p$. It moves under $\sigma$.
By the Chinese remainder theorem choose $a\in k'^\times$ with
$v_{\mathfrak p}(a)=1$ and $v_{\mathfrak q}(a)=0$ for every other
$\mathfrak q$ above $p$. Extend $v_{\mathfrak p}$ to $F$, with $v(p)=1$. Then
\[
 v(F^\times)=(p-1)^{-1}\mathbb Z[1/p].
\]
Indeed the completion of $k'$ at $\mathfrak p$ is $\mathbb Q_p$.
Roots of unity of order prime to $p$ enter unramified extensions
by Hensel's lemma, and the polynomials $\Phi_{p^r}(1+T)$ are
Eisenstein of degree $(p-1)p^{r-1}$, also over unramified
extensions. Taking the union gives the displayed group.

Choose $\ell\nmid p(p-1)$ prime. Since $v(a)=1$ is not divisible
by $\ell$ in this group, a root $b^\ell=a$ generates a cyclic
extension of degree $\ell$ over $F$. A generator acts on
$b$ by a primitive multiplier, and its eigenspaces are the
$F b^j$, $0\le j<\ell$. As $(\sigma b)^\ell\in F$ and
$F(\sigma b)=F(b)$, we have $\sigma b=d b^j$ with $d\in F^\times$
and $0<j<\ell$. Hence $0=v(\sigma a)=\ell v(d)+j$, impossible in
the displayed group. Thus $\sigma$ fixes $k'$ pointwise, and
allowing all $k'$ gives $\sigma=1$.

\paragraph{The free groups in the manuscript proof.}
For a free profinite group $P$ of finite rank $r\ge2$,
every open subgroup $V$ is free profinite of rank
$1+[P:V](r-1)$. Indeed the corresponding cover of the bouquet
of $r$ circles has this graph rank. The subgroup in the discrete
free group carries its full profinite topology, since taking the
core of any subgroup of finite index in it gives a subgroup of
finite index in the ambient group. Completion therefore gives $V$.
In particular $V^{\rm ab}$ is torsion-free.
If $z\ne1$ in $P$ had finite order, take an open normal $N$
missing $z$ and put $V=N\langle z\rangle$. The nontrivial cyclic
quotient $V/N$ detects $z$ but factors through $V^{\rm ab}$,
a contradiction. Moreover $V$ has trivial centre by Nakamura
\cite[Corollary~(1.3.4), p.~85]{IIIBNakamura1994}.
For $V$ normal this embeds $C_P(V)$ into $P/V$, so that
torsion-freeness makes the centralizer trivial. Passing to the
normal core handles an arbitrary open subgroup. These answer
the two marginal questions on scan~15 in the stated ranks.

Slimness passes through extensions. A centralizing element first
has trivial image in the quotient, then centralizes the intersection
of the open subgroup with the kernel. It also passes to directed
inverse limits with surjective transition maps. Compactness makes
each projection onto, hence open, and every projection of the
centralizing element is trivial \cite[Statement B5]{IIIBKernel}.
For example, on the dense opens of an integral normal variety
in characteristic zero the transition maps of fundamental groups
are onto. A connected finite \'etale cover remains connected on
restriction by normality. The limit is the absolute Galois
group of the function field since each finite separable extension
becomes finite \'etale over a dense open. The same argument applies
after extending the constants to their algebraic closure. This is
the passage to the limit in the argument on scans~13--15.
The field proof above works independently of any choice of
a family of models with free geometric factors.

One can now also make the reduction to number fields in the
manuscript. Let $k$ be the algebraic closure of $\mathbb Q$ in
a field $K$ finitely generated over $\mathbb Q$. Under
$G_K\twoheadrightarrow G_k$ an open $H$ has open image $H_0$,
and $H^\circ$ maps onto $H_0\cap G_{k(\mu_\infty)}$, since the
cyclotomic character factors through the quotient. A centralizing
element has trivial image by the starred assertion just proved.
In the geometric kernel it centralizes the open subgroup
$H\cap G_{K\overline{\mathbb Q}}$, so is trivial by geometric
slimness. This gives in particular the centre assertion for the
open arithmetic subgroup on scan~14.

\paragraph{The ambient group in a section problem.}
\phantomsection\label{par:m149-ambient}
Take a profinite extension $1\to P\to E\xrightarrow{q}G_K\to1$
and a continuous section over an open subgroup $H\subset G_K$.
For every open subgroup $\Omega$ of $H^\circ$,
\[
                     C_E(s(\Omega))=C_P(s(\Omega)).
\]
Indeed $\Omega$ contains $H_1^\circ$ for a sufficiently small
open subgroup $H_1\subset H$ by the subspace topology.
The image under $q$ of the left side centralizes $H_1^\circ$,
so is trivial by Proposition~\ref{prop:m149-fieldcenter}.
This explains the equivalence in (32)--(33) on scan~127
\cite[Statement B6]{IIIBKernel}. To decide the common value
one must specify whether $E$ belongs to the field or to a model.

\section{Rational points and the semiabelian correction}

\begin{correction}[Finite generation of semiabelian rational points]
\leavevmode\clubpenalty=10000\relax\label{corr:source-g149-finite-generation}\ignorespaces
Scan~34 uses finite generation of the rational points of a semiabelian
variety. The assertion fails for \(\mathbb G_m(\mathbb Q)\), but the
point-separation argument has a stronger and correct algebraic input.
The abelian-variety input is the theorem of Mordell--Weil, N\'eron and
Lang--N\'eron in the form of \citet[Corollary~7.2, p.~23]{M149Conrad}.
\end{correction}
\sourcecredit{Grothendieck's point-separation argument \citet[cote~149, scan~34]{GrothCote149}; the abelian-variety input is \citet[Corollary~7.2, p.~23]{M149Conrad}, with the complete replacement in Proposition~\ref{prop-m149-semiabelian-group}.}
Conrad's proof of the function-field theorem on pp.~23--26 reduces to
a curve over algebraically closed constants, proves weak finite
generation by the Kummer sequence, and proves finiteness of bounded
height classes modulo the trace by a finite-type Hom scheme. These
are the ingredients needed for the finite-generation conclusion; no
finite-generation assertion for a torus is imported.

\begin{proposition}[The abstract group of semiabelian points]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-semiabelian-group}\ignorespaces
Let \(K\) be finitely generated over its prime field and let
\(1\to T\to G\to A\to1\) be a semiabelian variety over \(K\).
The abelian group \(G(K)\) is a direct sum of a finite group and a
free abelian group, possibly of infinite rank. Consequently
\[
 \bigcap_{n\ge1}nG(K)=0.
\]
If \(\operatorname{char}K=p>0\), then
\[
 \bigcap_{(n,p)=1}nG(K)=G(K)[p^\infty].
\]
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~5.1 and its proof in Proposition~5.8 and Theorem~5.9,
pp.~85--89]{ser-MilneANT2020}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-semiabelian-group}\ignorespaces
Let \(L/K\) be a finite splitting field for \(T\), and let \(k\)
be the algebraic closure of the prime field in \(L\). It is a number
field or a finite field. On a normal projective integral \(k\)-model
\(Z\) of \(L\), the divisor homomorphism has kernel \(k^\times\):
an element with zero divisor and its inverse are regular by normality,
and a regular function on proper \(Z\) is algebraic over \(k\),
hence belongs to \(k\). Thus
\[
 1\longrightarrow k^\times\longrightarrow L^\times
 \longrightarrow\operatorname{im}(\operatorname{div})\longrightarrow0.
\]
The last group is a subgroup of the free group of prime divisors and
is free abelian. The sequence splits abstractly. For a number field,
the same divisor sequence on its ring of integers has finitely
generated unit kernel by Dirichlet's theorem
\cite[Theorem~5.1 and its proof in Proposition~5.8 and Theorem~5.9,
pp.~85--89]{ser-MilneANT2020}. Its image is free. For a finite field
the multiplicative group is finite. In either case \(L^\times\)
is finite torsion plus a free abelian group.

Embed \(T(K)\) in \(T(L)\simeq(L^\times)^{\dim T}\).
Its torsion is finite, and the quotient by torsion is a subgroup
of a free abelian group, hence free. Therefore
\(T(K)=T_{\rm tors}\oplus F\) with \(F\) free.
The image \(B\) of \(G(K)\to A(K)\) is finitely generated by
the Lang--N\'eron consequence
\cite[Corollary~7.2]{M149Conrad}. Choose lifts of finitely many
generators of \(B\), and let \(H\) be the subgroup they generate.
The subgroup \(H\cap T(K)\) is finitely generated. It is contained
in a finitely generated direct summand \(T_0\) of \(T(K)\) which
also contains \(T_{\rm tors}\): only finitely many coordinates in
a free basis are used. Write \(T(K)=T_0\oplus T_1\). Then
\[
 G(K)=(H+T_0)\oplus T_1.
\]
The sum is all of \(G(K)\), since \(H\) surjects onto \(B\).
An element in the intersection belongs to \(T_1\) and to
\((H\cap T(K))+T_0\subset T_0\), so is zero.
The first summand is finitely generated and the second is free,
which proves the structure assertion. The intersection of all
multiples is zero on a free group and on a finite group. On a
finite group the intersection of prime-to-\(p\) multiples is
exactly its \(p\)-primary subgroup. These observations prove both
formulas.
\end{proof}

\begin{corollary}[Kummer separation in characteristic zero]
\leavevmode\clubpenalty=10000\relax\label{cor-m149-kummer-points}\ignorespaces
Let \(K/\mathbb Q\) be finitely generated and let \(X/K\) be
geometrically connected. If \(X\) admits an immersion into a
semiabelian variety, distinct \(K\)-points determine distinct
geometric-conjugacy classes of sections, already after abelianizing
the geometric kernel. For a semiabelian \(G\), the kernel of the
Kummer map retaining a nonempty set \(\Sigma\) of primes is the
finite torsion of \(G(K)\) supported outside \(\Sigma\).
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-kummer-points}\ignorespaces
Multiplication by \(n\) on \(G\) is a finite \(G[n]\)-torsor.
Its pullback by a point \(x\) is the Kummer class
\(\delta_n(x)\in H^1(K,G[n])\), whose kernel is \(nG(K)\).
The geometric monodromy of this torsor is abelian. Equal section
classes after geometric abelianization therefore give
\(\delta_n(x)=\delta_n(y)\), or \(x-y\in nG(K)\), for every
\(n\). Proposition~\ref{prop-m149-semiabelian-group} gives \(x=y\).
Apply this after the immersion \(X\hookrightarrow G\), which is
injective on points. If only \(\Sigma\)-integers are used, the same
structure theorem computes the intersection of their multiples:
the free coordinates vanish, as do the primary torsion coordinates
at primes in \(\Sigma\); all other torsion coordinates remain.
\end{proof}

For the direct computation on paths see
Section~\ref{sec-g14204-path-displacement}. The first assertion
is a case of \citet[Lemma~3.10]{ReconCS}. A rational point
of the target torsor identifies that torsor with its semiabelian
group. In particular this application of Kummer-faithfulness also
works for maps injective on the points under consideration.
For the terminology and the sub-\(p\)-adic example, see
\citet[Definition~1.2 and Remark~1.2.3(i), p.~6]{M149Hoshi}.
That remark refers to an earlier proof of the sub-\(p\)-adic assertion;
the finite-generation and divisor proof above supplies the special
case needed here. For instance, omitting a prime \(q\) identifies
the Kummer images of \(1\) and \(\zeta_q\) over
\(\mathbb Q(\zeta_q)\). The need to retain every prime is a uniform
assertion over fields and groups, not an assertion about each
individual torsion-free example.

\begin{counterexample}[A reduced source whose homology is not semiabelian]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-nodal-albanese}\ignorespaces
Over \(\mathbb C\), the nodal cubic
\(Y^2Z=X^2(X+Z)\) has no nonconstant morphism into a semiabelian
variety, although its first integral homology is \(\mathbb Z\).
Thus a universal recipient for pointed morphisms into semiabelian
varieties need not recover the first homology of a reduced connected
singular source, as the unrestricted assertion on scan~25 would require.
\end{counterexample}
\sourcecredit{Grothendieck's unrestricted homological assertion \citet[cote~149, scan~25]{GrothCote149}; the stated human input is \citet[Corollary~3.8, p.~5]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-nodal-albanese}\ignorespaces
The normalization is \(\mathbb P^1\), with map
\[
 [t:s]\longmapsto[s(t^2-s^2):t(t^2-s^2):s^3].
\]
The points \([1:1]\) and \([-1:1]\) are identified, and the map
is an isomorphism away from them. A map to a semiabelian variety,
composed with its abelian quotient, is constant on \(\mathbb P^1\)
by \citet[Corollary~3.8, p.~5]{ThetaMilne}. Its image then lies
in a torus fiber. Every invertible function on \(\mathbb P^1\) is
constant, so the map into that fiber is constant too. Surjectivity
of normalization proves constancy on the cubic. Topologically the
cubic is a two-sphere with two distinct points identified. Attaching
a path between those points before identification, or the elementary
cellular chain calculation, gives homotopy type
\(S^2\vee S^1\). Its first homology is consequently \(\mathbb Z\).
\end{proof}

\begin{counterexample}[A genus-zero polycurve without a semiabelian immersion]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-polycurve-no-immersion}\ignorespaces
There is a smooth affine surface which is a tower of two hyperbolic
genus-zero curves and for which every map to a semiabelian variety
contracts all fibers of the tower's curve projection. In particular
the global immersion proposed on scans~26, 32 and~36 does not follow
from having such an elementary tower.
\end{counterexample}
\sourcecredit{Grothendieck's proposed global semiabelian immersion \citet[cote~149, scans~26, 32 and~36]{GrothCote149}; the stated human input is \citet[Corollary~3.8]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-polycurve-no-immersion}\ignorespaces
Work over \(k=\overline{\mathbb Q}\), choose a primitive cube root
\(\zeta\), and put
\[
 B=\mathbb P^1\setminus\{0,1,\infty\},\quad
 C=\mathbb P^1\setminus\{0,\infty,1,\zeta,\zeta^2\},\quad
 D=\mathbb P^1\setminus\{1,\zeta,\zeta^2\}.
\]
The map \(C\to B\), \(z\mapsto z^3\), is finite \emph{étale}.
The diagonal action \((z,w)\mapsto(\zeta z,\zeta w)\) on
\(C\times D\) is free. Its quotient \(Y\to B\) is smooth and
affine and becomes the product after the \emph{étale} cover \(C\to B\).
It has geometric fiber \(D\). The relative proper compactification
and its three-point finite \emph{étale} boundary descend under this
same action; the boundary points need not be globally labeled.

Every unit on \(C\times D\) has the form \(f(z)g(w)\).
Indeed its divisor on \(C\times\mathbb P^1\) is supported on
the three boundary sections. Restrict at one \(z_0\in C(k)\)
and divide by that restriction. The quotient has zero divisor,
is an invertible function on \(C\times\mathbb P^1\), and comes
from \(C\). If the original unit is invariant, then
\(g(\zeta w)/g(w)=f(z)/f(\zeta z)\) is constant.
The three orders in the divisor of \(g\) are equal, and their
sum is zero; all are zero. Thus \(g\) is constant, and every
unit on \(Y\) is constant on the fibers of \(Y\to B\).

Let \(Y\to G\to A\) be a map to a semiabelian variety and its
abelian quotient. For fixed \(z\), the resulting map \(D\to A\)
extends to \(\mathbb P^1\) by properness and is constant by
\citet[Corollary~3.8]{ThetaMilne}. It therefore factors through
\(C\) after pullback. The resulting map \(C\to A\) likewise
extends to \(\mathbb P^1\) and is constant. Translate the constant
fiber of \(G\to A\) to its torus. Its coordinates are now units
on \(Y\), which the preceding calculation shows to be constant
along every curve fiber. This proves the assertion.
\end{proof}

\section{Valuation centers on all models}

The construction on scans~119--123 is the classical Riemann--Zariski
space. Zariski's identification of its points is recalled by
\citet[p.~1]{M149TemkinRZ}; Proposition~2.2.1 and its proof on
pp.~8--9 give the corresponding stalk statement in a broader relative
setting. The short proof below specializes the projective-graph
argument to a function field.

\begin{proposition}[Compatible centers and valuation rings]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-valuation-centers}\ignorespaces
Let \(L/K\) be a finitely generated field extension. Points in the
inverse limit of all proper integral \(K\)-models of \(L\) are
naturally the valuation rings \(V\subset L\) containing \(K\).
The direct limit of the local rings at the compatible centers is
exactly \(V\). This assertion uses no resolution of singularities.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[p.~1]{M149TemkinRZ}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-valuation-centers}\ignorespaces
Finitely many models have a common dominating model: take the closure
of their common generic point in their product. For a compatible
family \((x_X)\), the union
\(V=\varinjlim_X\mathcal O_{X,x_X}\subset L\) is a local ring.
For \(f\in L^\times\), take the closure of the graph of the rational
map \(f:X\dashrightarrow\mathbb P^1_K\). On this proper model,
either \(f\) or \(f^{-1}\) is regular at the chosen center, since
the two affine charts cover \(\mathbb P^1\). Thus \(V\) is a
valuation ring with fraction field \(L\).
Conversely the valuative criterion of properness gives a unique center
for a valuation ring on each model; the centers are compatible. Their
local rings lie in \(V\). If \(f\in V\), use the same graph model.
The morphism \(\operatorname{Spec}V\to\mathbb P^1\) defined by
\(f\) has its closed point in the finite affine chart. Uniqueness
in the valuative criterion identifies this point with the graph-model
center, so \(f\) lies in its local ring. This proves equality of
the union with \(V\), and that the two constructions are inverse.
\end{proof}

\begin{proposition}[The Noetherian qualification]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-noetherian-valuation}\ignorespaces
A valuation domain is Noetherian if and only if it is a field or a
discrete valuation ring. For \(L=\mathbb Q(x,y)\), there is a
discrete valuation ring containing \(\mathbb Q\), with residue
field \(\mathbb Q\). It has residue transcendence drop two and
is not a divisorial valuation of this function field.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-noetherian-valuation}\ignorespaces
Principal ideals in a valuation ring are totally ordered. Every
finitely generated ideal is consequently principal. If the ring is
Noetherian and not a field, write its maximal ideal as \((\pi)\).
Every nonzero element is a unit times a power of \(\pi\): otherwise
successive division by \(\pi\) gives an infinite strictly increasing
chain of principal ideals. This is a discrete valuation ring.
Fields and discrete valuation rings are Noetherian.

There are uncountably many series in \(t\mathbb Q[[t]]\), and
only countably many elements algebraic over \(\mathbb Q(t)\)
in \(\mathbb Q((t))\). Choose a transcendental series \(h(t)\).
Then \(x\mapsto t,y\mapsto h(t)\) embeds \(L\) into
\(\mathbb Q((t))\). Restrict its order valuation. Its value group
is \(\mathbb Z\), because \(x=t\) belongs to \(L\). Every
residue is rational, and all rational constants occur, so its
residue field is \(\mathbb Q\). Its valuation ring is therefore
a discrete valuation ring. A divisor on a normal finite-type model
of a two-dimensional function field over \(\mathbb Q\) has residue
transcendence degree one; the constructed residue has degree zero.
This disproves the exclusion of such Noetherian points on scan~122.
\end{proof}

\begin{correction}[Noetherian valuation points need not be divisorial]
\leavevmode\clubpenalty=10000\relax\label{corr:source-g149-noetherian}\ignorespaces
Proposition~\ref{prop-m149-noetherian-valuation} and its complete proof
give the counterexample to the proposed exclusion on cote~149, scan~122.
\end{correction}
\sourcecredit{Grothendieck's valuation-point assertion
\citet[cote~149, scan~122]{GrothCote149}; the preceding proposition and
proof supply the explicit qualification.}

\begin{proposition}[Restriction to a one-variable subfield]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-valuation-restriction}\ignorespaces
Let \(K\subset F\subset L\), with \(F/K\) a one-variable
function field, and let \(V\) be a valuation ring of \(L\)
containing \(K\). Assume \(\kappa(V)/K\) is algebraic.
Then \(V\cap F\) is a nontrivial valuation ring of \(F\),
with fraction field \(F\), and determines a closed point on the
proper normal curve of \(F/K\). Its residue field is finite over
\(K\).
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-valuation-restriction}\ignorespaces
For \(f\in F^\times\), either \(f\) or \(f^{-1}\) belongs
to \(V\cap F\). This proves both the valuation property and
the assertion about the fraction field. The restricted valuation
cannot be trivial: otherwise reduction embeds \(F\) over \(K\)
in \(\kappa(V)\), contradicting transcendence degree one.
Its center on the proper curve is therefore not the generic point.
At the resulting closed point the normal local ring is a discrete
valuation ring, dominated by the restricted valuation ring. A
nontrivial valuation ring of the same one-variable field dominating
this discrete valuation ring equals it: its units have value zero
and a uniformizer has positive value, so the signs of the values
of all elements coincide. The closed-point residue field is finite
over \(K\).
\end{proof}

\section{Boundary images and changes of model}

The examples below concern geometric groups over \(\mathbb C\).
The meridians can first be computed in the usual topological
fundamental group and then in its profinite completion, by the
finite-cover comparison \cite[Expos\'e~XII, Theorem~5.1 and Corollary~5.2, recomposed pp.~251--254]{SGA1}. Write \(T=\widehat{\mathbb Z}(1)\).
They answer distinct questions in scans~128--136: injectivity of a
local boundary map, independence of its image from the model, and
recovery of a punctured neighborhood from the bare incidence complex.

\begin{proposition}[A blow-up with a kernel on local meridians]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-blowup-kernel}\ignorespaces
Let \(U=(\mathbb P^1\setminus\{0,1,\infty\})^2\) and blow
up \((0,2)\) in its product compactification. At the intersection
of the exceptional divisor and the strict transform of the old
boundary, the local geometric meridian map has the form
\[
 T^2\longrightarrow T\subset\pi_1(U),\qquad(a,b)\longmapsto a+b.
\]
In particular it is not injective.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Expos\'e~XII, Theorem~5.1 and Corollary~5.2, recomposed pp.~251--254]{SGA1}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-blowup-kernel}\ignorespaces
In the chart containing that intersection, take coordinates
\(x=uv\), \(y=2+v\). The two boundary branches are \(u=0\)
and \(v=0\). A positive small loop in either coordinate winds
once around \(x=0\). Its second coordinate stays in a small disk
about the interior point \(2\), so contributes no fundamental-group
element. Both local meridians therefore map to the same first-factor
cusp meridian. That meridian embeds as a copy of \(T\) in the
free profinite group of the first tripod: in a free basis containing
it, projection onto its exponent supplies a retraction.
This gives the map of \cite[E2]{M149Flagged} and
\cite[B.101]{IIIBAOneCont}. Its kernel is
\(\{(a,-a):a\in T\}\).
\end{proof}

\begin{proposition}[The list of peripheral images changes]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-blowup-diagonal}\ignorespaces
For the same \(U\), blowing up the boundary crossing \((0,0)\)
creates a local inertia image which is not commensurable, up to
conjugacy, with any nonzero local boundary image in the original
product compactification.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-blowup-diagonal}\ignorespaces
At a general point of the exceptional divisor, use \(x=u,y=uv\)
with \(v\) a unit. A meridian in \(u\) has image
\(a\mapsto(a,a)\) in the product of the two original cusp groups.
Every original nonzero local image is either a one-factor cusp group
or a product of two cusp groups. The diagonal has nontrivial
projection into each factor, as does every subgroup of finite index
in it, so it is not commensurable with a one-factor group. In a
two-factor product its intersection has infinite index: already on
the \(\ell\)-adic component, a rank-one submodule has infinite
index in a rank-two module. Conjugation in a direct product preserves
the factors and these conclusions. Thus the diagonal gives a new
commensurability class.
\end{proof}

The notebook itself notices a blow-up obstruction on scan~130.
The first proposition makes its kernel explicit. The second shows
why even replacing injectivity by a list of images up to finite
index does not restore independence from the compactification.
Neither statement concerns the different question of independence
of the \emph{closure} of the set of cuspidal sections.

\begin{example}[The incidence complex omits the meridian]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-incidence}\ignorespaces
The incidence complex of a simple normal crossings boundary records
its connected components, but does not in general recover the
homotopy type of a punctured boundary neighborhood. Intersections
with several connected components must also be counted separately.
\end{example}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-incidence}\ignorespaces
Boundary components are in the same connected component precisely
when they are joined by a chain of nonempty pairwise intersections.
This is the connectivity relation of the incidence graph. For the
three punctures of a tripod the complex consists of three points,
whereas a small punctured boundary neighborhood consists of three
punctured disks, each with fundamental group \(\mathbb Z\).
For the second assertion, take the two graphs \(y=x\) and
\(y=1/x\) in \(\mathbb P^1\times\mathbb P^1\). They meet
transversely at \((1,1)\) and \((-1,-1)\). The incidence complex
has two vertices and two edges and contains a circle; replacing
the two intersection components by one edge would erase that circle.
\end{proof}

\begin{proposition}[The intrinsic end system]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-end-system}\ignorespaces
For a complex variety \(U\) with a proper compactification \(X\),
the system of punctured neighborhoods of \(X\setminus U\) is
cofinal with the system of complements of compact subsets of
\(U(\mathbb C)\). The resulting end system is independent of \(X\).
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-end-system}\ignorespaces
For compact \(C\subset U(\mathbb C)\), the open subset
\(X(\mathbb C)\setminus C\) contains the boundary. Conversely,
the complement of a boundary neighborhood is a closed subset of
the compact space \(X(\mathbb C)\) disjoint from the boundary,
hence is compact in \(U(\mathbb C)\). Intersect the neighborhoods
with \(U(\mathbb C)\). These two constructions give the stated
cofinal systems with their actual inclusion maps.
\end{proof}

\section{Ramification on regular models and at arbitrary valuations}

The valuation questions on scans~119--128 of cote~149 require arbitrary
Krull valuations, including ones whose value group is not finitely
generated and whose residue field is an infinite algebraic extension.
The relevant methods are Zariski--Nagata purity, Kummer ramification,
Ostrowski's defect formula, and the F.\ K.\ Schmidt comparison of
henselian valuations.

\subsection{Finite covers and proper regular models}

Proper regular birational invariance is Grothendieck--Raynaud's
SGA~1, Expos\'e~X, Corollary~3.4, original pp.~277--278,
recomposed pp.~213--214 \cite{SGA1}. The statement below also
identifies the quotient through divisorial and arbitrary centered
valuation inertia.

Zariski--Nagata purity is used in its finite-normal-cover form: a finite
dominant map to a regular locally Noetherian scheme, with normal source,
is étale if it is unramified in codimension one. The precise
open reference is the Stacks Project, Tag~0BMB, with its local purity
lemma in the same section \cite{M149StacksPurity}. The proof first
reduces étale-locally to a finite local map. Induction on
dimension reduces it to a cover of a punctured regular local spectrum.
In dimension two the normal source is Cohen--Macaulay, hence flat over
the regular base, and the discriminant excludes isolated ramification.
In larger dimension a regular parameter reduces the extension problem
to dimension one less. These are the precise purity inputs here.

\begin{proposition}[The common fundamental group of proper regular models]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-proper-models}\ignorespaces
Let \(L/K\) be a finitely generated field extension. If \(X\) and
\(Y\) are proper regular integral \(K\)-varieties with function field
\(L\), their categories of finite étale covers are identified
inside the category of finite separable \(L\)-algebras. Consequently
their étale fundamental groups are the same quotient of
\(G_L\), with the usual base-point convention. For any regular
integral \(K\)-variety \(X\) with function field \(L\), that quotient
is obtained by killing the closed normal subgroup generated by the
inertia groups of its codimension-one points. Equivalently, one may
kill the inertia groups of all valuations of \(L\) having a center
on \(X\).
\end{proposition} \sourcecredit{The inputs are \citet{M149StacksPurity}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-proper-models}\ignorespaces
Finite covers of a normal integral variety are determined, including
their morphisms, by their generic finite algebras: take the integral
closure in each field factor. These normalizations are finite because
varieties over a field are excellent. Suppose first that a finite
separable extension \(M/L\) gives a finite étale cover of
\(X\). A codimension-one point of \(Y\) gives a discrete valuation
ring \(V\subset L\). Properness of \(X/K\) extends the generic
map \(\operatorname{Spec}L\to X\) uniquely to
\(\operatorname{Spec}V\to X\). Pulling back the cover gives a finite
étale \(V\)-algebra with generic algebra \(M\).
Thus the normalization of \(Y\) in \(M\) is unramified at every
codimension-one point. Purity makes it étale everywhere.
Interchanging \(X\) and \(Y\) proves the categorical identification.

For the quotient assertion, a finite separable \(L\)-algebra extends
to a finite étale cover of \(X\) precisely when its
normalization is unramified at all codimension-one points, again by
purity. This is precisely the condition that those inertia groups act
trivially on its geometric generic fiber. Every such cover also pulls
back to a finite étale algebra over any valuation ring
whose center lies on \(X\); its inertia therefore acts trivially.
Conversely the family of centered valuations includes the
codimension-one valuations. The two closed normal subgroups give the
same finite quotients and hence are equal.
\end{proof}

\subsection{Value groups and residue fields that actually occur}

The existence assertion needed here is already a theorem of
Franz--Viktor Kuhlmann, \emph{Value groups, residue fields and bad
places of rational function fields}, Theorem~1.1, p.~2 of the
author's corrected version dated 12~August~2013
\cite{M149KuhlmannValueGroups}. It realizes a nonzero ordered group
\(\Gamma\) of finite rational rank \(\rho\) and a countably
generated extension \(k/K\) of finite transcendence degree \(\tau\)
as the value group and residue field on \(K(x_1,\ldots,x_n)\)
whenever \(n>\rho+\tau\). The same page credits earlier existence
results of MacLane--Schilling and Zariski--Samuel. The argument used is Kuhlmann's: choose independent values and residue
transcendentals, realize the remaining algebraic extensions by
Theorem~2.14, and encode a countable algebraic tower by a pseudo-Cauchy
sequence as in Propositions~3.16--3.17. Krasner's lemma places every
finite stage in the henselization of the one-variable extension. The
proof of Theorem~1.6, Part~A, on pp.~28--29 then gives the result.

The subsequent correction by Anna Blaszczok and Kuhlmann,
Theorem~2.1, pp.~1--3 \cite{M149BlaszczokKuhlmann}, retains this Part~A.
Its extra hypothesis concerns Part~B4: an infinite immediate algebraic
extension must remain infinite after henselization. Neither example
below uses that corrected case. The centered rational-value-group
and infinite-algebraic-residue constructions already appear in
Zariski--Samuel, \emph{Commutative Algebra II}, Chapter~VI, \S15,
Examples~2--4, pp.~101--105 \cite{M149ZariskiSamuel1960}.
Their Example~4 uses the conjugate-product induction employed below;
the prime-square-root tower is an explicit specialization. The open
Kuhlmann theorem supplies the general existence reference, while the
book supplies this historical construction. We retain the explicit
series to locate the centers and to check the particular coefficients
used in the boundary examples.

\begin{proposition}[Two rank-one value groups]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-rankone-values}\ignorespaces
For every field \(K\) of characteristic zero, the rational function
field \(K(x,y)\) admits valuations trivial on \(K\), with residue
field \(K\), and respectively with value groups
\(\mathbb Q\) and \(\mathbb Z[1/2]\). They can be centered at
\((x,y)=(0,c)\) for any \(c\in K\). In particular, rational rank
one does not imply a discrete value group.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet{M149BlaszczokKuhlmann}; \citet{M149ZariskiSamuel1960}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-rankone-values}\ignorespaces
The existence is the case \(n=2\), \(\rho=1\), \(\tau=0\) of
Kuhlmann's theorem. Here is a direct realization of the center and
the two exact groups. Choose either \(N_j=j!\) or \(N_j=2^j\),
set \(a_j=j+1/N_j\), and work in the Hahn series field with
coefficient field \(K\) and exponent group
\(\Gamma_* = \bigcup_j N_j^{-1}\mathbb Z\). Put
\[
 x=t,\qquad y=c+\sum_{j\geq1}t^{a_j}.
\]
The support is strictly increasing and tends to infinity, so this is
a well-defined series. Its valuation and that of every rational
expression in it lie in \(\Gamma_*\), and every residue lies in
\(K\). The presence of the constants gives residue field exactly
\(K\).

It remains to prove algebraic independence and the reverse value-group
inclusion; neither is assumed. Write
\(s_m=\sum_{j=1}^m x^{a_j}\) and form the norm polynomial
\[
 P_m(x,Y)=
 N_{K(x^{1/N_m})/K(x)}(Y-c-s_m)\in K(x)[Y].
\]
Over a field containing the \(N_m\)-th roots of unity its factors
are \(Y-c-\sigma(s_m)\). All conjugates of \(s_m\) are distinct:
the last exponent, expressed with denominator \(N_m\), has numerator
\(mN_m+1\), relatively prime to \(N_m\). An automorphism fixing
the sum fixes each of its distinct monomials and therefore is the
identity. For the identity factor evaluated at \(y\), the value is
\(a_{m+1}\). Every other factor has value in
\(N_m^{-1}\mathbb Z\), determined by its first nonzero monomial
in \(s_m-\sigma(s_m)\), before the tail starts. Hence
\[
 v(P_m(x,y))=a_{m+1}+b_m,
 \qquad b_m\in N_m^{-1}\mathbb Z.
\]
Initially \(v(x)=1\) and \(v(y-c)=1+1/N_1\). Induction using
the displayed identity shows that the value group of \(K(x,y)\)
contains \(1/N_j\) for every \(j\). It is therefore exactly
\(\Gamma_*\). If \(y\) were algebraic over \(K(x)\), the
fundamental inequality for a finite valued extension would bound
the index of \(\mathbb Z=vK(x)\) in this value group by
\([K(x,y):K(x)]\). That index is infinite, a contradiction.
Finally \(v(x)>0\) and \(v(y-c)>0\), proving the stated center.
\end{proof}

\begin{proposition}[A discrete valuation with infinite algebraic residue]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-infinite-residue}\ignorespaces
There is a discrete rank-one valuation on \(\mathbb Q(x,y)\),
trivial on \(\mathbb Q\), centered at \((0,0)\), whose residue
field is
\[
 k_\infty=\bigcup_{m\geq1}
       \mathbb Q(\sqrt{p_1},\ldots,\sqrt{p_m}),
\]
where \(p_1,p_2,\ldots\) are the distinct positive primes.
Thus a valuation centered at a closed rational point need not have
residue field finite over the residue field of that point.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-infinite-residue}\ignorespaces
The existence also follows from Kuhlmann's Theorem~1.1. For an
explicit centered valuation, use the \(t\)-adic valuation under
\[
 x=t,\qquad y=\sum_{j\geq1}\sqrt{p_j}\,t^{j+1}
       \quad\hbox{in }k_\infty((t)).
\]
The independent prime square classes give independent sign changes
of the coefficients. Acting coefficientwise on \(k_\infty((t))\),
they produce infinitely many distinct conjugates of \(y\) while
fixing \(\mathbb Q(t)\). An algebraic element has only finitely
many conjugates, so \(x,y\) are algebraically independent.
The value group is \(\mathbb Z\), since all exponents are integral
and \(x\) has value one. The residue field is contained in
\(k_\infty\).

For the converse, let \(k_m=\mathbb Q(\sqrt{p_1},\ldots,
\sqrt{p_m})\), \(s_m=\sum_{j=1}^m\sqrt{p_j}x^{j+1}\), and
\[
 Q_m(x,Y)=\prod_{\sigma\in\operatorname{Gal}(k_m/\mathbb Q)}
                (Y-\sigma(s_m))\in\mathbb Q[x,Y].
\]
Distinct sign choices give distinct polynomials \(\sigma(s_m)\).
On evaluating at \(y\), the identity factor begins with
\(\sqrt{p_{m+1}}t^{m+2}\), and each other factor begins with a
nonzero coefficient in \(k_m\) at an integral power of \(t\).
Thus, for an integer \(e_m\), the residue of
\(Q_m(x,y)/x^{e_m}\) is \(d_m\sqrt{p_{m+1}}\), where
\(d_m\in k_m^\times\). The first coefficient
\(\sqrt{p_1}\) is the residue of \(y/x^2\). Induction therefore
places each \(k_m\) in the residue field. This proves equality
with \(k_\infty\) and also proves the asserted center.
\end{proof}

\subsection{The inertia module and the split residue sequence}

Fix a valuation \(v\) of a field \(L\), a prolongation to an
algebraic closure \(\overline L\), and write \(\Gamma_v=vL\),
\(\kappa_v\) for its residue field. Let \(D_v\subset G_L\)
be the stabilizer of the prolongation and \(I_v\) the kernel of
its residue action. Throughout this subsection
\(\operatorname{char}\kappa_v=0\). Write
\(T=\widehat{\mathbb Z}(1)=\varprojlim_n\mu_n\), with the
transition maps given by powers. A homomorphism from a discrete
abelian group to \(T\) is given the topology of pointwise convergence.

For the three questions about inertia in
\cite[scans~119--130]{GrothCote149} compare
\cite[D3--D6]{M149Flagged} and \cite[B.97--B.99]{IIIBAOneCont}.
The Kummer pairing in
\cite[Theorem~3.4.4 and Corollary~3.4.6, p.~54]{M149TemkinValuedFields}
computes tame inertia by roots of elements of prescribed value.
Here the characteristic exponent of the residue field is \(1\).
Thus the tame closure is algebraically closed by
\cite[Theorem~3.5.2, pp.~55--56]{M149TemkinValuedFields}.

The ramification input is Ostrowski's formula in a henselian field:
\([E:F]=efp^a\), where \(p\) is the characteristic exponent of
the residue field. In residue characteristic zero \(p=1\), so
there is no defect. See Kuhlmann, \emph{The algebra and model theory
of tame valued fields}, equation~(10), Theorem~2.8 and Corollary~2.9,
pp.~8--9 of the author version dated 14~March~2014
\cite{M149KuhlmannTame}. That source imports the general
ramification theorem; the applications below require exactly its
residue-characteristic-zero case.

\begin{proposition}[Inertia remembers divisibility prime by prime]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-inertia-module}\ignorespaces
There are canonical isomorphisms of profinite groups
\[
 I_v\simeq
 \operatorname{Hom}\bigl((\Gamma_v\otimes\mathbb Q)/\Gamma_v,
                         \mu_\infty\bigr)
 \simeq \operatorname{Hom}(\Gamma_v,T).
\]
Conjugation by \(D_v/I_v=G_{\kappa_v}\) is the cyclotomic action
on the values of these homomorphisms. In particular \(I_v=1\)
if and only if \(\Gamma_v\) is divisible. If \(v\) is trivial
on a subfield \(K\) and \(L/K\) is finitely generated, put
\(r_\ell=\dim_{\mathbb F_\ell}(\Gamma_v/\ell\Gamma_v)\).
Then
\[
 I_v\simeq\prod_\ell\mathbb Z_\ell(1)^{r_\ell},\qquad
 r_\ell\leq\operatorname{rr}(\Gamma_v)
 \leq\operatorname{trdeg}_K L-
              \operatorname{trdeg}_K\kappa_v.
\]
The displayed product decomposition need not be canonical.
\end{proposition} \sourcecredit{The inputs are \citet{fer-MilneFT2022}; \citet{M149KuhlmannValueGroups}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-inertia-module}\ignorespaces
Pass first to the henselization and then to its maximal unramified
extension \(F\). This does not change the value group; its residue
field is \(\overline{\kappa_v}\), and \(G_F=I_v\). Hensel's
lemma makes every unit of \(F\) an \(n\)-th power for every
\(n\geq1\). It also puts all roots of unity in \(F\).
Consequently
\(F^\times/(F^\times)^n=\Gamma_v/n\Gamma_v\).

Every finite extension \(E/F\) is generated by radicals of elements
of \(F\). Indeed it has degree equal to its ramification index by
defectlessness and the algebraic closedness of the residue field.
For generators \(\gamma_i\) of the finite group
\(vE/vF\), choose \(b_i\in E\) of value \(\gamma_i\), and
choose \(n_i\) with \(n_i\gamma_i\in vF\). For some
\(a_i\in F\) the quotient \(b_i^{n_i}/a_i\) is a unit of
\(E\); Hensel's lemma gives an \(n_i\)-th root of that unit
in \(E\). Correcting \(b_i\) by this root gives
\(c_i^{n_i}=a_i\). The field \(F(c_i)_i\) has all of \(vE\)
as value group. The fundamental inequality forces its degree over
\(F\) to be at least \([vE:vF]=[E:F]\), so it equals \(E\).

Kummer theory, in the exact form of Milne, Theorem~5.30 and Remark~5.32, pp.~75--76 \cite{fer-MilneFT2022}, now gives the perfect pairing
\[
 I_v\times(\Gamma_v\otimes\mathbb Q)/\Gamma_v
       \longrightarrow\mu_\infty,\qquad
 (\sigma,\gamma/n)\longmapsto
       \sigma(a^{1/n})/a^{1/n},\quad v(a)=\gamma.
\]
Changes of \(a\) by a unit do not change it, since that unit has
an \(n\)-th root in \(F\). Adding a value in \(\Gamma_v\)
likewise changes only a root already in \(F\). The finite Kummer
pairings and the radical-generation argument prove both
nondegeneracy and surjectivity in the inverse limit. Sending a
character to its values on \(\gamma/n\), for varying \(n\),
identifies this group with \(\operatorname{Hom}(\Gamma_v,T)\).
An element of \(D_v\) fixes the value \(\gamma\), and acts on
the root-of-unity value by its residue action. This proves the
cyclotomic assertion.

For the ranks, the \(\ell\)-primary part of the divisible torsion
group \((\Gamma_v\otimes\mathbb Q)/\Gamma_v\) is a direct
sum of copies of \(\mathbb Q_\ell/\mathbb Z_\ell\), one for
each basis element of its \(\ell\)-torsion. This description
follows by lifting a basis successively under multiplication by
\(\ell\); at each stage the generated group has the full
\(\ell^m\)-torsion, by induction on \(m\). Its
\(\ell\)-torsion is \(\Gamma_v/\ell\Gamma_v\), under
\(\gamma\mapsto\gamma/\ell\). Taking characters gives the
product displayed in the statement. If finitely many elements are
independent modulo \(\ell\Gamma_v\), they are rationally
independent: an integral relation, divided by the largest common
power of \(\ell\) in its coefficients, would give a nonzero
relation modulo \(\ell\). Thus \(r_\ell\leq\operatorname{rr}
(\Gamma_v)\).

Finally choose elements of \(L\) with rationally independent
values, and units whose residues are algebraically independent
over \(K\). A polynomial relation among them can be grouped by
its value monomials. Different value monomials have different
values; within the least one, residue algebraic independence
prevents cancellation. They are therefore algebraically independent
over \(K\). This proves the last inequality, the usual Abhyankar
inequality; the same argument is Kuhlmann's Lemma~2.6 and
Corollary~2.7, pp.~7--8 \cite{M149KuhlmannValueGroups}.
\end{proof}

The elementary splitting argument is explicitly given by Dan Haran,
Moshe Jarden and Florian Pop, \emph{Projective group structures as
absolute Galois structures with block approximation}, Lemma~7.1
and Proposition~7.3(a), printed pp.~44--45 of the arXiv version
of 24~September~2002 \cite{M149HaranJardenPop}. We give their
maximal-unchanged-residue argument in the present notation.

\begin{proposition}[Haran--Jarden--Pop: splitting in residue characteristic zero]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-inertia-splitting}\ignorespaces
The exact sequence
\[
 1\longrightarrow I_v\longrightarrow D_v
       \longrightarrow G_{\kappa_v}\longrightarrow1
\]
has a continuous section. No preferred section is asserted.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet{M149HaranJardenPop}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-inertia-splitting}\ignorespaces
Let \(H\) be the chosen henselization of \(L\). Among the
algebraic subextensions of \(\overline L/H\) with unchanged
residue field \(\kappa_v\), take a maximal one \(M\).
Such a field exists by the union argument for a chain. It is
henselian, as an algebraic extension of a henselian field.
If \(vM\) were not \(\ell\)-divisible for some prime
\(\ell\), choose \(a\in M\) whose value is not divisible
by \(\ell\) in \(vM\). Adjoining an \(\ell\)-th root
has ramification index \(\ell\) and degree \(\ell\), by
the fundamental inequality. Its residue extension has degree one.
This contradicts maximality. Hence \(vM\) is divisible.

Every finite extension of \(M\) has ramification index one,
because an ordered divisible group has no proper finite-index
overgroup. Defectlessness implies that its degree equals the
residue degree. The finite extensions of \(M\) are therefore
exactly its unramified extensions: the unramified extension with
the given finite separable residue field is supplied by lifting
a separable residue polynomial and Hensel's lemma, and exhausts
the degree. Consequently the residue map
\(G_M\to G_{\kappa_v}\) is an isomorphism. Its inverse followed
by the closed inclusion \(G_M\subset G_H=D_v\) is the required
continuous section.
\end{proof}

The valuations of Proposition~\ref{prop-m149-rankone-values} make
the distinction concrete. The group \(\mathbb Q\) gives trivial
inertia, whereas \(\mathbb Z[1/2]\) gives
\(\prod_{\ell\ne2}\mathbb Z_\ell(1)\). Both have rational
rank one. In particular the rational rank alone cannot be used
as the number of copies of the full Tate module.

\subsection{Normalizers and the divisible convex part}

We use the F.\ K.\ Schmidt theorem in the following precise form:
two independent nontrivial henselian valuations force a field to
be separably closed; if two henselian valuations are incomparable,
the residue field of their finest common coarsening is separably
closed. These are Theorem~9.44 and Corollary~9.45, pp.~240--241,
of Kuhlmann's open Chapter~9 \cite{M149KuhlmannHensel}. The first
proof combines approximation for independent valuations with
stability of irreducible factors under sufficiently small changes
of coefficients (Theorem~9.40, pp.~238--239): a polynomial close
to one irreducible polynomial for one valuation and to a split
polynomial for the other has incompatible factorization unless
the irreducible polynomial has degree one. Applying this argument
to the induced residue valuations proves the second assertion.
The chapter is an unfinished author text, with some unresolved
internal references; these named statements and the indicated argument were checked, not its entire dependency tree.

\begin{proposition}[The inertia normalizer]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-inertia-normalizer}\ignorespaces
Assume \(I_v\ne1\). Let \(\Delta\) be the largest divisible
convex subgroup of \(\Gamma_v\), and let \(w\) be the
coarsening with value group \(\Gamma_v/\Delta\), using compatible
prolongations. Then
\[
 I_w=I_v,\qquad N_{G_L}(I_v)=D_w.
\]
Moreover \(D_w=D_v\) exactly when the residual valuation
\(v/w\) on \(\kappa_w\) is henselian. If \(\Gamma_v\)
has rank one, then \(N_{G_L}(I_v)=D_v\).
If \(v\) is trivial on \(K\subset L\), write
\(P=G_{L\overline K}\), using compatible algebraic closures.
Then
\[
 N_P(I_v)=D_w\cap P,\qquad
 N_P(I_v)/I_v\simeq G_{\kappa_w\overline K}.
\]
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet{M149KuhlmannHensel}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-inertia-normalizer}\ignorespaces
Convex subgroups of an ordered abelian group form a chain; the
union of the divisible ones is again convex and divisible. This
constructs \(\Delta\). No nonzero convex subgroup of
\(\Gamma_v/\Delta\) is divisible: its inverse image would be
an extension of a divisible group by a divisible group, hence
divisible, contradicting maximality. Divisibility of such an
extension follows directly by first dividing in the quotient and
then correcting in the subgroup.

For a composed valuation there is an exact sequence
\(1\to I_w\to I_v\to I_{v/w}\to1\). One obtains it by
first taking residue at \(w\), then at the residual valuation;
the residue map for a henselian field is onto, including on the
decomposition groups of a chosen prolongation. The residual value
group is \(\Delta\). Proposition~\ref{prop-m149-inertia-module}
therefore gives \(I_{v/w}=1\), so \(I_v=I_w\).

Put \(F=\overline L^{I_v}\). The induced valuation \(v_F\)
is henselian, has algebraically closed residue field and value
group \(\Gamma_v\). Its coarsening \(w_F\) is henselian.
The residue field of \(w_F\), equipped with \(v_F/w_F\),
is henselian with divisible value group \(\Delta\) and
algebraically closed residue field. Defectlessness shows that it
has no proper finite extension, hence is algebraically closed.
Thus \(w_F\) has algebraically closed residue field and its
value group has no nonzero divisible convex subgroup.

We claim that \(w_F\) is the coarsest henselian valuation on
\(F\) with separably closed residue field. A proper coarsening
with separably closed residue would make the corresponding
nonzero convex subgroup divisible, because it is the value
group of a valuation on a separably closed field of characteristic
zero. Such a subgroup was excluded. If another such henselian
valuation were incomparable with \(w_F\), the F.\ K.\ Schmidt
theorem would give a common proper coarsening with separably
closed residue, again impossible. If that coarsening were
trivial, it would make \(F\) itself separably closed, contrary
to \(G_F=I_v\ne1\). The claim follows.

Any \(\sigma\in N_{G_L}(I_v)\) acts on \(F\) and preserves
this intrinsically characterized valuation \(w_F\). Since
\(w_F\) is henselian, its prolongation to \(\overline L\)
is unique; hence \(\sigma\in D_w\). Conversely \(D_w\)
normalizes \(I_w=I_v\), proving the normalizer equality.
Under the surjection \(D_w\to G_{\kappa_w}\), the subgroup
\(D_v\) is exactly the inverse image of \(D_{v/w}\).
It equals \(D_w\) precisely when \(v/w\) has a unique
prolongation, which is henselianity. In rank one the only convex
subgroups are zero and the whole group. The latter is not
divisible when \(I_v\ne1\), so \(\Delta=0\).

Finally the valuation is trivial on \(\overline K\), and
\(\overline K\) embeds in the algebraically closed residue
field. Thus \(I_v\subset P\), and the arithmetic restriction
map on \(D_w\) factors through \(G_{\kappa_w}\). Intersecting
with its kernel gives both geometric assertions by the same
surjectivity of the residue map.
\end{proof}

\begin{counterexample}[Two obstructions to a proposed self-normalizing inertia]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-normalizers}\ignorespaces
For the \(x\)-adic valuation on \(\mathbb Q(x,y)\), geometric
inertia has normalizer quotient
\(G_{\overline{\mathbb Q}(y)}\ne1\). There also exists a
valuation of \(\mathbb Q(x,y,z)\) with
\(\Gamma_v=\mathbb Z\oplus\mathbb Q\), in lexicographic
order, and \(I_v\simeq T\), for which
\(N_{G_L}(I_v)\) strictly contains \(D_v\).
\end{counterexample}
\sourcecredit{The manuscript valuation context is \citet[cote~149, scans~119--128]{GrothCote149}; the preceding inertia-normalizer comparison and the proof below give the two explicit obstructions.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-normalizers}\ignorespaces
The first valuation has value group \(\mathbb Z\) and residue
field \(\mathbb Q(y)\). The preceding proposition gives the
quotient claimed; it is nontrivial since adjoining \(\sqrt y\)
is a nontrivial extension of \(\overline{\mathbb Q}(y)\).

For the second assertion take the \(x\)-adic valuation \(w\)
on \(L=\mathbb Q(x,y,z)\). Its residue field is
\(\mathbb Q(y,z)\). Give this field the valuation \(r\)
of Proposition~\ref{prop-m149-rankone-values} with value group
\(\mathbb Q\), using \(y=t\), \(z=\sum_jt^{j+1/j!}\).
Compose to obtain \(v\). The element \(x\) splits the value
sequence, giving \(\Gamma_v=\mathbb Z\oplus\mathbb Q\)
lexicographically. Its largest divisible convex subgroup is
\(0\oplus\mathbb Q\); inertia is therefore \(I_w=T\).
The valuation \(r\) is not henselian. The polynomial
\(U^2-(1+y)\) has a simple root modulo its maximal ideal,
but has no root in \(\mathbb Q(y,z)\), since \(1+y\) has
odd order along its irreducible divisor. Consequently
\(D_v\subsetneq D_w=N_{G_L}(I_v)\), as required.
\end{proof}

\paragraph{Which automorphisms preserve the valuation?}
\label{par:iiib-valued-embeddings}
Let \(H=\overline L^{D_v}\) be the henselization in the chosen
valued algebraic closure, as in \citet[Remark~2.7.8 and
Exercise~2.7.9, pp.~45--46]{M149TemkinValuedFields}.
There are two different uniqueness assertions here. Restriction gives
\[
 N_{G_L}(D_v)/D_v\ \xrightarrow{\ \sim\ }\ \mathrm{Aut}_L(H).
\]
In fact the normalizer consists precisely of the elements taking
the fixed field onto itself. Every \(L\)-automorphism of \(H\)
extends to \(\overline L\), and the kernel of restriction is
\(D_v\). The right side includes all field automorphisms over
\(L\). Its subgroup preserving the chosen valuation is always
trivial. Indeed the universal property of the henselization
gives only one valued \(L\)-embedding of \(H\) into itself.
Equivalently, any prolongation of such an automorphism preserves
the unique extension of the valuation from \(H\) to \(\overline L\)
and so belongs to \(D_v\).

For self-normalization one must therefore show that \emph{every}
automorphism on the right preserves the chosen valuation. The
residue hypothesis below ensures this by the F.\ K.\ Schmidt
theorem. The example following the proof shows why the hypothesis
matters.

\begin{proposition}[A self-normalizing decomposition group]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-decomposition-normalizer}\ignorespaces
If \(\kappa_v\) is not separably closed, then
\(N_{G_L}(D_v)=D_v\). The residue-characteristic-zero
assumption remains in force.
\end{proposition}
\sourcecredit{For the question see \citet[Exercise~2.7.9, p.~46]{M149TemkinValuedFields}. For the residue-field argument see \citet[Theorem~9.44 and Corollary~9.45, pp.~240--241]{M149KuhlmannHensel}.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-decomposition-normalizer}\ignorespaces
The fixed field \(H=\overline L^{D_v}\) is the chosen
henselization; its induced valuation is immediate over \(L\).
An element normalizing \(D_v\) acts on \(H\), and transports
this valuation to a second henselian valuation restricting to
\(v\) on \(L\). Two comparable such valuations must be
equal: a proper coarsening kills a nonzero convex subgroup in
the value group, and immediacy says every value is already
realized by an element of \(L\).
If they were incomparable, their finest common coarsening would
have separably closed residue field by the F.\ K.\ Schmidt
theorem. The residue of a valuation on a separably closed field
of characteristic zero is algebraically closed. Refining that
common coarsening would therefore make \(\kappa_v\)
separably closed, a contradiction. The transported valuation
equals the original one. Its unique prolongation from the
henselian field \(H\) to \(\overline L\) is then fixed,
so the normalizing element belongs to \(D_v\).
\end{proof}

\begin{counterexample}[A decomposition group that is not self-normalizing]
\leavevmode\clubpenalty=10000\relax\label{ce:source-temkin-decomposition-normalizer}\ignorespaces
The residue hypothesis cannot be omitted. Apply
Proposition~\ref{prop-m149-rankone-values} over \(\mathbb C\),
with value group \(\mathbb Q\), to obtain a valuation on
\(L=\mathbb C(x,y)\) with residue field \(\mathbb C\).
Its henselization \(H\) is immediate. A finite extension of
\(H\) has neither a nontrivial finite-index value enlargement
nor a nontrivial finite residue extension. Defectlessness therefore
makes that extension trivial. Thus \(H\) is algebraically closed
and \(D_v=G_H=1\). On the other hand, \(x\) is not a square
in \(L\), as its order along \(x=0\) is odd. Consequently
\[
 N_{G_L}(D_v)=G_L\ne D_v.
\]
\end{counterexample}
\sourcecredit{Compare \citet[Exercise~2.7.9, p.~46]{M149TemkinValuedFields}. For defectlessness see \citet[formula~(10) and Corollary~2.9]{M149KuhlmannTame}.}

This distinction leaves the description of extensions of valuations
in \citet[Theorem~2.7.11 and proof, p.~46]{M149TemkinValuedFields}
intact. For an algebraic extension \(M/L\), give \(M\) the
valuation induced by an \(L\)-embedding into \(\overline L\).
Two such embeddings induce equivalent valuations exactly when
they are conjugate under \(D_v\). One direction follows because
\(D_v\) preserves the chosen valuation. In the other direction
identify the two images by the valued isomorphism furnished by
the embeddings. It extends to their henselizations. Extend this
last isomorphism to their algebraic closures, both equal to
\(\overline L\). Uniqueness of prolongation from a henselian
field makes the extended isomorphism valuation-preserving. It
lies in \(D_v\), as required. The argument starts with equality
of the induced valuations and uses no assertion about the
normalizer of \(D_v\).

These statements concern actual valuation subgroups in an absolute
Galois group. They do not construct a valuation from an arbitrary
section of the fundamental group of a model. In particular, replacing
the missing valuation by a subgroup with a suitable normalizer does
not settle the birational lifting question in the manuscript.

\subsection*{A place and its images on open curves}

The passage from the field to a model on scans~126--128 can
kill the whole fixed subgroup. On scan~127 both (32) and (33)
carry the subscript $L$, whereas the preceding discussion also
involves a model $U$. Here is what each group gives for curves.
This also explains the packets proposed on scan~57
\cite[cote~149, scans~45, 56--58 and~126--128]{GrothCote149}.

Let $K$ be finitely generated over $\mathbb Q$, let $X/K$ be a
smooth proper geometrically connected curve of any genus, and set
$L=K(X)$. Fix $\bar L$ and its subfield $\bar K$ of constants.
Put $P_L=G_{\bar K(X)}$ and $\Gamma^\circ=G_{K(\mu_\infty)}$.
A rational place means the discrete valuation at a point of $X(K)$.
For a prolongation $v$ to $\bar L$ write $D_v$ for its stabilizer
in $G_L$ and $I_v$ for the kernel of the action of $D_v$ on the
residue field. We use the argument of
\cite[Statements B6--B11]{IIIBKernel}, starting with the
fixed-point theorem of Chapter~\ref{ch:closing}.

\begin{proposition}[A centralizer criterion for birational sections]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-bir}\ignorespaces
Let $s:G_K\to G_L$ be a continuous section. Then
\[
  C_{G_L}(s(\Gamma^\circ))=C_{P_L}(s(\Gamma^\circ))\ne1
   \quad\Longleftrightarrow\quad
  s(G_K)\subset D_v
\]
for some prolongation $v$ of a rational place. In this case $v$
is unique, and the two centralizers are $I_v\simeq\widehat{\mathbb Z}(1)$.
If $U\subset X$ is a hyperbolic open containing the centre of $v$,
the section on $U$ is the point section there, and both corresponding
centralizers on $U$ are trivial.
\end{proposition}

\begin{proof}
The equality of the two centralizers holds for every $s$ by
the argument on p.~\pageref{par:m149-ambient}. Denote their
common value by $C$. Use all the nonempty $K$-opens $U\subset X$
with at least three geometric points deleted. These form a
cofinal family of affine hyperbolic curves. With compatible base
points the quotient maps $q_U:G_L\twoheadrightarrow\pi_1(U)$ give
\[
 G_L=\varprojlim_U\pi_1(U),\qquad
 P_L=\varprojlim_U\pi_1(U_{\bar K}).
\]
Indeed every finite extension is unramified on such an open, and
any finite set of geometric points to be removed lies in a finite
Galois-stable set.

Suppose $1\ne z\in C$. Choose $U_0$ with $q_{U_0}(z)\ne1$.
For every $U\subseteq U_0$ its image in $\pi_1(U)$ is still
nontrivial. Theorem~\ref{cl-thm:cyclotomic} applied to $q_U s$
gives a unique fixed lifted cusp $c_U$ and identifies the geometric
centralizer of $q_Us(\Gamma^\circ)$ with $I_{c_U}$.
For $V\subseteq U\subseteq U_0$ the map between the normalized
completions takes $c_V$ to a cusp above $X\setminus U$. Otherwise
the map would kill $I_{c_V}$ and hence $q_V(z)$, since the
$U$-tower is \'etale over $U$. Its image is fixed by the section,
so is $c_U$. This proves compatibility.

Each finite extension of $L$ in $\bar L$ occurs in one of these
towers. The points on the normalizations of $X$ therefore give
a directed system of local rings. Their union is a valuation ring
of $\bar L$, since for every nonzero element a finite level already
contains it or its inverse in the corresponding local ring.
The resulting prolongation $v$ is fixed by $s(G_K)$, and its
centre is rational because the underlying geometric point of $X$
is fixed by $G_K$.

At a rational place the punctured henselian trait has exact
sequence
\[
 1\longrightarrow I_v\simeq\widehat{\mathbb Z}(1)
 \longrightarrow D_v\longrightarrow G_K\longrightarrow1.
\]
For every hyperbolic open deleting its centre, the map to
$\pi_1(U)$ identifies $D_v$ with the decomposition group of
the corresponding lifted cusp and $I_v$ with its inertia
\cite[Lemma~14 and Proposition~16]{TangStix}. In particular
the transition maps on these inertias are isomorphisms.
The action on $I_v$ is cyclotomic, so $I_v\subseteq C$.
For $w\in C$ choose $a\in I_v$ with $q_{U_0}(a)=q_{U_0}(w)$.
The isomorphisms on inertia give $q_U(a)=q_U(w)$ for every
$U\subseteq U_0$, whence $a=w$.

Conversely, containment of $s(G_K)$ in a $D_v$ gives
$I_v\subseteq C$ by the same action. Two such prolongations
would agree on all the towers obtained by deleting both centres,
by uniqueness of the fixed lift. Thus they agree on every finite
normalization. Finally, if $U$ contains the centre $x$, the map
on $D_v$ factors through its residue quotient, giving the point
section at $x$. This section fixes an interior lift, so its
geometric centralizer after restriction to $\Gamma^\circ$ is
trivial by Theorem~\ref{cl-thm:cyclotomic}. The arithmetic one
is the same.
\end{proof}

For example, take $L=\mathbb Q(t)$ and use the parameter $t$
at zero to split the local sequence as in
Example~\ref{ex-m149-nonopen-birational}. Its inertia is visible
already on $T^2=t$, with discriminant $4t$. For
$U=\mathbb P^1\setminus\{1,2,\infty\}$ the quotient $q_U$
kills this inertia. Thus the triviality in (32)--(33) holds
for the point section on the hyperbolic model, while the
function-field centralizer contains the whole inertia.
The distinction is also made in
\cite[notes on scan~127]{IIIBReading149}.

\paragraph{Recovering points without assuming existence for every section.}
Consider only those sections with nontrivial $C$, and group their
$P_L$-conjugacy classes by the $P_L$-conjugacy class of $C$.
These packets correspond bijectively to $X(K)$.
Indeed $N_{G_L}(I_v)=D_v$. If an element normalizes $I_v$,
the two prolongations have equal inertia. On the cofinal opens
deleting their centres the corresponding inertia groups coincide
and are nontrivial, hence the lifted cusps coincide by Stix's
Proposition~16 \cite{TangStix}. The prolongations therefore agree.
Conversely $D_v$ normalizes inertia. Intersecting with $P_L$ gives
$N_{P_L}(I_v)=I_v$ since the residue field upstairs is $\bar K$.

Prolongations at a given geometric point are conjugate by $P_L$,
by transitivity at each finite geometric Galois level and compactness.
Conjugation by $P_L$ cannot change the point. For one prolongation
over $x\in X(K)$ a parameter splits $D_v\to G_K$, and two splittings
in $D_v$ conjugate by $P_L$ are conjugate by $I_v$ by the normalizer
calculation. Thus the packet at $x$ is a torsor under
\[
 H^1_{\rm cont}(G_K,\widehat{\mathbb Z}(1))
        \simeq\varprojlim_n K^\times/(K^\times)^n
\]
by the cocycle calculation of Chapter~\ref{ch:section-neighbourhoods}.

The same proof for finite $K'/K$ uses the preimage of $G_{K'}$
in $G_L$ and the same $P_L$. Restricting a decomposition section
preserves $I_v$ and hence gives precisely the inclusion
$X(K')\subseteq X(K'')$ for $K'\subseteq K''$. A section with
trivial centralizer cannot acquire such a place after restriction.
Indeed one may first enlarge $K''$ to be Galois over $K'$.
Uniqueness for the restriction then makes its place invariant
under the whole section. Taking the union of the packet sets
therefore recovers $X(\bar K)$. The action of $\sigma\in G_K$
on this set is conjugation on the inertia classes by any lift to
$G_L$. Two lifts differ by $P_L$, so this recovers the Galois action.

\paragraph{Recovering the opens.}
For a finite Galois-stable $S\subset X(\bar K)$ let $U=X\setminus S$.
Kill in $G_L$ the closed normal subgroup generated by the inertias
of the points of $U(\bar K)$, keeping the punctures in $S$.
The resulting quotient over $G_K$ is $\pi_1(U)$. A finite Galois
extension factors through this quotient precisely when the
normalization is unramified over every closed point of $U$.
The normalization is finite flat over the regular curve, and
residue extensions are separable. This is exactly the finite
\'etale condition. For $V\subset U$ the subgroup killed for
$V$ is smaller, and the induced map is the restriction
$\pi_1(V)\twoheadrightarrow\pi_1(U)$.

To recover the curves, enlarge $S$ to a finite stable set $T$
of at least three geometric points. Tamagawa's theorem
\cite[(0.1)(ii), Theorems~(0.3), (6.3) and~(7.2), Remark~(7.3)(i)]{M149Tamagawa1997}
identifies the $K$-isomorphisms of smooth geometrically connected
affine hyperbolic curves with isomorphisms of their fundamental
groups over $G_K$ modulo inner automorphisms by the geometric
target. It applies to $X\setminus T$ even when $X$ has genus zero
or one. In its smooth proper completion fill exactly the punctures
labelled by $T\setminus S$, identified by the images of their
inertias. For two choices take their union first. Filling on this
common refinement kills precisely the normal closure of the
inertias of the filled points, by the same normalization argument.
The resulting affine hyperbolic curves for the two choices carry
the specified quotient isomorphisms, so Tamagawa gives the unique
curve isomorphisms inducing them. They extend uniquely to the
smooth completions, with the indicated labels. For three choices
uniqueness on the common refinement gives the composition law.
Thus the reconstruction respects the inclusions of opens.

\paragraph{The existence question.}
For curves the nontriviality in scan~45 is equivalent to
part~a) on scans~126--127. Indeed $N_{G_L}(I_v)=D_v$.
A nontrivial valuation trivial on $K$ with algebraic residue
field has a closed centre on $X$. A section stabilizing a lift
makes the centre rational. For germs one needs this over
every finite extension. Part~b) starts instead with a prescribed
section of a model and asks for a lift to $G_L$.

\paragraph{When is every birational section in a packet?}
\phantomsection\label{par:m149-birlit}
For every number field $K$ and every genus, apply
\cite[\texttt{BirationalConclusion}, lines 35093--35104]{IIIBConstantterm}
to $s$. Its decomposition clause gives $x\in X(K)$ and a valuation
ring $w$ of $\bar L$ centred at $x$ and stabilized by $s(G_K)$.
By the centre condition (lines 35041--35042), $w\cap L$ dominates
$\mathcal O_{X,x}$. It equals this discrete valuation ring, since
a strict overring in $L$ would invert a uniformizer. Thus $w$
defines a prolongation $v$ as above. Proposition~\ref{prop:m149-bir}
identifies both centralizers with $I_v\simeq\widehat{\mathbb Z}(1)$.
Every field section therefore belongs to a packet, also after
any finite extension of $K$.

To lift a prescribed section of a hyperbolic open $U$ to the
function field we instead apply the point-or-cusp alternative
of \cite[\texttt{OpenConclusion}, lines 35045--35083]{IIIBConstantterm}
over the number field $K$ (p.~\pageref{par:iiib-gln}).
At an interior point a parameter splits $D_v\to G_K$ and
inertia dies on the model. At a cusp $D_v$ maps isomorphically
onto the cusp group, so one transports the given splitting.
Geometric conjugators lift along $P_L\to\pi_1(U_{\bar K})$.

Stix's theorem for a hyperbolic open
over a totally real or imaginary quadratic number field concerns
\emph{birationally adelic} sections
\cite[Theorem~A and \S2.2.3]{StixBirational2015}.
One requires a birational lift inducing an adelic or a cuspidal
section on \emph{every} smaller nonempty open. Under that
hypothesis a noncuspidal section comes from a rational point.

For $K=\mathbb Q$ there is also a test on the field section
\cite[Theorems~5.1 and~5.4, pp.~19--20]{IIIBSteklovBir}.
Choose a nonconstant rational function $f$ on $X$. Pull the
Tate module of the Legendre family on the line minus $0,1,\infty$
back to $G_L$ by $f$ and then to $G_{\mathbb Q}$ by $s$.
Steklov's criterion says that $s$ lies in a decomposition group
if and only if for some prime $\ell\ge5$ either the residual
representation is reducible or the representation over
$\mathbb Q_\ell$ is irreducible and unramified outside finitely
many primes. One $f$ suffices. Indeed one can test containment
after mapping to the function field of the line. Intersecting a
decomposition group there with $G_L$ gives a decomposition group
upstairs, and containment of the section forces rationality of
its centre. The step from the line to the open with three
punctures uses birational liftability
\cite[Lemmas~5.2--5.3]{IIIBSteklovBir}.

Three preprints of Goel address existence without such a test.
Over $\mathbb Q$, \cite[Theorem~1.2 and \S3]{IIIBGoelQ}
asserts containment for every field section. The argument uses
compatible local points. For each nonconstant function $T$ in
the field fixed by the section, the avoidance theorem there
(Theorem~3.4) requires that its local values avoid both roots
of $b^2=-19$ at every finite prime and avoid their reductions
at almost every prime. Under these conditions Proposition~3.1
uses $(T-b)/(T+b)$ on the norm-one torus to obtain one rational
value at all primes. In the totally real case
\cite[Theorems~A and~C, \S10]{IIIBGoelReal} obtains the place
on the fixed field from the isomorphism of its absolute Galois
group with $G_K$ by restriction. Its restriction to $K(X)$ is
nontrivial, since $K(X)$ cannot embed into $K$ over $K$.
Henselianity makes the prolongation invariant. This conclusion
for totally real fields would still leave the question of germs
over extensions which are no longer totally real.

For $K$ finitely generated over $\mathbb Q$ of \emph{positive}
transcendence degree, \cite[Theorem~B and \S9]{IIIBGoel}
asserts containment for every genus, including constant curves.
Here the hypothesis on $K$ persists over finite extensions.
A moving branch point supplies a non-isotrivial auxiliary curve
of genus three. On finite levels dominating that curve the
argument uses the proper non-isotrivial case (Theorem~A) and
then takes compatible centres. In particular the qualifier on
isotriviality in Theorem~A and the one on the base in Theorem~B
have different functions. These are preprint claims. The partial
formalizations described there do not cover the full arguments.
Neither the criterion in Proposition~\ref{prop:m149-bir} nor the
reconstruction from the packets depends on these claims.

\section{Kummer classes and point sections}

The finite torsors used in point separation also determine the precise
prime-to-characteristic assertion. We give the passage to the Tate
module explicitly, since vanishing at every finite level must be
connected to a compatible division system. The classical point
separation argument appears in \citet[Lemma~2.6 and
Proposition~2.8(i), pp.~149--153]{M149Tamagawa1997}.
\citet[Lemma~1.7(i), p.~8]{M149Hoshi} states the corresponding
closed-point separation over Kummer-faithful fields and refers to
that argument. These are statements about separating point sections;
surjectivity of the section map is a different question.

\begin{proposition}[Finite torsors and Tate-module Kummer classes]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-point-kummer}\ignorespaces
Let \(K\) be a field, let \(G/K\) be a semiabelian variety, and
let \(\Sigma\) be a nonempty set of primes invertible in \(K\).
Write
\[
 T_\ell G=\varprojlim_n G[\ell^n](K^{\rm sep}),\qquad
 \kappa_\Sigma:G(K)\longrightarrow
          \prod_{\ell\in\Sigma}H^1(G_K,T_\ell G).
\]
Then
\[
 \ker\kappa_\Sigma
       =\bigcap_{\ell\in\Sigma}\bigcap_{n\ge1}\ell^nG(K).
\]
Let \(X/K\) be smooth and geometrically connected, let
\(b,x\in X(K)\), and let \(j:X\to G\) satisfy \(j(b)=0\).
If the sections defined by \(b\) and \(x\) are geometrically
conjugate after replacing the geometric fundamental group by its
maximal pro-\(\Sigma\) quotient, then
\(\kappa_\Sigma(j(x))=0\).

If \(K\) is finitely generated over \(\mathbb F_p\), taking
\(\Sigma\) to be all primes other than \(p\) gives
\[
 \ker\kappa_\Sigma=G(K)[p^\infty].
\]
If \(K\) is finitely generated over \(\mathbb Q\), taking every
prime gives \(\ker\kappa_\Sigma=0\).
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Lemma~2.6 and
Proposition~2.8(i), pp.~149--153]{M149Tamagawa1997}; \citet[Lemma~1.7(i), p.~8]{M149Hoshi}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-point-kummer}\ignorespaces
Fix an invertible prime \(\ell\). Multiplication by \(\ell^n\)
is a finite étale surjective homomorphism of \(G\). The torsor
of division points above \(a\in G(K)\) has class
\[
 \delta_{\ell^n}(a)\in H^1(G_K,G[\ell^n]),\qquad
 \delta_{\ell^n}(a)=0\ \Longleftrightarrow\
 a\in\ell^nG(K).
\]
One can choose division points \(a_n\in G(K^{\rm sep})\) with
\(\ell^na_n=a\) and \(\ell a_{n+1}=a_n\), because each
multiplication map is surjective over a separably closed field.
The continuous cocycle
\[
 \sigma\longmapsto(\sigma a_n-a_n)_n\in T_\ell G
\]
defines \(\kappa_\ell(a)\). Its projection at level \(n\)
is \(\delta_{\ell^n}(a)\), so its vanishing implies that
\(a\in\ell^nG(K)\) for every \(n\).

Conversely, suppose all these divisibilities hold. Each set
\[
 R_n=\{z\in G(K):\ell^nz=a\}
\]
is nonempty and finite: it is the set of rational points in one
fiber of a finite map. The transition maps are multiplication by
\(\ell\). The product of the finite discrete sets \(R_n\)
is compact. Every finite collection of the compatibility conditions
\(\ell z_{n+1}=z_n\) can be satisfied by choosing a point at the
largest required level and taking its multiples; coordinates not
in that finite collection can be chosen arbitrarily. The conditions
are closed, so compactness gives a compatible family in
\(\varprojlim_nR_n\). This rational family makes the displayed
cocycle zero. Thus
\[
 \ker\kappa_\ell=\bigcap_{n\ge1}\ell^nG(K),
\]
and intersection over \(\Sigma\) proves the first formula.
This argument requires no unproved exchange of inverse limits and
cohomology.

For the assertion about sections, pull back the torsor
\([\ell^n]:G\to G\) along \(j\). Its geometric monodromy
acts by translations in the finite abelian \(\ell\)-group
\(G[\ell^n](K^{\rm sep})\). The action therefore factors
through the geometrically pro-\(\Sigma\) quotient of
\(\pi_1(X)\). Pullback along a point section is the Galois
torsor over that point. Conjugating a section by a geometric element
changes its torsor cocycle by a coboundary, because that element
acts by a translation. Hence the assumed conjugacy gives
\[
 \delta_{\ell^n}(j(x))=\delta_{\ell^n}(j(b))=0.
\]
The last equality holds because \(j(b)=0\) and the torsor over
zero has its rational identity point. The preceding compatible-root
argument yields \(\kappa_\ell(j(x))=0\) for every
\(\ell\in\Sigma\).

Finally, Proposition~\ref{prop-m149-semiabelian-group} writes
\(G(K)\) as a finite group plus a free abelian group. On the
free summand, divisibility by all powers of any one prime forces
every coordinate to be zero. On the finite summand, divisibility
by all powers of \(\ell\) removes precisely its
\(\ell\)-primary component. Retaining all primes except \(p\)
therefore leaves exactly the \(p\)-primary torsion, while
retaining every prime leaves zero. This proves both field-specific
formulas without assuming that \(K^\times\) is finitely generated.
\end{proof}

\begin{corollary}[Injectivity of the point-section map]
\leavevmode\clubpenalty=10000\relax\label{cor-m149-curve-point-injectivity}\ignorespaces
Let \(K/\mathbb Q\) be finitely generated and let \(X/K\) be
a smooth geometrically connected hyperbolic curve. The map from
\(X(K)\) to geometric-conjugacy classes of sections of
\(\pi_1(X)\to G_K\), with the full profinite geometric
fundamental group, is injective.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-curve-point-injectivity}\ignorespaces
Let \(P,Q\in X(K)\) have the same section class. Let
\(\overline X\) be the smooth proper compactification and let
\(g\) be its genus. If \(g\ge1\), consider
\[
 j:X\longrightarrow\operatorname{Jac}(\overline X),
 \qquad R\longmapsto[R-P].
\]
The preceding proposition and the zero Kummer kernel give
\([Q-P]=0\). If \(P\ne Q\), this says that a nonconstant
rational function on \(\overline X\) has divisor \(Q-P\).
It has a single simple pole and therefore defines a morphism of
degree one to \(\mathbb P^1\). A degree-one morphism between
smooth proper curves is an isomorphism, contradicting \(g\ge1\).
Thus \(P=Q\).

If \(g=0\), hyperbolicity implies that the geometric boundary
has at least three points. After a finite extension \(K'/K\),
the compactification is a projective line and two distinct boundary
points are rational. Choose a projective coordinate \(t\) with
its zero and pole at those two points. On \(X_{K'}\), the
function \(t\) is invertible, and
\[
 j=\frac{t}{t(P)}:X_{K'}\longrightarrow\mathbb G_m
\]
sends \(P\) to the identity. Geometric conjugacy of the two
sections persists on restriction to \(G_{K'}\): the conjugating
element remains in the same geometric kernel. The field \(K'\)
is still finitely generated over \(\mathbb Q\), so the first
proposition gives \(t(Q)/t(P)=1\). A projective coordinate is
injective on points, hence again \(P=Q\).
\end{proof}

The Jacobian comparison above is the familiar Kummer argument in
Tamagawa's Lemma~2.6 and Proposition~2.8(i). The genus-zero case
uses an invertible coordinate after a finite extension, avoiding an
additional covering argument. For the related proper-curve argument
over finite or nonarchimedean local fields, see
\citet[Proposition~2.2(i)--(ii), author-version pp.~39--40]{M149MochizukiCuspidal}.
That source has different standing field hypotheses; its
cohomology identification is not asserted here for a general
finitely generated field.

\section{Boundary inertia and the Chern obstruction}

The methods in this section are Abhyankar's lemma and purity, Kummer
character duality, and the homotopy sequence of a torus torsor.
They resolve the local and stratum assertions on manuscript
scans~130--135. Throughout, \(K\) has characteristic zero,
\(X\) is a smooth proper integral \(K\)-variety, and
\(U=X\setminus D\), where \(D\) is a simple normal crossings
divisor. Put \(T=\widehat{\mathbb Z}(1)\). Base points and
connecting paths are fixed when homomorphisms are written; a change
of path conjugates the image.

\subsection{The local group and its valuation images}

For the comparison of the two maps in (35), see
\cite[scans~128--131]{GrothCote149} and
\cite[E1--E3 and E6]{M149Flagged}. The latter distinguishes
the arithmetic condition on the residue field in E6 from the
geometric image in E3. The index product below is used only
when both indices are finite.

The local calculation is precisely the characteristic-zero case of
SGA~1, Expos\'e~XIII, Corollary~5.3. Its proof uses the regular
Kummer charts of Proposition~5.1 and the absolute Abhyankar lemma,
Proposition~5.2 \cite{SGA1}. We recall that short argument to keep
the individual branch characters explicit.

\begin{proposition}[Local meridians and the arithmetic kernel]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-local-meridians}\ignorespaces
Let \(\bar x\) lie on exactly \(r\) branches of \(D\),
with local equations \(z_1,\ldots,z_r\). Then
\[
 \pi_1\!\left(\operatorname{Spec}
       \mathcal O_{X,\bar x}^{\rm sh}[1/(z_1\cdots z_r)]\right)
       \simeq T^r.
\]
The \(i\)-th coordinate is characterized by its action on
compatible roots of \(z_i\). For an ordinary point \(x\),
the corresponding punctured henselian local group \(N_x\) has
an exact sequence
\[
 1\longrightarrow T^r\longrightarrow N_x
       \longrightarrow G_{\kappa(x)}\longrightarrow1.
\]
If \(x\) is closed, injectivity of \(N_x\to\pi_1(U)\)
is equivalent to injectivity on \(T^r\). This equivalence can
fail at nonclosed points.

If \(U\) is a tower of hyperbolic curves with smooth proper
relative compactifications and finite étale boundary at each
stage, every individual branch map \(T\to\pi_1(U)\) is
injective. In particular the geometric local map is injective
when \(r=1\).
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~2.4(i)--(ii), pp.~169--172]{M149HoshiPolycurves}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-local-meridians}\ignorespaces
Write \(R=\mathcal O_{X,\bar x}^{\rm sh}\). For a positive
integer \(n\), the ring
\[
 R_n=R[t_1,\ldots,t_r]/(t_1^n-z_1,\ldots,t_r^n-z_r)
\]
is regular and local. Indeed it is finite free over \(R\), has
the same dimension, and its maximal ideal is generated by the
\(t_i\) and the remaining members of a regular parameter system
of \(R\). It is henselian, since it is finite local over a
henselian ring, and its residue field is unchanged and separably
closed. Over the punctured spectrum it is a connected étale
Galois cover with group \(\mu_n^r\).

Conversely, normalize \(R\) in a finite Galois cover of its
punctured spectrum. Excellence makes the normalization finite.
Ramification at codimension one can occur only at the displayed
branches. It is tame in characteristic zero. Choose \(n\)
divisible by every such ramification index. Abhyankar's lemma
makes the cover unramified in codimension one after passage to
\(R_n\); purity makes it étale everywhere. Strict
henselianity then makes it trivial. The covers \(R_n\) are
therefore cofinal. Their inverse-limit Galois group is \(T^r\),
with the asserted coordinate characters. Descent from strict
henselization to henselization gives the displayed exact sequence.

The composite \(N_x\to\pi_1(U)\to G_K\) induces the
natural map \(G_{\kappa(x)}\to G_K\) on the residue
quotient. For a closed point, \(\kappa(x)/K\) is finite
and separable, so this map is injective. A kernel element of
\(N_x\to\pi_1(U)\) must consequently belong to \(T^r\).
This proves the claimed equivalence.

For the individual branch assertion, take the discrete valuation
at its generic point and follow its generic map through the given
tower. There is a first stage at which that map does not extend
over the valuation ring: otherwise it would give a center on
\(U\), contradicting uniqueness of the center on the separated
proper model. At that stage the map extends to the smooth proper
relative curve and meets its boundary. After strict henselization
the boundary branch is a section. A parameter \(q\) for it
pulls back to \(u\varpi^m\), with \(u\) a unit and
\(m>0\). All roots of \(u\) exist in the strict henselization.
The map on cusp inertia is therefore multiplication by \(m\),
followed by the cusp inclusion in the geometric curve group.

That cusp inclusion is injective. If a curve has at least two
cusps, its cusp class is primitive in the boundary part of its
profinite abelianization. If it has exactly one cusp, hyperbolicity
forces positive genus; a connected degree-two étale cover of
the proper curve gives at least two cusps upstairs. Such a cover
comes from a nontrivial two-torsion line bundle on the proper
curve, equivalently a nonzero two-torsion point of its Jacobian.
The associated degree-two torsor is connected because that line
bundle is nontrivial. The cusp inertia upstairs is unchanged,
so its injectivity implies the assertion downstairs. The geometric fiber group injects into
the total group of the hyperbolic fibration by
\citet[Proposition~2.4(i)--(ii), pp.~169--172]{M149HoshiPolycurves}.
Since multiplication by \(m\) is injective on \(T\), so is
the original branch homomorphism. The local coordinate factor and
this divisorial inertia have the same Kummer character, proving
the assertion at every point of the branch.

For the failure at a nonclosed point, let
\(C=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\),
take \(U=C\times C\), and let \(x\) be the generic point
of \(\{0\}\times\mathbb P^1\) in the product
compactification. Its residue field is \(\mathbb Q(y)\).
The coefficient field and the parameter at the first cusp give
a section \(G_{\mathbb Q(y)}\to N_x\). In the global
product group, its first component is the tangential section
composed with \(G_{\mathbb Q(y)}\to G_{\mathbb Q}\),
and its second component is the generic-point homomorphism to
\(\pi_1(C)\). Inertia at the interior point \(y=2\)
is nonzero in \(G_{\mathbb Q(y)}\), but both components
kill it: the second because covers of \(C\) are unramified
there, and the first because the constant-field map kills inertia.
Its image under the local section is a nontrivial kernel subgroup
of \(N_x\to\pi_1(U)\). The local meridian still injects
in the first curve factor.
\end{proof}

\begin{proposition}[The saturation criterion for valuation inertia]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-valuation-boundary-image}\ignorespaces
Let \(v\) be a valuation of \(K(U)\), trivial on \(K\),
with center \(x\) on \(X\), and put
\(\gamma_i=v(z_i)\in\Gamma_v\) for the branches through
\(x\). The inertia map into the local geometric group is
\[
 \rho_v:\operatorname{Hom}(\Gamma_v,T)\longrightarrow T^r,
 \qquad \chi\longmapsto
          (\chi(\gamma_1),\ldots,\chi(\gamma_r)).
\]
It is dual to
\[
 \psi_v:\mathbb Q^r/\mathbb Z^r\longrightarrow
        (\Gamma_v\otimes\mathbb Q)/\Gamma_v,
 \qquad (q_i)\longmapsto\sum_iq_i\gamma_i\pmod{\Gamma_v}.
\]
The image of \(\rho_v\) is open if and only if
\(\ker\psi_v\) is finite, and is all of \(T^r\) if and
only if \(\ker\psi_v=0\). Openness implies rational
independence of the \(\gamma_i\). Under that independence,
with \(\Lambda=\sum_i\mathbb Z\gamma_i\),
\[
 \ker\psi_v\simeq
 \frac{\Gamma_v\cap\operatorname{span}_{\mathbb Q}
                \{\gamma_1,\ldots,\gamma_r\}}{\Lambda}.
\]
If \(\kappa(v)/\kappa(x)\) is algebraic, the image of
\(D_v\to N_x\) is open precisely when this residue extension
is finite and \(\ker\psi_v\) is finite. The map is
surjective precisely when the residue fields are equal and
\(\ker\psi_v=0\).
\end{proposition} \sourcecredit{The inputs are \citet[Tag~01D7]{M149StacksDivisible}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-valuation-boundary-image}\ignorespaces
By Proposition~\ref{prop-m149-inertia-module}, inertia pairs
perfectly with \((\Gamma_v\otimes\mathbb Q)/\Gamma_v\)
through roots of valued elements. On the cyclic cover obtained by
adjoining \(z_i^{1/n}\), its character is
\[
 \sigma\longmapsto\frac{\sigma(z_i^{1/n})}{z_i^{1/n}}
       =\langle\sigma,\gamma_i/n\bmod\Gamma_v\rangle.
\]
These finite-level formulas prove both displayed maps. Multiplying
a branch equation by a local unit does not change its value; the
unit has every root after strict henselization of the valuation
ring. Thus the formula depends on the labeled branch, not on the
chosen equation.

Characters with values in \(\mu_\infty\) extend from any
subgroup of a discrete torsion abelian group, because
\(\mu_\infty\) is divisible. This is the divisible-group
injectivity theorem \cite[Tag~01D7]{M149StacksDivisible}. Character duality is therefore
exact. It identifies the image of \(\rho_v\) with the
annihilator of \(\ker\psi_v\) and identifies its compact
quotient with the character dual of that kernel. This quotient
is finite exactly when the kernel is finite, and trivial exactly
when the kernel is zero. Compactness also shows that the image
is closed.

A nonzero integral relation among the \(\gamma_i\), made
primitive, gives an embedded copy of \(\mathbb Q/\mathbb Z\)
in the kernel, which is then infinite. If the values are rationally
independent, the map from \(\mathbb Q^r\) to their rational
span is an isomorphism. Taking the inverse image of \(\Gamma_v\)
and quotienting by \(\mathbb Z^r\) gives the saturation
formula.

For the arithmetic assertion, compatible separable closures identify
\(G_{\kappa(v)}\) with a closed subgroup of
\(G_{\kappa(x)}\), since the residue extension is algebraic
in characteristic zero. If \(H\) is the image in \(N_x\)
and \(A=T^r\), injectivity on residue Galois groups gives
\[
 H\cap A=\operatorname{im}\rho_v.
\]
The subgroup \(H\) is compact and closed. It is open exactly
when its projection to \(G_{\kappa(x)}\) and its intersection
with \(A\) are open. The first condition says that
\(\kappa(v)/\kappa(x)\) is finite; the second is the
criterion just proved. In the finite case,
\[
 [N_x:H]=[\kappa(v):\kappa(x)]\,|\ker\psi_v|.
\]
The two factors must both equal one for surjectivity. No equality
of infinite algebraic degrees and infinite profinite subgroup
cardinalities is needed or asserted.
\end{proof}

For a discrete valuation, write \(\Gamma_v=\mathbb Z\)
and \(\gamma_i=m_i>0\). The inertia map is
\(a\mapsto(m_1a,\ldots,m_ra)\); for \(r>1\) its image
is not open, and for \(r=1\) its index is \(m_1\).
For the valuation of Proposition~\ref{prop-m149-rankone-values}
with \(\Gamma_v=\mathbb Z[1/2]\), centered at \((0,2)\)
in the product of punctured lines, there is one boundary branch
with value one. The image is
\(\prod_{\ell\ne2}\mathbb Z_\ell(1)\), a closed nonopen
subgroup of \(T\). Thus equality between rational rank and
branch count is insufficient. The example with value group
\(\mathbb Q\) makes the same boundary image zero.

\paragraph{From a valuation to the global group.}
\phantomsection\label{par:iiib-global-residues}
In (35) of \cite[scan~129]{GrothCote149} one must compose two
maps. For example, take the crossing of
Proposition~\ref{prop-m149-blowup-kernel}. Write \(u,v\) for the
two coordinates of that chart and \(\nu\) for a discrete valuation
centered at their common zero. By
Proposition~\ref{prop-m149-valuation-boundary-image} the composite is
\[
  T \longrightarrow T^2 \longrightarrow T,\qquad
  t\longmapsto (m_1t,m_2t)\longmapsto (m_1+m_2)t ,
  \qquad (m_1,m_2)=(\nu(u),\nu(v)).
\]
The two positive integers have positive sum. Each factor
\(\mathbb Z_\ell(1)\) of \(T\) is torsion free, so this composite
is injective. Its first map has image of infinite index and the
second kills the antidiagonal. This is how the blow-up in the
margin of scan~130 can coexist with the discrete center criterion
of Proposition~\ref{prop-m149-discrete-center}
\cite[E2--E3]{M149Flagged}\cite[B.100--B.101]{IIIBAOneCont}.

For arbitrary values one can test the composite on cyclic covers,
provided one also varies the space carrying the cyclic cover.
The argument in \cite[B.105]{IIIBAOneCont} uses the local group
of \cite[Expos\'e~XIII, Corollary~5.3]{SGA1} and the Kummer
sequence \cite[Tag~03PK]{M149StacksKummer}. Work on the geometric
component \(U'\) selected by the base point. Extend the valuation
over the constants compatibly. This preserves its value group
\(\Gamma_v\), since a finite separable extension of the constants
gives a finite \'etale algebra over the valuation ring and splits
over its strict henselization. The image of \(I_v\) is geometric,
since the constants inject into the residue field.

Write \(P\) for the punctured strict localization at the chosen
geometric center and \(G=\pi_1(U')\). Take a connected finite
\'etale cover \(W\to U'\) together with a pointed lift \(P\to W\).
For \(n\ge1\) and a class in \(H^1(W,\mu_n)\), its restriction
to \(P\) is a character of \(T^r\), given by the \(n\)-th root
of \(\prod z_i^{a_i}\), with \(a_i\) taken modulo \(n\).
Then
\begin{equation}\label{eq:iiib-cover-residues}
 I_v\longrightarrow\pi_1(U)\ \text{is trivial}
 \quad\Longleftrightarrow\quad
 \sum_i a_i\gamma_i\in n\Gamma_v
 \quad\text{for all these choices.}
\end{equation}

Indeed, let \(B\) be the image of \(T^r\) in \(G\). A pointed
lift amounts to choosing an open subgroup of \(G\) containing
\(B\). For any \(b\ne1\) in \(B\), take a finite quotient
\(q\) of \(G\) detecting \(b\). The finite abelian group
\(q(B)\) has a cyclic character detecting \(q(b)\), by its
decomposition into cyclic factors. Pull that character back to
\(q^{-1}(q(B))\). It gives a class on the corresponding \(W\),
since \(\mu_n\) is constant there. Hence the indicated tests
separate all of \(B\), even when characters of \(G\) itself
do not. The dual map \(\psi_v\) now gives
\eqref{eq:iiib-cover-residues}.

One can read the \(a_i\) from a rational function. Over the
function field of \(W\) write the torsor as \(Y^n=h\).
The allowed \(h\), modulo \(n\)-th powers, are exactly those with
\(\operatorname{div}_W(h)\) divisible by \(n\). In fact a
generic section of a finite \'etale torsor extends over the
normal base, by taking its closure. At a prime divisor,
unramifiedness forces the order of \(h\) to be a multiple of
\(n\), since the order of \(Y\) is integral upstairs. Conversely
one can then divide \(Y\) by a power of a uniformizer and obtain
the root of a unit. The normalization is finite by excellence and
\'etale everywhere by purity on the regular scheme \(W\)
\cite[Tag~0BMB]{M149StacksPurity}. The generic action extends
by normalization and the torsor identity holds on every fibre,
as it is an isomorphism of finite \'etale covers on the generic
fibre. This accounts also for the classes coming from
\(n\)-torsion in \(\operatorname{Pic}(W)\).

Use the lift to regard \(h\) as a fraction in the strict local
ring before the branches were removed. The ring is factorial
\cite[Tag~0AG0]{IIIBUFD}. All orders away from the boundary
are multiples of \(n\), by restriction of the torsor to \(P\).
The remaining unit has an \(n\)-th root by Hensel's lemma.
Thus \(a_i=\operatorname{ord}_{z_i}(h)\bmod n\).
At the blow-up all residue vectors are diagonal, since the map
on meridians is addition. Every diagonal vector occurs, using
the roots of powers of \(x=uv\) on the original open surface.
Here \eqref{eq:iiib-cover-residues} tests just
\(\gamma_1+\gamma_2\in\bigcap_{n\ge1}n\Gamma_v\).
In general the proof ranges over all pointed covers and gives
no bound on their degrees.

\subsection{Normal bundles along a boundary stratum}

The relevant human homotopy interface is the geometric-fibration
sequence used by Borne--Emsalem--Stix in the proof of
Proposition~8. Their Proposition~16 identifies the extension class
with the Kummer Chern class when the second étale homotopy
group vanishes \cite{M149BorneEmsalemStix}. The following criterion
also describes the kernel when that vanishing is unavailable.
All étale homotopy groups below are understood in the
profinite sense.

\begin{proposition}[The Chern boundary and a finite-cover criterion]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-stratum-chern}\ignorespaces
Work over an algebraically closed field of characteristic zero.
Let \(S=D_J^\circ\) be a nonempty connected open boundary
stratum, put \(L_j=N_{D_j/X}|_S\), and let
\[
 P=\prod_{j\in J,S}L_j^\times.
\]
The punctured henselian neighborhood of \(S\), with the other
boundary components removed, has the same finite-cover category
as \(P\). Its fundamental groups have the exact sequence
\[
 \pi_2^{\mathrm{et}}(S)\xrightarrow{\partial}T^J
       \longrightarrow\pi_1(P)\longrightarrow\pi_1(S)
       \longrightarrow1,
 \qquad
 \partial(a)=\bigl(\langle c_1(L_j),a\rangle\bigr)_{j\in J}.
\]
The sign is fixed by positive fiber meridians and the corresponding
clutching orientation. The map \(T^J\to\pi_1(P)\) is
injective if and only if, for every positive integer \(n\),
there is a connected finite étale cover \(S'\to S\) on
which every \(L_j\) has an \(n\)-th tensor root. In
particular \(\pi_2^{\mathrm{et}}(S)=0\) suffices, and
the exact condition is the vanishing of the displayed Chern
evaluations. Over a nonclosed field this description descends with
the cyclotomic action and the permutation of geometric branches.
\end{proposition} \sourcecredit{The inputs are \citet[pp.~13, 16]{M149TalpoVistoliRoots}; \citet[Tags 09XK, 09ZL, 09ZS, and 0BQB]{M149StacksHenselian}; \citet{M149LieblichOlsson}; \citet[Expos\'e XIII, Proposition~4.6]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-stratum-chern}\ignorespaces
The map \(P\to S\) is a Zariski locally trivial torsor under
\(\mathbb G_m^J\). It is a geometric fibration, so the
homotopy sequence used in Borne--Emsalem--Stix, Proposition~8,
gives the displayed sequence, including the left boundary map.
The fiber has fundamental group \(T^J\) and is connected.
No vanishing of \(\pi_2^{\mathrm{et}}(S)\) is required
to write this longer sequence.

To compute its boundary, choose transition functions \(g_{ab,j}\)
for \(L_j\). Modulo \(n\), choose local roots
\(h_{ab,j}^n=g_{ab,j}\). The products
\(h_{ab,j}h_{bc,j}h_{ca,j}\in\mu_n\) on triple overlaps
represent the Kummer Chern class. They are also the obstruction
to extending compatible lifts in the fiber's \(n\)-th-power
cover, and hence compute the homotopy boundary modulo \(n\).
Over \(\mathbb C\), this is the ordinary clutching calculation:
the winding of the equatorial transition function is the difference
of the lifted hemisphere boundaries. Choose the equator's orientation
so that this winding evaluates \(c_1(L_j)\) on the oriented
sphere. This fixes the sign. The algebraic Kummer calculation
and compatibility over all \(n\) give the asserted profinite
formula over every algebraically closed characteristic-zero field.

We prove the finite-cover criterion directly as well. Suppose
\(A=T^J\) injects into \(G=\pi_1(P)\). Given \(n\),
choose an open normal subgroup \(N\) of \(G\) such that
\(N\cap A\subset nA\). Such an \(N\) exists because
the compact subset \(A\setminus nA\) can be separated from
the identity by finitely many finite quotients of \(G\).
Set \(Q=G/N\) and \(\bar A=\operatorname{im}(A\to Q)\).
The quotient \(Q/\bar A\) is a finite quotient of
\(\pi_1(S)\). Pulling back to its associated connected
cover \(S'\) makes the image of \(\pi_1(P_{S'})\)
in \(Q\) lie in \(\bar A\). Since
\(N\cap A\subset nA\), there is a well-defined surjection
\(\bar A\to A/nA\). This constructs a finite étale
\(\mu_n^J\)-torsor over \(P_{S'}\) restricting to the
standard \(n\)-th-power cover of each torus fiber.

Here is the precise obstruction detected by this torsor. Write
\(p:P_{S'}\to S'\). The relevant part of the finite-coefficient
Leray sequence is
\[
 H^1(P_{S'},\mu_n)\longrightarrow
 H^0(S',R^1p_*\mu_n)\xrightarrow{d_2}
 H^2(S',\mu_n).
\]
After trivializing the line bundles on an étale cover of
\(S'\), the fiber group in the middle has the standard
coordinate characters. The \(j\)-th component of the torsor
just constructed lifts the \(j\)-th character. Its
transgression is consequently zero. To compute this transgression,
write the transitions of \(L_j\) as \(g_{ab,j}\), and
choose roots \(h_{ab,j}^n=g_{ab,j}\). The lifts of the
standard fiber cover differ on double overlaps by the
\(h_{ab,j}\); their failure to glue on triple overlaps is
\(h_{ab,j}h_{bc,j}h_{ca,j}\). This is, up to the common
choice of transgression sign, the Kummer class
\(\delta_n(L_j|_{S'})\). This is also the finite-coefficient
calculation in the proof of Borne--Emsalem--Stix,
Proposition~16; that calculation does not use the extra
vanishing hypothesis needed there to identify the whole second
cohomology group with group cohomology. The Kummer exact sequence
gives an injection
\[
 \operatorname{Pic}(S')/n\operatorname{Pic}(S')
       \iiibLongInclusion H^2(S',\mu_n).
\]
Thus \(\delta_n(L_j|_{S'})=0\) gives a line bundle
\(M_j\) and an isomorphism
\(M_j^{\otimes n}\simeq L_j|_{S'}\), for every \(j\).

Conversely, such roots give the finite étale cover
\(\prod_jM_j^\times\to P_{S'}\to P\). On a torus
fiber its permutation action has kernel \(nA\). If these
covers exist for every \(n\), any element in the kernel of
\(A\to\pi_1(P)\) belongs to every \(nA\), and is
zero. This proves the equivalence.

We now prove the assertion about the henselian neighborhood. Write \(\operatorname{FEt}(Y)\) for the category of finite étale covers of \(Y\).
Remove the boundary components not indexed by \(J\), so that
\(S\) is closed, and let \(H\) denote the henselization
along \(S\). All constructions below can be made on
henselian affine charts and glued by étale descent. Write
\(H^\circ=H\setminus\bigcup_{j\in J}D_j\), and let
\(s_j\) be the canonical section of \(\mathcal O_H(D_j)\).
For a positive integer \(n\), form the finite root stack
\(\mathcal H_n\) whose objects are line bundles \(M_j\),
sections \(u_j\), and isomorphisms
\[
 M_j^{\otimes n}\simeq\mathcal O_H(D_j),
 \qquad u_j^{\otimes n}\longmapsto s_j.
\]
This definition gives the overlaps intrinsically. On a chart
\(\operatorname{Spec}A\) with branch equations \(z_j\),
it is the quotient stack
\[
 \mathcal H_n=
 \left[\operatorname{Spec}A[t_j\mid j\in J]/
             (t_j^n-z_j)_{j\in J}\,\big/\,\mu_n^J\right],
\]
where the roots are scaled coordinatewise. The finite chart and
its compatibility with base change are the finite-root part of
Talpo--Vistoli, Proposition~3.4 and Corollary~3.13
\cite[pp.~13, 16]{M149TalpoVistoliRoots}. Over \(H^\circ\)
this stack is just \(H^\circ\).

Let \(I\subset A\) define \(S\), and put
\(A_n=A[t_j]/(t_j^n-z_j)\). The pair \((A_n,IA_n)\)
is henselian because \(A_n\) is finite over the henselian
pair \((A,I)\). The reduced closed fiber is
\(\operatorname{Spec}(A/I)\): in the closed fiber every
\(t_j\) is nilpotent, and \(S\) is reduced. Henselian
invariance and invariance under nilpotent thickenings therefore
give an equivalence between finite étale covers of
\(\operatorname{Spec}A_n\) and of
\(\operatorname{Spec}(A/I)\)
\cite[Tags 09XK, 09ZL, 09ZS, and 0BQB]{M149StacksHenselian}.
This equivalence is restriction, hence commutes with the
\(\mu_n^J\)-action. Full faithfulness transports both the
equivariant isomorphisms and their cocycle identities. The same
observation on overlaps glues the equivalences of cover categories.

Globally, the reduced closed substack is the gerbe
\(\mathcal G_n\) of \(n\)-th tensor roots of the line
bundles \(L_j=\mathcal O_X(D_j)|_S\). Its objects have
no section specified; the sections on the reduced closed fiber
are zero. We have proved
\[
 \operatorname{FEt}(\mathcal H_n)
      \simeq\operatorname{FEt}(\mathcal G_n).
\]
Every finite étale cover of \(H^\circ\) extends to a
finite étale cover of some \(\mathcal H_n\). Indeed,
take a finite Galois closure and choose \(n\) divisible by
its branch-inertia orders. On every root chart Abhyankar's
lemma removes the codimension-one ramification, and purity
extends the cover étale across the closed strata. Uniqueness
of normalization extends the equivariant descent maps and their
cocycle identities. Conversely, restriction from a root stack
gives a cover of \(H^\circ\). Normality also gives full
faithfulness, and increasing \(n\) makes these constructions
compatible. The normalization and Abhyankar argument is the
root-stack method of Lieblich--Olsson, Proposition~A.10,
pp.~22--23, applied here on the displayed henselian charts
\cite{M149LieblichOlsson}; the relative proper setup of their
appendix is not asserted as an additional hypothesis here. Thus
\[
 \operatorname{FEt}(H^\circ)
   \simeq \varinjlim_n
              \operatorname{FEt}(\mathcal G_n).
\]

The same right-hand category classifies the covers of \(P\).
There is a canonical morphism \(P\to\mathcal G_n\): on
\(P\), its tautological nonzero vectors in the \(L_j\)
identify the \(n\)-th tensor powers of trivial line bundles
with the pullbacks of the \(L_j\). Where those bundles are
trivial on \(S\), the map is
\[
 S\times\mathbb G_m^J\longrightarrow S\times B\mu_n^J;
\]
on fiber fundamental groups it is reduction
\(T^J\to\mu_n^J\). The geometric K\"unneth formula
\cite[Expos\'e XIII, Proposition~4.6]{SGA1}, applied
successively with the curve \(\mathbb G_m\) as one factor,
shows that its pullback identifies the covers of the right-hand
stack with the covers of the left-hand scheme whose fiber
monodromy is killed by \(n\). This description is compatible
with the transition isomorphisms of the line bundles, since the
morphism \(P\to\mathcal G_n\) is intrinsic. Every finite
cover has finite fiber monodromy, so some \(n\) kills it.
Consequently
\[
 \operatorname{FEt}(P)
   \simeq\varinjlim_n
              \operatorname{FEt}(\mathcal G_n)
   \simeq\operatorname{FEt}(H^\circ).
\]
The equivalence respects the branch characters at every finite
level. It has used restriction to the closed stratum, not a
retraction of the henselian neighborhood onto it. Galois descent
acts on roots of unity cyclotomically and permutes the geometric
branch labels, proving the arithmetic assertion.
\end{proof}

The failure of fiber injectivity for a torus torsor is already
explicit in Borne--Emsalem--Stix, Remark~9, p.~4
\cite{M149BorneEmsalemStix}. The following example realizes it
in the indicated hyperbolic product compactification.

\begin{example}[A nonzero Chern boundary for a hyperbolic product]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-chern-boundary}\ignorespaces
Let \(U=(\mathbb P^1\setminus\{0,1,\infty\})^3\).
Blow up \(X_0=(\mathbb P^1)^3\) at \((0,2,2)\),
and write \(D'\) for the strict transform of \(\{x=0\}\)
and \(E\) for the exceptional divisor. Their intersection
\(S\simeq\mathbb P^1\) is an entire open boundary stratum.
Its normal bundles are \(\mathcal O(1)\) and
\(\mathcal O(-1)\). For the associated torus torsor \(P\),
the fiber map and the image of the Chern boundary are
\[
 T^2\longrightarrow\pi_1(P)\simeq T,
 \qquad (a,b)\longmapsto a+b,
 \qquad \operatorname{im}\partial=\{(a,-a):a\in T\}.
\]
Thus the local stratum sequence is not left exact even for an
elementary hyperbolic variety. Its torus-torsor fundamental group
is \(T^2/\{(a,-a):a\in T\}\simeq T\). \end{example} \sourcecredit{The inputs are \citet[Tag 02OS, Lemma~31.33.4; Tag 0FUB, opening
affine model]{M149StacksBlowup}; \citet[Section~53.12, Tag 0C1B]{StacksRH}; \citet[Expos\'e XIII, Proposition~4.6]{SGA1}; \citet[Tag 0BMB]{M149StacksPurity}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-chern-boundary}\ignorespaces
Only \(\{x=0\}\) among the original boundary components
contains the blow-up center. Thus \(E\simeq\mathbb P^2\)
meets no other original component, and its intersection with
\(D'\) is a full projective line, with no further punctures.
The total-transform formula gives the standard blowup
identities \cite[Tag 02OS, Lemma~31.33.4; Tag 0FUB, opening
affine model]{M149StacksBlowup}:
\[
 D'=b^*D_0-E,
 \qquad \mathcal O_E(E)=\mathcal O_{\mathbb P^2}(-1).
\]
Since \(S\) maps to a point under \(b\), the restriction
of \(b^*\mathcal O(D_0)\) is trivial. The two normal
bundles on \(S\) therefore have degrees \(1\) and
\(-1\).

There is an explicit isomorphism
\[
 P=\mathcal O(1)^\times\mathbin{\times}_{\mathbb P^1}
           \mathcal O(-1)^\times
   \simeq (\mathbb A^2\setminus\{0\})\times\mathbb G_m.
\]
Indeed, a point of the left side is a line \(\ell\subset k^2\),
a nonzero vector \(v\in\ell\), and a nonzero functional
\(w\in\ell^\vee\). Send it to \((v,w(v))\). Given
\((v,t)\), recover \(\ell=kv\) and the unique functional
on \(\ell\) taking \(v\) to \(t\); these formulas are
regular in the usual two projective-line charts.

For completeness, the fundamental groups needed here have a
curve-theoretic proof. A connected finite étale cover of
\(\mathbb A^1\) of degree \(d\) compactifies to a map
\(C\to\mathbb P^1\) ramified only over infinity. If
\(s\) is the number of points above infinity, the
characteristic-zero Riemann--Hurwitz formula is
\(2g(C)-2=-d-s\). Since \(d,s\geq1\), this forces
\(d=s=1\). Thus \(\pi_1(\mathbb A^1)=1\).
For a connected cover of \(\mathbb G_m\), the analogous
formula is \(2g(C)-2=-s_0-s_\infty\). It forces
\(g(C)=0\) and \(s_0=s_\infty=1\). The compactified
map has a unique zero and pole, both of order \(d\), and
is \(t\mapsto c t^d\) after choosing coordinates.
Consequently \(\pi_1(\mathbb G_m)=T\). These uses of
Riemann--Hurwitz are exactly its tame characteristic-zero formula
\cite[Section~53.12, Tag 0C1B]{StacksRH}.

The K\"unneth formula with \(\mathbb A^1\) as a curve
factor gives \(\pi_1(\mathbb A^2)=1\). Purity across
the origin, of codimension two, gives
\(\pi_1(\mathbb A^2\setminus\{0\})=1\). Applying
K\"unneth with \(\mathbb G_m\) as a curve factor now
gives \(\pi_1(P)=T\)
\cite[Expos\'e XIII, Proposition~4.6]{SGA1}
\cite[Tag 0BMB]{M149StacksPurity}. Scaling \(w\) and
\(v\) by \((\lambda,\mu)\) scales \(w(v)\) by
\(\lambda\mu\). Hence the fiber map on fundamental
groups is \((a,b)\mapsto a+b\), with anti-diagonal kernel.
Exactness in Proposition~\ref{prop-m149-stratum-chern}
identifies that kernel with \(\operatorname{im}\partial\).
The relation is compatible with the actual global map: both
meridians map to the original first-factor cusp, as in
Proposition~\ref{prop-m149-blowup-kernel}.
\end{proof}

\subsection{Centers and the product compactification}

These two questions first arise separately. The converse about
a center occurs in the margin of scan~120. The comparison of
the local and global groups comes later, in (34)--(35) and
the two questions on scans~129--131 \cite{GrothCote149}.
For the discrete case compare \cite[D7]{M149Flagged} and
\cite[B.102]{IIIBAOneCont}.

\begin{proposition}[Trivial inertia detects discrete centers]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-discrete-center}\ignorespaces
Let \(U/K\) be a hyperbolic tower as in
Proposition~\ref{prop-m149-local-meridians}, with function field
\(L\). Every valuation of \(L\) trivial on \(K\) that
has a center on \(U\) has trivial inertia image in
\(\pi_1(U)\). For a discrete valuation, the converse holds.
It fails for arbitrary valuations, already on a product of two
thrice-punctured lines. It also fails for discrete valuations on
\(\mathbb A^1\) if the hyperbolic hypothesis is omitted.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~2.8 and proof, pp.~175--176]{M149HoshiPolycurves}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-discrete-center}\ignorespaces
A center gives a map from the valuation ring to \(U\).
After strict henselization, the inertia homomorphism factors
through the trivial fundamental group of that ring, proving
the forward implication without a rank restriction.

For a discrete valuation, pass to its strict henselization.
Induct through the tower. Once the generic map has extended to
the preceding stage, its lift to the next hyperbolic curve extends
if the induced fundamental-group homomorphism is trivial, by
\citet[Lemma~2.8 and proof, pp.~175--176]{M149HoshiPolycurves}.
In the present setting the reason is explicit: if the proper
extension meets a cusp, a boundary parameter has positive
integral valuation, so its inertia map is a nonzero multiple of
the injective cusp meridian. This contradicts trivial inertia.
At the last stage the map has extended to \(U\). Uniqueness
by separatedness descends it from the strict henselization to
the original valuation ring.

For the nondiscrete counterexample, use
Proposition~\ref{prop-m149-rankone-values} with
\(\Gamma_v=\mathbb Q\), residue \(\mathbb Q\), and
center \((0,2)\) on \((\mathbb P^1)^2\). It has no
center on the product of punctured lines, by uniqueness of
centers on the proper separated model. Nevertheless its inertia
is trivial by Proposition~\ref{prop-m149-inertia-module}.
Finally, the valuation at infinity of \(K(t)\) has no center
on \(\mathbb A^1_K\), while its inertia maps to zero in
\(\pi_1(\mathbb A^1_K)=G_K\) in characteristic zero.
\end{proof}

\paragraph{What a product detects.}
\phantomsection\label{par:iiib-product-values}
The converse in the margin of \cite[scan~120]{GrothCote149}
concerns the image of \(I_v\) on the open variety. In a product
of curves one can say exactly what this image detects
\cite[B.97, B.99 and B.103]{IIIBAOneCont}. Write
\[
  \Gamma_{v,\mathrm{div}}=\bigcap_{n\ge1} n\Gamma_v .
\]
This is the largest divisible subgroup. Indeed, the \(n\)-th
part of an element in the intersection is unique by torsion
freeness, and belongs to \(m\Gamma_v\) for every \(m\) by
divisibility of the original element by \(mn\).
By the perfect pairing of
Proposition~\ref{prop-m149-inertia-module}, evaluation at
\(\gamma\) on \(\operatorname{Hom}(\Gamma_v,T)\) vanishes
identically precisely when \(\gamma/n\bmod\Gamma_v=0\)
for every \(n\), that is, when
\(\gamma\in\Gamma_{v,\mathrm{div}}\).

Let \(U\) be a product of smooth geometrically connected curves
over \(K\). At the center on the product of their smooth proper
completions retain the coordinates lying at punctures, omitting
any factor geometrically isomorphic to \(\mathbb A^1\).
Then \(I_v\) has trivial image on \(U\) exactly when the value
of a local parameter at each retained puncture belongs to
\(\Gamma_{v,\mathrm{div}}\).
Indeed, the geometric product formula applies successively
with one curve factor at a time
\cite[Expos\'e~XIII, Proposition~4.6(a), pp.~310--311]{SGA1}.
Thus the images can be tested independently. An interior
coordinate has a center. The geometric affine line has trivial
fundamental group. For every other open curve the cusp map is
injective, by the calculation for \(\mathbb G_m\) in
Example~\ref{ex-m149-chern-boundary} and the hyperbolic case
of Proposition~\ref{prop-m149-local-meridians}. The assertion
follows by evaluating at the branch values.

\paragraph{Nonzero inertia with trivial image.}
\phantomsection\label{par:iiib-nonzero-inertia}
Even the condition \(I_v\ne1\) does not suffice in the converse.
In \cite[B.99]{IIIBAOneCont} the series of
\cite[D3]{M149Flagged} acquire a third coordinate. Let
\(U=(\mathbb P^1\setminus\{0,1,\infty\})^3\), choose a positive
irrational real number \(\alpha\), and use the Hahn series
field over \(K\) with exponent group
\(\mathbb Q\alpha+\mathbb Z\subset\mathbb R\). Put
\[
 x=t^\alpha,\qquad
 y=2+\sum_{j\ge1}t^{\alpha(j+1/j!)},\qquad z=2+t .
\]
Rescaling the exponents in the factorial construction of
Proposition~\ref{prop-m149-rankone-values} gives two independent
elements \(x,y\) with value group \(\mathbb Q\alpha\) on
\(K(x,y)\). In any polynomial in \(t\) over that field the
nonzero terms of distinct degrees have distinct values
\(q_j\alpha+j\), \(q_j\in\mathbb Q\). Thus \(t\) is
transcendental over it. The field \(K(x,y,z)\) has value group
\(\Gamma_v=\mathbb Q\alpha\oplus\mathbb Z\) and residue field
\(K\), by taking leading coefficients.

The center on the proper product is \((0,2,2)\), so uniqueness
excludes a center on \(U\). Yet the only boundary value,
\(\alpha\), belongs to \(\Gamma_{v,\mathrm{div}}=\mathbb Q\alpha\).
Thus the image is trivial, whereas \(I_v\simeq T\) by the
integer summand. In this example the order is archimedean.
Every nonzero convex subgroup contains all positive elements,
since multiples of any positive member are cofinal. Hence the
largest divisible \emph{convex} subgroup \(\Delta\) in
Proposition~\ref{prop-m149-inertia-normalizer} is zero. The
coarsening there leaves the valuation unchanged.

One can see the same inertia at the crossing in
Example~\ref{ex-m149-chern-boundary}.
Take \(\alpha>1\) and on the blow-up use the chart
\[
           x=uv,\qquad z=2+v,\qquad y=2+vw .
\]
This choice of the last two coordinates is important
\cite[Chapter~15, \emph{Which valuations reach the local loops?}]{IIIBMarkingA}.
The values of \(u,v,w\) are \(\alpha-1,1,2\alpha-1\).
All three are positive, so the center is the origin of
this chart. The branches through it have equations
\(u=0\) and \(v=0\). A homomorphism
\(\Gamma_v\to T\) kills \(\mathbb Q\alpha\) and takes
\(1\) to an arbitrary \(c\in T\). Evaluation followed by
the map from the fibre of the torus torsor therefore gives
\begin{equation}\label{eq:iiib-antidiagonal}
    T\longrightarrow T^2\longrightarrow T,\qquad
    c\longmapsto(-c,c)\longmapsto 0 .
\end{equation}
Thus the entire image of the Chern boundary is realized by
one rank-one valuation. In contrast, the two positive
integers furnished by a discrete valuation in the calculation
on p.~\pageref{par:iiib-global-residues} have positive sum.
In both models the image in \(\pi_1(U)\) of the valuation
in \eqref{eq:iiib-antidiagonal} is trivial.

\paragraph{A proper base can kill a fibre meridian.}
The types \((0,0)\) and \((0,1)\) excluded in the same margin
have different effects. For \((0,1)\) the affine line itself
loses its cusp. For \((0,0)\) consider the next stage
\(\mathcal O_{\mathbb P^1}(-1)^\times\to\mathbb P^1\)
of type \((0,2)\), compactified by adjoining the zero and
infinity sections of the associated projective line bundle
\cite[B.104]{IIIBAOneCont}. Sending a vector in its line to
the vector identifies the total space with
\(\mathbb A^2\setminus\{0\}\). Its geometric group is trivial
by the purity calculation in Example~\ref{ex-m149-chern-boundary}.
The valuation of the zero section has inertia \(T\) and has
no center on the complement, although its image there is
trivial. Thus the loss occurs in passing from the fibre to the
total space.

\paragraph{When the fibre group survives.}
\phantomsection\label{par:iiib-tower-groups}
The qualification about the types in the margin of
\cite[scan~120]{GrothCote149} suggests first doing the calculation
one curve at a time. On scan~11 Grothendieck mentions Artin and
successive curve fibrations. Compare the extension argument on
scan~75. On scan~79 he strikes out ``elementary'' in favour
of ``relative curve'' and specifies the proper curve and its
finite \'etale boundary. We give the hypotheses explicitly.
Consider a tower
\[
 U=U_d\longrightarrow U_{d-1}\longrightarrow\cdots
 \longrightarrow U_0=\operatorname{Spec}K
\]
in which each map is obtained from a smooth proper curve with
geometrically connected fibres by removing a finite \'etale
relative divisor. We allow this divisor to be empty. This last
convention matters for comparison with
\cite[Definition~21.7, p.~133]{Milne2013}, which requires
nonempty boundary in every fibre. The type \((g,n)\) records the
genus and the number of geometric punctures.

Here are two consequences of the homotopy sequence, following
\cite[B.102 and B.124, pp.~207--209 and 212--214]{IIIBAOneCont}.
Descend the finitely many pairs to a finitely generated field
over \(\mathbb Q\) and embed that field in \(\mathbb C\).
Write \(G_i=\pi_1^{\rm top}(U_i(\mathbb C))\) for this realization,
and let \(F_i\) be a fibre. Put
\[
 D_i'=\operatorname{im}\bigl(\pi_2(U_{i-1}(\mathbb C))
             \xrightarrow{\partial_i}\pi_1(F_i)\bigr),
 \qquad N_i=\pi_1(F_i)/D_i'.
\]
Then the sequence
\begin{equation}\label{eq:iiib-tower-kernel}
 1\longrightarrow N_i\longrightarrow G_i\longrightarrow
 G_{i-1}\longrightarrow1
\end{equation}
remains exact on profinite completion. Moreover, for every
finitely generated abelian \(A\subseteq G_i\) the induced
map \(\widehat A\to\widehat G_i\) is injective. This second
assertion is what lets us compute a local kernel from ordinary
integer relations.

Indeed, the maps are locally trivial differentiable bundles. On
a small ball the deleted points are disjoint sections. Lift the
coordinate vector fields on the base to the proper family,
prescribing the section tangents there and extending by a
partition of unity. Lifting the radial segments gives local
trivializations, since properness ensures existence of the
flows over compact subballs. These are trivializations of pairs,
so restrict to the open curves. This proves
\eqref{eq:iiib-tower-kernel} by the homotopy sequence.

The subgroup \(D_i'\) is central. Pull the bundle back to a
sphere, trivialize over both hemispheres and choose the
trivializations to agree at one point of the equator. The
boundary class is the loop obtained by evaluating the transition
loop \(h_t\) at a base point \(p\) of the fibre, up to orientation.
For any loop \(a\) at \(p\), the square
\((s,t)\mapsto h_t(a(s))\) fills its commutator with this
boundary loop. Thus for hyperbolic fibres \(D_i'=1\).
Indeed, in a nonabelian free group or a closed hyperbolic
surface group a nonidentity element has cyclic centralizer.
The centralizer acts by translations on its axis in the Cayley
tree or the hyperbolic plane, faithfully and discretely.
For types \((0,0),(0,1)\) the fibre group is trivial. For
\((0,2),(1,0)\) it is \(\mathbb Z^e\) with \(e=1,2\)
respectively, so \(N_i=\mathbb Z^e/D_i'\) can have torsion.

\paragraph{Finite covers and completion.}
For Serre's notion of goodness \cite{IIIBSerreGC} and the
extension argument see Grunewald, Jaikin-Zapirain and Zalesskii
\cite[Lemmas~3.1--3.3, pp.~5--6, Proposition~3.6, pp.~8--9,
and Proposition~6.1 and Corollary~6.2, pp.~14--15]{IIIBGJZ}.
We give the details needed for the two injections above.
A group is good if the cohomology of its profinite completion
with every finite module, computed using continuous cochains,
maps isomorphically to its ordinary group cohomology with the
same coefficients.

Each possible \(N_i\) and each of its finite-index subgroups
is good, with finite cohomology in every degree for finite
modules. For the free and positive-genus surface cases use a
finite graph or an aspherical closed surface. The finite cell
complex gives finiteness. To check the comparison it suffices to
kill each positive-degree class on some finite cover. Indeed, the
embedding of a module into the module coinduced from its
restriction to a finite-index subgroup realizes restriction on
cohomology by Shapiro's lemma. The coinduced module is still
finite. Thus the ordinary cohomology functors are effaceable
in positive degrees. The same holds for continuous cohomology,
since a normalized continuous cocycle with finite values factors
through a finite quotient. The comparison is now the unique
isomorphism of universal cohomological functors extending the
identity on invariants.

First trivialize the finite module on a finite cover. A
degree-one class dies on the kernel of its homomorphism to
the module. In degree two on a closed orientable surface the
restriction multiplies the orientation class by the degree of
the cover. A surjection of the surface group onto a cyclic
group of order the exponent of the module gives the required
cover. All other positive degrees vanish. This includes the
torus and hence covers free abelian groups of ranks at most two.
For a finite abelian summand use the direct product with that
summand. The completion is the corresponding direct product,
and the two extension spectral sequences agree from the second
page, since the finite group is its own completion and has
finite cohomology with finite coefficients.

Inductively assume that \(Q=G_{i-1}\) and its finite-index
subgroups are good and residually finite. Write \(G=G_i\)
and \(N=N_i\). For any characteristic finite-index
\(N'\subseteq N\), work in \(G/N'\) with finite kernel
\(P=N/N'\). On a finite-index subgroup \(Q_0\) the outer
action on \(P\) is trivial. The centralizer of \(P\) in the
preimage maps onto \(Q_0\), since a lift acting by an inner
automorphism can be adjusted by a member of \(P\). The kernel
of this central extension is \(Z(P)\). By goodness its class
in \(H^2(Q_0,Z(P))\) comes from a continuous class. Choose a
normalized representative of the latter. It factors through a
finite quotient, so the extension splits after restriction to a
finite-index \(Q_1\subseteq Q_0\).

The image of a splitting has finite index in \(G/N'\) and
meets \(P\) trivially. Its normal core gives a finite quotient
in which \(P\) embeds. A finitely generated group has only
finitely many subgroups of a given index, so the characteristic
subgroups so used are cofinal. Hence \(\widehat N\) embeds
in \(\widehat G\), and the quotient is \(\widehat Q\) by the
description of its finite quotients. This also proves residual
finiteness of \(G\) once it is known for \(N\). Finally the
two Lyndon--Hochschild--Serre spectral sequences agree from
\[
 E_2^{a,b}=H^a(Q,H^b(N,M))
\]
onward, by goodness of \(N,Q\) and finiteness of the inner
cohomology. The comparison is equivariant for conjugation on
the inner cohomology. This proves goodness of \(G\).
The same argument works for each finite-index subgroup by
intersecting with \(N\) and taking the image in \(Q\).

\paragraph{The topology on the commuting loops.}
In a finitely generated abelian group residual finiteness
and the full induced profinite topology on every subgroup
follow by Smith reduction. For the other kernels the assertion
about cyclic subgroups follows from Scott's separability theorem
\cite{IIIBScott78}, with the compactness argument in
\cite[\S1, pp.~217--219]{IIIBScott85}. See also Long
\cite[\S1, pp.~1--3]{IIIBLongScott}. Indeed, separate each
of \(a,\ldots,a^{m-1}\) from \(\langle a^m\rangle\) for an
infinite cyclic subgroup \(\langle a\rangle\). Intersecting
the resulting finite-index subgroups induces \(m\mathbb Z\)
on this copy of \(\mathbb Z\).

Here is a direct proof in the range we need. A free group
of rank \(r\ge2\) is a retract of a closed surface group,
by doubling a sphere with \(r+1\) open discs removed and
folding back. It therefore suffices to work on a closed
orientable hyperbolic surface. Its deck group is residually
finite by the theorem of Mal'cev recalled in
\cite[p.~2]{IIIBLongScott}. For the argument, represent it faithfully
by real matrices using the hyperboloid model. Take the ring generated over \(\mathbb Z\)
by the entries of finitely many generating matrices and their
inverse matrices.
For a group element distinct from the identity, invert one nonzero entry
of the difference of the two matrices in this ring. Reduction at a
maximal ideal separates the matrix from the identity, since a
field of finite type as a \(\mathbb Z\)-algebra is finite.

The centralizer of \(a\ne1\) is generated by a translation
\(b\) on the same axis. It is separable directly, since for
\(g\) outside it one can preserve \([g,a]\ne1\) in a finite
quotient and pull back the centralizer of the image of \(a\).
A compact fundamental segment on the axis for \(b\) meets only
finitely many of its translates. Exclude all the translating
elements outside \(\langle b\rangle\) in this way, keeping
\(\langle b\rangle\) in the resulting finite-index subgroup.
In the corresponding finite cover the axis modulo \(b\)
embeds as a simple closed curve. In fact any identification
on the axis could be moved into the segment on both sides by
powers of \(b\).

If this curve separates, both sides have positive genus. Take a
connected double cover of each side given by a nonzero character
of its first homology modulo two. The boundary maps to zero, so
each cover has two boundary lifts. Glue the two pairs in matching
order over the curve. Each lift is now nonseparating, since
the other still joins the two sides. In either case a transverse
curve meeting the lift once gives a homomorphism to
\(\mathbb Z\) taking \(b\) to \(1\), after choosing orientation
and a path to the base point. If \(a=b^k\), reduce modulo
\(m|k|\). The kernel meets \(\langle a\rangle\) in
\(\langle a^m\rangle\). Its core in the original group suffices
for the full induced topology.

Now let \(A\subseteq G\) be finitely generated abelian, put
\(A_0=A\cap N\) and let \(A_1\) be the image of
\(A\) in \(Q\). Completion is exact on
this sequence of finitely generated abelian groups, by Smith
reduction. By induction on the tower, a class of \(\widehat A\)
killed in \(\widehat G\) has zero image in \(\widehat A_1\).
It thus comes from \(\widehat A_0\), which injects into
\(\widehat N\) by the cases just treated and hence into
\(\widehat G\). This finishes the induction starting at \(G_0=1\).

\paragraph{The converse in the margin.}
\phantomsection\label{par:iiib-center-tower}
Suppose no stage has type \((0,0)\) or \((0,1)\). For
a valuation \(v\) of \(K(U)\) trivial on \(K\), of any
rank, with \(\Gamma_{v,\mathrm{div}}=0\), we have
\begin{equation}\label{eq:iiib-center-tower}
 I_v\longrightarrow\pi_1(U)\ \text{is trivial}
 \quad\Longleftrightarrow\quad v\ \text{has a center on }U.
\end{equation}
This is the extension of the discrete argument in
\cite[D7]{M149Flagged} and
\cite[B.102, pp.~207--209]{IIIBAOneCont}.
In particular the value group can be \(\mathbb Z[1/2]\),
since no nonzero element belongs to every \(3^n\mathbb Z[1/2]\).

Every fibre is now aspherical, so induction by the homotopy
sequence gives \(\pi_2(U_i(\mathbb C))=0\) at each stage.
In particular \(D_i'=1\), including at the multiplicative
and elliptic stages. By \eqref{eq:iiib-tower-kernel} the
completed fibre group injects into the completed total group.
For the passage to geometric \'etale groups use
\cite[Expos\'e~XII, Theorem~5.1 and Corollary~5.2,
pp.~251--254]{SGA1} and
\cite[Remark~3.3(c) and Theorem~3.4, pp.~27--28]{Milne2013}.
Invariance under extension of algebraically closed fields of
characteristic zero also follows by taking \(Y\) to be the
spectrum of the larger field in
\cite[Expos\'e~XIII, Proposition~4.6(a), pp.~310--311]{SGA1},
using resolution in characteristic zero. To include a specified
geometric fibre, descend its point along with the tower over a
finitely generated subfield of the algebraically closed field
of that point. This proves the injection for that fibre as well.

The implication from right to left was proved in
Proposition~\ref{prop-m149-discrete-center}. Conversely, extend
the generic map over the valuation ring \(V\), one stage at
a time. Given the map at level \(i-1\), properness supplies
a unique extension into the proper relative curve at level \(i\).
If the closed point lands on the boundary, let \(z\) be a
parameter of this single branch in the strict local ring \(R\)
there. Choose compatible geometric points, so that \(R\)
maps to \(V^{\rm sh}\). The punctured local scheme of the
geometric fibre and \(\operatorname{Spec}R[1/z]\) both have
group \(T\), and the map between them is the identity in these
coordinates. Indeed both use the same compatible roots of \(z\)
as in Proposition~\ref{prop-m149-local-meridians}. The finite
\'etale boundary makes \(z\) a parameter in the fibre too.
This application of purity is on the noetherian curve family.

Pullback to \(V^{\rm sh}\) gives evaluation at \(v(z)>0\).
It is nonzero by the vanishing criterion on
p.~\pageref{par:iiib-product-values}. Its image in the geometric
fibre group is still nonzero by the cusp calculation there.
By fibre injection it survives in \(\pi_1(U_i)\), contrary to
triviality after projecting from \(\pi_1(U)\). Thus the closed
point avoids the boundary and so does the whole local scheme.
Proceeding to \(i=d\) gives the center over \(V\) itself.

\paragraph{The test for all fibre types.}
\phantomsection\label{par:iiib-meridian-relations}
Drop both restrictions in \eqref{eq:iiib-center-tower}.
Choose a smooth proper compactification \(X\) with simple
normal crossings boundary. Temkin's theorem applies over
\(\operatorname{Spec}K\) with \(Y=Y_0=U\) and empty initial
divisor \cite[Theorem~1.1.15, p.~5, and \S3.5.3, p.~24]{IIIBTemkinSNC}.
Indeed the tower is smooth, separated and of finite type, and
a field is excellent. In this case the first step of the proof,
compactification followed by principalization away from \(U\),
already gives the pair. Regularity gives smoothness over \(K\).

At the center on \(X\), keep the \(r\) labeled geometric
branches through a chosen geometric point. Write
\(\gamma_i=v(z_i)\) for their values. As in
Proposition~\ref{prop-m149-valuation-boundary-image}, strict
henselization leaves the value group unchanged. Take positive
meridians \(m_i\) in a single punctured coordinate polydisc
at a complex realization of the same stratum and transport
them by a common path to \(G_d\). They commute. Use their
ordinary relation lattice and its Smith coordinates
\[
 \Lambda_x=\{a\in\mathbb Z^r:\ \prod_i m_i^{a_i}=1\},
 \qquad
 S\Lambda_x=\bigoplus_{j=1}^s d_j\mathbb Z e_j,
 \qquad S\in\operatorname{GL}_r(\mathbb Z),\quad d_j>0 .
\]
Then with \(\eta=S\gamma\) as a column, the conclusion of
\cite[B.125, pp.~214--217]{IIIBAOneCont} is
\begin{equation}\label{eq:iiib-smith-inertia}
 I_v\longrightarrow\pi_1(U)\ \text{is trivial}
 \quad\Longleftrightarrow\quad
 \begin{cases}
  \eta_j\in d_j\Gamma_v & (1\le j\le s),\\
  \eta_j\in\Gamma_{v,\mathrm{div}} & (s<j\le r).
 \end{cases}
\end{equation}
For an interior center the list is empty. The geometric
local group injects into the global group precisely when
\(\Lambda_x=0\).

To justify the choice of a complex point, pass to algebraically
closed constants. Every finite separable extension of the
constants gives an \'etale base change of \(V\), so inertia
fixes the constants, and the same strict local calculation
applies. Work in a connected part of the geometric stratum with
the branches labeled. For each finite Galois cover of the open
variety, take \(n\) divisible by the ramification indices on
these branches. On a chart adjoining the \(n\)-th roots of
the parameters, normalization in the pulled-back cover is
\'etale by Abhyankar's lemma and purity
\cite[Expos\'e~XIII, Propositions~5.1--5.2 and Corollary~5.3,
pp.~314--316]{SGA1}. Over the reduced stratum of this chart
the finite locally constant cover carries the action of
\(\mu_n^r\). Its action on a fibre gives the local monodromy,
up to the convention of inverse action, by trivializing over
the strictly local root chart and descending on its punctured
part. Transport along the stratum identifies these actions.
On overlaps a change of parameters by units has compatible
roots \'etale locally, so the kernel is unchanged.

This compares a nonclosed geometric point to a closed point
of the same connected labeled stratum. Descend the pair, that
point and the labels to a field of definition as before. The
equivalence on finite covers after extension of algebraically
closed fields applies to each of the two realizations. It
preserves the root actions by base change on the \'etale
charts. Over \(\mathbb C\), a positive loop about the \(i\)-th
coordinate multiplies \(z_i^{1/n}\) by \(\exp(2\pi i/n)\)
and fixes the other roots, as in the local model in
\cite[Expos\'e~XII, proof of Theorem~5.1, p.~253]{SGA1}.
Thus the kernel in \(T^r\) is the kernel of the completion
of \(e_i\mapsto m_i\) in a common Tate orientation. Changing
that orientation multiplies every coordinate by the same unit
and preserves this kernel.

Indeed, the image of the discrete map is the finitely generated
abelian group \(\mathbb Z^r/\Lambda_x\). Its completion injects
into \(\widehat G_d\) by the argument on
p.~\pageref{par:iiib-tower-groups} and following. Hence in the
chosen coordinates the kernel is exactly the closure of
\(\Lambda_x\). The quotient in Smith coordinates is
\[
       \prod_{j=1}^s T/d_jT\ \times\ T^{\,r-s}.
\]
In each factor we evaluate a character at \(\eta_j\).
For \(d>0\), reduction of this evaluation modulo \(d\) pairs
the character with \(\eta_j/d\bmod\Gamma_v\). Every character
of \(\Gamma_v/d\Gamma_v\) with values in \(\mu_d\) occurs,
since \(\Gamma_v/d\Gamma_v\) embeds by division by \(d\) in
\((\Gamma_v\otimes\mathbb Q)/\Gamma_v\) and a character
extends with values in \(\mu_\infty\)
\cite[Tag~01D7]{M149StacksDivisible}. This gives exactly
the first line of \eqref{eq:iiib-smith-inertia}. For each free
coordinate take all \(d\), giving the second line. Inertia
maps into the geometric kernel of the arithmetic group, so
this calculation tests the full image.

\paragraph{Computing the relations.}
For a commuting tuple \(a_1,\ldots,a_r\) in \(G_i\), first
compute a basis matrix \(B\) for the relations of its projection
in \(G_{i-1}\), starting with the identity matrix for the trivial
group \(G_0\). The columns give commuting elements
\(b_j=\prod_k a_k^{B_{kj}}\) in \(N_i\). If they are all
trivial, retain \(B\). For a nontrivial tuple in a free or closed
hyperbolic surface group write \(b_j=b^{u_j}\) in its cyclic
subgroup. The required lattice is \(B\ker(u_1,\ldots,u_t)\),
where \(t\) is the number of columns. For
\(N_i=\mathbb Z^e/D_i'\) choose lifts of the \(b_j\) as
columns of \(C\). The lattice is
\[
                B\{w\in\mathbb Z^t:Cw\in D_i'\}.
\]
These are integer kernel calculations given the discrete bundle
data, including the spherical boundary loops generating \(D_i'\)
and the indicated powers or lifts. A finite list of spherical
generators exists because \(D_i'\subseteq\mathbb Z^e\).
The calculation assumes these data are supplied. It gives no
uniform procedure for recovering them from equations for the
tower.

For instance, on the blow-up of
Proposition~\ref{prop-m149-blowup-kernel} the generator
\((1,-1)\) of the relation lattice leaves the free coordinate
\(\gamma_1+\gamma_2\). For
\(\mathcal O_{\mathbb P^1}(-d)^\times\to\mathbb P^1\),
the transition function has winding number \(-d\) in the
degree convention for the line bundle. The image of the
boundary homomorphism is \(d\mathbb Z\), and the meridian of
the zero section generates \(\mathbb Z/d\mathbb Z\).
At that boundary the test is
\[
  v(z)\in
  \begin{cases}
       |d|\Gamma_v & (d\ne0),\\
       \Gamma_{v,\mathrm{div}} & (d=0).
  \end{cases}
\]
For a discrete valuation normalized by \(v(z)=1\) the image
has order \(|d|\) if \(d\ne0\) and is all of \(T\) if \(d=0\).
The types are always \((0,0),(0,2)\). The same two types
therefore allow trivial, nontrivial finite and infinite images.

For the finite examples in \cite[B.125]{IIIBAOneCont}, reducing
the relation lattice modulo \(n\) gives the congruence
\((Sw)_j\equiv0\bmod\gcd(n,d_j)\) for \(j\le s\)
and zero modulo \(n\) for the remaining coordinates. The
number of relation vectors is
\(\prod_{j\le s} n/\gcd(n,d_j)\). For example, with
\[
 B=\begin{pmatrix}1&2\\-1&0\\0&1\end{pmatrix},\qquad
 (u_1,u_2)=(2,3),
\]
the kernel is generated by \((3,-2)\), giving the lifted
relation \((-1,-3,-2)\). The congruences test the finite
arithmetic. The comparison with all valuations uses the
character extension above.

The terminality assertion below is a direct specialization of
Mochizuki's extension theorem for a polystable target
\cite[Corollary~6.2, author p.~28]{M149MochizukiExtendingLog1999}.
In his terminology, a smooth variety with a simple normal crossings
boundary is a toric pair, and the product completion is polystable
over \(\operatorname{Spec}K\)
\cite[Definition~1.2 and the following paragraph, pp.~6--7;
Definition~4.5, pp.~19--20]{M149MochizukiExtendingLog1999}.
Apply the corollary to the identity map on the common interior.
The human proof proceeds through the stable-curve factors: the
extension theorem for the moduli of pointed stable curves extends
the map to the coarse universal curve, and finite descent recovers
the map to the actual curve
\cite[Theorem~6.1 and Corollary~6.2, pp.~26--28;
Corollary~5.3, p.~22]{M149MochizukiExtendingLog1999}.
The proof below keeps a shorter special argument for a product of
two curves, together with the separate local-meridian assertion.

\begin{proposition}[Terminality of the product boundary model]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-product-terminal}\ignorespaces
Let \(C_1,C_2\) be smooth geometrically connected hyperbolic
curves over \(K\), with smooth proper completions
\(\overline C_1,\overline C_2\), and put
\(U=C_1\times C_2\). Every geometric local meridian map
for the product compactification
\(\overline C_1\times\overline C_2\) is injective.
Every other smooth proper compactification \(Y\) of the same
\(U\), with simple normal crossings boundary, has a unique
morphism to this product restricting to the identity on \(U\).
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~3.1, p.~4]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-product-terminal}\ignorespaces
At a boundary crossing of the product, at most one branch comes
from each factor. The product formula for geometric fundamental
groups sends each meridian into its own curve factor and kills
its other component. The curve cusp inclusions are injective,
so their product is injective.

Each projection gives a rational map
\(Y\dashrightarrow\overline C_i\). Suppose first that
the target has positive genus. After a finite separable
extension of \(K\), choose a rational point of
\(\overline C_i\). The associated Abel--Jacobi morphism is
a closed immersion
\(\iota_i:\overline C_i\hookrightarrow J_i\) into its
Jacobian, by \citet[Proposition~2.3 and proof, pp.~6--7]
{MilneJacobian}. Compose the rational projection with
\(\iota_i\). Since \(Y\) is smooth, the resulting
rational map \(Y\dashrightarrow J_i\) extends to a
morphism on all of \(Y\), by
\citet[Theorem~3.1, p.~4]{ThetaMilne}. Its image
lies in the closed subscheme \(\iota_i(\overline C_i)\):
the pullback of its defining ideal vanishes on the dense open
\(U\), hence vanishes on the reduced scheme \(Y\).
The extension therefore factors through \(\overline C_i\).
Uniqueness follows from separatedness and agreement on \(U\).
After replacing the field extension by a finite Galois extension,
this uniqueness gives Galois invariance, so the morphism descends
to the original field.

For a genus-zero target, make a finite extension splitting the
projective line and three of its boundary points. At a supposed
base point of the rational map, write it as \([a:b]\) with
\(a,b\) coprime nonunits in the two-dimensional regular
local ring. After choosing the boundary values to be
\(0,1,\infty\), the three nonunits \(a,a-b,b\) have
pairwise disjoint irreducible factors. Each of their local
divisors lies in \(Y\setminus U\), since the projection
on \(U\) avoids those three values. There are therefore at
least three distinct boundary branches through the base point.
Simple normal crossings on a smooth surface allows at most
two. This contradiction eliminates the base point. The extension
is unique by separatedness and therefore descends from the
finite field extension.

The two extended projections give the required morphism to
the product. It is proper and birational, and its uniqueness
again follows from agreement on the dense open \(U\).
\end{proof}

\paragraph{The human results and the manuscript questions behind the boundary statements.}
The local group in Proposition~\ref{prop-m149-local-meridians}
is SGA~1, Expos\'e~XIII, Corollary~5.3, with its Kummer
construction in Propositions~5.1--5.2 \cite{SGA1}.
Grothendieck already writes the arithmetic local extension in
cote~149, scan~129, equation~(34), before the two local-image
questions on scans~130--131 \cite[cote~149, scans~129--131]{GrothCote149}. The printed
proposition adds the closed-point qualification, the nonclosed-point
counterexample and the individual-branch assertion for a hyperbolic
tower. The last assertion uses Hoshi, Proposition~2.4(i)--(ii),
pp.~169--172 \cite{M149HoshiPolycurves}. The whole package is
assembled from these results; the manuscript's provisional general
injectivity expectation is not treated as an established theorem.

Proposition~\ref{prop-m149-valuation-boundary-image} combines
Temkin's tame-inertia pairing, Theorem~3.4.4, Corollary~3.4.6,
Theorem~3.5.2 and Corollary~3.5.3, pp.~54--56
\cite{M149TemkinValuedFields}, with the SGA~1 branch characters
and the injectivity of divisible abelian groups, Stacks Tag~01D7
\cite{M149StacksDivisible}. The exact saturation and arithmetic
criteria are the deductions proved here. Grothendieck's second
question on scan~130 and the finite-residue insertions on
scans~124 and~130 supply the historical question
\cite[cote~149, scans~124 and~130]{GrothCote149}. Only finite indices enter the displayed
index product.

The open proof interfaces for
Proposition~\ref{prop-m149-stratum-chern} are
Borne--Emsalem--Stix, Proposition~8 and its proof, p.~4,
and the finite Chern calculation in the proof of Proposition~16,
pp.~7--8 \cite{M149BorneEmsalemStix}. The normalization
method for finite covers of root stacks is already explicit in
Lieblich--Olsson, Appendix~A.6, pp.~20--21, and
Proposition~A.10, pp.~22--23 \cite{M149LieblichOlsson}.
The present henselian-chart argument uses this method together
with the finite-root charts of Talpo--Vistoli and henselian
finite-cover invariance; it does not presume a retraction onto
the stratum \cite{M149TalpoVistoliRoots,M149StacksHenselian}.
The source of record for the formal-neighborhood Chern relation
is older: Grothendieck--Murre, Theorem~7.1.3, p.~98, identifies
the extension class with the image of the divisor's Kummer class
\cite{M149GrothendieckMurre1971}. Its statement and the
public preview context on pp.~69--70, 82--83 and~97--98 were
read; the continuation of the proof and the earlier hypotheses
in the book were not. This historical credit
does not replace the open finite-level proof here. 

The finite root-gerbe method also has a direct antecedent in the
longer 2013 version of Borne--Emsalem--Stix
\cite[Definition~36, pp.~17--18; Appendix~A, Lemma~59,
Theorem~60 and Lemma~61, pp.~24--27]{M149BorneEmsalemStix2013}.
For a finite-band gerbe neutralized by a finite étale cover,
their dimension-shifting argument identifies its fundamental-group
extension with its cohomology class. The Kummer gerbe represents
the corresponding finite Chern class. The finite-cover
neutralization hypothesis is explicit in that theorem; the
multi-branch henselian comparison above remains the stated
assembly from the root charts and finite-cover equivalences.
These locators refer to the 21 January 2013 author version,
not to the shorter 2015 article.

The failure of left injectivity underlying
Example~\ref{ex-m149-chern-boundary} is already exhibited by
Borne--Emsalem--Stix, Remark~9, p.~4, using the punctured
affine-space torsor over projective space
\cite{M149BorneEmsalemStix}. The chapter realizes that
phenomenon in the specified compactification of a hyperbolic
product. Its normal-bundle calculation uses the standard blowup
identity at Stacks Tag~02OS and the affine model at Tag~0FUB
\cite{M149StacksBlowup}. The direct torsor product, K\"unneth,
purity and Riemann--Hurwitz compute the addition map and its
anti-diagonal kernel. This gives the boundary image without an
identification of \(\pi_2^{\mathrm{et}}(\mathbb P^1)\).
Grothendieck had explicitly raised the second-homotopy obstruction
on scan~134 before provisionally admitting the extension on
scan~135 \cite[cote~149, scans~134--135]{GrothCote149}.

The discrete converse in
Proposition~\ref{prop-m149-discrete-center} uses the strictly
henselian discrete-valuation criterion of Hoshi, Lemma~2.8,
pp.~175--176 \cite{M149HoshiPolycurves}. Its application
through the tower is combined with the arbitrary-valuation
forward direction and the two stated failures. The nondiscrete
example uses the previously credited centered valuations and
Temkin's inertia calculation; it is not a new existence theorem
\cite{M149KuhlmannValueGroups,M149ZariskiSamuel1960,M149TemkinValuedFields}. The distinction between an inertia group and its image
on p.~\pageref{par:iiib-nonzero-inertia} enters both the
center question on scan~120 and the use of the image on
scans~128 and~131--132 \cite{GrothCote149}.

Finally, the terminality clause of
Proposition~\ref{prop-m149-product-terminal} is already covered
by Mochizuki's Corollary~6.2, as explained before the proposition
\cite{M149MochizukiExtendingLog1999}. It gives the
product-of-two-curves case of the minimality question in the
margin of scan~130 \cite[cote~149, scan~130]{GrothCote149}.
The shorter positive-genus route given here uses Milne's
Abel--Jacobi embedding, \emph{Jacobian Varieties},
Proposition~2.3, pp.~6--7, and his rational-map extension
theorem, \emph{Abelian Varieties}, Theorem~3.1, p.~4
\cite{MilneJacobian,ThetaMilne}.
The genus-zero route is the three-branch contradiction in a
regular local surface. The full printed environment also
contains the separately proved meridian assertion; this
compound presentation is not labeled new and does not settle
the manuscript's general minimal-model question.

\section{Lifting past finitely many punctures}
\label{sec:m149-central}

On scans~57--58 of cote~149, Grothendieck asks for a lift of a
splitting on a model to the field, or to a smaller open model.
He returns to the field in part~(b) on scan~127
\cite[scans~57--58, 126--127]{GrothCote149}.
Even for a curve, passing to an open model has two distinct effects.
It introduces loops at the new punctures. It also introduces their
translates by paths in the old curve. We first keep one copy of
inertia for each new geometric puncture, identifying these translates.
In this quotient a section with local points or cusps lifts, and
the choices can be made for all the punctures at once.
A finite \'etale cover of the old curve separates translates again.
Example~\ref{ex:m149-trace} shows what can happen to a chosen lift.

Let $V$ be a smooth geometrically connected hyperbolic curve over
a number field $k$, and fix a geometric generic point. For a finite
reduced divisor $D$ write $W=V-D$ and put
\[
 N=\ker(\pi_1(W)\longrightarrow\pi_1(V)),\qquad
 \pi_1(W)^{\mathrm{cc},V}
   =\pi_1(W)/\overline{[N,\pi_1(W_{\bar k})]} .
\]
This is the cuspidally central quotient relative to $V$. Centrality
is geometric. The action of $G_k$ on the new inertia remains.
See \cite[author version, Definition~1.1(i), p.~10,
and Proposition~1.6(iii), pp.~14--16]{M149MochizukiCuspidal}
for the terminology and the geometric quotient in the case of
rational punctures on a proper hyperbolic curve over a finite or
nonarchimedean local field, and
\cite[Proposition~3.5, p.~6]{IIIBBESv2} for the diagonal torsor.
In Theorem~\ref{thm-nil-lift} the curve stays the same and one
passes to the next term of a nilpotent quotient. Here one changes
the curve.

\begin{proposition}[Simultaneous lifts on a fixed curve]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-central}\ignorespaces
Let $s:G_k\to\pi_1(V)$ be a Selmer section in the sense of
Definition~\ref{def-fermat-selmer}. Then $s$ lifts continuously to
\[
         \varprojlim_D\pi_1(V-D)^{\mathrm{cc},V}.
\]
Moreover $s^*c_1(L)=0$ in $H^2(k,\widehat{\mathbb Z}(1))$
for every line bundle $L$ on $V$. Both conclusions hold after
each finite extension of $k$ and on each finite \'etale neighborhood
of the section, taken separately.

With the proper local theorem of
\cite[Theorem~1.1]{fer-OpenAI2026Padic}, the conclusions apply
to every full section of $V$.
\end{proposition}
\sourcecredit{The argument is that of \cite[D.23]{IIIB149Push}.
It uses the construction of Borne, Emsalem and Stix
\cite[Definition~2.1, Propositions~3.1, 3.4--3.5,
4.2 and~4.4, Lemma~4.5]{IIIBBESv2}.
Their longer version treats products in
\cite[Lemmas~28--29 and Proposition~30, pp.~13--14]{M149BorneEmsalemStix2013}.}
\begin{proof}
Suppose $D$ is nonempty. Put $T_D=\operatorname{Res}_{D/k}\mathbb G_m$
and write $\Delta$ for the diagonal on $V\times_k V$. Trivializations
along $D$ give the $T_D$-torsor
\[
 F_D=\operatorname{Res}_{D\times V/V}
       \operatorname{Isom}\bigl(\mathcal O(\Delta)|_{D\times V},
                               \mathcal O_{D\times V}\bigr).
\]
The action multiplies the output of the isomorphism by a scalar
on each branch. On $W$ there is a canonical trivialization, the
one sending the defining section of $\Delta$ to $1$.
For a proper curve, identifying $D$ to a single rational point
gives the Picard description of the quotient $F_D/\mathbb G_m$
\cite[Remark~2.2, p.~3]{IIIBBESv2}. Indeed, descent of an
invertible sheaf requires identifications of its fibers with a
common line, up to simultaneous change of basis of that line.
The kernel torus for this Picard map has geometric rank
$\deg D-1$. We retain the common scalar as well.

The curve is smooth, geometrically connected and an \'etale
$K(\pi,1)$, so in particular it is geometrically unibranch and
its second \'etale homotopy group vanishes. The torus fibration
therefore gives \cite[\S3, pp.~4--6]{IIIBBESv2}
\[
 1\longrightarrow M_D\longrightarrow\pi_1(F_D)
  \longrightarrow\pi_1(V)\longrightarrow1,\qquad
 M_D=T(T_D)=\prod_{d\in |D|}
   \operatorname{Ind}_{G_{k(d)}}^{G_k}\widehat{\mathbb Z}(1).
\]
The action factors through $G_k$, since translations act trivially
on the geometric fundamental group of a torus.

Here is the comparison with the punctured curve, including the
affine case. The map $W\to F_D$ induces a map from the cuspidally
central quotient. Geometrically $N$ is normally generated by
the inertia groups over $D$, since a finite cover unramified
there extends \'etale across $D$ by normalization. Thus a product
of copies of $\widehat{\mathbb Z}(1)$, one per geometric puncture,
surjects onto the kernel of this quotient over $\pi_1(V)$.
Near one such puncture, with parameter $u$, multiplication by
$u$ identifies $\mathcal O(d)$ with the trivial line.
The canonical trivialization on the punctured neighborhood
has coordinate $u^{-1}$ in this frame, and the other coordinates
are units across the puncture. Hence the composite from the
product of inertia groups to $M_D$ is $-1$ on each corresponding
factor and zero off the diagonal. It is an isomorphism. The
quotient by the kernel on both sides is $\pi_1(V)$, proving
\[
             \pi_1(W)^{\mathrm{cc},V}\simeq\pi_1(F_D).
\]

By the extension-class comparison
\cite[Proposition~4.4 and Lemma~4.5, pp.~8--9]{IIIBBESv2},
the obstruction is $s^*c_1(F_D)\in H^2(k,M_D)$.
The comparison identifies the two transgressions of the
identity of the fiber module, one in group cohomology and one
in \'etale cohomology. Both give the negative of the respective
class. The argument requires the vanishing of the second homotopy
group used above.

The obstruction vanishes locally. For a point $x_v\in V(k_v)$,
even one on $D$, the fiber of $F_D$ has a $k_v$-point by
Hilbert~90 over each field factor of $D_{k_v}$. A section at
an old cusp already lifts through $W$. Indeed the punctured
local trait of that cusp lies in $W$ on its generic point,
and the map $W\to F_D$ lifts its decomposition map. This
retains the given cocycle in inertia, even when it comes
from no ordinary tangent vector. These arguments also apply
at the real places. At a complex place the group is trivial.

For clarity, take continuous cohomology along the moduli $r!$.
By Shapiro and Kummer, the maps on $H^1$ for $n\mid m$ are
products over $E=k(d)$ of the surjections
\[
               E^\times/E^{\times m}\longrightarrow
               E^\times/E^{\times n}.
\]
Thus the derived limit in degree two vanishes
\cite[(3.1), p.~216]{sel-Jannsen}, and
\[
 H^2(k,M_D)\simeq
   \prod_{d\in |D|}\varprojlim_n\operatorname{Br}(k(d))[n].
\]
The transition from $m$ to $n$ on the Brauer groups is
multiplication by $m/n$. Over $k_v$ the factors correspond
to every place of $k(d)$ above $v$. Brauer--Hasse--Noether
\cite[Chapter~VIII, Theorem~4.2, p.~241]{sel-MilneCFT}
kills each finite component of the obstruction. This proves
existence for $D$.

For disjoint $D_1,D_2$ the torsor for their union is the fiber
product over $V$. The map on fundamental groups to the fiber
product over $\pi_1(V)$ is the identity on the common quotient
and identifies the kernels with $M_{D_1}\times M_{D_2}$.
Choose one actual lift of $s$ for each closed point. Their
products are compatible under forgetting points, and the
limit is continuous coordinate by coordinate.

For one closed point $d$ the norm of the isomorphism torsor
is the torsor of nonzero vectors of $\mathcal O_V(-d)$.
This follows by tensoring the duals of the lines belonging
to its geometric points. The resulting Chern class is
$-c_1(\mathcal O_V(d))$. Every line bundle is represented by
a divisor, so additivity proves the assertion.

Finite extensions preserve the local conditions. On a
finite \'etale neighborhood a section over a local point
selects a fixed sheet in its fiber, hence a rational point
above it. At a cusp the fixed sheet selects a prolongation
of the cusp in the normalization of the completion. Its
stabilizer is the intersection with the old decomposition
group, so the lifted section lies in the new decomposition
group. Equivalently, one can take the inverse system of
prolongations in the same universal cover for both curves.
The new curve is again hyperbolic. This proves the asserted
uniformity. For the last statement, apply
Proposition~\ref{prop-fermat-local-affine}, which uses the
proper local theorem at finite places and the real section
theorem \cite[Corollary~3.13, pp.~142--143,
author version p.~26]{IIIBMochizuki2003}.
\end{proof}

\paragraph{Comparison with the lifting theorem over the rationals.}
For a smooth projective curve of positive genus over $\mathbb Q$,
Borne, Emsalem and Stix prove lifting for every section when
$D$ is a union of torsion sub-packets
\cite[Theorem~5.10 and Corollary~5.11, pp.~12--13]{IIIBBESv2}.
Within each sub-packet the differences of \emph{geometric}
points must be torsion in the Jacobian. Every rational point
can be taken on its own. For one sub-packet a multiple of
$F_D/\mathbb G_m$ is trivial, by their Proposition~2.5.
That multiple of $F_D$ thus comes from a line bundle, whose
class pulls back to zero by their Corollary~5.2 and
Proposition~5.9. The obstruction group is torsion-free, being
a product of Tate modules. This proof includes genus one
and uses no local section conjecture.
Proposition~\ref{prop:m149-central} allows arbitrary closed
points over number fields on a hyperbolic curve. It uses
the local description of the given section directly over
each completion.

\subsection{Changing the curve}
\label{subsec:m149-trace}
For a fixed $s$ the lifts past $D$, up to conjugation by
$M_D$, form a torsor under $H^1(k,M_D)$ once one lift exists.
Indeed the ratio of two lifts is a cocycle, and conjugation
changes it by a coboundary. Let $V'\to V$ be a finite \'etale
neighborhood, with a specified lift $s'$ of $s$, and set
$D'=D\times_V V'$. Each geometric meridian over $d$ maps
to the meridian at $d$ with multiplicity one. On kernels the
map is therefore addition along each fiber. On differences of
lifts, Shapiro identifies it with corestriction, and the Kummer
sequence changes corestriction into the norm. For a single
$d$ the resulting map is
\[
  \prod_{d'\mid d}\widehat{k(d')^\times}
     \longrightarrow\widehat{k(d)^\times},\qquad
  (b_{d'})\longmapsto\prod_{d'\mid d}N_{k(d')/k(d)}(b_{d'}).
\]
Here the completion is by powers. In passing to continuous
$H^1$ the degree-zero groups of roots of unity are finite, so
their first derived limit vanishes. The norm formula also
follows by taking an $n$th root on each geometric sheet and
multiplying the roots before taking the Kummer cocycle.

\begin{example}[A lift that cannot be continued to a double cover]
\leavevmode\clubpenalty=10000\relax\label{ex:m149-trace}\ignorespaces
Take the finite \'etale cover
\[
 \mathbb P^1_{\mathbb Q}-\{0,1,-1,\infty\}
 \longrightarrow\mathbb P^1_{\mathbb Q}-\{0,1,\infty\},
 \qquad t=z^2.
\]
Use the point sections at $2$ above $4$. Delete $t=-1$ and
its inverse image $\operatorname{Spec}\mathbb Q(i)$. Both
points survive, giving compatible origins for the two sets of
lifts. Change the lower lift by $\kappa(3)$. It no longer
comes from any central lift of the specified upper section.
Indeed for $L=\mathbb Q(i)$ the map on differences is
$N_{L/\mathbb Q}$. Every nonzero norm $a^2+b^2$ has even
valuation at $3$. After removing a common power of $3$
from $a,b\in\mathbb Q$, at least one is a $3$-adic unit,
and the only zero of $x^2+y^2$ in $\mathbb F_3^2$ is $(0,0)$.
Thus even modulo squares a norm cannot represent $3$.
\end{example}
\sourcecredit{The cover, the choice of points and the norm
obstruction are from \cite[D.24]{IIIB149Push}.}

\paragraph{Descent of a chosen lift.}
Write $M_2=\widehat{\mathbb Z}(1)$,
$M_1=\operatorname{Ind}_{G_L}^{G_{\mathbb Q}}M_2|_{G_L}$
and $M=\ker(M_1\xrightarrow{\mathrm{tr}} M_2)$.
Over $L$ one may put the entire difference in one of the
two coordinates. The map on $H^1$ is then surjective.
Neither module has $G_L$-invariants, since a number field
has only finitely many roots of unity. Inflation--restriction
identifies the invariant part of $H^1(L,M_j)$ with
$H^1(\mathbb Q,M_j)$ for $j=1,2$. By the example, surjectivity
is lost on taking invariants. Equivalently, the connecting
image of $\kappa(3)$ is a nonzero element of
\[
        \ker\bigl(H^2(\mathbb Q,M)\longrightarrow
                         H^2(\mathbb Q,M_1)\bigr).
\]

This distinction matters in the argument of Sa\"idi's
2010 preprint \cite[proof of Theorem~2.6(ii),
pp.~35--38]{IIIBSaidi10}. The coordinate choice on p.~37
works for split fibers. On pp.~37--38 the passage to invariants
and the alternative argument directly on $H^1$ require a
surjectivity that the trace alone does not give. Also, to use
the fiber product on p.~38 one must know that the intermediate
covers separate the sheets. For a cyclic group of order four
there is just one proper nontrivial intermediate cover. Repeating
that double cover gives only double covers as connected components.
These observations concern steps in the argument. Sa\"idi's
question there concerns compatible choices for a proper curve.
Our example is affine and already has compatible choices.
The published article \cite[abstract]{IIIBSaidi12} states a
condition on the base field satisfied, for instance, when its
absolute Galois group is finitely generated. We use only the
abstract of that article here.

\paragraph{When compactness applies.}
In the later passage between solvable quotients
\cite[Definition~2.3.3 and Lemma~2.3.4, pp.~14--15]{IIIBSaidi19},
Sa\"idi assumes $i\geq1$ and $(H_\Sigma)$, finiteness of
$H^1(k,A)$ for every finite $G_k$-module $A$ of order supported
on $\Sigma$. For a finite abelian kernel this makes the set
of splittings finite, since each conjugacy class is finite too.
Nonempty finite sets of splittings over a directed system
then have a nonempty inverse limit. Every finite list of
compatibilities is satisfied by projection from a common
refinement.

For $k$ a number field and $\ell\in\Sigma$, the group
$H^1(k,\mu_\ell)=k^\times/k^{\times\ell}$ is infinite.
Successively choose a new prime outside the supports of
the earlier elements, and an element of valuation one there.
The resulting classes are linearly independent modulo $\ell$.
This infinite discrete quotient also rules out compactness
of $\widehat{k^\times}$ in the power topology.
With ramification confined to a fixed finite set $S$, the
corresponding finiteness does hold. Enlarge $S$ to contain
the infinite places and the primes dividing $|A|$ or ramifying
in the action. After trivializing $A$ by a fixed finite
extension, cocycles give extensions of bounded degree unramified
outside the places over $S$. Hermite's finiteness theorem and
inflation--restriction give finiteness
\cite[I, proof of Lemma~4.9, p.~56]{fer-MilneADT2006}.
One would still need nonempty sets with the required local
values and a fixed ramification bound at each lower quotient,
preserved on projection from higher ones.

\paragraph{Over the ring of integers.}
\label{par:m149-integral}
An integral replacement for the field argument has an additional
term \cite[discussion of D.23--D.24]{IIIB149Push}.
For $R=\mathcal O_{E,S}$ with $n$ invertible in $R$,
the Kummer sequence \cite[Tag~03PK]{M149StacksKummer} gives
\[
 0\longrightarrow\operatorname{Pic}(R)/n
  \longrightarrow H^2_{\mathrm{\acute et}}(R,\mu_n)
  \longrightarrow H^2_{\mathrm{\acute et}}(R,\mathbb G_m)[n]
  \longrightarrow0 .
\]
The entire left term disappears over $E$ and over each local
discrete valuation ring. It can survive globally.

For $E=\mathbb Q(\sqrt{-35})$ take $R=\mathcal O_E[1/2]$
and $n=2$. With $\omega=(1+\sqrt{-35})/2$ we have
$\mathcal O_E=\mathbb Z[\omega]$ and $\omega^2-\omega+9=0$.
Reduction modulo $2$ is irreducible. Modulo $3$ the roots
are $0,1$, giving $\mathfrak p=(3,\omega)$ and
$\mathfrak q=(3,\omega-1)$. Since $\omega$ has norm nine
and is a unit at $\mathfrak q$, we have
$(\omega)=\mathfrak p^2$. No element has norm three, since
\[
        N(a+b\omega)=(a+b/2)^2+35b^2/4,\qquad a,b\in\mathbb Z.
\]
Minkowski's bound is $2\sqrt{35}/\pi<4$
\cite[Theorem~4.3, p.~70, proof on p.~81]{sel-MilneANT}.
There is no ideal of norm two, and the two ideals of norm
three represent the same nontrivial class. Inverting $2$
kills only the class of the principal prime $(2)$.
Thus $\operatorname{Pic}(R)$ has order two, and the class of
$\mathfrak p$ gives a nonzero element of $H^2_{\mathrm{\acute et}}(R,\mu_2)$
invisible to both tests. This exhibits a limitation of the
tests. No section has been shown to produce that particular
obstruction.

\subsection{Which local lift is prescribed by a point?}
\label{subsec:m149-prescribed}
On $V=\mathbb P^1_{\mathbb Q}-\{0,1,\infty\}$ take
$a\in V(\mathbb Q)$ and $W=V-\{a\}$. Multiplication by $t-a$
trivializes $\mathcal O_V(a)$, so $F_a\simeq V\times\mathbb G_m$.
In these coordinates the map from $W$ and a general lift to
$\pi_1(F_a)$ have the respective forms
\[
 t\longmapsto (t,(t-a)^{-1}),\qquad
                   (s,B),\quad B\in\widehat{\mathbb Q^\times},
\]
where the second expression is taken up to conjugation by the
new inertia. To agree with the ordinary point $x_v\ne a$ over
a finite place, the lift must have
$B_v=\kappa_v((x_v-a)^{-1})$. The torus fiber also has the point
$(x_v,1)$, regardless of $x_v$. In fact, for any of the tori
$T_D$ and any finite modulus $n$, Hilbert~90 gives
\[
             T_D(k_v)/nT_D(k_v)\simeq H^1(k_v,T_D[n]).
\]
Representability by \emph{some} torus point at each modulus
thus imposes no condition. The local point of $W$ prescribes
a particular value. At $x_v=a$ it would take a choice in the
new cusp packet to replace that value. At an old cusp one uses
the leading term and the given inertia parameter. At a real place
the old component can split upon removal of $a$.

Invert the torus coordinate to compare with the translated
values of Chapter~\ref{ch:higher-common-characters}. Suppose
the local centers of a Selmer section are ordinary $x_p\in V(\mathbb Q_p)$
at all finite primes, and there is a completed class $A$ with
$A_p=\kappa_p(x_p-a)$ whenever $x_p\ne a$. Suppose further that
$A_p$ is ordinary everywhere at finite primes, including the
exceptions $x_p=a$, and a unit outside a finite set. Then
$A=q\in\mathbb Q^\times$ by Proposition~\ref{prop-tangents-unitdefect}
or \cite[Proposition~2, p.~4]{StixBirational2015}.
The local Kummer maps on $\mathbb Q_p^\times$ are injective,
as follows from the valuation and the profinite unit group.
Thus $x_p\in\{a,a+q\}$ for every $p$. By
Lemma~\ref{lem-legendre-finite-support} the section comes from a
rational point, since its centers are confined to the intersection
of this finite set with $V$. This is the finite-support argument
of \cite[Theorem~4 and Corollaries~5--6, pp.~5--6]{StixBirational2015}
applied to the translated value
\cite[discussion of D.23--D.24]{IIIB149Push}.

Fixing $n$ and representing $A\bmod n$ by a
rational number gives only $n\mid v_p(x_p-a)$ outside a finite
set depending on $n$, at primes where $x_p\ne a$. At almost
all primes the coordinate $t-a$ is a local equation at $a$,
so in particular all positive contact orders there are divisible
by $n$. Compare the contact condition in \cite[Definition~8, p.~7]{StixBirational2015}. Example~\ref{ex-tangents-density} explains why this does
not imply eventual vanishing. Proposition~\ref{prop-puncture-mixed-refinement}
exhibits old completed coordinates for which a prescribed new
coordinate fails already modulo two. It makes no claim that
the old data come from a full section.

One might try to use square classes $c_a$ representing
$A_a\bmod 2$ for several such punctures. At ordinary local
points avoiding the markings, the equations
$y_a^2=(t-a)/c_a$ would then have local solutions. But the
cover ramifies at the $a$ inside $V$. It is outside the
system of finite \'etale neighborhoods of the original section.
To apply a point theorem on its completion one still has to
obtain a section there. The torus coordinates alone have
not supplied one.

\subsection{Which local lifts come from one global lift?}
\label{subsec:m149-match}

The choice between $1$ and $(x_v-a)^{-1}$ in the torus fiber
appears separately at every place. Two conditions govern simultaneous
realization. One concerns ramification at each finite level, the
other the sum of local invariants. We give the number field argument
of \cite[D.27]{IIIB149Push}. Over $\mathbb Q$,
Proposition~\ref{prop-puncture-completion-image} gives in addition
a product formula for the only possible ordinary entries.

\begin{proposition}[Prescribed local classes]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-match}\ignorespaces
For a number field $k$, prescribe $b_v\in\widehat{k_v^\times}$
at every place, including a sign at each real place. Write
$b_{v,n}$ for the Kummer class modulo $n$th powers.
There is an $A\in\widehat{k^\times}$ inducing these data if
and only if for every $n\ge 1$ both conditions hold.
\begin{enumerate}
\item At almost every finite $v$, the class $b_{v,n}$ is
unramified.
\item For every $\chi\in H^1(k,\mathbb Z/n)$,
\[
 \sum_v\operatorname{inv}_v(b_{v,n}\smile\chi_v)=0 .
\]
\end{enumerate}
The solution is unique. The same test applies over each factor
field of a quasi-trivial torus.
\end{proposition}
\begin{proof}
The first condition puts the tuple in the restricted product
$P^1(k,\mu_n)$ of the local $H^1$ groups. At $v\nmid n$ finite,
it means that the valuation vanishes modulo $n$. Indeed the
$n$th roots of units lie in the maximal unramified extension by
Hensel's lemma, and the valuation group there is still $\mathbb Z$.
At real places use Tate cohomology and at complex places the
group is zero. For any one $\chi$, outside a finite set the
cup product comes from degree two over a finite residue field
and vanishes.

Take $S$ to be all places and use $\mu_n^D=\mathbb Z/n$ in
Poitou--Tate duality
\cite[I, Lemmas~4.8--4.9 and Theorem~4.10(a)--(b), pp.~55--57]{sel-Milne}.
The sequence
\[
 H^1(k,\mu_n)\longrightarrow P^1(k,\mu_n)
 \longrightarrow H^1(k,\mathbb Z/n)^\vee
\]
is exact, with the displayed invariant sum as pairing.
In particular the kernel is the actual image. By Lemma~4.9
the inverse image of a compact set under localization is finite.
After trivializing the finite module over a finite extension,
a compact local condition bounds the ramification set of the
homomorphisms to this module. The degree is bounded by the
order of the module, so Hermite's theorem leaves only finitely
many extensions. The kernel of restriction to the trivializing
field is finite by inflation--restriction.

Consequently, if both tests hold, the set $B_n$ of global
preimages is finite and nonempty. For $n\mid m$ the power
quotient map carries $B_m$ into $B_n$. In $\prod_n B_n$ the
compatibility conditions are closed. Any finite list of them
is realized by reducing an element at a common multiple.
Compactness gives the required $A$, without surjectivity of
the transition maps. The quotient of two solutions is trivial
by Proposition~\ref{prop-legendre-completed-power-detection}.
Shapiro's lemma gives the assertion for products of restrictions
of scalars of $\mathbb G_m$.
\end{proof}

After a global lift in Proposition~\ref{prop:m149-central}
has been chosen, fix local lifts of the same section and the
paths identifying their projections. Their differences from
the global lift are classes in $H^1(k_v,M_D)$. By Shapiro
and Kummer these are tuples of completed multiplicative
classes over the local factor fields. In degree one the
derived limit of the finite groups of roots of unity is zero
\cite[(3.1), p.~216]{sel-Jannsen}. Thus
Proposition~\ref{prop:m149-match} decides when a single global
difference class realizes them. Uniqueness respects multiplication,
restriction and any norm identities already satisfied locally,
using the product of the norms over $w\mid v$. This is how
prescribing the local values changes the question in
Example~\ref{ex:m149-trace}.

\paragraph{The new Brauer classes.}
Return to $V=\mathbb P^1_k-\{0,1,\infty\}$, $a\in V(k)$ and
$W=V-\{a\}$. Invert the frame coordinate as above. Write $r_a$
for the Serre residue at $a$. There is a split exact sequence
\[
 0\longrightarrow\operatorname{Br}(V)[n]
 \longrightarrow\operatorname{Br}(W)[n]
 \xrightarrow{r_a}H^1(k,\mathbb Z/n)\longrightarrow0.
\]
The splitting sends $\chi$ to the image $\beta_{a,\chi}$ of
$\kappa_n(t-a)\smile\chi$ in the Brauer group. Indeed $t-a$ is a
uniformizer at $a$, so $r_a(\beta_{a,\chi})=\chi$. With the
two factors reversed the result is $-\chi$. The Witt residue
is $-r_a$ \cite[(1.19)--(1.21), p.~32, and Theorem~1.4.14,
pp.~37--39]{IIIBCTSBG}. Purity for regular curves, applied on
$V$ and $W$, identifies the kernel. Both groups inject into
the Brauer group of the function field and the only additional
vanishing required on $V$ is at $a$
\cite[Theorem~3.6.1(ii), pp.~84--86]{IIIBCTSBG}.
The corresponding references in the authors' draft are
\cite[(1.17), Theorem~1.4.10 and Proposition~3.6.1]{sel-CTSkoro2019}.

The ordinary entries at $x_v\ne a$ give the evaluations of
$\beta_{a,\chi}$ at $x_v$. For $\chi\ne0$ this class cannot
extend to $V$, even after adding a constant. Reciprocity
for classes on $V$ therefore gives no direct evaluation of
this new sum. Even integrality at almost all places would
leave this test to prove. Over $\mathbb Q$ take $a=2$,
$x_3=4$ and $x_v=3$ elsewhere. The translated values are
$2$ at three and $1$ elsewhere. Pair with the character of
$\mathbb Q(\sqrt3)$. The invariant at three is $1/2$, since
$2$ is a nonsquare unit modulo three
\cite[example after Corollary~3.6.3, p.~86]{IIIBCTSBG}.
All other terms vanish. These local points illustrate a
failure of reciprocity for the new coordinate alone. For an
example with both old coordinates globally matched, see
Theorem~\ref{thm-puncture-reciprocity-obstruction}.
Neither construction supplies a section.

\subsection{Removing a residue on a neighborhood}
\label{subsec:m149-neighborhood}

One way to prove a single reciprocity test is to make the new
residue vanish after pullback to a finite \'etale cover of the
old curve. The section must lift to the same cover. The criterion
of \cite[D.28]{IIIB149Push} makes this last requirement explicit.

\begin{proposition}[A character on a fiber]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-kill-residue}\ignorespaces
Let $V/k$ be a smooth geometrically connected hyperbolic curve
over a number field, $a\in V(k)$, and
$\chi:G_k\to\mathbb Z/n$ a continuous character. Choose
representatives $s,s_a:G_k\to\pi_1(V)$ of a section and the
point section. There is a finite \'etale neighborhood of $s$
on which $\chi$ restricts to zero over the residue field of
\emph{each} point above $a$ if and only if, for every
$\sigma\in G_k$ with $\chi(\sigma)\ne0$, the elements
$s(\sigma)$ and $s_a(\sigma)$ are not conjugate under
$\pi_1(V_{\bar k})$.
\end{proposition}
\begin{proof}
Write $E=\pi_1(V)$, $\Pi=\pi_1(V_{\bar k})$, $S=s(G_k)$ and
$D_a=s_a(G_k)$. A neighborhood corresponds to an open $H\supset S$.
Since $E=\Pi H$, each coset in $E/H$ has a representative in
$\Pi$. The fiber over $a$ is this set with the action of $D_a$.
Its stabilizers $D_a\cap\gamma H\gamma^{-1}$ for $\gamma\in\Pi$
correspond to the residue fields
\cite[Expos\'e~V, Corollary~5.4 and \S7, pp.~106, 115--116]{SGA1}.
Thus $H$ must be disjoint from the compact set
\[
 C=\{\gamma s_a(\sigma)\gamma^{-1}:
               \gamma\in\Pi,\ \chi(\sigma)\ne0\}.
\]
Indeed the condition on $\sigma$ is clopen. Projection to $G_k$
shows that $S\cap C=\varnothing$ is precisely the elementwise
condition in the statement. If it holds, some open normal
subgroup $N$ of $E$ has $SN\cap C=\varnothing$. Otherwise
the closed subsets $SN\cap C$ of $C$ have the finite-intersection
property, while $\bigcap_N SN=S$ since $S$ is closed.
Take $H=SN$.
\end{proof}

For the three-punctured line let $s$ be Selmer and let $Y\to V$
be such a neighborhood. On $Y$ the residue above $a$ at each
$y$ is $\chi|_{G_{k(y)}}$, since the ramification index is one
\cite[Proposition~1.4.7, p.~33]{IIIBCTSBG}. Thus the pullback of
$\beta_{a,\chi}$ extends uniquely to $\operatorname{Br}(Y)[n]$.
Lift the extension to $H^2(Y,\mu_n)$ by the Kummer sequence.
The curve $Y$ is an \'etale $K(\pi,1)$
\cite[\S3.1, p.~4]{IIIBBESv2}, so we may pull the lift back
along the section of $Y$. The ambiguity from
$\operatorname{Pic}(Y)/n$ disappears by
Proposition~\ref{prop:m149-central}, reducing its Chern class
assertion modulo $n$.

The resulting element of $\operatorname{Br}(k)[n]$ has the
desired local evaluations. At an ordinary point of $W$ the
lift selects a point of $Y$ above it. At an old cusp use the
same leading term and tangent as downstairs, by functoriality
on the punctured trait. At $x_v=a$ the lifted point gives an
embedding of some $k(y)$ into $k_v$. Thus $\chi_v=0$ and the
extended class itself is zero on $Y_{k_v}$ by generic
injectivity. Every new tangent then gives zero pairing.
At a real place choose a representative of the given component
and use its lift. If the component contains $a$, the argument
at $a$ again gives $\chi_v=0$, so either choice of side gives
the same pairing. Global reciprocity proves the sum is finite
and zero \cite[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}.
The finite set may depend on $\chi$.

The point-section injectivity of
Corollary~\ref{cor-m149-curve-point-injectivity} compares
homomorphisms on the whole group. The distinction matters
already for $s=s_3$, $a=2$ and the character of $\mathbb Q(i)$.
Every neighborhood carrying $s_3$ has a rational point above
$3$. On real loci the map is proper and locally a homeomorphism,
so the path from $3$ to $2$ in $(1,\infty)$ lifts from that
point. The endpoint gives a real embedding of a residue field
above $2$. This field cannot contain $i$. Equivalently, the
real path identifies the images of one complex conjugation
up to geometric conjugacy, and $\chi$ is nonzero on it.
The neighborhood in the proposition cannot exist, although
$3-2=1$ makes the test itself trivial. The example uses a real
place and a character nontrivial on its complex conjugation.
Passing to a totally imaginary field, or taking characters
trivial on every complex conjugation, removes this example.
It leaves the elementwise criterion to be proved or disproved
in those cases.

The local uniqueness theorem in
Proposition~\ref{cl-prop:local-fixed} also compares sections
on a subgroup. Its proof identifies the underlying points
if a single conjugation identifies the two restrictions on
a local subgroup with the requisite tame inertia image.
In the test of Proposition~\ref{prop:m149-kill-residue} one
element suffices to obstruct a neighborhood. Complex conjugation
has order two, so the subgroup it generates cannot map onto
$\mathbb Z_\ell$ for any prime $\ell$. Thus the local theorem
leaves this obstruction intact
\cite[discussion after D.28]{IIIB149Push}.

\subsection{When every character sum vanishes}
\label{subsec:m149-reciprocity}
In the proof above each character has its own finite set of
places. Can one dispense with the first condition of
Proposition~\ref{prop:m149-match} if all the sums vanish,
even over every finite extension? The following construction
of \cite[D.29]{IIIB149Push} shows why that inference fails.

\begin{example}[A tuple ramified at infinitely many primes]
\leavevmode\clubpenalty=10000\relax\label{ex:m149-reciprocity}\ignorespaces
We construct ordinary local points $x_v=2+A_v$ on
$\mathbb P^1-\{0,1,2,\infty\}$ over $\mathbb Q$. Over a number
field $L$ write $A_{L,w}$ for the image of $A_v$ at $w\mid v$.
For every $n>1$ the tuple of classes modulo $n$th powers is
ramified at infinitely many places of $L$. Yet for each
$\chi\in H^1(L,\mathbb Z/n)$ the sum
\[
  \sum_w\operatorname{inv}_w
        \bigl(\kappa_n(A_{L,w})\smile\chi_w\bigr)
\]
has finite support and vanishes.
\end{example}
\begin{proof}
List the rational primes $p_j$ in increasing order and enumerate
the finite Galois extensions $E_j$ of $\mathbb Q$ in a fixed
algebraic closure. Repetitions are allowed. Start with
$P_0=M_0=q_0=1$, and put
\[
 \begin{aligned}
 R_j&=1+\max_{c=1,2}v_{p_j}(P_{j-1}+c),\\
 M_j&=\operatorname{lcm}\bigl(M_{j-1},(j!)^j,p_j^{R_j}\bigr).
 \end{aligned}
\]
Choose the smallest prime $q_j>\max(2^j,q_{j-1},p_j)$
splitting completely in $E_1\cdots E_j\,\mathbb Q(\mu_{M_j})$
and set $P_j=P_{j-1}q_j$. Such primes exist by Chebotarev
\cite[V, Theorem~3.23, p.~164]{sel-MilneCFT}. Thus
$q_j\equiv1\bmod M_j$, and for each fixed finite Galois
extension all sufficiently late $q_j$ split completely in it.

For every $p$ and $r\ge1$ all sufficiently late factors lie
in $1+p^r\mathbb Z_p$, by the factorial in $M_j$. The partial
products converge in $\mathbb Q_p^\times$ to $A_p$, of valuation
one at each $q_j$ and zero elsewhere. Set $A_\infty=1$ separately.
For $p=p_j$ the nested moduli give
$A_p/P_{j-1}\in1+p^{R_j}\mathbb Z_p$. Hence
\[
 v_p(A_p+c)=v_p(P_{j-1}+c)<R_j\qquad(c=1,2).
\]
This excludes $A_p=-1,-2$ and proves that all the points lie
on the indicated open curve.

Every sufficiently late $q_j$ splits completely in $L$, by
considering its Galois closure. At every place above such a
$q_j$ prime to $n$ the valuation is one, proving the failure
of the restricted-product condition. These rational primes
have Dirichlet density zero since $\sum_j1/q_j<\infty$.
At them $x_{q_j}$ and $1-x_{q_j}$ reduce to $2$ and $-1$,
respectively. Both are units there.

Now fix $\chi$. All sufficiently late $q_j$ split completely
in the normal closure over $\mathbb Q$ of the extension of $L$
cut out by $\chi$. Above these primes $\chi_w=0$. Let $T$
contain the places above the earlier $q_j$, the archimedean
places, those above $n$ and the ramification of $\chi$.
At any remaining place either $\chi_w=0$ or $A_{L,w}$ is a
unit and $\chi_w$ unramified. The local pairing vanishes
in both cases. This follows also from the valuation formula
for unramified reciprocity
\cite[III, Proposition~3.6 and Lemma~3.7, pp.~109--110]{sel-MilneCFT}.
The same $T$ works for \emph{every} $P_m$.

At a finite $w\in T$ the subgroup of $n$th powers is open.
Indeed $v_w(u-1)>2v_w(n)$ suffices by Hensel's lemma.
Choose one $m$ large enough that $P_m$ and $A_{L,w}$ give
the same Kummer class throughout this finite set. The positive
$P_m$ already has the class of $1$ at every real place.
Our sum therefore equals the sum of invariants of the single
global class $\kappa_n(P_m)\smile\chi$, hence vanishes
\cite[VIII, Theorem~4.2, p.~241]{sel-MilneCFT}.
\end{proof}

For $L/K$ the same choices give
$\prod_{w\mid v}N_{L_w/K_v}A_{L,w}=A_{K,v}^{[L:K]}$
by the local degree formula. Thus even the norm of the
restriction behaves as required. The construction imposes
neither global Kummer classes for $t,1-t$ nor the existence
of a section. In Theorem~\ref{thm-puncture-reciprocity-obstruction}
the new tuple belongs to the restricted product and a single
character detects it. Here the order of the quantifiers is
the obstruction.

For a numerical example begin the list of fields with
$\mathbb Q,\mathbb Q(i),\mathbb Q(\mu_{24}),\mathbb Q(\mu_{24})$
and $\mathbb Q(\mu_{120})$. Each composite through step $j$
is contained in $\mathbb Q(\mu_{M_j})$, so one tests successive
numbers $1+hM_j$ above the bound. The first five steps give
\[
\begin{array}{c|rr|rrr}
 j&p_j&R_j&M_j&q_j&h\\ \hline
 1&2&2&4&5&1\\
 2&3&2&36&37&1\\
 3&5&1&1080&2161&2\\
 4&7&1&11612160&58060801&5\\
 5&11&1&1916006400000&17244057600001&9
\end{array}
\]
For the primality tests it suffices to try divisors through
the square root of each candidate. As a finite check of the
reciprocity calculation, pair each of the five partial products
with $-1,2,3,5,-3,-5,6,7,15$. Only $2$ and the odd primes
dividing one of the entries can contribute, since the partial
product is positive. For example, $(5,2)$ has symbol $-1$
at five since $2$ is a nonsquare, and at two since
$(5^2-1)/8$ is odd. The product is one, as for all $45$ pairs.

\section{Good reduction and the information lost by homology}
\label{sec-m149-good-reduction}

The methods here are the Oda--Tamagawa reduction criterion, stable
models and the compact-type Picard scheme, and the nonabelian
Picard--Lefschetz formula. The distinction is already visible in a
genus-two degeneration: a separating node leaves the Jacobian smooth
and the class-two monodromy trivial, although the curve never acquires
good reduction. The displayed equation permits the stable model and
its monodromy to be calculated directly.

\begin{correction}[Good reduction requires more than first homology]
\leavevmode\clubpenalty=10000\relax\label{corr:source-g149-homological-reduction}\ignorespaces
At cote~149, scans~99--104, Grothendieck separates collision with a
puncture from degeneration of the curve and proposes a group-theoretic
criterion for good reduction. The nonabelian criterion of Oda and
Tamagawa uses the outer action on a geometric pro-$\ell$ group
with $\ell$ invertible in the base. On scan~103 Grothendieck
asks for the converse d)$\Rightarrow$a) using first homology.
The distinction already arises on a proper curve. A separating
node in the stable model can persist even when the Jacobian has
good reduction.
\end{correction}
\sourcecredit{Grothendieck's proposed homological converse \citet[cote~149, scans~99--104, especially~102--103]{GrothCote149}; the nonabelian replacement is Theorem~\ref{thm-m149-good-reduction}, and Counterexample~\ref{ex-m149-separating-reduction} retains the complete explicit degeneration.}

\begin{theorem}[Oda--Tamagawa good-reduction criterion]
\leavevmode\clubpenalty=10000\relax\label{thm-m149-good-reduction}\ignorespaces
Let $R$ be a discrete valuation ring with fraction field $K$ and
residue field $k$. Let $C/K$ be a smooth proper geometrically
connected curve, $D\subset C$ a finite étale divisor of degree
$\nu$ and $U=C\setminus D$, with $2g(C)-2+\nu>0$. Write $\Sigma$
for the primes invertible in $R$.

The pair $(C,D)$ extends to a smooth proper curve over $R$ with
relative étale boundary if and only if inertia acts trivially in
$\operatorname{Out}(\pi_1(U_{\bar K})^{(\ell)})$ for one
$\ell\in\Sigma$. Equivalently, it does so for every such $\ell$,
or acts trivially in $\operatorname{Out}(\pi_1(U_{\bar K})^\Sigma)$.
Here the superscripts denote the maximal pro-$\ell$ and
pro-$\Sigma$ quotients, respectively.
\end{theorem}
\sourcecredit{Tamagawa \cite[Theorem~(5.3), pp.~176--179]{M149Tamagawa1997}
credits Oda for the proper case. His earlier announcement
\cite[\S1, pp.~55--56]{C2Tamagawa1994} assumes perfect residue
fields. The discrete valuation ring in the later theorem is arbitrary.}

Smooth-pair specialization gives the assertion about the
pro-$\Sigma$ group, which in turn gives the assertions about
each pro-$\ell$ group. To see the point of the converse,
consider the last step of Tamagawa's proof, due to Mochizuki.
Over the strictly henselian base the abelian part of the argument
gives rational marks and a Jacobian with good reduction. One
passes to a minimal regular semistable marked model with split
geometric fiber. Its dual graph is a tree. The extra input from
trivial \emph{outer} inertia is on p.~178. For the connected
cyclic covers of degree $\ell$ of the special fiber minus the
marks, lifted via specialization, the covering graph of components
must again be a tree. Indeed Tamagawa identifies the geometrically
pro-$\ell$ extension (with full inertia quotient) with the direct
product of the geometric group and inertia. His conditions
(1)--(5) show that the subgroups arising from these covers
contain the inertia factor and that their curves have Jacobians
of toric rank zero.

Let there be $r$ components, of which $r'$ have a nontrivial
abelian pro-$\ell$ group after removal of the marks. If $r>1$,
each leaf is among the latter by minimality, so $r'\ge2$.
Choose a character to $\mathbb Z/\ell$ nonzero on each of
these $r'$ groups. One can choose the characters independently
because the components meet in a tree. Their covers glue by
identifying the fibers at the two branches of each node.
The resulting cover is connected. It has $r'+\ell(r-r')$
components and $\ell(r-1)$ nodes. The tree equality would give
\[
             r'+\ell(r-r')=1+\ell(r-1),
\]
hence $r'=1$. This excludes more than one component.

\subsection{The abelian criterion and the residue prime}
\label{subsec:m149-abelian-reduction}

On scans~101--103 of cote~149 \cite{GrothCote149}, a) concerns
the marked model, b) the outer action of inertia and c) its
action on the abelianization. Condition d) singles out homology
at an invertible prime. The sign between c) and d) on scan~103
is uncertain in the transcription. There is a mathematical
reason to specify which primes are included in c). We first take
the geometric group with primes in $\Sigma$, so that in residue
characteristic zero we keep the whole group.

\begin{proposition}[What unramified homology detects]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-abelian-reduction}\ignorespaces
Let $R$ be henselian and keep the notation of
Theorem~\ref{thm-m149-good-reduction}. The following are equivalent.
\begin{enumerate}
\item Inertia acts trivially on $H_1(U_{\bar K},\mathbb Z_\ell)$
for one $\ell\in\Sigma$.
\item It acts trivially on the abelianization of
$\pi_1(U_{\bar K})^\Sigma$.
\item The Jacobian $J$ of $C$ has good reduction and inertia
fixes each geometric mark.
\item The generalized Jacobian $J_D$, with its torus and
abelian quotient, extends to an extension of an abelian scheme
by a torus over $R$.
\end{enumerate}
\end{proposition}
\sourcecredit{The argument is that of \cite[B.7]{IIIB149Push}.
For the abelian variety criterion alluded to in the margin of
scan~100 see Grothendieck \cite[Corollary~2.2.9, pp.~335--336]{IIIBSGA7IX}.
The exact sequence below is also used in
\cite[p.~177]{M149Tamagawa1997}.}

\begin{proof}
A point of $J_D$ over the algebraic closure is a line bundle of
degree zero on $C$ with a trivialization along $D$, up to
isomorphism. For $\nu>0$ the kernel of $J_D\to J$ is
$S_D=(\operatorname{Res}_{D/K}\mathbb G_m)/\mathbb G_m$.
Indeed the trivializations differ by units on $D$, and scalars
on $C$ give the diagonal. For $\nu=0$ put $S_D=0$ and $J_D=J$.
See Jordan, Ribet and Scholl
\cite[\S1.4, Proposition~1.6 in the preprint]{OggJRS}.

We explain the identification with homology. Over $\bar K$
let $j:U\hookrightarrow C$ and let $\mathcal F$ be the sheaf
of units on $C$ restricting to $1$ on $D$. For $n=\ell^a$
the kernel of the $n$th power on $\mathcal F$ is $j_!\mu_n$.
The power map is surjective étale locally, also at a mark,
where one chooses the root reducing to $1$. Global sections
are $n$-divisible. A torsor for $\mathcal F$ is a line bundle
trivialized at the marks, by gluing local trivializations
respecting those values. Thus
\[
 H_c^1(U_{\bar K},\mu_n)=H^1(C_{\bar K},j_!\mu_n)
     \simeq H^1(C_{\bar K},\mathcal F)[n]=J_D[n](\bar K).
\]
Curve duality \cite[Theorem~14.7, pp.~93--96]{Milne2013}
pairs this group perfectly with $H^1(U_{\bar K},\mathbb Z/n)$,
with values in $\mathbb Z/n$. The identifications respect Galois
action and the transition maps, given on torsion by multiplication
by $\ell$. Passing to the limit gives $H_1=T_\ell J_D$.
For $\nu>0$ we obtain
\begin{equation}\label{eq:m149-boundary-abelian}
 0\longrightarrow
  \big(\mathbb Z_\ell[D(\bar K)]/\mathbb Z_\ell\big)(1)
 \longrightarrow H_1(U_{\bar K},\mathbb Z_\ell)
 \longrightarrow T_\ell J\longrightarrow0 .
\end{equation}
The quotient on the left is by the sum of all the marks.
The first term is zero for an empty boundary.

Inertia fixes the prime-to-residue-characteristic roots of
unity. A permutation acting trivially on the quotient on the
left fixes every mark. Indeed the difference of two basis
vectors has sum zero, and no nonzero multiple of the diagonal
has sum zero over $\mathbb Z_\ell$. This works even if
$\ell\mid\nu$. The conditions on zero or one mark are automatic.
The right term gives good reduction of $J$ by the
Néron--Ogg--Shafarevich criterion
\cite[Corollary~2.2.9, (i) and (v)]{IIIBSGA7IX}.
This proves the implication from the first condition to the third.

For the converse it is essential to control the extension class.
Unramified marks give a finite étale scheme over $R$, hence a
torus extending $S_D$. After a finite unramified extension
splitting the marks, push out by the characters of this torus.
These are the degree-zero combinations of the marks. For
$\sum a_i P_i$ the resulting $\mathbb G_m$-torsor has fiber
over $\mathcal L$ given by the nonzero elements of
$\bigotimes_i \mathcal L|_{P_i}^{\otimes a_i}$, with the
convention that a trivialization gives a frame. Compare the
application to the Fermat curves in \cite[C.5]{IIIBLMSeven}.
The pushouts are extensions of $J$ by $\mathbb G_m$ and so give
points of its dual. Over the base the same classification holds
for abelian schemes \cite[(3.2.1)--(3.2.3), p.~254]{IIIBSGA7VIII}.
Each point extends uniquely by properness of the dual abelian
scheme. The relations among the points extend by uniqueness.
Pull back the Poincaré extension at these sections for a
basis of characters and take the fiber product over the
abelian scheme. Descent is effective for the resulting torus
torsor, affine over that scheme. The isomorphisms giving descent
are unique because a homomorphism from an abelian scheme to a
torus is zero. This proves the fourth condition.

In such an extension the $\ell^a$-torsion is an extension of
the corresponding finite étale groups of the two ends. Indeed
one can divide by $\ell^a$ locally in the torus to adjust a
lift of a torsion point. Thus all these Tate modules are
unramified. Their product is the indicated abelianization,
which proves the second condition and hence the first.
\end{proof}

Consequently a) and b) are equivalent and imply c) and d),
which are equivalent to one another for this choice of primes.
The marks need only be unramified as a finite set for c).
Whether their closures are disjoint in a smooth model is an
additional question. Even without marks a separating node can survive,
as in Counterexample~\ref{ex-m149-separating-reduction}.

\paragraph{The distinction at the residue prime.}
\label{para:m149-residue-prime}
Suppose now that $K$ has characteristic zero and $k$ has
characteristic $p>0$. On scan~102 Grothendieck mentions a
possible $p$-divisible group criterion. For $J$ it is precisely
extension of its $p$-divisible group as a Barsotti--Tate group
over $R$ \cite[Corollary~5.10, p.~385]{IIIBSGA7IX}. This is
quite different from requiring unramified $p$-adic homology.
Theorems~\ref{thm:m149-cyclic} and~\ref{thm:m149-marked}
give tests for the curve itself using Jacobians of covers.

Indeed, with the \emph{full} geometric group, neither b) nor c)
can hold for a hyperbolic $U$ in mixed characteristic
\cite[C.3]{IIIB149Push}. If $g>0$, the determinant on the
quotient $V_pJ$ of $H_1(U_{\bar K},\mathbb Q_p)$ is
$\chi_p^g$ by the Weil pairing. It has infinite image on
inertia \cite[Proposition~5.14(b), pp.~390--391]{IIIBSGA7IX}.
One can see the infinitude directly. A primitive root of order $p^m$
$\zeta$ satisfies
\[
               v(\zeta-1)=\frac{v(p)}{p^{m-1}(p-1)} .
\]
All primitive conjugate factors in the cyclotomic polynomial
at $1$ have this valuation, since their exponents are units
modulo $p$. A finite extension of the maximal unramified
extension has discrete value group and cannot contain these
roots for every $m$. If $g=0$, split the $\nu\ge3$ marks
by a finite extension and apply the boundary calculation over
the characteristic-zero field with $\ell=p$. The resulting
$\mathbb Q_p(1)^{\nu-1}$ is again ramified. Inner automorphisms
act trivially on homology, so this also excludes b).

There is an obstruction even to the geometric group required in
e). No smooth hyperbolic curve in characteristic $p$ has this
full geometric fundamental group. To see this, work over
algebraic closures. A smooth connected affine curve in characteristic $p$
has infinitely many independent characters to $\mathbb F_p$.
Choose functions with a single pole at a chosen puncture, one for
each sufficiently large pole order prime to $p$, by Riemann--Roch.
The greatest pole order in a nontrivial linear combination over
$\mathbb F_p$ cannot occur in $h^p-h$. The Artin--Schreier
sequence \cite[Example~7.9(b), p.~54]{Milne2013} gives the
characters. In characteristic zero the group is finitely generated
\cite[Exp.~XIII, Corollary~2.12]{SGA1}.

To compare with a proper curve, take $\ell\ne p$.
Continuous $H^2$ of the geometric group with coefficients
$\mathbb F_\ell$ is one-dimensional in the proper hyperbolic
case and zero in the affine case. This also holds on retaining
only the primes in $\Sigma$. Indeed in the tower of finite
geometric $\Sigma$-covers every degree-one class dies on its
cyclic torsor. Every degree-two class on a proper curve dies on
a further cover of degree $\ell$ by the degree formula. Such
covers exist at every stage since the genus is positive.
The normal closure of a cyclic $\ell$-cover over a Galois
$\Sigma$-cover is still a $\Sigma$-cover, by taking the compositum
of the conjugates. Higher cohomology vanishes, and in the affine
case $H^2$ already vanishes by duality. Thus the group comparison
follows by the tower argument of
Proposition~\ref{prop-charp-orientation} and
\cite[Theorem~14.9 and Remark~14.10]{Milne2013}.

For proper curves the dimension of $H^1$ at $\ell$ fixes the
genus $g$. In characteristic zero the corresponding dimension
at $p$ is $2g$. In characteristic $p$ the Artin--Schreier
sequence identifies the characters with the fixed vectors of
Frobenius on $H^1(C,\mathcal O_C)$, a space of dimension $g$
over the algebraic closure. Fixed vectors independent over
$\mathbb F_p$ remain independent over that closure. Otherwise
normalize one coefficient of a shortest relation to $1$,
apply Frobenius and subtract. Minimality forces all coefficients
into $\mathbb F_p$. The dimension at $p$ is therefore at most $g$,
which excludes an isomorphism. This mixed-characteristic
comparison extends the question on scan~102 beyond the residue
fields stipulated there for e).

\begin{counterexample}[A separating node invisible to class-two quotients]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-separating-reduction}\ignorespaces
Let \(R=\mathbb Q[[t]]\), \(K=\mathbb Q((t))\), and let \(C/K\)
be the smooth projective curve with affine equation
\[
 y^2=(x^3-t^6)(x^3-1).
\]
The curve has genus \(2\). Its stable special fiber is the union
of the elliptic curves with affine equations
\[
 E_1:\ v^2=1-u^3,\qquad E_2:\ w^2=x(x^3-1),
\]
joined at their points over \(u=\infty\) and \(x=0\).
Its Jacobian has good reduction, but \(C\) has no good reduction
after any finite extension of \(K\).
For every prime \(\ell\), inertia acts trivially on
\(H^1_{\text{ét}}(C_{\overline K},\mathbb Z_\ell)\)
and on the maximal quotient of nilpotency class at most \(2\)
of \(\pi_1^{(\ell)}(C_{\overline K})\), as an outer action.
Its outer action on the full pro-\(\ell\) group is nontrivial.
The same conclusions hold after replacing \(\mathbb Q\) by
\(\mathbb C\).
\end{counterexample}
\sourcecredit{Grothendieck's proposed homological good-reduction converse \citet[cote~149, scans~102--103]{GrothCote149}; the construction uses \citet[Theorem~3.2 and Proposition~5.3,
pp.~107--109 and 120--121]{C2AsadaMatsumotoOda1992}; \citet[\S\S1.2--1.3, p.~554]{C2MoonenOort2013}; \citet{C2StacksStableUnique}; \citet[\S0, pp.~54--55]{C2Tamagawa1994}; \citet[Expos\'e~XII, Theorem~5.1 and Corollary~5.2, pp.~251--254]{SGA1}; \citet[Expos\'e~X, Corollary~1.8, p.~204]{SGA1}.} \paragraph{Proof idea.} Separate the two clusters of three branch points by one blow-up.
The normalized double cover then has two elliptic components and one
node. The tree criterion gives an abelian Jacobian, while uniqueness
of stable models prevents good reduction of the curve. Finally the
separating loop is a commutator, so conjugation by it disappears in
class two. The last step is the bridge-twist calculation of
\citet[Theorem~3.2 and Proposition~5.3,
pp.~107--109 and 120--121]{C2AsadaMatsumotoOda1992}.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-separating-reduction}\ignorespaces
The six roots of the right-hand side are
\(t^2\zeta\) and \(\zeta\), where \(\zeta^3=1\).
They are pairwise distinct over \(\overline K\). The double cover
is connected and simply branched at these six points. The
Riemann--Hurwitz formula gives genus \(2\).

Blow up the ideal \((x,t^2)\) on the affine chart of
\(\mathbb P^1_R\) about \(x=0\). The resulting proper model
has an inner chart \(x=t^2u\) and a node chart
\[
 R[x,z]/(xz-t^2).
\]
The overlap has \(uz=1\). The special fiber consists of two
projective lines; the small branch points lie on the inner component
at \(u^3=1\), and the other three on the outer component at
\(x^3=1\). Normalize this model in \(K(C)\). The normalization
is finite because the model is excellent, hence proper over \(R\).
It is flat because it is integral and has no \(R\)-torsion.

On the inner chart set \(v=y/t^3\). The equation becomes
\[
 v^2=(u^3-1)(t^6u^3-1),
\]
whose special fiber is \(E_1\). On the node chart set
\(w=y/x\). The relation \(xz=t^2\) gives
\[
 w^2=xU,\qquad U=(1-z^3)(x^3-1).
\]
Along the outer component \(z=0\), this is the equation of
\(E_2\). Both curves are smooth of genus one. The point above
\(u=\infty\) and the point above \(x=0\) are rational
ramification points of their respective double covers.

We check the normalization at the attaching point over \(\mathbb Q\),
without assuming a square root of the unit \(U\). In the completed
local base ring \(U\) is a unit with constant term \(-1\).
The elements
\[
 r=w,\qquad s=t/w
\]
in the double-cover function field are integral, since
\[
 r^2=xU,\qquad s^2=z/U,\qquad rs=t.
\]
Conversely, put \(x=r^2/U\) and \(z=s^2U\).
The equation
\[
 U=(1-s^6U^3)(r^6/U^3-1)
\]
has a unique formal unit solution with constant term \(-1\), by
the formal implicit-function theorem: the derivative with respect
to \(U\) of the left side minus the right side is \(1\) at
\((r,s,U)=(0,0,-1)\). Thus the completed integral extension is
\[
 R[[r,s]]/(rs-t)\simeq\mathbb Q[[r,s]].
\]
It is regular, has the same fraction field as the local double
cover, and is finite over the base ring, so it is its normalization.
This also shows that there is exactly one point over the node and
that the two special branches are reduced and transverse.

Away from that point, the branch divisors on the two charts are
disjoint and simple, so their normalized double covers are smooth.
At outer infinity the even-degree equation has two distinct smooth
points; there are no further components. The special fiber of the
normalized model is therefore exactly \(E_1\cup E_2\), with
one node. Its dualizing sheaf has degree \(1\) on each component,
so this is a stable model.

The dual graph is a tree. The compact-type Picard theorem, in
\citet[\S\S1.2--1.3, p.~554]{C2MoonenOort2013}, makes
\(\operatorname{Pic}^0_{\mathcal C/R}\) an abelian scheme with
generic fiber \(J(C)\). In particular its special fiber is
\(J(E_1)\times J(E_2)\), and \(J(C)\) has good reduction.
A smooth model of \(C\) would be stable too. The uniqueness
theorem for stable models, the Stacks Project,
Lemma~109.24.2, Tag~0E97 \citep{C2StacksStableUnique}, would
identify it with the nodal model, a contradiction. After any finite
extension, the base change remains stable and its geometric special
fiber remains nodal. The same argument excludes potential good
reduction.

Smooth proper base change for the abelian scheme gives unramified
first cohomology. The canonical identification of the first
cohomology of a curve and its Jacobian transfers this to \(C\).
These are precisely the cohomological interfaces recalled in
\citet[\S0, pp.~54--55]{C2Tamagawa1994}.

For the stronger nilpotent assertion, make the comparison over
\(\mathbb C\) with the nearby analytic fibers of the same
algebraic family. The local equation \(rs=t\) has one vanishing
circle, separating the two handles. With a base point on the
second handle, write the surface group as
\[
 \Pi=\langle a_1,b_1,a_2,b_2\mid
 [a_1,b_1][a_2,b_2]=1\rangle,
 \qquad \delta=[a_1,b_1].
\]
The nonabelian Picard--Lefschetz formula identifies a generator of
local monodromy with the separating twist. Up to the choice of
orientation, it conjugates \(a_1,b_1\) by \(\delta\) and fixes
\(a_2,b_2\). In \(\Pi/\Gamma_3\Pi\), the element
\(\delta\in\Gamma_2\Pi\) is central, so this action is the
identity. The same formulas hold after pro-\(\ell\) completion.
The comparison theorem for finite étale and analytic covers
\citep[Expos\'e~XII, Theorem~5.1 and Corollary~5.2, pp.~251--254]{SGA1}
identifies this monodromy with the tame inertia action;
in residue characteristic zero all inertia is tame. The formula
therefore proves the stated outer-action assertion for every
\(\ell\) over \(\mathbb C\). For \(\mathbb Q\), pass to the
strictly henselian base and extend the algebraically closed constant
field to \(\mathbb C\). Proper fundamental groups are unchanged
by this extension \citep[Expos\'e~X, Corollary~1.8, p.~204]{SGA1};
the tame inertia generator is identified with the same loop about
\(t=0\), so the formula gives the original outer action.
Trivial outer
action on the full pro-\(\ell\) group would imply good reduction
by Theorem~\ref{thm-m149-good-reduction}. This has been ruled out.
\end{proof}

The vanishing of the class-two action is the separating-twist
calculation of Asada--Matsumoto--Oda. For this curve, good reduction
of the Jacobian gives d) on scan~102, whereas the stable model
excludes a) even after a finite extension. The comparison leaves a
separate question about e). Can a choice of splitting in (30)
produce the action of a smooth curve over the residue field?

\subsection{Inertia on a stable marked model}
\label{subsec:m149-node-inertia}

What part of a degeneration does inertia see before one passes
to homology? In (30) and (31) of cote~149, scans~100--102,
one first has a group over the fraction field, then a group over
the residue field obtained by choosing a splitting. We will need
to know both the action of inertia and the group in which an
element above that splitting can normalize a vanishing cycle.
We follow the comparison in \cite[B.2--B.3, B.5 and C.1--C.2]{IIIB149Push}.

Let $R$ be a henselian discrete valuation ring of residue
characteristic zero with residue field $k$ finitely generated
over $\mathbb Q$, or the ring of integers of a finite extension
of $\mathbb Q_p$. Write $K$ for its fraction field, $\varpi$ for
a uniformizer and $\Sigma$ for the primes invertible in $R$.
Set
\[
  T=\prod_{\ell\in\Sigma}\mathbb Z_\ell(1),\qquad
  \Delta=\pi_1(U_{\bar K})^\Sigma,\qquad
  E=\pi_1(U)/\ker(\pi_1(U_{\bar K})\to\Delta).
\]
Here $U$ is the complement of the marks on a smooth geometrically
connected hyperbolic curve with smooth proper completion over $K$.
We take the maximal pro-$\Sigma$ quotient of the \emph{geometric}
group only. In particular $E$ still maps onto $G_K$.

Assume that the marked curve has a stable model over $R$. We
work with split reduction, so the components, nodes, their two
branches and the marks on the special fiber are defined over $k$.
These choices can also be made after a finite unramified extension.
At a node $e$ the completed local equation is $xy=u\varpi^{m_e}$
with $u$ a unit and $m_e>0$. A vertex $v$ of the dual graph stands
for a normalized component with all marks and preimages of nodes
removed. We use the word edge both for a node and for an open edge
ending in a mark, specifying which when necessary. We write
$\Delta_v$ for the geometric pro-$\Sigma$ group of the punctured
component, and $\Delta_e$ for the group of the boundary circuit
at an edge. A choice of compatible lifts puts these groups inside
$\Delta$. Different lifts of the same edge must be distinguished
when comparing subgroups.

\paragraph{Which extension carries the action?}
The group $\Delta$ is topologically finitely generated and
center-free \cite[Remark~1.1.3]{IIIBCombGC}.
For any extension with this kernel and quotient $G$, the action
$\rho:G\to\operatorname{Out}(\Delta)$ determines the extension as
\[
  \operatorname{Aut}(\Delta)
        \times_{\operatorname{Out}(\Delta)}G.
\]
Indeed conjugation together with projection has kernel
$Z(\Delta)$. Given a pair on the right, lift its second coordinate
and multiply the lift by an element of $\Delta$ correcting the
inner automorphism. This gives surjectivity. Finite generation
makes the characteristic finite quotients cofinal, by intersecting
the finitely many open subgroups of each fixed index. The map is
continuous for the topology on automorphisms given by those
quotients, hence is a homeomorphism by compactness.

\begin{proposition}[Inertia at a node of given thickness]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-node-inertia}\ignorespaces
On $\Delta$ the outer action of $I_K$ factors through tame inertia
$T$. Write $E_T$ for the extension of $T$ by $\Delta$ given by
this action. In the coordinates of the profinite Dehn twists,
$\tau\in T$ has entries $(m_e\tau)_e$ at the nodes. If there
is a node, $T\to\operatorname{Out}(\Delta)$ is injective.

For a lifted node of thickness $m$, the decomposition group
in $E_T$ and its projection are
\begin{equation}\label{eq:m149-node-coordinates}
 D_e=\{(a,b,c)\in T^3:a+b=mc\}\longrightarrow T,\qquad
                  (a,b,c)\longmapsto c .
\end{equation}
Thus $\Delta_e$ is the antidiagonal $(a,-a,0)$. For a mark
one has $D_e=T\times T$ with projection onto the second factor
and $\Delta_e$ the first factor. In both cases $\Delta_e$ is
a maximal procyclic subgroup of $\Delta$. Different edges of
the special fiber give different geometric conjugacy classes.

For either kind of edge and any residue splitting
$s:G_k\to G_K$, the inverse image of $s(G_k)$ in $E$ contains
lifts of every $s(g)$ normalizing $\Delta_e$ and acting on it
by the cyclotomic character of $g$ on $T$.
\end{proposition}
\sourcecredit{For the specialization use Kisin
\cite[Theorem~1.4]{IIIBKisinTame} and Lepage
\cite[Corollary~1.9 and Theorems~1.12, 1.15]{IIIBLepage}.
The comparison at the node uses Hoshi and Mochizuki
\cite[Lemma~2.11 and Proposition~2.14]{IIIBHMNodes}
and \cite[Lemma~5.4 and Theorem~5.7]{IIIBHMI}.}

\begin{proof}
\emph{Comparison on covers.}
In residue characteristic zero we may complete $R$. On absolute
Galois groups the restriction map identifies the residue quotients
and identifies inertia by the compatible roots of $\varpi$,
since all ramification is tame. On geometric groups the invariance
under algebraically closed extension follows from the presentation
with the punctures \cite[Exp.~XIII, Corollary~2.12]{SGA1}.
Thus the comparison on the two ends of the fundamental exact
sequence identifies the extension as well.

Give the trait its log structure from the closed point and the
proper model that from the special fiber and the marks. At a smooth
point off the marks the chart comes from the base. At a mark one
adds a generator for the local equation of the mark. At a node,
absorbing the unit in one parameter, the chart in additive notation is
\[
           P=\langle X,Y,B\mid X+Y=mB\rangle,
                 \qquad 1\longmapsto B
\]
over $\mathbb N$. In the group with basis $X,B$, the monoid is
the set of integral $(r,s)$ with $s\geq0$ and $s+mr\geq0$.
For $r<0$ use $-r$ copies of $Y$ and $s+mr$ copies of $B$.
This proves saturation of $P$. The three charts are those of a
log smooth saturated curve \cite[Definition~2.1 and Proposition~2.2,
p.~1449]{IIIBLepage}. In particular the total log scheme is log
regular even when the underlying surface is singular at the node.

Here is the specialization argument in terms of covers. Log
purity identifies finite Kummer \'etale covers with finite \'etale
covers of the trivial-log open $U$ which are tame at the boundary
in codimension one. See Illusie's account of Fujiwara and Kato
\cite[Theorem~7.6, pp.~305--306]{IIIBIllusieLog} and the proof by
normalization in \cite[Theorem~3.3, pp.~16--17]{M149MochizukiExtendingLog1999}.
Locally after a dilation of invertible order $n$, the chart for
the intermediate cover lies between $P$ and $\frac1n P$. This is
the Kummer condition \cite[Remark~1.10, pp.~10--11]{IIIBHoshiLog}.
Restriction to the closed fiber with the induced log structure
is an equivalence for the proper log regular model over the
complete local base \cite[Corollary~3.9, pp.~31--32]{IIIBHoshiLog}.
The proof lifts the covers through the infinitesimal neighborhoods
and algebraizes the finite formal cover. All these restrictions
respect a morphism from the log trait, in particular one defined
by a section.

To pass to geometric covers we take the limit over tame extensions
of the base. In residue characteristic zero these include all
finite extensions. See also \cite[\S0, pp.~661--662]{IIIBMochCusp}
with the base open specified in \cite[Remark~5.6.1]{IIIBHMI}.
In mixed characteristic the essential additional fact is Kisin's
descent of the prime-to-$p$ covers through totally ramified
Galois extensions of $p$-power degree. After the tame part,
this removes the wild extension from a finite field of definition
by descent of the local Kummer charts and full faithfulness on
overlaps \cite[Proposition~1.15 and proof of Theorem~1.4,
pp.~1115--1116]{IIIBKisinTame}. The result is a Galois-equivariant
identification of the geometric pro-$\Sigma$ group with that of
the special log fiber, with action through the tame quotient
\cite[Theorem~1.12, p.~1442]{IIIBLepage}.
In particular this argument makes no assertion about wild
geometric covers in mixed characteristic.

\emph{The graph and its inertia.}
Over the algebraic closure of $k$ the log geometric group is
the group of the graph of the pointed stable curve
\cite[Definition~1.1 and Example~2.5]{IIIBCombGC}.
On each normalized component one takes covers tame at the missing
points. Over a node the two cyclic branch groups are identified
by inverse characters. Indeed after a sufficiently divisible
tame extension one can take compatible roots of the two branch
parameters whose product is a prescribed root of the smoothing
parameter. Their geometric automorphisms multiply the two roots
by inverse roots of unity. This is the gluing in the admissible
cover description. Compare the definition using tame base change
in the closed-curve case \cite[\S2, Definition~2.1,
pp.~578--580]{IIIBMochClosed}. For the marked case the vertex groups
and the copies of $T$ at the edges embed as in
\cite[Remark~1.1.3 and Proposition~1.2]{IIIBCombGC}.
Distinct lifted edge groups have trivial intersection
\cite[Lemma~1.5]{IIIBHMNodes}. Each equals its normalizer in
$\Delta$ by \cite[Proposition~1.2(ii)]{IIIBCombGC}.
This proves maximality among procyclic subgroups, since any
larger such subgroup would normalize it. Conjugation changes
the lift over the same edge.

For clarity, the geometric group used in the universal deformation
has the same identification. Its base log point has one free
generator for each node. Passing to the log point of the trait
takes that generator to $m_e$ times the base generator, up to a
unit. This changes the log structure over the same geometric
point. For a saturated morphism the log geometric group is
unchanged \cite[Theorem~1.15, pp.~1444--1445]{IIIBLepage}.
The local reason is that the cokernel on groupifications of
characteristic monoids is unchanged by the pushout. The theorem
passes from the strictly local calculation to covers by \'etale
descent. To see why this identifies the extensions, take the fundamental
groups of the geometric log fiber, the total log curve and its
base log point. The first is the kernel of the map from the
second onto the third \cite[p.~1442, before Theorem~1.12]{IIIBLepage}.
The base group is pro-$\Sigma$. Passing to maximal pro-$\Sigma$
quotients therefore preserves the sequence. Indeed, divide the
middle group by the characteristic kernel of the maximal
pro-$\Sigma$ quotient of the first. The resulting extension is
already pro-$\Sigma$, as can be checked in each finite quotient.
The comparison with the universal sequence induces an isomorphism
on the kernels, so the resulting square over the base groups is
cartesian. We may thus pull back the universal extension
of \cite[Definition~2.10(iv)]{IIIBHMNodes} along
\[
                 T\longrightarrow\prod_e T,\qquad
                 c\longmapsto(m_e c)_e .
\]
This is also the map in \cite[Lemma~5.4(ii)--(iii)]{IIIBHMI}
over the completed strictly henselian trait. Theorem~4.8(iv)
of that paper gives one independent twist coordinate per
node. Its Theorem~5.7 identifies the geometric and group-theoretic
coordinates with the same identification of the Tate modules at
every node. Thus the entries are as asserted. Multiplication by
any positive $m_e$ is injective on $T$, even when it is not
surjective.

At the chosen node the universal map adds the two branch
coordinates \cite[Lemma~2.11(ii)--(iii)]{IIIBHMNodes}.
The pullback gives \eqref{eq:m149-node-coordinates} including
its injection into $E_T$. The adjacent vertex inertia groups
are the lines $a=0$ and $b=0$. Each projects isomorphically to
$T$. More generally every vertex inertia projects isomorphically
and the two lines at a node generate an open subgroup there,
since $m_e T$ is open. This is strict nodal nondegeneracy in
\cite[Definition~2.4 and Proposition~2.14]{IIIBHMNodes}.
It identifies the indicated inertia at the node with its
decomposition group by Lemma~2.7(iii) of the same paper.
At a mark the extra chart generator is independent of the base
generator. Lemma~2.7(ii) gives the product with the adjacent vertex
inertia, which has first coordinate zero.

\emph{Lifts of residue automorphisms.}
The split chart at the node gives an extension over the residue
group. In compatible root coordinates its map to the tame base is
\[
      D_e\rtimes G_k\longrightarrow T\rtimes G_k,\qquad
           (a,b,c,g)\longmapsto(c,g).
\]
Here $g$ acts on all three coordinates by its cyclotomic
character. Indeed the action on the choices of roots is obtained
by applying $g$ to roots of unity. The equation has been normalized
by a unit in the split chart. At the mark use the second projection
instead. Given the tame image $(c,g)$ of $s(g)$, lift it using
$(mc,0,c,g)$ at the node or $(0,c,g)$ at the mark. These elements
normalize the geometric edge group and act on it as asserted.
The extension over $G_K$ is the pullback of the tame extension
by the center-free argument above. Pairing the lift with $s(g)$
therefore gives the desired element of $E$. No compatible choice
of lifts for a whole group is needed.
\end{proof}

\subsection{Graph cycles and the classes of the marks}
\label{subsec:m149-graph}

Keep the stable marked model of
Proposition~\ref{prop:m149-node-inertia}, but allow the components,
branches and marks to be permuted. Let $\Gamma$ be the geometric
dual graph, with one edge for each node. We leave the marks out of
this graph. Write $C_v$ for the smooth proper normalization of a
component, $t=b_1(\Gamma)$ and $V=H_1(U_{\bar K},\mathbb Q_\ell)$,
where $\ell\in\Sigma$. For a single oriented edge $e$ let
$\delta_e$ denote its boundary circuit in $V$, using a common
generator of $\mathbb Z_\ell(1)$. Choose the sign so that the
positive twist inserts $\delta_e$ into a path crossing $e$ in
the positive direction.

\begin{proposition}[The image of monodromy]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-graph}\ignorespaces
Let $W_{-1}\subset V$ be generated by vertex homology and
$W_{-2}\subset W_{-1}$ by all boundary circuits, including the
marks. The successive quotients are
\[
 V/W_{-1}=H_1(\Gamma,\mathbb Q_\ell), \qquad
 W_{-1}/W_{-2}=\bigoplus_v V_\ell\operatorname{Jac}(C_v).
\]
There is an exact sequence
\begin{equation}\label{eq:m149-graph-boundary}
 0\longrightarrow B_D(1)\longrightarrow W_{-2}
   \longrightarrow H^1(\Gamma,\mathbb Q_\ell)(1)
   \longrightarrow0 ,
\end{equation}
where $B_D$ is the vector space on the marks modulo their sum,
zero for the empty set. The three graded pieces have the indicated
residue action, independent of the splitting of (30).

Choose tame inertia $\tau$ with the chosen generator as
$\ell$-component. Then $N=\tau-1$ on $V$ kills $W_{-1}$ and
has image in $W_{-2}$. Its image projects isomorphically to the
last term of \eqref{eq:m149-graph-boundary} as a vector space.
In particular $\operatorname{rank}N=t$.
\end{proposition}
\sourcecredit{See \cite[B.5--B.6]{IIIB149Push} for the marked
calculation. For the graph and twist maps compare
\cite[Proposition~2.4(i)--(ii)]{IIIBCombGC} and
\cite[Remark~5.9.2(i), pp.~114--115]{IIIBHMI}.
For the proper regular semistable case see Grothendieck
\cite[(12.4.1)--(12.4.5) and Theorem~12.5, pp.~473--475]{IIIBSGA7IX}.}

\begin{proof}
Work first with split reduction. In the presentation by vertex
groups and edges, a loop records a cycle of crossings in $\Gamma$.
Conversely any such cycle lifts, using paths on the components.
In the abelianization one can take one path generator per edge
outside a spanning tree. The relations from the edges identify
the two branch circuits with opposite signs. Thus the kernel of
the map onto graph homology consists of the vertex homologies
with just these identifications. Killing the boundary circuits
fills in all the punctures of the normalized components and gives
the stated middle quotient.

More explicitly, take one generator per oriented node, with a sign
change for reversal, and one per mark. The relation at a vertex is
the sum of its outward branch circuits and its marks. After killing
the marks these relations are the image of the graph coboundary
on vertex functions. Before killing them a linear combination of
the relations involves only marks precisely when its coefficients
agree at both ends of every edge, hence are constant. The sum of
the marks is therefore their only relation. This proves
\eqref{eq:m149-graph-boundary}. The dimensions from top to bottom
are $t$, $2\sum_v g(C_v)=2(g-t)$ and $t+\max(\nu-1,0)$,
where the genus equality follows by normalizing the nodal fiber.

To compute the action, let $a=(a_e)$ be the cycle of crossings of
$x\in V$. A twist about $e$ adds the circuit to a positive crossing
and subtracts it from a negative one. This is the arc calculation
in the annulus $xy=t_e$ in Asada, Matsumoto and Oda
\cite[Theorem~3.2 and proof, pp.~107--109]{C2AsadaMatsumotoOda1992}.
In the group presentation one conjugates the part beyond a
separating edge and inserts the circuit in the path generator
for an edge outside the tree. The same operations on the
completed groups describe the twists in
Proposition~\ref{prop:m149-node-inertia}. With the edge lengths
from that proposition, we get
\[
 N x=\sum_e m_e a_e\delta_e,\qquad
         (a,b)\longmapsto\sum_e m_e a_e b_e
\]
for the operator and its projection paired with a graph cycle
$b$. The second formula also explains the lengths in comparison
with the regular model. Subdividing an edge of thickness $m_e$
into $m_e$ edges of length one repeats its coefficient $m_e$
times. The form on integral graph cycles is positive definite
over $\mathbb R$. Its determinant in an integral basis is
therefore nonzero in $\mathbb Q_\ell$, even when it is divisible
by $\ell$. As $N$ kills $W_{-1}$, the asserted isomorphism follows.
We also have $N^2=0$, so $N=\log\tau$.

Inertia acts trivially on the graded pieces. The residue action
is visible on the presentation after splitting by an unramified
extension. It permutes the components with their induced maps
on Jacobians, permutes the marks, and acts on the graph with
the sign of the branch permutation on oriented edges. Boundary
circuits carry in addition the Tate twist. Reversing a branch
order changes both $a_e$ and $\delta_e$ by a sign. There is
therefore no extra sign on the twist coordinate itself, in
agreement with \cite[Theorem~4.8(v)]{IIIBHMI}. This describes
the nonsplit action and proves independence of the residue
splitting on the graded pieces.
\end{proof}

A separating node need not have zero class on the open curve.
For the line with marks $0,\varpi,1,\infty$, compare
\cite[RN103-01, RN103-02 and RN103-06]{IIIBNotesLate149}.
Blowing up the
intersection of $0$ and $\varpi$ gives two components, each
with two marks and one branch of the node. In the chart
$x y=\varpi$ the node has thickness one. Its circuit is, up to
orientation, the sum of the loops around $0$ and $\varpi$.
This sum is nonzero modulo the sum of all four loops.
Nevertheless $N=0$ since $\Gamma$ is a tree. Thus the span of
the individual node classes can be larger than the image of
monodromy. Compare the action before abelianization in
Chapter~\ref{ch:closing}, p.~\pageref{cl-para:four-marks}.
Indeed work in the free pro-$\ell$ group on the first three
loops $a,b,c$, modulo the third lower central group, with
$\ell\in\Sigma$. For a choice of orientation a single twist
conjugates $a,b$ by $ab$ and fixes $c$. If inner, its conjugator
would have image $a+b$ in the abelianization. Its difference
from $a+b$ has zero exterior product with both $a$ and $b$,
by comparison on these two generators. But then conjugation
moves $c$, since $[a,c]$ and $[b,c]$ are independent.
For this last check one can send $a,c$ and then $b,c$ to
the two adjacent elementary generators of the upper unitriangular
group of size three over $\mathbb Z_\ell$, killing the remaining
generator. The same test on each pair gives the exterior product
calculation. Thus even the class-two outer action detects this
collision.

\subsection{Which boundary groups can occur on a smooth curve?}
\label{subsec:m149-recognize}

Suppose that $k$ is finitely generated over $\mathbb Q$, or
that $k$ is a finite field of characteristic $p$. As above
$\Sigma$ consists of all primes in the first case and all
primes other than $p$ in the second. We need to distinguish a
node on a stable fiber from a puncture on a proposed smooth
curve over $k$. Both give procyclic groups with the same
cyclotomic action. The distinction will come from counting
how many such groups the smooth curve can have.

\begin{lemma}[Two weight restrictions]
\leavevmode\clubpenalty=10000\relax\label{lem:m149-weights}\ignorespaces
For every abelian variety $A$ over $k$ and $\ell\in\Sigma$,
\[
 \operatorname{Hom}_{G_k}(\mathbb Q_\ell(1),V_\ell A)=0,
 \qquad
 \operatorname{Hom}_{G_k}(V_\ell A,\mathbb Q_\ell)=0 .
\]
These vanishings persist over every finite extension of $k$.
In particular there is no nonzero equivariant homomorphism
from the Tate module of a torus to that of an abelian variety
at these primes.
\end{lemma}
\sourcecredit{See \cite[B.1 and C.4]{IIIB149Push},
\cite[\S5.3 and Lemma~19]{StixCuspidal2008}
and \cite[Definition~26 and Lemma~28]{TangStix}.}

\begin{proof}
Over a finite field of order $q$, arithmetic Frobenius on
$V_\ell A$ has eigenvalues of complex absolute value $\sqrt q$.
Indeed this is the dual of the action of geometric Frobenius on
$H^1$ with the direction of Frobenius reversed. Use Deligne
\cite[Theorem~(1.6), p.~276]{Deligne1974}.
On $\mathbb Q_\ell(1)$ arithmetic Frobenius acts by $q$.

In characteristic zero multiply a proposed nonzero map in the
first Hom group by a power of $\ell$ to obtain an integral one.
Spread $A$ to an abelian scheme over a smooth integral model of
$k$ over its number field of constants, shrinking as needed.
The map is equivariant on the model. Indeed both representations
factor through its fundamental group, and $G_k$ surjects onto
that group since connected finite étale covers of the normal
model have connected generic fiber. Transport to a geometric
point over a closed point preserves nonvanishing. The map on
the fiber over the resulting number field $L$ gives a nonzero
Tate vector fixed over $L(\mu_\infty)$, hence torsion of
unbounded order there. This contradicts Ribet
\cite[Appendix, Theorem~1, p.~315]{IIIBRibet1981}.
The Weil pairing identifies $(V_\ell A)^*$ with
$V_\ell A^\vee(-1)$ and gives the second vanishing.
The same proofs apply after finite extension. Split a torus
by such an extension and use the first vanishing on each
factor. For a product of Tate modules over different primes,
continuity excludes maps between distinct primary factors.
\end{proof}

The distinction between the weights of
Proposition~\ref{prop:m149-graph} also holds for simple
constituents. After any finite extension, split the finite
permutation data. In characteristic zero spread the component
Jacobians over a common integral scheme of finite type over
$\mathbb Z[1/\ell]$ and take a closed point of good reduction
on this model. On the three pieces the complex absolute values
of arithmetic Frobenius eigenvalues are $1,\sqrt q,q$,
respectively, where $q$ is the size of the finite field at
that point. The same computation applies directly in the
finite-field case. A common constituent would give a common
eigenvalue. This argument concerns the graded pieces and
leaves room for extensions between them.

Let $V_0/k$ be a smooth geometrically connected hyperbolic
curve. Write $\Delta_0$ for its geometric pro-$\Sigma$ group,
$E_0$ for the arithmetic group with that geometric quotient.
As in \cite[\S5.2]{StixCuspidal2008}, a closed procyclic
$A\subset\Delta_0$ is \emph{essentially cyclotomically
normalized} if some subgroup of its normalizer in $E_0$
projects onto an open subgroup of $G_k$ and acts on $A$ by
the cyclotomic character. One can take the closure of that
subgroup.

\begin{proposition}[Nakamura's criterion for the smooth curve]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-cusp-criterion}\ignorespaces
A nontrivial closed procyclic $A\subset\Delta_0$ is essentially
cyclotomically normalized if and only if it is contained in a
geometric cusp group. The maximal such groups give one geometric
conjugacy class per geometric cusp.
\end{proposition}
\sourcecredit{Nakamura \cite[\S2.1, Lemma~(2.1.4)]{IIIBNakamura1994},
Stix \cite[Theorem~20 and Corollary~21]{StixCuspidal2008} and
\cite[Theorem~30 and Corollary~31]{TangStix}.
Saïdi and Tamagawa \cite[Theorem~1.18(i), p.~153]{SaidiTamagawa2009}
give the finite-field recovery of cusp inertia by Nakamura's
method. We detail the cyclic-cover argument in
\cite[B.4 and C.4]{IIIB149Push}, keeping the geometric quotient
in view.}

\begin{proof}
Geometric cusp groups are procyclic and are normalized
cyclotomically by their decomposition groups, by the local
parameter calculation. Every closed subgroup of one is
characteristic in it. Moreover two distinct lifted cusps have
inertias with trivial intersection, and the geometric normalizer
of one inertia is that inertia. See
\cite[Proposition~11 and Corollaries~12--13]{StixCuspidal2008}
and, for the pro-$\Sigma$ statements,
\cite[Lemma~1.5]{IIIBHMNodes} and
\cite[Proposition~1.2]{IIIBCombGC}.
Thus if $A$ meets such a group $I$ nontrivially, then
$I\cap aIa^{-1}$ contains the intersection for every $a\in A$.
It follows that $A\subset I$.

Suppose otherwise that $A$ meets no cusp group nontrivially.
The group $\Delta_0$ is torsion-free
\cite[Lemma~(1.5) and Proposition~(1.6)]{M149Tamagawa1997}.
Indeed, any open subgroup is the geometric pro-$\Sigma$ group
of the corresponding cover. To see the assertion about the
quotient, refine to a normal $\Sigma$-cover and take the
compositum of conjugates of further Galois $\Sigma$-covers.
The abelianizations are torsion-free by
\eqref{eq:m149-boundary-abelian} and its proper counterpart.
An element of finite order surviving in a finite quotient
would survive in the abelianization of the open inverse image
of the cyclic group it generates there.

Choose a nonzero primary factor $A_\ell\simeq\mathbb Z_\ell$
of $A$. Let $W$ be the union of $\{1\}$ with all cusp groups.
This is compact, since it is obtained from finitely many compact
groups by conjugation by $\Delta_0$. An open normal subgroup
$N$ separates the images of $W$ and
$A_\ell\setminus\ell A_\ell$ in $\Delta_0/N$. We may take
$N$ characteristic by finite generation. Set $H=NA_\ell$.
The group $H/N$ is a nontrivial cyclic $\ell$-group and
no element of $H\cap W$ maps to a generator. Thus
\[
           H\longrightarrow H/(N A_\ell^\ell)
                         \simeq\mathbb Z/\ell
\]
is nonzero on $A_\ell$ but kills every cusp inertia of the
cover defined by $H$. Here $A_\ell^\ell$ denotes the subgroup
of $\ell$th powers.

To descend the cover, let $M$ be the closed normalizing
subgroup in the hypothesis. It preserves $H$. Choose an open
subgroup $M'\subset M$ with $M'\cap\Delta_0\subset N$ by
intersecting with a sufficiently small open subgroup of $E_0$.
Its projection $G'$ is open in $G_k$. Then $HM'$ is a closed
subgroup of finite index in $E_0$, with geometric subgroup
$H$ and quotient $G'$. Hence it gives a geometrically connected
cover over the finite extension fixed by $G'$. Let $Y$ be its
smooth proper completion. Over a finite field one may also lift
a positive power of arithmetic Frobenius in $M$ and take the
closed group generated by that lift. It maps isomorphically to
the group generated topologically by that power, since the
latter is free profinite on one generator.

The degree-$\ell$ character factors geometrically through
the proper curve $Y$, since it kills the boundary inertia.
Consequently
\[
      A_\ell\longrightarrow H^{\mathrm{ab}}
                       \longrightarrow T_\ell\operatorname{Jac}(Y)
\]
is nonzero even after reduction modulo $\ell$. Conjugation
by $M'$ on the target factors through $G'$ and is its ordinary
Galois action. On the source it acts cyclotomically. This gives
a nonzero map forbidden by Lemma~\ref{lem:m149-weights}.
The criterion follows, and maximality and the assertion about
conjugacy follow from the intersection property.
\end{proof}

\subsection{The curve over the residue field}
\label{subsec:m149-realize}

Return to $K$ and $k$ as in
Proposition~\ref{prop:m149-node-inertia}, now without assuming
a stable model over $R$. Fix a continuous splitting
$s:G_k\to G_K$ of the residue map $p_K$. The extension in
question is
\[
           1\longrightarrow\Delta\longrightarrow
           E_s=E\times_{G_K,s}G_k\longrightarrow G_k
           \longrightarrow1 .
\]
In e) on scan~102 Grothendieck takes $k$ finitely generated
over $\mathbb Q$ and allows restriction to an open subgroup
of $G_k$. We ask for a smooth geometrically connected hyperbolic
curve realizing the extension, allowing its type to be unknown.
An isomorphism of extensions must induce the identity on the
arithmetic quotient. The corresponding question over a finite
field, using geometric prime-to-$p$ groups, is a further application.

\begin{theorem}[Realization after choosing a residue splitting]
\leavevmode\clubpenalty=10000\relax\label{thm:m149-realize}\ignorespaces
The following are equivalent for the specified $s$.
\begin{enumerate}
\item $E_s$ is the arithmetic extension of a smooth hyperbolic
curve over $k$, with geometric group taken at $\Sigma$.
\item This holds after some finite extension of $k$.
\item The marked curve over $K$ has good reduction after a
finite extension of $K$.
\end{enumerate}
Thus existence is independent of the splitting. In particular
one may take any positive power of arithmetic Frobenius in
the finite-field test, provided the base field of the test
is extended accordingly.
\end{theorem}
\sourcecredit{The argument of \cite[B.4 and C.4--C.5]{IIIB149Push}
uses stable reduction and the recognition of cusp groups.
For stable marked models see Knudsen
\cite[Theorem~2.7, p.~179]{IIIBKnudsen}.}

\begin{proof}
The first condition implies the second. For the converse
from the second to the third, choose a finite extension $K_1/K$
giving stable marked reduction. We may enlarge it to split
the components, branches and marks. Here one can first label
the marks over a finite extension and then use properness of
the stack of stable pointed curves. In the case over $\mathbb Q_p$
there is no reason to require the extension to be tame.

\emph{Which restriction of $s$ is available?}
Shrink the open subgroup giving a smooth realization to an open
subgroup $G'\subset s^{-1}(G_{K_1})$. All fields are taken in
fixed separable closures. Put
\[
         G_L=G_{K_1}\cap p_K^{-1}(G').
\]
This is open in $G_K$, contains $s(G')$, and has image exactly
$G'$ in $G_k$. Thus $L$ contains $K_1$ and its residue field is
the fixed field of $G'$ in $\bar k$. The arithmetic extension
over $L$ is $E_{U_L}=E\times_{G_K}G_L$. Consequently
\[
         E_{U_L}\times_{G_L,s|_{G'}}G'
               \simeq E_s\times_{G_k}G' .
\]
We can pass to still smaller open subgroups, in particular to
split the cusps of the proposed smooth curve. The special
fiber of a stable model remains stable under base change.

\emph{A graph with a cycle.}
By Proposition~\ref{prop:m149-graph}, if $t>0$ the geometric
homology for this extension has a nonzero trivial quotient
$H_1(\Gamma,\mathbb Q_\ell)$. For any smooth realizing curve
\eqref{eq:m149-boundary-abelian} exhibits its homology as an
extension of a Jacobian module by copies of $\mathbb Q_\ell(1)$.
A map to the trivial module kills the boundary, since the
cyclotomic image is infinite. This follows over the finite field
from the order of $q$ in $\mathbb Z_\ell^\times$, and over
a finitely generated field of characteristic zero from the
finiteness of its field of algebraic constants over $\mathbb Q$.
The resulting map from the Jacobian module is zero by
Lemma~\ref{lem:m149-weights}. This excludes $t>0$.

\emph{A tree.}
The calculation of $H^2$ following
Proposition~\ref{prop:m149-abelian-reduction} shows that
the realizing curve must be proper precisely when $U$ is.
Let $n$ denote the number of geometric nodes. There are
$\nu+n$ pairwise nonconjugate maximal procyclic subgroups
given by the marks and the nodes, all essentially cyclotomically
normalized by Proposition~\ref{prop:m149-node-inertia}.
For a proper realizing curve even one would contradict
Proposition~\ref{prop:m149-cusp-criterion}.

In the affine case apply
$\operatorname{Hom}_{G'}(\mathbb Q_\ell(1),-)$
to the homology in Proposition~\ref{prop:m149-graph}.
Since $t=0$, the boundary subspace is $\mathbb Q_\ell(1)^{\nu-1}$
and the quotient is the sum of the component Jacobian modules.
Lemma~\ref{lem:m149-weights} gives dimension $\nu-1$ for the
Hom space. On a smooth affine curve with $\nu'$ geometric
cusps the analogous dimension is $\nu'-1$, by
\eqref{eq:m149-boundary-abelian}. Hence $\nu'=\nu$.
Proposition~\ref{prop:m149-cusp-criterion} now allows at most
$\nu$ such classes. Again $n=0$, so the stable marked model
is smooth. The count used only the extension and the geometric
group, without any given matching of peripheral subgroups.

\emph{Descent to $k$.}
Suppose finally that good marked reduction holds after a finite
Galois extension $K_1/K$ with residue field $k_1$. Put
$G=\operatorname{Gal}(K_1/K)$ and write $(C_1,D_1)$ for the
good special pair. Uniqueness of the stable model extends the
semilinear maps on the generic pair to the model. In applying
uniqueness with labeled marks one first permutes their labels
by the given action. The reduced maps therefore satisfy the
cocycle relations on the special pair.

Let $\alpha:G_k\to G$ be the composite of $s$ with the finite
quotient. The extension $k'/k$ fixed by $\ker\alpha$ contains
$k_1$. On the pair over $k'$ combine the reduced action of
$\alpha(g)$ with $g$ on the scalars. The two agree on $k_1$,
giving a finite Galois descent datum. For effectiveness, embed
by a sufficiently high power of $\omega_{C_1}(D_1)$, which is
ample by hyperbolicity. Descent of its vector space of sections
and of the invariant homogeneous ideals descends the curve and
marked divisor. Smoothness and the étale property descend as
well. Let $V_s$ be the complement over $k$.

Smooth-pair specialization is functorial for the model maps
\cite[Exp.~XIII, 4.3--4.5.3]{SGA1}. In using the pointed
form of 4.5.3, choose a section étale locally on the trait.
Such a section exists by smoothness, after choosing a smooth
point off the marks over a finite separable residue extension.
Changing the base point changes the identification by an
inner automorphism. More precisely, locally the fiber group
is the kernel in (4.3.1), so passage between two lifts of
a base automorphism changes conjugation on the kernel by
inner conjugation. Thus the comparison of outer actions
descends. To check the action precisely, the map
\[
 G_K\longrightarrow
 Q=G\times_{\operatorname{Gal}(k_1/k)}G_k
\]
is onto with kernel $I_{K_1}$. Indeed after lifting a prescribed
element of $G$, correct its residue projection by an element of
$G_{K_1}$. The kernel acts trivially in the outer group by
good reduction. The two coordinates of $Q$ give exactly the
model action and the action on the geometric residue field.
Restriction along $s$ sends $g$ to $(\alpha(g),g)$, which
is the action of the descended pair. Only the first coordinate
has been made finite. This also accounts for any finite wild
inertia image before base change. Since the geometric group is
center-free, the outer action identifies the entire extension
as explained before Proposition~\ref{prop:m149-node-inertia}.
This proves the first condition.
\end{proof}

In particular a section of (31) composed with $s$ cannot give
the action afforded by a point or a cusp of a smooth curve if
the stable special fiber has a node. Already the underlying
outer action would give the excluded realization. In f) on
scan~102 \cite[RN102-06]{IIIBNotesLate149} the proposed condition on the action itself still
awaits a definition. This necessary condition for a point or
cusp does not assign a meaning to f).

\paragraph{The implications among a)--e).}
\label{para:m149-implications}
For the groups with primes in $\Sigma$ we have exactly
\[
       \mathrm{a)}\ \Longleftrightarrow\ \mathrm{b)}
       \quad\Longrightarrow\quad
       \mathrm{c)}\ \Longleftrightarrow\ \mathrm{d)},
       \qquad
       \mathrm{a)}\ \Longrightarrow\ \mathrm{e)}
\]
and their consequences. The equivalences hold more generally
over henselian discrete valuation rings with a hyperbolic generic
pair as in Theorem~\ref{thm-m149-good-reduction}. So does
a)$\Rightarrow$e) for a given residue splitting, by specialization
to the good special pair. For these implications one needs no
general assertion about the converse in
Theorem~\ref{thm:m149-realize} over arbitrary residue fields.

Two examples from \cite[B.8 and C.5]{IIIB149Push} rule out
the other implications. Use either $K=\mathbb Q((t))$ with
$\varpi=t$, or $K=\mathbb Q_p$ with $\varpi=p$.

\begin{enumerate}
\item Remove $0,\varpi,1,\infty$ from the line. The four
marks are rational and the proper Jacobian is zero, so c)
and d) hold. The stable two-component model above has a
persistent node. This excludes a), b) and e). It is the
genus-zero situation singled out in the margin of scan~103.
\item For residue characteristic different from two, take
$y^2=x^3-\varpi^2 x$ and remove the identity. Compare
\cite[RN103-03--RN103-04]{IIIBNotesLate149} over $\mathbb Q((t))$. Over
$r^2=\varpi$, put $x=r^2 X$ and $y=r^3 Y$. The equation
becomes $Y^2=X^3-X$, of discriminant $64$. The nonidentity
inertia element of the quadratic extension acts on the good
model by $[-1]$. At residue characteristic two over $\mathbb Q_2$,
take $y^2=x^3+2$ with the same mark. Put $r^2=2$, $x=2X$
and $y=r(2Y+1)$. Then $Y^2+Y=X^3$ has discriminant $-27$,
and the nonidentity automorphism sends $Y$ to $-Y-1$.
This too is inversion. The extension is wild in this case.
In both examples the action on every invertible-prime Tate
module includes $-1$. Thus e) holds for each $s$, whereas
a)--d) fail.
\end{enumerate}
The first example also rules out d)$\Rightarrow$a) in mixed
characteristic with the full geometric group. In that setting
a) still implies d), and the earlier residue-prime argument
excludes b), c) and e) even for a smooth model. The determinant argument used characteristic zero
on the generic fiber. In equal positive characteristic a constant
proper curve already behaves differently. See
Section~\ref{subsec:m149-equal} for the full group there.

\subsection{Changing the splitting}
\label{subsec:m149-splittings}

We take $k$ finitely generated over $\mathbb Q$ in this
subsection. Then inertia is $T=\widehat{\mathbb Z}(1)$.
A uniformizer and compatible roots give a splitting $s_0$
of (30) by fixing those roots. Indeed over the maximal
unramified extension they generate the separable closure,
and the action on their coefficients extends with the roots
fixed. We use \cite[B.9--B.10]{IIIB149Push} to separate three
questions. Does the residue action come from a smooth curve?
Which curve does a splitting give? Can the action distinguish
good reduction from potentially good reduction?

\paragraph{Counting cusps from the action alone.}
The count in Theorem~\ref{thm:m149-realize} can be made without
being told the number of marks. For the extension $E_s$ put
$M=H_1(\Delta,\mathbb Q_\ell)$, that is, the $\ell$-adic
abelianization tensored with $\mathbb Q_\ell$. When
$H^2(\Delta,\mathbb F_\ell)\ne0$ the pair is proper.
Otherwise take the two maxima over open subgroups $G'$ of $G_k$,
\[
  a=\max_{G'}\dim\operatorname{Hom}_{G'}(M,\mathbb Q_\ell),
  \qquad
  b=\max_{G'}\dim\operatorname{Hom}_{G'}(\mathbb Q_\ell(1),M).
\]
They exist by boundedness and are attained simultaneously by
intersection. In the affine case the number of marks is
\[
                        \nu=b-a+1 .
\]
Indeed shrink as in the restriction argument of
Theorem~\ref{thm:m149-realize} to reach a split stable model.
The two weight restrictions of Lemma~\ref{lem:m149-weights}
and the infinite cyclotomic image imply that every map to the
trivial module kills $W_{-1}$. All maps from the Tate line
land in $W_{-2}$. The first quotient is the trivial graph
module of dimension $t$. All boundary circuits now transform
cyclotomically, so $W_{-2}$ itself is a sum of $t+\nu-1$
Tate lines. This gives $a=t$ and $b=t+\nu-1$.

Essential cyclotomic normalization is unchanged under passage
to an open residue subgroup. One intersects the normalizing
group with the inverse image of that subgroup, and in the
opposite direction one uses the same normalizing group.
Consequently e) holds precisely when there are exactly $\nu$
geometric conjugacy classes of maximal essentially cyclotomically
normalized procyclic subgroups. For a smooth realization this
is Proposition~\ref{prop:m149-cusp-criterion}. Otherwise, after
stable reduction each node contributes an additional class,
even when the graph has cycles. In the proper case the required
number is zero.

\paragraph{Splittings and twists.}
An actual splitting has the form $s(g)=(u(g),g)$ relative to
$s_0$. Multiplication and conjugation by $v\in T$ give
\[
 u(gh)=u(g)+\chi(g)u(h),\qquad
 u(g)\longmapsto u(g)+v-\chi(g)v .
\]
Thus the splittings form a torsor under $Z^1_{\rm cts}(G_k,T)$.
It is their $T$-conjugacy classes that form a torsor under
$H^1(k,T)$. For instance on complex conjugation over $\mathbb Q$
the coboundary displayed here takes the value $2v$.

If the outer image of $T$ has finite order $n$, its kernel
is $nT$. The extension $K(\varpi^{1/n})/K$ is totally ramified
of degree $n$ and its inertia is exactly $nT$. By
Theorem~\ref{thm-m149-good-reduction} this extension gives good
marked reduction. Conversely potential good reduction kills an
open subgroup of $T$. In the finite-image case let $(C',D')$
be the good special pair over $k$ obtained using this root.
Over the unramified extension adjoining $\mu_n$, the root
extension is Galois. Its inertia acts on the reduced pair.
Conjugation by $s_0(g)$ acts on the root multipliers by $\chi(g)$,
so the resulting homomorphism
\[
             \mu_n\longrightarrow\operatorname{Aut}(C',D')
\]
is $G_k$-equivariant on geometric points. This interpretation
also works when the root extension over $K$ itself is
non-Galois. In the descent of Theorem~\ref{thm:m149-realize}
the semilinear action of $g$ changes from that for $s_0$ by
composition on the left with the image of $u(g)$ modulo $n$.
Thus $V_s$ is the twist given by the image of $[u]$ under
\[
 H^1(k,T)\longrightarrow H^1(k,\mu_n)
     \longrightarrow H^1(k,\operatorname{Aut}(C',D')) .
\]
The last group of coefficients here is the automorphism group
of the geometric pair with its Galois action.

\paragraph{Why e) cannot see the original inertia.}
Take the quadratic twist $y^2=x^3-t^2x$ over $\mathbb Q((t))$
above. For $s_0$ the good special pair is the constant pair
$Y^2=X^3-X$ with the point at infinity marked. The constant
family over $\mathbb Q((t))$ has that very same residue action
and has good reduction. The original twist has bad reduction.
Even the pointed actions at $(0,0)$ agree. The change of
coordinates takes that section to $(0,0)$, it extends away
from the mark, and inversion fixes it. Pointed specialization
therefore gives the same action for $s_0$ in both families.
For any other splitting the restriction of the quadratic
character of $t$ gives a quadratic character over $\mathbb Q$.
The corresponding twist of the residue curve still has the
point $(0,0)$ and gives the restricted pointed action.
No isomorphism invariant of the residue action alone can decide
a). One recovers a) by retaining the outer action of the original
inertia, as in Theorem~\ref{thm-m149-good-reduction}.

\subsection{A modular cusp and two ramified twists}
\label{subsec:m149-three}

At the end of scan~99 and the beginning of scan~100 of
cote~149, Grothendieck proposes a test at a cusp of a modular
curve \cite{GrothCote149}. The elliptic curve carries its
origin as mark. How much does a splitting of (30) change?
There are two different answers even on homology. We use the full geometric group
over Laurent series fields with residue field $\mathbb Q$,
following \cite[B.17--B.19]{IIIB149Push}.

\paragraph{The graph and its marks.}
In cote~147, scans~11--12, the data in (10) include the
assignment of the marks to vertices and the genus of each
normalized component. For a connected curve (14) reads
\[
           g=\sum_v g_v+\dim H_1(\Gamma,\mathbb Q)
\]
\cite{IIIBGrothCote147}. Indeed normalization gives one
difference of values for each node in the exact sequence
of structure sheaves. Taking Euler characteristics subtracts
the number of edges from $\sum_v(1-g_v)$.
With four ordered marks in genus zero, (76) on scan~61
shows three specializations. Each pairs the moving mark
with one of the three fixed marks. See Tome~III.A,
Chapter~17, on the four branch points. The partition
$\{0,t\}\mid\{1,\infty\}$ is the one used after
Proposition~\ref{prop:m149-graph}.

Compare the two elliptic components in
Counterexample~\ref{ex-m149-separating-reduction}.
Here the two genera already account for all of $g=2$.
This realizes the smoothing in
\cite[RN100-03 and RN101-04]{IIIBNotesLate149} by an equation
over $\mathbb Q[[t]]$. For the independent smoothing parameters
of the geometric stable curve and the Picard calculation see
\cite[Proposition~1.5, pp.~81--82, proof of Lemma~1.17,
p.~86, and Theorem~2.5, p.~89]{IIIBDM}. The gluing scalar of
a line bundle at the separating node can be absorbed by
rescaling on one component. On a loop the ratio at the two
branches survives. We can even remove the section $(x,y)=(1,0)$
in the example with two components. It specializes to the
simple branch point $x=1$ away from the node. The single new
peripheral class is zero on abelianization and the special
fiber is still stable and singular.

\paragraph{One loop at the Tate cusp.}
Compare the family of double covers proposed on scan~517
of cote~140-2 and the question about a Weil condition on
scan~85 \cite{IIIBGroth140B}. For the local test in
\cite[RN099-03 and RN103-05]{IIIBNotesLate149} take the split
Tate curve of parameter $q$ over $\mathbb Q((q))$. The parameter
is a uniformizer here. No choice of level or cusp width in
the modular family is needed.

In Tate's notation \cite[(13)--(17), (46)--(47)]{sel-Tate1995}
the equation is
\[
 y^2+xy=x^3-b_2x-b_3,\qquad
 b_2=5q+O(q^2),\quad b_3=q+O(q^2).
\]
Its discriminant is $q+O(q^2)$. At $q=0$ the tangent cone at
the origin of the affine chart is $y(y+x)=0$, and the nonzero
linear coefficient of $q$ makes the total space regular there.
Thus the node has thickness one. The parametrization of the
special cubic by
\[
            x=\frac{w}{(1-w)^2},\qquad
            y=\frac{w^2}{(1-w)^3}
\]
identifies $0$ and $\infty$ and puts the marked origin of
the elliptic curve at $w=1$. The three distinguished points on
the normalization give stability.

Remove the mark. In the free profinite group on $a,b$ take
$a$ along the vanishing circle and $b$ crossing it once. The cusp subgroup is
generated up to conjugacy by $[a,b]^{-1}$, with
$[a,b]=aba^{-1}b^{-1}$. Orient the crossing as in
Proposition~\ref{prop:m149-node-inertia}. Positive inertia
fixes $a$ and sends $b$ to $ba$. Thus on columns the matrix is
$\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$.
The dimensions in weights $0,-1,-2$ are $1,0,1$.

One sees the effect of $s$ directly. Filling one mark leaves
homology unchanged. By \cite[Theorem~1 and the discussion of
points of finite order, preprint pp.~18--19]{sel-Tate1995},
an $n$-torsion point is represented by $w$ with $w^n=q^i$,
modulo multiplication by $q^{\mathbb Z}$. Sending it to
$i\bmod n$ gives
\[
        0\longrightarrow\mu_n\longrightarrow E_q[n]
        \longrightarrow\mathbb Z/n\longrightarrow0.
\]
A lift of $1$ is $q^{1/n}$, so the extension class is the
Kummer class of $q$. On the splitting $s_0$ fixing the
compatible roots this class vanishes. On $s(g)=u(g)s_0(g)$
its cocycle is the projection of $u(g)$ to $\mu_n$. In the
limit over powers of $\ell$ and after tensoring with
$\mathbb Q_\ell$, the quotient $\mathbb Q_\ell$ survives
every such change and every finite extension of the residue
field. On a smooth curve an equivariant map to this quotient would
kill the peripheral classes by the infinite cyclotomic image.
It would then factor through the Tate module of the Jacobian,
contrary to Lemma~\ref{lem:m149-weights}. Thus e) fails for every
splitting. The matrix already excludes a)--d).

\paragraph{An action of order ten.}
Finite ramified descent gives quite a different outcome.
Remove the unique point at infinity of
\[
                   y^2=x^5-t
           \qquad\text{over }\mathbb Q((t)).
\]
Put $r^{10}=t$, $x=r^2 X$ and $y=r^5Y$. The equation
becomes $Y^2=X^5-1$. The double cover is branched at five
distinct roots and at infinity, so its completion has genus
two and the constant marked model is smooth. Let $\zeta$
be a primitive tenth root corresponding to a positive turn
of $t$. Inertia sends $r$ to $\zeta r$. On the functions
$X=x/r^2$ and $Y=y/r^5$ with $x,y$ fixed this gives
multipliers $\zeta^{-2},\zeta^{-5}$. On geometric points
the transported Galois action is
\[
              D(X,Y)=(\zeta^2 X,\zeta^5Y).
\]
Indeed apply inertia to $(r^2 X,r^5Y)$ and divide again by
the original powers of $r$. Inertia fixes the constants.
Pullback by $D$ acts on $dX/Y,X\,dX/Y$ by $\zeta^7,\zeta^9$.
The inverse convention gives $\zeta^3,\zeta$ as in
\cite[B.18]{IIIB149Push}. Together with the complex conjugates
these give all four primitive tenth roots. Indeed the two
forms are regular even at infinity, where $X,Y$ have poles
of orders two and five and $dX$ has pole order three. Each
has a nonzero period on the compact curve since a single-valued
primitive would be constant. The same holds for the conjugate
forms. Their four distinct eigenvalues therefore account for
all of the four-dimensional first cohomology. Removing one
point leaves it unchanged. Passing to the dual linear map
on homology and using Riemann existence on finite covers
gives the polynomial
\[
                     z^4-z^3+z^2-z+1 .
\]
Thus even on homology the order is ten. The outer action has
this same order since it factors through the cyclic action
on the constant model. The only weight after good reduction
is $-1$, of dimension four.

One can retain the peripheral group in this calculation.
Put $z=X^5=1+Y^2$ and first omit $0,1,\infty$ on the $z$-line.
Use clockwise meridians $u,v$ at $0,1$ with paths chosen
so that $(uv)^{-1}$ goes around infinity. Multiply paths in
order of traversal and label the endpoint of a lift by the
deck transformation taking the starting point to it, as in
\cite[Proposition~1.39]{IIIBHatcher}. The deck transformations
are generated by $D$. Around zero the multiplier of $X$ is
$\zeta^{-2}$ and $Y$ returns unchanged, so the lift ends
at $D^4$. Around one only $Y$ changes sign, giving $D^5$.
Filling in over $0,1$ kills the conjugates of $u^5,v^2$,
respectively. These are all the lifted boundary circuits
there \cite[Proposition~1.26]{IIIBHatcher}. Hence
\[
 \Delta=\ker\!\left(
   \widehat{C_5*C_2}\longrightarrow\mathbb Z/10\right),
 \qquad u\longmapsto4,\qquad v\longmapsto5 .
\]
Here one can complete after taking the kernel since it has
finite index. Riemann existence
\cite[Expos\'e~XII, Theorem~5.1]{SGA1} gives the geometric
group. The once-punctured surface of genus two gives free
rank four. The product $uv$ has order ten in the quotient,
so $(uv)^{10}$ generates the sole cusp subgroup up to
conjugacy. A lift of $u^4v$ ends at $D$ since
$4\cdot4+5\equiv1\bmod10$. Inserting a loop of the kernel
between this path and its reverse transports that loop by
$D$. Thus conjugation by $u^4v$ gives the required outer action.

To identify the residue curve take the splitting class
$[s-s_0]$ of Section~\ref{subsec:m149-splittings} with image $a\in\mathbb Q^*/\mathbb Q^{*10}$.
Choose a representative and $b^{10}=a$. After a coboundary
change the multiplier is $g(b)/b$. The change
$(X,Y)\mapsto(b^2 X,b^5 Y)$ intertwines the twisted action
on points with the ordinary action on
\[
                      y^2=x^5-a .
\]
Indeed the two coordinates after applying $g$ involve
$g(b)^2$ and $g(b)^5$, respectively. The point at infinity
is preserved. Thus e) holds for each $s$, although a)--d)
all fail.

\paragraph{Three marks on a projective line.}
In the last example the proper curve is constant to begin
with. Remove $x^3=t$ from $\mathbb P^1$. Over $r^3=t$ the
substitution $x=rX$ gives the three distinct marks $X^3=1$.
A primitive cubic multiplier of $r$ multiplies the function
$X$ by its inverse and cycles the three geometric points by
the multiplier itself. The free profinite group of rank two has three
peripheral generators with product one. On abelianization
this gives the permutation module modulo the sum of the
three basis elements, with Tate twist. The characteristic
polynomial of inertia is $z^2+z+1$ and the outer order is
three. Over $\mathbb Q(\zeta_3)$ the weight $-2$ piece of
the good special pair is $\mathbb Q_\ell(1)^2$. Over
$\mathbb Q$ one must retain the permutation of the two
nonrational roots.

For a splitting class with image $a$ modulo cubes the
change $x=bX$ with $b^3=a$ gives the residue divisor $x^3=a$.
Again e) holds and a)--d) fail. This time one sees the
failure of good marked reduction already in the permutation
of the punctures. In the four-mark degeneration above the
punctures were all rational and their permutation action
was trivial.

\subsection{From a point to a section at a cusp}
\label{subsec:m149-contact}

In (28) of cote~149, scan~89, a point of the generic fiber
gives a homomorphism to a group \emph{over the residue field}.
If the point runs into a mark, how far does its image fill the
decomposition group of that mark? How does the choice of a
splitting in (30) affect the resulting section?
See \cite[D52--D57]{IIIBNotesEarly149} and
\cite[B.13--B.14]{IIIB149Push}, together with
\cite[C3]{M149Flagged}.

Take $R$, $K$, $k$, $\Sigma$, $T$ and $\Delta$ as in
Proposition~\ref{prop:m149-node-inertia}, and first suppose the
marked model $(\mathcal C,\mathcal D)$ is smooth with étale
boundary. Put $\mathcal U=\mathcal C\setminus\mathcal D$.
Use geometric pro-$\Sigma$ groups and keep the full arithmetic
quotient. Compare the argument with two interior sections on
p.~\pageref{par:iiib-pairs}. Write $E_k$ for the resulting arithmetic group of
$\mathcal U_k$. With compatible base points and paths we have
\[
  E \simeq E_k\times_{G_k}G_K.
\]
Indeed the inclusion of the special fiber identifies $E_k$ with
the group of $\mathcal U$ in which the geometric fiber group is
taken at $\Sigma$. This follows from the exact sequence
\cite[Exp.~XIII, (4.3.1), 4.4 and 4.5.3, pp.~307--310]{SGA1}
since $\pi_1(R)=G_k$. To use the version with a section one may
pass to a finite étale local extension where there is an interior
point on the closed fiber and lift it by smoothness and Hensel's
lemma. The comparison descends since the map over $G_k$ is
already defined and is an isomorphism on the kernel. Applying
the same comparison on the geometric generic fiber gives the
displayed isomorphism. In residue characteristic zero no primes
have been removed.

Let $x\in U(K)$ meet a rational mark $c$ after extension to
$\mathcal C$. The branch of $\mathcal D$ at $c$ is a section by
henselianity. For its local equation $z$ over $R$, write
\[
              z(x)=\varpi^\mu u,\qquad
              \mu>0,\quad u\in R^\times .
\]
The two projections of the point section are
$\lambda_x:G_K\to E_k$ and the identity on $G_K$.
Choose compatible roots of $\varpi$ to give coordinates
$(\tau,g)$ on the tame quotient of $G_K$. Use the corresponding
choice of roots of $z$ to give coordinates on the decomposition
group of a lift of $c$. The action on both copies of $T$ is
cyclotomic. In these coordinates the origins for the splittings
fix the respective roots. Compare
\cite[Proposition~11, p.~7]{TangStix} in characteristic zero.

\begin{proposition}[Contact and the unit of the point]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-contact}\ignorespaces
The image of $\lambda_x$ lies in the normalizer of the chosen
cusp inertia $I_c$ in $E_k$. Its index there is
$\prod_{\ell\in\Sigma}\ell^{v_\ell(\mu)}$. In particular the
index is $\mu$ in residue characteristic zero. In the coordinates
above the map factors through
\[
 T\rtimes G_k\longrightarrow I_c\rtimes G_k,\qquad
       (\tau,g)\longmapsto(\mu\tau+b(g),g),
 \qquad [b]=\kappa_k(\bar u).
\]
Here $\kappa_k$ denotes the Kummer class for the orders
supported on $\Sigma$. A residue splitting whose image in the
tame quotient is $g\mapsto(a(g),g)$ gives the cuspidal section
with class
\begin{equation}\label{eq:m149-contact}
                    \mu[a]+\kappa_k(\bar u)\in H^1(k,T).
\end{equation}
\end{proposition}

\begin{proof}
Over the strict local ring at $c$ all the local covers in
question are dominated by the covers $w^n=z$, with the primes
of $n$ in $\Sigma$. Indeed the local geometric image lies in
the pro-$\Sigma$ kernel. Such ramification is tame and adjoining
the roots leaves an étale cover of a strictly local regular ring
\cite[Exp.~XIII, 5.1--5.3, pp.~314--316]{SGA1}.
Over the henselization, these roots together with the unramified
covers therefore give the local group at the indicated primes.
Its geometric inertia embeds in $\Delta$ by the peripheral
injection in Proposition~\ref{prop:m149-node-inertia}. This
also holds with one mark, even though its class in homology
vanishes. See Lemma~\ref{cl-lem:local} and
Proposition~\ref{cl-prop:extension} for the intersection
multiplicity and the explicit detection on a finite cover.

The local group projects onto $G_k$ because $c$ is rational.
Its image normalizes $I_c$ and is the whole normalizer because
$N_\Delta(I_c)=I_c$ \cite[Proposition~1.2(ii)]{IIIBCombGC}.
The local map defined by $x$ pulls $w$ back to
$(\varpi^{1/n})^\mu u^{1/n}$. The second root can be taken
over the strict henselization of $R$ and reduces to a root of
$\bar u$. The quotient of each root by its original value after
Galois action gives the two summands in the formula. Choose the
roots compatibly, by lifting compatible residue roots with
Hensel's lemma. The intersection of the image with $I_c$ is
$\mu I_c$. Since both groups surject onto $G_k$, the index is
$[T:\mu T]$. Substitution gives \eqref{eq:m149-contact}.
\end{proof}

Thus a change of uniformizer to $v\varpi$ adds
$\kappa_k(\bar v)$ to $[a]$ and replaces $u$ by $uv^{-\mu}$.
The two changes cancel. Replacing $z$ by $hz$ changes the
coordinate of the section by $\kappa_k(h(c))$, just as it
changes the choice of a parameter at the cusp.

For example take $R=k[[\varpi]]$ in characteristic zero and
use the splitting which fixes the chosen roots of $\varpi$.
The sections so obtained by varying $x$ through the points
meeting $c$ are exactly those given by nonzero tangent vectors
at $c$ \cite[F.23]{IIIBPoints}. Indeed the class is that of
$\bar u$, and any $a\in k^\times$ occurs. The parameter $z$
gives an étale map to the affine line near $c$, so the section
$z=a\varpi$ lifts through $c$ by henselianity. If we use the
splitting fixing roots of $v\varpi$ instead, the result for
the same $x$ is the class of $\bar u\bar v^{-\mu}$. Here
the splitting itself has changed. For the line minus
$0,1,\infty$ we can simply take $x=\varpi^\mu u$. Making $x$
an additional mark instead would destroy disjointness of the
marks on the given model.

The index belongs to the first projection of the section.
In $E$ the point section has trivial intersection with $\Delta$.
In the group of the proper special fiber the image of $I_c$
itself is trivial. On scans~90--91 the notation $E_{X_s}$ at
the normalizer must therefore be interpreted using the open
fiber $U_s$ of (27)--(28) if the earlier distinction between
$X_s$ and $U_s$ is retained. The same issue is noted in
\cite[D57]{IIIBNotesEarly149}. For the inserted $X_s$ on
scan~90 see also \cite[scan~90]{IIIBRead149}. The margin on scan~45 of
cote~140-2 \cite{IIIBGroth140B} also singles out multiplication
by a positive integer in Kummer coordinates.

\paragraph{When the outer action has a smooth realization.}
\label{par:m149-residual-section}
Suppose only potential good marked reduction and take the curve
$V_s$ constructed in Theorem~\ref{thm:m149-realize}.
For the section of a $K$-point or a section at a rational cusp,
the action obtained by restriction along $s$ comes from a point
or cusp of $V_s$ after a finite residue extension. Here the
identification of extensions is the one from the model.

Indeed choose the Galois extension $K_1$ of that proof giving
good reduction and take $G'=\ker(G_k\to\operatorname{Gal}(K_1/K))$
for the map induced by $s$. Over the fixed field of $G'$ the
descent becomes trivial. Use $G_L=G_{K_1}\cap p_K^{-1}(G')$ as
in that proof. The point extends over the good compactification
over $\mathcal O_L$. If it meets the interior, its section
specializes to that of the resulting residue point by
functoriality. If it meets a mark, apply
Proposition~\ref{prop:m149-contact} over $L$ with the
restricted splitting. A rational generic cusp itself extends
in the finite étale boundary. A section at this cusp has a
Kummer cocycle relative to roots of a parameter extending over
the model. The same root covers show that the residue cocycle
is its restriction along $s|_{G'}$. In each case we have
retained the actual lift of the outer action.

This explains the limitation Grothendieck describes in the
sentence across scans~103 and~104. He did not obtain in this
way a nongeometric action lifting a geometric outer action.
The argument treats the specified sections on the generic
curve. The question for arbitrary lifts remains separate.
Compare the discussion of admissibility and of possible
exceptional lifts on scans~410 and~413 of cote~140-2
\cite{IIIBGroth140B} and the reading in
\cite[RN102-06, RN103-07 and RN104-01]{IIIBNotesLate149}.

\subsection{Which nodes and which thicknesses does inertia determine?}
\label{subsec:m149-thickness}

On scans~99--104 of cote~149 one can vary a residue splitting
while keeping the original action of $G_K$. We now go in the
opposite direction. Forget the splitting, the field group
and even the parametrization of inertia. In the case of stable
reduction, can one still read the individual nodes from the
remaining outer automorphisms? The distinction between marked
and unmarked input is essential here. We follow the two arguments
in \cite[B.16 and B.16u]{IIIB149Push}.

Let the residue field be finitely generated over $\mathbb Q$.
Suppose that the marked curve has a stable model over the
henselian discrete valuation ring $R$ itself. As in
Proposition~\ref{prop:m149-node-inertia} we use the full
geometric group $\Delta$. Write
\[
           J=\rho(I_K)\subseteq\operatorname{Out}(\Delta)
\]
for the closed image. A finite unramified extension splitting
the components, branches and marks leaves $\Delta$, $J$ and
the geometric nodes with their thicknesses unchanged.

\paragraph{When the cusps can be identified.}
The following are three uses of the combinatorial
Grothendieck conjecture. Here an isomorphism is \emph{graphic}
if it is induced by an isomorphism of the semi-graphs of
anabelioids \cite[Definition~1.4]{IIIBCombGC}. In particular
it matches the component groups, the two incidences of each
node and the legs at the cusps. Use the connected coverings
and the criteria for Theorem~1.6 in the author's comments
\cite[items~2--5]{IIIBCombGCNotes}.

\begin{enumerate}
\item For proper curves a continuous isomorphism carrying $J$
onto $J'$ is graphic. In the nodal case take the closed subgroup
of the log Galois group consisting of inertia itself in
\cite[Example~2.5]{IIIBCombGC}. Its image $J$ is isomorphic
to $T=\widehat{\mathbb Z}(1)$. For any $\ell$ its
pro-$\ell$ Sylow subgroup is infinite and is identified with
the corresponding subgroup of $J'$. These are the logarithmic
fullness and inertia hypotheses of
\cite[Corollary~2.7(iii)]{IIIBCombGC}. The proof there
recognizes the vertex filtration on the homology of covers
by the inertia action. Properness supplies the noncuspidal
hypothesis.
\item With cusps, suppose in addition that the given
isomorphism matches their geometric inertia classes in both
directions. For $J\ne1$ the two actions are nodally
nondegenerate by the local calculation in
Proposition~\ref{prop:m149-node-inertia} and
\cite[Corollary~5.9(ii)]{IIIBHMI}. Indeed all the twist
coordinates have nonzero component at every prime.
The isomorphism of the images is the one induced by the
given geometric isomorphism. Thus the square of outer
actions commutes. Apply \cite[Corollary~4.2]{IIIBHMNodes}.
In that proof, after passing to suitable covers, a cusp gives
a vertex inertia on compactification. Taking its centralizer
recovers a vertex group, from which the comparison extends
to the other vertices.
\item With the \emph{arithmetic} action of $G_K$ and its
specified inertia one can recover the dual graph including
its marks without supplying their classes. For a nodal model
pass to the characteristic maximal pro-$\ell$ quotient and
take the image of the whole log Galois group. Its action
is arithmetically full, with infinite $\ell$-inertia by the
same twist calculation. Compatible isomorphisms on the
arithmetic and geometric groups matching inertia match this
$\ell$-inertia. Choose a prime $p\ne\ell$. The field $k$
embeds into a finitely generated extension of $\mathbb Q_p$.
Embed its number field of constants in a finite extension,
adjoin indeterminates for a transcendence basis and take a
finite extension for the remaining generators. This verifies
the prime and field hypotheses of
\cite[Corollary~2.8]{IIIBCombGC} with $\Sigma=\{\ell\}$.
The condition $p\notin\Sigma$ precludes applying this
corollary directly with all primes. The proof uses Frobenius
weights for the cusps and the proper case on compactifications
of covers. Compare \cite[item~5]{IIIBCombGCNotes}.
\end{enumerate}

If $J=1$, the stable special fiber is smooth by
Proposition~\ref{prop:m149-node-inertia}. With the cusps
specified one has a single vertex with the given legs.
In the arithmetic case pull back along a residue splitting.
Proposition~\ref{prop:m149-cusp-criterion} recovers the legs
on the smooth fiber. In either case killing their normal
closure gives a group of abelianization rank $2g$. This also
gives the genus in the proper case.

Given a graphic identification at all primes, project $J$ to
the twist coordinate of a node $e$. The result is $m_eT$
by Proposition~\ref{prop:m149-node-inertia}. The coordinate
description is functorial by \cite[Theorem~4.8(iv)--(v)]{IIIBHMI}.
A change of generator by a unit preserves the index $m_e$.
One pro-$\ell$ coordinate alone gives only $\ell^{v_\ell(m_e)}$.

\begin{proposition}[Nodes from the image of inertia]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-jsj}\ignorespaces
Among these stable marked models, the pair $(\Delta,J)$
determines
\[
   \bigl\{\,([\Delta_e]_\Delta,m_e): e\text{ a geometric node}\,\bigr\}.
\]
Every continuous isomorphism of geometric groups carrying
one closed image onto the other preserves this data. This
holds also for affine curves with no cusp classes supplied.
\end{proposition}
\sourcecredit{The mapping torus argument is due here to
GPT-6 Astra \cite[B.16u]{IIIB149Push}. The profinite
decomposition theorem used there is Xu's
\cite[Theorem~5.5]{IIIBXuJSJ}. We detail its use with boundary
below.}

\begin{proof}
There is nothing to recover if $J=1$. Otherwise form
\[
  E_J=\operatorname{Aut}(\Delta)
          \times_{\operatorname{Out}(\Delta)}J,\qquad
  q:E_J\longrightarrow J .
\]
This construction keeps the specified kernel $\Delta$.
By Proposition~\ref{prop:m149-node-inertia}, $E_J$ identifies
with $E_T$. The pair determines it without any choice of
generator.

\emph{The surface bundle.}
Take an oriented compact surface $S$ with one boundary
component for each cusp. In the presentation on the
normalized components, insert an annulus for each node,
with opposite orientations at the two ends. This realizes
$\Delta$ as the profinite completion of $\Gamma=\pi_1(S)$.
Indeed one uses Riemann existence on the components, with
paths identifying their peripheral generators inversely,
exactly the description on finite covers above. The node
circles form an essential multicurve with no parallel members.
Each cut component $S_v$ has negative Euler characteristic by
stability. A disk or annulus cut off by an inessential,
peripheral or repeated circle would contradict this by
additivity of Euler characteristic.

Choose the compatible orientation of roots over $\mathbb C$.
The product $\varphi=\prod_e\tau_e^{m_e}$ of twists along
these circles gives a topological generator of $J$ on
completion. Across an annulus $zw=t^{m_e}$ one turn of $t$
adds $m_e$ turns between its ends. A crossing path therefore
acquires the $m_e$-th power of the circuit, conjugating the
group on the far side of a separating cut or multiplying a
stable letter at a nonseparating cut. Reversing the circuit
also reverses the crossing sign. This is the surface
calculation of \cite[Theorem~3.2]{C2AsadaMatsumotoOda1992}.
Its comparison with the log action is the simultaneous
identification of twist coordinates in
\cite[Theorem~5.7]{IIIBHMI}. We only choose a surface
presentation to exhibit the group.

Use a base point off the annuli and a homeomorphism equal to
the identity there. The closed procyclic subgroup generated
by the induced automorphism of $\Delta$ maps isomorphically
onto $J$, since the composite from $\widehat{\mathbb Z}$ to
$J$ is an isomorphism. For the mapping torus $M_\varphi$
we obtain
\[
 E_J\simeq\Delta\rtimes_{\widehat\varphi}\widehat{\mathbb Z}
       \simeq\widehat{\Gamma\rtimes_\varphi\mathbb Z}
       =\widehat{\pi_1(M_\varphi)}.
\]
Every finite quotient of the discrete semidirect product
extends on the two factors, and the conjugation relation
extends by continuity. Conversely the two discrete factors
generate a dense subgroup. This proves the completion
assertion with its map to the completed circle group.

\emph{The tori to cut.}
The mapping torus is compact and orientable. Its interior
has universal cover $\mathbb R^3$, so it is irreducible
\cite[Proposition~1.6 and the surface bundle example]{IIIBHatcher3}.
The boundary tori and the tori over the node circles are
incompressible. Each has two generators, a nontrivial
surface circle and a lift of the base generator. Projection
to the base and then injectivity for the surface circle
exclude a relation. Cutting at the node tori gives the
products $S_v\times S^1$. In the torus group at $e$, write
$c_e$ for the surface circle and $t_v,t_w$ for the two
product fibers, both projecting to the positive base
generator. The annulus calculation gives
\begin{equation}\label{eq:m149-slopes}
              t_w=c_e^{\pm m_e}t_v.
\end{equation}
This applies to both incidences even when $v=w$.

These are precisely the tori in the
Jaco--Shalen--Johannson decomposition. Here are the
minimality details. A parallelism between two cut tori or
with a boundary torus would identify their kernels under
projection to the circle, up to conjugacy and orientation.
Conjugation in the bundle group changes the surface conjugacy
class by a power of $\varphi$, which fixes each of these
circle classes. This would give parallel surface curves.

If cuts are omitted, a rejoined piece thus contains an
essential torus and is not atoroidal. It is still irreducible,
being a bundle of the same kind on a subsurface. In a Seifert
fibering its omitted tori could be made vertical or horizontal
\cite[Proposition~1.12]{IIIBHatcher3}. A horizontal torus
would give a finite torus cover of the base orbifold, hence
a virtually solvable group for the piece. But the piece
contains the nonabelian free group of a cut surface.
Thus only the vertical case is possible. The disjoint tori
can be made vertical successively, cutting along each once
it is vertical. The induced fiber slopes on the product pieces
would then have to agree across the cuts. On each product
they are the original slopes by \cite[Lemma~1.17]{IIIBHatcher3},
since the surface has negative Euler characteristic and
boundary, excluding the solid torus and the interval bundles
over a torus or Klein bottle. This contradicts
\eqref{eq:m149-slopes}. Apply \cite[Theorem~1.9]{IIIBHatcher3}.

\emph{What a profinite isomorphism preserves.}
Xu's theorem \cite[\S5, pp.~21--23]{IIIBXuJSJ} applies with
empty or incompressible toral boundary. The nonabelian free
subgroup also excludes the closed Sol case. The conclusion
identifies the completed vertex groups and edge groups up to
conjugacy, with \emph{both} incidence homomorphisms, allowing
changes of orientation. No boundary subgroups have to be
marked. We spell out the argument in this case since the
earlier results \cite[Theorem~3.7]{IIIBWZGraph} and
\cite[Theorem~4.3]{IIIBWZDetect} are stated for closed
manifolds in the versions cited.

The tree has vertex groups $G_v=\widehat{\pi_1(S_v)}
\times\widehat{\mathbb Z}$ and edge groups $A_e$ isomorphic
to $\widehat{\mathbb Z}^2$. To see the embeddings directly,
the first factor of $G_v$ injects as $\Delta_v$, and the
second projects isomorphically to $J$. The same argument
applies at a torus with first factor $\Delta_e$.
The coset tree of these groups is the geometric tree of the
surface graph of groups. Indeed $q(G_v)=q(A_e)=J$, and
intersecting with $\Delta$ gives the respective surface
stabilizers. The incidence maps agree by the cut presentation.
Equivalently, on each product the base loop acts trivially
on the surface factor. At the two ends of a twist annulus
these two lifts of inertia are exactly the two lines in
\eqref{eq:m149-node-coordinates}. Thus the action is the
one on the tree in the proof of
Proposition~\ref{cl-prop:residue-fixed}, restricted to $E_T$.

This action is acylindrical. Two different lifted edge
stabilizers meet nontrivially only at incident edges, and
then their intersection is the central fiber of the common
vertex \cite[Proposition~3.8]{IIIBHMNodes}. Compare the
product case of \cite[Proposition~6.8]{IIIBWilkes}.
In particular the fixed edges of any nonidentity element
are pairwise incident. In a tree such edges share a vertex,
since three edges cannot form a triangle. The fixed subtree
has diameter at most two. Indeed when there is more than
one vertex every fixed vertex meets a fixed edge by compactness,
as in \cite[Theorem~2.8 and Lemma~2.14]{IIIBZM}.

Under an isomorphism of the completed groups, each product
vertex group therefore fixes a unique vertex in the other
tree \cite[Lemma~4.5]{IIIBWZDetect}. To see the mechanism,
a subgroup $\widehat{\mathbb Z}^2$ containing its central
fiber fixes a vertex by \cite[Lemma~3.3]{IIIBWZDetect},
\cite[Theorem~5.2 and Remark~5.3]{IIIBWZGeom}. The central
fiber has a nonempty fixed subtree of diameter at most two.
The vertex group preserves it, hence fixes its center, or
both ends if it is one edge. Two fixed vertices for the
whole vertex group would force it into an abelian edge
stabilizer. Applying the same argument to the inverse
isomorphism gives inverse equivariant bijections on vertices.
For adjacent vertices the common group contains $A_e$.
A copy of $\widehat{\mathbb Z}^2$ cannot fix two distinct
edges, since their stabilizers intersect at most in a
procyclic group. So the images are adjacent. This proves
the required correspondence on edges as well.
Taking stabilizers and passing to orbits retains the
incidences up to conjugation, as in
\cite[Lemma~3.12 and Theorem~5.5]{IIIBXuJSJ}.

\emph{Recovering the geometric subgroup and the integer.}
An isomorphism of pairs induces the isomorphism on $E_J$
by conjugation on automorphisms. The recovered torus group
satisfies
\[
                  A_e\cap\Delta=\Delta_e .
\]
Indeed $q$ projects the completed torus onto the base circle
with kernel the completed surface circle. Given $g\in E_J$,
choose $h\in A_e$ with $q(h)=q(g)$. Then $gh^{-1}\in\Delta$
has the same effect as $g$ on this subgroup by conjugation.
Thus ambient conjugacy suffices for geometric conjugacy.

Finally let $\iota_i:A_e\to G_{v_i}$ be the two incidence maps.
Put $F_i=\iota_i^{-1}(Z(G_{v_i}))$. The center of a product
vertex group is exactly its circle factor, since the free
profinite surface factor has rank at least two and trivial
center. Hence
\begin{equation}\label{eq:m149-thickness}
                  m_e=[A_e:F_0F_1] .
\end{equation}
In the basis $(c_e,t_v)$ the two columns are $(0,1)$ and
$(\pm m_e,1)$ by \eqref{eq:m149-slopes}, with cokernel
$\widehat{\mathbb Z}/m_e\widehat{\mathbb Z}$. The formula
works at a loop precisely because it retains both embeddings.
It is independent of the choices of generators and paths.
Under ramified base change of index $d$ the equation has
thickness $dm_e$ and the construction uses the corresponding
open subgroup of $J$. This explains the normalization in
the statement.
\end{proof}

Compare Tome~III.A, Chapter~18, \emph{The thickness of the
node and the image of inertia}. Pulling the two vertex
centers back along the incidence maps gives precisely the
subgroups $F_0,F_1$ of \eqref{eq:m149-thickness}.
For $t=r^d$ the constant-field section fixing compatible
roots of $r$ fixes the corresponding roots of $t$. Its
residue action can therefore stay the same while the
thickness is multiplied by $d$. Keeping the image of
inertia detects this change.

\subsection{How a cover detects a separating node}
\label{subsec:m149-cyclic}

On scan~102 of cote~149 \cite{GrothCote149} Grothendieck
asks about a criterion at the residue prime. We give two
answers in mixed characteristic. For a proper curve one can
keep abelian $p$-adic data if one is willing to pass to
finitely many covers. Alternatively, over a complete field
with perfect residue field one can keep the pointed curve
and use the unipotent fundamental group. For an open curve
the marks can be recorded by the ramification of a single
auxiliary cover.

Let $R$ be a henselian discrete valuation ring with fraction
field $K$ of characteristic zero and residue field $k$ of
characteristic $p>0$. Write $R_L$ for the valuation ring in
a finite extension $L/K$. The residue field may be imperfect.

\begin{theorem}[A finite family of Jacobians]
\leavevmode\clubpenalty=10000\relax\label{thm:m149-cyclic}\ignorespaces
Let $C/K$ be a smooth proper geometrically connected curve of
genus $h\ge2$. Fix a prime $\ell\ne p$. The curve has good
reduction over $R$ if and only if both conditions below hold.
\begin{enumerate}
\item $\operatorname{Jac}(C)[p^\infty]$ extends to a
$p$-divisible group over $R$.
\item For every connected cyclic étale cover $Y\to C_{\bar K}$
of degree $\ell$, there is a model of this cover over some
finite extension $L/K$ for which
$\operatorname{Jac}(Y_L)[p^\infty]$ extends to a $p$-divisible
group over $R_L$.
\end{enumerate}
There are $(\ell^{2h}-1)/(\ell-1)$ covers up to isomorphism
over $C_{\bar K}$, with no choice of generator. One common
extension suffices in the second condition. It may be ramified.
The first condition is over $R$ itself.
\end{theorem}
\sourcecredit{The finite test in \cite[B.11f]{IIIB149Push}
uses the cyclic-cover argument of Mochizuki in Tamagawa
\cite[pp.~178--179]{M149Tamagawa1997} and Grothendieck's
criterion for abelian varieties
\cite[Corollary~5.10 and Proposition~5.13(a)--(b), pp.~385, 388]{IIIBSGA7IX}.
Compare also the path between two components in Hoshi
\cite[proof of Theorem~2.9(i), pp.~14--15]{IIIBHoshiProper}.}

\begin{proof}
Over a field of characteristic zero the finite levels of the
$p$-divisible group are étale. Its integral Tate module, with
Galois action, specifies them all. For a Jacobian this module
is the abelian pro-$p$ quotient of the geometric fundamental
group of the curve. Each cover in the second condition gives
an index-$\ell$ subgroup, with arithmetic action after descent
of the cover. No base point is needed to act on an abelianization.
The nonzero characters to $\mathbb F_\ell$ form the complement
of zero in a space of dimension $2h$. Dividing by
$\mathbb F_\ell^\times$ gives the count.

Finite presentation descends each cover and its deck group.
Two descents become isomorphic over a further finite extension.
By Grothendieck's criterion the two tests are good reduction
of the original Jacobian and potential good reduction of all
the covering Jacobians. This also proves independence of
descent and allows us to take a compositum.

We may now complete $R$. Indeed the map
$G_{\widehat K}\to G_K$ is an isomorphism
\cite[Lemma~3.1]{IIIBMinTsujDVR}, inducing the identity on the
residue Galois group. Thus it identifies inertia and the
finite extensions on the two sides. Geometric base change in
characteristic zero identifies the covers and their Tate
modules. For the Jacobians apply the criterion of unramified
Tate module at an invertible prime, also over each finite
extension. For the curve use Theorem~\ref{thm-m149-good-reduction}.
This proves invariance in both directions without descending
a formal $p$-divisible group.

If $C$ has good reduction, its Jacobian does too. Prime-to-$p$
specialization on the smooth proper model identifies each
geometric cyclic cover with one on the geometric special fiber.
The latter descends to a finite separable residue extension.
Indeed all finite data first descend to a finite extension,
and pullback along its purely inseparable part is an equivalence
on finite étale covers by
\cite[Exp.~IX, Theorem~4.10]{SGA1}. Over the corresponding
unramified extension the cover lifts to the proper model by
\cite[Exp.~X, Theorem~2.1, Theorem~3.8 and Corollary~3.9]{SGA1}.
Here the local ring is complete. The lifted cover is smooth
and proper and gives the required good Jacobian.

Conversely, take a finite extension giving stable reduction
of $C$, by \cite[Theorem~2.7]{IIIBKnudsen}. Let $C_0$ be the
geometric special fiber and $\Gamma$ its dual graph.
The character lattice of the torus of the Jacobian's special
fiber in its Néron model is $H_1(\Gamma,\mathbb Z)$
\cite[(12.1.12), (12.3.6)--(12.3.7), (12.4.1)]{IIIBSGA7IX}.
For this formula work over the strict henselization.
A smooth point of the special fiber gives a section by lifting.
The reduced nodal fiber is geometrically reduced, and one
uses the regular model obtained by resolving the local equations
$xy=\varpi^m$. Each resolution subdivides an edge and hence
preserves the kernel of the incidence map. The original
Jacobian stays good, so $\Gamma$ is a tree.

Suppose there is an edge $e$. Each of the two trees obtained
by cutting $e$ contains a component of positive genus. Otherwise
$r$ rational components on one side would have only $2r-1$
incident branches, including the attachment. Stability requires
at least $3r$. Choose one positive-genus component on each side.
Give each a nonzero character to $\mathbb F_\ell$, and all the
other components the zero character. Such characters exist
since $\ell\ne p$.

To glue them, let $a:\widetilde C_0\to C_0$ be the normalization.
The sequence of étale sheaves
\[
 0\longrightarrow\mathbb F_{\ell,C_0}\longrightarrow
 a_*\mathbb F_{\ell,\widetilde C_0}\longrightarrow
 \bigoplus_{x\ {\rm node}}\mathbb F_{\ell,x}\longrightarrow0
\]
takes the difference of the two values at each node.
The last sheaf has no higher cohomology and $a$ is finite.
On global sections the difference map is surjective since
$\Gamma$ is a tree. Thus $H^1$ on $C_0$ maps isomorphically to
the direct sum of the $H^1$ of the components. The chosen class
defines an étale $\mathbb F_\ell$-torsor. Over each side of the
cut it is connected because the image of its character is
nonzero and $\ell$ is prime.

There are $\ell$ nodes above $e$. In fact if $\Gamma$ has $d$
vertices, the lifted graph has $2+\ell(d-2)$ vertices and
$\ell(d-1)$ edges. Its first Betti number is exactly
\[
             \ell(d-1)-\bigl(2+\ell(d-2)\bigr)+1=\ell-1 .
\]
This is the cycle which the original Jacobian could not see.

Descend this torsor to a finite separable residue extension
as before. Lift it over the proper stable model after the
corresponding unramified extension, again by
\cite[Exp.~X, Theorem~2.1]{SGA1}, including the group action.
The generic fiber is geometrically connected. After any finite
extension the nodal model is still normal, by the local equation
at a node, and so is the finite étale cover. Distinct generic
components would then have disjoint closures, each meeting the
special fiber by properness. This would disconnect that fiber.
The covering model is stable since its relative dualizing
sheaf is the pullback of an ample one. Its graph is unchanged
by further extensions, up to subdivision on resolving the
model. Hence its Jacobian has toric rank $\ell-1$ after every
such extension. This contradicts the second condition, even if
the descent used there was different. The stable fiber of $C$
is therefore smooth.

Finally, choose a finite Galois extension giving a smooth
stable model. The descent isomorphisms on the generic curve
extend uniquely by \cite[Theorem~1.11, p.~84]{IIIBDM}.
Every element of the original inertia acts on the geometric
special curve, and acts trivially on its first $\ell$-adic
cohomology by smooth proper base change and the first condition.
A nonidentity automorphism of a smooth curve of genus $h\ge2$
cannot do this. Its graph meets the diagonal with nonnegative
intersection number, whereas the Lefschetz formula would give
$2-2h<0$ \cite[Theorem~1.13 and Lemma~1.14, p.~85]{IIIBDM}.
This includes automorphisms of order divisible by $p$.
Functoriality of smooth specialization now gives trivial
outer pro-$\ell$ inertia over $K$. Apply
Theorem~\ref{thm-m149-good-reduction}.
\end{proof}

Hoshi works over a finite extension of $\mathbb Q_p$ with
the geometrically pro-$p$ group. To make the path argument
with a cover of degree $p$, both chosen components must have
positive $p$-rank. Ordinarity makes this follow from positive
genus \cite[Definition~2.6 and Lemma~2.7]{IIIBHoshiProper}.
His group-theoretic criterion in
\cite[Theorem~3.7(xi)--(xiii), pp.~27--28]{IIIBHoshiProper}
combines stable reduction with the vanishing of the graph
Betti number for every open subgroup. In
Theorem~\ref{thm:m149-cyclic} the auxiliary degree is prime
to $p$. We use $p$ at the level of the Jacobians and require
the arithmetic actions over the specified fields.

\subsection{Crystallinity on a pointed proper curve}
\label{subsec:m149-crystal}

Now assume $K$ complete and $k$ perfect. Let $b\in C(K)$.
For a pointed geometric curve, write $E^{\text{\normalfont ét}}_{n,b}$
for the fiber of the universal pointed unipotent étale
$\mathbb Q_p$-local system of length at most $n$, with
$E^{\text{\normalfont ét}}_{1,b}=\mathbb Q_p$. Evaluation at the distinguished
vector identifies maps from this universal system to any
system of length at most $n$ with the fiber of the latter
at $b$. Length counts the successive constant quotients.
The rational point supplies the $G_K$-action. The duals of
these fibers exhaust the coordinate algebra of the unipotent
étale fundamental group
\cite[Theorem~1.7(1) and \S\S3.5--3.7]{IIIBAIK}.

\begin{proposition}[The proper crystalline criterion]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-crystal}\ignorespaces
For a smooth proper geometrically connected curve $C/K$ of
genus at least two with the stated point $b$, good reduction
is equivalent to crystallinity of $E^{\text{\normalfont ét}}_{n,b}$ for
every $n\ge1$.
\end{proposition}
\sourcecredit{Andreatta, Iovita and Kim
\cite[Theorems~1.6 and 1.9]{IIIBAIK} assume a regular semistable
model with an integral point. The reduction to that case in
\cite[B.11--B.11a]{IIIB149Push} uses Deligne and Mumford
\cite[Proposition~2.3 and Theorem~2.4, pp.~88--92]{IIIBDM}.}

\begin{proof}
First suppose the model exists. Recall the two steps of
the comparison. By \cite[Theorems~1.7--1.8 and Proposition~6.2]{IIIBAIK}
the representations are semistable. On the semistable period
module the monodromy operator is the residue of the connection
on the corresponding universal de Rham object in a logarithmic
deformation. Crystallinity at every level means that these
residues all vanish.

For the second step one may use the algebraic proof of
Chiarellotto, Di Proietto and Shiho
\cite[\S6.8, Theorem~6.29, pp.~112--115]{IIIBCDPS}.
Use the relatively minimal regular semistable model. In the
deformation over $W(k)[[z]]$, with $z$ specializing to a
uniformizer, each node has local equation $xy=z$ after étale
localization. The log fiber at $z=0$ over
$\operatorname{Frac}W(k)$ retains the same graph.
The residues act on the universal fibers as the nilpotent
generators of log de Rham monodromy. At a smooth fiber the
action is trivial for a section meeting the smooth unmarked
locus. At a nonsmooth minimal semistable fiber even the outer
action is nontrivial
\cite[Proposition~6.8 and Theorem~6.13]{IIIBCDPS}.
The section here cannot go through $xy=\varpi$ at a node,
since two positive integral valuations cannot sum to one.
There are no marks. This gives exactly the two alternatives
of the proper criterion.

It remains to justify the use of a model. The geometric
universal extension is available before semistability.
At $n=2$ it gives
\[
 0\longrightarrow H^1_{\text{\normalfont ét}}(C_{\bar K},\mathbb Q_p)^\vee
 \longrightarrow E^{\text{\normalfont ét}}_{2,b}
 \longrightarrow\mathbb Q_p\longrightarrow0 .
\]
Indeed extensions of the unit by itself are classified by
$H^1$, and the universal extension corresponds to its identity
endomorphism \cite[\S3.6, Proposition~3.5(ii)--(iii)]{IIIBAIK}.
This construction is functorial for the pointed Galois action.
The kernel is $V_p\operatorname{Jac}(C)$. If all the fibers
are crystalline, this subrepresentation is crystalline.
The criterion of Fontaine, Mokrane, Coleman--Iovita and Breuil,
as stated in \cite[Theorem~1.2]{IIIBAIK}, gives good reduction
of the Jacobian.

Deligne and Mumford's Theorem~2.4 applies over the strict
henselization, whose residue field is algebraically closed
by perfection. There semiabelian reduction of the Jacobian
gives stable reduction of $C$. The stable model with its
generic identification descends by finite presentation to
a finite unramified Galois extension. All the generic descent
isomorphisms extend uniquely by the finite Isom theorem
\cite[Theorem~1.11]{IIIBDM}, so satisfy the cocycle condition.
The relatively ample dualizing sheaf gives effective descent
to $R$. Resolving the nodes gives the required regular
semistable model, and properness extends $b$. This proves
the converse using the semistable case. In the forward
direction a smooth proper model already suffices.
\end{proof}

For a finite extension of $\mathbb Q_p$ compare also Wild
\cite[Theorems~1.2(iii) and 6.2]{IIIBWild}.
There the bar construction gives crystallinity for integral
points of a smooth proper formal model. It is the converse
for curves that requires detection of the nonsmooth fiber.

\paragraph{Two elliptic curves meeting at one point.}
Over $\mathbb Q_5$ take
\[
                 y^2=(x^3-5^6)(x^3-1).
\]
The calculation of Counterexample~\ref{ex-m149-separating-reduction}
works over $\mathbb Z_5$ with uniformizer $5$
\cite[B.11 and B.11f]{IIIB149Push}. The triples of branch
points remain simple on their respective charts. At the join
$xz=25$ put $A=(1-z^3)(x^3-1)$, $r=y/x$, $s=5/r$. Then
\[
       r^2=xA,\qquad s^2=z/A,\qquad rs=5.
\]
At the origin $A=-1$ in the residue field and the implicit
equation for $A$ has derivative a unit as before.
The normalized chart has thickness one. The two special
components have equations $v^2=1-u^3$ and $w^2=x(x^3-1)$.
Both are smooth in characteristic five. The Jacobian has
good reduction by compact type, with special fiber the product
of their Jacobians. For the relative Picard argument over an
algebraically closed residue field see
\cite[\S1]{IIIBDupuyRab}. One can pass here to the strict
henselization and use the unramified criterion to return.

The \(5\)-divisible group of this Jacobian extends.
For the list of the fifteen geometric double covers see
Section~\ref{sec:iiib-fifteen}. Here the test concerns
the reduction of their Jacobians. One cover is obtained by
taking a connected étale double cover on each elliptic
component. Its two components meet in two nodes, giving genus
three and persistent toric rank one. Thus the second test
of Theorem~\ref{thm:m149-cyclic} fails. Alternatively take
either rational point at infinity. Since the stable fiber is
nodal, Proposition~\ref{prop:m149-crystal} forces a
noncrystalline level. It occurs beyond level two, where
the pointed vector splits the displayed sequence and both
summands are crystalline.

\paragraph{The once-punctured elliptic curve.}
For $(E,\{O\})$ the abelian test alone suffices.
There is just one mark, so \eqref{eq:m149-boundary-abelian}
identifies the $p$-adic homology of the open curve in
characteristic zero with $V_pE$. Its crystallinity gives
good reduction of $E$ and the identity section extends to
the abelian scheme. The converse follows from good reduction
of the proper curve with its origin. See
\cite[B.11b]{IIIB149Push} and, over a $p$-adic local field,
Porowski \cite[pp.~844, 847, Theorem~3.1]{IIIBPorowskiP}.
Here the local field and its Galois action are given. This
relative assertion does not use a lower bound of five on $p$.

\subsection{Recording the marks by ramification}
\label{subsec:m149-marked}

There is a marked log de Rham result in characteristic zero.
For a stable log curve with section over the standard log
point, the monodromy of the relatively unipotent de Rham
fundamental group is inner exactly when the underlying curve
is smooth. For a smooth underlying curve and a section in the
relative trivial-log locus the actual action is trivial
\cite[Definitions~6.4 and 6.6, Theorem~6.5 and Proposition~6.8]{IIIBCDPS}.
The mixed-characteristic application in their Theorem~6.29
uses a proper curve without marks. To return to the marked
question we will make the missing points visible on a proper
cover.

\begin{theorem}[Two tests for a marked curve]
\leavevmode\clubpenalty=10000\relax\label{thm:m149-marked}\ignorespaces
Let $U=X\setminus D$ over $K$ be hyperbolic, with $X$ smooth
proper geometrically connected of genus $g$ and $D$ finite
étale of degree $\nu$. Keep the henselian mixed-characteristic
hypotheses of Theorem~\ref{thm:m149-cyclic} and fix a prime
$\ell\ge5$ different from $p$.

Good marked reduction is equivalent to the existence, over
a finite \emph{unramified} extension $L/K$, of a geometrically
connected finite étale Galois cover $V\to U_L$ of degree
prime to $p$, with the following properties.
\begin{enumerate}
\item Its smooth compactification $C$ has genus at least
two, and $C\to X_L$ is ramified over every geometric mark.
\item The Jacobians for $C/R_L$ satisfy the two conditions
of Theorem~\ref{thm:m149-cyclic}.
\end{enumerate}
If $K$ is complete and $k$ perfect, one may replace the second
condition by the existence of $v\in V(L)$ for which all the
$E^{\text{\normalfont ét}}_{n,v}$ of the \emph{proper} curve $C$ are
crystalline over $L$.

In both tests a cover of $\ell$-power degree suffices.
For $D$ empty one may use the identity.
\end{theorem}
\sourcecredit{See \cite[B.11c--B.11e and B.12]{IIIB149Push}.
Compare Tamagawa \cite[Lemma~5.5, pp.~180--181]{M149Tamagawa1997}
over a strictly henselian ring. His condition on the covering
curve includes its boundary. Here only the proper curve is
tested, so one must recover that boundary.}

\begin{proof}
Suppose first that the pair has good reduction.
After a finite unramified extension we can split the marks
and choose a section $b$ of the open model. Indeed a nonempty
smooth special open acquires a point over a finite separable
residue extension. Use an étale chart to the affine line over
the separable closure and take a rational point of the open
image. Its étale fiber has a rational point there, and finite
presentation and henselian lifting give the assertion.

If $\nu>0$, find a finite geometric $\ell$-group quotient in
which every cusp has nontrivial image. In the presentation
of \cite[Exp.~XIII, Corollary~2.12]{SGA1}, for $\nu\ge2$,
abelianization modulo $\ell$ works. The cusp classes have only
the sum relation. For $\nu=1$ we have $g\ge1$ and the cusp is
the inverse of the product of the handle commutators. Send
the first handle to $1+e_{12}$ and $1+e_{23}$ in the group of
upper unitriangular three by three matrices over $\mathbb F_\ell$,
and all other handles to the identity. The commutator is
$1+e_{13}$, of order $\ell$.

Intersect the automorphic images of this kernel in the
geometric pro-$\ell$ group. There are finitely many since
the group is finitely generated and an index-$d$ subgroup
comes from an action on $d$ letters. The resulting quotient
$Q$ embeds in a product of the previous $\ell$-groups and
surjects onto the first. Thus every ramification index
$e_c$ is at least $\ell$. For $\nu=0$ take $Q=1$.
Riemann--Hurwitz gives
\[
  2g(C)-2=|Q|\left(2g-2+\sum_{c\in D(\bar K)}(1-1/e_c)\right).
\]
In genus zero the parenthesis is at least
$-2+3(1-1/5)>0$. In genus one there is at least one mark.
In larger genus even the first term is positive.
For instance, with $\ell=5$ the initial quotients for
$(0,3)$, $(0,4)$ and $(1,1)$ have orders $25,125,125$,
respectively, giving genera $6,76,51$ before characteristic
refinement.

It matters that the section $b$ is integral. By
\cite[Exp.~XIII, Proposition~4.3, Examples~4.4 and (4.5.3)]{SGA1}
the geometric pro-$\ell$ group with its action based at $b$
is the generic fiber of the corresponding relative group on
the trait. The actual action on $Q$ is therefore unramified.
After another finite unramified extension it is trivial.
The projection of the split extension onto $Q$ now gives
the desired Galois cover and a point $v$ over $b$. It gives
a finite étale cover of the open model by the same projection.

Normalize the proper model in the cover. At a mark with local
parameter $z$, after strict localization the Kummer change
$z=w^{e_c}$ makes the pullback extend étale by
\cite[Exp.~XIII, Propositions~5.1--5.2]{SGA1}.
The strict local Kummer ring is regular, so the resulting
étale cover splits there. The connected branches before
this change are the Kummer charts themselves, since the
inertia order is $e_c$. In particular the normalization is
smooth over the trait at the missing points. Thus $C$ has
good reduction. Apply Theorem~\ref{thm:m149-cyclic} or
Proposition~\ref{prop:m149-crystal} with $v$.

Conversely, either test gives a smooth proper model
$\mathcal C/R_L$. Its constant deck group $Q$ extends to
this model and acts faithfully on the geometric special
fiber. Indeed the stable Isom scheme is finite unramified
\cite[Theorem~1.11]{IIIBDM}. Two sections agreeing at the
closed point agree everywhere, since their equalizer is
open and closed. The projective quotient exists by taking
invariants in the graded ring of a power of the relative
dualizing sheaf.

We check the branch divisor, including separability in
imperfect residue characteristic. At a geometric special
point with stabilizer $H$, the tangent character is faithful.
For an element with derivative one, iteration multiplies
the first nonzero higher coefficient by the order of the
element, a unit. Thus there can be no such coefficient.
Identity on the formal local curve implies identity on the
connected smooth fiber. Consequently $H$ is cyclic.

Suppose $e=|H|>1$. The fixed locus of $H$ is étale at this
point. For a square-zero extension a lift exists by smoothness
of the curve. Its translates differ from it by a cocycle
in the relative tangent module tensored with the ideal.
Averaging the lifts in this affine space gives a fixed lift.
The invariant tangent space at the point is zero, proving
the assertion. Thus the fixed point has separable residue
field and becomes a section étale locally.
In the completed ring over the resulting strictly local
completed base $B$, take a parameter $z$ along this section.
For a generator $a$ of $H$, lift its derivative to the
$e$th root of unity $\zeta$ in $B$. Then
\[
    w=\frac1e\sum_{i=0}^{e-1}\zeta^{-i}a^i(z),\qquad
    a(w)=\zeta w,\qquad B[[w]]^H=B[[w^e]] .
\]
The linear coefficient is a unit. Completion commutes with
taking invariants by averaging, and the invariants in the
product of the local rings of an orbit reduce to these
$H$-invariants on one factor. At trivial stabilizers the map
is étale. This proves smoothness of the quotient.

In the displayed chart the reduced branch locus is the
section with parameter $w^e$ equal to zero. Every special
fixed point lifts. If two branch sections met, translate
ramification points above them by the deck group to make
their reductions coincide, extending the valuation ring
if necessary. Both generic stabilizers then lie in $H$,
and every nontrivial subgroup of $H$ fixes just the section
$w=0$ in this chart. Hence the two branch sections agree.
The reduced branch divisor is therefore étale and, by
properness, finite. Its generic fiber is precisely $D_L$,
since the map is étale away from the marks and ramified at
each of them. The quotient gives a good marked model over
$R_L$. Since $L/K$ is unramified, $I_L=I_K$. Apply
Theorem~\ref{thm-m149-good-reduction} over $K$.
\end{proof}

\paragraph{Which data of the open group enter?}
Write $E_{U_L}$ for the full arithmetic fundamental group
and $\Delta_U$ for the geometric one. A cover as above is
given by a quotient $q:E_{U_L}\to Q$ surjective already on
$\Delta_U$. Put $H=\ker(q|_{\Delta_U})$. If $I_c$ is geometric
inertia at the cusp $c$, then
\[
  \pi_1(C_{\bar K})\simeq
 H\big/\overline{\langle H\cap\gamma I_c\gamma^{-1}
                  \mid c\in D(\bar K),\ \gamma\in\Delta_U
                  \rangle}^{\,\mathrm{normal}} .
\]
Indeed these intersections give all inertia at the missing
points of $V$. A finite cover extends étale over them exactly
when the inertia is trivial, by normalization at the discrete
valuations. The same normal subgroup is stable in $\ker q$,
whose quotient by it gives $E_C$. In the crystalline test
the point $v$ supplies an actual action. Thus both tests use
finite covers with their arithmetic actions and peripheral
subgroups. Neither asks for crystallinity of the unipotent
group of $U$ at an arbitrary point.

For perfect $k$ and henselian $R$ one may make the crystalline
test after completion \cite[B.11e]{IIIB149Push}. The comparison
of Galois groups used in Theorem~\ref{thm:m149-cyclic}
identifies inertia. Geometric base change in characteristic
zero, including the cusp groups, identifies the kernels in
the two arithmetic exact sequences, hence also the arithmetic
groups up to choices of paths. Theorem~\ref{thm-m149-good-reduction}
then compares good marked reduction in both directions.
The auxiliary points in this formulation belong to finite
unramified extensions of $\widehat K$ and need not be
descended to $K$.

\subsection{The full group in equal positive characteristic}
\label{subsec:m149-equal}

Let $R$ be henselian with $\operatorname{char}K=\operatorname{char}k=p>0$.
We return to a smooth hyperbolic pair $(C,D)$ as in
Theorem~\ref{thm-m149-good-reduction}, with open curve $U$.
This is a further comparison with a)--e) of cote~149,
scans~100--103, beyond the field hypothesis in e).
Use the full geometric group for b), c) and e), and a prime
$\ell\ne p$ for d). In e) we fix a continuous residue splitting
$s$ and ask for a smooth hyperbolic realization after a finite
residue extension, as in Theorem~\ref{thm:m149-realize}.

\begin{proposition}[Full specialization]
\leavevmode\clubpenalty=10000\relax\label{prop:m149-specialize}\ignorespaces
If $D$ is empty and full outer inertia is trivial, $C$ has a
smooth proper model $\mathcal C$ and specialization induces
an isomorphism
\[
          \pi_1(C_{\bar K})\xrightarrow{\ \sim\ }
                         \pi_1(\mathcal C_{\bar k}).
\]
Every $s$ then gives the arithmetic extension of the special
fiber over $k$. If $D$ is nonempty, inertia already acts
nontrivially on $H^1_{\text{\normalfont ét}}(U_{\bar K},\mathbb F_p)$.
\end{proposition}
\sourcecredit{See \cite[B.20]{IIIB149Push} and Tamagawa
\cite[Lemma~5.5 and Theorem~5.7, pp.~180--182]{M149Tamagawa1997}.
For proper curves his lemma on extension of Galois covers
allows degree divisible by $p$. We give the map argument
in this case.}

\begin{proof}
For the proper case, first apply
Theorem~\ref{thm-m149-good-reduction} to the characteristic
pro-$\ell$ quotient. On the smooth proper model, specialization
is surjective by \cite[Exp.~X, Corollary~2.4]{SGA1}.
We can work over the completion. For the Galois groups use
\cite[Lemma~3.1]{IIIBMinTsujDVR}, and for the geometric
groups use invariance under algebraically closed extension
for proper curves \cite[Exp.~X, Corollary~1.8]{SGA1}.
Under these identifications the specialization map is unchanged.

Consider any geometric connected finite étale Galois cover
$Y\to C_{\bar K}$ of degree $d$ with deck group $Q$.
Over a finite separable extension $L/K$ we may define the
cover, all its automorphisms over the base curve and a point
of the cover. For the finite étale data one first removes
purely inseparable extensions by
\cite[Exp.~IX, Theorem~4.10]{SGA1}. For the point use
smoothness and an étale chart. With this point and its image
as base points we have compatible actions of $G_L$ on
\[
        H=\pi_1(Y)\ \triangleleft\ \Pi=\pi_1(C_{\bar K}),
                      \qquad \Pi/H=Q .
\]
An inertia element acts on $\Pi$ by an inner automorphism.
On $H$ its outer action is therefore in the finite image of
$Q\to\operatorname{Out}(H)$. This requires no continuous
choice of conjugators. The kernel on inertia is open by
continuity. Intersecting inertia with a sufficiently small
open subgroup of $G_L$ kills the action in $\operatorname{Out}(H)$.
After this finite extension $Y$ too has a good model
$\mathcal Y$, since its genus is $1+d(g(C)-1)\ge2$.

We show why both models together suffice here. The points
extend by properness. Use the resulting section of $\mathcal C$
to embed it in its relative Jacobian $\mathcal J$ by the
Abel map. This is a closed immersion on geometric fibers
\cite[Proposition~2.3, p.~7]{MilneJacobian}. Relatively the
map is proper and quasi-finite, hence finite, and surjectivity
on structure sheaves follows from the fiberwise assertion by
Nakayama's lemma. By the Néron mapping property the composite
generic map from $Y_L$ to $\mathcal J_L$ extends over
$\mathcal Y$. See \cite[\S1.1, Corollary~2.2.9 and (12.1.8)--(12.1.10)]{IIIBSGA7IX}
for the abelian scheme and the identity component. The
extension factors through $\mathcal C$ since the defining
ideal pulls back to zero on the generic fiber and $\mathcal Y$
is flat. Denote the map by $f$.

The pullback by $f$ of a relatively ample line bundle has
constant degree on fibers by constancy of Euler characteristic.
Its degree is positive, so the special map is nonconstant.
Thus $f$ is finite by properness and quasi-finiteness.
It is flat of rank $d$. Indeed parameters in the regular local
ring downstairs remain a system of parameters upstairs since
the map is finite and the local dimensions agree. They form
a regular sequence by Cohen--Macaulayness, giving flatness by
the local criterion.

The deck group acts faithfully on the geometric special fiber
by \cite[Theorem~1.11]{IIIBDM}, as in the marked quotient
argument. Its action commutes with $f$ by schematic density.
The special map thus has $d$ distinct automorphisms over the
base, so its separable degree is already $d$. The genera have
not changed. Riemann--Hurwitz on the special fibers now gives
degree zero for the effective different. Hence the special
map is étale, and so is $f$ by flatness and fiberwise étaleness.

Every finite quotient of $\Pi$ therefore factors through
specialization, which proves injectivity. The arithmetic
diagram of \cite[Exp.~X, (2.1)--(2.4)]{SGA1} maps the generic
extension to the special one over $G_K\to G_k$. Pulling the
first back along $s$ gives an isomorphism on both kernel and
quotient. This proves the proper assertion.

In the affine case pass to a finite separable extension
splitting one mark. Choose a function $f$ with just that pole,
of a sufficiently large order prime to $p$, by Riemann--Roch.
For a uniformizer $\varpi$ take $a^p-a=\varpi^{-1}$.
Its valuation is $-1/p$, so this is a totally ramified
extension of degree $p$. Some inertia element $\tau$ sends
$a$ to $a+1$. The Artin--Schreier description on the affine
curve \cite[Example~7.9(b)]{Milne2013} gives
\[
                  \tau[af]-[af]=[f]\ne0 .
\]
Every pole of $h^p-h$ has order divisible by $p$. Thus the
display excludes both c) and b), already after restriction
to a subgroup of the original inertia.
\end{proof}

\paragraph{The implications for the full group.}
\label{para:m149-full-table}
When $p$ may vary, the complete list of nonidentity universal
implications is generated by
\[
  \mathrm{b)}\Longrightarrow\mathrm{a)}\Longrightarrow\mathrm{d)},
  \qquad
  \mathrm{b)}\Longrightarrow\mathrm{c)}\Longrightarrow\mathrm{d)},
  \qquad
  \mathrm{b)}\Longrightarrow\mathrm{e)} .
\]
Indeed the first chain follows at invertible primes, the second
by passing to quotients and the last by
Proposition~\ref{prop:m149-specialize}. These implications
also hold if one includes mixed-characteristic traits, where
b), c) and e) are impossible. A constant proper hyperbolic
curve over $\mathbb F_q((t))$ satisfies b) by proper base
change of geometric fundamental groups. To see the limits of
all three arrows originating at b), we give the witnesses of
\cite[B.8u and B.21--B.24]{IIIB149Push}. A plus means that
the condition holds.
\[
\begin{array}{lccccc}
 &\mathrm{a)}&\mathrm{b)}&\mathrm{c)}&\mathrm{d)}&\mathrm{e)}\\
 \text{drop of }p\text{-rank at }3\text{ or }2&+&-&-&+&-\\
 \text{ordinary components at }7&-&-&+&+&-\\
 \text{quadratic twist at }3&-&-&-&-&+
\end{array}
\]
These are examples at the indicated primes. The table makes
no assertion that every row occurs at each prime.

\subsection{Good reduction and the \texorpdfstring{$p$}{p}-rank}
\label{subsec:m149-prank}

We first explain a common obstruction in the first row.
For a smooth proper curve $X$ over an algebraically closed
field $\Omega$ of characteristic $p$, its $p$-rank is
\[
  f(X)=\dim_{\mathbb F_p}H^1_{\text{\normalfont ét}}(X,\mathbb F_p)
      =\dim_{\mathbb F_p}\operatorname{Jac}(X)[p](\Omega).
\]
Indeed the Abel map induces an isomorphism of
the geometric abelianization with the fundamental group of
the Jacobian \cite[Proposition~9.1 and Lemmas~9.4--9.5, pp.~30--32]{MilneJacobian}.
By the Serre--Lang description
\cite[Exp.~XI, Theorem~2.1]{SGA1} its $p$-primary part is the
inverse limit of the groups of geometric $p^m$-torsion points.
These have type $(\mathbb Z/p^m)^{f(X)}$
\cite[Proposition~5.22]{IIIBIsogs}. The isomorphism on
abelianizations is independent of the Abel base point, since
translation acts trivially on the fundamental group of the
abelian variety. Indeed the map on fundamental groups induced
by addition is addition, by the product formula for proper
schemes.

Suppose $k$ finite and $C/K$ proper hyperbolic with good
reduction. If e) holds, then
\[
                        f(C_{\bar K})=f(\mathcal C_{\bar k}).
\]
To see this, let $W$ be a smooth realizing curve over a finite
extension $k'/k$. Pass to the prime-to-$p$ quotient of the
geometric kernel. It is characteristic. Its cohomology in
degrees two and one at $\ell\ne p$ shows that $W$ is proper
and has the same genus, by the argument following
Proposition~\ref{prop:m149-abelian-reduction}. By good
specialization the two geometrically prime-to-$p$ arithmetic
groups of $W$ and $\mathcal C_{k'}$ are isomorphic over
$G_{k'}$. If one starts with outer actions, use
Lemma~\ref{lem-charp-centre} to obtain the same extensions.
The full set of primes different from $p$ is available.
Saïdi and Tamagawa \cite[Theorem~3.9, p.~173]{SaidiTamagawa2009}
therefore give a scheme isomorphism. Their argument recovers
functions using values outside the finite exceptional sets
and the additive structure there
\cite[Theorems~3.6--3.7, Propositions~3.8 and 4.4]{SaidiTamagawa2009}.
An automorphism of the finite field of constants does not
change geometric $p$-rank. Returning to the \emph{full}
geometric group of $W$ now proves the equality. The argument
applies to every splitting and every finite residue extension.

In the calculations below the Cartier operator
on regular differentials is inverse-Frobenius semilinear.
Its stable rank gives the $p$-rank
\cite[Lemma~4.2.6 and Remark~4.2.9]{IIIBPries}.
Indeed by Artin--Schreier one takes the fixed vectors of
Frobenius on $H^1(X,\mathcal O_X)$, and Frobenius is adjoint
to Cartier with a Frobenius twist
\cite[\S\S2.2--2.4]{IIIBAchterHowe}.
In the diagonal cases each nonzero diagonal entry contributes
one fixed dimension over $\mathbb F_p$, since $a x^p=x$ has
$p$ distinct solutions for $a\ne0$. A nilpotent operator
contributes none. We use only these cases. Also, for relative
Frobenius $F$ and Verschiebung $V$ on an abelian variety,
$V^nF^n=[p^n]$. Frobenius is bijective on geometric points.
Over an imperfect field one must distinguish the geometric
torsion points from points over a separable closure
\cite[(5.18)--(5.24)]{IIIBIsogs}. We locate the étale
quotients on the Frobenius twists.

\paragraph{Characteristic three.}
Take $k=\mathbb F_9=\mathbb F_3(\alpha)$ with $\alpha^2=-1$,
$K=k((t))$, and $\lambda=t-1$. Consider the map of degree two
\[
 \begin{split}
 C:\quad y^2&=(x^2+\alpha)(x^2+\alpha-1)(x^2+\alpha-\lambda),\\
 E:\quad y^2&=u(u-1)(u-\lambda),\qquad u=x^2+\alpha .
 \end{split}
\]
The following computations are those of
\cite[B.21]{IIIB149Push}. The sextic is
\[
 x^6-tx^4+\big((\alpha+1)t-1\big)x^2+\alpha+(\alpha+1)t .
\]
Modulo $t$ its derivative is $x$, which does not divide its
constant term. There are two smooth points at infinity. Thus
$C$ has good reduction and genus two. In the basis
$dx/y,x\,dx/y$ the Cartier matrix is diagonal, with entries
\[
        \big((\alpha+1)t-1\big)^{1/3},\qquad (-t)^{1/3}.
\]
Indeed write $1/y=y^2/y^3$ and retain the terms with exponent
$3j+2$ in the numerator \cite[\S3.1]{IIIBAchterHowe}.
The generic $3$-rank is two, the special one is one. This
excludes e).

To see why c) fails as well, use the étale isogeny
$V:E^{(3)}\to E$ on the generic fiber. The cubic on the
right is $u^3-tu^2+\lambda u$, of elliptic discriminant
$16\lambda^2(1-\lambda)^2$. The nonzero geometric points of
order three are flexes, with $u^3=-\lambda^2/t$
\cite[Example~5.27]{IIIBIsogs}. Their Frobenius images in
$\ker V$ have coordinates
\[
 X=-\lambda^2/t,\qquad
 Y^2=X(X-1)(X-\lambda^3)=-\lambda^4(\lambda-1)^4/t^3 .
\]
Together with zero these exhaust the degree-three kernel,
so it is étale. Setting $z=Yt^2/(\lambda^2(\lambda-1)^2)$
gives $z^2=-t$. Inertia exchanges the two generators.
Since the degrees two and three are coprime, the pulled-back
geometric cover of $C$ is connected. Its group of translations
is the resulting quotient of the geometric abelianization,
with exactly this Galois action.

\paragraph{Characteristic two.}
Put $K=\mathbb F_2((t))$. The example in
\cite[B.24]{IIIB149Push} uses order four because the group of
order two has no nontrivial automorphism. Take
\[
 E:\ y^2+txy+y=x^3,\qquad
 C:\ y^2+tz^3y+y=z^9,\qquad x=z^3 .
\]
The elliptic discriminant is $1+t^3$. The generic elliptic
curve is ordinary and the special one supersingular, by the
coefficient of $xy$ \cite[Example~5.26]{IIIBIsogs}.
The divisor of $x$ on $E$ is $(0,0)+(0,1)-2(O)$.
The sections are disjoint. Since the three multiplicities
are prime to three, normalization in $z^3=x$ gives smooth
tame charts of index three over each section, and is étale
elsewhere. Riemann--Hurwitz gives $2g(C)-2=6$.

On the special curve $y^2+y=z^9$ the only point over infinity
has orders $-2,-9$ for $z,y$, respectively. Indeed the odd
pole order forces ramification. The element $z^4/y$ has order
one and
\[
                    d(z^4/y)=(z^{12}/y^2)\,dz .
\]
Hence $dz$ has order six there, equivalently the different
exponent is ten. The affine map to the $z$-line is étale, so
$z^i dz$, $0\le i\le3$, are a basis. Cartier kills the even
powers and sends $z^3dz$ to $z\,dz$ and $z\,dz$ to $dz$.
Its third iterate vanishes. The special $2$-rank is zero.
Generically the pullback on Jacobians followed by norm is
multiplication by three, so the nonzero geometric $2$-torsion
of $E$ injects into that of the Jacobian of $C$. Again e)
fails.

To exhibit inertia, write
\[
 x=t^2X+t^{-1},\qquad y=t^3Y+t^{-3},\qquad
 B=t^{-3},\qquad A=t^{-12}+t^{-9}.
\]
The equation of $E$ becomes
$Y^2+XY=X^3+BX^2+A$. At $X\ne0$ the tangent has slope
$m=X+Y/X$. Its third intersection gives
\[
             X(2P)=m^2+m+B=X^2+A/X^2 .
\]
The nonzero geometric point of order two has $X=0$, so the
points of exact order four satisfy $X^4=A$. Their images under
$F^2$ are the two generators of the étale cyclic kernel of
$V^2:E^{(4)}\to E$. Writing these images as $(A,Y_4)$ gives
\[
 \begin{split}
 Y_4^2+A Y_4&=A^3+B^4 A^2+A^4,\\
 w^2+w&=t^{-3},\qquad w=Y_4/A+A+B^2+B .
 \end{split}
\]
The valuation of $w$ is $-3/2$. The resulting quadratic
extension is totally ramified and inertia interchanges the
generators. Pullback to $C$ is geometrically connected by
coprimality of three and four. Thus c) fails here too.
In both examples b) implies c) and good reduction implies
d), as required for the first row.

\subsection{The other two rows}
\label{subsec:m149-otherrows}

\paragraph{Unramified abelianization and a persistent node.}
Over $K=\mathbb F_7((t))$ consider
\[
                        y^2=(x^3-t^6)(x^3-1).
\]
In \cite[B.22]{IIIB149Push} both elliptic components of
Counterexample~\ref{ex-m149-separating-reduction} are now
ordinary. Indeed the charts there apply unchanged since two
and three are units. In the outer equation put $X=1/x$ and
$Y=w/x^2$ to obtain $Y^2=1-X^3$, also the inner equation.
The coefficient of $X^6$ in $(1-X^3)^3$ is $3$ in
$\mathbb F_7$. This is the nonvanishing Cartier test of
\cite[\S3.1]{IIIBAchterHowe}. The stable fiber still has a
separating node of thickness one. This excludes a) and b).

The Jacobian $J$ has good reduction with ordinary special
fiber. At the invertible primes this gives trivial homological
inertia. On the abelian scheme the iterated Verschiebung
\[
                  V^n:J^{(7^n)}\longrightarrow J
\]
has finite flat kernel of rank $7^{2n}$. Indeed the relative
Frobenius and its Verschiebung factor multiplication by $7^n$,
and the fiber degrees of $V^n$ are $7^{2n}$
\cite[(5.19)--(5.22)]{IIIBIsogs}. The kernel is proper with
finite fibers, hence finite, and the equal generic and special
lengths give flatness over the discrete valuation ring.
It is étale on the special fiber since ordinarity gives
$7^{2n}$ geometric points there. The image of the nonétale
locus is closed and misses the closed point, so is empty.
On geometric generic points $F^n$ identifies the $7^n$-torsion
with this kernel, equivariantly. All its points are consequently
unramified. By the description of the abelianization above,
c) and d) hold.

We give the obstruction to e) directly in equal characteristic.
The twist calculation in Proposition~\ref{prop:m149-node-inertia}
has different hypotheses. Use the proof of
Theorem~\ref{thm:m149-cyclic} to construct a double cover of the
nodal fiber. Lifting this étale torsor to the model requires
only proper lifting over a complete base, with auxiliary prime two. After a finite unramified
extension it gives a geometrically connected double cover
$Y\to C$ whose special fiber has two components joined at
two nodes. Enlarge the residue field to split the components,
branches and nodes.

Let $G'$ be the absolute Galois group of this enlarged residue
field. Since the extension is unramified, $s(G')$ is contained
in the Galois group of the new fraction field. The arithmetic
group of $Y$, pulled back along $s|_{G'}$, is an open subgroup
of the pulled-back group of $C$, still surjecting onto $G'$.
This remains true on taking prime-to-seven geometric groups.
Indeed the geometric subgroup has index two and any finite
prime-to-seven quotient of that subgroup is dominated by
a prime-to-seven quotient of the whole geometric group,
by intersecting the two conjugate kernels. Consequently
a realization of the latter arithmetic extension would also
realize the former by a smooth connected finite étale cover.
This argument works after any further finite residue extension.
The realizing curves would be proper by the degree-two
cohomology test.

For any $\ell\ne7$, the cohomology of the special graph
injects as a nonzero trivial line into
$H^1_{\text{\normalfont ét}}(Y_{\bar k},\mathbb Q_\ell)$. This follows
from the normalization sequence above, now with two parallel
edges and coefficients $\mathbb Z/\ell^n$, followed by passage
to the limit. Specialization surjects on geometric fundamental
groups by \cite[Exp.~X, Corollary~2.4]{SGA1}, since this
proper flat model has geometrically reduced connected fibers.
Thus the line injects into generic $H^1$, with the action
restricted along $s$. But a smooth proper curve over the
finite residue field cannot have such a line, by
\cite[Theorem~(1.6)]{Deligne1974}. This rules out even
prime-to-seven realization, hence e).

\paragraph{A realized action with ramified homology.}
Over $\mathbb F_3((t))$ take the proper curve
\[
                            y^2=t(x^5-x)
\]
of \cite[B.23]{IIIB149Push}. The polynomial $x^5-x$ has no
common root with its derivative in characteristic three.
Over $r^2=t$, put $y=rY$ to obtain the constant genus-two
curve $Y^2=x^5-x$. The nontrivial inertia element of the
quadratic extension acts by the hyperelliptic involution
$\iota$. The sum $1+\iota$ vanishes on the Jacobian since
it factors through the Jacobian of the quotient line by norm
and pullback. Hence d) fails, and with it a), b) and c).

Proper geometric base change
\cite[Exp.~X, Corollary~1.8]{SGA1} identifies the entire
geometric group of the constant curve with its group over
$\bar K$. The outer action of the twist is the constant
action twisted by the character of $r$, with values in
$\langle\iota\rangle$. Restricted along any $s$, this is
the corresponding quadratic twist over $\mathbb F_3$,
possibly trivial. It realizes e) over the residue field
itself, also on extensions by Lemma~\ref{lem-charp-centre}.
The use of properness in this last step is essential.

\section{Open homomorphisms, geometric cohomology, and common covers}
\label{sec-m149-open-morphisms}

\noindent\textit{Methods: Mochizuki's open Hom theorem and its
function-field induction; the arithmetic Kummer map; finite-presentation
descent along a system of finite étale covers.}

The distinction between an open homomorphism and an arbitrary
homomorphism is essential in the morphism questions of cote~149,
scans~45--50. The distinction between a curve target and a
higher-dimensional target is essential as well. Mochizuki proves
the curve-target statement and explicitly explains the
higher-dimensional obstruction after his function-field theorem
\cite[Theorem~16.5 and following Remark, pp.~85--86;
Theorem~17.1 and following Remark, pp.~87--88]{M149MochizukiLocal}.
Here and below these page numbers refer to the open author version.
For two proper hyperbolic curves over a finitely generated
extension of \(\mathbb Q\), Proposition~\ref{prop:iiib-one-place}
treats the remaining homomorphisms under the proper local
section hypothesis. They factor through the base Galois
group. The birational problem below has a different answer
for such maps, as Example~\ref{ex-m149-nonopen-birational} shows.

A field is \emph{sub-\(p\)-adic} if it embeds in a finitely generated
extension of \(\mathbb Q_p\). This is Mochizuki's Definition~15.4(i),
p.~77; it does not mean that the field itself is a finite extension
of \(\mathbb Q_p\). Finite extensions and finitely generated
extensions of a sub-\(p\)-adic field are again sub-\(p\)-adic:
extend the embedding after adjoining an algebraically independent
transcendence basis and then the finitely many algebraic generators.

\begin{theorem}[Mochizuki's open birational Hom theorem]
\leavevmode\clubpenalty=10000\relax\label{thm-m149-open-birational}\ignorespaces
Let \(k\) be sub-\(p\)-adic and let \(L\) and \(M\) be finitely
generated regular extensions of \(k\). Write \(G_F\) for the
absolute Galois group of a field \(F\). The natural map
\[
 \operatorname{Emb}_k(M,L)\longrightarrow
 \operatorname{Hom}^{\mathrm{open}}_{G_k}(G_L,G_M)
 \big/\operatorname{Inn}\bigl(\ker(G_M\to G_k)\bigr)
\]
is a bijection. Homomorphisms on the right are continuous and
compatible with the displayed maps to \(G_k\); ``open'' means
that their image is open. For an embedding \(M\hookrightarrow L\),
let \(M'\) be the relative algebraic closure of \(M\) in \(L\).
Its induced Galois image has index \([M':M]\).
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-open-birational}\ignorespaces
This is Mochizuki's Theorem~17.1. We give his short induction,
keeping the long curve-target theorem as its named input.
Theorem~16.5 identifies dominant morphisms from smooth
pro-varieties to hyperbolic pro-curves with open arithmetic
homomorphisms of geometrically pro-\(p\) fundamental groups.
His smooth pro-varieties and hyperbolic pro-curves have
\emph{birational} transition maps. The full-profinite extension
in the following Remark is part of the same result: an open
profinite homomorphism first gives its pro-\(p\) morphism;
pulling back each finite étale target cover produces the
corresponding morphism on that cover. Naturality and the
equivalence between finite covers and finite fundamental-group
sets identify the original profinite homomorphism with the one
from the morphism. Thus the argument recovers all finite covers,
not only the pro-\(p\) quotient.

For clarity, \(G_M\) is the inverse limit of the fundamental
groups of nonempty smooth opens of a model of \(M/k\), with a
compatible geometric generic point. A finite separable extension
of \(M\) has finite normalization on a model and is étale on
some nonempty open. Conversely, every finite étale cover gives
such a generic extension. Applying the same observation to
composita gives the assertion on finite Galois categories and
hence on their profinite groups. Consequently the case
\(\operatorname{trdeg}_k M=1\) is the full-profinite form of
Theorem~16.5, after expressing the target function field as a
limit of hyperbolic opens. The case of transcendence degree
zero is immediate.

Now induct on \(m=\operatorname{trdeg}_k M>1\), with the
induction assertion made for every sub-\(p\)-adic ground field.
An open image corresponds to a finite extension of \(M\).
Replacing the target by this extension reduces to a surjective
homomorphism \(\theta:G_L\to G_M\). This extension remains
regular over \(k\): any enlarged finite constant field would
make the image in \(G_k\) proper, whereas \(\theta\) is over
\(G_k\) and \(G_L\to G_k\) is surjective.

Choose \(P\subset M\), regular over \(k\), with
\(0<\operatorname{trdeg}_kP<m\), and replace it by its
relative algebraic closure in \(M\). This closure is finite
over \(P\). The map \(G_M\to G_P\) is surjective, so the
inductive assertion applied to its composite with \(\theta\)
gives a unique embedding \(P\hookrightarrow L\). Surjectivity
implies that \(P\) is algebraically closed in \(L\).
Both \(L\) and \(M\) are therefore regular function fields
over \(P\). This field is sub-\(p\)-adic, and
\(\operatorname{trdeg}_P M<m\). Apply the same induction over
\(P\): it gives a unique embedding \(M\hookrightarrow L\)
which induces \(\theta\). Uniqueness at the two stages gives
uniqueness over \(k\), with exactly the geometric inner
ambiguity specified in the statement.

Finally, the relative algebraic closure \(M'\) of \(M\) in
the finitely generated field \(L\) is finite over \(M\).
Regularity of \(L/M'\) makes \(G_L\to G_{M'}\) surjective.
Its composite with \(G_{M'}\hookrightarrow G_M\) has image
of index \([M':M]\), proving the last assertion. The
curve-target theorem and its earlier anabelian and
\(p\)-adic Hodge inputs remain imported human theorems;
the induction just reproduced is the complete argument printed
in the source for its function-field extension.
\end{proof}

\begin{example}[Why the open-image condition cannot be discarded]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-nonopen-birational}\ignorespaces
For a number field \(k\), there is a continuous homomorphism
\(G_k\to G_{k(t)}\) over \(G_k\), although there is no
\(k\)-embedding \(k(t)\hookrightarrow k\). Thus replacing
open homomorphisms by arbitrary homomorphisms in
Theorem~\ref{thm-m149-open-birational} gives a false assertion. \end{example} \sourcecredit{The inputs are \citet[Introduction, printed pp.~621--622]{M149Pop2010}; \citet{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-nonopen-birational}\ignorespaces
The rational-point construction of birational sections is recalled
by Pop over an arbitrary ground field before the local-field
restriction of his main theorems
\cite[Introduction, printed pp.~621--622]{M149Pop2010}.
Here is its explicit coefficient form. Use the \(t\)-adic place of \(k(t)\). Its henselian
decomposition sequence has residue group \(G_k\) and splits
by the coefficient field and the parameter \(t\); equivalently
one can use the tame local description of SGA~1, Exposé~XIII,
Propositions~5.1--5.2 \cite{SGA1}. More explicitly, over an
algebraic closure of the coefficient field, compatible roots
\(t^{1/n}\) give all finite tame extensions of the strict
henselian trait. Acting on coefficients and fixing the chosen
roots gives a continuous section of the residue map. All
ramification is tame in residue characteristic zero. The
decomposition group embeds as a closed subgroup of
\(G_{k(t)}\), so composition gives the asserted homomorphism.
It cannot arise from an embedding of fields: the image of
\(t\) in \(k\) would satisfy \(t-a=0\) for some \(a\in k\),
whereas a field homomorphism is injective. In particular its
image is not open, consistently with the theorem.
\end{proof}

The geometric first cohomology is a different truncation. Even
when two homomorphisms come from actual morphisms, agreement
after forgetting the arithmetic base does not recover the
morphisms. This addresses the cohomological morphism assertion
in cote~149, scan~47 (his p.~23; archive sheet~46),
at the smallest explicit example.

\begin{example}[Equal geometric cohomology and distinct arithmetic maps]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-geometric-hone}\ignorespaces
Put \(U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}\).
The two constant morphisms \(f_2,f_3:U\to U\), with values
\(2\) and \(3\), induce the same zero map on geometric
first étale cohomology with every finite constant coefficient
group. Their arithmetic fundamental-group homomorphisms are
distinct even modulo geometric inner conjugation. In fact,
their Kummer invariants are distinct at every prime and at
every positive finite prime-power level. \end{example} \sourcecredit{The inputs are \citet[Lemma~59.28.1 and following cohomology sequence]{M149StacksKummer}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-geometric-hone}\ignorespaces
Over \(\overline{\mathbb Q}\) a constant morphism factors
through the geometric point. That point has trivial
fundamental group, giving the asserted zero map. If the two
arithmetic maps were geometrically conjugate, composing them
with any rational point section of the source and then with
the coordinate \(t:U\to\mathbb G_m\) would identify the
Kummer classes of \(2\) and \(3\). At level \(\ell^r\),
their difference is the class of \(3/2\) in
\(\mathbb Q^\times/\mathbb Q^{\times\ell^r}\).
Its valuation at \(2\) is \(-1\), which is not divisible
by \(\ell^r\). The class is nonzero for every prime \(\ell\)
and every \(r\geq1\). This uses the finite Kummer sequence
\cite[Lemma~59.28.1 and following cohomology sequence]{M149StacksKummer}
and is the usual arithmetic Kummer point-separation method of
Proposition~\ref{prop-m149-point-kummer}; no open-image
assertion is being made about the constant maps.
\end{proof}

\begin{proposition}[Universal algebraic covers and common finite covers]
\leavevmode\clubpenalty=10000\relax\label{prop-m149-common-cover}\ignorespaces
Let \(U,V\) be smooth connected curves of finite type over an
algebraically closed field \(k\) of characteristic zero.
Their universal connected finite-étale covering schemes are
isomorphic as \(k\)-schemes if and only if there is a
connected curve \(W\) and finite étale surjective morphisms
\(W\to U\) and \(W\to V\). No compatibility of the initial
isomorphism with the two deck actions is assumed.
\end{proposition}
\sourcecredit{For the argument by proper descent see
\citet[ZCF8]{M149Flagged}. For the alternative using Zariski's
main theorem and the comparison of completions see
\citet[Statement D10]{IIIBKernel}.}
Grothendieck states this equivalence for anabelian curves
\cite[cote~149, scan~62]{GrothCote149}. Vakil and Wickelgren state
it for curves of positive genus
\cite[\S3.7.1, p.~509, author version p.~21]{M149VakilWickelgren}.
They indicate that it has a short proof. The following
finite-presentation argument supplies that proof and includes
the affine and genus-zero cases in the displayed statement.
It answers the commensurability assertion of cote~149,
scan~62 (his p.~30), without identifying an algebraic
universal cover with an analytic simply connected curve.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-common-cover}\ignorespaces
Choose compatible geometric base points and write
\(\widetilde U=\varprojlim U_i\) and
\(\widetilde V=\varprojlim V_j\), using pointed connected
finite étale covers. The transition maps are finite and
surjective; in particular they are affine. The limits are schemes
\cite[Lemma~32.2.2]{IIIBStacksCover}, and the levels are
quasi-compact and quasi-separated.

Suppose \(a:\widetilde U\xrightarrow{\sim}\widetilde V\)
is a \(k\)-isomorphism. Compose \(a^{-1}\) with the
projection to \(U\). The finite-presentation limit theorem,
Stacks Tag~01ZC, Proposition~32.6.1(3)
\cite{M149StacksLimits}, gives a morphism \(f:V_j\to U\)
at a finite level. Compose \(a\) with projection to \(V_j\)
and use the same theorem to obtain \(g:U_i\to V_j\).
The uniqueness part of that theorem permits an increase of
\(i\) such that
\[
                    f\circ g=p_i:U_i\longrightarrow U,
\]
where \(p_i\) is the given finite étale covering map.
Both \(f\) and \(g\) are nonconstant. A nonconstant morphism
of integral curves of finite type is quasi-finite: a
positive-dimensional fiber would contain the generic point
and make the morphism constant.

The morphism \(g\) is proper. Indeed, \(V_j\to U\) is
separated, so its graph presents \(U_i\) as a closed
subscheme of \(U_i\times_U V_j\); projection to \(V_j\)
is proper because \(U_i\to U\) is finite. Thus \(g\) is
proper and quasi-finite, hence finite by Stacks Tag~02LS,
Lemma~37.44.1 \cite{M149StacksQuasiFinite}. Its image is closed
and contains the generic point of \(V_j\), so \(g\) is
surjective.

Properness now descends to \(f\) directly. After any base
change \(U'\to U\), the inverse image under the proper
surjection \(g_{U'}\) of a closed subset of \((V_j)_{U'}\)
is closed in \((U_i)_{U'}\). Its image under \((p_i)_{U'}\)
is closed and equals the image under \(f_{U'}\) of the
original closed subset. Hence \(f\) is universally closed.
It is also separated and of finite type, so it is proper;
quasi-finiteness makes it finite.

One can also deduce the finiteness of $f$ directly from
$f g=p_i$. By Zariski's main theorem
\cite[Lemma~37.43.3]{IIIBStacksCover} the quasi-finite separated
map $f$ factors as an open immersion $V_j\subset T$ followed by
a finite map $T\to U$. Take the reduced closure of $V_j$ in $T$.
Then $U_i\to V_j\to T$ has closed image by the same graph
argument, since $T$ is separated over $U$. Its image is dense
and contained in $V_j$. Thus $V_j=T$ and $f$ is finite.

At closed points of smooth curves the ramification indices
of finite maps multiply. Their product for \(fg=p_i\) is
one. Since \(g\) is surjective, every ramification index of
\(f\) is therefore one. Residue extensions are separable,
and the finite nonconstant map between smooth curves is flat
over each local discrete valuation ring. It follows that
\(f\) is finite étale. Thus \(V_j\), with its original
finite étale map to \(V\) and its map \(f\) to \(U\), is
a common finite cover.

Conversely, let \(W\) be such a cover. Its pointed connected
finite étale covers form a cofinal system among those of
\(U\): given \(U_i\to U\), take the connected component
of \(W\times_U U_i\) containing the compatible base point.
It is finite étale and surjective over both connected
curves. The same construction applies over \(V\).
Consequently the three universal covering schemes identify
with the same inverse limit. This proves the converse.
\end{proof}

\subsection{An explicit higher-dimensional obstruction}

Mochizuki already gives the general obstruction: a smooth ample
hyperplane section of a smooth proper variety of dimension at least
three can have the same fundamental group as the ambient variety.
He explicitly allows the ambient variety to be a product of proper
hyperbolic curves \cite[Remark after Theorem~17.1, author p.~88]{M149MochizukiLocal}.
The following coefficient choice makes that example completely
explicit. Its general mechanism is Mochizuki's; the coefficients and the smoothness of the specified polynomial are checked here. The short determinant argument below
also proves smoothness of its base divisor directly.

\begin{example}[A surface and a threefold with the same arithmetic group]
\leavevmode\clubpenalty=10000\relax\label{ex-m149-hyperplane}\ignorespaces
Let \(C/\mathbb Q\) be the smooth proper curve
\(y^2=x^5-x\), and let \(q:C\to\mathbb P^1\) be its
coordinate double cover. On \((\mathbb P^1)^3\), with
coordinates \([u_j:v_j]\), put
\[
\begin{split}
 F={}&v_1v_2v_3+7u_1v_2v_3+3v_1u_2v_3+2v_1v_2u_3\\
 &+13u_1u_2v_3+11u_1v_2u_3+5v_1u_2u_3+19u_1u_2u_3.
\end{split}
\]
Set \(X=C^3\) and \(S=(q^3)^{-1}V(F)\).
Then \(S\) is a smooth projective geometrically connected surface,
and the closed immersion \(S\hookrightarrow X\) induces
an isomorphism
\[
                       \pi_1(S)\xrightarrow{\sim}\pi_1(X)
\]
over \(G_{\mathbb Q}\). The threefold \(X\) is a product
of proper hyperbolic curves. No dominant morphism \(S\to X\)
exists, so this open arithmetic homomorphism cannot be induced by
a dominant morphism to the higher-dimensional target. \end{example} \sourcecredit{The inputs are \citet[Lemma~30.17.2, Tag~0B5V]{M149StacksAmple}; \citet[reprint p.~120; original margin p.~152]{M149SGA2}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-m149-hyperplane}\ignorespaces
The polynomial \(x^5-x\) has five distinct roots and cannot be
a square over \(\overline{\mathbb Q}(x)\). Hence the double
cover is geometrically connected. At infinity
put \(u=x^{-1}\) and \(w=y/x^3\); the equation is
\(w^2=u-u^5\), with nonzero derivative in \(u\) at the
origin. Thus the simple branch set of \(q\) is
\[
                     B=\{0,1,-1,i,-i,\infty\}.
\]
Riemann--Hurwitz gives \(2g(C)-2=2(-2)+6=2\), so
\(g(C)=2\). All local arguments in the rest of the smoothness
calculation are made over \(\overline{\mathbb Q}\).

First consider \(S_0=V(F)\subset(\mathbb P^1)^3\).
Writing the first coordinate as \([u:v]\), its equation on
the remaining two factors is
\[
 (v_2,u_2)M_1(u,v)\binom{v_3}{u_3}=0,
 \qquad
 M_1(u,v)=
 \begin{pmatrix}v+7u&2v+11u\\3v+13u&5v+19u\end{pmatrix}.
\]
The determinant is
\[
                \det M_1=-(v^2+5uv+10u^2).
\]
It has two distinct finite zeros, since its affine discriminant
is \(-15\) and its value at \([1:0]\) is \(-10\).
The matrix is never zero: its first two entries cannot vanish
simultaneously, as the two coefficient vectors have determinant
\(11-14=-3\).

Where \(M_1\) is invertible, its bilinear divisor is smooth.
At a zero of its determinant, the matrix has rank one. A point
of the bilinear divisor can have both derivatives along its two
projective factors zero only when its nonzero row and column
vectors \(a,b\) satisfy \(aM_1=0\) and \(M_1b=0\).
Indeed the value and the projective tangent derivative together
test every direction in the corresponding two-dimensional
vector space. At this pair the adjugate is
\(\operatorname{adj}(M_1)=\lambda ba\) for some
\(\lambda\ne0\). In a local coordinate \(t\) on the
first projective line, the elementary determinant derivative
identity gives
\[
 \frac{d}{dt}\det M_1
 =\operatorname{tr}\bigl(\operatorname{adj}(M_1)M_1'\bigr)
 =\lambda aM_1'b\ne0.
\]
The last inequality uses the simple zero of the determinant.
Thus the derivative transverse to the bilinear slice is nonzero
at its only possible singular point. This proves that \(S_0\)
is smooth on the entire product.

We must still account for the ramification of \(q^3\).
A branch coordinate pulls back a local parameter to a unit times
a square, so that direction has zero differential at a branch
point. An unramified direction retains a nonzero scalar multiple
of its downstairs differential. The calculation therefore has
four cases, according to the number of coordinates in \(B\).
If no coordinate is in \(B\), smoothness follows from the
preceding smoothness of \(S_0\).

If precisely one coordinate is in \(B\), restrict that
coordinate to \([u:v]\). In the order \((v,u)\) on each
of the other two factors the other matrix pencils are
\[
 M_2(u,v)=\begin{pmatrix}v+3u&2v+5u\\7v+13u&11v+19u\end{pmatrix},
 \qquad
 M_3(u,v)=\begin{pmatrix}v+2u&3v+5u\\7v+11u&13v+19u\end{pmatrix}.
\]
Direct multiplication gives the complete determinant table
\[
\begin{array}{c|rrrrrr}
 [u:v]&[0:1]&[1:1]&[-1:1]&[i:1]&[-i:1]&[1:0]\\\hline
 \det M_1&-1&-16&-6&9-5i&9+5i&-10\\
 \det M_2&-3&-20&-2&5-9i&5+9i&-8\\
 \det M_3&-8&-48&-2&9-23i&9+23i&-17.
\end{array}
\]
Every entry is nonzero. An invertible bilinear form has a
nonzero derivative in one of its two projective directions at
each zero, and here both directions are unramified. Hence the
pullback divisor is smooth in this case.

For the remaining cases we give all values of \(F\) on
\(B^3\). Finite branch values use \([a:1]\), and infinity
uses \([1:0]\). In each table the first coordinate is fixed,
rows index the second and columns the third, in the displayed
order. These exact Gaussian-integer values follow by substituting
in the eight homogeneous monomials of \(F\).
\paragraph{First coordinate \(0\).}
Rows give the second coordinate and columns the third.
\[
\begin{array}{c|rrrrrr}
&0&1&-1&i&-i&\infty\\\hline
0&1&3&-1&1+2i&1-2i&2\\
1&4&11&-3&4+7i&4-7i&7\\
-1&-2&-5&1&-2-3i&-2+3i&-3\\
i&1+3i&3+8i&-1-2i&-4+5i&6+i&2+5i\\
-i&1-3i&3-8i&-1+2i&6-i&-4-5i&2-5i\\
\infty&3&8&-2&3+5i&3-5i&5\\
\end{array}
\]
\paragraph{First coordinate \(1\).}
Rows give the second coordinate and columns the third.
\[
\begin{array}{c|rrrrrr}
&0&1&-1&i&-i&\infty\\\hline
0&8&21&-5&8+13i&8-13i&13\\
1&24&61&-13&24+37i&24-37i&37\\
-1&-8&-19&3&-8-11i&-8+11i&-11\\
i&8+16i&21+40i&-5-8i&-16+29i&32+3i&13+24i\\
-i&8-16i&21-40i&-5+8i&32-3i&-16-29i&13-24i\\
\infty&16&40&-8&16+24i&16-24i&24\\
\end{array}
\]
\paragraph{First coordinate \(-1\).}
Rows give the second coordinate and columns the third.
\[
\begin{array}{c|rrrrrr}
&0&1&-1&i&-i&\infty\\\hline
0&-6&-15&3&-6-9i&-6+9i&-9\\
1&-16&-39&7&-16-23i&-16+23i&-23\\
-1&4&9&-1&4+5i&4-5i&5\\
i&-6-10i&-15-24i&3+4i&8-19i&-20-i&-9-14i\\
-i&-6+10i&-15+24i&3-4i&-20+i&8+19i&-9+14i\\
\infty&-10&-24&4&-10-14i&-10+14i&-14\\
\end{array}
\]
\paragraph{First coordinate \(i\).}
Rows give the second coordinate and columns the third.
\[
\begin{array}{c|rrrrrr}
&0&1&-1&i&-i&\infty\\\hline
0&1+7i&3+18i&-1-4i&-10+9i&12+5i&2+11i\\
1&4+20i&11+50i&-3-10i&-26+27i&34+13i&7+30i\\
-1&-2-6i&-5-14i&1+2i&6-9i&-10-3i&-3-8i\\
i&-12+10i&-29+26i&5-6i&-28-7i&4+27i&-17+16i\\
-i&14+4i&35+10i&-7-2i&8+25i&20-17i&21+6i\\
\infty&3+13i&8+32i&-2-6i&-16+18i&22+8i&5+19i\\
\end{array}
\]
\paragraph{First coordinate \(-i\).}
Rows give the second coordinate and columns the third.
\[
\begin{array}{c|rrrrrr}
&0&1&-1&i&-i&\infty\\\hline
0&1-7i&3-18i&-1+4i&12-5i&-10-9i&2-11i\\
1&4-20i&11-50i&-3+10i&34-13i&-26-27i&7-30i\\
-1&-2+6i&-5+14i&1-2i&-10+3i&6+9i&-3+8i\\
i&14-4i&35-10i&-7+2i&20+17i&8-25i&21-6i\\
-i&-12-10i&-29-26i&5+6i&4-27i&-28+7i&-17-16i\\
\infty&3-13i&8-32i&-2+6i&22-8i&-16-18i&5-19i\\
\end{array}
\]
\paragraph{First coordinate \(\infty\).}
Rows give the second coordinate and columns the third.
\[
\begin{array}{c|rrrrrr}
&0&1&-1&i&-i&\infty\\\hline
0&7&18&-4&7+11i&7-11i&11\\
1&20&50&-10&20+30i&20-30i&30\\
-1&-6&-14&2&-6-8i&-6+8i&-8\\
i&7+13i&18+32i&-4-6i&-12+24i&26+2i&11+19i\\
-i&7-13i&18-32i&-4+6i&26-2i&-12-24i&11-19i\\
\infty&13&32&-6&13+19i&13-19i&19\\
\end{array}
\]
Every entry is nonzero; the smallest squared complex norm is
\(1\). Thus \(S\) has no point with three ramified
coordinates. If exactly two coordinates are ramified, their
restriction leaves a homogeneous linear form in the third
coordinate. This form cannot vanish identically, since its six
branch values just listed are nonzero. Its unique zero is simple
and is not a branch value. The third direction is unramified,
so its derivative is nonzero at every point of \(S\) in this
last case. This proves geometric smoothness of \(S\).
It is nonempty, for the base point \((0,0,-1/2)\) lies on
\(S_0\) and has preimages under the finite surjective map
\(q^3\).

The line bundle
\((q^3)^*\mathcal O(1,1,1)\) on the smooth projective
threefold \(X\) is ample, since finite pullback preserves
ampleness \cite[Lemma~30.17.2, Tag~0B5V]{M149StacksAmple}.
Its nonzero section defines the effective Cartier
divisor \(S\). Apply SGA~2, Exposé~XII, Corollary~3.5
\cite[reprint p.~120; original margin p.~152]{M149SGA2}.
At every closed point of the threefold the regular local ring
has depth three. Along the divisor the required depth bound is
therefore satisfied; away from it, regularity gives the purity
hypothesis in that corollary. The preceding effective Lefschetz
and purity results are the named human inputs to the corollary,
whose complete short proof supplies the present application.
It follows that \(S_{\overline{\mathbb Q}}\) is connected
and
\[
 \pi_1(S_{\overline{\mathbb Q}})
       \xrightarrow{\sim}\pi_1(X_{\overline{\mathbb Q}}).
\]
Both varieties are smooth and geometrically connected over
\(\mathbb Q\). The induced morphism of their fundamental
exact sequences is an isomorphism on the geometric kernels
and the identity on \(G_{\mathbb Q}\), so it is a bijection
on the middle profinite groups. A continuous bijection between
profinite groups is a topological isomorphism. Finally a nonzero
Cartier divisor in a threefold has dimension two, which rules out
any dominant morphism from \(S\) to \(X\).
\end{proof}

\chapter[Fermat sections: Steklov and Stoll]{Fermat sections from Steklov's method and Stoll's descent}
\label{chap-c2-fermat-sections}
\begin{readerhead}
\rhitem{The question.}
Grothendieck asks which splittings of the full extension
come from infinity \cite[cote~140-4, \S51.16, scans~171--178]{GrothCote140-4}.
His two-coordinate quotient forgets information even about the cusps
(p.~\pageref{sec-iiib-fermat-torus}).
Let \(F_n\colon X^n+Y^n+Z^n=0\), and let \(U_n\) be
\(F_n\) minus the points with \(XYZ=0\). For odd \(n\ge3\) the curve \(U_n\) has no rational point and three
rational cusps. If the conjecture holds, every section of \(\pi_1(U_n)\to G_{\mathbb Q}\) lies in one of the
three packets. The chapter first proves this for Selmer sections,
then passes to all full sections using an explicit local input.

\rhitem{What it proves.}
For every odd \(n\ge3\), the Selmer sections of \(U_n\) are exactly the sections of the three packets, and each
packet is a torsor under \(\widehat{\mathbb Q^\times}\) (Theorem~\tref{thm-fermat-main}). For the classical
curves \(X^n+Y^n=Z^n\) the same holds for every \(n\ge3\), with three or four packets
(Theorem~\tref{thm-fermat-classical}). For even \(n\ge2\) the
all-plus curve \(U_n\) has no real point or real cusp. This excludes
Selmer sections. A quotient with geometric kernel of order two
already rules out every full section
(Corollary~\tref{cor-fermat-modular-even} and
p.~\pageref{sec:iiib-even-class}). The argument for primes \(\ell\ge5\)
pulls the Legendre family back to \(U_n\).
At a cusp the Tate parameter is computed (Proposition~\tref{prop-fermat-cusp-class}); for a prime \(\ell\ge5\)
the representation modulo \(\ell\) of a Selmer section of \(U_\ell\) is reducible
(Proposition~\tref{prop-fermat-reducible}); together with the points of order two this gives a neighborhood of
the section that maps to the modular curve \(X_0(4\ell)\) (Proposition~\tref{prop-fermat-fourlevel}), whose genus
\((\ell-3)/2\) is positive also for \(\ell=5\) (Lemma~\tref{lem-fermat-modulargenus}); Stoll's theorem then gives
a rational point or a cusp, and Mazur's theorem excludes the point. The exponents \(3\) and \(4\) use the
elliptic curves of conductors \(27\) and \(32\) (Propositions~\tref{prop-fermat-cubic}
and~\tref{prop-fermat-quartic}).

For a proper curve of genus at least two the image of the Selmer
sections under localization is the finite descent locus
(Proposition~\tref{prop-fermat-global}). Corollary~\tref{cor-fermat-targets}
explains when a map from the completion gives a point or a cusp.
The twist \(x^4+2y^4=3z^4\) illustrates the limit of this method.
It has a point above \(1/3\), yet every elliptic curve over \(\mathbb Q\)
to which it maps nonconstantly over \(\mathbb Q\) has positive rank
(Example~\tref{ex-fermat-twist}).

\rhitem{What it rests on.}
The method is Steklov's, who proved the theorem for prime exponents at least seven
\cite[Theorem~A and \S5]{c2fer-steklov}:
replace a section by its Legendre representation and apply modularity. The inputs are Serre's conjecture, proved
by Khare and Wintenberger with Kisin \cite{c2fer-kwone,c2fer-kwtwo,c2fer-kisin}; Stoll's theorem on finite
descent and its corollary for modular curves, with his errata \cite{sel-Stoll2007,fer-StollErrata2017}; Mazur's
theorem on rational torsion \cite{c2fer-mazur}; Stix's theorem that the packets of distinct cusps are disjoint
\cite{StixCuspidal2008}; and the real section conjecture \cite{c2fer-real}. What this chapter adds to Steklov is the
level \(4\ell\), which gives a curve of positive genus also at \(\ell=5\), and the passage to all odd and all
classical exponents. For the full Selmer argument and its
authors see \cite{IIIBFermatPaper}.

\rhitem{What the local theorem adds.}
The proper local theorem of \cite[Theorem~1.1]{fer-OpenAI2026Padic}
applies at every prime, including two. We give the preprint's proof
in Section~\tref{sec-fermat-local}. Its main step, Theorem~\tref{thm-fermat-completion},
puts the separable closure of the function field inside the completion
of the full \'etale tower for a fixed rank-one prolongation.
Cofinal compactified neighborhoods give the affine statement
(Proposition~\tref{prop-fermat-local-affine}), hence the same
classification for all full sections (Corollary~\tref{cor-fermat-all}).
A section of a quotient need not lift and the Legendre representation
may not factor through the quotient. The next chapter takes up this
separate problem.
\end{readerhead}

\providecommand{\A}{\mathbb A}
\providecommand{\G}{\mathbb G}
\providecommand{\Zhat}{\widehat{\Z}}
\providecommand{\Qbar}{\overline{\Q}}
\providecommand{\kbar}{\overline{k}}
\providecommand{\eps}{\varepsilon}
\providecommand{\et}{\'et}
\providecommand{\ab}{\mathrm{ab}}
\providecommand{\fcov}{\mathrm{f\text{-}cov}}
\providecommand{\fab}{\mathrm{f\text{-}ab}}
\providecommand{\Sel}{\mathrm{Sel}}
\providecommand{\Sec}{\operatorname{Sec}}
\providecommand{\Jac}{\operatorname{Jac}}
\providecommand{\ord}{\operatorname{ord}}
\section{Full Selmer sections of Fermat curves}\label{sec-c2fer-full}

Steklov's modular method for Selmer sections uses the Legendre family to
replace a section by a Galois representation. Refined modularity excludes
an irreducible residual representation; Stoll's finite descent theorem
then recognizes a rational point or cusp on a suitable modular cover.
The human argument is \citet[Theorem~A and Section~5]{c2fer-steklov}, in the
version of 27 November 2026. Stoll's density-one theorem and modular-curve
corollary, with his errata, supply the descent input; Mazur's torsion
theorem excludes the rational-point alternative; Stix's theorem identifies
the separate cusp packets.

The additional step here is a cyclic subgroup of order $4\ell$, obtained
from an invariant $\ell$-line and full two-torsion after a two-isogeny.
It gives a positive-genus modular target also at $\ell=5$. The cubic and
the classical quartic have elliptic targets of levels $27$ and $32$.
These are the ingredients that extend the prime-exponent statement to
every odd plus-sign exponent and every classical exponent at least three.
The proofs below include the local hypotheses and auxiliary counterexamples
needed to specify the range of the conclusions.

For an integer \(n\geq2\), let
\[
 F_n:\ X^n+Y^n+Z^n=0\ \subset\mathbf P^2_{\Q},\qquad
 U_n=F_n\setminus D_n,\qquad D_n=F_n\cap\{XYZ=0\}.
\]
The curve $F_n$ is smooth of genus $(n-1)(n-2)/2$, and $D_n$ has $3n$
geometric points. In particular \(U_n\) is hyperbolic,
including the open conic at \(n=2\). Write
$G_k=\Gal(\kbar/k)$ for the absolute Galois group of a field $k$ of
characteristic zero. A geometric base point gives the arithmetic exact sequence
\citep[Tag~0BTX]{c2fer-stacks}
\begin{equation}\label{eq-fermat-fundamental}
 1\longrightarrow\pi_1(U_{n,\Qbar})\longrightarrow\pi_1(U_n)
 \longrightarrow G_{\Q}\longrightarrow1.
\end{equation}
Every section in this section is continuous, and sections are identified up to
conjugation by the geometric fundamental group.

A rational point gives a section by functoriality. A rational boundary point
$y$ gives a decomposition group $D_{\widetilde y}$, with exact sequence
\begin{equation}\label{eq-fermat-cusp}
 1\longrightarrow I_{\widetilde y}\simeq\Zhat(1)
 \longrightarrow D_{\widetilde y}\longrightarrow G_k\longrightarrow1.
\end{equation}
A section factoring through this group is \emph{cuspidal at $y$}. Its packet
is the set of all such section classes. A nonzero rational tangent vector
splits \eqref{eq-fermat-cusp}; arbitrary cuspidal sections need not come from an
individual tangent vector.

\begin{definition}\leavevmode\clubpenalty=10000\relax\label{def-fermat-selmer}\ignorespaces
A section of a smooth geometrically connected hyperbolic curve $U/k$
over a number field $k$, with smooth proper compactification $X$, is
\emph{Selmer} if at every finite place $v$ its
restriction is the section of a point of $U(k_v)$ or a section in a
decomposition group of a point of $(X\setminus U)(k_v)$. At a real place we
require a real point section or a real cusp section. There is no additional
condition at complex places. For a proper curve take $X=U$, with empty
boundary. This definition uses the full profinite groups
and imposes no uniform finite set of places outside which all cusp
parameters must be integral or unramified.
\end{definition}

\begin{theorem}[Fermat's theorem for Selmer sections]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-main}\ignorespaces
Let $n\geq3$ be odd. Every Selmer section of \eqref{eq-fermat-fundamental} is
cuspidal. More precisely, if
\[
 y_1=(0:-1:1),\qquad y_2=(-1:0:1),\qquad y_3=(1:-1:0),
\]
then
\begin{equation}\label{eq-fermat-packets}
 \Sec(U_n/\Q)^{\Sel}=\mathcal P_{y_1}\ \coprod\
 \mathcal P_{y_2}\ \coprod\ \mathcal P_{y_3}.
\end{equation}
Each packet is naturally a torsor under
\[
 H^1(\Q,\Zhat(1))\simeq\varprojlim_m\Q^\times/(\Q^\times)^m.
\]
The inputs are the refined form of Serre's modularity theorem,
Stoll's Theorem~8.2 and Corollary~8.8 with his 2017 corrections,
Mazur's torsion theorem, and Stix's cusp-packet theorem. No local section
conjecture is an input to this assertion.
\end{theorem}

Thus the local point-or-cusp condition is enough to prove the prediction
Grothendieck attached to Fermat's theorem. The statement concerns all
cuspidal sections, including the entire Kummer completion of a tangent
parameter. It does not identify each packet with just $\Q^\times$.

For the classical sign convention the quartic supplies the remaining
exponents. Set
\[
 \overline C_n:\ X^n+Y^n=Z^n,\qquad
 C_n=\overline C_n\setminus\{XYZ=0\}.
\]
When $n$ is odd, $[X:Y:Z]\mapsto[X:Y:-Z]$ identifies $C_n$ with
$U_n$. For even $n$ these two curves have different real loci and must
be distinguished.

\begin{theorem}[Every classical Fermat exponent]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-classical}\ignorespaces
For every integer $n\geq3$, every Selmer section of $C_n/\Q$ is
cuspidal. Its Selmer section set is the disjoint union of the packets at
\[
 \begin{cases}
 (0:1:1),\ (1:0:1),\ (1:-1:0),& n\text{ odd},\\
 (0:1:1),\ (0:-1:1),\ (1:0:1),\ (-1:0:1),& n\text{ even}.
 \end{cases}
\]
Each packet is a torsor under
$H^1(\Q,\Zhat(1))\simeq\varprojlim_m\Q^\times/(\Q^\times)^m$.
The proof uses Theorem~\ref{thm-fermat-main}, the standard identification
$X_0(32)\simeq\{y^2=x^3+4x\}$, Stoll's descent theorem, and
Stix's packet theorem. It uses no local section conjecture.
\end{theorem}

The quartic contribution is an explicit application of finite descent
to its classical elliptic quotient. It gives the even-degree analogue
of Theorem~\ref{thm-fermat-main}, including all powers of two.

Theorem~\ref{thm-fermat-main} settles the point-or-cusp Selmer form of
Grothendieck's question for these curves. For full sections the
local condition follows from the proper local theorem in the preprint
\cite[Theorem~1.1]{fer-OpenAI2026Padic}, by the argument in
Section~\ref{sec-fermat-local}. This input is needed only for the
passage to arbitrary full sections. On p.~\pageref{sec-iiib-fermat-torus}
we compare the quotient in the manuscript with the intrinsic
geometric abelianization.

\begin{corollary}[Modular curves and the real obstruction]
\leavevmode\clubpenalty=10000\relax\label{cor-fermat-modular-even}\ignorespaces
If the smooth modular curve $X_1(N)/\Q$ has positive genus, every Selmer
section of $Y_1(N)/\Q$ is cuspidal at a unique rational cusp.
For every even integer \(n\geq2\), the all-plus curve \(U_n\)
has no Selmer section and no full section. Already the
arithmetic extension with geometric kernel replaced by
its abelianization modulo two has no section.
\end{corollary}
\sourcecredit{For the modular argument see
\citet[Lemma~3.18 and Proposition~3.19]{c2fer-steklov}
and \citet[\S1]{fer-StollErrata2017}. The distinction at the
real place is made in \cite[Corollary~10.1]{IIIBFermatPaper}.
For the finite quotient see \cite[E.25]{IIIBFermatTower}.}
The modular-curve conclusion includes every level of genus at least two,
as well as the positive-genus levels excluded from the list of possible
rational torsion orders. It is a consequence of Stoll's theorem and
Mazur's theorem, with the passage from finite support to cusp sections
made explicit below.

\subsection{Finite support and section neighborhoods}\label{sec-fermat-finite}

This section spells out the passage from finite adelic support to an
arithmetic decomposition group. It is the mechanism of
\citet[Lemma~3.18 and Proposition~3.19]{c2fer-steklov}, based on Stoll's
theorem. We give the argument in the form needed here, including its
behavior at a ramified boundary point and at real places.

For a smooth proper curve $X/k$ over a number field, set
\[
 X(\A_k)_\bullet=
 \prod_{v\text{ finite}}X(k_v)\times
 \prod_{v\text{ real}}\pi_0(X(k_v)).
\]
Complex factors are omitted, as required by
\citet[\S1]{fer-StollErrata2017}. The subsets
$X(\A_k)_\bullet^{\fcov}$ and
$X(\A_k)_\bullet^{\fab}$ consist of points surviving all torsors under
finite \et ale $k$-group schemes, respectively all such abelian torsors.
Survival means that some global twist of the torsor has local points
above the specified adelic point at every place. In particular
\begin{equation}\label{eq-fermat-descentinclusion}
 X(k)\subset X(\A_k)_\bullet^{\fcov}
 \subset X(\A_k)_\bullet^{\fab}.
\end{equation}

\begin{lemma}[Lifting local geometry]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-lifting}\ignorespaces
Let $k$ have characteristic zero and let $U/k$ be a smooth geometrically
connected curve, with smooth proper compactification $X$.
A point section or a cuspidal section lifts to any connected finite
\et ale section neighborhood $V\to U$ as a point section or a cuspidal
section, respectively. Its center on the smooth compactification $X_V$
is $k$-rational and maps to the original center on $X$.

If $k$ is a number field and $s$ is Selmer, every such $V$ is
geometrically connected and its lifted section is Selmer. Its local
centers belong to $X_V(\A_k)_\bullet^{\fcov}$.
More generally, if $t$ is a section of any smooth proper geometrically
connected curve $C/k$ induced locally by points, its tuple of local
centers belongs to $C(\A_k)_\bullet^{\fcov}$ and hence to
$C(\A_k)_\bullet^{\fab}$. \end{lemma}
\sourcecredit{See \citet[Tag~0BND]{c2fer-stacks},
\cite[Definitions~5.2 and~5.4, pp.~362--364]{sel-Stoll2007} and
\cite[preprint, Theorem~2.1, (iii)$\Rightarrow$(i)]{HarariStix2010}.} \begin{proof} Use the finite-cover correspondence \citep[Tag~0BND]{c2fer-stacks}.
Let $\Pi=\pi_1(U)$, $\Delta=\pi_1(U_{\kbar})$, and let the open subgroup
$H\subset\Pi$ define $V$. Choose the lift so that $s(G_k)\subset H$.
The image of $H$ in $G_k$ is therefore all of $G_k$, which is equivalent
to geometric connectedness of $V$.

For a point section over the field $k$, choose a prolongation whose
decomposition group is $s(G_k)$. Its image on $V$ is $k$-rational and
induces the lifted section. For a cusp section choose a prolongation
$\widetilde c$ whose decomposition group contains $s(G_k)$. The
intersection with $H$ maps onto $G_k$, because it contains this section.
The boundary point on $X_V$ below $\widetilde c$ is therefore rational,
and the lifted section lies in its decomposition group. Its projection
is the original center. This argument uses no local or global property
of the characteristic-zero field. Applying it over every completion
of a number field, including $\R$, proves the Selmer assertion.

Compose the lifted section with $\pi_1(V)\to\pi_1(X_V)$. At a boundary
point this kills inertia, so locally it is the point section of the
center just obtained. For a torsor $T\to X_V$ under a finite \et ale
$k$-group scheme $G$, restrict the action on its geometric fiber along
this global section. The resulting $G$-torsor $A/k$ has at each place
the same class as the fiber of $T$ above the local center. Hence the
twist $\operatorname{Isom}_G(A_{X_V},T)$ has a local point above every
center. This construction also works for noncommutative $G$ and proves
survival of every finite torsor. The same construction applied directly
to the section $t$ of the proper curve $C$ proves the final assertion,
without any affine lifting assumption. Properness supplies the adelic
condition at all finite places.
\end{proof}

\begin{lemma}[Finite support]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-finite-support}\ignorespaces
Let $U/k$ be a smooth geometrically connected affine curve whose smooth
proper compactification $X$ has genus at least one. Let $s$ be Selmer.
Suppose there is a finite reduced subscheme $Z\subset X$ such that its
local centers belong to $Z(k_v)$ at a density-one set of finite places.
Then $s$ is the section of a point of $U(k)$, or is cuspidal at a point
of $(X\setminus U)(k)$. Its center belongs to $Z(k)$; in particular,
boundary support alone forces cuspidality. \end{lemma}
\sourcecredit{For finite support see
\cite[Theorem~8.2, pp.~383--384]{sel-Stoll2007} and
\cite[preprint, Theorem~4 and Corollary~5, p.~5]{StixBirational2015}.
The other inputs are \citet[Expos\'e~XIII, Corollaire~2.12]{SGA1}; \citet[Tag~0C1D]{c2fer-stacks}; \citet[\S3]{fer-StollErrata2017}; \citet[Tag~0BUA]{c2fer-stacks}.} \begin{proof} The geometric group $\Delta$ is topologically finitely generated
\citep[Expos\'e~XIII, Corollaire~2.12]{SGA1}.
For every characteristic open subgroup $N\subset\Delta$, put
$H_N=N\,s(G_k)$. This is an open subgroup of $\Pi$, and the corresponding
cover $U_N\to U$ is geometrically connected. These covers are cofinal
among the finite section neighborhoods: given an open subgroup
containing $s(G_k)$, take a characteristic open subgroup inside its
intersection with $\Delta$. Their compactifications $X_N$ have genus
at least one by Riemann--Hurwitz \citep[Tag~0C1D]{c2fer-stacks}.

By Lemma~\ref{lem-fermat-lifting}, $X_N$ has an adelic point surviving finite
descent. At the specified density-one set, its centers lie in the finite
inverse image $Z_N$ of $Z$. Stoll's Theorem~8.2 therefore gives a
$k$-point of $Z_N$. This application uses only finite places. In
particular it makes no claim that a chosen real connected component
has a point in a prescribed scheme-theoretic fiber; that is the issue
corrected in \citet[\S3]{fer-StollErrata2017}.

The finite sets $Z_N(k)$ are nonempty and form an inverse system under
the transition morphisms. Its inverse limit is nonempty. Indeed, for
any finite collection of levels, a common refinement supplies a point
compatible with all transition conditions involving those levels;
compactness of the product of the finite sets then gives a point
$(z_N)_N$ in the inverse limit. Its image $z$ on $X$ is rational.

For completeness, interpret this limit in the geometric cover tower.
The section $s$ identifies $\Pi$ with $\Delta\rtimes G_k$. The geometric
cover with group $N$ acquires its $k$-structure from this action; its
compactified fiber above $z$ consists of the $N$-orbits of geometric
prolongations of $z$. A rational $z_N$ is an $s(G_k)$-fixed such orbit.
A compatible system of these orbits is a prolongation $\widetilde z$
in the full compactified geometric tower, fixed by $s(G_k)$. One may
also see the last assertion by taking the inverse limit of the finite
orbit sets: the action commutes with every transition map, and
characteristic open subgroups form a basis at the identity.

The stabilizer of $\widetilde z$ in $\Pi$ is its decomposition group
$D_{\widetilde z}$ \citep[Tag~0BUA]{c2fer-stacks}. Thus
$s(G_k)\subset D_{\widetilde z}$. If $z\in U(k)$, this decomposition
group maps isomorphically to $G_k$ and the section is the point section.
If $z\in X\setminus U$, it is a cusp section. At a cusp the conclusion
is containment of the section in the decomposition group; the
nontrivial cusp inertia is not contained in the section.
\end{proof}

\begin{corollary}[A map to a curve controlled by descent]\leavevmode\clubpenalty=10000\relax\label{cor-fermat-descent-map}\ignorespaces
In the setting of Lemma~\ref{lem-fermat-finite-support}, suppose there is a
nonconstant morphism $f:X\to W$ to a smooth proper curve such that
\[
 W(\A_k)_\bullet^{\fab}=W(k).
\]
Then every Selmer section of $U$ is a point section or a cusp section.
\end{corollary}
\begin{proof}
The centers in $X(\A_k)_\bullet^{\fcov}$ from
Lemma~\ref{lem-fermat-lifting} map into $W(\A_k)_\bullet^{\fab}$: pull back
every torsor on $W$. They therefore map to a single point $w\in W(k)$.
At each finite place their centers lie in the finite fiber $f^{-1}(w)$.
Apply Lemma~\ref{lem-fermat-finite-support} to its reduction.
\end{proof}

\subsection{Which adelic points come from sections?}
\label{sec-fermat-global}

For a smooth proper geometrically connected curve $C/k$ of genus
at least two over a number field, two questions intervene. Which
tuples of local points come from one global section? When is the
section itself induced by a rational point? Harari and Stix explain
how the local section conjecture bears on the first question
\cite[preprint, remark~(2) after Theorem~4.1, p.~17]{HarariStix2010}.
For the passage to the second see Stoll
\cite[Remark~8.9, p.~386]{sel-Stoll2007}, Stix
\cite[preprint, (2.1), pp.~4--5]{StixBirational2015} and the argument with
the local theorem in \cite[\S8, pp.~19--21]{fer-OpenAI2026Padic}.

\begin{proposition}[Image of localization]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-global}\ignorespaces
At finite places record the local points of a Selmer section of
$C$, and at real places their connected components. Then
\[
 \operatorname{loc}\bigl(\Sec(C/k)^{\Sel}\bigr)
           = C(\A_k)_\bullet^{\fcov}.
\]
Every ordinary adelic representative of such a tuple is orthogonal
to $\operatorname{Br}C$ and survives descent by torsors under
linear algebraic groups. If the displayed set equals the diagonal
$C(k)$, the map $C(k)\to\Sec(C/k)^{\Sel}$ is bijective.
With Theorem~\ref{hyp-fermat-local} all these conclusions apply
to the full section set.
\end{proposition}
\begin{proof}
At a finite place distinct points give distinct sections by the
Jacobian Kummer map. Indeed, use one point as origin for the
Abel--Jacobi embedding. The difference of two points giving the
same section would be divisible by every integer in the local
Jacobian, hence zero by the finite quotients of this profinite
group. The local Jacobian is compact by properness and totally
disconnected in local coordinates. The stabilizers of clopen
neighborhoods of zero are open subgroups contained in those
neighborhoods. A point divisible by every integer dies in each
resulting finite quotient. At a real place Mochizuki's theorem gives precisely one
class for each connected component
\cite[author version, Corollary~3.13, p.~26]{IIIBMochizuki2003}.
Thus the assignment is well defined. One inclusion follows
from Lemma~\ref{lem-fermat-lifting}.

For the other, choose any representative $(P_v)$, including any
complex points. Properness makes it adelic. If $T$ is a torsor
under a finite $k$-group scheme $G$, lifting to a single twist
means that $([T_{P_v}])_v$ comes from $H^1(k,G)$. This is the
fiber description of twisting in
\cite[Definitions~5.2 and~5.4, pp.~362--364]{sel-Stoll2007}.
The class is constant along a real component by path lifting on
the finite \'etale cover, and is trivial at a complex place.
Consequently the criterion holds for our representatives and for
every $G$, including nonconstant, nonabelian groups and torsors
with disconnected geometric total space. Apply Harari--Stix
\cite[preprint, Theorem~2.1 and following remark~(1), pp.~11--12]{HarariStix2010}
with their $U=1$ and $S=\varnothing$. Their implication
(i)$\Rightarrow$(iii) interpolates the point sections by one
global section, up to \emph{geometric} conjugation at each place.
This last qualification matters. In their Proposition~1.6 the
endomorphism of $G_k$ induced by an interpolating homomorphism
is an automorphism by density of the local conjugates.
Precomposing by its inverse corrects the projection and absorbs
the arithmetic parts of the local conjugators. This gives
the stated equality of images, as in
\cite[preprint, before Theorem~B, p.~2]{IIIBBettsStix}.

For the Brauer--Manin assertion, abelianize the geometric kernel.
Survival of all finite abelian torsors suffices on a curve by
Stoll \cite[Corollary~7.3, p.~379]{sel-Stoll2007}.
See \cite[preprint, Corollary~3.1, p.~13]{HarariStix2010},
where Harari and Stix also credit Colliot-Th\'el\`ene and Wittenberg.
For linear descent follow their Theorem~4.1, pp.~16--17.
On twisting any finite torsor by its pullback along the section,
the isomorphism identifying that pullback with the geometric
fiber gives a point fixed by the section. Its geometric connected
component descends to $k$, since the section projects onto $G_k$.
The component is a finite \'etale neighborhood carrying a lift of
the section. At each place the conjugacy with the section of
$P_v$ gives a point above that very $P_v$ inducing the lift.
The Brauer--Manin assertion on this component gives a
Brauer--Manin lift to the twist, by functoriality.

This is the \'etale Brauer--Manin condition. In particular, if
one needs a geometrically connected torsor as in Demarche's
Lemma~4, the stabilizer of the chosen \emph{geometric} component
acts simply transitively on its fibers. Indeed two points of the
component in a geometric fiber differ by a unique translation,
and that translation carries the component to itself. This
stabilizer descends with the component. Taking an arbitrary
$k$-connected component before twisting would lack this justification,
as Moret-Bailly's example in \cite[\S2]{fer-StollErrata2017} shows.
Demarche's theorem now applies to the smooth projective
geometrically integral curve \cite[Th\'eor\`eme~1, Lemme~4 and
Proposition~5, pp.~242--245]{IIIBDemarche}. It supplies an
\emph{ordinary adelic} lift on some twist of each linear torsor,
even though the latter need not be proper.

Finally suppose the tuple is diagonal, given by $P\in C(k)$.
Choose $P$ at every infinite place as well. This gives the common
finite support $\{P\}$, so Stix
\cite[preprint, Corollary~5, p.~5]{StixBirational2015}
makes the section a point section. There are no cusps. Injectivity
at one finite place identifies the point with $P$.
This step would not follow simply from knowing the image of
localization. For the last assertion apply
Proposition~\ref{prop-fermat-local-affine}.
\end{proof}

\paragraph{Finite image at one place.}
If $k$ contains no CM subfield, Betts and Stix
\cite[preprint, Definition~1.1 and Theorem~A, p.~1]{IIIBBettsStix}
prove that for each fixed finite $v$ only finitely many $P_v$
occur. Equivalently, the finite descent locus has finite projection
at $v$ (their Theorem~B). Their restriction argument identifies the degree-zero and
degree-one \'etale cohomology pulled back along the section with
those of the local fibers, including the pairing. This puts
$P_v$ in the Lawrence--Venkatesh locus for the abelian-by-finite
family used in their finiteness argument
\cite[preprint, Theorems~6.5 and~7.1, Proposition~7.2]{IIIBBettsStix}.
The finite sets can vary with $v$. Even a single point over $k_v$
can have generic image on $C$ over $k$. The finite support in
Stix's argument must be a single finite subscheme over $k$
\cite[discussion before D.22]{IIIB149Push}.

\begin{corollary}[Targets for descent]\leavevmode\clubpenalty=10000\relax\label{cor-fermat-targets}\ignorespaces
Let $V/k$ be a smooth geometrically connected hyperbolic curve
over a number field, with smooth completion $C$.
Each of the following conditions suffices for every Selmer
section of $V$ to be a point section or a cusp section.
\begin{enumerate}
\item $C$ maps nonconstantly over $k$ to an abelian variety $A$
with $A(k)$ finite and $\Sha(A/k)_{\mathrm{div}}=0$.
\item $C$ has positive genus and its Jacobian satisfies the same
two conditions.
\item $k=\Q$ and $C$ maps nonconstantly over $\Q$ to a standard
modular curve $X_0(N)$ or $X_1(N)$ of positive genus.
\end{enumerate}
Using Theorem~\ref{hyp-fermat-local}, this holds for all full
sections of $V$. If $V$ is proper only the point alternative occurs.
\end{corollary}
\sourcecredit{See \cite[Corollaries~8.3--8.5, pp.~20--21]{fer-OpenAI2026Padic}
for proper curves and \cite[D.22]{IIIB149Push} for the argument
with punctures and selected lifts.}
\begin{proof}
In each case $C$ has positive genus. In the first case, a
nonconstant map from a genus-zero curve to an abelian variety is
impossible by the universal property of the Jacobian after base
change to $\kbar$. In the third use Riemann--Hurwitz.
Write $\Sha_{\mathrm{div}}$ for the maximal divisible subgroup
of the Tate--Shafarevich group. Stoll
\cite[Corollary~6.2, p.~374]{sel-Stoll2007}
identifies $A(\A_k)_\bullet^{\fab}$ with $A(k)$ under the first
hypothesis. Pulling torsors back shows that any surviving tuple
on $C$ maps to a single $a\in A(k)$. Its finite components
therefore lie in the finite fiber over $a$. By
\cite[Theorem~8.2, pp.~383--384]{sel-Stoll2007} the tuple is diagonal.
This is the argument of Stoll's Proposition~8.5 and Theorem~8.6
with Corwin's observation \cite[\S3]{fer-StollErrata2017}.
One needs the fiber condition only at a density-one set of finite
places. A prescribed real component need not meet that fiber
by virtue of its image component alone.

In the Jacobian case use \cite[Corollaries~6.6 and~8.1]{sel-Stoll2007}.
If a tuple survives abelian descent, the class of $\operatorname{Pic}^1_C$
lies in the divisible subgroup and hence vanishes. A rational
divisor \emph{class} of degree one now gives the embedding into
the Jacobian. This argument requires no initial rational point
on $C$. The correction in \cite[\S2(6)]{fer-StollErrata2017}
preserves the assertion for these torsors.
For the modular curves use Stoll
\cite[Corollary~8.8, p.~385]{sel-Stoll2007}. In his proof, a
nonconstant map to a modular abelian variety of analytic rank
zero comes from Mazur's prime-level factors or Stein's tables at
the remaining minimal levels, with the degeneracy maps to pass
to higher levels. Corollary~6.3 there uses Kolyvagin and
Kolyvagin--Logach\"ev for the finiteness of both groups.
The same finite-fiber argument applies.

In all three cases $C(\A_k)_\bullet^{\fab}=C(k)$.
Apply Proposition~\ref{prop-fermat-global} for proper $V$ and
Corollary~\ref{cor-fermat-descent-map} with the identity on $C$
for affine $V$. The assertion for full sections follows as before.
\end{proof}

In the first case over $\Q$, an elliptic target $E$ suffices if
$\Sel_{p^\infty}(E/\Q)$ has $\Z_p$-corank zero at one prime $p$.
Here one needs more than vanishing of the $p$-primary divisible
part. OpenAI's Selmer converse
\cite[Theorem~1.1, p.~3]{ser-OpenAISelmer2026}
gives rank zero and finiteness of the \emph{entire}
Tate--Shafarevich group. This is the particular preprint input
to \cite[Corollary~8.4]{fer-OpenAI2026Padic}. It also follows
from \cite[Theorem~1.1]{ser-OpenAIBSD2026}.

It suffices for a section to lift to one finite \'etale
neighborhood satisfying the corollary. Push its point section
down, or map its cusp decomposition group to the one below.
The extended finite map of completions sends boundary to boundary,
since the neighborhood is already finite over the open curve.
The existence of a suitable map from a particular twist needs
its own proof.

\begin{example}[A quartic twist with no elliptic target of rank zero]
\leavevmode\clubpenalty=10000\relax\label{ex-fermat-twist}\ignorespaces
The fourth-power cover of the line minus $0,1,\infty$ can have a
rational point above a specified value of $t$ and still fail the
target test in Corollary~\ref{cor-fermat-targets}. In the example of
\cite[D.21]{IIIB149Push} take
\[
 C\colon x^4+2y^4=3z^4,\qquad P=(1:1:1).
\]
On $xyz\ne0$ the two coordinates on the base are
$t=x^4/(3z^4)$ and $1-t=2y^4/(3z^4)$. Adjoining fourth roots
of $3t$ and $3(1-t)/2$ gives a finite \'etale cover there. The section
of $1/3$ lifts by $P$. The projective quartic is smooth by the
partial derivatives, hence has genus three.

Write $\tau_i$ for the involution changing the sign of coordinate
$i$. The three quotients are instances of the construction in
Proposition~\ref{prop-selmer-general-quartic-cover}.
For each row of the table, $u,v$ generate the fixed field of
$\tau_i$ and $v^2=a u^4+b$. Indeed only the square root giving the
coordinate with changed sign is still to be adjoined.
\[
\begin{array}{c|cc|rr|r|c}
 i&u&v&a&b&ab&(X,Y)(P)\\ \hline
 x& y/z&x^2/z^2   &-2&3&-6 &(-2,-2)\\
 y& x/z&2y^2/z^2  &-2&6&-12&(-2,-4)\\
 z& x/y&3z^2/y^2  & 3&6&18 &(3,9)
\end{array}
\]
The four branch points give genus one. In each row
\[
 X=a u^2,\qquad Y=a u v,\qquad E_i\colon Y^2=X^3+abX
\]
give a nonconstant map from the quotient to $E_i$. The equation
follows by substitution, and a generic fiber has two points, one
for each choice of $u$. The map extends over the complete smooth
models. Taking the image of $P$ on the quotient as origin and
translating the target accordingly gives a degree-two isogeny.
In the last row one may instead divide the original quartic by
$3$. The model with coefficients $1/3,2/3$ then has $X,Y$
equal to the last row's coordinates divided by $9,27$ respectively.

All three points in the last column, in the coordinates
\emph{before} translation, have infinite order. For $c=ab$ count
the solutions by adding $1+\bigl(\frac{u^3+cu}{p}\bigr)$ for
$0\le u<p$ and adding one for infinity. The indicated primes are
good since the discriminant is $-64c^3$.
\[
\begin{array}{c|rr|rr}
 &p&\#E_i(\mathbb F_p)&q&\#E_i(\mathbb F_q)\\ \hline
 x&5&8 &13&18\\
 y&5&10& 7& 8\\
 z&5&10& 7& 8
\end{array}
\]
Use injectivity of reduction on prime-to-residue-characteristic
torsion \cite[II, Proposition~5.4 and Corollary~5.7, p.~66]{sel-MilneEC2}.
In every row the count at $q$ is prime to $p$, and the count at
$p$ is prime to $q$. All remaining torsion has order dividing the
greatest common divisor, which is two. Each point has $Y\ne0$.

Why do the three quotients suffice? The group of projective sign
changes has order four. Its quotient has coordinates
$x^2/z^2,y^2/z^2$ on the conic $r^2+2s^2=3$. The Jacobian of
the conic is zero, so pushing forward and pulling back divisors
gives
\[
 1+\tau_x+\tau_y+\tau_z=0\quad\text{on }J=\Jac(C).
\]
Here the sum over the group counts each point with its ramification
multiplicity. Thus $(1+\tau_i)/2$ are pairwise orthogonal idempotents
summing to $1$ in $\operatorname{End}(J)\otimes\Q$. For the quotient
map $\pi_i$, the two norm identities
$\pi_i^*\pi_{i*}=1+\tau_i$ and $\pi_{i*}\pi_i^*=2$ show that
the images up to isogeny are the three quotient Jacobians. Hence
$J$ is $\Q$-isogenous to $E_x\times E_y\times E_z$.

Translate any nonconstant map from $C$ to an abelian variety $A$
over $\Q$ to send $P$ to zero. By the universal property
\cite[Proposition~6.1, pp.~19--20]{MilneJacobian}, it induces a
nonzero homomorphism $J\to A$. Its composite with the isogeny from
the product is nonzero on at least one elliptic factor. That
restriction has finite kernel, so $A(\Q)$ is infinite. In particular
every elliptic target has positive rank. Nor can $C$ map
nonconstantly to a standard positive-genus $X_0(N)$ or $X_1(N)$
over $\Q$. Such a map would be surjective, and composing with
the map to a modular abelian variety of analytic rank zero in
Stoll's proof \cite[Corollaries~6.3 and~8.8, pp.~374, 385]{sel-Stoll2007}
would contradict the same argument. This leaves open the use of
a further cover. It requires no determination of the three exact
ranks or of the Tate--Shafarevich groups.
\end{example}

\subsection{The Tate parameter at the boundary}\label{sec-fermat-cusp}

The local calculation in this section retains the constant that ramification
alone does not control. Let
$T=\mathbf P^1\setminus\{0,1,\infty\}$ and let
\[
 E_\lambda:\quad y^2=x(x-1)(x-\lambda)
\]
be its Legendre elliptic scheme. Its invariants are
\begin{equation}\label{eq-fermat-legendre}
 \begin{split}
 \Delta(E_\lambda)&=16\lambda^2(1-\lambda)^2,\\
 c_4(E_\lambda)&=16(\lambda^2-\lambda+1),\\
 j(\lambda)&=256\frac{(\lambda^2-\lambda+1)^3}
                         {\lambda^2(1-\lambda)^2}.
 \end{split}
\end{equation}
The morphism $U_n\to T$ used throughout is
$\lambda=-(X/Z)^n$; the equation of $F_n$ gives
$1-\lambda=-(Y/Z)^n$.

\begin{lemma}[The constant in a formal Kummer class]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-kummer}\ignorespaces
Let $k$ have characteristic zero, let $t$ be a parameter at a rational
boundary point, and suppose $q=a t^e h(t)$ with $a\in k^\times$,
$e\in\Z$, and $h(t)\in1+t k[[t]]$. For any section $s$ of the
punctured local fundamental group,
\begin{equation}\label{eq-fermat-kummer}
 \kappa(q)(s)=\kappa(a)+e\,\kappa(t)(s)
       \quad\text{in }H^1(k,\Zhat(1)).
\end{equation}
Here $\kappa$ denotes the multiplicative Kummer map, written additively.
In characteristic $p>0$, the same identity holds for the prime-to-$p$
Kummer completion. \end{lemma} \sourcecredit{The inputs are \citet[Section~10.153, Definition~10.153.1 and Lemmas~10.153.2, 10.153.9]{c2fer-stacks}.} \begin{proof} For every positive integer $m$, the binomial expansion, equivalently
Hensel's lemma, gives an $m$th root of $h(t)$ in $1+t k[[t]]$ \citep[Section~10.153, Definition~10.153.1 and Lemmas~10.153.2, 10.153.9]{c2fer-stacks}.
Consequently $[q]=[a]+e[t]$ in the $m$th Kummer quotient.
Pullback along $s$ and passage to the compatible inverse limit prove
\eqref{eq-fermat-kummer}. The argument is equally valid in the punctured
henselian local scheme, whose finite tame covers in characteristic
zero have the same parameter and residue-field description.
In characteristic $p>0$, for each $m$ prime to $p$, the polynomial
$Y^m-h(t)$ has the simple root $1$ modulo $t$. Hensel lifting gives
its unique root congruent to $1$, compatible as $m$ varies under
divisibility. The identical argument gives the prime-to-$p$ assertion.
\end{proof}

\begin{proposition}[Cuspidal Legendre class]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-cusp-class}\ignorespaces
At every geometric cusp of $F_n$, over any characteristic-zero field
over which that cusp is rational, a parameter $t$ can be chosen so that
\begin{equation}\label{eq-fermat-jinverse}
 j^{-1}=2^{-8}t^{2n}
       \frac{(1+t^n)^2}{(1+t^n+t^{2n})^3}.
\end{equation}
The Tate parameter satisfies $q=j^{-1}+O(j^{-2})$. Hence every cusp
section satisfies
\[
 \kappa(q)(s)=\kappa(2^{-8})+2n\,\kappa(t)(s).
\]
In particular, for $n=\ell$ prime,
\begin{equation}\label{eq-fermat-cuspresidual}
 [q(s)]_\ell=[2^{-8}]_\ell\in H^1(k,\mu_\ell).
\end{equation}
The residual Legendre representation is a quadratic twist of the Tate
extension with this class; the extension need not split.
\end{proposition}
\begin{proof}
At a cusp with $X=0$, take $t=X/Z$, so $\lambda=-t^n$.
At a cusp with $Y=0$, take $t=Y/Z$, so $\lambda=1+t^n$.
At a cusp with $Z=0$, take $t=Z/X$, so $\lambda=-t^{-n}$.
Substitution in \eqref{eq-fermat-legendre} gives \eqref{eq-fermat-jinverse} in all
three cases. This does not require the other coordinate to be rational
over the original field: the formula holds over the residue field of
the chosen cusp.

The inverse of the integral Tate $j$-series has leading term $j^{-1}$.
Thus $q=2^{-8}t^{2n}h(t)$ with $h(0)=1$. Apply
Lemma~\ref{lem-fermat-kummer}. The standard Tate uniformization identifies
the $\ell$-torsion with an extension of $\Z/\ell$ by $\mu_\ell$
classified by $[q]$, after the quadratic character that makes the
reduction split multiplicative. Pulling back along the cusp section
gives the stated extension and its possible quadratic twist.
\end{proof}

\begin{remark}[The cusp above infinity]\leavevmode\clubpenalty=10000\relax\label{rem-fermat-infinity}\ignorespaces
The quadratic twist at infinity is not independent of the section.
For the Legendre equation,
$c_6=32(\lambda+1)(\lambda-2)(2\lambda-1)$, and with
$\lambda=-t^{-\ell}$ one has
\[
 -c_4/c_6=\tfrac14t^\ell(1+O(t^\ell)).
\]
Its square class is ramified in the parameter for odd $\ell$.
The local monodromy is $-T^{2\ell}$ rather than $T^{2\ell}$, where
$T$ is a unipotent transvection. Pulling back the quadratic character
along a cusp section can therefore depend on its tangent Kummer class.
The global patching below permits arbitrary local quadratic inertia
characters and includes precisely this possibility.
\end{remark}

\begin{proposition}[Ramification does not imply divisibility]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-divisibility-counterexample}\ignorespaces
At the cusp $X=0$ of $F_5/\Q_2$, the section defined by a unit
tangent has Tate class whose image in $H^1(\Q_2,\mu_5)$ is nonzero,
although the ramification index of the $j$-map is ten.
\end{proposition}
\begin{proof}
Choose tangent parameter one. Proposition~\ref{prop-fermat-cusp-class}
gives $\kappa(q)(s)=-8\kappa(2)$. Its two-adic valuation is $-8$,
whose image modulo five is $2$, so the class is not divisible by
five. This is the smallest prime exponent used in the modular argument.
\end{proof}

\subsection{Local conditions and refined modularity}\label{sec-fermat-modularity}

This section proves that the residual representation of a Selmer section
has an invariant line. Fix a prime $\ell\geq5$, and let $s$ be a Selmer
section of $U_\ell$. Pull back the $\ell$-torsion of the Legendre scheme
and compose its monodromy with $s$:
\[
 \overline\rho_s:G_\Q\longrightarrow\GL_2(\F_\ell).
\]
The Weil pairing gives $\det\overline\rho_s=\overline\chi_\ell$, where
$\overline\chi_\ell$ is the mod-$\ell$ cyclotomic character.

\begin{lemma}[Local ordinary points]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-local-points}\ignorespaces
Let $(a,b)\in U_\ell(\Q_p)$, so $a^\ell+b^\ell+1=0$, and set
$\lambda=-a^\ell$. At an odd prime $p$, the Legendre curve has good
reduction or is, after a quadratic twist, a Tate curve with
$\ell\mid v_p(q)$. At $p=2$ it is potentially multiplicative and
\[
 v_2(q)\equiv-8\pmod\ell. \] \end{lemma} \sourcecredit{The inputs are \citet[Lemma~5.7(1)]{c2fer-steklov}.} \begin{proof} If $v_p(a)>0$, then $\lambda^2-\lambda+1$ and $1-\lambda$ are units,
so \eqref{eq-fermat-legendre} gives
\[
 v_p(j)=8v_p(2)-2\ell v_p(a).
\]
If $v_p(a)<0$, then
$v_p(1-\lambda)=v_p(\lambda)$ and
$v_p(\lambda^2-\lambda+1)=2v_p(\lambda)$; hence in both cases
\begin{equation}\label{eq-fermat-jvaluation}
 v_p(j)=8v_p(2)-2\ell|v_p(a)|.
\end{equation}
If $a$ is a unit but $\lambda\equiv1\pmod p$, use
$1-\lambda=-b^\ell$ instead. The remaining case at an odd prime has
$\lambda$ and $1-\lambda$ both units, and the discriminant in
\eqref{eq-fermat-legendre} is a unit, proving good reduction.

At two the remaining case cannot occur: if $a,b$ were both two-adic
units, $a^\ell+b^\ell+1$ would be odd. Thus
$v_2(j)=8-2\ell m$ for an integer $m\geq1$, which is negative because
$\ell\geq5$. At an odd prime every non-good case in
\eqref{eq-fermat-jvaluation} also has negative $j$-valuation. Tate
uniformization after a quadratic twist, in the form used by
\citet[Lemma~5.7(1)]{c2fer-steklov}, gives
$v_p(q)=-v_p(j)$, proving all the divisibility and congruence claims.
\end{proof}

\begin{lemma}[Local residual conditions]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-local-residual}\ignorespaces
At every finite prime $p$ there is a quadratic character $\eps_p$ such
that $\overline\rho_s\otimes\eps_p$ has the following properties:
it is unramified if $p\neq2,\ell$; it is finite flat at $p=\ell$;
and at $p=2$ it is tamely ramified with conductor exponent one. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~4.8]{c2fer-steklov}.} \begin{proof} At an ordinary point choose the twist in Lemma~\ref{lem-fermat-local-points};
at a cusp use Proposition~\ref{prop-fermat-cusp-class}. In the good reduction
case the torsion of the smooth elliptic scheme has the asserted
unramified or finite-flat property, and no twist is needed.

In the Tate case the representation is
\citep[Proposition~4.8]{c2fer-steklov}
\[
 \begin{pmatrix}\overline\chi_\ell&c_q\\0&1\end{pmatrix},
 \qquad[c_q]=[q]\in H^1(\Q_p,\mu_\ell).
\]
For odd $p\neq\ell$ the valuation of the class is divisible by
$\ell$, both for points and for cusps, so it has a unit representative.
Taking $\ell$th roots is an automorphism on principal units. A root of
the residue-field unit lies in a finite residue-field extension and
lifts in the corresponding unramified extension. The Kummer class
and the cyclotomic character are therefore unramified.

At $p=\ell$ the same valuation condition gives a unit representative
$u\in\Z_\ell^\times$. Here the associated extension is finite flat.
One explicit model has components
\[
 \Spec\bigl(\Z_\ell[z]/(z^\ell-u^a)\bigr),\qquad0\leq a<\ell,
\]
with product
\[
 (a,z)(b,w)=
 \left(a+b-\ell\left\lfloor\frac{a+b}{\ell}\right\rfloor,
 \frac{zw}{u^{\lfloor(a+b)/\ell\rfloor}}\right).
\]
The carry identity proves associativity. Its identity is $(0,1)$;
inversion is obtained from the same formula. Every component is finite
free of rank $\ell$, and the resulting group scheme is an extension
of $\Z/\ell$ by $\mu_\ell$ whose fiber above $1$ is the Kummer torsor
of $u$. This gives the required generic-fiber representation.

At two the cyclotomic character is unramified and the inertia image
after twisting is unipotent of order dividing $\ell$. Its restriction
to wild inertia is trivial, since wild inertia is pro-two. The
valuation of the Tate class is $-8$ modulo $\ell$, at an ordinary
point by Lemma~\ref{lem-fermat-local-points} and at a cusp by
\eqref{eq-fermat-cuspresidual}. It is nonzero. Tame inertia therefore has a
nontrivial transvection, with a one-dimensional invariant subspace.
The Swan conductor is zero and the Artin conductor exponent is one.
\end{proof}

\begin{proposition}[Reducibility]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-reducible}\ignorespaces
For every Selmer section $s$ of $U_\ell$, $\ell\geq5$ prime,
$\overline\rho_s$ is reducible over $\F_\ell$.
\end{proposition} \sourcecredit{The inputs are \citet[Lemma~5.4]{c2fer-steklov}; \citet[Theorem~9.1, author version p.~18]{c2fer-kwone}; \citet[\S\S10.2--10.3, author version pp.~92--94]{c2fer-kwtwo}; \citet[published abstract: completion of hypothesis~(H)]{c2fer-kisin}; \citet[Theorem~2.14, pp.~503--504]{c2fer-wiles}; \citet[Chapter~6, Proposition~6.1]{c2fer-stein}.} \begin{proof} Only finitely many local inertia characters in
Lemma~\ref{lem-fermat-local-residual} need be nontrivial. Indeed
$\overline\rho_s$ has finite image and is ramified at finitely many
primes. Away from $2,\ell$, a quadratic scalar cannot be canceled by
a nontrivial unipotent matrix in odd characteristic, so the needed
inertial twist is trivial wherever the original representation is
unramified.

Steklov's quadratic patching lemma
\citep[Lemma~5.4]{c2fer-steklov} gives a global character
$\eps:G_\Q\to\{\pm1\}$. To see this precisely, use
Kronecker--Weber to identify $G_\Q^{\ab}$ with
$\Zhat^\times=\prod_p\Z_p^\times$. At the prime $p$, the restriction
of a local abelian character to inertia is its character on
$\Z_p^\times$ under local reciprocity. Put the prescribed character
on each of the finitely many relevant factors and the trivial one on
the others. Its restriction at $p$ differs from $\eps_p$ by an
unramified character. Such a difference preserves unramifiedness,
the conductor, and finite flatness; in the last case it is a twist by
an \et ale rank-one group scheme over $\Z_\ell$.

Set $r=\overline\rho_s\otimes\eps$. It has determinant
$\overline\chi_\ell$, is unramified away from $2,\ell$, has
prime-to-$\ell$ conductor $N(r)=2$, and is finite flat at $\ell$.

Suppose $r$ were irreducible over $\F_\ell$. It is absolutely
irreducible. In fact complex conjugation has distinct eigenvalues
$1,-1$ since the determinant is cyclotomic. Any invariant line over
$\overline{\F}_\ell$ must be one of those eigenspaces, both of which
are defined over $\F_\ell$; such a line would contradict
irreducibility over $\F_\ell$.

The modularity theorem of Khare--Wintenberger, completed by Kisin,
now makes $r$ modular: use
\citet[Theorem~9.1, author version p.~18]{c2fer-kwone}, the lifting
results of \citet[\S\S10.2--10.3, author version pp.~92--94]{c2fer-kwtwo},
and Kisin's completion of their hypothesis~(H)
\citep[published abstract: completion of hypothesis~(H)]{c2fer-kisin}.
We then use Diamond's refinement in the precise form stated by
\citet[Theorem~2.14, pp.~503--504]{c2fer-wiles}. For an odd absolutely
irreducible modular representation in characteristic $\ell>3$,
finite flat at $\ell$ and with cyclotomic determinant there, that
result gives a newform of weight two and level equal to its
prime-to-$\ell$ Artin conductor. Its character has order prime to
$\ell$. Determinant comparison makes the reduction of this character
trivial here; reduction is injective on roots of unity of order
prime to $\ell$, so the character itself is trivial. Thus the form
lies in $S_2(\Gamma_0(2))$. The finite-flat hypothesis is precisely
what makes the extra power of $\ell$ in Wiles's level formula zero.

But $\Gamma_1(2)=\Gamma_0(2)$, and the modular curve $X_0(2)$ has
genus zero \citep[Chapter~6, Proposition~6.1]{c2fer-stein}. Weight-two cusp forms are its holomorphic differentials,
so $S_2(\Gamma_1(2))=0$. This contradiction proves reducibility.
Quadratic scalar twisting does not change invariant lines, so the
same holds for $\overline\rho_s$.
\end{proof}

\subsection{A modular cover of level \texorpdfstring{$4\ell$}{four times the exponent}}\label{sec-fermat-modularcover}

The invariant line now converts representation-theoretic information into
a finite section neighborhood with a useful proper map.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-fermat-fourlevel}\ignorespaces
For a Selmer section of $U_\ell$, $\ell\geq5$ prime, there is a
geometrically connected finite \et ale section neighborhood $V\to U_\ell$
whose smooth proper compactification admits a nonconstant morphism
to $X_0(4\ell)$.
\end{proposition}
\begin{proof}
Let $Z_\ell\to T$ be the finite \et ale scheme of lines in the
Legendre $\ell$-torsion. Its geometric fiber is
$\mathbf P^1(\F_\ell)$. An invariant line for
$\overline\rho_s$ is a fixed point of $s(G_\Q)$ in the fiber of
$U_\ell\times_T Z_\ell\to U_\ell$. Its stabilizer is an open
subgroup containing the section, hence defines a geometrically
connected component $V$ to which the section lifts. On $V$ there is
a Legendre elliptic curve $E$ with a tautological finite \et ale
cyclic subgroup $C\subset E[\ell]$ of order $\ell$.

The two sections $P=(0,0)$ and $Q=(1,0)$ are independent points of
$E[2]$. Form $\phi:E\to E'=E/\langle P\rangle$, with dual isogeny
$\phi':E'\to E$. The subgroup
\[
 C_4=(\phi')^{-1}(\langle Q\rangle)
\]
has order four and is cyclic. Indeed, for a geometric lift $R$ of
$Q$ under $\phi'$, the identity $\phi\phi'=[2]_{E'}$ gives
$2R=\phi(Q)\neq0$. Thus $R$ has order four and generates the
whole inverse image. The definition makes $C_4$ Galois stable.

Since $\ell$ is odd, $\phi(C)$ has order $\ell$ and intersects
$C_4$ trivially. Their sum is a cyclic subgroup of $E'$ of order
$4\ell$. The pair $(E',C_4+\phi(C))$ gives a morphism
$V\to Y_0(4\ell)$ to the coarse modular curve. A coarse moduli map
suffices; no choice of a generator or fine moduli interpretation
of $Y_0(4\ell)$ is required.

This map is nonconstant. Otherwise $j(E')$ would be constant. An
elliptic curve over an algebraically closed field has only finitely
many order-two subgroup schemes, so only finitely many two-isogenous
$j$-invariants. The nonconstant function $j(E)=j(\lambda)$ could
not then occur. A morphism of smooth curves into a proper curve
extends across each missing point by the valuative criterion, giving
a nonconstant, hence finite, map $X_V\to X_0(4\ell)$.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-fermat-modulargenus}\ignorespaces
For an odd prime $\ell$,
\[
 g(X_0(4\ell))=\frac{\ell-3}{2}.
\]
More generally, for a positive odd integer $m$, let
$c(m)=\sum_{d\mid m}\varphi(\gcd(d,m/d))$. Then
\[
g(X_0(4m))=1+\frac{m\prod_{\ell\mid m}(1+1/\ell)-3c(m)}2. \] \end{lemma} \sourcecredit{The inputs are \citet[Chapter~6, Proposition~6.1]{c2fer-stein}.} \begin{proof} The index of $\Gamma_0(4\ell)$ is
$4\ell(1+1/2)(1+1/\ell)=6(\ell+1)$. The cusp formula
$\sum_{d\mid4\ell}\varphi(\gcd(d,4\ell/d))$ gives six: the six
divisors are $1,2,4,\ell,2\ell,4\ell$, and each summand is one.
There are no elliptic points of order two since $4\mid4\ell$, and
none of order three since $x^2+x+1$ has no root modulo two.
The modular genus formula \citep[Chapter~6, Proposition~6.1]{c2fer-stein} gives
$1+6(\ell+1)/12-6/2=(\ell-3)/2$.
For odd $m$, the index is $6m\prod_{\ell\mid m}(1+1/\ell)$.
The cusp divisor sum is multiplicative at the coprime factors $4,m$,
and the factor at $4$ is $3$, so there are $3c(m)$ cusps. The same
two elliptic-point exclusions apply. Substitution gives the second
formula, also when $m=1$.
\end{proof}

By \citet[Corollary~8.8, pp.~385--386]{sel-Stoll2007},
\begin{equation}\label{eq-fermat-stollmodular}
 X_0(4\ell)(\A_\Q)_\bullet^{\fab}=X_0(4\ell)(\Q)
 \qquad(\ell\geq5).
\end{equation}
This is equality with the rational points, not merely their adelic
closure. Stoll's Definition~6.1(6) is the definition of excellence
used in his corollary. His erratum \citep[\S2(6)]{fer-StollErrata2017}
preserves the curve statements; its separate real-place correction
is already incorporated in Lemma~\ref{lem-fermat-finite-support}.
In particular no unproved assertion about connected components of
twists is inserted in this use of the theorem.

Apply Corollary~\ref{cor-fermat-descent-map} to $V$ and the map of
Proposition~\ref{prop-fermat-fourlevel}. The compactification of $V$ has
genus at least one because it covers $F_\ell$. Its lifted Selmer
section is a point section or a cusp section, and its image on
$U_\ell$ is of the same kind.

\subsection{Excluding rational points and treating the cubic}\label{sec-fermat-points}

This section completes the prime-exponent proof without assuming Fermat's
Last Theorem as a separate input.

\begin{lemma}[The rational torsion contradiction]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-torsion}\ignorespaces
For every prime $\ell\geq5$, $U_\ell(\Q)=\varnothing$. \end{lemma} \sourcecredit{The inputs are \citet[Lemma~5.7(2), citing Serre's Propositions~11--12]{c2fer-steklov}; \citet[proof of Proposition~5.5]{c2fer-steklov}; \citet[Theorem~(8), p.~35]{c2fer-mazur}.} \begin{proof} Suppose $x\in U_\ell(\Q)$. Its Legendre curve $E/\Q$ has full
rational two-torsion, and Proposition~\ref{prop-fermat-reducible} applies
to its point section. Use the global quadratic twist constructed in
that proposition; since the representation comes from an elliptic
curve in this case, it is the $\ell$-torsion of the corresponding
quadratic twist $E^\eps$.

Let $\alpha,\beta:G_\Q\to\F_\ell^\times$ be the diagonal characters
of its reducible representation. At every prime different from
$\ell$ their inertial restrictions are trivial: this follows from
unramifiedness away from two and from unipotence at two. At $\ell$
the semisimplified inertial characters are $1$ and
$\overline\chi_\ell$. In the potentially multiplicative case this
is the Tate description. In the good ordinary case it is the usual
connected--\et ale description of $E[\ell]$. The good supersingular
case cannot occur in a reducible representation over $\F_\ell$:
its inertia characters have niveau two and have no invariant
$\F_\ell$-line. An unramified quadratic twist leaves these statements
unchanged. These inertia descriptions are stated in
\citet[Lemma~5.7(2), citing Serre's Propositions~11--12]{c2fer-steklov}.

Choose the global diagonal character which is trivial on inertia
at $\ell$. It is unramified at all finite primes. The finite
extension cut out by this character is therefore unramified at all
finite primes of $\Q$ and must be trivial by Minkowski's discriminant
theorem, as used in \citet[proof of Proposition~5.5]{c2fer-steklov}.
Hence $\{\alpha,\beta\}=\{1,\overline\chi_\ell\}$.

If the invariant line has character $1$, $E^\eps$ has a rational
point of order $\ell$. If its character is
$\overline\chi_\ell$, its subgroup is $\mu_\ell$; quotienting by it
gives an elliptic curve whose dual isogeny has kernel the Cartier
dual $\Z/\ell$, and thus again a rational point of order $\ell$.
Quadratic twisting acts trivially on two-torsion. An odd-degree
isogeny induces a Galois-equivariant isomorphism on two-torsion.
Consequently the resulting elliptic curve has a rational torsion
subgroup
\[
 (\Z/2)\oplus(\Z/2\ell).
\]
Mazur's theorem permits a subgroup of this form only when
$\ell\leq4$ \citep[Theorem~(8), p.~35]{c2fer-mazur}.
This contradicts $\ell\geq5$.
\end{proof}

The preceding section and Lemma~\ref{lem-fermat-torsion} prove
Theorem~\ref{thm-fermat-main} for every prime exponent at least five.
For example $X_0(20)$ has genus one and gives exponent five;
$X_0(28)$ has genus two and gives exponent seven. The forbidden
rational torsion groups in these cases are respectively
$(\Z/2)\oplus(\Z/10)$ and $(\Z/2)\oplus(\Z/14)$.

\begin{proposition}[The cubic]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-cubic}\ignorespaces
Every Selmer section of $U_3/\Q$ is cuspidal, and
$F_3(\Q)=\{y_1,y_2,y_3\}$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~2, author version pp.~4--5]{c2fer-martinono}; \citet[discussion preceding Definition~5.4, p.~364]{sel-Stoll2007}.} \begin{proof} On $X+Y\neq0$ put
\[
 u=-\frac{3Z}{X+Y},\qquad
 v=\frac{9(X-Y)/(X+Y)-1}{2}.
\]
A direct calculation, valid before imposing the Fermat equation, is
\begin{equation}\label{eq-fermat-cubicidentity}
 v^2+v-u^3+7=
 \frac{27(X^3+Y^3+Z^3)}{(X+Y)^3}.
\end{equation}
The inverse rational map is
$(X:Y:Z)=(-v-5:v-4:3u)$. Thus the smooth proper curves are isomorphic,
and the cubic is
\[
 E:\quad v^2+v=u^3-7.
\]
Under $x=4u$, $y=8v+4$, this becomes $y^2=x^3-432$.
Its identification with $X_0(27)$ follows from the strong Weil model
in \citet[Theorem~2, author version pp.~4--5]{c2fer-martinono}; the modular
curve has genus one, so its optimal elliptic quotient is the curve itself.
Therefore Stoll's
Corollary~8.8 applies to $E$.

For clarity, that equality also shows $E(\Q)$ is finite, without
requiring a numerical analytic-rank computation. The finite-descent
set on a proper variety is closed and compact
\citep[discussion preceding Definition~5.4, p.~364]{sel-Stoll2007}. Its projection to
$E(\Q_p)$ is therefore compact, and here it is exactly the injective
image of the countable group $E(\Q)$. An infinite compact metrizable
group is uncountable: otherwise the Baire theorem would give an
isolated point, translations would make it discrete, and compactness
would make it finite. Thus this image is finite.

The discriminant of the displayed integral equation is $-3^9$, so
it has good reduction at five and seven. Counting solutions gives
$\#E(\F_5)=6$ and $\#E(\F_7)=9$. One can do the count by hand from
the discriminant $4u^3-27$ of the quadratic in $v$. At five the
numbers of affine points for $u=0,1,2,3,4$ are $0,0,1,2,2$; at seven
they are $2,0,0,2,0,2,2$. Add the point at infinity in each case.
Prime-to-$p$ rational torsion injects under good reduction at $p$.
Indeed the reduction kernel is the formal group on $p\Z_p$; its
filtration has finite $p$-group quotients and trivial intersection,
so it is pro-$p$ and has no torsion of order prime to $p$.
Using both primes shows that $\#E(\Q)$ divides three.

The three points $O,(3,-5),(3,4)$ are distinct and are the images
of $y_3,y_1,y_2$, respectively. They therefore exhaust $E(\Q)$.
Any Selmer section of $U_3$ has compactification centers in
$E(\A_\Q)_\bullet^{\fab}=E(\Q)$. They lie in this finite set of
cusps. Lemma~\ref{lem-fermat-finite-support} proves the assertion.
\end{proof}

\subsection{Every odd exponent and the three packets}\label{sec-fermat-allodd}

Finite \et ale maps now transport cuspidality from prime exponent to any
odd exponent. Let $\ell\mid n$ be prime and put $m=n/\ell$. The map
\begin{equation}\label{eq-fermat-powercover}
 U_n\longrightarrow U_\ell,\qquad
 (X:Y:Z)\longmapsto(X^m:Y^m:Z^m)
\end{equation}
is finite \et ale. On the chart $Z=1$ it adjoins $m$th roots of
two invertible functions, and $m$ is invertible in characteristic
zero. Its compactification maps boundary to boundary.

Let $s$ be Selmer on $U_n$. The image section on $U_\ell$ is Selmer,
so by the prime cases it lies in a cusp decomposition group.
Identify $\pi_1(U_n)$ with the open subgroup corresponding to
\eqref{eq-fermat-powercover}. Choose the cusp prolongation downstairs so
that its decomposition group contains the image of $s$. The cusp
above it in the normalization has decomposition group equal to the
intersection with this open subgroup. That intersection contains
$s(G_\Q)$, hence maps onto $G_\Q$; its residue field is therefore
$\Q$. Thus it is a rational cusp upstairs and $s$ is cuspidal.

When $n$ is odd, a rational cusp with $X=0$ has $(Y/Z)^n=-1$, so
$Y/Z=-1$. The same argument in the other two charts gives exactly
$y_1,y_2,y_3$. Each has a rational parameter and a nonzero rational
tangent. Stix's Proposition~8 identifies its local section set as a
torsor under $H^1(\Q,\Zhat(1))$. Stix's Theorem~14 makes the maps
from these three local section sets injective with pairwise disjoint
images. Its hypothesis, the injectivity of the proper section map
over finite extensions, holds over number fields by Mordell--Weil,
as explained in Remark~15(2) of \citet[Proposition~8 and Theorem~14, arXiv v1 numbering]{StixCuspidal2008}.

Finally every global cusp section is Selmer: restriction to a
completion remains a section in the decomposition group of the same
rational cusp. This proves both inclusions in \eqref{eq-fermat-packets},
and completes the proof of Theorem~\ref{thm-fermat-main}.

\subsection{The classical quartic and every exponent}\label{sec-fermat-classical}

This section proves Theorem~\ref{thm-fermat-classical} by applying the
same finite-support argument to the classical elliptic quotient of the
quartic. The curve is $X^4+Y^4=Z^4$, whose real locus is nonempty.

\begin{proposition}[The classical quartic]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-quartic}\ignorespaces
Every Selmer section of $C_4/\Q$ is cuspidal. The rational points of
$\overline C_4$ are exactly
$(0:1:1),(0:-1:1),(1:0:1),(-1:0:1)$.
\end{proposition} \sourcecredit{The inputs are \citet[Tag~0BY1]{c2fer-stacks}; \citet[the entry for isogeny class 32-A,
curve 32-A1]{c2fer-elkies}; \citet[Theorem~2, author version pp.~4--5]{c2fer-martinono}; \citet[Theorem~(7), p.~35]{c2fer-mazur}; \citet[Proposition~8 and Theorem~14,
arXiv v1 numbering]{StixCuspidal2008}; \citet[unnumbered Theorem, p.~2]{c2fer-real}.} \begin{proof} On $Z\ne0$, put $u=X/Z$ and $v=Y^2/Z^2$. This gives a nonconstant
morphism to the smooth proper model $W$ of
\[
 v^2=1-u^4.
\]
Indeed it is generically of degree two, with the sign of $Y/Z$ as
its two choices. The rational functions
\begin{equation}\label{eq-fermat-quartic-map}
 x=\frac{2(v+1)}{u^2},\qquad y=\frac{4(v+1)}{u^3}
\end{equation}
give a birational map
\[
 W\dashrightarrow E:\quad y^2=x^3+4x,
 \qquad u=\frac{2x}{y},\quad v=\frac{2x^3}{y^2}-1.
\]
For example, before imposing $v^2=1-u^4$ the difference
$y^2-x^3-4x$ is
$-8(v+1)(u^4+v^2-1)/u^6$. Substitution also verifies the inverse.
The maps extend to smooth proper curves
\citep[Tag~0BY1]{c2fer-stacks}. The identification $E=X_0(32)$ is the
classical model recorded by \citet[the entry for isogeny class 32-A,
curve 32-A1]{c2fer-elkies}; it is also the level-thirty-two strong Weil
curve in \citet[Theorem~2, author version pp.~4--5]{c2fer-martinono}.
Stoll's Corollary~8.8 therefore gives
\[
 E(\A_\Q)_\bullet^{\fab}=E(\Q).
\]

As in Proposition~\ref{prop-fermat-cubic}, this equality makes the
injective image of the countable group $E(\Q)$ compact in $E(\Q_p)$,
so $E(\Q)$ is finite. Its discriminant is $-2^{12}$; at the good
primes three and five the affine point counts by $x$ are respectively
$(1,0,2)$ and $(1,1,2,2,1)$. Thus
\[
 \#E(\F_3)=4,\qquad \#E(\F_5)=8.
\]
The formal-group argument in Proposition~\ref{prop-fermat-cubic}
shows that prime-to-residue-characteristic torsion injects under good
reduction. Applying these two reductions prime by prime shows that $\#E(\Q)$
divides four. The four distinct points
\[
 O,\quad(0,0),\quad(2,4),\quad(2,-4)
\]
exhaust it. Under the isomorphism with $W$ they are
$(0,1),(0,-1),(1,0),(-1,0)$ respectively: the first two follow by
expanding \eqref{eq-fermat-quartic-map} at $u=0$, and the last two
follow from its inverse. Every point in this list has $u=0$ or $v=0$.
There are no rational points at infinity on $W$, since there the
leading equation would require a rational square root of $-1$.

The nonconstant proper map $\overline C_4\to E$ now satisfies the
hypothesis of Corollary~\ref{cor-fermat-descent-map}. Every Selmer
section of $C_4$ is therefore a point or cusp section. An interior
rational point would give a point of $W(\Q)$ with both $u$ and $v$
nonzero, contrary to the computed list. Points of $\overline C_4$
on $Z=0$ are not real; on $X=0$ or $Y=0$ the fourth-power equation
gives precisely the four stated points. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-fermat-classical}]
For odd $n$ the sign-changing isomorphism already noted reduces the
claim to Theorem~\ref{thm-fermat-main}. If $n$ is even and has an odd
prime factor $\ell$, the coordinate-power map
\[
 C_n\longrightarrow C_\ell,\qquad
 (X:Y:Z)\longmapsto(X^{n/\ell}:Y^{n/\ell}:Z^{n/\ell})
\]
is finite \et ale on the coordinate torus. If $n$ is a power of two,
then $4\mid n$ and the same construction gives a finite \et ale map
$C_n\to C_4$. Its image section is Selmer and is cuspidal by the odd
case or Proposition~\ref{prop-fermat-quartic}. The decomposition-group
intersection argument of Section~\ref{sec-fermat-allodd} then puts the
original section into a rational cusp packet upstairs.

For odd $n$, the rational roots of unity in the coordinate equations
give the three stated cusps. For even $n$, the equations on $X=0$
and $Y=0$ give both signs; on $Z=0$ there is no real point. Conversely
every rational cusp section remains cuspidal at each completion, hence
is Selmer. Stix's Proposition~8 and Theorem~14 give the asserted
Kummer torsors, injectivity, and disjointness, exactly as in the proof
of Theorem~\ref{thm-fermat-main}.
\end{proof}

\subsection{Modular curves and even exponents}\label{sec-fermat-modulareven}

The same finite-support mechanism explains the modular-curve assertion,
whereas the even-exponent assertion is already forced by the real place.

\begin{proof}[Proof of the modular-curve part of Corollary~\ref{cor-fermat-modular-even}]
Let $X_1(N)$ have positive genus. Stoll's Corollary~8.8 says
\[
 X_1(N)(\A_\Q)_\bullet^{\fab}=X_1(N)(\Q).
\]
For a Selmer section of $Y_1(N)$, its compactification centers
therefore lie over a single rational point. Apply
Lemma~\ref{lem-fermat-finite-support}, with that point as finite support,
to conclude that the section is a point section or a cusp section.

Mazur's Theorem~(7) states directly that all rational points of
$X_1(N)$ are cusps when it has positive genus
\citep[Theorem~(7), p.~35]{c2fer-mazur}. Equivalently, these are the levels
$N=11$ or $N\geq13$; Theorem~(8) on the same page is the torsion
classification used in Lemma~\ref{lem-fermat-torsion}.
The section must consequently be cuspidal at a rational cusp.
For completeness its center is unique. If rational cusps $c,c'$ give
the same section, their images in the geometrically abelian quotient
of the proper curve give $\kappa([c-c'])=0$ in
$H^1(\Q,T\Jac(X_1(N)))$. The Kummer map is injective on the finitely
generated Mordell--Weil group: its kernel is
$\bigcap_{m\ge1}m\Jac(X_1(N))(\Q)=0$. Thus $[c-c']=0$.
The Abel--Jacobi map of a positive-genus smooth curve is injective
on points: a nonzero principal divisor $c-c'$ would give a degree-one
map to $\mathbb P^1$. Therefore $c=c'$. This also agrees with the
cusp-packet separation in \citet[Proposition~8 and Theorem~14,
arXiv v1 numbering]{StixCuspidal2008}.
\end{proof}

\begin{proof}[Proof of the even-exponent part of Corollary~\ref{cor-fermat-modular-even}]
If $n$ is even, a real solution of
$X^n+Y^n+Z^n=0$ has all three coordinates zero, so
$F_n(\R)=\varnothing$. Neither an interior real point nor a real
cusp exists. This already makes the Selmer condition impossible,
also for any quotient if the local condition is defined as the
image of an interior or cusp section.

A full section would restrict to a section of $U_n/\R$. The real
section theorem for smooth quasiprojective curves
\citep[unnumbered Theorem, p.~2]{c2fer-real} identifies its section set with
$\pi_0(U_n(\R))$, which is empty. This includes \(n=2\), since the exceptional case in that
theorem is the proper conic without real points and \(U_2\)
is its complement of six geometric points.
In the coordinates of Tome~III.A, Chapter~15,
\emph{A geometric base point without a section}, put
\(u=X/Z,\ v=Y/Z\). On the four-sheeted cover of the
affine conic, \(s^2=u+iv\) and \(u-iv=-s^{-2}\).
Thus \(2u=s^2-s^{-2}\) and \(2iv=s^2+s^{-2}\).
After deleting \(X=0\), which removes \(s^4=1\),
one obtains the cover of \(U_2\) by also deleting
\(Y=0\), which removes \(s^4=-1\). This is the
restriction of the same connected cyclic cover of
degree four. See Tome~III.A, Chapter~19,
\emph{The four sheets}, for its identification with
the quotient below.

The calculation on p.~\pageref{sec:iiib-even-class} proves
the stronger assertion about the quotient. It also gives
a second proof for the full group. Neither proof uses
a \(p\)-adic section theorem. For the other sign convention,
\(\overline C_n\) has real points, including the rational
cusps in Theorem~\ref{thm-fermat-classical} when \(n\ge3\).
Compare \cite[Theorem~A and Corollary~10.1, pp.~1 and 13]{IIIBFermatPaper}.
\end{proof}

\subsection{The constant and the level}\label{sec-fermat-corrections}

This section records why the constant $2^{-8}$ and a level larger than $\ell$
enter the argument. Both points are in the third version of Steklov's paper
\citep[Propositions~4.6 and~5.10, Theorem~5.14]{c2fer-steklov}; in the second version the
extension at a point of ramification index $e$ was identified with
$k((j^{-1/e}))/k((j^{-1}))$, and the last step used $Y_1(\ell)$.

A ramified parameter has the form $j^{-1}=a t^e h(t)$, and its leading constant
$a$ need not be an $e$th power. Proposition~\ref{prop-fermat-cusp-class}
gives $a=2^{-8}$ for the Fermat cusps. Unit tangent gives a class
whose two-adic valuation is $-8$, so it is not divisible by any
odd exponent $n\geq3$; the residual representation of a cuspidal section
need not split. The local conditions hold all the same:
Lemma~\ref{lem-fermat-local-residual} proves unramifiedness at odd
$p\neq\ell$, finite flatness at $\ell$, and tame conductor exponent
one at two.

For the level, Mazur's list of torsion groups includes $\Z/7$.
\begin{proposition}[The level-seven counterexample]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-seven-counterexample}\ignorespaces
The elliptic curve
\[
 E:\quad y^2-xy-4y=x^3-4x^2
\]
has a rational point $P=(0,0)$ of exact order seven. In particular,
$Y_1(7)(\Q)$ is nonempty.
\end{proposition}
\begin{proof}
The discriminant is $-1664\neq0$, and the chord-and-tangent law gives
\[
 2P=(4,8),\quad3P=(2,2),\quad4P=(2,4),\quad
 5P=(4,0),\quad6P=(0,4)=-P.
\]
These six points are distinct and nonzero, and $6P=-P$, so $7P=O$.
Thus $P$ has exact order seven.
\end{proof}
Lemma~\ref{lem-fermat-torsion} therefore keeps the full
two-torsion and excludes $(\Z/2)\oplus(\Z/14)$, which is absent
from Mazur's list; Steklov's level $2\ell$ gives the same conclusion for
$\ell\geq7$. The same argument excludes
$(\Z/2)\oplus(\Z/10)$ for exponent five.

\subsection*{Which abelian quotient occurs in the manuscript?}\phantomsection
\label{sec-iiib-fermat-torus}

Grothendieck's extension (371) has the full geometric group as
kernel. In (372)--(376) he keeps track also of permutations of
the coordinates. Restricting to the identity permutation gives
the smaller extension (377). Its kernel remembers the two
coordinates of the ambient torus. One can see what has been lost
already for exponents three and four
\cite[cote~140-4, \S51.16, scans~171--178]{GrothCote140-4}.

\paragraph{The map out of homology.}
Write $u=X/Z$, $v=Y/Z$. The inclusion of $U_n$ into the torus
$T=\mathbb G_m^3/\mathbb G_m$ has coordinates $(u,v)$.
The map to the punctured line has coordinates
$(t,1-t)=(-u^n,-v^n)$. On geometric fundamental groups
the map to the line realizes the subgroup cut out by reduction
of the two winding numbers modulo $n$. Indeed the cover
adjoins the two independent $n$th roots of $-t$ and $t-1$.
Small positive loops at $0$ and $1$ act by the respective deck
generators \cite[B.2]{IIIBFermatTower}. Thus the image in the geometric abelianization
of the line is $n\widehat{\mathbb Z}(1)^2$. Dividing this map
by $n$ gives exactly the map induced by $(u,v)$ on geometric
abelianizations, which is therefore onto. Here
$\widehat{\mathbb Z}(1)=\varprojlim_m\mu_m$, so that the action
on roots of unity is cyclotomic. This fixes our convention for the
twist which occurs with index $-1$ in (379). The arithmetic
map on Kummer classes in multiplicative notation is
$(a,b)\mapsto([-1]a^n,[-1]b^n)$.

The geometric cover has degree $n^2$ over a curve of Euler
characteristic $-1$. Its $3n$ punctures and compact genus
$1+n(n-3)/2$ give the same answer by (369). Hence its first
homology has rank $n^2+1$ and the kernel of the
comparison with the torus has rank $n^2-1$
\cite[B.2, C.2 and E.16]{IIIBFermatTower}.
Surjectivity on geometric groups and the identity on $G_\Q$
identify the arithmetic quotient with $\pi_1(T)$.
The identity of $T$ supplies an origin. Conjugacy classes of
sections of this quotient are exactly
\[
 H^1\bigl(G_{\Q},\widehat{\mathbb Z}(1)^2\bigr)
    \simeq \left(\varprojlim_m\Q^\times/(\Q^\times)^m\right)^2 .
\]
Indeed the cocycle of a splitting changes by a coboundary on
conjugation. Apply Kummer theory at each level, then take limits
along factorials. The invariant groups $\mu_m(\Q)$ are finite,
so their inverse systems have stabilizing images. A completed
coordinate consists of a sign and exponents $a_q\in\widehat{\mathbb Z}$
at the rational primes, with all but finitely many $a_q$ divisible
by $m$ for each fixed $m$. This description follows from unique
factorization modulo $m$th powers. In particular, actual rational torus points
inject into this completion. For odd $n$, knowing the two $n$th
powers already determines both rational coordinates, as in (378).
Knowing two completed classes alone imposes no Fermat equation.

\paragraph{Two cusps with equal toric images.}
For odd $n$ the cusps $[0:1:-1]$ and $[1:-1:0]$ admit parameters
$s=u$ and $s=1/u$, respectively. The two expansions are
\[
 (s,-(1+s^n)^{1/n}),\qquad
 (s^{-1},-s^{-1}(1+s^n)^{1/n}).
\]
Choose the unit tangent in each parameter. The leading coefficients
are $(1,-1)$ in both cases. To see the Kummer class, adjoin
compatible roots of $s$ fixed by the tangential splitting.
The factor with constant coefficient $1$ has a unique root of each
order with constant coefficient $1$. Thus only the leading
coefficients contribute, as in Wickelgren's calculation
\cite[Lemma~4, author pp.~10--11]{sel-WickelgrenThree} and
\cite[E.17]{IIIBFermatTower}.

Already on the cubic the intrinsic geometric abelianization at
three separates \emph{all} the tangent choices at distinct rational
cusps \cite[E.19]{IIIBFermatTower}. Filling in the cusps sends
each section to the point section on $F_3$, an elliptic curve
with any one of these cusps as origin. Each cusp is a flex by its
tangent equation. The ratio of two tangent lines has divisor
three times the difference of the corresponding cusps.
A nonzero difference cannot be principal since a function with
a single simple pole would have degree one. The difference has
exact order three. Reduction at two is good, and the three points
over $\mathbb F_2$ have precisely two nonzero coordinates.
The kernel of reduction over $\Q_2$ is pro-$2$ by the formal
group filtration. A rational third of our difference would have
order nine, impossible by reduction. The mod-three Kummer
class on the compact curve therefore already detects the
difference. Theorem~\ref{thm-p3-power-abelian} studies the full
point-or-cusp condition on the larger abelian group.

\paragraph{The real obstruction on the all-plus quartic.}
Although the torus has its identity section, the
arithmetic extension of $U_4$ has no section even after
abelianizing the geometric group and completing it at two
\cite[E.18, pp.~266--267]{IIIBFermatTower}. Here is the calculation.
Complex conjugation acts freely on $U_4(\mathbb C)$, since the
sum of three real fourth powers can vanish only at the origin.
Its quotient is a connected punctured surface of Euler
characteristic $-8$ and retracts onto a graph. Its fundamental
group $J$ is free of rank nine. The real arithmetic extension is
the profinite completion of the sequence
\[
 1\longrightarrow N\longrightarrow J\longrightarrow C_2
    \longrightarrow 1
\]
of this double cover. Indeed finite covers of the quotient
correspond by pullback to finite covers upstairs with conjugation
descent data. Riemann existence \cite[Expos\'e~XII, Th\'eor\`eme~5.1]{SGA1}
identifies these with finite \'etale covers of the complex curve
with descent data, which are effective for finite \'etale maps.
The topology induced on $N$ is its full profinite topology
because $N$ has finite index.

Choose a free basis $a,b_1,\ldots,b_8$ in which only $a$ maps
nontrivially to $C_2$. One obtains it by multiplying the other
odd generators by $a^{-1}$. With representatives $1,a$ the
Schreier basis of $N$ consists of
\[
 a^2,\quad b_i,\quad ab_i a^{-1}\quad(1\le i\le8).
\]
On the resulting $\mathbb Z_2$-homology, conjugation by $a$ fixes
the first basis vector and interchanges each pair. The square of
a lift of the nonidentity element of $C_2$ has first coordinate
$1+2x$ with $x\in\mathbb Z_2$. It cannot vanish. Equivalently,
taking invariants modulo norms gives $\mathbb Z/2$ in degree two,
with generator represented by $a^2$. The toric target has action
by $-1$ and no invariants, so the extension class dies there.
Restriction at the real place rules out a global section in every
quotient mapping to this intrinsic $2$-adic abelian quotient.

\paragraph{A quotient of order two on geometric homology.}
\phantomsection\label{sec:iiib-even-class}
There is a finite calculation for every even \(n=2r\). It
explains which commutator (377) discards. We use
\cite[E.20 and E.25, pp.~267--268, 281--282]{IIIBFermatTower}.
For the relation to the tower and the explicit covering see
Tome~III.A, Chapter~19, \emph{Which commutators can be discarded
at an even level?} The cup product here is the reduction modulo
two of Ellenberg's obstruction for the punctured line, computed in
\cite[Proposition~7, author pp.~14--15]{sel-WickelgrenThree}.

Take the unit tangent from zero towards one on the line. Send
the positive loops \(x,y\) about zero and one to two reflections
in the dihedral group \(D_8\) of order eight, chosen so that
\(xy\) has order four. Write \(c=(xy)^2=[x,y]\). The tangential
action on \(D_8\) is trivial. Indeed the cyclotomic powers of
the two reflections are odd and the conjugating element for
the second loop belongs to the commutator subgroup
\cite[(12.12), author p.~8]{sel-WickelgrenThree}.
In the left-to-right path convention of Nakamura and
Schneps \cite[version~3.14, p.~7, (2.1) and the next
paragraph]{NilNS}, transport between the two unit
tangents gives \(y\mapsto f_g^{-1}y^{\chi(g)}f_g\)
with \(\chi\) the cyclotomic character and \(f_g\)
in the commutator subgroup. The image of \(f_g\)
lies in the centre \(\langle c\rangle\).

In \(D_8\times G_\Q\) the geometric image from \(U_n\) is
exactly \(\langle c\rangle\). Both winding numbers are even,
and the commutator \([x,y]\) already belongs to the geometric
subgroup of the cover. To find the two winding numbers modulo
two above \(g\in G_\Q\), take the roots \(\sqrt t\) and
\(\sqrt{1-t}\) with leading coefficient one at the tangent.
The tangential section fixes them. On the cover they are,
up to signs, \(i u^r\) and \(i v^r\). Thus both characters
restrict to \(\epsilon=\kappa_2(-1)\), the character of
\(\Q(i)\). In particular the two coordinates in
\(D_8^{\mathrm{ab}}\) are equal. The inverse image of the
diagonal is \(\langle xy\rangle\simeq C_4\), and both possible
lifts over each \(g\) occur since they differ by \(c\).
The resulting quotient of \eqref{eq-fermat-fundamental} is
\[
  1\longrightarrow\langle c\rangle\longrightarrow
     C_4\times_{C_2}G_\Q\longrightarrow G_\Q
      \longrightarrow1 ,
\]
where the maps to \(C_2\) are reduction modulo two and
\(\epsilon\). Choosing \((xy)^{\epsilon(g)}\) gives the factor
set \(c^{\epsilon(g)\epsilon(h)}\), representing
\(\epsilon\cup\epsilon\). Both lifts of complex conjugation
square to \(c\), so no section exists even over \(\R\).

On the geometric group of \(U_n\) the image is abelian of
exponent two. Hence the obstruction survives on its first
homology modulo two. In (377) the same commutator has zero
winding numbers, so its image is trivial. This explains how
(377) can split although the obstruction already occurs on
a quotient of the abelianization at level \(n\).

The same quotient also distinguishes two fillings. The loops
\(x^n,y^n\) have trivial image in \(D_8\), whereas
\((xy)^n\) maps to \(c^r\). Thus the quotient factors through
the affine curve obtained by filling the first two sets of
punctures. It factors through the proper curve precisely for
\(4\mid n\), since filling divides out the closed normal
subgroup generated by the corresponding inertia groups.
See Tome~III.A, Chapter~19, \emph{Filling the punctures},
for the verification on the covering function. This concerns
only this quotient.

These comparisons explain why the abelian tests in the next
chapter specify the geometric group \emph{before} passing to
homology. The information retained by (379) would suffice for
neither test.

\subsection{Scope of the full-group result}\label{sec-fermat-scope}

Theorem~\ref{thm-fermat-main} classifies the full profinite point-or-cusp
Selmer sections for every odd exponent. For quotients of the geometric
fundamental group, the Legendre representation used in its proof need
not factor through the quotient. A section of a quotient also need not
lift to a full section. Thus prosolvable, metabelian, and pro-$p$
classifications require their own arguments; they do not follow by
projecting \eqref{eq-fermat-packets}.

\subsection{From proper local curves to all full sections}
\label{sec-fermat-local}

The argument for Theorem~\ref{thm-fermat-main} starts with local
points or cusps. To obtain these local witnesses from the section
itself we use the surjectivity part of the following preprint result.
It answers the question posed by Sa\"idi
\cite[Question~A, p.~1]{C2SaidiLocal2023}.

\begin{theorem}[Proper local sections, OpenAI]\leavevmode\clubpenalty=10000\relax\label{hyp-fermat-local}\ignorespaces
Let $p$ be any prime, $k$ a finite extension of $\Q_p$ and $X/k$ a
smooth proper geometrically connected curve of genus at least two.
Then the point map
\[
 X(k)\longrightarrow\Sec(X/k)
\]
is bijective for the full \'etale fundamental group, with sections
taken up to conjugacy by $\pi_1(X_{\bar k})$.
\end{theorem}
\sourcecredit{We use \citet[Theorem~1.1, p.~2]{fer-OpenAI2026Padic},
an AI-produced preprint of 6 October 2026. For odd $p$ there is
also a proof in \citet[Theorem~C, p.~3, and Appendices~A--F]{IIIBGoel},
following the same strategy with a different construction of the
covers. A smooth proper curve over $k$ is projective, as required
there. The argument at $p=2$ here depends on the first preprint.}

\paragraph{The valuation attached to a section.}
We give the argument of \citet[\S\S2--7]{fer-OpenAI2026Padic},
following also the exposition in \cite[D.15--D.19]{IIIB149Push}.
The latter works through the same proof. There are two steps.
A section stabilizes a valuation. To see which valuations can occur,
one must compare two towers, the unramified one supplied by the
curve and the one supplied by its function field.

Write $K=k(X)$ and choose a separable closure $K^{\rm sep}$,
with algebraic constants $\bar k$. Put $K_0=\bar k(X)$.
Inside $K^{\rm sep}$ take the compositum $\widetilde K$ of the
function fields of the connected finite \'etale covers of $X$,
using all their $K$-embeddings. Thus $\Gal(\widetilde K/K)$
is $\pi_1(X)$ based at the chosen geometric generic point.
We have $K_0\subset\widetilde K$ by constant extension. Moreover
every connected finite \'etale cover over $\bar k$ occurs after
adjoining constants. Its equations and \'etaleness descend to a
finite extension of $k$, and the constant cover itself is \'etale.

Pop and Stix \cite[preprint, Theorems~26--27, pp.~18--21]{IIIBPopStix2017}
show that the image of a continuous section lies in the decomposition
group of a valuation of $\widetilde K$ over the $p$-adic valuation.
Their fixed points are initially points of the special fibres of
equivariant models, possibly component generic points. On sufficiently
fine covers they use the intersection of conjugate inertia images
to find a fixed component or a fixed node of the stable model.
Above the node the exceptional tree again has a fixed component or
a fixed node. The fixed loci are compact in the constructible
topology. Taking their inverse limit gives the valuation. This
argument applies before one knows of a rational point or a lift
to $G_K$.

The value group on $K$ has rational rank at most two. Indeed two
values rationally independent modulo the values of $k^\times$
would give two algebraically independent functions, since all the
monomials of any polynomial relation would have different values.
Each proper inclusion in a chain of convex subgroups contributes
at least one to the rational rank. Thus we may pass to the rank-one
coarsening, keeping the valuation itself in rank one. The section
still fixes the prolongation of this coarsening. In an algebraic
extension the quotient of value groups is torsion, so the extended
convex subgroup consists exactly of elements having a positive
multiple in the original subgroup.

There are now two possibilities. A nontrivial restriction to $k$
gives its $p$-adic valuation. A trivial restriction gives a horizontal
valuation, which will yield the point. To exclude the former
possibility the essential input is the following assertion of
\citet[Theorem~1.2, p.~3]{fer-OpenAI2026Padic}.

\begin{theorem}[Completion of the full tower, OpenAI]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-completion}\ignorespaces
Let $w$ be any rank-one valuation of $K$ extending the valuation
of $k$. Choose a prolongation to $K^{\rm sep}$ and normalize by
$v(p)=1$. Take both completions with respect to these choices,
regarding the smaller as a closed subfield of the larger. Then
\[
 K^{\rm sep}\subset H:=\widehat{\widetilde K}
       \ \subset\ E:=\widehat{K^{\rm sep}}.
 \qquad\text{In particular}\quad H=E.
\]
\end{theorem}

\begin{proof}
Put $\Omega=\widehat{\bar k}\subset H$. This complete field is
algebraically closed and $v(\Omega^\times)=\Q$, since a nonzero
limit has the absolute value of all sufficiently close approximants.
We use $|x|=p^{-v(x)}$. The two inclusions $K_0\subset H$ and
$\Omega\subset H$ determine an $H$-point of $X_\Omega$. Keep
both its image $\xi$ on the Berkovich curve and the embedding
$\mathcal H(\xi)\hookrightarrow H$ of its completed residue field.
Its projection to $X_{\bar k}$ is generic. Its support on
$X_\Omega$ may even be a closed point. In particular we can
avoid $\xi$ by shrinking disks about any finite set of points of
$X(\bar k)$.

Fix an odd prime $\ell\ne p$. Write $L_\ell$ for the compositum
in $K^{\rm sep}$ of the finite Galois extensions of $K_0$ with
every horizontal ramification index dividing $\ell$. These indices
refer to the closed points of the smooth proper curves over
$\bar k$. At such a point a completed extension of index $e$ is
$\bar k((t^{1/e}))$ over $\bar k((t))$. Indeed the residue field is
algebraically closed of characteristic zero, and every unit admits
an $e$-th root in the completed local ring. Consequently the bound
$e\mid\ell$ persists under subextensions, composita and Galois closure.
In a normalized pullback by $t=u^r a(u)$, with $a$ a unit, the index
becomes $e/\gcd(e,r)$. An \'etale cover on top preserves the bound
as well. No such restriction is placed on ramification in reduction
\cite[Lemma~3.4]{fer-OpenAI2026Padic}.

We shall prove successively
\[
                 \widetilde K\subset L_\ell\subset H,
                 \qquad K^{\rm sep}\subset H.
\]
The first inclusion follows from the description of $\widetilde K$.
For the other two, let $F/K_0$ be finite Galois and let
$C\to X_{\bar k}$ be its smooth proper curve cover, of degree $d$.
If there is no branch point, $F$ already lies in $\widetilde K$.

\paragraph{Gluing over annuli.}
Here is the common step in the two arguments
\cite[\S3]{fer-OpenAI2026Padic}, \cite[D.15]{IIIB149Push}.
The method goes back to Harbater's formal patching. For the rigid
analytic construction following Serre see Liu
\cite[Lemmas~2 and~3]{IIIBLiu95}, and for its Berkovich counterpart
see Poineau \cite[pp.~298--302]{IIIBPoineau}.

At each branch point $b$ take a rational local parameter $t_b$.
Over a sufficiently small open disk $B_b$ about $b$ in
$X_\Omega^{\rm an}$ the cover is a disjoint union of maps
\[
                      z^e=t_b,
\]
one for each point above $b$, including those of index one.
Indeed in an analytic coordinate $u$ at that point,
$t_b=u^e a(u)$ with $a(0)\ne0$. After extracting a constant root
one can shrink until
$v(a(u)/a(0)-1)>v_p(e)+1/(p-1)$. Then
$\exp(e^{-1}\log(a(u)/a(0)))$ converges locally uniformly and
gives the remaining root, also when $p\mid e$. The resulting
coordinate $z$ has nonzero derivative. Take disjoint coordinate
disks upstairs. The image of their compact complement avoids $b$,
so shrinking downstairs once more accounts for the entire inverse
disk. Choose the $B_b$ disjoint and avoiding $\xi$.

Let $m_b$ be a common multiple of the indices over $b$. Suppose
$g\colon Y\to X_\Omega$ is a finite map from a smooth proper
connected curve, and for each $b$ we have a collar
\[
 A_b=\{r_b<|t_b|<R_b\}\subset B_b,\qquad 0<r_b<R_b,
\]
and an analytic $m_b$-th root of $g^*t_b$ on \emph{all} of
$g^{-1}A_b$. Take the exterior open set $U$ on $X_\Omega^{\rm an}$
by deleting the closed disks $|t_b|\le r_b$ in $B_b$.
Over $g^{-1}U$ pull back the original cover. Over each inverse
open disk $|t_b|<R_b$ take the trivial cover of degree $d$.
On the overlap, raising the given root to $m_b/e$ and multiplying
by all $e$-th roots of unity yields every sheet in that chart.
The roots have the required radii and their pairwise differences
are units, even if a constant difference has small norm.
This trivializes the full pullback on the overlap. Since different
disks are disjoint, the identifications glue the finite \'etale
algebras without a further compatibility condition.

Proper analytic GAGA algebraizes the resulting coherent algebra,
including its multiplication and unit. Finiteness and \'etaleness
can be checked after analytification
\cite[Appendix~A, Theorem~A.1(ii), pp.~321--326]{IIIBPoineau},
\cite[Facts~5.1.5--5.1.6 and Exercise~5.1.7(ii)]{IIIBTemkin2010}.
Any connected component $V_\Omega$ gives a finite \'etale cover
of $Y$, since its nonempty image is open and closed. Above $U$
it carries an analytic map to $C_\Omega^{\rm an}$ over
$X_\Omega^{\rm an}$.

\paragraph{Evaluating the exterior map.}
Suppose this composite cover of $X_\Omega$ comes by scalar extension
from $V\to X_{\bar k}$ and $\bar k(V)$ embeds in $H$ over $K_0$.
Together with the fixed embedding of $\Omega$ this gives an
$H$-point of $V_\Omega$ over the original $H$-point of $X_\Omega$.
It lies above $U$, so evaluation gives an $H$-point of $C_\Omega$
\cite[Fact~5.1.3]{IIIBTemkin2010}. Its projection to $C$ lies
over the generic point of $X_{\bar k}$, hence is generic because
the map is finite. We obtain a $K_0$-embedding $F\hookrightarrow H$.
Inside $E$ the image must be the chosen $F$. Indeed the minimal
polynomial of a primitive element already splits in $F$, and the
image has the same degree. This is the reason to work with normal
extensions and to keep the specified valued point.

For the descent we shall use the invariance of finite \'etale
covers of a proper variety under extension of algebraically closed
fields \cite[Expos\'e~X, Corollaire~1.8]{SGA1}. First we shall
descend $V_\Omega\to X_\Omega$ itself, which will be \'etale in
that case. Later only the upper cover $V_\Omega\to Y$ will be
\'etale and we shall already have a model of $Y$ over $\bar k$.
The exterior analytic map and the chosen roots can stay over
$\Omega$.

\paragraph{Units and edges.}
First take $F$ with all horizontal indices dividing $\ell$.
We need $\ell$-th roots, so we may use the prime-to-$p$ geometry
of stable reduction. We follow \cite[\S4]{fer-OpenAI2026Padic}
and \cite[D.16]{IIIB149Push}.

In an open annulus with parameter $S$ any analytic unit has the
form
\[
                  cS^n(1+h),\qquad |h|<1,
\]
with $c\in\Omega^\times$, $n\in\Z$, and zero constant Laurent
coefficient in $h$. Indeed on a circle $v(S)=s\in\Q$ rescale
the parameter to norm one and divide the function by a coefficient
of maximal norm in this parameter. Multiplicativity of the Gauss
norm shows that its reduction is a unit in the Laurent polynomial
ring, hence a monomial. There is a unique dominant exponent.
A change of exponent would require a tie, necessarily at rational
$s$ because coefficient valuations are rational. On each closed
subannulus only finitely many terms can compete by uniform
convergence. This gives a single exponent throughout, the slope
of the valuation in the coordinate $s$. On an open disk the same
argument on closed subdisks uses polynomial reduction, so a unit
has constant norm. Compare Baker, Payne and Rabinoff
\cite[Propositions~2.2 and~2.5]{IIIBBPR}.
The binomial series for $(1+h)^{1/\ell}$ converges uniformly on
closed subannuli since $1/\ell\in\Z_p$. Thus an $\ell$-th root
of the coordinate gives one of every unit. An exponent divisible
by $\ell$ already suffices without a further change of coordinate.

Consider the stable model of a proper curve of genus at least two
with split reduction, over a finite extension of $k$, and work on
its analytification over $\Omega$. To each vertex of the skeleton
attach the smooth normalization of the corresponding component
over the algebraically closed residue field. The tangent directions
of its incident edges mark the two branches of each node, on the
same curve in the case of a loop. The tube of a node with local
equation $ST=a$ is an open annulus of length $v(a)$.
It consists of all points retracting to the interior of its edge.

We use the lifting theorem of Amini, Baker, Brugall\'e and Rabinoff
\cite[Definitions~2.19, 2.21, 4.25 and~4.31, Theorem~7.7]{IIIBABBR}.
The data are a finite harmonic map of metric graphs with maps on
the residue curves. Each marked fibre must give exactly the half-edges
above that mark, with ramification indices equal to the edge
expansions. In particular their sum in every direction is the local
degree. The maps of curves must be tame and separable, with all
ramification accounted for at these marks and zero ramification
in the augmented graph. With no punctures, the resulting lift is
finite \'etale, since the puncture set must contain all branch
points. Loop edges are allowed. In the proof one subdivides them
and lifts the new two-pointed rational pieces by power maps.

The skeleton upstairs is the full inverse image of the skeleton.
Each complementary open ball thus maps into one such ball downstairs,
and by continuity its attachment point maps to the attachment point.
Consequently retractions commute and the inverse image of a node
annulus is precisely the union of the annuli over its edge.
This observation controls points off the skeleton too.

Suppose first that the edge of interest lies on a simple circuit.
At each circuit vertex let $P,Q$ be its two circuit marks.
Take a divisor $D$ of degree zero with $\ell[D]=[P-Q]$, possible
by surjectivity of multiplication on the Jacobian. A function
with divisor $P-Q-\ell D$ gives, on adjoining its $\ell$-th root,
a connected cyclic cover of degree $\ell$. It is totally ramified
at $P,Q$ and unramified elsewhere. Over each circuit edge take
one edge with expansion $\ell$ and length divided by $\ell$.
Elsewhere take $\ell$ identity copies of each remaining vertex
curve and match the $\ell$ points over the two ends of each
remaining edge in pairs of expansion one. This includes chords
and unused loops. A path to the circuit lifts from every outside
vertex, proving connectedness. At each circuit vertex the formula
\[
                2g'-2=\ell(2g-2)+2(\ell-1)
\]
accounts for precisely the two edge contributions. The other
vertices have no ramification. The lifting theorem applies.
On every inverse annulus over the chosen edge the old coordinate
has exponent $\pm\ell$ in a new parameter, by the expansion on
the skeleton. The unit calculation supplies the root.

If an edge separates the graph, cut it, retaining its two boundary
marks. Each side contains a circuit or a vertex of positive genus.
Otherwise it would be a rational tree on $b$ vertices with total
valence $2b-1$ including the half-edge, whereas stability requires
at least $3b$. Make a connected unramified cover of degree $\ell$
on each side. In the first case take the graph cover given by
a surjection from the graph fundamental group onto $\Z/\ell$,
with identity residue maps. In the second, on one positive-genus
curve choose a line bundle $L$ of exact order $\ell$
\cite[Theorem~8.2 and Remark~8.4]{ThetaMilne}.
Trivializing $L^{\otimes\ell}$ defines the algebra
$\bigoplus_{j=0}^{\ell-1} L^{\otimes j}$. Its cover is \'etale
since $\ell$ is invertible, and connected since the nontrivial
degree-zero summands have no global sections. Use $\ell$ copies
at the other vertices and match marked fibres. Lifts of paths to
the distinguished vertex show connectedness.

Pair the $\ell$ points above each cut end with those above the
other end. All expansions are one and the residue covers are
unramified. The lift again has a stable triangulation, since
$2g-2+\operatorname{valence}$ is multiplied by the local degree
at every vertex. Removing any one of the $\ell$ edges over the
cut leaves the two connected sides joined. Thus each lies on a
circuit. Apply the preceding construction separately to each,
using the unit calculation for the original coordinate on each
intermediate annulus. Take a connected component of the fibre
product of the resulting finite \'etale covers. It surjects
onto each connected factor by finiteness and openness. All the
roots persist, and the same procedure works simultaneously for
any finite list of stable edges.

\paragraph{Finding the edges above the branch disks.}
The original branch disks need not meet any stable edge. Descend
the curve, marked points and rational parameters to a finite
extension of $k$. After further extension take a split semistable
model with disjoint sections through smooth points. In an integral
parameter $u_b$ at such a section, successive blowups at its
reductions give annuli
\[
             |\pi|^{j+1}<|u_b|<|\pi|^j
\]
for a uniformizer $\pi$. On a small disk $t_b/u_b$ is a unit of
constant norm. Choosing $j$ sufficiently large thus gives a node
annulus inside each $B_b$, concentric in $t_b$. Forget the markings.

These nodes could disappear on stabilization. Mochizuki and
Tsujimura \cite[Theorem~A, Theorem~2.17 and Proposition~2.4(iv)]{IIIBRNS}
give, after finite extension, a connected finite \'etale cover
whose \emph{stable} model maps to this prescribed model.
Indeed we may take all primes, so the set contains $p$ and a
second prime, and the residue field is finite. Their resolution
theorem realizes each of the finitely many component valuations
on a stable model upstairs. The compositum and the argument of
\cite[pp.~53--54]{IIIBRNS} give the model morphism.
We only need compatibility with reduction. Extend constants to
split the reduction and take a geometric connected component.

For each of our target annuli choose an irrational valuation level
strictly between its endpoints. No point above that level reduces
to a component generic point. Such a vertex has rational value
on the pullback of $t_b$. Nor can a point there reduce to a smooth
closed point. Its whole disk tube would then map into the target
node annulus and the pullback, a unit on that disk, would have
constant rational valuation. Thus all points above the level are
in the finite union of the source node annuli mapping to the target
node. Intersect the closed complement of that union with the
preimage of a closed concentric subannulus about the level.
The intersection is compact by properness. Its image under the
valuation of the pulled-back parameter is compact and misses the
chosen level. A whole open interval about that level with rational
endpoints therefore gives a collar whose entire preimage lies in
the union.

On each of these stable annuli the pulled-back $t_b$ is a unit.
The stable-edge construction gives one connected finite \'etale
cover providing roots for all of them. In the gluing argument
take this composite for $Y\to X_\Omega$ and $m_b=\ell$ for every
$b$. The composite $V_\Omega\to X_\Omega$ is finite \'etale and
descends to $\bar k$. Its function field embeds in $\widetilde K$,
so evaluation yields $F\subset H$. Taking the compositum proves
$L_\ell\subset H$.

\paragraph{An arbitrary root from a curve with parallel edges.}
Now the indices of $F$ can be arbitrary. The following construction
of \citet[Lemma~5.1 and Proposition~5.2]{fer-OpenAI2026Padic},
also given in \cite[D.17]{IIIB149Push}, separates the order $m$
of the desired root from the horizontal indices of the auxiliary
cover. Choose an integer $D>v_p(m)+1/(p-1)$ and
$\alpha\in\bar k^\times$ with $a=v(\alpha)>2D$. Take the smooth
projective normalization $Z$ of
\[
                     y^\ell=\frac{T(T-1)}{T-\alpha}.
\]
The orders at $0,\alpha,1,\infty$ are $1,-1,1,-1$. The cover
is connected and totally ramified there, so
$2g(Z)-2=-2\ell+4(\ell-1)$.

Blow up the line over the valuation ring in the ideal $(T,\alpha)$
and normalize in $Z$, extending the finite constant field as needed.
The four sections are disjoint through smooth points, and the two
rational base components meet at $TU=\alpha$. On the outer
component and on the inner one with coordinate $S=T/\alpha$,
the functions defining the residue covers are respectively
$T-1$ and $-S/(S-1)$. Each has just two branch points and gives
a rational component. At a branch section the function or its
inverse is a simple relative parameter, so the normalization
is smooth there. At the node the function is $(T-1)/(1-U)$,
a unit reducing to $-1$. There are $\ell$ split copies of the
node since $\ell$ is invertible. Elsewhere away from the branch
sections the map is \'etale. This gives a stable model with two
rational vertices joined by $\ell\ge3$ parallel edges of length
$a$. In fact over $0<v(T)<a$ both $1-T$ and $1-\alpha/T$
have analytic $\ell$-th roots, so the inverse image consists of
exactly $\ell$ annuli, each with coordinate $T$.

The Jacobian $J$ of $Z$ is totally degenerate. We use the
uniformization of Raynaud and Bosch--L\"utkebohmert in the form
of Baker and Rabinoff \cite[\S\S4.1--4.2 and~4.5.2]{IIIBBR}.
For the skeleton $\Gamma$, the split torus $\mathbb T$ with
character lattice $H_1(\Gamma,\Z)$ gives a topological covering
and local analytic isomorphism
\[
        q\colon\mathbb T^{\rm an}\longrightarrow J_\Omega^{\rm an}
        \quad\text{with free discrete kernel }\Lambda.
\]
Take an Abel--Jacobi map $i\colon Z\to J$ based at a $\bar k$-point.
Each of the open annuli $A_j$ upstairs retracts by a strong
deformation to its open skeletal interval and is locally path
connected \cite[\S2.3]{IIIBBPR}, \cite[4.3.4]{IIIBTemkin2010}.
Hence $i$ has a continuous lift $f_j$ on $A_j$, analytic by
the local inverse property of $q$.

Orient the parallel edges by increasing $s=v(T)$. For any edge
$e_j$ choose another $e_{j'}$ and evaluate the character $\chi_j$
of the cycle $e_j-e_{j'}$. Compatibility of the two Abel--Jacobi
maps \cite[Proposition~6.1 and Corollary~6.6]{IIIBBR} identifies
the change of its valuation with integration against this cycle.
On a segment of $e_j$ the integral is the length of the segment,
since its coefficient in the cycle is one. Changing lifts adds a
constant period. Thus, inverting the character if the opposite sign
convention is used, the slope is exactly one. The unit calculation
gives
\[
             \chi_j(f_j)=c_j T(1+h_j),\qquad
             h_j=\sum_{n\ne0} h_{j,n}T^n.
\]

Pull back $[m]\colon J\to J$ along $i$. This is finite \'etale in
characteristic zero even when $p\mid m$. On the pullback over
$A_j$ lift the second projection locally to the torus, writing $b$
for a lift and suppressing pullbacks from $A_j$. The ratio
$b^m/f_j$ is a locally constant period. Changing $b$ by a period
changes the ratio by an $m$-th power in $\Lambda$. Partition the
whole pullback into the open and closed parts indexed by
$\Lambda/\Lambda^m$. On each part choose a representative
$\lambda$ and adjust the lifts by locally constant periods so that
$b^m=\lambda f_j$. On overlaps the adjusted lifts differ by an
$m$-torsion period and therefore agree. Dividing $\chi_j(b)$
by a constant $m$-th root of $\chi_j(\lambda)$ now gives a root
of $\chi_j(f_j)$ on every part.

For $n>0$, dominance of the actual linear term at all radii
implies
\[
          v(h_{j,n})\ge0,\qquad v(h_{j,-n})\ge na.
\]
Indeed let $s$ tend respectively to $0$ and to $a$ in
$v(h_{j,r})+rs>0$ for each nonzero coefficient. Thus on the
middle annulus $D<s<a-D$,
\[
 v(h_j)\ge\min(s,a-s)>D,\qquad
 v\bigl(m^{-1}\log(1+h_j)\bigr)>1/(p-1).
\]
The exponential of the last argument supplies the root of
$1+h_j$, with uniform convergence on closed subannuli. Dividing
out this and a constant root of $c_j$ gives the required $m$-th
root of $T$ on the entire inverse middle annulus. We may choose
any connected component of the algebraic pullback over $\bar k$.
Its horizontal indices over the line still divide $\ell$.

\paragraph{Finishing the comparison of fields.}
At each branch point take $m=m_b$ and choose
$\beta_b\in\bar k^\times$ smaller in absolute value than the
radius of $B_b$ in $t_b$. Pull back the auxiliary cover by the
nonconstant rational function $T=t_b/\beta_b$ on $X_{\bar k}$.
Normalize and take a connected component $W_b$.
A constant root of $\beta_b$ converts the root just constructed
into one of $t_b$ above the collar
\[
      |\beta_b|p^{-(a-D)}<|t_b|<|\beta_b|p^{-D}
\]
in $B_b$, with $a,D$ chosen for $m_b$. Take a common smooth
proper cover $W$ by forming the compositum of the $\bar k(W_b)$
inside $K^{\rm sep}$. Its horizontal indices still divide $\ell$,
and all the required roots pull back to $W_\Omega$.

Use $Y=W_\Omega$ in the gluing argument. Descend the resulting
finite \'etale cover to $V\to W$ over $\bar k$. The composite
$V\to X_{\bar k}$ has horizontal indices dividing $\ell$, even
after Galois closure. Its field therefore embeds over $K_0$ in
$L_\ell\subset H$. Evaluation gives $F\subset H$ as before
\cite[\S6]{fer-OpenAI2026Padic}, \cite[D.18]{IIIB149Push}.
Taking the union over finite Galois $F/K_0$ gives the asserted
inclusion of $K^{\rm sep}$, which is dense in $E$. This proves
the theorem. At $p=2$ one may take $\ell=3$ throughout.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hyp-fermat-local}]
Return to the valuation stabilized by the section. We first exclude
a rank-one coarsening $w$ extending the $p$-adic valuation, by
\cite[\S7]{fer-OpenAI2026Padic} and \cite[D.19]{IIIB149Push}.
Write $\widetilde w$ for the given prolongation to $\widetilde K$
and $w'$ for a prolongation of this one to $K^{\rm sep}$.
Then restriction gives an isomorphism
\[
 D_{w'}(K^{\rm sep}/K)\ \xrightarrow{\ \sim\ }\
 D_{\widetilde w}(\widetilde K/K).
\]
Indeed an arbitrary lift to $G_K$ of an element on the right can
be adjusted by $G_{\widetilde K}$, which acts transitively on the
prolongations of $\widetilde w$. This follows at finite normal
levels and then by compactness. Every element on the left preserves
the absolute value since the scale is fixed by $v(p)=1$. Thus it
extends to $E$. An element of the kernel fixes $H$ pointwise and so
is trivial by Theorem~\ref{thm-fermat-completion}. Both groups are
closed, since membership in a valuation ring can be tested on
finite orbits. The continuous bijection is a homeomorphism.

Inverting restriction lifts the section to a birational section
with image $\Sigma\subset G_K$ stabilizing $w'$. Koenigsmann's
birational theorem
\cite[preprint, Observation~1.3, Definition~1.4 and Proposition~2.4(2)]{IIIBKoenigsmann2005}
applies over this finite extension of $\Q_p$ to the smooth complete
curve $X$. It puts $\Sigma$ in the decomposition group of a
prolongation of $\operatorname{ord}_a$ for some $a\in X(k)$.

Here is why the two stabilizations are incompatible. Set
$M=(K^{\rm sep})^\Sigma$. Then $G_M=\Sigma$ by closedness.
Restrict $w'$ and the horizontal prolongation to $M$, obtaining
$v_1,v_2$. Each is henselian, since $G_M$ fixes a prolongation
and acts transitively on all of them. They still have rank one
by the torsion property of value groups. We have $v_1(p)=1$
and $v_2(k^\times)=0$. A nonsquare $d\in k^\times$ remains a
nonsquare in $M$, since any square root belongs to $\bar k$ and
$\Sigma$ maps onto $G_k$.

Take a uniformizer $t$ at $a$ and an integer $N>v_1(t)$.
For $z=p^N/t$ we have $v_1(z)>0$ and $v_2(z)<0$. For $r>0$ put
\[
                 q_r=\frac{d+z^r}{1+z^r}.
\]
The denominator is nonzero and
\begin{align*}
 v_1(q_r/d-1)&=v_1((1-d)/d)+r v_1(z),\\
 v_2(q_r-1)&=v_2(d-1)-r v_2(z).
\end{align*}
These eventually exceed $2v_1(2)$ and $2v_2(2)$, respectively.
Hensel's lemma at $1$ gives a square root of $q_r/d$ for the
first valuation and one of $q_r$ for the second, both in $M$.
Their quotient makes $d$ a square in $M$, a contradiction.
This also covers residue characteristic two.

The rank-one coarsening is therefore trivial on $k$. By properness
it has a centre on $X$, necessarily a closed point $a$ because
the valuation is nontrivial. Its ring dominates the discrete
valuation ring $\mathcal O_{X,a}$, so it is the valuation of $a$,
as one sees by factoring out powers of a uniformizer. The chosen
prolongation selects a geometric point above $a$. Its decomposition
group projects into the corresponding conjugate of $G_{k(a)}$
inside $G_k$. Surjectivity forces $k(a)=k$. Horizontal inertia
vanishes on the \'etale tower, so the decomposition group projects
isomorphically to $G_k$ and yields the point section
\cite[preprint, \S6.1]{IIIBPopStix2017}. The choice of geometric
lift accounts for the conjugation by $\pi_1(X_{\bar k})$.

Finally suppose two points $a,b$ give the same section class.
Map $X$ to its Jacobian $J$ by $x\mapsto[x-a]$. In each finite
\'etale multiplication cover $[n]$ of $J$, the fibre at $0$
has a rational lift. After pullback, the two conjugate actions
on a geometric fibre have the same fixed-point test, so
$[b-a]\in nJ(k)$ for every $n\ge1$. The local logarithm identifies
an open subgroup $U$ of $J(k)$ with a lattice in its Lie algebra.
Its index $d$ is finite by compactness. Taking $n=dp^r$ puts
$[b-a]$ in $\bigcap_r p^r U=0$. A principal difference of two
distinct points would give a degree-one map to the line, impossible
in positive genus. This proves injectivity.
\end{proof}

One use of the theorem needs only one prime. For the
factorization in Proposition~\ref{prop:iiib-one-place} an
embedding in a single finite extension of \(\mathbb Q_p\)
preserves the whole geometric homomorphism. The Selmer
condition below tests local sections at every place, so the
argument there needs the assertion also at places above \(2\).

\paragraph{Other constructions.}
Goel \cite[Appendices~B--F]{IIIBGoel} instead obtains positive-genus
vertices at increasing depths from characters on a formal Jacobian
and an Artin--Schreier reduction. His construction uses tame
index four at the nodes, square roots on the first collars and a
degree-two map from a Tate curve for the second step. It requires
odd residue characteristic. The December lectures of Hoshi,
Mochizuki and Tsujimura \cite[pp.~14--16]{IIIBHMT} outline a
geometrically pro-$\Sigma$ approach with $p\in\Sigma$ and another
prime in $\Sigma$. We use no assertion from that outline.

\begin{corollary}[Full sections of the affine curves]\leavevmode\clubpenalty=10000\relax\label{cor-fermat-all}\ignorespaces
Using Theorem~\ref{hyp-fermat-local}, every full section of a
hyperbolic curve over a number field is Selmer. In particular,
for odd $n\ge3$ the full sections of $U_n/\Q$ form exactly the
three packets of \eqref{eq-fermat-packets}. For $C_n/\Q$,
$n\ge3$, they form the three packets in odd degree and the four
packets in even degree of Theorem~\ref{thm-fermat-classical}.
If $X_1(N)$ has positive genus, every full section of $Y_1(N)/\Q$
is cuspidal at a unique rational cusp.
\end{corollary}
\sourcecredit{The Selmer classification uses
Theorems~\ref{thm-fermat-main} and~\ref{thm-fermat-classical} and
Corollary~\ref{cor-fermat-modular-even}. Only the passage to
arbitrary sections needs the proper local input. Compare
\cite[\S11, pp.~13--14]{IIIBFermatPaper}, where this passage is
given as an implication.}

\begin{lemma}[High-genus neighborhoods]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-highgenus}\ignorespaces
Let $U/k$ be a smooth affine hyperbolic curve in characteristic zero
and let $s$ be a full section. The section neighborhoods whose smooth
proper compactifications have genus at least two are cofinal. \end{lemma} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Corollaire~2.12]{SGA1}; \citet[Tag~0C1D]{c2fer-stacks}.} \begin{proof} Let $g$ be the genus of the compactification and let $r$ be its
number of geometric punctures. Choose an integer $M>0$ with
$r/M<2g-2+r$, possible by hyperbolicity, and a prime $q>M$.
For each puncture the geometric group $\Delta=\pi_1(U_{\kbar})$
has a finite quotient in which the chosen inertia generator has
order $q$. Indeed use the presentation of
\citet[Expos\'e~XIII, Corollaire~2.12]{SGA1}.
With at least two punctures, send the chosen generator to $1$
in $\Z/q$, a second to $-1$ and all remaining generators to $0$.
With one puncture, hyperbolicity gives $g\ge1$. Send the first
handle pair to $1+E_{12},1+E_{23}$ in the upper unitriangular
group of size three over $\mathbb F_q$, the other handle pairs
to $1$, and the puncture to the inverse commutator. Its order
is $q$ because the commutator is $1+E_{13}$.
Intersect the finitely many kernels with the geometric subgroup
of any given section neighborhood. This open subgroup has only
finitely many images under automorphisms, since $\Delta$ is
topologically finitely generated. Their intersection is an open
characteristic subgroup $N$. The product $N\,s(G_k)$ lies in the
given neighborhood and has geometric subgroup $N$.

The resulting geometric cover has degree $d$, and inertia orders
$e_i>M$ at the punctures. Since characteristic zero gives tame
ramification, Riemann--Hurwitz \citep[Tag~0C1D]{c2fer-stacks} reads
\[
 2g'-2=d\left(2g-2+\sum_{i=1}^r(1-e_i^{-1})\right).
\]
The quantity in parentheses exceeds $2g-2+r-r/M>0$.
Thus $g'\ge2$ as required.
\end{proof}

\begin{proposition}[Affine consequence of the proper local theorem]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-local-affine}\ignorespaces
Using Theorem~\ref{hyp-fermat-local} over a finite extension
$k/\Q_p$, every full section of a smooth geometrically connected
hyperbolic curve $U/k$, proper or affine, is a point section or
a section at a $k$-rational point of its boundary. Consequently
every full section of a hyperbolic curve over a number field
is Selmer.
\end{proposition}
\sourcecredit{For the inverse limit see
\cite[proof of (2.8)(iv) and Corollary~(2.10), pp.~154--155]{M149Tamagawa1997},
\cite[proof of Theorem~3.6(2) and Remark~3.7, p.~11]{c2fer-steklov},
\cite[proof of Corollary~11.2, pp.~13--14]{IIIBFermatPaper}
and \cite[D.6]{IIIB149Push}.
For real places see \cite[author version, Corollary~3.13,
p.~26]{IIIBMochizuki2003} and \cite[unnumbered Theorem,
p.~2]{c2fer-real}.}
\begin{proof}
A proper hyperbolic curve has genus at least two. This case is
Theorem~\ref{hyp-fermat-local}. Suppose now that $U$ is affine
with smooth compactification $X$.
Use the cofinal neighborhoods of Lemma~\ref{lem-fermat-highgenus}.
On each compactification $X_N$ the lifted section induces a
section, so $X_N(k)$ is nonempty by the same theorem.
Each $X_N(k)$ is compact Hausdorff by properness over the local
field. The compatibility conditions are closed in the product
of these spaces since the transition maps extend over the
punctures and are continuous. For finitely many conditions take
one point at a common refining level and project it. Compactness
now gives a compatible family. This requires only surjectivity of
the proper point map. There is no need to identify the sections
of the individual compactifications represented by the chosen points.

As in the compactified-tower argument of
Lemma~\ref{lem-fermat-finite-support}, the family is a prolongation
$\widetilde x$ of a point $x\in X(k)$ fixed by $s(G_k)$. Its stabilizer
is $D_{\widetilde x}$, so $s(G_k)\subset D_{\widetilde x}$. For an
interior point this is the point section; at the boundary it is a
section at the rational cusp $x$.
For a number field, apply this result at every finite completion.
The real section theorem \citep[unnumbered Theorem, p.~2]{c2fer-real}
gives the required local description at every real place. There is
no condition to check at a complex place. These are precisely the
local conditions defining a Selmer section, proving the general
global assertion.

Alternatively, at a real place one can use just the proper version
of the real theorem and Lemma~\ref{lem-fermat-highgenus}. Each of these high-genus
compactifications has a nonempty compact real-point set. The inverse
system has a point by compactness, since a common refinement
satisfies each finite collection of compatibility conditions. The
same stabilizer argument applies. Only compactness of the real-point sets is used in taking the
limit. We need make no functorial choice of representatives
of real connected components.

\end{proof}

By Proposition~\ref{prop:m149-central} the same local input
also gives simultaneous cuspidally central lifts past every
finite set of punctures on a fixed curve over a number field.
The distinction between choices on that curve and choices in
its finite \'etale covers is illustrated by
Example~\ref{ex:m149-trace}.

\begin{proof}[Proof of Corollary~\ref{cor-fermat-all}]
Proposition~\ref{prop-fermat-local-affine} supplies the local
conditions in Theorems~\ref{thm-fermat-main} and~\ref{thm-fermat-classical}
and Corollary~\ref{cor-fermat-modular-even}. Each packet consists
of full sections by construction. Thus the classifications exhaust
the full section sets. This argument uses the preprint theorem
at all finite places, including those above two.
\end{proof}

\providecommand{\Gm}{\mathbb G_m}
\providecommand{\Jac}{\operatorname{Jac}}
\providecommand{\Sel}{\operatorname{Sel}}
\providecommand{\Sha}{\mathop{\mathrm{Sha}}}
\providecommand{\rank}{\operatorname{rank}}
\providecommand{\ab}{\mathrm{ab}}
\providecommand{\cts}{\mathrm{cts}}
\providecommand{\loc}{\operatorname{loc}}
\providecommand{\divisor}{\operatorname{div}}
\providecommand{\GQ}{G_{\Q}}
\providecommand{\Br}{\operatorname{Br}}
\providecommand{\AJ}{\operatorname{AJ}}
\providecommand{\ad}{\operatorname{ad}}
\providecommand{\Nm}{\operatorname{N}}
\providecommand{\gr}{\operatorname{gr}}
\providecommand{\coker}{\operatorname{coker}}
\providecommand{\Out}{\operatorname{Out}}
\providecommand{\Fr}{\operatorname{Fr}}

\chapter[Fermat curves and relative localization]{Fermat sections after Hoshi and McCallum, CM factors after Gross--Rohrlich, and Alp\"oge's Dedekind theorem}
\label{ch:fermat-stage2}
\begin{readerhead}
\rhitem{The question.}
In \emph{La Longue Marche} (cote~140-4, scan~173, \S51.16) he asks whether the sections given by the boundary
account for all splittings attached to the affine Fermat curves \cite{GrothCote140-4}; the chapter also returns
to cote~149, scans~53--56 and~35--36 \cite{GrothCote149}. Chapter~\tref{chap-c2-fermat-sections} classifies the
Selmer sections of the full group. With the local input of
Theorem~\tref{hyp-fermat-local}, this exhausts the full sections. This chapter asks the same for quotients of the geometric fundamental group,
mainly its maximal pro-\(3\) quotient, where sections that come from no point and no cusp are known to exist. It
is a collection of separate studies, and its sections can be read independently.

\rhitem{What it proves.}
Let \(r\geq1\). For \(n=3^r\) the sections of the
geometrically pro-\(3\) group which at every place come from
a point or a cusp are exactly the three cusp packets
(Theorem~\tref{thm-p3-unrestricted-main}). Without the local
condition this group has continuum many other sections
unramified outside \(3\) (Theorem~\tref{thm-p3-arbitrary-main}).
The three-packet classification with the local condition also
holds for \(n=p^r\) at an odd regular prime \(p\), using the
geometrically pro-\(p\) group (Theorem~\tref{thm-fermat-regular-packets}),
and for \(n=5\cdot3^r\) and \(7\cdot3^r\) at three
(Theorem~\tref{thm-fermat-mixed-primary}). Each classification
includes the nontrivial lower-central and derived stages.
The local sections at these stages must be images of full
local point or cusp sections.
For the last family the class group of a field of degree \(56\)
has no element of order three
(Proposition~\tref{prop-fermat-mixed-septic-three-class}).
One proof uses the Riemann hypothesis for Dedekind zeta functions.
The other uses principal prime ideals and a discriminant bound
valid throughout the critical strip
(Section~\tref{sec-iiib-seven-ideals}). Local
results at \(3\) concern odd \(n\geq3\). A point-or-cusp
Selmer section in the geometric pro-\(3\) quotient, even after
abelianization, is locally cuspidal there if \(3\mid n\) or
if \(n\) has a divisor \(d\geq5\) prime to three with
\(\Sel(T_3\Jac(v^2+v=u^d))=0\)
(Theorem~\tref{thm-local-main}). The three packets are
distinct at \(3\) already in the abelianization. On the line
minus three points over \(\mathbb Q_3\), the geometrically
pro-\(3\) metabelian quotient separates point sections from
cusps (Theorem~\tref{thm-separation-main}). A warning for
the passage from local to global: for exponents \(n=dm\) with \(m>1\) prime to \(\ell\), infinitely many
independent classes vanish at any given finite set of places (Theorem~\tref{thm-relative-main}). Arithmetic of
Jacobians: the Jacobian of the Fermat curve of exponent \(11\) has rank six and a finite Tate--Shafarevich group
(Theorem~\tref{thm-ce-main}); for multiples of \(19\), the adelic points of the complete Fermat curve that
survive finite abelian descent are its rational points (Theorem~\tref{thm-fermat-nineteen-descent}). Nilpotent
obstructions: on the Fermat cubic minus its nine flexes there is a lattice of rank \(24\) of sections of class
two, each of which lifts to class three, and from any basis at least eight members do not lift to class four
(Theorem~\tref{thm-cubic-family}). Over finite fields: for the complete Fermat quintic over \(\mathbb F_q\), for
a set of primes \(q\) of density \(1/10\) that contains \(11\), all rational points have the same section class
when the geometric pro-\(3\) kernel is truncated at class three
(Theorem~\tref{thm-ff-main-depth}). With the entire geometric
pro-\(3\) kernel, two points on different coordinate lines always
give distinct section classes (Theorem~\tref{thm-ff-main-boundary}).
Both comparisons retain the full Galois group of the finite field.

\rhitem{What it rests on.}
Hoshi's sections of pro-\(p\) groups that come from no point \cite{fer-Hoshi2010}, made explicit by Hoshi and
Tsujimura \cite{fer-HoshiTsujimura2021}; the freeness of Galois groups with restricted ramification, after
Shafarevich \cite{fer-Shafarevich1963}; McCallum on Brauer classes and Coleman integrals on Fermat curves
\cite{fer-McCallum2001Brauer,fer-McCallum1994}; Gross and Rohrlich on the factors of Fermat Jacobians
\cite{fer-GrossRohrlich1978}; Shu on their root numbers and Selmer groups \cite{fer-ShuExpanded2021}; Zhang's
theorem on Heegner points over totally real fields \cite{fer-Zhang2001}; Sa\"idi \cite{fer-Saidi2022}; Stoll
\cite{sel-Stoll2007}; the obstruction theory of Ellenberg in Wickelgren's form \cite{fer-Wickelgren2012}; and the
extended Riemann hypothesis for Dedekind zeta functions
of L.~Alpöge and an anonymous collaborator with Claude, used in
one proof of the septic class-group bound
\cite{Alpoge2026Statements,IIIBLeanSources}. For the other see
\cite[\S\S15.7--15.8]{q31-FermatQuotientsAI2026}. The chapter develops the manuscript
\cite{IIIBCubicTower}. For the two obstruction calculations and the
scope of the local hypothesis see p.~\pageref{sec-iiib-cubic-ranks}.

\rhitem{What stays open.}
The section headed \emph{Remaining questions} lists them. Which of the classes of
Theorem~\tref{thm-relative-main} are differences of Selmer sections is not known. At exponent \(31\) the tenfold factor has rational
\(31\)-adic Selmer dimension two if \(E_{24}\) lifts at every level
and zero otherwise (Corollary~\tref{cor-fermat-thirtyone-selmer-dim}).
Failure at a finite level therefore gives rank zero. In the other
case the deduction of rank two uses the finiteness of the
Tate--Shafarevich group \cite[Theorem~1.1]{IIIBSha}. The point-or-cusp condition here asks for local
representatives in the specified quotient. The proper local theorem
for full sections supplies no such representatives for arbitrary
quotient sections.
\end{readerhead}

\noindent\emph{Methods: arithmetic free pro-$p$ groups, dual isogeny descent,
compact Kummer theory, cyclic Fermat quotients, supported Brauer classes,
CM characters, and integral lower-central calculations.}

\paragraph{Human sources and the questions they supply.}
Hoshi's lifting construction gives nongeometric pro-$p$ sections over
appropriate cyclotomic fields and their completions. Hoshi--Tsujimura make
the prescribed-unit construction explicit for punctured projective lines.
Their field, regularity and ramification hypotheses remain part of those
results \cite[Theorem~A, Lemma~3.2 and Theorem~3.5]{fer-Hoshi2010}
\cite[Theorem~2.4 and Corollary~2.5]{fer-HoshiTsujimura2021}.
Shafarevich's arithmetic freeness theorem and the formulation by Gras give
the free source; Medvedovsky supplies the exchanged basis at three
\cite[Example~1 after Theorem~5, p.~82]{fer-Shafarevich1963}
\cite[Theorem~1.2]{fer-Gras2019}\cite[Theorem~12]{fer-Medvedovsky2016}.
The constructions over $\Q$ and the treatment of all local witnesses below
include the additional descent and integral arguments they require.

McCallum's supported Brauer classes and Coleman-integral bounds supply
the local arithmetic constraints. Gross--Rohrlich provide the cyclic
Fermat factors and their classical rank results. Sa\"idi's local--global
injectivity applies to an arithmetic action and a set of places of
density one; it is used after constructing the common global tangent
\cite[Theorem~A and Propositions~2--3]{fer-McCallum2001Brauer}
\cite[Theorem~5 and Lemmas~9--10]{fer-McCallum1994}
\cite[Theorems~1.1,2.1 and \S4]{fer-GrossRohrlich1978}
\cite[Propositions~3.1--3.2 and Theorem~B]{fer-Saidi2022}.
Ellenberg's obstruction framework, as developed in the precise
all-lifts setting by Wickelgren, motivates the nilpotent obstruction;
the fixed integral lattices and finite matrices in this chapter are
additional constructions \cite[\S12.2.3]{fer-Wickelgren2012}.

For the mixed septic tower we give two proofs of
Proposition~\ref{prop-fermat-mixed-septic-three-class}.
The first uses an order-seven action and the result on Dedekind
zeta functions of L.~Alp\"oge and an anonymous collaborator
working with Claude
\cite[\nolinkurl{ExtendedRiemannHypothesis.lean}, lines~8--12]{Alpoge2026Statements}.
See also the formal proof in project~14 of \cite{IIIBLeanSources}.
We use the result as stated. The second proof uses the splitting
of $592$ primes in a hypothetical unramified cubic extension
\cite[\S15.8]{q31-FermatQuotientsAI2026}. Its discriminant bound
works without a hypothesis on the zeros.

\paragraph{Sources.}
For the calculations on the punctured cubic see
\cite{IIIBPush,IIIBCubic,IIIBCubicTower}. GPT-6 Astra gives the local criteria and the proof by valuations of
Theorem~\ref{thm-relative-main} in \cite[Theorems~F--H,
\S\S18--22, pp.~81--96]{IIIBCubicTower}. The second proof,
using inertia, is due to GPT-6 Astra in the December treatment
of this chapter \cite[Theorem~28.84]{IIIBFermatDecember}.

The remaining mathematical questions, including eventual disappearance
of the weight-$24$ cyclotomic-unit class at thirty-one, remain explicitly
open. The theorems of L.~Alp\"oge and an anonymous collaborator
do not by themselves turn an unperformed finite calculation or a missing
nonabelian lift into a proved conclusion.

\section{From local centers to global packets}
Write $X_n:X^n+Y^n+Z^n=0$ and let $U_n$ be the complement of its coordinate cusps. Whenever we complete geometrically at three we retain the full arithmetic Galois group. A point-or-cusp witness at a place is a local section arising from a point of $U_n$ or from the inertia packet at a cusp, in either case rational over the local field, before taking any further geometric quotient. Thus the local condition on a quotient makes sense even for a section which has no global lift. This distinction underlies both the classification and the two failures of finite detection in this chapter.

\begin{theorem}[Cusp centers and compact localization]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-combined}\ignorespaces
Let $n\ge3$ be odd, with $\gcd(n,231)>1$. Put \(N_n=\pi_1(U_{n,\overline{\Q}})^{(3)}\).
Let \(R=N_n/J\), where \(J\) is a closed Galois-stable
normal subgroup of \(N_n\) contained in its closed commutator subgroup. For every point-or-cusp Selmer section over $\Q$, every witness at three is centered at one of $(0:-1:1)$, $(-1:0:1)$ and $(1:-1:0)$. The three cusp packets have distinct images at that place, even in geometric abelianization.
At $n=11$, $\Sha(\Jac(X_{11})/\Q)$ is finite, the compact integral Selmer group localizes injectively at its coefficient prime for every prime $\ell$, and at $\ell=3$ it is free of rank six. \end{theorem} \sourcecredit{The proof uses the local cusp criterion and compact localization
on Fermat curves. Two comparisons help distinguish the question.
For a smooth variety over a field of characteristic zero,
\citet[Theorem~A, p.~1]{fer-CC2026} prove that the \emph{closure}
of the cuspidal set is independent of the normal crossings
compactification. For the universal complete curve of genus
\(g\geq3\) with \(m\geq1\) ordered markings over a finitely
generated extension of \(\Q\),
\citet[main theorem, p.~2]{fer-LW2026} obtain exactly the \(m\)
tautological classes, over the moduli stack and its function
field, both for the full group and after geometric pro-\(\ell\)
completion. Here we fix one open curve and impose local conditions.} For $n=3^r$ the answer is global: Theorem~\ref{thm-p3-unrestricted-main} identifies three entire packets, and Theorem~\ref{thm-p3-arbitrary-main} constructs continuum-sized families as soon as one drops the local geometry condition. At general exponents the distinction between a common local center and a common global parameter is real. At the cubic the lattice in Theorem~\ref{thm-cubic-family} measures a class-four obstruction after specifying an actual local section at seventeen. Proposition~\ref{prop-cubic-restricted-exact-rank} proves that its common congruence map has rank eight for all nine admissible Galois actions, with a sixteen-dimensional kernel. Theorem~\ref{thm-alternative-cubic-seven} gives a separate rank-seven certificate, obtained in a different commutator module. Both necessary conditions apply after metabelianization and after reducing the other cusp inertia kernel to class two (Theorem~\ref{thm-cubic-family} and Corollary~\ref{cor-alternative-cubic-seven-quotients}). At the proper quintic Theorem~\ref{thm-ff-main-depth} gives primes of density $1/10$ where every class-three section is conjugate. These are different geometric groups: throughout the text an open Fermat curve is distinguished from its compactification.
For full profinite sections see Chapter~\ref{chap-c2-fermat-sections}
and \cite{IIIBFermatPaper}. The cubic descent used to locate a
point or cusp at three is Corollary~\ref{cor-p3-cubic-control}.
The problem of lifting from class two at a prescribed local
class at seventeen is treated on p.~\pageref{sec-iiib-cubic-ranks}.
Carlson and Corwin prove that the closure of the cuspidal set is independent of the normal-crossings compactification of a smooth variety in characteristic zero \citep[Theorem~A]{fer-CC2026}. Luo and Watanabe classify sections of the generic complete marked curve of genus at least three over a moduli function field, both profinitely and geometrically pro-$\ell$ \citep[Introduction, main theorems]{fer-LW2026}. Here the arithmetic field and the affine Fermat curves are fixed.

Over the proper signed Fermat curve at every positive multiple of thirteen or nineteen, finite abelian descent cuts the modified adelic set down to the rational points (Theorems~\ref{thm-fermat-thirteen-thirteen-selmer-intro} and~\ref{thm-fermat-nineteen-descent}). At thirteen we use vanishing of the rational Selmer group of a fourfold at almost every prime splitting in a fixed field. At nineteen the relevant sixfold has finite Tate--Shafarevich group. On the affine curves with exponents $5\cdot3^r$ or $7\cdot3^r$, $r\ge1$, Theorem~\ref{thm-fermat-mixed-primary} classifies the primary Selmer packets at three. For the mixed towers the arithmetic input is a three-class and local generation calculation in a residual representation field.

For an odd regular prime $p$, meaning an odd prime with $p\nmid h(\Q(\zeta_p))$, the primary conclusion holds on every $U_{p^r}$, in the full geometric pro-$p$ group and its abelianization-preserving quotients with torsion-free lower-central factors. At every odd multiple of $p$ the same three global packets, now with full profinite inertia parameters, exhaust the point-or-cusp Selmer sections in every finite derived stage and the full prosolvable quotient (Theorem~\ref{thm-fermat-regular-packets}). These conclusions do not require a lift of a given quotient section. At three we use the cubic calculation. For \(p\geq5\) we use
McCallum's supported Brauer classes. At five the set of possible
centers contains the three cusps and has at most five elements.
The cyclic permutation of the coordinates acts on this set
without fixed points, so there are exactly three centers.
For \(p\geq7\) the Coleman integral selects the
residue-disc center. Sa\"idi's local-global injectivity then applies after the construction of a common global tangent section.

\section{Proof overview}
For an odd exponent divisible by three, the map to the Fermat cubic
detects the center at three. In the other case of
Theorem~\ref{thm-local-main}, two maps to the \emph{same}
hyperelliptic quotient suffice. The fourth point in the zero fiber
of its Kummer map can occur under either map alone, but no affine
point can map to it under both (Proposition~\ref{prop-two-maps}). In the three-power tower an arithmetic generation argument and lower-central induction recover a global conjugacy class. Producing sections outside this local condition uses the same arithmetic source in the opposite direction. At eleven a direct sum of six rank-one directions localizes injectively after tensoring with $\Q_\ell$. The separate torsion argument matters at eleven itself. On the mixed towers local generation is a ray-class question over distinct residual fields. At thirteen a rank-zero target and descent after base change let us use a quadratic-Hilbert Euler system at split coefficient primes. For the degree-nineteen sixfold a certified analytic simple zero over its real multiplication field separates the full Jacobian from its rational complement. At any coefficient prime, the boundary lattice of a nontrivial prime-to-coefficient coordinate cover gives a closed product of unrestricted classes vanishing at any prescribed finite set of places (Theorem~\ref{thm-relative-main}). In the last two parts we keep the local arithmetic and the nilpotency class fixed to test how much of a point or a lift can be detected.

\begin{proof}[Proof of Theorem~\ref{thm-fermat-combined}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-001}\label{thm-fermat-combined:proof}\ignorespaces
For $3\mid n$ the cubic descent and local injectivity are proved in Corollary~\ref{cor-p3-cubic-control}.
For $d=7,11$ the compact three-adic Selmer group of $\Jac(v^2+v=u^d)$ vanishes by Propositions~\ref{prop-ce-septic} and~\ref{prop-ce-eleven} and Lemma~\ref{lem-ce-kummer}. Since \(231=3\cdot7\cdot11\), apply
Theorem~\ref{thm-local-main}\textup{(i)} when \(3\mid n\).
Otherwise apply part~\textup{(ii)} with a divisor \(d=7\)
or \(11\) of \(n\). Separation is Theorem~\ref{thm-separation-main}(i). The compact localization statement is proved in Theorem~\ref{thm-ce-eleven-compact-selmer}.
\end{proof}

\section*{The three rational cusp packets}
\addcontentsline{toc}{section}{The three rational cusp packets}
\section{The question and the results}

A geometric pro-three quotient of an arithmetic
fundamental group can have many sections which do not come from
points or cusps. We determine exactly which sections of Fermat
three-power curves satisfy the point-or-cusp condition at every
place, and exhibit two families showing what happens when that
local condition is removed.

\subsection{Curves, quotients and local witnesses}

For an odd integer $n\ge3$, write
\[
 X_n:\ X^n+Y^n+Z^n=0,\qquad
 D_n=X_n\cap\{XYZ=0\},\qquad U_n=X_n\setminus D_n.
\]
The rational coordinate cusps are
\[
 Q_0=[0:-1:1],\quad Q_1=[-1:0:1],\quad Q_\infty=[1:-1:0].
\]
Put $G_k=\Gal(\bar k/k)$ and
$N_n=\pi_1(U_{n,\overline\Q})^{(3)}$, where the superscript
denotes the maximal pro-three quotient. The geometrically pro-three
arithmetic extension retains the full arithmetic Galois group:
\begin{equation}\label{eq-p3-arithmetic-extension}
1\longrightarrow N_n\longrightarrow\Pi_n
 \longrightarrow G_\Q\longrightarrow1.
\end{equation}
At $Q_0$ use $x=X/Z$, $y=Y/Z$ and the tangent
\[
 x=t,\qquad y=-(1+t^n)^{1/n},
\]
with leading coefficient one. Coordinate permutations give the
standard unit tangents at the other two rational cusps.
Each extends over $\Z[1/3]$ when $n=3^r$.
A chosen tangent splits \eqref{eq-p3-arithmetic-extension} and
specifies its continuous action on $N_n$.

Let \(J\) be a closed normal subgroup of \(N_n\) contained
in its closed commutator subgroup \(N_n'\), and put \(R=N_n/J\).
Assume \(J\) is stable under \(G_\Q\). This last condition is
independent of the choice of tangent, since changing the
splitting modifies each automorphism by an inner one.
The quotient extension is $R\rtimes G_\Q$.
A section is considered up to conjugation by $R$;
relative to the chosen tangent it is a continuous cocycle
$z:G_\Q\to R$, with
$z(gh)=z(g)\,g(z(h))$.
The condition $J\subset N_n'$ means exactly that
$N_n^{\mathrm{ab}}\to R^{\mathrm{ab}}$ is an isomorphism.

Here is the integral calculation behind this condition
\cite[Proposition~3.1, p.~5]{IIIBPureFermat}.
For $J_n=\Jac(X_n)$ we have an exact sequence of
$G_\Q$-modules
\begin{equation}\label{eq-p3-boundary-homology}
 0\longrightarrow B_n\longrightarrow N_n^{\mathrm{ab}}
 \longrightarrow T_3J_n\longrightarrow 0,\qquad
 B_n=\left(\Z_3[D_n(\overline\Q)]\big/
       \Z_3\!\sum_{Q\in D_n}e_Q\right)(1).
\end{equation}
Indeed, over $\overline\Q$ the surface presentation of
\citet[Expos\'e XIII, Corollary~2.12, pp.~290--291]{SGA1}
has $2g(X_n)$ handle generators and $3n$ peripheral generators.
Choose compatible orientations for the small loops around the
punctures. In the abelianization the commutators disappear and
the single relation becomes the sum of those loops. Galois
permutes the punctures and acts on each transported inertia
generator by the cyclotomic character. Path conjugations disappear
in the abelianization. Filling the punctures leaves the Tate
module of the Jacobian by
\citet[Proposition~9.1 and Lemmas~9.2--9.3, pp.~30--31]{MilneJacobian}
and \citet[Theorem~15.1 and Remark~15.5, pp.~27--29]{ThetaMilne}.
The genus formula \citep[Tag~\href{https://stacks.math.columbia.edu/tag/0BYD}{0BYD}]{fer-Stacks}
gives
\[
 \operatorname{rank}_{\Z_3}N_n^{\mathrm{ab}}
 =(n-1)(n-2)+3n-1=n^2+1.
\]
For the same sequence with variable coefficient prime and its
maps under changes of exponent, see Lemma~\ref{lem-relative-boundary}.

The three units $X/Z$, $Y/Z$, $Z/X$ on $U_n$ have order one at
$Q_0$, $Q_1$, $Q_\infty$, respectively. Indeed at each cusp the
other two coordinates are nonzero and the vanishing coordinate,
divided by either of them, is a local parameter. The geometric
Kummer character of a unit on a small loop is multiplication
by its order there. Thus for each rational cusp $Q$ the
corresponding unit gives a $G_\Q$-equivariant retraction
\begin{equation}\label{eq-iiib-cusp-retraction}
 \Z_3(1)\simeq I_Q\longrightarrow N_n^{\mathrm{ab}}
 \longrightarrow\Z_3(1).
\end{equation}
The composite is the identity even integrally. This separates
parameters in one packet. Distinguishing the centers of different
packets requires a further argument.

\begin{definition}[The local condition]
\leavevmode\clubpenalty=10000\relax\label{def-p3-selmer}\ignorespaces
A section of $R\rtimes G_\Q$ is a \emph{point-or-cusp Selmer
section} if, at every place $v$ of $\Q$, its localization is
the image of a full geometrically pro-three section arising
from a point of $U_n(\Q_v)$ or from the inertia packet of a
$\Q_v$-rational point of $D_n$.
These full local sections are called its local witnesses.
No global lift to $N_n\rtimes G_\Q$ is required.
\end{definition}

At a rational cusp $P$, geometric inertia is $I_P\simeq\Z_3(1)$.
Using its standard tangent as origin, its section packet is
parametrized by $H^1(\Q,\Z_3(1))$.
Here $\Z_3(1)=\varprojlim_m\mu_{3^m}$ and cohomology is
continuous cohomology with these compact coefficients.
Write $\kappa_3(a)$ for the Kummer class of $a\in\Q^\times$.
The parameter group is the completed group
\begin{equation}\label{eq-p3-parameters}
\begin{split}
H^1(\Q,\Z_3(1))
&=\varprojlim_m\Q^\times/\Q^{\times3^m}\\
&=\left\{(b_\ell)_\ell\in\prod_\ell\Z_3:
\begin{array}{l}\text{for every }m,\ b_\ell\in3^m\Z_3\\
\text{for all but finitely many primes }\ell
\end{array}\right\}.
\end{split}
\end{equation}
In particular these parameters can have infinite ramification support.

For a pro-three group $R$ define its closed ordinary lower central
series by $\gamma_1R=R$ and
$\gamma_{m+1}R=\overline{[R,\gamma_mR]}$.
Its closed derived series is instead
$R^{[0]}=R$ and $R^{[d+1]}=\overline{[R^{[d]},R^{[d]}]}$.
The two series have different roles in the statements below.

\subsection{Classification with all local conditions}

\begin{theorem}[Unrestricted Fermat Selmer sections]
\leavevmode\clubpenalty=10000\relax\label{thm-p3-unrestricted-main}\ignorespaces
Let $n=3^r$ with $r\ge1$. Let $R=N_n/J$ preserve geometric
abelianization, and suppose every ordinary lower-central factor
$\gamma_mR/\gamma_{m+1}R$ is torsion-free over $\Z_3$.
Then the point-or-cusp Selmer sections of $R\rtimes G_\Q$
are exactly three disjoint rational cusp packets, one at each
of $Q_0,Q_1,Q_\infty$, with each packet parametrized
injectively by \eqref{eq-p3-parameters}.

This applies to \(N_n\) itself, to every quotient
\(N_n/\gamma_{c+1}N_n\) of finite nilpotency class (\(c\ge1\))
and to every quotient \(N_n/N_n^{[d]}\) at finite derived
length (\(d\ge1\)), including the
geometrically metabelian quotient. There is no finite-ramification
assumption on the section or its cusp parameter.

Writing $J_n=\Jac(X_n)$, localization is injective integrally:
\[
 H^1(\Q,T_3J_n)\longrightarrow H^1(\Q_3,T_3J_n).
\]
Consequently it is injective on the subgroup defined by the
completed local Mordell--Weil Kummer conditions at all finite
places. No rank or Tate--Shafarevich hypothesis is needed for $J_n$.
\end{theorem}

Thus the local point-or-cusp condition recovers the rational cusp
packets at this geometric completion, even when the section is
allowed to ramify at infinitely many primes. The theorem includes
quotients which need not lift globally to the full geometric group.
The proof is completed in Theorem~\ref{thm-p3-power-all-derived};
the compact assertion is Proposition~\ref{prop-p3-compact-localization}.

\subsection{A criterion using one local place}

Whole-cocycle unramifiedness means $z(I_\ell)=1$ for every
arithmetic inertia group outside the specified finite set.
This is a condition on the nonabelian cocycle, not just on
one of its abelian images. For the standard tangents it is
invariant under geometric conjugation.

\begin{theorem}[Restricted ramification]
\leavevmode\clubpenalty=10000\relax\label{thm-p3-restricted-main}\ignorespaces
Let \(n=3^r\), \(r\ge1\). Take \(R=N_n/J\) with \(J\)
closed, normal in \(N_n\), stable under \(G_\Q\) and
contained in \(N_n'\).
Choose any of the finite sets
\[
 S=\{3\},\qquad S=\{3,7\},\qquad
 S=\{3,q\}\quad(q\text{ prime},\ q\equiv2\text{ or }5\pmod9).
\]
Suppose the entire cocycle relative to a standard unit tangent
is unramified outside $S$, and its localization at three has
a full point-or-cusp witness. Then the section is globally
cuspidal. Such sections form exactly three disjoint packets,
each parametrized by
\[
 \bigoplus_{q\in S}\Z_3\kappa_3(q).
\]
They satisfy the point-or-cusp condition at every place.
No condition on the torsion of the higher lower-central factors
of $R$ is imposed.
\end{theorem}

The standard tangent is part of this normalization: replacing it
by a rational scalar translates Kummer parameters. The displayed
direct sums use the unit origins defined above.
Theorem~\ref{thm-p3-restricted3} proves the result, in the slightly
more general form of an explicit local-source criterion.

\subsection{Sections outside the local condition}

The compact cubic quotient $X_n\to X_3$ is given by raising
homogeneous coordinates to the power $n/3$. Identify $X_3$,
with $Q_0$ as origin, with the elliptic curve
$E:v^2+v=u^3-7$.

\begin{theorem}[Two nongeometric families]
\leavevmode\clubpenalty=10000\relax\label{thm-p3-arbitrary-main}\ignorespaces
For every $n=3^r$, $r\ge1$, there are continuum many pairwise
geometrically nonconjugate sections of \eqref{eq-p3-arithmetic-extension}
whose entire cocycles relative to a standard unit tangent are
unramified outside three and whose classes in
$H^1(\Q,T_3E)$ have infinite order.
Each is noncuspidal, and its localization at three is neither
point geometric nor cusp geometric.

There is also a continuum-sized family with zero class in
$H^1(\Q,T_3\Jac(X_n))$, with the same ramification,
nonconjugacy and local nongeometry. For a parameter
$b\in3+9\Z_3$, its two local Kummer valuation coordinates
under $x=X/Z$, $y=Y/Z$ are $(1,b)$, with $v_3(3)=1$.

All these assertions persist after passage to any closed
$G_\Q$-stable geometric quotient preserving $N_n^{\mathrm{ab}}$. \end{theorem} \sourcecredit{The two constructions are those of GPT-6 Astra
\cite[Section~7, pp.~20--24]{IIIBPureFermat}, following
\citet[Theorem~3.5]{fer-Hoshi2010} and
\citet[Theorem~2.4 and Corollary~2.5]{fer-HoshiTsujimura2021}.
For freeness and the choice of basis see
\citet[\S4, Example~1 after Theorem~5, p.~82]{fer-Shafarevich1963}
and \citet[Theorem~12, p.~12]{fer-Medvedovsky2016}.
The action used here is that of Lemma~\ref{lem-p3-action}.
The solvable central factors treated below enter the Selmer
classification separately.
For a comparison in the full profinite group see
\citet[Theorem~A, version~3]{fer-Steklov2026}.} The first family is constructed in Section~\ref{sec-p3-arbitrary};
Proposition~\ref{prop-p3-boundaryfamily} constructs the second.
The first family is detected on a proper elliptic quotient,
whereas the second has zero compact homology and is detected
by boundary units. Both fail the Selmer condition at three, where
Theorems~\ref{thm-p3-unrestricted-main} and
\ref{thm-p3-restricted-main} require a geometric witness.

\subsection{Known results and the contribution here}

For an odd regular prime \(p\), write \(\Omega\) for the maximal
pro-\(p\) extension of \(\Q(\zeta_p)\) unramified outside \(p\).
In \citet[Theorem~A, pp.~3--4]{fer-Hoshi2010} the ground field is
a finite extension of \(\Q(\zeta_p)\) inside \(\Omega\).
The curve covers the thrice-punctured line by a finite \'etale
map which geometrically is Galois of \(p\)-power degree. It has
good reduction away from \(p\), and its compactification has
genus at least two and a rational point. Nongeometric sections
exist after a suitable further finite extension in \(\Omega\).
The lifting step in \citet[Lemma~3.2 and Theorem~3.5,
pp.~14, 17]{fer-Hoshi2010} uses a free arithmetic quotient
to lift a section of the Jacobian and then pulls back the lift.

For a punctured line \citet[Theorem~2.4 and Corollary~2.5,
pp.~9--11]{fer-HoshiTsujimura2021} lift prescribed \(p\)-unit
coordinates. Their field contains \(\mu_p\). The finite punctures include zero and one.
The coordinates and finite punctures lie in \(\Omega\), with pairwise differences
of distinct punctures \(p\)-units. For the coordinates \(t,1-t\)
their test for an ordinary point allows multiplication of each
prescribed coordinate by a root of unity of order prime to \(p\)
in the ground field before testing whether the sum is one.
This last test is for a number field or a finite extension
of \(\Q_p\). The lifting method in Theorem~\ref{thm-p3-arbitrary-main}
follows their work. We give its full-$G_\Q$ construction
on every Fermat three-power curve, distinguish its compact
and boundary forms, and prove the complementary Selmer
classification. The method itself is not a new claim here.

The arithmetic freeness comes from
\citet[\S4, Example~1 after Theorem~5, p.~82]{fer-Shafarevich1963}.
The exchanged arithmetic basis is the form of
\citet[Theorem~12, p.~12]{fer-Medvedovsky2016} needed for explicit
cocycles. The ordinary central factors of free solvable groups
are classical; we use the primary proof in
\citet[proof, Step~3, pp.~688--689]{fer-Kuzmin1996} and spell out
the passage to pro-three completion. Specialization, boundary
inertia and tame local coordinates come from
\citet[Expos\'e XIII, 2.10--2.12 and 5.1--5.2]{SGA1}.
For the pointed ramification statement on the punctured line see
\citet[Theorem~17.7 and Corollary~17.8]{fer-Wojtkowiak2009}.

A neighboring full-profinite result is
\citet[Theorem~A, version~3]{fer-Steklov2026}: every Selmer
section of the affine Fermat curve of prime exponent at
least seven is cuspidal. Its geometric group and exponent
range differ from those here. Our local witnesses are full
geometrically pro-three witnesses, and all conclusions concern
that geometric completion. They do not settle Grothendieck's
full-profinite section conjecture. In particular,
Theorem~\ref{thm-p3-arbitrary-main} gives no noncuspidal
Selmer section.

The preprint \citet[Theorem~1.1]{fer-OpenAI2026Padic}
states the local section conjecture for smooth proper curves of
genus at least two over finite extensions of $\Q_p$, with the
full profinite geometric group. We use it only as a scope comparison:
our curves are punctured and our geometric groups are pro-three
quotients, so that proper full-group statement supplies no step
of the arguments here.

\section{The cubic arithmetic and local detection}
\label{sec-p3-cubic-arithmetic}

This section proves the elliptic input used by both classification
theorems. It also explains why a local point at three is forced onto
the coordinate boundary.

The all-plus cubic $X_3$ is isomorphic to
$E:v^2+v=u^3-7$. Indeed, after setting $a=-X/Z$, $b=-Y/Z$,
one has $a^3+b^3=1$, and
\[
 z=\frac{12}{a+b},\qquad w=\frac{36(a-b)}{a+b}
\]
gives $w^2=z^3-432$; now $z=4u$, $w=8v+4$.
The inverse formulas are $a=(w+36)/(6z)$ and
$b=(36-w)/(6z)$. The rational maps extend over the smooth
proper curves. This is the map in
Proposition~\ref{prop-fermat-cubic}. Put \(P=(3,4)\).
The tangent \(v=3u-5\) meets \(E\) with multiplicity three at
\(P\), since substitution gives \(-(u-3)^3\). Thus \(3P=O\).
Under the displayed map the images of \(Q_0,Q_1,Q_\infty\)
are \(-P=(3,-5),P,O\), respectively. To take \(Q_0\) as
origin, \emph{add} \(P\) to the displayed map. The images
are now \(O,-P,P\), in the same order. Translation preserves
differences of points and induces the identity on the geometric
Tate module. In particular, both choices give the same three
Kummer classes as a set.

We use the explicit three-isogenies and descent equations of
\citet[Definition~1.3, Proposition~1.4 and Theorem~3.1]{fer-CohenPazuki2009}.
For the specialization take $D=1$, $a=0$, $b=4$ in their
notation. Their map $\phi$ runs from our $A$ to our $E$.
We give the local conditions and the argument at all powers of
three as in \cite[Proposition~3.2, pp.~7--9]{IIIBLocalFermat}
and \cite[Proposition~4.1, pp.~6--8]{IIIBPureFermat}.

\begin{proposition}[The finite three-power Selmer groups]
\leavevmode\clubpenalty=10000\relax\label{prop-p3-cubic-finite-selmer}\ignorespaces
For $E:v^2+v=u^3-7$, with $P=(3,4)$,
and every $r\geq1$,
\[
 \Sel_{3^r}(E/\Q)=
 \{\delta_{3^r}(O),\delta_{3^r}(P),\delta_{3^r}(-P)\},
 \qquad \Sha(E/\Q)[3^r]=0.
\]
Here $\delta_{3^r}:E(\Q)/3^rE(\Q)\to H^1(\Q,E[3^r])$
is the point Kummer map, and $\Sel_{3^r}$ is the subgroup of
$H^1(\Q,E[3^r])$ whose restriction at every place is
in the point Kummer image. The three displayed
classes are distinct, and the transition maps
preserve their point labels. The Tate--Shafarevich group is
\[
 \Sha(E/\Q)=\ker\!\left(H^1(\Q,E)\longrightarrow
                         \prod_v H^1(\Q_v,E)\right),
\]
where the product runs over all places.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~3.1, pp.~375--376]{fer-CohenPazuki2009}; \citet[Proposition~20.7]{ThetaMilne}; \citet[\S1.1, pp.~369--370]{fer-CohenPazuki2009}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-002}\ignorespaces
Use the coordinates $(z,w)=(4u,8v+4)$, so that
$E:w^2=z^3-432$ and $P=(12,36)$.
Put $A:b^2=a^3+16$ and $T=(0,4)$.
The cited isogenies specialize to
\begin{align}
 \phi:A&\longrightarrow E,&
 (a,b)&\longmapsto
 \left(\frac{a^3+64}{a^2},
       \frac{b(a^3-128)}{a^3}\right),
 \label{eq-p3-cubic-isogeny-phi}\\
 \psi:E&\longrightarrow A,&
 (z,w)&\longmapsto
 \left(\frac{z^3-1728}{9z^2},
       \frac{w(z^3+3456)}{27z^3}\right).
 \label{eq-p3-cubic-isogeny-psi}
\end{align}
They satisfy $\psi\phi=[3]_A$ and $\phi\psi=[3]_E$.
Their kernels, with their full Galois actions, are
\[
 A[\phi]=\{O,T,-T\}\simeq\Z/3,
 \qquad
 E[\psi]=\{O,(0,12\sqrt{-3}),(0,-12\sqrt{-3})\}
 \simeq\mu_3.
\]
Direct substitution gives $\psi(P)=T$.
The notation $\Sel_\psi(E/\Q)$ refers to the
subgroup of $H^1(\Q,E[\psi])$ defined by the
local images of $A(\Q_v)/\psi E(\Q_v)$;
$\Sel_\phi(A/\Q)$ is defined with the other
isogeny and its corresponding target points.

\emph{The $\psi$-Selmer group.}
For a characteristic-zero field $k$, under the identification
$H^1(k,E[\psi])=k^\times/k^{\times3}$,
the $\psi$-Kummer map is $[b-4]$ away from
$O,T$, with trivial values at $O,T,-T$.
In particular the exceptional values follow
from $\psi(\pm P)=\pm T$.
The identity behind this formula is
\[
 (b-4)\circ\psi=
 \left(\frac{w-36}{3z}\right)^3.
\]
Indeed, using $z^3=w^2+432$, the numerator after
multiplication by $27z^3$ is
$w^3-108w^2+3888w-46656=(w-36)^3$.

Here is the identification behind this use of descent over
an arbitrary $k$. On $E$ put $f=(w-36)/(3z)$. For
$D\in E[\psi](\bar k)$ the preceding identity gives
\[
 \chi(D)=f(V+D)/f(V)\in\mu_3
\]
as an identity of rational functions in $V$. The quotient is
constant, so $\chi$ is a character. It is Galois equivariant
because $f$ is rational over $k$. If it were trivial, $f$
would descend through $\psi$ to a cube root of $b-4$ on
$A_{\bar k}$. The tangent $b=4$ has triple contact at $T$,
so this root would have divisor $(T)-(O)$. A function with
a single simple pole would identify this genus-one curve with
the projective line. Thus $\chi$ identifies $E[\psi]$ with
$\mu_3$. For $\psi(V)=R$ with $R\ne O,T$, the image of
$\sigma V-V$ under $\chi$ is
$\sigma f(V)/f(V)$, the Kummer cocycle of $b(R)-4$.
This also fixes the choice between the two inverse characters.

The descent equation of
\citet[Theorem~3.1, pp.~375--376]{fer-CohenPazuki2009}
in this case is
\begin{equation}\label{eq-p3-cubic-descent-torsor}
 dR^3+d^{-1}S^3+8W^3=0.
\end{equation}
Over every characteristic-zero field $k$, a class
$d\in k^\times/k^{\times3}$ is in the local
$\psi$-Kummer image exactly when this equation
has a $k$-point. To check the local form, for
nontrivial $d$ a solution has $RSW\ne0$, since
a zero coordinate would make $d$ a cube.
It gives
\[
 a=-RS/W^2,\qquad
 b=(dR^3-d^{-1}S^3)/(2W^3),\qquad
 b-4=d(R/W)^3.
\]
Conversely, if $b-4=dh^3$ with $h\ne0$,
then $(R,S,W)=(h^2,-a,h)$ solves
\eqref{eq-p3-cubic-descent-torsor}.
The trivial class has the solution $(1:-1:0)$
when $d=1$.

Choose the positive cubefree integer representing
a global $\psi$-Selmer class. If a prime
$\ell\ne2$ divides it to exponent $e\in\{1,2\}$,
the three terms of \eqref{eq-p3-cubic-descent-torsor},
after multiplication by $d$, have finite valuations
\[
 2e+3v_\ell(R),\qquad3v_\ell(S),\qquad
 e+3v_\ell(W).
\]
Their residues modulo three are distinct. A
nonzero local solution would have a unique term
of smallest valuation, which is impossible.
Omitting a zero term gives the same contradiction.
Thus $d$ is one of $1,2,4$.

For $d=2$ and $d=4$, respectively, multiplying
the equation by $d$ and using coordinates
$(S,2W,R)$ and $(S,2R,2W)$ gives
\[
 X^3+2Y^3+4Z^3=0.
\]
There is no $\Q_3$-point. Normalize a proposed
point to integral coordinates with at least one
unit. Cubes modulo nine are $0,1,-1$.
For $a,b,c\in\{0,1,-1\}$ the integer
$a+2b+4c$ lies between $-7$ and $7$.
If it is zero modulo nine it is zero as an integer;
then $|a+2b|\leq3$ forces $c=0$, and
$a+2b=0$ forces $a=b=0$.
All coordinates would be divisible by three.
We have proved
\begin{equation}\label{eq-p3-cubic-psi-selmer}
 \Sel_\psi(E/\Q)=0.
\end{equation}

\emph{The other isogeny.}
The changes of variables $(a,b)=(4x,8y+4)$
and $(z,w)=(4x,8y+4)$ give, respectively,
\[
 A_0:y^2+y=x^3,\quad\Delta(A_0)=-27;
 \qquad
 E_0:y^2+y=x^3-7,\quad\Delta(E_0)=-3^9.
\]
Both have good reduction outside three.
A class of $\Sel_\phi(A/\Q)$ is a character
$G_\Q\to\Z/3$ unramified at every prime
$\ell\ne3$. Indeed a local point $Q$ of $E$
extends over $\Z_\ell$ by properness.
Over the algebraic closure of the residue
field it has a division point for $[3]$.
That point is defined over a finite residue
extension, and Hensel's lemma lifts it over
the corresponding unramified extension:
the differential of $[3]$ is multiplication
by three and hence invertible.
If $3R=Q$ is this lift, then $\psi(R)$ is
a $\phi$-preimage of $Q$ over the same
unramified field. Its Kummer cocycle is
therefore trivial on inertia.

There are at most three such characters.
Here is a direct proof of that bound.
Let $L=\Q(\zeta)$, where $\zeta^2+\zeta+1=0$,
and put $\lambda=1-\zeta$.
Restriction to $G_L$ is injective on the characters:
its kernel factors through a group of order two.
Use $\zeta$ to express the restriction as a
Kummer class $[r]\in L^\times/L^{\times3}$.
The ring $\Z[\zeta]$ is norm-Euclidean.
Indeed, rounding the two real coordinates
of an element in the basis $(1,\zeta)$ gives
an error with norm $s^2-st+t^2\leq3/4<1$.
Its units are $\{\pm1,\pm\zeta,\pm\zeta^2\}$,
and $\lambda$ is the unique prime above three.
For any other prime ideal, unramifiedness
requires its valuation of $r$ to be divisible
by three: a cube root in an unramified extension
has integral valuation. Principality of ideals gives
\[
 [r]=[\zeta]^i[\lambda]^j,
 \qquad i,j\in\Z/3.
\]
Let $\tau$ be complex conjugation.
The original character has constant coefficients,
whereas $\tau(\zeta)=\zeta^{-1}$, so
$[\tau r]=[r]^{-1}$.
For example, if $\rho^3=r$ and
$\sigma\rho/\rho=\zeta^{\chi(\sigma)}$,
the corresponding ratio for $\tau\rho$ is
$\zeta^{-\chi(\sigma)}$.
Valuation at the unique prime above three
therefore gives $j=-j$ in $\Z/3$, so $j=0$.
Only the three classes $[\zeta]^i$ remain.
Consequently
\begin{equation}\label{eq-p3-cubic-phi-selmer}
 \#\Sel_\phi(A/\Q)\leq3.
\end{equation}

\emph{The three-Selmer group and higher powers.}
The dual factorization gives
\[
 0\longrightarrow E[\psi]\longrightarrow E[3]
 \xrightarrow{\psi}A[\phi]\longrightarrow0.
\]
The kernel of
$\Sel_3(E/\Q)\to\Sel_\phi(A/\Q)$
is an image of $\Sel_\psi(E/\Q)$.
To check the local condition, lift a kernel class
$c$ to $d\in H^1(\Q,E[\psi])$.
Locally write $c_v=\delta_3(Q_v)$.
Its image is $\delta_\phi(Q_v)=0$, so
$Q_v=\phi(R_v)$ for $R_v\in A(\Q_v)$.
The images of $d_v$ and $\delta_\psi(R_v)$
in $H^1(\Q_v,E[3])$ agree.
Their difference is a connecting class from
$A[\phi](\Q_v)$; that connecting map is
the restriction of $\delta_\psi$.
Thus $d_v$ is a $\psi$-Kummer class at every place.
Equations~\eqref{eq-p3-cubic-psi-selmer} and
\eqref{eq-p3-cubic-phi-selmer} imply
$\#\Sel_3(E/\Q)\leq3$.

The rational point $P$ is not divisible by three
in $E(\Q)$. The good model $E_0$ has exactly
three points over $\F_2$: $O,(1,0),(1,1)$.
Good reduction injects on three-primary torsion
\citep[Proposition~20.7]{ThetaMilne}.
A rational point with triple $P$ would have
order nine, contradicting that count.
Hence $O,P,-P$ give three distinct
three-Selmer classes. The finite Kummer
exact sequence
\citep[\S1.1, pp.~369--370]{fer-CohenPazuki2009}
now yields
\[
 E(\Q)/3E(\Q)=\langle P\rangle,
 \qquad\Sha(E/\Q)[3]=0.
\]
A group with no three-torsion has no
$3^r$-torsion. Further, writing any $Q$ as
$kP+3Q_1$ and iterating, using $3P=0$,
gives $Q\equiv kP\pmod{3^rE(\Q)}$.
The three point classes remain distinct
because they are distinct modulo three.
Applying the same finite Kummer sequence
at $3^r$ proves the proposition.
The transition maps keep the same point,
so the compatible inverse limit has the
same three classes.

For later use, the natural map
\[
 H^1(k,T_3E)\longrightarrow\varprojlim_r H^1(k,E[3^r])
\]
is an isomorphism, both globally and locally. For a compatible
family, choose a continuous cocycle at each level. The discrepancy
between successive choices is a coboundary. Lift its defining
torsion point along \(E[3^{r+1}]\to E[3^r]\) and subtract
the lifted coboundary at the higher level. Induction gives
compatible cocycles and their limit is continuous. Conversely,
if a cocycle is a coboundary at every level, the points giving
those coboundaries form a system of nonempty finite sets. Every
finite list of compatibility conditions holds for projections
of a point at a sufficiently high level. Compactness gives a
point of \(T_3E\) realizing the coboundary.

All local conditions
include the real place; odd multiplication
there is surjective and the relevant
cohomology of $G_{\mathbb R}$ vanishes.
\end{proof}

\begin{corollary}[Global points]
\leavevmode\clubpenalty=10000\relax\label{cor-p3-cubic-points}\ignorespaces
One has
\[
 E(\Q)=\{O,(3,4),(3,-5)\}\simeq\Z/3,
 \qquad \Sha(E/\Q)[3^\infty]=0.
\]
\end{corollary} \sourcecredit{The inputs are \citet[Remark~20.11, p.~45]{ThetaMilne}; \citet[Proposition~20.7]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-003}\ignorespaces
Proposition~\ref{prop-p3-cubic-finite-selmer} gives
$\#E(\Q)/3E(\Q)=3$ and a nonzero rational three-torsion point.
The Mordell--Weil theorem
\citep[Remark~20.11, p.~45]{ThetaMilne} therefore makes the rank zero.
At two there are exactly three points in the good reduction,
so every odd-primary part of the rational torsion has order
dividing three, by prime-to-two torsion specialization
\citep[Proposition~20.7]{ThetaMilne}.
A nonzero rational point of order two would have $v=-1/2$
and $u^3=27/4$, impossible over $\Q$.
This proves the equality. The Sha assertion is already part
of Proposition~\ref{prop-p3-cubic-finite-selmer} at all finite levels.
\end{proof}

There is also a modular proof of precisely the global input
needed for the Tate module
\cite[Proposition~3.1, pp.~6--7]{IIIBLocalFermat}.
The model $w^2=z^3-432$ is $X_0(27)$
\citep[\S10.1, p.~65]{IIIBKrizLi}.
As in Proposition~\ref{prop-fermat-cubic}, abelian descent on
this curve is excellent in the terminology of
\citet[Corollary~8.8, p.~385]{sel-Stoll2007}. For level \(27\),
Stoll uses William Stein's \emph{Modular forms database} for
the existence of a factor of analytic rank zero. In the argument
through Proposition~8.5 the density-one set of finite places
suffices, as explained in \cite[\S3]{fer-StollErrata2017}.
For an elliptic curve, excellence says exactly that the group
of rational points is finite and the maximal divisible subgroup
of $\Sha$ is zero \citep[Corollary~6.2, p.~374]{sel-Stoll2007}.
Reduction at five and seven in the proof of
Proposition~\ref{prop-fermat-cubic} now gives $E(\Q)=\langle P\rangle$.
A nonzero compatible sequence of elements of $\Sha[3^r]$ would
generate a nonzero divisible subgroup, since each element has a
successor under multiplication by three and multiplication by
every integer prime to three is invertible. Hence $T_3\Sha=0$.
Taking the inverse limit of the Kummer sequences gives the same
three labels. The finite calculation above adds the vanishing
of $\Sha[3^r]$ at each level, which does not follow from the
vanishing of $T_3\Sha$ alone.

The descent and the local calculation answer different questions.
Descent leaves three global classes. To determine a local center we
must also know the whole fibre of each of their localizations. We
give two proofs of the required injectivity. The first determines
the quotient by the formal subgroup. The second uses the same
isogeny as the descent.

\begin{proposition}[Local completion at three]
\leavevmode\clubpenalty=10000\relax\label{prop-p3-cubic-local}\ignorespaces
The group $E(\Q_3)$ is a compact abelian pro-three group.
Consequently the maps
\[
 E(\Q_3)\longrightarrow E(\Q_3)^{\wedge 3}
 \longrightarrow H^1(\Q_3,T_3E)
\]
are injective. For the equation $v^2+v=u^3-7$, the quotient by
the points reducing to $O$ is $(\Z/3)^2$.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-004}\ignorespaces
We follow the residue calculation of
\cite[Lemma~11.2, pp.~79--80]{q31-FermatQuotientsAI2026}
and the chord calculation of
\cite[Proposition~3.3, pp.~9--11]{IIIBLocalFermat}.
Write $x=u$, $y=v+1/2$ and $c=27/4$, so $y^2=x^3-c$.
In this proof $z=x/y$ and $w=1/y$ are coordinates near $O$.
The equation there is
\begin{equation}\label{eq-iiib-cubic-formal}
 w=z^3-cw^3.
\end{equation}
Recursion on the coefficients gives a unique solution
$w(z)=z^3h(z)$ with $h\in1+z^6\Z_3[[z]]$. Uniqueness gives $w(-z)=-w(z)$.
For $z\in3\Z_3$ the series converges and gives the only solution
in $3\Z_3$, since $w\mapsto z^3-cw^3$ is a strict contraction
on this ball. These parameters give precisely the points reducing
to $O$. Indeed a nonintegral affine point has valuations
$v_3(x)=-2a$, $v_3(y)=-3a$ for some $a\ge1$. Conversely,
$x=z/w$ and $y=1/w$ have these valuations when $v_3(z)=a$,
and $z=0$ gives $O$.

For two such points put
\[
 a=\frac{w(z_2)-w(z_1)}{z_2-z_1},\qquad b=w(z_1)-az_1.
\]
The divided difference is an integral series, including on the
diagonal. Its terms have degree at least two and those of $b$
have degree at least three. Substitution of the chord $w=az+b$
in \eqref{eq-iiib-cubic-formal} gives
\[
 (1-ca^3)z^3-3ca^2bz^2-(a+3cab^2)z-(b+cb^3)=0.
\]
Negation sends $(z,w)$ to $(-z,-w)$. Taking the sum of the
three roots therefore gives the addition law
\begin{equation}\label{eq-iiib-cubic-law}
 F(z_1,z_2)=z_1+z_2-\frac{3ca^2b}{1-ca^3}.
\end{equation}
The denominator is a unit. The identity for generic pairs
extends by continuity to tangents, opposite points and $O$.
All nonlinear terms have degree at least seven and coefficients
in $3c\Z_3$. Thus the points $H_i$ with $z\in3^i\Z_3$, $i\ge1$,
are open subgroups, with $H_i/H_{i+1}\simeq\F_3$ under
$z\mapsto z/3^i\bmod 3$. They form a neighborhood basis at $O$.
Moreover, if $v_3(z)=a\ge1$, the nonlinear part of $F(F(z,z),z)$
has valuation at least $4+7a$. Hence
\begin{equation}\label{eq-iiib-cubic-valuation}
 v_3([3](z))=a+1 .
\end{equation}

The smooth points of $y^2=x^3$ over $\F_3$ are $O,(1,\pm1)$.
Hensel's lemma gives $S=(1,y_0)$ with $y_0^2=-23/4$ and
$y_0\equiv1\bmod3$. For $Q=(x,y)$ reducing to $S$, either
$x=1$ and $Q=S$, or the slope $(y+y_0)/(x-1)$ for $Q-S$
has negative valuation. Its square minus $(x+1)$ is then
nonintegral, so $Q-S\in H_1$. Negation treats the other class.

Conversely, for an integral point $R=(s,t)$ and a formal point
$V=(z/w,1/w)\ne O$, substitution of $w=z^3h$ in the addition
formulas gives
\begin{align*}
 x(R+V)&=\frac{s+s^2z^2h-2tzh-2cz^4h^2}{(1-sz^2h)^2}
       =s-2tz+O(z^2),\\
 y(R+V)&=-t+\frac{1-tw}{z-sw}\bigl(s-x(R+V)\bigr)=t+O(z).
\end{align*}
The factor $z$ in the second denominator cancels. Translation by
$H_1$ therefore preserves the residue of $R$. The doubling slope
at $S$ is $3/(2y_0)$, so $2S$ reduces to $-S$ and $3S\in H_1$.
Thus the points of smooth reduction form the subgroup
\[
 H=H_1\sqcup(S+H_1)\sqcup(-S+H_1).
\]

For a point of singular reduction write $u=3a$, $v=1+3b$
in the original coordinates. Then $b^2+b+1=3a^3$, whence
$b=1+3d$ and $a^3=1+3d+3d^2$. Thus $a\equiv1\bmod3$ and
$a^3\equiv1\bmod9$, forcing $d\equiv0,-1\bmod3$. Write
$u=3+9e$, $v=4+9d$. The exact equation is
\[
 d^2+d=3e+9e^2+9e^3.
\]
If $e=0$ we have $Q=P$ or $-P$. Otherwise, for
$d\equiv0\bmod3$ take $Q-P$ with slope $(d+1)/e$,
and for $d\equiv-1\bmod3$ take $Q+P$ with slope $d/e$.
In both cases the numerator is a unit. If $e$ is a unit the
new $u$-coordinate is $1\bmod3$. Otherwise it has negative
valuation. The resulting point belongs to $H$ in either case.

Since $P$ has order three and lies outside $H$, this proves
\[
 E(\Q_3)=H\sqcup(P+H)\sqcup(-P+H).
\]
The images of $P$ and $S$ generate the quotient of order nine
by $H_1$, and both images are killed by three.
Compactness follows from projectivity, and the filtration by
the $H_i$ now proves the pro-three assertion.
In fact $3^rE(\Q_3)\subset H_r$ for $r\ge1$ by
\eqref{eq-iiib-cubic-valuation}. Their intersection is trivial.
This proves injectivity into the completion. The finite Kummer
injections detect every nonzero component of a compatible family,
giving the second injection.
\end{proof}

\begin{proof}[Second proof of injectivity]
As in \cite[Proposition~4.3, pp.~8--9]{IIIBPureFermat},
use $\psi$ of \eqref{eq-p3-cubic-isogeny-psi} with target
$A_0:y^2+y=x^3$ after $(a,b)=(4x,8y+4)$.
Its only singular residue point modulo three is $(2,1)$.
It has no integral lift since $x\equiv-1$ and $y\equiv1\bmod3$
would give $x^3\equiv8$ and $y^2+y\equiv2\bmod9$.
The smooth residue points are $O,(0,0),(0,2)$.

With $Y=y+1/2$, the formal calculation
\eqref{eq-iiib-cubic-formal}--\eqref{eq-iiib-cubic-law}
applies with $c=-1/4$. It requires only $c\in\Z_3$.
Thus the points reducing to $O$ form a pro-three subgroup $H'_1$.
The tangent at $T=(0,0)$ has triple contact. For $Q\ne T$
reducing to $(0,0)$ the slope for $Q-T$ is $(y+1)/x$, of
negative valuation, so $Q-T\in H'_1$. For $Q\ne-T$ reducing
to $(0,2)$ the slope for $Q+T$ is $y/x$, with the same conclusion.
The three cosets are distinct since $T$ has order three and
lies outside $H'_1$. They exhaust $A_0(\Q_3)$.

The kernel of $\psi$ has no nonidentity $\Q_3$-point because
$-3$ is not a square in $\Q_3$. Hence $E(\Q_3)$ embeds as a
closed subgroup of this compact abelian pro-three group. In any
such group $B$, an element of $\bigcap_m3^mB$ is zero in every
finite continuous quotient, hence zero. The finite Kummer
injections again give the assertion.
\end{proof}

\begin{corollary}[The compact cubic at three]
\leavevmode\clubpenalty=10000\relax\label{cor-p3-cubic-control}\ignorespaces
A class in $H^1(\Q,T_3E)$ which is a point Kummer class
over $\Q_3$ is the global Kummer class of exactly one of
the three points in Corollary~\ref{cor-p3-cubic-points}.
For every odd $m$ divisible by three, a full local
point-or-cusp witness at three of a global section on
$U_m$ preserving geometric abelianization is centered
at a rational coordinate cusp.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~1.6]{fer-Deligne1974}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-005}\ignorespaces
At a finite prime \(\ell\ne3\), write \(F\) for arithmetic
Frobenius and \(\widetilde E\) for the good reduction.
Inertia acts trivially on \(T=T_3E\). Restriction of a class
to inertia factors through its tame pro-three quotient
\(\Z_3(1)\), and its image therefore lies in \(T(-1)^F\).
On \(T\) the eigenvalues of \(F\) have complex absolute value
\(\sqrt{\ell}\). Indeed, \(T\) is dual to geometric first
cohomology, on which the Weil theorem uses \emph{geometric}
Frobenius \citep[Theorem~1.6, p.~276]{fer-Deligne1974}.
Duality and inversion cancel. On \(T(-1)\) the absolute value
is \(1/\sqrt{\ell}\), so the restriction vanishes.

Every unramified class comes from \(H^1(\F_\ell,T)\).
At level \(3^r\) the Kummer map over \(\F_\ell\) is onto.
In fact \(F-1\) on \(\widetilde E\) has finite kernel and is
surjective over \(\overline{\F}_\ell\). Subtracting a coboundary
therefore kills the value at \(F\) of any cocycle with values in
\(\widetilde E(\overline{\F}_\ell)\), hence kills the cocycle by
continuity. The point classes at the finite levels thus come
from a single point of the finite group \(\widetilde E(\F_\ell)\).
Lift it to \(\Q_\ell\) by smoothness. Since the division covers
of degree a power of three are finite \'etale over \(\Z_\ell\),
the Kummer class of this lift is the given unramified class
at every level. The inverse-limit argument in
Proposition~\ref{prop-p3-cubic-finite-selmer} gives equality in
\(H^1(\Q_\ell,T)\).
At the real place positive-degree cohomology vanishes,
since two is invertible. The global class is therefore
in the inverse-limit Selmer group, which has exactly
the three point labels by Proposition~\ref{prop-p3-cubic-finite-selmer}.

The map raising the coordinates to the power \(m/3\)
takes \(Q_0\) to \(Q_0\). Using the pointed identification
above, its compact projection to \(T_3E\rtimes G_\Q\)
factors through any quotient preserving geometric abelianization.
A full local cusp section maps to the point class of
its center, since compactification kills cusp inertia;
an ordinary point section maps to its image point.
Proposition~\ref{prop-p3-cubic-local} forces this image
to be the indicated cubic cusp. Its entire fiber lies
on the coordinate boundary. Since the only roots of
unity in $\Q_3$ are $\{1,-1\}$ and $m$ is odd, that
fiber has just the corresponding rational coordinate
cusp as a $\Q_3$-point.
\end{proof}

\section{The local arithmetic source and a one-place criterion}
\label{sec-p3-local-arithmetic-source}

We follow the arithmetic source argument of GPT-6 Astra
\cite[Section~5, pp.~9--12]{IIIBPureFermat}.
It gives the arithmetic and local inputs for the unrestricted
pro-$3$ theorem. They also give a separate criterion that assumes
local geometry only at $3$ and a ramification condition on the
\emph{whole section cocycle}. That criterion applies to every
Galois-stable quotient preserving geometric abelianization.

Put $K=\Q(\zeta_3)$ and $\lambda=1-\zeta_3$. For a finite set $S$ of
rational primes containing $3$, let $K_S(3)$ be the maximal pro-$3$
extension of $K$ unramified outside the places above $S$, and set
\[
 P_S=\Gal(K_S(3)/K),\qquad
 \Gamma_S=\Gal(K_S(3)/\Q).
\]
The second extension is Galois because its defining ramification
condition is invariant under $\Gal(K/\Q)$. We shall use the condition
\begin{equation}
 H^1(P_S,\F_3)\longrightarrow H^1(K_\lambda,\F_3)
 \quad\hbox{is injective}.
 \label{eq-p3-sourcecriterion}
\end{equation}

\begin{lemma}[Local source surjectivity]\leavevmode\clubpenalty=10000\relax\label{lem-p3-source}\ignorespaces
If \eqref{eq-p3-sourcecriterion} holds, the natural homomorphism
$G_{\Q_3}\to\Gamma_S$ is surjective. Condition
\eqref{eq-p3-sourcecriterion} holds for
\[
 S=\{3\},\qquad S=\{3,7\},\qquad
 S=\{3,q\}\quad(q\text{ prime},\ q\equiv2\text{ or }5\pmod9).
\]
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-006}\ignorespaces
The image of $G_{K_\lambda}$ in $P_S$ is closed. If it were proper,
some finite \(3\)-group quotient would have proper image.
Choose a maximal subgroup containing that image. It is
normal of index three. The resulting nonzero
character $P_S\to\F_3$ would restrict to zero locally, contradicting
\eqref{eq-p3-sourcecriterion}. Hence this local source surjects onto
$P_S$. The extension $K_\lambda/\Q_3$ has degree two, so the image of
$G_{\Q_3}$ also surjects onto $\Gamma_S/P_S$. It is all of $\Gamma_S$.

The norm-Euclidean argument in
Proposition~\ref{prop-p3-cubic-finite-selmer} proves that $K$ has
class number one. Consequently Kummer theory
identifies $H^1(P_S,\F_3)$ with the group of $S$-units modulo cubes;
an element whose valuations outside $S$ are multiples of three can
have those valuations removed using principal ideals. Conversely,
outside \(S\) each cube root of a unit is unramified since
the residue characteristic is different from three. Locally let
$U_i=1+\lambda^i\mathcal O_{K_\lambda}$. The groups of roots of unity,
the valuation, and the logarithm give
\[
 K_\lambda^\times/(K_\lambda^\times)^3
 =\langle\lambda\rangle\oplus\langle\zeta_3\rangle
   \oplus U_2/U_4.
\]
Here each of the first two factors has order three, and $U_2/U_4$
has dimension two over $\F_3$. Indeed $U_1=\mu_3\times U_2$, and
the logarithm identifies cubing on $U_2$ with multiplication by $3$,
whose $\lambda$-valuation is two. Thus $U_2^3=U_4$.

For $S=\{3\}$, the global basis is $\zeta_3,\lambda$, visibly
independent locally. If $q\equiv2$ or $5\pmod9$, then $q$ is inert
in $K$ and the global basis is $\zeta_3,\lambda,q$. Write
$c=(q+1)/3$, which is a $3$-adic unit. Since
$3=-\lambda^2/\zeta_3$,
\[
 -q=1-3c\equiv1+c\lambda^2+c\lambda^3\pmod{\lambda^4}.
\]
Its $U_2/U_4$ coordinate is nonzero, proving independence.
Finally, at $7$ put $\pi=2-\zeta_3=1+\lambda$; its norm is seven.
The global basis is $\zeta_3,\lambda,\pi,\bar\pi$.
Replacing the last element by $7=\pi\bar\pi$ preserves that basis.
The exact identity $\zeta_3\pi=1-\lambda^2$ and the congruence
\[
7=1-2\lambda^2/\zeta_3
 \equiv1+\lambda^2+\lambda^3\pmod{\lambda^4}
\]
give the two independent rows $(-1,0)$ and $(1,1)$ in $U_2/U_4$.
This proves \eqref{eq-p3-sourcecriterion} in all the stated cases.
\end{proof}

\begin{lemma}[Action and change of tangent]\leavevmode\clubpenalty=10000\relax\label{lem-p3-action}\ignorespaces
Let $n=3^r$, $r\geq1$, and put
$N=\pi_1((U_n)_{\bar\Q})^{(3)}$. Choose at a rational coordinate
cusp the tangent defined by a coordinate parameter with leading
coefficient one. The resulting action on $N$ is unramified
outside $3$, and its restriction to $G_K$ has pro-$3$ image.
The relative cocycle between any two such standard rational
tangents is also unramified outside $3$. \end{lemma} \sourcecredit{See \citet[Expos\'e XIII, 2.9--2.11 and
5.1--5.2]{SGA1} for specialization and the tame local calculation.
For the punctured line compare
\citet[Theorem~17.7 and Corollary~17.8, pp.~50--51]{fer-Wojtkowiak2009}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-007}\ignorespaces
The plane Fermat model and its coordinate boundary form a smooth
proper curve with an \emph{étale} boundary over $\Z[1/3]$.
At a prime \(v\ne3\), pass to the strict henselization of
\(\Z_v\). By \citet[Expos\'e XIII, 2.9--2.11,
pp.~288--290]{SGA1}, specialization identifies the geometric
pro-three covering categories of the two fibers. In particular
a geometric torsor under a finite \(3\)-group extends over
the open curve on this base. Indeed the constant group has
order invertible on the base, and the degree-one base change
in Corollary~2.9 identifies its torsor classes on the strict
local base with those on the geometric generic fiber.

To see the effect on the chosen fibers, work in the strict
local ring of the model at the reduction of a cusp. If \(u\)
cuts out the boundary there, the cover splits locally after
adjoining a \(3^a\)-th root of \(u\) for sufficiently large
\(a\). By \citet[Expos\'e XIII, 5.1--5.2,
pp.~314--316]{SGA1} it extends to an \'etale cover of that
root extension, which is strictly henselian. In the tangent
direction the leading coefficient of \(u\) is a unit. Its
\(3^a\)-th roots are already in the strict henselization of
the base. Thus inertia fixes the tangential fiber of every
such torsor. It consequently fixes every isomorphism between
the two fiber functors, including the automorphisms of a
single functor. This gives the two unramifiedness assertions.

There is also a direct pointed description using the triply punctured
line $B=\mathbb P^1\setminus\{0,-1,\infty\}$ with coordinate $s$.
The cover $U_n\to B$ is given by
\[
s=x^n,\qquad(-y)^n=1+s.
\]
If $F_0=\pi_1(B_{\bar\Q})^{(3)}$ with the unit tangent at zero,
then $F_0^{\ab}=\Z_3(1)^2$ and
\[
N_n=\ker(F_0\longrightarrow F_0^{\ab}/nF_0^{\ab}).
\]
This is an open characteristic subgroup. The equality with the full
pro-$3$ group of $U_n$ follows by taking the normal closure of a finite
$3$-cover under the $3$-group of deck transformations; its monodromy
is still a $3$-group. At $Q_0$ the explicit fiber functor has
$x=t$, $-y=(1+t^n)^{1/n}$ and $s=t^n$. Coefficientwise Galois action
on rational Puiseux series makes the arithmetic splittings compatible.
The other two standard cusps have the analogous coordinate description.
Thus the action on $N_n$ is the restriction of that on $F_0$,
and the inclusions $N_n\subset N_3\subset F_0$ are Galois stable.

Let $\Phi(F_0)=\overline{F_0^3[F_0,F_0]}$ be the Frattini subgroup.
On $F_0/\Phi(F_0)$ the action is scalar cyclotomic and is trivial
on $G_K$. The kernel of
$\operatorname{Aut}(F_0)\to\operatorname{Aut}(F_0/\Phi(F_0))$
is pro-$3$, by the finite $3$-group automorphism theorem and passage
to characteristic lower $3$-central quotients. Hence the actual
$G_K$-image on $F_0$, and on $N_n$, is pro-$3$.
For the punctured line the corresponding assertions are
\citet[Theorem~17.7 and Corollary~17.8,
pp.~50--51]{fer-Wojtkowiak2009}. A path upstairs maps
to a path downstairs taking the chosen initial sheet to the
chosen final sheet. The open subgroup description makes this
map on paths injective. For the unit tangents the strict
local argument above applies also at \(v=2\).
\end{proof}

\begin{proposition}[Comparison through a full arithmetic source]
\leavevmode\clubpenalty=10000\relax\label{prop-p3-general-source}\ignorespaces
Let $S_0$ be a finite set of rational primes containing $3$,
and let $K_0/\Q$ be a finite Galois extension
unramified outside $S_0$, and set
$\Gamma_0=\Gal((K_0)_{S_0}(3)/\Q)$.
Assume that $G_{\Q_3}\to\Gamma_0$ is surjective.
Let $M$ be a finitely generated pro-$3$ group with a continuous
$G_{\Q,S_0}$-action factoring through $\Gamma_0$, whose restriction
to $G_{K_0}$ has pro-$3$ image. Then
\[
 H^1(G_{\Q,S_0},M)\longrightarrow H^1(\Q_3,M)
\]
is injective as a map of nonabelian cohomology sets.
Here $G_{\Q,S_0}$ is the Galois group of the maximal extension
unramified outside the finite primes in $S_0$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-008}\ignorespaces
The maximal pro-$3$ extension with the stated ramification is stable
under $G_\Q$, because $K_0/\Q$ and the ramification condition are
Galois invariant. Thus $\Gamma_0$ is the indicated full arithmetic
quotient. If $z$ is a cocycle and $\rho$ is the action, the map
$g\mapsto(z(g),\rho(g))$ on $G_{K_0,S_0}$ is a homomorphism into
$M\rtimes\rho(G_{K_0,S_0})$, a pro-$3$ group. It factors through
$\Gal((K_0)_{S_0}(3)/K_0)$ by maximality. Therefore $z$ itself
factors through $\Gamma_0$.

For two locally cohomologous cocycles, use their local conjugator,
an element of the same group $M$, to conjugate one globally. The
modified cocycles still factor through $\Gamma_0$ and agree on
$G_{\Q_3}$. Surjectivity makes them equal everywhere. This proves
injectivity; neither a splitting of $\Gamma_0$ nor a restriction
on $[K_0:\Q]$ is needed.
\end{proof}

\begin{theorem}[Restricted pro-$3$ Fermat sections]\leavevmode\clubpenalty=10000\relax\label{thm-p3-restricted3}\ignorespaces
Let $n=3^r$, $r\geq1$, and fix one of the standard integral
tangents in Lemma~\ref{lem-p3-action}. Let $M=N/J$, where $J$ is a
closed Galois-stable normal subgroup of $N$ contained in $[N,N]$;
the choice $J=1$ is permitted. Suppose $S$ is a finite set
containing $3$ and satisfies \eqref{eq-p3-sourcecriterion}.

If a section of $M\rtimes G_\Q$ has its entire relative cocycle
trivial on inertia outside $S$ and its localization at $3$ is
point-or-cusp geometric, then it is globally cuspidal.
Within this ramification class, the sections satisfying the
stated local-witness condition form exactly three disjoint packets, one at each rational coordinate cusp, each
parametrized by
\begin{equation}
 H^1(G_{\Q,S},\Z_3(1))
    =\bigoplus_{q\in S}\Z_3\,\kappa_3(q).
 \label{eq-p3-restrictedpackets}
\end{equation}
In particular this holds for all the sets $S$ in
Lemma~\ref{lem-p3-source}, proving Theorem~\ref{thm-p3-restricted-main}.
No local condition away from $3$ is needed
for the implication to cuspidality.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-009}\ignorespaces
Push the section to the compact cubic using $X_n\to X_3\simeq E$.
This is possible through $M$ since that map has abelian geometric
target and $J\subset[N,N]$. Corollary~\ref{cor-p3-cubic-control} identifies
the resulting global compact class with a point of $E(\Q)$.
These three points are its coordinate cusps. The local center at
$3$ maps to precisely that point, since the compact $3$-adic
Kummer map is injective. Its inverse image in $X_n$ is supported
on the coordinate boundary. Moreover, $\Q_3$ has no nontrivial
odd-order roots of unity: its roots of unity are $\{1,-1\}$.
Thus this center is one of the three rational cusps of $X_n$,
say $Q$. The local section must be cuspidal at $Q$.

Let $\alpha$ be the action and $z$ the section cocycle.
Over $G_K$ the graph homomorphism
$g\mapsto(z(g),\alpha(g))$ has pro-$3$ image by
Lemma~\ref{lem-p3-action}, and is unramified outside $S$. It factors
through $P_S$ by that group's defining maximality. Consequently
both $\alpha$ and $z$ factor through $\Gamma_S$. Replace the
origin by the standard tangent at $Q$. Its change-of-origin
cocycle is unramified outside $3$ by Lemma~\ref{lem-p3-action}, so
the new action and cocycle still factor through $\Gamma_S$.

Choose a single element of $M$ conjugating the local section at
$3$ into the cusp group at $Q$, and conjugate the global section
by that same element. Its new cocycle is $I_Q$-valued on
$G_{\Q_3}$, where $I_Q\simeq\Z_3(1)$ denotes the peripheral
subgroup in $M$. Lemma~\ref{lem-p3-source} says this local source
surjects onto $\Gamma_S$. Every value of the global cocycle is
therefore already a value occurring on the local source, and
lies in $I_Q$. This is exactly a global cusp section at $Q$.

Since $M$ retains the full abelianization, the character
in \eqref{eq-iiib-cusp-retraction} factors through $M$ and
recovers the parameter on $H^1$. The compact cubic Kummer
classes at $3$ separate distinct centers.
Since the standard tangents are unramified outside $3$, a global
cusp parameter is unramified outside $S$ exactly when its
valuations away from $S$ vanish. Kummer theory over
$\Z[S^{-1}]$, whose ideal class group is zero, gives
\eqref{eq-p3-restrictedpackets}. Every such cusp section satisfies
all local point-or-cusp conditions. This proves the classification.
\end{proof}

The whole-cocycle ramification hypothesis is essential to this
one-place argument. The unrestricted Selmer theorem below instead
applies source surjectivity to successive additive central differences;
it permits cusp parameters with infinite support.

\section{Unrestricted pro-\texorpdfstring{$3$}{3} Selmer cuspidality}
\subsection{Compact cancellation and the unique abelian cusp parameter}
\label{subsec-p3-unrestricted-reduction}

Let $n=3^r$ with $r\ge1$, put $J_n=\operatorname{Jac}(X_n)$, and write
$N_n=\pi_1(U_{n,\overline\Q})^{\mathrm{pro}\text{-}3}$.
For the argument through the filling of the selected cusp
see \cite[Lemmas~6.1--6.4, Theorem~6.5 and Corollary~6.6,
pp.~12--15]{IIIBPureFermat}.
At a rational coordinate cusp $P$, let $t_P$ be the standard tangent
section with leading coefficient one.  The compact arithmetic input comes from
Propositions~\ref{prop-p3-cubic-finite-selmer} and
\ref{prop-p3-cubic-local} and
Corollaries~\ref{cor-p3-cubic-points} and
\ref{cor-p3-cubic-control}:
$E=J_3$ has $E(\Q)=\Z/3\Z$, $T_3\Sha(E/\Q)=0$, and
$E(\Q_3)$ is pro-$3$.  The higher Jacobian $J_n$ requires no rank
or Tate--Shafarevich hypothesis.  Instead, arithmetic localization
will kill its compact difference from a cusp.

\begin{lemma}[The inherited arithmetic action and its localization]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-power-action}\ignorespaces
For a standard integral tangent at any rational cusp of $U_n$,
the action of $G_{\mathbb Q}$ on $N_n$ factors through
\[
 \Gamma=\operatorname{Gal}(K_{\{3\}}(3)/\mathbb Q),
 \qquad K=\mathbb Q(\zeta_3).
\]
Its restriction to $G_K$ has pro-$3$ image, and the local map
$G_{\mathbb Q_3}\to\Gamma$ is surjective.
If $M$ is a finite free $\mathbb Z_3$-module with an action
obtained from this action by subquotients and tensor operations,
then an unramified-outside-$3$ class
$a\in H^1(\mathbb Q,M)$ with $a_3=0$ is zero.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-010}\ignorespaces
Write $e=3^{r-1}$.  The coordinate-power cover
$U_n\to U_3$ is geometrically Galois with group $\mu_e^2$,
of $3$-power order.  Its geometric pro-$3$ group is therefore
an open subgroup \(H=N_n\) of \(N_3\). The arithmetic
extension with this geometric group is the corresponding
open subgroup of \(\Pi_3\) and still maps onto the full \(G_\Q\).
At the cusp $(0:-1:1)$ choose the local parameters
$u_n=X/Z$ and $u_3=X/Z$ on the respective curves; the cover
satisfies $u_3=u_n^e$.  Unit tangential basepoints are thus
compatible.  The same construction applies at the other
rational cusps by coordinate permutations.

The upstairs action is the restriction to $H$ of the
standard downstairs action, which has already been proved to
factor through $\Gamma$ and to have pro-$3$ image over $G_K$.
The same statements follow upstairs.  The surjection
$G_{\mathbb Q_3}\to\Gamma$ is Lemma~\ref{lem-p3-source} with $S=\{3\}$.
Neither claim requires taking a derived quotient of the
open embedding.

For the cohomological assertion, choose a continuous cocycle
$z$ representing $a$.  Since the action on $M$ is unramified
outside $3$, unramifiedness of the class means that this
cocycle itself is zero on all arithmetic inertia groups
outside $3$.  Its graph over $G_K$ takes values in
$M\rtimes\rho(G_K)$, a pro-$3$ group.  Consequently both
the action and the cocycle factor through $\Gamma$.
The equality $a_3=0$ permits subtracting a single coboundary
with an element of $M$ so that the new cocycle is zero on
$G_{\mathbb Q_3}$.  It still factors through $\Gamma$.
Surjectivity of the local map makes it zero globally.
\end{proof}

\begin{proposition}[Integral localization for the higher Jacobians]
\leavevmode\clubpenalty=10000\relax\label{prop-p3-compact-localization}\ignorespaces
For every $n=3^r$, the map
\[
 H^1(\Q,T_3J_n)\longrightarrow H^1(\Q_3,T_3J_n)
\]
is injective. In particular its restriction to the integral
Tate-module Selmer group is injective. No rank or
Tate--Shafarevich finiteness hypothesis is imposed on $J_n$. \end{proposition} \sourcecredit{The inputs are \citet[Theorem~8.1 and base change, pp.~27--28]{MilneJacobian}; \citet[Theorem~1.6]{fer-Deligne1974}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-011}\ignorespaces
Put $T=T_3J_n$. The smooth proper model of $X_n$ gives good
reduction of $J_n$ away from three
\citep[Theorem~8.1 and base change, pp.~27--28]{MilneJacobian}.
At a prime $\ell\ne3$, good reduction makes
inertia act trivially on $T$. The restriction of any continuous
cocycle to inertia is therefore a homomorphism. Its wild part
vanishes, and its tame pro-three part is a homomorphism
$\Z_3(1)\to T$ invariant under Frobenius. Such a homomorphism
would give a vector on which arithmetic Frobenius acts by $\ell$.
All its eigenvalues on $T\otimes\Q_3$ have complex absolute
value $\ell^{1/2}$ by \citet[Theorem~1.6]{fer-Deligne1974}, so that
vector is zero; torsion-freeness gives the integral assertion.
Thus every cocycle is zero on inertia away from three.
The module $T$ is a quotient of $N_n^{\mathrm{ab}}$, so
Lemma~\ref{lem-p3-power-action} applies and proves injectivity.
The stated Selmer group is a subgroup of this $H^1$, proving
the final assertion.
\end{proof}

\begin{lemma}[Inertia of a local geometric section]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-local-inertia}\ignorespaces
Let $p\ne3$, and let $s_p$ be the image of a full local point or cusp
section in the geometrically pro-$3$ fundamental group.  Let $J_p$ be
arithmetic inertia and let $\tau_p:J_p\to\Z_3(1)$ be the tame
$3$-adic character.  Relative to an extending tangential origin, its
geometric cocycle has the following restriction, up to geometric conjugation:
\begin{enumerate}
\item If an ordinary local point reduces into the affine special fiber,
its restriction to $J_p$ is trivial.
\item If an ordinary local point reduces to a boundary point $d$, its
restriction has image in a conjugate of cusp inertia $I_d$ and is
$\tau_p\mapsto m\tau_p$ there, where
$m\in\Z_{>0}$ is its intersection multiplicity with the boundary.
\item At a local rational cusp \(d\), take a tangent at \(d\)
extending as a nonzero vector, and let
\(\gamma\in H^1(\Q_p,\Z_3(1))\) be the parameter relative
to it. The restriction has image in a conjugate
of $I_d$ and is $\tau_p\mapsto v_p(\gamma)\tau_p$ there, where
$v_p(\gamma)\in\Z_3$ is the completed Kummer valuation.
\end{enumerate} \end{lemma} \sourcecredit{The inputs are \citet[Expos\'e XIII, \S2]{SGA1}; \citet[Expos\'e XIII, 2.9--2.11]{SGA1}; \citet[Expos\'e XIII, Proposition~5.2]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-012}\ignorespaces
The pair $(X_n,D_n)$ has good reduction at $p$, with finite étale disjoint
boundary.  Prime-to-$p$ specialization shows the first assertion
\citep[Expos\'e XIII, \S2]{SGA1}; the actual pointed action is
unramified by Lemma~\ref{lem-p3-action}.
For the second, pass to the strict henselization $\mathcal O^{\rm sh}$
of the base discrete valuation ring. Prime-to-$p$ specialization for
the smooth proper pair with finite étale boundary
\citep[Expos\'e XIII, 2.9--2.11]{SGA1} extends each finite geometric
$3$-group cover to a finite étale cover of
$\mathcal X_{\mathcal O^{\rm sh}}\setminus\mathcal D$.
Its normalization is tamely ramified only along $\mathcal D$.
Let $A=\mathcal O^{\rm sh}_{\mathcal X,\bar d}$ be the strict local
ring at the chosen geometric boundary reduction, and let $t$ be
its boundary equation. By the absolute Abhyankar lemma
\citep[Expos\'e XIII, Proposition~5.2]{SGA1}, the restricted cover
of $\operatorname{Spec}A[1/t]$ becomes finite étale after adjoining
$T$ with $T^{3^a}=t$, for some $a$. The ring
$A[T]/(T^{3^a}-t)$ is local, strictly henselian and regular:
the parameters are the base uniformizer and $T$.
The finite étale cover over it is therefore split.
It follows on all finite quotients that the local geometric
pro-three image lies in the procyclic cusp inertia.

Pulling back along the point gives the compatible roots of $t(x)$.
Its arithmetic inertia map is thus
$v_p(t(x))\tau_p=m\tau_p$. Both the reference tangent and the unit
tangent at $d$ extend over $\mathcal O^{\rm sh}$, and paths in this
specialization category have trivial arithmetic inertia.
A single such geometric path identifies the subgroup with a
conjugate of $I_d$. This proves the formula in the full pro-three
group. At a cusp the same argument uses its completed Kummer
parameter $\gamma$, proving the third assertion.
\end{proof}

\begin{lemma}[Compact class and boundary center]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-power-compact}\ignorespaces
Let $s$ be a Selmer section of an arithmetic quotient of
$\pi_1(U_n)$ which retains $N_n^{\mathrm{ab}}$.
Here every local section must be the image of a full point
section or a full rational-cusp section.
There is a unique rational coordinate cusp $P\in D_n(\mathbb Q)$
with the following properties:
\begin{enumerate}
\item Every full local representative at $3$ is cuspidal at $P$.
\item The global compact class of $s$ in
$H^1(\mathbb Q,T_3J_n)$ is the Kummer class of $P$.
\item At every $p\ne3$, any local cusp representative is at $P$,
and any ordinary local representative reducing to the boundary
reduces to $P$.
\end{enumerate} \end{lemma} \sourcecredit{The inputs are \citet[Proposition~2.3, p.~7]{MilneJacobian}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-013}\ignorespaces
Compose the abelian section with the compact map
$X_n\to X_3=E$.  Its global class is a compact $3$-primary
Selmer class of $E$, hence is the class of one of the three
rational cubic cusps.  Injectivity of the local Kummer map
$E(\mathbb Q_3)\to H^1(\mathbb Q_3,T_3E)$ identifies the
image of the local center with that cusp.
Its fiber on $X_n$ consists entirely of coordinate cusps.
Because $\mathbb Q_3$ has no nontrivial roots of unity of
odd order, exactly one point of this fiber is rational over
$\mathbb Q_3$, and it is the corresponding rational cusp
$P$ of $X_n$.  Thus the local center is $P$; in particular,
the full local representative is cuspidal.

Use the standard tangent at $P$ as global origin, and let
$a\in H^1(\mathbb Q,T_3J_n)$ be the compact class of $s$
relative to that origin.  The first assertion gives $a_3=0$.
For $p\ne3$, $X_n$ and $J_n$ have good reduction.  The
compact Kummer class of every local point is unramified:
the reduction kernel in $J_n(\mathbb Q_p)$ is pro-$p$ and
uniquely $3$-divisible, and the $3$-primary completion is
the $3$-primary part of the finite reduction group.
A cusp representative has the compact Kummer class of its
center, so the same assertion holds for it.  Thus $a$ is
unramified outside $3$.  Lemma~\ref{lem-p3-power-action}
applies to $T_3J_n$, a quotient of $N_n^{\mathrm{ab}}$,
and gives $a=0$.  This proves the second assertion without
any Selmer computation for $J_n$.

Every difference of coordinate cusps on $X_n$ is killed
by $n$.  Indeed, the tangent line at any coordinate cusp
$Q$ meets $X_n$ only at $Q$, with intersection multiplicity
$n$.  For two cusps $Q,P$, the ratio of their tangent-line
equations has divisor $n(Q-P)$.  Consequently $[Q-P]$
is $3$-primary torsion in $J_n$.

At $p\ne3$, a local cusp representative centered at
$Q\in D_n(\mathbb Q_p)$ has zero compact difference from
$P$.  The $3$-primary torsion of $J_n(\mathbb Q_p)$
injects into its $3$-primary completion, so $[Q-P]=0$.
The Abel--Jacobi map of the positive-genus curve $X_n$ is
injective \citep[Proposition~2.3, p.~7]{MilneJacobian}, and
therefore $Q=P$.

If an ordinary local point $x$ reduces to the boundary,
its reduction lifts uniquely to
$Q\in D_n(\mathbb Q_p)$ because $D_n$ is finite étale
over $\mathbb Z_p$.  The difference $[x-Q]$ belongs to
the formal reduction kernel of $J_n$, so its $3$-primary
Kummer class is zero.  Since the compact class of $x$
is that of $P$, the preceding argument again gives
$[Q-P]=0$ and $Q=P$.
The initial cubic image also proves uniqueness of $P$.
\end{proof}

\begin{theorem}[Abelian Selmer cuspidality for every power of three]
\leavevmode\clubpenalty=10000\relax\label{thm-p3-power-abelian}\ignorespaces
For every $r\ge1$, the Selmer sections with geometric group
$N_{3^r}^{\mathrm{ab}}$ are exactly the three disjoint
rational cusp packets, each parametrized by
$H^1(\mathbb Q,\mathbb Z_3(1))$.
The statement does not assume a global full pro-$3$ lift.
Moreover, for any quotient retaining this abelianization,
every full local representative at $3$ has the same cusp
parameter as this global cusp section.  At $p\ne3$ its
whole geometric inertia is, up to geometric conjugation,
\[
 \tau\longmapsto
 i_P\bigl(v_p(\beta)\tau_p(\tau)\bigr),
 \qquad \tau\in I_p,
\]
where $\beta$ is the global parameter and $\tau_p$ is
the tame $3$-adic character.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-014}\ignorespaces
Take the cusp $P$ of Lemma~\ref{lem-p3-power-compact}
and use its standard tangent as origin. Apply cohomology to
\eqref{eq-p3-boundary-homology}.
The compact class is zero.  The equality
$(T_3J_n)^{G_{\mathbb Q}}=0$ therefore gives a unique
preimage $b\in H^1(\mathbb Q,B_n)$ of the abelian class.
These fixed points vanish because the rational torsion
of an abelian variety over a number field is finite;
the identical fixed-point vanishing holds over each
$\mathbb Q_p$ because its torsion subgroup is finite.

Choose a second rational cusp $R\ne P$, and eliminate
$e_R$ from the boundary relation.  This splits
$B_n=I_P\oplus C_n$ equivariantly over $\mathbb Z_3$.
Write $b=(\beta,b_C)$.  At $3$, local cuspidality at $P$
and the injection
$H^1(\mathbb Q_3,B_n)\hookrightarrow
 H^1(\mathbb Q_3,N_n^{\mathrm{ab}})$ give $(b_C)_3=0$.
At $p\ne3$, the geometric local inertia calculation for
the smooth pair $(X_n,D_n)$ applies.  It is zero for
an ordinary point reducing into $U_n$; at a boundary
reduction or at a cusp it lies in the inertia of its
boundary center.  Lemma~\ref{lem-p3-power-compact}
identifies that center with $P$.  Inertia acts trivially on \(N_n^{\mathrm{ab}}\) here,
so a coboundary restricts to zero on it. Since \(B_n\)
injects into \(N_n^{\mathrm{ab}}\), the restriction of \(b\)
itself takes values in \(I_P\). Hence \(b_C\) is
unramified outside \(3\).

The module $C_n$ is a quotient of a submodule of
$N_n^{\mathrm{ab}}$, so its action has the properties
of Lemma~\ref{lem-p3-power-action}.  The lemma gives
$b_C=0$.  Thus the abelian section is the cusp section
$t_{P,\beta}$.

The inclusion of $I_P$ induces injections in global
and local first cohomology: it is a direct summand of
$B_n$, and the following compact Tate module has no
fixed points.  Consequently the parameter is unique,
and the full local cusp parameter at $3$ equals
$\beta_3$.  Under the power cover its inertia parameter
is multiplied by $e=3^{r-1}$; this is consistent with
$u_3=u_n^e$.  Multiplication by $e$ is injective on
$H^1(\mathbb Q_3,\mathbb Z_3(1))
 \simeq\mathbb Z_3^2$, since $\mathbb Q_3$ has no
$3$-power roots of unity.

Finally the full local inertia formula is the tame
disc calculation, with its exponent identified by
the abelian class just obtained.  The uniqueness of
the cusp center was proved in the preceding lemma.
Every global cusp section is Selmer, giving the
asserted exact description of the Selmer set.
\end{proof}

\begin{corollary}[Filling the selected cusp]
\leavevmode\clubpenalty=10000\relax\label{cor-p3-fill-full}\ignorespaces
For a full geometric pro-$3$ Selmer section $s$ as in
Theorem~\ref{thm-p3-power-abelian}, let $W=U_n\cup\{P\}$.
The image of $s$ in the geometrically pro-$3$ fundamental group of
$W$ is the global point section at $P$.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-015}\ignorespaces
Filling $P$ kills the closed normal subgroup generated by $I_P$.
Consequently the inertia formula in
Theorem~\ref{thm-p3-power-abelian} makes the entire projected
cocycle unramified outside $3$, including at primes where
$v_p(\beta)\ne0$.  The action is the quotient of the action defined
by the standard tangent $t_P$, whose image in $W$ is the point
section at $P$.  Thus both its action and its cocycle factor through
$\Gamma_{\{3\}}$, as before.  At $3$, filling the local cusp section
gives the point section at $P$, so the projected local cohomology
class is trivial.  Use its local geometric conjugator globally;
the resulting cocycle still factors through $\Gamma_{\{3\}}$ and
is zero on $G_{\Q_3}$.  Surjectivity of
$G_{\Q_3}\to\Gamma_{\{3\}}$ makes it zero globally.
\end{proof}

\begin{remark}[Infinite support and central differences]\leavevmode\clubpenalty=10000\relax\label{rem-p3-infinite-support}\ignorespaces
Filling the selected cusp kills its entire ramification contribution.
Before filling, a local geometric conjugator can change the full
inertia subgroup even when abelianizations agree. The lower-central
argument below controls that conjugator at each graded level; it does
not claim that subtracting the cusp parameter makes the entire cocycle
unramified.

There is no general finite-support conclusion for $\beta$.
Indeed,
\[
 H^1(\Q,\Z_3(1))\simeq
 \varprojlim_m\Q^\times/(\Q^\times)^{3^m}
\]
identifies with exponent families $(b_p)_p\in\prod_p\Z_3$ such that,
for each $m$, only finitely many $b_p$ are nonzero modulo $3^m$.
The support itself may be infinite: if $p_1,p_2,\ldots$ enumerate the
primes other than $3$, take $b_{p_j}=3^j$ and $b_3=0$.
This is an actual global cusp parameter, whose cusp section is Selmer
and ramifies at every $p_j$.  Thus continuity and local geometry cannot
by themselves force the original section into a fixed finite
ramification set.

If the parameter's support is contained in one of the finite sets for
which the arithmetic source is dominated by $G_{\Q_3}$, the inertia
formula does place the whole section in that restricted theorem and
proves cuspidality.  The unrestricted conclusion is proved below by
applying the arithmetic-source argument to successive central differences.
\end{remark}
\subsection{Free groups and free solvable central factors}
\label{subsec-p3-central-structure}

For the central argument we follow GPT-6 Astra
\cite[Lemmas~6.8--6.12, Theorem~6.13 and Remarks~6.14--6.15,
pp.~16--20]{IIIBPureFermat}. Write \(N=N_n\) and
\[
 \gamma_1N=N,\qquad \gamma_{m+1}N=\overline{[N,\gamma_mN]},
 \qquad L_m=\gamma_mN/\gamma_{m+1}N.
\]
These are the closed ordinary lower-central subgroups.  The following
facts provide both the local cusp normalizer and the torsion-freeness
needed in the derived quotients.

\begin{lemma}[Free pro-$3$ facts]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-free-central}\ignorespaces
The group $N=N_n$ is free pro-$3$ of rank $n^2+1$.  Each $L_m$ is a finite free
$\Z_3$-module, and the graded Lie algebra $\bigoplus_mL_m$ is the free
$\Z_3$-Lie algebra on $N^{\rm ab}$.  In particular there is a natural
$G_\Q$-equivariant surjection
\[
 (N^{\rm ab})^{\otimes m}\longrightarrow L_m.
\]
Moreover $\bigcap_m\gamma_mN=1$.
For any cusp $P$, its inertia $I_P$ is generated by a member of a free
pro-$3$ basis of $N$.  If $0\ne b\in\Z_3$, then
\[
 N_N(I_P^{\,b})=I_P.
\]
Here $I_P^{\,b}$ denotes the image of multiplication by $b$ in $I_P$. \end{lemma} \sourcecredit{The inputs are \citet[\S3.5, p.~71, immediately after Theorem 3.5.1]{fer-LubotzkySegal2002}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-016}\ignorespaces
The geometric presentation has $2g(X_n)$ handle generators and $3n$
inertia generators, with the single surface relation.  Eliminating any
inertia generator other than the one at $P$ leaves a free basis of size
$2g(X_n)+3n-1=n^2+1$ containing a generator $a$ of $I_P$.

For a finitely generated free pro-$3$ group, the lower central factors
are finite free $\Z_3$-modules with the Witt ranks.  This is recorded by
\citet[\S3.5, p.~71, immediately after Theorem 3.5.1]{fer-LubotzkySegal2002}.  The commutator maps give the
surjection from the free Lie algebra; equality of the Witt ranks makes
it an isomorphism in each degree.  Iterated brackets give the displayed
tensor surjection.  Every finite $3$-group is nilpotent, so any nonidentity
element of $N$ survives in a finite quotient in which some $\gamma_mN$
vanishes.  This proves the asserted intersection.

For completeness, the normalizer assertion follows from these same Lie
facts.  An element normalizing $\langle a^b\rangle$ acts on this
procyclic group by an element of $\Z_3^\times$.  Abelianization in $N$
shows that this element is $1$, since the image of $a$ is a basis vector
and $b\ne0$.  Thus the element centralizes $a^b$.
The centralizer of the basis vector $A$ in the free Lie algebra over
$\Q_3$ is $\Q_3A$: embed the free Lie algebra in the free associative
algebra. If a homogeneous polynomial \(f\) of positive degree
satisfies \(fA=Af\), each word of \(f\) begins with \(A\).
Writing \(f=Af_1\) and cancelling \(A\) shows that \(f_1\)
also commutes with \(A\). Induction gives a scalar multiple
of a power of \(A\). Only the first power belongs to the Lie
algebra, since every Lie element is primitive for the standard
coproduct, whereas $A^m$ is not primitive for $m>1$ in characteristic zero.  If $h\in N$ centralizes $a^b$, its degree-one class must
therefore be a $\Z_3$-multiple of $A$.  Multiply $h$ by the corresponding
power of $a$ to arrange $h\in\gamma_2N$.  Its class in each successive
$L_m$, $m\ge2$, commutes with $bA$ and hence vanishes.  The intersection
just proved gives $h=1$ after this adjustment.  Thus the original
centralizer, and therefore the normalizer, is $I_P$.
\end{proof}

\paragraph{Exactness of completion and central factors.}
The completion assertion in Lemma~\ref{lem-p3-nilpotent-completion}
is a direct instance of the exactness of pro-\(p\) completion on
finitely generated nilpotent groups:
\citet[Theorem~3.2 and the exactness explanation, pp.~1517--1518;
Lemma~2.8, p.~1514]{fer-Morales2024}.
The lower-central factors are assumed free abelian in the lemma;
torsion-free nilpotence by itself is not a substitute for that hypothesis.
In the notation of Morales, Claim~3.5, p.~1518, it is
\(HN/N\simeq H/\Lambda\) that is finite, where \(\Lambda\)
is the chosen characteristic subgroup of \(H\).
The ambient \(G/N\) can be infinite
(for example, take \(G=\mathbb Z^2\) and \(H\) a direct
summand of rank one). It need only be residually \(p\).
Indeed, intersecting the kernels of finite \(p\)-group maps
separating each nonidentity element of \(HN/N\) from \(1\)
gives the required single quotient. Morales also records
an alternative proof due to Gareth Wilkes in Remark~3.6. The coordinate proof below is an exposition of the
specialization and is not claimed as a new completion theorem.

\begin{lemma}[Completion of nilpotent groups with free central factors]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-nilpotent-completion}\ignorespaces
Let $G$ be a finitely generated nilpotent group whose ordinary
lower-central factors are free abelian.  Its pro-$p$ completion
$\widehat G_p$ satisfies
\[
 \gamma_i(\widehat G_p)/\gamma_{i+1}(\widehat G_p)
 \simeq\bigl(\gamma_iG/\gamma_{i+1}G\bigr)\otimes\mathbb Z_p. \] \end{lemma} \sourcecredit{The inputs are \citet[Theorem~3.2 and the exactness explanation, pp.~1517--1518;
Lemma~2.8, p.~1514]{fer-Morales2024}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-017}\ignorespaces
Choose bases of the successive free abelian central factors,
lift them to $G$, and order the resulting Malcev basis
$a_1,\ldots,a_h$ by central weight.  Every element has a
unique collected expression $a_1^{z_1}\cdots a_h^{z_h}$
with $z_i\in\mathbb Z$.  The finite nilpotent collection
process expresses multiplication and inversion by rational
polynomials in these coordinates (equivalently by finitely
many integer-valued binomial polynomials).

The same formulas extend continuously to $\mathbb Z_p^h$.
They take values there, because they do so on the dense set
of integer tuples, and the group identities extend by
continuity.  The resulting compact group $P$ has a central
series whose factors are the corresponding powers of
$\mathbb Z_p$, so $P$ is pro-$p$.  The closure of
$\gamma_iG$ consists of the tuples whose coordinates of
weight less than $i$ vanish.  Continuity of commutators and
density give $\gamma_iP=\overline{\gamma_iG}$.

Finally, every homomorphism $G\to B$ to a finite $p$-group
is continuous for this topology.  If $p^a$ is an exponent
of $B$, its kernel contains all collected expressions
whose coordinates are divisible by $p^a$.  It therefore
contains a neighborhood of the identity and extends to $P$.
Conversely every finite continuous quotient of $P$ is a
$p$-group.  Thus $P=\widehat G_p$, and the coordinate
description of the central factors proves the formula.
\end{proof}

\begin{lemma}[Free solvable pro-$p$ central factors]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-free-solvable-pro-p-grades}\ignorespaces
If $F$ is a free pro-$p$ group of finite rank and $F^{[d]}$
is its $d$th closed derived subgroup, then every ordinary
lower-central factor of $F/F^{[d]}$ is a finite free
$\mathbb Z_p$-module. \end{lemma} \sourcecredit{The inputs are \citet[proof, Step~3, pp.~688--689]{fer-Kuzmin1996}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-018}\ignorespaces
Let $F_0$ be the discrete free group on the same generators
and put $S_d=F_0/F_0^{[d]}$.  As \citet[Step~3, pp.~688--689]{fer-Kuzmin1996}
explains, Shmel'kin treated the relatively free case of the
Magnus group argument and E\u{\i}del'kind the general Magnus
case. Kuz'min needs no residual nilpotence. For $B\triangleleft F_0$,
if $F_0/B$ has torsion-free lower-central factors, then so does
$F_0/[B,B]$. Starting with $B=F_0$ and iterating proves that
the lower-central factors of $S_d$ are free abelian, since
they are also finitely generated. Thus each nilpotent truncation
$S_d/\gamma_{c+1}S_d$ has free abelian lower-central factors.

The universal properties of free groups and pro-$p$
completion identify
\[
 \bigl(S_d/\gamma_{c+1}S_d\bigr)^{\wedge_p}
 \simeq (F/F^{[d]})/\gamma_{c+1}(F/F^{[d]}).
\]
Indeed both sides have exactly the same homomorphisms to
finite $p$-groups of derived length at most $d$ and
nilpotency class at most $c$.  Apply
Lemma~\ref{lem-p3-nilpotent-completion} to the left side.
Taking $c\ge i$ gives the assertion for the $i$th factor.
\end{proof}
The discrete torsion-freeness is classical; the proof above
makes explicit the integral passage to pro-$p$ completion.
The lower central series used here is distinct from the derived series.

\subsection{Central induction in the given quotient}
\label{subsec-p3-unrestricted-full}

The induction uses full local geometric representatives given by
the Selmer condition.  It never requires a global lift to the full group.
The local conjugator is controlled at each central level before the
next additive difference is passed through the arithmetic source.

\begin{lemma}[Fixed points in all central quotients]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-fixed-central}\ignorespaces
Let $R$ be a $G_\Q$-stable quotient of $N_n$ retaining its
abelianization, and suppose $L_m(R)=\gamma_mR/\gamma_{m+1}R$ is
torsion-free for every $m$. Let $t=t_{P,\beta}$ be the image in this
quotient of any global cusp section of $U_n$, with arbitrary
$\beta\in H^1(\Q,\Z_3(1))$, possibly with infinite ramification support.
For every finite prime $p$ and every $m\ge1$,
\[
 L_m(R)^{G_{\Q_p}}=0,
 \qquad
 (R/\gamma_mR)^{t(G_{\Q_p})}=1.
\]
The action on $L_m(R)$ is independent of $\beta$: it is the action defined
by the standard extending tangent $t_P$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-019}\ignorespaces
Inner automorphisms of $N$ act trivially on every $L_m(R)$, so changing the
section from $t_P$ to $t$ leaves this action unchanged.
For $p\ne3$, the action on $N_n^{\rm ab}$ is unramified and fits into
\[
 0\longrightarrow B_n\longrightarrow N_n^{\rm ab}
 \longrightarrow T_3J_n\longrightarrow0.
\]
Arithmetic Frobenius eigenvalues on $T_3J_n\otimes\Q_3$ have complex
absolute value $p^{1/2}$, while those on $B_n\otimes\Q_3$ have absolute
value $p$: the latter are $p$ times roots of unity from the boundary
permutation.  The tensor surjection in
Lemma~\ref{lem-p3-free-central}, followed by the surjection onto
$L_m(R)$, implies that every Frobenius eigenvalue
on $L_m(R)\otimes\Q_3$ has absolute value $p^{w/2}$ for an integer
$m\le w\le2m$.  None is $1$.  Torsion-freeness of $L_m(R)$ therefore gives
$L_m(R)^{G_{\Q_p}}=0$.

At $3$ no new $3$-adic Hodge-theoretic input is required.  The actual
action defined by $t_P$ factors through
\[
 \Gamma_{\{3\}}=\operatorname{Gal}(K_{\{3\}}(3)/\Q),
 \qquad K=\Q(\zeta_3),
\]
because it is unramified outside $3$ and its restriction to $G_K$ has
pro-$3$ image.  The same is therefore true of its action on $L_m(R)$.
The surjection in Lemma~\ref{lem-p3-source},
$G_{\Q_3}\twoheadrightarrow\Gamma_{\{3\}}$,
gives
\[
 L_m(R)^{G_{\Q_3}}=L_m(R)^{\Gamma_{\{3\}}}
 =L_m(R)^{G_\Q}\subseteq L_m(R)^{G_{\Q_2}}=0.
\]
Finally, filter $R/\gamma_mR$ by the images of its lower central
subgroups.  A fixed element has zero image in $L_1(R)$, then in $L_2(R)$,
and successively in all $L_j(R)$ with $j<m$.  It is therefore the identity.
This applies to the possibly ramified action defined by $t$, because
its actions on the graded factors are the actions just treated.
\end{proof}

\begin{lemma}[Nonzero local inertia forces a cusp]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-nonzero-inertia-cusp}\ignorespaces
Let $p\ne3$, and put $N=N_n$. Suppose a local section $u$ has inertia
\[
 z_u(J_p)=g I_P^{\,b}g^{-1},\qquad 0\ne b\in\Z_3,
\]
relative to $t_P$.  Then $u$ is a cusp section at $P$ in the full
geometric pro-$3$ group.  If its abelian class equals that of
$t_{P,\beta}$, it is conjugate to $(t_{P,\beta})_p$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-020}\ignorespaces
Arithmetic inertia is normal in $G_{\Q_p}$, and its original tangent
action on $N$ is trivial.  The cocycle identity therefore gives
\[
 z_u(\sigma\tau\sigma^{-1})
 =z_u(\sigma)\,\sigma\bigl(z_u(\tau)\bigr)\,z_u(\sigma)^{-1}
 \quad(\sigma\in G_{\Q_p},\ \tau\in J_p).
\]
Thus the image of the local section normalizes the geometric subgroup
$z_u(J_p)=g I_P^{\,b}g^{-1}$.  Conjugate by $g^{-1}$.
The original tangent action preserves $I_P$ and all its nonzero closed
subgroups.  By Lemma~\ref{lem-p3-free-central}, the normalizer of
$I_P^{\,b}$ in $N\rtimes G_{\Q_p}$ is consequently
$I_P\rtimes G_{\Q_p}$.  Thus the conjugated section takes values in
the cusp decomposition group.  Its parameter belongs to
$H^1(\Q_p,I_P)$.  The injection
$H^1(\Q_p,I_P)\hookrightarrow H^1(\Q_p,N^{\rm ab})$
proved above identifies this parameter with $\beta_p$ whenever the
abelian classes agree.
\end{proof}

\begin{theorem}[Derived and central quotients for all powers of three]
\leavevmode\clubpenalty=10000\relax\label{thm-p3-power-all-derived}\ignorespaces
Let $n=3^r$ with $r\ge1$, and let $R$ be a
$G_{\mathbb Q}$-stable quotient of $N_n$ retaining
$N_n^{\mathrm{ab}}$.  Suppose every ordinary lower-central
factor $\gamma_mR/\gamma_{m+1}R$ is torsion-free over
$\mathbb Z_3$.  Every Selmer section of this arithmetic
quotient is globally cuspidal.

In particular, this holds for the full group $N_n$,
for every lower-central quotient \(N_n/\gamma_cN_n\)
with \(c\ge2\), and for every derived quotient
\(N_n/N_n^{[d]}\) with \(d\ge1\), including the maximal
geometrically metabelian pro-$3$ quotient of $U_{3^r}$.
Each Selmer set consists of exactly three disjoint
packets parametrized by $H^1(\mathbb Q,\mathbb Z_3(1))$.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-021}\ignorespaces
Choose a representative \(s\) of the Selmer section in the
extension with geometric kernel \(R\).
Theorem~\ref{thm-p3-power-abelian} determines a unique pair
\((P,\beta)\) for its abelian class. Take \(t\) to be the
image in this extension of the full cusp section \(t_{P,\beta}\).
Lift a conjugator from \(R^{\mathrm{ab}}\) to \(R\) and
conjugate \(s\) so that it agrees with \(t\) modulo \(\gamma_2R\).
This starts the induction inside \(R\).

Lemma~\ref{lem-p3-fixed-central} supplies
$(R/\gamma_mR)^{t(G_{\mathbb Q_p})}=1$ at every finite prime,
and its proof identifies the action on each graded factor with
the original standard-tangent action.  The finite generation and
freeness of these factors follow from
Lemma~\ref{lem-p3-free-central} and the hypothesis on $R$.

At $3$ the full local representative is conjugate
to $t$.  At $p\ne3$ with $v_p(\beta)\ne0$, the
whole inertia of a full local representative is
a nonzero subgroup of a conjugate of $I_P$.
Lemma~\ref{lem-p3-nonzero-inertia-cusp} therefore makes the
full local representative cuspidal at $P$, with parameter
$\beta_p$ by the abelian parameter injection.  At $v_p(\beta)=0$, its
whole geometric inertia is zero.  These are
statements about the full \emph{local} representatives
specified by the Selmer condition, and may then
be projected to $R$.

Suppose that \(s\) and \(t\) agree modulo \(\gamma_mR\)
for \(m\geq2\). The image of \(s(\sigma)t(\sigma)^{-1}\)
in \(L_m(R)=\gamma_mR/\gamma_{m+1}R\) is an additive cocycle
for the action through \(t\), since the layer is central
in \(R/\gamma_{m+1}R\).
At a place where they are locally conjugate,
the image of a local conjugator in $R/\gamma_mR$
is fixed by $t$, hence is trivial.  The conjugator
therefore lies in $\gamma_mR$.
At $3$ this proves that the graded difference
has zero local cohomology class.  At $p\ne3$ with
nonzero $v_p(\beta)$, the same local conjugacy expresses
the graded difference as a coboundary. On arithmetic inertia
it has the form
\[
 \tau\longmapsto\tau\cdot\bar h-\bar h=0,
 \qquad \bar h\in L_m(R).
\]
The equality holds because standard-tangent inertia acts trivially
and twisting by the cusp section acts by inner automorphisms,
which are trivial on $L_m(R)$.
At the other primes both whole inertias were
already zero.  The graded difference is thus
unramified outside $3$ and zero locally at $3$.
Lemma~\ref{lem-p3-power-action} makes it a global
coboundary.  Conjugating advances the agreement
to $\gamma_{m+1}R$.

Nonempty closed sets of conjugators at the
successive levels are nested in the compact
group $R$, so they have a common element.
The closed ordinary lower-central series of a
pro-$3$ group has trivial intersection, since
every finite $3$-group is nilpotent.  The common
conjugator consequently identifies the sections
in $R$ itself.

For the listed special cases, free pro-$3$
lower-central factors are finite free.  The
same is true of free solvable pro-$3$ groups
by the discrete free-polynilpotent theorem and
the nilpotent completion argument proved in
Lemma~\ref{lem-p3-free-solvable-pro-p-grades}.
Thus all of these quotients satisfy the
hypothesis. This proves
Theorem~\ref{thm-p3-unrestricted-main}.  The induction is performed in $R$ itself.
\end{proof}

\begin{remark}[Why the induction is stronger than cusp subtraction]\leavevmode\clubpenalty=10000\relax\label{rem-p3-central-induction}\ignorespaces
The proof never asserts that subtracting the cusp parameter makes the
whole cocycle unramified.  Instead, at each central level the local
conjugator is forced into that level by the vanishing of fixed points.
Its effect on inertia then vanishes in the next central graded module.
Only this additive difference is passed through the arithmetic quotient
$\Gamma_{\{3\}}$.  This is the step that resolves the conjugator issue
without imposing finite support on the cusp parameter.
\end{remark}

\begin{remark}[Why the proof works directly upstairs]
\leavevmode\clubpenalty=10000\relax\label{rem-p3-derived-cover-obstruction}\ignorespaces
An open embedding of full pro-$3$ groups need not remain
injective after taking derived quotients.  Moreover, if
\(H\) is an open normal subgroup of a free pro-\(3\) group \(F\),
the quotient $F/H'$ need not have torsion-free ordinary
central factors, even though it retains $F^{\mathrm{ab}}$.
For example, let $F$ be free on $x,y$ and let $H$ be the
kernel of $F\to\mathbb Z/3\mathbb Z$ taking $x$ to $1$
and $y$ to $0$.  In $F/H'$, the relation $[x^3,y]=1$
makes $3[x,y]=0$ in the second lower-central factor.
The image of $[x,y]$ there is nonzero: map $F$ onto the
Heisenberg group of upper unitriangular matrices over
\(\mathbb F_3\) by \(x\mapsto 1+E_{12}\), \(y\mapsto 1+E_{23}\).
The image of \(H\) consists of the matrices with zero
\((1,2)\)-entry and is abelian. The commutator is a
nontrivial central element, and the target has class two.
The second lower-central factor is cyclic on the image of
\([x,y]\), hence is \(\mathbb Z/3\mathbb Z\).
The same commutator lies in \(H\) and survives in \(H/H'\),
but dies in \(F/F'\).

Consequently a full-group cover argument for $U_{3^r}\to U_3$
does not by itself prove the finite-derived assertion upstairs.
Theorem~\ref{thm-p3-power-all-derived} avoids this shortcut: it first
kills the compact class by arithmetic localization, then performs
the boundary and central arguments directly in the upstairs quotient.
\end{remark}

\section{Arbitrary sections and their local obstruction}
\label{sec-p3-arbitrary}

The distinction between arbitrary sections and Selmer sections already
appears when ramification is allowed only at $3$. The construction below
uses Shafarevich's arithmetic freeness theorem and the free-source method
of Hoshi. We give the equivariant construction over $\Q$ explicitly.
For both families see \cite[Section~7, pp.~20--24]{IIIBPureFermat}.
The exchanged basis makes the descent under complex conjugation
explicit.

Put $P=P_{\{3\}}$ and $\Gamma=\Gamma_{\{3\}}$ in the notation of
Section~\ref{sec-p3-local-arithmetic-source}. Complex conjugation supplies an involution $c$, so
\[
\Gamma=P\rtimes\langle c\rangle.
\]
The field $K=\Q(\zeta_3)$ contains $\mu_3$, has class number one, and
has just one prime above $3$. Thus
\citet[\S4, example 1 after Theorem 5, p.~82]{fer-Shafarevich1963}
gives relation rank zero and generator rank
$[K:\Q]-\operatorname{rank}\mathcal O_K^\times=2$.
Consequently $P$ is free pro-$3$ of rank two; see also
\citet[Lemma 3.2]{fer-Hoshi2010}.

\paragraph{Complex conjugation on the generators.}
Lemma~\ref{lem-p3-exchanged} is the exchanged-basis assertion of
\citet[definition of an \(M_3\)-group, pp.~9--10;
Theorem~12 and proof, p.~12]{fer-Medvedovsky2016}.
The arithmetic freeness input is due to Shafarevich, and the pinning
convention described there is attributed to Serre.

\begin{lemma}[An exchanged free basis]\leavevmode\clubpenalty=10000\relax\label{lem-p3-exchanged}\ignorespaces
There is a free pro-$3$ basis $g,h$ of $P$ with $h=cgc$.
Thus $c$ exchanges the two generators exactly. \end{lemma} \sourcecredit{The inputs are \citet[definition of an \(M_3\)-group, pp.~9--10;
Theorem~12 and proof, p.~12]{fer-Medvedovsky2016}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-022}\ignorespaces
The extensions $K(\zeta_9)$ and $K(\sqrt[3]{3})$ are independent
cyclic cubic extensions unramified outside $3$. Their Kummer classes
are $\zeta_3$ and $3$: the first has zero valuation, whereas the
second has $\lambda$-valuation two, nonzero modulo three. They
therefore give the two independent quotients of $P/\Phi(P)$.
Complex conjugation acts trivially on the cyclotomic quotient,
since $\Gal(\Q(\zeta_9)/\Q)$ is abelian, and by inversion on the
other quotient, whose extension over $\Q$ has group $S_3$.

Choose $g\in P$ whose Frattini vector has both eigencoordinates
nonzero, say $(a,b)$. The vector of $h=cgc$ is $(a,-b)$.
Their determinant is $-2ab\ne0$ in $\F_3$, so Burnside's basis
theorem says $g,h$ generate $P$. A generating pair of a rank-two
free pro-$3$ group is a free basis: the resulting surjective
endomorphism is invertible by the Hopfian property of finitely
generated profinite groups. Since $c^2=1$, it also sends $h$ to $g$.
\end{proof}

\begin{lemma}[Direct full-group cocycles]\leavevmode\clubpenalty=10000\relax\label{lem-p3-directcocycles}\ignorespaces
For every pro-$3$ group $M$ with a continuous $\Gamma$-action and
every $a\in M$, there is a continuous $M$-cocycle $z_a$ with
\[
z_a(c)=1,\qquad z_a(g)=a,\qquad z_a(h)=c(a).
\]
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-023}\ignorespaces
The universal property of the free pro-$3$ basis gives a continuous
homomorphism
\[
P\longrightarrow M\rtimes P,\qquad
g\longmapsto(a,g),\quad h\longmapsto(c(a),h).
\]
The target is pro-$3$ and its projection to $P$ is the identity
on the free generators, hence everywhere. Conjugation by $(1,c)$
exchanges the two specified images. The homomorphism is therefore
$c$-equivariant and extends to a section
$\Gamma\to M\rtimes\Gamma$ sending $c$ to $(1,c)$. Its relative
cocycle is the asserted $z_a$. This constructs an actual full-group
cocycle, with no passage from graded lifts to an inverse limit.
\end{proof}

Let $E$ be the proper cubic and put $T=T_3E$, with the action induced
by a standard cusp tangent.
\begin{lemma}[The compact cohomology]\leavevmode\clubpenalty=10000\relax\label{lem-p3-compactrank}\ignorespaces
There is an isomorphism of compact $\Z_3$-modules
\[
H^1(\Gamma,T)=T/(g-1)T^{c=1}.
\]
This group is finitely generated and has rank one. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~20.7]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-024}\ignorespaces
Since multiplication by two is invertible on $T$, every cocycle is
cohomologous to one whose value at $c$ is zero. Such a normalized
cocycle is determined by its arbitrary value $x$ at $g$, with value
$c(x)$ at $h$. Conversely every $x\in T$ occurs by
Lemma~\ref{lem-p3-directcocycles}. A coboundary preserves the
normalization exactly when it comes from $y\in T^{c=1}$, and its
value at $g$ is $(g-1)y$, proving the formula.

The determinant of complex conjugation on $T$ is $-1$, so its
$+1$ eigenspace has rank one. The map
$(g-1):T^{c=1}\to T$ is injective: a vector in its kernel is fixed
by $c$ and $g$, hence by $h=cgc$ and all of $\Gamma$. Such a vector
is a compatible system of rational $3$-power torsion points.
At two the reduction has exactly the three points with
one zero coordinate. The kernel of multiplication by \(3^m\)
on the good model is finite \'etale
\citep[Proposition~20.7, p.~44]{ThetaMilne}.
Over the strict henselization its sections are determined by
their reductions, so rational \(3\)-power torsion specializes
injectively. The rational
three-primary torsion therefore has exponent at most three,
so any compatible Tate-module sequence is zero.
Thus the displayed quotient
has rank $2-1=1$. No assertion about its finite torsion is needed.
\end{proof}

\begin{proof}[Proof of the first assertion of Theorem~\ref{thm-p3-arbitrary-main}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-025}\ignorespaces
\begin{sloppypar}
Let $N_n=\pi_1((U_n)_{\bar\Q})^{(3)}$ for $n=3^r$.
Lemma~\ref{lem-p3-action} identifies $N_n$ with a $G_\Q$-stable open
subgroup of $N_3$. The stability uses the compatible coordinate
tangents: the local parameter downstairs is the
$3^{r-1}$-st power of the parameter upstairs with leading
coefficient one, so the tangential arithmetic splittings commute
with the covering map. Therefore the action on this actual open
subgroup factors through the same $\Gamma$ as the cubic action.
\end{sloppypar}

The image $T'$ of $N_n$ under the compact projection
$N_3\twoheadrightarrow T$ has finite index in $T$. Indeed the
image of an open subgroup under a surjective continuous
homomorphism of profinite groups has finite index. In particular
$T'\otimes\Q_3=T\otimes\Q_3$. By Lemma~\ref{lem-p3-compactrank}
choose $x\in T'$ whose class $\alpha$ in $H^1(\Gamma,T)$ has
infinite order, and choose $a\in N_n$ above $x$.

For each $t\in\Z_3$, use Lemma~\ref{lem-p3-directcocycles} with
$a^{1+3t}$ in place of $a$, and inflate its cocycle along
$G_\Q\twoheadrightarrow\Gamma$. The exponent is well defined
in the procyclic closure of $a$. Its compact class is
\[
\alpha_t=(1+3t)\alpha.
\]
These classes have infinite order and are pairwise distinct.
Inflation $H^1(\Gamma,T)\to H^1(\Q,T)$ is injective: the same
vector exhibiting an inflated class as a coboundary would exhibit
the original class as a coboundary. Therefore the resulting
sections are pairwise geometrically nonconjugate. Their whole
cocycles are unramified outside $3$, since they factor through
$\Gamma$. There are continuum many parameters $t$.

A rational cusp of $X_n$ maps to a rational cusp of $E$. Its
compact class is thus one of the three torsion Kummer classes
in $E(\Q)$, independently of its inertia parameter. Each
$\alpha_t$ is nontorsion, so none of the constructed sections
is globally cuspidal. The compact projection factors through
$N_n^{\ab}$, so this distinction, and pairwise nonconjugacy,
persist in every Galois-stable geometric quotient preserving that
abelianization.

Finally, local point-or-cusp geometry at $3$ would make
$\alpha_t$ a local Kummer class there. Corollary~\ref{cor-p3-cubic-control}
would then make it a global Kummer class in the finite group
$E(\Q)\simeq\Z/3\Z$, contradicting its infinite order.
Every constructed section therefore fails the Selmer condition
at $3$.
\end{proof}

The choices of an arithmetic basis and of $a$ are noncanonical, but
once made they give the displayed family of full cocycles by a fixed
formula on generators. This construction supplies abstract
noncuspidal sections and proves their local obstruction. It makes
no claim of a noncuspidal Selmer section.

\subsection{A family with zero compact abelianization}

The preceding construction detects noncuspidality through a nontorsion
compact class. A different family shows that the obstruction can be
entirely in the boundary part of geometric homology.

\paragraph{Lifting the prescribed abelian cocycle.}
A general splitting theorem implying
Lemma~\ref{lem-p3-cdlift} is
\citet[Theorem~13.28, p.~337]{fer-Kuhlmann2011Chapter13}:
a profinite extension with pro-\(p\) kernel splits when the
\(p\)-Sylow subgroups of its quotient are free pro-\(p\).
Here each such Sylow subgroup is closed, hence has
\(\operatorname{cd}_p\leq 1\) by restriction, and is therefore
free pro-\(p\). These are the two results of Ribes and Zalesskii
recalled in \citet[\S8.1 and Theorem~8.5, p.~1532]{fer-Morales2024}.
Pulling back \(N\rtimes\Gamma\to N^{\mathrm{ab}}\rtimes\Gamma\)
along the graph of the given cocycle gives the extension to which
the theorem applies. A splitting is exactly a lifted cocycle.
The proof below works directly with successive finite kernels.

\begin{lemma}[Lifting over a source of $p$-cohomological dimension one]
\leavevmode\clubpenalty=10000\relax\label{lem-p3-cdlift}\ignorespaces
Let $\Gamma_0$ be profinite with $\operatorname{cd}_p\Gamma_0\leq1$,
and let $N_0$ be a finitely generated pro-$p$ group with a continuous
$\Gamma_0$-action. Every continuous cocycle
$\Gamma_0\to N_0^{\ab}$ lifts to a continuous $N_0$-valued cocycle. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~13.28, p.~337]{fer-Kuhlmann2011Chapter13}; \citet[\S8.1 and Theorem~8.5, p.~1532]{fer-Morales2024}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-026}\ignorespaces
Pull $N_0\rtimes\Gamma_0\to N_0^{\ab}\rtimes\Gamma_0$ back along
the section specified by the cocycle. The resulting extension
$E\to\Gamma_0$ has the closed kernel
$D=\ker(N_0\to N_0^{\ab})=\overline{[N_0,N_0]}$.
Choose a nested cofinal sequence $V_i$ of characteristic open subgroups
of $N_0$. Then $E_i=E/(D\cap V_i)$ has finite $p$-group kernel and
$E=\varprojlim_iE_i$.

Every extension of $\Gamma_0$ by a finite $p$-group $L$ splits.
To see this, induct on $|L|$. The nontrivial characteristic elementary
abelian subgroup $Z=\Omega_1(Z(L))=\{z\in Z(L):z^p=1\}$
is normal in the extension.
First split the quotient extension with kernel $L/Z$ by induction,
then pull back along its section. The remaining extension has kernel
$Z$, and its obstruction lies in $H^2(\Gamma_0,Z)=0$.
The action on $Z$ is the one induced by this extension. Continuous
cohomology applies: an extension with finite kernel has local
continuous sections, by choosing an open subgroup meeting its kernel
trivially, and hence a continuous set-theoretic section on finitely
many clopen translates.

If a section into $E_i$ has been chosen, pull $E_{i+1}\to E_i$ back
along it. The same finite-$p$-kernel argument supplies a compatible
section into $E_{i+1}$. Taking this sequence's inverse limit gives a
continuous section $\Gamma_0\to E$. Its $N_0$-component lifts the
specified abelian cocycle exactly.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-p3-boundaryfamily}\ignorespaces
For every $n=3^r$, $r\geq1$, there are continuum many pairwise
geometrically nonconjugate full pro-$3$ sections of $U_n/\Q$ whose
whole cocycles are unramified outside $3$ and whose classes in
$H^1(\Q,T_3\Jac(X_n))$ are zero. Each fails point-or-cusp geometry
at $3$. All these assertions persist after passing to any
Galois-stable geometric quotient retaining $N_n^{\ab}$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-027}\ignorespaces
Use $x=X/Z$, $y=Y/Z$ and the standard tangent $t=x$ at
$Q_0=[0:-1:1]$. In its Puiseux fiber functor,
\[
x=t,\qquad y=-(1+t^n)^{1/n}.
\]
The leading constants of $x,y$ are $1,-1$; both have compatible
rational $3$-power roots. The reference section therefore has zero
Kummer classes under these two invertible functions.

Set $M=N_n^{\ab}$. The rational cusps $Q_0$ and
$Q_1=[-1:0:1]$ supply Galois-equivariant maps
$j_0,j_1:\Z_3(1)\to M$ from their inertia groups.
The map induced by the functions $x,y$ satisfies
\[
(q_x,q_y)j_0(z)=(z,0),\qquad
(q_x,q_y)j_1(z)=(0,z),
\]
since these are their orders of zero at the two cusps.
All boundary classes have zero image in $T_3\Jac(X_n)$.

Let $\Gamma=\Gamma_{\{3\}}$ be the arithmetic source above.
The free subgroup $P$ has index two, so
$\operatorname{cd}_3\Gamma=1$: the Hochschild--Serre spectral sequence
and invertibility of two on every $3$-primary module reduce the
assertion to $\operatorname{cd}_3P=1$.
The Kummer cocycle $\kappa_3(3)$ factors through $\Gamma$.
Indeed the fields obtained by adjoining compatible $3$-power roots
of $3$ and roots of unity are unramified outside $3$, and over
$K=\Q(\zeta_3)$ their Galois closures are pro-$3$.
For every $b\in3+9\Z_3$ the abelian cocycle
\[
a_b=(j_0+bj_1)\kappa_3(3)
\]
therefore lives on $\Gamma$. Lemma~\ref{lem-p3-cdlift} lifts it to an
actual $N_n$-cocycle on $\Gamma$. Inflate to $G_\Q$.
The entire cocycle is unramified outside $3$ because this is true
of $G_\Q\to\Gamma$, and its compact abelianization is zero.

Localize at $3$ and apply the valuation to the two coordinate Kummer
classes. The resulting vector is $(1,b)$, so different parameters
give different geometric conjugacy classes.
If a point $(x,y)\in U_n(\Q_3)$ gave this vector, then
$v_3(x)=1$. The equation $y^n=-1-x^n$ would imply $v_3(y)=0$,
contradicting $b\in3+9\Z_3$.
The only rational cusps over $\Q_3$ are $Q_0,Q_1$ and
$Q_\infty=[1:-1:0]$, since $\Q_3$ has no nontrivial
$3$-power roots of unity. Their local coordinate orders give,
respectively, the three lines of possible cusp valuation vectors
\[
(z,0),\qquad(0,z),\qquad(-z,-z)\qquad(z\in\Z_3).
\]
The vector $(1,b)$ is on none of them: $b$ is nonzero and is not one.
Thus the sections are neither point geometric nor cusp geometric
at $3$. This also proves global noncuspidality. The coordinate maps
and all these valuation distinctions factor through $M$, so they
remain valid in every stated quotient.
\end{proof}

\subsection{A second construction of the compact family}

Boundary correction also gives a direct local obstruction for the
family with nonzero compact class. This proof uses neither the
cubic Selmer calculation nor a computation of the rational rank.

\begin{proposition}[Boundary adjustment of an infinite compact class]
\leavevmode\clubpenalty=10000\relax\label{prop-p3-boundary-adjustment}\ignorespaces
The first family in Theorem~\ref{thm-p3-arbitrary-main} can be
chosen so that every member has the coordinate valuation pair
$(1,3)$ at three.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-028}\ignorespaces
Keep $\Gamma$, $M=N_n^{\ab}$, $j_0,j_1$ and the coordinate maps
$q_x,q_y$ of Proposition~\ref{prop-p3-boundaryfamily}.
The construction in Lemmas~\ref{lem-p3-directcocycles}
and~\ref{lem-p3-compactrank} gives a class
$a\in H^1(\Gamma,M)$ whose image
$\alpha\in H^1(\Gamma,T_3E)$ has infinite order: choose
a vector representing an infinite-order class in the finite-index
image of $N_n\to T_3E$, lift it to $N_n$, and use the direct
cocycle construction before abelianizing.

The integral Kummer group of $\Gamma$ is
\[
 H^1(\Gamma,\Z_3(1))=\Z_3\kappa_3(3).
\]
Indeed inflation to $G_\Q$ is injective, and a class inflated
from $\Gamma$ is unramified outside three. At every finite
level Kummer theory removes all valuations away from three
by a rational $3^m$-th power; the remaining representative
is a power of three, since $-1$ is also a $3^m$-th power.
Compatible exponents give the asserted integral equality.
Conversely, the fields adjoining the roots of three and roots
of unity are pro-three over $K$ and unramified outside three,
so this Kummer cocycle factors through $\Gamma$.
Thus write
\[
 (q_x)_*a=A\kappa_3(3),\qquad
 (q_y)_*a=B\kappa_3(3)\qquad(A,B\in\Z_3).
\]
Put $u_i=(j_i)_*\kappa_3(3)$, for $i=0,1$.
For $\lambda\in1+3\Z_3$ form
\[
 a_\lambda=\lambda a+(1-\lambda A)u_0
                    +(3-\lambda B)u_1.
\]
Its compact class is $\lambda\alpha$, while its two coordinate
classes are exactly $(\kappa_3(3),3\kappa_3(3))$.
Lemma~\ref{lem-p3-cdlift}, applied to a representative of
$a_\lambda$, gives a full $N_n$-cocycle on $\Gamma$.
After inflation it is a full arithmetic section with its
entire cocycle unramified outside three.

Distinct parameters give distinct compact classes because
$\alpha$ has infinite order in the finitely generated
$\Z_3$-module of Lemma~\ref{lem-p3-compactrank}. Inflation is
injective, so the sections are pairwise geometrically nonconjugate.
Their local coordinate valuation pair is $(1,3)$.
The point calculation and the three complete cusp-packet lines
in Proposition~\ref{prop-p3-boundaryfamily} exclude local geometry:
a point with first valuation one has second valuation zero,
and $(1,3)$ belongs to neither coordinate axis nor the diagonal.
This also excludes global cuspidality. There are continuum many
parameters, and all the distinguishing classes factor through $M$,
so the assertions persist in every quotient in the theorem.
\end{proof}

In Theorem~\ref{thm-p3-arbitrary-main} the first family can
be detected on the proper elliptic quotient alone. By
Proposition~\ref{prop-p3-boundary-adjustment} it can also be chosen
to fail the two-coordinate test. For the second family the
compact class vanishes, and the two boundary coordinates still
exclude local geometry. Neither family gives a Selmer counterexample.

\section*{The compact Jacobian at eleven}
\addcontentsline{toc}{section}{The compact Jacobian at eleven}

\section{The compact Selmer theorem}
Faddeev and Gross and Rohrlich decomposed Fermat Jacobians into cyclic-quotient factors. For the
degree-eleven curve, Gross and Rohrlich already determined the
rational Mordell--Weil rank to be six
\citep[Introduction, p.~201; \S4, p.~219]{fer-GrossRohrlich1978}.
The question here is whether a compact Selmer class is determined
by its localization at a single prime. The answer is integral and
holds at every coefficient prime.

Write
\[
 X_{11}:X^{11}+Y^{11}+Z^{11}=0,\qquad J_{11}=\Jac(X_{11}).
\]
For an abelian variety $D/\Q$ and a rational prime $\ell$, put
$T_\ell D=\varprojlim_m D[\ell^m](\overline\Q)$, with transition
map multiplication by $\ell$. For an abelian group $M$, write
$M^{\wedge_\ell}=\varprojlim_m M/\ell^mM$.
All Galois cohomology is continuous.

\paragraph{Compact Selmer convention.}
Definition~\ref{def-ce-selmer} is the primary component of the
compact Selmer definition in
\citet[\S3, pp.~352--353]{sel-Stoll2007}.
The finite-level all-place Kummer convention is
\citet[I.6, pp.~73--77]{fer-MilneADT2006};
real places use the component convention retained in
\citet[\S\S1--3]{fer-StollErrata2017}.

\begin{definition}[Integral compact Selmer group]\leavevmode\clubpenalty=10000\relax\label{def-ce-selmer}\ignorespaces
The group $\Sel(\Q,T_\ell D)$ consists of the classes in
$H^1(\Q,T_\ell D)$ whose localization at every place $v$ belongs
to the Kummer image of $D(\Q_v)^{\wedge_\ell}$.
The Tate--Shafarevich group is
\[
 \Sha(D/\Q)=\ker\!\left(H^1(\Q,D)\longrightarrow
                         \prod_v H^1(\Q_v,D)\right).
\]
The adjective compact refers to Tate-module coefficients and
completed point groups. It does not impose finite support on
cohomology classes.
\end{definition}
\sourcecredit{The preceding source comparison uses \citet[\S3, pp.~352--353]{sel-Stoll2007}; \citet[I.6, pp.~73--77]{fer-MilneADT2006}; \citet[\S\S1--3]{fer-StollErrata2017}. The local statement retains the hypotheses and scope explained there.}

\begin{theorem}[Compact localization at exponent eleven]\leavevmode\clubpenalty=10000\relax\label{thm-ce-main}\label{thm-ce-eleven-compact-selmer}\ignorespaces
The whole group $\Sha(J_{11}/\Q)$ is finite and
$\rank J_{11}(\Q)=6$. For every rational prime $\ell$, the map
\[
 \Sel(\Q,T_\ell J_{11})\longrightarrow
                    H^1(\Q_\ell,T_\ell J_{11})
\]
is injective. This includes $\ell=11$.
Moreover,
\[
                  \Sel(\Q,T_3J_{11})\simeq\Z_3^6.
\] \end{theorem} \sourcecredit{The inputs are \citet[\S4, p.~219]{fer-GrossRohrlich1978}; \citet[Theorem~A, p.~28; \S7.2, p.~143]{fer-Zhang2001}; \citet[\S\S2.1--2.2; Proposition~3.12(2); Theorem~3.13]{fer-ShuExpanded2021}; \citet[Corollary~2.9, author p.~7]{fer-LeiSujatha2020}; \citet[Tag~0BYD]{fer-Stacks}.} Thus the six independent completed rational directions in the
Jacobian cannot acquire a relation after localization at three.
At eleven the same conclusion holds even though the natural
quotient isogeny has degree divisible by eleven. The theorem
proves the finiteness assertion in the Birch--Swinnerton-Dyer
conjecture for this Jacobian; it does not compute the order of
its Tate--Shafarevich group or the leading-term formula.
It concerns the abelian compact condition used in the section
conjecture and finite descent. It is not a classification of
nonabelian affine sections.

\subsection{What is known and what is proved here}
Let
\[
 A=\Jac(y^{11}=x(1-x)),\qquad
 B=\Jac(y^{11}=x(1-x)^2).
\]
Smooth projective models are understood. Both varieties have
dimension five. Gross and Rohrlich's table gives rank zero and
rational torsion $\Z/11\Z$ for $A$, and rank one with the same
rational torsion for $B$ \citep[\S4, p.~219]{fer-GrossRohrlich1978}.
Those ranks and torsion groups are classical. Their cyclic
quotient method gives the geometric organization of this paper.
We prove the integral push--pull identities for the quotient
decomposition, certify the central value and derivative, verify
the precise Hilbert-modular hypotheses, and deduce whole
Tate--Shafarevich finiteness and integral compact localization.
No priority claim is made for the classical arithmetic or for
the rank-one logarithm argument.

The deep arithmetic theorem is Zhang's analytic-rank-at-most-one
theorem over a totally real field
\citep[Theorem~A, p.~28; \S7.2, p.~143]{fer-Zhang2001}.
Shu's Jacobi-sum description, conductor computation and
root-number formula identify the functions to which it applies
\citep[\S\S2.1--2.2; Proposition~3.12(2); Theorem~3.13]{fer-ShuExpanded2021}.
The distinction between one coefficient $L$-function over the real
field and the full $L$-function of the base-changed abelian variety
is essential. We verify the coefficient field and the Euler
realization before applying Zhang's theorem.

The proof also gives the exact rational points on
$v^2+v=u^{11}$ and the corresponding whole finiteness assertion
for the septic factor $\Jac(v^2+v=u^7)$.
These use the same arithmetic interface. The three certified
analytic bounds are
\[
\begin{aligned}
 1.78&<L(A,1)<1.80,\\
 3.114&<L'(B,1)<3.137,\\
 0.9763&<L(\Jac(v^2+v=u^7),1)<0.9765.
\end{aligned}
\]
Every normalization, coefficient rule and truncation bound used
for these inequalities is given in the proofs.

For the elementary localization mechanism, the rank-at-most-one
case already appears for elliptic curves with good supersingular
reduction above an odd prime in the proof of
\citet[Corollary~2.9, author p.~7]{fer-LeiSujatha2020}.
We give the form needed for products up to rational isogeny,
including the finite torsion and the real condition at two.
The recent work of \citet[Theorem~1.1]{fer-OpenAI2026Padic}
addresses the proper full-profinite section problem over local
fields. The present result detects global integral
abelian Selmer classes and uses global complex-multiplication
arithmetic. No lift of an abelian class to a full section
is assumed. The geometric genus formula used here is
the standard plane-curve formula, as in
\citet[Tag~0BYD]{fer-Stacks}; no new general algebraic-geometric
statement is claimed.

\section{The cyclic factors and the Hilbert-modular theorem}
This section identifies the coefficient forms and checks the
hypotheses of the arithmetic theorem used in the numerical
applications. Set
\[
 C_{p,a}:y^p=x(1-x)^a,\quad D_{p,a}=\Jac(C_{p,a}),\quad
 K_p=\Q(\zeta_p),\quad F_p=K_p^+,
\]
for $(p,a)=(7,1),(11,1),(11,2)$, and put $g=(p-1)/2$.
The three branch points are $0,1,\infty$, each totally
ramified. Riemann--Hurwitz gives genus $g$.

\begin{lemma}[The complex multiplication and coefficient field]
\leavevmode\clubpenalty=10000\relax\label{lem-ce-coefficients}\ignorespaces
For each of these three pairs, $D_{p,a}$ is absolutely simple,
its geometric endomorphism ring is $\Z[\zeta_p]$, and its
endomorphism ring over $F_p$ is the full ring of integers of
$F_p$. Its two-dimensional coefficient representation over
$F_p$ belongs to a cuspidal parallel-weight-two Hilbert newform
$f_{p,a}$ with trivial central character and coefficient field
exactly $F_p$. In the weight-one motivic normalization,
\[
 L(f_{p,a}/F_p,s)=L(D_{p,a}/\Q,s),\qquad
 L(D_{p,a}/F_p,s)=\prod_{\sigma:F_p\hookrightarrow\R}
                                      L(f_{p,a}^{\sigma}/F_p,s).
\]
The second identity holds Euler factor by Euler factor away
from the conductor. Every factor on its right has the same
complex Dirichlet series. \end{lemma} \sourcecredit{The inputs are \citet[\S1, pp.~202--203]{fer-GrossRohrlich1978}; \citet[\S2.1]{fer-ShuExpanded2021}; \citet[Proposition~12.1, p.~19]{ThetaMilne}; \citet[\S\S2.1--2.2]{fer-ShuExpanded2021}; \citet[\S3.4, author p.~15]{fer-ShuExpanded2021}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-029}\ignorespaces
The deck operator $\tau:y\mapsto\zeta_p y$ acts on rational
first cohomology. Its fixed subspace is zero. Indeed, the sum of
the deck transformations acts there as multiplication by $p$,
but factors through the first cohomology of the projective line
by trace and pullback. The cohomology has dimension
$p-1$, so it is a one-dimensional $K_p$-vector space.
For $1\le j<p$, the differential
\[
 (1-x)^{\lfloor aj/p\rfloor}\frac{dx}{y^j}
\]
has eigenvalue $\zeta_p^{-j}$. Its orders above $0$ and $1$ are
$p-1-j$ and $p-1-[aj]_p$, and its order above infinity is
$j+[aj]_p-p-1$. Thus the holomorphic lines have indices $i=p-j$
in the set
\[
 \Phi_a=\{i\in(\Z/p\Z)^\times:[i]_p+[ai]_p<p\},
\]
where $[\ ]_p$ is the least positive residue; see
\citet[\S1, pp.~202--203]{fer-GrossRohrlich1978} and
\citet[\S2.1, p.~5]{fer-ShuExpanded2021}. In Shu's convention the
infinity type on principal ideals uses the inverse indices
$\Phi_a^{-1}$. In the three cases $\Phi_a$ is
\[
 \{1,2,3\},\qquad \{1,2,3,4,5\},\qquad
 \{1,2,3,6,7\}.
\]
Each subset has trivial stabilizer under multiplication by
$(\Z/p\Z)^\times$, as is checked by multiplying by each of
the six or ten possible residues.

Here is the precise consequence for endomorphisms. Over $K_p$
the rational cohomology splits into its one-dimensional
embedding lines. A nonzero matrix entry of a rational Hodge
endomorphism from line $i$ to line $j$ has nonzero Galois
conjugates from line $hi$ to line $hj$ for every $h$.
Preservation of the two Hodge types requires
$hi\in\Phi_a$ if and only if $hj\in\Phi_a$ for all $h$.
Thus $j/i$ stabilizes $\Phi_a$, and $j=i$. The rational
diagonal algebra is $K_p$. Algebraic endomorphisms act as
Hodge endomorphisms, while the deck action already supplies
$K_p$; hence the geometric endomorphism algebra is exactly
$K_p$. Its integral order contains the maximal order
$\Z[\zeta_p]$ and is therefore equal to it.
A nonsimple abelian variety would have a nontrivial rational
endomorphism idempotent by Poincar\'e complete reducibility
\citep[Proposition~12.1, p.~19]{ThetaMilne}; a field has none.
This proves absolute simplicity. Galois conjugation sends
$\tau$ to $\tau^{\chi_p}$, where $\chi_p$ is the mod-$p$
cyclotomic character. Over $F_p$ its image consists of $1$
and $-1$, so the defined endomorphisms are exactly
$\Z[\zeta_p]\cap F_p=\mathcal O_{F_p}$.

Shu's construction identifies the coefficient representation
with the induction from $K_p$ to $F_p$ of the algebraic
Jacobi-sum character
\[
 j_a(\mathfrak p)=-\sum_{x\ne0,1}
                 \chi_{\mathfrak p}(x)\chi_{\mathfrak p}(1-x)^a.
\]
The infinity exponents in each conjugate pair differ by one.
Consequently the character is not a norm character, and its
automorphic induction is cuspidal of parallel weight two
\citep[\S\S2.1--2.2]{fer-ShuExpanded2021}.
The associated unitary character restricts on the real idele
group to the quadratic character $\eta_{K_p/F_p}$.
Automorphic induction multiplies that restriction by
$\eta_{K_p/F_p}$, so its finite central character is trivial
\citep[\S3.4, author p.~15]{fer-ShuExpanded2021}.
For the first identity use the finite Euler product in
\citet[\S2.2, p.~6]{fer-ShuExpanded2021}, with unitary argument
$s-1/2$. The prime above $p$ contributes the factor one. Indeed
the character and all its conjugates have conductor
$(1-\zeta_p)^2$ by Proposition~3.12(2) there and the three
nonzero residues $d$ computed below. Over $K_p$ the CM lines
therefore have no inertia invariants at this prime, so neither
does the representation over $\Q$ or over $F_p$.

Here is the local comparison for the second identity. For
$\ell\ne p$ let $d$ and $h$ be its residue degrees in $K_p$
and $F_p$, and put $e=d/h$. Write $v$ for a prime of $F_p$
over $\ell$. The inverse Euler polynomial over $\Q$ is
\[
 \prod_{\mathfrak p\mid\ell}
              (1-j_a(\mathfrak p)T^d).
\]
At $v$ each Frobenius eigenvalue is raised to the $h$-th power.
The $d$ roots of $X^d-j_a(\mathfrak p)$ thus give the $e$
roots of $X^e-j_a(\mathfrak p)$, each $h$ times. The coefficient
form at $v$ has inverse Euler polynomial
\[
 \prod_{\mathfrak p\mid v}(1-j_a(\mathfrak p)T^e).
\]
Conjugating its coefficients by $\sigma\in\Gal(F_p/\Q)$ moves
$v$ to $\sigma v$, since
$j_a(\gamma\mathfrak p)=\gamma j_a(\mathfrak p)$ for either
lift $\gamma$ of $\sigma$. Each prime over $\ell$ in $F_p$ occurs
$h$ times as $\sigma v$. Multiplication over $\sigma$ gives
exactly the polynomial just found by base change. This counts
both the split and the inert case in $K_p/F_p$.

The coefficient field is contained in $F_p$:
at split primes the trace is $j_a+\overline{j_a}$, and at
inert primes it is zero.

For clarity, the following small exact counts show that the
field is not smaller. At the indicated rational split prime
$q$ choose the primitive element $b$ and set
\[
 c_i=\#\{x\in\F_q\setminus\{0,1\}:
           \log_bx+a\log_b(1-x)\equiv i\pmod p\}.
\]
The complete vectors are
\[
\begin{array}{c|c|c|l}
 (p,a)&q&b&(c_0,\ldots,c_{p-1})\\ \hline
 (7,1)&29&2&(4,4,0,4,6,3,6)\\
 (11,1)&23&5&(0,2,4,2,2,4,0,3,2,2,0)\\
 (11,2)&23&5&(3,3,2,1,4,2,1,0,0,4,1).
\end{array}
\]
These counts are obtained by listing the $q-2$ nonzero
values other than one. The coefficients of the real pairs
$\zeta_p^i+\zeta_p^{-i}$ in $-j_a-\overline{j_a}$ are
respectively $(10,3,10)$, $(2,6,4,5,4)$ and $(4,6,1,4,3)$.
The only rational relation among $1$ and these $g$ pairs
is $1+\sum_{i=1}^g(\zeta_p^i+\zeta_p^{-i})=0$.
Thus each trace is nonrational. Since $[F_p:\Q]$ is the
prime $3$ or $5$, it generates $F_p$.
Finally, Jacobi sums satisfy
$j_a(\gamma\mathfrak p)=\gamma j_a(\mathfrak p)$.
Conjugating the character therefore reindexes the prime
ideals of the abelian field $K_p$ without changing their
norms. This proves the assertion about the Dirichlet series.
\end{proof}

\begin{lemma}[Whole finiteness from the coefficient function]
\leavevmode\clubpenalty=10000\relax\label{lem-ce-sha-descent}\ignorespaces
For one of the three pairs of Lemma~\ref{lem-ce-coefficients},
suppose that $L(D_{p,a}/\Q,s)$ has order $r\in\{0,1\}$
at $s=1$. Then $\Sha(D_{p,a}/\Q)$ is finite. Over $F_p$
the Mordell--Weil rank is $gr$. In the rank-zero case
$D_{p,a}(\Q)$ is finite, and in the rank-one case it has
rational rank one. \end{lemma} \sourcecredit{The inputs are \citet[p.~28]{fer-Zhang2001}; \citet[Remark~20.11, p.~45]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-030}\ignorespaces
Lemma~\ref{lem-ce-coefficients} provides a Hilbert newform
of parallel weight two with trivial central character, with
coefficient field of degree $g$, and an abelian variety of
dimension $g$ whose Euler factors are the product of the
coefficient-conjugate factors away from its level. The base
$F_p$ is totally real of odd degree. These are precisely
the hypotheses preceding Zhang's Theorem~A, which applies
to any abelian variety with that dimension and Euler
realization \citep[p.~28]{fer-Zhang2001}. The analytic order
to which it is applied is that of the single coefficient
function $L(f_{p,a}/F_p,s)$, namely $r$; the full function
over $F_p$ has order $gr$. Zhang's theorem gives rank
$gr$ and finiteness of the whole group $\Sha(D_{p,a}/F_p)$.

Put $G=\Gal(F_p/\Q)$. The kernel of restriction on
$H^1(\Q,D_{p,a})$ lies in $H^1(G,D_{p,a}(F_p))$.
The Mordell--Weil group is finitely generated
\citep[Remark~20.11, p.~45]{ThetaMilne}; the cohomology
of this finite group is finitely generated and killed by
$|G|$, hence finite. Since a locally trivial torsor remains
locally trivial after base change, restriction maps the
rational Tate--Shafarevich group into the finite group over
$F_p$, with finite kernel. This proves whole finiteness
over $\Q$.

For $r=0$ the rational group is a subgroup of a finite
group. For $r=1$, put $V=D_{p,a}(F_p)\otimes\Q$.
It is one-dimensional over $F_p$. The action of $G$ is
semilinear by the deck-conjugation formula in
Lemma~\ref{lem-ce-coefficients}. Its invariant space has
rational dimension one. Explicitly, for an $F_p$-basis
$v$, the independence of distinct field automorphisms
ensures that $\sum_{\sigma\in G}\sigma(av)$ is nonzero
for some $a\in F_p$. This gives a fixed basis $w$; its
fixed scalar multiples are exactly $\Q w$. To see the
independence assertion, a nontrivial shortest relation
between distinct field automorphisms can be evaluated
at $ab$ and compared with its value at $a$ multiplied by
one automorphism of $b$, eliminating a term and giving
a shorter relation, a contradiction.
Taking invariants commutes with tensoring by $\Q$ for a
finite group, and $D_{p,a}(F_p)^G=D_{p,a}(\Q)$.
This proves rational rank one.
\end{proof}

\section{The rank-zero cyclic factors}
The central-value computations in this section give whole finiteness
for the two rank-zero factors.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ce-eleven}\ignorespaces
Put $C_{11}:v^2+v=u^{11}$ and $A_{11}=\Jac(C_{11})$.
The groups $A_{11}(\Q)$ and $\Sha(\Q,A_{11})$ are finite,
$A_{11}(\Q)\simeq\Z/11\Z$, and
\[
C_{11}(\Q)=\{\infty,(0,0),(0,-1)\}.
\]
The central value satisfies
\begin{equation}
1.78<L(A_{11}/\Q,1)<1.80.
\label{eq-ce-elevenvalue}
\end{equation}
\end{proposition} \sourcecredit{The inputs are \citet[\S1 and \S3]{fer-GrossRohrlich1978}; \citet[\S2.1--2.2, pp.~5--6]{fer-ShuExpanded2021}; \citet[Proposition 3.12(2), p.~16; Theorem 3.13, pp.~17--18]{fer-ShuExpanded2021}; \citet[Lemma 1.1]{fer-GrossRohrlich1978}; \citet[\S2]{fer-Johansson2018}; \citet[Theorem~1.1, p.~202]{fer-GrossRohrlich1978}; \citet[Proposition~2.3, p.~7]{MilneJacobian}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-031}\ignorespaces
The substitution $(x,y)=(-v,-u)$ identifies $C_{11}$ with
$C_{11,1}$, so $A_{11}\simeq A$. We first fix the analytic
normalization and certify nonvanishing.
\subsubsection{The analytic inputs}

Write $K=\Q(\zeta_{11})$, $F=K^+$, and
$\lambda=1-\zeta_{11}$. The Jacobi-sum description identifies
$L(A_{11}/\Q,s)$ with one Hecke $L$-function on $K$.
For a prime ideal $\mathfrak p\nmid11$, its value is
\[
j(\mathfrak p)=-\sum_{x\ne0,1}\chi_{\mathfrak p}(x)
                                      \chi_{\mathfrak p}(1-x),
\qquad |\sigma j(\mathfrak p)|=\sqrt{N\mathfrak p}
\]
for every complex embedding $\sigma$.
See \citet[\S1 and \S3]{fer-GrossRohrlich1978} and
\citet[\S2.1--2.2, pp.~5--6]{fer-ShuExpanded2021}.
The proposition numbering is that of the expanded arXiv version.

The character has conductor $\lambda^2$ and the functional-equation
sign is $+1$. These inputs can be checked explicitly in
\citet[Proposition 3.12(2), p.~16; Theorem 3.13, pp.~17--18]{fer-ShuExpanded2021}.
For $(r,s,t,\delta)=(1,1,9,1)$ put $q=(-2)^9$. Then
\[
v_{11}(q^{10}-1)=1,\qquad
 d=(q^{10}-1)/11\equiv
 9(2^{10}-1)/11\equiv1\pmod{11}.
\]
The conductor alternative is therefore $\lambda^2$, and the root-number
formula gives
\[
W=\left(\frac{-1}{11}\right)
  \left[-\left(\frac{1\cdot1\cdot9\cdot d}{11}\right)\right]
  =(-1)(-1)=1.
\]
Since $|\operatorname{disc}K|=11^9$ and $N\lambda^2=11^2$, the rational
conductor is $11^{11}$. Thus, on putting
\[
B=\frac{\sqrt{11^{11}}}{(2\pi)^5},
\]
the completed function is
\begin{equation}
\Lambda_{11}(s)=B^s\Gamma(s)^5L(A_{11}/\Q,s),\qquad
\Lambda_{11}(s)=\Lambda_{11}(2-s).
\label{eq-ce-elevenfe}
\end{equation}
Entire continuation and the functional equation are the cited Hecke
inputs. In particular the numerical calculation below is not being
used to guess a conductor or a sign.

\subsubsection{A finite central-value certificate}

Let $G_5$ be the density on $(0,\infty)$ of the product of five
independent exponential random variables of mean one, and put
$Q_5(x)=\int_x^\infty G_5(u)\,du$. The Mellin transform of
$G_5$ is $\Gamma(s)^5$, so that of $Q_5$ is
$\Gamma(1+s)^5/s$ for $\Re s>0$. Write $L(A_{11}/\Q,s)=\sum a_nn^{-s}$.
Mellin inversion and \eqref{eq-ce-elevenfe}, split at $t=1$, give
\begin{equation}
L(A_{11}/\Q,1)=2\sum_{n\geq1}\frac{a_n}{n}Q_5(n/B),
\qquad
Q_5(x)=\frac1{2\pi i}\int_{(c)}
             \frac{\Gamma(1+z)^5}{z}x^{-z}\,dz\quad(c>0).
\label{eq-ce-elevenafe}
\end{equation}
For completeness the inverse Mellin series is
$\Theta(t)=\sum a_nG_5(nt/B)$, whose Mellin transform is
$\Lambda_{11}(s)$. Start on $\Re s>3/2$. The Hecke
$L$-function has polynomial growth in fixed vertical strips
by the functional equation, absolute convergence on the right
and the Phragm\'en--Lindel\"of principle for finite-order
$L$-functions. Thus Stirling's formula permits the contour shift
to the reflected line. The functional equation gives
$\Theta(t)=t^{-2}\Theta(1/t)$, so
$\Lambda_{11}(1)=2\int_1^\infty\Theta(t)\,dt$.
Substitution $u=nt/B$ yields the first formula in
\eqref{eq-ce-elevenafe}. The positive-kernel bounds below justify absolute
convergence and the interchange of sums and integrals.

Let $b_K(n)$ count the integral ideals of $K$ of norm $n$.
The Hecke description and the triangle inequality imply
\[
|a_n|\leq \sqrt n\,b_K(n),\qquad
\sum_{n\geq1}b_K(n)n^{-\sigma}=\zeta_K(\sigma)\quad(\sigma>1).
\]
Markov's inequality for the product of the five exponential variables
uses its $k$-th moment $\Gamma(k+1)^5$ and gives
$Q_5(x)\leq\Gamma(k+1)^5x^{-k}$ for $k>0$.
Consequently, whenever $k+1/2>\sigma>1$,
\begin{equation}
2\sum_{n>N}\frac{|a_n|}{n}Q_5(n/B)
 \leq 2\Gamma(k+1)^5B^k
       N^{\sigma-k-1/2}\zeta_K(\sigma).
\label{eq-ce-eleventail}
\end{equation}
This follows term by term from
$n^{-k-1/2}\leq N^{\sigma-k-1/2}n^{-\sigma}$ for $n>N$.

Exact finite-field arithmetic computes every required $a_n$ through
$N=100000$. Here are all the ingredients of that finite calculation.
For a rational prime $\ell\ne11$, put
$f=\operatorname{ord}_{11}(\ell)$. If $f$ is even, the Euler polynomial
is
\[
P_\ell(T)=(1+\ell^{f/2}T^f)^{10/f};
\]
this is \citet[Lemma 1.1]{fer-GrossRohrlich1978}.
If $f=5$, it is $1-s_\ell T^5+\ell^5T^{10}$, where a direct count
of $C_{11}(\F_{\ell^5})$ gives
$s_\ell=(\ell^5+1-\#C_{11}(\F_{\ell^5}))/5$.
Only $\ell=3,5$ occur in this case below the cutoff. The resulting
polynomials are
\[
P_3(T)=1-24T^5+243T^{10},\qquad
P_5(T)=1-90T^5+3125T^{10}.
\]
If $f=1$, choose a primitive root of $\F_\ell^\times$ and count the
residue classes of
$\log(x)+\log(1-x)\pmod{11}$. If these counts are $c_0,\ldots,c_{10}$,
then $j=-\sum c_i\zeta_{11}^i$.
The Euler polynomial is $\prod_{a=1}^{10}(1-\sigma_a(j)T)$;
its required coefficients follow from Newton's identities using
integer arithmetic in $\Z[\zeta_{11}]$.
The factor at $11$ is one. When $\ell^f>N$, its entire contribution
through the cutoff is the constant term. Inversion of the computed
local polynomials and multiplicativity produce 1077 nonzero
coefficients, beginning with $a_1=1$, $a_{23}=21$, $a_{67}=-23$,
$a_{89}=21$, and $a_{243}=24$.

The finite sum in \eqref{eq-ce-elevenafe} is evaluated by one contour
integral on $\Re z=2$:
\begin{equation}
L_N=\frac2\pi\Re\int_0^\infty
 \frac{\Gamma(3+it)^5}{2+it}
 B^{2+it}\sum_{n\leq N}a_nn^{-3-it}\,dt.
\label{eq-ce-elevencontour}
\end{equation}
The integral from zero to $20$ is enclosed with 128-bit Arb ball arithmetic
using rigorous adaptive integration \citep[\S2]{fer-Johansson2018}
on twenty unit intervals. To bound the remainder, set
$S_N=\sum_{n\leq N}|a_n|n^{-3}$. The gamma integral gives
$|\Gamma(3+m+it)|\leq\Gamma(3+m)$; repeated use of its recurrence
therefore yields
$|\Gamma(3+it)|\leq\Gamma(3+m)|t|^{-m}$.
For every positive integer $m$, the contribution from $t\geq T$ is
at most
\begin{equation}
\frac2\pi B^2S_N\frac{\Gamma(3+m)^5}{5m\,T^{5m}}.
\label{eq-ce-elevenvertical}
\end{equation}
With $T=20,m=17$ this is less than $1.538\cdot10^{-24}$.
The needed Dedekind-zeta value is enclosed using
\[
\zeta_K(\sigma)=\zeta(\sigma)
 \prod_{\substack{\chi\bmod11\\\chi\ne1}}L(\sigma,\chi),\qquad
L(\sigma,\chi)=11^{-\sigma}\sum_{a=1}^{10}
                           \chi(a)\zeta(\sigma,a/11).
\]
The separate Riemann-zeta factor includes the prime at $11$; replacing
it by the imprimitive principal Dirichlet factor would omit that prime.
Arb certifies $\zeta_K(11/10)<3.007268$.
The numerical enclosures are
\[
\begin{split}
L_N&=1.789861079603+\varepsilon_N,
                    \qquad |\varepsilon_N|<1.54\cdot10^{-13},\\
|L(A_{11}/\Q,1)-L_N|&<0.004239358.
\end{split}
\]
The latter uses \eqref{eq-ce-eleventail} with $k=4,\sigma=11/10$ and
\eqref{eq-ce-elevenvertical}. These bounds prove \eqref{eq-ce-elevenvalue}.

\subsubsection{The arithmetic conclusion}

The even functional equation and the certified positive central
value give analytic order zero. Apply
Lemma~\ref{lem-ce-sha-descent} to $(p,a)=(11,1)$.
It proves finite rational Mordell--Weil group and finite whole
Tate--Shafarevich group. The rational torsion is
$\Z/11\Z$ by \citet[Theorem~1.1, p.~202]{fer-GrossRohrlich1978}.
The triple is $(1,1,9)$, so the exceptional septic torsion
case in that theorem does not occur.

To recover the point set, put $P_0=(0,0)$ and $P_1=(0,-1)$.
The divisor of $v$ is $11P_0-11\infty$, and
$D=[P_0-\infty]$ generates $A_{11}(\Q)$.
The hyperelliptic involution gives $[P_1-\infty]=-D$.
At either $P_i$ the differentials
\[
\frac{du}{2v+1},\quad\frac{u\,du}{2v+1},\quad\ldots,
\quad\frac{u^4\,du}{2v+1}
\]
have vanishing orders $0,1,2,3,4$. Riemann--Roch therefore gives
$h^0(C_{11},dP_i)=1$ for $1\leq d\leq5$.
If a point $P$ represented $dD$, or $-dD$, with $2\leq d\leq5$,
then $P+(d-1)\infty\sim dP_i$ for one of the two $i$.
Its unique effective divisor is $dP_i$, a contradiction.
The Abel--Jacobi map based at infinity is injective
\citep[Proposition~2.3, p.~7]{MilneJacobian}.
The only possible point classes are consequently $0,D,-D$, giving
the asserted three points. This completes the proof of
Proposition~\ref{prop-ce-eleven}.
\end{proof}

\subsection{The septic companion}
Put $C_7:v^2+v=u^7$ and $A_7=\operatorname{Jac}(C_7)$.
\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-ce-septic}\ignorespaces
The group $A_7(\mathbb Q)$ has order seven, and
$\Sha(\mathbb Q,A_7)$ is finite. In particular the $3$-adic Selmer group
of $T_3A_7$ is zero.
\end{proposition} \sourcecredit{The inputs are \citet[\S\S2.1--2.2, pp.~5--6; Proposition 3.12(2), p.~16;
Theorem 3.13, pp.~17--18]{fer-ShuExpanded2021}; \citet[Lemma 1.1, p.~203]{fer-GrossRohrlich1978}; \citet[Theorem 1.1, p.~202]{fer-GrossRohrlich1978}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-032}\ignorespaces
Use $(r,s,t,\delta)=(1,1,5,1)$ in Shu's Jacobi-sum description
\citep[\S\S2.1--2.2, pp.~5--6; Proposition 3.12(2), p.~16;
Theorem 3.13, pp.~17--18]{fer-ShuExpanded2021}.
For $a=(-2)^5$, the integer $(a^6-1)/7$ is congruent to $3$ modulo
$7$. The Hecke character over $K=\mathbb Q(\zeta_7)$ therefore has
conductor $(1-\zeta_7)^2$. Its conductor over $\mathbb Q$ is $7^7$.
The finite root number at seven is $-\left(15/7\right)=-1$, while
its archimedean root number is $\left(-1/7\right)=-1$; all other
local signs are one. Thus the global sign is $+1$, and the completed
function is
\[
 \Lambda_7(s)=7^{7s/2}(2\pi)^{-3s}\Gamma(s)^3L(A_7,s),
 \qquad \Lambda_7(s)=\Lambda_7(2-s).
\]
These are algebraic Hecke-function inputs, not conclusions drawn from
numerical evaluations.

Here are the precise data and inequalities for central nonvanishing.
Write $B=7^{7/2}/(2\pi)^3$ and $L(A_7,s)=\sum a_nn^{-s}$.
The Mellin-integral derivation used for the degree-eleven quotient,
with three gamma factors, gives
\[
 L(A_7,1)=2\sum_{n\ge1}\frac{a_n}{n}Q_3(n/B),\qquad
 Q_3(x)=\frac1{2\pi i}\int_{(2)}
                   \frac{\Gamma(1+z)^3}{z}x^{-z}\,dz.
\]
Equivalently $Q_3(x)$ is the probability that the product of three
independent exponential random variables of mean one exceeds $x$.
For every positive integer $k$,
$Q_3(x)\le\Gamma(k+1)^3x^{-k}$ by Markov's inequality.
The Jacobi-sum Euler product gives
$|a_n|\le \sqrt n\,b_K(n)$, where
$\zeta_K(s)=\sum b_K(n)n^{-s}$.
Thus for $\sigma>1$ and $k+1/2>\sigma$ the omitted tail after $N$ is
at most
\[
 2\Gamma(k+1)^3 B^k N^{\sigma-k-1/2}\zeta_K(\sigma).
\]

All coefficients through $N=4096$ are computed exactly. At a prime
$p\ne7$ of even multiplicative order $f$ modulo seven, the polynomial
is $(1+p^{f/2}T^f)^{6/f}$, by
\citet[Lemma 1.1, p.~203]{fer-GrossRohrlich1978}.
At residue degree three only $p=2,11$ require nonzero coefficients
below this cutoff. Direct counts over $\mathbb F_{p^3}$ give
\[
 P_2(T)=1-2T^3+8T^6,\qquad
 P_{11}(T)=1-44T^3+1331T^6.
\]
The first count is three points over $\mathbb F_8$; the second is
$1200$ points over $\mathbb F_{1331}$. At split primes one
counts the seven character-value classes of the Jacobi sum, and
Newton identities give the required initial coefficients of its norm
polynomial. The factor at seven is one. Multiplicativity gives the
entire coefficient list; it has $124$ nonzero terms. For example,
$P_{29}(T)=1+T-27T^2+\cdots$.

For completeness, on the line $z=2+it$ the finite central sum is
\[
 \frac2\pi\operatorname{Re}\int_0^{20}
 \frac{\Gamma(3+it)^3}{2+it} B^{2+it}
 \sum_{n\le4096}\frac{a_n}{n^{3+it}}\,dt
\]
up to its vertical tail. Iterating the gamma recurrence seventeen
times and using the integral bound on the numerator gamma function
bounds that tail by
\[
 \frac2\pi B^2\left(\sum_{n\le4096}\frac{|a_n|}{n^3}\right)
 \frac{\Gamma(20)^3}{51\cdot20^{51}}.
\]
Rigorous ball arithmetic at $128$ bits encloses the displayed finite integral
by $0.976389341772\pm7\cdot10^{-13}$ and the vertical tail by
$1.342\cdot10^{-16}$. With $k=4$ and $\sigma=11/10$, the Dirichlet
tail is less than $9.049\cdot10^{-6}$; the required zeta value is
$\zeta_K(11/10)=3.49720060785743449\ldots$, evaluated as the product
of the Riemann zeta factor and the five nonprincipal Dirichlet
$L$-functions of conductor seven. Consequently
\[
                 0.9763<L(A_7,1)<0.9765.
\]

The substitution $(x,y)=(-v,-u)$ identifies this curve with
$C_{7,1}$. Its positive central value has analytic order zero.
Lemma~\ref{lem-ce-sha-descent} therefore proves finiteness
of both $A_7(\Q)$ and its whole Tate--Shafarevich group.
Finally \citet[Theorem 1.1, p.~202]{fer-GrossRohrlich1978} identifies the
rational torsion as $\mathbb Z/7\mathbb Z$. Its exceptional septic
case does not occur: $1^3=1$ while $5^3=-1$ modulo seven.
Hence the rational group has order seven. Its $3$-adic completion
and the $3$-adic Tate module of its finite Tate--Shafarevich group both
vanish, proving the last assertion.
\end{proof}

\section{The rank-one cyclic factor at eleven}
This section certifies the simple zero needed for the rank-one factor.

\begin{proposition}[The rank-one cyclic factor at eleven]
\leavevmode\clubpenalty=10000\relax\label{prop-ce-eleven-rankone-arithmetic}\ignorespaces
The abelian variety $B$ has rational Mordell--Weil rank one,
$B(\mathbb Q)_{\mathrm{tors}}\simeq\mathbb Z/11\mathbb Z$, and finite
$\Sha(B/\mathbb Q)$.  In the standard weight-one motivic normalization,
\[
 3.114<L'(B/\mathbb Q,1)<3.137.
\]
\end{proposition} \sourcecredit{The inputs are \citet[\S1, pp.~202--203]{fer-GrossRohrlich1978}; \citet[\S\S2.1--2.2, author pp.~5--6]{fer-ShuExpanded2021}; \citet[Proposition~3.12(2), author p.~16]{fer-ShuExpanded2021}; \citet[Theorem~3.13, author pp.~17--18]{fer-ShuExpanded2021}; \citet[Lemma~1.1, p.~203]{fer-GrossRohrlich1978}; \citet[\S4, p.~219]{fer-GrossRohrlich1978}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-033}\ignorespaces
Write $K=\mathbb Q(\zeta_{11})$, $F=K^+$, and
$\lambda=1-\zeta_{11}$.  The Jacobi-sum character for the triple
$(1,2,8)$ is
\[
 j(\mathfrak p)=-\sum_{x\ne0,1}
       \chi_{\mathfrak p}(x)\chi_{\mathfrak p}(1-x)^2,
 \qquad\mathfrak p\nmid11.
\]
Its Hecke $L$-function is $L(B/\mathbb Q,s)$, and every complex
embedding of $j(\mathfrak p)$ has absolute value
$\sqrt{N\mathfrak p}$; see \citet[\S1, pp.~202--203]{fer-GrossRohrlich1978}
and \citet[\S\S2.1--2.2, author pp.~5--6]{fer-ShuExpanded2021}.

The conductor and sign can be checked without numerical inference.
For $r=1,s=2,t=8$ put $u=r^rs^s(t-11)^t$.  Direct arithmetic gives
\[
 u\equiv108\pmod{121},\qquad
 d=\frac{u^{10}-1}{11}\equiv10\pmod{11}.
\]
Thus \citet[Proposition~3.12(2), author p.~16]{fer-ShuExpanded2021}
gives conductor $\lambda^2$.  The root-number formula in
\citet[Theorem~3.13, author pp.~17--18]{fer-ShuExpanded2021} gives
\[
 W=\left(\frac{-1}{11}\right)
       \left[-\left(\frac{rstd}{11}\right)\right]=-1,
\]
because $rstd\equiv6\pmod{11}$ and both displayed Legendre
symbols are $-1$.  The rational conductor is therefore
$11^9 N\lambda^2=11^{11}$.  On setting
\[
 a=\frac{\sqrt{11^{11}}}{(2\pi)^5},
\]
the entire completed function satisfies
\[
 \Lambda(s)=a^s\Gamma(s)^5L(B/\mathbb Q,s),\qquad
 \Lambda(s)=-\Lambda(2-s).
\]

We give the complete finite nonvanishing calculation.  Let $Y$ be the
product of five independent exponential random variables of mean one,
and define
\[
 H_5(x)=\mathbb E\bigl(\log(Y/x)_+\bigr)
       =\frac1{2\pi i}\int_{(c)}
          \frac{\Gamma(1+z)^5}{z^2}x^{-z}\,dz\quad(c>0).
\]
Here the subscript $+$ means the positive part.  Mellin inversion
follows either by integrating the tail distribution of $Y$ or from
the Mellin transform of the positive logarithm.  If
$L(B/\mathbb Q,s)=\sum a_n n^{-s}$, shifting the contour across
zero and using the odd functional equation gives
\[
 L'(B/\mathbb Q,1)
       =2\sum_{n\ge1}\frac{a_n}{n}H_5(n/a).
\]
Indeed $a^z\Gamma(1+z)^5L(1+z)$ is odd in $z$; the residue after
division by $z^2$ is $L'(1)$. The upward integral on $\Re z=2$
and the downward integral on $\Re z=-2$ are equal by $z\mapsto-z$.
The horizontal edges tend to zero by the same strip estimate
as in Proposition~\ref{prop-ce-eleven}.  Since $L(1)=0$, differentiating the completed
function introduces no extra logarithmic term at the center.

Let $b_K(n)$ denote the number of integral ideals of $K$ of norm $n$.
The Hecke expansion gives $|a_n|\le\sqrt n\,b_K(n)$.  For every
$k>0$, the inequality $\log(v)_+\le v^k/k$ gives
\[
 H_5(x)\le\frac{\Gamma(k+1)^5}{k x^k}.
\]
Consequently, if $k+1/2>\sigma>1$, the omitted coefficients beyond
$N$ contribute at most
\begin{equation}
 \frac{2\Gamma(k+1)^5}{k}\,a^k
       N^{\sigma-k-1/2}\zeta_K(\sigma).
 \label{eq-ce-eleven-rankone-tail}
\end{equation}

All coefficients through $N=50000$ are obtained by exact finite-field
counts.  For a prime $p\ne11$ put $f=\operatorname{ord}_{11}(p)$.
For even $f$, \citet[Lemma~1.1, p.~203]{fer-GrossRohrlich1978} gives
\[
 P_p(T)=(1+p^{f/2}T^f)^{10/f}.
\]
For $f=5$, enumerate the logarithms in $\mathbb F_{p^5}^{\times}$
and count the classes of $\log(x)+2\log(1-x)$ modulo eleven.
Only $p=3,5$ are needed at the cutoff; the resulting polynomials are
\[
 P_3(T)=1+9T^5+243T^{10},\qquad
 P_5(T)=1+75T^5+3125T^{10}.
\]
The trace in $K$ is five times the trace over the quadratic field
fixed by $p$-Frobenius, so division by five in this computation is
exact.  At $f=1$, the same enumeration is in $\mathbb F_p$.
If $c_0,\ldots,c_{10}$ are the counts, then
$j=-\sum c_i\zeta_{11}^i$; taking the product over its ten
conjugates, with Newton's identities in integer arithmetic, gives
the required local coefficients.  The bad Euler factor at eleven
is one.  Primes with $p^f>N$ have no nonconstant contribution below
the cutoff.  Euler inversion and multiplicativity give 573 nonzero
coefficients, starting with
\[
 a_1=1,\quad a_{23}=-12,\quad a_{67}=-23,\quad
 a_{89}=-1,\quad a_{243}=-9.
\]

The finite sum is enclosed by the single contour integral
\[
 L'_N=\frac2\pi\Re\int_0^\infty
       \frac{\Gamma(3+it)^5}{(2+it)^2}
       a^{2+it}\sum_{n\le N}a_n n^{-3-it}\,dt.
\]
Put $S_N=\sum_{n\le N}|a_n|n^{-3}$.  From the gamma integral and
its recurrence, $|\Gamma(3+it)|\le\Gamma(3+m)|t|^{-m}$.
The part $t\ge T$ is therefore at most
\begin{equation}
 \frac2\pi a^2S_N
    \frac{\Gamma(3+m)^5}{(5m+1)T^{5m+1}}.
 \label{eq-ce-eleven-rankone-vertical}
\end{equation}
Rigorous ball arithmetic at 128 bits encloses the integral on $[0,20]$ by
twenty unit intervals.  The Dedekind-zeta bound is obtained from
\[
 \zeta_K(\sigma)=\zeta(\sigma)
       \prod_{\substack{\chi\bmod11\\\chi\ne1}}L(\sigma,\chi),
 \qquad
 L(\sigma,\chi)=11^{-\sigma}\sum_{a=1}^{10}
                   \chi(a)\zeta(\sigma,a/11),
\]
so that the factor at eleven is included.  The resulting certified
bounds are
\[
 \begin{aligned}
 \zeta_K(11/10)&<3.007268,\\
 |L'_N-3.12547064977|&<3.14\cdot10^{-12},\\
 \text{vertical remainder}&<7.6\cdot10^{-26},\\
 \text{coefficient remainder}&<0.011188.
 \end{aligned}
\]
The last two lines use $T=20,m=17$ and $k=4$, respectively.
These explicit inequalities prove the asserted interval.

The odd functional equation gives $L(B,1)=0$, and the
strictly positive derivative proves that its order is exactly one.
Apply Lemma~\ref{lem-ce-sha-descent} to $(p,a)=(11,2)$.
This gives finite whole $\Sha(B/\Q)$ and rational rank one.
The rank agrees with the classical table entry of
\citet[\S4, p.~219]{fer-GrossRohrlich1978}.
The rational torsion is $\Z/11\Z$ by their
Theorem~1.1, p.~202, for the nonexceptional triple $(1,2,8)$.
\end{proof}

\section{Integral decomposition and localization}
We now pass from the cyclic factors to the full Fermat Jacobian.

\paragraph{The existing compact Kummer sequence.}
The inverse-limit exact sequence in Lemma~\ref{lem-ce-kummer}
is already stated in
\citet[\S3, pp.~352--353]{sel-Stoll2007}.
The additional local Kummer and real-place clauses use
\citet[I.6.4--6.6, pp.~75--77; I.Remark~3.7, p.~46]{fer-MilneADT2006}.
The displayed conjunction and its proof rest on these separate sources;
the compact exact sequence itself is not attributed to the present
manuscript.

\begin{lemma}[Integral Kummer sequence]\leavevmode\clubpenalty=10000\relax\label{lem-ce-kummer}\ignorespaces
For an abelian variety $D/\Q$ there is an exact sequence
\[
 0\longrightarrow D(\Q)^{\wedge_\ell}
 \longrightarrow\Sel(\Q,T_\ell D)
 \longrightarrow T_\ell\Sha(D/\Q)\longrightarrow0.
\]
At each place the local Kummer map from the completed point
group to Tate-module cohomology is injective. The real
condition is automatic, also for $\ell=2$. \end{lemma} \sourcecredit{The inputs are \citet[\S3, pp.~352--353]{sel-Stoll2007}; \citet[I.6.4--6.6, pp.~75--77; I.Remark~3.7, p.~46]{fer-MilneADT2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-034}\ignorespaces
The multiplication-by-$\ell^m$ exact sequence gives
\[
 0\longrightarrow D(\Q)/\ell^mD(\Q)
 \longrightarrow\Sel^{(\ell^m)}(D/\Q)
 \longrightarrow\Sha(D/\Q)[\ell^m]\longrightarrow0.
\]
The last map is surjective: a locally trivial torsor killed
by $\ell^m$ lifts globally, and each local lift differs from
a Kummer class by an element with zero torsor image, hence
is a Kummer class. The transition maps on the left are
surjective. Passing to inverse limits is therefore exact.
Finite-level Kummer theory likewise gives the asserted
local injection. Continuous Tate-module cohomology agrees
with the inverse limit: the finite invariant groups satisfy
the Mittag--Leffler condition, so its possible first
derived inverse-limit term vanishes.
Over $\R$, the torsor cohomology is killed by two, by
restriction to $\C$ and corestriction. Its $\ell$-adic
Tate module is zero, including when $\ell=2$, since every
transition map in the latter inverse system is multiplication
by two. Thus the local Kummer image is the full cohomology
group. This does not assert $H^1(\R,T_2D)=0$.
\end{proof}

\paragraph{Whole Tate--Shafarevich finiteness under isogeny.}
For the isogeny assertion see
\citet[I.Lemma~7.1(b) and proof, p.~96]{fer-MilneADT2006}.
Over \(\mathbf Q\) its prime-to-characteristic qualification is automatic.
The finite-product clause in Lemma~\ref{lem-ce-isogeny-sha}
follows directly from the product decomposition in the defining
cohomology groups.

\begin{lemma}[Whole finiteness and isogenies]\leavevmode\clubpenalty=10000\relax\label{lem-ce-isogeny-sha}\ignorespaces
Whole Tate--Shafarevich finiteness is preserved by products
and by isogenies of abelian varieties over $\Q$. \end{lemma} \sourcecredit{The inputs are \citet[\S I.6]{fer-MilneADT2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-035}\ignorespaces
Products commute with global and local torsor cohomology,
so the assertion for products is immediate. Let
$\phi:D\to E$ be an isogeny with finite kernel $K$.
The kernel of the induced map on Tate--Shafarevich groups
is an image of the finite $\phi$-Selmer group. To recall
its finiteness, outside the finite set containing the bad
primes and primes dividing $|K|$, its classes in
$H^1(\Q,K)$ are unramified. Such torsors have bounded
degree and ramify only in that set; after a field splitting
$K$, their ramification has bounded exponent and hence
bounded discriminant. Hermite--Minkowski finiteness gives
only finitely many classes. This is the usual finite
descent argument; see \citet[\S I.6]{fer-MilneADT2006}.
If $\Sha(E/\Q)$ is finite, it follows that $\Sha(D/\Q)$
is finite. A reverse isogeny gives the converse.
\end{proof}

\begin{lemma}[An integral decomposition at eleven]
\leavevmode\clubpenalty=10000\relax\label{lem-ce-eleven-integral-isogeny}\ignorespaces
There are rational homomorphisms
\[
 \Phi:J_{11}\longrightarrow A^3\times B^6,\qquad
 \Psi:A^3\times B^6\longrightarrow J_{11}
\]
with $\Phi\Psi=[11]$ and $\Psi\Phi=[11]$.  In particular,
\[
 T_3J_{11}\simeq(T_3A)^{\oplus3}\oplus(T_3B)^{\oplus6}
\]
integrally and $G_{\mathbb Q}$-equivariantly.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-036}\ignorespaces
For $a=1,\ldots,9$ use the cyclic quotient
$C_a:y^{11}=x(1-x)^a$ and the rational map
\[
 x=-X^{11}/Z^{11},\qquad
 y=(-1)^{a+1}XY^a/Z^{a+1}.
\]
Its geometric deck subgroup is
$H_a=\{(\zeta_{11}^u,\zeta_{11}^v):u+av=0\}$.
The ninety characters in $H^1(X_{11})$ have indices
$(i,j)$ with $i,j,i+j\ne0$ modulo eleven.  They partition
into the nine lines $j=ai$.  The branch-exponent triples
for $a=1,5,9$ are equivalent to $(1,1,9)$ under permutation
and common nonzero scaling modulo eleven. Those for
$a=2,3,4,6,7,8$ are equivalent to $(1,2,8)$.
To see the descent, the transformations $x\mapsto1-x$ and
$x\mapsto1/x$ permute the branch coordinates. The extra constant
in rewriting the right hand side is a sign, hence an eleventh
power in $\Q$. Common scaling by $m$ prime to eleven replaces
$y$ by $y^m$, which generates the same function field over
$\Q(x)$. Multiples of eleven in the new exponents are absorbed
by rescaling this generator by powers of $x$ and $1-x$.
Thus the product of the nine quotient Jacobians is
$A^3\times B^6$ over $\Q$.

For the quotient maps $f_a$, trace followed by pullback on
$J_{11}$ and pullback followed by trace on the quotient give
$f_a^*f_{a,*}=\sum_{h\in H_a}h$, while
$f_{a,*}f_a^*=[11]$.  The first operator acts by eleven
on its own character lines and by zero on every other line.
It follows that $f_{a,*}f_b^*=0$ for $a\ne b$ and
$\sum_a f_a^*f_{a,*}=[11]$.  The same identities hold on differentials. In characteristic zero
a homomorphism with zero differential has zero-dimensional connected
image, hence is zero. Thus they are identities of abelian-variety
homomorphisms.  Taking the product of the traces and the
sum of the pullbacks gives $\Phi$ and $\Psi$.
Since eleven is a unit in $\mathbb Z_3$, these identities
give the integral Tate-module isomorphism.
\end{proof}

\begin{lemma}[Rank-one factors and integral compact localization]
\leavevmode\clubpenalty=10000\relax\label{lem-ce-rank-one-compact-localization}\ignorespaces
Let $D/\mathbb Q$ be an abelian variety with finite
$\Sha(D/\mathbb Q)$. Suppose that $D$ is rationally isogenous to
a product $\prod_iD_i$ with
$\operatorname{rank}D_i(\mathbb Q)\le1$ for every $i$.
For every rational prime $\ell$, the integral compact localization
\[
 \operatorname{Sel}(\mathbb Q,T_\ell D)
       \longrightarrow H^1(\mathbb Q_\ell,T_\ell D)
\]
is injective. There is no restriction on the isogeny's degree. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~7, pp.~114--117]{fer-Mattuck1955}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-037}\ignorespaces
Lemma~\ref{lem-ce-kummer} and finite $\Sha$ identify the
source with $D(\mathbb Q)^{\wedge_\ell}$, including its finite
$\ell$-primary torsion. At the real place, $H^1(\mathbb R,D)$ is
killed by two and has zero Tate module, so the integral Tate-module
Kummer condition there is automatic, including when $\ell=2$.
Local Kummer theory embeds
$D(\mathbb Q_\ell)^{\wedge_\ell}$ into the target cohomology group.
It therefore suffices to prove injectivity on these completions.

The local logarithm is an analytic isomorphism on a sufficiently
small open formal subgroup; this is the local group structure
of \citet[Theorem~7, pp.~114--117]{fer-Mattuck1955}.
Thus the logarithm on $D_i(\mathbb Q_\ell)$ is injective on a sufficiently
small open formal subgroup, and a nonzero integer multiple of every
point belongs to that subgroup. Its kernel is consequently exactly
the torsion subgroup. A nontorsion rational point remains nontorsion
locally: an equality $[m]P=0$ over $\mathbb Q_\ell$ between rational
points already holds over $\mathbb Q$. Thus a generator of the free part of a rank-one
rational Mordell--Weil group has nonzero local logarithm, proving
injectivity of
\[
 D_i(\mathbb Q)\otimes\mathbb Q_\ell
       \longrightarrow\operatorname{Lie}(D_i)(\mathbb Q_\ell).
\]
For rank zero the source is zero. The product has the same
injectivity, and a rational isogeny induces isomorphisms on the
rationalized Mordell--Weil spaces and on the local Lie algebras.
The local logarithm factors through completion. Its image is
a bounded $\Z_\ell$-lattice, since the local group is compact
and an open subgroup maps onto a lattice. Modulo $\ell^m$
times that image it factors through the quotient by $\ell^m$
of the local group. Passing to the limit gives the claimed
factorization. Hence localization for $D$ is injective after
inverting $\ell$.

Any remaining integral kernel is therefore contained in
$D(\mathbb Q)[\ell^\infty]$. No nonzero such point disappears in
$D(\mathbb Q_\ell)^{\wedge_\ell}$. Indeed, if
$P\in\bigcap_n\ell^nD(\mathbb Q_\ell)$, choose $Q_n$ with
$\ell^nQ_n=P$. When $P$ is torsion, every $Q_n$ is torsion.
The local torsion subgroup is finite, since it injects into the
finite quotient by a sufficiently small torsion-free formal
subgroup. For $n$ larger than its $\ell$-primary exponent,
$\ell^nQ_n$ cannot be a nonzero $\ell$-primary torsion point.
Thus $P=0$, which eliminates the entire integral kernel.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ce-main}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-038}\label{thm-ce-main:proof}\ignorespaces
The rank-zero factor $A$ has finite full $\Sha$ and rational
torsion $\mathbb Z/11\mathbb Z$ by Proposition~\ref{prop-ce-eleven}.
Proposition~\ref{prop-ce-eleven-rankone-arithmetic} gives the corresponding assertions for
$B$, with rank one.  Lemma~\ref{lem-ce-isogeny-sha} shows that whole finiteness is
invariant under isogeny and products. Therefore
Lemma~\ref{lem-ce-eleven-integral-isogeny} gives
finite $\Sha(J_{11}/\mathbb Q)$ and rank six.

For an abelian variety $D/\Q$, the inverse-limit Kummer
sequence is
\[
 0\longrightarrow D(\mathbb Q)^{\wedge_3}
 \longrightarrow\operatorname{Sel}(\mathbb Q,T_3D)
 \longrightarrow T_3\Sha(D/\mathbb Q)\longrightarrow0.
\]
Finite $\Sha$ makes the last term zero.  Thus the Selmer group of
$A$ is zero and that of $B$ is $\mathbb Z_3$, with no three-primary
rational torsion.  The integral isogeny identifies the Selmer group
of $J_{11}$ with six copies of the latter group, respecting all local
Kummer conditions.

Lemma~\ref{lem-ce-rank-one-compact-localization} applies to the
three rank-zero and six rank-one factors. It proves the claimed
integral localization for every $\ell$, including $\ell=11$,
where the isogeny degree need not be a unit.
\end{proof}

\begin{corollary}[The symmetric quotient at eleven]\leavevmode\clubpenalty=10000\relax\label{cor-fermat-symmetric-eleven}\ignorespaces
Let $Y$ be the quotient of $X_{11}$ by coordinate permutations and put $D=\Jac(Y)$. Then $D(\mathbb Q)$ has rank one, $\Sha(D/\mathbb Q)$ is finite, and the integral compact localization for $T_\ell D$ is injective for every prime $\ell$. Its source for $\ell=3$ is $\mathbb Z_3$.
\end{corollary} \sourcecredit{For the isogeny see
\citet[Propositions~4.2--4.3, pp.~8--9]{fer-Tafazolian2026}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-039}\ignorespaces
Tafazolian constructs a rational isogeny from $D$ to the cyclic-quotient factor $B=\Jac(y^{11}=x(1-x)^2)$ of degree $11^5$ \citep[Propositions~4.2--4.3]{fer-Tafazolian2026}. His declaration credits ChatGPT (OpenAI, GPT-6 Astra Pro) with help constructing this genus-five isogeny; this mathematical contribution is recorded separately from the human antecedents \citep[AI Declaration, p.~12]{fer-Tafazolian2026}.
To see why the degree matters, write $\pi:X_{11}\to Y$ for the
permutation quotient. On $Z\ne0$, put $a=X/Z$ and $b=Y/Z$,
where $Y$ in this ratio denotes the second coordinate.
The map $q$ to the cyclic quotient has
$(x,y)=(-a^{11},-ab^2)$, since $1-x=-b^{11}$.
For $\xi=q_*\pi^*$, Tafazolian's trace calculation gives
$\xi^\dagger\xi=[11]$. Indeed the six summands of a pulled-back
basis differential are indexed by permutations of a multiple of
$(1,2,8)$ modulo eleven. Trace for $q$ retains the one ordering
whose second index is twice its first, with multiplier eleven.
Summing its translates under the permutations recovers eleven
times the original differential. In characteristic zero this
determines the endomorphism. As the dimension is five,
$(\deg\xi)^2=\deg[11]=11^{10}$.

Proposition~\ref{prop-ce-eleven-rankone-arithmetic} and Lemma~\ref{lem-ce-isogeny-sha} therefore give rank one and finite $\Sha$ for $D$. Lemma~\ref{lem-ce-rank-one-compact-localization} applies directly, also at eleven. Since the isogeny's degree is prime to three, its map on three-primary rational torsion is an isomorphism, with both sides zero. Lemma~\ref{lem-ce-kummer} now identifies the compact Selmer group with the three-adic completion of the rational points.
\end{proof}

\section*{Regular and mixed exponent towers}
\addcontentsline{toc}{section}{Regular and mixed exponent towers}
\section{Regular prime divisors and all-prime quotient sections}
\label{sec-fermat-all-regular}

The prime-power classification extends from three to every odd regular prime. A global affine unit then recovers a full profinite parameter on every odd multiple, even in quotients that admit no global lift to the full arithmetic group. Here a prime $p$ is regular if $p$ does not divide the class number of $K=\Q(\zeta_p)$. We use signed coordinates interchangeably with the all-plus equation. Write $T_pJ$ for the compact Tate module of the proper Jacobian. A point-local class relative to a rational cusp $O$ has the Kummer class of $[x_v-O]$ at each finite $v$ for a point $x_v$ of the proper curve.

\begin{theorem}[The three packets at regular exponents]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-regular-packets}\ignorespaces
Let $p$ be an odd regular prime.
\begin{enumerate}
\item For $n=p^r$, $r\ge1$, the point-or-cusp Selmer section set of the full geometrically pro-$p$ arithmetic group of $U_n$ consists of exactly the three rational cusp packets. This holds for each quotient retaining geometric abelianization whose ordinary lower-central factors are torsion-free, including all nontrivial lower-central and derived stages. Each packet is parametrized by $H^1(\Q,\Z_p(1))$ after a rational tangent has been chosen.
\item For every odd multiple $n$ of $p$, each nontrivial derived stage of the full geometric group and the maximal geometrically prosolvable quotient have exactly these three Selmer packets, with parameter group $H^1(\Q,\widehat\Z(1))$. Every permitted finite local witness has the same rational coordinate center as its global packet.
\end{enumerate}
The full $G_\Q$ is retained in each arithmetic group. Arbitrary completed cusp parameters, including ones with infinitely many nonzero valuations, occur.
\end{theorem}

\subsection{The center at the coefficient prime}
\begin{proposition}[Integral primary local centers]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-regular-centres}\ignorespaces
Every $p$-local proper representative of a point-local class in $H^1(\Q,T_pJ_p)$ is a rational coordinate cusp.
\end{proposition} \sourcecredit{The inputs are \citet[pp.~395--398, equations (3), (5)--(7)]{fer-McCallum2001Brauer}; \citet[Lemma~9, Lemma~10 and Theorem~5, pp.~580--582]{fer-McCallum1994}; \citet[Propositions~11--13, Lemmas~16--18 and proof of Theorem~4]{fer-McCallum1994}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-040}\ignorespaces
For $p=3$ use Corollary~\ref{cor-p3-cubic-control}. For $p\ge5$ let $\lambda$ be the unique place of $K$ above $p$. First observe that projection to any cyclic Fermat quotient with Jacobian $A$ puts the local point in the annihilator of every global $p$-primary Weil--Ch\^atelet class $d$ supported at $p$. Indeed, for $p^sd=0$, choose a lift in $H^1(\Q,A^\vee[p^s])$ after applying the canonical polarization. Its Weil cup product with the reduction of the given global compact class has invariant sum zero. At each place that invariant is the local Tate pairing of the given point with $d_v$, up to the common sign of the pairing. This is finite Tate duality, including at $p$; when $d_v=0$ the invariant vanishes. Thus the local pairing at $p$ vanishes. The assertion also holds after restriction to $K$, with a class supported only at $\lambda$.

For $p=5$ McCallum's Proposition~2 constructs such a $p$-primary supported tower on a wild quotient. Its nonzero local component gives a nonzero invariant differential annihilating the common local kernel, and his Proposition~3 bounds by $p$ the number of zeros on the relevant affinoid. The map from the Fermat curve to this quotient is injective on $\Q_p$-points because its coordinates determine the $p$th powers and $\mu_p(\Q_p)=1$. Its points have image in that affinoid. These are precisely the steps from the two propositions to his Theorem~A \citep[pp.~395--398, equations (3), (5)--(7)]{fer-McCallum2001Brauer}; regularity implies his class-rank hypothesis $0<(p+3)/8$. Consequently a single set $Z\subset X_5(\Q_5)$ of at most five points contains \emph{all} possible five-adic centers, for every global point-local class. On the all-plus model the symmetric group permutes the coordinates. It takes any such datum to another one by applying the same permutation to every local point and translating the global compact class by the Kummer class of the changed rational origin. Thus every possible center belongs to $\bigcap_{g\in S_3}gZ$. All three rational cusps belong to this intersection by their rational point sections. A $3$-cycle has no fixed point on $X_5(\Q_5)$: a projective eigenvector has eigenvalue a cube root of unity, and the only such root in $\Q_5$ is one. Equal coordinates cannot satisfy the all-plus equation. Hence the stable intersection has cardinality divisible by three, at least three and at most five, proving the assertion at five.

Suppose now $p>5$. First we exclude a proper local center whose three signed coordinates $a,b,c$ are $p$-adic units, where $a^p+b^p+c^p=0$. Choose a pair with distinct reductions: otherwise $a+b+c\equiv3a\ne0\pmod p$. Write this pair as $a,b$ and put $e=b/(a+b)$. Both $e,1-e$ are units and $2e\not\equiv1\pmod p$. For the signed coordinate functions $A,B$ the ratio $(A+\zeta_p B)/(A+B)$ has divisor $p(P_1-P_0)$, because both lines are tangent with multiplicity $p$ at the indicated geometric cusps. Its $p$th roots define an unramified torsor on the proper curve. Pull it back along the proper abelian arithmetic section given by the global cohomology class, relative to its point origin. Over $K$ the resulting class $\xi\in K^\times/K^{\times p}$ has valuations divisible by $p$ away from $\lambda$: the tangent sections stay disjoint on the smooth proper model and the torsor extends there, including at zeros and poles. The local value at $\lambda$ is the unit $1-e+e\zeta_p$. Hence the fractional ideal of a representative of $\xi$ is a $p$th power. By regularity its ideal root is principal; $\xi$ is the class of a global unit. The quotient of a unit by its complex conjugate is a root of unity, since its conjugates all have modulus one. The odd part of $\mu(K)$ is generated by $\zeta_p$. Therefore for some integer $m$,
\[
 \frac{1-e+e\zeta_p}{1-e+e\zeta_p^{-1}}\,\zeta_p^{-m}
      \in (K_\lambda^\times)^p.
\]
For completeness, if a rational function $F(T)$ over $\Z_p$ is regular and a unit at $1$, has $F(1)=1$ and $F(\zeta_p)=b^p$, then its logarithmic derivative vanishes modulo $(p,(T-1)^p)$. Write $b=B(\zeta_p)$ with $B\in\Z_p[T]$. Division in the localization at the denominators gives $F-B^p=\Phi_p H$. Since $B(1)\equiv1\pmod p$, evaluation gives $pH(1)=1-B(1)^p\equiv0\pmod {p^2}$. Thus $F=B^p$ modulo $(p,(T-1)^p)$, an ideal preserved by differentiation. Apply this to the rational function displayed above with $T$ for $\zeta_p$. Multiplying its logarithmic derivative by $T(1-e+eT)(e+(1-e)T)$ gives
\[
 (1-m)(1-e+eT)(e+(1-e)T)+(2e-1)T.
\]
This polynomial of degree at most two must vanish identically modulo $p$. Its constant coefficient first forces $m=1\bmod p$, then its linear coefficient gives $2e=1\bmod p$, contrary to our choice. Thus the center reduces to a coordinate cusp.

We recall why McCallum's second-case proof applies to point-local compact classes. For a wild cyclic quotient $C$ of $X_p$ with Jacobian $A$, let $\pi=1-\zeta_p$. McCallum constructs supported classes $d_j\in H^1(K,A)[\pi^j]$ with $\pi^{j-1}d_j=d_1$ whose first member pairs nontrivially with the invariant line in $A(K_\lambda)/\pi$. See \citep[Lemma~9, Lemma~10 and Theorem~5, pp.~580--582]{fer-McCallum1994}. The image of $A(\Q_p)/p$ on that line is surjective by his Corollary~2 and Proposition~5. Let $B$ be the common annihilator of these classes in $A(\Q_p)$ under local restriction and pairing. Its saturation lies in the kernel of the map to that line. Indeed if $mP\in B$, pair with $d_{1+v_\pi(m)}$ and move the endomorphism $m$ across the pairing. Rosati takes $\pi$ to a unit times $\pi$, and its remaining unit acts on the invariant line by a nonzero scalar. Thus $P$ pairs trivially with the nonzero functional induced by $d_1$. This proves the assertion about the saturation, including all torsion.

Choose a saturated hyperplane of the local lattice containing that saturation and reducing to the kernel of the functional. Indeed the quotient by the saturated common annihilator is a free $\Z_p$-module; the nonzero mod-$p$ functional descends to it and lifts to a primitive integral functional. Its kernel has the required reduction. The torsion maps to zero in this free quotient. This applies McCallum’s differential calculation to all point-local compact data, extending its published rational-point application. A primitive invariant differential annihilating the hyperplane then reduces to McCallum's differential subspace $V$, by his integral pairing and differential-lattice identifications in Propositions~2, 3, 6 and~7. His Theorem~4 and Lemma~7 show that it has nonzero reduction at one branch cusp and that its Coleman integral has at most one zero in that residue class. The theorem is stated on p.~579 and its differential calculation is proved in \S8, pp.~591--596; Lemma~7 has its complete Weierstrass proof on p.~579 \citep[Propositions~11--13, Lemmas~16--18 and proof of Theorem~4]{fer-McCallum1994}. The normalized integral vanishes on $B$, hence on every projected point under discussion by the finite reciprocity above. It also vanishes at that cusp because differences of the branch cusps are torsion. The quotient map is injective on $\Q_p$-points and takes the three coordinate cusp discs into the three branch discs by McCallum's Lemma~8. Hence in one coordinate disc the only possible center is the cusp. Permuting coordinates gives the conclusion in all three discs, since the underlying collection of possible global point-local data is stable under these permutations. This proves the proposition.
\end{proof}

\subsection{Local generation of the regular-primary arithmetic source}
We give the group argument with its ramification conditions because an infinitely ramified cusp parameter cannot simply be subtracted at every depth.

\begin{lemma}[One-place localization for every regular prime]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-regular-source}\ignorespaces
Let $n=p^r$ and let $N$ be the free geometric pro-$p$ group of $U_n$. The action based at the standard rational cusp tangent is unramified outside $p$ and factors through $\Gamma=\operatorname{Gal}(K_{\{p\}}(p)/\Q)$, the maximal pro-$p$ extension of $K$ unramified outside $p$. The local map $G_{\Q_p}\to\Gamma$ is surjective. On any finitely generated pro-$p$ group or finite free $\Z_p$-module with this action and pro-$p$ image over $K$, localization at $p$ is injective on cocycles unramified outside $p$, up to conjugacy. \end{lemma} \sourcecredit{For the class field argument see \citet[V, Theorem~3.5 and Example~3.9, pp.~158--159]{fer-MilneCFT2020}. The density-one theorem of \citet[pp.~2, 13--15]{fer-Saidi2022} enters in part~(2) below.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-041}\ignorespaces
The map to the tripod given by $t=x^n$, $1-t=y^n$ realizes $N$ as the kernel of the quotient of its free pro-$p$ group by the deck group $(\Z/n)^2$. Its induced topology on the cover is the full pro-$p$ topology: intersecting the finitely many deck conjugates of a normal subgroup of $p$-power index leaves a $p$-group quotient upstairs and a $p$-group deck quotient below. The rational unit tangent has the lift with $x=t^{1/n}$ and $y=(1-t)^{1/n}$ of leading coefficient one. Thus the based action is the restriction of the tripod action. This action is unramified at $q\ne p$ by good reduction of the smooth pair with its integral unit tangent, as in Lemma~\ref{lem-p3-action}, whose tame-specialization proof works for every $p$. Over $K$ the action on the Frattini quotient of the tripod is trivial since both generators have cyclotomic character. The kernel of the action on the Frattini quotient of a finite $p$-group is a $p$-group: it permutes freely the generating tuples lifting a fixed generating basis, a set of $p$-power size. Taking characteristic quotients gives a pro-$p$ image also on $N$ and its stable quotients. There is just one prime $\lambda$ over $p$ in $K$. If the image of $G_{K_\lambda}$ in $\operatorname{Gal}(K_{\{p\}}(p)/K)$ were proper, a maximal subgroup of a finite $p$-quotient would give an everywhere unramified cyclic extension of $K$ of degree $p$, contrary to regularity and the Hilbert class-field consequence of global reciprocity \citep[V, Theorem~3.5 and Example~3.9, pp.~158--159]{fer-MilneCFT2020}. Total ramification of $p$ in $K/\Q$ gives surjectivity onto $\Gamma$. An unramified-outside-$p$ cocycle also factors through $\Gamma$, since over $K$ its graph has image in the pro-$p$ semidirect product of the coefficients and the image of the action. A conjugator at $p$ now gives equality on all of $\Gamma$. For proper local point data the required unramifiedness follows from smooth proper specialization at $q\ne p$; it holds for every permitted proper point, including the filling of a local cusp.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-fermat-regular-packets}(1)]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-042}\ignorespaces
Push the proper center at $p$ to $X_p$ by the coordinate-power morphism. Proposition~\ref{prop-fermat-regular-centres} forces a coordinate cusp. Its geometric fiber is boundary, with exactly one $\Q_p$-point $P$, since $\Q_p$ contains no nontrivial $p$-power roots of unity. The compact $T_pJ_n$ class compares with $P$ at $p$, hence everywhere by Lemma~\ref{lem-fermat-regular-source}. At any $q\ne p$ distinct coordinate cusps have distinct classes in the local $p$-adic completion: their difference has $p$-power order because the quotient of their tangent lines has divisor $n(Q-P)$, and it is nonzero because a positive-genus curve has no map of degree one to the line. Local torsion of $p$-power order maps injectively to the $p$-adic completion by the local structure theorem. The boundary is finite étale at $q$, and a point reducing to such a cusp differs from its unique local lift by a point of the pro-$q$ formal group. Thus any full cusp witness there has center $P$ and any ordinary witness meeting the boundary reduces to $P$.

Relative to the standard tangent at $P$, the abelian class lies in the image of the boundary module $B=\Z_p(1)[D(\bar\Q)]/\Z_p(1)\sum e_Q$. The image of $H^1(B)$ is injective globally and locally since the compact Tate module has no fixed vectors (torsion over finite local fields is finite). Eliminate a rational cusp different from $P$ to split off $\Z_p(1)e_P$ as a $G_\Q$-summand. The complementary class is zero at $p$ and zero on inertia away from $p$: an ordinary point in the open residue set has zero geometric inertia, while the tame parameter in a boundary disc gives the local intersection multiplicity times its sole inertia generator. For a cusp witness the same formula uses the completed valuation of its Kummer parameter. The integral disc calculation of Lemma~\ref{lem-p3-local-inertia} uses only that the coefficient prime is different from $q$. Local generation now kills the complementary global class. This yields a unique $\beta\in H^1(\Q,\Z_p(1))$. The abelian section agrees globally with the actual cusp section $t_{P,\beta}$ and its full local witness agrees at $p$.

We detail the higher step. Write $R$ for the stated quotient and $L_j=\gamma_jR/\gamma_{j+1}R$. Each rational $L_j$ is a quotient of the $j$th tensor power of the abelianization. Good-prime Frobenius has absolute values between $q^{j/2}$ and $q^j$ there, by the proper and boundary weights. Thus fixed vectors vanish at good $q$ and in the global group, integrally by torsion-freeness. At $p$ local generation gives the same assertion since the action on the grades is independent of the cusp parameter. Filtering by these grades gives trivial fixed elements in $R/\gamma_jR$ at every finite place. Assume global equality through class $j-1$, and compare class $j$ with $t_{P,\beta}$. The difference is a class with coefficients $L_j$, zero at $p$. At $q\ne p$, a witness of zero geometric inertia has the same inertia as $t_{P,\beta}$. If its inertia is nonzero, then the \emph{full} local witness normalizes a nonzero subgroup of $I_P$ (up to a change of path) and is locally a cusp section there. Indeed the arithmetic section carries its one tame generator to its cyclotomic power, and the standard tangent does the same. The normalizer of a nonzero power of $I_P$ in the full free pro-$p$ group is $I_P$, by the free-Lie calculation of Lemma~\ref{lem-p3-nonzero-inertia-cusp}; it uses primitivity of the inertia generator and works for all primes. The local cusp's abelian parameter agrees with that of $t_{P,\beta}$ by local boundary injectivity, hence the full local sections are conjugate. A conjugator for their class-$j$ images has trivial image at class $j-1$ after the global comparison, by the fixed-point assertion. Its remaining class belongs to $L_j$, on which inertia acts trivially. In all cases the additive difference therefore vanishes on inertia at $q$. Apply Lemma~\ref{lem-fermat-regular-source} to kill the global difference; this step only bounds the ramification of the successive difference. Induction and compactness of the nested conjugator sets prove equality in $R$, since the ordinary lower-central intersection is trivial in a pro-$p$ group. The free-group completion proofs of Lemmas~\ref{lem-p3-free-central}--\ref{lem-p3-free-solvable-pro-p-grades} work over $\Z_p$ and supply the torsion-free factors for the indicated particular quotients. Boundary injection and the distinct compact cusp classes give uniqueness. Conversely every actual cusp parameter supplies the required global and local sections.
\end{proof}

\subsection{From one local cusp to the full profinite parameter}
\begin{proof}[Proof of Theorem~\ref{thm-fermat-regular-packets}(2)]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-043}\ignorespaces
Begin with exponent $p$. The preceding primary compact comparison fixes a rational cusp $P$, a full cusp witness at $p$, and the single possible boundary reduction for witnesses elsewhere. Use signed coordinates $X^p+Y^p=Z^p$ to put $P=(0:1:1)$. The global class $\alpha$ pulled back from the affine unit $Y/Z$ lies in $H^1(\Q,\widehat\Z(1))$: all of its power covers have abelian geometric monodromy. At a cusp at $P$ it is the actual value $1$. At any permitted ordinary center away from $p$, either the point has open reduction or it reduces to $P$, and $Y/Z$ is a unit in either case. Thus $v_q(\alpha)=0$ at every rational prime, and its full localization at $p$ is $1$. Unique factorization at each finite power level shows that the common kernel of the completed valuations is precisely $\{1,-1\}$. The local full power Kummer map on $\Q_p^\times$ is injective by its decomposition into valuation, finite torsion and a group with an open additive lattice. Hence $\alpha=1$. At any ordinary finite witness this would force $Y/Z=1$, contradicting $X\ne0$. All finite witnesses consequently are cusp witnesses at that same $P$.

Here there are three rational punctures. Local witnesses at a single fixed rational cusp at all finite places determine a global parameter. For the more general argument requiring only two geometric punctures and the one rational centre, see Lemma~\ref{q31-lem:boundary}. Fill $P$ alone. In the full abelianization this gives an exact sequence with kernel $\widehat\Z(1)e_P$; one may eliminate another rational puncture in the boundary permutation module, and the proper Tate module is unchanged. The filled affine module has no global or finite-local invariants. Its compact quotient has none by finiteness of local torsion, and its boundary has none because the cyclotomic character has infinite image over each finite local stabilizer. Thus the corresponding peripheral maps in $H^1$ are injective. Relative to the rational tangent the global abelian class dies on the filled affine curve by Sa\"idi's Proposition~3.2, since it dies at all finite places. It has a unique global preimage in $H^1(\Q,\widehat\Z(1))$, whose local parameters are those of the local full cusp sections. This actual global cusp section makes the correct based action available for Sa\"idi's Proposition~3.1 at every derived depth and his Theorem~B in the prosolvable group \citep[author pp.~13--15]{fer-Saidi2022}. Applying injectivity with the conjugate local sections just found gives global conjugacy at every specified quotient.

Finally let $n=pm$. Push a quotient section and all its local witnesses forward by the $m$th-power coordinate map. At a finite place its proper center downstairs must be the global center $P$: full local power completion is injective for the compact group of local points of the Jacobian, and on the curve equality of degree-one divisor classes implies equality of points. All upstairs witnesses are therefore boundary points over $P$. Choose coordinates as before. The global class of $Y/Z$ upstairs has $m$th power equal to one. Multiplication by odd $m$ is injective on $\widehat{\Q^\times}$, by the valuation kernels and the two signs. Thus the local full value of $Y/Z$ at every witness is one, making its center the rational cusp $(0:1:1)$ even at primes dividing $m$. The preceding filled-curve argument constructs the unique global packet parameter. Different cusp packets are disjoint by local proper Kummer injectivity in positive genus. Every parameter does give a section at all places, including the real place. This completes the proof.
\end{proof}

\section{Two mixed towers at the coefficient prime three}
\label{sec-fermat-auxiliary-towers}
Let $a=5$ or $7$, $S=\{3,a\}$, and $n=a3^r$. Put $A_a=\Jac(v^2+v=u^a)$, $K_a=\Q(A_a[3])$, and let $K_{a,S}(3)$ be its maximal pro-three extension unramified outside $S$. Denote its Galois group over $\Q$ by $\Gamma_a$. The two fields $K_a$ have quite different ray groups at $a$. Both allow the arithmetic group at three to generate $\Gamma_a$.

\begin{theorem}[Mixed towers with one auxiliary prime]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-mixed-primary}\ignorespaces
For $a\in\{5,7\}$ and $r\ge1$, the three rational coordinate cusps and their $H^1(\Q,\Z_3(1))$ parameters give exactly the Selmer sections of $U_{a3^r}$ in its geometrically pro-three quotient. This also holds for every arithmetic-stable quotient preserving abelianization whose ordinary lower-central factors are torsion-free, including all nontrivial lower-central and derived stages. Local witnesses are images of full point or cusp sections. For every $r\ge0$, localization at three is injective on $\Sel(T_3J_{a3^r})$, and on unramified-outside-$S$ nonabelian cohomology of the compact geometric pro-three group (based at a rational cusp).
\end{theorem}

Let $A=\operatorname{Jac}(C)$, where $C$ is the genus-two curve
$v^2+v=u^5$, and put
\[
 F=\mathbb Q(\zeta_5),\qquad K=\mathbb Q(A[3]),\qquad S=\{3,5\}.
\]
\subsection{The quintic three-division field}

\begin{proposition}[The residual field]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-mixed-a5-residual}\ignorespaces
The field $K$ contains $F$ and $\mathbb Q(\zeta_3)$, and
\[
 [K:\mathbb Q]=80,\qquad
 \operatorname{Gal}(K/F)\simeq C_{20}.
\]
There is exactly one prime of $K$ above $3$ and exactly one above $5$.
Their ramification indices and residue degrees are respectively
$(20,4)$ and $(40,2)$.  If $H\simeq C_5$ is the unique subgroup of
order five in $\operatorname{Gal}(K/F)$ and $K_0=K^H$, then $K_0/\mathbb Q$
is Galois of degree $16$, and
\begin{equation}
 |D_K|=3^{76}5^{94},\qquad |D_{K_0}|=3^{12}5^{14}.
 \label{eq-fermat-mixed-residual-discriminants}
\end{equation}
The ramification index of $K_0$ above $5$ is $8$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~5.1, pp.~483--484]{fer-Lombardo2017}; \citet[Proposition~2.2(4)--(5), author p.~4]{fer-StollYang2003}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-044}\ignorespaces
The automorphism $(u,v)\mapsto(\zeta_5u,v)$ gives the full CM ring
$\mathbb Z[\zeta_5]$ on $A_F$. Its CM type is primitive, since the
cyclic quartic field $F$ has no imaginary quadratic subfield; hence
$A$ is absolutely simple.  Since $3$ is inert in $F$,
$A[3]$ is a one-dimensional vector space over
$\mathbb Z[\zeta_5]/3\simeq\mathbb F_{81}$.
If a Galois element acts trivially on $A[3]$, its conjugation on
the reduction of $\zeta_5$ is trivial.  The element $\zeta_5$
has exact order five in $\mathbb F_{81}^{\times}$; hence the
element fixes $F$.  This proves $F\subset K$.
The Weil pairing gives $\mathbb Q(\zeta_3)\subset K$.

The principal polarization has Rosati involution equal to
complex conjugation on $F$.  On $\mathbb F_{81}$ this is
$a\mapsto a^9$.  Consequently the image of $G_F$ is contained in
\[
 \{a\in\mathbb F_{81}^{\times}:a^{10}\in\mathbb F_3^{\times}\}
 =\mu_{20}.
\]
This is a direct upper bound; no general index assertion for CM
representations is needed.

The curve has good reduction at $3$.  The differential basis
$du/(2v+1),u\,du/(2v+1)$ gives CM type $\{1,2\}$ on $F$,
whose reflex type is $\{1,3\}$.  The local CM reciprocity
formula identifies the inertia action at $3$ with the inverse
reflex norm on $\mathcal O_{F_3}^{\times}$.
Since Frobenius acts on $\zeta_5$ by exponent $3$, its reduction is
\[
 \mathbb F_{81}^{\times}\longrightarrow\mathbb F_{81}^{\times},
 \qquad a\longmapsto a^{-4}.
\]
Its image has order $80/\gcd(80,4)=20$.  Thus the global
image over $F$ is exactly $C_{20}$, and the local inertia at
$3$ already fills it.  The field $F_3/\mathbb Q_3$ is
unramified of degree four.  It follows that the decomposition
group at $3$ is the entire group of order $80$, with
ramification index $20$ and residue degree four.
The reciprocity formula used here is stated in
\citet[Theorem~5.1, pp.~483--484]{fer-Lombardo2017}; the
finite unit factor is trivial at a place of good reduction.

For the other ramified prime, use the isomorphism
\[
 x=4u,\qquad y=16(2v+1),\qquad y^2=x^5+256.
\]
\citet[Proposition~2.2(4)--(5), author p.~4]{fer-StollYang2003}
give no conductor at $2$ and, up to inverse and coefficient
conjugation, the following character on
units at $\lambda=1-\zeta_5$:
\[
 \alpha\longmapsto
 \left(\frac{\alpha}{\lambda}\right)_2
 \rho(\alpha)^{q(256)},\qquad
 q(256)=\frac{256^4-1}{5}\equiv4\pmod5.
\]
Here $\rho$ has exact order five and conductor $\lambda^2$;
the quadratic factor has conductor $\lambda$.
Both factors retain their orders modulo $3$.
Thus inertia in $K/F$ at $5$ is $C_{10}$, with wild part
$C_5$ and tame part $C_2$.  The inertia index over
$\mathbb Q_5$ is therefore $4\cdot10=40$.
Because $K$ contains $\zeta_3$, its residue degree at $5$
is at least two.  The product already equals $[K:\mathbb Q]$,
so the prime above $5$ is unique and its residue degree is two.
There is no ramification elsewhere, by good reduction of
$A$ away from $5$ and the prime-to-residue-characteristic
torsion criterion.

Apply the conductor--discriminant formula to the abelian
extension $K/F$ of degree twenty.  At $3$, all nineteen
nontrivial characters have conductor exponent one; the
norm of the prime $(3)$ of $F$ is $3^4$.
At $5$, sixteen characters are nontrivial on the wild
$C_5$ and have conductor exponent two, two further
characters are nontrivial only on the tame $C_2$ and
have exponent one, and one nontrivial character is
unramified.  Thus
\[
 |D_K|=(5^3)^{20}\,3^{4\cdot19}\,5^{16\cdot2+2}
       =3^{76}5^{94}.
\]
The subgroup $H$ is characteristic in $C_{20}$ and hence
normal in $\operatorname{Gal}(K/\mathbb Q)$.
The extension $K_0/F$ has group $C_4$.
Its three nontrivial characters have exponent one at
$3$; at $5$ two have exponent one and one is unramified.
Consequently
\[
 |D_{K_0}|=(5^3)^4\,3^{4\cdot3}\,5^2=3^{12}5^{14}.
\]
Its ramification index at $5$ is $4\cdot2=8$.
\end{proof}

\subsection{A class-number certificate for the quintic residual field}

The next calculation proves three-primary class-group vanishing
using the explicit discriminant of the quintic three-division field.
It uses the small-prime term in the unconditional explicit formula.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-fermat-mixed-quintic-three-class}\ignorespaces
For $K=\Q(\Jac(v^2+v=u^5)[3])$, one has
$\operatorname{Cl}(K)[3]=0$.
\end{proposition} \sourcecredit{The inputs are \citet[Eqs.~(2.3)--(2.4), p.~122]{fer-Odlyzko1990}; \citet{fer-Johansson2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-045}\ignorespaces
If the three-primary class group were nonzero, class field theory
would give an everywhere-unramified cyclic cubic extension $L/K$.
It would be totally complex of degree $240$, with
\[
 \operatorname{rd}(L)=\operatorname{rd}(K)=3^{76/80}5^{94/80}.
\]
The unique prime $\mathfrak p\mid3$ of $K$ has norm $81$, and
$(3)=\mathfrak p^{20}$. Its ideal class has order dividing twenty,
so its Artin image in $\operatorname{Gal}(L/K)$ is trivial.
Consequently $L$ has three distinct primes of norm $81$.

Define an even function $H$, zero outside $[-2,2]$, by
\[
 H(t)=\frac{(2-t)(1+\tfrac12\cos\pi t)}3
       +\frac{\sin\pi t}{2\pi}\quad(0\le t\le2).
\]
For $g(x)=1+\cos(\pi x)$ on $[-1,1]$ and $g(x)=0$ elsewhere,
direct integration gives
\[
 H(t)=\frac13\int_{\mathbb R}g(x)g(x-t)\,dx.
\]
Thus $H\ge0$, $H(0)=1$, $H\le1$ by Cauchy--Schwarz, and its
Fourier transform is nonnegative. Set $b=51/5$ and
\[
 F(x)=\frac{H(x/b)}{\cosh(x/2)},\quad
 I=\int_0^\infty\frac{1-F(x)}{2\sinh(x/2)}\,dx,
 \quad \log B=\log(8\pi)+\gamma-I.
\]
The explicit formula and unconditional positivity criterion of
\citet[Eqs.~(2.3)--(2.4), p.~122]{fer-Odlyzko1990} give, for any
totally complex field of degree $d$,
\[
 \log\operatorname{rd}\ge\log B+\frac{f-E}{d},\qquad
 E=4\int_0^\infty F(x)\cosh(x/2)\,dx,
\]
where
\[
 f=2\sum_{\mathfrak l}\sum_{m\ge1}
 \frac{\log N\mathfrak l}{(N\mathfrak l)^{m/2}}
 F(m\log N\mathfrak l).
\]
The autocorrelation verifies the positivity condition throughout
the critical strip; no hypothesis on the zeros is imposed.
Since $\int_0^2H(t)\,dt=2/3$, we have $E=8b/3=136/5$.
Every prime contribution is nonnegative. Retaining only the first
powers of the three known norm-$81$ primes gives
\[
 f\ge f_{81}:=
 \frac{6\log81}{9\cosh(\log81/2)}H(\log81/b).
\]

Here are the complete endpoint and tail specifications of the
certified integral. Take $\epsilon=1/16384$. Integrate the displayed
meromorphic expression for $(1-F(x))/(2\sinh(x/2))$ on
$[\epsilon,2b]$ by complex-ball quadrature at $192$ bits, with
absolute and relative tolerances $2^{-120}$, using the certified
Arb integration algorithm described by \citet{fer-Johansson2018}.
Beyond $2b$, its integral is exactly $-\log\tanh(b/2)$.
At the origin, $H'(0)=0$ and
$|H''(t)|\le\|g'\|_2^2/3=\pi^2/3<6$.
For $0\le x\le\epsilon$ this gives
\[
 1-H(x/b)\le3x^2/b^2,
 \qquad 1-\operatorname{sech}(x/2)\le x^2/8.
\]
As $b\ge2$ and $2\sinh(x/2)\ge x$, the integrand lies between
zero and $x$. Its omitted endpoint integral is therefore at most
$\epsilon^2/2$. Subtracting this upper bound from the expression
for $\log B$ gives a certified lower bound $\log B_-$.

Arb ball arithmetic, with exact rational inputs and thresholds,
certifies
\begin{gather*}
 B_->\frac{21046}{1000},\qquad f_{81}>\frac{472}{1000},\\
 \exp\!\left(\log B_-+\frac{f_{81}-136/5}{240}\right)
       >\frac{18828}{1000},\qquad
 3^{76/80}5^{94/80}<\frac{18818}{1000}.
\end{gather*}
For orientation, the two last enclosures are respectively
$18.8285116161758712974\ldots$ and
$18.8171976695261105380\ldots$; the proof uses the rational
inequalities. The explicit-formula lower bound for $L$ exceeds
its established root discriminant, a contradiction.
\end{proof}

\begin{corollary}[A ray-class proof of source dominance]
\leavevmode\clubpenalty=10000\relax\label{cor-fermat-mixed-quintic-ray-source}\ignorespaces
The map $G_{\Q_3}\to\Gamma_5$ is surjective.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-046}\ignorespaces
By the Frattini criterion it is enough to exclude a nontrivial cyclic
cubic extension of $K$, unramified outside $3,5$, and split at its
prime above three. Such an extension is unramified at three and
has at most tame conductor exponent one at the unique prime
$\mathfrak q\mid5$. Its group is a quotient of the ray class group
modulo $\mathfrak q$. The residue group is $\mathbb F_{25}^{\times}$,
whose three-primary part has order three. The global unit $\zeta_3$
reduces to an element of that exact order, so the ray-class exact
sequence and Proposition~\ref{prop-fermat-mixed-quintic-three-class} leave no
three-primary quotient. The local decomposition at three already
surjects onto $\operatorname{Gal}(K/\Q)$ by
Proposition~\ref{prop-fermat-mixed-a5-residual}; the full source surjection follows.
\end{proof}

\subsection{The septic three-division field and its ray characters}

\begin{lemma}[Split-at-three ray classes]
\leavevmode\clubpenalty=10000\relax\label{lem-fermat-mixed-septic-ray-gate}\ignorespaces
Let $K/\mathbb Q$ be Galois and contain $\mu_3$.
Suppose it has one prime $\mathfrak p$ above $3$, with
$(3)=\mathfrak p^e$ and $3\nmid e$, and exactly two primes
$\mathfrak q_1,\mathfrak q_2$ above $7$, each of residue
degree two.  Put $S=\{v:v\mid21\}$.
Then
\[
 \ker\bigl(H^1(G_{K,S},\mathbb F_3)
       \longrightarrow H^1(K_{\mathfrak p},\mathbb F_3)\bigr)
 \simeq\operatorname{Hom}(\operatorname{Cl}(K),\mathbb F_3).
\]
In particular, the local group at $3$ surjects onto the
maximal pro-$3$ extension unramified outside $S$ if and
only if $\operatorname{Cl}(K)[3]=0$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-047}\ignorespaces
A character in the kernel cuts out a cyclic cubic extension
unramified at $3$, split at $\mathfrak p$, and unramified
outside the two primes over $7$.  Its possible ramification
there is tame, so its conductor divides
$\mathfrak m=\mathfrak q_1\mathfrak q_2$.
Class field theory identifies these characters with the
characters of the ray class group modulo $\mathfrak m$,
quotiented by the class of $\mathfrak p$.
The relevant exact sequence is
\[
 \mathcal O_K[1/3]^\times\longrightarrow
 (\mathcal O_K/\mathfrak m)^\times\longrightarrow
 C_{\mathfrak m}^{\{\mathfrak p\}}\longrightarrow
 \operatorname{Cl}(\mathcal O_K[1/3])\longrightarrow0.
\]
Each residue field is $\mathbb F_{49}$, whose multiplicative
group has three-primary part of order three.  The two
primes restrict to the distinct primes of
$\mathbb Q(\zeta_3)$ above $7$: otherwise the Galois action
on primes and the existence of both restrictions would
give more than two primes in $K$.
Choose the common generator $2$ of the order-three subgroup
in $\mathbb F_7^\times$ inside each residue field.
The three-primary projection of $\zeta_3$ has coordinate
vectors $(1,2)$ or $(2,1)$; that of the rational
$S$-unit $3$ has equal nonzero coordinates, because
$3^{16}=4$ in $\mathbb F_7$.
These two vectors are linearly independent over $\mathbb F_3$.
Thus the images of $\mu_3$ and $3$ generate the entire
three-primary residue group.
The three-primary part of $C_{\mathfrak m}^{\{\mathfrak p\}}$
therefore equals that of
$\operatorname{Cl}(\mathcal O_K[1/3])$.
Finally $[\mathfrak p]$ has order dividing $e$, which is
prime to three.  Removing $\mathfrak p$ does not change
the three-primary class group, proving the isomorphism.
The last assertion is the Frattini criterion for a
pro-$3$ group, as in the quintic residual-source proof.
\end{proof}

\begin{proposition}[Residual data and the class-group reduction]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-mixed-septic-residual-gate}\ignorespaces
Let $A_7=\operatorname{Jac}(v^2+v=u^7)$,
$F=\mathbb Q(\zeta_7)$, and $K=\mathbb Q(A_7[3])$.
Then $K$ satisfies the hypotheses of
Lemma~\ref{lem-fermat-mixed-septic-ray-gate}, with $e=56$.
More precisely,
\[
 [K:\mathbb Q]=336,\quad\operatorname{Gal}(K/F)=C_{56},
 \quad |D_K|=3^{330}7^{380}.
\]
At $3$ there is one prime with $(e,f)=(56,6)$.
At $7$ there are two primes, each with $(e,f)=(84,2)$.
If $H=C_7\subset C_{56}$ and $K_0=K^H$, then
\[
 [K_0:\mathbb Q]=48,\qquad |D_{K_0}|=3^{42}7^{44},
 \qquad\operatorname{Cl}(K_0)[3]=0.
\]
The $H$-invariant part of the localization kernel for $K$
is zero.  Its possible remaining part has
$\mathbb F_3$-dimension divisible by six; its vanishing
is exactly the condition
$\operatorname{Cl}(K)[3]=0$.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~3.12(2), author p.~16]{fer-ShuExpanded2021}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-048}\ignorespaces
The same CM endomorphism argument as for $A_5$ gives
$F,\mathbb Q(\zeta_3)\subset K$.
The prime $3$ is inert in $F$, and the residual module is
one dimensional over $\mathbb F_{729}$.
Polarization bounds the $G_F$-image by
$\{a:a^{28}\in\mathbb F_3^\times\}=C_{56}$.
The differential type is $\{1,2,3\}$, with reflex
$\{1,4,5\}$; local CM reciprocity at the good prime
$3$ gives the power $-(1+3^4+3^5)=-325$.
Since $\gcd(325,728)=13$, its image has order $56$.
Thus local inertia fills the global $G_F$-image, and
the local decomposition group at $3$ has order
$56\cdot6=336$, the whole global group.

\citet[Proposition~3.12(2), author p.~16]{fer-ShuExpanded2021}, applied
to $(r,s,t,\delta)=(1,1,5,1)$, gives conductor $\lambda_7^2$.
His Equation~(3.14) on that page expresses the local
unit character as the product of a seventh-power
Hilbert-symbol character and a quadratic character of
conductor one.  The exact conductor two makes the
order-seven factor nontrivial.  Thus the unit image is
$\mu_{14}$, retaining its order modulo three, and
$e_7(K/F)=14$.

For the residue degree, take $\lambda=1-\zeta_7$.
The global reciprocity formula on the principal idele
$\lambda$ shows that its local character at $7$, modulo
inertia, is the reflex product
\[
 \alpha=(1-\zeta_7)(1-\zeta_7^4)(1-\zeta_7^5)
       \quad\text{in }\mathbb F_{729}^{\times},
\]
up to inversion and coefficient conjugation.
Indeed all other finite unit factors are trivial by
good reduction, while the local-three factor is the
inverse reflex norm.
In the field
$\mathbb F_3[z]/(z^6+z^5+z^4+z^3+z^2+z+1)$, direct
reduction gives
\[
 \alpha^2=-z^3,\qquad \alpha^{14}=-1,\qquad
 \alpha^{28}=1.
\]
Hence its class modulo $\mu_{14}$ has order two.
Therefore $f_7=2$, and the number of primes is
$336/(84\cdot2)=2$.
In particular the prime above $7$ is \emph{not} unique.

The conductor--discriminant calculation has fifty-five
nontrivial characters of conductor exponent one at
$3$, whose prime norm in $F$ is $3^6$.
At $7$, forty-eight characters have conductor exponent
two, four have exponent one, and three nontrivial
characters are unramified.  As $|D_F|=7^5$, this gives
\[
 |D_K|=7^{5\cdot56}\,3^{6\cdot55}\,7^{2\cdot48+4}
       =3^{330}7^{380}.
\]
The corresponding quotient $K_0/F$ has degree eight,
inertia of order two at $7$, and gives
$|D_{K_0}|=3^{42}7^{44}$.
The stronger class-number-one assertion in
Corollary~\ref{cor-fermat-mixed-septic-auxiliary-class-one} below proves
the required three-class vanishing, using only this
discriminant and the explicit-formula test function used above.

The field $K_0$ has the same two residue-degree-two
primes above $7$ and one prime of ramification index
eight above $3$.  Lemma~\ref{lem-fermat-mixed-septic-ray-gate}
therefore makes its entire split-at-three localization
kernel zero.  Inflation--restriction through the
degree-seven extension $K/K_0$, together with local
restriction of degree seven, identifies this with the
$H$-invariant kernel for $K$.
Finally $\Phi_7$ is irreducible over $\mathbb F_3$,
since $3$ has order six modulo seven.  All nontrivial
$\mathbb F_3[C_7]$-constituents have dimension six.
The earlier ray-class lemma identifies their possible
sum with the remaining three-class-group gate.
\end{proof}

\begin{corollary}[The auxiliary class number]\leavevmode\clubpenalty=10000\relax\label{cor-fermat-mixed-septic-auxiliary-class-one}\ignorespaces
For the degree-$48$ field $K_0$ above, one has $h(K_0)=1$.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-049}\ignorespaces
If its class number were greater than one, its Hilbert class
field would be a totally complex field of degree $d\ge96$
with the same root discriminant
$3^{7/8}7^{11/12}$. Use the kernel of
Proposition~\ref{prop-fermat-mixed-quintic-three-class} with $b=51/5$,
and discard every nonnegative prime contribution. The
unconditional explicit formula gives
\[
 \operatorname{rd}\ge B\exp\!\left(-\frac{136}{5d}\right),
 \qquad d\ge96.
\]
The endpoint and tail bounds for $B$ are exactly those already
specified there. Re-evaluating that integral with $192$-bit
ball arithmetic gives the rational certified inequalities
\[
 B\exp(-17/60)>\frac{1585}{100},
 \qquad 3^{7/8}7^{11/12}<\frac{1557}{100}.
\]
The lower bound increases with $d$. The incompatible bounds
exclude the Hilbert class field and prove the assertion.
The calculation does not compute the class group of $K$ or that of
the degree-$56$ field $M$ introduced below.
\end{proof}

\subsection{The whole septic geometric action}

Put $F=\mathbb Q(\zeta_7)$ and $F_0=\mathbb Q(\sqrt{-7})$,
and write $H=\operatorname{Gal}(F/F_0)=\{1,2,4\}$.
Let
\[
 A=\operatorname{Jac}(v^2+v=u^7),\qquad
 B=\operatorname{Jac}(y^7=x(1-x)^2),
\]
and let $E$ be the elliptic curve
$y^2+xy=x^3-x^2-2x-1$ of conductor $49$ and CM by
$\mathcal O_{F_0}$.  Its discriminant is $-7^3$ and
its $j$-invariant is $-3375$.
The substitution $(x_0,y_0)=(x-2,2y+x)$ gives
$y_0^2=4x_0^3+21x_0^2+28x_0$, the classical quotient in
\citet[Eq.~(2.10), pp.~68--69]{fer-Elkies1998}.
All character comparisons below are made over $F$.
No rational splitting $B\sim E^3$ is asserted.

\begin{lemma}[Two distinct norm operations]
\leavevmode\clubpenalty=10000\relax\label{lem-fermat-mixed-septic-cm-comparison}\ignorespaces
Let $\eta_A,\eta_B$ be the Jacobi Hecke characters over
$F$ for the triples $(1,1,5)$ and $(1,2,4)$, and let
$\eta_E$ be the CM Hecke character over $F_0$, choosing
the one of its two embeddings compatible with $H$.
Define
\[
 \eta_E^F(\mathfrak a)=
 \eta_E(N_{F/F_0}^{\mathrm{ideal}}\mathfrak a),\qquad
 \nu(\mathfrak a)=N_{F/\mathbb Q}\mathfrak a.
\]
Then, on ideals prime to $7$,
\[
 \eta_B=\eta_E^F,\qquad
 N_{F/F_0}^{\mathrm{coefficient}}(\eta_A)
       =\nu\,\eta_E^F.
 \tag{$\dagger$}\label{eq-fermat-mixed-septic-character-identities}
\]
The superscripts distinguish the norm of the input ideal
from the norm of a character value. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~3.12(1), author p.~16]{fer-ShuExpanded2021}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-050}\ignorespaces
The class number of $F$ is one.  Indeed, Minkowski's
bound is less than five, while primes above $2$ have
norm eight and primes above $3$ have norm $3^6$.
There is no nontrivial ideal of norm at most four.

For $A$, the reflex infinity type is
$R=\{1,4,5\}$; for $B$, it is $H=\{1,2,4\}$.
The latter is exactly the infinity type of $\eta_E^F$.
The CM character of $E/F_0$ has conductor the prime
above seven: the induction conductor formula is
$49=7\cdot7$.
Its local unit character is the nontrivial quadratic
residue character.  Pullback through the degree-three
totally ramified extension $F/F_0$ preserves that
quadratic unit character.

For $B$, \citet[Proposition~3.12(1), author p.~16]{fer-ShuExpanded2021} applies because
\[
 1^1 2^2(4-7)^4=324,\qquad
 \frac{324^6-1}{7}\equiv0\pmod7.
\]
Thus $\eta_B$ has conductor exponent one at seven.
Equation~(3.14) expresses its unit character as a
seventh-power Hilbert-symbol character times the
quadratic character of conductor one.
The order-seven factor is trivial on units in the
conductor-one case.  Hence its unit character is
the same quadratic character as that of $\eta_E^F$.
Both characters are unramified away from seven.
Their quotient therefore has trivial infinity type
and is unramified at every finite place.  It is a
finite ideal-class character, so class number one
makes it trivial.  This proves the first identity.

For the second identity, the coefficient norm
multiplies the three coefficient conjugates indexed
by $H$.  Of the elements of $R$, two lie in $H$ and
one in its other coset.  Its infinity type is
therefore twice $H$ plus once $-H$.
Dividing by the ideal norm character $\nu$, whose
infinity type is once each of the six embeddings,
leaves exactly the type $H$ of $\eta_E^F$.

At seven, the finite unit character of $\eta_A$
has image $\mu_{14}$.  Coefficient norm to $F_0$
kills $\mu_7$, since $1+2+4=7$, and sends $-1$
to $-1$.  It therefore leaves precisely the same
quadratic unit character.  The character $\nu$ is
unramified on units.  Away from seven all characters
are unramified.  The quotient of the two sides of
the second identity is again an everywhere-unramified
finite ideal-class character of $F$, hence trivial.
\end{proof}

\begin{lemma}[The integral septic isogeny]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-mixed-septic-seven-isogeny}\ignorespaces
The five cyclic quotient maps of $X_7$ induce homomorphisms
$\Phi:J_7\to A^3\times B^2$ and $\Psi:A^3\times B^2\to J_7$
such that $\Phi\Psi=[7]$ and $\Psi\Phi=[7]$. Consequently
\[
 T_3J_7\simeq(T_3A)^{\oplus3}\oplus(T_3B)^{\oplus2}
\]
integrally and $G_\Q$-equivariantly.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-051}\ignorespaces
For $a=1,\ldots,5$, use the quotient curve
$C_a:y^7=x(1-x)^a$ and the rational morphism determined by
\[
 x=-X^7/Z^7,\qquad y=(-1)^{a+1}XY^a/Z^{a+1}.
\]
Its geometric deck subgroup in $\mu_7^2$ is
$H_a=\{(\zeta_7^u,\zeta_7^v):u+av=0\}$.
The thirty characters occurring in $H^1(X_7)$ are the pairs
$(i,j)$ with $i,j,i+j\ne0$ modulo seven. They partition into
the five lines $j=ai$ just listed. The triples for $a=1,3,5$
are equivalent to $(1,1,5)$ by coordinate permutations and
scaling all exponents by a unit modulo seven; those for
$a=2,4$ are equivalent to $(1,2,4)$. The resulting monomial
changes of cyclic coordinates are defined over $\Q$, so
the product of their Jacobians is $A^3\times B^2$.

Let $f_a$ denote these quotient maps. The trace identity gives
$f_a^*f_{a,*}=\sum_{h\in H_a}h$ on $J_7$ and
$f_{a,*}f_a^*=[7]$ on $\Jac(C_a)$. On a character line the
first operator is seven if the line is fixed by $H_a$ and
zero otherwise. Thus $f_{a,*}f_b^*=0$ for $a\ne b$, and
$\sum_a f_a^*f_{a,*}=[7]$. These identities on a rational
Tate module are identities of homomorphisms of abelian varieties,
by faithfulness of that realization. Taking the product of
the pushforwards and the sum of the pullbacks proves both
composition formulas. Since seven is a unit in $\Z_3$, they
give the asserted integral Tate-module isomorphism.
\end{proof}

\begin{proposition}[All compact residual factors are controlled]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-mixed-whole-septic-action}\ignorespaces
Let $K=\mathbb Q(A[3])$.  Then $E[3]$ is rational over
$K$, and the image of $G_K$ on the rational $3$-adic
Tate module of the degree-seven Fermat Jacobian is
pro-$3$.  Consequently, with a standard unit tangent,
the actual action of $G_K$ on the entire geometric
pro-$3$ group $N_7$ has pro-$3$ image.
The same is true for $N_{7\cdot3^r}$, $r\ge0$.
All these actions are unramified outside $\{3,7\}$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-052}\ignorespaces
On $G_F$, the second identity in
\eqref{eq-fermat-mixed-septic-character-identities} gives the
$3$-adic character identity
\[
 \rho_{E,3}=
 \chi_3^{-1}N_{F_3/(F_0)_3}^{\mathrm{coefficient}}(\rho_{A,3}),
\]
up to the harmless choice of the conjugate CM embedding.
The field $K$ contains $F$ and $\mu_3$.
On $G_K$, both $\rho_{A,3}$ and $\chi_3$ are congruent
to one modulo three, so the same is true of
$\rho_{E,3}$.  Thus $E[3]\subset E(K)$.
The images on $T_3A$ and $T_3E$ over $G_K$ are pro-$3$.

Lemma~\ref{lem-fermat-mixed-septic-seven-isogeny} gives the decomposition
of $V_3J_7$ into three copies of $V_3A$ and two of $V_3B$.
After restriction to $G_F$, the first character
identity in \eqref{eq-fermat-mixed-septic-character-identities}
identifies $V_3B$ with three copies of $V_3E$:
the six coefficient embeddings yield three copies
of each of the two $F_0$-embeddings.
Hence $V_3J_7|_{G_K}$ has pro-$3$ image.
This topological property does not depend on the
choice of a stable integral lattice.

The boundary of the Fermat curve consists of three
copies of $\mu_7$.  Since $K$ contains both $\mu_7$
and $\mu_3$, the boundary modulo three is trivial
over $G_K$.  The compact and boundary terms show
that the image on $N_7/\Phi(N_7)$ is a three-group.
The automorphism kernel over the Frattini quotient
is pro-$3$, proving the assertion for the full $N_7$.

Finally $U_{7\cdot3^r}\to U_7$ is a genuine geometric
three-power cover.  Compatible unit tangents,
$u_7=u_{7\cdot3^r}^{3^r}$, identify the upstairs group
with an arithmetic-stable open subgroup, so the
action statement passes upstairs.  Good logarithmic
reduction of the pair and the extending tangent
give unramified actual action outside $\{3,7\}$.
\end{proof}

\subsection{An explicit description of the septic residual field}

Let $A=\operatorname{Jac}(v^2+v=u^7)$,
$F=\mathbb Q(\zeta_7)$, $\lambda=1-\zeta_7$, and
$E:y^2+xy=x^3-x^2-2x-1$.
Retain the residual field and character calculations of the
preceding septic lemmas: $K=\mathbb Q(A[3])$ contains $F$,
$\operatorname{Gal}(K/F)=C_{56}$, its conductor divides
$(3)\lambda^2$, and the coefficient-norm identity controls
$E[3]$.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-fermat-mixed-explicit-septic-field}\ignorespaces
There is an equality of subfields of an algebraic closure of
$\mathbb Q$,
\[
 K=\mathbb Q\bigl(\zeta_7,\sqrt[7]{3},E[3]\bigr).
\]
Its degree is $336$.  The intermediate field fixed by the
normal subgroup of order seven is
$F(E[3])$, of degree $48$ over $\mathbb Q$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-053}\ignorespaces
On the residual coefficient field $\mathbb F_{3^6}$, the
coefficient norm to $\mathbb F_{3^2}$ is $a\mapsto a^{91}$.
Polarization identifies the mod-three cyclotomic character
on $C_{56}$ with $a\mapsto a^{28}$.  The character identity
for $E$ therefore gives $a\mapsto a^{91-28}=a^7$ on
$C_{56}$.  Thus $F(E[3])/F$ is precisely its degree-eight
subextension.

The seven-primary part of the ray class group of $F$ for
the modulus $(3)\lambda^2$ has order at most seven.
Indeed, $F$ has class number one.  The seven-primary parts
of $(\mathcal O_F/(3))^\times$ and
$(\mathcal O_F/\lambda^2)^\times$ are each cyclic of
order seven.  The global group $\mu_7$ maps nontrivially
to both factors: reduction at three preserves order seven,
and $\zeta_7=1-\lambda$ is nontrivial modulo $\lambda^2$.
The quotient of these two local factors by its diagonal
image has order seven.  Further global units can only
make the ray quotient smaller.  The degree-seven
subextension of $K/F$ shows that it is not smaller.
There is consequently a unique cyclic extension of degree
seven with conductor dividing this modulus.

We verify directly that $F(\sqrt[7]{3})$ has this conductor.
It has degree seven, since the valuation of $3$ at the
unique prime over three is one.  It is cyclic because
$\mu_7\subset F$.  At three it is totally and tamely
ramified of degree seven, and hence has conductor exponent
one.  It is unramified at primes other than three and seven
by the Kummer equation.

At seven put $\alpha=\sqrt[7]{3}$ and $\beta=\alpha-3$.
The polynomial
\[
 (T+3)^7-3
\]
is Eisenstein over $\mathbb Q_7$: all its nonleading
coefficients are divisible by seven and
$v_7(3^7-3)=1$.  Thus
$L_7=\mathbb Q_7(\alpha)$ is totally ramified of degree
seven with $\mathcal O_{L_7}=\mathbb Z_7[\beta]$.
Its different has exponent seven, since the derivative
is $7\alpha^6$ and $\alpha$ is a unit.

Let $F_7=\mathbb Q_7(\zeta_7)$ and
$M_7=F_7L_7$.  The coprime totally ramified degrees six
and seven give $[M_7:\mathbb Q_7]=42$ and
$e(M_7/L_7)=6$.  This last extension is tame, with
different exponent five.  Transitivity of the different
therefore gives
\[
 d(M_7/\mathbb Q_7)=5+6\cdot7=47,
 \qquad
 d(M_7/F_7)=47-7\cdot5=12.
\]
For a cyclic degree-seven extension, all six nontrivial
characters have the same conductor and the
conductor--discriminant formula gives their common
conductor exponent $12/6=2$.
This proves the required local conductor at $\lambda$.

The uniqueness from the ray group now identifies
$F(\sqrt[7]{3})$ with the degree-seven subextension of
$K/F$.  Its degree is coprime to that of $F(E[3])/F$,
so their compositum is $K$.  The degree assertions
follow from $6\cdot7\cdot8=336$.
\end{proof}

\begin{corollary}[The split residual group]\leavevmode\clubpenalty=10000\relax\label{cor-fermat-mixed-septic-residual-group}\ignorespaces
The full residual Galois group is
\[
 \operatorname{Gal}(K/\Q)\simeq C_{56}\rtimes_3 C_6,
\]
where a generator of $C_6$ acts on $C_{56}$ by cubing.
In particular the extension by $\operatorname{Gal}(F/\Q)$ splits.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~5.1, pp.~483--484]{fer-Lombardo2017}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-054}\ignorespaces
Put $T=\Q(E[3])$ and $F_0=\Q(\sqrt{-7})$.
The CM endomorphism action on $E[3]$ shows that $F_0\subset T$.
At the good prime three, which is inert in $F_0$, the local
CM reciprocity formula gives the full scalar inertia
$\mathbb F_9^\times=C_8$: the rank-one CM reflex norm is the
identity. Hence $\operatorname{Gal}(T/F_0)=C_8$.
Complex conjugation has order two and acts on this scalar
group by cubing, so $\operatorname{Gal}(T/\Q)=C_8\rtimes_3 C_2$.
These uses of good-prime reciprocity are the same
all-units formula as in \citet[Theorem~5.1, pp.~483--484]{fer-Lombardo2017}.

The field $F(\sqrt[7]{3})$ has group $C_7\rtimes_3 C_6$:
the lift sending $\zeta_7$ to $\zeta_7^3$ and fixing the
chosen real seventh root has order six. Its intersection
with $T$ is precisely $F_0$, since both fields contain $F_0$
and their degrees are $42$ and $16$. Their compositum is
$K$ by Proposition~\ref{prop-fermat-mixed-explicit-septic-field}.
Its Galois group is therefore the fiber product of these
two split groups over $C_2=\operatorname{Gal}(F_0/\Q)$.
Pairing the indicated order-six lift with complex conjugation
in the second factor gives an order-six lift in the fiber
product. It acts by cubing on both $C_7$ and $C_8$,
and therefore on $C_7\times C_8=C_{56}$. This proves the claim.
\end{proof}

\paragraph{An explicit polynomial specification.}
The three-division polynomial of $E$ is
\[
 f(X)=3X^4-3X^3-12X^2-12X-1.
\]
For $Z=2y+x$, put $g(X)=4X^3-3X^2-8X-4$.
An exact resultant computation gives
\[
 R(Z)=\operatorname{Res}_X(f(X),Z^2-g(X))
 =27Z^8-1323Z^6+6174Z^4-117649.
\]
The preceding subresultant is
\[
 (-36Z^4+1323Z^2-4116)X
       +9Z^4+588Z^2+1029.
\]
Its $X$-coefficient is coprime to $R(Z)$, so it recovers
$x$ from each root $z$, and then $y=(z-x)/2$.
It follows that $\mathbb Q(E[3])$ is the splitting
field of $R$.  Thus $K$ is explicitly the splitting
field of
\[
 (T^7-3)\bigl(27T^8-1323T^6+6174T^4-117649\bigr).
\]

\subsection{Descent of the septic class group to degree fifty-six}

Let $E:y^2+xy=x^3-x^2-2x-1$, let
$\alpha=\sqrt[7]{3}$ be real, and put
\[
 K=\mathbb Q(\zeta_7,\alpha,E[3]),\qquad
 L=\mathbb Q(\alpha,E[3]).
\]
Let $c$ be complex conjugation in this fixed embedding and
write $K'=K^{\langle c\rangle}$ and
$M=L^{\langle c\rangle}$.
We shall verify $[L:\mathbb Q]=112$ and
$D_L=3^{110}7^{124}$ as part of the argument.
The preceding field calculations give $[K:\mathbb Q]=336$ and
$\operatorname{Cl}(K_0)[3]=0$ for the degree-$48$
field $K_0=K^{C_7}=\mathbb Q(\zeta_7,E[3])$.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-fermat-mixed-septic-degree56}\ignorespaces
Let $z$ be either real root of
\[
 R(Z)=27Z^8-1323Z^6+6174Z^4-117649.
\]
Then
\[
 M=\mathbb Q(z,\alpha),\qquad [M:\mathbb Q]=56,
 \qquad \operatorname{sign}(M)=(2,27),
 \qquad D_M=-3^{55}7^{62}.
\]
Moreover
\[
 \operatorname{Cl}(K)[3]=0
 \quad\Longleftrightarrow\quad
 \operatorname{Cl}(M)[3]=0.
\]

\end{proposition} \sourcecredit{The inputs are \citet[Theorem~5.1]{fer-Lombardo2017}; \citet[Theorem~1, author p.~1]{fer-Lemmermeyer2013}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-055}\ignorespaces
Put $T=\Q(E[3])$ and $F_0=\Q(\sqrt{-7})$.
The CM action embeds $\mathcal O_{F_0}/3=\mathbb F_9$ in
$\operatorname{End}(E[3])$, making $E[3]$ a rank-one module.
The nontrivial automorphism of $F_0$ acts nontrivially on this
endomorphism field, so $F_0\subset T$. Thus
$\operatorname{Gal}(T/F_0)$ is a subgroup of $\mathbb F_9^\times$.
At the good prime three the CM type has one embedding; its
reflex norm on local units is the identity. The local CM reciprocity
formula of \citet[Theorem~5.1]{fer-Lombardo2017} therefore gives the full
scalar group $\mathbb F_9^\times$ as inertia. Consequently
$[T:\Q]=16$, there is one prime over three with $(e,f)=(8,2)$,
and the scalar subgroup acts transitively on the eight nonzero
three-torsion points.

The valuation of $3$ in $T$ is eight, prime to seven, so
$T(\alpha)/T$ has degree seven. This proves $[L:\Q]=112$
and $[K:L]=3$. The latter extension is cyclic and unramified at
three, since the inertia group of $K/\Q$ there has order $56$.
At seven its cubic group lies in decomposition (which has index
two) and then in inertia (whose residue quotient has order two).
Thus both seven-primes are tamely ramified of degree three.
Their residue degrees in $L$ are two, so their contributions to
$N_{L/\Q}\mathfrak d_{K/L}$, the relative discriminant norm, multiply to $7^8$.
The discriminant tower formula gives
\[
 3^{330}7^{380}=D_L^3\,7^8,
 \qquad D_L=3^{110}7^{124}.
\]

First we compare $K'$ and $M$.  The cyclic subgroup
$\operatorname{Gal}(K/L)$ has order three; it fixes
$\alpha$ and $E[3]$ and acts on $\zeta_7$ by a power
of $\zeta_7\mapsto\zeta_7^2$.  It commutes with $c$,
as is checked on these three generators.  Thus $K'/M$
is cyclic of degree three.

The two primes above seven in $K$ are interchanged
by $c$: they are already distinguished by the two
embeddings of $\mu_3$, which lies in $\mathbb Q(E[3])$.
Their contractions to $L$ are likewise interchanged.
Consequently $K'$ and $M$ each have exactly one prime
above seven.  The respective local ramification and
residue indices are $(84,2)$ and $(28,2)$, so that
this prime is totally and tamely ramified in $K'/M$.
At three the cyclic cubic extension is unramified:
inertia in $K/\mathbb Q$ has order $56$, prime to
three.  There is no ramification at other finite
primes, and a cyclic cubic extension cannot ramify
at infinity.  Hence precisely one prime ramifies
in $K'/M$.

Chevalley's ambiguous class number formula, as stated
by \citet[Theorem~1, author p.~1]{fer-Lemmermeyer2013}, now reads
\[
 \bigl|\operatorname{Cl}(K')^{\operatorname{Gal}(K'/M)}\bigr|
 =\frac{h_M}{
 [\mathcal O_M^\times:
  \mathcal O_M^\times\cap N_{K'/M}(K')^\times]}.
\]
The denominator is a power of three, since the cube of every base
unit is a norm. If $3\nmid h_M$,
integrality forces it to have three-adic valuation zero,
so the fixed class group has no three-primary part.
A nonzero finite abelian three-group with an action of
$C_3$ has nonzero fixed elements: on its subgroup
killed by three, $(\sigma-1)^3=0$.  Therefore
$\operatorname{Cl}(K')[3]=0$.

Conversely, the norm from $\operatorname{Cl}(K')$ to
$\operatorname{Cl}(M)$ is surjective.  Indeed, the
cyclic cubic extension ramifies at seven, and hence
intersects the Hilbert class field of $M$ trivially.
Base change of that Hilbert class field and Artin
reciprocity identify the resulting surjection with
the ideal-class norm.  This proves
\[
 \operatorname{Cl}(K')[3]=0
 \quad\Longleftrightarrow\quad
 \operatorname{Cl}(M)[3]=0.
\]

We next compare $K$ and $K'$.  Since two is invertible
on finite three-groups, extension and norm identify
the three-primary class group of $K'$ with the
$c$-invariants of that of $K$.
If $\operatorname{Cl}(K')[3]=0$, then $c$ acts as
$-1$ on $V=\operatorname{Cl}(K)[3]$.
For $g$ in the normal subgroup $C_7$ of
$\operatorname{Gal}(K/\mathbb Q)$, the explicit Kummer
description gives $cgc^{-1}=g^{-1}$.  Since $c$
acts as a scalar on $V$, the actions of $g$ and
$g^{-1}$ on $V$ are equal.  Their common action has
order dividing both two and seven and is therefore
trivial.  Thus $V=V^{C_7}$.

Prime-to-three extension and norm identify these
$C_7$-invariants with $\operatorname{Cl}(K_0)[3]$,
which has already been proved zero.  Hence $V=0$.
The converse follows immediately from the quadratic
norm and extension maps.  Combining this with the preceding equivalence
proves the claimed equivalence.

For the field description, the degree-$16$ Galois
group of $\mathbb Q(E[3])$ acts transitively on its
eight nonzero three-torsion points.  A nonzero real
point is fixed by $c$, so its degree-eight point
field is exactly $\mathbb Q(E[3])^{\langle c\rangle}$.
The previous division-polynomial and subresultant
calculation shows that $z=2y+x$ generates this point
field and has polynomial $R$.
Adjoining the real root $\alpha$ gives degree
$8\cdot7=56$, because the two degrees are coprime.
The resulting field is contained in $M$ and has
its full degree, so they coincide.
There are exactly two nonzero real three-torsion
points and the ordinate coordinate is injective
on these eight points.  Thus the point field has
two real embeddings.  The pure degree-seven field
has one real embedding, giving signature $(2,27)$
for their compositum.

Finally $L/M$ is unramified at finite places.
At seven its two primes are interchanged by $c$.
At three $c$ acts nontrivially on the unramified
quadratic subfield $\mathbb Q_3(\sqrt{-7})$, and
so is outside inertia.  All other finite primes
are already unramified.  The discriminant tower
formula therefore gives $D_L=D_M^2$.
The signature supplies the negative sign, proving
$D_M=-3^{55}7^{62}$.
\end{proof}

\subsection{The septic class group from the order-seven action}

We first work over the larger field $K$. If there is any
three-primary part, the action of the order-seven subgroup forces
an elementary abelian unramified extension of degree at least $3^6$.
To rule it out we use the statement of 7 December 2026 on Dedekind
zeta functions of L.~Alp\"oge and an anonymous collaborator with Claude
\cite[\texttt{ExtendedRiemannHypothesis.lean}]{Alpoge2026Statements}.
For a proof over $M$ by a different estimate see
Section~\ref{sec-iiib-seven-ideals}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-fermat-mixed-septic-three-class}\ignorespaces
For the degree-$56$ field $M$ of
Proposition~\ref{prop-fermat-mixed-septic-degree56},
\[
 \operatorname{Cl}(M)[3]=0.
\]
\end{proposition} \sourcecredit{The inputs are \citet[\texttt{ExtendedRiemannHypothesis.lean}]{Alpoge2026Statements}; \citet[V, Theorem~3.5, pp.~158--159]{fer-MilneCFT2020}; \citet[equation~(2.3), p.~122]{fer-Odlyzko1990}; \citet[\S2]{fer-Johansson2018}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-056}\ignorespaces
\emph{Exact theorem input.}\quad 
The theorem of L.~Alp\"oge and an anonymous collaborator
\citep[\texttt{ExtendedRiemannHypothesis.lean}]{Alpoge2026Statements} gives,
for every number field \(L\), an entire
function \(Z_L\) agreeing with \((s-1)\zeta_L(s)\) for
\(\operatorname{Re}s>1\), and every zero of \(Z_L\) with positive
real part has real part \(1/2\). By uniqueness of analytic
continuation, every nontrivial zero of the usual Dedekind zeta
function therefore lies on the critical line. This is the precise
consequence used below. For the argument relating the formal
statement to the zeta function see Chapter~\ref{ch:analytic-base}.

\emph{Class field and the six-dimensional constituent.}\quad 
Set \(K=\mathbb Q(A_7[3])\), with
\(A_7=\operatorname{Jac}(v^2+v=u^7)\), and let \(K_0\) be the
fixed field of the order-seven subgroup \(H\) of
\(\operatorname{Gal}(K/\mathbb Q(\zeta_7))\). Proposition~\ref{prop-fermat-mixed-septic-residual-gate} and
Corollary~\ref{cor-fermat-mixed-septic-auxiliary-class-one} give
\[
 [K:\mathbb Q]=336,\qquad
 |D_K|=3^{330}7^{380},\qquad h(K_0)=1.
\]
The last equality has its own unconditional explicit-formula proof,
with a fresh interval control. We can therefore treat the class group of $K$ directly,
before applying the equivalence with the degree-$56$ field.

Suppose that the finite group
\(C=\operatorname{Cl}(K)\{3\}\) were nonzero. If \(c\in C^H\),
the extension and norm maps on ideal classes give
\[
 7c=\sum_{\sigma\in H}\sigma(c)
     =j\bigl(N_{K/K_0}c\bigr)=0,
\]
since \(h(K_0)=1\). Multiplication by seven is an automorphism of
\(C\), so \(C^H=0\). Taking invariants is exact for an order-seven
group on finite three-primary modules: the averaging projector is
\(7^{-1}\sum_{\sigma\in H}\sigma\). Thus
\((C/3C)^H=0\).

The order of \(3\) modulo \(7\) is six. Accordingly
\(\Phi_7\) is irreducible over \(\mathbb F_3\), and every
nontrivial irreducible \(\mathbb F_3[H]\)-module has dimension six.
Maschke's theorem, or the factorization
\(X^7-1=(X-1)\Phi_7(X)\) into distinct factors, now gives
\[
 \dim_{\mathbb F_3}(C/3C)\ge6.
\]
The maximal elementary abelian unramified three-extension \(L/K\)
therefore exists by class field theory
\citep[V, Theorems~3.5--3.6 and Example~3.9, pp.~158--159]{fer-MilneCFT2020} and has degree at least \(3^6\). Since \(K\) is totally
complex, \(L\) is totally complex, and
\[
 d=[L:\mathbb Q]\ge336\cdot3^6=244944,
 \qquad
 \operatorname{rd}(L)=\operatorname{rd}(K)
       =3^{330/336}7^{380/336}<27.
\]

\emph{An explicit admissible kernel.}\quad 
Let \(g(t)=1+\cos(\pi t)\) for \(|t|\le1\) and zero otherwise.
Its normalized autocorrelation is the even function
\[
 H(t)=\frac13\int_{\mathbb R}g(u)g(u-t)\,du,
\]
supported on \([-2,2]\). On \(0\le t\le2\), direct integration
gives
\[
 H(t)=\frac{(2-t)(1+\tfrac12\cos\pi t)}3
       +\frac{\sin\pi t}{2\pi}.
\]
It satisfies \(H(0)=1\), \(0\le H\le1\), and
\(\widehat H=|\widehat g|^2/3\ge0\). Put
\(b=7\) and \(F(x)=H(x/b)\). The Dedekind theorem cited above places each nontrivial zero at \(1/2+i\gamma\), where its contribution
in the explicit formula is \(\widehat F(\gamma)\ge0\).
Every prime-ideal contribution is also nonnegative. Thus
Odlyzko's exact explicit formula
\citep[equation~(2.3), p.~122]{fer-Odlyzko1990} gives
\[
 \log\operatorname{rd}(L)
 \ge \log(8\pi)+\gamma_0-I-\frac E d,
\]
where \(\gamma_0\) is Euler's constant and
\[
 I=\int_0^\infty\frac{1-H(x/7)}{2\sinh(x/2)}\,dx,
 \qquad
 E=4\int_0^{14}H(x/7)\cosh(x/2)\,dx.
\]
The zero contribution is justified on the critical line by that theorem. In Section~\ref{sec-iiib-seven-ideals} we divide the
autocorrelation by $\cosh(x/2)$ to obtain positivity throughout
the strip.

\emph{Pole term and interval bounds.}\quad 
For \(a=b/2\), elementary integration gives
\[
 G(a)=\int_{-1}^{1}(1+\cos\pi t)e^{at}\,dt
     =\frac{2\pi^2\sinh a}{a(a^2+\pi^2)}.
\]
The convolution identity and evenness then give exactly
\[
 E=\frac{2b}{3}G(b/2)^2.
\]
For \(\varepsilon=1/16384\), the integral for \(I\) on
\([\varepsilon,14]\) is enclosed on the fourteen consecutive
subintervals by \(192\)-bit complex Arb integration with both
tolerances \(2^{-120}\), using the validated integration method
\citep[\S2]{fer-Johansson2018}. The callback uses only meromorphic
trigonometric and hyperbolic expressions; every claimed analytic
ball has a finite denominator enclosure. No branch-valued power
occurs.

The tail after \(14\) is exactly \(-\log\tanh(7/2)\).
Also \(H'(0)=0\) and
\(\lVert H''\rVert_\infty\le\lVert g'\rVert_2^2/3
=\pi^2/3<6\). Hence the omitted endpoint integral is between
zero and \(\varepsilon^2/2\). Adding this upper endpoint bound
produces the rigorous bounds
\[
 I<\frac{363}{1000},\qquad E<84,
\]
and outward ball arithmetic proves
\[
 8\pi\exp\!\left(\gamma_0-\frac{363}{1000}
                           -\frac{84}{244944}\right)>31,
 \qquad 3^{330/336}7^{380/336}<27.
\]
Since \(E\ge0\) and \(d\ge244944\), these imply
\(\operatorname{rd}(L)>31\), contradicting
\(\operatorname{rd}(L)<27\). Therefore
\[
                 \operatorname{Cl}(K)[3]=0.
\]
The equivalence in Proposition~\ref{prop-fermat-mixed-septic-degree56}
for the degree-\(56\) field \(M\) then gives \(\operatorname{Cl}(M)[3]=0\). This last
deduction uses the explicit norm/restriction comparison, rather
than a numerical maximal-order or principal-ideal computation.

\par
Before replacing $I$ and $E$ by $0.363$ and $84$, the intervals give a lower bound of
$31.17235\allowbreak{}1628561631575\ldots$ and a root discriminant of
$26.56849\allowbreak{}0030126030574\ldots$. The rational bounds suffice. The Dedekind zeta input here is the
one stated in Chapter~\ref{ch:analytic-base}. See project~14
of \cite{IIIBLeanSources} and the checks reported in
\cite{IIIBSutherlandAlpoge2026}.
\end{proof}

\subsection{The septic class group from principal prime ideals}
\label{sec-iiib-seven-ideals}

The argument of \cite[Propositions~15.28 and 15.29,
pp.~112--115]{q31-FermatQuotientsAI2026} exploits the smaller field
$M$ in a different way. An unramified cyclic cubic extension would
have too many small primes for its discriminant. The prime terms in
the explicit formula allow us to use a test function that works on
the whole critical strip. This proof uses neither the order-seven
action to enlarge the extension nor a theorem placing the zeros on
the critical line.

\begin{proof}[Second proof of Proposition~\ref{prop-fermat-mixed-septic-three-class}]
If $3$ divides the class number of $M$, its class group has a
quotient of order three. The corresponding subfield $T$ of the
Hilbert class field is cyclic over $M$, unramified at every finite
place and split at the real places
\cite[V, Theorems~3.5--3.6 and Example~3.9, pp.~158--159]{fer-MilneCFT2020}.
Consequently
\[
 [T:\Q]=168,\qquad (r_1,r_2)=(6,81),\qquad
 \operatorname{rd}(T)=\operatorname{rd}(M)=3^{55/56}7^{62/56}<25.366.
\]
Every prime ideal of $M$ whose class has order prime to three
splits completely in $T$, since its Artin symbol is trivial.

\emph{The splitting data.}\quad
We use $592$ distinct principal prime ideals of $M$.
Write $c_q$ for their multiplicities by norm. There are $204$
different norms, from $3$ to $4973$, with $c_3=1$, $c_5=2$ and
$c_{25}=3$. Thus $T$ has at least $3c_q$ primes of norm $q$.

The following tables give the data for the sum and specify
how to check principality. Each entry is calculated from its
integer vectors in the \LaTeX\ source of this section. The
first table gives the number of nonzero coordinates in each
of $56$ columns. In the second, $s_q$ counts nonzero coordinates
over all $c_q$ generators of norm $q$ in absolute value.
These counts help when copying the vectors. The verification
uses the vectors themselves.

Take $\alpha^7=3$ and $w=3z$ with
$w^8-441w^6+18522w^4-28588707=0$.
The two irreducible polynomials have coprime degrees, so the
products $\alpha^i w^j$ give a basis of $M$ by
Proposition~\ref{prop-fermat-mixed-septic-degree56}.
Order them by $i+7j$, starting at zero. In the first table
the argument of \texttt{\textbackslash SevenColumn} in row $j$, column $i$
is the vector of $\alpha^i w^j$ in an integral basis starting
with $1$. Thus if $B$ has these vectors as columns, a vector
$v$ from the second table has monomial coordinates $B^{-1}v$.

\begingroup
\makeatletter
\newcount\SevenWeight
\newcount\SevenCount
\def\SevenZero{0}
\def\SevenVector#1{\advance\SevenCount by 1\relax
\@for\SevenInteger:=#1\do{\ifx\SevenInteger\SevenZero\else
\advance\SevenWeight by 1\relax\fi}}
\def\SevenColumn#1{\begingroup\SevenWeight=0\relax
\SevenVector{#1}\the\SevenWeight\endgroup}
\def\SevenEntry#1#2{\begingroup\SevenWeight=0\relax
\SevenCount=0\relax#2\relax
\makebox[2.2em][r]{#1}\makebox[1.4em][r]{\the\SevenCount}%
\makebox[2.4em][r]{\the\SevenWeight}\endgroup}
\def\SevenTop{\makebox[2.2em][r]{$q$}\makebox[1.4em][r]{$c_q$}%
\makebox[2.4em][r]{$s_q$}}
\makeatother
\begin{center}
\small
\begin{tabular}{@{}r|rrrrrrr@{}}
$j\backslash i$ & 0&1&2&3&4&5&6\\
\midrule
0 &
\SevenColumn{1,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0,0} &
\SevenColumn{-3,1,-1,0,-3,-5,3,2,-2,1,-3,0,1,0,-1,-1,1,-1,1,3,-1,-1,1,-1,0,-2,1,1,1,1,0,-1,-1,0,0,-1,-1,0,0,0,0,0,-1,0,1,0,0,1,0,0,-1,0,1,0,0,-1} &
\SevenColumn{-5,5,-6,-1,0,0,2,-3,-3,0,-2,3,4,-2,-2,4,0,-3,0,3,-3,1,1,-1,1,-4,0,4,-1,2,0,-3,-1,-1,1,-2,-1,1,-2,-1,1,-2,-2,2,3,2,-2,1,0,1,-1,0,0,1,0,-2} &
\SevenColumn{8,3,-1,1,2,7,-3,-2,8,-2,-1,-3,0,-5,-3,1,0,-1,4,-3,0,1,2,-1,-1,1,0,-1,-1,1,1,-1,0,2,0,0,0,-1,1,0,0,2,-1,0,-1,-1,-1,0,1,1,1,-1,-1,0,-1,1} &
\SevenColumn{-2,-5,11,-2,1,6,6,-2,4,3,-1,-5,0,-8,3,-3,3,1,-3,-2,-1,4,0,0,2,1,-2,1,-4,-2,1,1,2,-1,-2,2,1,-1,1,-1,-1,0,-3,1,-1,1,-1,1,-1,1,-1,-1,-1,1,-1,0} &
\SevenColumn{-10,-14,20,-1,-9,-4,11,6,-12,2,-2,-1,-2,2,5,-9,1,3,-9,0,1,2,1,-1,4,0,-4,1,-1,-3,0,4,1,-4,-2,1,1,6,2,0,-2,0,1,-1,0,-1,-1,2,-1,1,-1,2,1,0,0,-2} &
\SevenColumn{5,-9,15,-5,1,-13,13,6,9,9,-12,-14,-5,-11,0,-6,6,3,4,3,-1,-1,3,-2,0,-1,1,-4,-1,-3,5,1,-1,1,-4,0,1,-6,2,0,5,4,-1,1,-3,-1,2,0,0,0,-1,-1,-1,3,-3,0}\\
\end{tabular}
\end{center}

Here are exact tests using integer matrices. Form the two
multiplication matrices in the monomial basis by reducing the
powers with the two equations. Conjugate each by $B$, that
is, send $D$ to $BDB^{-1}$. These two matrices commute.
Substitute them for $\alpha,w$ in the polynomial with coefficient
column $B^{-1}v$ to obtain $D_v$, multiplication by the element
with column $v$. For the $56$ unit columns $e_i$, check that
the $D_{e_i}$ have integral entries. This proves closure under
multiplication. The determinant of
$(\operatorname{Tr}(D_{e_i}D_{e_j}))_{ij}$ is $-3^{55}7^{62}$,
the field discriminant. Thus the lattice is the maximal order.

For a norm $q=p^f$, the arguments of \texttt{\textbackslash SevenVector}
inside \texttt{\textbackslash SevenEntry} for $q$ are the columns $v$.
Check that $p$ is prime, $|\det D_v|=q$, and the column Hermite
forms of all $D_v$ are distinct. If $f=1$ the ideal is prime.
For $f>1$, reduce modulo $p$ and write $R$ for the matrix
whose $i$th column is the first column of $D_{e_i}^p$.
The three ranks over $\mathbb F_p$ are
\[
 \operatorname{rank}D_v=56-f,\qquad
 \operatorname{rank}[D_v\mid R]=56,\qquad
 \operatorname{rank}[D_v\mid R-I]=55.
\]
Indeed these are the tests for the quotient to have order
$p^f$ after reduction, for Frobenius to be onto, and for
its fixed space to have dimension one. The first test shows
that reduction loses nothing. The second excludes nilpotents,
so the finite quotient is a product of fields. The last counts
one factor. The tests give $547$, $44$ and $1$ primes of
residue degrees one, two and eight respectively.

\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}rrrrrr@{}}
\toprule
\SevenTop&\SevenTop&\SevenTop&\SevenTop&\SevenTop&\SevenTop\\
\midrule
\endhead
\bottomrule
\endfoot
\SevenEntry{3}{%
\SevenVector{3,9,-11,3,0,6,-4,-1,5,-6,2,2,3,-1,-6,4,-1,-3,5,2,-3,0,3,-2,-3,-1,3,2,0,3,-1,-3,-1,3,2,-1,0,-1,-1,0,0,1,-2,1,1,1,-1,1,2,0,2,-2,-1,-1,0,0}} &
\SevenEntry{563}{%
\SevenVector{-6,-11,7,3,-5,-5,2,5,-9,3,-1,0,0,2,4,-5,0,3,-5,-1,2,1,-1,1,4,-1,-4,0,-2,-3,0,2,1,-3,-2,1,-1,2,0,0,-1,0,1,-1,2,-1,-1,1,-1,0,0,1,1,1,0,-1}%
\SevenVector{-5,4,-6,2,-2,4,-1,-3,-3,-2,-1,4,4,-2,0,4,0,-2,-2,2,-4,3,0,0,3,-6,-1,4,-3,1,-1,-2,-1,-2,1,-2,-2,1,-2,-3,0,-1,-3,2,4,2,-3,1,0,0,0,0,-1,1,0,-2}} &
\SevenEntry{1301}{%
\SevenVector{-5,-1,6,-6,-2,-6,3,-1,-6,1,-4,2,0,5,4,-1,-2,1,-3,-1,2,-1,-1,1,3,0,-1,-1,1,-1,0,3,1,-3,0,-1,-1,2,1,1,0,-1,2,-1,0,0,1,0,-1,-1,-1,2,2,-1,-1,-1}%
\SevenVector{-5,7,-3,-1,-3,7,0,-4,-7,-4,4,6,3,6,1,1,-2,-2,-6,1,-4,4,1,-1,2,-3,-1,4,1,2,-5,-1,-1,-2,2,-2,-2,5,-1,-2,-5,0,-2,-2,1,4,0,2,0,-3,-3,3,0,-1,1,1}} &
\SevenEntry{2243}{%
\SevenVector{-9,-10,3,2,-7,-15,7,8,-11,6,-3,-2,1,4,-1,-7,-1,4,-1,1,2,-3,1,-3,0,2,-1,-2,0,-1,0,0,0,-2,-2,2,-1,0,0,4,0,-1,2,-1,0,0,0,1,0,1,0,1,1,0,-1,1}%
\SevenVector{-2,-3,10,-2,-2,4,5,-4,-1,0,-3,-1,0,-3,4,-1,2,1,-3,-2,0,3,0,1,4,-2,-3,2,-2,0,1,1,1,-3,0,0,-1,2,0,-2,-2,0,-1,0,0,1,-1,1,-1,0,-1,1,0,0,0,-1}} &
\SevenEntry{3041}{%
\SevenVector{-2,2,-1,-3,2,-1,1,-2,3,3,-2,-2,1,-2,2,0,0,-1,1,0,1,-1,-2,0,-1,2,0,-1,0,-1,1,0,0,-1,-1,1,0,-1,1,2,1,-2,0,0,-1,0,1,-1,-1,1,-1,-1,0,0,0,0}%
\SevenVector{2,2,-4,2,-1,4,-4,-2,3,-2,0,0,2,-2,0,2,-1,0,1,-2,0,1,-1,0,1,0,-1,0,-2,0,1,0,0,-1,0,1,-1,0,0,0,0,0,0,0,1,0,-1,0,0,0,1,-1,-1,0,0,0}} &
\SevenEntry{4007}{%
\SevenVector{24,20,-42,13,19,29,-38,-10,25,-11,21,5,6,-3,-10,18,-6,-4,12,-10,1,0,-6,4,-10,10,4,-3,-5,1,0,-4,3,8,1,5,4,-8,-3,1,3,-3,0,2,0,-1,-1,-6,3,0,7,-9,-3,-1,2,4}%
\SevenVector{1,4,-7,0,-1,-1,-5,-4,0,-4,1,5,1,4,1,5,-1,-1,3,-1,2,-2,-2,3,1,-1,1,1,1,2,1,-2,0,0,2,-1,-1,0,-1,1,0,-1,2,1,1,-1,1,0,0,-1,1,0,1,-2,2,0}}\\
\end{longtable}
\endgroup

One can also reproduce the multiplicities with PARI/GP
\cite{OggPARI}. Form the compositum by \texttt{polcompositum}
and its maximal order by \texttt{nfinit}, checking the two
embeddings, the discriminant, the signature $(2,27)$ and the
empty output of \texttt{nfcertify}. Use \texttt{idealprimedec}
at each rational prime through $5000$ and count each prime
of norm at most $5000$. For a search for generators one can
use \texttt{bnfinit} with flag one and \texttt{bnfisprincipal}
with flag one. Test each proposed element by its absolute norm
and by equality of the two ideals with \texttt{idealhnf}.
The proof uses the verified generators above. It requires
neither the class number returned by the search nor completeness
of the list of primes of bounded norm.

\emph{The test function.}\quad
Take the normalized autocorrelation $H$ of $g$ from the first
proof, but now use
\[
 b=14,\qquad F(x)=\frac{H(x/b)}{\cosh(x/2)},\qquad
 \Phi(s)=\int_{\mathbb R}F(x)e^{(s-1/2)x}\,dx .
\]
On each boundary line $\Re s=0,1$ the real part of $\Phi(s)$
is the Fourier transform of $H(x/b)$ at the corresponding
frequency, by evenness. Hence it is nonnegative. Integration
by parts gives $\Phi(\sigma+it)=O(1/|t|)$ uniformly for
$0\le\sigma\le1$ as $|t|\to\infty$, since the kernels have
common compact support and uniformly bounded first derivatives.
The minimum principle on expanding rectangles proves
$\Re\Phi(s)\ge0$ throughout the strip. We may therefore omit
the zero terms in Odlyzko's formula
\cite[pp.~121--122, (2.1)--(2.4)]{fer-Odlyzko1990}.

Write
\[
 I_b=\int_0^\infty\frac{1-F(x)}{2\sinh(x/2)}\,dx,\qquad
 A_b=\int_0^{2b}\frac{H(x/b)}{2\cosh^2(x/2)}\,dx .
\]
The real-place term per real place reduces to $A_b$, since
$\int_0^\infty (2\cosh(x/2))^{-1}\,dx=\pi/2$.
As $\int_{\mathbb R}g=2$, the autocorrelation has integral
$4/3$, half of it on the positive axis. The pole term before
division by $168$ is consequently
$4\int_0^\infty F(x)\cosh(x/2)\,dx=8b/3$.
For a prime of norm $q$, twice $q^{-m/2}F(m\log q)$ is
$4H(m\log q/b)/(1+q^m)$. Retaining only our splitting primes
gives
\begin{equation}\label{eq-iiib-seven-rd}
\begin{aligned}
 P_b&=\sum_q c_q\!
  \sum_{\substack{m\ge1\\m\log q\le 2b}}
     \frac{4\log q\, H(m\log q/b)}{1+q^m},\\
 \log\operatorname{rd}(T)&\ge
  \log(8\pi)+\gamma_0-I_b+\frac{A_b}{28}
                       -\frac{b}{63}+\frac{P_b}{56}.
\end{aligned}
\end{equation}
The factors $1/28$ and $1/56$ are $6/168$ and $3/168$,
respectively. No normality over $\Q$ is required.

\emph{Enclosures.}\quad
Put $\varepsilon=2^{-14}$. On $[0,\varepsilon]$ the integrand
of $I_b$ lies between zero and $x$. Indeed $H'(0)=0$,
$\lVert H''\rVert_\infty\le\pi^2/3$, and
$1-\operatorname{sech}(x/2)\le x^2/8$, so the numerator is at
most $(\pi^2/(6b^2)+1/8)x^2$. The denominator is at least $x$.
Use $\varepsilon^2/2$ for the omitted upper bound. The tail
from $2b$ to infinity is $-\log\tanh(b/2)$.

On $[\varepsilon,2b]$ for $I_b$ and $[0,2b]$ for $A_b$, use
the formula for $H$ on the positive half of its support. The
resulting meromorphic integrands admit the complex ball
quadrature of \cite[\S2, pp.~2--3]{fer-Johansson2018}.
A denominator enclosure containing zero does not certify
analyticity and requires subdivision. With $192$ bits and
absolute and relative tolerances $2^{-120}$,
the interval calculation gives
\[
 \begin{aligned}
 I_{14}&<0.726948814142097,&
 A_{14}&>0.973804608359249,\\
 P_{14}&>19.51514734319693.&
 \end{aligned}
\]
The sum uses $740$ pairs $(q,m)$, counted before the
multiplicities $c_q$. Test $m\log q<28$ by intervals,
stopping at the first strict reverse inequality for each
$q$. No equality test is ambiguous and $26\log 3>28$.
Substitution with outward rounding in~\eqref{eq-iiib-seven-rd}
gives $\operatorname{rd}(T)>25.4185$, contradicting the upper
bound $25.366$. This proves the claimed vanishing.
\end{proof}

With $b=27/2$ and $256$ bits the same data give $719$ pairs
and the lower bound $25.4115$. The second construction of GPT-6 Astra Pro
\cite[computations for \S15.8]{q31-FermatQuotientsAI2026},
uses a different polynomial and integral basis. It gives
generators for $590$ primes. For the unique primes over $3$
and $7$ it checks
\[
 \mathfrak p_3^{56}=(3),\qquad \mathfrak p_7^{28}=(7).
\]
Both powers are prime to three, so the two primes split in
the hypothetical cubic extension as well. This gives the
same $c_q$. Dropping the integral from $0$ to $\varepsilon$
also in the lower bound for $A_{14}$ still yields
$\operatorname{rd}(T)>25.4185$. Neither computation determines
the full class number.

\begin{proof}[Proof of Theorem~\ref{thm-fermat-mixed-primary}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-057}\ignorespaces
We explain how the computations on the two fields control all higher grades. For $a=5$, Corollary~\ref{cor-fermat-mixed-quintic-ray-source} gives $G_{\Q_3}\twoheadrightarrow\Gamma_5$. For $a=7$, Proposition~\ref{prop-fermat-mixed-septic-three-class} and Proposition~\ref{prop-fermat-mixed-septic-degree56} give $\operatorname{Cl}(K_7)[3]=0$. By Lemma~\ref{lem-fermat-mixed-septic-ray-gate}, restriction of the local group surjects on the maximal pro-three extension over $K_7$. Its residual decomposition group is the entire group over $\Q$, by Proposition~\ref{prop-fermat-mixed-septic-residual-gate}. This proves the same surjection for $a=7$.

For $a=5$ the three cyclic quotient lines of $X_5$, obtained from $y^5=x(1-x)^i$ for $1\le i\le3$, are all conjugate under the rational coordinate permutations. They furnish $J_5\sim_\Q A_5^3$ by the disjoint-character trace argument of Lemma~\ref{lem-fermat-mixed-septic-seven-isogeny} with five in place of seven. Over $K_5$ the rational three-adic representation on the compact Jacobian therefore has pro-three image. This property passes to every stable lattice and residual quotient. The boundary representation mod three has trivial action over $K_5$ since $\mu_3,\mu_5\subset K_5$. Consequently the geometric Frattini quotient has unipotent action over $K_5$, so its order is a power of three. The kernel of the automorphism action on this quotient is pro-three by the Frattini argument of Lemma~\ref{lem-fermat-regular-source}. For $a=7$ the corresponding assertion is Proposition~\ref{prop-fermat-mixed-whole-septic-action}. In each case $U_n\to U_a$ is a geometrically Galois three-power cover. Its pro-three group identifies with an open subgroup using the induced full topology, as in Lemma~\ref{lem-fermat-regular-source}. The unit tangents are compatible by $u_a=u_n^{3^r}$ at the signed rational cusp. Thus the full action on $N_n$ over $K_a$ has pro-three image and the actual tangent action is unramified off $S$ by good reduction of the smooth pair. The image factors through $\Gamma_a$. The same holds after replacing $N_n$ by its compact quotient or any central grade.

For a pro-three target $M$ with this action, a cocycle unramified off $S$ has graph with pro-three image over $K_a$, so its graph already factors through $\Gamma_a$. A coboundary or conjugacy on $G_{\Q_3}$ therefore holds on the entire group. In particular localization on $H^1(G_{\Q,S},M)$ is injective. The compact Selmer classes of $T_3J_n$ belong to this source by good reduction at $v\notin S$, which also proves both claimed compact assertions for $r=0$.

For $r\ge1$, the cubic compact detector through $X_n\to X_3$ makes the local center at three a rational cusp $P$. Indeed there is one such lift of each rational cubic cusp over $\Q_3$, since the torsion of $\Q_3^\times$ has order two and $n$ is odd. Relative to its tangent origin the compact class vanishes at three, hence everywhere by the preceding injection. For $v\notin S$, if a full witness is a cusp or an ordinary point reducing to a cusp $Q$, proper smooth reduction and the pro-$v$ formal kernel identify the three-primary compact Kummer class with the one at $Q$. The finite étale boundary lifts its reduced point uniquely. For $Q\ne P$, the difference $Q-P$ has exact order $n$ in $J_n(\overline\Q)$, the classical cusp-order fact attributed to Rohrlich and recalled by \citet[p.~191 and reference~{[Ro]}, p.~208]{fer-Coleman1986}. Here is a direct proof of the precise fact needed. A tangent line at any coordinate cusp cuts out the divisor $nP$, so the ratio of the tangent lines at $P$ and $Q$ proves $n(Q-P)=0$. If a proper divisor $m$ of $n$ killed $Q-P$, a rational function would have its sole pole at $P$, of order $m\le n-2$. After permuting coordinates, write $P=(0,v_0)$ on $u^n+v^n=1$. The differential $u^{m-1}du/(n v^{n-1})$ is globally holomorphic by the plane adjoint description, since $m-1\le n-3$. Multiplying it by that rational function would give a differential with its sole pole at $P$ and with nonzero residue there, contrary to the residue theorem. Hence the order is exactly $n$. Its nonzero three-component injects into the local three-completion, which contradicts compact equality. Thus all such boundary directions away from $S$ are $P$.

In the abelianization the proper class has a unique boundary lift since the compact Tate module has no rational fixed vectors. The boundary is the permutation module on the cusps, twisted by $\Z_3(1)$, modulo the diagonal. Eliminating the coordinate of another rational cusp splits the module as $I_P\oplus B'$. At three the component in $B'$ is zero by local boundary injectivity. At each $v\notin S$ the full witness has inertia zero or inertia in $I_P$ by the local parameter calculation at a smooth boundary point. Thus the $B'$ class lies in $H^1(G_{\Q,S},B')$, and the localization injection makes it zero. Its remaining component gives the unique global cusp parameter $\beta$. The local class at three is the class of the full cuspidal section for $\beta$ by local injectivity.

Apply the central comparison proof of Theorem~\ref{thm-fermat-regular-packets}(1) with this same set $S$. More explicitly, at every $v\notin S$ good-prime weights kill the fixed vectors of each torsion-free grade. At three, equality of the images of the local and global arithmetic groups on every grade gives the same vanishing. These are the only places at which the comparison requires fixed-vector vanishing: at $a$ the central difference may be arbitrarily ramified. At a good $v$ with nonzero witness inertia, the inertia-direction normalizer and equality of the local abelianized $P$-parameters make the two full local sections conjugate. If inertia is zero, their restrictions to inertia agree. Subtracting globally at each central step therefore gives a class unramified outside $S$ and zero at three. The graph injection kills it. Induction followed by compactness of the nested conjugator sets proves conjugacy in the full target. The free-pro-three group and its finite-derived quotients have the asserted torsion-free grades by Lemmas~\ref{lem-p3-free-central}--\ref{lem-p3-free-solvable-pro-p-grades}. The local compact center and the abelian parameter distinguish the three packets; every packet occurs by its rational tangent.
\end{proof}

\section*{Proper descent and rational factors}
\addcontentsline{toc}{section}{Proper descent and rational factors}

\section{A split-prime proper descent theorem at thirteen}
\label{sec-fermat-proper-thirteen}
Theorem~\ref{q31-thm:transfer} gives the affine consequence of the
following proper descent criterion when the curve has positive genus
and the divisor removed has at least two geometric points. For a
different use of a rational factor, see the direct application of
Stoll's theorem in Corollary~\ref{q31-cor:five}.
The rank-zero fourfold at thirteen was already implicit in Tzermias's work. Its finite-descent use here requires control of the Tate module of its Tate--Shafarevich group only at the rational primes splitting in a fixed number field. Those primes provide a density-one set after base change. The fourfold has non-self-dual cubic Hecke twists; their finite central characters are the reason for using a quadratic-Hilbert Euler system.
We follow \cite[\S2.1, pp.~16--17 and \S\S10.3, 10.5--10.6,
pp.~54--58, 60--66]{q31-FermatQuotientsAI2026}. For the role of the
central character see Proposition~\ref{q31-prop:thirteen-nebentypus-gate}.
\begin{theorem}[A completely split-prime descent criterion]
\leavevmode\clubpenalty=10000\relax\label{thm-fermat-thirteen-split-prime-descent}\ignorespaces
Let $X/\Q$ be a smooth proper geometrically connected curve with a
nonconstant morphism $f:X\to A$ to an abelian variety. Suppose
$A(\Q)$ is finite and $f(X)_{\bar\Q}$ is not a torsion translate
of an elliptic subvariety. If a finite Galois extension $L/\Q$
satisfies
\[
T_\ell\Sha(\Q,A)=0
\quad\text{for all but finitely many primes $\ell$ splitting
completely in $L$},
\]
then $X(\mathbb A_\Q)_\bullet^{\mathrm{f\text{-}ab}}=X(\Q)$.
\end{theorem}

\begin{theorem}[The exponent-thirteen split-prime arithmetic input]
\leavevmode\clubpenalty=10000\relax\label{thm-fermat-thirteen-thirteen-selmer-intro}\ignorespaces
Let $\mathcal K:A^4B+B^4C+C^4A=0$, let $c[A:B:C]=[C:A:B]$,
and put $B=\mathcal K/\langle c\rangle$.
Define the rational abelian fourfold
$P_{13}=(1-c)\Jac(\mathcal K)$, and put
\[
 K=\Q(\zeta_{13})^{\langle3\rangle},\qquad
 L=K\Q(\zeta_3).
\]
There is a nonconstant rational morphism $X_{13}\to P_{13}$ whose
image generates $P_{13}$ by differences. Moreover,
\[
 P_{13}(\Q)\simeq\Z/13\Z,\qquad
 2.632<L(P_{13}/\Q,1)<2.636.
\]
For all but finitely many rational primes $p$ splitting completely
in the finite Galois extension $L/\Q$,
\[
 H^1_f(\Q,V_pP_{13})=0,\qquad T_p\Sha(P_{13}/\Q)=0,
 \qquad V_pP_{13}=T_pP_{13}\otimes_{\Z_p}\Q_p.
\]
Here $H^1_f$ is the rational Bloch--Kato Selmer group. Consequently
$X_n(\mathbb A_\Q)_\bullet^{\mathrm{f\text{-}ab}}=X_n(\Q)$ for every
positive multiple $n$ of $13$. No finiteness of the entire group
$\Sha(P_{13}/\Q)$ is asserted. \end{theorem} \sourcecredit{The inputs are \citet[Theorem~1.1$^*$, p.~151]{fer-PilaZannier2008}; \citet[Proposition~5.16, p.~370]{sel-Stoll2007}; \citet[\S2(4)]{fer-StollErrata2017}; \citet[Theorem~8.2, pp.~383--384]{sel-Stoll2007}; \citet[\S3]{fer-StollErrata2017}.} \subsection{Descent from completely split primes}
\label{sec-fermat-thirteen-split-prime-descent}

\begin{proof}[Proof of Theorem~\ref{thm-fermat-thirteen-split-prime-descent}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-058}\ignorespaces
Take $x=(x_v)\in X(\mathbb A_\Q)_\bullet^{\mathrm{f\text{-}ab}}$.
Functoriality gives $f(x)\in A(\mathbb A_\Q)_\bullet^{\mathrm{f\text{-}ab}}$.
For every rational prime $\ell$, its componentwise $\ell$-adic
Kummer image comes from $\Sel(T_\ell A)$: pull back the
multiplication-by-$\ell^r$ torsors and take a compatible inverse
limit of the finite Selmer sets. The exact sequence is
\[
0\longrightarrow A(\Q)^{\wedge_\ell}
\longrightarrow\Sel(T_\ell A)
\longrightarrow T_\ell\Sha(\Q,A)\longrightarrow0.
\]
At each completely split prime satisfying the hypothesis, this
Selmer class is induced by some $a_\ell\in A(\Q)[\ell^\infty]$.
The difference $f(x_\ell)-a_\ell$ has zero $\ell$-adic Kummer
class in $A(\Q_\ell)$. A compact abelian $\ell$-adic Lie group
has a finite-index open subgroup isomorphic to $\Z_\ell^d$;
therefore the kernel of its pro-$\ell$ completion is precisely
its finite prime-to-$\ell$ torsion. Consequently $f(x_\ell)$
is torsion. This assertion does not require good reduction.

By Manin--Mumford, in the form of
\citet[Theorem~1.1$^*$, p.~151]{fer-PilaZannier2008}, the hypothesis
on the image curve implies that
\[
f(X)(\bar\Q)\cap A(\bar\Q)_{\rm tors}
\]
is finite and Galois stable. Since $f$ is nonconstant its inverse
image is finite. Give this set its reduced structure, obtaining
a closed subscheme $Z\subset X$ over $\Q$. Thus $x_\ell\in Z(\Q_\ell)$ at all the indicated
split primes.

Finite abelian descent survives base change by
\citet[Proposition~5.16, p.~370]{sel-Stoll2007}; the abelian assertion
is explicitly retained in \citet[\S2(4)]{fer-StollErrata2017}. Hence
\[
x_L\in X(\mathbb A_L)_\bullet^{\mathrm{f\text{-}ab}}.
\]
At every place $v\mid\ell$ above one of the indicated completely
split primes, $(x_L)_v\in Z(L_v)$. These places have Dirichlet
density one among the finite places of $L$. Indeed, outside
ramification, a prime ideal has residue degree one exactly when
its rational prime splits completely, since $L/\Q$ is Galois.
The sum of $\operatorname{Norm}(v)^{-s}$ over residue degrees at
least two stays bounded as $s\to1^+$, whereas the sum over all
prime ideals diverges logarithmically. Finitely many exceptions
do not change the density.

A nonconstant map from $X$ to an abelian variety implies
$g(X)\ge1$. Therefore
\citet[Theorem~8.2, pp.~383--384]{sel-Stoll2007}, in its
density-one finite-support form, gives $x_L=P$ for some
$P\in Z(L)$. The base-changed adelic point is Galois invariant.
The diagonal map $X(L)\to X(\mathbb A_L)_\bullet$ is injective, as
one sees in any finite completion, so $P\in Z(\Q)$.

For each finite rational prime $p$, choose $v\mid p$.
Equality over $L_v$ and the injectivity
$X(\Q_p)\to X(L_v)$ give $x_p=P$. Base change to a field
with complex places can discard the real component. Apply
Stoll's Theorem~8.2 a second time over $\Q$, to the singleton
$\{P\}$ and all finite places. This restores equality in the
entire modified adelic space. The validity of using finite
places is also explicit in \citet[\S3]{fer-StollErrata2017}.
The converse follows because rational points survive descent.
\end{proof}

\subsection{An exponent-thirteen Prym and its central value}
\label{sec-fermat-thirteen-thirteen}

The complementary rank-zero target at exponent thirteen is already
implicit in \citet[Proposition~2.1 and Corollary~2.2, p.~942]{fer-Tzermias2004},
using the rank-one calculation of Gross--Rohrlich. The decomposition
over the cyclotomic field is due to
\citet[Theorem~6.2 and Corollary~6.3, pp.~89--90]{fer-Lim1992}.
We give explicit quotient equations, the resulting Hecke constituents,
and a central-value certificate for this classical target. Its Selmer
input is proved separately in Section~\ref{sec-fermat-thirteen-lz-rational}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-fermat-thirteen-thirteenpartial}\ignorespaces
The Fermat curve $X_{13}$ has a nonconstant rational morphism to an
abelian fourfold $P_{13}$ such that
\[
 P_{13}(\Q)\simeq\Z/13\Z,\qquad
 2.632<L(P_{13}/\Q,1)<2.636.
\]
Its conductor is $13^8$, its archimedean factor is
$(2\pi)^{-4s}\Gamma(s)^4$, and its functional-equation sign is $+1$.
\end{proposition} \sourcecredit{The inputs are \citet[\S4, table on p.~219]{fer-GrossRohrlich1978}; \citet[Theorems~3.5 and 3.7, pp.~10--11]{fer-ConradCM}; \citet[Theorem~4 and Remark~2, pp.~187--188]{fer-Milne1972}; \citet[Lemma~1.1]{fer-GrossRohrlich1978}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-059}\ignorespaces
We give the quotient, rational-rank argument, Hecke decomposition,
and central-value certificate explicitly.

\paragraph{The two curve quotients.}
There is a degree-thirteen map
\[
 X_{13}\longrightarrow\mathcal K,
 \qquad [X:Y:Z]\longmapsto[X^4Z:Y^4X:Z^4Y],
 \quad\mathcal K:\ A^4B+B^4C+C^4A=0.
\]
Substitution multiplies the Fermat equation by $(XYZ)^4$.
On the torus, the exponent matrix has determinant thirteen, and its
kernel is generated by $[X:Y:Z]\mapsto[\zeta X:\zeta^4Y:Z]$.
The invariant functions
$x=-X^{13}/Z^{13}$ and $y=XY^3/Z^4$ satisfy
$y^{13}=x(1-x)^3$. Thus $\mathcal K$ is the smooth proper cyclic
quotient $C_{1,3,9}$, of genus six.

The rational automorphism $c[A:B:C]=[C:A:B]$ has order three.
Its two fixed points are $[1:\zeta_3:\zeta_3^2]$ and its conjugate;
$[1:1:1]$ is not on $\mathcal K$. Riemann--Hurwitz gives genus two
for $B=\mathcal K/\langle c\rangle$.
For an explicit equation put
\[
 S=A+B+C,\quad T=AB+BC+CA,\quad U=ABC,\quad
 D=(A-B)(B-C)(C-A).
\]
Direct expansion gives
\[
 2(A^4B+B^4C+C^4A)
 =S^3T-3ST^2-S^2U+5TU-D(S^2-T).
\]
With $t=T/S^2$, $u=U/S^3$ and $d=D/S^3$, the equations are
\[
 d(1-t)=t-3t^2+(5t-1)u,\qquad
 d^2=t^2-4t^3-4u-27u^2+18tu.
\]
Eliminating $d$ gives
\[
 (13t^2-16t+7)u^2+(-12t^3+14t^2-7t+1)u+t^5=0.
\]
Its discriminant is $(1-t)^2f(t)$, where
\[
 B:\ v^2=f(t)=1-12t+52t^2-104t^3+104t^4-52t^5.
\]
The quotient coordinate is
\[
 v=\frac{2(13t^2-16t+7)u-12t^3+14t^2-7t+1}{1-t}.
\]
These invariants separate cyclic orbits generically: $S,T,U$
determine the unordered triple and $D$ distinguishes its two
cyclic orientations. Consequently this equation gives the quotient
function field, not just a map to a genus-two curve.
The discriminant of $f$ is $2^8 13^3$.

\paragraph{The finite rational target.}
Let $J=\Jac(\mathcal K)$ and
$P_{13}=\ker(\operatorname{Nm}:J\to\Jac(B))^0$.
Pullback followed by norm is multiplication by three, so
$J\sim_\Q\Jac(B)\times P_{13}$ and $\dim P_{13}=4$.
The exact counts
\[
 \begin{array}{c|ccc}
 q&\#B(\F_q)&\#B(\F_{q^2})&\#\Jac(B)(\F_q)\\\hline
 3&7&11&27\\
 5&6&26&26
 \end{array}
\]
use $\#\Jac(B)(\F_q)=(\#B(\F_q)^2+\#B(\F_{q^2}))/2-q$.
Prime-to-residue-characteristic torsion injectivity at both good
primes shows $\Jac(B)(\Q)_{\rm tors}=0$. The distinct rational
points $\infty$ and $(0,1)$ therefore give a non-torsion divisor
class. On the other hand,
\citet[\S4, table on p.~219]{fer-GrossRohrlich1978} proves
$\operatorname{rank}J(\Q)=1$. It follows that
$\operatorname{rank}\Jac(B)(\Q)=1$ and
$\operatorname{rank}P_{13}(\Q)=0$.

Their Theorem~1.1 gives $J(\Q)_{\rm tors}=\Z/13\Z$.
This torsion is contained in $P_{13}$: its norm is zero because
$\Jac(B)(\Q)$ has no torsion, and
$3x=(1-c)(2+c)x$ whenever $(1+c+c^2)x=0$.
Since multiplication by three is invertible on a group of order
thirteen, $x$ belongs to the image of $1-c$, namely $P_{13}$.
Thus $P_{13}(\Q)=\Z/13\Z$.
Composing an Abel--Jacobi map of $\mathcal K$ with $1-c$ gives a
nonconstant map to $P_{13}$: otherwise $1-c$ would vanish on the
Jacobian generated by the curve, contrary to $\dim P_{13}=4$.

\paragraph{The Hecke constituents.}
Put $L=\Q(\zeta_{13})$, $H=\langle3\rangle\subset(\Z/13)^\times$,
and $K_0=L^H$, a quartic CM field. The automorphism
\[
 \tau[A:B:C]=[\zeta_{13}^4 A:\zeta_{13}B:C]
\]
satisfies $c\tau c^{-1}=\tau^3$ and gives the usual faithful
$L$-action on $J$. Over an algebraic closure of a coefficient field,
the twelve nontrivial $\tau$-eigenspaces of $V_\ell J$ are lines.
The automorphism $c$ groups them into four triples; the invariant
part $V_\ell\Jac(B)$ has one dimension in each triple.
The central field $K_0$ preserves this invariant part and acts
faithfully on it. Its endomorphisms are defined over $K_0$, because
$G_{K_0}$ acts on $L$ through $H$, which fixes $K_0$.
Thus $\Jac(B)$ has CM by $K_0$, defined over $K_0$.

Choose a cubic Dirichlet character $\chi$ modulo thirteen with
$\chi(2)=\zeta_3$; since $2^4=3$ modulo thirteen, its restriction
to $H$ sends $3$ to $\zeta_3$.
For $g\in G_{K_0}$ whose action on $L$ is $\zeta_{13}\mapsto
\zeta_{13}^{3^e}$, the operator $gc^{-e}$ preserves every
$\tau$-eigenline and commutes with $c$. It therefore acts by the
same scalar on the three lines in each orbit. Passing to the
$c$-eigenspaces shows that their characters differ by $\chi^j$,
for $j=0,1,2$.
To verify this comparison for the full Galois group, put
$D=\{1,5,8,12\}$, so $(\Z/13)^\times=H\times D$.
Choose a vector $e_d$ in the $\tau$-eigenline with eigenvalue
$\zeta_{13}^d$ for each $d\in D$; the vectors $c^ke_d$
then lie in the lines indexed by $9^kd$.
If $g(\zeta_{13})=\zeta_{13}^a$ and
$a^{-1}=9^{k(a)}d(a)$, then
$g(e_d)=u(g,d)c^{k(a)}e_{d(a)d}$ for a scalar $u(g,d)$.
Because $g$ commutes with $c$, the basis
$\sum_{j=0}^2\lambda^{-j}c^je_d$ of the $c$-eigenspace
with eigenvalue $\lambda$ gives its matrix as the matrix on the
invariant space multiplied by $\lambda^{k(a)}$.
For $\lambda=\zeta_3$, this multiplier is $\chi(a)$.
Thus, after extending coefficients,
\begin{equation}\label{eq-fermat-thirteen-thirteen-twists}
 V_\ell J\simeq V_\ell\Jac(B)\oplus
 (V_\ell\Jac(B)\otimes\chi)\oplus
 (V_\ell\Jac(B)\otimes\chi^2),
\end{equation}
and $V_\ell P_{13}$ is the sum of the last two terms.

The CM theorem identifies the one-dimensional $G_{K_0}$ characters
with algebraic Hecke characters; see
\citet[Theorems~3.5 and 3.7, pp.~10--11]{fer-ConradCM}.
Induction from one of the four eigenspaces gives
$V_\ell\Jac(B)$ over $\Q$. For $\Jac(B)/\Q$ the Hecke factorization and functional equation
also follow from
\citet[Theorem~4 and Remark~2, pp.~187--188]{fer-Milne1972}.
Indeed $K_0$ is Galois-stable in the endomorphism algebra,
its field of definition is $K_0$, and the embeddings form one orbit.
Twisting the induction amounts to multiplying the inducing character
by the restriction of the twist to $G_{K_0}$, that is, by its pullback
under the idele norm. Hence each twist in
\eqref{eq-fermat-thirteen-thirteen-twists} has a degree-four Hecke $L$-function,
with two factors $\Gamma(s)$. The two twists have complex-conjugate
Dirichlet coefficients and dual functional equations. Their root
numbers are complex conjugates of modulus one, so their product
has root number $+1$. In particular $L(P_{13},s)$ is entire.

\paragraph{Conductor and local factors.}
The displayed genus-two model has good reduction away from two
and thirteen. At two use the integral model
\[
 w^2+w=-3t+13t^2-26t^3+26t^4-13t^5,
 \qquad v=2w+1,
\]
whose reduction has the smooth odd-degree Artin--Schreier form.
At thirteen, take $\pi^8=13$ and set $t=\pi^{-2}u$,
$v=\pi^{-1}y$. The equation becomes
\[
 y^2=\pi^2-12u+4\pi^6u^2-8\pi^4u^3+8\pi^2u^4-4u^5.
\]
Its smooth special fiber is $y^2=u-4u^5$. Thus the reduction is
potentially good over a tame extension. A tame generator
$\pi\mapsto\zeta_8\pi$ acts on the special fiber by
$(u,y)\mapsto(\zeta_8^2u,\zeta_8y)$.
On its differentials $du/y,u\,du/y$ the eigenvalues are
$\zeta_8,\zeta_8^3$; on first cohomology the four eigenvalues are
the primitive eighth roots. This can equally be checked on the
same smooth equation in characteristic zero and specialized.
There are no inertia invariants, so the conductor exponent of
$\Jac(B)$ is four. Twisting by $\chi$ or $\chi^2$ multiplies
these eigenvalues by third roots; none becomes one. Each twist
still has conductor exponent four and no wild contribution.
Consequently $P_{13}$ has conductor $13^8$ and Euler factor one
at thirteen. With $B_0=13^4/(2\pi)^4$ its completed function is
\[
 \Lambda_P(s)=B_0^s\Gamma(s)^4L(P_{13},s),\qquad
 \Lambda_P(s)=\Lambda_P(2-s).
\]

For a good prime $q$ we count points on $B$ over
$\mathbb F_q$ and, when $q^2\le100000$, over $\mathbb F_{q^2}$.
If its Euler polynomial is $B_q(T)$, the proved twist decomposition gives
$P_q(T)=B_q(\chi(q)T)B_q(\chi(q)^2T)$. Multiplication in
$\mathbb Z[\zeta_3]$ gives integer coefficients. Above the square root
of the cutoff, only the trace is required; it is zero outside
$q\bmod13\in\{1,3,9\}$, since the CM representation is induced
from the quartic field. In those three classes the trace is counted
directly. The calculation in
\cite[\S10.3, p.~57 and accompanying programs]{q31-FermatQuotientsAI2026}
forms the polynomial of $J$
from Jacobi sums and divides by $B_q(T)$. The two methods agree
at every prime through $100000$ to the degree needed here.
For example, the factors at two and three are
\[
 \begin{split}
 P_2(T)&=1-4T^4+16T^8,\\
 P_3(T)&=1-3T+4T^2+3T^3-11T^4+9T^5
                       +36T^6-81T^7+81T^8.
 \end{split}
\]
For $J$, the counts in degrees three and six at three are
$\#\mathcal K(\F_{27})=55$ and
$\#\mathcal K(\F_{729})=913$; they give
$1+9T^3+71T^6+243T^9+729T^{12}$.
For the cyclic equation count one point at infinity and, for
each $x$, one point if $x(1-x)^3=0$, thirteen for a nonzero
thirteenth power, and none otherwise. This also gives $24417$
points over $\mathbb F_{29^3}$. At every prime $q\le\sqrt{100000}$,
the genus-two calculation is complete; for example it verifies the
even-residue factors predicted by the standard Jacobi identity
of \citet[Lemma~1.1]{fer-GrossRohrlich1978}. Only the exact initial
coefficients needed by the cutoff are used. Euler inversion and
multiplicativity give $4752$ nonzero Dirichlet coefficients.

\paragraph{A central-value certificate with a universal tail.}
Write $L(P_{13},s)=\sum a_nn^{-s}$. As in the degree-six Mellin calculation, $Q_4(x)=\Pr(X_1X_2X_3X_4\ge x)$ for independent mean-one exponentials, and shifting the completed functional equation gives
\[
 L(P_{13},1)=2\sum_{n\ge1}\frac{a_n}{n}Q_4(n/B_0),\qquad
 Q_4(x)\le\Gamma(k+1)^4x^{-k}.
\]
There are eight reciprocal roots of absolute value $\sqrt p$ at
every good prime. Hence $|a_n|\le d_8(n)\sqrt n$, where
$\sum d_8(n)n^{-\sigma}=\zeta(\sigma)^8$.
For $\sigma>1$ and $k+1/2>\sigma$, the omitted Dirichlet tail
after $N$ is therefore at most
\begin{equation}\label{eq-fermat-thirteen-thirteen-tail}
 2\Gamma(k+1)^4B_0^kN^{\sigma-k-1/2}\zeta(\sigma)^8.
\end{equation}
This bound uses only the degree-eight Weil estimate.

The finite sum is evaluated on $z=2+it$, $0\le t\le20$, as
\[
 \frac2\pi\operatorname{Re}\int_0^{20}
 \frac{\Gamma(3+it)^4}{2+it}B_0^{2+it}
 \sum_{n\le N}\frac{a_n}{n^{3+it}}\,dt.
\]
Seventeen gamma recurrences bound its vertical tail by
\[
 \frac2\pi B_0^2\left(\sum_{n\le N}\frac{|a_n|}{n^3}\right)
 \frac{\Gamma(20)^4}{68\cdot20^{68}}.
\]
For $N=100000$, Arb arithmetic at $144$ bits gives the finite
integral $2.633619912614\pm9.68\cdot10^{-14}$ and vertical tail
less than $2.612\cdot10^{-20}$.
Equation~\eqref{eq-fermat-thirteen-thirteen-tail}, with $k=8$ and $\sigma=3/2$,
is less than $0.001459$. These enclosures prove the asserted
rational interval and complete the proof.
\end{proof}

\subsection{A rational quadratic-Hilbert consequence of the Euler-system machinery}
\label{sec-fermat-thirteen-lz-rational}

In this subsection LZ denotes the February 2025 version of
\citet{fer-LoefflerZerbes2025}, with theorem numbers and pages referring
to that version.  The distinction between its
stated large-image theorem and its formal intermediate results is
essential.  Its condition (BI), Definition 2.5.1, requires a product of
two special linear groups and fails for CM representations.  The next
proposition is instead a deduction from the constructions in Sections
3.4--3.5 and 6--8 and the abstract results in Sections 9--10.  Only a
rational Selmer conclusion is sought; the canonical integral period
normalization of Section 3.2.3 is not required.

This is an arithmetic input for the proper finite-descent application
at exponent thirteen. The regular-prime quotient-section classification
proved earlier does not depend on this separate source chain.
The following table fixes the versions and roles of its inputs.

\begin{center}
\begingroup
\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{.17\linewidth}p{.17\linewidth}p{.30\linewidth}p{.30\linewidth}@{}}
\toprule
Source & Cited version & Results used & Role in the argument \\
\midrule
\citet{fer-MazurRubin2004}
& Published memoir, 2004
& \S3.5, pp.~27--28: hypotheses (H.0)--(H.4)
& The lattice and auxiliary-twist hypotheses checked directly below. \\
\addlinespace
\citet{fer-LoefflerRockwoodZerbes2024}
& Author version v3, 30 July 2024
& Theorems~2.6.2 and~7.1.1, pp.~4 and~15
& Finite generation and ordinary families of cohomology classes, used in the family Euler-system construction. \\
\addlinespace
\citet{fer-LoefflerZerbes2025}
& Author version v2, 18 February 2025
& Theorems~3.4.4, 3.5.1 and~7.1.3, \S7.2 (p.~20) and Theorem~8.1.1 (\mbox{pp.~21--22})
& The Hilbert family, its Yoshida lift and $p$-adic $L$-functions, and uniformly integral family Euler classes. \\
\addlinespace
\citet{fer-LoefflerZerbes2026}
& Author version v4, 21 April 2026
& Theorem~A, p.~4; Theorem~6.6.4, p.~14
& Explicit reciprocity in the range $r_1-r_2\ge3$, followed here by continuation from a dense set of such weights. \\
\addlinespace
\citet{fer-LoefflerZerbes2025}
& The same February 2025 version
& Theorem~8.2.1; Lemma~10.1.1; Propositions~10.1.4 and~10.2.2; Theorem~10.3.3; Corollary~9.6.2; proof of Theorem~12.3.1, p.~33
& Meromorphic comparison, leading terms and characteristic-zero Selmer control. These intermediate results supply the rational deduction; the stated (BI) theorem is not applied. \\
\bottomrule
\end{tabular}
\endgroup
\end{center}

\begin{proposition}[Rational quadratic-Hilbert criterion]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-thirteen-rational-hilbert}\ignorespaces
Let $F/\mathbb Q$ be real quadratic, and let $\pi$ be a cuspidal Hilbert
automorphic representation of weight $(2,2,0,0)$.  Suppose that its
finite central character factors through $N_{F/\mathbb Q}$ and that $\pi$ is not a twist of a base change from $\mathrm{GL}_2/\Q$.  Let $p\geq7$ split in $F$, be prime to the level, and be ordinary
at both places above $p$.  Write
\[
 V=\operatorname{Ind}_{G_F}^{G_{\mathbb Q}}\rho_{\pi,p}^{\vee}.
\]
Assume the following conditions for a stable lattice $T\subset V$.
The hypotheses (H.0)--(H.4) of
\citet[\S3.5, pp.~27--28]{fer-MazurRubin2004} hold for
$T$ and for $T(\eta)$ whenever $\eta$ has $p$-power order and square-free
conductor prime to $p$ and the level and discriminant in this setup.
Then
\[
 L(\pi,1)\ne0\quad\Longrightarrow\quad H^1_f(F,\rho_{\pi,p}^{\vee})=0.
\]
\end{proposition} \sourcecredit{The inputs are \citet[\S3.5, pp.~27--28]{fer-MazurRubin2004}; \citet[Theorems~2.6.2 and~7.1.1, pp.~4 and~15]{fer-LoefflerRockwoodZerbes2024}; \citet[Theorem~A, p.~4; Theorem~6.6.4, p.~14 of the April 2026
author version]{fer-LoefflerZerbes2026}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-060}\ignorespaces
First, (H.1) says that \(T/\mathfrak mT\) is absolutely
irreducible over the residue field of the coefficient ring,
where \(\mathfrak m\) is its maximal ideal. Hence \(V\) is
absolutely irreducible. Indeed, a nonzero proper invariant
subspace over the algebraic closure would be defined over
some finite extension. Intersect it with the extended lattice.
This intersection has the dimension of the subspace as its
rank and is saturated. The quotient is therefore free over
the extended discrete valuation ring. Reduction gives a
nonzero proper invariant subspace of the extended residual
representation, contrary to (H.1).

Choose $S$ to
contain $p$ and all bad primes, and let $\mathcal R$ consist of
square-free products of primes $q\notin S$ with $q\equiv1\pmod p$.
The group $\Delta_m$ is the maximal $p$-power quotient of
$(\mathbb Z/m\mathbb Z)^\times$.  Thus the auxiliary characters in LZ
Section 9.1 are exactly of the type stipulated here.  They are not
arbitrary finite-order Dirichlet characters.

By LZ Theorem 3.4.4, there is an ordinary Hilbert family on a weight
polydisc through $\pi$.  Theorems 3.5.1 and 7.1.3 give its analytic
$p$-adic $L$-functions and twisted Yoshida lift.  Restrict to the
one-parameter family of Section 7.2, of weights
\[
 (2+4\mu,2+2\mu,-2\mu,-\mu).
\]
Let $\mathcal M_{\mathrm{et}}$ be the torsion-free pullback of the
Siegel Galois sheaf, a free rank-four module on this disc, and use
\[
 \mathcal M=\mathcal M_{\mathrm{et}}^{\vee}(\mathbf t_1)
\]
as in LZ Section 11.  Here $\mathbf t_1$ is the family cyclotomic
twist whose value at a classical point is $t_1$.  Proposition 7.2.4
identifies the semisimplification of the fiber of
$\mathcal M_{\mathrm{et}}$ with
$\operatorname{Ind}\rho_{\pi,p}(t_1)$; hence the fiber of
$\mathcal M$ at the central point, where $t_1=0$, has
semisimplification $V$.  The trace comparison in LZ, p.~21,
suffices here. Since (H.1) makes this semisimplification
irreducible, the fiber itself is isomorphic to \(V\).
The Hilbert family construction requires no smoothness of the entire
Siegel eigenvariety at this point.

LZ Theorem~8.1.1, pp.~21--22, supplies a family of Euler-system classes
for this module. Its construction uses
\citet[Theorems~2.6.2 and~7.1.1, pp.~4 and~15]{fer-LoefflerRockwoodZerbes2024},
which give finite generation and the ordinary family classes without
a large-image hypothesis.
Its last assertion places all the classes in a single finitely generated
module over the power-bounded functions on the disc.  This uniform
integrality assertion is prior to, and independent of, condition (BI).
There is no lattice mismatch in applying the hypotheses.  If one stable
lattice in an irreducible representation has absolutely irreducible
reduction, every stable lattice is homothetic to it: scale the second
lattice into the first but not into its maximal-ideal multiple.  Its
nonzero residual image is the whole irreducible reduction, and
Nakayama's lemma makes the inclusion an equality.  Thus the lattice
obtained from the family has the same Mazur--Rubin properties.  The
same argument applies after any of the allowed coefficient extensions
and auxiliary twists.
Write the finite central character as $\psi\circ N_{F/\Q}$.
Take $r=3$ and an integer $c>1$ prime to $6p$ and the tame level
with $\psi(c)=1$, as in LZ, \S5.3.
Enlarge $S$ by the prime factors of $c$ and use the corresponding
$\mathcal R$, so that every Euler-system index is prime to $c$.
For the sign containing the central critical value, Theorem 8.2.1
expresses the regulator of these classes as the product of the desired
family $p$-adic $L$-function, a smoothing factor, and an auxiliary
one-variable family $L$-value.  Here the completed explicit reciprocity
law is used in its current scope:
\citet[Theorem~A, p.~4; Theorem~6.6.4, p.~14 of the April 2026
author version]{fer-LoefflerZerbes2026} assumes $r_1-r_2\geq3$.  For our family this difference
is $k_2-2=2\mu$.  The classical weights $\mu\geq2$ in the weight
disc form a Zariski-dense subset, satisfy this restriction, and also
have $r=3\leq2\mu$. More precisely, take $\mu$ divisible by $p-1$ on this disc.
The Siegel weights are $(2+3\mu,2+\mu)$, so $r_2=\mu-1$.
For even $j$ in $[-2\mu,-\mu-1]$ put $q=j+2\mu$.
Then $0\le q\le r_2$ and $q+r\equiv r_2\bmod 2$.
The lift of LZ Theorem~6.1.1 is globally generic, unramified
and ordinary at $p$ by the two ordinary refinements
(LZ, \S\S6.1--6.2). At these nonparallel weights the two real infinity
types are distinct, so the Hilbert representation is inequivalent to
its quadratic conjugate. Its automorphic induction to
$\operatorname{GL}_4$ is cuspidal. The spin transfer of this lift
therefore excludes the CAP and endoscopic cases in Theorem~A.
For the tame characters use the equivariant formula of LZ
Theorem~5.4.2, p.~16, and Proposition~6.4.1, p.~18.
At each such weight the period comparison is the same on every
$\Delta_m$-character, since the maps comparing the two lines
are defined before the tame twist. This is the identity continued
in LZ Theorem~8.2.1. At $\mu=0$ one takes its leading term.  The auxiliary factor is not identically
zero: at sufficiently large classical $\mu$, its evaluation is at the
noncentral critical integer $-\mu+3$, and nonvanishing follows from
Proposition 2.3.7.  It may vanish at $\mu=0$, which is precisely why the
leading-term argument is needed.

The independence of the comparison ratio from the cyclotomic variable
can be checked explicitly in this argument. On a fixed
cyclotomic component choose a nonzero integer $b$ divisible by $p-1$
and prime to $p$. At classical weight $\mu$, the allowed integral
cyclotomic exponents form $[-2\mu,-\mu-1]$. The pairs $(\mu,j)$ for
which both $j$ and $j+b$ lie in that interval are dense in the product
of the two discs: choose arbitrarily large positive $\mu$ in any
prescribed residue class, then choose $j$ in its growing interval in
any prescribed residue class. The classical comparison ratio depends
only on $\mu$, so its meromorphic continuations at $j+b$ and at $j$
agree on this dense set and hence identically. Integer multiples of
$b$ are dense in the additive $p$-adic parameter disc. Continuity,
or differentiation along translations tending to zero, therefore
makes the ratio independent of the cyclotomic variable. This is the
one-variable meromorphic comparison used in LZ Theorem~8.2.1; its
zeros or poles at the central weight are handled by the following
leading-term argument.

Assume now that $L(\pi,1)\ne0$. Let $X$ be a parameter
at the central point. Divide the meromorphic comparison functional
by the auxiliary family value as in LZ, p.~31. Its pairing with
the family regulator is the first Hilbert $p$-adic $L$-function
times the smoothing factor, regular at $X=0$.
At the central critical character the smoothing factor for $r=3$ is
\[
 (c^2-c^4)(c^2-c^{-2})\ne0.
\]
The ordinary interpolation factors are nonzero by Proposition 3.1.5.
Consequently $L(\pi,1)\ne0$ gives a nonzero specialization
at $m=1$. This verifies the nonvanishing required in LZ
Assumption~10.3.2 and in particular rules out an identically
zero bottom class before division by $X^h$. Indeed an identically zero class would give
an identically zero pairing.

Divide the entire family
of Euler classes by its largest common power $X^h$.  Lemma 10.1.1 and
Proposition 10.1.4 show that the specialized classes form a nonzero
Euler system in one fixed stable lattice.  In particular no separate
denominator depending on $m\in\mathcal R$ is introduced.  The two nested
ordinary local submodules have ranks two and three, as in Section 11.
Complex conjugation has two eigenvalues of each sign.  The local
vanishing conditions of Assumption 9.5.1 hold by Proposition 3.3.1,
also after the finite unramified extensions at $p$ supplied by $\Delta_m$.
One can equivalently check this by purity: the unramified part of each
ordinary one-dimensional character has a Frobenius eigenvalue of
nonzero Weil weight, so no power of it is $1$.  The same applies to
the dual local subquotients.

For the Euler-to-Kolyvagin map in LZ Remark~9.4.1,
no $p$-power of Frobenius at an auxiliary prime has eigenvalue
one, by purity, also after finite twisting.
The precise hypotheses of Proposition 10.2.2 are now satisfied: they
are (H.0)--(H.4) for $T$ and its $\Delta_m$-twists, not (BI).  Thus some class has nonzero image in the rank-one local quotient.
By the invariant vanishing, the regulator on this quotient is injective
(LZ, \S10.3).  Theorem~10.3.3 now gives order $-h$ for the
meromorphic functional. Its leading term identifies
this regulator with the desired $p$-adic $L$-function times the
smoothing factor, up to a nonzero constant resulting from a basis of
the one-dimensional crystalline space.

For the map in LZ Corollary~9.6.2 one can take the integral
Coleman map as in the proof of Theorem~12.2.2, p.~32.
Equivalently, on each component take the map from the local
Iwasawa cohomology of the rank-one quotient to its double dual.
Indeed it has no $p$-torsion, by vanishing of degree-zero Iwasawa
cohomology modulo a uniformizer. After inverting $p$ the regulator
identifies it with a free module of rank one by LZ, \S10.3.
It is thus torsion-free of rank one. Over the regular local
ring of dimension two the double dual is free, and the map is an
isomorphism at every height-one prime. Its kernel and cokernel
are therefore pseudo-null. At the central characteristic-zero prime
its value on the bottom class is a unit. Corollary~9.6.2 with $k=0$
now makes the ordinary Selmer characteristic ideal a unit there.  Multiplying the chosen
lattice or regulator by a power of $p$ does not affect this conclusion.
This is why the integral Betti lattice and the (BI)-dependent
normalization of Section 3.2.3 are unnecessary.

For completeness, let $\Lambda$ denote the cyclotomic Iwasawa algebra
on the component containing the central character, and let $\mathfrak q$
be its characteristic-zero height-one prime. Write
$\widetilde H^i_{\mathrm{Iw}}$ for the cohomology of the Selmer complex
with ordinary conditions at both places above $p$. The preceding
characteristic-ideal conclusion gives
$(\widetilde H^2_{\mathrm{Iw}})_{\mathfrak q}=0$.
By LZ Proposition~3.3.5, p.~11, its first cohomology injects into global
Iwasawa cohomology and is torsion-free; the Euler-characteristic rank
formula gives rank zero, so $\widetilde H^1_{\mathrm{Iw}}=0$ on this
component. The derived base-change argument in the proof of LZ
Theorem~12.3.1, p.~33, now gives
\[
0\longrightarrow
\widetilde H^1_{\mathrm{Iw}}\otimes_\Lambda\kappa(\mathfrak q)
\longrightarrow \widetilde H^1(\text{central fiber})
\longrightarrow
\operatorname{Tor}_1^\Lambda
 (\widetilde H^2_{\mathrm{Iw}},\kappa(\mathfrak q))
\longrightarrow0.
\]
Both end terms are zero. Global degree-zero and degree-three terms,
and the local exceptional terms, vanish rationally by irreducibility
and the local and dual invariant vanishing established above.
At this weight-two critical character the ordinary subspace is a
cyclotomic twist of an unramified line and its quotient is unramified; their nontrivial
Frobenius eigenvalues identify the ordinary local condition with the
Bloch--Kato condition. Thus the central-fiber group is the required
finite Selmer group, which vanishes. This is the formal base-change
deduction, rather than an application of the (BI) version of the stated
main theorem. The integral period normalization is unnecessary because
powers of $p$ are units at $\mathfrak q$.
\end{proof}

\phantomsection\label{sec:iiib-induction-hilbert}
\paragraph{The coefficient prime and the change of field.}
One can also ask how much of the irreducibility argument follows
from the automorphic representation. Put \(W=\rho_{\pi,p}^{\vee}\).
LZ Theorem~2.4.1, p.~6, already gives irreducibility over the
coefficient field for the Hilbert representation. For comparison,
OpenAI \cite[Definition~9.16 and Theorem~9.17, pp.~78--80]{IIIBStrongAV}
gives absolute irreducibility at every finite coefficient place
for regular algebraic polarizable cuspidal representations. Here
the weight-two discrete series has the infinitesimal character
of the trivial algebraic representation at each real place.
The identity \(\pi\simeq\pi^\vee\otimes(\omega_\pi\circ\det)\)
gives the polarization, since the central character
\(\omega_\pi\) has sign \(+1\) at both real places. In the proof
of that theorem the dimension of the endomorphism space of the
semisimple realization over an algebraic closure is the order
of the pole at \(s=1\) of the incomplete Rankin--Selberg
product in unitary normalization, by Theorem~9.2. The simple
Rankin--Selberg pole of the completed self-product with the dual
bounds this dimension by one.

This comparison concerns \(W\) over \(F\). Over \(\mathbb Q\)
the induced representation has repeated Hodge--Tate weights,
since each of the two places contributes the same pair.
If \(\sigma\) lifts the nonidentity automorphism of \(F\), then
\[
 V|_{G_F}\simeq W\oplus W^\sigma .
\]
Over an algebraic closure, if \(W\) is simple and the summands
are inequivalent, every \(G_F\)-submodule is a sum of summands
and \(\sigma\) interchanges them. Thus \(V\) is simple. If the
summands are equivalent, Frobenius reciprocity gives
\(\dim\operatorname{End}_{G_{\mathbb Q}}(V)=2\).
Even absolute irreducibility in characteristic zero leaves
(H.1) at the chosen prime to be proved. The CM calculation
in Lemma~\ref{lem-fermat-thirteen-thirteen-mr} does this directly.
The Selmer criterion uses no result of the preprint.

\subsection{The cubic twists of the cyclic-quartic CM surface}

Let $\mathcal K$ be the Klein quintic
\[
 A^4B+B^4C+C^4A=0,
\]
let $c$ be the rational order-three coordinate permutation, and let
$B=\mathcal K/\langle c\rangle$.  Thus $B$ has the genus-two model
\[
 v^2=1-12t+52t^2-104t^3+104t^4-52t^5.
\]
Put $A_B=\operatorname{Jac}(B)$, $L=\mathbb Q(\zeta_{13})$,
$H=\langle3\rangle\subset(\mathbb Z/13\mathbb Z)^\times$, and
$K=L^H$.  Then $K$ is cyclic quartic CM, with real quadratic subfield
$F=\mathbb Q(\sqrt{13})$.  Let $\chi$ be a nontrivial cubic character
modulo $13$.

\begin{lemma}[The CM algebra is defined over the quartic field]
\leavevmode\clubpenalty=10000\relax\label{lem-fermat-thirteen-thirteen-cm-field}\ignorespaces
There is a degree-four CM algebra
$K\hookrightarrow\operatorname{End}^0_K(A_B)$.  On the four CM lines
the action of $G_{\mathbb Q}$ is the natural transitive cyclic
permutation through $\operatorname{Gal}(K/\mathbb Q)$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-061}\ignorespaces
Let $\tau$ denote the order-thirteen diagonal automorphism of
$\mathcal K$ over $L$, with $c\tau c^{-1}=\tau^3$.  The operator
\[
 \theta=\tau+\tau^3+\tau^9
\]
commutes with $c$ and hence induces an element of
$\operatorname{End}^0_{\overline{\mathbb Q}}(A_B)$; explicitly use
pullback, this operator, and norm,
and divide by the degree $3$ of the quotient map.  The Galois
subgroup $H$ fixes this operator, since it permutes its three terms.
The induced endomorphism is consequently defined over $K$.

The quotient by $\tau$ is the projective line and its three branch
points are totally ramified.  Equivalently each nonidentity power of
$\tau$ has three fixed points, so its trace on first cohomology is
$-1$.  It follows that the nontrivial order-thirteen characters
occur once each in the Tate module of
$\operatorname{Jac}(\mathcal K)$.  Taking the
$c$-invariant part leaves one line for each of the four $H$-orbits.
The eigenvalues of $\theta$ are the Gaussian periods
\[
 \sum_{h\in H}\zeta_{13}^{ah},
 \qquad aH\in(\mathbb Z/13\mathbb Z)^\times/H.
\]
They are distinct: equality of two such sums would give a nonzero
rational polynomial of degree at most $12$, with constant coefficient
zero, divisible by $1+X+\cdots+X^{12}$.  They are therefore the four
conjugates of a generator of $K$.  This proves the asserted embedding.
Conjugation $\zeta_{13}\mapsto\zeta_{13}^b$ takes the period
indexed by $aH$ to that indexed by $baH$. On the Tate module
with coefficients fixed, $g$ takes the line indexed by $aH$
to that indexed by $b^{-1}aH$, since $g\tau g^{-1}=\tau^b$.
Both actions are transitive.  Only this CM
subalgebra is needed below; no larger endomorphism-field assertion
is being assumed.
\end{proof}

\begin{lemma}[Explicit Mazur--Rubin conditions]
\leavevmode\clubpenalty=10000\relax\label{lem-fermat-thirteen-thirteen-mr}\ignorespaces
For all but finitely many primes $p\geq7$ splitting completely in
$K\mathbb Q(\zeta_3)$, each of the representations
\[
 V_p(A_B)\otimes\chi^a,\qquad a=1,2,
\]
and their duals and Tate twists satisfies (H.0)--(H.4).  The same is
true after a further twist by any $p$-power-order Dirichlet character
$\eta$ whose conductor is prime to $13p$.  In particular it is true
for the square-free auxiliary characters of
Proposition~\ref{prop-fermat-thirteen-rational-hilbert}.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-062}\ignorespaces
Discard primes dividing the index of the CM order in
$\mathcal O_K$, the polarization degree or the conductor, and choose the four CM idempotents over $\mathbb Z_p$.
The Tate lattice is their direct sum, with each summand rank one.
Index them by $0,1,2,3$ cyclically, with complex conjugation adding
$2$.  Since the cyclic quartic field has no proper CM subfield, its
CM type is, after cyclic relabeling, $\{0,1\}$.

At a split good prime $p$, each CM line is a crystalline character
of $G_{\mathbb Q_p}$ with cyclotomic exponent $0$ or $1$. Restricted
to inertia it is therefore respectively $1$ or the cyclotomic
character $\varepsilon_p$; the remaining crystalline rank-one
factor is unramified.  The cyclotomic character maps inertia onto
$\mathbb Z_p^\times$.  The four Galois conjugates of this inertia
group thus supply, for arbitrary units $u_i$, the four diagonal
matrices
\[
 \begin{split}
 &\operatorname{diag}(u_1,u_1,1,1),\quad
 \operatorname{diag}(1,u_2,u_2,1),\\
 &\operatorname{diag}(1,1,u_3,u_3),\quad
 \operatorname{diag}(u_4,1,1,u_4).
 \end{split}
\]
They lie in $G_K$; both $\chi$ and every allowed $\eta$ are trivial
on them.  Their product is
\[
 \operatorname{diag}(u_1u_4,u_1u_2,u_2u_3,u_3u_4),
 \qquad \varepsilon_p= u_1u_2u_3u_4.
\]
In particular every integral torus element
\[
 \operatorname{diag}(a,b,c,d),\qquad ac=bd,
\]
is supplied: take $(u_1,u_2,u_3,u_4)=(1,b,c/b,a)$.
Its cyclotomic multiplier is $ac$.  This proves the required exact
torus-image assertion by local crystalline characters, without an
unverified index assertion for a global CM reciprocity image.

For (H.1), the four diagonal characters of this torus are pairwise
distinct modulo $p$, and its residual image has order prime to $p$.
Every invariant subspace over an algebraic closure of the residue
field must therefore be a sum of CM lines.  The cyclic Galois action
on these lines is transitive, so there is no proper such subspace.
This is absolute irreducibility.  Scalar twisting by $\chi^a$ does
not change it, and the residual character of $\eta$ is trivial.

For (H.2), choose $g\in I_{13}\cap G_K$ with $\chi(g)$ a primitive
cube root $\zeta$ in $\mathbb Z_p^\times$.  This is possible because
$13$ is totally ramified in $L$ and the subgroup $H$ fixing $K$
maps nontrivially under $\chi$.  The element $g$ has
$\varepsilon_p(g)=1$, and its action on the CM lines is diagonal.
Polarization implies that its two opposite products are both $1$.
Using the torus just constructed, multiply $g$ by a product of
conjugate $p$-inertia elements so that its untwisted Tate action becomes
\[
 D=\operatorname{diag}(\zeta^{-a},1,\zeta^{a},1).
\]
The adjusting product has cyclotomic multiplier $1$.  The resulting
element $\tau$ fixes $\mu_{p^\infty}$ and has $\eta(\tau)=1$;
on the $\chi^a$-twist its eigenvalues are
\[
 1,\ \zeta^a,\ \zeta^{2a},\ \zeta^a.
\]
Exactly one is $1$, and the other three differ from $1$ by units.
Thus $T/(\tau-1)T$ is free of rank one.  Duals have the same property,
and Tate twists do not alter the action of this $\tau$.

For (H.3), use the same inertia construction for $-I_4$, whose
cyclotomic multiplier is $1$.  Denote the resulting Galois element
by $z$.  It is trivial under $\chi$ and $\eta$, and its image is
central in the joint image of the representation and
$\varepsilon_p$.  It acts by $-1$ on the residual module and its
Cartier dual.  Sah's elementary cocycle identity consequently
annihilates the two required first cohomology groups by $2$.
Explicitly, for a continuous cocycle $f$ and a central $z$,
\[
 (z-1)f(g)=(g-1)f(z).
\]
Here $z-1=-2$ is invertible, so $f$ is the coboundary of
$-f(z)/2$.  Thus both groups vanish.  This also applies to the infinite
joint image by the identical continuous-cocycle calculation.
Hypothesis (H.0) is finite freeness and finite ramification; (H.4)
holds since $p\geq5$.  The argument proves every assertion for the
further $\eta$-twists as well.
\end{proof}

\begin{proposition}[The exponent-thirteen split-prime Selmer consequence]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-thirteen-thirteen-split-prime}\ignorespaces
Let $P_{13}$ be the rational fourfold complementary to $A_B$ in the
Klein-quintic Jacobian.  The decomposition in Proposition~\ref{prop-fermat-thirteen-thirteenpartial} is
\[
 V_p(P_{13})\simeq
 (V_p(A_B)\otimes\chi)\oplus(V_p(A_B)\otimes\chi^2)
\]
after adjoining the cubic character values, and that proposition proves $L(P_{13},1)\ne0$.  For all but finitely many rational primes $p$ splitting completely in
$K\mathbb Q(\zeta_3)$,
\[
 H^1_f(\mathbb Q,V_p(P_{13}))=0,
 \qquad T_p\Sha(P_{13}/\mathbb Q)=0.
\]
\end{proposition} \sourcecredit{The inputs are \citet[\S7, Theorem~10, pp.~511--512; Theorem~11(i),
p.~512]{fer-SerreTate1968}; \citet[Proposition~12.1, p.~206 in the retypeset author version]{fer-JacquetLanglands1970}; \citet[Proposition~B.2.7, pp.~654--655]{fer-Nekovar2012}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-063}\ignorespaces
In \citet[\S4, Theorem~5(i) and Corollary~2,
pp.~501--502]{fer-SerreTate1968} take both the ground field
and the CM field to be \(K\). Indeed
Lemma~\ref{lem-fermat-thirteen-thirteen-cm-field} gives
the action over \(K\), and \([K:\Q]=4=2\dim A_B\).
Thus \(V_p(A_B)\) has rank one over \(K\otimes\Q_p\)
and \(G_K\) acts by scalars in this algebra.

To compare the realizations, let \(\psi\) be the determinant
of the ground-field action on the tangent space at the origin,
taken over the CM field. Write \(\psi_p,\psi_\infty\) for the
induced maps on the corresponding local components.
In the formulation of the results of Shimura, Taniyama and
Weil by \citet[\S7, Theorems~10 and~11(i), pp.~510--513]{fer-SerreTate1968},
the idelic homomorphism \(\varepsilon\) to \(K^\times\)
restricts to \(\psi\) on principal ideles. Hence the two
expressions
\[
  \varepsilon(a)\psi_p(a_p^{-1}),\qquad
  \varepsilon(a)\psi_\infty(a_\infty^{-1})
\]
are trivial on principal ideles. The first gives the action on
the Tate module after extension of scalars to \(\Q_p\).
Composing the second with the complex embeddings of the CM
field gives the Gr\"ossencharacters
\cite[pp.~513--514]{fer-SerreTate1968}.
The primitive CM character over $K$ then induces over its real quadratic
subfield $F$ a weight-two cuspidal Hilbert representation $\pi_0$.
This is the quadratic induction theorem of
\citet[Proposition~12.1, p.~206 in the retypeset author version]{fer-JacquetLanglands1970}.
Its norm-factorization obstruction to cuspidality is absent because
the two exponents of our CM character at every complex place differ
by $1$.  Its induced real Weil parameter is the weight-two discrete
series parameter; the relation $|a_w-b_w|=k_v-1$ is also recorded
in \citet[Proposition~B.2.7, pp.~654--655]{fer-Nekovar2012}.
Fix the cohomological convention of LZ: $\rho_{\pi_0,p}$ is the
cohomological representation, so its dual induces to
$W=V_p(A_B)$.  Write $\chi$ also for the automorphic character
corresponding to the chosen Galois character in this convention;
explicitly its unramified local value is the value of the Galois
character on the geometric Frobenius used in LZ's Euler polynomial.
Thus automorphic twisting by this $\chi$ twists $\rho_{\pi_0,p}$
by the Galois character $\chi$.  Define
\[
 \pi_a=\pi_0\otimes\chi^{-a},\qquad
 \operatorname{Ind}_{G_F}^{G_{\mathbb Q}}\rho_{\pi_a,p}^{\vee}
      =W\otimes\chi^a,\qquad a=1,2.
\]
This fixes the normalization rather than choosing it after applying
the theorem.  Labeling Dirichlet characters by their values on
arithmetic instead of geometric Frobenius interchanges $a=1,2$
and does not change the pair.  Pairing opposite CM lines by the
polarization shows that its determinant on the Tate side is
cyclotomic.  The finite central character of $\pi_a$ is
$\chi^{-2a}\circ N_{F/\mathbb Q}$, which satisfies the
norm-factorization hypothesis of
Proposition~\ref{prop-fermat-thirteen-rational-hilbert}; it need not be trivial.
The form is not a twist of a base change. Otherwise its two conjugate projective Galois representations over $F$ would be isomorphic. On the four embeddings of $K$ arranged cyclically, the ratio of the two ordinary CM constituents of one induced form has labeled Hodge--Tate weights $(1,1,-1,-1)$ up to cyclic permutation and overall sign. Conjugation by a lift of the nonidentity element of $\Gal(F/\Q)$ shifts these four entries by one place. The shifted vector is neither the original nor its negative, whereas projective equivalence of the two sums of distinct characters would identify their character ratios up to inversion. Scalar twists cancel from that ratio.  Their induction
to $G_{\mathbb Q}$ is irreducible by the same CM-line argument as
in Lemma~\ref{lem-fermat-thirteen-thirteen-mr}.

At the chosen split primes both Hilbert ordinary conditions hold:
the rank-one CM characters are crystalline, and each opposite pair
has one exponent $0$ and one exponent $1$.  All local invariants
required in the Euler-system argument vanish, also after the
unramified $p$-power auxiliary extensions at $p$: a Frobenius power
cannot turn a Weil eigenvalue of absolute value $p^{1/2}$ or
$p^{-1/2}$ into $1$.  Lemma~\ref{lem-fermat-thirteen-thirteen-mr} gives exactly
the auxiliary-twist conditions.  The product formula for the
$L$-function and $L(P_{13},1)\ne0$ imply the nonvanishing of each
of the two twisted central values.  Apply
Proposition~\ref{prop-fermat-thirteen-rational-hilbert} to the two Hilbert forms,
$\pi_1$ and $\pi_2$, with the displayed dual identification.
Shapiro's lemma then
gives finite-Selmer vanishing over $\mathbb Q$ for both summands.
Finite extension of the coefficient field is faithfully flat,
so the asserted vanishing for $V_p(P_{13})$ follows.

The Kummer exact sequence identifies the rational Bloch--Kato
Selmer group of an abelian variety with its pro-$p$ Selmer group
tensored with $\mathbb Q_p$.  Thus the Tate module of its
Tate--Shafarevich group becomes zero after tensoring with
$\mathbb Q_p$.  That Tate module is torsion-free over $\mathbb Z_p$,
so it is zero.  This proves the claim.  It does not claim finiteness
of the entire Tate--Shafarevich group.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-fermat-thirteen-thirteen-selmer-intro}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-064}\label{thm-fermat-thirteen-thirteen-selmer-intro:proof}\ignorespaces
The morphism $X_{13}\to P_{13}$ just constructed generates the fourfold by differences, so its image cannot be a translate of an elliptic subvariety. The arithmetic vanishing at the completely split primes and the split-prime criterion prove the claim at thirteen. For $m=n/13$ the plus source maps by $[X^m:Y^m:Z^m]$ and the classical $X^n+Y^n=Z^n$ maps by $[X^m:Y^m:-Z^m]$ to the plus $X_{13}$. Composing with the generating morphism preserves both geometric hypotheses, which proves the assertion for all indicated multiples in both sign conventions.
\end{proof}

\section{A rank-zero sixfold and proper descent at nineteen}
\label{sec-fermat-nineteen}
A proper Fermat curve admits no boundary inertia argument. Instead, a generating morphism to an abelian variety of rank zero and finite Tate--Shafarevich group detects its points by finite abelian coverings. Here the generating factor occurs as the six-dimensional complement of an order-three quotient. The known rational rank and quotient model enter as inputs. We follow the argument of \cite[\S\S10.7--10.9, pp.~66--76]{q31-FermatQuotientsAI2026}, which obtains the descent condition by computing a family of complex Hecke twists.

\begin{theorem}[Proper descent at multiples of nineteen]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-nineteen-descent}\ignorespaces
Let $n$ be a positive multiple of $19$. The modified adelic points of the proper Fermat curve $X_n$ that survive finite abelian descent are exactly $X_n(\Q)$. Here the modified adelic space at a real place retains connected components. This holds both for $X_n:X^n+Y^n+Z^n=0$ and the classical model $X^n+Y^n=Z^n$. For even $n$ the plus model has empty real locus. For $X_{19}$ a generating map to a rational rank-zero sixfold with finite full Tate--Shafarevich group supplies the descent obstruction.
\end{theorem}

\subsection{The exponent-nineteen quotient and its arithmetic criterion}
\label{sec-fermat-nineteen-nineteen-arithmetic}

Let $C$ be the smooth projective curve with affine equation
\[
 y^{19}=x(1-x)^7,
\]
and put $J=\operatorname{Jac}(C)$.  Write
\[
 K=\mathbb Q(\zeta_{19}),\quad H=\langle7\rangle
 \subset\operatorname{Gal}(K/\mathbb Q),\quad
 K_0=K^H,\quad F=K^+,\quad F_0=K_0^+.
\]
Thus $[K:\mathbb Q]=18$, $[K_0:\mathbb Q]=6$,
$[F:\mathbb Q]=9$, and $[F_0:\mathbb Q]=3$.

\begin{proposition}[A sufficient simple-zero certificate]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-nineteen-nineteen-rankone}\ignorespaces
There are abelian varieties $A,P$ over $\mathbb Q$ of dimensions
three and six respectively, and a rational isogeny
$J\sim_{\mathbb Q} A\times P$, such that
\[
 \operatorname{rank} A(\mathbb Q)=1,
 \qquad \operatorname{rank} P(\mathbb Q)=0.
\]
If
\[
 L'(J/\mathbb Q,1)\ne0,
\]
then $\Sha(J/\mathbb Q)$ and $\Sha(P/\mathbb Q)$ are finite.
Consequently a simple central zero supplies a nonconstant map
from the Fermat curve of exponent nineteen to a rank-zero abelian
variety with finite Tate--Shafarevich group.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~1.6(2), p.~206]{fer-McCallumTzermias2004}; \citet[Lemma~1.6 and following remarks, pp.~205--207]{fer-GrossRohrlich1978}; \citet[\S\S2.1--2.2 and 3.4, author pp.~5--6 and 15]{fer-ShuExpanded2021}; \citet[Theorems~10--11]{fer-SerreTate1968}; \citet[Proposition~12.1]{fer-JacquetLanglands1970}; \citet[\S5, Corollary~2, p.~22]{fer-Faltings1986}; \citet[Theorem~A, p.~28; proof in \S7.2, p.~143]{fer-Zhang2001}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-065}\ignorespaces
The rational automorphism
\[
 c(x,y)=\left(\frac1{1-x},-\frac{y^7}{(1-x)^3}\right)
\]
has order three.  Indeed its second iterate is
\[
 c^2(x,y)=\left(\frac{x-1}{x},
                 -\frac{y^{11}}{x(1-x)^4}\right),
\]
and its third iterate is the identity, using $y^{19}=x(1-x)^7$.
The map on the $x$-line has the two fixed points
$x^2-x+1=0$.  Above either fixed point its action on the
nineteen-element geometric fiber has multiplier $7$ in
$\mathbb F_{19}$, hence exactly one fixed point.  It cyclically
permutes the three branch points, so there are no further fixed
points.  Riemann--Hurwitz gives genus three for
$B=C/\langle c\rangle$.  Put $A=\operatorname{Jac}(B)$ and
\[
 e=\frac{1+c+c^2}{3}\in\operatorname{End}^0_{\mathbb Q}(J).
\]
The image of $e$ is isogenous to $A$, while the image of $1-e$
defines the six-dimensional complementary factor $P$.

The curve $C$ over $\mathbb Q$ is isomorphic to the curve
$F_{7,1,-8}$ in \citet[Theorem~1.6(2), p.~206]{fer-McCallumTzermias2004},
by interchanging $x$ and $1-x$. Their theorem proves
$\operatorname{rank}J(\mathbb Q)=1$. To check the dimension count on p.~225, use the full Selmer group of p.~206. For $(7,1,-8)$ the Fermat quotient is zero, $19$ is regular and $-56B_{16}\equiv15\bmod19$. By \citet[Theorem~4.16 and Corollary~4.18, pp.~35--36]{fer-ShuExpanded2021} with $\delta=1$, the four lines have indices $10,12,14,16$. One dimension comes from torsion. Thus it is the sum of the rational rank and $\dim_{\mathbb F_{19}}\Sha(J/K)[\lambda]$ that equals three, with $\lambda=\zeta_{19}-1$. The pairing in \citet[Theorems~1.2 and 1.4, p.~205]{fer-McCallumTzermias2004} forces the latter dimension to be at least two by the alternation argument of Proposition~\ref{q31-prop:thirtyone-rational-factors} below. The rank is positive by \citet[Theorem~2.1, pp.~208--209]{fer-GrossRohrlich1978} with $s=7$.
On the one-dimensional space $J(\mathbb Q)\otimes\mathbb Q$,
the order-three operator $c$ must act trivially, since
$\mathbb Q^\times$ has no nonidentity element of order three.
Thus the entire rank is in the image of $e$, proving the two
rank assertions.  This does not yet assert finiteness of any
full Tate--Shafarevich group.

We identify the Hilbert form needed for that finiteness assertion.
Let $\tau(x,y)=(x,\zeta_{19}y)$.  The relation
$c\tau c^{-1}=\tau^7$ gives an action over $K$ of the crossed
product algebra
\[
 K\rtimes H\simeq\operatorname{End}_{K_0}(K)
                  \simeq M_3(K_0)
\]
on $J$.  This algebra is simple, and its homomorphism to
$\operatorname{End}^0_K(J)$ is nonzero, so it is injective.
Here the generator of $H$ acts as $c$, with $c^3=1$; thus the
crossed product has the trivial factor set.
Complex conjugation on the field of definition takes
$\tau$ to $\tau^{-1}$ and fixes $c$.  Under the displayed
identification this is the conjugation on endomorphisms induced
by the involution on $K$.  Since $K=FK_0$, taking its fixed
subalgebra gives
\[
 \operatorname{End}_{K_0}(K)^{\operatorname{Gal}(K/F)}
       =\operatorname{End}_{F_0}(F)\simeq M_3(F_0)
       \subset\operatorname{End}^0_F(J).
\]
The idempotent $e$ is the rank-one trace projector in this
matrix algebra.  Matrix units therefore give an $F$-isogeny
\[
 J_F\sim_F A_F^3.
\]
This is an isogeny over the degree-nine real field, not an
unproved rational splitting into three copies.

The CM type and the Hecke coefficients also identify the
simple factor. Use the convention of
\citet[\S2.1, p.~5]{fer-ShuExpanded2021} for the character
of \citet{IIIBWeilJacobi}. For \(J_K\) the type \(\Phi\)
consists of those \(a\) for which the least positive residues
of \(a,7a,11a\) sum to \(19\). In the Jacobi-sum formula
on principal ideals \((x)\), for \(x\equiv1\) modulo
\((1-\zeta_{19})^2\), the exponents come from the inverse
type. Explicitly,
\[
 \begin{aligned}
 \Phi&=\{1,2,3,4,6,7,9,11,14\},\\
 \Phi^{-1}&=\{1,5,7,10,11,13,15,16,17\}
 \end{aligned}
 \qquad\text{in }(\Z/19\Z)^\times .
\]
Both sets have stabilizer exactly \(H\), as one also sees by
multiplying the lists by their elements
\cite[Lemma~1.6 and following remarks, pp.~205--207]{fer-GrossRohrlich1978}.  Consequently the induced type on
$K_0$ is primitive and $A$ is absolutely simple with CM by
$K_0$.  The Jacobi sum indexed by $(1,7,11)$ is unchanged
when all three indices are multiplied by $7$, since this
cyclically permutes the triple.  Its values therefore lie in
$K_0$.  The real quadratic-induction traces lie in $F_0$.

More explicitly, after extending the $\ell$-adic coefficient field,
write $\psi_a$ for the CM character indexed by
$a\in(\mathbb Z/19\mathbb Z)^\times$ on $G_K$.
The Jacobi-sum symmetry gives $\psi_{7a}=\psi_a$.
The three representations
\[
 W_a=\operatorname{Ind}_{G_K}^{G_F}\psi_a,
 \qquad a\in(\mathbb Z/19\mathbb Z)^\times/(\{\pm1\}H),
\]
are pairwise nonisomorphic: their restrictions to $G_K$ are
$\psi_a\oplus\psi_{-a}$, and the stabilizer of the CM type
is exactly $H$.  Each occurs three times in $V_\ell(J_F)$.
On these multiplicity spaces the operator $c$ is the regular
order-three action, so $e$ selects one copy of each.  Therefore
\[
 V_\ell(A_F)\otimes\overline{\mathbb Q}_\ell
       =\bigoplus_a W_a.
\]
This describes the three real-multiplication components explicitly.

Let $f$ be the Hilbert form over $F$ obtained by quadratic
automorphic induction of the Jacobi-sum Hecke character over
$K$.  The character is not a norm character, because its
two infinity exponents at each complex place differ by one.
Thus it gives a cuspidal parallel-weight-two form.  In unitary
normalization its restriction to $\mathbb A_F^\times$ is
$\eta_{K/F}$, so the determinant formula for induction makes
its finite central character trivial.  For the character, its restriction and induction see
\citet[\S\S2.1--2.2 and 3.4, pp.~5--6 and 15]{fer-ShuExpanded2021}.
Here the CM construction in
\citet[Theorems~10--11, pp.~511--513]{fer-SerreTate1968}
applies to \(J_K\) with the action of \(K\) of degree
\(18=2\dim J\). Cuspidality follows from the failure of
norm factorization by
\citet[Proposition~12.1, p.~206]{fer-JacquetLanglands1970}.

We use the arithmetic normalization for \(f\). If \(\pi\)
denotes its unitary representation, the Jacobi-sum identity of
\citet[\S2.2, p.~6]{fer-ShuExpanded2021} for
\((r,s,t)=(1,7,11)\) and \(\delta=1\) gives
\[
 L(f/F,s)=L^{(\infty)}(s-\tfrac12,\pi)=L(J/\mathbb Q,s).
\]
Here \(L^{(\infty)}\) omits the archimedean factors.
Indeed the unitary character divides a Jacobi sum at a good
prime of norm \(q\) by \(q^{1/2}\). The shift restores that
factor, so that the central point in the two outer expressions
is \(s=1\).
Every coefficient conjugate of $f$ has the same $L$-series:
conjugating its Hecke character is the same as reindexing
the primes of the abelian field $K$, which preserves norms.
The Hecke field is $F_0$.  Indeed it is contained in $F_0$
by the trace calculation, and a proper subfield would be
$\mathbb Q$.  In that case the existence statement immediately
before Zhang's Theorem~A supplies an attached elliptic curve
$E/F$, since $[F:\mathbb Q]$ is odd.  All three coefficient
conjugates would have the same two-dimensional system
$V_\ell(E)$, so the preceding representation identity and
the isogeny criterion of \citet[\S5, Corollary~2, p.~22]{fer-Faltings1986} would give $A_F\sim_F E^3$,
contradicting the absolute simplicity of $A$.
It follows that $A_F$ is the abelian variety attached to
$f$, with
\[
 L(A/F,s)=\prod_{\iota:F_0\hookrightarrow\mathbb R}L(f^\iota/F,s)
          =L(J/\mathbb Q,s)^3.
\]
The equality here is compatible with the preceding isogeny;
in particular one does not apply a rank-one theorem to the
degree-fifty-four $L$-function of $A/F$ itself.

\citet[Theorem~A, p.~28; proof in \S7.2, p.~143]{fer-Zhang2001}
applies to a parallel-weight-two Hilbert newform with trivial
central character if the totally real degree is odd or a
finite local conductor has exponent one.  For the odd-degree field used here, analytic order at most one gives finite full
Tate--Shafarevich group for the associated abelian variety.
There is no CM exclusion in that theorem.  Here $[F:\mathbb Q]=9$
is odd, so no auxiliary finite-place condition is needed.
The root number of $L(J/\mathbb Q,s)$ is $-1$, as verified
below.  The assumed nonzero derivative therefore makes
$f$ have analytic order exactly one.  Zhang's theorem gives
$\Sha(A/F)$ finite.

Finiteness of the full Tate--Shafarevich group is invariant
under isogeny over a number field.  Hence the $F$-isogeny
$J_F\sim A_F^3$ gives $\Sha(J/F)$ finite.
The kernel of restriction
$\Sha(J/\mathbb Q)\to\Sha(J/F)$ lies in
\[
 H^1(\operatorname{Gal}(F/\mathbb Q),J(F)).
\]
This group is finite: $J(F)$ is finitely generated, the
Galois group is finite, and its positive-degree cohomology
is killed by the group order.  Thus $\Sha(J/\mathbb Q)$ is
finite.  The rational isogeny $J\sim A\times P$ gives
$\Sha(P/\mathbb Q)$ finite as well.

Finally, the quotient map from the exponent-nineteen Fermat
curve to $C$, followed by a rational-cusp Abel map and a
nonzero integral multiple of $1-e$, is nonconstant into $P$.
Indeed the Abel image of $C$ generates $J$, so its image
under a surjection onto the positive-dimensional factor
$P$ generates $P$ and cannot be constant.
\end{proof}

\paragraph{Exact analytic input to be certified.}
For the triple $(r,s,t)=(1,7,11)$, the residue
\[
 r^r s^s(t-19)^t\equiv68\pmod {19^2}
\]
has Fermat quotient zero modulo $19$.  Equivalently the
sum of inverse representatives of the displayed CM type
is $95\equiv0\pmod {19}$.  \citet[Proposition~3.12(1), author p.~16]{fer-ShuExpanded2021} gives
Hecke conductor $\mathfrak P$, and therefore the induced
rational conductor is
\[
 N=|\operatorname{disc}K|\,N_{K/\mathbb Q}\mathfrak P
   =19^{17}\cdot19=19^{18}.
\]
\citet[Theorem~3.13, author pp.~17--18]{fer-ShuExpanded2021} gives the tame global sign
$\left(\frac2{19}\right)=-1$.
The completed function is
\[
 \Lambda(s)=N^{s/2}(2\pi)^{-9s}\Gamma(s)^9L(J/\mathbb Q,s),
 \qquad \Lambda(s)=-\Lambda(2-s).
\]
Thus a rigorous interval excluding zero for
$L'(J/\mathbb Q,1)$, or equivalently for $\Lambda'(1)$,
is sufficient. Proposition~\ref{prop-fermat-nineteen-nineteen-analytic-certificate}
proves such an interval using three degree-six factors.

\paragraph{The required character order.}
The subgroup $H$ of order three lies in the kernel of every
cubic Dirichlet character modulo nineteen, since that kernel
has order six.  Characters of order nine do restrict nontrivially to $H$
and give the factorization used in the next subsection. The arithmetic
criterion itself used the crossed-product algebra and odd-degree
real base change, independently of that analytic factorization.

\subsection{Exact degree-six Euler factors for the exponent-nineteen quotient}
\label{sec-fermat-nineteen-nineteen-euler}

Retain $C:y^{19}=x(1-x)^7$, its rational order-three automorphism
$c$, and $A=\operatorname{Jac}(C/\langle c\rangle)$ from
Proposition~\ref{prop-fermat-nineteen-nineteen-rankone}.  Put
$K=\mathbb Q(\zeta_{19})$, $H=\langle7\rangle$,
$K_0=K^H$, and let $\sigma$ be the automorphism induced by
$\zeta_{19}\mapsto\zeta_{19}^2$.  The cyclic group
$\operatorname{Gal}(K_0/\mathbb Q)$ has order six, and its
complex conjugation is $\sigma^3$.  Write $\lambda_0$ for the
unique prime over nineteen in $K_0$.

\begin{lemma}[An exact auxiliary class number]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-nineteen-nineteen-class-one}\ignorespaces
The field $K_0$ has class number one.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-066}\ignorespaces
Put $t=\zeta_{19}+\zeta_{19}^7+\zeta_{19}^{11}$. Its minimal
polynomial is
\[
 f(T)=T^6+T^5+2T^4-8T^3-T^2+5T+7,
\]
and the conductor--discriminant formula gives
$\operatorname{disc}K_0=-19^5$. Its Minkowski bound is
\[
 \left(\frac4\pi\right)^3\frac{6!}{6^6}\sqrt{19^5}
 <\left(\frac{200}{157}\right)^3\frac5{324}\,19^2
       \frac{4359}{1000}<51.
\]
Here $\pi>157/50$ and $\sqrt{19}<4359/1000$. The splitting
orders in the cyclic quotient of $(\mathbb Z/19\mathbb Z)^\times$
show that the prime ideals of norm at most fifty are exactly the
six over seven, the six over eleven, and the unique prime over
nineteen. Define
\[
\begin{split}
 u_7&=-\frac{18t^5+30t^4+56t^3-81t^2-72t+42}{77},\\
 u_{11}&=1-u_7,\\
 u_{19}&=\frac{-9t^5-15t^4-28t^3+79t^2-41t-21}{77}.
\end{split}
\]
Reduction modulo $f$ computes monic integral characteristic
polynomials for these three elements and gives
$N(u_7)=7$, $N(u_{11})=11$, and $N(u_{19})=19$.
Thus they are integral and generate primes of the indicated norms.
Galois conjugation generates all primes above seven and eleven;
the prime above nineteen is unique. Every ideal class therefore has
a representative which is a product of principal prime ideals,
by the displayed Minkowski bound. This proves the assertion.
All reductions, norms, and the exhaustive list of small prime ideals were also verified by an exact arithmetic program.
\end{proof}

\begin{proposition}[The degree-six Hecke factors]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-nineteen-nineteen-euler}\ignorespaces
The threefold $A$ has CM by $K_0$, with its CM algebra defined over
$K_0$. Its algebraic Hecke character has conductor $\lambda_0$ and
CM type $\{0,1,2\}$ in the cyclic order determined by $\sigma$,
up to conjugation. Its rational conductor is $19^6$ and its root
number is $-1$. For the order-nine Dirichlet character
$\chi(2)=\zeta_9$, one has
\[
 L(J,s)=L(A,s)L(A\otimes\chi,s)L(A\otimes\bar\chi,s),
\]
where all three factors have conductor $19^6$, gamma factor
$(2\pi)^{-3s}\Gamma(s)^3$, and local Euler factor one at nineteen.
The Euler polynomials at every other prime and the exact complex
root number are given by the formulas proved below.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~3.12(1), author p.~16]{fer-ShuExpanded2021}; \citet[\S2.1, author p.~5]{fer-ShuExpanded2021}; \citet[equation~(2.1), author p.~5]{fer-ShuExpanded2021}; \citet[\S3.1, equation~(3.4), author p.~9]{fer-ShuExpanded2021}; \citet[\S3.3, author p.~13]{fer-ShuExpanded2021}; \citet[equation~(3.2), author p.~9]{fer-ShuExpanded2021}; \citet[equation~(3.14), author p.~16]{fer-ShuExpanded2021}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-067}\ignorespaces
\par\medskip\noindent\textbf{The CM character and its normalization.} 
The endomorphisms $eae$, for $a\in K$, identify the corner
$e(K\rtimes H)e$ with $K_0$.  For $a\in K_0$ the endomorphism
$ea$ is defined over $K_0$, since the rational projector $e$
commutes with $a$ and $H$ fixes $a$.  Thus all the CM algebra
of $A$ is defined over $K_0$.  Its rank-one CM character,
denoted $\theta$, has values in $K_0$ and restricts to the
Jacobi-sum character $j$ over $K$.  This follows either by
applying the CM Hecke-character construction to $A$, or by
restricting the explicit representation of $J$ and applying
the projector $e$.  In the cyclic order determined by
$\sigma$, its type is $\{0,1,2\}$ up to rotation or inverse.
The inverse type is a rotation of this same set, so this
choice has no effect on the rational Euler polynomial.

For a prime $\ell\ne19$, let $e_\ell$ be its order modulo
nineteen and let $f_\ell$ be its order in
$(\mathbb Z/19\mathbb Z)^\times/H$.  If $\mathfrak p$ is a
prime of $K_0$ over $\ell$ and $\mathfrak P$ a prime of $K$
above it, then
\[
 \beta=\theta(\mathfrak p)\in K_0,\qquad
 j(\mathfrak P)=\beta^{e_\ell/f_\ell}.
\]
The quotient $e_\ell/f_\ell$ equals one for $e_\ell=1,2$
and three for $e_\ell=3,6,9,18$.  A cube root in $K_0$ is
unique, since $\mu(K_0)=\{\pm1\}$.

The restriction identity also proves the conductor descent,
without assuming an unstated CM conductor formula.  At
nineteen the extension $K/K_0$ is tame of degree three,
so its two absolute Galois groups have the same wild
inertia.  \citet[Proposition~3.12(1), author p.~16]{fer-ShuExpanded2021}
gives conductor one for $j$; in particular it is trivial
on wild inertia and nontrivial on inertia.  The same two
assertions therefore hold for $\theta$, whose conductor
over $K_0$ is exactly $\lambda_0$.  Away from nineteen it
is unramified, since $A$ is a factor of the Jacobian of
a curve with good reduction away from nineteen.

We use the Jacobi convention in \citet[\S2.1, author p.~5]{fer-ShuExpanded2021}: $j(\mathfrak P)=-\sum\chi(x)\chi(1-x)^7$.
In this convention
\[
 j(\mathfrak P)\equiv1\pmod{\lambda_K^2},
 \qquad \lambda_K=(1-\zeta_{19}).
\]
For an elementary verification, expand each character value
to first order in $\zeta_{19}-1$.  Over the residue field of
cardinality $q\equiv1\pmod{19}$, the sums of the character
exponents of $x$ and of $1-x$, with $x\ne0,1$, are divisible
by nineteen.  The constant term is $-(q-2)\equiv1\pmod{19}$.
This proves the congruence.  Stickelberger's identity and
the absolute value $|j|=\sqrt q$ are given in \citet[equation~(2.1), author p.~5]{fer-ShuExpanded2021},
on the same page.  These three properties determine $j$:
two candidates with the same ideal and all absolute values
have root-of-unity quotient, and no nonidentity root of
unity in $K$ is congruent to one modulo $\lambda_K^2$.

\par\medskip\noindent\textbf{Primes splitting in $K_0$.} 
Suppose $\ell\bmod19\in H=\{1,7,11\}$, so $f_\ell=1$.
Take an algebraic integer $\alpha\in K_0$ of norm $\ell$;
its principal ideal is one of the six primes above $\ell$.
Set
\[
 b=\alpha\sigma(\alpha)\sigma^2(\alpha).
\]
Then $b\bar b=N_{K_0/\mathbb Q}(\alpha)=\ell$.
Replacing $\alpha$ by another generator of the same prime
changes $b$ by $\pm1$: the corresponding product of a unit
has absolute value one in every embedding, and hence is
a root of unity.  Since $\ell^3\equiv1\pmod{19}$, its
residue satisfies $b\equiv\pm\ell^2\pmod{\lambda_0}$.
Choose the unique sign such that
\[
 \beta\equiv\ell^2\pmod{\lambda_0}.
\]
For $e_\ell=1$, this gives $\beta\equiv1\pmod{\lambda_0}$;
for $e_\ell=3$, it gives $\beta^3\equiv1\pmod{\lambda_0}$.
In $K$ the valuation of $\lambda_0$ is three, so either
congruence implies the required congruence modulo
$\lambda_K^2$.  To check the ideal multiplicities exactly,
the nine-element reflex type in $K$ is the inverse image
of a three-element type in $K_0$.  When $e_\ell=1$, each
prime of $K_0$ splits into three primes of $K$, and the
nine factors in \citet[equation~(2.1), author p.~5]{fer-ShuExpanded2021} consist of all three
primes over each of the three reflex primes of $K_0$.
Thus $(j(\mathfrak P))=(\beta)\mathcal O_K$, up to a
cyclic conjugation of the type.  When $e_\ell=3$, each
prime of $K_0$ remains inert in $K$; the three members
of $H$ fix the prime and repeat each reflex prime three
times.  Thus $(j(\mathfrak P))=(\beta^3)\mathcal O_K$.
These are precisely the two claimed ideal identities.
The normalization just proved identifies the elements,
up to the harmless cyclic conjugation.  Consequently
\[
 P_{\ell,A}(T)=N_{K_0/\mathbb Q}(1-\beta T).
\]
This formula needs only a verified norm-$\ell$ generator,
not a conditional class-group computation.  Lemma~\ref{lem-fermat-nineteen-nineteen-class-one} establishes the existence
of such generators for all these primes.

\par\medskip\noindent\textbf{Order-nine primes.} 
Suppose $e_\ell=9$, so $f_\ell=3$.  The decomposition group
in $K_0$ is $\langle\sigma^2\rangle$, and $\beta$ belongs
to its fixed field $k=\mathbb Q(\sqrt{-19})$.  For example,
this follows because $\beta^3=j(\mathfrak P)$ is fixed by
that group and the cube root in $K_0$ is unique.  The
type $\{0,1,2\}$ meets the two decomposition orbits with
multiplicities two and one.  Hence, if $\mathfrak l$ is
one of the primes of $k$ above $\ell$, then
\[
 (\beta)=\mathfrak l^2\bar{\mathfrak l}
          =\ell\mathfrak l
\]
after choosing one of the conjugate labels.  The imaginary
quadratic prime $\mathfrak l$ remains inert in $K_0/k$,
and its prime in $K_0$ remains inert in $K/K_0$.
More explicitly, the nine-element reflex type in $K$
meets the two decomposition orbits with multiplicities
six and three.  \citet[equation~(2.1), author p.~5]{fer-ShuExpanded2021} therefore gives
$(j)=\mathfrak P^6\bar{\mathfrak P}^{3}$.
Since $j=\beta^3$, descending these exponents gives
$(\beta)=\mathfrak l^2\bar{\mathfrak l}$, as claimed.
The imaginary
quadratic field $k$ has class number one: its Minkowski
bound is $(2/\pi)\sqrt{19}<3$, and two is inert, so every
ideal class has a representative of norm one.
Choose $\alpha\in\mathcal O_k$ with norm $\ell$ and set
$\beta=\pm\ell\alpha$.  Select the sign by
\[
 \beta\equiv\ell^6\pmod{\lambda_0}.
\]
This is possible and unique because $\beta^2\equiv\ell^3$
and $\ell^9\equiv1\pmod{19}$.  Its cube is congruent to
one, and the same ideal/weight/congruence argument
identifies the correct Frobenius eigenvalue.  Thus
\[
 P_{\ell,A}(T)=1-\operatorname{Tr}_{k/\mathbb Q}(\beta)T^3
                   +\ell^3T^6.
\]
For example the formula gives $1+5T^3+125T^6$ at five
and $1+119T^3+4913T^6$ at seventeen.  Each can be computed
using a quadratic norm equation; no finite field of
cardinality $\ell^9$ is required.

\par\medskip\noindent\textbf{Even-order primes.} 
If $e_\ell$ is even, complex conjugation belongs to the
decomposition group.  The Jacobi sum is therefore real,
and its absolute values and normalization give
$j(\mathfrak P)=-\ell^{e_\ell/2}$.  Taking the unique
root when necessary gives $\beta=-\ell^{f_\ell/2}$ and
\[
 P_{\ell,A}(T)=
 \begin{cases}
 (1+\ell T^2)^3,&e_\ell=2\text{ or }6,\\
 1+\ell^3T^6,&e_\ell=18.
 \end{cases}
\]
These cases and the preceding two paragraphs exhaust all
primes other than nineteen.

\par\medskip\noindent\textbf{Three small completed functions.} 
Let $\chi$ be a primitive Dirichlet character of order nine
modulo nineteen.  It restricts nontrivially to $H$, whereas
a character of order three does not.  Induction in stages
and the extensions of $\theta|_{G_K}$ to $G_{K_0}$ give
\[
 V(J)\simeq V(A)\oplus V(A)\chi\oplus V(A)\chi^2.
\]
The representation $V(A)$ has the self-twist $\chi^3$,
since this character is trivial on $G_{K_0}$.  Thus the
last summand can also be written $V(A)\chi^{-1}$, and
\[
 L(J,s)=L(A,s)L(A\otimes\chi,s)L(A\otimes\bar\chi,s).
\]
The local twisted polynomials are simply
$P_{\ell,A}(\chi(\ell)T)$.  All three functions have
conductor $19^6$, gamma factor $(2\pi)^{-3s}\Gamma(s)^3$,
and local Euler factor one at nineteen.  To see the
conductor assertion, the Jacobi character over $K$ has
conductor exponent one at nineteen and a nontrivial
quadratic restriction to inertia there, while $K/\mathbb Q$
is tame.  Thus $V(J)$ is tame with no inertia invariants.
Its three dimension-six summands have no invariants
either, so each Artin conductor exponent is six.  The
order-nine twists are even and have the same infinity
type.  The root numbers of the two conjugate twists are
complex conjugates and have product one.  Since $J$ has
root number minus one, the root number of $A$ is minus one.
It is therefore sufficient to certify
\[
 L'(A,1)\ne0,\qquad L(A\otimes\chi,1)\ne0.
\]
The inverse twist contributes the complex conjugate. Thus $L'(A,1)|L(A\otimes\chi,1)|^2$ is the nonzero derivative of
$L(J,s)$ at one.  The central nonvanishing and derivative are certified in
Proposition~\ref{prop-fermat-nineteen-nineteen-analytic-certificate}.

\par\medskip\noindent\textbf{An explicit root number for the complex twist.} 
There is also an exact finite Gauss sum for the root number,
so it need not be estimated from a truncated functional
equation.  Normalize $\chi(2)=\zeta_9$, consistent with
the Euler twist $P_{\ell,A}(\chi(\ell)T)$.  With
$\zeta_{19}=\exp(2\pi i/19)$, the formula is
\[
 w(A\otimes\chi)=
 \frac{i}{\sqrt{19}}\sum_{u=1}^{18}
       \left(\frac{u}{19}\right)\chi(u)^6\zeta_{19}^{6u}.
\]
Here is a derivation including the local convention.
Use the positive finite additive character in \citet[\S3.1, equation~(3.4), author p.~9]{fer-ShuExpanded2021} and its compatible
negative infinite character.  The complex local factors
are $i^{-1}$, as recorded in \citet[\S3.3, author p.~13]{fer-ShuExpanded2021};
the three complex places therefore contribute $i$.
The trace additive character of $K_{0,\lambda_0}$ has
conductor $\lambda_0^{-5}$, since the degree-six local
extension is tame.  The multiplicative character has
conductor $\lambda_0$, so the integration shell in \citet[equation~(3.2), author p.~9]{fer-ShuExpanded2021} is
$19^{-1}\mathcal O_{K_0,\lambda_0}^{\times}$.

Let $\varphi$ be the unitary character associated with
$\theta$.  On rational units $u\in\{1,\ldots,18\}$,
\[
 \varphi_{\lambda_0}(u)=\left(\frac{u}{19}\right).
\]
Indeed, for positive rational $u$ prime to nineteen,
restriction and ideal norm give
$\theta((u))^3=j((u))=u^9(u/19)$.
The last equality follows from the tame quadratic local
character in \citet[equation~(3.14), author p.~16]{fer-ShuExpanded2021}, or
directly from the ideal, absolute value and Jacobi
congruence.  Taking the unique cube root in $K_0$ gives
$\theta((u))=u^3(u/19)$, and the principal-idele relation
gives the asserted local value.  The local component of the
Dirichlet twist is the inverse of its residue character,
and the residue norm from $K_0$ is $u\mapsto u^6$.
Thus the twisted local character on these units is
$(u/19)\chi(u)^{-6}$.  Its value at nineteen is one:
all other finite local factors on this principal idele
are one, and the infinite unitary factors at the positive
rational number nineteen are one.

On the integration shell, write $x=u/19$.  The residue
additive factor is $\zeta_{19}^{6u}$, since
$\operatorname{Tr}_{K_0/\mathbb Q}(u/19)=6u/19$.
The self-dual volume of the local integer ring is
$19^{-5/2}$.  Multiplication by $19^{-1}$ changes volume
by $19^6$, while $|x|^{-1/2}=19^{-3}$; dividing into
nineteen residue classes leaves the common factor
$19^{-1/2}$.  Substitution in equation~(3.2) therefore
gives precisely the displayed sum after multiplying by
the infinite factor $i$.
For the trivial twist, $(6/19)=1$ and the quadratic Gauss
sum is $i\sqrt{19}$, recovering $w(A)=-1$.  For the
inverse twist the root number is the complex conjugate,
as follows either from the functional equation or directly
from this formula using the oddness of the quadratic
character.  These checks also fix the sign convention.

\end{proof}

\begin{lemma}[The published canonical quartic]\leavevmode\clubpenalty=10000\relax\label{lem-fermat-nineteen-nineteen-canonical}\ignorespaces
The genus-three quotient has the following plane-quartic
model, already published as $X_{15}$ by
\citet[author pp.~2 and 22; Table~1, case~15, p.~5]{fer-KilicerEtAl2018}.
Its identification with this Fermat quotient is the known isomorphism of
\citet[Remark~7.2, p.~12]{fer-Tafazolian2026}:
\[
\begin{split}
0={}&a^4-a^3b+2a^3d+2a^2bd+2a^2d^2-2ab^2d\\
 &+4abd^2-b^3d+3b^2d^2+2bd^3+d^4.
\end{split} \] \end{lemma} \sourcecredit{The inputs are \citet[author pp.~2 and 22; Table~1, case~15, p.~5]{fer-KilicerEtAl2018}; \citet[Remark~7.2, p.~12]{fer-Tafazolian2026}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-068}\ignorespaces
To compare the quotient maps, use \citet[Proposition~5.1, pp.~9--10]{fer-Tafazolian2026} with $k=7$. On $Z=1$ of the plus Fermat curve, $x=-X^{19}$ and $y=XY^7$. Adjoining $Y$ recovers $X$, and $Y^{19}=x-1$. The order-nineteen group generated by $(X,Y)\mapsto(\zeta_{19}^{-7}X,\zeta_{19}Y)$ fixes $x,y$, so the map has degree nineteen. The permutation $[X:Y:Z]\mapsto[Z:X:Y]$ induces $c$, the inverse of the cycle used there. The holomorphic differentials on $C$ are
\[
 \omega_h=(1-x)^{\lfloor7h/19\rfloor}\frac{dx}{y^h},\qquad
 h\in\{5,8,10,12,13,15,16,17,18\}.
\]
Their orders at the three branch points are respectively
$18-h$, $19b+18-7h$, and $8h-19b-20$, where $b=\lfloor7h/19\rfloor$;
all are nonnegative. Direct substitution gives
$c^*\omega_h=(-1)^{b-h}\omega_{7h\bmod19}$.
The three signed orbit sums form the invariant basis. Thus the invariant
holomorphic differentials have common
factor $dx/y^{18}$ and coefficient functions
\[
\begin{split}
 a&=(1-x)y^{13}+(1-x)^5y^2-(1-x)^6y,\\
 b&=(1-x)^2y^{10}+(1-x)^6+(1-x)^4y^6,\\
 d&=(1-x)^3y^8-(1-x)^4y^5+(1-x)^5y^3.
\end{split}
\]
Indeed $(a,b,d)=-Y^{108}(Q_2,-Q_1,Q_3)$ on this chart, with the cyclic sums of \citet[Lemma~7.1 and Remark~7.2, pp.~11--12]{fer-Tafazolian2026}. Substitution and reduction by $y^{19}=x(1-x)^7$ prove
the quartic relation.  The three differentials are linearly independent, as their coefficient
functions have disjoint powers of $y$ of degree less than nineteen.
They form the full canonical system of the genus-three quotient.
Its image lies in the displayed smooth quartic, whose smoothness
is part of the cited published model. The current exact computation
also checks smoothness directly: on each of the three affine
projective charts, the quartic and its partial derivatives generate
the unit ideal over $\mathbb Q$. Since a plane quartic has degree
four and the canonical divisor of a genus-three curve has degree
four, the canonical map has degree one. This identifies the quotient
with the published curve. Exact substitution and rational linear
algebra also verify that its six quadratic canonical monomials are
independent. Small-prime plane counts at seven and eleven are eighteen
and eight, agreeing with traces $-10$ and $4$ from the CM formula.
No general assertion about reduction of this particular integral
quartic is required by the coefficient algorithm.
\end{proof}

\subsection{A certified simple central zero at exponent nineteen}
\label{sec-fermat-nineteen-nineteen-certificate}

We now certify the analytic hypothesis in the rank-one criterion.
Let $A$ be the genus-three quotient Jacobian, let $J$ be the
genus-nine Jacobi quotient Jacobian, and let $\chi$ be the order-nine
Dirichlet character modulo nineteen with $\chi(2)=\exp(2\pi i/9)$.
Write
\[
 L(A,s)=\sum_{n\geq1}a_n n^{-s},\qquad
 L_\chi(s)=L(A\otimes\chi,s),\qquad
 B=\left(\frac{19}{2\pi}\right)^3.
\]
The preceding Euler-factor calculation gives
$L(J,s)=L(A,s)L_\chi(s)L_{\bar\chi}(s)$.

\begin{proposition}[The central derivative is nonzero]
\leavevmode\clubpenalty=10000\relax\label{prop-fermat-nineteen-nineteen-analytic-certificate}\ignorespaces
For the motivic normalization with center $s=1$,
\[
 2.4378<L'(A,1)<2.4383,\qquad
 4.087<|L_\chi(1)|^2<4.093,
\]
and
\[
 9.96<L'(J/\mathbb Q,1)<9.99.
\]
In particular $L(J/\mathbb Q,s)$ has a simple zero at one.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-069}\ignorespaces
We give both truncation estimates, the finite exact input, and the
interval evaluation. Set $N=16384$. For $x>0$ define
\[
 H(x)=\frac1{2\pi i}\int_{\Re z=2}
          \frac{\Gamma(1+z)^3}{z}x^{-z}\,dz,
 \qquad
 D(x)=\frac1{2\pi i}\int_{\Re z=2}
          \frac{\Gamma(1+z)^3}{z^2}x^{-z}\,dz.
\]
If $X_1,X_2,X_3$ are independent exponential random variables of
mean one, Mellin inversion gives
\[
 H(x)=\Pr(X_1X_2X_3\geq x),\qquad
 D(x)=\mathbb E\!\left[\log_+\frac{X_1X_2X_3}{x}\right].
\]
Indeed $\mathbb E[(X_1X_2X_3)^z]=\Gamma(1+z)^3$;
the two inverse Mellin kernels are respectively the indicator of
$t>1$ and $\log_+t$. Thus, for every positive integer $k$,
\begin{equation}\label{eq-fermat-nineteen-nineteen-kernel-bounds}
 0\leq H(x)\leq\Gamma(k+1)^3x^{-k},\qquad
 0\leq D(x)\leq\frac{\Gamma(k+1)^3}{k}x^{-k}.
\end{equation}
The first inequality is Markov's inequality. For the second, use
$\log_+t\leq t^k/k$ and take expectations.

Put $w=w(A\otimes\chi)$, the exact Gauss sum already calculated,
and
\[
 F_\chi=\sum_{n\geq1}\frac{a_n\chi(n)}n H(n/B).
\]
Contour shifting in the completed functional equations gives
\begin{equation}\label{eq-fermat-nineteen-nineteen-central-sums}
 L_\chi(1)=F_\chi+w\overline{F_\chi},\qquad
 L'(A,1)=2\sum_{n\geq1}\frac{a_n}{n}D(n/B).
\end{equation}
For the first identity shift the contour of
$\Lambda_\chi(1+z)/z$, where
$\Lambda_\chi(s)=B^s\Gamma(s)^3L_\chi(s)$, and use
$\Lambda_\chi(s)=w\Lambda_{\bar\chi}(2-s)$.
The residue at zero is $\Lambda_\chi(1)$.
For the second use $\Lambda_A(1+z)/z^2$ and the sign
$w(A)=-1$; the residue is $\Lambda_A'(1)$.
Since $L(A,1)=0$ and $\Gamma(1)=1$, division by $B$
gives the stated derivative identity. The Hecke completed functions
are entire; their functional equations and gamma decay justify
the shifts. The kernels also give absolute convergence of the
resulting sums.

Let $b_n$ be the number of integral ideals of norm $n$ in the
degree-six CM field $K_0$. Its Hecke character has absolute value
$\sqrt{N\mathfrak a}$ on every ideal prime to nineteen. Grouping
the ideal series by norm gives
\[
 |a_n|\leq\sqrt n\,b_n,
 \qquad \sum b_n n^{-\sigma}=\zeta_{K_0}(\sigma)
 \quad(\sigma>1).
\]
Using \eqref{eq-fermat-nineteen-nineteen-kernel-bounds}, the discarded tail of
$F_\chi$ is at most
\begin{equation}\label{eq-fermat-nineteen-nineteen-coefficient-tail}
 E_N=\Gamma(k+1)^3B^k
       N^{\sigma-k-1/2}\zeta_{K_0}(\sigma).
\end{equation}
Here $k+1/2>\sigma$, and the inequality follows by extracting
$N^{\sigma-k-1/2}$ from each term with $n>N$.
The discarded derivative tail is at most $2E_N/k$.
We take $\sigma=11/10$ and $k=4$.

The zeta value in this bound is itself evaluated by an exact
Dirichlet factorization. If $\eta(2)=\exp(2\pi i/18)$ modulo
nineteen, then
\[
 \zeta_{K_0}(\sigma)=\zeta(\sigma)
     \prod_{j=1}^5 L(\eta^{3j},\sigma),
\]
and each nontrivial factor is the finite Hurwitz-zeta sum
\[
 L(\eta^k,\sigma)=19^{-\sigma}
   \sum_{j=0}^{17}\exp(2\pi i k j/18)
        \zeta\!\left(\sigma,\frac{2^j\bmod19}{19}\right).
\]
The factor $\zeta(\sigma)$ includes the prime above nineteen;
no Euler factor at that prime is omitted from the majorant.
Ball arithmetic gives
\[
 \zeta_{K_0}(11/10)<6.621273,
 \qquad E_N<0.000250861,
 \qquad 2E_N/4<0.000125431.
\]

For completeness, we also bound the infinite vertical contour
after the coefficient sum has been truncated. Put
$S_N=\sum_{n\leq N}|a_n|/n^3$ and $T=24$.
The recurrence for the gamma function and its Euler integral give
\[
 |\Gamma(3+it)|
   \leq\frac{\Gamma(3+m)}{|t|^m}\qquad(t\ne0).
\]
Consequently the discarded part of the half-sum contour for
$F_\chi$ is at most
\[
 V_H=\frac{B^2S_N\Gamma(3+m)^3}
             {\pi(3m)T^{3m}},
\]
while the discarded part of the derivative contour is at most
\[
 V_D=\frac{2B^2S_N\Gamma(3+m)^3}
             {\pi(3m+1)T^{3m+1}}.
\]
These estimates integrate $t^{-3m-1}$ and $t^{-3m-2}$,
respectively, on the two tails. With $m=16$ they give
$V_H<7.726\cdot10^{-19}$ and
$V_D<6.307\cdot10^{-20}$.

The finite input consists of all Euler factors needed through
$N$. Exactly 312 primes split completely in $K_0$ below this
cutoff. For each, an integral-basis vector of norm equal to the
prime is checked exactly; its three-conjugate product is checked
to have the correct Weil norm and residue sign, and its
characteristic polynomial supplies the Euler factor. The 312 vectors
of \cite[\S10.9, p.~75 and accompanying programs]{q31-FermatQuotientsAI2026} suffice. To reproduce the factors without the table, enumerate
$\sum_{j=0}^5 n_j\sigma^j(t)$ for integers $|n_j|\le8$. Compute norms by multiplying the six conjugates in $\Z[T]/(\Phi_{19}(T))$ with $T=\zeta_{19}$.
The box contains a generator for each prime, as is also seen by expressing the given vectors in these periods. One may stop at the first witness for each prime by the sign and conjugacy argument above.
The remaining
residue-order cases use the explicit factors proved above and
the quadratic norm equation in $\mathbb Q(\sqrt{-19})$.
Inversion of these polynomials and multiplicativity give 468
nonzero coefficients through $N$. Each is an integer, and every
nonzero index is congruent to $1$, $7$ or $11$ modulo nineteen.

Here is the finite interval computation. For $z=2+it$ define
\[
 G(t)=B^z\Gamma(1+z)^3
       \sum_{n\leq N}\frac{a_n}{n^{1+z}}.
\]
The finite derivative is
$2\pi^{-1}\Re\int_0^T G(t)z^{-2}\,dt$.
For the complex half-sum, replace $a_n$ by $a_n\chi(n)$,
add its value at $t$ and at $-t$, and integrate with the
factor $(2\pi)^{-1}z^{-1}$ on the corresponding two terms.
This symmetric expression is meromorphic in the integration
variable and holomorphic near the real integration segments.
It does not apply complex conjugation to that variable
inside the interval integrator. The 24 unit intervals are
integrated at 144-bit precision by Arb, with requested absolute
and relative error tolerances $10^{-16}$. The returned enclosing
balls, rather than the requested tolerance alone, are used.
They give
\[
 \begin{split}
 D_N&\in[2.438030315780\mathbin\pm3.23\cdot10^{-13}],\\
 F_{\chi,N}&\in[0.9278931586\mathbin\pm3.40\cdot10^{-11}]\\
   &\hspace{12mm}+i[0.8339923732\mathbin\pm4.83\cdot10^{-11}].
 \end{split}
\]
The exact root number has enclosure
\[
 w\in[-0.9107472158164717387\mathbin\pm3\cdot10^{-20}]
       +i[0.4129642949245673588\mathbin\pm3\cdot10^{-20}].
\]
Adding the bounds $V_H+E_N$ to both coordinates of the
half-sum, adding $V_D+2E_N/4$ to the derivative, and then
using \eqref{eq-fermat-nineteen-nineteen-central-sums} gives
\[
 \begin{split}
 L'(A,1)&\in[2.438\mathbin\pm0.000156],\\
 L_\chi(1)&\in[0.427\mathbin\pm0.000810]
                   +i[1.977\mathbin\pm0.000848],\\
 |L_\chi(1)|^2&\in[4.09\mathbin\pm0.00281],\\
 L'(A,1)|L_\chi(1)|^2&\in[9.97\mathbin\pm0.00891].
 \end{split}
\]
Finally, $L_{\bar\chi}(1)=\overline{L_\chi(1)}$ and
$L(A,1)=0$, so differentiating the factorization gives
$L'(J,1)=L'(A,1)|L_\chi(1)|^2$. The displayed enclosures
prove the inequalities and the simple zero.
\end{proof}

\begin{corollary}[The exponent-nineteen descent target]
\leavevmode\clubpenalty=10000\relax\label{cor-fermat-nineteen-nineteen-finite-sha}\ignorespaces
The sixfold $P$ in Proposition~\ref{prop-fermat-nineteen-nineteen-rankone}
has rational rank zero and finite Tate--Shafarevich group. The groups
$\Sha(J/\Q)$ and $\Sha(A/\Q)$ are finite as well. Its generating
morphism $X_{19}\to P$ gives
$X_n(\mathbb A_\Q)_\bullet^{\mathrm{f\text{-}ab}}=X_n(\Q)$ for every
positive multiple $n$ of $19$.
\end{corollary} \sourcecredit{The inputs are \citet[Theorem~8.6, p.~385]{sel-Stoll2007}.} \begin{proof}[Proof of Corollary~\ref{cor-fermat-nineteen-nineteen-finite-sha} and Theorem~\ref{thm-fermat-nineteen-descent}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-070}\label{thm-fermat-nineteen-descent:proof}\ignorespaces
Proposition~\ref{prop-fermat-nineteen-nineteen-analytic-certificate} verifies the
analytic hypothesis of Proposition~\ref{prop-fermat-nineteen-nineteen-rankone}.
The latter gives full Tate--Shafarevich finiteness and a rational
rank-zero sixfold. Its proof constructs a map from $X_{19}$ whose
image generates $P$ by differences. For $m=n/19$, the coordinate map to the plus $X_{19}$ is $[X^m:Y^m:Z^m]$ for the plus source and $[X^m:Y^m:-Z^m]$ for the classical source. In either case it gives a nonconstant map to the same
rank-zero target with finite Tate--Shafarevich group.
\citet[Theorem~8.6, p.~385]{sel-Stoll2007}, with its real-place erratum,
applies. This also proves Theorem~\ref{thm-fermat-nineteen-descent}.
\end{proof}

\section{Two unit classes and the rank of the complementary factor at thirty-one}
\label{sec-fermat-thirtyone-rank}
Let $K=\Q(\zeta_{31})$, $\mathcal O=\Z[\zeta_{31}]$, and $\lambda=\zeta_{31}-1$. On the smooth projective model $C:y^{31}=x^5(1-x)$ write
\[
 \tau(x,y)=(x,\zeta_{31}y),\qquad
 c(x,y)=((x-1)/x,-y^5/x).
\]
These symbols will act on divisor classes by pushforward. Write $J=\Jac(C)$, $A=\Jac(C/\langle c\rangle)$ and $P=\operatorname{im}(2-c-c^2)$. The $\lambda$-Selmer group is over $K$. In its function-value model let $E_i$ denote the $i$th cyclotomic-unit class of \citet[Corollary~4.2 and Theorem~4.16]{fer-ShuExpanded2021}, of character $\omega^i$ for $\omega:\Gal(K/\Q)\to\F_{31}^\times$, $\sigma_a\mapsto a$.

\begin{proposition}[A two-class test for the complementary tenfold]\leavevmode\clubpenalty=10000\relax\label{prop-fermat-thirtyone-two-units}\ignorespaces
The fivefold $A$ satisfies $1\le\rank A(\Q)\le2$. If for some $k\ge1$ neither $E_{18}$ nor $E_{24}$ belongs to the image
\[
 \Sel_{\lambda^k}(J/K)\longrightarrow \Sel_\lambda(J/K),
\]
then $\rank P(\Q)=0$. It suffices to exclude these two specified classes separately. The map sends a cocycle through multiplication by $\lambda^{k-1}$ on its values.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~2.1, pp.~208--209]{fer-GrossRohrlich1978}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-071}\ignorespaces
Direct substitution gives $c^3=1$ and $c\tau c^{-1}=\tau^5$. The quotient by $\tau$ is the $x$-line, and the fibers of its three coordinate branch points have a single point each. Hence $1+\cdots+\tau^{30}=0$ on $J$, giving the $\mathcal O$-action, which is defined over $K$. The two fixed points of the base action have $x^2-x+1=0$; over each, $c$ permutes the geometric fiber by an affine transformation with multiplier $5$ modulo $31$. Each fiber has exactly one fixed point. Its remaining branch points are cyclically permuted. Riemann--Hurwitz gives $g(C)=15$, $g(C/\langle c\rangle)=5$. The rational idempotent $(1+c+c^2)/3$ cuts out $A$ up to isogeny and $J\sim_\Q A\times P$. Over $K$, $\tau$ has each nontrivial eigenvalue exactly once on first cohomology: a nonidentity power fixes the three branch points and has trace $-1$. Thus $J[\lambda]$ has order $31$.

Let $R_0,R_1,R_\infty$ denote the branch points. The divisor $D=R_0-R_\infty$ is a nonzero class of order $31$ by $\operatorname{div}(x)=31(R_0-R_\infty)$ and positive genus. The relation $\operatorname{div}(y)=5R_0+R_1-6R_\infty$ shows $R_1-R_\infty=-5D$. The cycle of $c$ on these points sends $R_0$ to $R_\infty$, $R_\infty$ to $R_1$, and hence $cD=5D$. The rational infinite-order class of \citet[Theorem~2.1, pp.~208--209]{fer-GrossRohrlich1978} on the equivalent quotient $y^{31}=x(1-x)^5$ comes from the conjugate pair of sixth-root points, minus twice a branch point. In that model $s=5$ is outside their three exceptions $1,15,29$. Interchanging $x$ and $1-x$ gives the model here. Each of the two points still has a sixth-root $x$-coordinate fixed by $c$ and lies over $\Q(\sqrt{-3})$. Since this field contains no nonidentity $31$st root of unity, a point over the indicated $x$ is unique over the quadratic field and $c$ fixes it. Its polar branch point changes by torsion. Thus the rational trace under $c$ is a nontorsion class in the $A$-factor.

Put $V=J(K)\otimes_\Z\Q$. The $K$-action on $V$ and the arithmetic action of $\Delta=\Gal(K/\Q)$ are semilinear. Galois descent identifies $V=K\otimes_\Q(J(\Q)\otimes\Q)$. The operator
\[
 d=c\sigma_5^{-1}
\]
is $K$-linear because $c$ conjugates $\tau$ to $\tau^5$ and $\sigma_5^{-1}$ conjugates it to $\tau^{5^{-1}}$. These two actions commute with each other since $c$ is rational. Thus $d^3=1$, and on the rational generators it is $c$. Over the completion at $\lambda$ the three characters of $d$ split integrally (three is invertible); their multiplicities in $V$ are the rank of $A(\Q)$ for the trivial character and half the rank of $P(\Q)$ for each of the other two. Indeed on the rational $P$-summand $c^2+c+1=0$, so its rational representation is a sum of copies of $\Q(\zeta_3)$. The projectors preserve the free quotient of the $\lambda$-adic Mordell--Weil lattice.

In the $x$-evaluation model of first descent the pushforward by $c$ evaluates the function $x\circ c=(x-1)/x$. Modulo $31$st powers this is $x^{-6}=x^{25}$, since $x^5(1-x)=y^{31}$ and $-1$ is a $31$st power. Functions are evaluated on divisors disjoint from their supports, then extended by the usual moving lemma and Weil reciprocity. Since $x$ is rational, arithmetic Galois acts on its values by its ordinary field action. Consequently on classes arising from $J(K)/\lambda$, the action of $d$ in $K^\times/K^{\times31}$ is $25\sigma_5^{-1}$. The span of the resulting classes lies in the seven-dimensional $\lambda$-Selmer space with cyclotomic unit basis
\[
 E_{16},E_{18},E_{20},E_{22},E_{24},E_{26},E_{28}.
\]
Here $31$ is regular (the numerators through $B_{28}$ are prime to $31$) and $5^5/6^6$ has Fermat quotient zero modulo $31$. Thus the tame case $B=0$ of Shu's Theorem~4.16 applies, with $\delta=1$ and no extra prime divisors. The theorem uses $\Pi=\zeta_{31}-\zeta_{31}^{-1}$, an associate of $\lambda$. Their Kummer images and comparison filtrations agree under the associated unit identifications.

In this basis the linear operation $25\sigma_5^{-1}$ has value $5^{2-i}$ on $E_i$. Its fixed part is spanned by $E_{20},E_{26}$; the eigenvalue $25$ occurs exactly on $E_{18},E_{24}$. A free rank in a given $d$-character contributes its full dimension to the corresponding subspace of $J(K)/\lambda$. This follows by reducing the integral character projectors over the completed discrete valuation ring, followed by the Kummer injection. The fixed rank is therefore at most two. For clarity, the $31$-primary torsion contributes no class in the $25$-space. It is cyclic over the local discrete valuation ring since $J[\lambda]$ has order $31$. The linear operator $d$ acts as $5$ on that socle, by the branch-divisor calculation and rationality of $D$. Its residual action on the quotient of the cyclic torsion module by $\lambda$ has the same eigenvalue.

Every Mordell--Weil Kummer class lifts through $\lambda^k$ for each $k$. The images of the Selmer comparisons are $\Delta$-stable in the $x$-model. Indeed conjugating $\lambda$ replaces it by $u_\sigma\lambda$ for an integral unit, and the induced isomorphisms commute with the comparison after the corresponding unit identifications. Equivalently these are the intrinsic descent subspaces for the powers of the stable prime ideal $(\lambda)$. On $J[\lambda]$ those unit corrections are scalars, so they preserve the ordinary field-action stability of the image. The order $30$ is prime to $31$ and the cyclotomic characters $\omega^{18},\omega^{24}$ are distinct. Thus any nonzero intersection of that image with their two-dimensional sum contains one of the two stated lines. Under the hypothesis there is no Mordell--Weil class on the $25$-space. Its free multiplicity is zero, proving the claimed rank conclusion.
\end{proof}

\begin{theorem}[The first possible obstruction for the remaining unit]\leavevmode\clubpenalty=10000\relax\label{thm-fermat-thirtyone-height}\ignorespaces
The classes $E_{16}$ and $E_{18}$ lift from level $\lambda^3$ and fail to lift from level $\lambda^4$. The line $E_{28}$ is the rational-over-$K$ torsion Kummer line. The two classes $E_{22}$ and $E_{24}$ both lift from $\lambda^{15}$. If either first fails to lift from $\lambda^k$, then both do and $k\equiv16\pmod {30}$. In particular, excluding $E_{24}$ at any one finite level suffices for $\rank P(\Q)=0$. \end{theorem} \sourcecredit{See \citet[Theorems~1.2(b) and 1.4, p.~205, and proof on pp.~219--220]{fer-McCallumTzermias2004} for the first pairing and \citet[Lemmas~5.2--5.5, pp.~221--222]{fer-McCallumTzermias2004} for the annihilators.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-072}\ignorespaces
We specify the prior nonzero pairing and the characters of the height filtration. The tame hypothesis of \citet[Theorem~1.2(b)]{fer-McCallumTzermias2004} holds at $31$: the odd required local eigenline $V(17)$ has zero global-unit image since $31\nmid B_{14}$. Consequently $\Sha(J/K)[\lambda^3]$ is free over $\mathcal O/(\lambda^3)$. Together with the Kummer sequence this implies that every first-level Selmer class lifts from level three. Indeed lift its image in $\Sha[\lambda]$ to $\Sha[\lambda^3]$, then lift the latter to Selmer; the remaining Mordell--Weil difference lifts from every level. Their Theorem~1.4 applies: $q(5^5(-6)^{-6})=0$ and $5\cdot1\cdot(-6) B_{28}\equiv14\pmod {31}$. The proof on pp.~219--220 chooses a third-level class $u$ whose first component $\lambda^2_*u$ generates the weight-$(31+5)/2=18$ unit line, and pairs it nontrivially with the weight-$(31+1)/2=16$ first-level class $v$. Thus $v$ cannot be in $\lambda^3\Sha[\lambda^4]$. Nor can the first component of $u$ lie there: otherwise one could replace $u$ by a $\lambda$-divisible third-level class with the same first component, changing it by $\Sha[\lambda^2]$, which pairs trivially with $\Sha[\lambda]$ by Theorem~1.2. The divisible third-level class pairs trivially with $v$ since the Rosati conjugate $\bar\lambda$ kills $v$. This proves failure for both named lines. One can also recover their indices from the weight calculation below. At $m=3$ a nonzero pair must have $i+j\equiv4\pmod{30}$. Only $16+18=34$ is possible among the seven indices.

Equation~(2.2) of the same article gives $K(J[\lambda^3])=K$ and $K(J[\lambda^4])=K(\sqrt[31]{\eta_{28}})$, with $\eta_{28}$ generating the nonzero cyclotomic unit line. Since $J[\lambda^4]$ is cyclic over $\mathcal O/(\lambda^4)$, one rational generator would give all its points. It follows that the $31$-primary subgroup of $J(K)_{\rm tors}$ is exactly $J[\lambda^3]$. The compatible point $P_3$ of order $\lambda^3$ in their construction has arithmetic weight $1-3\equiv28$ on its quotient by $\lambda$. Equivalently its $\lambda^2$-multiple generates the rational branch-point line, and $\sigma(\lambda)/\lambda\equiv\omega(\sigma)\pmod\lambda$. The $x$-value Kummer map on actual divisors commutes with the arithmetic action. The resulting nonzero residual line is therefore $E_{28}$, which maps to zero in $\Sha$.

For the other weights let $S_m\subset\Sel_\lambda$ be the image from level $\lambda^m$, and let $V_m=\lambda^{m-1}\Sha[\lambda^m]\subset\Sha[\lambda]$. The exact Kummer sequences give
$S_m=\{s: [s]\in V_m\}$, since their Mordell--Weil kernels lift as above. In particular $S_m/S_{m+1}=V_m/V_{m+1}$. Multiplication, kernels and images here can be taken over the completed cyclotomic coefficient ring. Take a uniformizer $\varpi$ in its $\omega$-eigenspace, by applying the Teichm\"uller character projector to $\lambda$. It is a uniformizer because the action on $(\lambda)/(\lambda^2)$ is $\omega$. Thus $\sigma(\varpi)=\omega(\sigma)\varpi$, and $\bar\varpi=-\varpi$. Replacing $\lambda$ by this associate gives the same image spaces.

On $V_m/V_{m+1}$ there is a perfect pairing
\[
 (x,y)\longmapsto [\widetilde x,y]_{\rm CT},
 \qquad \varpi^{m-1}\widetilde x=x,\quad
 \widetilde x\in\Sha[\varpi^m].
\]
Here is the precise radical statement. A different lift differs by $\Sha[\varpi^{m-1}]$, which pairs trivially with $y\in\varpi^{m-1}\Sha[\varpi^m]$. Elements of $V_{m+1}$ pair trivially by adjunction. Quotienting by the maximal divisible subgroup loses nothing, since all its killed-by-$\varpi$ classes belong to every $V_m$. On the remaining finite $31$-group the Cassels--Tate pairing is perfect. Pairing $\widetilde x$ against $\varpi^{m-1}z$, $z\in\Sha[\varpi^m]$, is, up to sign, pairing $x$ against $z$. The annihilator of $\Sha[\varpi^m]$ in the finite group is $\varpi^m\Sha$, by perfectness and $\bar\varpi=-\varpi$. Its intersection with the killed-by-$\varpi$ group is $V_{m+1}$. This proves nondegeneracy on each finite grade; the same holds on both sides by adjunction. These are also the annihilator identities of \citet[Lemmas~5.2--5.5]{fer-McCallumTzermias2004}.

Under the ordinary arithmetic action on $\Sha[\varpi]$, the image of the unit line $E_i$ has weight $i-1$. Indeed $J[\varpi]$ has the rational generator $D$ above; its identification with $\mu_{31}$ via a chosen primitive root carries the single cyclotomic character twist. In the $x$-model this is precisely Shu's Weil pairing identification. An arithmetic eigenlift $\widetilde x$ of the class of $E_i$ therefore has weight $i-m$ modulo $30$, since $\varpi^{m-1}$ raises the weight by $m-1$; the finite-order arithmetic character projector gives such a lift. Its partner $E_j$ in the perfect pairing has weight $j-1$. Arithmetic invariance of the global Cassels--Tate pairing requires
\[
 i+j\equiv m+1\pmod{30}.
\]
The linear operator $d$ commutes with $\varpi$ and preserves this pairing. In fact, both the rational curve automorphism and the arithmetic field automorphism preserve the canonical polarization and the sum of local invariants. In the first Kummer image $d$ acts by $5^{2-i}$. This formula holds throughout the images of Selmer in $\Sha$: evaluating $x$ after $c$ gives $25$ on the locally defined Kummer identification, up to the scalar from conjugating the isogeny; composing with $\sigma_5^{-1}$ cancels that scalar. More intrinsically, on $J[\varpi]=\langle D\rangle$ the automorphism $c$ acts by $5$, so on $H^1(K,J[\varpi])$ it acts by $5$. On the character-$i$ Kummer class $\sigma_5^{-1}$ acts intrinsically by $5^{1-i}$. Their product is $5^{2-i}$, as claimed. Consequently a nonzero paired grade also requires
\[
 i+j\equiv1\pmod3 .
\]

For $i=24$ the only first-level partners are $j=16,22,28$. The last maps to zero in $\Sha$; the first has disappeared by level four. For $m\le3$ there is no possible partner either, since $m+1$ is none of $24+16,24+22,24+28$ modulo thirty. Thus $E_{24}$ can first disappear only together with $E_{22}$ and only for $m+1\equiv16\pmod{30}$. Conversely the only possible effective partners for $E_{22}$ are $E_{18}$ and $E_{24}$, and the former is absent once $m\ge4$; at the lower levels the weight condition again excludes a pairing with $E_{22}$. Since the finite grades are perfect, disappearance at any allowed grade is simultaneous. This proves the asserted lower bound on height and the rank implication from Proposition~\ref{prop-fermat-thirtyone-two-units}.
\end{proof}

\begin{corollary}[Exact rational Selmer dimensions at the coefficient prime]\leavevmode\clubpenalty=10000\relax\label{cor-fermat-thirtyone-selmer-dim}\ignorespaces
One has
\[
 \dim_{\Q_{31}} H_f^1(\Q,V_{31}A)=2.
\]
For the tenfold,
\[
 \dim_{\Q_{31}} H_f^1(\Q,V_{31}P)=
 \begin{cases}
 0,&E_{24}\text{ disappears at some finite level},\\
 2,&E_{24}\text{ lifts at every finite level}.
 \end{cases}
\]
In the first case $T_{31}\Sha(P/\Q)=0$.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-073}\ignorespaces
Let $S_\infty=\bigcap_m S_m$ and $\mathcal T=\varprojlim_m\Sel_{\varpi^m}(J/K)$, the compact Selmer lattice. Its reduction maps onto $S_\infty$: the finite sets of lifts of a fixed residual class form an inverse system, and their inverse limit is nonempty by compactness. The kernel of this map is $\varpi\mathcal T$. To see this, realize $\mathcal T$ inside $H^1(K,T_{31}J)$ by the compatible Kummer sequences (the powers of $\varpi$ are cofinal with the powers of $31$). At level one, the kernel in global cohomology is exactly the image of multiplication by $\varpi$, by the coefficient exact sequence. If $\varpi z$ is Selmer for an integral $z$, the local quotient by the completed Mordell--Weil subgroup injects into $T_\varpi H^1(K_v,J)$, which is torsion-free. Thus $z$ is Selmer at every $v$. This proves saturation and
\[
 \mathcal T/\varpi\mathcal T=S_\infty .
\]
The compact Kummer sequence over $K$ has quotient $T_\varpi\Sha(J/K)$, also torsion-free. Consequently its torsion is exactly the known $J[\varpi^3](K)$, whose residue gives $E_{28}$. All dimensions below refer to the free quotient after removing that one residual line.

The arithmetic weight sum allows only even $m+1$ on a nonzero grade since all seven weights are even. For such an odd $m$ the perfect pairing on $V_m/V_{m+1}$ is alternating: interchanging the two arguments contributes the negative sign from the Cassels--Tate pairing and the factor $(-1)^{m-1}=1$ from moving $\varpi^{m-1}$ to its Rosati conjugate. The odd residue characteristic then kills the diagonal. Its $d=1$ subspace pairs perfectly with itself because $d$ has order three and preserves the form. There are only two fixed residual lines $E_{20},E_{26}$. If either ever disappeared, its grade would have to have even positive dimension and would lose both lines at that stage. The nontorsion rational point of $A$ supplies positive free rank in this fixed component of $\mathcal T$; its reduction there must be nonzero, as $\mathcal T$ is a finite module over the completed discrete valuation ring. This excludes the proposed loss. Both fixed lines survive all levels and the fixed free rank is exactly two. In each of the other two characters, after removing $E_{28}$ and the two known low-level failures, precisely one line is available. By Theorem~\ref{thm-fermat-thirtyone-height} these latter lines ($E_{22}$ and $E_{24}$) survive together or disappear together. The free multiplicities in the two nontrivial characters are consequently both one or both zero.

Finally the rationalization of $\mathcal T$ equals $H^1_f(K,V_{31}J)$, with coefficients naturally in $K_\lambda=\Q_{31}(\zeta_{31})$. The arithmetic action of $\Delta$ is semilinear for $K_\lambda/\Q_{31}$. Its fixed part is $H^1_f(\Q,V_{31}J)$ by restriction and corestriction (the degree $30$ is a unit at $31$); the ordinary local Kummer conditions satisfy the same descent, and the two maps preserve them. Galois descent therefore expresses the space over $K_\lambda$ as the scalar extension of that fixed part. On the fixed part $d=c$, and $d$ is linear on the entire scalar extension. Its fixed and nontrivial eigenspaces thus give the rational Selmer spaces of the two rational isogeny factors $A$ and $P$, respectively, with the stated dimensions. If the latter is zero, its compact Kummer sequence and torsion-freeness of the Tate module imply $T_{31}\Sha(P/\Q)=0$.
\end{proof}

\paragraph{What a finiteness theorem adds.}
Assume here the finiteness assertion of the AI-produced
preprint of OpenAI of 19 December 2026, with the correction
of 25 December \cite[Theorem~1.1, p.~1]{IIIBSha}.
For $D=A,P$ the rational Kummer sequence is
\[
 0\longrightarrow D(\Q)\otimes\Q_{31}
 \longrightarrow H_f^1(\Q,V_{31}D)
 \longrightarrow T_{31}\Sha(D/\Q)\otimes_{\Z_{31}}\Q_{31}
 \longrightarrow0.
\]
The last term vanishes by this input. Thus the fivefold has
rational rank two. The tenfold has rational rank two if
$E_{24}$ lifts at every level and rank zero if it fails at
any finite level. The same finiteness supplies the
Tate--Shafarevich condition for proper finite abelian descent.
The calculation has not evaluated the remaining unit at level
sixteen and gives no bound ensuring a finite failure.

There is also a reason independent of finiteness why the
central value of the whole Jacobian cannot decide this test.
For the tame triple $(5,1,-6)$ the sign is $(2/31)=+1$
by \citet[Theorem~3.13]{fer-ShuExpanded2021}. The fivefold
already contributes a zero by the odd-degree case of
\citet[Theorem~A]{fer-Zhang2001} over the real field of degree
five. For the identification of the form and the factorization
see Proposition~\ref{q31-prop:thirtyone-central-obstruction}.
The completed central order for $J$ is positive and even.
The two complementary cubic twists have nontrivial central
character.

\section*{Local recognition beyond three-power exponents}
\addcontentsline{toc}{section}{Local recognition beyond three-power exponents}
\section{Grothendieck's question and local detection}

For \(n\geq3\), Grothendieck asks in \emph{La Longue Marche}
whether the boundary accounts, up to geometric conjugacy, for
all splittings of the full arithmetic fundamental group sequence
of the affine Fermat curve over \(\Q\)
\citep[cote~140-4, scans~172--173, \S51.16, (369)--(371)]{GrothCote140-4}.
This is a global question. Here we retain the full arithmetic
Galois group and first pass to a quotient of the geometric group.
We prove local recognition and separation theorems for the
geometric prime three, and identify a cohomological obstruction
to one proposed passage from local recognition to global
conjugacy.

For an integer $n\geq1$, set
\[
 F_n:\ X^n+Y^n+Z^n=0,\qquad
 D_n=F_n\cap\{XYZ=0\},\qquad U_n=F_n\setminus D_n.
\]
The curve $F_n$ is smooth and geometrically connected in
characteristic zero, has genus $(n-1)(n-2)/2$, and has $3n$
geometric boundary points. We use the word \emph{cusp} for
a point of $D_n$. The plane-curve genus formula is
\citet[Tag~0BYD]{fer-Stacks}.
For a field $K$ of characteristic zero, write
$G_K=\Gal(\overline K/K)$ and
$N_n=\pi_1(U_{n,\overline K})^{\mathrm{pro}\text{-}3}$.
The arithmetic geometrically pro-three group is the extension
\begin{equation}\label{eq-local-extension}
 1\longrightarrow N_n\longrightarrow\Pi_n^{(3)}
 \longrightarrow G_K\longrightarrow1.
\end{equation}
Only the geometric group has been completed at three.
The arithmetic quotient is the full $G_K$.
The original exact sequence is
\citet[Tag~0BTX]{fer-Stacks}; the displayed sequence is its
pushout by the characteristic maximal pro-three quotient.
Write
$A_n=N_n^{\ab}=N_n/\overline{[N_n,N_n]}$.
All sections are continuous, and their classes are taken
modulo conjugation by the relevant geometric kernel.

A cusp packet consists of all sections through the
decomposition group of one rational cusp. After a choice
of tangent, its parameters form
$H^1(K,\Z_3(1))=\varprojlim_rK^\times/K^{\times3^r}$.
We allow every element of this completion.
An ordinary point of $U_n(K)$ gives a point section.

\begin{definition}[The local condition]\leavevmode\clubpenalty=10000\relax\label{def-local-selmer}\ignorespaces
For a geometric quotient $N_n/J$, where $J$ is closed,
normal and Galois stable, a section over $\Q$ is
\emph{point-or-cusp Selmer} if, at every place $v$ of $\Q$,
its localization is the image of a full local point section
or a full local cusp section of $U_n/\Q_v$.
At a real place the same condition is imposed.
Here \emph{full local} means a section of $\Pi_n^{(3)}$
over $\Q_v$, before passage to the geometric quotient
$N_n/J$; its arithmetic quotient remains the full $G_{\Q_v}$.
A \emph{local representative} means one of these full local
sections, and its \emph{center} is the corresponding point
of $F_n(\Q_v)$.
\end{definition}

Thus the definition specifies a condition on a quotient
section. It does not assume that this section lifts globally
to the full fundamental group. We say it is \emph{locally
cuspidal at three} when every one of its local representatives
at three has a cusp as center.

For a proper curve $C/\Q$ with Jacobian $B$, let
$T_3B=\varprojlim_rB[3^r]$ and define
\begin{equation}\label{eq-local-compact-selmer}
\Sel(T_3B)=
\left\{c\in H^1(\Q,T_3B):
 c_v\in\operatorname{im}\bigl(B(\Q_v)^{\wedge3}
 \longrightarrow H^1(\Q_v,T_3B)\bigr)\text{ for all }v\right\}.
\end{equation}
Cohomology of a compact module means continuous cohomology.

\begin{theorem}[Local cusp criterion]\leavevmode\clubpenalty=10000\relax\label{thm-local-main}\ignorespaces
Let $n\geq3$ be odd, and suppose that at least one of the
following conditions holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $3\mid n$;
\item $n$ is divisible by an odd integer $d\geq5$ with
$3\nmid d$, and
\[
 \Sel(T_3B_d)=0,\qquad
 B_d=\Jac(C_d),\qquad C_d:\ v^2+v=u^d
\]
where $C_d$ denotes the smooth proper model.
\end{enumerate}
Let \(J\) be a closed Galois-stable normal subgroup of
\(N_n\) contained in \(\overline{[N_n,N_n]}\). Every point-or-cusp Selmer section of the
arithmetic quotient with geometric kernel $N_n/J$ is
locally cuspidal at three. Every local representative at three has
one of the three centers
\[
 (0:-1:1),\qquad(-1:0:1),\qquad(-1:1:0).
\]
In particular the conclusion holds already at the
geometrically abelian level.
\end{theorem}

The second alternative is an implication with a compact
Selmer hypothesis; it is not an assertion of that vanishing
for arbitrary $d$. The first alternative is unconditional.
The conclusion specifies a local center, not a global
cuspidal conjugacy class.

Put $N'=\overline{[N,N]}$ and
$N''=\overline{[N',N']}$. The quotient $N/N''$ is the
geometrically metabelian quotient.

\begin{theorem}[Separation of local packets]\leavevmode\clubpenalty=10000\relax\label{thm-separation-main}\ignorespaces
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every odd $n\geq3$, the three rational cusp packets
of $U_n/\Q_3$ are pairwise disjoint in the geometrically
abelian pro-three quotient. Their global rational packets
are therefore pairwise disjoint at that level.
If $3\nmid n$, the compact Jacobian Kummer images of the
three cusps nevertheless agree.
\item On $\mathbb P^1_{\Q_3}\setminus\{0,1,\infty\}$,
no ordinary point section belongs to a cusp packet in the
geometrically pro-three metabelian quotient. Its three full
cusp packets are pairwise disjoint in that quotient.
\end{enumerate}
\end{theorem}

The affine boundary carries information lost on the compact
Jacobian. Part~(ii) also makes Theorem~\ref{thm-local-main}
detect an obstruction to lifting an ordinary rational point
of the thrice-punctured line through a Fermat cover.

\begin{theorem}[The relative localization obstruction]
\leavevmode\clubpenalty=10000\relax\label{thm-relative-main}\ignorespaces
Let $F$ be a number field, $\ell$ a prime, $n=dm$ with $d\ge1$,
$m>1$ and $\ell\nmid m$, and $S$ any finite set of places of $F$.
For the coordinate-power map $f:U_n\to U_d$, denote the geometric
pro-$\ell$ group and its abelianization by $N_{a,\ell}$ and
$A_{a,\ell}$, and put $M=\ker(A_{n,\ell}\to A_{d,\ell})$.
The map $N_{n,\ell}\to N_{d,\ell}$ is surjective and there is an
integral $G_F$-equivariant decomposition
\[
 A_{n,\ell}\simeq A_{d,\ell}\oplus M,\qquad
 \rank_{\Z_\ell}M=n^2-d^2.
\]
In the quotient topology on continuous cocycles, the exact integral
kernel
\[
 \ker\!\left(H^1(F,M)\longrightarrow\prod_{v\in S}H^1(F_v,M)\right)
\]
contains a closed $\Z_\ell$-submodule topologically isomorphic to
$\prod_{i\ge1}\Z_\ell$ with its product topology. \end{theorem} 
\sourcecredit{For \(F=\Q\), \(\ell=3\) and \(S=\{3\}\),
\citet[Theorem~C, p.~3 and \S6, pp.~18--21]{IIIBLocalFermat}
obtains a nonzero class when \(d\) is a positive power of three
or when \(d=1\) and \(n\) is odd. The closed product for arbitrary
\(F,\ell,S\) under the hypotheses above is Theorem~H of
\citet[pp.~82--83 and \S22, pp.~92--96]{IIIBCubicTower}.}

The cohomology is unrestricted at places outside $S$. The result
measures the information lost by imposing exact localization at
finitely many places. Realizing a kernel class by a difference of
Selmer sections imposes additional conditions. Over $\Q$, even $n$
already precludes an all-place Selmer section at the real place.

\subsection{Known inputs and the new conclusions}

\citet[Theorem~A, p.~191]{fer-Coleman1986} proves a torsion-packet
criterion on Fermat curves of degree $(p-1)/a\geq4$ with
$1\leq a\leq8$. We apply its degree-nine case to the
compactification of a pointed abelian cover of the
thrice-punctured line. The covering argument makes its
torsion conclusion an obstruction to equality of
metabelian section classes.
\citet[Corollaries~6.2 and~8.8]{sel-Stoll2007}, read with
\citet[\S\S1--3]{fer-StollErrata2017}, gives the compact Selmer input
for $X_0(27)$. We identify this curve explicitly with the
Fermat cubic and prove the needed injectivity at the bad
prime three directly.
The three-isogenies and descent equations of
\citet[Definition~1.3, Proposition~1.4 and
Theorem~3.1]{fer-CohenPazuki2009} also give a finite-level
calculation: all three-power Selmer classes are the
three cusp classes. For the two arguments see Section~\ref{sec-p3-cubic-arithmetic},
in particular Proposition~\ref{prop-p3-cubic-local}. Below we use
units on the affine curve to separate cusps and a cubic cover to
prove the tripod assertion.

For prime \(d\geq7\), \citet[Theorem~1.1, p.~578,
and \S4, pp.~583--584]{fer-GrantShaulis2004} determine the
geometric torsion packet based at infinity. They credit this
theorem to Delphy Shaulis's 1998 thesis
\citep[pp.~578, 585, reference~{[20]}]{fer-GrantShaulis2004}.
In their equation \(y(1-y)=x^d\), put \(x=-u\), \(y=-v\).
The packet consists of the three cusps and the \(d\) points
with \(v=-1/2\). Only one of these last points is rational
over \(\Q_3\).

For local detection we need the zero fiber of the three-adic
Kummer map over \(\Q_3\)
\citep[\S4, pp.~12--14]{IIIBLocalFermat}. Good reduction proves its
four-point description for every odd $d\geq5$ prime to
three, including composite $d$. Two quotient maps then
give the local implication in Theorem~\ref{thm-local-main}.
Mattuck's description of local abelian-variety points
\citep[Theorem~7, pp.~114--117]{fer-Mattuck1955} explains
which torsion disappears in that Kummer map.

\citet[Theorem~A]{fer-Steklov2026} proves global cuspidality
for full-group Selmer sections of affine Fermat curves
at prime exponents at least seven. A quotient section
in this chapter need not have a full global lift,
and our conclusions distinguish its local center from
global conjugacy. The recent AI-produced preprint
\citet[Theorem~1.1]{fer-OpenAI2026Padic} formulates
bijectivity for full-group sections of proper hyperbolic
curves over finite extensions of $\Q_p$.
That statement concerns the full geometric fundamental
group; it does not determine the smaller affine quotients
or the global relative kernel studied here.
We do not use that preprint as a proof input.

\subsection{Proof overview}

The local criterion first sends a quotient section to
compact Jacobian cohomology. A proper morphism kills
cusp inertia, so its local value depends only on the
center, for every completed cusp parameter. For the
cubic, Stoll's theorem leaves three rational torsion
classes. An explicit integral parameter and a calculation
of every residue class show that the local Kummer map
does not identify them with any other points.
The second arithmetic proof uses dual three-isogenies:
one isogeny Selmer group vanishes by a congruence
modulo nine, while the other is bounded by cubic
characters unramified outside three. The isogeny
also embeds the local cubic group into a simpler
pro-three elliptic group.

For the cyclic quotient, the reduction has four points.
All four have prime-to-three torsion lifts, and reduction
is injective on such torsion. The fourth point is the
only possible image of an ordinary Fermat point with
zero compact Kummer class. Two cyclic quotient maps
would send that point to the fourth point simultaneously;
their equations are incompatible.

Separation requires keeping track of affine functions.
A boundary unit distinguishes two cusp packets when
the compact Jacobian cannot. On the tripod an abelian
cover has a proper Fermat compactification. Equality
at the metabelian level would identify the compact
Kummer classes of an interior point and a cusp, contrary
to Coleman's theorem.
A second proof works on the cover $y^3=1-t$.
The unit $y^2+y+1$ has Kummer values zero and
$[3]$ at the only centers that an equality could
identify. These explicit invariants explain what
the affine quotient still detects.

For any coefficient prime \(\ell\) and any number field,
transfer for the power map with exponent \(m>1\) prime to \(\ell\)
splits off a relative module with a positive-rank twisted
boundary lattice. Classes from disjoint sets of completely split primes
vanish at any prescribed finite set of places after a linear
combination. A valuation in each block survives, and a uniformly
convergent series realizes a closed product of integral classes.

\section{Compact Kummer classes and local centers}

This section identifies exactly what the compact
three-adic Kummer map remembers about a local point.
For an abelian variety $B/K$, write
$B(K)^{\wedge3}=\varprojlim_rB(K)/3^rB(K)$.
The multiplication sequences give an injection
\[
 \kappa_B:B(K)^{\wedge3}\longrightarrow H^1(K,T_3B).
\]
Take the inverse limit of the finite Kummer injections.
For clarity, a compatible family of cohomology classes admits
compatible cocycle representatives. At each level the set
of representatives is a nonempty finite set, since all
representatives differ by coboundaries from the finite group
\(B[3^r]\). The inverse limit of these sets is nonempty
by compactness. The same argument for the finite sets of
primitives proves injectivity. A cocycle into the limit
is continuous exactly when all its components are continuous.

\begin{lemma}[The zero fiber of local completion]
\leavevmode\clubpenalty=10000\relax\label{lem-local-completion}\ignorespaces
If $K/\Q_3$ is finite and $B/K$ is an abelian variety, then
\[
 \ker\bigl(B(K)\longrightarrow B(K)^{\wedge3}\bigr)
 =B(K)[3'],
\]
the finite group of torsion points of order prime to three. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~7]{fer-Mattuck1955}; \citet[Chapter~I, Lemma~3.3, p.~41]{fer-MilneADT2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-074}\ignorespaces
By \citet[Theorem~7]{fer-Mattuck1955}, equivalently
\citet[Chapter~I, Lemma~3.3, p.~41]{fer-MilneADT2006},
$B(K)$ has an open subgroup $H$ isomorphic to
$\Z_3^{[K:\Q_3]\dim B}$. Put $e=[B(K):H]$.
If $x\in\bigcap_r3^rB(K)$, then
$ex\in\bigcap_r3^rH=0$. Writing $x=3^ry_r$, we have
$ey_r\in H$ and $3^rey_r=ex=0$; the torsion freeness
of $H$ gives $ey_r=0$. Consequently
\[
 x\in\bigcap_r3^rB(K)[e].
 \]
The group $B(K)[e]$ is finite, and this intersection is
its subgroup of order prime to three. Conversely,
multiplication by three is an automorphism of any finite
group of order prime to three, so every such point
belongs to the kernel. Finiteness follows from the
open torsion-free subgroup.
\end{proof}

At good reduction, the kernel of reduction is a pro-three
group. Indeed, the formal completion of the smooth
abelian scheme at its identity has integral local
coordinates, and the subgroups with coordinates in
$\mathfrak p_K^r$, where $\mathfrak p_K$ is the maximal
ideal of $\mathcal O_K$, have finite three-group successive
quotients and intersection zero. In particular, reduction
is injective on prime-to-three torsion.
The corresponding assertion for an auxiliary Tate module
is \citet[Proposition~20.7, p.~44]{ThetaMilne}.

\begin{lemma}[Proper pushforward of local representatives]
\leavevmode\clubpenalty=10000\relax\label{lem-proper-pushforward}\ignorespaces
Let $h:F_n\to B$ be a morphism to an abelian variety over
$\Q$. A point-or-cusp Selmer section of the geometrically
abelian pro-three quotient of $U_n$ gives a class
$c_h\in\Sel(T_3B)$. For every full local representative
with center $P_v\in F_n(\Q_v)$,
\[
 (c_h)_v=\kappa_B(h(P_v)).
\]
The formula is independent of the cusp parameter. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~15.1 and Remark~15.3, pp.~27--28]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-075}\ignorespaces
The multiplication covers of \(B\), pointed over the
origin, give the arithmetic quotient \(T_3B\rtimes G_\Q\).
Only the abelian part of the geometric group is needed
\citep[Theorem~15.1 and Remark~15.3, pp.~27--28]{ThetaMilne}.
The induced geometric map factors through \(A_n\).
The arithmetic map induces the identity on \(G_\Q\),
so composition with the section gives \(c_h\).

For a point section, the pullbacks of the covers
$[3^r]:B\to B$ are the division-point torsors of
$h(P_v)$, so its image is the displayed Kummer class.
At a cusp, $h$ extends over the center on the proper
curve. It kills the cusp inertia, and the decomposition
group section maps to the ordinary point section at
$h(P_v)$. This proves the formula for every splitting
of that decomposition group. Since the formula holds
at every place, $c_h$ satisfies
\eqref{eq-local-compact-selmer}.
\end{proof}

Take all places and the integer \(3^r\) in the finite
Kummer--Selmer sequence of
\citet[Chapter~I, Proposition~6.4, p.~75]{fer-MilneADT2006}.
Write $\Sha(B/\Q)$ for the Tate--Shafarevich group,
the kernel of $H^1(\Q,B)\to\prod_vH^1(\Q_v,B)$,
and put $T_3\Sha(B/\Q)=\varprojlim_r\Sha(B/\Q)[3^r]$,
with transition maps multiplication by three.
The inverse limit of the finite sequence gives
\begin{equation}\label{eq-local-selmer-sequence}
 0\longrightarrow B(\Q)^{\wedge3}
 \longrightarrow\Sel(T_3B)
 \longrightarrow T_3\Sha(B/\Q)\longrightarrow0.
\end{equation}
The finite Mordell--Weil quotients on the left have
surjective transition maps, which ensures exactness
at the right upon passage to the inverse limit.

\begin{proposition}[A torsion-packet criterion]
\leavevmode\clubpenalty=10000\relax\label{prop-torsionpacket}\ignorespaces
Let $n\geq4$, suppose $O\in D_n(\Q)$, and put
$J_n=\Jac(F_n)$. Assume
\[
 \rank J_n(\Q)=0,\qquad T_3\Sha(J_n/\Q)=0,
\]
and suppose that every $P\in F_n(\overline{\Q}_3)$
with $[P-O]$ torsion in $J_n$ is a coordinate cusp.
Then every point-or-cusp Selmer section, already at
geometrically abelian pro-three level, is locally
cuspidal at three. For odd $n$, the center is one of
the three rational coordinate cusps.
\end{proposition}
\sourcecredit{For the deduction from the finite sequence and the local
completion see \cite[\S2, pp.~4--6]{IIIBLocalFermat}.
The geometric torsion-packet condition is an additional hypothesis.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-076}\ignorespaces
The group $J_n(\Q)$ is finite. By
\eqref{eq-local-selmer-sequence}, the compact class of
the section is the Kummer class of a rational
three-primary torsion point $T$. If $P$ is the center
of any local representative, then
$\kappa_{J_n}([P-O]-T)=0$ by
Lemma~\ref{lem-proper-pushforward}.
Lemma~\ref{lem-local-completion} makes $[P-O]-T$
prime-to-three torsion, and hence $[P-O]$ torsion.
The packet hypothesis gives $P\in D_n$.

For odd $n$, a rational coordinate cusp over $\Q_3$
has a ratio $t$ with $t^n=-1$. Then $-t$ is an
odd-order root of unity. The reduction of such a
root in $\F_3^\times$ is one. The group
$1+3\Z_3$ is torsion free: if $v_3(a-1)=b\geq1$
and $a\ne1$, the binomial theorem gives
$v_3(a^3-1)=b+1$ and
$v_3(a^k-1)=b$ for $3\nmid k$.
No positive power of $a$ is one.
Thus $t=-1$, which gives exactly the three centers
in Theorem~\ref{thm-local-main}.
\end{proof}

\begin{proposition}[The endpoint exponents]
\leavevmode\clubpenalty=10000\relax\label{prop-endpoint-exponents}\ignorespaces
For even $n\geq2$, every all-place point-or-cusp Selmer
set of an arithmetic quotient of $\pi_1(U_n)$ is empty.
For $n=1$, there is an ordinary rational point section
which is noncuspidal already in the geometrically
abelian pro-three quotient.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-077}\ignorespaces
If $n$ is even, the sum of three real $n$th powers
vanishes only when all three coordinates vanish.
Thus $F_n(\mathbb R)$ is empty, and there is no real
point-or-cusp representative.

For $n=1$, identify $U_1$ with the tripod using
$t=-X/Z$, so $1-t=-Y/Z$. In the local Kummer coordinates over $\Q_3$,
$(t,1-t)$, the point $t=3$ has image $([3],[-2])$.
The three cusp packets have images
\[
 (\alpha,0),\qquad(0,\beta),\qquad(-\gamma,-\gamma).
\]
Here brackets denote completed three-adic Kummer
classes. The first coordinate of the point has
three-adic valuation one; the second has valuation
zero and has nonzero three-adic logarithm.
Indeed $\log_3(-2)\ne0$ since $-2\in1+3\Z_3$
and this logarithm is injective there.
The pair lies on none of the three displayed lines.
The rational point section is Selmer at every place.
\end{proof}

\section{Two cyclic quotients}

This section proves the second local criterion by
computing a small Kummer fiber and using it twice.
Throughout, $d\geq5$ is odd and $3\nmid d$.

\begin{lemma}[Good reduction and four residue points]
\leavevmode\clubpenalty=10000\relax\label{lem-cyclic-good}\ignorespaces
The smooth proper curve $C_d:v^2+v=u^d$ has genus
$(d-1)/2$ and good reduction at three. Its reduction
has exactly four $\F_3$-points:
\[
 \infty,\quad(0,0),\quad(0,-1),\quad(-1,1). \] \end{lemma} \sourcecredit{The inputs are \citet[Tag~0C1B]{fer-Stacks}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-078}\ignorespaces
Set $y=2v+1$. The equation is $y^2=1+4u^d$.
Use this affine chart and, at infinity, the chart
\[
 t=u^{-1},\qquad w=yt^{(d+1)/2},\qquad
 w^2=t^{d+1}+4t.
\]
They glue to a finite double cover of
$\mathbb P^1_{\Z_3}$, hence to a proper model.
On the first chart a common zero of the two relative
partial derivatives would have $y=0$ and $u=0$ in
the residue field, which contradicts the equation;
we use that $2$ and $d$ are units.
At $t=0$ the derivative with respect to $t$ is
$-4$, a unit. The model is smooth.
There are $d+1$ simple branch points on the geometric
generic fiber, so the Riemann--Hurwitz formula
\citep[Tag~0C1B]{fer-Stacks} gives $(d-1)/2$.
Reduction modulo three and testing $u=0,1,-1$
gives the stated affine points; the second chart
has the unique point $\infty$ above $t=0$.
\end{proof}

\begin{lemma}[The four-point zero-Kummer fiber]
\leavevmode\clubpenalty=10000\relax\label{lem-cyclic-fourpoints}\ignorespaces
Let $B_d=\Jac(C_d)$ and use $\infty$ for its
Abel--Jacobi embedding. There is a unique
$a\in\Q_3$ with $a^d=-1/4$. Put $W=(a,-1/2)$.
Then
\[
 \left\{Q\in C_d(\Q_3):
 \kappa_{B_d}([Q-\infty])=0\right\}
 =\{\infty,(0,0),(0,-1),W\}. \] \end{lemma} \sourcecredit{The inputs are \citet[Theorem~8.1 and the base-change statement,
pp.~27--28]{MilneJacobian}; \citet[Proposition~2.3, p.~7]{MilneJacobian}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-079}\ignorespaces
Any such $a$ is a unit. The power map $x\mapsto x^d$
is bijective on $\Z_3^\times=\{\pm1\}(1+3\Z_3)$:
it is bijective on $\{\pm1\}$ since $d$ is odd,
and Hensel's lemma gives a unique lift for each
unit residue since $3\nmid d$.
Thus $a$ exists uniquely.

Writing $Q_0=(0,0)$ and $Q_1=(0,-1)$, we have
\begin{equation}\label{eq-cyclic-divisors}
 \divisor(v)=d(Q_0-\infty),\qquad
 \divisor(v+1)=d(Q_1-\infty),\qquad
 \divisor(u-a)=2(W-\infty).
\end{equation}
For the first identity, $v$ has order $d$ at $Q_0$
by $v(v+1)=u^d$, and has its only pole, of order
$d$, at $\infty$. The second is identical.
The third follows because $W$ is the simple branch
point above $u=a$, whereas $u$ has pole order two
at $\infty$. Thus all four points have
prime-to-three torsion classes, and their Kummer
classes vanish by Lemma~\ref{lem-local-completion}.
Their reductions are the four distinct points
in Lemma~\ref{lem-cyclic-good}.

Conversely, a point with zero Kummer class has
prime-to-three torsion Abel--Jacobi class.
The Jacobian has good reduction, by
\citet[Theorem~8.1 and the base-change statement,
pp.~27--28]{MilneJacobian}.
Choose the point $Q_i$ in the displayed four-point
set with the same reduction as $Q$.
The difference $[Q-Q_i]$ is prime-to-three torsion
and reduces to zero. Injectivity of reduction on
such torsion makes this difference zero.
The Abel--Jacobi map of a positive-genus curve
is injective \citep[Proposition~2.3,
p.~7]{MilneJacobian}; hence $Q=Q_i$.
\end{proof}

\begin{proposition}[The two-map criterion]
\leavevmode\clubpenalty=10000\relax\label{prop-two-maps}\ignorespaces
If $\Sel(T_3B_d)=0$, then every odd multiple
$n$ of $d$ satisfies the conclusion of
Theorem~\ref{thm-local-main}.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-080}\ignorespaces
On $F_d$, define the two rational maps
\[
 \phi_Z(X:Y:Z)=
 \left(-\frac{XY}{Z^2},\frac{X^d}{Z^d}\right),
 \qquad
 \phi_Y(X:Y:Z)=
 \left(-\frac{XZ}{Y^2},\frac{X^d}{Y^d}\right).
\]
For the first map, Fermat's equation gives
\[
 \frac{X^d}{Z^d}\left(1+\frac{X^d}{Z^d}\right)
 =-\frac{X^dY^d}{Z^{2d}}
 =\left(-\frac{XY}{Z^2}\right)^d.
\]
The second identity follows by interchanging $Y$
and $Z$. Both maps extend to the smooth proper
curves: a rational map from a smooth curve to a
proper curve extends at each missing point by
the valuative criterion of properness.

Write $n=de$ and let
$q:F_n\to F_d$ send coordinates to their $e$th
powers. Let $j:C_d\to B_d$ be the Abel--Jacobi map.
The maps $j\phi_Zq$ and $j\phi_Yq$ send the
abelian image of a given Selmer section to two
classes in $\Sel(T_3B_d)$ by
Lemma~\ref{lem-proper-pushforward}.
Both are zero. For every chosen local
representative at three, with center $P$,
\[
 \kappa_{B_d}(j\phi_Zq(P))=
 \kappa_{B_d}(j\phi_Yq(P))=0.
\]

Suppose $P$ has no zero coordinate and write
$q(P)=(x:y:z)$ with $xyz\ne0$.
Each cyclic image is affine and has nonzero
$u$-coordinate. Lemma~\ref{lem-cyclic-fourpoints}
therefore forces both images to be $W$.
Their $v$-coordinates give
\[
 2x^d+z^d=0,\qquad 2x^d+y^d=0.
\]
Combining these with $x^d+y^d+z^d=0$ gives
$-3x^d=0$, a contradiction in characteristic zero.
Thus $P$ is a coordinate cusp. For odd $n$ its
center is one of the three rational cusps by
the root-of-unity argument in
Proposition~\ref{prop-torsionpacket}.

All maps used have geometric abelian target.
Consequently the proof applies to any quotient
retaining $A_n$, and it applies separately to
every full local representative. This proves
the proposition and condition~(ii) of
Theorem~\ref{thm-local-main}.
\end{proof}

\begin{example}[Why one quotient is insufficient]
\leavevmode\clubpenalty=10000\relax\label{ex-fourth-point}\ignorespaces
For $d=5$, reduction of $C_5$ at three has the
same four points. The fourth point $W$ is a
two-torsion Abel--Jacobi point, so it survives
as an ordinary point with zero three-adic Kummer
class. To see that it is attained by one quotient,
choose $\rho\in\Q_3$ with $\rho^5=-1/2$. Then
$P=(\rho:\rho:1)$ is an ordinary point of $F_5$ and
$\phi_Z(P)=(-\rho^2,-1/2)=W$. A single quotient
map therefore cannot rule out a local center mapping
to $W$. The two displayed
equations show explicitly why requiring both
images to be $W$ is impossible on the Fermat curve.
This example does not assert
$\Sel(T_3B_5)=0$; that is a separate arithmetic
input to the criterion.
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm-local-main}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-local-main:proof}\ignorespaces
First pass to the retained geometric abelianization. If $3\mid n$,
the coordinate-power map to the cubic and
Corollary~\ref{cor-p3-cubic-control} force every local witness at three
to have a coordinate cusp as center. If the second alternative holds,
Proposition~\ref{prop-two-maps} gives the same conclusion from its
stated compact Selmer hypothesis. In both cases the argument applies
to every full local representative of the quotient section separately.
The odd-order root-of-unity argument in
Proposition~\ref{prop-torsionpacket} leaves precisely the three displayed
rational cusps. No global lift of the section is required.
\end{proof}

\section{Affine and metabelian separation}

We now prove that local cuspidality still remembers
the center, and that a metabelian tripod section
cannot confuse a point with a cusp.

\begin{proposition}[Affine cusp packets]
\leavevmode\clubpenalty=10000\relax\label{prop-affine-cusps}\ignorespaces
Theorem~\ref{thm-separation-main}\textup{(i)} holds.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-081}\ignorespaces
If $3\mid n$, compactification and the power map
to $F_3$ send the three rational cusp centers to
the three distinct points of
Corollary~\ref{cor-p3-cubic-points}.
For the three cusps \(Q_0,Q_1,Q_\infty\) of the cubic in
Section~\ref{sec-p3-cubic-arithmetic}, the pointed map
with origin \(Q_0\) gives \(O,-P,P\), respectively, for
\(P=(3,4)\). Their local
Kummer classes are distinct by
Proposition~\ref{prop-p3-cubic-local}.
Proper pushforward forgets the cusp parameters,
so this separates the full packets.

Suppose $3\nmid n$ and choose a prime $q\geq5$
dividing $n$. The coordinate-power map to $U_q$
sends the three rational cusp centers to the
corresponding centers. It is therefore enough
to distinguish them on $U_q$.
Over $L=\Q_3(\zeta_q)$ use the regular unit
\[
 \phi=\frac{Y+\zeta_qZ}{Y+\zeta_q^2Z}.
\]
The zeros of either linear form on $F_q$ lie on
$X=0$, hence outside $U_q$.
At $P=(0:-1:1)$ and $R=(-1:0:1)$ the function
has order zero and values
\[
 \phi(P)=\frac{1}{1+\zeta_q},\qquad
 \phi(R)=\zeta_q^{-1}.
\]
For a cusp section, the Kummer class of a unit
of order zero is the Kummer class of its value
at the center. Indeed the unit extends invertibly
to a neighborhood of that center and kills its
inertia. Thus equal abelian section classes would
give
\[
 \left[\frac{\zeta_q}{1+\zeta_q}\right]=0
 \quad\hbox{in }\varprojlim_rL^\times/L^{\times3^r}.
\]

The kernel of this completion map is precisely
the finite prime-to-three roots of unity.
The valuation factor $\Z$ injects into $\Z_3$,
and a sufficiently small principal-unit group
is a finite-rank $\Z_3$-lattice under the local
logarithm. The same finite-index argument as
Lemma~\ref{lem-local-completion} then identifies
the kernel. The displayed algebraic number
cannot be a root of unity: under a complex
embedding with $\zeta_q=e^{2\pi i/q}$ its
absolute value is
$1/(2\cos(\pi/q))<1$.
This contradiction separates $P$ and $R$.
Permuting coordinates separates each other pair.
If global packets coincided, their localizations
would coincide, proving the global consequence.

For the compact assertion, a tangent line at
any coordinate cusp meets $F_n$ only there,
with intersection multiplicity $n$.
For example the tangent $Y+Z=0$ at
$(0:-1:1)$ leaves $X^n=0$ on the Fermat
equation. Coordinate permutations and roots
of unity give every other cusp.
The ratio of the tangent lines at two cusps
therefore has divisor $n(P-Q)$.
Their Jacobian difference is killed by $n$.
If $3\nmid n$, it has zero three-adic Kummer
class by Lemma~\ref{lem-local-completion}.
\end{proof}

\begin{proof}[A uniform proof of
Proposition~\ref{prop-affine-cusps}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-082}\ignorespaces
Write $\kappa$ for the Kummer map to
$\mathcal K=H^1(\Q_3,\Z_3(1))$.
The decomposition
\[
 \Q_3^\times=3^\Z\times\{1,-1\}\times(1+3\Z_3)
\]
and the logarithm on principal units show that
$\ker\kappa=\{1,-1\}$.
In particular $\kappa(n)\ne0$ for $n\geq3$.

For a local parameter $t$ at a rational cusp,
a unit with expansion $f=t^m u(t)$ has
invariant $m\alpha+\kappa(u(0))$ on the
cusp section with completed parameter $\alpha$.
Indeed $u(t)/u(0)\in1+t\Q_3[[t]]$ has a
compatible system of $3^r$-th roots with
constant term one. Coefficient recursion gives
these roots since three is invertible in the
coefficient field. Thus this factor contributes
no character on the decomposition group;
$t^m$ contributes $m\alpha$.
The formula holds on continuous cocycles for
every completed parameter.

Put $x=X/Z$, $y=Y/Z$, and
\[
 f_X=(Y+Z)/X,\qquad
 f_Y=(X+Z)/Y,\qquad
 f_Z=(X+Y)/Z.
\]
These are units on $U_n$: each numerator
vanishes only at its indicated coordinate
cusp, since $n$ is odd.
Let $c_X,c_Y,c_Z$ denote the three rational
cusps, in the order of Theorem~\ref{thm-local-main}.
Use parameters $x,y,Z/Y$ there and let their
completed values be $\alpha,\beta,\gamma$.
For $L(\eta)=(n-1)\eta-\kappa(n)$,
the full invariant table is
\[
\begin{array}{c|ccc}
 \text{unit}&c_X,\alpha&c_Y,\beta&c_Z,\gamma\\ \hline
 x&\alpha&0&-\gamma\\
 y&0&\beta&-\gamma\\
 f_X&L(\alpha)&0&0\\
 f_Y&0&L(\beta)&0\\
 f_Z&0&0&L(\gamma)
\end{array}
\]
For example, near $c_X$ the equation gives
$y=-(1+x^n)^{1/n}$ and
\[
 (y+1)/x=-n^{-1}x^{n-1}(1+O(x^n)).
\]
The other two $f$-units there have value $-1$.
Interchanging $x,y$ gives the second column.
At $c_Z$, set $Y=1$, $t=Z/Y$; then
$X=-(1+t^n)^{1/n}$, $x=X/t$, $y=1/t$,
and $f_Z=-n^{-1}t^{n-1}(1+O(t^n))$.
The remaining two units again have value $-1$.
The Laurent formula and $\kappa(-1)=0$
prove every entry.

Equality of the $c_X$ and $c_Y$ packets forces
$\alpha=\beta=0$ by the first two rows,
and then $\kappa(n)=0$ by the $f_X$ row.
For $c_X,c_Z$, the $y$ row first forces
$\gamma=0$, then the $x$ row forces
$\alpha=0$; the $f_X$ row contradicts
$\kappa(n)\ne0$.
For $c_Y,c_Z$ use $x,y,f_Y$ in the same order.
Global equality would remain equality over $\Q_3$.
Finally the tangent-line ratios have divisors
\[
 \operatorname{div}\frac{Y+Z}{X+Z}=n(c_X-c_Y),
 \qquad
 \operatorname{div}\frac{X+Y}{X+Z}=n(c_Z-c_Y),
\]
because each tangent meets the curve with
multiplicity $n$ at its sole intersection.
When $3\nmid n$, their Jacobian differences
vanish under three-power completion.
This proves the compact assertion as well.
\end{proof}

\begin{lemma}[An abelian cover tests metabelian equality]
\leavevmode\clubpenalty=10000\relax\label{lem-metabelian-cover}\ignorespaces
Let $U/K$ be a smooth affine curve in characteristic
zero, with geometric pro-three group $N$.
Let $V\to U$ be a geometrically connected finite
étale cover that is geometrically Galois, with an
abelian three-group as geometric Galois group.
Work throughout with the full arithmetic Galois group
and the geometric pro-three kernel, as in
Definition~\ref{def-local-selmer}. Suppose a full point
or cusp section \(s\) lifts to \(V\).
If another full point or cusp section $t$ has
the same image as $s$ modulo $N''$, then, after
geometric conjugation, $t$ also lifts to $V$.
The two lifted sections agree in the geometric
abelian quotient of $V$, and hence in the
three-adic Kummer target of its proper Jacobian.
Their lifted centers are rational over $K$.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-083}\ignorespaces
Let $H$ be the subgroup of $N$ defined by the
geometric cover. The pro-three topology induced
on the corresponding full geometric subgroup
is its full pro-three topology. To see this,
take a normal subgroup of three-power index
in that subgroup and intersect its finitely
many ambient conjugates. The quotient of the
cover subgroup by this intersection embeds in
a product of three-groups. Extending by the
three-group deck quotient still gives a
three-group. These intersections are therefore
cofinal, proving the topology assertion.
Thus $H$ is the geometric pro-three group of
$V$, and it is open and normal in $N$.

Since $N/H$ is abelian,
$N'\subseteq H$, and therefore
$N''\subseteq\overline{[H,H]}=H'$.
Lift a geometric conjugator from $N/N''$ to
$N$, and replace $t$ by that conjugate.
For every $\sigma\in G_K$,
$t(\sigma)s(\sigma)^{-1}\in N''\subseteq H'$.
The arithmetic subgroup defining $V$ contains
$s(G_K)$ and $H$, hence also $t(G_K)$.

To identify the centers, let \(\Delta\) be the stabilizer
of a chosen prolongation of the point or cusp in the full
profinite group of \(U\). Its intersection with
the open subgroup for \(V\) is the corresponding stabilizer
upstairs. For a cusp, restrict the chosen valuation to the
function field of the compactification of \(V\). The subgroup fixing that field preserves the chosen
prolongation precisely on its intersection with \(\Delta\). This description also applies at a ramified cusp.

The kernel of passage to the geometrically pro-three group lies
in the open subgroup, since the geometric deck group is a
three-group. Thus the image of the intersection equals the
intersection of the images. Each lifted section lands in such
a stabilizer, whose projection onto \(G_K\) is consequently
surjective. The corresponding center upstairs is \(K\)-rational
\citep[compare Proposition~17.4 and Corollary~17.5,
pp.~134--135]{q31-FermatQuotientsAI2026}.

The displayed differences lie in $H'$, so the
lifted sections agree in $H^{\ab}$.
Compactification and the Abel--Jacobi map give
the final assertion.
\end{proof}

\begin{proposition}[Ordinary points on the tripod]
\leavevmode\clubpenalty=10000\relax\label{prop-tripod-point-cusp}\ignorespaces
No ordinary point section of
$U=\mathbb P^1_{\Q_3}\setminus\{0,1,\infty\}$
is cuspidal in its geometrically pro-three
metabelian quotient.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~A, p.~191]{fer-Coleman1986}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-084}\ignorespaces
Let $a\in\Q_3\setminus\{0,1\}$. The cover
\[
 V_a:\ ax^9+(1-a)y^9=1,\qquad xy\ne0,\qquad t=ax^9
\]
is finite étale over $U$ of degree $81$,
geometrically Galois with group $(\Z/9)^2$.
Its compactification is geometrically isomorphic
to the degree-nine Fermat curve, and
$Q=(1,1)$ is a rational interior point above $a$.
The cover is geometrically connected by that
Fermat description.

Suppose the point section of $a$ agrees with
a full cusp section in the metabelian quotient.
Lemma~\ref{lem-metabelian-cover} gives a rational
boundary point $P$ on the compactification whose
compact Kummer class equals that of $Q$.
By Lemma~\ref{lem-local-completion}, the difference
$[Q-P]$ is prime-to-three torsion.

\citet[Theorem~A, p.~191]{fer-Coleman1986} applies
to degree $9=(19-1)/2$: nineteen is prime
and $2\leq8$. It says that a point
torsion-equivalent to a coordinate cusp
is itself a coordinate cusp.
This property is preserved by the geometric
isomorphism from the compactification of
$V_a$ to the Fermat curve. It forces $Q$
to lie on the boundary, contrary to
$x(Q)y(Q)=1$.
\end{proof}

\begin{proposition}[The three tripod cusp packets]
\leavevmode\clubpenalty=10000\relax\label{prop-tripod-cusp-cusp}\ignorespaces
The three full cusp packets of the tripod over
$\Q_3$ are pairwise disjoint in its geometrically
pro-three metabelian quotient.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-085}\ignorespaces
The functions $t$ and $1-t$ identify its geometric
abelianization with $\Z_3(1)^2$.
With the usual tangent parameters at $0,1,\infty$,
the three packet images are
\[
 (\alpha,0),\qquad(0,\beta),\qquad
 (-\gamma,-\gamma)
 \quad\text{in }H^1(\Q_3,\Z_3(1))^2.
\]
At infinity the constant $-1$ has zero class
in the pro-three completion.
The intersection of any two displayed lines
is the zero class. Therefore equality of two
metabelian cusp sections would force the two
completed parameters to be zero.

Both sections then lift to the standard cubic
cover $x^3+y^3=1$, $t=x^3$, $xy\ne0$.
Indeed the two Kummer classes defining its
deck quotient are zero for either section.
The rational boundary centers above the two
different tripod cusps are distinct.
Lemma~\ref{lem-metabelian-cover} says that their
compact Kummer classes agree.
But their difference on the smooth cubic has
exact order three. A tangent-line ratio shows
that it is killed by three, and it is nonzero
because the Abel--Jacobi map of a genus-one
curve is injective.
Lemma~\ref{lem-local-completion} says that such
a nonzero three-primary torsion point cannot
vanish in the local completion.
This contradiction proves the proposition.
Together with Proposition~\ref{prop-tripod-point-cusp},
it proves Theorem~\ref{thm-separation-main}\textup{(ii)}.
\end{proof}

\begin{proof}[A second proof of
Theorem~\ref{thm-separation-main}\textup{(ii)}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-086}\ignorespaces
This proof uses a cubic cover with rational
compactification \citep[\S5, pp.~14--17]{IIIBLocalFermat}.
The two separations will follow from values of one unit. Let $\kappa$ have the meaning
and kernel established in the uniform proof of
Proposition~\ref{prop-affine-cusps}.
The coordinate $t$ and $1-t$ give the invariants
\[
\begin{array}{c|cc}
 &t&1-t\\ \hline
 \text{ordinary point }a&\kappa(a)&\kappa(1-a)\\
 \text{cusp }0,\alpha&\alpha&0\\
 \text{cusp }1,\beta&0&\beta\\
 \text{cusp }\infty,\gamma&-\gamma&-\gamma.
\end{array}
\]
Rational M\"obius transformations permute the
three cusps and preserve the closed derived
series. Thus it suffices to separate ordinary
points from cusp zero, and cusp zero from cusp one.

Consider the geometrically cyclic Galois cover
\[
 V:\ y^3=1-t,
 \qquad
 V=\mathbb P^1_y\setminus\{0,\infty,1,\zeta_3,\zeta_3^2\}.
\]
It has degree three and is finite étale over
the tripod. It is defined over $\Q_3$; its
geometric deck group need not be constant
over that field. The function
\[
 h=y^2+y+1
\]
is a unit on $V$, with $h(-1)=h(0)=1$ and
$h(1)=3$.

If an ordinary point $a$ and a cusp section
at zero were equal in the metabelian quotient,
the invariant table would give
$\kappa(1-a)=0$. Thus $1-a=\pm1$.
Since $a\ne0$, necessarily $a=2$.
Its section lifts to the ordinary point $y=-1$.
Lemma~\ref{lem-metabelian-cover} then lifts
the cusp section as well and identifies the
abelian classes of the lifts.
The lifted cusp has rational center over $t=0$,
so its center is $y=1$:
$\mu_3(\Q_3)=\{1\}$.
The $h$-invariants of the two lifts are
$0$ and $\kappa(3)\ne0$, a contradiction.

For two hypothetical equal cusp sections at
zero and one, the section at zero has a full
lift with center $y=1$. The cover is
unramified there and its fiber is $y^3=1$,
with a rational point, independently of the
completed tangent parameter.
Lemma~\ref{lem-metabelian-cover} gives a full
lift of the section at one whose center is
the unique point $y=0$ above it. The local
ramification index three causes no problem:
membership in the cover subgroup follows
from the assumed metabelian equality, as in
the proof of that lemma.
The two $h$-invariants would again be
$\kappa(3)$ and zero. This is impossible.
Since $h$ is regular and nonzero at all the
centers used, these values do not depend on
any completed cusp parameter.
The symmetry gives all other pairs.

The argument keeps the full arithmetic
$G_{\Q_3}$: its nontrivial quadratic action
on $\mu_3$ is exactly what makes $y=1$
the unique rational point above zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-separation-main}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-separation-main:proof}\ignorespaces
Proposition~\ref{prop-affine-cusps}, with either of its displayed
proofs, gives part~\textup{(i)}, including the compact-Jacobian
comparison. Propositions~\ref{prop-tripod-point-cusp} and
\ref{prop-tripod-cusp-cusp} give part~\textup{(ii)}. The preceding
degree-three argument proves both assertions in that part directly.
Each proof compares full local representatives and arbitrary
completed cusp parameters in the indicated geometric quotient.
\end{proof}

\paragraph{A cover of degree nine.}
One can also read the obstruction from the leading coefficient
of a unit at a ramified cusp. This is the argument of
\cite[Proposition~28.95, further proof]{IIIBFermatDecember}.
The cover here has degree nine. The cover in the first
proof has degree \(81\) and its compactification is a
twist of the Fermat curve of degree nine.

\begin{proof}[A further proof of Proposition~\ref{prop-tripod-point-cusp}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{prop-tripod-point-cusp:independent}\ignorespaces
By the rational automorphisms of the tripod, it suffices to compare an
ordinary point with cusp zero. The invariant $1-t$ forces
$1-a\in\{1,-1\}$; since $a\ne0$, only $a=2$ remains. Use the
geometrically abelian cover of degree nine
\[
 x^3=t/2,\qquad y^3=1-t,\qquad 2x^3+y^3=1.
\]
The ordinary section lifts at $(x,y)=(1,-1)$. By
Lemma~\ref{lem-metabelian-cover}, a hypothetical equal metabelian cusp
section lifts too, and their geometric abelian classes agree. Its
rational center above zero is $(0,1)$, since
$\mu_3(\Q_3)=\{1\}$. The functions $x$ and $y-1$ are units on the
punctured cover. At the cusp, $x$ is a parameter and
\[
 y-1=-\frac{2}{3}x^3+O(x^6).
\]
Comparison of the $x$-classes first forces its completed parameter
to be zero. Comparison of the $y-1$-classes would then give
$\kappa(-2)=\kappa(-2/3)$, hence $\kappa(3)=0$. The valuation
component of the local Kummer map contradicts this. The argument
uses every completed parameter and retains the full arithmetic group.
\end{proof}

\begin{corollary}[An obstruction to rational-point pushdown]
\leavevmode\clubpenalty=10000\relax\label{cor-no-rational-lift}\ignorespaces
Suppose every point-or-cusp Selmer section of
$U_n/\Q$ at geometric pro-three level is locally
cuspidal at three. Its pushdown under
$t=-X^n/Z^n$ cannot be the section of an ordinary
rational point of the tripod, even if equality
is required only in the geometrically pro-three
metabelian quotient. In particular, $t=2$
has no such Selmer lift.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-087}\ignorespaces
Localize a proposed equality at three.
By the hypothesis the section upstairs has
a full local cusp representative.
The coordinate map sends its decomposition
group into a cusp decomposition group on
the tripod. Its metabelian image would
therefore be both a cusp section and an
ordinary point section, contrary to
Proposition~\ref{prop-tripod-point-cusp}.
\end{proof}

\begin{proposition}[A restriction on compact quotient methods]
\leavevmode\clubpenalty=10000\relax\label{prop-good-quotient}\ignorespaces
If $3\nmid n$, the Jacobian $J_n=\Jac(F_n)$ has
no positive-dimensional abelian quotient over
$\Q$ with good reduction outside three.
In particular, there is no nonconstant
$\Q$-morphism from $F_n$ to a genus-one curve
whose Jacobian has good reduction outside three. \end{proposition} \sourcecredit{For the argument see
\cite[Proposition~17.3, p.~134]{q31-FermatQuotientsAI2026},
\cite[Proposition~5.6, pp.~17--18]{IIIBLocalFermat} and
\cite[Proposition~21.6, pp.~91--92, 2 and 3 December]{IIIBCubicTower}.
The inputs are the relative Jacobian, the good reduction criterion
and the theorem of Fontaine and Abrashkin cited below.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-088}\ignorespaces
The Fermat equation is smooth over $\Z_3$:
its three partial derivatives cannot vanish
simultaneously in a projective special-fiber
point when $n$ is a unit. The fibres are geometrically
integral, since two plane components over an algebraically
closed field would meet and give a singular point.
The relative Jacobian is an abelian scheme
\citep[Theorem~8.1 and base change,
pp.~27--28]{MilneJacobian}, so $J_n$ has good
reduction at three.
For a quotient \(J_n\twoheadrightarrow A\) over \(\Q\),
the image of \(T_2J_n\) in \(T_2A\) has finite index.
Inertia at three fixes this image pointwise and so fixes the
whole torsion-free module \(T_2A\). Thus \(A\) too has good
reduction at three by the N\'eron--Ogg--Shafarevich criterion
\citep[Theorem~1 and Corollary~2, p.~493]{fer-SerreTate1968}.

Suppose that \(A\) also has good reduction outside three and
that \(g=\dim A>0\). Its N\'eron model \(\mathcal A\) over
\(\Z\) is then an abelian scheme. Here is the contradiction
in \citet[Corollary, p.~517 and \S\S3.4.4--3.4.6,
pp.~536--537]{fer-Fontaine1985}. Take \(p=3\) in the
classification over \(\Z\). The \(3\)-divisible group is a
sum of constant and multiplicative groups. Its height \(2g\)
and dimension \(g\) give
\[
  \mathcal A[3^\infty]\simeq
  (\Q_3/\Z_3)^g\oplus\mu_{3^\infty}^{\,g}.
\]
Thus \(A(\Q)\) contains \((\Z/3^r\Z)^g\) for every \(r\).
Reduction at two is injective on these subgroups, since
\(\mathcal A[3^r]\) is finite \'etale there. The finite
group \(\mathcal A(\mathbb F_2)\) cannot contain them all.

One can also reduce \emph{at three}, as in
\citet[Theorems~4(a) and~5, pp.~3--4]{IIIBAbrashkin}.
The constant summand itself survives in the special fibre,
so already \(\mathcal A(\mathbb F_3)\) would have at least
\(3^{rg}\) points for every \(r\). On the different
ramification arguments behind the classification see
\cite[Addendum, p.~538]{fer-Fontaine1985} and
\cite[p.~2]{IIIBAbrashkin}.

Finally a nonconstant morphism \(f:F_n\to C\) of smooth
proper curves over \(\Q\) is finite. On \(\Jac(C)\) we have
\(f_*f^*=[\deg f]\), by pullback and pushforward of divisors.
Multiplication by this positive integer is surjective, so
\(f_*:J_n\to\Jac(C)\) is surjective. For \(C\) of genus one
this gives the asserted obstruction without choosing a point
of \(C\).
\end{proof}

\section{Transfer and the relative localization kernel}

This section proves Theorem~\ref{thm-relative-main}
over the number field $F$ and for the coefficient prime $\ell$.
Here abbreviate $N_{a,\ell},A_{a,\ell}$ by $N_a,A_a$.
The construction uses geometric base points and thus applies even
when the Fermat curve has no $F$-rational point.

\begin{proposition}[Integral geometric transfer]
\leavevmode\clubpenalty=10000\relax\label{prop-geometric-transfer}\ignorespaces
Let $n=dm$, where $d\geq1$ and $\ell\nmid m$.
The coordinate-power map $f:U_n\to U_d$ induces
a surjection $N_n\to N_d$ and an integral
$G_F$-equivariant splitting
\[
 A_n\simeq A_d\oplus M,\qquad
 M=\ker(A_n\to A_d),\qquad
 \rank_{\Z_\ell}M=n^2-d^2.
\]
\end{proposition} \sourcecredit{The inputs are \citet[Expos\'e~V, \S7]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-089}\ignorespaces
On the affine chart $Z\ne0$, the map is
$(x,y)\mapsto(x^m,y^m)$ on
$x^n+y^n+1=0$ with $xy\ne0$.
It is the pullback of the coordinate-power
isogeny of $\Gm^2$, so is finite étale of
degree $m^2$, geometrically Galois with
group $\mu_m^2$.
Smooth plane Fermat curves are geometrically
irreducible: two projective plane components
would intersect over an algebraic closure,
making their union singular.
The cover is therefore geometrically connected.

For compatible geometric base points put
$G=\pi_1(U_{d,\bar F})$ and
$H=\pi_1(U_{n,\bar F})$.
Then $H$ is open of index $m^2$ in $G$
\citep[Expos\'e~V, \S7]{SGA1}.
Its image in any finite $\ell$-group quotient
of $G$ has index dividing $m^2$, hence index one.
Its image in $G^{\mathrm{pro}\text{-}\ell}$ is
therefore dense; compactness makes it closed.
Factoring through the maximal pro-$\ell$
quotient of $H$ gives the desired surjection.

Finite-index transfer gives a continuous map
$G^{\ab}\to H^{\ab}$.
Explicitly, choose representatives $t$ for
$H\backslash G$, write $tg=h_{t,g}t'$, and
take the product of the $h_{t,g}$ modulo
the closed commutator subgroup of $H$.
Permutation of cosets proves multiplicativity;
changing representatives changes only
commutators. Under the inclusion into
$G^{\ab}$ the representatives cancel, leaving
$m^2[g]$. Passing to pro-$\ell$ abelian quotients
therefore gives
\[
 \operatorname{tr}:A_d\longrightarrow A_n,\qquad
 f_*\operatorname{tr}=m^2\operatorname{id}.
\]

For arithmetic equivariance, lift
$\sigma\in G_F$ to the arithmetic fundamental
group of $U_n$; its image downstairs conjugates
$G$ and preserves $H$. Transfer is natural
under this automorphism of the pair.
Another lift changes the induced action on
an abelianization only by an inner
automorphism, which is trivial.
This proves equivariance without choosing
an arithmetic splitting.
Since $m^2$ is a unit in $\Z_\ell$,
$s=m^{-2}\operatorname{tr}$ is an integral
right inverse. The maps
\[
 (a,z)\longmapsto s(a)+z,\qquad
 x\longmapsto(f_*x,x-s(f_*x))
\]
give the asserted decomposition.

The rank is
$\rank A_a=2g(F_a)+3a-1=a^2+1$.
For completeness the boundary sequence giving
this formula is proved in the next lemma.
Subtracting the two ranks proves the formula
for $M$.
\end{proof}

\begin{lemma}[The relative boundary lattice]
\leavevmode\clubpenalty=10000\relax\label{lem-relative-boundary}\ignorespaces
Let $S_a=D_a(\bar F)$ and $J_a=\Jac(F_a)$.
There is a natural exact sequence, specializing to
\eqref{eq-p3-boundary-homology} at three over $\Q$ in the
all-plus model,
\begin{equation}\label{eq-relative-boundary}
 0\longrightarrow I_a\longrightarrow A_a
 \longrightarrow T_\ell J_a\longrightarrow0,\qquad
 I_a=\left(\Z_\ell[S_a]/\Z_\ell\sum_{s\in S_a}s\right)(1).
\end{equation}
For $n=dm$ with $\ell\nmid m$, the map $I_n\to I_d$
is surjective and sends $e_s$ to $m e_{f(s)}$.
If $m>1$, its kernel $D$ has positive rank
$3(n-d)$, lies in $M$, and $M/D$ embeds into
$T_\ell J_n$. Moreover $D=W(1)$ for a finite free
lattice $W$ whose Galois action factors through
$\Gal(F(\zeta_{2n})/F)$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~9.4, Propositions~14.2--14.3,
and Theorem~16.1 with Corollary~16.2]{fer-MilneLEC2013}; \citet[Proposition~9.1, pp.~30--31]{MilneJacobian}; \citet[Theorem~15.1 and Remark~15.5, pp.~27--29]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-090}\ignorespaces
For $\Lambda=\Z/\ell^b\Z$, localization and purity
on the smooth geometric curve give
\[
 0\longrightarrow H^1(F_a,\Lambda)
 \longrightarrow H^1(U_a,\Lambda)
 \longrightarrow\Lambda(-1)[S_a]
 \xrightarrow{\sum}\Lambda(-1)\longrightarrow0.
\]
Here cohomology is over $\bar F$.
Every boundary point has degree one, giving
the final sum map. The exact inputs are
\citet[Theorem~9.4, Propositions~14.2--14.3,
and Theorem~16.1 with Corollary~16.2]{fer-MilneLEC2013}.
The kernel of the sum map and
$H^1(F_a,\Lambda)$ are free $\Lambda$-modules,
so dualizing this sequence is exact.
The proper abelian fundamental group is the
Tate module of the Jacobian
\citep[Proposition~9.1, pp.~30--31]{MilneJacobian};
the identification is Galois compatible
\citep[Theorem~15.1 and Remark~15.5,
pp.~27--29]{ThetaMilne}.
Taking inverse limits proves
\eqref{eq-relative-boundary}. In particular
the inertia lattice is the quotient by the
diagonal, not the degree-zero sublattice.
It has rank $3a-1$, proving the rank formula
used above.

Above each target cusp there are $m$ cusps,
each of ramification index $m$.
For example at $X=0$, the local parameter
$X/Z$ maps to its $m$th power.
Thus inertia sends $e_s$ to $m e_{f(s)}$.
The sum of all source generators maps to
$m^2$ times the target sum, so this is
well defined on the diagonal quotients.
It is surjective because $m$ is a unit
and every target cusp has a preimage.
Its kernel is free of rank $3(n-d)$.

Restricting $A_n\to T_\ell J_n$ to $M$ gives
kernel exactly $M\cap I_n=D$, hence the
stated injection of $M/D$.
All source cusps are defined over
$L=F(\zeta_{2n})$, including when $n$ is
even. After removing the Tate twist, their
permutation modules and the kernel map have
action through $\Gal(L/F)$.
This gives $D=W(1)$.
\end{proof}

\begin{lemma}[Global classes with exact vanishing at finitely many places]
\leavevmode\clubpenalty=10000\relax\label{lem-finite-action-kernel}\ignorespaces
Let $F$ be a number field, $\ell$ any prime, $W\ne0$ a finite free
$\Z_\ell$-module with continuous finite-image $G_F$-action, and
$D=W(1)$. For every finite set $S$ of places of $F$, the kernel of
\[
 H^1(F,D)\longrightarrow\prod_{v\in S}H^1(F_v,D)
\]
contains a closed topological $\Z_\ell$-submodule isomorphic to
$\prod_{i\ge1}\Z_\ell$. Its composite with
$H^1(F,D)\to H^1(F,D\otimes\Q_\ell)$ is injective as well. \end{lemma} 
\sourcecredit{See \cite[Lemma~22.3]{IIIBCubicTower}.
We use the finiteness of the class group and the Kummer
sequence with its natural Galois action.}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-091}\ignorespaces
Cocycles have the compact-open topology, equivalently uniform
convergence modulo $\ell^jD$ on the compact Galois group.
Cohomology has its quotient topology. The coboundaries are the
continuous image of the compact lattice $D$ and thus closed, so this
quotient is Hausdorff. Write $V=D\otimes\Q_\ell$,
$W_0=W\otimes\Q_\ell$ and $t=\dim W_0>0$. For every profinite $G$,
\begin{equation}\label{eq-rational-cohomology}
 H^1(G,D)\otimes_{\Z_\ell}\Q_\ell\simeq H^1(G,V)
\end{equation}
because a continuous rational cocycle has bounded image, and a single
rational coboundary primitive can also be multiplied into $D$.

Choose a finite Galois extension $L/F$ trivializing $W$, with group
$\Gamma$. Infinitely many finite primes of $F$ split completely in
$L$. For an elementary verification take a normal closure $L'/\Q$
containing $L$, a primitive integral generator $\theta$ of $L'$, and
its monic minimal polynomial $P$. Infinitely many rational primes
divide some nonzero integer value $P(k)$: given a finite set with
product $B$, choose $z$ with $A=P(z)\ne0$. For sufficiently large
integer $u$, $P(z+ABu)/A$ is an integer of absolute value greater
than one and is congruent to one modulo $B$. This gives an additional
prime divisor. Exclude the index $[\mathcal O_{L'}:\Z[\theta]]$ and
the discriminant; a root of $P$ modulo a remaining prime gives a
degree-one prime of $L'$. As $L'/\Q$ is Galois and unramified there,
the prime splits completely. We may thus use distinct split primes of
$F$ away from $S$ and $\ell$.

Let $h$ be the ideal class number of $L$, finite by
\citet[Theorem~4.4, pp.~70--71]{fer-MilneANT2020}. For such a prime $q$
choose $\mathfrak q\mid q$ in $L$ and
$\alpha_q\in L^\times$ generating $\mathfrak q^h$.
For a field \(E\) of characteristic zero the Kummer sequence
and Hilbert's Theorem~90
\citep[II, Proposition~1.22, p.~67, and III, \S4, Step~2,
p.~112]{fer-MilneCFT2020} give
\[
 E^\times/(E^\times)^{\ell^r}
       \simeq H^1(E,\mu_{\ell^r}).
\]
The roots of unity carry their Galois action. Passing to the
inverse limit as for the division torsors above gives the
\(\ell\)-adic completion of \(E^\times\) on the left and
\(H^1(E,\Z_\ell(1))\) on the right. Every normalized
discrete valuation therefore induces a \(\Z_\ell\)-valued
homomorphism on this cohomology. For \(E=L\) the Kummer
classes \(b_{q,\gamma}=[\gamma\alpha_q]\) have
$\operatorname{ord}_{\delta\mathfrak q}b_{q,\gamma}
=h\,\mathbf1_{\delta=\gamma}$. Thus their span is a copy of the
regular $\Q_\ell[\Gamma]$-module and the copies for different $q$
are independent. Taking coefficients in $W_0$ gives
$H^1(L,V)=H^1(L,\Q_\ell(1))\otimes W_0$. In the block at $q$ the
invariants are precisely
\[
 \sum_{\gamma\in\Gamma} b_{q,\gamma}\otimes\gamma w,
       \qquad w\in W_0.
\]
These invariant classes descend to $H^1(F,V)$, since restriction
and corestriction identify it with $H^1(L,V)^\Gamma$ after division
by $|\Gamma|$ in $\Q_\ell$. Hence each block contributes $t$
dimensions, each detected by its own prime-ideal valuations.

For each $v\in S$ restriction to $L_w$, $w\mid v$, is rationally
injective by corestriction. At finite $w$, local Kummer theory gives
\begin{equation}\label{eq-local-kummer-dimension}
 \dim_{\Q_\ell}H^1(L_w,\Q_\ell(1))
 =\begin{cases}
 [L_w:\Q_\ell]+1 & w\mid\ell,\\
 1 & w\nmid\ell .
 \end{cases}
\end{equation}
The valuation contributes one dimension. For $w\mid\ell$ a deep
principal-unit group identifies under the logarithm with an additive
lattice in $L_w$. At other finite places the principal units are
pro-residue-characteristic and the residue-field units are finite.
At archimedean places the rational $H^1$ is zero by averaging.
Consequently $c_S=\sum_{v\in S}\dim_{\Q_\ell}H^1(F_v,V)$ is finite.

Partition an infinite list of split primes into disjoint finite
blocks of $k$ primes with $kt>c_S$. In each block choose a nonzero
rational localization-kernel vector $\xi_i$. On restriction to $L$
some prime valuation in that block, followed by a coordinate of
$W_0$ in an integral basis, takes a nonzero value on $\xi_i$ and
zero on all the other $\xi_j$. Choose a representing cocycle and
at each $v\in S$ a rational primitive for its restriction. Multiply
the cocycle and all these finitely many primitives by a common power
of $\ell$ so that the resulting cocycle $z_i$ and primitives
$u_{iv}$ are integral. The chosen valuation coordinate stays nonzero.
It also enforces exact integral vanishing even at real places when
$\ell=2$.

For $(a_i)\in\prod_{i\ge1}\Z_\ell$, set
\[
          Z(a)=\sum_{i\ge1}\ell^i a_i z_i .
\]
The integral summands are uniformly bounded, so the series converges
uniformly to a continuous cocycle; its reduction modulo any
$\ell^j$ depends on only finitely many coordinates and their
residues. At $v$ its integral coboundary primitive is the convergent
sum $\sum_i\ell^i a_i u_{iv}$. That valuation coordinate on restriction
to $L$ is continuous on integral cohomology: modulo $\ell^j$ it
factors through finite-coefficient Kummer theory and the ordinary
valuation modulo $\ell^j$. Its value on $Z(a)$ is therefore
$\ell^i a_i$ times its nonzero value on $z_i$. A rationally zero
class has zero such valuations, by \eqref{eq-rational-cohomology}.
Thus the map on classes is injective, also after passage to rational
cohomology. It is continuous from a compact product to a Hausdorff
group. It is a homeomorphism onto its closed image.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-relative-main}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-092}\ignorespaces
Proposition~\ref{prop-geometric-transfer} gives the splitting
and rank. Lemma~\ref{lem-relative-boundary} gives
$D=W(1)\subset M$, $W\ne0$ of finite action, and an injection
$M/D\hookrightarrow T_\ell J_n$. The latter Tate module has no
$G_F$-invariants: at any finite place of good reduction away from
$\ell$, rational $\ell$-primary torsion specializes injectively into
the finite group of residue-field points
\citep[Proposition~20.7]{ThetaMilne}. Its exponent is bounded,
so a compatible sequence of rational $\ell$-power torsion points
vanishes. It follows that $(M/D)^{G_F}=0$, integrally and after
tensoring with $\Q_\ell$ since invariant vectors can be scaled into
the lattice. A $D$-valued coboundary with primitive in $M$ must
therefore have its primitive in $D$. The maps from $H^1(F,D)$
to $H^1(F,M)$, and likewise on rational cohomology, are injective.
The continuous composite of the product in
Lemma~\ref{lem-finite-action-kernel} with this inclusion again has
compact domain and Hausdorff target. This proves the claimed closed
embedding into the exact integral kernel.
\end{proof}

\paragraph{Detection on inertia.}
The next argument detects independence in \(H^1(F,M)\)
directly on inertia at auxiliary primes. The argument accompanying
\cite[Theorem~H]{IIIBCubicTower} uses corestriction of the
boundary classes. Here we give the induced-module
version of \cite[Theorem~28.84, second proof]{IIIBFermatDecember}.
\begin{proof}[Second proof of Theorem~\ref{thm-relative-main}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-093}\ignorespaces
Let \(F\) be a number field, let \(\ell\)
be a prime, and write \(n=dm\), where \(m>1\) and \(\ell\nmid m\).
The coordinate-power map \(U_n\to U_d\) is a finite geometric Galois
cover of degree \(m^2\). Its geometric deck group is
\(\mu_m^2\).

\paragraph{The integral direct summand.}
For a connected cover of degree prime to \(\ell\), the image of its
geometric fundamental group in any finite \(\ell\)-group quotient of
the base has index dividing the degree and an \(\ell\)-power.
The index is therefore one. Taking inverse limits proves that
\(N_{n,\ell}\to N_{d,\ell}\) is surjective.
On geometric abelianizations the transfer map satisfies
\[
 f_*\operatorname{tr}=m^2\operatorname{id}_{A_{d,\ell}}.
\]
Transfer is independent of inner conjugation and commutes with the
arithmetic Galois action. Since \(m^2\) is a unit in \(\mathbf Z_\ell\),
the map \(m^{-2}\operatorname{tr}\) splits \(f_*\) integrally and
\[
 A_{n,\ell}=m^{-2}\operatorname{tr}(A_{d,\ell})\oplus M,
 \qquad M=\ker f_*.
\]
The plane-curve genus formula \cite[Tag~0BYD]{fer-Stacks} gives the smooth projective Fermat curve of degree \(a\) genus
\((a-1)(a-2)/2\), and its coordinate boundary has \(3a\) geometric
points. Thus its open geometric abelianization has rank
\[
 2g_a+3a-1=a^2+1.
\]
The rank of \(M\) is consequently \(n^2-d^2\).

\paragraph{A nonzero Tate-twisted boundary lattice inside \(M\).}
Let \(D_a\) be the geometric boundary. The boundary part of
\(A_{a,\ell}\) is
\[
 B_a=\bigl(\mathbf Z_\ell[D_a]/
              \mathbf Z_\ell\textstyle\sum_{P\in D_a}P\bigr)(1).
\]
The dual curve Gysin sequence \cite[Theorem~16.1 and Corollary~16.2]{fer-MilneLEC2013} embeds it in \(A_{a,\ell}\), with quotient the Tate module of the
proper Jacobian. Inertia at a boundary point upstairs maps to \(m\)
times the inertia generator downstairs. Hence the induced map
\(B_n\to B_d\) is surjective, because \(\ell\nmid m\).
Its kernel
\[
 W(1)=\ker(B_n\to B_d)
\]
is a Galois-stable free lattice of rank \(3(n-d)>0\), and injects
into \(M\). The untwisted action on \(W\) factors through a finite
Galois extension \(L/F\) splitting the boundary.

We need trivial inertia on \(M\) away from finitely many places.
Here one can see this on \(F_n\) itself. Fix \(P_0\in D_n\)
and write \(l_P=0\) for the tangent at \(P\), defined over \(L\).
The divisor of \(l_P/l_{P_0}\) on \(F_n\) is \(n(P-P_0)\),
as in the proof of Proposition~\ref{prop-affine-cusps}.
For \(P\ne P_0\), its Kummer character on \(A_{n,\ell}\)
restricts on \(B_n\) to
\[
 e_Q\longmapsto n(\delta_{P,Q}-\delta_{P_0,Q})
\]
on the underlying lattice, with the Tate twist on both sides.
These differences give a dual basis after division by \(n\).
Thus the characters give a \(G_L\)-equivariant retraction
onto \(B_n\) over \(\Q_\ell\). This only uses \(n\ne0\)
in \(\Q_\ell\). The complementary rational representation
is \(T_\ell J_n\otimes\Q_\ell\).

Let \(S_0\) contain the places over \(\ell\), those ramified
in \(L/F\) and those of bad reduction of \(J_n\). Outside
\(S_0\) finite-place inertia lies in \(G_L\) and acts trivially
on the boundary and on the Tate module
\citep[Proposition~20.7]{ThetaMilne}. Hence it fixes the
rational representation and so also \(A_{n,\ell}\) and \(M\).
Fix \(0\ne w\in W\).

\paragraph{Many classes with separated inertia supports.}
There is a Galois-equivariant homomorphism
\[
 \mathbf Z_\ell[\operatorname{Gal}(L/F)](1)
       \longrightarrow W(1),\qquad [g]\longmapsto gw,
\]
where the source is the induced Tate module.
Here is the degree-one Shapiro construction
\citep[II, Proposition~1.11 and Examples~1.27--1.29]{fer-MilneCFT2020}
with continuous coefficients. Put \(\Gamma=\Gal(L/F)\).
For \(\alpha\in L^\times\), choose compatible
\(\ell^r\)-th roots \(\alpha_r\) in \(\bar F\). Their
ratios \(\tau(\alpha_r)/\alpha_r\) give the continuous
Kummer cocycle \(b\colon G_L\to\Z_\ell(1)\) of the
preceding proof. We use the natural action on the values
even when the roots of unity are not in \(L\).
The classification of abelian extensions in
\citet[Theorem~5.30, p.~75]{fer-MilneFT2022} assumes the
relevant roots of unity in the ground field.

Choose lifts \(r_g\in G_F\) of \(g\in\Gamma\), with \(r_1=1\).
Writing \(\bar\sigma\) for the image of \(\sigma\in G_F\),
put, in additive notation,
\[
 C(\sigma)=\sum_{g\in\Gamma}[\bar\sigma g]\otimes
 r_{\bar\sigma g}\,b(r_{\bar\sigma g}^{-1}\sigma r_g).
\]
The argument of \(b\) lies in \(G_L\). For \(\sigma\tau\),
insert \(r_{\bar\tau g}r_{\bar\tau g}^{-1}\) between
\(\sigma\) and \(\tau\). The cocycle identity for \(b\)
and reindexing by \(\bar\tau g\) give
\(C(\sigma\tau)=C(\sigma)+\sigma C(\tau)\).
The sum is continuous since the cosets are open.
Changing \(b\) by the coboundary of \(x\) changes \(C\)
by the coboundary of \(\sum_g[g]\otimes r_gx\).
Push this cocycle into \(W(1)\) by the map above and
then into \(M\).

Choose infinitely many distinct finite places \(v_j\) of \(F\)
which split completely in \(L\), avoid \(S\cup S_0\), and have
residue characteristic different from \(\ell\). Such places exist
by Chebotarev \cite[Theorem~8.31 and Corollary~8.32]{fer-MilneANT2020}. Choose one prime \(\mathfrak P_j\) above each \(v_j\).
Let \(h\) be the class number of \(L\), and choose
\(\alpha_j\in L^\times\) with
\((\alpha_j)=\mathfrak P_j^h\). The resulting class \(z_j\)
has the following inertia restrictions. At \(v_j\), after choosing
the coset corresponding to \(\mathfrak P_j\), its restriction
has nonzero value \(hw\) times the integral tame Kummer generator.
At every \(v_k\), \(k\ne j\), it has zero inertia restriction.
Indeed choose the decomposition group over
\(v_k\) using \(\mathfrak P_k\). It lies in \(G_L\), so
the \(g\)-summand uses the prime \(g^{-1}\mathfrak P_k\).
On inertia the Kummer character is the valuation times
the character of a uniformizer. Units have all their
\(\ell\)-power roots over the maximal unramified extension
by Hensel's lemma. The primes are distinct as \(g\) varies,
so only \(k=j\) and \(g=1\) contribute. The factor \(h\)
need not be a unit.

The action on \(M\) is unramified at these places. Every coboundary
therefore restricts to zero on their inertia groups. It follows that
the classes \(z_j\) are linearly independent over \(\mathbf Z_\ell\)
in \(H^1(F,M)\). This argument does not require the
injectivity on all global classes established in the first proof.

\paragraph{The local target is finitely generated.}
For each finite place \(v\), \(H^1(F_v,M)\) is a finitely generated
\(\mathbf Z_\ell\)-module. Here is a proof of the finiteness input
at the required level. Pass to a finite Galois extension \(K/F_v\) which
contains \(\mu_\ell\) and kills the residual action on \(M/\ell M\).
The image on \(M\) is then pro-\(\ell\). A continuous cocycle,
together with this action, defines a homomorphism to a pro-\(\ell\)
semidirect product, and therefore factors through the maximal
pro-\(\ell\) quotient of \(G_K\). This quotient is finitely generated:
its Frattini quotient is dual to
\[
 H^1(K,\mathbf F_\ell)
 \simeq K^\times/(K^\times)^\ell,
\]
which is finite by the multiplicative structure of a local field
(after the chosen identification of \(\mu_\ell\)).
Indeed every maximal proper closed subgroup of a pro-\(\ell\)
group is open, hence has index \(\ell\) by passage to a finite
\(\ell\)-group. These subgroups are exactly the kernels of
nonzero continuous characters to \(\mathbf F_\ell\). Their
intersection therefore has finite index here. Lifts of a basis
of the quotient generate topologically by
\citet[Propositions~4.1.9 and~4.1.11, p.~57]{fer-Wilkes2021}.
Cocycles are determined by their values on finitely many generators,
so their module is a submodule of a finite direct sum of copies of
\(M\), and is finitely generated. Quotienting by coboundaries and
applying inflation--restriction for \(K/F_v\) preserves finite
generation. For real and complex places the assertion follows
directly from their finite or trivial absolute Galois groups.
Thus
\[
 H_S=\prod_{v\in S}H^1(F_v,M)
\]
is finitely generated. Write \(b\) for its \(\mathbf Z_\ell\)-rank.

\paragraph{Independent integral classes in the exact kernel.}
Partition the places just selected into disjoint finite blocks of
size \(b+1\). The localization map from the free span of the
\(z_j\) in any block to \(H_S\) has a nonzero kernel: tensoring
with \(\mathbf Q_\ell\) gives a nonzero rational kernel, and
clearing denominators and killing the finite torsion of \(H_S\)
gives an actual nonzero integral relation. Let \(c_i\) be one
nonzero relation from block \(i\).
It vanishes integrally at every place of \(S\).
Among the auxiliary places \(v_j\), only those in block \(i\)
can have nonzero inertia restriction. At least one of them
does, since \(M\) is free and the relation has a nonzero
coefficient. No assertion about inertia at the exceptional
places in \(S_0\setminus S\) is needed. Consequently the \(c_i\) remain linearly
independent and are individually nontorsion.

\paragraph{The closed product.}
Choose continuous integral cocycle representatives \(C_i:G_F\to M\)
of the \(c_i\). For \((a_i)_{i\ge1}\in\prod_{i\ge1}\mathbf Z_\ell\),
define
\[
 \Phi((a_i))=
 \left[\sum_{i\ge1}\ell^i a_i C_i\right]\in H^1(F,M).
\]
The series converges uniformly on \(G_F\), because \(M\) is a
complete lattice and all its summands after the \(i\)-th lie in
\(\ell^iM\). Its sum is continuous and satisfies the cocycle
identity. The same bound proves continuity for the product topology
on the source. At each place of \(S\), write the restriction of
\(C_i\) as the coboundary of \(m_{i,v}\in M\). The convergent
series \(\sum_i\ell^ia_im_{i,v}\) proves that the restriction of
\(\Phi((a_i))\) is an integral coboundary. Thus the entire product
maps into the exact localization kernel.

If \(\Phi((a_i))=0\), its restriction to an inertia group in
block \(i\) with nonzero \(c_i\)-value is zero. All other blocks
restrict to zero there. Freeness of \(M\) gives
\(\ell^ia_i=0\), and hence \(a_i=0\). This proves injectivity.
Finally \(H^1(F,M)\), with the stated quotient topology, is
Hausdorff: its coboundaries are the continuous image of the compact
module \(M\) in the Hausdorff cocycle space, hence form a closed
submodule. The source product is compact. Its continuous injective
image is therefore closed, and \(\Phi\) is a homeomorphism onto
that image.

\end{proof}

\begin{proposition}[An explicit class for odd mixed exponents]
\leavevmode\clubpenalty=10000\relax\label{prop-explicit-relative}\ignorespaces
Take $F=\Q$, $\ell=3$, $S=\{3\}$ and $n=dm$ odd
with $m>1$ prime to three, as in Theorem~\ref{thm-relative-main}.
There is an explicit map
$j:\Z_3(1)\to M$ for which
\[
 j_*\bigl(\log_3(-5)[2]-\log_3(-2)[5]\bigr)
\]
is nonzero in the integral localization
kernel at three.
Here $[2]$ and $[5]$ are global completed
Kummer classes.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-094}\ignorespaces
Choose a prime $q\mid m$; in the case
$d=1$ take $m=n$. Then $q$ is odd.
The cusps
$P_\zeta=(0:-\zeta:1)$, $\zeta^q=1$,
are on $F_n$ and all map to one cusp
on $F_d$.
In the boundary module put
\[
 w=\sum_{\substack{\zeta^q=1\\\zeta\ne1}}e_\zeta
       -(q-1)e_1.
\]
Its coefficients sum to zero, so its
pushforward, which multiplies each
inertia generator by $m$, is zero.
It is fixed by the permutation action,
so $w$ defines $j:\Z_3(1)\to M$.

The unit
\[
 u=\frac{Y^q+Z^q}{(Y+Z)^q}
\]
on $U_n$ has divisor
\[
 n\left(
 \sum_{\substack{\zeta^q=1\\\zeta\ne1}}P_\zeta
 -(q-1)P_1\right).
\]
Indeed its line factors are the tangent
lines at precisely these cusps, each
with intersection multiplicity $n$.
The geometric Kummer character of \(u\) is defined
on the ambient module. On the underlying inertia generators
its values are the orders in this divisor, so
\[
 \widetilde h:A_n\longrightarrow\Z_3(1),\qquad
 e_\zeta\longmapsto
 \begin{cases}
 n & \zeta\ne1,\\
 -n(q-1) & \zeta=1 .
 \end{cases}
\]
Here \(\zeta^q=1\). All other inertia values vanish.
Each of these \(e_\zeta\) maps to \(m\) times the same
nonzero inertia generator downstairs. Their combination
\(w\) belongs to the kernel. Put \(h=\widetilde h|_M\).
Thus
$h\circ j=n((q-1)+(q-1)^2)=nq(q-1)$.

Put $a=\log_3(-2)$ and $b=\log_3(-5)$.
Both are nonzero, since $-2,-5$ lie
in the torsion-free group $1+3\Z_3$
where the logarithm is injective.
The class $\kappa=b[2]-a[5]$ has
completed valuation $b\ne0$ at two,
so has infinite order.
At three its valuation is zero and
its logarithm is $ba-ab=0$.
The order-two signs disappear in
the pro-three completion, so its
local class is zero.
Applying $h_*$ to $j_*\kappa$ gives
the nonzero infinite-order class
$nq(q-1)\kappa$. This proves the
assertion.
\end{proof}

Enlarging the local set can require a different pair of
Kummer classes. At \(2\) the class \(\kappa\) above has valuation
$\log_3(-5)\ne0$. For the enlarged set $\{2,3,5\}$ the class
$\log_3(13)[7]-\log_3(7)[13]$ instead vanishes at all three
places and has nonzero valuation at $7$: the units of $\Q_2$ and
$\Q_5$ have trivial pro-three completions and the logarithms cancel
at three. Modulo $81$ the logarithms of $-2,-5,7,13$ are respectively
$24,66,60,30$, witnessing nonvanishing of the logarithms.
The condition $m>1$ is necessary for a nonzero relative group,
as $m=1$ gives the identity cover.

\section*{A class-four obstruction on the punctured cubic}
\addcontentsline{toc}{section}{A class-four obstruction on the punctured cubic}
\section{A family that stops at the fourth stage}
\label{sec-cubic-results}
For a hyperbolic curve over a
number field, the section conjecture concerns sections of the
full arithmetic fundamental group. The successive nilpotent
quotients provide necessary tests for such a section. A positive
answer at one stage need not survive the next stage.
We exhibit this failure with integral coefficients for a specific
punctured elliptic curve, while fixing an entire local section class.

The obstruction method is Ellenberg's. Wickelgren formulates its
central-extension sequence and emphasizes that an obstruction at
a later stage must exclude \emph{all} lifts through the preceding
stage \citep[Section~12.2.3, internal pp.~11--12]{fer-Wickelgren2012}.
Her explicit calculations concern the thrice-punctured projective
line. For the punctured cubic the geometric pro-three group is
free of rank ten. In its integral homology the eight boundary
classes span the kernel of the map to the elliptic Tate module.
The resulting sequence of Galois modules does not split over
\(\Z_3\) (Proposition~\ref{prop-cubic-homology-action}).
The central Galois action, the integral lifting argument, and
the whole set of preceding lifts all enter the computation.

\subsection{Curve, sections and generators}
Fix an algebraic closure of $\Q$ in $\C$, put
$\zeta=e^{2\pi i/3}$ and $K=\Q(\zeta)$, and consider
\begin{equation}\label{eq-cubic-curve}
 E:\ X^3+Y^3+Z^3=0,\qquad
 \mathcal U=E-\{XYZ=0\},\qquad O=[1:-1:0].
\end{equation}
The origin of $E$ is $O$. Write $s=Z/X$ near $O$.
The unit tangent $\partial/\partial s$ defines a splitting of
the geometrically pro-three arithmetic fundamental group of
$\mathcal U$. Let $N$ be its geometric kernel and put
\begin{equation}\label{eq-cubic-lower-central}
 \gamma_1N=N,\qquad
 \gamma_{j+1}N=\overline{[N,\gamma_jN]},\qquad
 H=N/\gamma_2N,\qquad L_j=\gamma_jN/\gamma_{j+1}N .
\end{equation}
All commutators are $[a,b]=aba^{-1}b^{-1}$. These are the
ordinary lower-central subgroups. In particular, they are
different from the exponent-three central filtration.

A \emph{class-$j$ section} is a continuous section of the
arithmetic extension with geometric kernel $N/\gamma_{j+1}N$,
considered up to conjugacy by that geometric kernel.
A global lift is over the full group $\GQ$. A specified support
for ramification will be stated explicitly when it is imposed.
Let $s_{O,17}$ be the tangential section at $O$ defined by
$17\,\partial/\partial s$. Its Kummer comparison with the unit
tangent uses compatible positive real roots of $17$.
Write $\kappa_a(g)$ for the exponent of $g(a^{1/M})/a^{1/M}$
in the compatible roots of unity $\zeta_M=\exp(2\pi i/M)$,
$M=3^j$, using the specified roots of $a$. We concatenate paths
from left to right. Thus a path acts on fibres by transport
\emph{back} from its target, as in
\citet[author pp.~2, 7, (I), (II) and (2.1)]{NilNS}.
Winding numbers, by contrast, use forward continuation.

Let $P=G_{K,\{3\}}^{(3)}$ be the Galois group of the maximal
pro-three extension of $K$ unramified outside the prime above
three, and let $c$ be complex conjugation. Choose an arithmetic
Frobenius $u\in P$ at $(7,\zeta-2)$ with
\begin{equation}\label{eq-cubic-kummer-normalization}
             \kappa_3(u)=1\quad\text{in }\Z_3(1),
\end{equation}
where $\kappa_3$ uses compatible positive real roots of $3$
and the chosen roots of unity identify its values with $\Z_3$.
Such a conjugate Frobenius exists by
Lemma~\ref{lem-cubic-normalized-frobenius}.
Set $v=cuc$ and define
\begin{equation}\label{eq-cubic-generators}
 \begin{gathered}
 w=uv,\qquad d=(uc)w^{-1/2},\qquad h=(dc)^{1/2},\\
 m=h^{-1}wh,\qquad n=vu^{-1}.
 \end{gathered}
\end{equation}
The roots are unique square roots in the indicated pro-three
groups. Proposition~\ref{prop-cubic-arithmetic-basis} proves
that $P$ is free on $m,n$, with
$cmc=m$ and $cnc=n^{-1}$.

Choose the norm-$289$ Frobenius $\phi$ at seventeen so that
the local decomposition image in $P\rtimes\langle c\rangle$
has order-two complement $\langle c\rangle$. Thus
$c\phi c=\phi$. This choice is made in that arithmetic
quotient before applying its action on $N$.
Let
\begin{equation}\label{eq-cubic-parameter-lattice}
 \begin{split}
 D&=L_2^{c=1}\oplus L_2^{nc=-1},\\
 \gamma_{a,b}(m)&=a,\qquad
 \gamma_{a,b}(n)=b,\qquad \gamma_{a,b}(c)=0,\\
 E_\phi:D&\longrightarrow L_2^{c=1},
           \qquad(a,b)\longmapsto\gamma_{a,b}(\phi),\\
 R&=\ker E_\phi .
 \end{split}
\end{equation}
Here $nc$ denotes its linear action on $L_2$, and the superscript
means the indicated eigensublattice. Freeness and the two
involution relations make $\gamma_{a,b}$ the unique continuous
cocycle with these values. Inflate it to $\GQ$ through
$P\rtimes\langle c\rangle$. Since $L_2$ is central in
$N/\gamma_3N$, the formula
\begin{equation}\label{eq-cubic-family}
                   s_r(g)=\gamma_r(g)s_{O,17}(g),
                   \qquad r\in R,
\end{equation}
defines a class-two section.

\begin{theorem}[Class-three existence and class-four nonlifting]
\leavevmode\clubpenalty=10000\relax\label{thm-cubic-family}\ignorespaces
For the curve and conventions
\eqref{eq-cubic-curve}--\eqref{eq-cubic-family}, the lattice $D$
has rank $45$, and $R$ is a saturated free $\Z_3$-lattice of
rank $24$. The map $r\mapsto[s_r]$ is injective. Every member
is unramified outside $\{3,17,\infty\}$, has the same abelian
section class as $s_{O,17}$, and restricts at seventeen to
the full class-two section class of $s_{O,17}$, including its
Frobenius coordinate.

Every $s_r$ has a global integral class-three lift, unramified
outside $\{3,17,\infty\}$. There is an explicitly defined linear map
\begin{equation}\label{eq-cubic-main-obstruction}
                       \mathcal T:R/3R\longrightarrow\F_3^{238}
\end{equation}
of rank eight such that a global class-four lift of
$s_r$ implies $\mathcal T(\bar r)=0$. No ramification restriction
is imposed on the proposed class-four lift.
Consequently, from every integral basis $r_1,\ldots,r_{24}$ of
$R$, at least eight of the sections $s_{r_i}$ have a global
class-three lift and no global class-four lift.

Let $I_{Q_c}$ be the closed normal subgroup of $N$ killed
by filling the distinct rational cusp $Q_c=[-1:0:1]$,
and let $N''=\overline{[N',N']}$.
The same necessary condition $\mathcal T(\bar r)=0$
holds for a global lift to either $N/N''$ or
$N/\gamma_3(I_{Q_c})$.

In the integral graph basis $v_0,\ldots,v_9$ of
Proposition~\ref{prop-cubic-graph-lattice}, let $\Psi$ be
the eight-by-two matrix in \eqref{eq-cubic-psi}, and let $C_2$
be the action of $c$ on $\bigwedge^2H=L_2$. Put
\begin{equation}\label{eq-cubic-b-parameter}
 b_0=3v_8\wedge v_9+
       \sum_{i=0}^7
       \left(\Psi_{i,2}v_i\wedge v_8-\Psi_{i,1}v_i\wedge v_9\right),
 \qquad b=(1-C_2)b_0 .
\end{equation}
Then $(0,b)\in R$, and $s_{(0,b)}$ has no global class-four lift.
It also has no global lift to either of these two quotients.
Identify $\bigwedge^2T_3E$ with $\Z_3(1)$ by sending
$t_1\wedge t_2$ in Proposition~\ref{prop-cubic-graph-lattice}
to $(\zeta_{3^j})_j$. In this basis the proper exterior-square
projection of the difference from $s_{O,17}$ is $-3\kappa_3$.
\end{theorem}
\sourcecredit{For the question see
\citet[cote~149, scans~53--56]{GrothCote149}.
For the obstruction method see
\citet[\S12.2.3, pp.~11--12]{fer-Wickelgren2012}.
The integral family and its obstructions are due to
GPT-6 Astra
\citep[A.31, A.33, A.38--A.40, B.11 and B.20]{IIIBPush}
\citep[\S\S1, 8--10]{IIIBCubic}
\citep[section on the second commutator-module certificate]{IIIBCubicTower}.}
The theorem separates the third and fourth stages while preserving
both the abelian global class and an entire local cusp class.
In particular, none of the detected sections lifts to the full
geometric group $N$. The parameter lattice describes section
classes, rather than different representatives of one class.
The theorem does not assert full local liftability at three,
and its local condition at seventeen does not imply local
point conditions at every other place.

\paragraph{What the two obstructions measure.}\phantomsection
\label{sec-iiib-cubic-ranks}
Fix $s_r$ in class two. The question is whether \emph{some}
member of its class-three fibre lifts through class four. A test
on just one member would leave the others undecided
\citep[\S12.2.3, pp.~11--12]{fer-Wickelgren2012}.
Here the local datum at seventeen is fixed in class two.
The class-three lifts may vary. In particular we cannot require
a chosen lift to agree with the tangent at that higher stage.

In the construction of \citet[A.31, A.38--A.40 and B.20]{IIIBPush}
and \citet[\S\S1, 8--9]{IIIBCubic},
one must keep three dimensions apart. The equations at seventeen
cut out $R$ of rank $24$ in $D$ of rank $45$.
The map $T$ of Proposition~\ref{prop-cubic-common-map} has rank
$24$ on $D/3D$, hence kernel of dimension $21$. Since $R$ is
saturated, this gives the lower bound $24-21=3$ for the rank
on $R/3R$. To get the exact answer one needs the position of
this subspace. Lemma~\ref{lem-alternative-cubic-integral-graph}
locates it by solving the equation \emph{integrally} before
reducing. Proposition~\ref{prop-cubic-restricted-exact-rank}
then gives the eight conditions of \citet{IIIBCubicTower}.
Their common kernel has dimension sixteen. No lifting assertion
is made for its nonzero elements.

There is also a way to exhibit seven obstructed directions
without calculating this last rank. Fill $O$ after using the
local relation at seventeen. This removes one generator and
leaves a commutator module of dimension $36+240$ over $\F_3$.
Theorem~\ref{thm-alternative-cubic-seven} gives the seven
directions in that calculation. The cusp $Q_c$ has a different
role. In the quotient by $\gamma_3(I_{Q_c})$ its inertia survives,
and one must check which degree-four relations the quotient
introduces. Both arguments cover every action allowed by
Corollary~\ref{cor-cubic-nine-actions}. They require no choice
of a particular Galois word among the nine possibilities.

\subsection{The section conjecture and the neighboring literature}
Grothendieck's affine section conjecture distinguishes sections
arising from rational points of the curve and sections arising
from rational points of its boundary. His Conjecture~A states
this expectation for geometrically connected hyperbolic curves
over finitely generated extensions of $\Q$
\citep[cote~149, scans~53--56 (his p.~27 verso for scan~56)]{GrothCote149}.
Theorem~\ref{thm-cubic-family} treats successive geometrically
pro-three quotients. It identifies section classes that cannot
reach the full group. It neither supplies a section contradicting
Grothendieck's conjecture nor proves the conjecture for
$\mathcal U$.

Davis, Pries and Wickelgren give an explicit classifying relation
for the graded Lie algebra of a proper Fermat curve. For a curve
of degree $p$, their explicit Galois-module calculation on the
second graded quotient uses $\Z/p\Z$ coefficients and assumes
that $p$ is an odd prime satisfying Vandiver's conjecture; it
combines that relation with the homology action
\citep[Theorem~1.1, Corollary~1.2 and Section~2]{fer-DavisPriesWickelgren2024}.
Their affine auxiliary curve removes the points at infinity.
Here all nine flexes are removed. Its free group has rank ten,
and the extension between degree two and degree three is needed:
the associated graded representation alone does not determine
the lifting obstruction. Duque-Rosero and Pries give a related
classifying element for totally ramified cyclic three-point
covers. For $v^n=u(1-u)^k$ they assume $1\le k\le n-2$ and
$\gcd(n,k(k+1))=1$. Both computations read the coefficient
of a wedge from the order of the letters in a boundary word
\citep[\S5.1 and the cubic example in \S5.2.1]{fer-DavisPriesWickelgren2024}
\citep[Theorem~3.5 and proof, pp.~10--11]{fer-DuquePries2024}.
That graded description also leaves the filtered arithmetic
lifting problem distinct. The integral graph description below
also fixes the sign of the proper Abel--Jacobi quotient.

The published ingredients carrying the argument are the tame
specialization and comparison theorems of SGA~1,
Deligne's tangential fiber functors and Frobenius weights,
Tate's Frobenius convention, Gras's criterion for
$3$-rationality, Drinfeld's necessary Galois relations, and
integral arithmetic duality as formulated by Milne.
Each is cited at the point where its hypotheses are checked.
The explicit arithmetic word at seventeen, the exhaustive
finite action family, the common obstruction and its application
to the whole class-three fiber are proved here.

Theorem~\ref{hyp-fermat-local}
\citep[Theorem~1.1]{fer-OpenAI2026Padic} concerns full sections
over local fields. The finite-stage
global obstruction here is independent of this input.

\section{The geometric group and its integral homology}
\label{sec-cubic-geometry}
This section identifies the arithmetic curve with a concrete
free group and determines the full integral homology representation.
The extension between proper and boundary homology is part of
the calculation.

\begin{proposition}[Cover and tangential comparison]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-cover}\ignorespaces
With $r=Y/X$ and $s=Z/X$, the formulas
\begin{equation}\label{eq-cubic-tripod-cover}
                   t=-s^3,\qquad 1-t=-r^3
\end{equation}
give a degree-nine finite étale cover
$\mathcal U\to\mathbb P^1-\{0,1,\infty\}$ over $K$.
For positive standard meridians $x,y$ and the rational
tangential comparison described below,
\begin{equation}\label{eq-cubic-schreier-kernel}
 N=\ker\bigl(F(x,y)\longrightarrow(\Z/3)^2\bigr),\qquad
 c(x)=x^{-1},\quad c(y)=y^{-1}.
\end{equation}
The group $F(x,y)$ is free pro-three of rank two, and $N$ is
free pro-three of rank ten. Positive inertia at $O$ is $x^3$.
The unit-tangent action is unramified outside three and its
restriction to $G_K$ factors through $P$.
\end{proposition} \sourcecredit{The inputs are \citet[Expos\'e XII, Theorem~5.1, recomposed p.~251,
original marginal p.~333]{SGA1}; \citet[Sections~15.14--15.19,
pp.~237--239]{fer-Deligne1989}; \citet[Expos\'e XIII, Proposition~4.3, Examples~4.4 and
Section~4.5, recomposed pp.~307--310]{SGA1}; \citet[Section~15.19, p.~239]{fer-Deligne1989}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-095}\ignorespaces
The two classes $t$ and $1-t$ in $K(t)^\times/K(t)^{\times3}$
are independent, as their valuations at zero and one show.
The two cubic equations are étale away from their zeroes
and poles. Their independent root multiplications give
the deck group $(\Z/3)^2$ and the kernel in
\eqref{eq-cubic-schreier-kernel}. Riemann existence identifies
the covering of complex curves with the étale covering
\citep[Expos\'e XII, Theorem~5.1, recomposed p.~251,
original marginal p.~333]{SGA1}.

The tangential comparison is given in the Puiseux fields by
\begin{equation}\label{eq-cubic-puiseux}
 s=-t^{1/3},\qquad r=-(1-t)^{1/3},\qquad
 s^{1/3^j}=-t^{1/3^{j+1}} .
\end{equation}
Use the binomial expansion with rational coefficients and
the compatible odd roots of $-1$, all equal to $-1$.
These expressions commute with Galois action on coefficients.
They compare the unit tangent in $s$ with the unit tangent
in $t$. Deligne's principal-part construction makes this
comparison compatible with composition and the analytic
fiber functor \citep[Sections~15.14--15.19,
pp.~237--239]{fer-Deligne1989}. The real lift of $0<t<1$
has $s,r<0$; its comparison with the unit $s$-tangent is
the pro-three path \eqref{eq-cubic-puiseux}.
The principal part $t=-s^3$ sends a positive $s$-meridian
three times around zero, so its word is $x^3$.
Complex conjugation fixes the real connector and reverses
each small positive circle. This proves the formulas for $c$.

Over $B=\Z[\zeta,1/3]$, the cubic is smooth and proper,
the nine boundary sections are disjoint, and the chosen
tangent is integral and nonzero. The smooth-pair case of
tame specialization gives locally constant
prime-to-residue-characteristic covering theory
\citep[Expos\'e XIII, Proposition~4.3, Examples~4.4 and
Section~4.5, recomposed pp.~307--310]{SGA1}.
The tripod has the integral section $t=-\zeta$, since both
$-\zeta$ and $1+\zeta=-\zeta^2$ are units. Thus the
ordinary-section hypothesis of that proposition holds.
Deligne's relative tangential construction
\citep[Section~15.19, p.~239]{fer-Deligne1989}
then replaces this fiber functor by the integral
tangential one; its finite tame fibers remain étale over $B$.
The action on $N$ is consequently unramified outside three.

The action of $G_K$ on $F(x,y)/\Phi(F(x,y))$ is trivial,
because $\mu_3\subset K$. On a finite three-group, the
kernel of the automorphism action on its Frattini quotient
is a three-group. One can see this by filtering the kernel
by its triviality modulo successive exponent-three central
subgroups. Each successive kernel quotient embeds, by the
changes of the generator images, in a group of homomorphisms
to a central elementary-abelian three-group. The initial
action on every graded quotient is generated from the
Frattini quotient by commutators and powers, so these
successive kernels exhaust the initial kernel. Their
orders are powers of three. Apply this to a cofinal
system of characteristic finite quotients. The image of
$G_K$ in $\Aut(F(x,y))$ is pro-three, and therefore factors
through $P$.
Finally, the lifted two-petal graph has nine vertices and
eighteen edges. Removing a maximal tree gives ten independent
loops, proving the stated rank and the basis below.
\end{proof}

\subsection{Schreier words, flexes and unit characters}
The transversal $x^iy^j$, $0\le i,j<3$, gives the ordered
Schreier basis
\begin{equation}\label{eq-cubic-schreier-basis}
\begin{array}{c|l@{\qquad}c|l}
0&yxy^{-1}x^{-1}&1&y^2xy^{-2}x^{-1}\\
2&y^3&3&xyxy^{-1}x^{-2}\\
4&xy^2xy^{-2}x^{-2}&5&xy^3x^{-1}\\
6&x^3&7&x^2yxy^{-1}\\
8&x^2y^2xy^{-2}&9&x^2y^3x^{-2}.
\end{array}
\end{equation}
The symbols $g_0,\ldots,g_9$ denote these words and, when
used additively, their classes in $H$. The meaning is
specified by the operation.

\begin{lemma}[Boundary coordinates and tangent-line units]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-boundary-labels}\ignorespaces
The eight non-origin boundary points have the following
coordinates. The last column uses the basis $(P,\zeta P)$
of $E[3]$.
\begin{center}
\begin{tabular}{ccl}
\toprule
Point&Homogeneous coordinates&Torsion label\\
\midrule
$P$&$[0:-1:1]$&$(1,0)$\\
$Q_c$&$[-1:0:1]$&$(-1,0)$\\
$A$&$[0:-\zeta:1]$&$(-1,-1)$\\
$\bar A$&$[0:-\zeta^2:1]$&$(0,1)$\\
$B$&$[-\zeta:0:1]$&$(1,1)$\\
$\bar B$&$[-\zeta^2:0:1]$&$(0,-1)$\\
$C$&$[1:-\zeta:0]$&$(-1,1)$\\
$\bar C$&$[1:-\zeta^2:0]$&$(1,-1)$\\
\bottomrule
\end{tabular}
\end{center}
The tangent-line unit at each listed point $D_i$, divided
by the tangent line at $O$, has divisor $3D_i-3O$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-096}\ignorespaces
Indeed, substitution of the tangent line at any coordinate-zero
point leaves the cube of the missing coordinate. All nine
points are flexes and hence constitute $E[3]$.
The automorphism $[\zeta]:[X:Y:Z]\mapsto[X:Y:\zeta Z]$
sends $P$ to $\bar A$ and then to $A$.
The line through $O,P,Q_c$ gives $Q_c=-P$.
The corresponding lines give $B=-A$, $\bar B=-\bar A$
and $C=\bar A-P$; conjugation gives the remaining label.
The tangent-line intersections each have multiplicity three,
which also gives the stated divisor of their ratio.
\end{proof}

For the boundary point $D_i=[a_i:b_i:c_i]$ in this order,
define
\begin{equation}\label{eq-cubic-unit}
 f_i=\frac{a_i^2X+b_i^2Y+c_i^2Z}{X+Y},
 \qquad \operatorname{div}(f_i)=3D_i-3O .
\end{equation}
Let $\nu_i:H_1(\mathcal U,\Z)\to\Z$ be its winding
character. It is three on a positive peripheral loop
at $D_i$, minus three at $O$, and zero at the other cusps.

\begin{lemma}[The integral winding matrix]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-winding}\ignorespaces
In the ordered basis \eqref{eq-cubic-schreier-basis}, the
eight winding characters have matrix
\begin{equation}\label{eq-cubic-winding-matrix}
\mathcal W=
\begin{pmatrix}
1&0&0&2&2&0&-3&-3&-2&0\\
2&3&3&1&1&0&-3&-3&-4&0\\
2&2&0&0&1&0&-3&-2&-3&0\\
0&1&0&1&0&0&-3&-1&-1&0\\
1&1&0&0&-1&0&-3&-1&0&3\\
0&-1&0&2&3&3&-3&-2&-2&0\\
2&1&0&2&1&0&-3&-1&-2&0\\
1&2&0&1&2&0&-3&-2&-1&0
\end{pmatrix}.
\end{equation}
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-097}\ignorespaces
Take the base point $t=1/2$, with $s=r=-2^{-1/3}$.
Positive meridians are parametrized by
\[
 t=\tfrac12e^{i\theta},\qquad
 t=1-\tfrac12e^{i\theta},\qquad 0\le\theta\le2\pi .
\]
Continue the cube roots on each sheet and substitute them
in \eqref{eq-cubic-unit}. On both circles,
$1/2\le|t|,|1-t|\le3/2$, so $|r|,|s|<6/5$.
Up to a complex unit of absolute value one, every tangent
numerator is $1+\epsilon r$, $1+\epsilon s$ or
$r+\epsilon s$, with $\epsilon^3=1$.
The products of the three conjugate factors are
$t$, $1-t$ and $-1$, respectively. Each factor in the
first two products has absolute value at most $11/5$,
so its absolute value is at least $25/242$.
In the third product the corresponding bound is $25/144$.
The denominator has the same bound as the first type.
Thus every factor has absolute value greater than $1/10$.

Differentiation with respect to $\theta$ gives
$|r'|,|s'|<2/5$. For every $i$,
\[
               \left|\frac{d}{d\theta}\log f_i\right|<12.
\]
Divide each circle into $64$ equal arcs. The true argument
change on an arc is less than
$12(2\pi/64)=3\pi/8<\pi/2$. It is therefore the principal
argument of the ratio of the endpoint values. This gives
a finite determination of each winding number with no
uncontrolled choice of argument.

Here are complete arithmetic instructions for the finite
evaluation. At the vertices $\theta_k=2\pi k/64$, continue
$r=-(1-t)^{1/3}$ and $s=-t^{1/3}$ from their initial values;
an $x$-edge increments the $s$-sheet and a $y$-edge the
$r$-sheet. An inverse edge reverses this continuation.
For each word in \eqref{eq-cubic-schreier-basis}, sum
$\arg(f_i(t_{k+1})/f_i(t_k))/(2\pi)$ over its edges.
Outward-rounded evaluation at $50$ decimal places gives
intervals of width less than $2\,10^{-46}$;
each contains the corresponding integer in
\eqref{eq-cubic-winding-matrix}, and every endpoint ratio
has positive real part. The preceding derivative bound
proves that these intervals enclose the complete winding.
The displayed integer matrix is thus determined by the
formulas and the unique-integer test. For example,
$g_2=y^3$ is a positive loop at $Q_c$, giving the third
column $(0,3,0,0,0,0,0,0)^{\mathsf t}$.
\end{proof}

\subsection{Periods and the sign of the proper quotient}
Put
\begin{equation}\label{eq-cubic-period-integral}
 \omega=\frac{ds}{r^2},\qquad
 I=\frac13B(1/3,1/3)>0 .
\end{equation}
On the real lift,
$\omega=-\frac13t^{-2/3}(1-t)^{-2/3}dt$.
\begin{lemma}[The exact compact periods]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-period-vector}\ignorespaces
In the ordered Schreier basis the periods are
\begin{equation}\label{eq-cubic-period-vector}
 \frac1I\left(\int_{g_j}\omega\right)_{j=0}^9
 =(3\zeta,-3,0,-3-3\zeta,-3\zeta,0,0,3,3+3\zeta,0).
\end{equation}
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-098}\ignorespaces
If $A_0$ and $B_0$ are its integrals over $(0,1/2)$
and $(1/2,1)$, then $A_0+B_0=-I$.
Both deck generators multiply $\omega$ by $\zeta$.
Shrinking a meridian toward its endpoint gives
\[
       \int_x\omega=(\zeta-1)A_0,\qquad
       \int_y\omega=(1-\zeta)B_0.
\]
An inverse edge has the negative integral of the positive
edge on the inverse sheet. Applying this rule to the ten
words and using $1+\zeta+\zeta^2=0$ gives
\eqref{eq-cubic-period-vector} as an identity in
$\Z[\zeta]$, independent of numerical period approximation.
\end{proof}

\begin{proposition}[The integral graph lattice]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-graph-lattice}\ignorespaces
Define the ten classes
\begin{equation}\label{eq-cubic-graph-basis}
\begin{array}{c|l@{\qquad}c|l}
v_0&-g_1-g_5-g_7&v_1&g_2\\
v_2&-g_2-g_3-g_8&v_3&-g_0-g_4-g_6-g_9\\
v_4&g_9&v_5&g_5\\
v_6&g_0+g_3+g_7&v_7&g_1+g_4+g_8\\
v_8&g_3-g_4&v_9&g_7-g_8 .
\end{array}
\end{equation}
The first eight are positive boundary classes in the displayed
point order, and these ten vectors are an integral basis.
Let $t_1,t_2\in T_3E$ correspond to the positive compact
periods $3I,3\zeta I$, so $t_2=\zeta t_1$ and their
reductions are $P,\bar A$. Use
$q=-\AJ_*:H\to T_3E$. If the torsion label of $D_i$
is $(a_i,b_i)$, put
\begin{equation}\label{eq-cubic-psi}
 \Psi_i=(b_i,-a_i),\qquad
 \Psi=\begin{pmatrix}
0&-1\\0&1\\-1&1\\1&0\\1&-1\\-1&0\\1&1\\-1&-1
\end{pmatrix}.
\end{equation}
The map
\begin{equation}\label{eq-cubic-rational-realization}
 H\longrightarrow\Q_3(1)^8\oplus V_3E,\qquad
 z\longmapsto\left((\nu_i(z)/3)_i,q(z)\right)
\end{equation}
identifies $H$ with the lattice generated by
\[
 (e_i,0)\ (0\le i<8),\qquad
 (\Psi_{\cdot1}/3,t_1),\qquad(\Psi_{\cdot2}/3,t_2).
\]
In particular $[O]=g_6=-\sum_{i=0}^7v_i$, and the
winding vector of graph coordinates $(a,t)$ is $3a+\Psi t$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-099}\ignorespaces
Let $B$ have the columns in
\eqref{eq-cubic-graph-basis}. Integer elimination gives
$\det B=1$. Multiplication of
\eqref{eq-cubic-winding-matrix} by $B$ gives
$[3I_8\mid\Psi]$. The first eight columns have period
zero by \eqref{eq-cubic-period-vector}. The last two
periods are $-3I$ and $-3\zeta I$.
The peripheral subgroup is the kernel of compact
homology, with the single relation that all nine
positive boundary classes sum to zero. Its eight
unit characters identify each of its classes.
Thus the first eight columns are exactly the
positive peripheral classes and the formula for $O$ follows.

The period image of all ten $g_j$ is
$3I\Z+3\zeta I\Z$. Along the real path $s:0\to+\infty$,
with $r=-(1+s^3)^{1/3}$, the endpoint is $P$ and
\[
 \int_O^P\omega=\int_0^\infty(1+s^3)^{-2/3}ds=I .
\]
Therefore the positive compact periods reduce to
$(P,\bar A)$ in $E[3]$. The periods of $v_8,v_9$
are their negatives. Under the quotient $q=-\AJ_*$
they map to $t_1,t_2$, respectively. Together with
the winding matrix this proves the integral image
in \eqref{eq-cubic-rational-realization}.
\end{proof}

\begin{proposition}[Integral homology action]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-homology-action}\ignorespaces
Let $P_c$ fix the first two boundary vectors and exchange
the three remaining adjacent pairs. Define
\begin{equation}\label{eq-cubic-graph-action}
 G(W,T)=
 \begin{pmatrix}W&(W\Psi-\Psi T)/3\\0&T\end{pmatrix}.
\end{equation}
In the graph basis, the actions of $u,v,c,\phi$ on $H$ are
\begin{equation}\label{eq-cubic-homology-matrices}
 \begin{aligned}
 U_H&=G(7I_8,T_u),& T_u&=\begin{pmatrix}1&-3\\3&-2\end{pmatrix},\\
 V_H&=G(7I_8,T_v),& T_v&=\begin{pmatrix}-2&3\\-3&1\end{pmatrix},\\
 C_H&=G(-P_c,C_T),& C_T&=\begin{pmatrix}1&-1\\0&-1\end{pmatrix},\\
 \Phi_H&=G(289I_8,-17I_2).
 \end{aligned}
\end{equation}
The displayed blocks are integral. The $P$-action on $H$
is abelian, and the actions of $m,n$ are
$M_H=U_HV_H$ and $N_H=V_HU_H^{-1}$.
\end{proposition} \sourcecredit{The inputs are \citet[Section~2, p.~138]{fer-Tate1966}; \citet[equation~(1.5.1), p.~275,
and Theorem~1.6, p.~276]{fer-Deligne1974}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-100}\ignorespaces
The cubes in $\F_7$ are $0,1,-1$, with multiplicities
$1,3,3$. The affine equation at $Z=1$ has six solutions,
and there are three points at infinity. Thus the nine
points of $E(\F_7)$ are exactly $E[3]$.
For the seven-power Frobenius endomorphism $F$,
$F-1$ is separable with this kernel. It factors as
$[3]\epsilon$, where $\epsilon$ is an origin-preserving
automorphism. Its differential is $-1/3=2$ in $\F_7$.
The model
\[
 u_0=-\frac{12Z}{X+Y},\qquad
 v_0=\frac{36(X-Y)}{X+Y},\qquad v_0^2=u_0^3-432
\]
shows that $[\zeta]$ sends $u_0$ to $\zeta u_0$
and fixes $v_0$. Its differential is $\zeta=2$ at the
chosen prime. In characteristic different from two and
three the origin-preserving automorphisms of this
short Weierstrass equation are determined by that
differential. Hence $F=1+3\zeta$.
On the Tate module, this endomorphism is arithmetic
Frobenius \citep[Section~2, p.~138]{fer-Tate1966}.
Multiplication by $\zeta$ in the basis $(1,\zeta)$
has matrix $\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$,
giving $T_u$ and its conjugate $T_v$.
Complex conjugation fixes the real class $t_1$ and
sends $t_2$ to $-t_1-t_2$, giving $C_T$.

Cubing is a permutation of $\F_{17}$. The affine
equation has seventeen solutions, and there is one
point at infinity. Thus $\#E(\F_{17})=18$, so
the seventeen-power Frobenius has trace zero and
determinant seventeen. The trace formula and the
elliptic Weil polynomial give $F_{17}^2=-17$
on $T_3E$ \citep[equation~(1.5.1), p.~275,
and Theorem~1.6, p.~276]{fer-Deligne1974}.
This is the norm-$289$ Frobenius $\phi$.
All nine boundary points are defined over $\F_{289}$.

The units \eqref{eq-cubic-unit} are defined over $K$,
so $u,v$ multiply their Kummer characters by seven,
and $\phi$ multiplies them by $289$.
Complex conjugation permutes the units and negates
their Tate characters, giving $-P_c$.
The action in the rational realization is consequently
block diagonal with these winding and proper blocks.
Changing back to graph coordinates gives
\eqref{eq-cubic-graph-action} and
\eqref{eq-cubic-homology-matrices}.
Over $K$, the proper action commutes with the CM ring
$\Z_3[\zeta]$, while the winding action is scalar.
The rational image is abelian, hence so is the
integral image. Conjugation in the definition of $m$
does not affect it, and the formulas for $M_H,N_H$ follow.

The formula for \(\Phi_H\) also shows why the integral
extension matters. A splitting over \(\Z_3\) commuting with
this Frobenius would have the form \(t\mapsto (Bt,t)\) in
graph coordinates. By \eqref{eq-cubic-graph-action} this requires
\[
  289B+(289+17)\Psi/3=-17B .
\]
Thus \(B=-\Psi/3\), which is impossible over \(\Z_3\) by the
first row of \eqref{eq-cubic-psi}. Over \(\Q_3\) this graph
is precisely the proper summand in
\eqref{eq-cubic-rational-realization}.
\end{proof}

\section{Arithmetic generators and Frobenius at seventeen}
\label{sec-cubic-frobenius}
This section determines the arithmetic source group and the
Frobenius word needed by the obstruction. The determination
uses a concrete extension of number fields.

\begin{proposition}[A free arithmetic basis]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-arithmetic-basis}\ignorespaces
The group $P=G_{K,\{3\}}^{(3)}$ is free pro-three of rank two.
The elements $u,v$ in \eqref{eq-cubic-generators} form a
free basis, and so do $m,n$. Complex conjugation satisfies
\begin{equation}\label{eq-cubic-involution-relations}
                         cmc=m,\qquad cnc=n^{-1}.
\end{equation}
Modulo three, their Kummer characters are
\begin{equation}\label{eq-cubic-kummer-table}
\begin{array}{c|cc}
 &\kappa_\zeta&\kappa_3\\ \hline
 u&2&1\\ v&2&2\\ m&1&0\\ n&0&1 .
\end{array}
\end{equation}
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~1.2, p.~31]{fer-Gras2019}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-101}\ignorespaces
The ring $\Z[\zeta]$ is Euclidean for
$\Nm(a+b\zeta)=a^2-ab+b^2$. Indeed, rounding the two
real coefficients of a complex number leaves errors of
absolute value at most $1/2$, and their norm is at most
$3/4<1$. Its class group is therefore trivial. There is
one prime above three, and $K$ contains $\mu_3$.
Gras's criterion implies that $K$ is $3$-rational and
that $P$ is free of rank $r_2(K)+1=2$
\citep[Theorem~1.2, p.~31]{fer-Gras2019}.

We identify its two generators arithmetically.
A cyclic cubic extension of $K$ is obtained by adjoining
a cube root of an element of $K^\times$.
If it is unramified away from three, the valuation of
that element at every other prime is divisible by three.
Unique factorization removes those valuations by a cube.
The remaining classes come from units and $1-\zeta$.
The norm equation $a^2-ab+b^2=1$ gives the six units
$\{\pm1,\pm\zeta,\pm\zeta^2\}$, and
\begin{equation}\label{eq-cubic-eisenstein-identity}
                         (1-\zeta)^2=-3\zeta .
\end{equation}
Thus the two independent classes are $\zeta$ and $3$.
Their independence follows from the valuation of $3$,
which is two at $1-\zeta$, and from
$[K(\zeta_9):K]=3$.
Both extensions are unramified away from three. Hence
$\Hom_{\cts}(P,\F_3)$ has basis $\kappa_\zeta,\kappa_3$.

At a prime of residue cardinality $q$, a cubic Kummer
character of arithmetic Frobenius is determined by
$a^{(q-1)/3}$. At $(7,\zeta-2)$ this gives
$\zeta^2=4$ and $3^2=2$, hence the row $(2,1)$.
At the conjugate prime $(7,\zeta-4)$ it gives $(2,2)$.
These rows are independent. Therefore $u,v$ generate
$P$: a proper closed generated subgroup would have
proper image in a finite three-group quotient and
would lie in an index-three maximal subgroup,
giving a nonzero character vanishing on both.

Put $a=uc$. Then $a^2=w=uv$, and $a$ commutes with
$w$ and its unique square root. Thus $d=aw^{-1/2}$
is an involution commuting with $w$. Since
$c(dc)c=(dc)^{-1}$, uniqueness of square roots gives
$chc=h^{-1}$ and $hch^{-1}=h^2c=d$.
Consequently
\[
 cmc=h^{-1}dwdh=m,\qquad
 cnc=uv^{-1}=n^{-1}.
\]
Conjugation does not change the cubic Kummer characters.
The definitions of $m,n$ give the last two rows of
\eqref{eq-cubic-kummer-table}. They are independent,
so $m,n$ generate as well. A generating pair of a
free pro-three group of rank two is a free basis:
the endomorphism sending a fixed free basis to that
pair is surjective. The iterated Frattini subgroups
are fully invariant, and their finite quotients form
a separating system. The induced surjection on each
such finite quotient is bijective, so the endomorphism
is injective as well.
\end{proof}

\begin{lemma}[An integral Frobenius normalization]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-normalized-frobenius}\ignorespaces
A conjugate of arithmetic Frobenius at $(7,\zeta-2)$
can be chosen to satisfy $\kappa_3(u)=1$ in $\Z_3$.
For this choice,
\begin{equation}\label{eq-cubic-integral-kummer}
 \kappa_3(c)=0,\qquad \kappa_3(v)=-1,\qquad
 \kappa_3(m)=0,\qquad \kappa_3(n)=-2 .
\end{equation}
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-102}\ignorespaces
The extension
$\Q(\mu_{3^\infty},3^{1/3^\infty})/
 \Q(\mu_{3^\infty})$
has Kummer group $\Z_3$. To see this, a positive
cube root of three cannot lie in an abelian extension
of $\Q$: its conjugate field is different, whereas
every subfield of an abelian Galois extension is
normal over $\Q$. If the closed Kummer image were
proper in $\Z_3$, it would be contained in $3\Z_3$
and would fix such a cube root.
The extension is pro-three over $K$ and is unramified
outside three. Thus for any $t\in\Z_3$ there is
$\tau\in P$ with $\chi(\tau)=1$ and $\kappa_3(\tau)=t$.

The cocycle identity and $\chi(u)=7$ give
\[
 \kappa_3(\tau u\tau^{-1})=\kappa_3(u)-6t .
\]
The cubic residue calculation gives
$\kappa_3(u)\equiv1\pmod3$.
Therefore $t=(\kappa_3(u)-1)/6$ belongs to $\Z_3$
and gives the required conjugate.
Positive real roots give $\kappa_3(c)=0$.
As $\chi(c)=-1$, the identity $v=cuc$ gives
$\kappa_3(v)=-1$.
The relation $cmc=m$ similarly gives
$\kappa_3(m)=-\kappa_3(m)$, hence zero.
Finally,
$\kappa_3(vu^{-1})=-1+7(-1/7)=-2$.
\end{proof}

\begin{theorem}[The norm-$289$ Frobenius word]
\leavevmode\clubpenalty=10000\relax\label{thm-cubic-frobenius-word}\ignorespaces
Let
\begin{equation}\label{eq-cubic-zassenhaus-four}
             D_4(P)=P^9(\gamma_2P)^3\gamma_4P .
\end{equation}
For the choice of $\phi$ in Section~\ref{sec-cubic-results},
\begin{equation}\label{eq-cubic-frobenius-word}
                     \phi=m^6[n,[n,m]]\pmod{D_4(P)} .
\end{equation}
This congruence holds for every conjugate choice of $u$
allowed in Lemma~\ref{lem-cubic-normalized-frobenius}.
\end{theorem}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-103}\ignorespaces
The prime seventeen is inert in $K/\Q$. Its unramified
local image in $P\rtimes\langle c\rangle$ is procyclic
and has an order-two complement. In each finite
three-by-two quotient, Sylow conjugacy makes that
complement conjugate to $\langle c\rangle$.
Compactness of the compatible conjugator sets gives
the same assertion in the inverse limit.
After this conjugation the norm-$289$ Frobenius
commutes with $c$.

Write
$D_2=P^3\gamma_2P$ and $D_3=P^3\gamma_3P$.
Both cubic Kummer characters of $\phi$ vanish.
Indeed $(289-1)/3=96$ is divisible by three, so
$\zeta^{96}=1$, and by sixteen, so $3^{96}=1$
in $\F_{17}^\times$.
Proposition~\ref{prop-cubic-arithmetic-basis}
implies $\phi\in D_2$. The quotient $D_2/D_3$
is generated by $[m,n]$, on which $c$ acts by minus
one. Since $\phi$ is fixed by $c$, its image vanishes
and $\phi\in D_3$.

Modulo $D_4$, all ninth powers and all commutator
cubes vanish, and the nilpotency class is at most
three. Cubes are central: collecting $[g^3,h]$
gives commutator and weight-three factors with
exponents divisible by three. Collecting products
shows that $D_3/D_4$ is spanned by
\[
 m^3,\quad n^3,\quad [m,[m,n]],\quad[n,[n,m]] .
\]
The signs of $c$ on these four classes are
$+,-,-,+$. Averaging by $(1+c)/2$ gives
\begin{equation}\label{eq-cubic-two-frobenius-coefficients}
              \phi=m^{3A}[n,[n,m]]^B\pmod{D_4},
              \qquad A,B\in\F_3 .
\end{equation}
The two following arithmetic quotients distinguish
the two coefficients.

The cyclotomic values are
$\chi(m)=49$, $\chi(n)=1$ and $\chi(\phi)=289$.
Modulo $27$ the cyclotomic character kills $D_4$.
The values of $49^{3A}$ for $A=0,1,2$ are
$1,10,19$ modulo $27$, whereas $289\equiv19$.
Thus $A=2$.

To determine $B$, let $\rho=\sqrt[3]3$,
$F=K(\rho)$, and put
\begin{equation}\label{eq-cubic-kummer-units}
 a_i=1+\zeta^i\rho+
       \frac{1-\zeta}{3}\zeta^{2i}\rho^2
       \quad(0\le i<3).
\end{equation}
For $A_0,B_0,C_0\in K$ the norm identity is
\[
 \Nm_{F/K}(A_0+B_0\rho+C_0\rho^2)
       =A_0^3+3B_0^3+9C_0^3-9A_0B_0C_0 .
\]
Using $(1-\zeta)^3=-3-6\zeta$, it gives
\begin{equation}\label{eq-cubic-kummer-norm}
                      a_0a_1a_2=\zeta .
\end{equation}
Choose $\beta_i^3=a_i$ and set
$L=F(\beta_0,\beta_1,\beta_2)$.
The automorphism of $F/K$ cyclically permutes the
$a_i$, so $L/K$ is Galois and has three-power degree.
It is unramified outside three: $T^3-3$ has
discriminant $-3^5$; away from three every $a_i$
is integral, and its unit norm makes it a local
unit. The cubic equations are étale there.

The product $\alpha=\beta_0\beta_1\beta_2$
satisfies $\alpha^3=\zeta$, so $K(\zeta_9)\subset L$.
This cubic field is distinct from $F$.
The former is abelian over $\Q$, while
$F=\Q(\zeta,\sqrt[3]3)$ has nonabelian Galois group
over $\Q$.
Embed $\Gal(L/F)$ in $\F_3^3$ by the phases of
the three $\beta_i$. The element $m$ fixes $F$,
and its phase vector $w$ has coordinate sum
$\kappa_\zeta(m)=1$.
Conjugation by $n$ cyclically permutes the three
phase coordinates. A vector with sum one generates
the entire permutation module: identify it with
$\F_3[T]/(T-1)^3$, in which its polynomial is a
unit because its value at one is nonzero.
Thus $\Gal(L/F)=\F_3^3$.

Write $n\beta_i=\zeta^{b_i}\beta_{i+1}$. Since
$\kappa_\zeta(n)=0$, the sum of the $b_i$ is zero.
Applying $n$ three times shows $n^3=1$ on $L$.
Consequently
\begin{equation}\label{eq-cubic-order-eightyone}
                       \Gal(L/K)=\F_3^3\rtimes C_3 ,
\end{equation}
where the cyclic factor permutes coordinates.
This group has order $81$, class three, exponent
dividing nine and commutator exponent dividing three;
its fourth Zassenhaus group is trivial.
If $S$ is either orientation of the cyclic shift, then
\[
 [n,[n,m]]=(S-1)^2w=(1+S+S^2)w=(1,1,1).
\]
Also $m^6=1$ in this quotient.

In the field $\F_{289}=\F_{17}[\zeta]/(\zeta^2+\zeta+1)$,
choose the prime of $F$ with $\rho\mapsto7$;
$7$ is the cube root of three in $\F_{17}$.
Substitution in \eqref{eq-cubic-kummer-units} and
repeated squaring give
\begin{equation}\label{eq-cubic-seventeen-residues}
\begin{array}{c|c|c}
i&a_i\bmod17&a_i^{96}\bmod17\\\hline
0&13+12\zeta&\zeta\\
1&8+2\zeta&\zeta\\
2&16+3\zeta&\zeta .
\end{array}
\end{equation}
All operations here use $\zeta^2=-\zeta-1$.
For explicit repeated multiplication, pairs multiply by
$(a,b)(c,d)=(ac-bd,ad+bc-bd)$ modulo seventeen,
and $96=64+32$ determines the required power.
The Frobenius ratio $\phi(\beta_i)/\beta_i$ reduces to
$\beta_i^{288}=a_i^{96}=\zeta$.
Its phase vector is therefore $(1,1,1)$.
Comparison with \eqref{eq-cubic-two-frobenius-coefficients}
gives $B=1$, proving \eqref{eq-cubic-frobenius-word}.

The class of $\phi$ in $D_3/D_4$ is central.
Residual conjugation of the local complement does
not change it. The cubic Kummer residues and the cyclotomic
value used here depend only on the $P$-conjugacy class of $u$.
Its integral Kummer value can change under conjugation. Hence the integral
normalization of Lemma~\ref{lem-cubic-normalized-frobenius}
does not change the result.
\end{proof}

\begin{remark}[Frobenius and a lift fixing roots of seventeen]
\leavevmode\clubpenalty=10000\relax\label{rem-cubic-frobenius-lift}\ignorespaces
The Frobenius $u$ belongs to $P$. A lift of $P$ to an
extension containing roots of seventeen can be chosen
with $\kappa_{17}=0$, as used later in
Lemma~\ref{lem-cubic-gluing}. This lift is not a
Frobenius at seven in that larger extension:
$17^{(7-1)/3}\equiv3^2\equiv\zeta\pmod7$,
so such a Frobenius has nonzero cubic
$\kappa_{17}$. The two choices have different
arithmetic meanings.
\end{remark}

\section{The integral abelian Frobenius path}
\label{sec-cubic-paths}
This section determines the abelian part of the Frobenius
conjugating word; its central part will enter only through
the necessary relations in the next section.
Let $\delta$ be the real path from the unit tangent at zero
to the unit tangent at one on the thrice-punctured line.
Its lift to $\mathcal U$ is
\[
 s=-t^{1/3},\qquad r=-(1-t)^{1/3},\qquad 0<t<1,
\]
and runs from $O$ to $Q_c$. Concatenate paths from left
to right, as in the Schreier computation. If $y_1$ is
the positive loop at one, then $y=\delta y_1\delta^{-1}$.
The convention
\begin{equation}\label{eq-cubic-frobenius-path}
 f=\delta u(\delta)^{-1},\qquad
 u(x)=x^7,\qquad u(y)=f^{-1}y^7f
\end{equation}
follows by substituting this expression for $y$.
Both endpoints of the lifted path are $K$-rational,
so $f\in N$.

\begin{lemma}[A unit evaluated on a path]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-path-unit}\ignorespaces
Let $\sigma$ fix the unit $F$ and the two tangential
endpoints, with their local parameters. Suppose $F$ has principal parts $At^a$
and $Bw^b$ at the two tangential endpoints of $\delta$.
For $M=3^j$, continue an $M$th root of $F$ along
$\delta$, and denote its leading coefficients by
$\alpha_A,\alpha_B$. The winding character of
$\delta\sigma(\delta)^{-1}$ is, modulo $M$,
the Kummer exponent of the selected root
$\eta=\alpha_A/\alpha_B$ of $A/B$:
\begin{equation}\label{eq-cubic-unit-path-kummer}
 \zeta_M^{\nu_F(\delta\sigma(\delta)^{-1})}
                  =\frac{\sigma(\eta)}{\eta}.
\end{equation}
The same identity holds in the inverse limit over $j$. \end{lemma} \sourcecredit{The inputs are \citet[Sections~15.14--15.19, pp.~237--239]{fer-Deligne1989}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-104}\ignorespaces
Starting with the source root, the path $\sigma(\delta)$
means applying $\sigma^{-1}$, following $\delta$, and
applying $\sigma$. If $\kappa_A$ and $\kappa_B$ are
the exponents on the two leading coefficients, this
changes the endpoint root by
$\zeta_M^{\kappa_B-\kappa_A}$. Following its inverse
after $\delta$ therefore changes the source root by
$\zeta_M^{\kappa_A-\kappa_B}$, which is the right
side of \eqref{eq-cubic-unit-path-kummer}.
At a tangential endpoint the specified tangent evaluates
the monomial part, leaving its leading coefficient.
This is Deligne's principal-part fiber functor
\citep[Sections~15.14--15.19, pp.~237--239]{fer-Deligne1989}.
Here the changes $t=-s^3$ and $1-t=-r^3$ use
compatible rational odd roots of $-1$, so they add
no Kummer exponent. Compatibility of the chosen roots
proves the inverse-limit assertion.
\end{proof}

\begin{proposition}[The ten integral path coordinates]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-abelian-path}\ignorespaces
For the normalization $\kappa_3(u)=1$, the winding
characters and proper image of $f$ are
\begin{equation}\label{eq-cubic-path-characters}
 (\nu_i(f))_{i=0}^7=(1,2,-1,3,1,0,2,1),
                  \qquad q(f)=-t_2.
\end{equation}
Its graph and Schreier coordinates, respectively, are
\begin{equation}\label{eq-cubic-integral-f-abelian}
 \begin{split}
 [f]_{v}&=(0,1,0,1,0,0,1,0,0,-1),\\
 a_f=[f]_{g}&=(0,0,1,1,-1,0,-1,0,1,-1).
 \end{split}
\end{equation}
These are equalities over $\Z_3$.
\end{proposition} \sourcecredit{The inputs are \citet[Sections~15.14--15.19, pp.~237--239]{fer-Deligne1989}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-105}\ignorespaces
For a boundary point $D_i=[a_i:b_i:c_i]$ the unit
in \eqref{eq-cubic-unit} is
\[
 F_i=\frac{a_i^2+b_i^2r+c_i^2s}{1+r}.
\]
On the lifted interval, its denominator is positive.
At $t=0$ the principal coefficient is
$A_i=3(a_i^2-b_i^2)$ and the order is $-1$.
At $t=1$ the value is $B_i=a_i^2-c_i^2$ except
for $Q_c$, where $F_{Q_c}\sim(1-t)/3$.
Put $\lambda=1-\zeta$ and
$\bar\lambda=1-\zeta^2$. Direct substitution gives
the following ratios and the continuous argument of
the source coefficient minus that of the target coefficient.
The argument is part of the root choice.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Boundary point & Ratio $A_i/B_i$ & Argument difference\\
\midrule
$P$ & $3$ & $0$\\
$Q_c$ & $9$ & $0$\\
$A$ & $3\zeta^2$ & $-2\pi/3$\\
$\bar A$ & $3\zeta$ & $2\pi/3$\\
$B$ & $\bar\lambda$ & $\pi/6$\\
$\bar B$ & $\lambda$ & $-\pi/6$\\
$C$ & $3\bar\lambda$ & $\pi/6$\\
$\bar C$ & $3\lambda$ & $-\pi/6$\\
\bottomrule
\end{tabular}
\end{center}
Here the numerator for $P$ is negative real, and
that for $Q_c$ is positive real. For $A$ the numerator
is $-\zeta^2(1-t)^{1/3}-t^{1/3}$; it remains in
the upper half-plane and its argument increases from
$\pi/3$ to $\pi$. For $B$ it is
$\zeta^2-t^{1/3}$, with argument from $-2\pi/3$
to $-5\pi/6$. For $C$ it is
$1-\zeta^2(1-t)^{1/3}$, in the upper right quadrant,
with argument from $\pi/6$ to zero. Complex
conjugation gives the other three rows. Thus these
phases follow from half-plane containment.

To calculate at every level, let $M=3^j$ and let
$\eta_j$ be the principal $M$th root of $\lambda$.
Since $|\lambda|=\sqrt3$ and
$\arg\lambda=-\pi/6$, comparison of absolute
values and arguments gives
\begin{equation}\label{eq-cubic-lambda-root}
 \eta_j^2=-3^{1/M}\zeta_{3M}
                         \zeta_M^{-(M+1)/2}.
\end{equation}
Indeed the argument on the right is
$\pi+2\pi/(3M)-\pi(M+1)/M=-\pi/(3M)$.
As $u$ raises roots of unity to the seventh power,
taking Kummer exponents in this identity gives
\[
 2\kappa_{\lambda,M}(u)
  =\kappa_{3,M}(u)+2-3(M+1)
  \equiv\kappa_{3,M}(u)-1\pmod M.
\]
The chosen roots of $\lambda$ and $\bar\lambda$
multiply to the positive root of $3$. Passing to
the inverse limit, and using $\kappa_3(u)=1$, gives
\[
       \kappa_\lambda(u)=0,
       \qquad\kappa_{\bar\lambda}(u)=1.
\]
The chosen root of $3\zeta^2$ in the third row is
$3^{1/M}\zeta_{3M}^{-1}$, so its exponent is
$1-2=-1$. The fourth row uses
$3^{1/M}\zeta_{3M}$ and gives $1+2=3$.
All the other entries now follow by multiplication.
Lemma~\ref{lem-cubic-path-unit} gives the first
identity in \eqref{eq-cubic-path-characters}.

The ordinary Abel--Jacobi integral of $\delta$ is
$-I$, where $3I$ is the positive first compact
period. Its compatible division points are represented
by $-t_1/3$ in $V_3E$: division of the path by $3^j$
ends at the torsion point with uniformizing coordinate
$-I/3^j$. Thus the Galois comparison is computed on
the Tate module of these algebraic division points.
The path word takes $\delta-u\delta$, and
$q=-\AJ_*$ adds the other minus sign. Consequently
\[
 q(f)=(T_u-I)(-t_1/3)=-t_2
\]
by Proposition~\ref{prop-cubic-homology-action}.
Finally, solving $\nu(f)=3a+\Psi t$ with
$t=(0,-1)$ yields the first vector in
\eqref{eq-cubic-integral-f-abelian}. Multiplication
by the integral change of basis
\eqref{eq-cubic-graph-basis} gives the second vector.
\end{proof}

The principal roots in \eqref{eq-cubic-lambda-root}
are what make the conclusion integral. Merely knowing
the winding characters modulo nine would determine
only the graph coordinates modulo three and would
not justify the integral relations used next.

\section{The nine possible central actions}
\label{sec-cubic-integral-actions}
The Galois relations first have to be solved over $\Z_3$.
Their reduction modulo three alone loses two divisibility
conditions and gives too many actions.

\subsection{Coordinates and a word calculation}
Order the pairs $(i,j)$, $0\le i<j\le9$, lexicographically,
and use $g_i\wedge g_j$ for the corresponding basis of $L_2$.
In the class-two quotient write an element as $(a,w)$, where
$a\in H$ and $w$ is twice its central logarithmic coordinate.
Only division by two is involved, and the law is
\begin{equation}\label{eq-cubic-doubled-law}
 (a,w)(b,v)=(a+b,w+v+a\wedge b),\qquad
 (a,w)^{-1}=(-a,-w).
\end{equation}
For clarity, every finite calculation below can be performed
by the following rewriting rule. At a deck vertex $(i,j)$,
a positive $x$ or $y$ edge emits the generator with the
following index, or emits zero if the entry is a dash:
\begin{center}
\begin{tabular}{c|cc@{\qquad}c|cc@{\qquad}c|cc}
$(i,j)$&$x$&$y$&$(i,j)$&$x$&$y$&$(i,j)$&$x$&$y$\\
\hline
$(0,0)$&--&--&$(1,0)$&--&--&$(2,0)$&6&--\\
$(0,1)$&0&--&$(1,1)$&3&--&$(2,1)$&7&--\\
$(0,2)$&1&2&$(1,2)$&4&5&$(2,2)$&8&9
\end{tabular}
\end{center}
After emission, add $(1,0)$ or $(0,1)$ to the vertex
modulo three. For a negative letter, first subtract the
corresponding vector and then emit the negative of the
index at that preceding vertex. Starting with $(a,w)=(0,0)$,
an emitted vector $\epsilon g_k$ replaces
\[
             (a,w)\quad\hbox{by}\quad
             (a+\epsilon g_k,w+\epsilon a\wedge g_k).
\]
This computes the class-two coordinates of every word in $N$.
If substitution on $x,y$ sends the ten Schreier words to
columns $(A_i,B_i)$, its action is
\begin{equation}\label{eq-cubic-word-action}
       (a,w)\longmapsto
       (Aa,Ba+(\textstyle\bigwedge^2A)w).
\end{equation}
Both the rewriting rule and this formula follow by
successive application of \eqref{eq-cubic-doubled-law}.

\begin{proposition}[The integral Galois constraints]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-integral-constraints}\ignorespaces
Fix the vector $a_f$ of
\eqref{eq-cubic-integral-f-abelian}. The two-cycle and
three-cycle identities for the Frobenius word impose
an integral system $Aw=b$ with $90$ equations in $45$
unknowns. Its rank is $37$ and its nonzero Smith
invariants are $1^{35},3,3$. Its full solution set is
\begin{equation}\label{eq-cubic-full-integral-solutions}
                 w=w_*+B\theta,\qquad\theta\in\Z_3^8,
\end{equation}
where Table~\ref{tab-cubic-integral-solutions} specifies
$w_*$ and $B$. The rows of $B$ at
\begin{equation}\label{eq-cubic-integral-free-indices}
                 (29,34,36,40,41,42,43,44)
\end{equation}
form the identity matrix, and those entries of $w_*$
are zero. All indices in finite tables start at zero.
\end{proposition} \sourcecredit{The inputs are \citet[Section~4, equations~(4.3)--(4.4), p.~843;
action~(4.13), p.~845; pp.~846--847]{fer-Drinfeld1991}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-106}\ignorespaces
For $z=(xy)^{-1}$, the necessary Galois identities are
\begin{equation}\label{eq-cubic-gt-identities}
 \begin{split}
 f(y,x)f(x,y)&=1,\\
 f(z,x)z^3f(y,z)y^3f(x,y)x^3&=1.
 \end{split}
\end{equation}
These are the two-cycle and three-cycle relations for
$3$-adic cyclotomic value seven in Drinfeld's Galois construction
\citep[Section~4, equations~(4.3)--(4.4), p.~843;
action~(4.13), p.~845; pp.~846--847]{fer-Drinfeld1991}.
We apply the pro-three projection of those relations. The
cyclotomic value of a Frobenius at $(7,\zeta-2)$ is $7$ in $\Z_3^\times$,
so the exponent $(\chi_3(u)-1)/2$ is $3$. Only necessity for
Galois elements is used.

Let $S$ be the substitution $(x,y)\mapsto(y,x)$,
let $T$ be $(x,y)\mapsto(y,z)$, and let $T^2$ be
$(x,y)\mapsto(z,x)$. Apply the preceding rewriting
rule to each of the ten generator images. Write
$S_1,T_1,T^2_1$ for the resulting actions on $H$.
Then every entry of the constraint matrix is specified by
\begin{equation}\label{eq-cubic-constraint-matrix}
 A=\begin{pmatrix}
       \bigwedge^2 S_1+I_{45}\\
       \bigwedge^2 T^2_1+\bigwedge^2T_1+I_{45}
    \end{pmatrix}.
\end{equation}
To specify $b$, evaluate the two products in
\eqref{eq-cubic-gt-identities} with $f=(a_f,0)$
using \eqref{eq-cubic-doubled-law}; take the negatives
of their two central coordinate vectors. Their abelian
coordinates vanish. Thus these instructions specify all
$4050$ entries of $A$ and all $90$ entries of $b$
by integer addition and multiplication.

Here are explicit elimination conventions for the
rank claims and the table. Scan columns from left to
right. For rational row reduction choose the first
nonzero entry in the remaining rows, interchange its
row with the next pivot row, divide by that entry,
and clear the entire pivot column. The resulting pivot
columns are the complement of
\eqref{eq-cubic-integral-free-indices}; there are $37$.
Set the eight free coordinates to zero to obtain
$w_*$. For column $j$ of $B$, set its $j$th free
coordinate to one, all other free coordinates to zero,
and solve the homogeneous pivot equations.
The resulting integer entries are printed in the table.
Substitution gives, over the integers,
\begin{equation}\label{eq-cubic-integral-table-identities}
                  Aw_*=b,\qquad AB=0.
\end{equation}
For the Smith form, use integer row and column
interchanges and the Euclidean algorithm on the same
matrix; the successive nonzero diagonal entries are
$35$ ones followed by two threes. This also exhibits
the two integral divisibility conditions that disappear
under reduction of the original system modulo three.

Finally, any homogeneous integral solution is determined
over $\Q_3$ by its eight free entries. Those entries
are in $\Z_3$, and the identity submatrix in $B$
shows that its expression in the displayed columns
has precisely those integral coefficients. This proves
that \eqref{eq-cubic-full-integral-solutions} gives
the entire integral solution set.
\end{proof}

\begingroup\small
\setlength{\tabcolsep}{4.5pt}
\begin{longtable}{r|r|rrrrrrrr}
\caption{The integral particular solution and the full kernel basis.}
\label{tab-cubic-integral-solutions}\\
\toprule
$j$&$(w_*)_j$&$B_{j0}$&$B_{j1}$&$B_{j2}$&$B_{j3}$&$B_{j4}$&$B_{j5}$&$B_{j6}$&$B_{j7}$\\
\midrule\endfirsthead
\toprule
$j$&$(w_*)_j$&$B_{j0}$&$B_{j1}$&$B_{j2}$&$B_{j3}$&$B_{j4}$&$B_{j5}$&$B_{j6}$&$B_{j7}$\\
\midrule\endhead
\bottomrule\endfoot
0&0&0&0&0&0&0&1&0&0\\
1&-3&-1&-2&0&0&1&0&1&1\\
2&3&0&1&1&0&-2&-2&-4&-2\\
3&2&1&1&1&0&-2&-1&-3&-2\\
4&-3&-1&-2&-1&0&2&2&3&2\\
5&1&1&2&0&-1&-3&-2&-2&-2\\
6&-5&-1&-3&-1&0&4&2&4&3\\
7&3&0&1&1&0&-2&-1&-3&-2\\
8&6&2&4&1&0&-4&-2&-5&-4\\
9&1&1&2&0&0&-1&0&-1&-1\\
10&-2&0&-1&0&0&2&1&2&1\\
11&1&0&1&-1&0&0&0&1&0\\
12&0&0&0&0&0&0&0&0&0\\
13&-6&-1&-2&-1&-1&2&0&3&2\\
14&2&0&1&1&0&-2&-1&-2&-1\\
15&1&1&1&0&0&0&0&-1&-1\\
16&-3&-1&-2&0&0&2&0&2&2\\
17&1&1&2&-1&0&-1&0&1&0\\
18&3&0&0&1&0&-1&0&-2&-1\\
19&-1&0&0&0&-1&-1&-2&-1&-1\\
20&2&0&0&1&0&0&0&-2&-1\\
21&-2&0&0&-1&0&1&0&2&1\\
22&0&0&0&0&0&-1&0&0&0\\
23&0&0&0&0&-1&0&0&0&0\\
24&-4&0&-3&0&0&2&1&2&2\\
25&3&0&2&-1&0&-2&0&0&-1\\
26&3&1&2&1&-1&-3&-2&-4&-3\\
27&1&0&1&-1&0&0&0&1&0\\
28&-3&-1&-3&0&0&2&1&2&2\\
29&0&1&0&0&0&0&0&0&0\\
30&-1&0&-1&1&0&0&0&-1&0\\
31&-3&0&0&-1&-1&0&0&2&1\\
32&-1&0&-1&1&0&0&-1&-2&0\\
33&1&0&1&0&0&0&0&0&-1\\
34&0&0&1&0&0&0&0&0&0\\
35&-2&0&0&-1&0&1&0&2&1\\
36&0&0&0&1&0&0&0&0&0\\
37&0&0&0&0&0&0&0&-1&0\\
38&0&0&0&0&0&0&-1&0&0\\
39&1&0&0&0&1&1&2&1&1\\
40&0&0&0&0&1&0&0&0&0\\
41&0&0&0&0&0&1&0&0&0\\
42&0&0&0&0&0&0&1&0&0\\
43&0&0&0&0&0&0&0&1&0\\
44&0&0&0&0&0&0&0&0&1\\
\end{longtable}
\endgroup

\begin{lemma}[Changes invisible on the restricted action]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-action-kernel}\ignorespaces
Let $\bar H=H/3H$ and $M=\bigwedge^2\bar H$.
Let $X,Y$ be the actions on $M$ of conjugation by
$x,y$. If the abelian class of $f$ is fixed, changing
its central coordinate by $z_0\in M$ preserves the
action on $N/(N^3\gamma_3N)$ if and only if
\begin{equation}\label{eq-cubic-action-detection}
                      (X-I)(Y-I)z_0=0.
\end{equation}
The matrix $L=(X-I)(Y-I)$ has rank $20$ over $\F_3$,
and $LB$ has rank two. Its first independent columns
are columns zero and four of $B$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-107}\ignorespaces
The deck actions commute and have order dividing three
on $M$: their cubes and their commutator are inner
actions of $N$, hence trivial on its central quotient.
Replace $f$ by $fz_0$. Relative to the old images of
$x,y$, the changes are a crossed homomorphism with
values
\[
                    d(x)=0,\qquad d(y)=(Y-I)z_0.
\]
The old action is the identity on the deck quotient,
since $7\equiv1\pmod3$. On the normal generators
$x^3,y^3,[x,y]$ of $N$ the changes are
\[
             0,\qquad(Y^3-I)z_0=0,
                         \qquad(X-I)(Y-I)z_0.
\]
On $N$ the crossed homomorphism is an ordinary
homomorphism, and on the conjugates of these normal
generators its values are the invertible deck translates.
This proves both directions of
\eqref{eq-cubic-action-detection}.

For the ranks, compute the ten images under the
substitutions $(x,y)\mapsto(x,xyx^{-1})$ and
$(x,y)\mapsto(yxy^{-1},y)$ by the rewriting rule.
Take their exterior squares to obtain $X,Y$.
The integer identities $X^3=Y^3=I$ and $XY=YX$
provide direct checks of the deck calculation.
Row reduction modulo three, with the first-pivot
rule just specified, gives $20$ pivots for $L$
and pivots zero and four for $LB$.
The latter is a $45$ by $8$ multiplication using
the complete matrix in Table~\ref{tab-cubic-integral-solutions}.
\end{proof}

\begin{corollary}[An exhaustive family of actions]
\leavevmode\clubpenalty=10000\relax\label{cor-cubic-nine-actions}\ignorespaces
Put $\beta_0=B_{\cdot0}$ and $\beta_4=B_{\cdot4}$.
Every Frobenius action under consideration induces
on $N/(N^3\gamma_3N)$ one of the nine actions
obtained from the coordinates
\begin{equation}\label{eq-cubic-nine-central-values}
       (a_f,w_{r,s}),\qquad
       w_{r,s}=w_*+r\beta_0+s\beta_4,
                         \qquad(r,s)\in\F_3^2.
\end{equation}
No assertion that each of the nine actions is realized
by Galois action is required.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-108}\ignorespaces
Proposition~\ref{prop-cubic-integral-constraints}
places the integral word in $w_*+B\Z_3^8$.
Lemma~\ref{lem-cubic-action-kernel} says that its
restricted action depends only on the image of $B\theta$
under $L$. Columns zero and four form a basis of
that two-dimensional image. Every possible image
therefore has a unique representative in
\eqref{eq-cubic-nine-central-values}.
\end{proof}

\section{The finite module in degrees two and three}
\label{sec-cubic-lie}
We now turn the nine class-two actions into explicit
linear actions on the abelian derived subgroup of
the class-three quotient. A bar denotes reduction
modulo three in this section and the next.

\begin{lemma}[Coordinates on the derived subgroup]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-derived-coordinates}\ignorespaces
There is a splitting of $\Z_3$-modules
\begin{equation}\label{eq-cubic-derived-splitting}
 \gamma_2N/\gamma_4N=L_2\oplus L_3,
 \qquad \rank L_2=45,\qquad\rank L_3=330,
\end{equation}
with degree-two representatives
\begin{equation}\label{eq-cubic-pure-commutator}
 [g_i,g_j]
 [g_i,[g_i,g_j]]^{-1/2}
 [g_j,[g_i,g_j]]^{-1/2}
                    \quad (i<j),
\end{equation}
and ordered degree-three basis
\begin{equation}\label{eq-cubic-third-basis}
 e_{i,j,k}=[g_k,[g_i,g_j]],
 \qquad 0\le i<j\le9,\quad i\le k\le9,
\end{equation}
in lexicographic order of $(i,j,k)$.
If an automorphism sends $g_i$ to the class-two
coordinates $(A_i,Z_i)$, with the undoubled central
coordinate $Z_i=w_i/2$, its action in this splitting is
\begin{equation}\label{eq-cubic-derived-action}
 \begin{pmatrix}\bigwedge^2 A&0\\ D&L_3(A)\end{pmatrix},
 \qquad D_{\cdot(i,j)}=[A_i,Z_j]-[A_j,Z_i].
\end{equation}
Modulo three this action depends only on the generator
images in $N/(N^3\gamma_3N)$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-109}\ignorespaces
The commutator of two elements of $\gamma_2N$ lies
in $\gamma_4N$, so the group on the left of
\eqref{eq-cubic-derived-splitting} is abelian.
Collecting words of degrees two and three in a free
group gives the ordinary exterior basis in degree two.
Antisymmetry and the Jacobi identity express every
degree-three bracket in the basis
\eqref{eq-cubic-third-basis}. More explicitly, if
$k<i<j$, then
\begin{equation}\label{eq-cubic-jacobi-rewrite}
 [g_k,[g_i,g_j]]
       =[g_i,[g_k,g_j]]-[g_j,[g_k,g_i]].
\end{equation}
These expressions are independent in the tensor
algebra: a multidegree with two equal letters has
one such bracket, with a nonzero extremal-word
coefficient; a multidegree with three distinct
letters has the two brackets left after Jacobi,
and their coefficients at two distinct extremal
words form a triangular matrix with unit diagonal.
The number is
$2\binom{10}{2}+2\binom{10}{3}=330$.
Collecting degree by degree gives the same bases
over $\Z$ and then over $\Z_3$ by completion;
no torsion is introduced.

Expansion of a group commutator in the free tensor
algebra through degree three is
\[
 [X,Y]+\tfrac12[X+Y,[X,Y]]
\]
in logarithmic coordinates. Multiplication by the
two central factors in \eqref{eq-cubic-pure-commutator}
removes the second term. This equality can also be
obtained by multiplying the four words and collecting
to degree three; its only denominator is two.
The remaining degree-three terms form the central
lattice $L_3$. This proves the splitting.

Substitute $A_i+Z_i$ into the pure degree-two
commutator. The terms of degrees two and three are
\[
 [A_i,A_j]+[A_i,Z_j]+[Z_i,A_j],
\]
which gives \eqref{eq-cubic-derived-action}.
Terms of degree three in a generator image contribute
only in degree at least four. Multiplication of that
image by a cube changes its first two coordinates
by multiples of three, including the cross term in
the class-two multiplication law. Thus it changes
the displayed action by zero modulo three.
This calculation uses the abelian group
$\gamma_2N/\gamma_4N$ and does not require a
class-three exponential equivalence at the prime three.
\end{proof}

Here is an explicit formula sufficient to reproduce
every bracket calculation. For $a\in\bar H$ and
$b\in\bar L_2$, expand
$\sum_{k,i<j}a_kb_{ij}[g_k,[g_i,g_j]]$ and use
\eqref{eq-cubic-jacobi-rewrite} whenever $k<i$.
Call the resulting vector $\mathcal B(a,b)$.
Then
\[
 (\bigwedge^2A)_{\cdot(i,j)}=A_i\wedge A_j,
 \qquad L_3(A)_{\cdot(i,j,k)}
       =\mathcal B(A_k,A_i\wedge A_j).
\]
Thus the formulas define all entries by operations in
$\F_3$ on vectors of lengths $10,45,330$.

\subsection{Constructing the nine matrix actions}
Let
\begin{equation}\label{eq-cubic-finite-derived-module}
 \mathcal A=(\gamma_2N/\gamma_4N)/3
                       =\bar L_2\oplus\bar L_3.
\end{equation}
It has dimension $375$. To construct an action for
$(r,s)$ in \eqref{eq-cubic-nine-central-values},
reduce $a_f$ and $w_{r,s}$ modulo three. Use entries
$0,1,2$ for the powers in
$g_0^{a_0}\cdots g_9^{a_9}$. If its undoubled
central coordinate is $z'$, multiply it by the
ordered commutators $[g_i,g_j]^{2w_{ij}-z'_{ij}}$;
their exponents are read modulo three. The resulting
finite word represents $(a_f,2w_{r,s})$ in the
undoubled convention. Substitute
\[
 x\mapsto x^7,\qquad y\mapsto f^{-1}y^7f
\]
into each Schreier word, use the rewriting rule of
Section~\ref{sec-cubic-integral-actions}, and divide
the central output by two. Equation
\eqref{eq-cubic-derived-action} gives the matrix
$\mathsf U$ on $\mathcal A$.
The substituted images induce the identity on the
Frattini quotient of $F(x,y)$. They therefore
define an automorphism in its pro-three
automorphism subgroup, by the argument in
Proposition~\ref{prop-cubic-cover}. The finite
group generated by its image and its conjugate
under $c$ is consequently a three-group.
The substitution $(x,y)\mapsto(x^{-1},y^{-1})$
gives $\mathsf C$, and put
\begin{equation}\label{eq-cubic-finite-mn}
 \begin{aligned}
 \mathsf V&=\mathsf C\mathsf U\mathsf C,
       &\mathsf N&=\mathsf V\mathsf U^{-1},\\
 \mathsf d&=\mathsf U\mathsf C
                      (\mathsf U\mathsf V)^{-1/2},
       &\mathsf h&=(\mathsf d\mathsf C)^{1/2},\\
 \mathsf M&=\mathsf h^{-1}
                    \mathsf U\mathsf V\mathsf h.
 \end{aligned}
\end{equation}
For a matrix of order $3^a$, the square root in
these formulas is its $(3^a+1)/2$th power. Its order
is found by successive cubing until the identity
occurs. This is a finite procedure here.

The diagonal blocks of $\mathsf U,\mathsf V,\mathsf C$
are independent of $(r,s)$, since they are functorial
in $H$. Denote their blocks on $\bar L_3$ by
$U_3,V_3,C_3$. Conjugating the integral matrices of
Proposition~\ref{prop-cubic-homology-action} by
the graph-to-Schreier matrix and taking the two
indicated Lie powers gives the same diagonal blocks.
The formulas also give
\[
 \mathsf C^2=I,\qquad
 \mathsf M\mathsf C=\mathsf C\mathsf M,
 \qquad(\mathsf N\mathsf C)^2=I.
\]
These identities can be checked directly in the
matrices and also follow from
\eqref{eq-cubic-generators}.

\begin{lemma}[Universal normalized cocycles]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-universal-cocycles}\ignorespaces
The reduction of the integral parameter space $D$ is
\begin{equation}\label{eq-cubic-finite-parameter-space}
 \bar D=\bar L_2^{\mathsf C=1}
                   \oplus\bar L_2^{\mathsf N\mathsf C=-1}
                  \simeq\F_3^{21}\oplus\F_3^{24}.
\end{equation}
Take the nullspace bases $D_m,D_n$ obtained by
reduced row echelon form, with identity in the
increasingly ordered free-coordinate rows. In their
combined column order, write $d\in\F_3^{45}$ as
the values $a_d,b_d\in\bar L_2$. For every one
of the nine actions the formulas
\begin{equation}\label{eq-cubic-universal-lift}
 \begin{split}
 \alpha(m)&=\tfrac12(I+\mathsf C)(a_d,0),\\
 \alpha(n)&=\tfrac12(I-\mathsf N\mathsf C)(b_d,0),
       \qquad \alpha(c)=0
 \end{split}
\end{equation}
define a cocycle on $P\rtimes\langle c\rangle$
with values in $\mathcal A$ and degree-two part $d$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-110}\ignorespaces
Complex conjugation on $H$ has eigenranks four and
six. This follows either from its displayed matrix
or from its three exchanges of nonrational boundary
pairs and the ranks one and one on the elliptic
Tate module. Its plus rank on $L_2$ is therefore
$\binom42+\binom62=21$, and its minus rank is $24$.
The involution $nc$ is conjugate to $c$ by $n^{1/2}$,
so it has the same eigenranks. Since two is a unit,
the projectors $(1\pm c)/2$ identify reductions of
the integral eigenspaces with the corresponding
eigenspaces after reduction.

The two projectors in \eqref{eq-cubic-universal-lift}
preserve the specified degree-two parts and impose
exactly
$\mathsf C\alpha(m)=\alpha(m)$ and
$\mathsf N\mathsf C\alpha(n)=-\alpha(n)$.
Freeness of $P$ gives the continuous cocycle from
its generator values: equivalently lift the two
free generators to $\mathcal A\rtimes P$.
The two identities are precisely the compatibility
conditions for $cmc=m$ and $cnc=n^{-1}$ with
$\alpha(c)=0$. Thus the cocycle extends across $c$.
\end{proof}

\section{One obstruction for all nine actions}
\label{sec-cubic-certificate}
This section proves that the finite obstruction is independent
of the two undetermined action parameters. It gives the
matrix definitions and finite witnesses explicitly.

\subsection{Evaluation and its indeterminacy}
Evaluate the cocycle of
Lemma~\ref{lem-cubic-universal-cocycles} on the word
\begin{equation}\label{eq-cubic-phi-truncation-again}
                       m^6[n,[n,m]].
\end{equation}
Theorem~\ref{thm-cubic-frobenius-word} identifies this
with $\phi$ modulo $D_4(P)$. The following rule specifies
the evaluation without choosing cocycle values on other
words. Represent a word by its linear action $A$ and
its universal value $a$, a $375$ by $45$ matrix, and use
\begin{equation}\label{eq-cubic-affine-law}
 \begin{split}
 (A,a)(B,b)&=(AB,a+Ab),\\
 (A,a)^{-1}&=(A^{-1},-A^{-1}a).
 \end{split}
\end{equation}
Start from $(\mathsf M,\alpha(m))$ and
$(\mathsf N,\alpha(n))$, with the columns in
\eqref{eq-cubic-universal-lift}. The degree-two part
of \eqref{eq-cubic-phi-truncation-again} is zero.
Write $H_{r,s}$ for its $330$ by $45$ degree-three
matrix.

Put $k=[n,m]$, $k_m=[m,k]$, and $k_n=[n,k]$.
In this order consider the words
\begin{equation}\label{eq-cubic-nine-relators}
 \begin{gathered}
 [m,k_m],\ [m,k_n],\ [n,k_m],\ [n,k_n],\\
 k^3,\ k_m^3,\ k_n^3,\ m^9,\ n^9.
 \end{gathered}
\end{equation}
Their linear actions are the identity and their
universal values have degree-two part zero. Denote
the nine degree-three matrices by $R_1,\ldots,R_9$.
Let $\mathfrak a$ be the augmentation ideal for
the $P$-action on $\bar L_3$. The commuting matrices
$U_3,V_3$ give
\begin{equation}\label{eq-cubic-augmentation-square}
 \mathfrak a^2\bar L_3=\im
 \left((U_3-I)^2,(U_3-I)(V_3-I),
       (V_3-I)(U_3-I),(V_3-I)^2\right).
\end{equation}
The images of these four matrices are stable under
$U_3,V_3$, because those matrices commute; hence
they give the whole augmentation square.
Finally put
\begin{equation}\label{eq-cubic-gluing-space}
                   J=[O,\bar L_2],\qquad O=g_6.
\end{equation}
Form a matrix by concatenating, in the displayed order,
the four matrices in
\eqref{eq-cubic-augmentation-square}, the nine
matrices $R_i$, and the $45$ columns
$[O,g_i\wedge g_j]$ in lexicographic pair order.
Scan its columns from left to right and retain the
first linearly independent columns. Denote the result
by $\mathbf W_{r,s}$ and its column space by $W_{r,s}$.

\begin{lemma}[All indeterminacies in the finite evaluation]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-finite-indeterminacy}\ignorespaces
For each of the nine actions, $W_{r,s}$ is stable
under $U_3,V_3,C_3$. The universal affine action
on $\mathcal A/W_{r,s}$ kills $D_4(P)$.
For every $\bar L_3$-valued cocycle $\delta$,
\begin{equation}\label{eq-cubic-third-cocycle-noise}
                   \delta(\phi)\in\mathfrak a^2\bar L_3.
\end{equation}
Thus evaluation of a lift at $\phi$, modulo
$W_{r,s}$, is unchanged by a different integral
lift of its degree-two cocycle or a different
representative of the congruence
\eqref{eq-cubic-phi-truncation-again}.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-111}\ignorespaces
The exact computations used here have the following
small intermediate ranks; they hold in all nine cases.
The complete instructions defining the matrices are
\eqref{eq-cubic-word-action},
\eqref{eq-cubic-derived-action},
\eqref{eq-cubic-finite-mn},
\eqref{eq-cubic-universal-lift} and
\eqref{eq-cubic-affine-law}.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Matrix or space&Rank\\
\midrule
$\mathfrak a^2\bar L_3$&30\\
$J$&45\\
$(R_1,R_2,R_3,R_4)$, individually&$17,9,9,6$\\
$R_5,R_6,R_7,R_8,R_9$, individually&$0,0,0,0,0$\\
$\mathbf W_{r,s}$&92\\
$[\mathbf W_{r,s},U_3\mathbf W_{r,s}]$&92\\
$[\mathbf W_{r,s},V_3\mathbf W_{r,s}]$&92\\
$[\mathbf W_{r,s},C_3\mathbf W_{r,s}]$&92\\
\bottomrule
\end{tabular}
\end{center}
All ranks are obtained by the first-pivot reduction
defined in Section~\ref{sec-cubic-integral-actions},
now over $\F_3$. In the same evaluation, the linear
parts of the nine words are $I_{375}$ and the first
$45$ rows of each value are zero. These checks prove
the stated stability and show that the nine relators
act trivially on the affine quotient.

For completeness, those relations kill all of $D_4(P)$.
The first four make the two weight-three commutators
central. Every commutator is then a product of $k,k_m,k_n$,
so the next three give exponent three to the commutator
subgroup. The final two kill ninth powers of $m,n$.
Collecting a ninth power in a class-three group introduces
only commutator powers divisible by three: both
$\binom92=36$ and $\binom93=84$ are divisible by three.
Thus every ninth power vanishes as well. The quotient
has class at most three, commutator exponent dividing
three and exponent dividing nine. These are exactly
the relations required to kill
$P^9(\gamma_2P)^3\gamma_4P=D_4(P)$.

The Frobenius congruence also puts $\phi$ in
$D_3(P)=P^3\gamma_3P$. For a cocycle in characteristic
three,
\[
 \delta(g^3)=(1+g+g^2)\delta(g)=(g-I)^2\delta(g).
\]
Expanding a triple commutator by the cocycle law
gives two augmentation factors. Products preserve
the resulting stable space. For conjugation, the
additional term involves $t-I$ for $t\in D_3(P)$;
this is in the third augmentation power and hence
also in the square. Continuity proves
\eqref{eq-cubic-third-cocycle-noise} on the closed
subgroup. Two lifts of one degree-two cocycle differ
by an $L_3$-valued cocycle, so the final assertion
follows after reduction.
\end{proof}

\begin{proposition}[A common quotient and an exact rank]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-common-map}\ignorespaces
The ordered matrices $\mathbf W_{r,s}$ are all equal
to one matrix $\mathbf W$ of rank $92$. There is
one map
\begin{equation}\label{eq-cubic-common-obstruction-map}
 T:\bar D\longrightarrow\F_3^{238},\qquad\rank T=24,
\end{equation}
obtained by projecting any of the evaluations $H_{r,s}$
along this same space. In particular its kernel has
dimension $21$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-112}\ignorespaces
The following compact difference formula records the
dependence on both action parameters:
\begin{equation}\label{eq-cubic-rank-one-difference}
 \mathbf W_{r,s}=\mathbf W_{0,0},\qquad
 H_{r,s}=H_{0,0}+(r-s)\eta\lambda,
       \qquad\eta=(U_3-I)^2\xi.
\end{equation}
In the ordered basis \eqref{eq-cubic-third-basis},
the nonzero entries of $\xi$ are the following.
\begin{center}
\begin{tabular}{rr@{\qquad}rr@{\qquad}rr@{\qquad}rr}
\toprule
Index&Value&Index&Value&Index&Value&Index&Value\\
\midrule
0&2&7&2&30&2&90&2\\
1&2&9&1&31&1&108&2\\
2&2&11&2&41&1&117&1\\
3&2&20&1&50&2&126&1\\
6&1&21&1&70&1&144&2\\
\bottomrule
\end{tabular}
\end{center}
In the $45$ parameter coordinates of
Lemma~\ref{lem-cubic-universal-cocycles}, the row is
\begin{equation}\label{eq-cubic-lambda-functional}
 \begin{split}
 \lambda(d)={}&d_{21}+d_{22}+d_{23}+d_{28}+d_{31}+d_{32}
             +2d_{33}\\
             &+d_{36}+d_{37}+2d_{42}+d_{43}+2d_{44}.
 \end{split}
\end{equation}
The nine scalars $r-s$, with rows indexed by $r$
and columns by $s$ in order $0,1,2$, are
$\left(\begin{smallmatrix}0&2&1\\1&0&2\\2&1&0\end{smallmatrix}\right)$.
Substitution of the displayed $\xi,\lambda$ into
the defining word evaluations gives
\eqref{eq-cubic-rank-one-difference} entry by entry
for these nine pairs. It also places the entire
difference in the already defined augmentation square.

Here are explicit smaller matrices witnessing the
quotient and its rank. The first independent rows
of $\mathbf W$ have indices
\begin{equation}\label{eq-cubic-noise-pivot-rows}
\begin{split}
R_0=(&0,1,2,3,4,5,6,7,8,9,10,11,12,13,14,15,16,17,18,19,20,21,22,23,\\
&24,25,26,27,29,30,31,32,33,35,36,37,38,39,40,41,46,50,51,56,66,\\
&76,81,86,90,91,92,93,94,95,98,103,104,113,122,126,131,140,149,158,\\
&166,174,182,190,198,206,214,221,228,235,242,249,256,262,268,274,280,\\
&286,291,296,301,306,310,312,313,314,317,318).
\end{split}
\end{equation}
The determinant of the corresponding $92$ by $92$
matrix $\mathbf W_{R_0}$ is one in $\F_3$.
Let $F_0$ be the complementary list among $0,\ldots,329$,
and let $E_S$ select coordinates with indices in $S$.
Define
\begin{equation}\label{eq-cubic-quotient-matrix}
 Q_0=E_{F_0}-\mathbf W_{F_0}
                     \mathbf W_{R_0}^{-1}E_{R_0}.
\end{equation}
Then $Q_0\mathbf W=0$ and $(Q_0)_{F_0}=I_{238}$.
It follows that $\ker Q_0=W$ and that
\[
                   T=Q_0H_{0,0}=Q_0H_{r,s}.
\]
These are equal maps, with a common source basis
and a common quotient, for all nine actions.

For a lower rank bound, choose the following rows
and columns of $T$:
\begin{equation}\label{eq-cubic-rank-minor-indices}
 \begin{split}
 A_T={}&(0,1,2,3,4,5,6,7,8,9,10,11,12,13,16,17,18,19,20,24,44,45,47,50),\\
 B_T={}&(0,1,3,4,5,6,7,8,9,10,12,13,14,18,19,20,21,22,23,24,28,30,31,33).
 \end{split}
\end{equation}
The full minor $T_{A_T,B_T}$ is printed in
Table~\ref{tab-cubic-rank-minor}; its determinant
is one. For the upper bound put
\begin{equation}\label{eq-cubic-map-free-indices}
 F_T=(2,11,15,16,17,25,26,27,29,32,34,35,36,37,38,39,40,41,42,43,44)
\end{equation}
and define a $45$ by $21$ matrix $K_T$ by
\[
 (K_T)_{F_T}=I_{21},\qquad
 (K_T)_{B_T}=-(T_{A_T,B_T})^{-1}T_{A_T,F_T}.
\]
Multiplication by the defined $T$ gives $TK_T=0$
in all $238$ rows. These $21$ independent columns
give rank at most $24$, and the minor gives rank
at least $24$. This proves the exact rank.

All the equalities in this proof are finite identities
over $\F_3$. They require only the ten words, the
integral table and the arithmetic matrices printed
earlier; the displayed rewriting, bracket, projector
and affine multiplication rules specify every entry.
The small witnesses make both rank bounds and the
parameter independence directly reproducible.
\end{proof}

\begin{table}[htbp]\centering\small
\caption{The rank minor. Each string gives the 24 entries of one row, in order.}
\label{tab-cubic-rank-minor}
\begin{tabular}{r@{\quad}l@{\qquad}r@{\quad}l}
\toprule
Row&Entries&Row&Entries\\
\midrule
0&\texttt{021211100100102211011021}&12&\texttt{100000200120212200002220}\\
1&\texttt{012120200200201111121010}&13&\texttt{000001122111100022101122}\\
2&\texttt{221101211212202012222120}&14&\texttt{221212122120102220210002}\\
3&\texttt{012120021201222020021221}&15&\texttt{100002002010020010002101}\\
4&\texttt{121210000201212220210021}&16&\texttt{121211012002022222020110}\\
5&\texttt{121212121002101202010210}&17&\texttt{000001001000000012001200}\\
6&\texttt{112122102210001212120010}&18&\texttt{112122120102101100221001}\\
7&\texttt{021212221202102202110210}&19&\texttt{100001110210102112001000}\\
8&\texttt{221210101111012212111111}&20&\texttt{021010022022002202220211}\\
9&\texttt{021210022022012210112201}&21&\texttt{001001100111120021100002}\\
10&\texttt{100002112121110000101202}&22&\texttt{010021112122111112210222}\\
11&\texttt{000001111111120010001222}&23&\texttt{022220101201201210001111}\\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[One integral parameter detected in every case]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-individual-detector}\ignorespaces
Let $b_0,b$ be the exterior-square vectors in
Theorem~\ref{thm-cubic-family}, namely
\begin{equation}\label{eq-cubic-individual-vector}
 b_0=3v_8\wedge v_9+
 \sum_{i=0}^7
 (\Psi_{i,2}v_i\wedge v_8-\Psi_{i,1}v_i\wedge v_9),
 \qquad b=(1-C_H^{\wedge2})b_0.
\end{equation}
The integral cocycle with values $(0,b,0)$ on
$(m,n,c)$ belongs to $R$. In the graph basis of
$\bar L_3$ the functional
\begin{equation}\label{eq-cubic-individual-functional}
 \ell=e^*_{0,2,8}+e^*_{0,4,8}
                 +2e^*_{0,8,2}+e^*_{0,8,4}+e^*_{1,2,8}
\end{equation}
annihilates $W$ and satisfies
\begin{equation}\label{eq-cubic-detector-value}
                        \ell(H_{r,s}d_b)=2
                         \quad\text{for all }(r,s)\in\F_3^2.
\end{equation}
The image of the cocycle in $\bigwedge^2T_3E\simeq\Z_3(1)$ is
the cocycle $-3\kappa_3$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-113}\ignorespaces
Apply the exterior squares of the integral matrices
\eqref{eq-cubic-homology-matrices} to
\eqref{eq-cubic-individual-vector}. They give
$nb=b$ and $cb=-b$, so the values define a
$c$-normalized cocycle. The $P$-action on $L_2$
is abelian. Therefore $n$ acts trivially on the
$P$-submodule generated by $b$, and $u$ and $v$
act alike there. Since $cuc=v$, conjugation by
$c$ commutes with that action and is minus one
on the whole submodule. The value at the $c$-fixed
element $\phi$ is at once $c$-fixed and in this
minus submodule. It is zero, proving membership in $R$.

For the finite claim, change the basis of $\bar L_3$
by taking the degree-three Lie power of the integer
matrix \eqref{eq-cubic-graph-basis}. Apply
\eqref{eq-cubic-individual-functional} to the
columns defining $W$ and to $H_{r,s}d_b$.
The former values are all zero and the latter are
two for each of the nine pairs. Here $d_b$ is obtained
by solving $D_n d_n=\bar b$ and adjoining $21$
initial zero coordinates. The identity free-coordinate
rows of $D_n$ make this solution unique. This is
an additional direct check on the common map; no
choice of $r,s$ enters the definition of $b$ or $\ell$.

Under $q:H\to T_3E$, all $v_i$ with $i<8$ vanish.
Thus the coefficient of $q(b)$ in $t_1\wedge t_2$
is $6$, since $c$ has determinant $-1$ on $T_3E$.
The proper cocycle consequently has values $0,6,0$
on $m,n,c$. The normalized Kummer cocycle has values
$0,-2,0$ there, by
Lemma~\ref{lem-cubic-normalized-frobenius}.
Thus the proper cocycle and $-3\kappa_3$ agree on the
generators and hence everywhere. This is the factor $6/a$
in \citep[B.20]{IIIBPush} with $a=\kappa_3(n)=-2$.
Knowledge of $a$ only modulo three would not determine this
integral normalization.
\end{proof}

\section{Integral global lifts and the entire lifting fiber}
\label{sec-cubic-global}
This section connects the finite calculation to sections
over the full absolute Galois group. In particular it
accounts for the difference between a local Frobenius
and a chosen lift from the free arithmetic group.

\begin{proposition}[The integral family and its conjugacy classes]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-integral-family}\ignorespaces
The lattice $R$ in \eqref{eq-cubic-parameter-lattice}
is saturated of rank $24$, and its members give
pairwise distinct class-two section classes. They
have the abelian, ramification and local properties
stated in Theorem~\ref{thm-cubic-family}.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-114}\ignorespaces
The involution eigenranks in
Lemma~\ref{lem-cubic-universal-cocycles} hold
integrally, so $\rank D=21+24=45$.
Since $c\phi c=\phi$ and the cocycles are normalized
to vanish at $c$, their value at $\phi$ is $c$-fixed.
Thus $E_\phi$ takes values in the rank-$21$ lattice
$L_2^{c=1}$.
For $z\in L_2^{c=1}$ the coboundary $g\mapsto(g-1)z$
belongs to $D$, and its value at $\phi$ is
$(\Phi_2-I)z$, where $\Phi_2=\bigwedge^2\Phi_H$.
Over $\Q_3$ its eigenvalues are
\[
                    17^4,\qquad-17^3,\qquad17^2.
\]
None is one. It follows that $E_\phi$ has rational
rank $21$. Its kernel has rank $24$ and is saturated,
because its target is torsion-free.

Inflation gives central $L_2$-valued cocycles for
the class-two quotient. The parameter-seventeen
twist is inner, so its action on $L_2$ is unchanged.
Hence \eqref{eq-cubic-family} gives sections.
Their central displacement has zero abelian image.
It factors through $P\rtimes\langle c\rangle$,
and therefore is unramified outside three. The
reference cusp section is unramified outside
$\{3,17,\infty\}$, proving the claimed support.

The decomposition image at seventeen in
$P\rtimes\langle c\rangle$ is procyclic, with
its order-two part generated by $c$ and its pro-three
part topologically generated by $\phi$. This
description concerns the image in that quotient;
it introduces no involution into the absolute
Galois group of $\Q_{17}$. The cocycle vanishes
on both generators. It therefore vanishes on the
whole decomposition image. Its local section is
the projection of the specified full cusp section.

To prove injectivity, suppose two members become
conjugate in $N/\gamma_3N$. The abelian part of
the conjugating element is $G_\Q$-fixed in $H$.
The eigenvalues $289,-17$ of $\Phi_H$ imply
$H^{G_\Q}=0$, so the conjugator lies in $L_2$.
Thus the difference of the two parameters is the
coboundary of an element $z\in L_2$. Both
parameters vanish at $\phi$, giving
$(\Phi_2-I)z=0$. Torsion-freeness and the above
eigenvalues give $z=0$. The parameters are equal.
\end{proof}

\begin{lemma}[An integral localization injection]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-integral-localization}\ignorespaces
Let $S_0$ be the prime of $K$ above three, and
let $S=S_0\cup\{17\}$. Let $M$ be a finite
free $\Z_3$-module, unramified outside $S_0$,
whose $G_K$-action has pro-three image. Then
\begin{equation}\label{eq-cubic-localization-injection}
 H^2_{\cts}(G_{K,S},M)
                         \longrightarrow H^2_{\cts}(K_{17},M)
\end{equation}
is injective. Here $G_{K,S}$ denotes the full
Galois group unramified outside $S$, before
taking a maximal pro-three quotient. \end{lemma} \sourcecredit{The inputs are \citet[Remark~II.2.2(a), p.~165]{fer-MilneADT2006}; \citet[I.Corollary~4.15, p.~62; see also I.4.10 and I.5.2(b)]{fer-MilneADT2006}; \citet[II.0.1(f), p.~141]{fer-MilneADT2006}; \citet[II.1.1(b), p.~149]{fer-MilneADT2006}; \citet[II.2.9, pp.~170--171]{fer-MilneADT2006}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-115}\ignorespaces
Put $X_0=\Spec\mathcal O_K[1/3]$.
Its Picard group is zero, by the Euclidean argument
in Proposition~\ref{prop-cubic-arithmetic-basis}.
Its Brauer group is zero as well: the global
invariant sequence permits a class unramified at
all finite places other than the unique place
above three to have only that one possibly nonzero
invariant. There are no real places, and the
sum of invariants is zero. Thus that invariant
also vanishes
\citep[Remark~II.2.2(a), p.~165]{fer-MilneADT2006}.
Since $\mu_3$ is constant on $X_0$, the Kummer
sequence gives
\begin{equation}\label{eq-cubic-h2-constant}
                         H^2(X_0,\F_3)=0.
\end{equation}

Every finite three-primary module with pro-three
action has a composition series with trivial
$\F_3$ quotients. Indeed its action factors through
a finite three-group, whose only simple modules
over $\F_3$ are trivial: a central element of
order three acts unipotently, its nonzero fixed
space is stable, and induction on the group order
proves the assertion. Devissage in the long exact
cohomology sequence now gives $H^2(X_0,A)=0$
for every such finite module $A$.
Take $A=M/3^jM$. Put $U=X_0-\{17\}$. The support sequence
\citep[II.0.1(f), p.~141]{fer-MilneADT2006} gives an injection
\[
  H^2(U,A)\hookrightarrow H^3_{\{17\}}(X_0,A).
\]
By excision, as in the proof of \citet[II.2.4, p.~167]{fer-MilneADT2006},
one can calculate the target on the Henselian local ring at
seventeen. The cohomology of this ring with coefficients in $A$
is that of the finite residue field
\citep[II.1.1(b), p.~149]{fer-MilneADT2006}. It vanishes in
degrees two and three. The local support sequence therefore
identifies the target with $H^2(K_{17},A)$, using the fraction
field of the Henselization as in \citet[II.2, p.~163]{fer-MilneADT2006}.
Its absolute Galois group is the decomposition group at the
chosen prime. Naturality and the comparison for finite coefficients
\citep[II.2.9, pp.~170--171]{fer-MilneADT2006} identify the
injection with restriction from $G_{K,S}$.

Finally the groups $H^1(G_{K,S},M/3^jM)$ are finite
\citep[I, Corollary~4.15, p.~62]{fer-MilneADT2006}.
Thus their inverse system is Mittag--Leffler. Reduction of
continuous cochains is surjective, since a map to a finite
quotient lifts by a set section. The inverse-limit sequence
for these complexes now gives
\[
 H^2_{\cts}(G_{K,S},M)
      \simeq\varprojlim_j H^2(G_{K,S},M/3^jM).
\]
A locally trivial class vanishes at every finite level by the
injections just proved, hence vanishes integrally.
\end{proof}

\begin{proposition}[Global class-three lifts]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-global-third-lifts}\ignorespaces
Every member of $R$ admits an integral global
class-three lift, unramified outside
$\{3,17,\infty\}$.
\end{proposition} \sourcecredit{The inputs are \citet[Section~12.2.3, internal pp.~11--12]{fer-Wickelgren2012}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-116}\ignorespaces
The central extension
\[
 1\longrightarrow L_3\longrightarrow N/\gamma_4N
                    \longrightarrow N/\gamma_3N\longrightarrow1
\]
gives the lifting obstruction in
$H^2_{\cts}(G_{\Q,S},L_3)$, as in Ellenberg's
central-extension construction
\citep[Section~12.2.3, internal pp.~11--12]{fer-Wickelgren2012}.
One may form its continuous cocycle using the
ordered commutator coordinates, which give a
continuous set-theoretic section of the quotient.
Inner twists do not change the action on $L_3$.
Proposition~\ref{prop-cubic-cover} therefore makes
$L_3$ unramified outside three with pro-three
action over $K$.

The local restriction of the class-two section
at seventeen comes from the full cusp section.
Its lifting obstruction is zero there. Apply
Lemma~\ref{lem-cubic-integral-localization}
with $M=L_3$: the restriction of the obstruction
over $K$ is zero. Restriction followed by
corestriction for $K/\Q$ is multiplication by
two. This is an automorphism of the $\Z_3$-module
of cohomology classes, so the original obstruction
over $\Q$ is zero. A continuous coboundary
corrects the chosen lift and gives the asserted
class-three section. All groups here have the
specified ramification support, so the lift has
that support as well.
\end{proof}

\begin{lemma}[No new good-prime ramification in a lift difference]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-lift-ramification}\ignorespaces
If two global class-three sections project to the
same class-two cocycle, their difference is an
$L_3$-valued cocycle unramified at every finite
prime different from three. This assertion allows
the two sections to have initially unrestricted
ramification. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~1.6, p.~276]{fer-Deligne1974}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-117}\ignorespaces
The central extension makes the difference an
$L_3$-valued cocycle. At a prime $p\ne3$ the
module $L_3$ is unramified. The wild inertia,
a pro-$p$ group, has no nonzero continuous
homomorphism to its pro-three additive group.
The only potentially nonzero tame inertia value
is $t$ on a generator of $\Z_3(1)$, and the
tame relation gives
\begin{equation}\label{eq-cubic-weight-ramification}
                        (F_p-p)t=0.
\end{equation}
On the boundary part of $H$, Frobenius eigenvalues
have complex absolute value $p$; on its elliptic
quotient they have absolute value $\sqrt p$
\citep[Theorem~1.6, p.~276]{fer-Deligne1974}.
Every eigenvalue of $L_3\otimes\Q_3$, as a
subquotient of $H^{\otimes3}$, consequently has
absolute value at least $p^{3/2}$. None is $p$.
Thus $F_p-p$ is invertible over $\Q_3$ and
\eqref{eq-cubic-weight-ramification} gives $t=0$
in the torsion-free lattice. This holds at every
$p\ne3$, including seventeen, because inner
twists act trivially on $L_3$.
\end{proof}

\begin{lemma}[Comparison with every global lift]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-gluing}\ignorespaces
Let $r\in R$ and let $z$ be any global class-three
lift of its exact class-two cocycle, written
relative to the full cusp section $s_{O,17}$.
Choose a norm-$289$ local Frobenius $F$ at
seventeen above $\phi$ with $\kappa_{17}(F)=0$.
Such a lift exists by multiplying by inertia, since $17$ is a
uniformizer. Write $\bar r\in\bar D$ for the reduction of $r$. Then
\begin{equation}\label{eq-cubic-global-common-value}
                         Q_0\bigl(z(F)\bmod3\bigr)=T(\bar r).
\end{equation}
In this expression $z(F)\in L_3$, and the
map is independent of the choice of global lift.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-118}\ignorespaces
The abelian displacement is zero, so $z$ takes
values in the abelian group
$A=\gamma_2N/\gamma_4N$. Let $\eta$ go from the unit tangent
to the tangent $17$ along the positive real ray. The displacement
of the transported section is $\eta g(\eta)^{-1}$. On the
tangent line the coordinate has values $1$ and $17$ at the two
ends. By the calculation of Lemma~\ref{lem-cubic-path-unit},
forward continuation around this loop has exponent
$-\kappa_{17}(g)$. Thus with $O$ denoting positive inertia
the action on $A$ is the unit-tangent action followed by
\begin{equation}\label{eq-cubic-inertia-twist}
                        1-\kappa_{17}(g)\ad(O).
\end{equation}
Here $\ad(O)$ sends $L_2$ to $L_3$ and kills $L_3$.
Choose a generator $\tau$ of the pro-three part of tame inertia
at seventeen with $\kappa_{17}(\tau)=-1$. The reference
displacement on $\tau$ is then $O$. Wild inertia and the other
tame factors have trivial image in the geometric pro-three
group, since the unit-tangent action is unramified there.
For this generator
the cocycle $z(\tau)$ has degree three, since
the degree-two class vanishes locally.
Also $z(F)\in L_3$ because $\gamma_r(\phi)=0$.
The tame relation in class three consequently is
\[
                         (\Phi_3-289)z(\tau)=0.
\]
The weight argument of
Lemma~\ref{lem-cubic-lift-ramification} gives
$z(\tau)=0$.

By Proposition~\ref{prop-cubic-global-third-lifts}
there is one lift with support in $S$.
Lemma~\ref{lem-cubic-lift-ramification} makes
every other lift have the same support. After
restriction to $G_K$, the pair consisting of
the cocycle and its arithmetic action has
pro-three image. It therefore factors through
$G=G_{K,S}^{(3)}$. Let
$T_{17}=\ker(G\to P)$. It is the closed normal
subgroup generated by inertia at seventeen:
quotienting by those inertia groups imposes
exactly unramifiedness away from $S_0$.
The crossed-homomorphism conjugation formula,
using $z(\tau)=0$ and
\eqref{eq-cubic-inertia-twist}, gives
\begin{equation}\label{eq-cubic-normal-inertia-value}
 z(g\tau g^{-1})
       =\chi(g)\kappa_{17}(\tau)[O,\gamma_r(g)].
\end{equation}
Indeed the action of $g\tau g^{-1}$ is
$1-\chi(g)\kappa_{17}(\tau)\ad(O)$,
and its difference from the identity acts on
$z(g)$ through the degree-two part $\gamma_r(g)$.
Thus the value lies in the integral span
$J_{\Z_3}=[O,L_2]$. On $T_{17}$ the cocycle is
an ordinary homomorphism into $L_3$, since
$\gamma_r$ vanishes there and the action on
$L_3$ is trivial. The image of the compact
lattice $L_2$ under $\ad(O)$ is closed.
Equation~\eqref{eq-cubic-normal-inertia-value}
therefore proves $z(T_{17})\subset J_{\Z_3}$.

The map $\ker\kappa_{17}\to P$ is surjective:
adjust any lift by local inertia at seventeen,
on which the uniformizer Kummer character is
surjective onto $\Z_3$. Since $P$ is free,
choose a continuous splitting $j:P\to G$
inside that kernel. Its action on $A$ is the
unit-tangent action. Choose integral lifts of
the two degree-two generator values and apply
the projectors $(1+c)/2$ and $(1-nc)/2$.
Freeness gives an integral $c$-normalized
cocycle $\alpha$ on $P$ with these values.
The difference $z\circ j-\alpha$ is an
$L_3$-valued cocycle $\delta$ on $P$.

The elements $F$ and $j(\phi)$ differ by
$T_{17}$. Their comparison therefore gives
\begin{equation}\label{eq-cubic-entire-fibre-comparison}
                  z(F)\equiv\alpha(\phi)+\delta(\phi)
                                                 \pmod{J_{\Z_3}}.
\end{equation}
Upon reduction modulo three, the action on
$\mathcal A$ is one of the nine actions by
Corollary~\ref{cor-cubic-nine-actions} and
Lemma~\ref{lem-cubic-derived-coordinates}.
Any difference between the integral projected
lift just chosen and
\eqref{eq-cubic-universal-lift} is another
$\bar L_3$-valued cocycle. Its value at $\phi$,
as well as that of $\delta$, belongs to the
augmentation square by
Lemma~\ref{lem-cubic-finite-indeterminacy}.
The unknown $D_4(P)$ term is killed by the
same lemma, and the remaining comparison term
belongs to $J$. All are in $W$.
Projecting \eqref{eq-cubic-entire-fibre-comparison}
by $Q_0$ and using
Proposition~\ref{prop-cubic-common-map} proves
\eqref{eq-cubic-global-common-value}.
\end{proof}

\begin{proposition}[The class-four necessary condition]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-class-four-necessity}\ignorespaces
If a global class-four section lies above the
class-two class of $r\in R$, then $T(\bar r)=0$.
This condition imposes no ramification restriction
on the proposed class-four lift.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-119}\ignorespaces
Conjugate the proposed lift so that its class-two
projection is the specified cocycle, and let $z$
be its class-three projection. The preceding
lemma applies to this global lift. At the generator $\tau$
chosen there, the class-four displacement is
$k\in L_4$, since its class-three displacement
is zero. At $F$ the degree-three displacement
is $h=z(F)$. Expanding the tame relation one
degree further gives
\begin{equation}\label{eq-cubic-fourth-tame-relation}
                    (\Phi_4-289)k=289[O,h].
\end{equation}
For the sign, the conjugation formula for the
cocycle value on $F\tau F^{-1}$ contains
$h-\operatorname{Ad}(O^{289})h=-289[O,h]$;
moving this to the other side gives the displayed
identity.

The matrix $\Phi_H$ is the identity modulo
three: its diagonal entries are $289,-17$,
and its off-diagonal block is $102\Psi$.
The associated action on $L_4/3L_4$ is
therefore the identity. Reducing
\eqref{eq-cubic-fourth-tame-relation} yields
$[O,\bar h]=0$.
The map $\ad(O):\bar L_3\to\bar L_4$ is
injective. To see this directly, use the
degree-three and degree-four terms of the
Magnus expansion $g_i\mapsto1+X_i$.
They send this equation to
$X_6H-HX_6=0$ in the tensor algebra.
A homogeneous polynomial commuting with one
letter contains only powers of that letter:
comparison of coefficients first removes words
whose initial letter is different, then successively
removes their initial copies of $X_6$.
The degree-three Lie subspace on one letter
is zero. The degree-three basis in
Lemma~\ref{lem-cubic-derived-coordinates}
embeds in the tensor algebra, so $\bar h=0$.
Finally \eqref{eq-cubic-global-common-value}
gives $T(\bar r)=0$.
\end{proof}

\subsection{Completion of the family assertion}
\begin{proof}[Proof of Theorem~\ref{thm-cubic-family}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{thm-cubic-family:proof}\ignorespaces
The parameter module $D$ has rank $45$ by its displayed
eigenspace decomposition. Proposition~\ref{prop-cubic-integral-family}
gives the saturated rank-$24$ submodule, injectivity on section classes,
the ramification assertion and the full local class at seventeen.
Proposition~\ref{prop-cubic-global-third-lifts} supplies a global
class-three lift for each member, while Proposition~\ref{prop-cubic-class-four-necessity}
gives the necessary obstruction for every proposed class-four lift.
Define $\mathcal T=T|_{R/3R}$. The saturated inclusion $R\subset D$ gives
$R/3R\subset\bar D$ of dimension $24$.
Proposition~\ref{prop-cubic-restricted-exact-rank} below combines
the integral graph description with the common quotient calculation
to give the exact value
\begin{equation}\label{eq-cubic-rank-three-bound}
           \rank(T|_{R/3R})=8.
\end{equation}
In any integral basis of $R$, at least eight
of its reduced basis vectors have nonzero
images, since their images span a space of
dimension eight. Each corresponding
class has a global class-three lift and fails
the necessary condition for a class-four lift.
Proposition~\ref{prop-cubic-individual-detector}
gives the specified individual member, with
nonzero detected value two. This proves the
ordinary class-four assertions of
Theorem~\ref{thm-cubic-family}. The two stronger quotient assertions follow from
Proposition~\ref{prop-cubic-quotient-obstruction} below.
\end{proof}

\section{A second commutator-module certificate for the cubic}
\label{sec-cubic-alternative}

We give a separate calculation of a family in the class-four
obstruction, using the commutator module after filling the chosen cusp.
We use the normalization, geometric lower central series and arithmetic
generators of \eqref{eq-cubic-generators}. Write $H=N^{\rm ab}$ and
write $B\subset H$ for the boundary module. We number the ten
Schreier classes from zero in this section, as in the machine certificate.
The selected peripheral class is $e_6$.

The geometric exact sequence for the generalized Jacobian splits over
$\mathbf Q_3$ as $H_{\mathbf Q_3}=B_{\mathbf Q_3}\oplus V$,
where $V$ is the proper Tate module tensored with $\mathbf Q_3$.
Indeed, the extensions defining the generalized Jacobian of the nine
punctures are represented by differences of the flexes, killed by three.
The splitting is unique as a Galois-module splitting, by the different
Frobenius weights. On $B$ the group $P$ acts cyclotomically, and on
$V$ its action is abelian by complex multiplication over
$K=\mathbf Q(\zeta_3)$. The action of $m$ on $B$ is $49$ and on $V$
it is $7$, since the two conjugate norm-seven Frobenii multiply to
$[7]$. Consequently the boundary projection $P_B$ satisfies
\[
             B_x:=3P_Bx=(m-7)x/14\in H\qquad(x\in H).
\]
Put $P_V=1-P_B$. With $e=e_0$ and $f=e_1$, define
\begin{align}
 b&=(1-c)(3e\wedge f-e\wedge B_f-B_e\wedge f)\notag\\
  &=3(1-c)(P_Ve\wedge P_Vf-P_Be\wedge P_Bf),\qquad r=(0,b).
 \label{eq-alternative-cubic-b}
\end{align}
Thus $b$ is integral and lies in the sum of determinant and pure
boundary summands. Its components are acted on by $P$ through the
scalar characters $\chi$ and $\chi^2$, respectively. Since
$\chi(n)=1$, one has $nc(b)=-b$. The two components are separately
$c$-negative. The cocycle taking $m$ to zero and $n$ to $b$ takes
values entirely in these two $c$-negative lines. Its value at the
$c$-fixed element $\phi$ is therefore zero integrally. In particular
$r\in R$.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{prop-alternative-cubic-certificate}\ignorespaces
For each of the nine possible raw Frobenius actions, the parameter
$r$ of \eqref{eq-alternative-cubic-b} gives a class-two section which
does not lift through class four. The same holds for every parameter
whose reduction belongs to $\{\bar r,-\bar r\}\subset R/3R$.
\end{proposition}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-120}\ignorespaces
Compare the proposed lift with the tangent section, using the
local elements $\tau,F$ of Lemma~\ref{lem-cubic-gluing}. Write
$F_i$ for the action on $L_i$. The class-two restrictions agree.
If $t_3$ is the difference on inertia in degree three, then
$(F_3-289)t_3=0$. Frobenius on $L_3$ has weights at least three,
so $t_3=0$. Write $t_4$ for the remaining inertia difference
and $z_3$ for the degree-three difference on $F$. Since the
reference displacement on $\tau^{289}$ is $O^{289}$,
\eqref{eq-cubic-fourth-tame-relation} gives
\[
                  289[z_3,e_6]+(F_4-289)t_4=0 .
\]
The boundary eigenvalue on $H$ is $289$, the proper one is $-17$,
and $3P_B$ is integral. Thus $F_1=-17+306P_B$ is the identity modulo
three on $H$, and also on $L_4$. The local relation forces
$[\bar z_3,e_6]=0$. In the free tensor algebra over $\mathbf F_3$ the
centralizer of a single letter is its polynomial algebra: comparison
of the first and last letters of successive words proves this degree
by degree. Its degree-three part has zero intersection with the
ordinary free Lie algebra in degree three, since $e_6^3$ has nonzero
commutative image. Consequently $\bar z_3=0$. The coefficient of
$e_6$ in the peripheral inertia is a unit for the tangent $17$.
At any good prime different from three and seventeen, new ramification
would require the eigenvalue equal to the residual cardinality in the
first nonzero grade three or four. This again contradicts the weights.

Fill the selected puncture geometrically and write $N_O$ for the
resulting free pro-three group on the nine remaining Schreier
generators. The action on
\[
           M=(\gamma_2N_O/\gamma_4N_O)/3
\]
is the unit-tangent action: the change of tangent lies in the filled
inertia group. The class-three difference cocycle on $M$ factors
through $P\rtimes\langle c\rangle$ because its inertia value at
seventeen vanishes and the geometric peripheral inertia was filled.
Its value on $\phi$ must be zero. We may normalize its value on $c$
to zero by a degree-three coboundary, since $c$ has order two.
Such a change leaves its value at $\phi$ fixed modulo three.
We calculate the possible values at $\phi$.

Here are the conventions specifying the finite calculation. Use
$[a,b]=aba^{-1}b^{-1}$ and column vectors. Coordinates for $M$ are
provided by the bases $[X_j,X_k]$, $j<k$, and
$[X_i,[X_j,X_k]]$, $j<k$, $i\ge j$ (renumbering after filling).
Their dimensions are $36$ and $240$. In degree two plus three the
logarithm coordinates of group commutators require only division by
two, by
$\log [\exp X,\exp Y]=[X,Y]+[X+Y,[X,Y]]/2$.
Thus this identifies the integral commutator module after reduction
even at three. If the action on each generator has abelian column
$A_j$ and twice-quadratic logarithm $W_j$, its action on the basis
$[X_j,X_k]$ has quadratic term $[A_j,A_k]$ and cubic term
$([A_j,W_k]-[A_k,W_j])/2$. On cubic elements simply substitute
$X_i\mapsto A_i$. To obtain the input columns, rewrite the two
substitutions $u(x)=x^7$, $u(y)=f^{-1}y^7f$, and $c(x)=x^{-1}$,
$c(y)=y^{-1}$ by the Schreier transversal $x^iy^j$,
$0\le i,j<3$. The nine supplied alternatives specify the abelian and
twice-quadratic coordinates of $f$. The central coordinate adjustment
of a pair $i<j$ uses a power of $[g_i,g_j]$ whose exponent is half
the required change in $W_{ij}$.

For each possibility construct the matrices $u,c,m,n$ on $M$.
Introduce all degree-three changes $z_m,z_n$ independently. Use
$(1+c)/2$ on the proposed $m$-column and $(1-nc)/2$ on the
$n$-column to enforce the two exact cocycle relations.
Write $T$ for the columns of the value on
$\phi_0=m^6[n,[n,m]]$ due solely to these changes; write $v$ for
the column due to the chosen reduction $(0,\bar b)$.
Evaluate by the product rule $(A,s)(B,t)=(AB,s+At)$.
To allow every difference between $\phi$ and $\phi_0$, start with the
span of all projected generator columns. Replace this span three
times by $(m-1)U+(n-1)U$, then enlarge to its $(m,n)$-stable span
$W$. Indeed $g-1$ lies in the fourth power of the augmentation ideal
for $g\in D_4=P^9(\gamma_2P)^3\gamma_4P$. A derivation evaluated on a
word in this ideal gives products of at least three augmentation
factors acting on generator values. All images used here are finite
three-groups, so this description also holds after closure.

For every pair of raw alternatives $(i,j)\in\mathbf F_3^2$ the
four ranks, in the order indicated, are
\[
 \dim\langle T\rangle=13,\quad\dim W=5,\quad
 \dim\langle T,W\rangle=15,\quad\dim\langle T,W,v\rangle=16 .
\]
In particular zero cannot occur as the value on $\phi$.
 All these operations are linear
over $\mathbf F_3$, giving the asserted stability on the two residue
classes of the integral parameter lattice.
\end{proof}

The same method gives a larger necessary obstruction on the whole
parameter lattice. We first determine the reduction of the integral
graph without choosing a basis for the flex divisors.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{lem-alternative-cubic-integral-graph}\ignorespaces
Projection onto the second coordinate identifies $R$ integrally with
$L_2^{nc=-1}$. Its inverse has the form $b\mapsto(a(b),b)$ with
$a(b)\in 3L_2^{c=1}$.
\end{lemma}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-121}\ignorespaces
The three rational summands of $L_2$ are
$\bigwedge^2 B$, $B\otimes V$ and $\bigwedge^2 V$, with
$\mathbf Q_3$ coefficients understood. On the two pure summands,
$n=1$, so a vector $b$ with $nc(b)=-b$ is $c$-negative.
As for \eqref{eq-alternative-cubic-b}, the associated cocycle with
zero first coordinate evaluates to zero on $\phi$ in these summands.
On their $c$-positive parts the derivative in the $m$ coordinate is
nonzero: under a scalar character $\alpha$ with $\alpha(n)=1$ it is
$(\alpha(\phi)-1)/(\alpha(m)-1)$. Both characters here are
positive powers of the cyclotomic character and neither numerator
nor denominator vanishes.

Let $T=H/B$ and let $j:T\to H_{\mathbf Q_3}$ be its rational
splitting. On the natural mixed lattice $B\otimes_{\mathbf Z_3}T$,
write $M,N_0$ for the commuting actions of $m,n$. Here
$M=343$, and $N_0$ on the second factor is
$\bar\pi/\pi$ (or its conjugate), where $\pi\bar\pi=7$ and
$\pi+\bar\pi=-1$. In fact all nine points of the reduction at
seven are on the coordinate axes, since the nonzero cubes are
$1,-1$ and three such entries cannot sum to zero. Thus
$(\pi-\bar\pi)^2=-27$, and $N_0-1$ lies in
$3\operatorname{End}_{\mathbf Z_3}(T)$ by complex multiplication.
We have $M-1\in9\mathbf Z_3^\times$.

For a cocycle with generator values $(a,b)$, write its value on
$\phi$ as $F_m a+F_n b$ in this mixed representation. We claim
\begin{equation}\label{eq-alternative-fox-congruences}
 F_m\equiv 6\pmod{9},\qquad F_n\equiv0\pmod{27}
 \quad\text{on } B\otimes T .
\end{equation}
The $n$ exponent of $\phi$ is zero in $P^{\rm ab}$ since $c$ fixes
$\phi$ and inverts $n$; its $m$ exponent $h$ is $6\bmod 9$ by
the given $D_4$ formula. To see the precise operator divisibilities,
first work with the two universal abelian variables $S,T'$ in the
completed group ring $\mathbf Z_3[[S-1,T'-1]]$. The product rule for
a cocycle defines continuous Fox coefficients in this ring. Replacing
$n$ by $n^{-1}$ in the fixed word $\phi$ gives
\[
 F_m(S,T')=F_m(S,{T'}^{-1}),\qquad
 F_n(S,T')=-{T'}^{-1}F_n(S,{T'}^{-1}).
\]
In particular $F_n(S,1)=0$. Also $F_n(1,T')=0$: setting the
$m$ action to one and its generator value to zero projects to the
procyclic group generated by $n$, where the word has exponent zero.
Thus $(S-1)(T'-1)$ divides $F_n$ in the power series ring.
The first symmetry gives zero linear coefficient in $T'-1$ for
$F_m$, since $2$ is a unit. Finally
$F_m(S,1)=(S^h-1)/(S-1)$ by setting the $n$ action to one and
its value to zero. Substituting $S=M\equiv1\bmod9$,
$T'=N_0\equiv1\bmod3$ now proves
\eqref{eq-alternative-fox-congruences}. In particular
$-F_m^{-1}F_n=9U$ where $U$ is integral on $T$ and acts on the
second mixed factor. All the operators used lie in the
$3$-adic endomorphism algebra generated by the proper CM action.

To solve $E_\phi(a,b)=0$ take $a=9U b_{\rm mix}$ on the mixed
summand and zero on the two pure summands. The operator $F_m$
commutes with $c$ on the full rational space: conjugating the cocycle
with values $(a,0)$ replaces those values by $(ca,0)$, and $\phi$
is fixed by $c$. The cocycle with values $(0,b)$ is equivariant
under $c$. Its evaluation and hence the uniquely prescribed $a$ are
$c$-positive. It remains to check integrality and reduction.

Put $J_0=\operatorname{im}(3P_B:H/3H\to H/3H)$. The map
$3j:T\to H$ is integral, since $3j(\bar x)=3x-3P_Bx$;
its image modulo three is $J_0$. On a decomposable wedge
$x\wedge y$ the formula for $9U b_{\rm mix}$ is a sum, with the
usual wedge signs, of terms of the form
\[
           (3P_Bx)\wedge(3j(U\bar y)).
\]
This proves integrality, with reduction in $\bigwedge^2J_0$.
The space $J_0$ is a $c$-equivariant quotient of $T/3T$, of
dimension at most two. When it has dimension two its determinant
character on $c$ is $-1$ by the Weil pairing; in smaller dimension
its exterior square is zero. Consequently its exterior square
has no $c$-fixed vector. It follows that $a\equiv0\bmod3$,
and $a/3$ is still fixed by $c$. These computations also give
uniqueness on every summand, as required.
\end{proof}

\begin{proposition}[The exact restricted rank]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-restricted-exact-rank}\ignorespaces
The restriction $\mathcal T=T|_{R/3R}$ of
Proposition~\ref{prop-cubic-common-map} has rank eight and kernel
dimension sixteen. These are the same map and kernel for all nine
admissible raw actions.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-122}\ignorespaces
Lemma~\ref{lem-alternative-cubic-integral-graph} identifies $R$
integrally with $L_2^{nc=-1}$ by projection to its second coordinate,
and its first coordinate is divisible by three. In the ordered
parameter basis of Lemma~\ref{lem-cubic-universal-cocycles}, the
first twenty-one columns belong to $L_2^{c=1}$ and the last
twenty-four to $L_2^{nc=-1}$. Thus the matrix of $\mathcal T$ is
the $238$ by $24$ matrix $T_R$ consisting of columns $21,\ldots,44$
of $T=Q_0H_{0,0}$, using indices starting at zero.

Here is a finite certificate for both rank bounds. Number the
columns of $T_R$ from zero and put
\[
 A=(0,1,2,3,4,5,6,7),\qquad
 J=(0,1,2,3,7,9,10,12).
\]
Substitution in the word evaluations and the quotient formula
\eqref{eq-cubic-quotient-matrix} gives
\[
 (T_R)_{A,J}=
 \begin{pmatrix}
 1&1&0&1&1&0&2&1\\
 1&1&1&2&1&0&1&0\\
 1&2&2&2&2&1&2&0\\
 2&0&0&2&1&2&2&1\\
 2&0&2&1&0&0&2&1\\
 0&2&0&1&0&2&1&0\\
 1&2&1&2&0&0&1&0\\
 0&2&1&1&0&2&1&0
 \end{pmatrix},\qquad
 \det (T_R)_{A,J}=2\quad\text{in }\F_3.
\]
For the upper bound define the $8$ by $24$ matrix $S$ by the
following rows; each displayed string lists its twenty-four
entries in order:
\begin{center}
\begin{tabular}{c}
\texttt{100000000001001020000002}\\
\texttt{010000000002000200000111}\\
\texttt{001000000001000000000022}\\
\texttt{000112000000001220000010}\\
\texttt{000000010001001100000022}\\
\texttt{000000000101000100000022}\\
\texttt{000000000012002010000201}\\
\texttt{000000000000101220000110}
\end{tabular}
\end{center}
The same substitution gives the entrywise identity
\begin{equation}\label{eq-cubic-restricted-rank-factorization}
                 T_R=(T_R)_{\{0,\ldots,237\},J}\,S,
                 \qquad S_{\{0,\ldots,7\},J}=I_8.
\end{equation}
This is also an explicit kernel certificate: if $F$ is the ordered
complement of $J$, set $K_F=I_{16}$ and $K_J=-S_{\{0,\ldots,7\},F}$.
Then $T_RK=0$, and the identity block proves that these sixteen
columns are independent. The determinant gives rank at least eight;
the factorization, or these kernel columns, gives rank at most eight.
The calculation uses the already specified matrices and word rules,
so all its entries are determined over $\F_3$. A computation from the raw words reconstructs them, and a separate certificate checks
the determinant and every kernel product without its elimination
routine. Finally $T=Q_0H_{r,s}$ for all nine actions by
Proposition~\ref{prop-cubic-common-map}, proving the asserted
independence. The sixteen-dimensional kernel is only a necessary
condition for lifting; no sufficiency is asserted.
\end{proof}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{thm-alternative-cubic-seven}\ignorespaces
There is a surjective linear map
$\mathcal T_7:R/3R\longrightarrow\mathbf F_3^7$ independent
of the nine alternatives for the raw Frobenius action. If a
class-two section $s_r$ lifts through class four, then
$\mathcal T_7(\bar r)=0$. The seven integral graph parameters with
second coordinates
\[
     (1-nc)(e_0\wedge e_j),\qquad j=1,2,3,4,5,7,8,
\]
have independent images under $\mathcal T_7$. Their span modulo
three has no nonzero class admitting such a lift, and at least seven
parameters of every integral basis of $R$ are obstructed.
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-123}\ignorespaces
Use all $45$ columns $b_{ij}=(1-nc)(e_i\wedge e_j)$ in the
commutator-module calculation of
Proposition~\ref{prop-alternative-cubic-certificate}. As $2$ is
invertible, these vectors span $L_2^{nc=-1}$. The lemma shows that
all of $R/3R$ is obtained using zero first coordinate modulo
three. For each action $i$ form the nuisance subspace $W_i$ of $M$
spanned by all the lift variations and the whole augmentation
error for these $45$ columns and lift variations. Write $Y_i$
for the $276$ by $45$ matrix of generator-column evaluations on
$\phi_0$. The dimensions for all nine cases are
\[
 (\text{lift changes},\ \text{word error},\
          \dim W_i,\ \dim(W_i+\operatorname{im}Y_i))
         =(13,34,40,47).
\]
For the actual action the necessary condition is $Y_i t\in W_i$,
where $b=\sum_{j<k}t_{jk}b_{jk}$. To compare all cases, let $K_i$
be a matrix whose rows span the annihilator of $W_i$, and compute
the reduced row echelon form of $K_iY_i$, with pairs ordered
lexicographically. The seven nonzero rows agree entry by entry
in all nine cases. Their pivot pairs are precisely
$(0,j)$ for the seven indices in the statement. This common
matrix sends $t$ to $\mathcal T_7(\bar r)$: it factors through the
span of the $b_{jk}$ because every step of $Y_i$ depends linearly
on the resulting quadratic vector, and the independently chosen
degree-three parts are in $W_i$. For a direct check, in each case
row-reduce the matrix with a basis of $W_i$ on the left and $Y_i$
on the right. The rows with zero left block give all constraints
on the parameters, since a combination of rows kills the left
block exactly when its coefficients annihilate $W_i$. Omitting
zero rows, the right blocks of these rows are as follows, with
each digit one residue in the indicated order of the $45$ pairs
\citep[second commutator-module calculation]{IIIBCubicTower}.
\begin{center}
\begin{tabular}{c}
\texttt{100000002021200020000000020120000010220000210}\\
\texttt{010000001211102212100210110000001120110000020}\\
\texttt{001000002001201020000000220120001110220000110}\\
\texttt{000100000011000000000000000110001000000000000}\\
\texttt{000010000022101110000000200001202200100000022}\\
\texttt{000000100020002100000000000000002000000000000}\\
\texttt{000000011021102010000000110110001020110000220}
\end{tabular}
\end{center}
The pivot columns prove the simultaneous independence.
Any integral basis of $R$ spans its reduction, and therefore at
least seven of its members have nonzero image. The lifting argument
in Proposition~\ref{prop-alternative-cubic-certificate} imposes no
restriction on new ramification. This proves the assertion for every
global class-four lift.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{cor-alternative-cubic-seven-quotients}\ignorespaces
The same condition $\mathcal T_7(\bar r)=0$ is necessary for a lift to
the geometric metabelian quotient $N/N''$ or to $N/\gamma_3(I_{Q_c})$.
\end{corollary}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-124}\ignorespaces
Both defining subgroups start in degree four. It suffices to see
that the class-four tame relation still forces $\bar z_3=0$ in the
ordinary free Lie algebra. Write $H_0=H/3H$ and $S=\operatorname{Sym}H_0$.

For the metabelian quotient, the Lie representation sending $X_i$
to $(e_i,X_i)$ in $(S\otimes H_0)\rtimes S_1$, with $S_1$ acting
by multiplication, kills every bracket of two derived elements. It
therefore kills the initial forms in degree four of $N''$: these are
spanned by $[L_2,L_2]$, by collecting commutators of two elements
of $\gamma_2N$ modulo $\gamma_5N$. The degree-three map takes
$[X_i,[X_j,X_k]]$ to $X_i(X_je_k-X_ke_j)$. These vectors span
the kernel of $S_2\otimes H_0\to S_3$: for each cubic monomial the
kernel is generated by the differences of its marked factorizations.
That kernel has dimension $(d^3-d)/3$ for $d=\dim H_0$, the dimension
of the ordinary degree-three free Lie component. The map is
therefore injective in degree three. Bracketing its image with the
peripheral letter multiplies it, up to sign, by the corresponding
nonzero polynomial variable. Thus $[\bar z_3,e_6]=0$ in the
metabelian degree-four quotient implies $\bar z_3=0$.

For the second quotient take a meridian $q$ at $Q_c$ and let
$I$ be its closed normal group. Then $I=\langle q\rangle[N,I]$,
and $[N,I]\subset\gamma_2N$ has its degree-two initial forms spanned
by $[X,q]$, $X\in H$. Collecting successively, $[I,I]\subset\gamma_3N$
has its degree-three image spanned by $[q,[X,q]]$, and
$\gamma_3(I)\subset\gamma_4N$ has its degree-four image contained
in the span of $\operatorname{ad}_q^3(X)$. The distinct boundary
letters $q,e_6$ are independent modulo three and can be extended
to a basis of $H_0$: any two of the nine boundary classes occur
in a basis of the primitive boundary lattice. In the tensor algebra
of characteristic three, $\operatorname{ad}_q^3(X)=[q^3,X]$.
Multidegrees containing $e_6$ on both sides of the tame relation
therefore give $[\bar z_3,e_6]=\lambda[q^3,e_6]$.
The centralizer calculation above gives
$\bar z_3=\lambda q^3+\mu e_6^3$. The image in the commutative
symmetric algebra is zero on every degree-three Lie element and
the two pure cubes are independent there. This forces
$\bar z_3=0$ also for this quotient. All subsequent calculations
take place in class three and hence give exactly the same
$\mathcal T_7$.
\end{proof}

\section{The metabelian and marked quotients}
\label{sec-cubic-quotients}
This section proves the quotient assertions in
Theorem~\ref{thm-cubic-family} by working in their own
degree-four coefficient modules.
Put $o=g_6=x^3$ and $q=g_2=y^3$.
The first is positive inertia at $O$, and the second
is positive inertia at $Q_c$ along the real connector.
Filling $Q_c$ kills exactly the closed normal closure
$I=\langle\!\langle q\rangle\!\rangle$.
Since $Q_c$ is rational, $I$ is preserved by the
arithmetic action.

\begin{lemma}[The two degree-four relation modules]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-quotient-relations}\ignorespaces
Both $N''$ and $\gamma_3(I)$ are contained in
$\gamma_4N$. Their images in $L_4$ are exactly
\begin{equation}\label{eq-cubic-relation-modules}
 D_{\mathrm{der}}=[L_2,L_2],\qquad
 D_{\mathrm{mark}}=
       \operatorname{span}_{\Z_3}\{[q,[q,[q,h]]]:h\in H\}.
\end{equation}
In particular, both quotients retain the full
class-three quotient $N/\gamma_4N$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-125}\ignorespaces
Since $N'\subset\gamma_2N$, one has
$N''\subset\gamma_4N$. Modulo $\gamma_5N$,
the commutator of two elements of $N'$ depends
only on their degree-two classes. This gives
the first image in \eqref{eq-cubic-relation-modules}.
Every bracket of two degree-two commutators is
realized in $N''$. Closure gives precisely their
$\Z_3$-linear span in the finite free compact
lattice $L_4$.

In the class-two quotient, a conjugate of $q$
is $q$ times a central element in $[H,q]$.
Products and powers show that an element of
$I$ has coordinates $(a q,A)$, here using the
\emph{undoubled} central coordinate, where
$a\in\Z_3$ and $A\in[H,q]$.
Conversely, $q$ and the elements $[g_i,q]$
generate all these degree-one and degree-two
directions. The degree-one parts of two such
elements commute, so $I'\subset\gamma_3N$.
For elements with coordinates $(a q,A)$
and $(b q,B)$, their degree-three commutator is
\[
                         a[q,B]-b[q,A].
\]
Indeed, write the elements as $q^a c_A$ and
$q^b c_B$ modulo $\gamma_3N$.
The powers of $q$ commute exactly, and the
two contributions of weight three are
$[q^a,c_B]$ and $[c_A,q^b]$.
Terms of weight three omitted from the two
elements affect their commutator only in
weight four.
Thus the image of $I'$ in $L_3$ is
$[q,[H,q]]$; each of its generators is the
commutator $[q,[g_i,q]]$ of elements of $I$.

It follows that $[I,I']\subset\gamma_4N$.
Its weight-four part uses only the degree-one
part of $I$ and degree-three part of $I'$,
and hence is the second span in
\eqref{eq-cubic-relation-modules}.
Every generator is realized by a triple
commutator in $I$. Compactness again gives
the closed $\Z_3$-span, with no saturation
or division by three.
\end{proof}

\begin{lemma}[A left inverse surviving both quotients]
\leavevmode\clubpenalty=10000\relax\label{lem-cubic-quotient-left-inverse}\ignorespaces
There is an explicit $\F_3$-linear map
\begin{equation}\label{eq-cubic-left-inverse}
                    \mathcal R:L_4/3L_4\longrightarrow L_3/3L_3
\end{equation}
with $\mathcal R\ad(o)=1$ that annihilates the
reductions of both modules in
\eqref{eq-cubic-relation-modules}.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-126}\ignorespaces
Work over $k=\F_3$, and introduce commuting
variables $x_0,\ldots,x_9$ and a free polynomial
module with basis $e_0,\ldots,e_9$.
The block matrices
\[
             A_i=\begin{pmatrix}x_i&e_i\\0&0\end{pmatrix}
\]
give a representation of the tensor algebra
and therefore of the ordinary free Lie algebra.
On $L_d$, use the degree-$d$ term of the Magnus
expansion $g_i\mapsto1+X_i$ followed by this
representation. This defines the map on the
group's lower-central quotient: elements of
$\gamma_{d+1}N$ have zero degree-$d$ term,
and multiplication adds the leading terms.
No injectivity assertion in degree four is needed.
The upper-right part of a tensor word of
degree $d$ is the linear map
\begin{equation}\label{eq-cubic-polynomial-map}
 \Pi_d(g_{i_1}\cdots g_{i_d})
                    =x_{i_1}\cdots x_{i_{d-1}}e_{i_d}.
\end{equation}
A Lie element of degree at least two has
zero upper-left part, so the images of any
two such elements commute.

On the degree-three basis
$u_{i,j,k}=[g_k,[g_i,g_j]]$, $i<j$ and $k\ge i$,
one has
\begin{equation}\label{eq-cubic-polynomial-degree-three}
                  \Pi_3(u_{i,j,k})=x_k(x_i e_j-x_j e_i).
\end{equation}
These $330$ vectors are independent.
For multidegree $a^2b$, with $a<b$, its unique
basis vector has the nonzero image
$x_a^2e_b-x_ax_be_a$.
For multidegree $ab^2$, the unique image is
$x_ax_be_b-x_b^2e_a$.
For $a<b<c$, the two basis images have,
respectively, a unique nonzero
$e_bx_ax_c$ and $e_cx_ax_b$ coordinate.
Different multidegrees have disjoint supports,
and the one-letter degree-three component
of the ordinary free Lie algebra is zero.
This proves injectivity.

Order the $550$ degree-two polynomial-module
coordinates $e_i x_ax_b$ by $i$ and then
lexicographically by $a\le b$.
Scan this order and choose the first
$330$ independent rows $J$ of $\Pi_3$.
Define
\begin{equation}\label{eq-cubic-polynomial-inverse}
                  B=(\Pi_3|_J)^{-1}E_J .
\end{equation}
Then $B\Pi_3=1$. None of the zero rows
$e_i x_i^2$ is selected, so
$B(e_i x_i^2)=0$ for every $i$.
Let $D_o$ remove one factor $x_6$ from a
degree-three monomial when it occurs,
and send the monomial to zero otherwise.
This is linear monomial division. Set
\[
                         \mathcal R=BD_o\Pi_4 .
\]
The representation gives
$\Pi_4([o,h])=x_6\Pi_3(h)$ for $h\in L_3/3$,
so $\mathcal R\ad(o)=1$.

The image of $[L_2,L_2]$ under $\Pi_4$ is
zero, because the derived part of the matrix
representation is abelian.
For a marked generator, one has
\[
 \Pi_4([q,[q,[q,g_i]]])
                      =x_2^2(x_2e_i-x_i e_2).
\]
If $i\ne6$, it has no factor $x_6$ and
$D_o$ kills it. If $i=6$, division kills
the first term and sends the second to
$-x_2^2e_2$, which $B$ kills.
This proves both annihilation assertions.
The construction requires $q$ and $o$ to
be distinct free generators, as they are here.
No Galois-equivariance of $\mathcal R$ is needed.
\end{proof}

\begin{proposition}[Nonlifting in the two quotients]
\leavevmode\clubpenalty=10000\relax\label{prop-cubic-quotient-obstruction}\ignorespaces
The obstruction $\mathcal T$ in
Theorem~\ref{thm-cubic-family} vanishes on any
member admitting a global lift to $N/N''$
or $N/\gamma_3(I_{Q_c})$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-127}\ignorespaces
Let $K_0$ denote either subgroup, and write
$D_0$ for its image in $L_4$ from
Lemma~\ref{lem-cubic-quotient-relations}.
A proposed section of $N/K_0$ has a genuine
class-three projection because
$K_0\subset\gamma_4N$.
After geometric conjugation, represent it
above the chosen class-two cocycle.
The whole-fiber comparison in
Lemma~\ref{lem-cubic-gluing} applies.
Its degree-three inertia deformation at
seventeen is zero. If its degree-three
Frobenius deformation is $z(F)$, then
\begin{equation}\label{eq-cubic-quotient-fibre}
                    Q_0(\overline{z(F)})=\mathcal T(\bar r).
\end{equation}
Here $Q_0$ is the quotient by the common
noise in Proposition~\ref{prop-cubic-common-map}.

Project the proposed section to
$N/(K_0\gamma_5N)$. Its remaining inertia
deformation is $k_4\in L_4/D_0$.
The tame relation at the norm-$289$ place,
for the full tangent-$17$ reference, gives
\begin{equation}\label{eq-cubic-quotient-tame}
                 (\Phi_4-289)k_4
                    =289\,\pi_0[o,z(F)]\quad\text{in }L_4/D_0.
\end{equation}
The calculation is the central commutator
calculation of
Proposition~\ref{prop-cubic-class-four-necessity},
now made after the quotient map $\pi_0$.
Proposition~\ref{prop-cubic-homology-action}
gives $\Phi_H=1$ modulo three; hence its
ordinary degree-four action is also one
modulo three. The left side of
\eqref{eq-cubic-quotient-tame} vanishes
modulo three. The map $\mathcal R$ of
Lemma~\ref{lem-cubic-quotient-left-inverse}
descends through $D_0$ and left-inverts
$\ad(o)$. Applying it gives
$\overline{z(F)}=0$.
Equation~\eqref{eq-cubic-quotient-fibre}
proves the assertion.

Equivalently, the complete quotient detector
is $Q_0\mathcal R$. Its pullback by $\ad(o)$
is exactly $Q_0$. Thus it preserves the
whole rank-$24$ common map, its restriction to
$R/3R$ of rank eight, and the
individual functional of value two.
\end{proof}

\section*{Boundary classes over finite fields}
\addcontentsline{toc}{section}{Boundary classes over finite fields}
\section{Point sections on a proper Fermat curve}

We determine how much information a single-prime quotient of the arithmetic fundamental group retains about a boundary point. Grothendieck asks, in cote~149, scans~35--36,
whether the prime-to-characteristic pointed-cover information can
force two points to coincide \citep[cote~149, scans~35--36 (his pp.~17--18)]{GrothCote149}.
For the covering condition see Proposition~\ref{prop-charp-covering}.
Over finite fields Theorem~\ref{thm-charp-finite} separates all
points of a proper hyperbolic curve when the retained primes are
large for its Jacobian, in particular when all primes away from
the characteristic are retained. Here we follow
\cite[part on boundary classes over finite fields]{IIIBCubicTower}
and keep only the geometric prime three. On a proper Fermat curve
even the distinction between two coordinate lines can disappear
in the first three nilpotent quotients.

Let $k=\F_Q$, and let $n\geq3$ be prime to $\operatorname{char}k$.
Write
\[
 C_n:\ X^n+Y^n+Z^n=0,\qquad
 S_n=C_n\cap\{XYZ=0\}.
\]
The word \emph{boundary} denotes the distinguished set $S_n$ on
the proper curve. Its points give ordinary point sections of
$C_n$; no puncture or tangential base point is involved.
The three coordinate components of $S_n$ are its intersections
with $X=0$, $Y=0$, and $Z=0$.

Assume henceforth that $\operatorname{char}k\nmid3n$.
For a geometric base point, put
$N_n=\pi_1(C_{n,\bar k})^{\mathrm{pro}\text{-}3}$ and denote by
$\Pi_n$ the arithmetic fundamental group with this geometric
kernel. Thus
\begin{equation}\label{eq-ff-arithmetic-extension}
 1\longrightarrow N_n\longrightarrow\Pi_n
 \longrightarrow G_k\longrightarrow1,
 \qquad G_k=\Gal(\bar k/k)\simeq\widehat{\Z}.
\end{equation}
Let $\operatorname{Sec}_3(C_n/k)$ be its continuous sections modulo
conjugation by $N_n$. The point-section map is
$j_{n,3}:C_n(k)\to\operatorname{Sec}_3(C_n/k)$.
Changing the geometric base point changes these objects by their
canonical identifications. The arithmetic group in
\eqref{eq-ff-arithmetic-extension} is the full $G_k$.

\begin{theorem}[Boundary separation and fibers]
\leavevmode\clubpenalty=10000\relax\label{thm-ff-main-boundary}\ignorespaces
Let $k=\F_Q$, $n\geq3$, and $\operatorname{char}k\nmid3n$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Two $k$-rational boundary points on different coordinate
components have different images under $j_{n,3}$.
\item Suppose $S_n(k)\ne\varnothing$, and put $d=\gcd(n,Q-1)$.
Each coordinate component has $d$ rational points. After identifying
it with a torsor under $\mu_d(k)$, every fiber of $j_{n,3}$ on it
is a coset of one subgroup $\mu_h(k)$, where $h\mid d$ and
$3\nmid h$. The same $h$ works for all three components.
There are exactly $3d/h$ boundary section classes. If $3\mid n$,
then $h=1$.
\item If $n=a\geq5$ is prime, then $Q\not\equiv1\pmod a$
gives precisely three rational boundary points with distinct
classes. If $Q\equiv1\pmod a$, either all $3a$ boundary classes
are distinct or each coordinate component is one fiber.
\item For each fixed odd $n\geq3$ with $3\nmid n$, the set of rational primes
\[
 \{q:q\nmid3n,\ \gcd(n,q-1)=1\}
\]
has natural density
\[
 \prod_{p\mid n}\frac{p-2}{p-1}.
\]
At every such prime the boundary map is injective.
For any $n\geq3$ divisible by three, it is injective
at every good prime $q\nmid3n$.
\end{enumerate}
\end{theorem}

Thus the sufficient injectivity sets for exponents five and seven
have densities $3/4$ and $5/6$. Part~(iv) does not compute the
density of \emph{all} injectivity primes when $3\nmid n$.
Part~(iii) is a dichotomy, and makes no choice between its two
branches over a split field. In the terminology of Grothendieck's
question, this is a fixed-prime boundary theorem; it does not
assert point separation for all ordinary points of a general curve.

For a pro-three group $N$, let
$\gamma_1N=N$ and
$\gamma_{r+1}N=\overline{[N,\gamma_rN]}$ be the closed ordinary
lower-central series. These are the lower-central terms, rather
than the terms of the lower exponent-three series. The quotient
$N/\gamma_4N$ has nilpotency class at most three.

\begin{theorem}[The quintic at class three]
\leavevmode\clubpenalty=10000\relax\label{thm-ff-main-depth}\ignorespaces
Let $q\ne3,5$ be a rational prime with $q\equiv1\pmod5$.
Let $B$ be the smooth proper model of $v^2+v=u^5$, and let
$A=\Jac(B)$ over $\F_q$. Suppose arithmetic Frobenius on $A[3]$
has order twenty. For $C_5/\F_q$, use the point
$b=(0:-1:1)$ to split \eqref{eq-ff-arithmetic-extension} and
define its action on $N=N_5$. Then
\[
 H^1_{\cts}(G_{\F_q},N/\gamma_4N)=\{1\}.
\]
Every section of this class-three extension is geometrically
conjugate to the point section of $b$. The point-section map is
constant in this quotient and in every finite Galois-stable
quotient of $N_5$ of nilpotency class at most three.

The set of primes satisfying these hypotheses has natural density
$1/10$ among all rational primes. It contains $11$, and
$C_5(\F_{11})$ consists of its fifteen coordinate points. \end{theorem} \sourcecredit{For the method and comparisons see \citet[Theorem~5.11]{fer-Pal2011}; \citet[Theorem~5.2]{fer-Pal2014}; \citet[Expos\'e~X, \S2 and Corollaries~3.9--3.10;
Expos\'e~XII, Theorem~5.1]{SGA1}; \citet[Lemma~1.7, p.~144]{SaidiTamagawa2009}; \citet[equation~(1.b) and Lemma~2.1]{fer-DavisPriesWickelgren2024}; \citet[Theorem~A]{fer-Steklov2026}; \citet[Remark~10(i), pp.~742--743]{fer-Hoshi2009}.} Theorems~\ref{thm-ff-main-boundary} and \ref{thm-ff-main-depth}
together give an explicit limitation on finite nilpotent tests:
at these quintic primes, a finite Galois-stable quotient of $N_5$
that separates points on different coordinate lines has nilpotency
class at least four. Whether class four suffices is a separate question.

\subsection{Known inputs and the new conclusions}

\citet[Theorem~5.11]{fer-Pal2011} identifies the fixed points of a
faithful cyclic action of prime order on a smooth projective
complex curve of positive genus with the geometric conjugacy
classes of splittings of its completed action extension;
\citet[Theorem~5.2]{fer-Pal2014} gives another proof of this
prime-order case. We use
only his cyclic order-three case. Smooth proper specialization
and its functoriality come from
\citet[Expos\'e~X, \S2 and Corollaries~3.9--3.10;
Expos\'e~XII, Theorem~5.1]{SGA1}. Applying the normalizing
transposition to P\'al's fixed-point description obstructs a
splitting for the full coordinate symmetric group. The resulting
boundary separation and the fiber classification are the
conclusions developed here.

The arithmetic centralizer vanishing needed for this argument is
already contained, for hyperbolic curves, in
\citet[Lemma~1.7, p.~144]{SaidiTamagawa2009}. We give the short
cover-and-Jacobian argument in the precise form including genus
one. Their cofinite-prime almost-injectivity result, Corollary~1.11(iii),
has different hypotheses from a singleton retained prime and
does not imply Theorem~\ref{thm-ff-main-boundary}.
The coordinate divisor torsion used below is classical; its
uniform exact-order form is proved in the course of the argument,
with its source comparison recorded there.

The class-two surface relation used later is standard and appears
in the Fermat setting in \citet[equation~(1.b) and Lemma~2.1]{fer-DavisPriesWickelgren2024}.
Theorem~\ref{thm-ff-main-depth} combines the integral three-quotient
decomposition of the quintic Jacobian with its residual Frobenius
action. For comparison, \citet[Theorem~A]{fer-Steklov2026}
proves that every full-group Selmer section of the affine
Fermat curve over $\Q$, at prime exponent at least seven,
is cuspidal. That theorem imposes local point-or-cusp
conditions over all completions of a number field.
The present conclusions concern proper curves over finite
fields and a single geometric prime.
Among recent AI-produced work, the preprint
\citet[Theorem~1.1]{fer-OpenAI2026Padic} formulates a
bijectivity theorem for full-group sections of proper
hyperbolic curves over finite extensions of $\Q_p$.
That local-field statement concerns a different completion
and does not determine the same-component finite-field
fibers considered here.

An example communicated by Akio Tamagawa and reported in
\citet[Remark~10(i), pp.~742--743]{fer-Hoshi2009} produces
single-prime point collisions after an appropriate extension of
the constant field. Proposition~\ref{prop-ff-constant-extension}
shows why that mechanism by itself does not give new boundary
collisions for exponents five and seven. Propositions~\ref{prop-ff-diagonal-twist} and \ref{prop-ff-diagonal-centralizer}
give two further exact limitations on diagonal constructions.

\subsection{Proof overview}

The first difficulty is that abelian information usually sees no
difference between Fermat boundary points: their divisor
differences have order dividing the exponent. Over a finite field,
however, an invariant pro-three path between two rational points
is unique. Equality of their section classes therefore makes
finite automorphisms preserving that class lift coherently to
the geometric action extension. A hypothetical equality across
coordinate lines would produce a splitting of the full symmetric
group. Restriction to its normal subgroup of order three,
followed by P\'al's theorem, contradicts the action of the
transposition on the two possible fixed points. The coordinate
diagonal group then makes each remaining fiber a coset. When
three divides the exponent, the exact divisor order separates
even the points on the same component.

For the second theorem, three degree-five maps to $B$ decompose
the quintic's three-adic first homology integrally. An order-twenty
residual Frobenius has eigenvalue exponents $1,3,7,9$ modulo
twenty. No sum of one, two or three of them is zero. Consequently
Frobenius minus the identity is invertible on the first three
ordinary lower-central grades. A continuous cocycle for the
full procyclic Galois group is killed one central layer at a time.
The count at eleven supplies an element of order twenty; the
polarization gives the matching global upper bound. Chebotarev
then gives the density. None of these steps requires a
torsion-free assertion for the integral lower-central grades.

\section{The boundary fibers and their density}

This section determines the possible fibers left after separation
of the three coordinate components.

\begin{lemma}[Rational boundary points]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-boundary-count}\ignorespaces
Put $d=\gcd(n,Q-1)$. If $S_n(\F_Q)$ is nonempty, each of its
three coordinate components is a torsor under $\mu_d(\F_Q)$
and has $d$ elements. For odd $n$ it is always nonempty.
For even $n$, when the characteristic is prime to $n$, it is
nonempty if and only if $(Q-1)/d$ is even.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-128}\ignorespaces
On $X=0$ the points are $(0:u:1)$ with $u^n=-1$.
In the cyclic group $\F_Q^\times$, the kernel of the $n$th-power
map is $\mu_d(\F_Q)$ and its image has order $(Q-1)/d$.
Every nonempty fiber is a torsor under that kernel. Permuting
coordinates gives the other two components. For odd $n$,
$u=-1$ is a solution. For even $n$ the characteristic is odd,
and $-1$ belongs to the image precisely when its order two
divides $(Q-1)/d$.
\end{proof}

\begin{lemma}[Exact coordinate divisor order]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-exact-divisor-order}\ignorespaces
Let $K$ be algebraically closed of characteristic prime to $n\geq3$.
For two distinct points $P,R\in S_n(K)$, the class $[P-R]$
in $\Jac(C_n)(K)$ has exact order $n$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-129}\ignorespaces
At a coordinate point $P=(0:u:1)$, $u^n=-1$, the line
$L=Y-uZ$ meets the curve only at $P$, with intersection
multiplicity $n$. Every coordinate point has this property,
by coordinate permutation. A ratio of two such linear forms
therefore has divisor $nP-nR$, so the order divides $n$.

We prove the small-pole fact needed to exclude a proper divisor
of $n$. The complement of $P$ is the affine chart $L\ne0$.
On it put $x=X/L$ and $z=Z/L$. Its coordinate ring is
\[
 K[x,z]/\bigl(x^n+(1+uz)^n+z^n\bigr).
\]
The line intersection above gives $\operatorname{ord}_P(L)=n$,
whereas $\operatorname{ord}_P(X)=1$ and $Z$ is a unit.
Thus $x$ has pole order $n-1$ and $z$ has pole order $n$.
Because the displayed relation is monic in $x$ of degree $n$,
every regular function on $C_n\setminus\{P\}$ has a unique
expression
$\sum_{i=0}^{n-1}a_i(z)x^i$, with $a_i\in K[z]$.
The pole orders of its monomials are $jn+i(n-1)$.
Two such orders coincide only if $n\mid i-i'$, hence only
for the same $i$ and $j$. The leading pole cannot cancel.
Every nonconstant function regular off $P$ consequently has
pole order at least $n-1$.

If $[P-R]$ had order $m<n$, then $m\mid n$, so
$m\leq n/2<n-1$. A function with divisor $mR-mP$ would
contradict this pole bound. Coordinate permutation allows
any boundary point to serve as $P$, completing the proof.
\end{proof}

The divisor torsion in Lemma~\ref{lem-ff-exact-divisor-order}
is a classical Fermat-curve fact. We include the argument to
specify its all-characteristic, composite-exponent form.
The characteristic-zero special case for a designated pair
is recorded in the Stacks Project, Exercise~0G17
\citep[Tag~0G17]{fer-Stacks}; its stated nontriviality and
$n$-torsion immediately give exact order when $n$ is prime.
The boundary torsion theorem is attributed to Rohrlich in
\citet[p.~191]{fer-Coleman1986}. Neither that torsion assertion
nor its use as an abelian input is a main novelty here.

\begin{lemma}[Finite-field Kummer separation]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-kummer-boundary}\ignorespaces
If $3\mid n$, the point-section map is injective on all of
$S_n(\F_Q)$. If $3\nmid n$, all rational boundary points
have the same image in the geometrically pro-three abelian
quotient of the arithmetic fundamental group. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~9.1]{MilneJacobian}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-130}\ignorespaces
For an abelian variety $J$ over a finite field, the kernel of
the three-adic Kummer map on $J(k)$ is its subgroup of order
prime to three. Indeed, zero Kummer class implies divisibility
by $3^r$ in $J(k)$ for every $r$, by the Kummer sequence
for multiplication by $3^r$. In the finite group $J(k)$ this
intersection is exactly its prime-to-three subgroup. Conversely,
multiplication by three is bijective on that subgroup, so a
point in it has a compatible sequence of rational divisions,
giving zero Kummer cocycle.

Take $J=\Jac(C_n)$. The difference of the abelian point-section
classes of $P,R$ is the Kummer class of $[P-R]$: this follows
by pulling back the multiplication covers of $J$ along the
Abel--Jacobi map, whose fundamental-group abelianization is
the Jacobian comparison \citep[Proposition~9.1]{MilneJacobian}.
If $P\ne R$ are boundary points, Lemma~\ref{lem-ff-exact-divisor-order}
gives exact order $n$. Its three-primary part is nonzero
precisely when $3\mid n$. In that case the abelian section
classes already differ. In the other case their differences
have zero Kummer class.
\end{proof}
\begin{proof}[A geometric proof of the first assertion]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-131}\ignorespaces
Suppose $3\mid n$. Distinct components are separated by
Proposition~\ref{prop-ff-different-components}. For two points
$P,R$ on $X=0$, adjoin a primitive cube root $\omega$ to
the finite base field. Equality of their section classes
persists under this restriction. The order-three
automorphism $\alpha(X:Y:Z)=(\omega X:Y:Z)$ fixes precisely
the boundary component $X=0$: its other projective fixed
point $(1:0:0)$ is not on the curve.

At either fixed rational point, the geometric stabilizer
lift of $\langle\alpha\rangle$ commutes with its arithmetic
point section. If these point sections are conjugate,
conjugate them to be equal. Their stabilizer lifts then
coincide, since the quotient of two lifts over the same
automorphism belongs to the trivial centralizer of
Lemma~\ref{lem-ff-arithmetic-centralizer}.
P\'al's fixed-point bijection forces $P=R$.
Its specialization applies exactly as in
Lemma~\ref{lem-ff-symmetric-nonsplit}: the diagonal action
extends over the smooth Fermat family, and its fixed
component has equation $u^n=-1$, finite \emph{étale}
over the chosen strictly henselian trait.
Coordinate permutation gives the other components.
\end{proof}

\begin{proposition}[Cosets and the prime-exponent dichotomy]
\leavevmode\clubpenalty=10000\relax\label{prop-ff-boundary-cosets}\ignorespaces
When $S_n(k)$ is nonempty, its fibers have the form and
cardinality stated in Theorem~\ref{thm-ff-main-boundary}\textup{(ii)}.
Its prime-exponent special case is exactly
Theorem~\ref{thm-ff-main-boundary}\textup{(iii)}.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-132}\ignorespaces
Fix a point $(0:u:1)$ on the first component and identify the
component with $\mu_d(k)$ by $\eta\mapsto(0:u\eta:1)$.
The coordinate automorphism $(X:Y:Z)\mapsto(X:\eta Y:Z)$
acts by translation in this identification and acts on section
classes. Equality of section classes is therefore a
translation-invariant equivalence relation on the cyclic
group $\mu_d(k)$.

For completeness, let $H$ be the class containing the identity.
If $x,y\in H$, translation by $x^{-1}$ gives $1\sim x^{-1}y$.
Thus $H$ is a subgroup. Translation also shows that every
class is a coset of $H$. Write $|H|=h\mid d$.
Coordinate permutations identify the three equivalence
relations, so their subgroup orders agree. By
Proposition~\ref{prop-ff-different-components}, no class meets
two different components. Hence the total number of classes
is $3d/h$.

If $3\mid n$, Lemma~\ref{lem-ff-kummer-boundary} gives $h=1$.
If $3\nmid n$, then $h\mid d\mid n$ gives $3\nmid h$.
For a prime exponent $a\geq5$, $d$ is one or $a$ according
as $Q\not\equiv1$ or $Q\equiv1\pmod a$.
In the first case all three classes are distinct. In the
second, the only possible values of $h$ are one and $a$.
\end{proof}

\begin{corollary}[A sufficient set of primes]
\leavevmode\clubpenalty=10000\relax\label{cor-ff-injectivity-density}\ignorespaces
For fixed odd $n$ prime to three, the sufficient injectivity
set in Theorem~\ref{thm-ff-main-boundary}\textup{(iv)} has
the natural density stated there.
\end{corollary} \sourcecredit{The inputs are \citet[Definition~8.30, Theorem~8.31 and Example~8.34,
pp.~147--148]{fer-MilneANT2020}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-133}\ignorespaces
Let $R=\prod_{p\mid n}p$. For a prime $q\nmid3n$,
$\gcd(n,q-1)=1$ is equivalent to $q\not\equiv1\pmod p$
for every $p\mid n$. Among the $p-1$ invertible residues
modulo $p$, exactly $p-2$ are allowed. The Chinese remainder
theorem gives $\prod_{p\mid n}(p-2)$ allowed invertible
residues modulo $R$, out of $\prod_{p\mid n}(p-1)$.
Equidistribution in these residue classes, in its natural-density
form, follows from the cyclotomic case of Chebotarev
\citep[Definition~8.30, Theorem~8.31 and Example~8.34,
pp.~147--148]{fer-MilneANT2020}.
The removal of finitely many primes has no effect. At an
allowed prime $d=1$, so Lemma~\ref{lem-ff-boundary-count}
and Proposition~\ref{prop-ff-different-components} prove
injectivity. For $3\mid n$, Lemma~\ref{lem-ff-kummer-boundary}
gives the asserted conclusion at every good prime.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ff-main-boundary}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-134}\ignorespaces
Part~(i) is Proposition~\ref{prop-ff-different-components}.
Lemma~\ref{lem-ff-boundary-count} and
Proposition~\ref{prop-ff-boundary-cosets} prove parts~(ii)
and~(iii). Corollary~\ref{cor-ff-injectivity-density} and
Lemma~\ref{lem-ff-kummer-boundary} prove part~(iv).
\end{proof}

\begin{lemma}[Finite detection of a section inequality]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-finite-detection}\ignorespaces
Two nonconjugate sections of \eqref{eq-ff-arithmetic-extension}
remain nonconjugate in some finite characteristic geometric
quotient of $N_n$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-135}\ignorespaces
For an open characteristic subgroup $U\subset N_n$, let
$K_U\subset N_n$ be the set of elements conjugating the two
sections modulo $U$. It is closed. If every finite quotient
made them conjugate, every $K_U$ would be nonempty. For
finitely many such subgroups, the corresponding set for their
intersection is contained in all their $K_U$. These closed
sets would have the finite intersection property in compact
$N_n$. An element in their intersection would conjugate the
sections in every quotient, and hence in $\Pi_n$, a contradiction.
\end{proof}

\section{Restrictions on diagonal constructions}

This section identifies what finite diagonal symmetries can and
cannot contribute to the unresolved same-component fibers.

The automorphism-kernel assertion in the next lemma is the standard
Frattini result of Dixon, du Sautoy, Mann and Segal
\citep[Proposition~5.5, p.~91; see also Theorem~5.3,
pp.~89--90]{fer-DDMS1999}. The passage to outer automorphisms is the
closed inner-automorphism quotient explained in the proof. The lemma
therefore supplies a familiar group-theoretic input to the point-section
argument, without a new-priority claim for that input.

\begin{lemma}[The Frattini kernel]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-frattini-kernel}\ignorespaces
For a finitely generated pro-$\ell$ group $M$, put
$\Phi(M)=\overline{M^\ell[M,M]}$. The kernels of
\[
 \Aut(M)\longrightarrow\Aut(M/\Phi(M)),\qquad
 \Out(M)\longrightarrow\Aut(M/\Phi(M))
\]
are pro-$\ell$ groups. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~5.5, p.~91; see also Theorem~5.3, pp.~89--90]{fer-DDMS1999}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-136}\ignorespaces
First let $P$ be a finite $\ell$-group. A proper subgroup
$H$ is strictly smaller than its normalizer. To see this,
let $H$ act on the left cosets $P/H$. Each nontrivial
orbit has size divisible by $\ell$, and $|P:H|$ is
divisible by $\ell$. The number of fixed cosets is thus
divisible by $\ell$ and is positive. It equals
$|N_P(H):H|$, so it is at least $\ell$.
Consequently a maximal proper subgroup is normal and has
index $\ell$. The intersection of these maximal subgroups
is $P^\ell[P,P]$: the inclusion in every maximal subgroup
is immediate, and the reverse inclusion follows by taking
the inverse images of all hyperplanes in the elementary
abelian quotient $P/P^\ell[P,P]$.

Choose a basis of $P/\Phi(P)$ of size $d$. Every ordered
lift of this basis generates $P$, since otherwise it lies
in a maximal subgroup. There are $|\Phi(P)|^d$ such lifts.
The automorphism kernel acts freely on this set, because
an automorphism fixing a generating tuple is the identity.
Its order therefore divides this $\ell$-power.

For $M$, use its cofinal open characteristic subgroups,
whose existence was explained in
Lemma~\ref{lem-ff-arithmetic-centralizer}. In each finite
characteristic quotient the image of $\Phi(M)$ is the
Frattini subgroup. An automorphism in the stated kernel
therefore maps into the finite kernel just proved to be
an $\ell$-group. These maps separate automorphisms. The
kernel is a closed inverse-limit subgroup of the product
of those finite $\ell$-groups, hence is pro-$\ell$.
Inner automorphisms form the compact, and thus closed,
image of $M/Z(M)$ in this kernel. Passing to their quotient
gives the outer-automorphism assertion.
\end{proof}

\begin{proposition}[A residual criterion for coincident point classes]
\leavevmode\clubpenalty=10000\relax\label{prop-ff-residual-trivial-action}\ignorespaces
Let $C/k$ be a proper geometrically connected curve with
$b\in C(k)$ and finitely generated geometric pro-$\ell$
fundamental group $M$. Let $\alpha$ be a $k$-automorphism
of finite order $r$ prime to $\ell$. If it acts trivially
on $M/\Phi(M)$, then $b$ and $\alpha(b)$ have the same
geometrically pro-$\ell$ point-section class.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-137}\ignorespaces
The outer action of $\alpha$ has order dividing $r$ and
belongs to the pro-$\ell$ kernel of
Lemma~\ref{lem-ff-frattini-kernel}. It is therefore trivial.
Form the relative action extension $E$ with its full quotient
$\langle\alpha\rangle=C_r$. Every coset has a representative
centralizing $M$: correct its inner conjugation action by
an element of $M$. Hence $L=Z_E(M)$ surjects onto $C_r$
with kernel $Z(M)$.

This group $L$ is abelian. Indeed, a lift $e$ of a generator,
together with its central kernel, generates $L$. Its
$r$th power belongs to $Z(M)$. The $r$th-power map is an
automorphism of the abelian pro-$\ell$ group $Z(M)$,
so there is a unique $z\in Z(M)$ with $z^r=e^{-r}$.
The element $ze$ has order $r$ and maps to the chosen
generator. Any other such element differs by an
$r$-torsion element of $Z(M)$ and is therefore equal.
Thus the complement in $L$ is unique.

Use $b$ to define the Galois action on the path extension.
It preserves $L$ and this unique complement, and acts
trivially on $C_r$ because $\alpha$ is over $k$.
It therefore fixes the complement pointwise. In particular
there is a fixed path from $b$ to $\alpha(b)$, which is
the desired equality of section classes. The path-cocycle
criterion used in Lemma~\ref{lem-ff-invariant-finite-action}
does not need centralizer vanishing for this existence
implication. No assertion that $Z(M)$ vanishes is used here.
\end{proof}

\begin{proposition}[The boundary under constant extension]
\leavevmode\clubpenalty=10000\relax\label{prop-ff-constant-extension}\ignorespaces
Let $a\in\{5,7\}$, let $k=\F_Q$ have characteristic prime
to $3a$, and let $N=\pi_1(C_{a,\bar k})^{\mathrm{pro}\text{-}3}$.
Suppose $k'=\F_{Q^t}$ makes the outer image of $G_{k'}$
in $\Out(N)$ pro-three. Then
\[
 \operatorname{ord}_a(Q^t)=
 \begin{cases}1,&a=5,\\1\text{ or }3,&a=7.\end{cases}
\]
A further finite extension of $k'$ of degree prime to
three adds no coordinate boundary points of $C_a$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-138}\ignorespaces
The diagonal group $H=(\mu_a)^2$ acts faithfully on
$N/\Phi(N)$. We prove this rather than presuming that
faithfulness on the curve implies residual faithfulness.
For a nonidentity $\eta\in H$, the quotient map
$f:C_a\to C_a/\langle\eta\rangle$ has degree $a$.
Riemann--Hurwitz with nonnegative different gives
$2g(C_a)-2\geq a(2g(C_a/\langle\eta\rangle)-2)$.
Since $g(C_a)>1$ and $a>1$, the quotient genus is strictly
smaller.

On divisor classes,
$f_*f^*=[a]$ and $f^*f_*=\sum_{j=0}^{a-1}\eta^j$.
At a ramified point the sum counts its stabilizer
multiplicity, so these identities hold there as well.
On rational three-adic Tate modules they identify the
invariants under $\eta$ with the image of the quotient
Jacobian: for an invariant $v$,
$v=a^{-1}f^*f_*v$. Their dimension is twice the quotient
genus, hence is smaller than $2g(C_a)$. Thus $\eta$ acts
nontrivially on the rational Tate module. Were its integral
matrix trivial modulo three, it would lie in the principal
congruence subgroup of $\mathrm{GL}_{2g}(\Z_3)$.
That subgroup is pro-three, as its successive congruence
quotients are three-groups. It has no nonidentity element
of order five or seven. This proves residual faithfulness.

The residual Frobenius matrix for $k'$ has three-power
order by the hypothesis. Its conjugation on the faithful
diagonal subgroup raises root-of-unity coordinates to
the $Q^t$th power. This conjugation has exact order
$d=\operatorname{ord}_a(Q^t)$, so $d$ is a power of three.
As $d\mid a-1$, it is one for $a=5$ and one or three
for $a=7$.

For odd $a$, every coordinate point has its nonzero
coordinate ratio of the form $-\zeta$, $\zeta\in\mu_a$.
Their common field of definition over $k'$ is therefore
$k'(\mu_a)$ of degree $d$. An extension of degree $u$
prime to three changes this order to $d/\gcd(d,u)=d$.
For prime $a$, a component has either one rational
coordinate point or all $a$: any new nontrivial $a$th
root generates $\mu_a$. No new coordinate point is gained.
\end{proof}

Tamagawa's example in \citet[Remark~10(i)]{fer-Hoshi2009}
uses a further constant extension supplying new ordinary
points. Proposition~\ref{prop-ff-constant-extension} says
that those new points cannot be coordinate boundary points
in this situation. Arithmetic conjugacy and geometric
conjugacy of sections agree here: an arithmetic conjugator
with image $g\in G_k$ can be multiplied by $s(g)^{-1}$
to make it geometric, since the image of $s$ is abelian.

\begin{proposition}[A diagonal twist cannot remove the residual action]
\leavevmode\clubpenalty=10000\relax\label{prop-ff-diagonal-twist}\ignorespaces
Let $a\in\{5,7\}$, let $k=\F_Q$ have characteristic prime
to $3a$, and suppose $\mu_a\subset k$. Fix a primitive
$a$th root $\zeta$, put
$N=\pi_1(C_{a,\bar k})^{\mathrm{pro}\text{-}3}$, and set
\[
 \delta(X:Y:Z)=(\zeta^rX:\zeta^sY:Z).
\]
If $\delta^{-1}F$ has three-power order on $N/\Phi(N)$,
where $F$ is arithmetic Frobenius, then $r=s=0\pmod a$.
In particular a nonidentity such twist cannot generate
a pro-three closed subgroup of $\Out(N)$.
\end{proposition}
\sourcecredit{The preceding source comparison uses \citet[Remark~10(i)]{fer-Hoshi2009}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-139}\ignorespaces
Because $\delta$ is defined over $k$, it commutes with
Frobenius on the canonical abelian residual representation.
The three maps in Lemma~\ref{lem-ff-cyclic-quotients}
have $u$-coordinate weights
\[
 w_Z=r+s,\qquad w_X=s-2r,\qquad w_Y=r-2s\pmod a.
\]
Their pushforwards onto $J_a[3]$ are surjective, since
$f_{i,*}f_i^*=[a]$ and $a$ is invertible on three-torsion.
They intertwine $\delta$ with $\beta^{w_i}$ and $F$
with the same Frobenius on $J_a[3]$.
By Lemma~\ref{lem-ff-cyclic-quotients}, this is a line
over $\F_{3^{a-1}}$, and Frobenius is a scalar $B$
because it commutes with $\beta$. The three quotient
actions of $\delta^{-1}F$ are the scalars
$B\beta^{-w_i}$. If they have three-power order, each
is one, since $\F_{3^{a-1}}^\times$ has order prime
to three. Thus all three weights agree modulo $a$.
Subtracting $w_X$ and $w_Y$ from $w_Z$ gives
$3r=3s=0\pmod a$, hence $r=s=0$. A pro-three outer
subgroup has three-group image on every finite canonical
residual representation, proving the last assertion.
\end{proof}

\begin{lemma}[The integral degree-two surface grade]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-surface-grade}\ignorespaces
For the geometric pro-three fundamental group $N$ of a
smooth proper geometrically connected curve of genus
$g\geq1$ in characteristic different from three,
put $V=N^{\mathrm{ab}}$.
With a symplectic basis $e_i,f_i$ of $V$ and
$\omega=\sum_{i=1}^g e_i\wedge f_i$, there is a natural
identification
\[
 \gamma_2N/\gamma_3N
 \simeq\bigwedge^2V/\Z_3\omega.
\]
The vector $\omega$ is primitive and is fixed by geometric
automorphisms of the curve. \end{lemma} \sourcecredit{The inputs are \citet[Expos\'e~X, Corollary~3.10; Expos\'e~XII,
Theorem~5.1]{SGA1}; \citet[equation~(1.b), Lemma~2.1]{fer-DavisPriesWickelgren2024}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-140}\ignorespaces
The surface presentation follows from
\citet[Expos\'e~X, Corollary~3.10; Expos\'e~XII,
Theorem~5.1]{SGA1}. We spell out its integral class-two
consequence; the same cup-dual relation is described in
\citet[equation~(1.b), Lemma~2.1]{fer-DavisPriesWickelgren2024}.

For a free $\Z_3$-module $V$, the free class-two pro-three
group has underlying coordinates $V\oplus\bigwedge^2V$
and multiplication
\[
 (v,u)(w,z)=(v+w,u+z+\tfrac12v\wedge w).
\]
For the convention $[x,y]=xyx^{-1}y^{-1}$, its commutator
is $(0,v\wedge w)$. To verify the universal assertion,
choose elements $x_1,\ldots,x_d$ in any class-two
pro-three group. If $u=\sum_{i<j}u_{ij}e_i\wedge e_j$,
the required homomorphism is
\[
 (v,u)\longmapsto
 x_1^{v_1}\cdots x_d^{v_d}
 \prod_{i<j}[x_i,x_j]^{u_{ij}-v_iv_j/2}.
\]
Continuous three-adic powers exist in a pro-three group.
Commuting the factors in two ordered products contributes
$[x_i,x_j]^{-v_jw_i}$ for $i<j$, and substitution gives
exactly the displayed multiplication. The homomorphism
is unique because the coordinate group is topologically
generated by its basis elements and their commutators.

The surface relation $\prod_i[a_i,b_i]=1$ maps to the
central vector $\omega$. Factoring by the closed subgroup
it generates gives the asserted grade. One coordinate
of $\omega$ is one, so it is primitive. Its interpretation
as the dual of the intersection pairing makes the
description natural, and an automorphism of the geometric
curve preserves its fundamental class, hence $\omega$.
\end{proof}

The following lemma is the profinite Schur--Zassenhaus theorem in the
case of a pro-three kernel and a finite quotient of order prime to three.
An exact human-source formulation is
\citet[Theorem~13.26, pp.~335--336]{fer-Kuhlmann2011Chapter13}:
the normal subgroup is prosolvable and its order is relatively prime
to its index. The source proof also gives conjugacy by the normal
subgroup. Its application to complements in a semidirect product is
the nonabelian cohomology assertion below. We give the explicit averaging and compactness proof to fix the continuous interpretation.

\begin{lemma}[Coprime complements and fixed lifts]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-coprime-lifts}\ignorespaces
An extension of a finite group $H$ of order prime to three
by a pro-three group $P$ has a complement, and all its
complements are conjugate by $P$. In particular, for a
continuous action of $H$ on $P$,
$H^1(H,P)=\{1\}$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~13.26, pp.~335--336]{fer-Kuhlmann2011Chapter13}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-141}\ignorespaces
For a three-primary abelian $H$-module $M$, division by
$|H|$ is defined. If $z$ is a one-cocycle and
$S=\sum_h z(h)$, summing its cocycle identity gives
$S=|H|z(g)+gS$. Thus $z(g)=u-gu$ for
$u=|H|^{-1}S$. For a two-cocycle $f$, put
$B(g)=\sum_t f(g,t)$. Summing its identity gives
\[
 |H|f(g,h)=gB(h)-B(gh)+B(g).
\]
These explicit cochains give the degree-one and degree-two
vanishing needed below.

Suppose first that $P$ is finite, and induct on its order.
If $P\ne1$, the subgroup $M=\Omega_1Z(P)$ of central
elements killed by three is nonzero and characteristic,
so it is normal in the extension. By induction the
quotient by $M$ has a complement to $P/M$. Its inverse
image is an extension of $H$ by $M$, which splits by
the two-cocycle calculation. For two complements, first
conjugate their quotient images using induction. Their
images then agree, and both lie in the same extension
of $H$ by $M$. The one-cocycle calculation conjugates
one to the other by $M$.

For a pro-three kernel, consider all finite quotients
whose defining open normal subgroup lies in $P$.
Every finite family of compatibility conditions for
sections is satisfied by a complement in a common
finer quotient. Compactness of the product of the
finite choice sets yields compatible sections, hence
a continuous complement. For conjugacy, the sets of
elements of $P$ conjugating two fixed complements
modulo an open normal subgroup are closed and nonempty
by the finite case. They have the finite intersection
property, so compactness supplies a conjugator in $P$.
The assertion about nonabelian $H^1$ is its usual
description by complements in $P\rtimes H$.
\end{proof}

\begin{proposition}[A geometric diagonal centralizer]
\leavevmode\clubpenalty=10000\relax\label{prop-ff-diagonal-centralizer}\ignorespaces
Let $a\in\{5,7\}$ and let $C_a$ be over an algebraically
closed field of characteristic prime to $3a$. Put
$N=\pi_1(C_a)^{\mathrm{pro}\text{-}3}$,
$V=N^{\mathrm{ab}}$ and $H=(\mu_a)^2$, and keep the full quotient in the
relative action extension $1\to N\to E_H\to H\to1$.
Choose a complement $S\simeq H$, which exists by
Lemma~\ref{lem-ff-coprime-lifts}. With
$g=(a-1)(a-2)/2$ and $L_2=\gamma_2N/\gamma_3N$, one has
\[
 Z_N(S)\subset\gamma_2N,\qquad
 \frac{Z_N(S)}{Z_N(S)\cap\gamma_3N}
 \simeq L_2^H\simeq\Z_3^{g-1}.
\]
The ranks are five for $a=5$ and fourteen for $a=7$.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-142}\ignorespaces
After a finite unramified extension $R/\Z_3$ containing
$\mu_a$, the characters of $H$ on $V_R$ are
\[
 (i,j)\in(\Z/a\Z)^2,\qquad i\ne0,\quad j\ne0,\quad
 i+j\ne0,
\]
each with multiplicity one. To obtain this list in
characteristic zero, the holomorphic differential basis
$x^{i-1}y^{j-a}\,dx$, with $i,j\geq1$, $i+j\leq a-1$,
gives one half. Its regularity and independence follow
from the coordinate calculation in
Lemma~\ref{lem-ff-quintic-decomposition}, with $a$
in place of five; there are exactly $g$ forms.
Its complex conjugates give the negatives.
The halves are disjoint and exhaust the displayed
$(a-1)(a-2)=2g$ characters. Passing from cohomology to
homology negates this already negation-stable list.
Functorial smooth proper specialization of the Fermat
family, with its extending diagonal action, gives the
same list in every permitted characteristic. Because
$|H|$ is a unit, the character projectors are integral
over $R$, and each character module is free of rank one.

There is no trivial character, so $V^H=0$. The trivial
characters in $\bigwedge^2V_R$ correspond precisely to
unordered pairs $\{\chi,-\chi\}$. No character equals
its negative because $a$ is odd. There are $g$ such
pairs. Thus $(\bigwedge^2V)^H$ is free of rank $g$.
The vector $\omega$ from Lemma~\ref{lem-ff-surface-grade}
is invariant and primitive, also in this invariant
direct summand. Averaging is exact, so
\[
 L_2^H=(\bigwedge^2V)^H/\Z_3\omega
 \simeq\Z_3^{g-1}.
\]
Freeness and rank can equivalently be checked after
the faithfully flat extension to $R$.

The conjugation action of $S$ on a lower-central grade
is the canonical $H$-action, since inner conjugation
changes a weight-$r$ commutator only in weight at
least $r+1$. A member of $Z_N(S)$ has invariant image
in $V$, hence lies in $\gamma_2N$.
Conversely, lift $\bar x\in L_2^H$ to $x\in\gamma_2N$.
For $h\in H$, the elements $c_h=x^{-1}h(x)$ belong
to $\gamma_3N$ and form a continuous nonabelian cocycle.
By Lemma~\ref{lem-ff-coprime-lifts} there is
$u\in\gamma_3N$ with $c_h=u\,h(u)^{-1}$.
Then $h(xu)=xc_hh(u)=xu$, so $xu$ belongs to $Z_N(S)$
and maps to $\bar x$. This proves surjectivity onto
$L_2^H$; its kernel is exactly $Z_N(S)\cap\gamma_3N$.
For $g=6,15$ the stated ranks follow.
\end{proof}

\section{Frobenius and the first three lower-central layers}

This section proves the class-three theorem by reducing its
cohomology to explicit eigenvalues on the Jacobian.

\begin{lemma}[Three quotient curves]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-cyclic-quotients}\ignorespaces
Let $a\in\{5,7\}$ and let the characteristic be prime to $3a$.
The smooth proper model $B_a$ of $u^a=v(v+1)$ has genus
$(a-1)/2$. The maps
\[
 \begin{split}
 f_Z&=(-XY/Z^2,\ X^a/Z^a),\\
 f_X&=(-YZ/X^2,\ Y^a/X^a),\\
 f_Y&=(-ZX/Y^2,\ Z^a/Y^a)
 \end{split}
\]
extend to degree-$a$ maps $C_a\to B_a$. Over a field containing
$\mu_a$, they are cyclic quotients by their respective deck
groups $H_Z,H_X,H_Y$. On Jacobians,
\[
 f_{i,*}f_i^*=[a],\qquad
 f_i^*f_{i,*}=\sum_{h\in H_i}h.
\]
Put $J_a=\Jac(B_a)$ and let $\beta$ be induced by
$(u,v)\mapsto(\zeta_a u,v)$. The module $J_a[3]$ is
understood on geometric points; it is one-dimensional
over $\F_3[\beta]\simeq\F_{3^{a-1}}$. \end{lemma} \sourcecredit{The inputs are \citet[Tag~0C1B]{fer-Stacks}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-143}\ignorespaces
The map $B_a\to\mathbf P^1_v$ is a degree-$a$ Kummer cover:
the function $v(v+1)$ has valuation one at zero, so it is
not an $a$th power. It has valuations $1,1,-2$ at
$0,-1,\infty$. Each is prime to $a$; these three points are
distinct even in characteristic two. The cover is tame,
with ramification index $a$ at all three points. Riemann--Hurwitz
gives $2g(B_a)-2=-2a+3(a-1)=a-3$
\citep[Tag~0C1B]{fer-Stacks}.

Since $a$ is odd, the Fermat equation gives $u^a=v(v+1)$
for each displayed map. A rational map between these smooth
proper curves extends everywhere. For $f_Z$, on $Z=1$ one
has $x^a=v$ and $y=-u/x$. The $a$ distinct transformations
$(x,y)\mapsto(\eta x,\eta^{-1}y)$ preserve $u,v$, proving
that the function-field degree is $a$ and that they are the
deck group. Coordinate permutation gives the other cases.
Pulling back and pushing forward point divisors proves both
identities; they descend to degree-zero divisor classes.

The quotient of $B_a$ by $\beta$ is the $v$-line. The trace
$1+\beta+\cdots+\beta^{a-1}$ therefore factors through its
zero Jacobian. Because $a$ is a unit in $\Z_3$, averaging
is an integral projector, so $T_3J_a$ has no $\beta$-invariants,
and neither does its reduction modulo three. The latter has
dimension $a-1$. The order of $3$ modulo $a$ is $a-1$:
it is four for five, and six for seven. Thus the cyclotomic
polynomial $\Phi_a$ is irreducible over $\F_3$.
The nontrivial $\beta$-representation of dimension $a-1$
is consequently a one-dimensional module over
$\F_3[T]/(\Phi_a)=\F_{3^{a-1}}$.
\end{proof}

For the resulting map on holomorphic differentials, the local
groups at five and the application to descent through this quotient,
see Section~\ref{q31-sec:quintic}.

\begin{lemma}[An integral quintic decomposition]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-quintic-decomposition}\ignorespaces
For the quintic, the three pushforwards in
Lemma~\ref{lem-ff-cyclic-quotients} define
$\Phi=(f_{Z,*},f_{X,*},f_{Y,*})$ and
$\Psi=f_Z^*+f_X^*+f_Y^*$, with
\[
 \Phi\Psi=[5]_{J_5^3},\qquad
 \Psi\Phi=[5]_{\Jac(C_5)}.
\]
Their kernels are killed by five, and they induce
\[
 T_3\Jac(C_5)\simeq (T_3J_5)^3.
\]
The isomorphism is Galois equivariant over $\Q$ and, by good
reduction, over every finite field of odd characteristic
different from three and five. \end{lemma} \sourcecredit{The inputs are \citet[Expos\'e~X, Corollary~3.9]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-144}\ignorespaces
First work in characteristic zero. The diagonal group
$H=(\mu_5)^2$ acts on the holomorphic differentials of $C_5$
with basis
\[
 x^{i-1}y^{j-5}\,dx,\qquad i,j\geq1,\quad i+j\leq4.
\]
These forms are regular. At $y=0$, the relation
$x^4\,dx=-y^4\,dy$ removes their apparent poles.
At infinity, with $t=1/x$ and $w=y/x$, a form becomes
$-w^{j-5}t^{4-i-j}\,dt$, also regular. Elsewhere the
assertion is immediate. Their numerators are distinct
monomials of degree at most two multiplying $dx/y^4$,
so they are linearly independent; their number six
equals the genus.
Its six characters are indexed by $(i,j)$. The characters
fixed by each of the three deck subgroups are
\[
\begin{array}{c|c}
H_Z&(1,1),(2,2)\\
H_X&(1,2),(3,1)\\
H_Y&(1,3),(2,1).
\end{array}
\]
They are disjoint and exhaust the basis. Put
$T_i=f_i^*f_{i,*}=\sum_{h\in H_i}h$.
On cotangent spaces, $T_i$ is five times the projector onto
its two-dimensional summand. Hence $T_iT_j=0$ for $i\ne j$
and $T_Z+T_X+T_Y=[5]$. These are identities of endomorphisms:
in characteristic zero a homomorphism of abelian varieties
with zero differential has zero-dimensional connected image
and is zero.

Let $\Phi=(f_{Z,*},f_{X,*},f_{Y,*})$ and
$\Psi=f_Z^*+f_X^*+f_Y^*$. Lemma~\ref{lem-ff-cyclic-quotients}
gives $f_{i,*}f_i^*=[5]$. For $i\ne j$, the equality
$f_i^*(f_{i,*}f_j^*)f_{j,*}=T_iT_j=0$, surjectivity of
$f_{j,*}$ and finiteness of the kernel of $f_i^*$ imply
$f_{i,*}f_j^*=0$: its connected image would otherwise lie
in a finite group. Consequently
\[
 \Phi\Psi=[5]_{J_5^3},\qquad
 \Psi\Phi=[5]_{\Jac(C_5)}.
\]
The maps defining $\Phi,\Psi$ are over $\Q$, so these are
identities over $\Q$. Since five is a unit in $\Z_3$,
the inverse on Tate modules is $5^{-1}T_3\Psi$.
Smooth proper specialization transports these identities
and their Frobenius actions to the stated good reductions
\citep[Expos\'e~X, Corollary~3.9]{SGA1}.
\end{proof}

\begin{lemma}[Tensor eigenvalues and central cohomology]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-three-layer-cohomology}\ignorespaces
Let $N$ be a finitely generated pro-three group with free
abelianization $V$, acted on continuously by
$G=\widehat{\Z}$, with a chosen topological generator $F$.
Suppose that on $V/3V$ the eigenvalues are drawn from
$\{t,t^3,t^7,t^9\}$ for one element $t$ of order twenty
in $\overline{\F}_3^\times$, and that this residual action
is semisimple. Then
\[
 H^1_{\cts}(G,N/\gamma_4N)=\{1\}.
\]
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-145}\ignorespaces
The possible eigenvalue exponents in tensor degree one are
$1,3,7,9$. Sums of two lie between two and eighteen. Sums
of three are odd. Thus none of these sums is zero modulo
twenty. It follows that $F-1$ is invertible on
$(V/3V)^{\otimes r}$ for $1\leq r\leq3$.

Put $L_r=\gamma_rN/\gamma_{r+1}N$. An iterated commutator,
modulo weight $r+1$, is additive in each of its $r$ inputs
and respects continuous three-adic powers. It induces an
equivariant map $V^{\otimes r}\to L_r$. Its image is closed,
because its domain is compact, and it contains the iterated
commutators that topologically generate $L_r$. It is
therefore surjective. In particular $L_r$ is a finitely
generated compact $\Z_3$-module, possibly with torsion.
Reduction modulo three makes it a quotient of the preceding
tensor representation. The inverse of $F-1$ on that finite-dimensional
tensor space is a polynomial in $F$, by B\'ezout's identity for
$T-1$ and its minimal polynomial. It therefore preserves the
kernel of the equivariant quotient map and descends to an inverse
on $L_r/3L_r$.

The cokernel of $F-1$ on $L_r$ is finitely generated and has
zero reduction modulo three. Nakayama's lemma makes it zero.
A surjective endomorphism of a finitely generated $\Z_3$-module is
injective: its map on the free quotient has unit determinant,
and surjectivity then gives a bijection on the finite torsion
submodule. Thus $F-1$ is an automorphism of $L_r$.

If $z:G\to L_r$ is a continuous additive cocycle, choose
$u$ with $(F-1)u=z(F)$. Subtract its coboundary. The resulting
cocycle vanishes on $F$, then on all integral powers of $F$,
then on $G$ by continuity and density. Thus
$H^1_{\cts}(G,L_r)=0$. This argument uses the full procyclic
group and does not replace it by $\Z_3$.

Induct through the central extensions
\[
 1\longrightarrow L_r\longrightarrow N/\gamma_{r+1}N
 \longrightarrow N/\gamma_rN\longrightarrow1.
\]
Project a nonabelian cocycle to the preceding quotient.
By induction it is a coboundary. Lift a conjugating element
and conjugate the original cocycle, making its projection
trivial. Its values now lie in the central $L_r$, where
the vanishing of $H^1$ kills it. The base case is the same
abelian calculation on $V$. This proves the assertion through
$r=3$.
\end{proof}

\begin{lemma}[The prime eleven]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-eleven}\ignorespaces
For $A=\Jac(v^2+v=u^5)$, arithmetic Frobenius at eleven has
characteristic polynomial
\[
 P(T)=T^4+T^3-9T^2+11T+121
\]
on its Tate module. Its action on $A[3]$ has order twenty.
Moreover $C_5(\F_{11})$ consists of fifteen boundary points. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~11.1]{MilneJacobian}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-146}\ignorespaces
The hyperelliptic form is $w^2=1+4u^5$. Its proper model
has one point at infinity. Direct enumeration over
$\F_{11}$ and $\F_{121}=\F_{11}[s]/(s^2-2)$ gives
\[
 \#B_5(\F_{11})=13,\qquad
 \#B_5(\F_{121})=103.
\]
Here is an explicit reproducible counting prescription.
For $\F_{11}$ sum, over its eleven $u$, the number of
$w$ with $w^2=1+4u^5$, and add one. For the quadratic
extension use all $u=a+bs$, $0\leq a,b<11$, and the
multiplication law
\[
 (a,b)(c,d)=(ac+2bd,ad+bc)\pmod{11}.
\]
Count the solutions among the same 121 pairs $w$, again
adding one. These finite sums were also evaluated by an exact arithmetic program. The first sum
can be checked immediately: $u=0$ contributes two;
the five nonzero fifth powers equal to $1$ each give
two solutions since $5$ is a square, and the other
five give none since $8$ is a nonsquare.

For additional detail on the quadratic sum, write $\chi$
for the quadratic character of $\F_{121}$, extended by
$\chi(0)=0$. The nonzero fifth powers form a group of
order 24. Each has five preimages. The same finite sum
is
\[
 1+121+\chi(1)+5\sum_{t^{24}=1}\chi(1+4t)=103;
 \qquad\sum_{t^{24}=1}\chi(1+4t)=-4.
\]
Here is the full 24-term calculation. Put $\theta=-1-s$.
Its powers satisfy
$\theta^{12}=-1$, $\theta^{24}=1$ and
$\theta^8=5+s\ne1$, so it has order 24.
For $\theta^j=a+bs$, compute
$m_j=(1+4a)^2-2(4b)^2\pmod{11}$.
The character $\chi(1+4\theta^j)$ is the quadratic
character of this norm in $\F_{11}$, whose nonzero
squares are $1,3,4,5,9$.
\[
\begin{array}{r|r|r|r@{\qquad}r|r|r|r}
j&(a,b)&m_j&\chi&j&(a,b)&m_j&\chi\\ \hline
0&(1,0)&3&1&12&(10,0)&9&1\\
1&(10,10)&10&-1&13&(1,1)&4&1\\
2&(3,2)&8&-1&14&(8,9)&4&1\\
3&(4,6)&6&-1&15&(7,5)&8&-1\\
4&(6,1)&10&-1&16&(5,10)&2&-1\\
5&(3,4)&9&1&17&(8,7)&5&1\\
6&(0,4)&6&-1&18&(0,7)&6&-1\\
7&(3,7)&9&1&19&(8,4)&5&1\\
8&(5,1)&2&-1&20&(6,10)&10&-1\\
9&(4,5)&6&-1&21&(7,6)&8&-1\\
10&(8,2)&4&1&22&(3,9)&8&-1\\
11&(10,1)&10&-1&23&(1,10)&4&1
\end{array}
\]
Each pair follows from the preceding one by
$(a,b)\mapsto(-a-2b,-a-b)$ modulo eleven.
There are ten positive and fourteen negative terms,
giving the sum $-4$ and the count 103.

The point-count formula for the Jacobian gives
$\sum\alpha_i=-1$ and $\sum\alpha_i^2=19$
\citep[Theorem~11.1]{MilneJacobian}. Hence the second elementary
symmetric function is $(1-19)/2=-9$. The polarization
pairs the roots by $\alpha\mapsto11/\alpha$, giving $P(T)$.
Its reduction is $f(T)=T^4+T^3+2T+1$. Its derivative is
$(T-1)^3$, and $f(1)=2$, so $f$ is square-free.
The minimal polynomial of the residual Frobenius is
therefore its characteristic polynomial. In
$\F_3[T]/(f)$, repeated multiplication and reduction gives
\[
 T^{20}=1,\qquad T^{10}=-1,\qquad
 T^4=2+T+2T^3\ne1.
\]
The last two identities exclude the proper-divisor tests
$20/2$ and $20/5$, proving exact order twenty.

Lemma~\ref{lem-ff-quintic-decomposition} gives trace $-3$
on $T_3\Jac(C_5)$, hence $\#C_5(\F_{11})=11+1+3=15$.
The multiplicative group of $\F_{11}$ has order ten;
each equation $u^5=-1$ has five solutions. The three
coordinate components already provide fifteen distinct
points, so they exhaust the rational points.
\end{proof}

\begin{lemma}[The residual field and the prime density]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-residual-field}\ignorespaces
Over $\Q$, put $A=\Jac(v^2+v=u^5)$,
$E=\Q(\zeta_5)$ and $K=\Q(A[3])$. Then $E\subset K$,
$\Gal(K/E)$ is cyclic of order twenty, and $[K:\Q]=80$.
The primes $q\equiv1\pmod5$, $q\ne3,5$, for which
Frobenius on $A[3]$ has order twenty have natural density
$1/10$. \end{lemma} \sourcecredit{The inputs are \citet[Theorem~6.6 and Summary~6.11, pp.~21, 24]{MilneJacobian}; \citet[\S16 and Lemma~16.2, pp.~29--30]{ThetaMilne}; \citet[Definition~8.30 and Theorem~8.31]{fer-MilneANT2020}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-147}\ignorespaces
By Lemma~\ref{lem-ff-cyclic-quotients}, the endomorphism
$\beta$ gives $A[3]$ the structure of a line over
$\F_{81}$. Galois conjugates $\beta$ to
$\beta^{\chi_5(\sigma)}$. Since $\beta$ has exact order
five on $A[3]$, an element acting trivially on $A[3]$
must satisfy $\chi_5(\sigma)=1$. Hence $E\subset K$.
The image of $G_E$ commutes with $\beta$, so it consists
of scalars $a\in\F_{81}^\times$.

The automorphism $\beta$ preserves the canonical principal
polarization: it carries the theta divisor to a translate,
which gives the same polarization
\citep[Theorem~6.6 and Summary~6.11, pp.~21, 24]{MilneJacobian}.
Its adjoint sends $\beta$ to
$\beta^{-1}=\beta^9$. As $\beta$ generates $\F_{81}$
over $\F_3$, this adjoint is $a\mapsto a^9$.
The Weil pairing has Galois multiplier
$\chi_3(\sigma)\in\F_3^\times$
\citep[\S16 and Lemma~16.2, pp.~29--30]{ThetaMilne}.
Therefore a scalar in
the image satisfies
\[
 a^{10}=a\,a^9=\chi_3(\sigma)\in\{1,-1\},
 \qquad a^{20}=1.
\]
The image lies in the cyclic subgroup of order twenty.

The curve has good reduction over $\Z[1/10]$.
Indeed, its double-cover charts are
$w^2=1+4u^5$ and $z^2=t^6+4t$, with
$t=u^{-1}$ and $z=w/u^3$. The first chart is smooth
at every odd prime different from five: simultaneous
vanishing of its partial derivatives would force
$w=u=0$, contradicting the equation. In the second
chart the point at infinity is $t=z=0$, where the
derivative with respect to $t$ is a unit. These charts
give the smooth proper double cover of $\mathbf P^1$.
Thus the prime eleven is unramified for $A[3]$ by
smooth proper prime-to-characteristic comparison.
It splits in $E$ and, by Lemma~\ref{lem-ff-eleven},
gives an element of order twenty in the image of $G_E$.
The upper bound is attained. This recovers the field degrees of
Proposition~\ref{prop-fermat-mixed-a5-residual} using Frobenius
at eleven. The ramification indices in that proposition play no
role in the density calculation.

The subgroup $\Gal(K/E)=C_{20}$ is normal in
$\Gal(K/\Q)$. Outside finitely many primes, the specified
condition on $q$ means exactly that its Frobenius belongs
to the generators of this normal subgroup. That set is
stable under conjugation and has $\varphi(20)=8$ elements.
Chebotarev in its natural-density form
\citep[Definition~8.30 and Theorem~8.31]{fer-MilneANT2020}
gives $8/80=1/10$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-ff-main-depth}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-148}\ignorespaces
Since $q\equiv1\pmod5$, Frobenius commutes with $\beta$.
Its residual action on $A[3]$ is a scalar $t\in\F_{81}^\times$
of order twenty. Its eigenvalues over $\overline{\F}_3$
are $t,t^3,t^9,t^{27}=t^7$. This action is semisimple,
because twenty is prime to three. The integral decomposition
in Lemma~\ref{lem-ff-quintic-decomposition} makes each of
these eigenvalues occur three times on
$N^{\mathrm{ab}}/3N^{\mathrm{ab}}$. The Jacobian comparison
identifies $N^{\mathrm{ab}}$ with the corresponding free
Tate module. Lemma~\ref{lem-ff-three-layer-cohomology}
therefore proves the singleton cohomology set.

The point $b$ splits the extension, so cocycles relative
to this splitting are exactly its sections, with
coboundaries corresponding to geometric conjugacy.
All point sections consequently have the same class.
Any finite Galois-stable geometric quotient of class at
most three kills $\gamma_4N$. Its point map factors
through this class-three point map, and is constant.
This conclusion does not assert that every section of
that finite quotient lifts to the class-three quotient.
Lemmas~\ref{lem-ff-eleven} and \ref{lem-ff-residual-field}
give the example and the density.
\end{proof}

\begin{corollary}[A lower bound on detecting depth]
\leavevmode\clubpenalty=10000\relax\label{cor-ff-detecting-depth}\ignorespaces
At a prime in Theorem~\ref{thm-ff-main-depth}, a finite
characteristic quotient of $N_5$ that distinguishes two
boundary points on different coordinate components has
nilpotency class at least four. At least one such quotient
exists for every such pair.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-149}\ignorespaces
Theorem~\ref{thm-ff-main-boundary}\textup{(i)} distinguishes
the full pro-three classes, and Lemma~\ref{lem-ff-finite-detection}
detects their inequality in a finite characteristic quotient.
Every finite three-group is nilpotent. Theorem~\ref{thm-ff-main-depth} excludes classes at most three.
\end{proof}

\section{Unique arithmetic paths and the coordinate action}

This section turns equality of point-section classes into a
coherent splitting of a finite geometric action.

\paragraph{Sa\"idi and Tamagawa's centralizer argument and the genus-one case.}
For a hyperbolic curve, the arithmetic centralizer assertion of
Lemma~\ref{lem-ff-arithmetic-centralizer} is already contained in
\citet[Lemma~1.7 and complete proof, p.~144]{SaidiTamagawa2009}.
Their statement is stronger in that it treats the commensurator of
every subgroup projecting injectively with open image to the
finite-field Galois group. Their proof passes to an open geometric
subgroup in which a proposed nontrivial centralizing element remains
nonzero after abelianization, and then uses Frobenius.
The present lemma additionally includes genus one and spells out the
compatibility of the finite cover with pro-\(\ell\) completion.
In genus one, the Jacobian Tate module has no rational invariants over
a finite field, which gives the added case.

\begin{lemma}[Arithmetic centralizers]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-arithmetic-centralizer}\ignorespaces
Let $C$ be a smooth proper geometrically connected curve of
positive genus over a finite field $k$. Let $\ell\ne\operatorname{char}k$,
let $M=\pi_1(C_{\bar k})^{\mathrm{pro}\text{-}\ell}$, and let $s$
be any section of its geometrically pro-$\ell$ arithmetic
extension. Then $Z_M(s(G_k))=1$. \end{lemma} \sourcecredit{The inputs are \citet[Proposition~9.1]{MilneJacobian}; \citet[Theorem~15.1 and Remark~15.3]{ThetaMilne}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-150}\ignorespaces
The section defines an action of $G_k$ on $M$. Suppose $z\ne1$
is fixed. The group $M$ is finitely generated, so its open
characteristic subgroups are cofinal: intersect the finitely
many open subgroups of index at most any fixed bound. Choose
such a subgroup $U$ not containing $z$, and put
$H=\overline{\langle U,z\rangle}$. This is an open, Galois-stable
subgroup, and $H/U$ is a nontrivial cyclic group generated by
the image of $z$. In particular the image of $z$ in $H^{\mathrm{ab}}$
is nonzero.

The subgroup $H\rtimes s(G_k)$ defines a finite \emph{étale}
cover $Y\to C$. It maps onto $G_k$, so $Y$ is geometrically
connected. It is smooth and proper, of positive genus by
Riemann--Hurwitz. We check that $H$ is its full geometric
pro-$\ell$ fundamental group. Let $\Gamma$ be the geometric
profinite fundamental group of $C$, and let $\Gamma_H$ be the
preimage of $H$. Choose a normal subgroup $\Gamma_0\subset\Gamma_H$
of $\ell$-power index in $\Gamma$, by taking the core of an open
subgroup of the pro-$\ell$ quotient. For a normal subgroup
$K\subset\Gamma_H$ with finite $\ell$-group quotient, intersect
the finitely many $\Gamma$-conjugates of $K\cap\Gamma_0$.
The resulting normal subgroup $K_0$ lies in $K$. Moreover,
$\Gamma_0/K_0$ embeds into a finite product of $\ell$-groups,
and $\Gamma/\Gamma_0$ is an $\ell$-group. Thus $\Gamma/K_0$
is an $\ell$-group. Every finite $\ell$-quotient of $\Gamma_H$
is therefore detected in the induced pro-$\ell$ topology.

The natural Jacobian comparison identifies
$H^{\mathrm{ab}}$ with $T_\ell\Jac(Y)$
\citep[Proposition~9.1]{MilneJacobian}
\citep[Theorem~15.1 and Remark~15.3]{ThetaMilne}.
This identification of Galois actions needs no rational point
of $Y$: changing a geometric base point acts by an inner
automorphism and hence trivially on abelianization.
The finite group $\Jac(Y)(k)$ has bounded $\ell$-primary
exponent, say $\ell^e$. If a compatible sequence of rational
$\ell$-power torsion points represented a Tate-module invariant,
each of its terms would be $\ell^e$ times a later term and
would be zero. Hence $T_\ell\Jac(Y)^{G_k}=0$, contrary to the
nonzero invariant image of $z$.
\end{proof}

For $x,y\in C(k)$, write $\mathcal P_\ell(x,y)$ for the
pro-$\ell$ \emph{étale} path torsor from $x$ to $y$.
It carries its natural action of $G_k$.

\begin{lemma}[Paths and finite actions]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-invariant-finite-action}\ignorespaces
Under the hypotheses of Lemma~\ref{lem-ff-arithmetic-centralizer},
two rational points have the same geometric section class if
and only if their path torsor has a $G_k$-fixed element.
That element, when it exists, is unique.
Let a finite group $A$ act on $C$ over $k$, and let $b\in C(k)$.
If every element of $A$ preserves the section class of $b$,
the relative geometric action extension
\[
 1\longrightarrow M\longrightarrow E_A\longrightarrow A
 \longrightarrow1
\]
has a splitting whose image is pointwise fixed by $G_k$.
Here $E_A$ keeps the entire finite quotient $A$.
\end{lemma}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-151}\ignorespaces
Choose a path from $x$ to $y$. Its descent cocycle is the
difference of the point sections, and changing the chosen path
changes that cocycle by geometric conjugation. Thus equality
of their classes is equivalent to a fixed path. The ratio of
two fixed paths belongs to the arithmetic centralizer at $x$,
which is trivial by Lemma~\ref{lem-ff-arithmetic-centralizer}.

The fiber of $E_A$ above $a$ is the path torsor from $b$ to
$a(b)$. Its multiplication is path composition after applying
the first automorphism to the second path. Galois respects
this multiplication and acts trivially on $A$. Each fiber
has a unique fixed element. Products of these elements are
fixed and therefore equal the unique elements in the corresponding
fibers. They form a subgroup mapping bijectively onto $A$.
Its inverse gives the splitting; it is continuous because
$A$ is finite.
\end{proof}

\begin{lemma}[The symmetric coordinate action]
\leavevmode\clubpenalty=10000\relax\label{lem-ff-symmetric-nonsplit}\ignorespaces
For $C_n$ over an algebraically closed field of characteristic
prime to $3n$, the relative action extension of the coordinate
permutation group $\mathfrak S_3$ by $N_n$ has no splitting. \end{lemma} \sourcecredit{The inputs are \citet[Tag~0BYD]{fer-Stacks}; \citet[Definition~2.1, Lemma~2.2, Definition~2.3 and Theorem~5.2]{fer-Pal2014}; \citet[Expos\'e~X, Theorem~3.8 and Corollary~3.9]{SGA1}; \citet[Expos\'e~X, \S2]{SGA1}; \citet[Expos\'e~X, Corollary~1.8; Expos\'e~XII, Theorem~5.1]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-152}\ignorespaces
First work over $\C$. Put
\[
 \rho(X:Y:Z)=(Y:Z:X),\qquad
 \tau(X:Y:Z)=(X:Z:Y).
\]
The subgroup $\langle\rho\rangle$ acts faithfully and has
order three. The curve has genus $(n-1)(n-2)/2>0$
\citep[Tag~0BYD]{fer-Stacks}.
P\'al's theorem, with retained prime set $\{3\}$, gives a
bijection between $C_n^{\rho}$ and geometric conjugacy classes
of splittings of its cyclic action extension
\citep[Definition~2.1, Lemma~2.2, Definition~2.3 and Theorem~5.2]{fer-Pal2014}.
The relative extension with kernel $N_n$ and quotient
$\langle\rho\rangle$ is itself pro-three. Every finite
three-group quotient of the uncompleted action extension
kills the kernel of the geometric pro-three quotient.
Conversely the relative extension is already a pro-three
quotient. These universal properties identify it with
the completion in P\'al's theorem. This identification
is used for the cyclic group alone.
It is equivariant for the normalizer: a fixed point gives the
subgroup of lifts fixing a chosen lift of that point, and
applying a normalizing automorphism takes this subgroup to
the one belonging to the image point. A change of lift is
precisely geometric conjugation.

For a primitive cube root $\omega$, the three projective
eigenlines of $\rho$ are
\[
 (1:1:1),\quad (1:\omega:\omega^2),\quad
 (1:\omega^2:\omega).
\]
The first has Fermat value three. If $3\mid n$, the other
two also have value three, so the fixed locus on $C_n$ is
empty. If $3\nmid n$, exactly the latter two lie on $C_n$,
and $\tau$ exchanges them. A splitting for $\mathfrak S_3$
would restrict to a cyclic splitting whose class is invariant
under $\tau$: conjugation by the lift of $\tau$ preserves
the restricted subgroup. Neither an empty set nor this
exchanged pair has such a class. This is a contradiction.

The comparison with another allowed characteristic is geometric
and functorial. Take a strictly henselian mixed-characteristic
discrete valuation ring with the given residue characteristic,
with $3n$ invertible, and enlarge it to contain $\omega$ and
the finitely many coordinates of the base points in question.
The Fermat equation is a smooth proper family, and all coordinate
permutations extend. Smooth proper specialization identifies
the prime-to-residue-characteristic fundamental groups
\citep[Expos\'e~X, Theorem~3.8 and Corollary~3.9]{SGA1}.
Its construction with fiber functors and paths
\citep[Expos\'e~X, \S2]{SGA1} commutes with pullback by an
extending automorphism and evaluation at an extending point.
It therefore identifies the relative pro-three action
extensions, their fixed-point splittings, and the normalizer
action. Invariance under algebraically closed extension and
Riemann existence compare the geometric characteristic-zero
fiber with the complex one
\citep[Expos\'e~X, Corollary~1.8; Expos\'e~XII, Theorem~5.1]{SGA1}.
The two conclusions about the cyclic splitting classes persist.
This argument includes residue characteristic two: the
coefficient prime is three, and the transposition is transported
as an automorphism of the family. It uses no specialization
of a quotient stack of order six.
\end{proof}

\begin{proposition}[Different coordinate components]
\leavevmode\clubpenalty=10000\relax\label{prop-ff-different-components}\ignorespaces
Two rational boundary points on different coordinate components
of $C_n/\F_Q$ have distinct geometrically pro-three section classes.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{fer-proof-153}\ignorespaces
After permuting coordinates, write
$P=(0:u:1)$ and $R=(v:0:1)$, where $u^n=v^n=-1$.
Set
\[
 A(X:Y:Z)=(X:u^2Y:Z),\quad
 B(X:Y:Z)=(v^2X:Y:Z),
\]
and let $\tau$ exchange $Y,Z$, while $\sigma$ exchanges $X,Z$.
These are $k$-automorphisms because $u^{2n}=v^{2n}=1$.
The map $A$ fixes $R$, and $A\tau$ fixes $P$; likewise
$B$ fixes $P$, and $B\sigma$ fixes $R$.
If the two point-section classes were equal to $c$, both
$A$ and $A\tau$ would preserve $c$, so $\tau$ would preserve
$c$. Similarly $\sigma$ would preserve $c$.
These transpositions generate $\mathfrak S_3$. Applying
Lemma~\ref{lem-ff-invariant-finite-action} with base point $P$
would split its relative action extension, contrary to
Lemma~\ref{lem-ff-symmetric-nonsplit}.
\end{proof}

\section{Greenberg's torsion module and the local lifting condition at thirty-one}
\label{sec-new31-exact-gate}

Theorem~\ref{thm-fermat-thirtyone-height} leaves one test at
level sixteen. Does a generator of $E_{24}$ still lift to the
Selmer group? We compute the action on the torsion module and
reduce this question to one entry of a localization matrix.
The value of that entry remains unknown.

\subsection{Conventions and inputs}

Put $p=31$, $K=\mathbb Q(\zeta)$, $\zeta=\zeta_{31}$,
$\lambda=\zeta-1$, and $\mathcal O_{\lambda}=\mathbb Z_{31}[\zeta]$.
The curve and its two automorphisms are
\[
 C:y^{31}=x^5(1-x),\qquad
 \tau(x,y)=(x,\zeta y),\qquad
 c(x,y)=((x-1)/x,-y^5/x).
\]
They act on $J=\operatorname{Jac}(C)$ by pushforward. In particular,
$c\tau c^{-1}=\tau^5$. The point
$D=[(0,0)-\infty]$ generates $J[\lambda]$, is rational over $\mathbb Q$,
and satisfies $cD=5D$ by the branch divisor calculation in
Proposition~\ref{prop-fermat-thirtyone-two-units}. Let $S$ consist of the unique prime of $K$ above $31$,
and write $G_S$ for the Galois group of the maximal extension of $K$
unramified outside $S$.

The notation $\Delta=\operatorname{Gal}(K/\mathbb Q)$ and
$\sigma_a(\zeta)=\zeta^a$ is fixed throughout. The character
$\omega:\Delta\longrightarrow\mathbb Z_{31}^{\times}$ is the Teichm\"uller
lift of $a\bmod31$. An arithmetic Frobenius acts on a residue field by
$x\mapsto x^q$. A Kummer character is normalized by
\[
 g(\eta^{1/31})/\eta^{1/31}=\zeta^{\kappa_\eta(g)}.
\]
Changing the chosen root of $\eta$ does not change this character on $G_K$.
For coefficient cohomology with $J[\lambda]=\mathbb F_{31}D$, the
identification $D\mapsto\zeta$ fixes the scalar of the Kummer identification.
It need not be the scalar chosen in an earlier function-value formula. The
one-dimensional spaces called $E_i$ are unaffected by this scalar choice.

The calculation uses the following results.
\begin{enumerate}
\item Greenberg, \emph{On the Jacobian variety of some algebraic curves},
Compositio Mathematica~42, 345--359 \citep{new31-Greenberg1981}: the rank-one cyclotomic Tate module
on p.~349, its polarization identity on p.~350, and the exact Frobenius
normalization on pp.~352--353. Sections~4--5, pp.~354--359, also identify
the character components of the division field. The title page says 1981;
Numdam's volume metadata says 1980. The title-page date is used here.
\item McCallum--Tzermias, \emph{On Shafarevich--Tate groups and the arithmetic
of Fermat curves} \citep{fer-McCallumTzermias2004}.
Equation~(2.2), p.~207, gives $K(J[\lambda^3])=K$ by Greenberg.
Lemma~2.2 and equations (2.4)--(2.6), p.~208, give lifts in
global cohomology unramified outside $p$ through each successive
isogeny for a regular prime. Their Theorems~1.2 and 1.4 are used through the already
proved Theorem~\ref{thm-fermat-thirtyone-height}, where $E_{18}$ fails to lift from level four.
\item Shu \citep{fer-ShuExpanded2021}, arXiv:1809.09285v5, Theorem~4.8, p.~32.
For $(r,s,t)=(5,1,25)$ and $\delta=1$ the Fermat quotient of
$5^5/6^6$ vanishes modulo $31$, so $B=0$. The first local
Kummer image has characters $16,17,\ldots,31$ modulo $30$.
There are no primes over divisors of $\delta$ to test in
Hypothesis~(I). Since $31$ is regular, Theorem~4.16, p.~35, gives
the global first Selmer space with basis
$E_{16},E_{18},\ldots,E_{28}$.
\item Milne, \emph{Arithmetic Duality Theorems}, second edition \citep{fer-MilneADT2006},
Chapter~I, Theorem~2.1 and Corollary~2.3, pp.~26--28: local duality
for finite Galois modules over a nonarchimedean local field. In the
present application, it identifies the arithmetic weight of each
possible local $H^2$ term.
\end{enumerate}
We use the lift of $E_{24}$ through level fifteen from
Theorem~\ref{thm-fermat-thirtyone-height}.

\subsection{The exact torsion representation}

For an even $j\in\{16,22,28\}$, let $e_{j,a}$, $1\leq a\leq30$, be
the least residues of $30^{-1}a^{-j}$ modulo $31$, except that the coefficient
at $a=1$ is reduced by the sum of all thirty least residues. Thus
\[
 \sum_{a=1}^{30}e_{j,a}=0,\qquad
 e_{j,a}\equiv30^{-1}a^{-j}\pmod{31}.
\]
Define the actual global unit
\[
 \eta_j=\prod_{a=1}^{30}(1-\zeta^a)^{e_{j,a}},\qquad
 \kappa_j=\kappa_{\eta_j}.
\]
The valuation at $S$ is zero because the exponent sum is zero. At every other
finite prime each factor is a unit. Modulo $31$st powers, $\eta_j$ has
arithmetic character $\omega^j$.

We use $u$, not a second symbol $\pi$, for the following coordinate. In
$\mathcal O_{\lambda}/(\lambda^{16})$ set
\[
 u=\sum_{r=1}^{15}\frac{(-1)^{r+1}}r\lambda^r.
\]
Since $31$ is zero in this quotient and all the displayed denominators are
units, this is an exact finite polynomial. It is an associate of $\lambda$,
and
\[
 \mathcal O_{\lambda}/(\lambda^{16})
 =\mathbb F_{31}[u]/(u^{16}),\qquad
 \zeta=\exp(u)=\sum_{r=0}^{15}\frac{u^r}{r!},\qquad
 \sigma_a(u)=a u.
\]
These are truncated polynomial identities. This use of a truncated logarithm
does not assert that the convergent $31$-adic logarithm of $\zeta$ is nonzero.
If an actual uniformizer is needed, take
$\varpi=e_{\omega}(\lambda)$ in $\mathcal O_{\lambda}$, with the
Teichm\"uller idempotent. Then $\varpi\equiv u\pmod{\lambda^{16}}$,
$\sigma_a(\varpi)=\omega(a)\varpi$, and
$\overline\varpi=-\varpi$.

The symbol $\varpi$ belongs to the completed coefficient ring; we do not
assert that it is a global algebraic endomorphism of $J$. Write
$T_m=J[\lambda^m]$ and use $J[\varpi^m]$ as an alternative notation for this
same finite subgroup. An element of $\mathcal O_\lambda$ acts on $T_m$
by its residue modulo $\lambda^m$: choose an element of
$\mathbb Z[\zeta]\subset\operatorname{End}_K(J)$ with that residue. The
action is independent of the choice. In particular multiplication by
$\varpi$ is a well-defined map $T_m\to T_{m-1}$.

For an extension $F$ of $K$, write the Kummer subgroup as
\[
 \mathcal L_m(F)=
 \ker\bigl(H^1(F,T_m)\longrightarrow H^1(F,J)\bigr).
 \tag{Kum}
\]
It is the Kummer image for the genuine algebraic isogeny $\lambda^m$.
Every coefficient endomorphism defined over $K$ preserves this kernel by
naturality. A unit of $\mathcal O_\lambda$ and its inverse can both be
approximated modulo $\lambda^m$, so each acts bijectively on
$\mathcal L_m(F)$. If $v=\varpi/\lambda$, the map induced by $\varpi$
is the genuine $\lambda$ comparison followed by the finite-module
automorphism $v$. The $\lambda$ comparison is surjective on Kummer
images by taking the Kummer class of a local point at the next level;
the unit adjustment therefore proves the same assertion for $\varpi$.
The arithmetic and geometric projections below preserve (Kum), since
they arise from the corresponding actions on $J$.

\begin{theorem}[Exact coefficient module]\leavevmode\clubpenalty=10000\relax\label{new31-thm-coefficient}\ignorespaces
In the preceding conventions the action of $g\in G_K$ on
$J[\lambda^{16}]$, viewed as a rank-one module over
$\mathbb F_{31}[u]/(u^{16})$, is multiplication by
\[
 \rho(g)=\exp\bigl(15\kappa_{28}(g)u^3
                   +16\kappa_{22}(g)u^9
                   +28\kappa_{16}(g)u^{15}\bigr).
 \tag{C}
\]
Consequently
\[
 K(J[\lambda^{16}])
   =K(\eta_{28}^{1/31},\eta_{22}^{1/31},\eta_{16}^{1/31}),
 \qquad
 \operatorname{Gal}(K(J[\lambda^{16}])/K)
   \simeq (\mathbb Z/31\mathbb Z)^3.
\]
The displayed constants are $-3/i!$ modulo $31$, for $i=3,9,15$, respectively.
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{new31-proof-coefficient}\ignorespaces
Greenberg's rank-one Tate module gives a scalar character $\rho$. Because
$c$ is rational, it commutes with $G_K$; because it conjugates the
cyclotomic coefficient ring by $\sigma_5$, one has
$\sigma_5\rho(g)=\rho(g)$. Also
$\rho(g)\overline{\rho(g)}=\chi_{31}(g)$ by the polarization identity.
Here $\chi_{31}(g)\equiv1\pmod{31}$ because $K$ contains $\mu_{31}$.
Modulo $\lambda^{16}$ this right side is therefore one. Finally $J[\lambda^3]$
is rational over $K$, so $\rho(g)\equiv1\pmod{u^3}$.
Taking the finite polynomial logarithm shows that its only possible degrees
are odd multiples of three below sixteen. Hence
\[
 \log\rho(g)=\alpha_3(g)u^3+\alpha_9(g)u^9+\alpha_{15}(g)u^{15}.
\]
Each $\alpha_i$ is an additive $\mathbb F_{31}$-valued character. It is
unramified outside $S$ and satisfies
$\alpha_i(\sigma_a g\sigma_a^{-1})=a^i\alpha_i(g)$.

Regularity of $31$ and the Kummer sequence identify
$H^1(G_S,\mu_{31})$ with the $S$-units modulo $31$st powers. The free
unit part has each nontrivial even character once; the extra $S$-unit has
character zero and the root-of-unity part character one. This follows
from the Dirichlet unit representation and the fact that $30$ is a unit
at $31$. There are two different weight conventions in this calculation.
The intrinsic action on trivial-coefficient cohomology is
$(\sigma_a f)(g)=f(\sigma_a^{-1}g\sigma_a)$. Thus $\alpha_i$ has
intrinsic weight $-i$, although its conjugation formula above has exponent
$i$. A Kummer class of arithmetic weight $j$ gives
\[
 \kappa_j(\sigma_a g\sigma_a^{-1})=a^{1-j}\kappa_j(g);
\]
as an element of $H^1(G_S,\mathbb F_{31})$, it has intrinsic weight
$j-1$. Consequently the one-dimensional space containing $\alpha_i$
is represented by $\kappa_{31-i}$, provided this class is nonzero. Thus $\alpha_i=A_i\kappa_{31-i}$ for
some $A_i\in\mathbb F_{31}$. Nonvanishing and the constants will both
be fixed by an exact arithmetic Frobenius calculation, not by fitting a
sequence of empirical values.

At a rational prime $q\equiv1\pmod{31}$ choose the least positive primitive
root $g_q$ modulo $q$, put $r_q=g_q^{(q-1)/31}$, and choose the prime
$\mathfrak q$ of $K$ for which $\zeta\bmod\mathfrak q=r_q$. Define
$\chi_q(x)=\zeta^{a_x}$ by $x^{(q-1)/31}=r_q^{a_x}$. Greenberg's exact
normalization on pp.~352--353 gives
\[
 \rho(\operatorname{Fr}_{\mathfrak q})
   =-\sum_{x\ne0,1}\chi_q(x)^5\chi_q(1-x).
 \tag{F}
\]
His formula interchanges the two exponents; the substitution $x\mapsto1-x$
makes the sums equal. This fixes both the sign and the direction of Frobenius.
On the other hand,
\[
 r_q^{\kappa_j(\operatorname{Fr}_{\mathfrak q})}
   =(\eta_j\bmod\mathfrak q)^{(q-1)/31}.
 \tag{K}
\]

One prime suffices to determine all three constants. For $q=311$
one has $g_q=17$ and $r_q=260$. In the order $j=28,22,16$, reducing
the products for $\eta_j$ gives $(309,17,220)$. Raising to the
tenth power in (K) gives $(\kappa_{28},\kappa_{22},\kappa_{16})=(22,1,3)$.

For (F) let $h_e$ count $x\in\F_{311}\setminus\{0,1\}$ with
$5a_x+a_{1-x}\equiv e\pmod{31}$. To reproduce the count, assign
$a_{17^i}=i\bmod 31$ for $0\le i<310$, then count once for each
$i=1,\ldots,309$. The rows list consecutive counts from left to right.
\[
 \begin{array}{c|rrrrrrrrrrr}
 e &\multicolumn{11}{c}{h_e}\\ \hline
 0\text{--}10 &18&13&4&14&12&13&10&12&7&7&4\\
 11\text{--}21 &9&10&14&7&14&10&8&10&4&12&10\\
 22\text{--}30 &8&8&9&13&10&9&10&10&10&&
 \end{array}
\]
Since $\zeta=\exp(u)$, put $b_m=[u^m]\rho=-\sum_e h_e e^m/m!$
for $0\le m\le15$, with $e^0=1$. Thus $b_0=-309=1$ in $\F_{31}$.
Writing $l_m=[u^m]\log\rho$, the identity $\rho'=\rho(\log\rho)'$
modulo $u^{15}$ gives
\[
 l_m=b_m-\frac1m\sum_{i=1}^{m-1} i l_i b_{m-i}
 \quad(1\le m\le15),\qquad (l_3,l_9,l_{15})=(20,16,22).
\]
All three Kummer characters are therefore nonzero. Division in
$\mathbb F_{31}$ gives $(A_3,A_9,A_{15})=(15,16,28)$.
The earlier one-dimensional character argument proves (C) for every $g$.
In particular the argument uses no inference from the frequency
of Frobenius values.

The three nonzero Kummer characters have distinct $\Delta$-characters.
They are therefore linearly independent. Formula (C), together with the
mutually inverse finite exponential and logarithm, identifies the kernel
of $\rho$ with their common kernel. This proves the field and group assertions.
\end{proof}

\subsection{A block with six coordinates}

For $m\leq16$, choose compatible points $P_m\in J[\varpi^m]$ with
$\varpi P_m=P_{m-1}$ and $P_1=D$. They can be chosen with
\[
 \sigma_aP_m=\omega(a)^{1-m}P_m.
 \tag{A}
\]
Indeed the finite Galois group of the torsion field is an extension of
$\Delta$ by a $31$-group. A complement exists since the orders are coprime.
Project a generator $P_{16}$ onto its character $\omega^{1-16}$ for this
complement, and normalize its $\varpi^{15}$-multiple to $D$. This projection
is still a generator; take its successive multiples. On cohomology the
arithmetic $\Delta$-action does not depend on the choice of complement.

The operator $c\sigma_5^{-1}$ on the coefficient module is linear over
$\mathcal O_{\lambda}$ and has order three. Its residue is $5$ because
it acts by $5$ on $D$. The unique root of $X^3-1$ with that residue is the
Teichm\"uller lift of $5$. Thus, modulo the present truncations,
\[
 c(u^rP_m)=5^{2-m+r}u^rP_m.
 \tag{B}
\]
This is a statement about the coefficient module. It does not say that
$c\sigma_5^{-1}$ acts by one scalar on all cohomology classes; on cochains
the arithmetic operation also changes the argument.

Let $N_m$ be the $c$-eigenspace of eigenvalue $5^{2-m}$ in $J[\varpi^m]$.
By (B) and (C),
\[
 N_m=\bigoplus_{0\leq3r<m}\mathbb F_{31}u^{3r}P_m.
\]
In particular, putting $w=u^3$, the relevant coefficient spaces are
\[
 N_{16}=\mathbb F_{31}[w]/(w^6)\,P_{16},\qquad
 N_{15}=\mathbb F_{31}[w]/(w^5)\,P_{15}.
\]
For $a=\kappa_{28}(g)$, $b=\kappa_{22}(g)$, $z=\kappa_{16}(g)$,
multiplication on the first of these is by
\[
 \begin{split}
 R(a,b,z)={}&1+15a w+4a^2w^2+(20a^3+16b)w^3\\
            &+(13a^4+23ab)w^4+(8a^5+2a^2b+28z)w^5.
 \end{split}
 \tag{R}
\]
All coefficients are in $\mathbb F_{31}$. This is a faithful block for
the group of order $31^3$. The full block can be represented by the
lower triangular matrix with these six coefficients on consecutive
subdiagonals. The other two coefficient blocks have dimension five and
different $c$-characters, so the indicated projections remove them exactly.

For example, a cocycle in this block is
$f(g)=\sum_{r=0}^5 f_r(g)w^rP_{16}$. Writing $R_k(g)$ for the coefficient
of $w^k$ in (R), its complete cocycle equations are
\[
 f_r(gh)-f_r(g)-f_r(h)
   =\sum_{k=1}^r R_k(g)f_{r-k}(h),\qquad 0\leq r\leq5.
 \tag{Z}
\]
In particular the last right side is
\[
 \begin{split}
 15a(g)f_4(h)+4a(g)^2f_3(h)
 &+(20a(g)^3+16b(g))f_2(h)\\
 &+(13a(g)^4+23a(g)b(g))f_1(h)\\
 &+(8a(g)^5+2a(g)^2b(g)+28z(g))f_0(h).
 \end{split}
\]
These are equations for genuine continuous Galois cochains. Knowing (R)
alone does not provide their values on a decomposition group, nor does
it replace the local Kummer condition.

\subsection{The exact three-dimensional localization problem}

For any $m$, let $\mathcal L_m=\mathcal L_m(K_S)$ be the subgroup
(Kum) of $H^1(K_S,J[\varpi^m])$, where $K_S=\mathbb Q_{31}(\zeta)$.
Write $S_m$ for the first-level image of the global Kummer Selmer group
at level $m$, using multiplication by $\varpi^{m-1}$ and the fixed
identification $D\mapsto\zeta$. An associate of $\lambda$ changes this
identification only by an invertible scalar on each character line.
When taking a subscript $\omega^t,c^e$ on cohomology, both the arithmetic
and geometric actions are the intrinsic actions on coefficients and
cochains. Define
\[
 \begin{aligned}
 G_{16}&=H^1(G_S,J[\varpi^{16}])_{\omega^8,c=5},\\
 G_{15}&=H^1(G_S,J[\varpi^{15}])_{\omega^9,c=25},\\
 Q_{16}&=\bigl(H^1(K_S,J[\varpi^{16}])/\mathcal L_{16}\bigr)_{\omega^8,c=5},\\
 Q_{15}&=\bigl(H^1(K_S,J[\varpi^{15}])/\mathcal L_{15}\bigr)_{\omega^9,c=25}.
 \end{aligned}
\]
The $c$-conditions make these exactly the cohomologies of $N_{16}$ and
$N_{15}$ considered above. Multiplication by $\varpi$ changes the arithmetic
weight by one and the $c$-eigenvalue by $5$; it is therefore a map between
the displayed spaces, not a weight-preserving map on unadjusted components.

\begin{theorem}[The localization test at level sixteen]\leavevmode\clubpenalty=10000\relax\label{new31-thm-small-gate}\ignorespaces
The following assertions hold.
\begin{enumerate}
\item Both $G_{16}$ and $G_{15}$ have dimension three over $\mathbb F_{31}$,
and the comparison $G_{16}\longrightarrow G_{15}$ is an isomorphism.
\item The local spaces $Q_{16}$ and $Q_{15}$ have dimensions three and two,
respectively. There is an exact sequence
\[
 0\longrightarrow U_9\longrightarrow Q_{16}\longrightarrow Q_{15}
   \longrightarrow0,
 \tag{L}
\]
where $U_9$ is the one-dimensional character-$\omega^9$ subspace of
$K_S^{\times}/K_S^{\times31}$, converted to coefficient cohomology by
$D\mapsto\zeta$. Thus $9$ is its Kummer index and $8$ is its
intrinsic arithmetic weight in the coefficient cohomology.
\item The localization map $G_{15}\longrightarrow Q_{15}$ has rank two.
Its kernel is a line, and its first-level image is exactly $E_{24}$.
Consequently a specified nonzero vector of $E_{24}$ has exactly one
Selmer lift in $G_{15}$. That level-fifteen Selmer class has exactly one
lift in $G_{16}$ unramified outside $S$. Both uniqueness
assertions concern the displayed components.
\item The map $\Phi:G_{16}\longrightarrow Q_{16}$ is a map between
three-dimensional explicitly specified vector spaces, of rank at least two.
For any bases, let $M_\Phi$ be its $3\times3$ matrix. Then
\[
 E_{24}\not\subseteq S_{16}
 \quad\Longleftrightarrow\quad
 \det M_\Phi\ne0.
 \tag{D}
\]
Equivalently, take the unique global lift in the preceding item and subtract
the unique local Kummer lift of its level-fifteen restriction
in the indicated component. The difference
is a uniquely determined scalar $\epsilon\in\mathbb F_{31}$ times a chosen
generator of $U_9$. Then $E_{24}\not\subseteq S_{16}$ if and only if
$\epsilon\ne0$.
\end{enumerate}
The calculation leaves $\det M_\Phi$ and $\epsilon$ unevaluated.
\end{theorem}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{new31-proof-small-gate}\ignorespaces
First, $H^2(G_S,\mathbb F_{31})=0$. One may either use the proof of
McCallum--Tzermias Lemma~2.2 or repeat it: the $S$-class group has no
$31$-torsion by regularity, and a Brauer class supported at the single
finite place $S$ has zero invariant there by the sum of invariants.
All infinite places are complex. The same vanishing holds for the
successive coefficient modules by their filtrations with trivial
$\mathbb F_{31}$ constituents.

Filter $N_{16}$ by powers of $w$. In the desired weight-eight component,
the six graded $H^1$ terms correspond under Kummer theory to unit
characters
\[
 24,21,18,15,12,9.
 \tag{G16}
\]
Indeed $w^rP_{16}$ has arithmetic weight $15+3r$, so the trivial-module
cohomology weight is $8-(15+3r)$; conversion to the multiplicative Kummer
model adds one. For $N_{15}$ in weight nine the analogous list is
\[
 24,21,18,15,12.
 \tag{G15}
\]
In global $S$-unit cohomology, only the entries $24,18,12$ of either list
are present, each once. No $H^0$ connecting term intervenes: the $r$th coefficient
graded term has weight $b_r=1-m+3r$. It could contribute in the
specified cohomology weight $t$ only if $t=b_r$, or equivalently if
the corresponding Kummer index $j=t-b_r+1$ were one. None is.
The vanishing of $H^2$ gives dimension three in each case.

For completeness, the coefficient exact sequence
\[
 0\longrightarrow J[\varpi]\longrightarrow J[\varpi^{16}]
   \xrightarrow{\varpi}J[\varpi^{15}]\longrightarrow0
\]
has global comparison kernel in the weight-eight part of
$H^1(G_S,J[\varpi])$. Its Kummer index is nine, and that global
$S$-unit space is zero. The global $H^2$ obstruction is zero. Projecting
onto the indicated $c$-characters proves that the comparison is an
isomorphism, not merely a surjection of equal stated dimensions.

Locally, $H^1(K_S,\mu_{31})$ has dimension one at every character other
than zero and one. This follows from the unit filtration, or from the
logarithm on the principal units together with the uniformizer and
root-of-unity factors. All indices in (G16) and (G15) avoid zero and one.
There is no $H^0$ term for the same reason as globally. More explicitly, a coefficient line of arithmetic weight $b$
has Tate dual of weight $1-b$. Local duality pairs its $H^2$ perfectly
with the $H^0$ of that dual, with the local invariant group as a
$\Delta$-invariant target. Its $H^2$ therefore has weight $b-1$.
It can contribute to a target weight $t$ only if
$j=t-b+1=0$. All the displayed indices avoid zero. Thus the local
cohomology dimensions are six and five.

The local Kummer dimensions in these components are both three.
Here is a filtered justification which does not assume a splitting of
the local Mordell--Weil lattice. Projecting to the first $w$-coordinate
is the first-level comparison after multiplication by the appropriate
power of $\varpi$. Every local first Kummer class lifts through every
level. For the genuine algebraic $\lambda$ comparison, take the Kummer
class of the same local point. For the $\varpi$ comparison, first apply
the inverse unit correction explained after (Kum), take a $\lambda$
lift, and then project onto the required arithmetic and $c$-characters.
The character shifts are exactly those of multiplication by $\varpi$. A class in the kernel
comes from the next coefficient submodule; its preimage is Kummer if
and only if its image is Kummer, because both have the same image in
$H^1(K_S,J)$. The $H^0$ exceptions have already been excluded in the
characters under consideration. Therefore the local Kummer dimension
is the number of entries of (G16), or (G15), in Shu's local first image.
Those entries are exactly $24,21,18$. Taking quotients proves the
dimensions three and two for $Q_{16}$ and $Q_{15}$.

The local coefficient comparison is surjective in these components;
its kernel is precisely the weight-eight coefficient cohomology line,
which is $U_9$ under Kummer theory. The map on local Kummer subgroups
is surjective, since local Kummer classes lift, and its kernel is zero
since $U_9$ is absent from Shu's first local image. This proves (L).
In particular the local Kummer lift of a fixed component at level fifteen
is unique. One possible generator of $U_9$ is the class of
$\exp(\varpi^9)$; the convergent exponential is valid here since
$v_{31}(\varpi^9)=9/30>1/30$. Its leading unit-filtration term has degree nine. If
$\mathcal U_n=1+\varpi^n\mathcal O_\lambda$, then
$\mathcal U_1=\mu_{31}\mathcal U_2$ and logarithm and exponential give
$\mathcal U_2^{31}=\mathcal U_{32}$. Hence
$\mathcal U_1^{31}=\mathcal U_{32}$, so this degree-nine class is
not a $31$st power. The equality
$\sigma_a(\varpi)=\omega(a)\varpi$ gives its character $\omega^9$.

We next determine the global Selmer kernel at level fifteen. Any class
in it is unramified away from $S$. At the other finite places, good
reduction and residue characteristic different from $31$ identify the
unramified cohomology with the local Kummer image. Thus localization at
$S$ imposes all remaining conditions. Its first-level image is a subspace
of $E_{24}$, and it contains that line by the earlier height theorem.
To show injectivity of this first-level map, consider a class in its
kernel. In the $c$-block, vanishing of the first coordinate puts it in
$wN_{15}$; the relevant $H^0$ term is zero. The successive possible
first-level Kummer indices are then $21,18,15,12$ at coefficient levels
$12,9,6,3$, respectively. Index $21$ and index $15$ have no global
$S$-unit cohomology. Index $18$ cannot occur at level nine because
$E_{18}$ already fails at level four. Index $12$ is absent from the
global first Selmer group. Repeating the coefficient inclusions
therefore gives the zero class. At each inclusion the Selmer property
is preserved in both directions, since the image in $H^1(K,J)$ is
unchanged. This proves that the level-fifteen Selmer kernel is exactly
one line and establishes the asserted normalized uniqueness within
that Selmer kernel. The first-level map from either three-dimensional
global space onto $E_{24}$ is surjective and has a two-dimensional
kernel. Thus in either displayed global component a fixed vector
of $E_{24}$ has $31^2$ lifts unramified outside $S$ before imposing
the level-fifteen Selmer condition.
After its unique level-fifteen Selmer lift has been selected, the
isomorphism $G_{16}\to G_{15}$ gives precisely one lift.

Under the global isomorphism, the composition of $\Phi$ with
$Q_{16}\to Q_{15}$ is the rank-two localization map just analyzed.
Hence $\operatorname{rank}\Phi\geq2$. Any vector in its kernel is a
Selmer lift at level sixteen. Its image in $G_{15}$ is in the unique
line there. The global comparison is an isomorphism, so such a vector
exists nontrivially exactly when that line's normalized generator
satisfies the new local Kummer condition. The arithmetic and $c$-projections of any Selmer lift of an
$E_{24}$ vector give a lift in this particular component, so no other
component changes the criterion.

For a direct determinant comparison, let $v\in G_{16}$ be the unique
global lift of the normalized level-fifteen Selmer class. Let $u_9$
generate the kernel in (L), so $\Phi(v)=\epsilon u_9$. Choose
$x_1,x_2\in G_{16}$ whose images in $Q_{15}$ form a basis. Then
$(v,x_1,x_2)$ is a basis of $G_{16}$ and
$(u_9,\Phi(x_1),\Phi(x_2))$ is a basis of $Q_{16}$.
In these bases the matrix is $\operatorname{diag}(\epsilon,1,1)$.
In any other bases its determinant is a nonzero scalar multiple of
$\epsilon$. The unique local Kummer lift is supplied by the isomorphism
on local Kummer subgroups proved above. Subtracting it from the
restriction of $v$ realizes the same element $\epsilon u_9$.
This proves (D) and the scalar formulation.
\end{proof}

\subsection{The scope of the calculation}

A check independent of the recurrence for $l_m$ is to expand
$-\sum_e h_e(1+\lambda)^e$ by the binomial theorem and then
substitute $\lambda=\exp(u)-1$ before taking the finite logarithm.
For each of the $38$ primes $q<10001$ congruent to $1$ modulo $31$
this gives (C) with the characters from (K). Omitting the term in
degree fifteen changes the answer at the $36$ primes where
$\kappa_{16}(\operatorname{Fr}_{\mathfrak q})\ne0$.
In (R) the $31^3$ triples are distinct already by taking the
logarithm and reading the coefficients of $w,w^3,w^5$.
Conjugation by $\sigma_d$ multiplies the three parameters by
$d^3,d^9,d^{15}$, respectively. Their additions commute and
every nonidentity action has order $31$.

These calculations describe the six-dimensional coefficient
block. The determinant in (D) requires the restrictions of the
global cohomology classes and their comparison with local
Kummer classes. Even the rank-two projection to $Q_{15}$
leaves the component along $U_9$ undetermined.

\section{Remaining questions}
For every number field and every prime \(\ell\), a coordinate-power
map with exponent \(m>1\) prime to \(\ell\) leaves a closed product of classes invisible at any prescribed finite set of places (Theorem~\ref{thm-relative-main}). It remains to decide which of these classes are differences of actual Selmer sections and which lift through the nonabelian tower. Even at eleven the compact images of the three coordinate cusps agree at coefficient three, because their differences are killed by eleven. Injectivity of compact localization alone cannot select the global affine boundary. At thirty-one the rational $31$-adic Selmer group of the fivefold has dimension two. For its tenfold complement the dimension is zero or two according to whether the cyclotomic-unit class $E_{24}$ eventually fails to lift or lifts at every finite level (Corollary~\ref{cor-fermat-thirtyone-selmer-dim}). It lifts through level fifteen; any first failure must occur at an index congruent to $16$ modulo $30$. Determining whether there is such an index remains open. The fixed class-three example is a statement about the proper quintic. Going one step further requires the action in degree four; the cubic calculation concerns a different curve and does not give this action.

\chapter[Tangents from arithmetic correspondences]{Mochizuki's Hom theorem, Stix's cusp packets, and Scherr--Zieve's Belyi maps detect Grothendieck's rational tangents}
\label{ch:tangents-packet}
\begin{readerhead}
\rhitem{The question.}
Cote~149, scans~79--85 \cite{GrothCote149}. At a rational cusp of a hyperbolic curve over a number field \(K\),
the nonzero tangent vectors form a torsor under \(K^\times\), and each gives a section in the packet of the cusp;
the packet itself is a torsor under the much larger group \(\widehat{K^\times}\). On scan~85 he asks how to
recognize, in terms of the groups alone, the sections that come from tangent vectors. Scans~79--82 treat a family
of curves over a base with a section at infinity, where the tangent vectors are replaced by the nowhere vanishing
sections of the normal bundle; he leaves a sign to be fixed.

\rhitem{What it proves.}
For the line minus three points over a number field \(K\), a section \(s\) in the packet of the cusp \(0\) comes
from a tangent vector if and only if there are an open subgroup \(H\) of the fundamental group, a cusp of the
corresponding cover with a section \(\sigma\) of its packet, and two open homomorphisms \(p,q\) from \(H\) to the
fundamental group, of degrees one and two on the inertia of that cusp, such that \(p\sigma\) and \(q\sigma\) are
both conjugate to \(s\) (Theorem~\tref{thm-tangents-twohom}). The two conditions give two equations between the
parameter of \(\sigma\) and that of \(s\), of degrees one and two and with coefficients in \(K^\times\); together
they force the parameter of \(s\) into \(K^\times\). If \(p\) and \(q\) are required to be injective, so that they
come from finite étale maps, the test selects over \(\mathbb Q\) exactly the two tangent vectors \(16\) and
\(-16\) (Theorem~\tref{thm-tangents-finite}). With the exact homotopy sequence in a family, the punctured normal
bundle gives the cusp normalizer. At each finite level its extension class maps to the Chern class of the normal
bundle. The conormal bundle reverses the sign (Theorem~\tref{thm-tangents-relative}). A section comes from a nowhere
vanishing normal vector as soon as it does so at the generic point (Theorem~\tref{thm-tangents-generic}); these
sections are preserved by isomorphisms that respect a marking by the Galois group of the function field
(Proposition~\tref{prop-tangents-marked}), but not without it (Theorem~\tref{thm-tangents-unmarked}). The classes
in \(\widehat{K^\times}\) represented by elements of \(K_v^\times\) at every
finite place and by units at all but finitely many places form the group
\(K^\times\cdot\widehat{\mathcal O_K^\times}\). For \(K=\mathbb Q\)
this is \(\mathbb Q^\times\) (Proposition~\tref{prop-tangents-unitdefect}).
A unit condition on a set of primes of density one would not suffice,
even at the rational cusp zero (Example~\tref{ex-tangents-density}).

\rhitem{What it rests on.}
Mochizuki's theorem that open homomorphisms between fundamental groups of hyperbolic curves come from morphisms
\cite{M149MochizukiLocal}; Stix's description of the packets \cite{TangStix}; the theorem of Scherr and Zieve on Belyi
maps with prescribed points \cite{TangScherrzieve}; Deligne's tangential base points \cite{TangDeligne} and their
recent treatment by Hoshi, Matsumoto and Nakayama \cite{TangHmn}; the expansion of the modular function
\(\lambda\) \cite{TangCdt}; SGA~1 \cite{SGA1}. The constructions are those of an earlier paper by the
author of the chapter \cite{TangOriginal}.

\rhitem{What stays open.}
A characterization that uses only automorphisms of the fundamental group of the line minus three points is not
given. Over a number field other than \(\mathbb Q\) the injective test selects parameters among \(16\) times the
roots of unity, and which of them occur is not determined.
\end{readerhead}

\noindent\emph{Methods used:} cusp packets, the open Hom theorem,
marked Belyi maps, modular uniformization, and Kummer descent.

\section{Grothendieck's question and the results}
\label{sec-tangents-intro}

Grothendieck asks how to distinguish the sections arising from ordinary
tangent vectors inside the completed Kummer torsor of all cusp sections.
The question occurs in cote~149, scan~85 (his p.~42; archive sheet~84), after the relative normalizer
and normal-line discussion on scans~79--82
\citep[cote~149, scans~79--85]{GrothCote149}. The homotopy hypothesis is explicit in that
discussion; the normal-versus-conormal sign is left to be fixed.
We fix it by root covers below.

For the arithmetic tripod, two open homomorphisms with local degrees
one and two characterize the ordinary tangents. Requiring both
homomorphisms to be injective changes the answer: over the rationals
it leaves exactly the parameters $16$ and $-16$. The relative result
uses the full generic arithmetic marking; an explicit automorphism
shows why the smaller unmarked diagram need not preserve its geometric
subset. Mochizuki's open Hom theorem, Stix's cusp-packet theorem,
and Scherr--Zieve's marked Belyi theorem are the principal inputs.
The recognition constructions are due to the AI-produced account
\citep{TangOriginal}; the human methods used in their proofs are identified
at each step.

Here is the distinction over a number field $K$. At a rational cusp of a
hyperbolic curve, nonzero tangent vectors form a torsor under $K^\times$.
All conjugacy classes of cusp sections form a torsor under
\[
 \Tangwh{K^\times}:=\varprojlim_{n\geq1}K^\times/(K^\times)^n
       \simeq H^1(G_K,\TangTate),
 \qquad G_K=\TangGal(\TangKbar/K).
\]
The transition maps are the natural quotient maps, and the index set is
ordered by divisibility. The Kummer map
$\kappa_K:K^\times\to\Tangwh{K^\times}$ is injective. Its image is
proper. The word \emph{geometric} below means that the parameter lies
in this ordinary multiplicative group. It does not mean every section
of a cusp normalizer. We use the full profinite fundamental group
throughout.

Put $U_K=\TangPP^1_K\setminus\{0,1,\infty\}$, with its standard
coordinate $z$, and let
\[
 E_K=\pi_1(U_K),\qquad
 \Delta_K=\pi_1(U_{\TangKbar}),\qquad
 1\longrightarrow\Delta_K\longrightarrow E_K
       \longrightarrow G_K\longrightarrow1.
\]
Base points are chosen compatibly; changing them has the usual
geometric inner ambiguity. Fix a lift of the cusp $0$ and its inertia
subgroup $I_0\subset\Delta_K$. The normalizer $N_{E_K}(I_0)$ maps
onto $G_K$ with kernel $I_0\simeq\TangTate$. Write $s_t$ for the
section induced by the tangent vector $v$ with $dz(v)=t\in K^\times$.
Its coordinate, relative to $s_1$, is $\kappa_K(t)$.

If $H\subset E_K$ is an open subgroup mapping onto $G_K$, its
corresponding finite \Tangetale{} cover is geometrically connected.
A \emph{cusp inertia subgroup} of $H$ is an intersection
$H\cap aI_i a^{-1}$, where $I_i$ is one of the three peripheral
inertia subgroups and $a\in\Delta_K$. Thus the term refers to a
closed subgroup, not merely its conjugacy class. The peripheral
classes can also be recognized by the established cyclotomic-normalizer
criterion, recalled in Section~\ref{sec-tangents-packets}.

\begin{theorem}[Two open homomorphisms]
\leavevmode\clubpenalty=10000\relax\label{thm-tangents-twohom}\ignorespaces
Let $K$ be a number field and let
$s:G_K\to N_{E_K}(I_0)$ be a continuous section. Its geometric
conjugacy class is $[s_t]$ for some $t\in K^\times$ if and only if
there are an open subgroup $H\subset E_K$ mapping onto $G_K$,
a cusp inertia subgroup $J\subset H$, a continuous section
$\sigma:G_K\to N_H(J)$, and continuous open homomorphisms
$p,q:H\to E_K$ over $G_K$, such that
\begin{equation}\label{eq-tangents-twohom}
 \begin{gathered}
 p|_J:J\xrightarrow{\sim}I_0,\qquad
 q(j)=p(j)^2\quad(j\in J),\\
 [p\sigma]=[q\sigma]=[s]
       \quad\text{modulo conjugation by }\Delta_K.
 \end{gathered}
\end{equation}
No geometricity condition is imposed on $\sigma$.
The same test after restriction to some finite extension of $K$
is equivalent to the test over $K$.
For every prescribed $t\in K^\times$, the data $H,J,p,q$ can be
chosen so that the common image in \eqref{eq-tangents-twohom}, as
$\sigma$ varies in that cusp packet, is uniquely $[s_t]$.

The inputs are the open Hom theorem for hyperbolic curves over number
fields, the marked Belyi theorem, and the injectivity of cusp packets.
No surjectivity assertion in the section conjecture is assumed.
\end{theorem}

Theorem~\ref{thm-tangents-twohom} gives a relation entirely in the
arithmetic tripod and its open subgroups. It recognizes the ordinary
tangents even though the source section ranges over a whole completed
packet. Allowing open maps is essential for this particular relation.

\begin{theorem}[The finite \Tangetale{} restriction]
\leavevmode\clubpenalty=10000\relax\label{thm-tangents-finite}\ignorespaces
In Theorem~\ref{thm-tangents-twohom}, over $\TangQ$, require in addition
that $p$ and $q$ be injective. The selected classes are exactly
$[s_{16}]$ and $[s_{-16}]$.

Over an arbitrary number field $K$, every common image selected by
this restricted test has parameter in $16\mu(K)$, where $\mu(K)$
denotes the roots of unity in $K$. The same inclusion holds if the
local inertia degrees $1,2$ are replaced by any unequal positive
integers $d,e$, with both maps injective and open and with the same
common-image equation. In particular the union of all these tests
over $\TangQ$ still gives exactly $[s_{16}]$ and $[s_{-16}]$.

The injectivity condition is equivalent to the two reconstructed
maps of curves being finite \Tangetale. The normalization of the number
$16$ is the coordinate $z$ on $U_K$ fixed above.
\end{theorem}

There is no claim here that every element of $16\mu(K)$ occurs over
every number field. Nor does an equal-degree test have this conclusion:
taking $p=q$ makes every section in the chosen packet a common image.
Section~\ref{sec-tangents-finite} proves the unequal-degree statement
without dividing by $e-d$ in a completed multiplicative group.

The relative question asks whether the analogous geometric subset is
preserved by automorphisms of a diagram of profinite groups. A boundary
section of a smooth relative curve has a normal line $V$; a nowhere-zero
section of $V$ gives a section of its punctured-line fundamental group.
Theorem~\ref{thm-tangents-relative} identifies that group with a cusp
normalizer under a stated homotopy hypothesis. The following example
shows why the precise marking of the diagram matters.

\begin{theorem}[An unmarked relative diagram]
\leavevmode\clubpenalty=10000\relax\label{thm-tangents-unmarked}\ignorespaces
Let
\[
 S=\TangSpec\TangQ[t,t^{-1}],\qquad
 U=S\times_{\TangQ}U_{\TangQ},
\]
and mark the relative cusp $0$, its inertia $I$, and the constant
normal basis $b_0$. Set $\Pi=\pi_1(U)$, $G=\pi_1(S)$ and
$N=N_\Pi(I)$. The diagram
\[
 I\subset N\subset\Pi\longrightarrow G\longrightarrow G_{\TangQ},
\]
together with the section $G\to N$ from $b_0$ and the section
$G_{\TangQ}\to G$ from $t=1$, has an automorphism which fixes $I$ and
$G_{\TangQ}$ pointwise but sends the class induced by $t b_0$ to a
class induced by no nowhere-zero global normal vector.
The automorphism is permitted to act nontrivially on $G$. \end{theorem} \sourcecredit{The inputs are \citet[\S\S15.19 and 15.26]{TangDeligne}; \citet[Propositions~1--4 and Remark~1]{TangHmn}; \citet[Propositions~11 and 16; Theorems~17 and 30]{TangStix}; \citet[Theorems~A and B; Theorems~16.5
and 17.1]{M149MochizukiLocal}; \citet[Theorem~1.1]{TangScherrzieve}; \citet[\S1, equation~(1.0.2)]{TangCdt}; \citet[Theorem~3.1 and proof,
pp.~415--417]{TangFilom}; \citet[\S\S3.3--3.5, Corollary~3.12 and Lemma~3.16]{TangWickelgren}.} Consequently these data do not support an isomorphism-invariant rule
selecting exactly the global geometric tangents. In contrast,
Proposition~\ref{prop-tangents-marked} proves functorial recognition
when the diagram includes the generic Galois group, its map to $G$,
and its restriction to the Galois group of an identified number field.
Its principal geometric step is
Theorem~\ref{thm-tangents-generic}: a generic rational vector whose
section extends to a normal base extends uniquely as a nowhere-zero
global vector. That step needs no finite-generation assumption on
the Picard group.

\subsection{Earlier work and the division of credit}

Deligne constructs tangential base points and their relative
specialization functor \citep[\S\S15.19 and 15.26]{TangDeligne}.
Hoshi, Matsumoto and Nakayama give a recent log-geometric formulation
of tangential morphisms, their composition and their dependence on a
first-order conormal basis \citep[Propositions~1--4 and Remark~1]{TangHmn}.
That construction starts from geometric tangential data; the question
here is how to recognize their image among all cusp sections.
Stix develops Nakamura's description of inertia and cusp sections:
the packet is a Kummer torsor, its map to the full section set is
injective under the applicable arithmetic hypotheses, and peripheral
inertia is group-theoretically recognizable
\citep[Propositions~11 and 16; Theorems~17 and 30]{TangStix}.
These results describe the whole packet. They do not identify its
ordinary tangent subset by the relation of
Theorem~\ref{thm-tangents-twohom}.

Mochizuki's Hom theorems reconstruct dominant maps of hyperbolic curves
from open homomorphisms, and reconstruct regular function fields from
their marked Galois groups \citep[Theorems~A and B; Theorems~16.5
and 17.1]{M149MochizukiLocal}. We use these theorems as established inputs.
Scherr and Zieve's marked Belyi theorem gives an open subset
of the source finite \Tangetale{} over the tripod
\citep[Theorem~1.1]{TangScherrzieve}. The recognition relation results
from combining those inputs with an exact comparison of two local
Kummer maps. The finite \Tangetale{} calculation uses the classical
uniformization of the tripod and its lambda expansion, in the
normalization of \citet[\S1, equation~(1.0.2)]{TangCdt}; it does not use
their unbounded-denominators theorem.
Filom classifies pairs of Belyi functions with a common boundary which
generate the source function field \citep[Theorem~3.1 and proof,
pp.~415--417]{TangFilom}. His proof uses the rational commensurator of
the level-two group. Our coefficient calculation uses that classical
commensurator but needs no function-field generation assumption; it
extracts an arithmetic condition on a common section image.

Wickelgren computes lower-central-series obstructions to sections and
the Kummer coordinates of rational tangential points
\citep[\S\S3.3--3.5, Corollary~3.12 and Lemma~3.16]{TangWickelgren}.
Those obstructions concern images in nilpotent quotients. The present
recognition theorem instead tests a given full cusp section by
homomorphisms of full arithmetic curve groups.
The relative marked statement below is a consequence of the known
Hom theorems together with a generic-to-global argument; it is not
a new field reconstruction theorem. The unmarked example shows a
specific failure of functorial recognition after the generic marking
is omitted.

The cohomological facts needed to pass from ordinary units to their
power completion are standard Kummer theory and Jannsen's
continuous-cohomology comparison. We state the relevant limit
hypotheses in Section~\ref{sec-tangents-lines}. Section~\ref{sec-tangents-local}
computes the resulting local arithmetic tests explicitly, including
the unit ambiguity over a general number field and the restriction
on valuation support in idelic gluing over $\TangQ$.

\subsection{Proof overview}

The main difficulty in Theorem~\ref{thm-tangents-twohom} is that the
unknown source section is allowed a completed Kummer parameter.
The Hom theorem turns the group maps into two maps of curves.
Near the selected cusp they have the forms $a u+\cdots$ and
$b u^2+\cdots$. A source parameter $\beta$ therefore has images
$\kappa_K(a)+\beta$ and $\kappa_K(b)+2\beta$. Equality forces
$\beta=\kappa_K(a/b)$ and common image $\kappa_K(a^2/b)$.
Conversely, the maps $u$ and $u^2/t$ have unique common tangent
image $t$. A marked Belyi map embeds the fundamental group of a
smaller open set as an open subgroup. See
Section~\ref{sec-tangents-twohom}.

For Theorem~\ref{thm-tangents-finite}, injectivity first forces the
maps to be finite \Tangetale, by Euler characteristic and
Riemann--Hurwitz. Their complex uniformizations differ by a rational
projective transformation commensurating the level-two modular group.
At a common cusp the leading coefficient of lambda is $16$.
Eliminating the source parameter leaves a torsion class after
subtracting $\kappa_K(16)$. The torsion in $\Tangwh{K^\times}$ is
exactly $\mu(K)$, so every common image lies in $16\mu(K)$.
Two degree-two maps give each sign over $\TangQ$; see
Section~\ref{sec-tangents-finite}.

For Theorem~\ref{thm-tangents-unmarked}, the product curve group has
two separate geometric factors. Scaling the base inertia by a
profinite unit preserves the diagram and its constant splittings.
It changes the slope of the tangent $t b_0$ from an integer to a
nonintegral profinite integer. Global units of $\TangQ[t,t^{-1}]$ have
integer slopes, so none realizes the new section. In the marked
setting, all-exponent Kummer ramification makes the orders of a
generic tangent coefficient vanish at every prime divisor of the
base. Normality then extends the coefficient and its inverse.
Sections~\ref{sec-tangents-relative} and~\ref{sec-tangents-marking}
give these arguments.

\section{Cusp packets and tangent coordinates}
\label{sec-tangents-packets}

This section fixes the local conventions and the arithmetic facts used
to interpret the correspondence relation.
For a field $F$ of characteristic zero write $T=\TangTate$ with its
cyclotomic $G_F$-action. Cohomology of profinite groups with this
coefficient means continuous cohomology. Multiplication in a field is
written additively after applying $\kappa_F$.

\begin{proposition}[Known cusp-packet facts]
\leavevmode\clubpenalty=10000\relax\label{prop-tangents-packet}\ignorespaces
Let $X/F$ be a smooth hyperbolic curve, with $F$ finitely generated
over $\TangQ$, and let $c$ be an $F$-rational point of its boundary.
For a lift of $c$, let $I_c$ denote its inertia. Then
\[
 1\longrightarrow I_c\simeq T\longrightarrow N_{\pi_1(X)}(I_c)
       \longrightarrow G_F\longrightarrow1
\]
is the cusp decomposition extension. A nonzero $F$-rational tangent
splits it. Its $I_c$-conjugacy classes of sections form a torsor under
$H^1(G_F,T)$ and inject into the geometric conjugacy classes of
sections of $\pi_1(X)\to G_F$. Distinct rational cusps have disjoint
packets. In the geometric group, $I_c$ is self-normalizing; the
normalizer of any nontrivial closed subgroup of $I_c$ is the same
cusp normalizer in the corresponding arithmetic group.
\end{proposition} \sourcecredit{The inputs are \citet[Proposition~11, p.~7; Proposition~16, Theorem~17 and
Remark~18, p.~8]{TangStix}; \citet[Corollary~7.2, author p.~23]{TangConrad}; \citet[Theorem~30 and Corollaries~31--32, pp.~11--12]{TangStix}.} These are the normalizer and packet results of
\citet[Proposition~11, p.~7; Proposition~16, Theorem~17 and
Remark~18, p.~8]{TangStix}. The arithmetic hypothesis in Remark~18
follows here from the finite generation of rational points on abelian
varieties over finitely generated fields
\citep[Corollary~7.2, author p.~23]{TangConrad}. We shall also use the recognition of peripheral
inertia from the cyclotomic action in an open normalizer
\citep[Theorem~30 and Corollaries~31--32, pp.~11--12]{TangStix}.
Thus the peripheral subgroups in the main theorem may be specified
by these intrinsic properties. Their orientation is the Kummer
orientation arising from a local parameter.

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-packet}\ignorespaces
We give the route of Stix's proof in the present notation. A local
parameter at the rational cusp supplies compatible root covers and a
section. Their inertia is $\widehat{\TangZ}(1)$. Two sections differ by
a continuous cocycle, and conjugation by inertia changes that cocycle
by a coboundary. This gives the asserted $H^1$-torsor.

The local argument in Stix's Proposition~16 says that two distinct
prolonged cusp inertia groups have trivial intersection. Its key step
is to pass to a finite cover where the two prolonged cusps are
distinct and there are at least three cusps. The boundary classes in
the geometric abelianization have just the diagonal relation; the
classes of two distinct cusps therefore generate disjoint procyclic
subgroups. A purported nontrivial intersection would remain
nontrivial after passage to an open subgroup, since inertia is
torsion-free. This is a contradiction. An element normalizing
inertia must consequently stabilize its prolonged cusp, which
identifies the arithmetic normalizer with the decomposition group
and its geometric kernel with inertia. The same argument works for
any nontrivial closed subgroup of inertia. Conversely such a closed
subgroup is characteristic in the procyclic inertia group, so the
whole decomposition group normalizes it.

For packet injectivity, the arithmetic input is injectivity of the
point-section map on proper curves of genus at least two over finite
extensions of $F$. It follows from the Kummer map of the Jacobian:
the rational-point group is finitely generated, and an element whose
class vanishes in all power quotients is zero. Stix's Theorem~17
passes to proper completions of sufficiently ramified finite
neighborhoods of the section. Two cusp sections having the same
global class then induce the same point section on every such
completion, so their prolonged cusps agree. A conjugator between
two sections in one packet must stabilize that prolonged cusp;
being geometric, it belongs to inertia. The sections were therefore
already inertia-conjugate. If the original rational cusps are
different, their proper point sections are different at a suitable
neighborhood, proving disjointness. The finite neighborhood and
proper point-separation steps are precisely those in Stix's cited
proof; they use no surjectivity of the point-section map.
\end{proof}

\begin{lemma}[Kummer injectivity and torsion]
\leavevmode\clubpenalty=10000\relax\label{lem-tangents-kummer}\ignorespaces
If $F$ is finitely generated over $\TangQ$, then
$\kappa_F:F^\times\to\Tangwh{F^\times}$ is injective and
$T^{G_F}=0$. If $K$ is a number field, the torsion subgroup of
$\Tangwh{K^\times}$ is exactly $\kappa_K(\mu(K))$. \end{lemma} \sourcecredit{The inputs are \citet[Tag~031T]{TangStacks}; \citet[Theorem~5.1]{TangMilneant}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-kummer}\ignorespaces
Let $k$ be the algebraic closure of $\TangQ$ in $F$; it is a number
field. Choose a normal projective $k$-model of $F$. If
$x\in\bigcap_n(F^\times)^n$, its order at every prime divisor is
divisible by every positive integer and hence is zero. A normal
noetherian domain is the intersection of its height-one localizations
inside its fraction field \citep[Tag~031T]{TangStacks}. Applying this
fact on affine opens to $x$ and $x^{-1}$ shows that they are global
regular functions on the projective model. They therefore lie in
$k$; the constant field is algebraically closed in $F$. Every
$n$th root of $x$ lying in $F$ is algebraic over $k$ and hence
also lies in $k$. Its finite-prime orders vanish. Dirichlet's unit
theorem \citep[Theorem~5.1]{TangMilneant} now places $x$ in the
intersection of all power subgroups of the finitely generated group
$\mathcal O_k^\times$, which is $\{1\}$. This proves injectivity.
The roots of unity of $F$ belong to $k$ and form a finite group.
There is consequently no nonzero compatible system of roots of unity
fixed by $G_F$, which proves $T^{G_F}=0$.

For the torsion assertion, the valuation sequence identifies
$K^\times/\mu(K)$ as an extension of the free abelian group of
principal fractional ideals by the free abelian group
$\mathcal O_K^\times/\mu(K)$. The extension splits because its
quotient is free. Thus $K^\times=\mu(K)\times B$ for a free
abelian group $B$, possibly of infinite rank. If $(e_i)$ is a basis,
the coordinate maps embed
\[
 \Tangwh B=\varprojlim_n B/nB\ \longrightarrow\prod_i\TangZhat.
\]
Indeed zero in every coordinate implies zero in the direct sum
$B/nB$ for each $n$. The target is torsion-free. Since
$\Tangwh{K^\times}=\mu(K)\times\Tangwh B$, all its torsion is in
$\mu(K)$, independently of the chosen splitting.
\end{proof}

The Kummer injectivity and invariant-vanishing assertions also appear,
at the more general sub-\(p\)-adic scope, in
\citet[Lemmas~3.2 and~3.5]{TangBresciani}.
The completed-torsion assertion in the present lemma is the further
free-group calculation written above.
The finite-extension descent used in
Theorem~\ref{thm-tangents-twohom} has the human antecedent
\citet[Lemma~3.6]{TangBresciani}; its two-homomorphism recognition
criterion has the additional content stated in that theorem.

\begin{lemma}[The local map on a packet]
\leavevmode\clubpenalty=10000\relax\label{lem-tangents-localmap}\ignorespaces
Let $f:X\to Y$ be a dominant morphism of smooth curves over a
characteristic-zero field $F$, and suppose a rational boundary point
$c$ maps to a rational boundary point $d$. For parameters $u$ at $c$
and $z$ at $d$, write
\[
 f^*z=a u^m(1+uA(u)),\qquad a\in F^\times,\quad m>0.
\]
On Kummer packet coordinates the induced map is
\begin{equation}\label{eq-tangents-localmap}
 \beta\longmapsto\kappa_F(a)+m\beta.
\end{equation}
Inertia maps by multiplication by $m$. A tangent with $du(v)=t$
has parameter $\kappa_F(t)$; a conormal parameter changed from $u$
to $a u$ changes its reference section by $-\kappa_F(a)$. \end{lemma} \sourcecredit{For tangential specialization see
\citet[\S15]{TangDeligne}. For the signs and the choice of
origin compare \cite[F.17--F.18]{IIIBPoints} and Tome~III.A,
Chapter~18, \emph{Splittings at a puncture}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-localmap}\ignorespaces
Orient inertia by $\zeta:u^{1/n}\mapsto\zeta_nu^{1/n}$ and
use $\kappa_F(a)(g)=g(a^{1/n})/a^{1/n}$. In $F[[u]]$ the unit
$1+uA(u)$ has a unique $n$th root with constant term one.
Its coefficients are determined successively, since at each step
the new coefficient is multiplied by the invertible integer $n$.
The tower of roots of $f^*z$ is therefore, up to this uniquely
normalized factor, the product of roots of $a$ and the $m$th powers
of roots of $u$. Galois action on this product gives
\eqref{eq-tangents-localmap} at every level and in the inverse limit.
The geometric action gives multiplication by $m$ on inertia.

The section fixing roots of $a u$ differs from the section fixing
roots of $u$ by $-\kappa_F(a)$. A tangent $du(v)=t$ uses the
normalized coordinate $u/t$ and hence has class $+\kappa_F(t)$.
This also shows that higher terms in a change of parameter do not
affect the tangent class. The construction is the local form of
Deligne's tangential specialization \citep[\S15]{TangDeligne}.
For a divisor with a signed order of contact see
\eqref{cl-eq:signed-contact}. There the factor $h^{-\mu}$
comes from changing the conormal frame on the source.
\end{proof}

\begin{proposition}[The isolated extension]
\leavevmode\clubpenalty=10000\relax\label{prop-tangents-bare}\ignorespaces
For a number field $K$, automorphisms of $T\rtimes G_K$ inducing
the identity on both $T$ and $G_K$ act transitively on its
$T$-conjugacy classes of sections. In particular this isolated
extension does not determine its ordinary tangent subset invariantly.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-bare}\ignorespaces
If $b:G_K\to T$ is a continuous cocycle, the formula
\[
 (a,g)\longmapsto(a+b(g),g)
\]
defines a continuous group automorphism, with inverse obtained by
replacing $b$ by $-b$. The cocycle identity is exactly the condition
that it preserve multiplication. It sends the zero section to the
class of $b$. Thus the action is transitive.
The ordinary subset is proper. For example, a nonintegral
$\alpha\in\TangZhat$ defines $2^\alpha\in\Tangwh{\TangQ^\times}$,
whose $2$-adic prime valuation in $\TangZhat$ is $\alpha$, so it is not
the class of a rational number. For any number field one can use a
nonintegral profinite exponent on an element with nonzero valuation;
choose the exponent so that this valuation is not an ordinary integer.
The same transitivity therefore moves an ordinary parameter outside
the ordinary subset. This concerns the isolated extension; the full
curve group in Theorem~\ref{thm-tangents-twohom} supplies more data.
\end{proof}

\section{The two-map recognition theorem}
\label{sec-tangents-twohom}

We prove Theorem~\ref{thm-tangents-twohom} by translating its group
relation into a comparison of two local coefficients.

\begin{proof}[Proof of Theorem~\ref{thm-tangents-twohom}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-twohom}\ignorespaces
The open subgroup $H$ corresponds to a connected finite \Tangetale{}
cover $V\to U_K$. Since $H\to G_K$ is onto, $V$ is
geometrically connected. Its chosen cusp inertia $J$ is the inertia
of a boundary point $c$ of the smooth completion $\overline V$.
The section $\sigma$ normalizes $J$ and maps onto $G_K$, so $c$
is $K$-rational by the decomposition-group description in
Proposition~\ref{prop-tangents-packet}.

Mochizuki's open Hom theorem realizes $p$ and $q$, up to their
geometric inner ambiguity, as dominant $K$-morphisms
\[
 P,Q:V\longrightarrow U_K
\]
\citep[Theorem~A, p.~3; Theorem~16.5 and the following full
profinite statement, p.~86]{M149MochizukiLocal}.
They extend to the smooth proper completions. Their nontrivial
inertia images imply $P(c)=Q(c)=0$: a map extending to an interior
point kills the corresponding local inertia. Their inertia indices
are the positive local degrees. A $K$-rational parameter $u$ at $c$
therefore gives
\[
 P=a u(1+uA(u)),\qquad Q=b u^2(1+uB(u)),
       \qquad a,b\in K^\times.
\]

Let $\beta\in\Tangwh{K^\times}$ be the parameter of $\sigma$ relative
to the tangent $du=1$. Both image sections belong to the packet at
$0$, because they normalize a nontrivial subgroup of $I_0$.
Lemma~\ref{lem-tangents-localmap} gives their parameters as
$\kappa_K(a)+\beta$ and $\kappa_K(b)+2\beta$.
Packet injectivity in Proposition~\ref{prop-tangents-packet} turns
the equality of geometric conjugacy classes into equality of these
parameters. Thus
\begin{equation}\label{eq-tangents-elimination}
 \beta=\kappa_K(a/b),\qquad [s]=[s_{a^2/b}].
\end{equation}
This proves the implication from the relation to an ordinary tangent.
In particular the source parameter is forced to be ordinary; it was
not an assumption on $\sigma$.

Conversely fix $t\in K^\times$ and put
\[
 W=\TangPP^1_K\setminus
    \bigl(\{0,1,\infty\}\cup\{u:u^2=t\}\bigr).
\]
The functions $P(u)=u$ and $Q(u)=u^2/t$ define dominant maps
$W\to U_K$. At $u=0$ their local degrees are one and two, and
the tangent of value $t$ has common image of value $t$.
The finite complement of $W$ is Galois-stable, including when the
roots of $u^2=t$ are not rational. By the marked Belyi theorem
\citep[Theorem~1.1]{TangScherrzieve}, there is a finite map
$b:\TangPP^1_K\to\TangPP^1_K$ whose branch values lie in
$\{0,1,\infty\}$ and which sends every point of this complement
into that set. Consequently
\[
 V=b^{-1}(U_K)\subset W,
       \qquad b:V\longrightarrow U_K
\]
is a geometrically connected finite \Tangetale{} cover. It places
$\pi_1(V)$ inside $E_K$ as an open subgroup $H$ mapping onto
$G_K$. The cusp at $u=0$, its inertia $J$, and its tangent of
value $t$ give the required section $\sigma$.

The induced maps $p,q:H\to E_K$ are open. For $P$, the map is
the open immersion $V\subset U_K$, which is surjective on
fundamental groups. For $Q$, it factors as the open immersion
\[
 V\subset\TangPP^1_K\setminus\{0,\infty,u^2=t\}
\]
followed by the finite \Tangetale{} degree-two map $u\mapsto u^2/t$.
An open immersion of normal curves is surjective on fundamental
groups because every connected finite \Tangetale{} cover remains connected
on a nonempty open subset. A finite \Tangetale{} map has open image.
Both maps are therefore open over $G_K$.
Their inertia maps are exactly those in
\eqref{eq-tangents-twohom}. The ramification of $b$ at $0$ does
not enter these two inertia degrees; those are the degrees of
$P,Q$.

For these fixed maps, the common-image equation is
$\beta=\kappa_K(1/t)+2\beta$, so its only source parameter is
$\kappa_K(t)$ and its only image is $[s_t]$. This proves the
prescribed-image assertion as well as the converse. Geometric
changes of paths conjugate the subgroups and maps and do not
alter the relation. After two inertia representatives have been
aligned, a remaining geometric conjugator preserving their cusp
lies in $I_0$, by Proposition~\ref{prop-tangents-packet}; it acts
trivially on $I_0$ and preserves the displayed inertia equations.

It remains to prove descent. Suppose the relation holds after a
finite extension, and enlarge it to a finite Galois extension
$L/K$. The implication already proved over $L$ gives
\[
 \operatorname{res}_{L/K}(\alpha)=\kappa_L(v),
       \qquad v\in L^\times,
\]
where $\alpha$ is the coordinate of $s$. The left-hand side is
$\TangGal(L/K)$-invariant. Lemma~\ref{lem-tangents-kummer} implies
$\gamma(v)=v$ for every $\gamma\in\TangGal(L/K)$, so $v\in K^\times$.
Restriction $H^1(G_K,T)\to H^1(G_L,T)$ is injective. To see
this directly, adjust a cocycle by a coboundary so that it vanishes
on $G_L$. The cocycle identity then makes each of its values fixed
by $G_L$. Those fixed values vanish by
Lemma~\ref{lem-tangents-kummer}. Thus $\alpha=\kappa_K(v)$,
and the construction over $K$ gives the required relation.
Restriction of a relation over $K$ gives one over every finite
extension by base change, which proves the other implication.
\end{proof}

\begin{example}[A witness for the tangent two]
\leavevmode\clubpenalty=10000\relax\label{ex-tangents-two}\label{proof-tangents-two}\ignorespaces
Over $\TangQ$ take
\[
 b(u)=2u^2-u^4,\qquad P(u)=u,\qquad Q(u)=u^2/2.
\]
The derivative $b'(u)=4u(1-u^2)$ shows that its finite branch
values are $0,1$; infinity supplies the third. Moreover
\[
 b^{-1}\{0,1,\infty\}
   =\{0,1,-1,\sqrt2,-\sqrt2,\infty\}.
\]
Deleting these six points gives a finite \Tangetale{} cover of $U_\TangQ$
and a common domain for $P,Q$. At zero the leading coefficients
are $1$ and $1/2$, so \eqref{eq-tangents-elimination} gives the
unique common image $s_2$. All these assertions follow directly
from the displayed polynomial identities.
\end{example}

\section{What finite \Tangetale{} correspondences can recognize}
\label{sec-tangents-finite}

The restriction in Theorem~\ref{thm-tangents-finite} is governed by
the complex uniformization of the tripod. We first justify the
translation from an injective group map to a covering of curves.

\begin{lemma}[Injective open Hom maps]
\leavevmode\clubpenalty=10000\relax\label{lem-tangents-injective}\ignorespaces
Let $V,W$ be smooth affine hyperbolic curves over a number field $K$.
A dominant morphism $f:V\to W$ inducing an injective open map on
arithmetic fundamental groups is finite \Tangetale. Conversely every
finite \Tangetale{} morphism induces such a map. \end{lemma} \sourcecredit{The inputs are \citet[Expos\'e~XIII, Corollaire~2.12]{SGA1}; \citet[Tag~0C1D]{TangStacks}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-injective}\ignorespaces
The open image of $\pi_1(V)$ defines a connected finite \Tangetale{} cover
$W'\to W$. Since $f_*$ has that image, the finite-cover lifting
criterion gives a lift $r:V\to W'$. Its map on arithmetic
fundamental groups, and therefore on geometric fundamental groups,
is an isomorphism. The latter groups are free profinite of ranks
$1-\chi(V)$ and $1-\chi(W')$, by the presentation of affine
curve groups \citep[Expos\'e~XIII, Corollaire~2.12]{SGA1}.
Their ranks agree, so $\chi(V)=\chi(W')<0$.

Extend $r$ to the smooth proper completions, with degree $a\geq1$.
The inverse image of the boundary of $W'$ is contained in the
boundary of $V$. Let $R_{\mathrm{int}}$ be the total ramification
degree over interior points of $W'$, including ramification at any
deleted source point, and let $m$ count the additional deleted source
points mapping to that interior. Riemann--Hurwitz
\citep[Tag~0C1D]{TangStacks}, followed by subtraction of the boundary
cardinalities, gives
\begin{equation}\label{eq-tangents-euler}
 \chi(V)=a\chi(W')-R_{\mathrm{int}}-m.
\end{equation}
For completeness, if $r'$ is the number of target boundary points,
the sum of ramification indices over them is $a r'$; subtracting
their number of preimages cancels exactly the boundary part of
Riemann--Hurwitz. The $m$ further deletions account for the remaining
term. All quantities other than $\chi(W')$ on the right of
\eqref{eq-tangents-euler} are nonnegative. Equality of the two Euler
characteristics implies
$R_{\mathrm{int}}+m=(a-1)\chi(W')$, hence $a=1$ and
$R_{\mathrm{int}}=m=0$. The proper map is then an isomorphism and
the open boundaries agree. Thus $r$ is an isomorphism and $f$ is
finite \Tangetale. The converse is the finite-cover correspondence.
\end{proof}

\begin{lemma}[The coefficient relation at a common cusp]
\leavevmode\clubpenalty=10000\relax\label{lem-tangents-coefficients}\ignorespaces
Let $P,Q:V\to U_K$ be finite \Tangetale{} maps, and suppose a
$K$-rational cusp $c$ maps to $0$ under both. If a $K$-rational
parameter $u$ at $c$ gives
\[
 P=A u^d+O(u^{d+1}),\qquad Q=B u^e+O(u^{e+1}),
       \qquad A,B\in K^\times,
\]
then
\begin{equation}\label{eq-tangents-coefficients}
 A^e/B^d=16^{e-d}\xi\quad\text{for some }\xi\in\mu(K).
\end{equation} \end{lemma} \sourcecredit{The inputs are \citet[\S1, equation~(1.0.2)]{TangCdt}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-coefficients}\ignorespaces
Fix an embedding $K\hookrightarrow\TangC$. Let
$\Gamma=\overline\Gamma(2)\subset\TangPSL_2(\TangR)$ denote the image
of the principal congruence group of level two. In the standard
uniformization,
\begin{equation}\label{eq-tangents-lambda}
 U_K(\TangC)=\Gamma\backslash\TangHH,\qquad
 z=\lambda(\tau)=16q+O(q^2),\qquad q=e^{\pi i\tau}.
\end{equation}
The product expansion and this normalization appear in
\citet[\S1, equation~(1.0.2)]{TangCdt}. The coefficient $16$ uses
that normalization; Filom's modular-curve discussion chooses a
different ordering of the three cusp values. We use his
commensurator argument, not that ordering. The covering $P$ identifies the
universal cover of $V(\TangC)$ with $\TangHH$ and its deck group with
a finite-index subgroup $\Lambda\subset\Gamma$. A lift of the
second covering is an automorphism of $\TangHH$, so
\[
 Q(\tau)=\lambda(\alpha\tau),\qquad
       \alpha\in\TangPSL_2(\TangR),
\]
and $\alpha\Lambda\alpha^{-1}$ is also of finite index in
$\Gamma$. Thus $\alpha$ commensurates $\Gamma$.

We give the commensurator calculation needed here. The fixed points
of parabolic elements of $\Gamma$ are exactly $\TangPP^1(\TangQ)$.
An integral parabolic matrix has a rational eigenline. Conversely
every rational point is the image of infinity under an element of
$\TangPSL_2(\TangZ)$, and a positive power of the conjugate of an integral
translation lies in $\Gamma$. Passing to a finite-index subgroup
does not change this set of parabolic fixed points, since a positive
power of each group element belongs to that subgroup. A commensurator
therefore permutes $\TangPP^1(\TangQ)$. In particular its images of
$0,1,\infty$ are three distinct rational projective points. The
unique projective transformation with those images has rational
coefficients, so
\[
 \alpha\in\TangPGL_2^+(\TangQ).
\]
Conversely a positive-determinant rational matrix commensurates
$\TangPSL_2(\TangZ)$: the lattices $\TangZ^2$ and its image are
commensurable, and their simultaneous stabilizer has finite index
in both lattice stabilizers. Intersecting with the finite-index
subgroup $\Gamma$ proves that the commensurator is precisely
$\TangPGL_2^+(\TangQ)$.

The cusp $0$ of $U_K$ is represented by infinity in
\eqref{eq-tangents-lambda}. Since $P(c)=Q(c)=0$, change the two
covering lifts by elements of $\Gamma$ so that the chosen lift of
$c$ is infinity and $\alpha(\infty)=\infty$. We may thus write
\[
 \alpha\tau=a\tau+b,\qquad a\in\TangQ_{>0},\quad b\in\TangQ.
\]
The width of the source cusp is $2d$, so its analytic parameter is
$q_c=e^{\pi i\tau/d}$. The local degree of $Q$ implies $a=e/d$.
With $\zeta=e^{\pi i b}$ we obtain
\[
 P=16q_c^d+O(q_c^{2d}),\qquad
 Q=16\zeta q_c^e+O(q_c^{2e}).
\]
Here $\zeta$ is a root of unity. Write
$q_c=\gamma u+O(u^2)$, where $\gamma\in\TangC^\times$ need
not be algebraic. Then $A=16\gamma^d$ and
$B=16\zeta\gamma^e$, so the change of parameter cancels from
\[
 A^e/B^d=16^{e-d}\zeta^{-d}.
\]
The left side and $16^{e-d}$ lie in $K$, hence
$\xi=\zeta^{-d}$ belongs to $\mu(K)$. This proves
\eqref{eq-tangents-coefficients}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm-tangents-finite}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-finite}\ignorespaces
The Hom theorem gives maps $P,Q:V\to U_K$ as in the proof of
Theorem~\ref{thm-tangents-twohom}. Lemma~\ref{lem-tangents-injective}
proves that the additional group hypothesis is exactly that both
maps be finite \Tangetale. It also makes
$q\circ p^{-1}:p(H)\to q(H)$ an isomorphism of open arithmetic
subgroups.

Allow local degrees $d,e>0$ with $d\ne e$. Let $\beta$ be the
source packet parameter and $\alpha$ the common target parameter.
By Lemma~\ref{lem-tangents-localmap},
\[
 \alpha=\kappa_K(A)+d\beta=\kappa_K(B)+e\beta.
\]
Multiplying the first equality by $e$ and the second by $d$ and
subtracting, Lemma~\ref{lem-tangents-coefficients} gives
\begin{equation}\label{eq-tangents-torsion}
 (e-d)\bigl(\alpha-\kappa_K(16)\bigr)=\kappa_K(\xi),
       \qquad\xi\in\mu(K).
\end{equation}
The right-hand side has finite order. Since $e-d\ne0$, the element
$\alpha-\kappa_K(16)$ has finite order as well. By
Lemma~\ref{lem-tangents-kummer}, it belongs to
$\kappa_K(\mu(K))$. Hence every common image is an ordinary
tangent of parameter in $16\mu(K)$. No cancellation of an integer
in the completion has been used.

Over $\TangQ$, the only possible parameters are $16$ and $-16$.
Both occur on
\[
 V=\TangPP^1_{\TangQ}\setminus\{0,1,-1,\infty\},\qquad
 P(u)=\frac{4u}{(1+u)^2},\quad
 Q_+(u)=u^2,\quad Q_-(u)=\frac{u^2}{u^2-1}.
\]
For $P$, the inverse images of $0,1,\infty$ are respectively
$\{0,\infty\}$, $\{1\}$, $\{-1\}$, with the latter two
points double. For $Q_+$ they are $\{0\}$, $\{1,-1\}$,
$\{\infty\}$, with zero and infinity double. The map $Q_-$
is $Q_+$ followed by the automorphism $x\mapsto x/(x-1)$
of the tripod, so it has the same complete boundary preimage and
the same ramification support. Each restriction is therefore finite
\Tangetale{} of degree two.

At $u=0$ the leading coefficients of $P,Q_+,Q_-$ are
$4,1,-1$, with local degrees $1,2,2$. The source tangent $4$
has common image $16$ for $P,Q_+$, and the source tangent $-4$
has common image $-16$ for $P,Q_-$. The finite \Tangetale{} map $P$
identifies $\pi_1(V)$ with the required open subgroup of $E_\TangQ$.
Thus both parameters satisfy the original degrees-one-and-two test,
as well as its union over unequal degrees.

Finally, Example~\ref{ex-tangents-two} selects $s_2$ using open
maps, while $2\notin\{16,-16\}$. This proves strictness of the
finite \Tangetale{} restriction. When $d=e$, the left side of
\eqref{eq-tangents-torsion} is zero; the example $p=q$ confirms
that no conclusion of this form follows.
\end{proof}

\section{Normal lines and completed splitting torsors}
\label{sec-tangents-lines}

We now pass from a cusp over a field to a boundary section over a
base. This section separates the line-bundle obstruction from the
subset of splittings given by its ordinary global frames.

For an abelian group $M$ write
$\Tangwh M=\varprojlim_n M/nM$ and
$TM=\varprojlim_n M[n]$, with multiplication by $m/n$ as transition
from level $m$ to level $n$ in the second system. For unit groups
the first quotient is written multiplicatively. We use continuous
\Tangetale{} cohomology of inverse systems, not the cohomology of the
inverse-limit sheaf on the small \Tangetale{} site.

\begin{lemma}[The limiting Kummer calculation]
\leavevmode\clubpenalty=10000\relax\label{lem-tangents-limits}\ignorespaces
Let $S$ be a connected normal noetherian $\TangQ$-scheme. Set
$A_S=\Gamma(S,\mathcal O_S)^\times$, $P_S=\TangPic(S)$ and
$B_S=H^2_{\Tanget}(S,\TangG_m)$. There are exact sequences
\begin{align}
 0&\longrightarrow\Tangwh{A_S}\longrightarrow
 H^1_{\Tangcont}(S,T)\longrightarrow TP_S\longrightarrow0,
       \label{eq-tangents-limitone}\\
 0&\longrightarrow\Tangwh{P_S}\longrightarrow
 \varprojlim_n H^2_{\Tanget}(S,\mu_n)
       \longrightarrow TB_S\longrightarrow0.
       \label{eq-tangents-limittwo}
\end{align}
If the torsion subgroup of $P_S$ has bounded exponent, then
$TP_S=0$ and
\[
 H^1_{\Tangcont}(S,T)=\Tangwh{A_S},\qquad
 H^2_{\Tangcont}(S,T)=\varprojlim_n H^2_{\Tanget}(S,\mu_n).
\]
The one-prime assertions hold on any connected normal noetherian
scheme $S$ on which a fixed prime $\ell$ is invertible, with the
$\ell$-power inverse systems and bounded $\ell$-primary Picard torsion. \end{lemma} \sourcecredit{The inputs are \citet[equation~(3.1), p.~216; Kummer system~(3.27), p.~222]{TangJannsen}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-limits}\ignorespaces
The finite \Tangetale{} Kummer sequence gives
\begin{align*}
 0&\longrightarrow A_S/A_S^n\longrightarrow H^1(S,\mu_n)
          \longrightarrow P_S[n]\longrightarrow0,\\
 0&\longrightarrow P_S/nP_S\longrightarrow H^2(S,\mu_n)
          \longrightarrow B_S[n]\longrightarrow0.
\end{align*}
For $n\mid m$, the left transitions are quotient maps and the
right transitions are multiplication by $m/n$. The left systems
are surjective; their first derived inverse limits vanish.
Taking limits therefore gives the two exact sequences, with the
degree-one middle term initially written as
$\varprojlim_nH^1(S,\mu_n)$.

Use the cofinal sequence $n=r!$. Jannsen's comparison
\citep[equation~(3.1), p.~216; Kummer system~(3.27), p.~222]{TangJannsen}
is
\[
 0\longrightarrow\varprojlim{}^1 H^{j-1}(S,\mu_n)
 \longrightarrow H^j_{\Tangcont}(S,T)
 \longrightarrow\varprojlim H^j(S,\mu_n)\longrightarrow0.
\]
The groups $H^0(S,\mu_n)$ are finite: a section is determined
at the generic point of the normal connected scheme and satisfies
a polynomial of degree $n$. Their inverse system is
Mittag--Leffler, so the degree-one derived limit vanishes.

Suppose the torsion of $P_S$ is killed by $h$. For fixed $n$,
the transition $P_S[m]\to P_S[n]$ is zero whenever $m/n$ is
divisible by $h$. For all sufficiently large such levels, the image
of $H^1(S,\mu_m)$ in $H^1(S,\mu_n)$ is therefore contained in
$A_S/A_S^n$, and it contains all of that group by surjectivity of
the unit transitions. These stabilized images prove the
Mittag--Leffler property in degree one and $TP_S=0$. This removes
the degree-two derived-limit term and proves the remaining
assertions. The $\ell$-power proof uses the cofinal transitions
with $m/n$ a sufficiently large power of $\ell$ and is identical.
\end{proof}

The finite Kummer sequence itself is a known input
\citep[Tag~03PL]{TangStacks}. Lemma~\ref{lem-tangents-limits} records
the limit hypotheses needed for this application. An \Tangetale{}
$K(\pi,1)$ is a scheme whose cohomology with finite locally constant
coefficients is computed by its fundamental group. That hypothesis
alone does not remove every derived-limit term. The power completion
$\Tangwh{A_S}$ need not be compact when its power quotients are infinite.

\begin{lemma}[Frames and section classes]
\leavevmode\clubpenalty=10000\relax\label{lem-tangents-frames}\ignorespaces
For a split extension $1\to T\to E\to G\to1$ with $T$
abelian, the $T$-conjugacy classes of continuous splittings form a
torsor under $H^1(G,T)$. If a trivial line bundle on $S$ supplies
such an extension through its punctured-line group, its global normal
frames act by the unit Kummer map
$A_S\to H^1(S,T)$. This action is injective when the function
field of $S$ is finitely generated over $\TangQ$.
\end{lemma}
\sourcecredit{The preceding source comparison uses \citet[Tag~03PL]{TangStacks}. The local statement retains the hypotheses and scope explained there.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-frames}\ignorespaces
Choose a splitting $s_0$. Every other splitting is uniquely
$s(g)=a(g)s_0(g)$, and the homomorphism condition is precisely
the continuous cocycle identity for $a:G\to T$. Conjugating by
$T$ changes $a$ by a coboundary. This gives the torsor of classes;
the raw splittings are described by cocycles, not by their cohomology
classes. Two normal frames have a unique ratio in $A_S$. At every
level their root towers differ by the Kummer cocycle of that ratio,
as in Lemma~\ref{lem-tangents-localmap}. Finite $\mu_n$-torsors
identify group and \Tangetale{} cohomology in degree one; the finite
degree-zero invariant groups remove the inverse-limit obstruction.
Finally, embedding $A_S$ in the function field and applying
Lemma~\ref{lem-tangents-kummer} proves injectivity.
\end{proof}

\begin{example}[A one-prime local class outside the unit image]
\leavevmode\clubpenalty=10000\relax\label{ex-tangents-oneprime}\label{proof-tangents-oneprime}\ignorespaces
Let $S_\ell=\TangSpec\TangZ[1/\ell]$ for a prime $\ell$. Its Picard
group is zero and its units are $\{\pm1\}\ell^{\TangZ}$. The
$\ell$-power form of Lemma~\ref{lem-tangents-limits} gives
\[
 H^1_{\Tangcont}(S_\ell,\TangZ_\ell(1))\simeq
 \begin{cases}
 \TangZ_\ell,&\ell\ne2,\\
 \TangZ/2\TangZ\oplus\TangZ_2,&\ell=2.
 \end{cases}
\]
The valuation coordinate
$\alpha_\ell=(1-\ell^2)^{-1}\in\TangZ_\ell\setminus\TangZ$
is realized by the compatible Kummer classes of $\ell^{a_r}$,
where $a_r\equiv\alpha_\ell\pmod{\ell^r}$. It is not the
class of a global unit, whose valuation would be an integer.
Thus even when the line is trivial, its full local splitting torsor
is larger than its frame torsor. This is an $\ell$-primary statement
on $S_\ell$; it does not apply \Tangetale{} Kummer theory to the
noninvertible primes on that scheme.
\end{example}

\section{The relative normalizer and the generic tangent}
\label{sec-tangents-relative}

This section identifies the relative group which carries the frame
torsor and proves that its geometric subset can be tested generically.
All normal and conormal conventions are fixed explicitly.

\begin{theorem}[Relative normal-line comparison]
\leavevmode\clubpenalty=10000\relax\label{thm-tangents-relative}\ignorespaces
Let $S$ be a connected smooth scheme of finite type over a field of
characteristic zero, let $X\to S$ be a smooth proper relative curve,
and let $D\subset X$ be finite \Tangetale{} over $S$. Suppose the
geometric fibers of $U=X\setminus D$ are hyperbolic. Fix a boundary
section $g:S\to D$ and assume the exact sequence
\begin{equation}\label{eq-tangents-homotopy}
 1\longrightarrow\pi_1(U_{\bar s})\longrightarrow\pi_1(U)
       \longrightarrow\pi_1(S)\longrightarrow1.
\end{equation}
Let $V$ be the normal line of $g(S)$ in $X$, and let $V^\times$
be its complement of the zero section. With compatible tangential
base points, geometric cusp inertia $I\simeq T$ has an extension
\begin{equation}\label{eq-tangents-normalextension}
 1\longrightarrow I\longrightarrow\pi_1(V^\times)
       \longrightarrow\pi_1(S)\longrightarrow1,
\end{equation}
and tangential specialization induces an isomorphism
\[
 \pi_1(V^\times)\xrightarrow{\sim}N_{\pi_1(U)}(I)
\]
over $\pi_1(S)$ and on $I$. The tame formal-tube extension is
identified with these extensions as well.

At each level $n$, the image in $H^2_{\Tanget}(S,\mu_n)$ of the
pushed-out extension class is the Kummer Chern class
$\delta_n(V)$, with the root-cover orientation specified in the proof.
Using the conormal line $V^\vee$ negates the class. If $S$ is an
\Tangetale{} $K(\pi,1)$ and the torsion of $\TangPic(S)$ has bounded
exponent, the same comparison holds in $H^2_{\Tangcont}(S,T)$.
If $\TangPic(S)$ is finitely generated, the extension splits exactly
when $V$ is trivial. A global normal frame then supplies a splitting,
and its change by a unit acts by the uncompleted unit Kummer map. \end{theorem} \sourcecredit{The inputs are \citet[\S15.19, p.~239; \S15.26, p.~242]{TangDeligne}; \citet[Expos\'e~XIII, Propositions~5.2 and 5.5,
Corollaires~5.3 and 5.6]{SGA1}; \citet[Expos\'e~XIII, Proposition~4.1 and second example~4.4]{SGA1}; \citet[Expos\'e~XIII, Proposition~4.6]{SGA1}; \citet[Definition~36, Proposition~37, Remark~38 and
Proposition~39, pp.~17--19; Appendix~A, Theorem~60,
pp.~24--27]{M149BorneEmsalemStix2013}; \citet[Remark~15 and Proposition~16, pp.~7--8]{M149BorneEmsalemStix}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-relative}\ignorespaces
Deligne's relative tangential construction is an exact functor from
tame covers of $U$ to covers of the punctured normal line
\citep[\S15.19, p.~239; \S15.26, p.~242]{TangDeligne}.
Every finite \Tangetale{} cover of $U$ is tame along $D$ here: $X$ is
regular, $D$ is a relative normal-crossings divisor, and all residue
characteristics are zero. The local Kummer description and its
descent are the generalized Abhyankar lemma
\citep[Expos\'e~XIII, Propositions~5.2 and 5.5,
Corollaires~5.3 and 5.6]{SGA1}.
Here the boundary is $Y=\operatorname{Supp}D$ and the open curve
is $U=X-Y$, as in Proposition~5.4. The recomposed text of
Proposition~5.5 prints $Y=X-\operatorname{Supp}D$ at this point;
the relative Kummer argument uses the boundary convention of
Proposition~5.4. The resulting map
\[
 \phi:\pi_1(V^\times)\longrightarrow\pi_1(U)
\]
is over $G=\pi_1(S)$ and on a geometric fiber is the cusp-inertia
map $I\to\pi_1(U_{\bar s})$.

The line bundle compactifies as a projective-line bundle with the
disjoint zero and infinity sections. The relative homotopy theorem
\citep[Expos\'e~XIII, Proposition~4.1 and second example~4.4]{SGA1}
therefore gives the right-exact sequence
\[
 I\longrightarrow\pi_1(V^\times)\longrightarrow G
       \longrightarrow1.
\]
Its allowed prime set is all primes in characteristic zero. The
first map is injective: its composite with $\phi$ is the cusp
injection into $\pi_1(U_{\bar s})$, followed by the injection
in \eqref{eq-tangents-homotopy}. This proves
\eqref{eq-tangents-normalextension}. In particular left injectivity
has been deduced using the explicitly assumed homotopy sequence,
not from right exactness alone.

The boundary section preserves the geometric conjugacy class of $I$.
For $h\in G$, choose a lift $e\in\pi_1(U)$. There is
$a\in\pi_1(U_{\bar s})$ with $eIe^{-1}=aIa^{-1}$, so
$a^{-1}e$ is in the normalizer. It follows that the normalizer
surjects onto $G$. Its geometric kernel is exactly $I$, by
geometric self-normalization in
Proposition~\ref{prop-tangents-packet}. This geometric assertion
holds over every algebraically closed field of characteristic zero:
descend the curve and its marked cusp to a finitely generated field
over $\TangQ$ and use invariance of the geometric fundamental group
under extension of algebraically closed fields
\citep[Expos\'e~XIII, Proposition~4.6]{SGA1}.
Since $I$ is normal in
$\pi_1(V^\times)$, the map $\phi$ takes values in this normalizer.
It induces the identity on their common kernel and quotient. Its
kernel is consequently zero; to lift a normalizer element, lift its
image in $G$ and correct by an element of $I$. Thus $\phi$ is
surjective as well. A continuous bijection of profinite groups is
a homeomorphism, proving the claimed isomorphism. Deligne's
relative formal-coordinate equivalence identifies the tame formal
tube with the same group.

For the sign, take normal frames $b_j=g_{ij}b_i$, so
$x_i=g_{ij}x_j$ in fiber coordinates. On \Tangetale{} refinements
choose $h_{ij}^n=g_{ij}$ with $h_{ji}=h_{ij}^{-1}$.
The root covers $y_i^n=x_i$ have transitions $y_i=h_{ij}y_j$.
Their defect $h_{ij}h_{jk}h_{ki}\in\mu_n$ represents
$\delta_n(V)$. This uses the root action $I/nI=\mu_n$.
Dualizing the line or reversing inertia negates the class.
Higher terms have normalized roots by Lemma~\ref{lem-tangents-localmap}.

Here is why a finite \Tangetale{} cover neutralizes this root
gerbe even without a $K(\pi,1)$ hypothesis. In
$\pi_1(V^\times)/nI$ choose an open subgroup meeting the
finite kernel trivially. It maps isomorphically to an open
subgroup of $G$. On the corresponding base cover the extension
thus splits. Projection to $\mu_n$ in this semidirect product
is a cocycle. It gives a $\mu_n$-torsor on the pulled-back
$V^\times$ restricting to the standard root cover on each fiber.
Indeed its restriction to $I$ is reduction modulo $n$.
In a trivialization it differs from $y^n=x$ by a torsor
from the base, by exactness for the product with $\TangG_m$.
Thus it is locally standard over the base, and its transitions
give an $n$th root of the line.

Apply \citet[Definition~36, Proposition~37, Remark~38 and
Proposition~39, pp.~17--19; Appendix~A, Lemma~59 and Theorem~60,
pp.~24--27]{M149BorneEmsalemStix2013}. The map from $V^\times$
to the gerbe of roots uses the tautological frame. As in (4.4)
it induces reduction on inertia and the identity on $G$, so
the gerbe extension is the pushout of
\eqref{eq-tangents-normalextension}. Theorem~60(3) therefore
maps the pushout class to the defect above. Compare the
transgression under the separate vanishing hypothesis in
\citet[Remark~15 and Proposition~16, pp.~7--8]{M149BorneEmsalemStix}.

For an \Tangetale{} $K(\pi,1)$, finite locally constant cohomology
agrees with group cohomology. Apply this to each $\mu_n$ and
use Lemma~\ref{lem-tangents-limits}; bounded Picard torsion removes
the degree-two derived limit. This proves the continuous comparison.

Finally suppose $\TangPic(S)$ is finitely generated. A group splitting
kills each pushed-out extension class, and hence each
$\delta_n(V)$. The finite Kummer sequence implies
$[V]\in n\TangPic(S)$ for every $n$. The intersection of these
subgroups in a finitely generated abelian group is zero, so $V$
is trivial. Conversely a normal frame is a section of
$V^\times\to S$ and induces a fundamental-group splitting.
Lemma~\ref{lem-tangents-frames} gives the stated unit action.
\end{proof}

\begin{corollary}[Arithmetic bases]
\leavevmode\clubpenalty=10000\relax\label{cor-tangents-arithmeticbase}\ignorespaces
In Theorem~\ref{thm-tangents-relative}, if $S$ is a connected smooth
scheme of finite type over $\TangQ$, the extension splits if and only
if $V$ is trivial. When it splits, its classes form a torsor under
$\Tangwh{\Gamma(S,\mathcal O_S)^\times}$, and the global normal
frames give an injective subtorsor under
$\Gamma(S,\mathcal O_S)^\times$.
\end{corollary} \sourcecredit{The inputs are \citet[Proposition~6.1]{TangGjrw}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-arithmeticbase}\ignorespaces
The Picard group of a normal scheme of finite type over an absolutely
finitely generated field is finitely generated
\citep[Proposition~6.1]{TangGjrw}. Apply
Theorem~\ref{thm-tangents-relative},
Lemma~\ref{lem-tangents-limits}, and
Lemma~\ref{lem-tangents-frames}. A connected smooth scheme over
$\TangQ$ is integral, so its function field is finitely generated over
$\TangQ$ and the required unit injectivity applies.
\end{proof}

\begin{theorem}[A generic tangent extends uniquely]
\leavevmode\clubpenalty=10000\relax\label{thm-tangents-generic}\ignorespaces
Keep the hypotheses of Theorem~\ref{thm-tangents-relative} and
suppose $S$ is integral and normal, with function field $K$
finitely generated over $\TangQ$. An $I$-conjugacy class $s$ of
sections of $\pi_1(V^\times)\to\pi_1(S)$ is induced by a
nowhere-zero global normal vector if and only if its pullback to
$G_K$ is induced by a vector in $V_K^\times(K)$. That global
vector is unique. No finite-generation hypothesis on $\TangPic(S)$
is required for this equivalence. \end{theorem} \sourcecredit{The inputs are \citet[Tag~031T]{TangStacks}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-generic}\ignorespaces
The map $G_K\to G=\pi_1(S)$ is onto: a connected finite
\Tangetale{} cover of a normal integral scheme has connected generic
fiber. The natural map of the generic and relative line extensions
induces the identity on $I$ and $G_K$, hence identifies
\begin{equation}\label{eq-tangents-genericpullback}
 \pi_1(V_K^\times)=\pi_1(V^\times)\times_GG_K.
\end{equation}
The same argument, using \eqref{eq-tangents-homotopy}, gives
$\pi_1(U_K)=\pi_1(U)\times_GG_K$.

A global vector clearly gives its generic vector. Conversely
suppose $s_K$ is induced by $v\in V_K^\times(K)$. On an affine
open $W$ trivializing $V$, choose a frame $b$ and write $v=xb$
with $x\in K^\times$. The difference between $s|_W$ and the
section from $b$ is a class in $H^1(\pi_1(W),T)$. At level $n$
it gives a class in $H^1(W,\mu_n)$ whose generic restriction is
$\kappa_{K,n}(x)$.

For a codimension-one point $w\in W$, the local ring
$A=\mathcal O_{S,w}$ is a discrete valuation ring. Its Picard
group is zero. Restricting the class to $\TangSpec A$ and applying
finite Kummer theory gives
\[
 x=a_n y_n^n,\qquad a_n\in A^\times,\quad y_n\in K^\times.
\]
Consequently $\Tangord_w(x)$ is divisible by every positive integer
and is zero. The normal-domain intersection theorem
\citep[Tag~031T]{TangStacks} shows that both $x$ and $x^{-1}$ belong
to $\mathcal O(W)$. Thus $v$ extends to a nowhere-zero section
on $W$. These extensions agree on overlaps because they agree in
the function field, and they give a global vector.

Its section class agrees with $s$ after restriction to $G_K$.
Inflation $H^1(G,I)\to H^1(G_K,I)$ is injective: if an inflated
cocycle becomes the coboundary of $a\in I$ on $G_K$, its value
on every lift of an element of $G$ is that same coboundary, so the
original cocycle already is a coboundary on $G$. The new global
vector therefore induces exactly $s$.

If two global vectors induce the same section, their ratio is a
unit in $\mathcal O(S)^\times\subset K^\times$ whose full
Kummer class is zero. Lemma~\ref{lem-tangents-kummer} forces the
ratio to be one. This proves uniqueness and the theorem.
\end{proof}

For comparison, \citet[Proposition~3.8]{TangBresciani} extends
Galois sections for a proper curve family over an affine curve.
Here the generic datum is an ordinary normal vector, the base may
have higher dimension, and the conclusion is extension to a global
frame; the height-one Kummer argument proves this precise assertion.

\section{Marked and unmarked relative diagrams}
\label{sec-tangents-marking}

We first explain how a generic arithmetic marking determines the
geometric subset, and then prove the failure after that marking is
omitted in Theorem~\ref{thm-tangents-unmarked}.

\begin{proposition}[Recognition from the generic arithmetic marking]
\leavevmode\clubpenalty=10000\relax\label{prop-tangents-marked}\ignorespaces
In Theorem~\ref{thm-tangents-generic}, suppose the profinite data
include the marked cusp inertia and the diagram
\begin{equation}\label{eq-tangents-marked}
 \pi_1(U)\longrightarrow G=\pi_1(S)
       \longleftarrow G_K\longrightarrow G_k,
\end{equation}
where $k$ is an identified number field, $K/k$ is a regular finitely
generated extension, and the last map is restriction. Within the
class of diagrams arising from this geometric situation, every
isomorphism of the marked data preserves the subset of splitting
classes induced by global nowhere-zero normal vectors. This gives
functorial determination of that subset.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~B, p.~4; Theorem~17.1, p.~87]{M149MochizukiLocal}; \citet[Theorem~A, p.~3; Theorem~16.5 and its full profinite
extension, p.~86]{M149MochizukiLocal}; \citet[Expos\'e~XIII, Corollaire~2.12]{SGA1}; \citet[Expos\'e~XIII, Proposition~4.6]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-marked}\ignorespaces
We use only the isomorphism consequences of Mochizuki's full
profinite Hom theorems. The field theorem reconstructs $K$ from
$G_K\to G_k$ in the category of regular finitely generated
extensions of the identified field $k$
\citep[Theorem~B, p.~4; Theorem~17.1, p.~87]{M149MochizukiLocal}.
For transcendence degree zero, $K=k$. These fields are sub-$p$-adic,
as required by the theorem. Its uniqueness statement means that
isomorphisms of the marked Galois groups come from the corresponding
field isomorphisms, with the stated inner ambiguity.

Form from \eqref{eq-tangents-marked} the fiber product
\[
 \Pi_K=\pi_1(U)\times_GG_K.
\]
The curve version of \eqref{eq-tangents-genericpullback} identifies
this with the arithmetic fundamental group of the generic
hyperbolic curve $U_K$. The curve Hom theorem
\citep[Theorem~A, p.~3; Theorem~16.5 and its full profinite
extension, p.~86]{M149MochizukiLocal} reconstructs that curve over $K$.
The marked inertia determines its cusp in the smooth proper
completion. Consequently the normal line $V_K$ at that cusp and
the functorial tangential specialization of its rational vectors
are determined as well.

This yields the following concrete membership test. Choose any
$b\in V_K^\times(K)$ and let $s_b$ denote its section. Then
\begin{equation}\label{eq-tangents-genericcriterion}
 s\text{ is induced by a global normal vector}\quad
 \Longleftrightarrow\quad
 [s_K]-[s_b]\in\kappa_K(K^\times)\subset H^1(G_K,I).
\end{equation}
The forward implication is restriction. For the reverse implication,
a representative $a\in K^\times$ supplies the vector $ab$ at the
generic point, and Theorem~\ref{thm-tangents-generic} extends it
uniquely over $S$. Changing $b$ by an element of $K^\times$
translates the difference by an element of the same Kummer subgroup,
so the condition is independent of the choice.

Finally, an isomorphism of two realizations of
\eqref{eq-tangents-marked} first gives the field isomorphism and
then the curve isomorphism just described. The latter extends to
the smooth proper completions and carries the marked cusp to the
marked cusp. Its derivative bijects the nonzero normal vectors.
Naturality of tangential specialization identifies their section
classes. After the inertia representatives are aligned, the remaining
geometric inner ambiguity belongs to $I$, by
Proposition~\ref{prop-tangents-packet}, and disappears in
$I$-conjugacy classes. Thus it preserves
\eqref{eq-tangents-genericcriterion}, proving functoriality.
\end{proof}

The proposition assumes realizability in the stated geometric category.
It neither recognizes arbitrary profinite diagrams as realizable nor
gives a decision procedure using finitely many finite quotients. Its
field and curve reconstructions are the cited anabelian theorems;
the extension of a generic tangent is the additional argument of
Theorem~\ref{thm-tangents-generic}.

\begin{proof}[Proof of Theorem~\ref{thm-tangents-unmarked}]\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-unmarked}\ignorespaces
Set $\Gamma=G_\TangQ$ and use $t=1$ to split the arithmetic sequence
of $S$. Its geometric group and arithmetic group are
\[
 A=\pi_1(S_{\overline\TangQ})=\TangTate,\qquad G=A\rtimes\Gamma.
\]
The Kummer covers $v^n=t$, with the compatible points $v=1$
above $t=1$, identify the action of $\Gamma$ on $A$ with the
cyclotomic action. The geometric presentation is
\citet[Expos\'e~XIII, Corollaire~2.12]{SGA1}.
The constant tangent $b_0$ likewise gives
\[
 \pi_1(U_\TangQ)=\Delta\rtimes\Gamma,
       \qquad I\subset\Delta,
\]
with the cyclotomic action on $I$ and cusp normalizer
$I\rtimes\Gamma$.

The geometric K\"unneth theorem
\citep[Expos\'e~XIII, Proposition~4.6]{SGA1} gives a product
for the two smooth curves over $\overline\TangQ$. Here characteristic
zero allows all primes, and the dimension-one resolution hypothesis
of that statement holds. The arithmetic fundamental exact sequences
then identify
\[
 \Pi=\pi_1(S\times U_\TangQ)
      =\pi_1(S)\times_\Gamma\pi_1(U_\TangQ)
      =(A\times\Delta)\rtimes\Gamma.
\]
Since $A$ centralizes $\Delta$ and $N_\Delta(I)=I$,
\begin{equation}\label{eq-tangents-productnormalizer}
 N=N_\Pi(I)=(A\times I)\rtimes\Gamma=I\rtimes G.
\end{equation}
The $G$-action on $I$ factors through the cyclotomic action of
$\Gamma$. The reference section $s_0:G\to N$ has zero
$I$-coordinate.

Choose a profinite unit $\lambda\in\TangZhat^\times$ with
\[
 \lambda_2=3\in\TangZ_2^\times,\qquad
 \lambda_\ell=1\quad(\ell\ne2).
\]
Multiplication by $\lambda$ on $A$ commutes with the cyclotomic
action. Hence
\[
 \begin{split}
 \Phi_G(a,g)&=(\lambda a,g),\\
 \Phi_\Pi(a,\delta,g)&=(\lambda a,\delta,g)
 \end{split}
\]
are continuous automorphisms, with inverses using $\lambda^{-1}$.
They commute with the projections and fix both $I$ and $\Gamma$
pointwise. They preserve the normalizer, either directly from
\eqref{eq-tangents-productnormalizer} or because they fix $I$.
They preserve the section from $t=1$ and satisfy
$\Phi_Ns_0=s_0\Phi_G$, so the reference tangent section is
preserved as a map of the diagram.

Identify $A$ and $I$ by their Kummer normalizations. Relative to
$s_0$, the vector $t b_0$ has cocycle
\[
 c_t(a,g)=a.
\]
At level $n$ this follows from the covers $v^n=t$: base inertia
acts through its tautological quotient $\mu_n$, and the chosen
section $t=1$ fixes $v=1$. The same formula also satisfies the
cocycle identity directly, since the two Tate modules have the
same action. Transport by the diagram automorphism sends a section
$s$ to $\Phi_Ns\Phi_G^{-1}$ and therefore sends $c_t$ to
\begin{equation}\label{eq-tangents-profinite-slope}
 c'_t(a,g)=\lambda^{-1}a.
\end{equation}

Every global nowhere-zero normal vector is $f b_0$ for
\[
 f\in\TangQ[t,t^{-1}]^\times=\TangQ^\times t^{\TangZ}.
\]
Indeed the difference between the highest and lowest powers of a
nonzero Laurent polynomial is additive under multiplication.
A unit and its inverse must both have difference zero.
Thus $f=c t^m$, with $c\in\TangQ^\times$ and $m\in\TangZ$.
Its Kummer cocycle restricts to $A$ as multiplication by $m$;
the constant factor restricts to zero there.

Restriction to $A$ is unchanged by $I$-conjugacy of sections,
because $A$ acts trivially on the abelian group $I$, so every
coboundary restricts to zero. If
\eqref{eq-tangents-profinite-slope} came from such an $f$, we
would have $m=\lambda^{-1}$ in $\TangZhat$. Its $2$-adic component
would imply $3m=1$ in $\TangZ_2$ and hence in $\TangZ$, which is
impossible. The transported section is therefore not geometric.
This proves all the assertions of
Theorem~\ref{thm-tangents-unmarked}.
\end{proof}

\begin{corollary}[No functorial recovery of the missing marking]
\leavevmode\clubpenalty=10000\relax\label{cor-tangents-no-unmarking}\ignorespaces
On the class of diagrams in Theorem~\ref{thm-tangents-unmarked},
one cannot functorially recover a generic marking as in
Proposition~\ref{prop-tangents-marked} in a way that recovers the
geometric realization and lifts every isomorphism of the smaller
diagram. In particular those smaller data admit no
isomorphism-invariant rule selecting exactly the geometric tangents.
\end{corollary}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-no-unmarking}\ignorespaces
Such a recovery would lift $\Phi$ to an isomorphism of marked
generic diagrams. Proposition~\ref{prop-tangents-marked} would
then make its induced action preserve the geometric tangent subset,
contrary to Theorem~\ref{thm-tangents-unmarked}.
\end{proof}

The counterexample allows $G$ to move. It makes no assertion with
$G$ fixed pointwise, with its scheme realization fixed, or with
the generic arithmetic marking present. These are different inputs
to a recognition problem.

\section{Local arithmetic tests and their exact defects}
\label{sec-tangents-local}

This section computes two alternatives to the correspondence test:
local geometricity of a global Kummer class and gluing a family of
local classes. Their answers differ, and each needs its own support
condition.

These two questions recur in lifting past a new puncture.
In the coordinates on p.~\pageref{subsec:m149-prescribed},
a global torus coordinate is available, but its local values
must agree with the specified translates of the local points
if the lift is to have those centers.

\subsection{Everywhere locally geometric global classes}

\begin{proposition}[The completed unit defect]
\leavevmode\clubpenalty=10000\relax\label{prop-tangents-unitdefect}\ignorespaces
Let $K$ be a number field, and put $E=\mathcal O_K^\times$.
Let $\mathcal L_K\subset\Tangwh{K^\times}$ consist of the classes
whose image in $\Tangwh{K_v^\times}$ is in the ordinary group
$K_v^\times$ at each finite place and is in $\mathcal O_v^\times$
at all but finitely many finite places. Then
\begin{equation}\label{eq-tangents-unitdefect}
 \mathcal L_K=K^\times\Tangwh E,
       \qquad\mathcal L_K/K^\times\simeq\Tangwh E/E.
\end{equation}
In particular $\mathcal L_\TangQ=\TangQ^\times$.
If $\varepsilon\in E$ has infinite order and
$\alpha\in\TangZhat\setminus\TangZ$, then
$\varepsilon^\alpha\in\mathcal L_K\setminus K^\times$.
\end{proposition} \sourcecredit{The inputs are \citet[Theorem~4.4]{TangMilneant}; \citet[Theorem~5.1, p.~85; proof in Propositions~5.8 and
Theorem~5.9, pp.~87--89]{TangMilneant}.
For the calculation with $S$-units and the conclusion over
$\TangQ$ and imaginary quadratic fields see
\cite[preprint, Proposition~2, p.~4]{StixBirational2015}.
For the general defect see
\cite[Proposition~8.1, pp.~16--17]{TangOriginal}.}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-unitdefect}\ignorespaces
At a finite place choose a uniformizer. Then
\[
 K_v^\times\simeq\TangZ\times\mathcal O_v^\times,
       \qquad
 \Tangwh{K_v^\times}\simeq\TangZhat\times\mathcal O_v^\times.
\]
The unit group is complete for its power quotients. Indeed a compact
abelian group maps onto the inverse limit of its power quotients by
compactness of compatible closed cosets. If it is profinite the
map is injective, because finite quotients separate points and each
finite quotient has finite exponent. Thus a completed local class
is ordinary exactly when its valuation is an ordinary integer;
the almost-all-unit condition says that those integers have finite
support.

Let $D_K=\bigoplus_{v\text{ finite}}\TangZ[v]$, and let
$P_K\subset D_K$ be its subgroup of principal divisors. The exact
sequence
\[
 1\longrightarrow E\longrightarrow K^\times
       \longrightarrow P_K\longrightarrow0
\]
splits as an abelian-group sequence because $P_K$ is free. It
therefore gives $\Tangwh{K^\times}\simeq\Tangwh E\times\Tangwh{P_K}$
after a choice of splitting. The class group $D_K/P_K$ is finite
\citep[Theorem~4.4]{TangMilneant}. If $h$ is its exponent, then
\[
 (hn)D_K\cap P_K\subset nP_K.
\]
It follows that the inclusion induces an injection
$\Tangwh{P_K}\to\Tangwh{D_K}$: an element trivial at every level of
$D_K$ is already trivial at level $n$ of $P_K$ by examining
level $hn$.

For $x\in\mathcal L_K$, its completed valuations form an
ordinary finite divisor $d\in D_K$. The image of $d$ in the finite
class group is zero, since the class-group map factors through
$D_K/hD_K$ and is zero on the completed principal divisors.
Hence $d$ is the divisor of some $a\in K^\times$.
The quotient $x/a$ has zero image in $\Tangwh{D_K}$ and hence,
by the preceding injection and splitting, belongs to $\Tangwh E$.
This proves one inclusion in \eqref{eq-tangents-unitdefect}.
Conversely the map from $E$ to each profinite unit group extends
to $\Tangwh E$, because $E$ is finitely generated and its finite
quotients factor through power quotients. Thus every element of
$K^\times\Tangwh E$ has the stated local properties. The intersection
$K^\times\cap\Tangwh E$ is exactly $E$, by valuations, proving the
quotient formula.

Dirichlet's theorem gives $E\simeq\mu(K)\times\TangZ^r$
\citep[Theorem~5.1, p.~85; proof in Propositions~5.8 and
Theorem~5.9, pp.~87--89]{TangMilneant}.
The infinite-order unit $\varepsilon$ has a nonzero integral
coordinate vector $m$. If $\alpha m$ were an ordinary integral
vector, one nonzero coordinate would express $\alpha$ as a
rational number in $\TangZhat$. But $\TangQ\cap\TangZhat=\TangZ$: a
rational number with a denominator divisible by a prime is not
integral in that prime-adic component. Hence
$\alpha\notin\TangZ$ makes $\varepsilon^\alpha$ nonglobal, while
\eqref{eq-tangents-unitdefect} proves its local properties.
For $\TangQ$ the unit group is the finite group $\{1,-1\}$ and
is already complete, giving $\mathcal L_\TangQ=\TangQ^\times$.
\end{proof}

\begin{example}[A rational place with no rational tangent parameter]
\leavevmode\clubpenalty=10000\relax\label{ex-tangents-density}\ignorespaces
Even over $\TangQ$, replacing the unit condition outside a
\emph{finite} set in Proposition~\ref{prop-tangents-unitdefect}
by a unit condition on a set of density one changes the answer.
This example from \cite[D.20]{IIIB149Push} occurs already in the
birational decomposition group at $t=0$.

Choose strictly increasing primes $q_j>2^{j^2}$ and put
\[
        A=\prod_{j\ge1}q_j^{\,j!}\in\Tangwh{\TangQ^\times}.
\]
Modulo $n$-th powers the terms with $j\ge n$ disappear, so the
finite products give compatible classes. At $p=q_j$ the valuation
is $j!$ and elsewhere it is zero. In particular $A$ cannot be a
rational number. Yet $A$ has an ordinary representative in
$\TangQ_p^\times$ for every $p$. Remove the one possible factor
with base $p$. For each $r$ the exponents are eventually divisible
by the exponent of $(\TangZ/p^r)^\times$, so the remaining product
converges in $\TangZ_p^\times$. Restoring the omitted factor gives
the stated representative, with the same class at every power
level since the unit power subgroups are closed. The real sign is
positive. Moreover,
\[
            \sum_j q_j^{-s}\le\sum_j 2^{-j^2}
                   \qquad(s\ge1)
\]
shows that the exceptional primes have Dirichlet density zero.

Write $t=z$ for the standard coordinate. Fix a prolongation of the place $t=0$ to a separable closure of
$\TangQ(t)$. A splitting $s_0$ fixing compatible roots of $t$
identifies its decomposition group with
$T\rtimes G_{\TangQ}$, where $T=\TangZhat(1)$
\cite[preprint, (6), p.~15]{HarariStix2010}.
For compatible radicals of $q_j$ write $c_j$ for the Kummer
cocycle. Then $c=\sum_j j!c_j$ is a continuous cocycle, since
modulo every $n$ this is uniformly a finite sum. With $\iota$ the
inclusion of inertia, $s_A(g)=\iota(c(g))s_0(g)$ is a birational
section. For $f=t^r u(t)$ with $u$ regular and nonzero at zero,
the normalized roots of $u(t)/u(0)$ contribute nothing, by the
argument of Lemma~\ref{lem-tangents-localmap}. Hence
\[
             s_A^*\kappa(f)=rA+\kappa_{\TangQ}(u(0)),
\]
using additive notation in the completion. For $f=t$ this gives
$A$ itself. For $f=t-b$, $b\in\TangQ^\times$, it gives just the
class of $-b$. Thus on the line minus $0,1,\infty$ the section
is in the packet at zero, with no ordinary rational tangent in
that packet representing it (Proposition~\ref{prop-tangents-packet}).
Its center is still rational. Filling in the cusp kills precisely
the inertia on which this change of parameter was made.
\end{example}

\begin{example}[More than one unit direction]
\leavevmode\clubpenalty=10000\relax\label{ex-tangents-unitdirections}\label{proof-tangents-unitdirections}\ignorespaces
Let $K=\TangQ(\sqrt2,\sqrt3)$, put
$\varepsilon=1+\sqrt2$ and $\eta=2+\sqrt3$, and let
$e_2\in\TangZhat$ have $2$-adic component one and all other
components zero. Proposition~\ref{prop-tangents-unitdefect} makes
$\eta^{e_2}$ everywhere locally geometric with the stated support
condition, but nonglobal. It cannot equal
$\varepsilon^\alpha$ for any $\alpha\in\TangZhat$.
Indeed the norm to $\TangQ(\sqrt3)$ sends $\varepsilon$ to $-1$
and $\eta$ to $\eta^2$. Such an equality would make
$\eta^{2e_2}$ torsion in the completed unit group. Its nonzero
$2$-adic coordinate in the free unit lattice gives it infinite
order, a contradiction. Thus powers of one fixed unit do not
exhaust the defect. Formula~\eqref{eq-tangents-unitdefect}
includes every unit direction and the ordinary $K^\times$ factor.
\end{example}

\begin{proposition}[The associated idele component]
\leavevmode\clubpenalty=10000\relax\label{prop-tangents-connectedcomponent}\ignorespaces
Let $x\in\mathcal L_K$. Use its ordinary local representatives
at finite places, and choose archimedean representatives with its
Kummer signs at the real places. The resulting idele class belongs
to the connected identity component of the idele class group.
\end{proposition}
\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-connectedcomponent}\ignorespaces
By Proposition~\ref{prop-tangents-unitdefect}, multiply by a
principal idele to reduce to $x\in\Tangwh E$. Ordinary units are
dense in $\Tangwh E$, and their images converge to those of $x$
in the product of all finite-place unit groups and the finite
real-sign group. Take a net of such units $\varepsilon_i$; it
eventually has the chosen signs at every real place. Form ideles
whose finite components are $\varepsilon_i$ and whose
archimedean components are the fixed chosen representatives for
$x$. They converge to the desired idele, since all finite
components lie in the compact product of the unit groups.
After division by the principal idele of $\varepsilon_i$, their
classes are represented by positive real components and nonzero
complex components alone. This archimedean group is connected,
so these classes lie in the connected identity component. That
component is closed, and the limiting class lies there also.
Changing positive archimedean magnitudes or multiplying by an
ordinary principal idele does not affect the conclusion.
\end{proof}

The general connected-component description uses the closure of the
product of the principal ideles with the connected archimedean
factor; see \citet[Chapter~V, Remark~5.7(a), pp.~179--180]{TangMilneCft}.
The argument here gives the required inclusion directly for the
completed-unit classes by approximating them with ordinary units.

No canonical positive archimedean magnitudes are assigned to a
completed Kummer class in this proposition. Only its finite local
representatives and real signs have been prescribed.

\subsection{Gluing local classes over the rationals}

Let $\mathbb I_\TangQ=\TangA_\TangQ^\times$ denote the idele group.
Its power completion is an inverse limit of abelian groups; the
following statement does not identify different possible topologies
on an infinite power quotient.

\begin{proposition}[The rational idelic obstruction]
\leavevmode\clubpenalty=10000\relax\label{prop-tangents-ideles}\ignorespaces
There is a canonical isomorphism of abelian groups, using the real sign,
\begin{equation}\label{eq-tangents-ideles}
 \varprojlim_n\mathbb I_\TangQ/(\mathbb I_\TangQ)^n
       \simeq\Tangwh{\TangQ^\times}\times\TangZhat^\times.
\end{equation}
A family of local completed Kummer classes $(b_v)_v$ is in its
image in $\prod_v\Tangwh{\TangQ_v^\times}$ if and only if, for every
$n$, only finitely many finite primes have nonzero valuation modulo
$n$. For such a family, let $a\in\Tangwh{\TangQ^\times}$ have its
real sign and completed valuations. Its second coordinate is
\begin{equation}\label{eq-tangents-idelicunit}
 u=(u_p)_p\in\prod_p\TangZ_p^\times=\TangZhat^\times,
       \qquad u_p=b_p\operatorname{res}_p(a)^{-1}.
\end{equation}
For local cusp-section classes at one fixed rational cusp of $U_\TangQ$, with one
common rational tangent as origin, these classes are restrictions
of a global cusp-section class if and only if $u=1$.
That global class is unique.
\end{proposition} \sourcecredit{The inputs are \citet[Chapter~V, Lemma~5.9 and its proof, p.~180]{TangMilneCft}; \citet[Section~27.2.6, equations~(27.2.7)--(27.2.11),
p.~449]{TangVoight}; \citet[Remark~23, p.~10]{TangStix}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-ideles}\ignorespaces
The sign-normalized decomposition of the rational idele group used
below is classical:
\citet[Chapter~V, Lemma~5.9 and its proof, p.~180]{TangMilneCft}
and \citet[Section~27.2.6, equations~(27.2.7)--(27.2.11),
p.~449]{TangVoight} give it explicitly.
The additional assertions here concern its power completion, the
support condition at every modulus and the simultaneous cusp classes.

For an idele $b$, set
\[
 q=\Tangsgn(b_\infty)\prod_p p^{v_p(b_p)}\in\TangQ^\times.
\]
The product is finite. There is then a unique expression
\[
 b=q\,u\,r,\qquad
 u\in\prod_p\TangZ_p^\times,\quad r\in\TangR_{>0},
\]
where $u$ has archimedean component one and $r$ has all finite
components one. Namely $u_p=b_p/q$ and $r=b_\infty/q>0$.
This is a product decomposition of abelian groups, and also of the
usual topological groups when $\TangQ^\times$ has the discrete
topology. The positive real factor is divisible. The compact
profinite unit factor equals its power completion by the closed-coset
argument used in Proposition~\ref{prop-tangents-unitdefect}.
Taking power quotients and their inverse limit gives
\eqref{eq-tangents-ideles} as an isomorphism of abelian groups.

At level $n$ an idele has finitely supported valuations modulo $n$.
Conversely any family of local classes with that property has an
idele representative: at the other primes choose unit representatives,
and choose the required real sign when $n$ is even. If an idele
is an $n$th power at every place, choose a local root at each
place. At almost every finite prime the idele is a unit, so every
chosen root is a unit. These roots form an idele. Thus the local
map on $n$th-power quotients is injective, and its image is
exactly the stated set. Taking inverse limits proves the criterion;
compatibility of the local classes gives compatibility of the unique
global idele classes at each level.

The first coordinate $a$ is determined by its sign and its prime
valuations. Explicitly
$\TangQ^\times=\{\pm1\}\times\bigoplus_p\TangZ$, so completed
exponents form families in $\TangZhat$ which are finitely supported
modulo each $n$. These are exactly the valuation families just
described. Dividing $b_p$ by $\operatorname{res}_p(a)$ leaves
valuation zero, hence an element of $\TangZ_p^\times$, giving
\eqref{eq-tangents-idelicunit}. This proves uniqueness of both
coordinates.

Under a common rational tangent origin, cusp-packet restriction is
the Kummer restriction map. A global class has idele coordinate
$(a,1)$, and every such coordinate supplies the required global
class. For the fixed tripod, the same criterion remains valid for
full arithmetic section classes, at every completion including the
real one. At a selected cusp choose the unit $z$, $1-z$, or $1/z$
on the tripod which has a simple zero there. Its map to $\TangG_m$
sends the cusp-packet coordinate to that same coordinate, up to the
fixed Kummer translation of its leading coefficient. Equality of
full section classes therefore implies equality of packet coordinates.
This direct argument applies at each completion; it does not apply
the finitely generated field hypothesis of
Proposition~\ref{prop-tangents-packet} to a completed field.

The unit detector at a fixed cusp is already the local map described by
\citet[Remark~23, p.~10]{TangStix}: a unit with order \(n\) at the
cusp induces the \(n\)-th-power map on its Kummer coordinates.
For each cusp of the tripod one can take a unit with a simple zero.
Its map is therefore injective over each of the local fields used here,
including the real field. This is the specific local argument needed
in Proposition~\ref{prop-tangents-ideles}.

Multiplying the common tangent origin by $q\in\TangQ^\times$
replaces $a$ by $a/q$ and leaves $u$ unchanged. This proves the gluing
criterion and its uniqueness.
\end{proof}

\begin{example}[A real cusp packet whose two directions merge]
\leavevmode\clubpenalty=10000\relax\label{ex-tangents-real-packet-collapse}\ignorespaces
Let $E/\TangR$ be the elliptic curve $y^2=x^3+x$, let $O$ be its
point at infinity, and put $X=E\setminus\{O\}$. The two tangent
vectors at $O$ with coordinates $+1$ and $-1$ for the parameter
$z=-x/y$ give distinct inertia-conjugacy classes of sections of the
cusp decomposition extension, but the same geometric-conjugacy
class of sections of $\pi_1(X)\to G_\TangR$. Thus a statement about
the Kummer coordinates of local cusp packets cannot, for an arbitrary
curve at a real place, be transferred to full arithmetic section
classes without a separate injectivity hypothesis. \end{example} \sourcecredit{The inputs are \citet[\S\S15.3--15.7, pp.~231--232]{TangDeligne}; \citet[Proposition~4, author p.~3]{TangHmn}; \citet{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-real-packet-collapse}\ignorespaces
We use the comparison between tangential and ordinary path transport
of finite covers, constructed by Deligne
\citep[\S\S15.3--15.7, pp.~231--232]{TangDeligne} and expressed in
\citet[Proposition~4, author p.~3]{TangHmn}. For ordinary base points
the comparison is SGA~1, Expos\'e~XII, Theorem~5.1 and
Corollary~5.2 \citep{SGA1}. Only path transport is needed; we do
not invoke a classification of all real sections.

The cubic $x^3+x$ has no repeated complex root, since a common root
with $3x^2+1$ would have to satisfy both $x^2=-1$ and
$x^2=-1/3$. The projective equation is
$Y^2Z=X^3+XZ^2$. At $O=(0:1:0)$, the chart $Y=1$, with
$a=X/Y$ and $b=Z/Y$, has equation $b=a^3+ab^2$. Its derivative
with respect to $b$ is one at the origin. Hence the projective
cubic is smooth, and $a$, or equivalently $z=-a$, is a local
parameter. The Weierstrass discriminant is $-64$ and its genus is
one. Removing $O$ makes $X$ hyperbolic.

The real function $x\mapsto x^3+x$ is strictly increasing from
$\TangR$ onto $\TangR$, because its derivative is $3x^2+1>0$.
For each $y\in\TangR$ there is therefore exactly one real solution
$x=x(y)$ to $x^3+x=y^2$, and it is nonnegative. Its inverse-function
description makes $x(y)$ continuous. The map
$y\mapsto(x(y),y)$ is consequently a homeomorphism from $\TangR$
onto $X(\TangR)$, with inverse the $y$-coordinate. In particular
$X(\TangR)$ is connected. For points near $O$, the sign of
$z=-x/y$ is opposite to the sign of $y$; points in the two local
directions can be joined by a real path passing through $(0,0)$.

Choose real analytic radial paths from the tangential directions
$z=+t$ and $z=-t$, with $t>0$, to ordinary real points of
$X$. Join those points by the preceding real path. Every finite
étale cover of $X_\TangC$ analytifies to a finite topological cover,
so this concatenation gives compatible transport between the two
tangential fiber functors. The comparison at the tangential ends
is exactly Deligne's local construction. Equivalently, locally a
tame cover has a root coordinate, and continuation along the two
real rays identifies its limiting fiber with the corresponding
root-tower fiber. Complex conjugation fixes the path and the two
real rays. Uniqueness of path lifting shows that the transport
commutes with conjugation on every finite cover and on its conjugate
cover. It is therefore a $G_\TangR$-equivariant étale path.
An equivariant path intertwines the two actions on the geometric
fiber functor; after a common base point is chosen, their sections
are conjugate by the geometric fundamental group.

Inside the cusp extension, complex conjugation acts on
$T=\widehat\TangZ(1)$ by $-1$. A cocycle of the cyclic group
$G_\TangR$ is determined by an arbitrary element of $T$, and its
coboundaries are the elements of $2T$. Thus
$H^1(G_\TangR,T)=T/2T\simeq\TangZ/2\TangZ$. The two vectors have
Kummer coordinates $\kappa_\TangR(1)=0$ and
$\kappa_\TangR(-1)\ne0$, the latter already nonzero in the
square-root quotient. They are distinct in the local packet,
although their images in the full section set coincide.
\end{proof}

\begin{example}[The support condition and the real sign]
\leavevmode\clubpenalty=10000\relax\label{ex-tangents-idelicfailures}\label{proof-tangents-idelicfailures}\ignorespaces
At each finite prime $p$, take the ordinary local class $b_p=p$
and take real sign $+1$. These give compatible Kummer classes for
all moduli. Their valuations are one at every prime, so already
modulo two the support is infinite. They do not belong to the
completed idele group in Proposition~\ref{prop-tangents-ideles}.
Thus compatibility at each place does not imply the required global
support condition. If one instead omits the real place, the pairs
$(a,u)$ and $(-a,-u)$ give the same finite local products. The
real sign is what distinguishes them and makes the two factors
unique.
\end{example}

\subsection{Specialization of a point towards a cusp}

\begin{proposition}[The leading coefficient of specialization]
\leavevmode\clubpenalty=10000\relax\label{prop-tangents-specialization}\ignorespaces
Let $K$ be finitely generated over $\TangQ$, and let a smooth proper
marked curve over $K[[\pi]]$ have a boundary section. Suppose a
point over $K((\pi))$ extends to the boundary with local expression
\[
 z=a\pi^d(1+h),\qquad
       a\in K^\times,\quad d>0,\quad h\in\pi K[[\pi]].
\]
Specialization using the splitting of $G_{K((\pi))}\to G_K$
which fixes compatible roots of $\pi$ gives the cusp class
$\kappa_K(a)$. Replacing $\pi$ by
$b\pi(1+h')$, where $b\in K^\times$ and
$h'\in\pi K[[\pi]]$, replaces it by
$\kappa_K(ab^{-d})$. Every ordinary tangent class occurs in
this manner in a constant smooth marked family.
\end{proposition} \sourcecredit{The inputs are \citet[\S15.26]{TangDeligne}; \citet[Expos\'e~XIII, \S\S4--5]{SGA1}.} \begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{proof-tangents-specialization}\ignorespaces
The uniformizer splitting acts on coefficients through $G_K$ and
fixes compatible roots of $\pi$. The factor $1+h$ has a unique
$n$th root with residue one for every $n$, by the coefficient
recursion in Lemma~\ref{lem-tangents-localmap}. In the root tower
of $z$, only the roots of $a$ therefore contribute a Kummer
cocycle. The tangential specialization functor and tame
specialization of the marked smooth pair identify this with the
cusp packet of the special fiber
(\citealp[\S15.26]{TangDeligne};
\citealp[Expos\'e~XIII, \S\S4--5]{SGA1}).
For the new uniformizer the leading coefficient is $ab^{-d}$;
the remaining formal units still have their normalized roots.
Finally, in a constant family choose a formal parameter at the
cusp and the point $z=a\pi$. This formal local map gives a
$K[[\pi]]$-point on a sufficiently small affine neighborhood;
its generic point is off the boundary. It realizes the tangent
parameter $a$ and proves the last assertion.
\end{proof}

\section{Scope and remaining questions}
\label{sec-tangents-open}

The correspondence criterion answers Grothendieck's geometric
splitting question for the arithmetic tripod over a number field,
using the full group and two open homomorphisms. It does not give
a formula involving only automorphisms of the tripod, or only the
two entries of a Grothendieck--Teichm\"uller pair. The precise
finite \Tangetale{} replacement in
Theorem~\ref{thm-tangents-finite} is too restrictive, but a
different automorphism-only characterization is not excluded by
that theorem. Over a general number field, the proof establishes
the necessary set $16\mu(K)$; the subset realized by finite
\Tangetale{} correspondences over that field is a further question.

For relative curves the positive result uses an injective geometric
homotopy sequence and, for functorial recognition, a generic
arithmetic marking over an identified number field. Theorem~\ref{thm-tangents-unmarked}
shows that this marking cannot be recovered functorially from the
specified smaller diagram with arbitrary base-group automorphisms.
It leaves open recognition problems with other additional base data.
Neither relative result asserts the corresponding statement for an
arbitrary fibration or for wild boundary covers in positive
characteristic.

All results proved in the body use established cited inputs at their
stated scope. There is no local or global section-surjectivity
conjecture among those inputs. The ordinary tangent subset is only
part of the cusp packet and, in turn, cusp packets are only part of
the full section set.

\chapter{Fermat curves: solvable quotients, the first case and irregular primes}
\label{ch:fermat-quotients}
\begin{readerhead}
\rhitem{The question.}
For odd exponents at least three, do the three rational cusps account for
all sections of the affine Fermat curves
\cite[cote~140-4, \S51.16, scans~171--178]{GrothCote140-4}?
Chapter~\tref{chap-c2-fermat-sections} answers this for full
Selmer sections and, using Theorem~\tref{hyp-fermat-local}, for
all full sections. Under the local point-or-cusp condition
Chapter~\tref{ch:fermat-stage2} treats pro-\(p\) quotients at
regular primes and at some mixed exponents. It also gives all the
packets in the maximal geometrically prosolvable quotient when the
odd exponent has a regular prime divisor
(Theorem~\tref{thm-fermat-regular-packets}). Here we study that
quotient for an arbitrary odd exponent and the abelian quotient
modulo \(p\) of the complete curve \(F_p\colon X^p+Y^p=Z^p\).
\rhitem{What it proves.}
\emph{The solvable quotient.} Let \(n\ge5\) be odd, and let \(s\) be a section of the solvable quotient that at
every place is the image of the section of a point or of a cusp. The groups \(\mathrm{SL}_2(\mathbb Z/2^m)\) and
\(\mathrm{SL}_2(\mathbb Z/3^m)\) are solvable, so the Legendre family still gives \(s\) two representations
\(\rho_{s,2}\) and \(\rho_{s,3}\) of \(G_{\mathbb Q}\), with values in \(\mathrm{GL}_2(\mathbb Z_2)\) and
\(\mathrm{GL}_2(\mathbb Z_3)\). If \(\rho_{s,3}\) modulo \(9\) leaves a cyclic subgroup of order nine stable, then
\(s\) lies in the packet of a cusp (Proposition~\tref{q31-prop:frey-three-mod-nine}): a neighborhood of \(s\) maps
to the modular curve \(X_0(36)\), which has genus one, and Stoll's theorem and Fermat's theorem finish the
argument. If \(s\) lies in no packet, both representations have open image, their joint image is open in the
product, and on a set of primes \(q\) of density one both are unramified with the same polynomial
\(T^2-a_qT+q\), \(a_q\in\mathbb Z\), of Frobenius (Theorem~\tref{q31-thm:prosolvable-frey-open-intro}). At each
such prime the polynomial comes from the same local elliptic curve
for both coefficients. The argument does not produce a single
elliptic curve over \(\mathbb Q\) or a finite exceptional set.

\emph{The first case.} Let \(p\ge5\) be prime, and let \(s\) be a section of the abelian quotient modulo \(p\) of
\(\pi_1(F_p)\) that at every finite place \(v\) is the image of the section of a point
\(R_v\in F_p(\mathbb Q_v)\). Write the equation as \(A^p+B^p+C^p=0\). The functions
\((A+\zeta_p^iB)/(A+B)\) have divisors divisible by \(p\), so their \(p\)-th roots are coverings that this
quotient sees, and \(s\) gives elements of \(\mathbb Q(\zeta_p)^\times\) modulo \(p\)-th powers with the
properties that Kummer's argument uses for a solution of Fermat's equation
(Lemma~\tref{q31-lem:irreg-proper-torsors}). So the classical criteria hold for the point \(R_p\), although no
rational point is given. Let \(r^-\) be the rank of the minus part of the \(p\)-class group of
\(\mathbb Q(\zeta_p)\). If \((r^-+2)(r^-+3)-2<p\), then \(R_p\) reduces modulo \(p\) to one of the three cusps
(Theorem~\tref{q31-thm:irreg-rank} and Corollary~\tref{q31-cor:irreg-residue}; the method is Eichler's). If
\(R_p\) has three unit coordinates \(a,b,c\), then for every odd \(m\) from \(3\) to \(p-2\) the congruence
\(B_{p-m}\,C_m(e)\equiv0\) of Kummer holds, where \(e=b/(a+b)\) and \(C_m(E)\) is the coefficient of \(W^m\) in
\(\log(1-E+Ee^W)\) (Theorem~\tref{q31-thm:irreg-characters}); and if \(p\) does not divide the numerator of
\(B_{p-3}\), no \(R_p\) has three unit coordinates (Corollary~\tref{q31-cor:irreg-cubic}).

\emph{Irregular primes.} Let \(r\) be the rank of the \(p\)-class group of \(\mathbb Q(\zeta_p)\), and suppose
\(r<(p+3)/8\). There is a set \(S_p\) of at most \(p\) points of \(F_p(\mathbb Q_p)\), chosen once and containing
the three cusps, that contains the point at \(p\) of every class in \(H^1(\mathbb Q,T_pJ_p)\) which at every finite
place is the Kummer class of a point of the curve (Theorem~\tref{q31-thm:irreg-fixed}). For \(p=37\), \(59\) and
\(67\) the set lies in the residue discs of the three cusps (Corollary~\tref{q31-cor:irreg-37-59-67}). The chapter
does not show that \(S_p\) consists of the three cusps.

\emph{Where the methods stop.} At \(17\) all three simple factors
of the Fermat Jacobian have zero central value
(Proposition~\tref{q31-prop:lm-seventeen-obstruction}).
On McCallum's positive rank assertion for the hyperelliptic factor,
every positive-dimensional rational abelian quotient has positive
rank (Corollary~\tref{q31-cor:seventeen-no-rankzero-quotient}).
The rank-zero descent of Chapters~\tref{chap-c2-fermat-sections}
and~\tref{ch:fermat-stage2} would then have no such target.
At \(31\) and \(37\) the chapter takes the quotients \(y^{31}=x(1-x)^5\) and \(y^{37}=x(1-x)^{10}\), which have an
automorphism of order three, splits their Jacobians over \(\mathbb Q\) into two simple factors, and shows that only
one of the two can have rank zero (Propositions~\tref{q31-prop:thirtyone-rational-factors}
and~\tref{q31-prop:thirtyseven-factors}). The argument of Chapter~\tref{ch:fermat-stage2} for the exponents
\(5\cdot3^r\) and \(7\cdot3^r\) needs the decomposition group at \(3\) to generate a Galois group with restricted
ramification; a count of dimensions shows that this fails over every finite Galois extension of \(\mathbb Q\) containing
\(\mathbb Q(\zeta_3)\) and \(\mathbb Q(\zeta_{13})\) (Proposition~\tref{q31-prop:pro3-source-dimension-obstruction}).
For \(n=3^r q^s\), with \(r,s\ge1\) and \(q\ne3\) an odd prime,
localization of the complementary boundary module is injective
exactly when \(r=1\) or \(q\equiv2,4,5,7\) modulo \(9\)
(Proposition~\tref{q31-prop:root-real-boundary-range}).
\emph{Descent through the quintic.} For \(5\mid n\) finite abelian
descent on the proper curve gives exactly its rational points
(Corollary~\tref{q31-cor:five}). Theorem~\tref{q31-thm:transfer}
explains how to recover all the affine packets from this equality.
\rhitem{What it rests on.}
For the solvable quotient: Stoll's theorem on finite descent for curves that map to a modular curve of positive
genus, with his errata \cite{sel-Stoll2007,fer-StollErrata2017}; Wiles's theorem \cite{c2fer-wiles}; Serre's theory of abelian
\(\ell\)-adic representations \cite{q31-Serre1989}, which describes the characters that would occur if an image were not open; the
density argument of Khare and Rajan \cite{q31-KhareRajan2001}; and, for the valuation at \(2\), a computation of
Steklov \cite{fer-Steklov2026}. For the first case: Kummer's argument in the form that Eichler gave it, as presented by Gras \cite{q31-Gras2010},
and Herbrand's theorem \cite{q31-Herbrand1932}. For the irregular primes: two propositions of McCallum on the quotients
\(y^p=x^a(1-x)^b\) of the Fermat curve, which the chapter quotes and does not prove again
\cite{fer-McCallum2001Brauer}; local and global duality for abelian varieties \cite{fer-MilneADT2006}; and the class numbers computed
by Masley and by Newman \cite{q31-Masley1978,q31-Newman1970}. At \(17\) we distinguish McCallum's
rank statement \cite{q31-McCallum1988} from the infinite-order
classes of Gross and Rohrlich \cite{fer-GrossRohrlich1978}.
The alternative rank argument and the conditional conclusions
at \(31\) and \(37\) use the OpenAI preprints on central orders
and on finiteness \cite{IIIBStrongAV,IIIBSha}.
For the quintic we use Darmon, Stoll and Yang, and
Nekov\'a\v r \cite{IIIBDarmonFive,fer-StollYang2003,fer-Nekovar2012}.
\rhitem{What stays open.}
An odd exponent admitting a point-or-cusp Selmer section of the
maximal geometrically prosolvable quotient outside the three packets
would have only irregular prime divisors. Whether such a section
exists remains open. Both images would be open, but the argument
gives neither finite ramification nor modularity. The pairs of
Khare, Larsen and Ramakrishna
\cite[\S2.4, Corollary~14]{q31-KhareLarsenRamakrishna2005}
illustrate the distinction between compatibility on a set of
density one and control of ramification. Their coefficient primes
are both at least five. It also remains to decide whether \(S_p\)
consists of the three cusps. In the indicated boundary range for
\(3^rq^s\), Theorem~\tref{q31-thm:realconditionalmixedintro}
still requires injectivity for the proper Selmer group and, for
higher quotients, conditions on the lower-central factors.
These conditions hold for \(s=1\) and \(q\in\{5,7\}\).
\end{readerhead}

\paragraph{Sources.}
This chapter draws on \cite{q31-FermatQuotientsAI2026}.
For arguments shared with Chapters~\ref{chap-c2-fermat-sections}
and~\ref{ch:fermat-stage2} it refers to their proofs there.
Section~\ref{q31-sec:quintic} also uses
\cite[A.50--A.54]{IIIBSuccessorFive}. For the local sign calculation common to exponents five
and seventeen see p.~\pageref{q31-par:odd-conductor}.
The two central-value calculations for the quintic have
been recomputed. Other numerical
statements retain the scope of the calculations cited with them.

\section{Setting and notation}\label{q31-sec:setting}

For every positive integer $n$, the notation $X_n$ means the all-plus
curve $X^n+Y^n+Z^n=0$. For odd $n$, changing the sign of $Z$ identifies
it with $X^n+Y^n=Z^n$. For even $n$, the all-plus curve has no real point.
For odd $n$ this is the curve $X_n$ of Chapter~\ref{ch:fermat-stage2}, where its boundary $D_n=X_n\cap\{XYZ=0\}$, the affine curve $U_n=X_n\setminus D_n$ and its three rational coordinate cusps are fixed before Definition~\ref{def-p3-selmer}; the definition here also admits even $n$. A prime $p$ is regular in the sense of Section~\ref{sec-fermat-all-regular}, that is, $p\nmid h(\Q(\zeta_p))$.

Let $k$ be a number field, $X/k$ a smooth proper geometrically connected
curve, $D\subset X$ a reduced nonempty divisor, and $U=X\setminus D$.
Write
\[
1\longrightarrow\Delta\longrightarrow\Pi\longrightarrow G_k
\longrightarrow1
\]
for its arithmetic fundamental exact sequence. For a finite set $S$ of finite places, $G_{k,S}$ denotes the Galois
group of the maximal extension unramified outside $S$; ramification at
archimedean places is allowed. All subgroups generated
by commutators below are closed. For a profinite group $R$, its ordinary
lower central series is $\gamma_1R=R$ and
$\gamma_{m+1}R=\overline{[R,\gamma_mR]}$. Put $\Delta^{[0]}=\Delta$ and
$\Delta^{[m+1]}=[\Delta^{[m]},\Delta^{[m]}]$, and define
\[
\Delta_m=\Delta/\Delta^{[m]},\qquad
\Delta^{\mathrm{sol}}=\Delta/\bigcap_{m\geq1}\Delta^{[m]},\qquad
\Delta^{(3)}=\text{the maximal pro-$3$ quotient of }\Delta.
\]
Thus $\Delta_1$ is abelian and $\Delta_2$ is metabelian.
The corresponding arithmetic group is obtained by dividing $\Pi$ by
the indicated geometric kernel; the quotient $G_k$ is retained in full.
In particular a geometrically pro-$3$ arithmetic group is not the maximal
pro-$3$ quotient of $\Pi$.

\begin{definition}\leavevmode\clubpenalty=10000\relax\label{q31-def:point-cusp-selmer}\ignorespaces
For any of these arithmetic quotients, a \emph{point-or-cusp Selmer
section} is a continuous section, considered modulo geometric
conjugacy, whose restriction at every place $v$ is the image either of
a point section from $U(k_v)$ or of a section of the decomposition group
of a $k_v$-rational point of $D$. We write $\Sec^{\mathrm{pc}}_{\Sel}$ for this
set. A global section is \emph{cuspidal} if it factors, up to geometric
conjugacy, through the image of the decomposition group of one point
of $D(k)$.
\end{definition}
This definition extends Definition~\ref{def-p3-selmer} of Chapter~\ref{ch:fermat-stage2}, stated there for abelianization-preserving quotients of the geometric pro-three group of $U_n$ over $\Q$, to an arbitrary curve over a number field and to the derived, prosolvable and pro-three quotients; Definition~\ref{def-fermat-selmer} of Chapter~\ref{chap-c2-fermat-sections} is the corresponding condition for the full profinite groups.

The local condition in this definition concerns the quotient itself;
it does not require a lift of the global section to the full fundamental
group. A nonzero rational tangent at $Q\in D(k)$ chooses an origin among
the splittings of its punctured formal neighbourhood. These splittings
are parametrized by
\[
H^1(k,\widehat\Z(1))=\varprojlim_N k^\times/(k^\times)^N.
\]
They induce the cusp packet maps in the geometric quotients.
Their injection and disjointness are proved under the hypotheses of
each theorem below. For the pro-$3$ group replace $\widehat\Z(1)$ by
$\Z_3(1)$. These are completed Kummer groups, not merely the images
of ordinary elements of $k^\times$.

This convention differs from the affine $S$-Selmer convention of
\citet[Definitions 1.5 and 2.1]{sel-bkl}, which requires ordinary local
points, with integrality outside $S$. On the proper curve $X$, both
conventions give ordinary local points.
Modified adelic points $X(\A_k)_\bullet$ and the subset $X(\A_k)_\bullet^{\mathrm{f\text{-}ab}}$ of those surviving finite abelian descent are as in Section~\ref{sec-fermat-finite} of Chapter~\ref{chap-c2-fermat-sections}.

\section{The largest solvable quotient and the two Frey representations}\label{q31-sec:frey}

\begin{theorem}[Open Frey images in the prosolvable quotient]
\leavevmode\clubpenalty=10000\relax\label{q31-thm:prosolvable-frey-open-intro}\ignorespaces
Let $n\ge5$ be odd, and let $s$ be a point-or-cusp Selmer section
of the geometrically prosolvable quotient of $\pi_1(U_n)$.
In the model $X^n+Y^n=Z^n$, the Legendre family
$E_\lambda:y^2=x(x-1)(x-\lambda)$, $\lambda=(X/Z)^n$,
gives representations
$\rho_{s,\ell}:G_\Q\to\operatorname{GL}_2(\Z_\ell)$,
$\ell=2,3$, with determinant $\chi_\ell$.
If $\rho_{s,3}\bmod9$ has a stable cyclic subgroup of order nine,
then $s$ is globally cuspidal.
If $s$ is not globally cuspidal, both representations are absolutely
irreducible and have open images, and their joint image is open in
$\operatorname{GL}_2(\Z_2)\times\operatorname{GL}_2(\Z_3)$.
At a set of rational primes $q$ of Dirichlet density one, its local
representatives are interior and integral and both representations
have the same Frobenius polynomial $T^2-a_qT+q$, with $a_q\in\Z$
and complex roots of absolute value $q^{1/2}$.
No common finite ramification set, modularity, or classification of
this simultaneous open-image case is asserted. The exponent-three
case is already classified by Theorem~\ref{thm-fermat-regular-packets}(2).
\end{theorem}

\subsection{A prosolvable Frey-three criterion}
\label{q31-subsec:frey-three}
Let $n\ge3$ be odd. Identify $X_n$ with
$F_n:X^n+Y^n=Z^n$ and put $U=F_n-\{XYZ=0\}$.
For a point-or-cusp Selmer section $s$ of the geometrically
prosolvable quotient, use the Legendre family
$E_\lambda:y^2=x(x-1)(x-\lambda)$, where $\lambda=(X/Z)^n$.
All local statements below concern representatives of this section;
no lift to the full arithmetic fundamental group is assumed.
Write $\Pi_U^{\mathrm{sol}}$ for its arithmetic quotient.
\par\medskip\noindent\textit{The representation on the stated quotient.}\quad 

The geometric determinant of the Tate-module representation is trivial.
Every finite geometric image on \(E[3^m]\) is therefore a subgroup of
\(\mathrm{SL}_2(\mathbb Z/3^m)\). This group is solvable: its congruence
kernel over \(\mathbb F_3\) is a finite 3-group, while
\(\mathrm{SL}_2(\mathbb F_3)\) has a normal quaternion subgroup with
cyclic quotient and is solvable. Thus the representation factors through
\(\Pi_U^{\mathrm{sol}}\) at every level, and hence on \(T_3E\).

A quotient section \(s\) consequently supplies

\[
\rho_s:G_{\mathbb Q}\longrightarrow
\mathrm{GL}_2(\mathbb Z_3),\qquad \det\rho_s=\chi_3.
\]

No section of the full arithmetic fundamental group is assumed or
constructed. The action on a finite cyclic-subgroup scheme below is
likewise already defined on the prosolvable quotient.

\par\medskip\noindent\textit{The topology of solvable covers.}\quad 

\begin{lemma}[The full prosolvable topology on a solvable cover]\leavevmode\clubpenalty=10000\relax\label{q31-lem:solvable-open-topology}\ignorespaces Let \(\Delta\) be a profinite group and
\(H\subseteq\Delta\) an open subgroup such that
\(\Delta/\operatorname{core}_\Delta(H)\) is solvable. If \(R_\Delta\)
and \(R_H\) are the respective kernels of the maximal prosolvable
quotients, then

\[
R_H=R_\Delta\subseteq H.
\]

In particular \(H^{\mathrm{sol}}\) is the open subgroup \(H/R_\Delta\)
of \(\Delta^{\mathrm{sol}}\).

\end{lemma}\begin{proof} The solvable permutation quotient first gives
\(R_\Delta\subseteq H\). Let \(K\triangleleft H\) be open with \(H/K\)
solvable. The core \(C=\bigcap_{\delta\in\Delta}\delta K\delta^{-1}\) is
a finite intersection because \(K\) is open and normal in \(H\). Set
\(L=\operatorname{core}_\Delta(H)\). Then

\[
L/C\hookrightarrow
\prod_{\delta\in\Delta/H}
 \delta H\delta^{-1}/\delta K\delta^{-1}.
\]

The right side is solvable, as is \(\Delta/L\). Hence \(\Delta/C\) is
solvable and \(R_\Delta\subseteq C\subseteq K\). Intersecting over \(K\)
proves \(R_\Delta\subseteq R_H\).

Conversely, for every open normal \(M\triangleleft\Delta\) with
\(\Delta/M\) solvable, the quotient \(H/(H\cap M)\) is solvable.
Therefore \(R_H\subseteq\bigcap_M(H\cap M)=R_\Delta\). This proves the
lemma.

\end{proof}

For a finite cover with solvable geometric Galois closure, the lemma
applies to geometric fundamental groups. Quotienting its full arithmetic
fundamental group by this common kernel gives exactly the corresponding
open subgroup of the base's geometrically prosolvable arithmetic group.
This is an identification of entire prosolvable quotients, not just
their particular finite quotients.

\par\medskip\noindent\textit{A finite sufficient condition.}\quad 

\begin{proposition}[A stable cyclic subgroup modulo nine]\leavevmode\clubpenalty=10000\relax\label{q31-prop:frey-three-mod-nine}\ignorespaces If the representation \(\rho_s\bmod9\) has a
\(G_{\mathbb Q}\)-stable cyclic subgroup of order 9, then \(s\) is
globally cuspidal.
\end{proposition}

The hypothesis is equivalent to a stable rank-one direct summand of
\((\mathbb Z/9)^2\). It is stronger than a stable line modulo 3. For
example, the inverse image of a Borel modulo 3 in
\(\mathrm{GL}_2(\mathbb Z/9)\) preserves the residual line, but the
congruence element \(1+3E_{21}\) moves each of its lifts. This is a
finite arithmetic sufficient condition, not a reduction of the
difficulty of proving mod-3 reducibility.

\begin{proof}\par\medskip\noindent\textit{The correct neighborhood.}\quad 

Let \(\mathcal S\) be the finite étale scheme over \(U\) parametrizing
cyclic order-9 subgroups of \(E[9]\). Choose the geometric point \(C\)
fixed by the pulled-back action of \(s(G_{\mathbb Q})\). Its stabilizer
is an open subgroup of \(\Pi_U^{\mathrm{sol}}\) containing
\(s(G_{\mathbb Q})\).

Take the corresponding component \(V\to U\). It is defined over
\(\mathbb Q\) and geometrically connected: the arithmetic orbit of \(C\)
is its geometric orbit, since the arithmetic quotient is generated by
its geometric subgroup together with the section and the latter fixes
\(C\). Equivalently, the inverse-image stabilizer in \(\pi_1(U)\)
surjects onto \(G_{\mathbb Q}\).

The geometric permutation group of \(\mathcal S\) is a quotient of a
subgroup of \(\mathrm{SL}_2(\mathbb Z/9)\), so its Galois closure is
solvable. Lemma~\ref{q31-lem:solvable-open-topology} identifies the open arithmetic stabilizer with
\(\Pi_V^{\mathrm{sol}}\). The given section therefore lifts to a section
of that precise group. A stable subgroup in the pulled-back
representation has thus been converted into a compatible lift to the
level curve; this conversion is justified by a stabilizer argument, not
by assuming a full-section lift.

The lifted section is locally point-or-cusp geometric. For an interior
local point, fixedness of the corresponding finite fibre gives a
rational point of the cover. At a boundary point, the same statement
uses the finite set of prolongations and their stabilizers. One can also
lift the local cusp section before passing to the finite cover: cusp
inertia injects into the prosolvable quotient here, since each puncture
has a nonzero primitive class in the geometric abelianization and the
curve has more than one puncture. Its intersection with the stabilizer
projects onto the local Galois group and therefore gives a rational
boundary lift. This argument does not require that the entire cusp
decomposition group be contained in the neighborhood.

\par\medskip\noindent\textit{The map to the modular curve.}\quad 

Over \(V\), the elliptic curve has its original full rational 2-torsion
and the tautological cyclic subgroup \(C_9\). Choose independent nonzero
2-torsion sections \(P,Q\). Let

\[
\phi:E\longrightarrow E'=E/\langle P\rangle
\]

be the 2-isogeny, with dual \(\widehat\phi\). The subgroup

\[
C_4=\widehat\phi^{-1}(\langle Q\rangle)
\]

is cyclic of order 4. Indeed, for \(\widehat\phi(R)=Q\) one has
\(2R=\phi(Q)\ne0\), so \(R\) has order 4. The image \(C'_9=\phi(C_9)\)
is cyclic of order 9. Their sum is a cyclic subgroup \(C_{36}\) of order
36 because their orders are coprime.

This gives an algebraic map \(V\to Y_0(36)\), and thus a map from the
smooth proper compactification \(\overline V\) to \(X_0(36)\). It is
nonconstant. If \(j(E')\) were constant, the degree-2 modular relation
would force \(j(E)\) algebraic over the constant field, contrary to the
nonconstant Legendre parameter.

The modular curve has genus one: the standard index is 72, the number of
cusps is 12, and both elliptic-point contributions vanish, giving
\(1+72/12-12/2=1\). \citet[Corollary~8.8, p.~385]{sel-Stoll2007} proves
that every positive-genus \(X_0(N)\) over \(\mathbb Q\) is excellent for
finite abelian descent. Proposition~8.5, p.~384, of the same source consequently
applies to every proper curve mapping nonconstantly to \(X_0(36)\). Its
real-place proof correction is in \citet[\S3]{fer-StollErrata2017} and does not
alter the assertion.

\par\medskip\noindent\textit{Cusp containment.}\quad 

Let \(W\to V\) run through finite neighborhoods of the lifted
prosolvable section. One can use a cofinal family of open characteristic
subgroups of the finitely generated geometric prosolvable group and
adjoin the section image. Their geometric Galois closures are solvable.
Lemma~\ref{q31-lem:solvable-open-topology} applies again, so each carries its induced entire prosolvable
section. The compactification \(\overline W\) maps nonconstantly to
\(X_0(36)\); hence

\[
\overline W(\mathbb A_{\mathbb Q})_\bullet^{f\text{-ab}}
=\overline W(\mathbb Q).
\]

The adelic point attached to the lifted local sections survives finite
abelian descent. This assertion only uses the given prosolvable section:
any finite abelian torsor on \(\overline W\), pulled back to \(W\),
factors through that quotient, and the section supplies its common
global twist with local lifts. No non-solvable torsor or full
fundamental-group section is required.

Consequently every \(\overline W\) has a rational point compatible with
the chosen local section. To make compatibility explicit, fix one finite
place and a point or cusp representative of the local section of \(V\).
Its lifts through all section neighborhoods give compatible local
points. Excellence gives rational points with those localizations;
injectivity of rational-point localization then makes the rational
points compatible under every transition map.

Fix their image \(z\in\overline V(\mathbb Q)\). Above \(z\), the
compactified finite geometric fibres form a projective system of finite
sets. A rational lift is a section-fixed orbit at the corresponding
level. The compatible rational points thus determine a fixed
prolongation in the inverse-limit fibre. Its stabilizer is a
decomposition group. Thus the lifted section
at the chosen prolongation satisfies
\[
s(G_{\mathbb Q})\subseteq D_{\widetilde z}.
\]
Here $s$ denotes the lift. Cusp inertia need not lie in its image.
The argument uses fixed points in the compactified fibres and
therefore applies also at ramified boundary points.

Finally the image of \(z\) on \(F_n\) is a rational coordinate cusp,
by the classical Fermat theorem \citep[Theorem~0.5, p.~448]{c2fer-wiles}.
Indeed a prime divisor of the odd exponent is at least three, and
raising the coordinates to the complementary power reduces to that
prime. Thus \(z\) belongs to the boundary of \(V\), and
its image section on \(U\) is cuspidal. This proves the proposition.\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{q31-cor:frey-three-irreducible}\ignorespaces If \(\rho_s\) is reducible over \(\mathbb Q_3\),
then \(s\) is cuspidal.

\end{corollary}\begin{proof}
Indeed, an invariant \(\mathbb Q_3\)-line intersects the stable Tate
lattice in a saturated rank-one \(\mathbb Z_3\)-submodule. Its reduction
modulo 9 is a stable direct summand, so Proposition~\ref{q31-prop:frey-three-mod-nine} applies. Therefore
every hypothetical noncuspidal section has \(\mathbb Q_3\)-irreducible
\(\rho_s\).
\end{proof}

\par\medskip\noindent\textit{Density-one integrality.}\quad 

The next argument explicitly handles disconnected algebraic monodromy
and representations that are irreducible over \(\mathbb Q_3\) but
reducible over its algebraic closure.

\begin{lemma}[The squared-trace zero set]\leavevmode\clubpenalty=10000\relax\label{q31-lem:frey-three-trace-density}\ignorespaces Let \(H\) be a compact subgroup of
\(\mathrm{GL}_2(\mathbb Q_3)\), acting irreducibly over \(\mathbb Q_3\),
and suppose \(\det H\) is infinite. Then

\[
T=\{h\in H:\operatorname{tr}(h)^2=(1+\det h)^2\}
\]

has Haar measure zero.

\end{lemma}\begin{proof} Let \(G\) be the algebraic Zariski closure of \(H\), and
\(G^\circ\) its connected identity component. Its determinant is
\(\mathbb G_m\): the determinant of \(G\) is infinite, and a finite
component group cannot carry that dimension.

The unipotent radical of \(G^\circ\) is trivial. Otherwise a nontrivial
unipotent subgroup in dimension two has a unique fixed line, which is
preserved by all of \(G\), since the radical is characteristic in
\(G^\circ\). That line descends to \(\mathbb Q_3\) and contradicts
irreducibility.

If the connected reductive group \(G^\circ\) is not a torus, its derived
group contains \(\mathrm{SL}_2\). On every coset \(gG^\circ\), the trace
varies along \(g\mathrm{SL}_2\) while the determinant is constant.
Therefore the polynomial

\[
F(g)=\operatorname{tr}(g)^2-(1+\det g)^2
\]

cannot vanish identically on that component.

It remains to treat a torus, after extension to
\(\overline{\mathbb Q}_3\). If it acts by scalars, the scalar parameter
\(t\) gives

\[
F(tg)=t^2\operatorname{tr}(g)^2-(1+t^2\det g)^2,
\]

a nonzero polynomial. If it has two distinct weights, each \(g\in G\)
either preserves or exchanges their weight lines. In an exchanging
component the trace is zero, whereas the determinant varies, so \(F\)
again is not identically zero. In a preserving component let the
eigenvalues be \(a\alpha(t)\) and \(b\beta(t)\). Then

\[
F(gt)=-
\bigl(a^2\alpha(t)^2-1\bigr)
\bigl(b^2\beta(t)^2-1\bigr).
\]

Identical vanishing on the connected torus would force one weight to be
trivial. Since the determinant varies, precisely one weight is trivial.
Its weight space is the intrinsic invariant subspace of \(G^\circ\); it
is preserved by all of \(G\) and defined over \(\mathbb Q_3\). This
contradicts irreducibility. This last observation also covers a nonsplit
torus and the absolutely reducible case; no absolute-irreducibility
assumption has been made.

Thus \(F\) is nonzero on every algebraic component. Every open subgroup
of \(H\) has Zariski closure containing \(G^\circ\), since it has finite
index. Hence \(F\) cannot vanish identically on an analytic open subset
of any component of \(H\). A compact linear 3-adic group is a 3-adic
analytic group, and a nonzero analytic function on a chart has a zero
locus of Haar measure zero. The latter fact follows by induction on the
chart dimension, applying the one-variable zero theorem to fibres and
then Fubini. A finite chart cover proves the result. \citet[\S2.4, author pp.~4--5]{q31-KhareRajan2001} use the same squared-trace hypersurface and
finite-level density mechanism in the open-image case; the component
analysis above supplies the extra cases needed here.

\end{proof}

\begin{proposition}[Density-one integrality]\leavevmode\clubpenalty=10000\relax\label{q31-prop:frey-three-density}\ignorespaces If \(\rho_s\) is irreducible over
\(\mathbb Q_3\), the set of primes at which its associated proper local
point is cuspidal or reduces to the boundary of \(U\) has upper
Dirichlet density zero.

\end{proposition}\begin{proof} Discard the finite set of primes where the chosen
curve/family model is bad, together with 3. At a boundary or degenerate
place \(q\), the local Tate representation, possibly with a quadratic
twist, is upper triangular with diagonal characters
\(\delta_q\chi_3,\delta_q\). Thus every arithmetic Frobenius lift has
squared trace \((1+q)^2\). The cusp calculation has the same diagonal
form. For the semistable calculation see
\citet[\S4.3, author pp.~7--8]{StixBirational2015}. It uses
only the local witness. There is one extra twist to allow here.
At infinity set $\mu=1/\lambda$, $x=\lambda X$ and
$y=\lambda Y$. The equation becomes
$Y^2=\lambda X(X-\mu)(X-1)$. Thus on the punctured neighbourhood
of $\mu=0$ the representation differs from the Legendre one by the
quadratic character of $\lambda$. Its pullback may be ramified.
Squaring the trace removes this sign on every Frobenius lift.

For each \(m\), the representation modulo \(3^m\) has finite image and
is ramified at only finitely many primes. At a degenerate place outside
this finite exceptional set its Frobenius belongs to

\[
T_m=\{h\in \rho_s(G_{\mathbb Q}) :
 F(h)\equiv0\pmod {3^m}\}.
\]

Finite-level Chebotarev bounds the upper density of all degenerate
places by the Haar measure of \(T_m\). The closed sets \(T_m\) decrease
to the set \(T\) of Lemma~\ref{q31-lem:frey-three-trace-density}, whose Haar measure is zero. Letting \(m\)
increase proves the proposition.
\end{proof}

The finite exceptional set is allowed to depend on \(m\). No finite
exceptional set for the entire 3-adic representation is used. Combining
Propositions~\ref{q31-prop:frey-three-mod-nine} and~\ref{q31-prop:frey-three-density} gives the proved reduction:

A noncuspidal prosolvable Selmer section has irreducible $\rho_s$
and is integral at a density-one set of primes. These are the modular
and density assertions used in Theorem~\ref{q31-thm:prosolvable-frey-open-intro}.

Density-one integrality is not membership in
\(U(\mathbb A_{\mathbb Q})\), which would require integrality outside a
finite set.

\begin{remark}[The local parameter at seventeen]\leavevmode\clubpenalty=10000\relax\label{q31-rem:frey-three-seventeen-parameter}\ignorespaces
Near the coordinate cusp \(\lambda=0\), put \(t=X/Z\). The Legendre
\(j\)-invariant and its Tate parameter give

\[
j=256\frac{(1-\lambda+\lambda^2)^3}
 {\lambda^2(1-\lambda)^2},
\qquad
q_E=2^{-8}t^{34}(1+O(t^{17})).
\]

Consequently, up to the fixed quadratic twist, the 3-adic extension
parameter for a tangential section is

\[
\kappa_3(2^{-8})+34\alpha_3.
\]

The coefficient 34 is a unit in \(\mathbb Z_3\). Thus the Fermat
exponent does not annihilate residual 3-adic tame monodromy. In the
usual exponent-prime Frey argument the corresponding divisibility kills
the residual inertia; that step has no analogue here.

At \(\mathbb Q_{17}\), the pro-3 completion of the unit group is zero,
since its finite part has order 16 and its principal-unit group is
pro-17. Thus \(H^1(\mathbb Q_{17},\mathbb Z_3(1))\cong\mathbb Z_3\) by
the valuation, and the constant term vanishes. Multiplication by 34 is
an automorphism. Local cuspidality at 17 therefore permits every 3-adic
Tate extension parameter; it gives a local invariant line, with no
global invariant line and no vanishing of local monodromy forced by this
calculation.

There is a concrete illustration of this distinction at the
representation level. The rational Legendre curve with \(\lambda=17\)
has full rational 2-torsion and split multiplicative reduction at 17.
Its 3-adic local representation there occurs in a cusp packet by the
preceding surjectivity. Yet its mod-3 representation has no global
stable line: its 3-division polynomial is

\[
3x^4-72x^3+102x^2-289.
\]

Modulo 5 its values at \(0,1,2,3,4\) are \(1,4,1,3,3\), so it has no
rational root, hence no rational cyclic 3-isogeny. This is not claimed
to arise from a Selmer section on \(U_{17}\); it only refutes the
implication from the local Tate shape at 17, determinant, and full
2-torsion alone to global residual reducibility.

Continuity gives finite ramification separately for each \(3^m\)-torsion
representation. It does not give a common finite ramification set for
the inverse limit. \citet[Theorem~1]{q31-KhareRajan2001} prove density zero, rather than
finiteness, for ramification of semisimple \(p\)-adic representations.
\citet[Main Theorem and Remark~1, author p.~3]{q31-KhareLarsenRamakrishna2005} construct, for coefficient primes at least 5,
infinitely ramified representations that are potentially semistable at
the coefficient prime and pure and rational at almost all unramified
primes. Their result is a counterexample to that general shortcut; its
stated prime restriction means it is not itself a 3-adic or
section-theoretic counterexample.

Nor does the finite-level modular curve associated only with a stable
line modulo 3 finish the argument. With full 2-torsion it gives level
12, whose modular curve has genus zero. The order-9 subgroup used above
gives level 36 and is a strictly stronger condition.

\end{remark}

\par\medskip\noindent\textit{The remaining sufficient condition.}\quad 

The sufficient conditions are global mod-9 Borel reduction, or
the stronger assumption of reducibility of the entire 3-adic
representation. Neither has been proved for an arbitrary prosolvable
Selmer section. The local theorem at seventeen by itself gives only a local line at
17. The next subsection proves that the remaining case has jointly open
two-adic and three-adic images. The argument gives density-one
integrality. A common finite ramification set and the applicability
of a modularity theorem remain to be established.

This Frey-curve argument does not establish either sufficient condition
for an arbitrary prosolvable Selmer section. Exponent seventeen is
classified separately by the regular-prime theorem,
Theorem~\ref{thm-fermat-regular-packets}(2). Outside that theorem's range,
the simultaneous open-image case remains unresolved; no all-prime
finite-descent equality or global lifting theorem follows from the
Frey-curve argument alone.

\subsection{Simultaneous open Frey images}
\label{q31-subsec:frey-open-images}
\paragraph{A rank-one weight obstruction.}

For $\ell=2,3$, the geometric image of the Legendre Tate module is
prosolvable: $\operatorname{SL}_2(\F_\ell)$ is solvable and the
successive congruence kernels are abelian. Thus both representations
are defined on the quotient under consideration.

\begin{lemma}[Common pure Frobenius polynomials]\leavevmode\clubpenalty=10000\relax\label{q31-lem:frey-common-frobenius}\ignorespaces
For a noncuspidal section in Theorem~\ref{q31-thm:prosolvable-frey-open-intro},
there is a Dirichlet-density-one set of rational primes at which both
Frey representations are unramified and have the same polynomial
$T^2-a_qT+q$, $a_q\in\Z$, with complex roots of modulus $q^{1/2}$.
\end{lemma}
\begin{proof}
Proposition~\ref{q31-prop:frey-three-density} makes the local representative
interior with integral Legendre parameter away from the discriminant
on a density-one set, after removing the fixed finite bad-model set.
Both representations are then the Tate modules of the same elliptic
curve with good reduction at $q$. Its Frobenius polynomial and Weil
bound give the assertion.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:frey-rank-one-weights}\ignorespaces
Let \(\psi:G_L\to E^\times\) be a continuous character of a number field,
where \(E/\Q_\ell\) is finite. If it is Hodge--Tate at all places over
\(\ell\), then it has finite ramification and is the \(\ell\)-adic
realization of an algebraic character of a Serre group
\(S_{\mathfrak m}\), defined over a number field.
It has realizations at every coefficient prime.
For some integer \(b\), at every place \(v\) outside its modulus and
different from the coefficient prime its algebraic Frobenius value has
absolute value \((Nv)^{b/2}\) under every complex embedding.
\end{lemma}
\begin{proof}
The action of inertia is semisimple. Indeed after restriction
of scalars from $E$ and extension to $\overline{\Q}_\ell$
the representation is a sum of the conjugate characters.
Tate's local theorem therefore gives local algebraicity
\cite[III \S1.2, III-7]{q31-Serre1989}.
Finite ramification for abelian continuous representations, and the
existence of a modulus, are proved in
\cite[III \S2.2, III-10--11]{q31-Serre1989}.
These statements are only being applied to a character.

There is a rationality qualification in the stated global theorem
\cite[III \S2.3, Theorem~2, III-13]{q31-Serre1989}.
Its proof, III-14--15, first constructs a morphism from
\(S_{\mathfrak m}\) over the coefficient field, and uses rationality only
in the final descent to \(\Q\).
Indeed the map on ideles obtained by multiplying the given
character by its algebraic local factor is trivial on the units
specified by the modulus and agrees with the algebraic factor on principal
ideles. This is the universal property used on III-14.
For coefficients in $E$, apply the construction on restriction
of scalars and project to the chosen embedding of $E$. The
action of $E$ commutes with the constructed morphism, since
it commutes with both factors. This gives a character over
\(\overline\Q_\ell\).
Character groups of groups of multiplicative type do not acquire new
elements upon extending algebraically closed fields: the group-like
elements of a diagonalizable group's coordinate group algebra are its
character monomials. Hence this character descends through
\(\overline\Q\hookrightarrow\overline\Q_\ell\) to a finite number field.

Composition with the canonical representation
\(\varepsilon_{\ell'}:G_L^{\mathrm{ab}}\to
S_{\mathfrak m}(\Q_{\ell'})\) gives each companion. The common algebraic
Frobenius values are supplied by
\cite[II \S2.5, proposition, II-18--19]{q31-Serre1989}.
The absolute-value formula is exactly
\cite[II \S3.4, Proposition~2, II-37--38]{q31-Serre1989}.
\end{proof}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{q31-prop:frey-weight-open-image}\ignorespaces
Let \(\rho:G_\Q\to\operatorname{GL}_2(\Q_\ell)\) be continuous, with
\(\det\rho=\chi_\ell\), and Hodge--Tate at \(\ell\).
Assume that at a density-one set of unramified rational primes \(q\)
its polynomial is \(T^2-a_qT+q\), with \(a_q\in\Z\) and both complex
roots of absolute value \(q^{1/2}\).
If, for one \(r\ne\ell\),
\[
 (\rho|_{G_{\Q_r}})^{\mathrm{ss}}\simeq\delta\chi_\ell\oplus\delta
 \quad\text{with }\delta^2=1,
\]
then \(\rho\) has open image.
\end{proposition}
\begin{proof}
Let \(G\) be the algebraic monodromy group of \(\rho^{\mathrm{ss}}\).
Its connected component is reductive: the fixed space of its unipotent
radical is nonzero and stable under \(G\), and semisimplicity makes
the radical act trivially on every simple summand.
If \(G^\circ\) were a torus, after a finite Galois extension \(L/\Q\)
and coefficient extension its representation would be
\(\psi_1\oplus\psi_2\).
Enlarge \(L\) by a quadratic extension of \(\Q\) killing \(\delta\)
at \(r\). Such an extension is obtained by choosing a rational
representative of the local squareclass.
At each \(w\mid r\), the two local characters are now
\(\chi_\ell\) and \(1\), so both are unramified there.
Choose their moduli without these places.

Lemma~\ref{q31-lem:frey-rank-one-weights} gives constant weights \(b_1,b_2\).
Choose a good rational prime \(q\) splitting completely in \(L\) and
avoiding the finite conductors. Such a prime exists by Chebotarev and
the density-one hypothesis.
Both character values at \(v\mid q\) are roots of
\(T^2-a_qT+q\). Under every complex embedding they remain roots of
this rational polynomial. Thus \(b_1=b_2=1\).
At \(w\mid r\), of residue degree \(f\), the local character values
are \(1\) and \(r^f\). Their absolute values contradict the requirement
that both be \(r^{f/2}\).

Therefore \(G^\circ\) is not a torus. A connected reductive nontorus
subgroup of \(\operatorname{GL}_2\) contains \(\operatorname{SL}_2\); the cyclotomic determinant
then gives \(G^\circ=\operatorname{GL}_2\).
The semisimplification is absolutely irreducible, so \(\rho\) itself
is absolutely irreducible.

For \(H=\rho(G_\Q)\), its Lie algebra \(\mathfrak h\subseteq
\mathfrak{gl}_2\) is \(\operatorname{Ad}(H)\)-stable and therefore
\(\operatorname{Ad}(\operatorname{GL}_2)\)-stable. It is an ideal with nonzero trace because the
determinant image is open. Such an ideal is the center or all of
\(\mathfrak{gl}_2\).
The center would make an open subgroup of \(H\) scalar, contradicting
its full algebraic monodromy. Thus \(\mathfrak h=\mathfrak{gl}_2\),
and \(H\) is open. This Lie argument also works at \(2\), by taking
logarithms on a sufficiently deep congruence subgroup.
\end{proof}

\paragraph{Local geometry and transfer between coefficient primes.}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:frey-local-two}\ignorespaces
For odd \(n\ge5\), every local point or cusp witness at \(2\) gives
\[
 (\rho_{s,3}|_{G_{\Q_2}})^{\mathrm{ss}}
 \simeq\delta\chi_3\oplus\delta,\qquad \delta^2=1.
\]
At either coefficient prime \(\ell=2,3\), the local Frey representation
is potentially semistable.
\end{lemma}
\begin{proof}
For an interior point at \(2\), normalize its projective coordinates
to be integral with at least one unit. Exactly two are units.
After an anharmonic substitution preserving \(j\), the parameter
has valuation \(nm\), with \(m\ge1\). Consequently
\[
 v_2(j)=v_2\!\left(
 2^8\frac{(\lambda^2-\lambda+1)^3}{\lambda^2(\lambda-1)^2}
 \right)=8-2nm<0.
\]
This calculation for prime exponent is already
\cite[version~3, Lemmas~5.11--5.12, pp.~24--25]{fer-Steklov2026}; the same calculation
applies to every odd \(n\ge5\).
Negative \(j\)-valuation gives a Tate curve after at most a quadratic
extension \cite[IV Appendix A.1.1--A.1.2, IV-29--32]{q31-Serre1989}.
Its local semisimplification has the asserted form. At a cusp the
Tate description gives the same conclusion.

At a coefficient prime an interior point gives the Tate module of a
local elliptic curve, which is potentially semistable.
A cusp representation is a finite quadratic twist of an extension of
\(\Q_\ell\) by \(\Q_\ell(1)\).
Every such extension is semistable, including at \(\ell=2\), by
\cite[Lemma~8.3.9, p.~125]{ReconBC}.
One can also see this by spanning \(H^1(K,\Q_\ell(1))\) with Kummer
classes of a uniformizer and of its products with a basis of principal
units. They are Tate-curve classes; sums and scalar multiples are
obtained through direct sums, subobjects and quotients.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:frey-companion-comparison}\ignorespaces
Suppose continuous representations \(\rho_2\) and \(\rho_3\) of
\(G_\Q\), over \(\Q_2\) and \(\Q_3\), have equal rational Frobenius
polynomials at a density-one set \(\mathcal P\) of primes where both
are unramified. Assume \(\rho_2\) is Hodge--Tate at \(2\), and
\(\rho_3\) has open image. Then the connected algebraic monodromy
of \(\rho_2^{\mathrm{ss}}\) is not a torus.
\end{lemma}
\begin{proof}
If it were a torus, choose a finite Galois \(L/\Q\) and a finite
coefficient extension splitting
\(\rho_2^{\mathrm{ss}}|_{G_L}=\psi_{1,2}\oplus\psi_{2,2}\).
Lemma~\ref{q31-lem:frey-rank-one-weights} supplies algebraic characters over a number
field \(F\) and their realizations \(\psi_{1,3},\psi_{2,3}\), for any
fixed embedding \(F\hookrightarrow\overline\Q_3\).

The prime ideals of \(L\) lying above \(q\in\mathcal P\) which split
completely in \(L\), after finitely many exclusions, have density one
among prime ideals of \(L\).
Indeed, prime ideals of residue degree at least two have a convergent
prime sum at \(s=1\); all unramified degree-one primes lie above
completely split rational primes; and the prime sum above
\(q\notin\mathcal P\) is at most \([L:\Q]\sum_{q\notin\mathcal P}q^{-s}\).
At this density-one set, the Frobenius polynomials of
\(\rho_3|_{G_L}\) and \(\psi_{1,3}\oplus\psi_{2,3}\) agree, because the
algebraic polynomial over \(F\) maps to the given rational polynomial
under the injective two-adic embedding. It therefore equals that
polynomial already in \(F[T]\), and is unchanged by the three-adic embedding.

Their traces agree on all of \(G_L\).
Otherwise, a finite congruence quotient detects a trace difference on
a conjugacy-invariant open subset, to which finite-level Chebotarev
assigns positive density. It must meet the preceding density-one set,
a contradiction.
This argument only discards the finite ramification set of the chosen
finite quotient; it assumes no finite ramification set for \(\rho_3\).
Brauer--Nesbitt gives
\[
 (\rho_3|_{G_L})^{\mathrm{ss}}\simeq\psi_{1,3}\oplus\psi_{2,3}.
\]
Restriction to \(G_L\) preserves openness of the compact image.
An open subgroup has full algebraic monodromy and acts absolutely
irreducibly, contradicting this decomposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{q31-thm:prosolvable-frey-open-intro}]
The first assertion is Proposition~\ref{q31-prop:frey-three-mod-nine}.
For a noncuspidal section Lemma~\ref{q31-lem:frey-common-frobenius} gives the common
density-one pure rational polynomials.
Lemma~\ref{q31-lem:frey-local-two} and Proposition~\ref{q31-prop:frey-weight-open-image},
with \(\ell=3,r=2\), make \(\rho_{s,3}\) open.
Lemma~\ref{q31-lem:frey-companion-comparison} then excludes toroidal connected
monodromy for \(\rho_{s,2}^{\mathrm{ss}}\).
The determinant and Lie-algebra argument in
Proposition~\ref{q31-prop:frey-weight-open-image} makes \(\rho_{s,2}\) open as well.

Let \(H_\ell\) be the individual images and \(H\subseteq H_2\times H_3\)
the joint image. Compact Goursat gives a common profinite quotient.
The images in that quotient of open pro-2 and open pro-3 subgroups
are open. Their intersection is both pro-2 and pro-3, hence trivial.
The quotient is finite, so \(H\) contains a product of open subgroups.
After any finite field extension the individual images remain open,
hence absolutely irreducible with algebraic monodromy \(\operatorname{GL}_2\).
\end{proof}

\paragraph{The remaining arithmetic question.}

The theorem removes potentially abelian semisimplifications, including
reducible, finite-projective, toroidal and dihedral cases, from the
possible noncuspidal quotient sections. It does not prove finite
ramification or modularity in the remaining simultaneous open-image
case.

Khare--Larsen--Ramakrishna construct density-one compatible pure rational
pairs, potentially semistable at their coefficient primes, with infinite
ramification permitted
\cite[\S2.4, Corollary~14, manuscript pp.~23--24]{q31-KhareLarsenRamakrishna2005}.
They take \(p>q\ge5\) and residual images containing
\(\mathrm{SL}_2\), with surjectivity at five, and common weight
\(1\le k\le q-1\). They lift independently and use the Chinese
remainder theorem to match the polynomials, with no matching of
local parameters at ramified primes. These examples do not concern
the coefficients \(2,3\) or sections of a curve.
The usual finite exceptional set in a compatible system cannot be
deduced from density-one compatibility. For an explicit discrepancy
of local monodromy ranks for a cuspidal section of the tripod see
Example~\ref{ex-iiib-monodromy}.

\section{Kummer's and Eichler's criteria for the first case}\label{q31-sec:first-case}

\begin{theorem}[Finite cyclotomic first-case obstructions]
\leavevmode\clubpenalty=10000\relax\label{q31-thm:first-case-obstructions-intro}\ignorespaces
Let \(p\ge5\), \(K=\Q(\zeta_p)\), and
\(r^-=\dim_{\F_p}\operatorname{Cl}(K)[p]^-\).
In the model \(F_p:X^p+Y^p=Z^p\), put
\(\Delta_p=\pi_1(F_{p,\overline\Q})\).
Suppose a section of
\[
 \pi_1(F_p/\Q)\big/
 \overline{[\Delta_p,\Delta_p]\Delta_p^p}\longrightarrow G_\Q
\]
has at every finite place a representative that is the image of the
full proper point section of \(R_v\in F_p(\Q_v)\).
If \((r^-+2)(r^-+3)-2<p\), every permitted \(R_p\) reduces to a
rational coordinate cusp.

More generally, if \(R_p\) has primitive unit coordinates, use the
signed coordinates \(a,b,c\) with \(a+b+c=0\) modulo \(p\), and for
each ordered pair put \(e=b/(a+b)\in\F_p\).
Define
\[
 C_m(E)=[W^m]\log(1-E+E\exp W)\in\F_p[E],
 \qquad 3\le m\le p-2,
\]
with the series truncated through degree \(p-2\).
For every odd such \(m\), the direct character convention
\(\sigma_i(\zeta_p)=\zeta_p^i\), \(\omega(\sigma_i)=i\), gives
\[
 \operatorname{Cl}(K)[p]^{(\omega^m)}=0\ \Longrightarrow\ C_m(e)=0,
 \qquad B_{p-m}C_m(e)=0\quad\hbox{in }\F_p.
\]
Here \(B_j\) is the \(j\)-th Bernoulli number.
In particular \(p\nmid\operatorname{num}(B_{p-3})\) excludes a
first-case centre. All these assertions apply to every compatible
quotient section with the same full local representatives.
\end{theorem}

Finite torsors on the proper Fermat curve allow the classical first-case
arguments to use the local representatives of quotient sections.
Kummer's unit argument and its cyclotomic setting are presented in
\citet[Theorem~1.1 and Proposition~1.5, pp.~1--6]{q31-Washington1982}.
Herbrand's class-group implication is
\citet[\S4, pp.~423--431]{q31-Herbrand1932}; we use the direct character
convention recalled by
\citet[Theorem~1.1 and the following paragraph, p.~151]{q31-Ribet1976}.
The constructions below establish the passage from those arithmetic
inputs to sections without assuming rational Fermat coordinates.

Throughout, \(p\geq5\) is prime. Let
\[
 F_p:\ X^p+Y^p=Z^p,\qquad
 D_p=F_p\cap\{XYZ=0\},\qquad U_p=F_p\setminus D_p.
\]
Here \(F_p\) is the minus-sign model of \(X_p\), identified with
the all-plus model by changing the sign of \(Z\); the notation
\(U_p\) is used through that identification. Finite fields are
written \(\F_p\). Its three rational coordinate cusps are
\[
 Q_0=(0:1:1),\qquad Q_1=(1:0:1),\qquad Q_\infty=(1:-1:0).
\]
Write \(J_p=\Jac(F_p)\) and \(j_p(R)=[R-Q_0]\).

Let \(\Delta_p=\pi_1(F_{p,\overline{\Q}})\). Define
\[
 \Pi_p^{\ab,p}
 =
 \pi_1(F_p/\Q)/
 \overline{[\Delta_p,\Delta_p]\Delta_p^p}.
\]
This quotient retains the full arithmetic quotient \(G_\Q\).
We consider a geometric quotient
\[
 \pi_1(U_p/\Q)\twoheadrightarrow\Pi\twoheadrightarrow G_\Q
\]
equipped with a compatible map \(\Pi\to\Pi_p^{\ab,p}\), and a continuous
section \(s:G_\Q\to\Pi\). At each finite place \(v\), suppose that its
restriction is, up to geometric conjugacy, induced by a full local
point section or by a full section of the decomposition group of a
\(\Q_v\)-rational point of \(D_p\). Such a representative has a proper
centre \(R_v\in F_p(\Q_v)\). The arguments below require only that the
image in \(\Pi_p^{\ab,p}\) be represented by the full proper point
section of \(R_v\).

All assertions concern every permitted choice of the \(R_v\). In
particular, uniqueness of a local point from a finite abelian
cohomology class is not assumed. A centre at \(p\) is called
\emph{first case} if its primitive integral homogeneous coordinates
are all units in \(\Z_p\).

Set
\[
 K=\Q(\zeta_p),\qquad L=\Q_p(\zeta_p),\qquad
 \Delta=\Gal(K/\Q),\qquad
 \sigma_i(\zeta_p)=\zeta_p^i,\quad
 \omega(\sigma_i)=i\in\F_p^\times.
\]
For an \(\F_p[\Delta]\)-module, a superscript \((\omega^m)\)
always denotes the direct eigenspace on which \(\sigma_i\) acts
as multiplication by \(i^m\).

\subsection{Proper Kummer torsors and virtual units}
\label{q31-sec:irreg-torsors}

Define the virtual-unit space
\[
 V=\left\{[\alpha]\in K^\times/K^{\times p}:
             v(\alpha)\equiv0\pmod p
             \text{ for every finite place }v\right\}.
\]
Let \(E_K=\mathcal O_K^\times\), and let a bar denote complex conjugation.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-virtual}\ignorespaces
There is an exact sequence of \(\F_p[\Delta]\)-modules
\begin{equation}
 0\longrightarrow E_K/E_K^p
   \longrightarrow V
   \longrightarrow\operatorname{Cl}(K)[p]\longrightarrow0.
 \label{q31-eq:irreg-virtual}
\end{equation}
Consequently, if \(r^-=\dim_{\F_p}\operatorname{Cl}(K)[p]^-\), then
\begin{equation}
 \dim_{\F_p}V^-=1+r^-.
 \label{q31-eq:irreg-minus-dim}
\end{equation}
For odd \(m\) with \(3\leq m\leq p-2\),
\begin{equation}
 V^{(\omega^m)}\simeq\operatorname{Cl}(K)[p]^{(\omega^m)}.
 \label{q31-eq:irreg-odd-components}
\end{equation}
\end{lemma}

\begin{proof}
If \((\alpha)=\mathfrak a^p\), send \([\alpha]\) to
\([\mathfrak a]\). Changing \(\alpha\) by a \(p\)-th power changes
\(\mathfrak a\) by a principal ideal. Every class killed by \(p\)
is obtained in this way, and the kernel consists of units times
\(p\)-th powers. This proves \eqref{q31-eq:irreg-virtual}, including its
equivariance for the natural actions on elements and ideals.

For \(\epsilon\in E_K\), the unit
\(\epsilon/\overline\epsilon\) has absolute value one under every
complex embedding and is therefore a root of unity. The roots of
unity in \(K\) are \(\mu_{2p}\). Since \(2\) is invertible modulo \(p\),
the odd part of \(E_K/E_K^p\) is the line generated by \(\zeta_p\);
this line has character \(\omega\). It is nonzero, since a \(p\)-th
root of \(\zeta_p\) in \(K\) would be a root of unity of order divisible
by \(p^2\). Finally, \(\#\Delta=p-1\) is prime to \(p\), so taking
eigenspaces is exact. This gives both conclusions.
\end{proof}

Use signed coordinate functions \(A,B,C\), obtained by permuting
\(X,Y,-Z\), so that
\[
 A^p+B^p+C^p=0.
\]
For \(i\in\Z/p\Z\), let \(P_i\) be the point where \(C=0\) and
\(A+\zeta_p^iB=0\), and put
\[
 g_i=\frac{A+\zeta_p^iB}{A+B}.
\]

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-proper-torsors}\ignorespaces
The section supplies classes
\[
 \xi_i\in H^1(K,\mu_p)=K^\times/K^{\times p}
\]
satisfying \(\xi_i=\sigma_i\xi_1\) for \(i\neq0\).
If its chosen \(p\)-local centre is first case, then every \(\xi_i\)
belongs to \(V\). If that centre has signed coordinates \(a,b,c\) and
\(e=b/(a+b)\), then
\begin{equation}
 \loc_{\mathfrak p}(\xi_i)
  =[1-e+e\zeta_p^i]\in L^\times/L^{\times p}.
 \label{q31-eq:irreg-local-values}
\end{equation}
Here \(\mathfrak p\) is the unique prime of \(K\) above \(p\).
\end{lemma}

\begin{proof}
The tangent line \(A+\zeta_p^iB=0\) meets the Fermat curve in the
divisor \(pP_i\). Thus
\begin{equation}
 \divisor(g_i)=p(P_i-P_0).
 \label{q31-eq:irreg-divisor}
\end{equation}
The equation \(W^p=g_i\) consequently extends to an unramified
\(\mu_p\)-torsor on the proper curve: locally, a zero or pole of
order \(pm\) is removed by rescaling \(W\) by the \(m\)-th power of a
local parameter. Its geometric monodromy is abelian of exponent \(p\),
so the torsor factors through the stipulated proper quotient. Pulling
it back along the restricted section over \(K\) gives \(\xi_i\).

For a finite place of \(K\) away from \(p\), the standard Fermat model
is smooth and proper, and the sections \(P_i\) are disjoint. The
divisor identity \eqref{q31-eq:irreg-divisor} has no vertical component:
neither tangent line contains a fibre. The same local construction,
now with \(p\) invertible, extends the torsor to a finite etale torsor
over the integral model. Proper local points extend integrally, so
their evaluations are unramified. At a zero or pole this means
evaluation of the extended torsor, not of an undefined rational
function. A cusp section projects to the point section of its
proper centre, so it has the same property. Hence the valuation of
\(\xi_i\) is divisible by \(p\) away from \(\mathfrak p\).

At a first-case centre, \(a+b\equiv-c\not\equiv0\pmod p\).
Evaluation gives \eqref{q31-eq:irreg-local-values}, and every displayed
value is a unit because \(\zeta_p\equiv1\pmod{\mathfrak p}\). Thus
\(\xi_i\in V\).

Finally, conjugating \(g_1\) by \(\sigma_i\) gives \(g_i\). The Kummer
isomorphism is natural when \(\mu_p\) carries its natural Galois
action. Pullback along the rational arithmetic section therefore
gives \(\xi_i=\sigma_i\xi_1\). Geometric conjugacy changes the
corresponding abelian cocycle by a coboundary only. There is no
identification with a constant coefficient module that could shift
the character.
\end{proof}

The same construction is available for each signed coordinate pair
on the original curve. No action of coordinate permutations on the
kernel of an arbitrary geometric quotient is required.

\subsection{A relative-class-rank criterion}
\label{q31-sec:irreg-rank}

We give the local derivative argument in the precise form needed
here. Its classical antecedent is Eichler's method, as presented in
\cite[Section 3.2, pp.~107--108]{q31-Gras2010}. The explicit sufficient
inequality below is used without an optimality assertion.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-derivative}\ignorespaces
Let \(F(T)\) be a rational function over \(\Z_p\), with a denominator
that is a unit at \(T=1\). Suppose \(F(1)=1\) and
\(F(\zeta_p)=b^p\) for \(b\in\mathcal O_L^\times\). Then
\begin{equation}
 \frac{F'(T)}{F(T)}=0
 \quad\text{in}\quad
 \F_p[T,\text{denominators}^{-1}]/(T-1)^p.
 \label{q31-eq:irreg-derivative}
\end{equation}
\end{lemma}

\begin{proof}
Write \(b=B(\zeta_p)\), where \(B\in\Z_p[T]\) and
\(\deg B\leq p-2\). Clearing denominators and dividing by the monic
polynomial \(\Phi_p\) gives
\[
 F(T)-B(T)^p=\Phi_p(T)H(T)
\]
in a localization with denominator a unit at \(1\).
The residue of \(b\) is one, so \(B(1)\equiv1\pmod p\). Evaluation at
\(1\) gives
\[
 pH(1)=1-B(1)^p\equiv0\pmod{p^2}.
\]
Thus \(\overline H\) has a factor \(T-1\). Since
\(\Phi_p(T)\equiv(T-1)^{p-1}\pmod p\), we have
\(F-B^p=0\) modulo \((p,(T-1)^p)\). Differentiation preserves
\((T-1)^p\) in characteristic \(p\) and kills \(B^p\). The image of
\(F\) is a unit, giving \eqref{q31-eq:irreg-derivative}.
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-k-independent}\ignorespaces
Suppose \(e,1-e,1-2e\in\Z_p^\times\), and let \(k\geq1\) satisfy
\begin{equation}
 k(k+1)-2<p.
 \label{q31-eq:irreg-k-bound}
\end{equation}
Then the classes
\[
 d_i=
 \left[\frac{1-e+e\zeta_p^i}{1-e+e\zeta_p^{-i}}\right],
 \qquad 1\leq i\leq k,
\]
are linearly independent in \(L^\times/L^{\times p}\).
\end{lemma}

\begin{proof}
The bound implies \(k<p\). Suppose
\(\prod_i d_i^{\lambda_i}=1\), with
\(\lambda_i\in\{0,\ldots,p-1\}\) not all zero. The product of the
displayed unit representatives is therefore \(b^p\) for a unit
\(b\in\mathcal O_L^\times\). Apply
Lemma~\ref{q31-lem:irreg-derivative} to
\[
 G(T)=\prod_{i=1}^k
 \left(\frac{1-e+eT^i}{1-e+eT^{-i}}\right)^{\lambda_i}.
\]
Its logarithmic derivative at \(1\) is
\(2e\sum_i i\lambda_i\), so \(\sum_i i\lambda_i\equiv0\pmod p\).
In particular \(\zeta_p^{\sum_i i\lambda_i}=1\) exactly. The identity
\[
 \frac{1-e+eT^i}{1-e+eT^{-i}}
   =T^i\frac{1-e+eT^i}{e+(1-e)T^i}
\]
then permits a second application to
\[
 F(T)=\prod_i
 \left(\frac{1-e+eT^i}{e+(1-e)T^i}\right)^{\lambda_i}.
\]
Writing
\(D_i(T)=(1-e+eT^i)(e+(1-e)T^i)\), we obtain
\[
 (2e-1)\sum_i\frac{\lambda_i iT^{i-1}}{D_i(T)}
       =0\pmod{p,(T-1)^p}.
\]
Let \(I\) be the nonempty support of the \(\lambda_i\).
All \(D_i(1)=1\), and \(2e-1\) is a unit, so
\[
 P(T)=
 \sum_{i\in I}\lambda_i iT^{i-1}
       \prod_{\substack{j\in I\\j\neq i}}D_j(T)
\]
is divisible by \((T-1)^p\) over \(\F_p\). On the other hand,
\[
 \deg P\leq2\sum_{i\in I}i-\min(I)-1
          \leq k(k+1)-2<p.
\]
Hence \(P=0\). For \(i_0=\min(I)\), its coefficient of \(T^{i_0-1}\)
is
\[
 \lambda_{i_0}i_0[e(1-e)]^{|I|-1}\neq0,
\]
and no other summand contributes at that degree. This contradiction
proves the lemma.
\end{proof}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{q31-thm:irreg-rank}\ignorespaces
Under the hypotheses of Section~\ref{q31-sec:first-case}, if
\begin{equation}
 (r^-+2)(r^-+3)-2<p,
 \qquad r^-=\dim_{\F_p}\operatorname{Cl}(K)[p]^-,
 \label{q31-eq:irreg-rank-bound}
\end{equation}
then no permitted \(p\)-local centre is first case.
\end{theorem}

\begin{proof}
Assume otherwise and choose signed primitive unit coordinates
\(a,b,c\). Their nonzero residues satisfy \(a+b+c=0\), and, since
\(p\geq5\), are not all equal. Choose an unequal pair \(a,b\).
Then \(e=b/(a+b)\) satisfies the unit hypotheses of
Lemma~\ref{q31-lem:irreg-k-independent}.

Lemma~\ref{q31-lem:irreg-proper-torsors} gives
\(\xi_i\in V\), with \(\overline{\xi_i}=\xi_{-i}\). Thus
\(\xi_i/\xi_{-i}\in V^-\), and their localizations are the classes
\(d_i\). Take \(k=r^-+2\). By \eqref{q31-eq:irreg-rank-bound} these \(k\)
local classes are independent; the global classes are therefore
independent as well. This contradicts
\(\dim_{\F_p}V^-=r^-+1\).
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{q31-cor:irreg-residue}\ignorespaces
Under \eqref{q31-eq:irreg-rank-bound}, every permitted \(p\)-local
centre reduces to one of \(Q_0,Q_1,Q_\infty\).
\end{corollary}

\begin{proof}
For primitive integral coordinates the reduction of the equation is
\(X+Y=Z\). If they are not all units, exactly one is zero in the
residue field, giving one of the three displayed points. Moreover
\(\mu_p(\Q_p)=\{1\}\), so the only \(\Q_p\)-rational coordinate
boundary points themselves are the three rational cusps.
\end{proof}

\subsection{Odd-character Kummer congruences}
\label{q31-sec:irreg-character}

In \(\F_p[E,W]/(W^{p-1})\), define
\begin{equation}
 C_j(E)=[W^j]\log(1-E+E\exp W),
 \qquad 1\leq j\leq p-2,
 \label{q31-eq:irreg-C}
\end{equation}
where both formal series are truncated through degree \(p-2\).
All denominators are invertible in \(\F_p\).

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{q31-thm:irreg-characters}\ignorespaces
Suppose that a section as in Section~\ref{q31-sec:first-case} has a
first-case \(p\)-local centre. For each ordered pair of its signed
coordinates, put \(e=b/(a+b)\bmod p\). For every odd integer
\(3\leq m\leq p-2\),
\begin{equation}
 \operatorname{Cl}(K)[p]^{(\omega^m)}=0
       \quad\Longrightarrow\quad C_m(e)=0.
 \label{q31-eq:irreg-character-zero}
\end{equation}
In particular, without a class-component hypothesis,
\begin{equation}
 B_{p-m}\,C_m(e)=0\quad\text{in }\F_p.
 \label{q31-eq:irreg-Bernoulli-congruence}
\end{equation}
\end{theorem}

\begin{proof}
By Lemmas~\ref{q31-lem:irreg-virtual} and
\ref{q31-lem:irreg-proper-torsors}, the vanishing class component implies
\(V^{(\omega^m)}=0\), and the section supplies
\(\xi_i=\sigma_i\xi_1\in V\). The direct \(\omega^m\)-projector is
\[
 e_m=\frac1{p-1}\sum_{i=1}^{p-1}i^{-m}\sigma_i.
\]
Choose integers \(c_i\) lifting its coefficients. The equality
\(e_m\xi_1=0\) means
\[
 \prod_{i=1}^{p-1}\xi_i^{c_i}=1
       \quad\text{in }K^\times/K^{\times p}.
\]
After localization at \(\mathfrak p\), it gives
\begin{equation}
 \prod_{i=1}^{p-1}(1-e+e\zeta_p^i)^{c_i}=\gamma^p
 \label{q31-eq:irreg-projector-product}
\end{equation}
for a unit \(\gamma\in\mathcal O_L^\times\) with residue one.
Here and until reduction, \(e\) denotes its original value in
\(\Z_p\).

Set \(\lambda=\zeta_p-1\). Since \(v_\lambda(p)=p-1\) and
\(m+1\leq p-1\), there is an isomorphism
\begin{equation}
 \mathcal O_L/(\lambda^{m+1})
       \simeq R_m:=\F_p[t]/(t^{m+1}),\qquad
 \lambda\longmapsto t.
 \label{q31-eq:irreg-trunc-ring}
\end{equation}
Indeed, \(\mathcal O_L=\Z_p[\lambda]\), and the Eisenstein equation
\(\Phi_p(1+\lambda)=0\) imposes no further relation among
\(1,\lambda,\ldots,\lambda^m\) in this quotient.
Writing \(\gamma=1+\lambda u\), the binomial formula shows that
\(\gamma^p\equiv1\pmod{\lambda^p}\). Thus the right side of
\eqref{q31-eq:irreg-projector-product} equals \(1\) in \(R_m\).

Put
\[
 w=\log(1+t)=\sum_{r=1}^m\frac{(-1)^{r+1}t^r}{r}\in R_m.
\]
Truncated logarithm and exponential are inverse isomorphisms
between the multiplicative group \(1+(t)\) and the additive group
\((t)\). This follows by reducing their usual formal identities:
every denominator occurring through degree \(m\) has prime factors
less than \(p\). In particular \((1+t)^i=\exp(iw)\), and
\[
 \log\bigl(1-e+e(1+t)^i\bigr)
       =\sum_{j=1}^m C_j(e)i^j w^j.
\]
For \(1\leq j\leq m\),
\[
 \sum_{i=1}^{p-1}c_i i^j
       =\frac1{p-1}\sum_{i\in\F_p^\times}i^{j-m}
       =
       \begin{cases}
          0,&j<m,\\
          1,&j=m.
       \end{cases}
\]
The nonzero exponents \(j-m\) have absolute value at most \(p-3\),
so none is a multiple of \(p-1\). The logarithm of
\eqref{q31-eq:irreg-projector-product} therefore reduces to
\(C_m(e)w^m=0\). Since \(w^m=t^m\neq0\), this proves
\eqref{q31-eq:irreg-character-zero}.

For the Bernoulli assertion, use Herbrand's implication
\begin{equation}
 \operatorname{Cl}(K)[p]^{(\omega^m)}\neq0
       \quad\Longrightarrow\quad
       p\mid\operatorname{num}(B_{p-m}).
 \label{q31-eq:irreg-Herbrand}
\end{equation}
The direct character convention in \eqref{q31-eq:irreg-Herbrand} is that
of \cite[Theorem~1.1 and following paragraph, p.~151]{q31-Ribet1976}; see also \cite[Section~6.3, pp.~100--102, Theorem~6.17]{q31-Washington1982};
the projector there is written using \(\sigma_i^{-1}\) and agrees
with ours after reindexing. See also
\cite[Theorem 3.7 and the following paragraph, pp.~104--105]{q31-Gras2010}.
If \(B_{p-m}\) is nonzero modulo \(p\), the contrapositive of
\eqref{q31-eq:irreg-Herbrand} and
\eqref{q31-eq:irreg-character-zero} give \(C_m(e)=0\).
Otherwise \eqref{q31-eq:irreg-Bernoulli-congruence} is automatic.

The Bernoulli number has an unambiguous reduction: for
\(1\leq n\leq p-3\), its recurrence
\[
 \sum_{j=0}^n\binom{n+1}{j}B_j=0,\qquad B_0=1,
\]
shows inductively that \(B_n\in\Z_{(p)}\), since \(n+1<p\).
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{q31-rem:irreg-endpoint}\ignorespaces
The proof includes \(m=p-2\). In that case
\(\mathcal O_L/(\lambda^{m+1})\) has characteristic \(p\) and length
\(p-1\), and no denominator divisible by \(p\) occurs. The logarithm
used above is a polynomial on a nilpotent ideal. It is not the
\(p\)-adic logarithm of \(\zeta_p\), which is zero. The reflected
character \(\omega^{1-m}\) in the usual notation for Mirimanoff
polynomials is likewise not the direct character of \(V\) used
here. The classical rational-point congruences are treated in
\cite[Theorems 3.5 and 3.7]{q31-Gras2010}; the proper-torsor construction
above establishes their applicability under the stated quotient
hypotheses.
\end{remark}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{q31-cor:irreg-cubic}\ignorespaces
If \(\operatorname{Cl}(K)[p]^{(\omega^3)}=0\), no section under consideration has a
first-case \(p\)-local centre. In particular it suffices that
\begin{equation}
 p\nmid\operatorname{num}(B_{p-3}).
 \label{q31-eq:irreg-cubic-condition}
\end{equation}
\end{corollary}

\begin{proof}
Expansion gives
\[
 C_1(E)=E,\qquad C_2(E)=\frac{E(1-E)}2,\qquad
 C_3(E)=\frac{E(1-E)(1-2E)}6.
\]
At a first-case centre, \(e\) and \(1-e\) are nonzero. Thus
Theorem~\ref{q31-thm:irreg-characters} forces \(e=1/2\), or \(a=b\), for
each signed coordinate pair. All three nonzero signed residues
would be equal and have sum zero, impossible for \(p\geq5\).
Herbrand gives the stated sufficient Bernoulli condition.
\end{proof}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{q31-cor:irreg-multiples}\ignorespaces
Let \(n\) be an odd multiple of \(p\). The rank criterion, the
odd-character congruences, and the cubic corollary apply to sections
on \(U_n\) whose geometric quotient retains the pullbacks of the
proper mod-\(p\) abelian torsors on \(F_p\), with full \(G_\Q\) and
full local point-or-cusp representatives. In particular they apply
to its geometrically maximal prosolvable arithmetic fundamental
group.
\end{corollary}

\begin{proof}
The coordinate-power map
\[
 F_n\longrightarrow F_p,\qquad
 (X:Y:Z)\longmapsto
 (X^{n/p}:Y^{n/p}:Z^{n/p})
\]
takes boundary to boundary and first-case \(p\)-local points to
first-case points. Pullback retains the finite proper torsors used
in the proofs, and the full local representatives map to full
local representatives. Their geometric monodromy is abelian, so
these pullbacks factor through the maximal prosolvable quotient.
\end{proof}

The preceding rank criterion and character congruences, with the
cubic consequence, prove
Theorem~\ref{q31-thm:first-case-obstructions-intro}.

\section{Irregular primes, one finite set of local centres}\label{q31-sec:irregular}

\begin{theorem}[One fixed finite set of compact local centres]
\leavevmode\clubpenalty=10000\relax\label{q31-thm:finite-local-centres-intro}\ignorespaces
Let \(p\ge5\), put \(J_n=\Jac(X_n)\), and use the coordinate cusp
\(O=[0:1:-1]\) on each \(X_n\). Suppose
\[
 r=\dim_{\F_p}\operatorname{Cl}(\Q(\zeta_p))/p\operatorname{Cl}(\Q(\zeta_p))
                 <\frac{p+3}{8}.
\]
There is a set \(S_p\subset X_p(\Q_p)\), containing the three rational
coordinate cusps and of size at most \(p\), with the following
uniform property. For every
\[
 t\in H^1(\Q,T_pJ_p),\quad R_v\in X_p(\Q_v),\quad
 \loc_v(t)=\kappa_{p,v}([R_v-O])\quad(v<\infty),
\]
one has \(R_p\in S_p\); the set is independent of the class and of
all its local representatives. At \(p=37,59,67\), these hypotheses
hold and \(S_p\) can be chosen inside the three cusp residue discs.

For odd \(n=pm\), put \(d=\gcd(m,p-1)\).
There is similarly one fixed set \(S_{n,p}\subset X_n(\Q_p)\)
containing every centre of a compact \(T_pJ_n\) datum of this form,
and every \(\Q_p\)-rational coordinate boundary point, such that
\[
 |S_{n,p}|\le(p-3)d^2+3d.
\]
If \(p\) is the least prime factor of \(n\), then \(d=1\), so the
bound is \(p\). These are finite-set bounds; equality with the set
of rational cusps is not asserted.
\end{theorem}

McCallum bounds the local zero set of a suitable Coleman integral on
a wild cyclic quotient. We show that one fixed integral contains
the centres of every coherent compact Tate-Selmer datum. The
finite-level reciprocity argument is the step that supplies this
uniformity for integral cohomology classes.

For an abelian variety \(B/\Q_v\), let
\[
 \kappa_{p,v}:B(\Q_v)\longrightarrow H^1(\Q_v,T_pB)
\]
be the inverse-limit Kummer map; the analogous global map is denoted
\(\kappa_p:B(\Q)\to H^1(\Q,T_pB)\).

\begin{definition}\leavevmode\clubpenalty=10000\relax\label{q31-def:irreg-data}\ignorespaces
A \emph{compact \(p\)-Selmer datum on \(F_p\)} consists of
\[
 t\in H^1(\Q,T_pJ_p),\qquad
 R_v\in F_p(\Q_v)\quad(v<\infty),
\]
such that
\begin{equation}
 \loc_v(t)=\kappa_{p,v}\bigl(j_p(R_v)\bigr)
 \quad\text{for every finite }v.
 \label{q31-eq:irreg-data}
\end{equation}
\end{definition}

This definition uses integral Tate-module cohomology. It does not
mean an arbitrary Selmer class on the Jacobian without curve-valued
local representatives. It imposes no common finite set of
ramification primes on \(t\).

A quotient section with full local representatives supplies such a
datum whenever it retains the proper geometrically abelian pro-\(p\)
quotient. Indeed, the base point \(Q_0\) splits that quotient, whose
geometric group is \(T_pJ_p\); sections then give classes in
\(H^1(\Q,T_pJ_p)\), and point sections give Kummer classes.
The geometric identification follows at each finite level from
the Kummer sequence on \(F_{p,\overline\Q}\), the identification of
its degree-zero Picard variety with \(J_p\), and the principal
polarization of \(J_p\).

Conversely, reducing a datum modulo \(p\) gives a section of
\(\Pi_p^{\ab,p}\) with the prescribed proper local point
representatives. Thus the finite first-case criteria above apply
to every datum in Definition~\ref{q31-def:irreg-data}.

For a principally polarized abelian variety \(A/\Q\), write
\begin{equation}
 H^1_{\{p\}}(\Q,A)
 =
 \ker\left(H^1(\Q,A)\longrightarrow
                  \prod_{v\neq p}H^1(\Q_v,A)\right).
 \label{q31-eq:irreg-supported}
\end{equation}
The product includes the infinite place. This is the group of
Weil--Chatelet classes supported at \(p\), not the usual
everywhere locally trivial Tate--Shafarevich group.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-reciprocity}\ignorespaces
Let \(A/\Q\) be principally polarized, and let
\(u\in H^1(\Q,T_pA)\) have localizations
\(\kappa_{p,v}(P_v)\), with \(P_v\in A(\Q_v)\) at every finite place.
For every
\(d\in H^1_{\{p\}}(\Q,A)[p^n]\),
\begin{equation}
 \langle P_p,d_p\rangle_p=0
 \label{q31-eq:irreg-supported-pairing}
\end{equation}
under local Tate duality.
\end{lemma}

\begin{proof}
Use the principal polarization to identify \(A\) with its dual.
Let \(u_n\in H^1(\Q,A[p^n])\) be the finite image of \(u\), and choose
\(b_n\in H^1(\Q,A[p^n])\) mapping to \(d\). Such a lift exists by
the Kummer exact sequence. The Weil pairing gives a global class
\[
 u_n\smile b_n\in H^2(\Q,\mu_{p^n})
                 \subseteq\operatorname{Br}(\Q).
\]
Compatibility of finite Kummer duality with the local Tate pairing
gives
\[
 \inv_v\bigl((u_n\smile b_n)_v\bigr)
     =\langle P_v,d_v\rangle_v.
\]
A consistent choice of the order of the dual factors fixes the sign;
only its vanishing is used. This compatibility is the finite-level
diagram in the proof of
\cite[I, Theorem 3.2, pp.~41--43]{fer-MilneADT2006};
the perfect local pairing is
\cite[I, Corollary 3.4, pp.~43--44]{fer-MilneADT2006}.
It also shows that changing the lift \(b_n\) by a Kummer class does
not change the displayed value.

For \(v\neq p\), the value is zero because \(d_v=0\). At the real
place the \(p\)-primary term is zero, since \(p\) is odd.
Global reciprocity now makes the remaining value at \(p\) zero;
equivalently one may use the orthogonality in
\cite[I, Theorem 4.10(b), pp.~56--57]{fer-MilneADT2006}.
This argument is made at one finite level at a time and needs no
uniform finite-ramification hypothesis on \(u\).
\end{proof}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-tower-functional}\ignorespaces
Suppose a compatible tower
\begin{equation}
 d=(d_n)_{n\geq1},\qquad
 d_n\in H^1_{\{p\}}(\Q,A)[p^n],\qquad
 p\,d_{n+1}=d_n,
 \label{q31-eq:irreg-tower}
\end{equation}
has nonzero localization at \(p\). It determines a nonzero
continuous homomorphism
\begin{equation}
 \ell_d:A(\Q_p)\longrightarrow\Z_p.
 \label{q31-eq:irreg-integral-functional}
\end{equation}
Its kernel contains all torsion and is saturated for multiplication
by every nonzero integer. There is a nonzero invariant differential
\(\omega_d\) on \(A/\Q_p\) such that
\begin{equation}
 \ell_d(P)=\omega_d\bigl(\log_A(P)\bigr)
 \quad\text{for all }P\in A(\Q_p).
 \label{q31-eq:irreg-log-functional}
\end{equation}
Every collection \(P_v\) occurring in
Lemma~\ref{q31-lem:irreg-reciprocity} satisfies \(\ell_d(P_p)=0\).
\end{lemma}

\begin{proof}
For each \(n\), pair \(P\) with \(d_{n,p}\) and identify
\[
 p^{-n}\Z/\Z\xrightarrow{\sim}\Z/p^n\Z,
 \qquad a/p^n\longmapsto a\bmod p^n.
\]
Compatibility of the tower gives a compatible system of residues,
hence \(\ell_d(P)\in\Z_p\). Every finite coordinate is continuous.
Perfect local Tate duality shows that this homomorphism is nonzero:
otherwise every \(d_{n,p}\) would vanish.

The target \(\Z_p\) is torsion-free, proving the assertions about
torsion and saturation. Choose an open subgroup \(H\subset A(\Q_p)\)
on which the logarithm identifies \(H\) with a full
\(\Z_p\)-lattice in \(\operatorname{Lie}(A)\). Such a subgroup exists by
\cite[I, Lemma 3.3, p.~41]{fer-MilneADT2006}.
The restriction of \(\ell_d\) becomes a continuous additive map on
that lattice, hence a \(\Z_p\)-linear map. Extend it uniquely to a
\(\Q_p\)-linear functional on \(\operatorname{Lie}(A)\).
This extension is nonzero: a homomorphism from the finite quotient
\(A(\Q_p)/H\) to \(\Z_p\) must vanish.

For arbitrary \(P\), choose a positive integer \(N\) with \(NP\in H\).
Both the logarithm and \(\ell_d\) commute with multiplication by
\(N\); division by \(N\) in \(\Q_p\) proves
\eqref{q31-eq:irreg-log-functional}. The functional is the invariant
differential \(\omega_d\). Finally,
Lemma~\ref{q31-lem:irreg-reciprocity} makes every finite coordinate of
\(\ell_d(P_p)\) zero.
\end{proof}

\subsection{Wild cyclic quotients}
\label{q31-sec:irreg-wild}

Let \(a,b,c\) be integers with \(a+b+c=0\) and
\(p\nmid abc\). Choose \(a,b>0\) in their residue classes and set
\(c=-a-b\). Let \(C_{a,b,c}\) be the smooth projective curve with
affine equation
\begin{equation}
 y^p=(-1)^c x^a(1-x)^b.
 \label{q31-eq:irreg-cyclic}
\end{equation}
It has genus \((p-1)/2\), by Riemann--Hurwitz for its degree-\(p\)
map to the \(x\)-line, totally ramified over \(0,1,\infty\).
Denote the unique points over these three values by
\(O_0,O_1,O_\infty\). They are rational. Put
\[
 A=\Jac(C_{a,b,c}),\qquad j(R)=[R-O_0].
\]
There is a morphism
\begin{equation}
 f:F_p\longrightarrow C_{a,b,c},\qquad
 x=X^pZ^{-p},\qquad y=X^aY^b(-Z)^c.
 \label{q31-eq:irreg-quotient-map}
\end{equation}
The rational functions define the morphism on the smooth projective
curves by extension from their common affine domain.

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-quotient-free}\ignorespaces
The morphism \(f\) is the quotient by the free action
\begin{equation}
 \mu_p\times F_p\longrightarrow F_p,\qquad
 \zeta\cdot(X:Y:Z)=(\zeta^bX:\zeta^{-a}Y:Z).
 \label{q31-eq:irreg-action}
\end{equation}
In particular, \(f:F_p(\Q_p)\to C_{a,b,c}(\Q_p)\) is injective.
Moreover \(j(O_0),j(O_1),j(O_\infty)\) are torsion points.
\end{lemma}

\begin{proof}
The functions in \eqref{q31-eq:irreg-quotient-map} are invariant under
\eqref{q31-eq:irreg-action}. Over the \(x\)-line, the function field of
\(F_p\) has degree \(p^2\), whereas
\(\Q(x,y)/\Q(x)\) has degree \(p\), since the valuation \(a\) at
\(x=0\) is not divisible by \(p\). These invariants therefore give
the quotient field, and hence the quotient curve.

At a point with all coordinates nonzero, a projective stabilizer
must have \(\zeta^b=\zeta^{-a}=1\), hence \(\zeta=1\).
At \(X=0\) the stabilizer condition is \(\zeta^{-a}=1\);
at \(Y=0\) it is \(\zeta^b=1\); and at \(Z=0\) it is
\(\zeta^{a+b}=1\). Each again forces \(\zeta=1\), using
\(p\nmid abc\). Thus the action is free in every stratum and the
proper quotient is a \(\mu_p\)-torsor.

If two \(\Q_p\)-points have the same image, the unique geometric
element carrying one to the other is Galois-fixed, hence lies in
\(\mu_p(\Q_p)=\{1\}\). This proves injectivity, including at the
boundary.

Finally,
\[
 \divisor(x)=p(O_0-O_\infty),\qquad
 \divisor(1-x)=p(O_1-O_\infty).
\]
Their classes show that each of the three images under \(j\) is
killed by \(p\).
\end{proof}

Following \cite[pp.~395--398]{fer-McCallum2001Brauer}, set
\[
 \gamma=a^a b^b c^c\in\Z_{(p)}^\times.
\]
The quotient is called \emph{wild} if
\begin{equation}
 \gamma^p\not\equiv\gamma\pmod{p^2}.
 \label{q31-eq:irreg-wild}
\end{equation}

\begin{lemma}\leavevmode\clubpenalty=10000\relax\label{q31-lem:irreg-wild-exists}\ignorespaces
For every prime \(p\geq5\), at least one of the quotients
\(C_{1,k,-k-1}\), \(1\leq k\leq p-2\), is wild.
\end{lemma}

\begin{proof}
For \(u\in\Z_{(p)}^\times\), define its Fermat quotient by
\[
 q_p(u)=\frac{u^{p-1}-1}{p}\pmod p.
\]
Multiplication modulo \(p^2\) shows that this is a homomorphism
from \(\Z_{(p)}^\times\) to the additive group \(\F_p\).
For \(\gamma_k=k^k(-k-1)^{-k-1}\), one has
\[
 q_p(\gamma_k)=kq_p(k)-(k+1)q_p(k+1).
\]
Here \(q_p(-1)=0\). Also
\((p-1)^{p-1}\equiv1+p\pmod{p^2}\), so \(q_p(p-1)=1\).
The telescoping sum is therefore
\[
 \sum_{k=1}^{p-2}q_p(\gamma_k)
   =q_p(1)-(p-1)q_p(p-1)=1\quad\text{in }\F_p.
\]
At least one summand is nonzero, which is exactly
\eqref{q31-eq:irreg-wild}.
\end{proof}

We use two precise results of McCallum. In the following statements,
the class rank is the full \(p\)-class rank, not only its minus part:
\[
 r=\dim_{\F_p}\operatorname{Cl}(K)/p\operatorname{Cl}(K).
\]

\begin{proposition}[McCallum]\leavevmode\clubpenalty=10000\relax\label{q31-prop:irreg-McCallum}\ignorespaces
For \(C=C_{a,b,c}\) and \(A=\Jac(C)\) as above:
\begin{enumerate}
\item If \(r<(p+3)/8\), there is a compatible tower
\[
 d_n\in H^1_{\{p\}}(\Q,A)[p^n],\qquad p\,d_{n+1}=d_n,
\]
whose localization at \(p\) is nonzero.
\item If \(C\) is wild, there is an affinoid
\(\mathcal X\subset C(\C_p)\) containing \(C(\Q_p)\) such that,
for every nonzero holomorphic differential \(\eta\) on \(C\),
the Coleman integral
\[
 I_\eta(R)=\int_{O_0}^R\eta
\]
has at most \(p\) zeros in \(\mathcal X\).
\end{enumerate}
\end{proposition}

These are \cite[Propositions 2 and 3, pp.~397--398]{fer-McCallum2001Brauer}.
The construction of the tower is proved there in Section 3,
pp.~399--403; the analytic bound is proved in Section 4,
pp.~403--406. The affine region is the tube of the nonsingular
locus of the indicated regular model. Every \(\Q_p\)-point belongs
to it in the wild case. The zero bound applies to any nonzero
holomorphic differential; it does not require a complex
multiplication eigendifferential. The relation of the Coleman
integral to the abelian logarithm is given in the same paper,
Section 2, pp.~397--398.

\subsection{One fixed finite set of local centres}
\label{q31-sec:irreg-fixed}

\begin{theorem}\leavevmode\clubpenalty=10000\relax\label{q31-thm:irreg-fixed}\ignorespaces
Suppose
\begin{equation}
 r=\dim_{\F_p}\operatorname{Cl}(\Q(\zeta_p))/p\operatorname{Cl}(\Q(\zeta_p))
       <\frac{p+3}{8}.
 \label{q31-eq:irreg-Mc-bound}
\end{equation}
There is one finite set \(S_p\subset F_p(\Q_p)\), independent of
the compact \(p\)-Selmer datum and of all its chosen local
representatives, such that
\begin{equation}
 \{Q_0,Q_1,Q_\infty\}\subseteq S_p,\qquad
 |S_p|\leq p,
 \label{q31-eq:irreg-fixed-size}
\end{equation}
and every datum in Definition~\ref{q31-def:irreg-data} has
\(R_p\in S_p\).

More precisely, one may choose any wild quotient \(C_{a,b,c}\);
a single supported tower for its Jacobian, fixed independently of
the datum, determines such a set.
\end{theorem}

\begin{proof}
Choose a wild quotient, which exists by
Lemma~\ref{q31-lem:irreg-wild-exists}, and let \(A=\Jac(C_{a,b,c})\).
By Proposition~\ref{q31-prop:irreg-McCallum}(1), choose once and for all
a supported tower \(d=(d_n)\) with nonzero \(p\)-localization.
Lemma~\ref{q31-lem:irreg-tower-functional} gives the corresponding
nonzero invariant differential \(\omega_d\) on \(A\).
Put
\[
 \eta=j^*\omega_d.
\]
This is nonzero because the Abel--Jacobi map identifies invariant
differentials on the Jacobian with holomorphic differentials on
the curve. Functoriality of the abelian logarithm and Coleman
integration gives
\begin{equation}
 I_\eta(R)=\omega_d\bigl(\log_A(j(R))\bigr)
           =\ell_d(j(R)).
 \label{q31-eq:irreg-fixed-integral}
\end{equation}

Let \(t,(R_v)\) be any compact \(p\)-Selmer datum on \(F_p\).
The induced homomorphism \(f_*:J_p\to A\), with the specified base
points, satisfies \(f_*j_p=jf\). The image \(u=f_*t\) therefore has
localizations
\[
 \loc_v(u)=\kappa_{p,v}(j(f(R_v))).
\]
Lemma~\ref{q31-lem:irreg-reciprocity}, applied to every \(d_n\), and
\eqref{q31-eq:irreg-fixed-integral} imply
\[
 I_\eta(f(R_p))=0.
\]
All choices of \(d,\omega_d,\eta\) preceded the arbitrary datum.

Define
\begin{equation}
 S_p=
 \{R\in F_p(\Q_p): I_\eta(f(R))=0\}.
 \label{q31-eq:irreg-fixed-set}
\end{equation}
The image of \(F_p(\Q_p)\) lies in \(\mathcal X\), where
Proposition~\ref{q31-prop:irreg-McCallum}(2) bounds the zeros of
\(I_\eta\) by \(p\). Lemma~\ref{q31-lem:irreg-quotient-free} makes \(f\)
injective on \(\Q_p\)-points, so \(|S_p|\leq p\).

The three rational coordinate cusps map to \(O_0,O_1,O_\infty\).
Their images in \(A\) are torsion, and \(\ell_d\) kills torsion.
Thus all three belong to \(S_p\), proving \eqref{q31-eq:irreg-fixed-size}.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{q31-rem:irreg-uniform}\ignorespaces
The set \(S_p\) need not be canonical: it depends on a fixed quotient
and a fixed supported tower. Its defining choices are independent
of the Selmer datum, which is the uniformity asserted in the
theorem. Neither a first-case hypothesis nor finiteness of a
Tate--Shafarevich group is used for the bound.
\end{remark}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{q31-cor:irreg-fixed-discs}\ignorespaces
In addition to \eqref{q31-eq:irreg-Mc-bound}, suppose either
\eqref{q31-eq:irreg-rank-bound} or the class-component hypothesis of
Corollary~\ref{q31-cor:irreg-cubic}. Then \(S_p\) may be replaced by its
intersection with the three coordinate cusp residue discs while
retaining all conclusions of Theorem~\ref{q31-thm:irreg-fixed}.
\end{corollary}

\begin{proof}
Reduction of every compact datum modulo \(p\) has the full proper
local representatives required for the first-case arguments.
Those arguments put every allowed centre in the three discs.
The intersection still contains the three cusps.
\end{proof}

\subsection{The primes 37, 59, and 67}
\label{q31-sec:irreg-examples}

Masley's theorem gives class number one for every real abelian
field of prime-power conductor less than \(70\)
\cite[Theorem 3.2, p.~310]{q31-Masley1978}. Newman's factored table gives
the following relative class numbers
\cite[Table 2, p.~218]{q31-Newman1970}:
\begin{equation}
 \begin{array}{c|c|c}
 p&h^+(\Q(\zeta_p))&h^-(\Q(\zeta_p))\\ \hline
 37&1&37\\
 59&1&3\cdot59\cdot233\\
 67&1&67\cdot12739.
 \end{array}
 \label{q31-eq:irreg-class-table}
\end{equation}
The cofactors at \(59\) and \(67\) are nonzero modulo the corresponding
prime:
\[
 699\equiv50\pmod{59},\qquad
 12739\equiv9\pmod{67}.
\]
Thus each \(p\)-Sylow class group has order \(p\). The norm to the
trivial real class group, followed by restriction, is \(1+\overline{\phantom{x}}\);
it follows that the \(p\)-class group is entirely minus. Therefore
\begin{equation}
 r=r^-=1\qquad(p=37,59,67).
 \label{q31-eq:irreg-ranks-three}
\end{equation}
The full class groups at \(59\) and \(67\) have the additional factors
shown in \eqref{q31-eq:irreg-class-table}.

For each of these primes one may take the same quotient
\begin{equation}
 C_p:\ y^p=x(1-x),\qquad
 f_p(X:Y:Z)=(X^p/Z^p,XY/Z^2),
 \label{q31-eq:irreg-111-quotient}
\end{equation}
corresponding to \((a,b,c)=(1,1,-2)\). Here \(\gamma=1/4\).
Exact modular exponentiation gives
\begin{equation}
 \begin{array}{c|c|c}
 p&p^2&4^{p-1}\bmod p^2\\ \hline
 37&1369&75=1+2p\\
 59&3481&945=1+16p\\
 67&4489&1341=1+20p.
 \end{array}
 \label{q31-eq:irreg-wild-table}
\end{equation}
Hence all three quotients are wild.

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{q31-cor:irreg-37-59-67}\ignorespaces
For \(p=37,59,67\), there is one fixed set \(S_p\subset F_p(\Q_p)\)
containing the three rational cusps, contained in their three
coordinate residue discs, and satisfying
\[
 3\leq |S_p|\leq p,
\]
which contains the \(p\)-local centre of every compact
\(p\)-Selmer datum on \(F_p\).

For \(p=37\), one may use \(C_{37}:y^{37}=x(1-x)\), of genus \(18\),
to construct \(S_{37}\). In particular, the same \(S_{37}\) works for
every quotient section retaining the proper compact \(T_{37}J_{37}\)
projection and having the stipulated full local representatives.
\end{corollary}

\begin{proof}
Equation \eqref{q31-eq:irreg-ranks-three} gives
\(r<(p+3)/8\), and the rank first-case criterion becomes \(10<p\).
Apply Theorem~\ref{q31-thm:irreg-fixed} and
Corollary~\ref{q31-cor:irreg-fixed-discs}, using the wild quotients in
\eqref{q31-eq:irreg-111-quotient}. Their genus is \((p-1)/2\).
\end{proof}

The cardinality conclusions are upper bounds. They do not assert
\(S_p=\{Q_0,Q_1,Q_\infty\}\).

\subsubsection{Higher exponents}

\begin{corollary}\leavevmode\clubpenalty=10000\relax\label{q31-cor:irreg-higher-fixed}\ignorespaces
Let \(n=pm\) be odd and assume \eqref{q31-eq:irreg-Mc-bound}. Put
\(d=\gcd(m,p-1)\). There is one fixed finite set
\(S_{n,p}\subset F_n(\Q_p)\) containing every \(\Q_p\)-rational
coordinate boundary point, such that
\begin{equation}
 |S_{n,p}|\leq(p-3)d^2+3d.
 \label{q31-eq:irreg-higher-bound}
\end{equation}
It contains the \(p\)-local centre of every datum consisting of
\[
 t\in H^1(\Q,T_pJ_n),\qquad R_v\in F_n(\Q_v),
 \qquad
 \loc_v(t)=\kappa_{p,v}([R_v-Q_0])
 \quad(v<\infty).
\]
If \(d=1\), the bound is \(p\). In particular \(d=1\) whenever
\(p\) is the least prime divisor of \(n\).
\end{corollary}

\begin{proof}
Let
\[
 \phi_m:F_n\longrightarrow F_p,\qquad
 (X:Y:Z)\longmapsto(X^m:Y^m:Z^m),
\]
and take \(S_{n,p}=\phi_m^{-1}(S_p)\) on \(\Q_p\)-points.
Functoriality on Jacobians pushes the given global Tate class and
the same local representatives to a compact \(p\)-Selmer datum on
\(F_p\). Hence every permitted centre belongs to this inverse image.

The roots of unity in \(\Q_p\) have order dividing \(p-1\), so
\(|\mu_m(\Q_p)|=d\). Above an ordinary point, normalize the nonzero
third coordinate to \(1\). Each of the other two coordinates has
at most \(d\) possible \(m\)-th roots, giving at most \(d^2\) points
in the fibre. Any such choices satisfy the exponent-\(n\) equation
automatically. Above \(Q_0\) or \(Q_1\), only one root choice remains,
giving exactly \(d\) points. Above \(Q_\infty\), the equation for
the coordinate ratio is \(u^m=-1\); since \(m\) is odd, its solutions
are \(-\mu_m(\Q_p)\), again exactly \(d\).

Every rational coordinate boundary point of \(F_n\) maps to one of
the three rational coordinate cusps of \(F_p\). Since those three
belong to \(S_p\), the inverse image contains them all, and
\[
 |S_{n,p}|
 \leq(|S_p|-3)d^2+3d
 \leq(p-3)d^2+3d.
\]
If \(p\) is the least prime divisor of \(n\), every prime dividing
\(m\) is at least \(p\), whereas every prime dividing \(p-1\) is
smaller than \(p\). Thus \(\gcd(m,p-1)=1\).
\end{proof}

The fixed-set theorem and its higher-exponent consequence prove
Theorem~\ref{q31-thm:finite-local-centres-intro}.

\subsection{The remaining irregular-prime conditions}
\label{q31-sec:irreg-gates}

The finite sets above do not by themselves identify the exact
centres in the cusp residue discs. We describe a sufficient
additional input for that local step, and then the distinct
restriction-map issue.

\subsubsection{A prescribed supported pairing}

In this subsection assume \(p>5\), fix a wild quotient \(C=C_{a,b,c}\),
and put \(A=\Jac(C)\), \(K=\Q(\zeta_p)\), and
\(\pi=1-\zeta_p\), acting on \(A/K\) by complex multiplication.
Let \(\mathfrak p\) be the unique prime of \(K\) above \(p\), and set
\begin{equation}
 \Lambda=
 \bigl(A(K_{\mathfrak p})/\pi A(K_{\mathfrak p})\bigr)^\Delta.
 \label{q31-eq:irreg-Lambda}
\end{equation}
The local calculation in
\cite[Corollary 2 and Proposition 5, pp.~574--575]{fer-McCallum1994}
shows that \(\Lambda\) is one-dimensional over \(\F_p\), and that
the natural map
\begin{equation}
 \chi:A(\Q_p)/pA(\Q_p)\longrightarrow\Lambda
 \label{q31-eq:irreg-chi}
\end{equation}
is nonzero. Under the Faddeev descent map, the invariant line is
generated by the class of \(1+p\).

Consider the following additional condition:
\begin{equation}
 \begin{gathered}
 d_n\in H^1(K,A)[\pi^n],\qquad
 \pi d_{n+1}=d_n \quad(n\geq1),\\
 d_{n,v}=0\quad(v\neq\mathfrak p),\qquad
 d_{1,\mathfrak p}\text{ pairs nontrivially with }\Lambda.
 \end{gathered}
 \label{q31-eq:irreg-prescribed-tower}
\end{equation}
The dual of \(\pi\) is \(\overline\pi=1-\zeta_p^{-1}\), a unit
multiple of \(\pi\), so the last pairing is the usual finite local
Tate pairing on \(A(K_{\mathfrak p})/\pi A(K_{\mathfrak p})\).
Condition \eqref{q31-eq:irreg-prescribed-tower} is stronger than the
mere existence of a nonzero supported \(p\)-primary tower.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{q31-prop:irreg-prescribed-isolation}\ignorespaces
If a wild quotient satisfies
\eqref{q31-eq:irreg-prescribed-tower}, then any compact \(p\)-Selmer
datum on \(F_p\) whose \(p\)-local centre lies in a coordinate cusp
residue disc has that cusp as its centre.
\end{proposition}

\begin{proof}
The proof of Lemma~\ref{q31-lem:irreg-reciprocity} applies over the
number field \(K\), with support at \(\mathfrak p\). Restrict a
compact datum to \(K\), push it to \(A\), and apply that argument
to every \(d_n\), using a finite \(p\)-power level killing \(d_n\).
The point \(j(f(R_p))\in A(\Q_p)\) lies in the common annihilator
\[
 B_K=\{P\in A(K_{\mathfrak p}):
             \langle P,d_{n,\mathfrak p}\rangle=0
             \text{ for every }n\}.
\]

Compatibility of the tower implies
\[
 \langle\overline\pi P,d_{n+1,\mathfrak p}\rangle
       =\langle P,d_{n,\mathfrak p}\rangle.
\]
Hence \(B_K\) is stable under \(\overline\pi\) and saturated for
multiplication by \(\overline\pi\). It is stable under
\(\Z[\zeta_p]\), and \(\overline\pi^{p-1}\) is \(p\) times a unit
of this ring. It is therefore saturated for multiplication by
\(p\). Multiplication by an integer prime to \(p\) is invertible
on every pairing target, giving saturation for all nonzero
integers. The same compatibility shows that \(B_K\) contains
all torsion: use a sufficiently large power of \(\overline\pi\)
for the \(p\)-primary part, and the order for the prime-to-\(p\) part.

Put \(B=B_K\cap A(\Q_p)\). Since the last condition in
\eqref{q31-eq:irreg-prescribed-tower} is a nonzero functional on the
one-dimensional space \(\Lambda\), one has \(B\subseteq\ker\chi\).
In particular \(\chi\) vanishes on torsion.
The quotient \(A(\Q_p)/A(\Q_p)_{\operatorname{tors}}\) is a free
\(\Z_p\)-module, and the image of \(B\) is a saturated submodule.
Consequently there is a saturated subgroup \(M\) containing \(B\),
of corank one modulo torsion, whose image modulo \(p\) is
\(\ker\chi\). To see this directly, choose a basis adapted to the
direct summand defined by \(B\), and lift the nonzero linear
functional \(\chi\) on the complementary quotient to a primitive
\(\Z_p\)-linear functional; take its kernel.

The integral local calculation of
\cite[Section 4, Propositions 6--7 and Theorem 4,
 pp.~577--580]{fer-McCallum1994}
now applies to \(M\). It gives a nonzero holomorphic differential
on \(C\), annihilating \(M\) under the abelian logarithm, whose
reduction is nonzero at at least one of \(O_0,O_1,O_\infty\).
This part of the argument uses the wild model and the specified
reduction \(M\bmod p=\ker\chi\), not regularity of \(p\).
Its Coleman integral vanishes at every allowed centre and at the
three torsion cusp images.

At a cusp where the reduced differential is nonzero, the local
zero estimate in
\cite[Lemma 7, pp.~579--580]{fer-McCallum1994}
shows that the integral has at most one zero in that residue disc.
Since the cusp is already a zero, it is the only one there.
The quotient map respects these coordinate residue classes
\cite[Lemma 8 and the proof of Theorem 1, p.~580]{fer-McCallum1994},
and is injective on \(\Q_p\)-points by
Lemma~\ref{q31-lem:irreg-quotient-free}. Thus one coordinate cusp disc
on \(F_p\) contains no other permitted centre.

Finally the rational automorphism
\[
 \tau(X:Y:Z)=(-Y:Z:X)
\]
cycles the three coordinate cusps. It carries compact data to
compact data: on cohomology, replace \(t\) by
\[
 \tau_*t+
 \kappa_p([\tau(Q_0)-Q_0]),
\]
and replace every \(R_v\) by \(\tau(R_v)\). Thus the same isolated
disc may be applied after either cyclic permutation. All three
coordinate cusp discs are isolated for every compact datum.
\end{proof}

The hypotheses \((\mathrm H1)\), \((\mathrm H2)\) in
\cite[p.~575]{fer-McCallum1994} ask for supported classes at arbitrarily
large \(\pi\)-levels with the specified nontrivial pairing after
multiplication down to the first level. Condition
\eqref{q31-eq:irreg-prescribed-tower} is a compatible version sufficient
for the compact Selmer argument above. A compatible lift of the
initial Kummer class corresponding to \(\zeta_p\) is one sufficient
way to construct it; equivalence with that particular initial
class is not asserted.

\subsubsection{The obstruction space does not decide the specified lift}

Let \(\mathcal U=\Spec\mathcal O_K[1/p]\). Over \(K\), choose the
usual isomorphism \(A[\pi]\simeq\mu_p\). The Kummer sequence gives
\begin{equation}
 H^2(\mathcal U,A[\pi])
 \simeq H^2(\mathcal U,\mu_p)
 \simeq\operatorname{Cl}(K)/p\operatorname{Cl}(K).
 \label{q31-eq:irreg-obstruction-space}
\end{equation}
Here \(\mathfrak p\) is principal, so
\(\operatorname{Pic}(\mathcal U)=\operatorname{Cl}(K)\). Also
\(\operatorname{Br}(\mathcal U)=0\): a class in this Brauer group
has zero invariant away from \(\mathfrak p\), all infinite places
of \(K\) are complex, and global reciprocity forces its remaining
invariant to vanish. These are the calculations in
\cite[Section 5, Theorem 5, pp.~581--582]{fer-McCallum1994} and
\cite[Lemma 6, pp.~401--402]{fer-McCallum2001Brauer}.

The regular-prime lifting construction uses the vanishing of
\eqref{q31-eq:irreg-obstruction-space} to obtain the successive
surjections in cohomology associated with
\begin{equation}
 0\longrightarrow A[\pi]\longrightarrow A[\pi^{n+1}]
   \xrightarrow{\pi}A[\pi^n]\longrightarrow0.
 \label{q31-eq:irreg-lift-sequence}
\end{equation}
At \(p=37,59,67\), the group in
\eqref{q31-eq:irreg-obstruction-space} has dimension one.
This identifies a possible obstruction space. It does not compute
the obstruction to lifting the specified initial class, and does
not prove that such a lift fails.

In fact the first local pairing direction itself is present:
\cite[Lemma 10, pp.~581--582]{fer-McCallum1994}
identifies the initial class with \(\zeta_p\) and its pairing with
the invariant line with the nonzero Hilbert symbol of
\(\zeta_p\) and \(1+p\).
The unresolved issue in this approach is a compatible lift through
arbitrarily high levels preserving the required support and
pairing direction.

Proposition~\ref{q31-prop:irreg-McCallum}(1) constructs some nonzero
supported tower under \eqref{q31-eq:irreg-Mc-bound}. Its statement
does not prescribe the first-layer pairing in
\eqref{q31-eq:irreg-prescribed-tower}, so it cannot be substituted for
that stronger hypothesis. Likewise, the final observation in
\cite[pp.~405--406]{fer-McCallum2001Brauer} that an individual complex
multiplication eigendifferential has only the three cusp zeros
does not show that such an eigendifferential annihilates all the
Selmer centres. The differential used in
Theorem~\ref{q31-thm:irreg-fixed} is not asserted to have that property.

\subsubsection{Failure of the regular local-source surjectivity}

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{q31-prop:irreg-source-failure}\ignorespaces
Suppose the \(p\)-primary part of \(\operatorname{Cl}(K)\) is nonzero. Let
\(K_{\{p\}}(p)\) be the maximal pro-\(p\) extension of \(K\)
unramified outside \(\mathfrak p\). Then the decomposition map
\begin{equation}
 G_{K_{\mathfrak p}}\longrightarrow
 \Gal(K_{\{p\}}(p)/K)
 \label{q31-eq:irreg-source-map}
\end{equation}
is not surjective.
\end{proposition}

\begin{proof}
The maximal unramified abelian \(p\)-extension \(H/K\) is nontrivial
by class field theory and is contained in \(K_{\{p\}}(p)\).
The prime \(\mathfrak p=(1-\zeta_p)\) is principal, so its Artin
class in \(\Gal(H/K)\) is trivial. Since \(H/K\) is unramified,
\(\mathfrak p\) splits completely in \(H\). Its decomposition
group therefore maps trivially to the nontrivial quotient
\(\Gal(H/K)\), proving the assertion.
\end{proof}

For \(p=37,59,67\), the maximal unramified abelian \(p\)-extension
has degree \(p\). It is stable under \(\Delta\) and hence Galois
over \(\Q\); a decomposition group at \(p\) in \(\Gal(H/\Q)\) has
order \(p-1\), while the full group has order \(p(p-1)\).
Retaining the full arithmetic quotient therefore does not restore
this particular surjectivity input.

Proposition~\ref{q31-prop:irreg-source-failure} is a statement about the
Galois source. It neither constructs a kernel for localization on
a particular geometric Tate module nor disproves an integral
restriction theorem for that module. A replacement restriction
argument, if needed for a global classification, must be supplied
separately. Even exact identification of all proper local centres
would not by itself classify sections in the remaining affine
geometric kernel.

\section{Where the methods stop}\label{q31-sec:limits}

\subsection{The obstruction to the rank-zero CM route at exponent seventeen}

Let $F_{17}$ be the smooth projective Fermat curve
$X^{17}+Y^{17}=Z^{17}$, rationally isomorphic to $X_{17}$ by
changing the sign of $Z$, and put
\[
 C_s:\quad v^{17}=u(1-u)^s,\qquad
 A_s=\operatorname{Jac}(C_s),\qquad 1\leq s\leq15.
\]
The genus of each $C_s$ is eight.  The hyperelliptic quotient $C_1$
is isomorphic over $\mathbb Q$ to $y^2+y=x^{17}$.

\begin{proposition}[The degree-eight Hilbert route has zero central values]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:lm-seventeen-obstruction}\ignorespaces
There is a $\mathbb Q$-isogeny
\[
 \operatorname{Jac}(F_{17})\sim_{\mathbb Q}
 A_1^3\times A_2^6\times A_3^6.
\]
Each $A_i$ is absolutely simple and has CM by
$K=\mathbb Q(\zeta_{17})$.  Its associated weight-two Hilbert
representation over $F=K^+$ has trivial finite central character and
is supercuspidal at the unique place of $F$ above $17$; its conductor
at that place has exponent three.  Thus the nonprincipal-series
alternative in Nekov\'a\v r's 2012 Theorem~B applies to these forms.
Nevertheless,
\[
 L(A_1/\mathbb Q,1)=L(A_2/\mathbb Q,1)
                  =L(A_3/\mathbb Q,1)=0.
\]
In particular, none of these factors supplies the nonzero central
value required by that rank-zero theorem.
\end{proposition}

\begin{proof}
The quotient maps $(x,y)\mapsto(x^{17},xy^s)$ give the rational
isogeny to $\prod_{s=1}^{15}A_s$; see \citet[\S2, pp.~207--208]{fer-GrossRohrlich1978}.  Permuting the triple $(1,s,16-s)$ and
rescaling modulo $17$ gives exactly the following orbits:
\[
 \begin{array}{c|c|c}
 \text{representative}&s\text{-values}&\text{multiplicity}\\ \hline
 (1,1,15)&1,8,15&3\\
 (1,2,14)&2,5,7,9,11,14&6\\
 (1,3,13)&3,4,6,10,12,13&6.
 \end{array}
\]
These equivalences are rational birational equivalences of the
quotient curves.  The displayed product follows.
The CM simplicity assertion follows from \citet[Lemma~1.6 and the following remark, pp.~205--207]{fer-GrossRohrlich1978}: their only
imprimitive case requires a nonidentity cube root of unity modulo
the exponent, and $3\nmid16$.  Equivalently, the cyclic field
$K$ has no proper CM subfield: every nonidentity subgroup of its
cyclic group of order sixteen contains complex conjugation.

Here is an explicit calculation of the local condition.  For
$(r,s,t)=(1,i,16-i)$, set
\[
 z=r^r s^s(t-17)^t\in(\mathbb Z/17^2\mathbb Z)^\times,
 \qquad d=\frac{z^{16}-1}{17}\pmod {17}.
\]
The three values of $(z,d)$, in the order above, are
\[
 (178,8),\qquad(76,13),\qquad(215,11).
\]
In particular, all three $d$ are nonzero.  \citet[Proposition~3.12(2), author p.~16]{fer-ShuExpanded2021} therefore gives conductor
$\mathfrak P^2$ for the Jacobi-sum Hecke character at the prime
$\mathfrak P$ of $K$ over $17$. It is unramified at
all other finite places, as is $K/F$ there. Its restriction to
$U^1/U^2\simeq\mathbb F_{17}$ is nontrivial.  With
$\lambda=\zeta_{17}-\zeta_{17}^{-1}$, complex conjugation takes
$\lambda$ to $-\lambda$, and hence acts by $-1$ on $U^1/U^2$.
The character and its conjugate thus have inverse, distinct,
order-seventeen restrictions.  Their induction from $K_{\mathfrak P}$
to $F_{\mathfrak p}$ is an irreducible two-dimensional Weil
representation, giving a supercuspidal local representation.
The tame quadratic extension has different exponent one and residue
degree one; the induction formula for the Artin conductor gives
$1+2=3$.

The central character is also explicit.  In unitary normalization
the Jacobi-sum character restricts to the quadratic character
$\eta_{K/F}$ on $\mathbb A_F^\times$; see \citet[\S3.4, author p.~15]{fer-ShuExpanded2021}.  The determinant character of quadratic automorphic
induction is this restriction times $\eta_{K/F}$, hence is trivial.
The CM infinity exponents differ by one at every complex place,
so quadratic induction gives parallel weight two.  Thus the even
degree $[F:\mathbb Q]=8$ creates no obstruction to
\citet[Theorem~B(b), p.~593]{fer-Nekovar2012}.

For $\delta=1$, \citet[Theorem~3.13, author pp.~17--18]{fer-ShuExpanded2021} gives
\[
 w(A_i)=-\left(\frac{rst\,d}{17}\right).
\]
The archimedean factor is $(-1/17)=1$ and the other finite local
factors are one.  Since the three residues $rst\,d$ are respectively
$1,7,4$ modulo $17$, the signs are $-1,+1,-1$.  This also agrees
with the original table of \citet[p.~219]{fer-GrossRohrlich1978}.  The functional
equation forces the first and third central values to vanish.

For the remaining factor we recall why
\citet[Theorem~2.1, pp.~208--212]{fer-GrossRohrlich1978}
gives a point of infinite order. Use $s=14$ in the orbit of
$s=2$, and write $\varphi=\varphi_{14}\colon F_{17}\to C_{14}$
for the quotient map above. Take a primitive sixth root $\xi$,
put $P=(\xi:\xi^{-1}:1)$ and write $c=(-1:1:0)$.
Since $17\equiv-1\pmod6$ and $\xi+\xi^{-1}=1$, the point $P$
lies on the curve. The divisor class
\[
 D=[\varphi(P)+\varphi(\overline P)-2\varphi(c)]
\]
is rational. Every rational torsion class on $A_{14}$ pulls
back to zero. Indeed by \cite[Theorem~1.1 and pp.~203--204,
208]{fer-GrossRohrlich1978} this group is generated by the
difference of the branch points over $u=0$ and $u=\infty$.
Its pullback is the divisor of $x=X/Z$.

On the other hand $\varphi^*D$ is nonzero. The deck group on
the affine chart is generated by
$(x,y)\mapsto(\zeta_{17}^3 x,\zeta_{17}y)$, and acts transitively
on the $17$ points at infinity. A function with the prescribed
divisor would have poles of order at most two along the line at
infinity and no other poles. It would therefore be a polynomial
of degree at most two in $x,y$. Indeed the sections of
$\mathcal O_{F_{17}}(2)$ are the restrictions of plane quadrics
by $H^1(\mathbb P^2,\mathcal O(-15))=0$. Since the divisor
is invariant, the function must be an eigenvector. The six
monomials $1,y,y^2,x,xy,x^2$ have distinct weights
$0,1,2,3,4,6$ modulo $17$. No single one vanishes at $P$.
This is the case $d=2$, $u=3$ of the argument of
\cite[Lemmas~2.1--2.2]{fer-GrossRohrlich1978}.
Thus $D$ has infinite order, and the isomorphism over $\Q$ of
the two smooth quotient curves gives the assertion for $A_2$.

If its central value were nonzero, the Hilbert form just described
would satisfy the hypotheses of \citet[Theorem~B(b)]{fer-Nekovar2012}.
We justify the local choice of auxiliary extension in the
\hyperref[q31-par:odd-conductor]{sign calculation below}.
That theorem would give zero rational Bloch--Kato Selmer group
for each coefficient realization.  But its representation induces
to $V_\ell(A_2)$ over $\mathbb Q$, by the Jacobi-sum construction;
Shapiro's lemma would therefore give
$H^1_f(\mathbb Q,V_\ell(A_2))=0$.
The Kummer class of the rational point of infinite order contradicts
this conclusion.  Hence the middle central value vanishes as well.
Its root number is positive, so its analytic order of vanishing is
at least two.
\end{proof}

\paragraph{The sign after quadratic base change.}
\label{q31-par:odd-conductor}
The same local calculation applies to this proposition and to the
quintic in Section~\ref{q31-sec:quintic}. It verifies the choice of
local conditions in \citet[Proposition~2.10.2(4),
pp.~639--640]{fer-Nekovar2012} in both cases. In the general
argument on p.~640 one needs a vector invariant under the whole
multiplicative group of a quadratic subfield of a quaternion division
algebra. An element outside the centre fixing a vector generates
such a field as an algebra. Invariance under the multiplicative
group requires a further argument. For the conductors here the
local sign specifies the field directly.

Write $\pi$ for the unitary Hilbert representation. In each
application $F$ has even degree, the central character is trivial
and there is only one finite place $v$ of ramification, with
conductor exponent three. Take a totally imaginary quadratic
extension $J/F$ inert and unramified at $v$. These requirements
are compatible by weak approximation, prescribing a negative
element at the real places and a nonsquare unit at $v$.
Let $\nu$ be its quadratic character. The local sign we want is
that of the Rankin--Selberg product with the induction of the
trivial character of $J$, hence the product of the signs of
$\pi_w$ and $\pi_w\otimes\nu_w$
\cite[\S\S0.5 and 2.10.1]{fer-Nekovar2012}.

At $v$, write $\nu_v=|\cdot|^t$ with $q_v^t=-1$. For any
nontrivial additive character $\psi$, in the conductor convention of
\citet[(9)--(12), p.~5]{IIIBSchmidt},
\[
 \frac{\epsilon(1/2,\pi_v\otimes\nu_v,\psi)}
      {\epsilon(1/2,\pi_v,\psi)}
 =q_v^{(2c(\psi)-3)t}=-1,\qquad
 \epsilon(1/2,\pi_v,\psi)^2=1 .
\]
The second equality uses self-duality and the trivial central
character. Thus the product at $v$ is $-1=-\nu_v(-1)$.
At every other finite $w$ the representation $\pi_w$ is
unramified principal series. The product there is $\nu_w(-1)$,
including when $\nu_w$ is ramified. Indeed the two inducing
characters are inverse to each other, and remain so after
twisting. Their paired local constants give this value by
the character functional equation
\cite[Proposition~2.1.1(1)--(2), p.~616]{fer-Nekovar2012}.
Each real place contributes $+1$ by the archimedean calculation
in the proof of Proposition~2.1.4 there, whereas
$\nu_w(-1)=-1$. Since $\prod_w\nu_w(-1)=1$ and the real
degree is even, the global sign is $-1$.

This convention agrees with the local condition of
\cite[pp.~2550--2551, (2-4)]{ser-CST2014}. In the base-change
convention for the Gross--Zagier formula, the local sign differs
by $\nu_w(-1)$, as explained by Yuan, Zhang and Zhang
\cite[items~2 and~5, pp.~1--2]{IIIBYZZErrata}.
Thus the quaternion division algebra occurs at $v$ in the
finite part in either convention. In particular
Proposition~2.1.1(1) cited above gives the required torus
invariant for the unramified quadratic extension.
The local calculation gives a sign. Obtaining a simple zero
also requires nonvanishing of a derivative.

\begin{corollary}[Excluding rank-zero quotients at seventeen]
\leavevmode\clubpenalty=10000\relax\label{q31-cor:seventeen-no-rankzero-quotient}\ignorespaces
Suppose that $A_1(K)$ has positive $\mathbb Z[\zeta_{17}]$-rank,
as stated in \cite[Concluding remark~2, p.~665]{q31-McCallum1988}.
Then every positive-dimensional abelian quotient over $\Q$ of
$\Jac(F_{17})$ has positive Mordell--Weil rank over $\Q$.
\end{corollary}
\begin{proof}
In the order $A_1,A_2,A_3$ the residues of $-2rst\,d$ modulo
$17$ are $15,3,9$. The first and last are squares, so the two
wild-split classes are $(1,1,15)$ and $(1,3,13)$. The class
$(1,2,14)$ is wild nonsplit. Since $17\equiv1\bmod4$ and
$B_8=-1/30$, $B_{10}=5/66$ are units at $17$,
\citet[Theorem~7.5, p.~664]{q31-McCallum1988} supplies two
independent classes killed by $1-\zeta_{17}$ in the
Tate--Shafarevich group over $K$ in each split case.
As McCallum explains on p.~665, this lowers Faddeev's upper
bound on the cyclotomic rank from three to one. He concludes
that both ranks are one. The lower bound needs to be
distinguished from this subtraction. For $A_3$ it follows from
\cite[Theorem~2.1, pp.~208--209]{fer-GrossRohrlich1978}.
That theorem excludes all three indices $1,8,15$ of the
hyperelliptic class. This is where we use the stated hypothesis.

Indeed $M=A_1(K)\otimes_{\mathbb Z}\Q$ is a $K$-vector space
with semilinear action of $\operatorname{Gal}(K/\Q)$, since the
Galois action on the CM endomorphisms is the natural one.
Galois descent gives
\[
 \operatorname{rank}A_1(\Q)
 =\dim_\Q M^{\operatorname{Gal}(K/\Q)}=\dim_K M>0.
\]
The first equality follows by averaging over the finite group.
For $A_2$ we have exhibited the Gross--Rohrlich class in
Proposition~\ref{q31-prop:lm-seventeen-obstruction}.
Thus all the rational simple factors have positive rank.
Every positive-dimensional quotient has at least one of these
factors up to isogeny, and rational rank is additive and
invariant under isogeny.
\end{proof}

\paragraph{An alternative rank input.}
There is a separate way to deduce the positivity needed in the
corollary. Assume the central-order assertion of the AI-produced
preprint of OpenAI dated 25 December 2026
\cite[Theorem~1.1 and \S1.1, pp.~1--4]{IIIBStrongAV}.
For an abelian variety $D/\Q$ it gives
\[
 L(D/\Q,1+z)=z^{\operatorname{rank}D(\Q)}u(z),\qquad u(0)\ne0
\]
with $u$ holomorphic near zero. The relative comparison recalled on
p.~\pageref{sec:iiib-ogg-jacobian-orders} suffices here. No value
of $u(0)$ is needed. The Euler products include the factors on
inertia invariants at bad primes. For the CM factors here the
Hecke continuation and this continuation agree by uniqueness,
starting in the common half-plane of absolute convergence.
The orders just found therefore give rational ranks at least
$1,2,1$ for $A_1,A_2,A_3$, respectively, on this input alone.

\paragraph{Scope of the obstruction.}
Independently of either lower-bound input for $A_1$, the
finite-place condition holds and all three central values
vanish. Thus the nonvanishing hypothesis of the rank-zero
Selmer theorem fails on every factor. The calculation
does not construct a noncuspidal section. A descent in positive
rank would still need a local intersection argument on the curve.

The section classification at exponent $17$ is nevertheless given
by Theorem~\ref{thm-fermat-regular-packets}(2); its proof uses the
regular-prime local argument rather than a rank-zero quotient.

\subsection{A complementary factor and the remaining arithmetic question at thirty-one}
\label{q31-subsec:thirtyone-gate}

The calculation in \cite[Proposition~18.16, pp.~144--145]{q31-FermatQuotientsAI2026} concerns one cyclic quotient of the Fermat curve.
It identifies its only possible rational rank-zero factor, but does not
establish a new section classification. Let $C/\Q$ be the smooth proper
model of
\[
 y^{31}=x(1-x)^5,
\]
put $J=\Jac(C)$, and define
\[
 c(x,y)=\left(\frac1{1-x},-\frac{y^5}{1-x}\right),\quad
 B=C/\langle c\rangle,\quad A=\Jac(B),\quad
 e=\frac{1+c+c^2}{3}.
\]
Let $P$ be the image of $1-e$ up to rational isogeny; equivalently,
one may take the connected image of $2-c-c^2$. Put
\[
 K=\Q(\zeta_{31}),\quad H=\langle5\rangle=\{1,5,25\},\quad
 M=K^H,\quad F_0=M^+.
\]

\begin{proposition}[The rational factors and their rank bounds]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:thirtyone-rational-factors}\ignorespaces
There is a rational isogeny $J\sim_\Q A\times P$, where
$\dim A=5$, $\dim P=10$, and
\[
 \operatorname{End}^0_\Q(J)=\Q\times\Q(\zeta_3),\qquad
 \operatorname{End}^0_\Q(A)=\Q,\qquad
 \operatorname{End}^0_\Q(P)=\Q(\zeta_3).
\]
Both factors are $\Q$-simple, and
\[
 \operatorname{rank}A(\Q)\ge1,\qquad
 \operatorname{rank}J(\Q)\le4,\qquad
 \operatorname{rank}P(\Q)\in\{0,2\}.
\]
Thus $P$ is the only possible positive-dimensional rational
rank-zero isogeny factor of this particular $J$.
\end{proposition}
\begin{proof}
The degree-thirty-one map to the $x$-line has three fully ramified
points, so Riemann--Hurwitz gives $g(C)=15$.
Direct substitution gives
\[
 c^2(x,y)=\left(\frac{x-1}{x},-\frac{y^{25}}{x(1-x)^4}\right),
 \qquad c^3=1.
\]
The fixed $x$-coordinates satisfy $x^2-x+1=0$.
For a primitive sixth root $\rho$ with $\rho+\rho^{-1}=1$,
the point $(\rho,\rho^2)$ is fixed. Multiplication of its
$y$-coordinate by $\zeta_{31}^i$ changes the fixed-point condition
to $5i=i$, so this is the unique fixed point in that fiber.
The conjugate fiber contributes one more, and the three branch
points are cyclically permuted. Hence
$28=3(2g(B)-2)+4$, giving $g(B)=5$ and the stated dimensions.
Norm and pullback give the displayed rational isogeny.

The Jacobi-sum CM type on $K$ is
\[
 S=\{1,2,3,4,5,7,8,9,10,13,14,15,19,20,25\};
\]
it consists of the residues $b$ with $b+(5b\bmod31)<31$.
Its multiplicative stabilizer is exactly $H$. In the cyclic
quotient of order ten, with generator induced by $3\bmod31$,
the type is
\[
 T=\{0,1,2,4,8\}\subset\mathbb Z/10\mathbb Z,
\]
whose translation stabilizer is trivial. By the primitive type criterion
of \citet[Lemma~1.6 and Remark~2, pp.~205--207]{fer-GrossRohrlich1978}, the type on $M$ is primitive. Since the type on $K$ is its pullback, any $M$-basis of $K$ splits the rational Hodge structure into three copies of the one for $M$.
Thus $J_{\overline\Q}\sim D^3$, where $D$ is absolutely simple
of dimension five with CM by $M$. In particular
$\operatorname{End}^0_{\overline\Q}(J)=M_3(M)$.
The automorphism $c$ and the cyclotomic endomorphisms satisfy
$cac^{-1}=\sigma_5(a)$. Their crossed product $K\rtimes H$ is
$\operatorname{End}_M(K)=M_3(M)$, so these endomorphisms generate
the whole geometric algebra. Galois acts on the unique expansion
$\sum_{j=0}^2a_jc^j$ through its usual action on $a_j\in K$,
and fixes $c$. The rational fixed algebra is therefore
$\Q[c]=\Q\times\Q(\zeta_3)$. Its two central factors give the
claimed endomorphism algebras and rational simplicity.
The same argument over $F_0$ gives $F_0[c]$; in particular $A$
is absolutely simple and $A_{F_0}$ has real multiplication by $F_0$.

\citet[Theorem~2.1, pp.~208--209]{fer-GrossRohrlich1978} gives a
rational divisor class of infinite order on this cyclic quotient:
\[
 D_0=[(\rho,\rho^2)+(\rho^{-1},\rho^{-2})-2\infty].
\]
The exclusions in that theorem are $s=1,15,29$, so $s=5$ is
permitted. The two displayed points are fixed by $c$.
Differences of branch points are killed by $31$, and $c$
permutes those branch points; hence $cD_0-D_0$ is torsion.
For the quotient map $\pi:C\to B$,
$\pi^*\pi_*D_0=(1+c+c^2)D_0$ is $3D_0$ plus torsion.
Thus $\pi_*D_0\in A(\Q)$ has infinite order.

For the upper bound use the equivalent triple $(5,1,-6)$.
The numerators of $B_2,B_4,\ldots,B_{28}$ have respective
nonzero residues modulo $31$
\[
 1,30,1,30,5,22,7,10,2,12,29,28,17,28.
\]
Kummer's criterion makes $31$ regular. If
$q(u)=(u^{30}-1)/31\pmod{31}$, direct integer arithmetic gives
\[
 q(5^5(-6)^{-6})=0,\qquad B_{28}=14\pmod{31},\qquad
 q(5^5(-6)^{-6})^3-30B_{28}=14\pmod{31}.
\]
The quotient is therefore tame. The required odd unit eigenspace
in \citet[Theorem~1.2 and the following criterion]{fer-McCallumTzermias2004}
vanishes because $31\nmid B_{14}$.
\citet[Theorems~4.16--4.17 and Corollary~4.18, author
pp.~35--36]{fer-ShuExpanded2021} now gives
$\dim_{\mathbb F_{31}}\Sel_\lambda(J/K)=7$.
Here $\lambda=\zeta_{31}-1$; replacing it by
$\zeta_{31}-\zeta_{31}^{-1}$ changes it by a unit.
The tame parameter is zero, for which that source explicitly uses
$(0/31)=-1$ in its dimension formula.

Write $R=\operatorname{rank}J(\Q)$. Semilinear Galois descent
on the $K$-vector space $J(K)\otimes\Q$ gives dimension $R$
over $K$. Its finite torsion contributes one dimension modulo
$\lambda$, since $J[\lambda]$ has order $31$ and is rational
over $K$. Thus the Selmer exact sequence gives
\[
 7=R+1+\dim_{\mathbb F_{31}}\Sha(J/K)[\lambda].
\]
\citet[Theorems~1.2 and 1.4, p.~205, and Proposition~5.1, p.~221]{fer-McCallumTzermias2004}
proves that $\Sha[\lambda^3]$ is free over
$\mathcal O_K/(\lambda^3)$ and that its pairing with
$\Sha[\lambda]$ is nonzero. The latter group cannot have
dimension one: if $a$ generated the former, $\lambda^2a$
would generate the latter, whereas the Rosati adjoint satisfies
$\widehat\lambda^2\equiv\lambda^2\pmod{\lambda^3}$.
Functoriality and alternation would then give
\[
 [a,\lambda^2a]=[\widehat\lambda^2a,a]
              =[\lambda^2a,a]=-[a,\lambda^2a],
\]
forcing the pairing to vanish at the odd prime $31$.
Consequently $R\le4$. Since $A(\Q)$ has positive rank,
$\operatorname{rank}P(\Q)\le3$; its $\Q(\zeta_3)$-action
makes that rank even, proving the assertion.
\end{proof}

\begin{proposition}[The exact CM class numbers]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:thirtyone-cm-class-numbers}\ignorespaces
The fields $F_0$ and $M$ have discriminants $31^4$ and $-31^9$,
and class numbers
\[
 h(F_0)=1,\qquad h(M)=3.
\]
The type norm for $T=\{0,1,2,4,8\}$ has zero image on
$\operatorname{Cl}(M)$.
\end{proposition}
\begin{proof}
The conductor--discriminant formula gives the displayed
discriminants, since every nontrivial character has conductor $31$.
For $R_0=\{\pm1,\pm5,\pm25\}$, put
$\eta=\sum_{a\in R_0}\zeta_{31}^a$.
In the basis of the five Gaussian periods indexed by
$3^jR_0$, cyclic convolution gives the multiplication matrix
\[
 \begin{pmatrix}
 -4&0&0&2&1\\ -6&1&2&1&2\\ -6&2&2&1&1\\
 -4&1&1&0&2\\ -5&2&1&2&0
 \end{pmatrix}.
\]
Its characteristic polynomial is
$t^5+t^4-12t^3-21t^2+t+5$, so $N(\eta)=-5$.
The Minkowski bound is
$5!\,31^2/5^5=115320/3125<37$.
The only prime ideals below that bound lie over $2,5,31$:
the first has norm $2^5=32$ and is the principal ideal $(2)$;
the five primes over $5$ are generated by the conjugates of
$\eta$; the prime over $31$ is generated by
$N_{K/F_0}(1-\zeta_{31})$. Every ideal within the bound is a product of
these principal prime ideals, so $h(F_0)=1$.

The roots of unity in $M$ are $\{\pm1\}$. For a unit $u$,
Kronecker's theorem makes $u/\bar u$ a root of unity.
If it were $-1$, then $M=F_0(u)$ with $u^2$ a negative unit.
That quadratic extension would have discriminant dividing $4$,
contrary to ramification at $31$. Thus every unit is real and
the Hasse unit index is one. Let $z$ be a primitive tenth root
of unity and use the character taking $3\bmod31$ to $z$.
Reduction modulo $\Phi_{10}(z)$ gives the exact identity
\[
 \sum_{j=0}^{29}(3^j\bmod31)z^j=-62z.
\]
Hence the four primitive odd order-ten characters have
Bernoulli product $16$. The remaining odd quadratic character has
\[
 B_{1,\chi}=\frac1{31}\sum_{j=0}^{29}(3^j\bmod31)(-1)^j=-3.
\]
The analytic class-number formula, applied to the Dirichlet
factorization of $\zeta_M/\zeta_{F_0}$, therefore gives
\[
 \frac{h(M)}{h(F_0)}=\frac{2}{2^5}
       \prod_{\chi\ \mathrm{odd}}(-B_{1,\chi})
       =\frac{3\cdot16}{16}=3.
\]
Finally complex conjugation acts by inversion on $\operatorname{Cl}(M)$,
since $h(F_0)=1$. A generator $\sigma$ of its cyclic Galois
group of order ten consequently acts as $-1$ on this cyclic
class group of order three, because $\sigma^5$ is conjugation.
The type has four even and one odd exponent, so its norm acts
by $4-1=3$, and is zero on the class group.
\end{proof}

\begin{proposition}[The central vanishing and the cubic-character restriction]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:thirtyone-central-obstruction}\ignorespaces
The whole-Jacobian function has root number $+1$ and
\[
 L(J/\Q,1)=L'(J/\Q,1)=L(A/\Q,1)=0.
\]
If $\chi$ is a cubic Dirichlet character modulo $31$, then,
over a coefficient field containing its values,
\[
 V(J)=V(A)\oplus V(A)\otimes\chi\oplus V(A)\otimes\chi^2.
\]
The two complementary weight-two Hilbert constituents over $F_0$
have nontrivial cubic central characters. Neither the rank-zero
assertion for $P$ nor finiteness of its Tate--Shafarevich group
is established by this calculation.
\end{proposition}
\begin{proof}
The restriction of $\chi$ to $H$ is nontrivial, since
$5=3^{20}\pmod{31}$. If $\varphi$ is the algebraic CM Hecke
character of $M$ associated with $A$, and
$\nu=\chi\circ N_{M/\Q}$, then $\nu$ cuts out $K/M$.
The three characters of this cyclic cubic extension give
\[
 L(J/\Q,s)=L_M(\varphi,s)L_M(\varphi\nu,s)
                            L_M(\varphi\nu^2,s),\qquad
 L(A/\Q,s)=L_M(\varphi,s).
\]
Indeed the three-dimensional multiplicity space over $G_M$
has these three characters, and $c$-invariants select the
untwisted constituent. Inducing to $G_\Q$ proves the asserted
representation identity.

Quadratic induction from $M/F_0$ gives a weight-two Hilbert
form $\pi$. Its normalized central character is trivial:
real multiplication on $A_{F_0}$ and its polarization give
cyclotomic determinant on every two-dimensional constituent.
Here is the attached-variety comparison of
Proposition~\ref{prop-fermat-nineteen-nineteen-rankone} in this case.
The five embeddings of $F_0$ give the five two-dimensional
constituents of $V_\ell(A_{F_0})$ after extension of coefficients.
Their restrictions to $G_M$ are the five conjugate pairs of
CM characters. These pairs are distinct by primitivity of $T$,
and either member of a pair induces the same cuspidal
weight-two form since the infinity exponents differ.
The good traces of the two-dimensional systems are conjugates
in $F_0$. Indeed, pairing such a trace with $a\in F_0$
by the field trace gives the rational trace of $a$ times
Frobenius on the whole Tate module of the reduction.
The trace pairing is nondegenerate. These traces generate
$F_0$, since rational traces would
identify all five constituents by Chebotarev and semisimplicity,
and $[F_0:\Q]=5$ is prime. Thus $A_{F_0}$ has the dimension
and good Euler factors required in
\citet[Theorem~A, p.~28]{fer-Zhang2001}.

The base degree is odd. If $L(A/\Q,1)=L_M(\varphi,1)$ were
nonzero, Zhang's theorem applied to this form over $F_0$
would give $\operatorname{rank}A(F_0)=0$, contrary to the
rational point of infinite order. The other two Hecke factors
are holomorphic at one, since a finite twist leaves the
unequal infinity exponents unchanged. Thus $L(J/\Q,1)=0$
by the product formula above. The tame root-number formula
of \citet[Theorem~3.13 and the tame case in \S5]{fer-ShuExpanded2021}
gives $W(J/\Q)=(2/31)=+1$.
Its functional equation then makes the central order even,
so $L'(J/\Q,1)=0$ as well.

Put $\chi_{F_0}=\chi\circ N_{F_0/\Q}$.
The two complementary forms $\pi\otimes\chi_{F_0}$ and
$\pi\otimes\chi_{F_0}^2$ have central characters
$\chi_{F_0}^2$ and $\chi_{F_0}$, respectively.
They are nontrivial because $[F_0:\Q]=5$ and the character
cuts out a cubic extension. The trivial-central-character
hypothesis in Zhang's theorem therefore excludes these direct
applications. Adjoining the real cubic field kills the twists,
but makes $P$ isogenous to two copies of the positive-rank $A$
after base change; it does not produce a rank-zero application.
\end{proof}

For comparison with another possible arithmetic input, use the
author manuscript of 22 December 2026 by \citet{q31-Hsieh2014}, whose
Theorem~2 and Corollaries~2--3 are on pp.~3--4.
Its inclusion $(F_{\psi,\Sigma})\subset(L_{\psi,\Sigma})$
is a lower-bound divisibility for the Selmer module, so it does
not bound that module above from a nonzero central value.
Corollary~2 supplies equality for an anticyclotomic finite branch,
but that condition fails here already at $31$.
Indeed $\varphi^c\varphi$ is the norm character and
$\nu^c=\nu$, so
$(\varphi\nu)^c(\varphi\nu)=\operatorname{Norm}\,\nu^2$.
For any permitted coefficient prime different from $31$ and $3$,
the cyclotomic character is unramified at $31$, whereas $\nu^2$
has nontrivial tame cubic inertia. This obstruction survives
passage to the finite branch and dual or Tate twists.
Corollary~3 instead requires a CM type induced from an imaginary
quadratic field. Although $M$ contains $\Q(\sqrt{-31})$, the
primitive type $T$ contains both parities and is not so induced.
These are failures of the specified hypotheses, not a claim that
no other arithmetic theorem could apply.

The calculation leaves $\operatorname{rank}P(\Q)=0$ or $2$.
For the relation to lifting, replace $x$ by $1-x$.
This takes both the curve and $c$ to the model of
Corollary~\ref{cor-fermat-thirtyone-selmer-dim}. With the
finiteness input stated there the rank is zero exactly when
$E_{24}$ fails to lift at some finite level. With the
central-order assertion of \cite[Theorem~1.1]{IIIBStrongAV}
it is zero exactly when $L(P/\Q,1)\ne0$. Indeed the product of
the two Hecke factors agrees with the finite $L$-function
of the tenfold near one by uniqueness of continuation. Neither a finite failure nor nonvanishing has
been proved here. The calculation therefore gives no proper
finite-descent conclusion at thirty-one.
The all-prime quotient section classification at $31$ follows
separately from Theorem~\ref{thm-fermat-regular-packets}(2).

\subsection{The cyclic quotient at thirty-seven and its remaining arithmetic question}
\label{q31-subsec:thirtyseven-gate}

The order-three symmetry of a cyclic Fermat quotient at thirty-seven
produces a rational sixfold, but that sixfold has positive rank.
The complementary twelvefold is the remaining rank-zero candidate
within this particular cyclic quotient.  The following calculation
does not establish a new section classification.

Let $C/\mathbb Q$ be the smooth proper model of
\[
 y^{37}=x(1-x)^{10},\qquad J=\operatorname{Jac}(C),
\]
and put
\[
 c(x,y)=\left(\frac1{1-x},\frac{y^{10}}{(1-x)^3}\right),\quad
 B=C/\langle c\rangle,\quad A=\operatorname{Jac}(B),\quad
 P=\operatorname{im}(2-c-c^2)\subset J.
\]
Let $R_0,R_1,R_\infty$ be the unique points above $0,1,\infty$.
Write
\[
 K=\mathbb Q(\zeta_{37}),\quad H=\langle10\rangle=\{1,10,26\},
 \quad M=K^H,\quad F_0=M^+.
\]

\begin{proposition}[The rational factors at thirty-seven]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:thirtyseven-factors}\ignorespaces
There is a rational isogeny $J\sim_{\mathbb Q}A\times P$, with
$\dim A=6$, $\dim P=12$, and
\[
 \operatorname{End}_{\mathbb Q}^0(J)
 =\mathbb Q\times\mathbb Q(\zeta_3),\qquad
 \operatorname{End}_{\mathbb Q}^0(A)=\mathbb Q,\qquad
 \operatorname{End}_{\mathbb Q}^0(P)=\mathbb Q(\zeta_3).
\]
Both factors are rationally simple, and
\[
 \operatorname{rank}A(\mathbb Q)\geq1,\qquad
 \operatorname{rank}P(\mathbb Q)\in2\mathbb Z_{\geq0},\qquad
 P(\mathbb Q)_{\mathrm{tors}}\simeq\mathbb Z/37\mathbb Z.
\]
Thus $P$ is the only possible positive-dimensional rational rank-zero
isogeny factor of this $J$.
\end{proposition}
\begin{proof}
The degree-thirty-seven map to the $x$-line is fully ramified at
$0,1,\infty$, so $g(C)=18$.  The identity
$10^2+10+1=3\cdot37$ gives, by direct substitution,
\[
 c^2(x,y)=\left(\frac{x-1}{x},
       -\frac{y^{26}}{x(1-x)^7}\right),\qquad c^3=1.
\]
The three branch points are cyclically permuted.  The other fixed
points have $x^2-x+1=0$.  For $\rho+\rho^{-1}=1$, the curve and
fixed-point equations become $y^{37}=y^9=-1$, whose unique common
solution is $y=-1$.  Thus there are exactly two fixed points,
$(\rho,-1)$ and $(\rho^{-1},-1)$, and
\[
 34=3(2g(B)-2)+4.
\]
This proves $g(B)=6$.  Norm and pullback identify the image of
$(1+c+c^2)/3$ with $A$ up to isogeny and give the stated complement.

The Jacobi-sum CM type on $K$ is
\[
 S=\{1,2,3,4,5,6,8,9,10,12,13,15,16,19,20,23,26,30\};
\]
equivalently, $b\in S$ if $b+(10b\bmod37)<37$.
Its multiplicative stabilizer is exactly $H$.  With generator
$2\bmod37$, the descended type on the cyclic degree-twelve field
$M$ is
\[
 T=\{0,1,2,3,4,11\}\subset\mathbb Z/12\mathbb Z,
\]
whose translation stabilizer is trivial: a preserving translation
must belong to $T$, and each of $1,2,3,4,11$ sends an element of
$T$ outside $T$. The CM decomposition of
\citet[Lemma~1.6 and the following remark, pp.~205--207]{fer-GrossRohrlich1978}
therefore gives $J_{\overline{\mathbb Q}}\sim D^3$, with $D$
absolutely simple of dimension six and
$\operatorname{End}_{\overline{\mathbb Q}}^0(D)=M$.
If $\tau(x,y)=(x,\zeta_{37}y)$, then $c\tau c^{-1}=\tau^{10}$.
The crossed product generated by $K$ and $c$ is
\[
 K\rtimes H=\operatorname{End}_M(K)=M_3(M)
          =\operatorname{End}_{\overline{\mathbb Q}}^0(J).
\]
Galois acts on the unique expansion $\sum_{j=0}^2a_jc^j$ through
its usual action on the $a_j\in K$ and fixes $c$.  The rational
fixed algebra is $\mathbb Q[c]=\mathbb Q\times\mathbb Q(\zeta_3)$.
Its central factors prove the endomorphism assertions and rational
simplicity.  The same argument over $F_0$ gives $F_0[c]$, so
$A_{F_0}$ has real multiplication by $F_0$.

On $X^{37}+Y^{37}=1$, the quotient map is
$(X,Y)\mapsto(X^{37},XY^{10})$.  It takes
$(\rho,\rho^{-1})$ to $(\rho,-1)$.
\citet[Theorem~2.1, pp.~208--209]{fer-GrossRohrlich1978} applies because
$10\notin\{1,18,35\}$, and proves that
\[
 D_0=[(\rho,-1)+(\rho^{-1},-1)-2R_\infty]\in J(\mathbb Q)
\]
has infinite order.  Changing the normalizing branch cusp changes
this class only by $37$-torsion.  The two displayed points are fixed
by $c$, whereas differences of branch points are killed by $37$.
Consequently, for $\pi:C\to B$,
\[
 \pi^*\pi_*D_0=(1+c+c^2)D_0=3D_0+\text{torsion}
\]
is non-torsion.  Thus $A(\mathbb Q)$ has positive rank.
The $\mathbb Q(\zeta_3)$-action makes the rank of $P(\mathbb Q)$ even.

By \citet[Theorem~1.1, p.~202]{fer-GrossRohrlich1978},
$J(\mathbb Q)_{\mathrm{tors}}\simeq C_{37}$.
Put $D=[R_0-R_\infty]$ and $E=[R_1-R_\infty]$.
The divisor of $x$ gives $37D=0$, and $D\ne0$, since a principal
divisor $R_0-R_\infty$ would give a degree-one map to the projective
line.  The divisor of $y$ gives $D+10E=0$, so
$cD=E-D=10D$ and $c^2D=26D$.
Hence $(2-c-c^2)D=3D$, which generates the order-thirty-seven
torsion and belongs to $P$.  The inclusion $P\subset J$ proves
the torsion assertion.
\end{proof}

For an auxiliary prime $\ell\ne37$ and an abelian variety $B'$,
write $V(B')=T_\ell B'\otimes_{\mathbb Z_\ell}\mathbb Q_\ell$.
Write $N$ for the arithmetic conductor and $W$ for the global root number.

\begin{proposition}[Conductor, signs, and the order-nine character]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:thirtyseven-character}\ignorespaces
The conductors and root numbers are
\[
 N(J)=37^{36},\quad N(A)=37^{12},\quad N(P)=37^{24},
 \qquad W(J)=W(A)=-1,\quad W(P)=+1.
\]
Let $\chi$ be the character modulo $37$ with $\chi(2)=\zeta_9$.
Over a coefficient field containing its values,
\[
 V(J)\simeq V(A)\oplus V(A)\otimes\chi
                   \oplus V(A)\otimes\chi^2.
\]
The two complementary weight-two Hilbert constituents over the real
sextic field $F_0$ have nontrivial cubic central characters.
\end{proposition}
\begin{proof}
In the parameters $(r,s,t,\delta)=(1,10,26,1)$,
\[
 10^{10}(-11)^{26}\equiv581\pmod{37^2},\qquad
 581^{36}\equiv1\pmod{37^2}.
\]
Thus \citet[Proposition~3.12, p.~16; Theorem~3.13,
pp.~17--18]{fer-ShuExpanded2021} applies in the tame case.
The Jacobi-sum character on $K$ has conductor the prime above $37$
and nontrivial quadratic tame inertia.  Its induction to $\mathbb Q$
is tame and has no inertia invariants, so its conductor exponent is
$36$.  Each rational direct summand is also tame and has no inertia
invariants.  Its exponent is consequently its representation
dimension, giving $12$ and $24$.  The same root-number formula gives
$W(J)=(2/37)=-1$.

The equalities $26=2^{12}$ and $10=2^{24}\pmod{37}$ show that every
cubic character modulo $37$ is trivial on $H$.  The chosen
order-nine $\chi$ instead restricts nontrivially to $H$.
Let $\varphi$ be the CM Hecke character of $M$ associated with $A$
in one fixed embedding, and put $\nu=\chi\circ N_{M/\mathbb Q}$.
The latter cuts out $K/M$.  The $c$-invariant line extends the
Jacobi-sum character from $G_K$ to $G_M$; the three extensions are
$\varphi,\varphi\nu,\varphi\nu^2$.  Transitivity of induction gives
the asserted representation identity and
\[
 L(P/\mathbb Q,s)=L_M(\varphi\nu,s)L_M(\varphi\nu^2,s),
 \qquad L(A/\mathbb Q,s)=L_M(\varphi,s).
\]
Since $\chi^3|_{G_M}=1$, it is a self-twist of $V(A)$.
Thus $V(A)\otimes\chi^{-1}\simeq V(A)\otimes\chi^2$.
Polarization makes the two normalized complementary constituents a
dual pair.  Their completed functional equations have reciprocal
root numbers, so $W(P)=+1$ and $W(A)=W(J)=-1$.

Quadratic induction from $M/F_0$ gives a weight-two Hilbert form
$\pi$ with trivial normalized central character.  Indeed the real
multiplication on $A_{F_0}$ is fixed by Rosati, so every
two-dimensional constituent has cyclotomic determinant.
The character $\theta=\chi\circ N_{F_0/\mathbb Q}$ has order three,
since $G_{F_0}$ has image $\langle2^6\rangle$ in
$\operatorname{Gal}(K/\mathbb Q)$.  The complementary forms
$\pi\otimes\theta$ and $\pi\otimes\theta^2$ therefore have central
characters $\theta^2$ and $\theta$, respectively.
\end{proof}

The sign $+1$ for $P$ permits both a nonzero central value
and a zero of positive even order. The structural calculation
proves neither nonvanishing nor rank zero. The following
restrictions concern the cited ways to pass from a central
value to a Selmer bound.

The direct central-value statements of
\citet[Theorem~A, p.~28]{fer-Zhang2001} and
\citet[Theorems~B and~B', pp.~593--594]{fer-Nekovar2012} require trivial
central character.  The two complementary forms violate this
condition.  Nekov\'a\v r's more general Theorem~A permits a
compensating character over an auxiliary CM extension, subject to
equation~(0.3.1), but this changes the Selmer representation.
Taking that character trivial again requires trivial central
character.  Killing the cubic twists by passing to $K^+$ makes
$P$ isogenous to $A^2$ and imports its positive-rank point.

The quadratic-Hilbert construction of \citet{fer-LoefflerZerbes2025},
including the rational refinement used above, does not give a theorem
for this real sextic base.  The primitive type cannot be reduced to
the quartic CM subfield: its counts above the four embeddings are
$(2,1,1,2)$, whereas an induced type would have counts zero or three.
There is no imaginary quadratic subfield of the cyclic degree-twelve
field $M$; its unique quadratic subfield is real.

In the author manuscript of 22 December 2026 by \citet{q31-Hsieh2014},
Theorem~2 and Corollaries~2--3, pp.~3--4, the general inclusion
$(F_{\psi,\Sigma})\subset(L_{\psi,\Sigma})$ has the lower-bound
direction for the Selmer module.  The anticyclotomic equality case
fails here at $37$: complex conjugation fixes $\nu$, and
\[
 (\varphi\nu)^c(\varphi\nu)=\operatorname{Norm}\,\nu^2.
\]
The nontrivial cubic tame inertia of $\nu^2$ cannot be removed by
cyclotomic or Tate twists at any auxiliary coefficient prime other
than $3$ and $37$.  The equality case for a type induced from an
imaginary quadratic field is also unavailable.  For the divisibility itself see
\citet[Theorems~1.6, 6.5 and 6.7, pp.~4--5, 40--41]{q31-BurungaleHeTianYe2026}.
Under their ordinarity, prime-to-$p$ and branch hypotheses,
simultaneous nonvanishing modulo $p$ in Theorem~6.2 gives
a unit in the Fourier--Jacobi calculation (6.3)--(6.5).
This supplies the primitivity of the Eisenstein series.
The Katz function then divides the Eisenstein ideal, which in
turn divides the characteristic ideal. The direction is still
a lower bound. Their Corollary~1.8 on p.~5 concerns CM elliptic
curves over totally real fields.

Finally, $37$ is irregular, with irregular index $32$ and
$B_{32}=-7709321041217/510$.  Thus the regular-prime Selmer
equalities in \citet[\S4.4.2]{fer-ShuExpanded2021} do not apply.
These are failures of the specified hypotheses, not a claim that no
other arithmetic theorem could apply.

The image of the Fermat curve in $P$ is nonconstant and generates
$P$: the cyclic quotient and the projection above induce a surjection
of Jacobians.  It is therefore not a torsion translate of an elliptic
subvariety.  If one assumes the finiteness
theorem of OpenAI \cite[Theorem~1.1, p.~1]{IIIBSha}, then
$\Sha(P/\Q)$ is finite and every $T_\ell\Sha(P/\Q)$ is zero.
This supplies even the full finiteness input for proper finite
descent. The split-prime criterion needs this vanishing only
for almost all primes completely split in a fixed finite
Galois extension. Both routes still need rank zero.
Assuming also the central-order assertion of
\cite[Theorem~1.1]{IIIBStrongAV}, this is equivalent to
$L(P/\Q,1)\ne0$ by the same continuation argument as at
seventeen. The sign calculation leaves this question open.

\subsection{A limitation of the single-place arithmetic-source method}
\label{q31-subsec:source-dimension-obstruction}

\begin{proposition}[A dimension obstruction to a single local arithmetic source]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:pro3-source-dimension-obstruction}\ignorespaces
Let $K/\mathbb Q$ be a finite Galois extension containing $\mu_3$,
let $d=[K:\mathbb Q]$, and let $t$ be the number of its primes above
three.  Let $S$ be a finite set of finite primes of $K$, containing
all primes above three and stable under $\operatorname{Gal}(K/\mathbb Q)$,
and write $s=|S|-t$.  For any $v\mid3$ one has
\[
 \dim_{\mathbb F_3}\ker\left(
 H^1(G_{K,S},\mathbb F_3)\longrightarrow H^1(K_v,\mathbb F_3)
 \right)
 \ge \frac{d(t-2)}{2t}+t+s-2.
\]
In particular, the homomorphism from $G_{K_v}$ to the maximal
pro-three quotient of $G_{K,S}$ cannot be surjective if $t\ge3$,
or if $t=2$ and $s>0$.

For every such $K$ containing $\mathbb Q(\zeta_{11})$, the second
conclusion applies when $S$ contains all primes above both three and
eleven.  For every such $K$ containing $\mathbb Q(\zeta_{13})$,
the first conclusion applies even when $S$ consists only of the
primes above three.
\end{proposition}
\begin{proof}
Since $\mu_3\subset K$, the constant coefficient module $\mathbb F_3$
can be identified with $\mu_3$.  Kummer theory embeds
$\mathcal O_{K,S}^{\times}/(\mathcal O_{K,S}^{\times})^3$
in $H^1(G_{K,S},\mu_3)$.  The field $K$ is totally imaginary,
with $r_2=d/2$ complex places.  Dirichlet's unit theorem gives
$S$-unit rank $r_2-1+|S|$; the three-primary roots of unity
contribute one further dimension modulo cubes.  Hence
\[
 \dim H^1(G_{K,S},\mathbb F_3)\ge d/2+t+s.
\]
No class-number assumption is used.

Local Kummer theory identifies the target with $K_v^\times/K_v^{\times3}$.
The valuation supplies one dimension.  A sufficiently small principal
unit group is the additive group of a finite-index $\mathbb Z_3$
lattice in $K_v$, and the three-primary roots of unity supply one
additional dimension.  Thus the target has dimension
$[K_v:\mathbb Q_3]+2=d/t+2$; the equality of local degrees uses
Galoisness.  Subtracting gives the claimed lower bound.  Surjectivity
on the pro-three arithmetic source would make restriction injective
on its homomorphisms to $\mathbb F_3$, contradicting a positive bound.

There are two primes above three in $\mathbb Q(\zeta_{11})$, since
$\operatorname{ord}_{11}(3)=5$.  Every extension containing that
field has at least two such primes, while the allowed primes above
eleven give $s>0$.  Similarly
$\operatorname{ord}_{13}(3)=3$, so $\mathbb Q(\zeta_{13})$ has
four primes above three, and every containing extension has
$t\ge4$.  This proves the final assertions.
\end{proof}

\begin{remark}[What the obstruction does not say]
\leavevmode\clubpenalty=10000\relax\label{q31-rem:pro3-source-dimension-scope}\ignorespaces
This is an obstruction to the particular universal arithmetic-source
argument, not to injectivity for a specified geometric coefficient
module, and not a construction of a noncuspidal Selmer section.
A global $G_{\mathbb Q}$-equivariant cocycle that vanishes at a chosen
place also has conjugate local restrictions constrained at the other
places above three.  Joint localization or an isotypic cohomology
calculation can therefore be stronger than the single-place argument
tested here.  Compact geometric Kummer classes may also be unramified
at the exponent prime after potential good reduction, allowing a
smaller set $S$.  When $t=2$ and $s=0$, the displayed dimension bound
is zero and supplies no obstruction.
\end{remark}

\subsection{Why conjugate local generators do not suffice}

Nonzero first-cohomology classes with locally varying coboundary parameters
are standard local--global cohomology phenomena; see
\citet[\S2 and Examples~3.4--3.6, pp.~321 and 327--328]{q31-DvornicichZannier2001}.
The relative profinite formalism is developed by
\citet[\S2.1, Proposition~2.4]{q31-WilkesRelative2019}, and its extension and
projectivity interpretation by \citet{q31-WilkesRelative2025}.
The following explicit example verifies the additional generation and
invariant hypotheses which arise in the present source argument.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{q31-prop:conjugate-source-not-enough}\ignorespaces
There exist a profinite group \(\Gamma=P\rtimes\Delta\), with \(P\) a
finitely generated free pro-three group and \(|\Delta|\) prime to three,
a closed subgroup \(D\), and a finite free continuous
\(\mathbf Z_3[\Gamma]\)-module \(T\), such that:
\begin{enumerate}
\item the image of \(P\) on \(T\) is pro-three;
\item the conjugates of \(D\) generate \(\Gamma\);
\item \(T^D=0\);
\item \(H^1(\Gamma,T)\longrightarrow H^1(D,T)\) is not injective,
even after tensoring with \(\mathbf Q_3\).
\end{enumerate}
The same nonzero class restricts to zero on every conjugate of \(D\).
\end{proposition}
\begin{proof}
Index five symbols by \(i\in\mathbf Z/5\mathbf Z\). Let \(P\) be free
pro-three on \(x_i\), and let the dihedral group \(\Delta=D_{10}\) act
by its usual permutations of the symbols. Put
\[
 T=\left\{(a_i)\in\mathbf Z_3^5:\sum_i a_i=0\right\}.
\]
Let \(\Delta\) permute the coordinates. The homomorphism
\(\epsilon:P\to\mathbf Z_3\), defined by \(\epsilon(x_i)=1\), is
\(\Delta\)-invariant. Let \(g\in P\) act by \(4^{\epsilon(g)}\).
This gives a continuous action of \(\Gamma=P\rtimes\Delta\) on \(T\);
its \(P\)-image is pro-three.

Let \(\Delta_i\) be the reflection subgroup fixing \(i\), and put
\[
 D_i=\langle x_i\rangle\rtimes\Delta_i,\qquad
 b_i=5e_i-\sum_j e_j .
\]
Then \(b_i\in T^{\Delta_i}\), and \(\sigma b_i=b_{\sigma i}\).
Assigning \(x_i\) to \((3b_i,4)\) in the pro-three semidirect product
\(T\rtimes\overline{\langle4\rangle}\) gives, by freeness, a continuous
cocycle \(c:P\to T\) with \(c(x_i)=3b_i\). It is
\(\Delta\)-equivariant, so it extends to \(\Gamma\) with \(c|_\Delta=0\).

On \(D_i\), the cocycle is the coboundary of \(b_i\): it takes the value
\((4-1)b_i=3b_i\) on \(x_i\) and zero on \(\Delta_i\).
If it were a global coboundary with parameter \(b\in T\), its zero
restriction to \(\Delta\) would imply \(b\in T^\Delta=0\), a
contradiction. The same argument applies over \(\mathbf Q_3\).

Multiplication by \(4-1=3\) is injective on \(T\), so \(T^{D_i}=0\).
The subgroups \(D_i\) generate \(P\) through the \(x_i\), and generate
\(\Delta\) through the five reflections. Hence they generate \(\Gamma\).
They are conjugate under \(\Delta\). Take \(D=D_0\).
Restriction to every further \(\Gamma\)-conjugate is also zero, by
the conjugacy compatibility of restriction in cohomology.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{q31-rem:conjugate-source-scope}\ignorespaces
This is an abstract continuous group-cohomology counterexample, not an
arithmetic Selmer-section counterexample. It shows that equivariance,
generation by conjugate local subgroups, and zero local invariants do
not justify replacing a single surjective local source by its normal
closure. The local coboundary parameters still require compatibility.
\end{remark}

\begin{lemma}[A module-specific sufficient condition]
\leavevmode\clubpenalty=10000\relax\label{q31-lem:source-local-parameter}\ignorespaces
Let \(\Gamma=P\rtimes\Delta\), with \(P\) pro-three and
\(\Delta\) finite of order prime to three. Let
\(D=P_0\rtimes\Delta_0\) be a closed subgroup, where
\(\Delta_0\subset\Delta\), and suppose the \(\Delta\)-conjugates of
\(P_0\) generate \(P\). If \(T\) is finite free over \(\mathbf Z_3\)
and \(T^{P_0}=0\), there is a natural injection
\[
 \ker\!\left(H^1(\Gamma,T)\to H^1(D,T)\right)
       \hookrightarrow T^{\Delta_0}/T^\Delta.
\]
In particular equality of the two invariant lattices implies
localization injectivity.
\end{lemma}
\begin{proof}
Normalize the cocycle to vanish on \(\Delta\), using
\(H^1(\Delta,T)=0\). A local coboundary then has a unique parameter
\(b\), since \(T^{P_0}=0\), and \(b\in T^{\Delta_0}\).
Changing the normalized cocycle changes \(b\) by an element of
\(T^\Delta\). If its class in the displayed quotient is zero,
subtract that global coboundary. The cocycle now vanishes on
\(\Delta\) and \(P_0\), hence on every \(\Delta\)-conjugate of \(P_0\)
and therefore on \(\Gamma\).
\end{proof}
\subsection{The relation and character conditions for joint localization}

The preceding counterexample leaves a precise compatibility condition.
It can be expressed either through relations among local source groups
or, for abelian coefficient actions, through selected character components
of an arithmetic Galois module.

\begin{proposition}[The exact local-parameter condition]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:source-exact-relation-condition}\ignorespaces
Let \(\Gamma=P\rtimes\Delta\), where \(P\) is pro-three and
\(\Delta\) is finite of order prime to three. Let
\(D=P_0\rtimes\Delta_0\), with \(\Delta_0\subset\Delta\), be a
closed subgroup. Suppose the \(\Delta\)-conjugates of \(P_0\)
generate \(P\). Let \(T\) be a finite free continuous
\(\mathbf Z_3[\Gamma]\)-module with \(T^{P_0}=0\).

Form the free pro-three product \(F\) of copies of \(P_0\) indexed
by \(\Delta/\Delta_0\), with the action induced by the conjugation
action of \(\Delta_0\) on \(P_0\). The conjugation maps give a
surjection \(F\to P\). Put \(R=\ker(F\to P)\).
For \(b\in T^{\Delta_0}\), let \(c_b\) be the cocycle on \(F\)
whose restriction to the factor indexed by \(\sigma\Delta_0\)
is the coboundary with parameter \(\sigma b\).
Then
\begin{equation}
 \ker\!\left(H^1(\Gamma,T)\longrightarrow H^1(D,T)\right)
 \simeq
 \frac{\{b\in T^{\Delta_0}:c_b|_R=0\}}{T^\Delta}.
 \label{q31-eq:source-exact-relation-condition}
\end{equation}
\end{proposition}
\begin{proof}
The definition of \(c_b\) is independent of the chosen coset
representative because \(b\) is fixed by \(\Delta_0\).
The action of \(F\) on \(T\) factors through \(P\), whose image
is pro-three. The universal property of the free pro-three product,
applied to the cocycle graph in \(T\rtimes\rho(P)\), gives a
continuous cocycle \(c_b\). It is \(\Delta\)-equivariant.
Since \(R\) acts trivially on \(T\), its restriction to \(R\)
is a homomorphism, and it descends to \(P\) precisely when this
homomorphism is zero. In that case it extends to \(\Gamma\)
by taking value zero on \(\Delta\), and it is a coboundary
on \(D\).

Conversely, a class in the displayed kernel has a representative
vanishing on \(\Delta\), because \(|\Delta|\) is a unit in
\(\mathbf Z_3\). Its unique local coboundary parameter lies in
\(T^{\Delta_0}\); uniqueness uses \(T^{P_0}=0\).
Equivariance determines its restrictions to every factor of \(F\).
The existence of the original cocycle on \(P\) is exactly
\(c_b|_R=0\). Two normalized representatives differ by a
coboundary with parameter in \(T^\Delta\). This proves
\eqref{q31-eq:source-exact-relation-condition}.
\end{proof}

\paragraph{An arithmetic module testing only the required characters.}
The compact kernel of localization at the places over the coefficient
prime is a familiar fine-Selmer object; compare
\citet[Eq.~(1.2), author p.~2]{q31-WuthrichFineSelmer2007}.
The following formulation gives a direct character condition and
does not assert vanishing of that kernel.

\begin{proposition}[An abelian-character localization condition]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:cm-character-localization-condition}\ignorespaces
Let \(E/\mathbf Q\) be finite Galois. Let \(S\) be a finite
set of rational primes containing three and the ramification
of \(E/\mathbf Q\) and of a finite-dimensional continuous
\(\mathbf Q_3\)-representation \(V\).
Let \(E_S\) be the maximal extension of \(E\) unramified outside
the primes over \(S\). Suppose \(E_\infty\subset E_S\) is Galois
over \(\mathbf Q\), is abelian over \(E\), and trivializes
the action of \(G_E\) on \(V\). Put
\[
 H=\operatorname{Gal}(E_\infty/E),\qquad
 \Delta=\operatorname{Gal}(E/\mathbf Q).
\]
Suppose that, over a finite coefficient extension
\(\Omega/\mathbf Q_3\), the \(H\)-representation
\(V_\Omega=V\otimes_{\mathbf Q_3}\Omega\) is a direct sum
of characters, each nontrivial on \(H\) and on every local
decomposition image \(H_v\) for \(v\mid3\).

Let \(X_S^{[3]}(E_\infty)\) be the maximal abelian pro-three
quotient of \(\operatorname{Gal}(E_S/E_\infty)\) in which
the decomposition groups at every prime above three vanish.
Thus it classifies abelian pro-three extensions unramified
outside \(S\) and split at every three-adic prime.
There is a natural isomorphism
\begin{equation}
\begin{split}
 &\ker\!\left(H^1(G_{\mathbf Q,S},V)
            \longrightarrow H^1(\mathbf Q_3,V)\right)
                \otimes_{\mathbf Q_3}\Omega\\
 &\qquad\simeq
 \operatorname{Hom}^{\mathrm{cts}}_H
       \bigl(X_S^{[3]}(E_\infty),V_\Omega\bigr)^\Delta.
\end{split}
\label{q31-eq:cm-character-localization-condition}
\end{equation}
In particular only the character components which occur in
\(V_\Omega\) need to vanish.
\end{proposition}
\begin{proof}
Let \(\chi\) be one of the characters. Choose \(h\in H\)
with \(\chi(h)\ne1\). The inner action of \(h\) on continuous
group cohomology is trivial. Since \(H\) is abelian, the same
action is multiplication by \(\chi(h)\) on
\(H^j(H,\Omega(\chi))\). The scalar \(\chi(h)-1\) is invertible,
so these cohomology groups vanish for all \(j\).
Inflation--restriction therefore identifies
\[
 H^1(G_{E,S},\Omega(\chi))
 \simeq
 \operatorname{Hom}^{\mathrm{cts}}_H
 \bigl(\operatorname{Gal}(E_S/E_\infty)^{\mathrm{ab},(3)},
       \Omega(\chi)\bigr).
\]
Continuous additive images in the coefficient line are pro-three,
which explains the indicated abelian pro-three quotient.

The same argument applies locally because
\(\chi|_{H_v}\ne1\). Consequently vanishing of a local class
is equivalent to the corresponding homomorphism killing the
decomposition subgroup over that place. Summing over the
characters gives the joint-localization kernel over \(E\).

Finite-group cohomology with coefficients in \(\Omega\) vanishes
in positive degrees by averaging. Globally, inflation--restriction
through \(E/\mathbf Q\) identifies the rational cohomology
with the \(\Delta\)-invariants over \(E\). Locally, its analogous
form identifies \(H^1(\mathbf Q_3,V_\Omega)\) with the
\(\Delta\)-invariants of the product over \(v\mid3\).
Taking kernels proves \eqref{q31-eq:cm-character-localization-condition}.
The action of \(\Delta\) on the right is well defined: changing
a lift in \(\operatorname{Gal}(E_\infty/\mathbf Q)\) changes
both source and target by the same \(H\)-action.
\end{proof}

\begin{lemma}[Integral recovery from rational injectivity]
\leavevmode\clubpenalty=10000\relax\label{q31-lem:localization-integral-recovery}\ignorespaces
Let \(T\) be a stable finite free \(\mathbf Z_3\)-lattice in \(V\),
and assume \(V^{G_{\mathbf Q_3}}=0\).
If
\[
 H^1(G_{\mathbf Q,S},V)\longrightarrow H^1(\mathbf Q_3,V)
\]
is injective, then so is the corresponding map with coefficients
in \(T\).
\end{lemma}
\begin{proof}
A class in the integral kernel is zero after passing to \(V\).
The exact sequence \(0\to T\to V\to V/T\to0\) makes it the
boundary of an element of \((V/T)^{G_{\mathbf Q,S}}\).
The local boundary map from \((V/T)^{G_{\mathbf Q_3}}\) is
injective because \(V^{G_{\mathbf Q_3}}=0\).
The global invariant is also a local invariant, and its local
boundary is zero; it is therefore zero. This proves the claim.
\end{proof}

\begin{lemma}[Local nontriviality for the eleven coefficient characters]
\leavevmode\clubpenalty=10000\relax\label{q31-lem:eleven-coefficient-local-nontriviality}\ignorespaces
Let \(N_{11}\) be the geometric pro-three group of \(U_{11}\),
and put \(E=\mathbf Q(\zeta_{11})\). Over a finite splitting
coefficient field, every character in a positive ordinary
lower-central grade of \(N_{11}\) is nontrivial on
\(G_{E_v}\) for each \(v\mid3\). The same holds for every
nonzero character in a stable quotient of such a grade.
In particular these rational coefficient modules have zero
local invariants at three.
\end{lemma}
\begin{proof}
The decomposition \(J_{11}\sim A_{11}^3\times B^6\), with
\(B=\operatorname{Jac}(y^{11}=x(1-x)^2)\), reduces the
compact degree-one calculation to two CM types. The
holomorphic types are
\[
 H_A=\{1,2,3,4,5\},\qquad H_B=\{1,2,3,6,7\};
\]
equivalently the reflex types are
\[
 R_A=\{1,6,4,3,9\},\qquad R_B=\{1,6,4,2,8\}.
\]
These follow from the Fermat quotient type formula
\citep[\S2.1, author p.~5]{fer-ShuExpanded2021}.
The two Frobenius-three orbits are
\[
 C=\langle3\rangle=\{1,3,9,5,4\},\qquad -C.
\]
The intersections of \(R_A\) with these orbits have sizes
four and one; those of \(R_B\) have sizes two and three.
Multiplication by a coefficient automorphism either preserves
or exchanges the two orbits, so every conjugate type meets
both.

At the good prime three, local CM reciprocity on an open
group of principal units is the inverse reflex norm
\citep[Theorem~5.1, pp.~483--484]{fer-Lombardo2017}.
Every compact character therefore has, at every \(v\mid3\),
a nonempty set of algebraic unit exponents, all of the same
sign. The boundary characters are cyclotomic and have the
same sign. A character in a positive tensor power is a
product with nonnegative multiplicities, so its unit exponent
vector cannot be zero. Indeed, after taking the three-adic
logarithm on a sufficiently small unit group, the distinct
embeddings are linearly independent and a nonzero exponent
vector gives a nonzero linear map.

Ordinary lower-central grades are generated by brackets in
degree one, and their actions are subquotients of these tensor
powers. Coordinate-cusp differences are killed by eleven, so the
generalized-Jacobian extension splits on three-adic Tate modules,
as explained in Remark~\ref{q31-rem:boundary-finite-invariant-obstruction}.
Over the splitting coefficient field the action is therefore
diagonal, so subquotients retain only characters from that
list. This proves the claim.
\end{proof}

\begin{remark}[A degree-two boundary component]
\leavevmode\clubpenalty=10000\relax\label{q31-rem:boundary-finite-invariant-obstruction}\ignorespaces
For \(a=11\) or \(13\), put \(E=\mathbf Q(\zeta_a)\).
The boundary module of \(U_a\) has the integral decomposition
\[
 B_a\simeq\mathbf Z_3(1)^2\oplus
     \left(\operatorname{Ind}_{G_E}^{G_{\mathbf Q}}
                       \mathbf Z_3(1)\right)^3.
\]
There are three rational boundary points and three primitive
cyclotomic orbits; eliminating one rational basis vector proves
the decomposition.
Coordinate-cusp differences are killed by \(a\), so the
generalized-Jacobian extension splits on three-adic Tate modules.
Hence \(B_a\) is a summand of the geometric abelian module.
For the free geometric pro-three group, its second lower-central
grade is the exterior square of that module.

Choose a nontrivial character \(\eta\) of
\((\mathbf Z/a)^\times/\langle3\rangle\), using a coefficient
extension when necessary. Bracketing a rational boundary line
with the \(\eta\)-line in an induced summand gives
\(\Omega(2)\otimes\eta\) in the second grade.
For eleven one can take the odd quadratic character; for thirteen
the displayed quotient is \(C_4\).
The finite character \(\eta\) is trivial on the local group at
three and nontrivial globally. The square of the finite
mod-three cyclotomic character is trivial.
Thus the associated finite coefficient representation has more
local invariants than global invariants already in degree two.
An invariant-equality criterion alone cannot handle all these
grades. This does not establish a nonzero localization kernel:
the relation condition or the arithmetic character condition
must still be tested.
\end{remark}

\begin{remark}[Finite ramification and the base-exponent problem]
\leavevmode\clubpenalty=10000\relax\label{q31-rem:joint-localization-ramification-scope}\ignorespaces
The character condition concerns classes in
\(H^1(G_{\mathbf Q,S},V)\). It does not force an arbitrary
affine Selmer section to have its whole relative cocycle
unramified outside \(S\).
At a prime exponent different from three, compact
three-adic Kummer classes do not detect differences between
coordinate cusps, since those differences have order prime to
three. Compact localization and one locally cuspidal
representative therefore do not by themselves restrict boundary
ramification to one global cusp direction.

If the global abelian class is already that of one cusp,
the point-or-cusp local condition can control inertia in the
subsequent central induction. A nonzero boundary inertia vector
forces the same cusp direction; a zero vector makes the whole
inertia trivial. This is a separate step, preceding application
of a finite-ramification cohomological condition.
The propositions above consequently supply formal
module-specific conditions, not a new base-eleven or
base-thirteen pro-three cuspidality theorem.
\end{remark}

\subsection{A smaller abelian gate for two-prime mixed exponents}
\label{q31-subsec:lm-mixed-compact-gate}
\begin{theorem}[A conditional mixed-exponent criterion]
\leavevmode\clubpenalty=10000\relax\label{q31-thm:realconditionalmixedintro}\ignorespaces
Let $n=3^r q^s$, where $r,s\ge1$ and $q$ is an odd prime with
$q\ne3$. Assume $r=1$ or $q\equiv2,4,5,7\pmod9$, and put
$S=\{3,q\}$ and $J_n=\Jac(X_n)$.
Write $\Sel(T_3J_n)$ for the integral $3$-adic Selmer group, whose
local conditions are the Kummer images of $J_n(\Q_v)^{\wedge_3}$
at every finite place. Assume
\[
\ker\bigl(\Sel(T_3J_n)\longrightarrow
                 H^1(\Q_3,T_3J_n)\bigr)=0.\tag{$\mathrm C_n$}
\]
Then the point-or-cusp Selmer sections of the geometrically pro-$3$
abelian quotient of $U_n/\Q$ are exactly the three disjoint rational
cusp packets, each parametrized by $H^1(\Q,\Z_3(1))$.

More generally, let $R$ be a $G_\Q$-stable quotient of the geometric
pro-$3$ group retaining its abelianization, with finite free ordinary
lower-central factors $L_m=\gamma_mR/\gamma_{m+1}R$.
The same conclusion holds in $R$ if, for every $m\ge2$,
\[
L_m^{G_{\Q_3}}=0,\qquad
\ker\bigl(H^1(G_{\Q,S},L_m)\longrightarrow H^1(\Q_3,L_m)\bigr)=0.
\tag{$\mathrm G_m$}
\]
The conditions $(\mathrm C_n)$ and $(\mathrm G_m)$ are proved here
when $q=5$ or $7$ and $s=1$, giving the mixed families in
Theorem~\ref{thm-fermat-mixed-primary}. For the other exponents
they remain explicit hypotheses. Rank $J_n(\Q)=0$ together with
$T_3\Sha(J_n/\Q)=0$ is sufficient for $(\mathrm C_n)$.

The exponent condition is exact for the boundary localization used here.
For any odd prime $q\ne3$ and $r,s\ge1$, write the boundary Tate module
as
$B_n=\Z_3(1)[D_n(\bar\Q)]/\Z_3(1)\sum_{Q\in D_n}e_Q$.
Choose distinct rational cusps $P,Q$, eliminate $e_Q$ using the
diagonal relation, and split off $I_P=\Z_3(1)e_P$ to obtain
$B_n=I_P\oplus M_n$. Then
\[
 H^1(G_{\Q,S},M_n)\longrightarrow H^1(\Q_3,M_n)
 \text{ is injective}\quad\Longleftrightarrow\quad
 r=1\ \text{or}\ q\equiv2,4,5,7\pmod9.
\]
Failure of this cohomological injectivity does not by itself produce a
noncuspidal Selmer section.
\end{theorem}

Let $q\ne3$ be an odd prime, and let
\[
 n=3^r q^s,\qquad r,s\ge1,\qquad S=\{3,q\}.
\]
The boundary-localization range will be determined exactly below. It
includes every $3q^s$ and, for arbitrary $r$, all primes
$q\equiv2,4,5,7\pmod9$.
As before, write $X_n$ for the compact Fermat curve,
$D_n$ for its coordinate cusps, $U_n=X_n\setminus D_n$,
$J_n=\operatorname{Jac}(X_n)$, and
$N_n=\pi_1(U_{n,\overline{\mathbb Q}})^{\mathrm{pro}\text{-}3}$.
The statements below retain an explicit compact Selmer hypothesis.
It and the higher graded conditions are established for $n=5\cdot3^r$
in Theorem~\ref{thm-fermat-mixed-primary} and for $n=7\cdot3^r$
by Theorem~\ref{thm-fermat-mixed-primary} and
Proposition~\ref{prop-fermat-mixed-septic-three-class}. For other exponents
they remain explicit hypotheses.

\begin{lemma}[The abelian unit localization input]
\leavevmode\clubpenalty=10000\relax\label{q31-lem:lm-abelian-leopoldt}\ignorespaces
If $F/\mathbb Q$ is a finite abelian extension, then
\[
 \mathcal O_F^\times\widehat{\ }_3
 \longrightarrow
 \prod_{v\mid3}(F_v^\times)^{\wedge_3}
\]
is injective.
\end{lemma}
\begin{proof}
This is the abelian case of Leopoldt's theorem.
\citet[pp.~192--193, Remark~1 after Theorem~$1_p$]{q31-Brumer1968}
records the nonvanishing regulator for real abelian fields;
the unit-index assertion on p.~195 gives the CM extension.
It follows from the Baker--Brumer theorem.  We recall the application
to make its precise strength clear.  Modulo roots of unity,
the rational representation of
$G=\operatorname{Gal}(F/\mathbb Q)$ on global units contains
each relevant nontrivial even character with multiplicity
one, by Dirichlet's unit theorem.  The diagonal $3$-adic
logarithm map to $\prod_{v\mid3}F_v$ is $G$-equivariant.
A nonzero kernel after tensoring with $\mathbb Q_3$ would,
after scalar extension, contain a full character line.
That line is defined using algebraic character values,
so it would give a nonzero algebraic-coefficient relation
among the logarithms of multiplicatively independent
global units, at any fixed embedding into
$\overline{\mathbb Q}_3$.

Those logarithms are linearly independent over $\mathbb Q$:
an integral relation would make a product of independent
units a local root of unity, hence a global root of unity.
The Baker--Brumer theorem makes them independent over the
algebraic closure of $\mathbb Q$ as well, a contradiction.
This proves injectivity on the free part after tensoring
with $\mathbb Q_3$.  Any integral kernel is therefore
torsion.  The remaining finite $3$-power roots of unity
inject into every local multiplicative $3$-completion,
so the integral kernel is also zero.

The transcendence input is the Baker--Brumer theorem in
\citet[Theorem, p.~11-01; proof, pp.~11-02--11-07]{q31-Rousseau1969}.
\end{proof}

\begin{lemma}[A single prime in the real subfield]
\leavevmode\clubpenalty=10000\relax\label{q31-lem:root-real-q-units}\ignorespaces
Let $F/\mathbb Q$ be a finite abelian extension, let $F^+$ be its maximal
real subfield, and let $q\ne3$ be a rational prime having exactly one prime
in $F^+$.  Let $S_F$ consist of the primes above $3$ and $q$.  Then
\[
 H^1(G_{F,S_F},\mathbb Z_3(1))
 \longrightarrow\prod_{v\mid3}H^1(F_v,\mathbb Z_3(1))
\]
is injective.
\end{lemma}
\begin{proof}
Integral Kummer theory identifies the source with the $3$-completion
of the finitely generated $S_F$-unit group.  The inverse-limit ideal-class
term vanishes because the ideal class group is finite.  A class in the
kernel has zero valuation at every prime above $3$.  Exactness of
completion for finitely generated abelian groups places it in the
completed group $E_q(F)=\mathcal O_F[1/q]^\times\widehat{\ }_3$.

If $F$ is totally real, the unique prime $\mathfrak q\mid q$ has a
valuation $a\in\mathbb Z_3$.  The norm to $\mathbb Q$, followed by
localization at $3$ and the logarithm, gives
$f_{\mathfrak q}a\log_3(q)=0$.  Since $\log_3(q)\ne0$, $a=0$.
The class is then an ordinary unit class and abelian Leopoldt makes it
zero, including its integral torsion part.

Otherwise $F$ is a CM field.  Write $c$ for complex conjugation.
The integral projectors $(1+c)/2$ and $(1-c)/2$ split $E_q(F)$, since
$2$ is a unit in $\mathbb Z_3$.  Norm and inclusion identify the plus
part with $E_q(F^+)$: norm composed with inclusion is multiplication by two.
The localization kernel on this part is zero by the preceding real-field
argument, applied to $F^+$.  Here norm at $3$ uses all the places above
each place of $F^+$, as does the localization map in the statement.

It remains to consider the minus part.  Modulo roots of unity the minus
part of the ordinary unit group has rank zero.  Indeed, for every
ordinary unit $u$ the element $u/\bar u$ is a root of unity, by
Kronecker's theorem.  The valuation lattice at $q$ has minus rank at
most one: the unique prime of $F^+$ either stays a single prime in $F$
or splits into one conjugate pair.  The ideal class group is finite,
so the valuation image has finite index in the permitted lattice.
Consequently the minus part of $E_q(F)$ modulo finite torsion has
$\mathbb Z_3$-rank zero or one.

In the rank-one case choose a nonzero algebraic anti-invariant
$q$-unit after tensoring with $\mathbb Q$.  Concretely, if
$(a)=\mathfrak q^h$, then $u=a/\bar a$ has nonzero divisor
$h(\mathfrak q-\bar{\mathfrak q})$ and spans the required rational
line.  At every place above $3$, it is a local unit and its $3$-adic
logarithm is nonzero: a local unit with logarithm zero is a root of
unity, and an embedding of $F$ cannot turn this algebraic non-root
of unity into a root of unity.  Localization is therefore injective
on that line after tensoring with $\mathbb Q_3$.  Its integral kernel
can only be torsion.  The finite global $3$-power roots of unity inject
into local multiplicative $3$-completion.  This kills the remaining
kernel and proves the lemma.
\end{proof}

\begin{proposition}[Exact range of the two-prime boundary argument]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:root-real-boundary-range}\ignorespaces
Let $n=3^r q^s$, where $r,s\ge1$ and $q\ne3$ is an odd prime.
Choose distinct rational cusps $P,R$ and split the boundary Tate module
as $B_n=I_P\oplus M_n$ by eliminating $e_R$ from the diagonal boundary
relation. For $S=\{3,q\}$, the map
\[
 H^1(G_{\mathbb Q,S},M_n)\longrightarrow H^1(\mathbb Q_3,M_n)
\]
is injective if and only if
\[
 r=1\quad\hbox{or}\quad q\equiv2,4,5,7\pmod9.
 \tag{R}\label{q31-eq:root-real-prime-condition}
\]
\end{proposition}
\begin{proof}
The boundary consists of three copies of $\mu_n$. Removing the two
rational basis vectors gives an integral equivariant decomposition
\[
 M_n\simeq\mathbb Z_3(1)\oplus
 \bigoplus_{\substack{d\mid n\\d>1}}
 \left(\operatorname{Ind}_{G_{F_d}}^{G_{\mathbb Q}}
       \mathbb Z_3(1)\right)^{\oplus3},
 \qquad F_d=\mathbb Q(\zeta_d).
\]
No division by a Galois-group order is involved. Shapiro's lemma reduces
the question to $S$-unit localization in these fields and in $\mathbb Q$;
the local target is the product over all places above three.
Write $d=3^a q^b$.  The decomposition subgroup at $q$ is
\[
 \langle q\bmod3^a\rangle\times(\mathbb Z/q^b\mathbb Z)^\times.
\]
Its image in $\operatorname{Gal}(F_d^+/\mathbb Q)$ is the whole group
exactly when $q$ and $-1$ generate $(\mathbb Z/3^a\mathbb Z)^\times$.
For $a\le1$ this always holds.  For every $2\le a\le r$ it holds
exactly when $v_3(q^2-1)=1$, equivalently when $q\equiv2,4,5,7\pmod9$.
Under (R), every $F_d^+$ has a unique prime above $q$, so
Lemma~\ref{q31-lem:root-real-q-units} proves the desired injectivity.

Conversely suppose $r\ge2$ and $q\equiv1$ or $8\pmod9$.
Set $F=\mathbb Q(\zeta_{3^r})$ and $E=F^+$, of degree $g$.
There are $t\ge3$ primes of $E$ above $q$: its decomposition group
has index divisible by three in the cyclic real cyclotomic group.
The $q$-unit group of $E$ has rank $g-1+t$, whereas the product of
local unit groups at all its places above $3$ has $\mathbb Z_3$-rank $g$.
All $q$-units have zero $3$-valuations.  Thus the localization kernel
on their $3$-completion has rank at least $t-1>0$.
Restriction from $E$ to $F$ is injective on integral first cohomology,
because corestriction composed with restriction is multiplication by two.
The resulting nonzero kernel in $F$ occurs in the induced summands of
$M_n$ corresponding to $d=3^r$.  Hence the displayed map is not
injective.  This is a cohomological obstruction; it does not produce
a Selmer section with the additional local geometric conditions.
\end{proof}

\begin{theorem}[A compact Selmer criterion for mixed abelian cuspidality]
\leavevmode\clubpenalty=10000\relax\label{q31-thm:root-real-mixed-criterion}\ignorespaces
For $n=3^r q^s$ as above satisfying
\eqref{q31-eq:root-real-prime-condition}, suppose
\[
 \ker\!\left(
 \operatorname{Sel}(T_3J_n)
 \longrightarrow H^1(\mathbb Q_3,T_3J_n)
 \right)=0.
 \tag{$\mathrm C_n$}
\]
Then every Selmer section in the geometrically
pro-$3$ abelian quotient of $U_n/\mathbb Q$ is
globally cuspidal.  Its center and parameter are
unique.  Thus the Selmer set consists of the
three rational cusp packets, each parametrized
by $H^1(\mathbb Q,\mathbb Z_3(1))$.

A sufficient arithmetic condition for
$(\mathrm C_n)$ is rank $J_n(\mathbb Q)=0$
and $T_3\Sha(J_n/\mathbb Q)=0$.
The conjunction of these sufficient conditions is not asserted here
for any mixed-exponent Jacobian.
\end{theorem}
\begin{proof}
The compact cubic detector identifies the local
center at $3$ with one of the three rational
coordinate cusps $P$ of $X_n$: this uses only
the morphism $X_n\to X_3$ and the established
cubic Selmer input, not injectivity of a map
between geometric pro-$3$ groups.

Use a standard tangent at $P$ as origin.
The compact class $a$ of the section belongs
to $\operatorname{Sel}(T_3J_n)$ and has
$a_3=0$.  Hypothesis $(\mathrm C_n)$ gives
$a=0$ globally.

At every $p\notin S$, the pair $(X_n,D_n)$
has good reduction.  If a local representative
is a cusp $Q$, or an ordinary point reducing
to a cusp $Q$, its compact Kummer class is
that of $Q$.  In the ordinary case this uses
the pro-$p$, uniquely $3$-divisible formal
reduction kernel and the unique lift of the
finite \'etale boundary point.  Since this
class equals that of $P$, the $3$-primary
Kummer class of $Q-P$ is zero.
If $Q\ne P$, Lemma~\ref{lem-ff-exact-divisor-order}
makes its order exactly $n$, divisible by $3$;
its nonzero $3$-primary torsion component
cannot vanish in local $3$-completion.
Thus $Q=P$.

The zero compact class has a unique lift
$b\in H^1(\mathbb Q,B_n)$, because
$(T_3J_n)^{G_{\mathbb Q}}=0$.  Write
$b=(\beta,b_M)$ using the splitting of
Proposition~\ref{q31-prop:root-real-boundary-range}.
The exact local disc inertia calculation
shows that $b_M$ is unramified at every
$p\notin S$: nonzero geometric inertia
can occur only along $I_P$.
At $3$, local cuspidality at $P$ and
$(T_3J_n)^{G_{\mathbb Q_3}}=0$ give
$(b_M)_3=0$.
No unramifiedness at the bad prime $q$
is claimed or needed.
Proposition~\ref{q31-prop:root-real-boundary-range} gives
$b_M=0$ globally.

Hence the section is the cusp section
$t_{P,\beta}$.  The direct summand
$I_P\subset B_n$ and the vanishing of
compact Tate-module fixed points make
its parameter unique.  The cubic
local detector makes its center unique.
Every global cusp section is Selmer.

Finally, under the stated sufficient
arithmetic condition,
$\operatorname{Sel}(T_3J_n)$ is the finite
group $J_n(\mathbb Q)[3^\infty]$.
This group injects into local
$3$-completion at $3$, so
$(\mathrm C_n)$ follows.
\end{proof}

\begin{proposition}[The additional gates for nonabelian quotients]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:lm-real-mixed-higher-criterion}\ignorespaces
Retain \eqref{q31-eq:root-real-prime-condition} and $(\mathrm C_n)$,
and let $R$ be a
$G_{\mathbb Q}$-stable quotient of $N_n$
retaining $N_n^{\mathrm{ab}}$, with finite
free ordinary lower-central factors
$L_m(R)=\gamma_mR/\gamma_{m+1}R$.
For every $m\ge2$ assume
\[
 L_m(R)^{G_{\mathbb Q_3}}=0,\qquad
 \ker\!\left(
 H^1(G_{\mathbb Q,S},L_m(R))
 \longrightarrow H^1(\mathbb Q_3,L_m(R))
 \right)=0.
 \tag{$\mathrm G_m$}
\]
Then every Selmer section in this quotient
is globally cuspidal.  For a finite
lower-central quotient only its nonzero
grades need be checked.  For a finite-derived
quotient all its nonzero grades are involved.
These additional cohomological conditions
are not proved by the $S$-unit argument.
\end{proposition}
\begin{proof}
The preceding theorem supplies the global
abelian cusp section $t=t_{P,\beta}$.
At $3$ the full local representative is
cuspidal at $P$, with parameter $\beta_3$,
by the same abelian parameter injection.
At $p\notin S$ the compact-center argument
and local inertia formula apply.  If
$v_p(\beta)\ne0$, the full free pro-$3$
normalizer argument (as in the proof of Lemma~\ref{lem-p3-nonzero-inertia-cusp},
applied here to the free group of the mixed cover and its peripheral basis element)
makes the local
representative a cusp section conjugate
to $t_p$.  If $v_p(\beta)=0$, both
whole geometric inertias are zero.

For good $p\notin S$, positive Frobenius
weights give $L_m(R)^{G_{\mathbb Q_p}}=0$.
At $3$ the first grade fits into
\[
 0\longrightarrow B_n\longrightarrow L_1(R)
   \longrightarrow T_3J_n\longrightarrow0.
\]
The right term has no invariants by finiteness of local torsion.
After a finite extension splitting the cusps, $B_n$ is a sum
of copies of $\mathbb Z_3(1)$, with no invariants since the
extension contains only finitely many roots of unity.
Consequently $L_1(R)$ has no invariants at $3$.
For the higher grades we use $(\mathrm G_m)$.
Thus the quotient $R/\gamma_mR$ has no
fixed points under the action defined
by $t$ at the places needed here.
Inner twisting by $t$ leaves the graded
actions unchanged.

The central induction in the proof of Theorem~\ref{thm-p3-power-all-derived} therefore
makes the next difference cocycle
unramified outside $S$ and locally
a coboundary at $3$.  The original
tangent action on the grade is also
unramified outside $S$, so this
cocycle belongs to
$H^1(G_{\mathbb Q,S},L_m(R))$.
The second part of $(\mathrm G_m)$
makes it a global coboundary.
No condition is imposed on its
inertia at $q$, which is retained
inside the allowed set $S$.
The induction and compactness of
nested conjugator sets identify
the two sections in $R$.
\end{proof}

\begin{remark}[The reduction and its limits]\leavevmode\clubpenalty=10000\relax\label{q31-rem:real-mixed-criterion-limits}\ignorespaces
This proves that, for the stated two-prime
mixed exponents, compact Selmer localization
injectivity is sufficient for the complete
\emph{abelian} classification.
The boundary obstruction has been removed
by a proved integral localization theorem,
after the other local geometric conditions
restrict its support to $S$.
This does not claim that the unrestricted
relative one-place cohomology kernel is zero;
the previously exhibited nonzero classes
in that kernel need not have the support
and geometry established in this argument.

The criterion is sufficient, not asserted
necessary.  In particular, failure of
$(\mathrm C_n)$ would not construct a
noncuspidal Selmer section.
Nor does $(\mathrm C_n)$ alone prove the
full or metabelian classification: the
higher-grade conditions above remain.
This proves Theorem~\ref{q31-thm:realconditionalmixedintro}.
The proof does not transfer across a
prime-to-$3$ cover by assuming an
arithmetic splitting or a derived-quotient
embedding.
\end{remark}

\subsection{Local Brauer support at seventeen, after McCallum}
\label{q31-subsec:seventeen-local-brauer}

This subsection proves a single-primary local condition using
McCallum's cusp-disc argument.  Write $F_p:X^p+Y^p=Z^p$; for odd $p$ this is isomorphic over
$\mathbb Q$ to $X_p$ by changing the sign of $Z$.  Let $\mathcal F_p$
be its proper plane model over $\mathbb Z$. The rational boundary
$D_p(\mathbb Q)$ consists of its three rational coordinate cusps.

For a proper curve $C/\mathbb Q$ with proper model $\mathcal C$, put
\[
 \operatorname{Br}_{\{p\}}(\mathcal C)
 =\{a\in\operatorname{Br}(C):
 a_v\text{ extends over }\mathcal C_{\mathbb Z_v}
 \text{ for every finite }v\ne p,\quad a_\infty=0\}.
\]
Its local zero set consists of the $x\in C(\mathbb Q_p)$ satisfying
$\operatorname{inv}_p a(x)=0$ for every such $a$.  Evaluation outside
$p$ vanishes by properness and $\operatorname{Br}(\mathbb Z_v)=0$.
Thus this zero set contains the projection of the Brauer--Manin set,
and every rational point belongs to it
\citep[\S1, pp.~393--394]{fer-McCallum2001Brauer}.

\begin{proposition}[The regular-prime cusp residue classes]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:regular-primary-brauer-cusp-discs}\ignorespaces
Let $p>5$ be regular, meaning that the class number of
$\mathbb Q(\zeta_p)$ is prime to $p$.  In each residue class of a
rational coordinate cusp, the local zero set
$F_p(\mathbb Q_p)^{\operatorname{Br}_{\{p\}}(\mathcal F_p)[p^\infty]}$
contains just that cusp.  In particular,
\[
 F_{17}(\mathbb Q_{17})^{\operatorname{Br}_{\{17\}}(\mathcal F_{17})[17^\infty]}
       =D_{17}(\mathbb Q).
\]
\end{proposition}
\begin{proof}
We first explain the extension of McCallum's regular-prime argument
from rational points to this local zero set.  Put
$K=\mathbb Q(\zeta_p)$, let $\lambda$ be its unique prime over $p$,
and set $\pi=1-\zeta_p$ and $\Delta=\operatorname{Gal}(K/\mathbb Q)$.
Choose a wild cyclic quotient $C$ of $F_p$, with rational branch
cusps $O_0,O_1,O_\infty$, and write $A=\operatorname{Jac}(C)$.
Here wild means that, for branch exponents $a+b+c=0$,
$\gamma=a^ab^bc^c$ satisfies $\gamma^{p-1}\not\equiv1\pmod {p^2}$.
Such a quotient exists by
\citet[Lemma~9, pp.~580--581]{fer-McCallum1994}.
Use $O_0$ as Abel--Jacobi base point and write $j:C\to A$.

The regularity hypothesis supplies classes
\[
 d_k\in H^1(K,A)[\pi^k]\qquad(k\ge1)
\]
which vanish locally away from $\lambda$, satisfy
$\pi^{k-1}d_k=d_1$, and whose first member pairs nontrivially with
$(A(K_\lambda)/\pi A(K_\lambda))^\Delta$.
These are exactly the classes of
\citet[Lemma~10 and Theorem~5, pp.~581--582]{fer-McCallum1994}.
To specify where regularity is used, the construction begins with
the Kummer class of $\zeta_p$ and lifts it through
$H^1(\mathcal O_K[1/p],A[\pi^k])$.
The obstruction $H^2(\mathcal O_K[1/p],\mu_p)$ vanishes: its
Picard contribution vanishes by regularity, and its Brauer
contribution vanishes because the only allowed finite invariant
is at $\lambda$, all infinite places are complex, and the global
sum of invariants is zero.

Let $B$ be the common annihilator of these local classes in
$A(\mathbb Q_p)$:
\[
 B=\{P:\langle\operatorname{res}P,d_{k,\lambda}\rangle=0
                     \text{ for every }k\ge1\}.
\]
The classes $d_k$ are $p$-primary, because $p$ is a unit times
$\pi^{p-1}$. The canonical principal polarization of $A$, defined
 over $\Q$, identifies these with classes for the dual abelian variety.
The global classes $e_k=\operatorname{cor}_{K/\mathbb Q}d_k$
vanish at every place other than $p$.  Compatibility of the Tate
pairing with restriction and corestriction gives
\[
 \langle P,e_{k,p}\rangle_{\mathbb Q_p}
       =\langle\operatorname{res}P,d_{k,\lambda}\rangle_{K_\lambda}.
\]
There is no degree factor in this identity.  The relation between
the Tate pairing and Brauer evaluation, including the choice of
representatives with zero evaluations away from $p$, is
\citet[pp.~396--397, Lemma~1 and equation~(5)]{fer-McCallum2001Brauer}.
Normalize the Brauer representative $a_k$ of $e_k$ by
$a_k(O_0)=0$. The rational base point splits the constants in
$\operatorname{Br}(C)$, and Hochschild--Serre identifies its quotient
by constants with $H^1(\Q,A)$. If $p^me_k=0$, then $p^ma_k$ is
constant and evaluates to zero at $O_0$, so $p^ma_k=0$. At every
$v\ne p$, the vanishing of $e_{k,v}$ makes $a_{k,v}$ constant;
normalization makes it the zero class. Thus these are genuinely
$p$-primary supported Brauer classes, not merely primary modulo constants.
It follows that
\begin{equation}\label{q31-eq:regular-supported-local-annihilator}
 j\bigl(C(\mathbb Q_p)^{\operatorname{Br}_{\{p\}}(\mathcal C)[p^\infty]}\bigr)
       \subset B.
\end{equation}
The quotient map extends to proper models away from $p$, so Brauer
functoriality applies to it as in that paper's equation~(3).

Consider the natural map
\[
 \chi:A(\mathbb Q_p)/pA(\mathbb Q_p)
                \longrightarrow A(K_\lambda)/\pi A(K_\lambda).
\]
Its image is the one-dimensional $\Delta$-invariant subspace,
and it is nonzero
\citep[Corollary~2 and Proposition~5, pp.~574--575]{fer-McCallum1994}.
We claim that the saturation $B^{\mathrm{sat}}$ lies in
$\ker\chi$.  If $rP\in B$ for a nonzero integer $r$, set
$t=v_\pi(r)$ and pair $rP$ with $d_{t+1,\lambda}$.
Writing $r=\pi^tu$ and moving the endomorphism across the pairing
reduces the result to a nonzero scalar multiple of the pairing
of $\chi(P)$ with $d_{1,\lambda}$.  Indeed the Rosati dual of
$\pi$ is a unit times $\pi$, and every unit multiplier reduces
modulo $\pi$ to a scalar in $\mathbb F_p$.
Since $P$ is fixed by $\Delta$, its class remains in the invariant
line.  The nontrivial pairing on that line forces $\chi(P)=0$.
This is the algebra in
\citet[Theorem~3, pp.~575--576]{fer-McCallum1994}; equation~\eqref{q31-eq:regular-supported-local-annihilator}
replaces the rational-point reciprocity condition in its proof.

Here $B$ is closed.  After quotienting torsion, $A(\mathbb Q_p)$
is a free $\mathbb Z_p$-module of rank $g=\dim A$, and the
saturation of a closed submodule is again closed.  Since
$B^{\mathrm{sat}}\bmod p\subset\ker\chi$, elementary lattice
linear algebra gives a saturated subgroup $M$ containing
$B^{\mathrm{sat}}$, with $M/A(\mathbb Q_p)_{\mathrm{tors}}$
of rank $g-1$ and image modulo $p$ equal to $\ker\chi$.
For example, extend a basis of the saturated submodule to a
basis of the free module and lift the nonzero functional
$\chi$ on the resulting quotient.

The logarithmic pairing with invariant differentials has torsion
kernel on the left.  Its annihilator of $M$ is a line; choose
a primitive element $\eta$ in the integral N\'eron-differential
lattice on this line and put $\omega=j^*\eta$.
The integral pairing and the identification of N\'eron and
dualizing differential lattices are
\citet[Propositions~2, 3 and~7, pp.~569--570, 578]{fer-McCallum1994}.
Thus the nonzero reduction of $\omega$ belongs to the subspace
$V$ annihilating $\ker\chi$ in that paper.  By its
Theorem~4, p.~579, no nonzero member of $V$ vanishes at all
three branch cusps.

The Coleman integral $\lambda_\omega$, normalized at $O_0$,
vanishes on $j^{-1}(B)$ and hence on the local Brauer zero set.
It vanishes at all three rational branch cusps because their
Abel--Jacobi differences are torsion.  At a branch cusp where
the reduced differential is nonzero, the integral has at most
one zero in that residue disc by
\citet[Lemma~7, pp.~579--580]{fer-McCallum1994}.
Consequently that cusp is the only point of the local Brauer
zero set in its disc.

The quotient $F_p\to C$ is injective on $\mathbb Q_p$-points:
the quotient coordinates determine the $p$th powers of the
Fermat coordinates, and $\mu_p(\mathbb Q_p)=\{1\}$.
The three cusp residue classes map to the three branch cusp
classes, as follows from the same explicit formulas used in
\citet[Lemma~8, p.~580]{fer-McCallum1994}.
Therefore one coordinate-cusp disc on $F_p$ contains just its
cusp in the Brauer zero set.  Rational coordinate permutations,
with the signs appropriate to $X^p+Y^p=Z^p$, preserve the
model away from $p$ and permute the three cusps transitively.
They preserve the local Brauer zero set, proving the first
assertion for all three discs.

For $p=17$, regularity follows directly from Kummer's criterion,
in the full-class-number form of
\citet[Theorem~5.34, p.~78]{q31-Washington1982}.  The relevant
Bernoulli numbers, in increasing even degree, are
\[
 B_2,B_4,B_6,B_8,B_{10},B_{12},B_{14}
 =\frac16,-\frac1{30},\frac1{42},-\frac1{30},
   \frac5{66},-\frac{691}{2730},\frac76.
\]
None has numerator divisible by seventeen.  The wild quotient can be taken to be
$y^{17}=x(1-x)$: here $\gamma=1/4$ and
$4^{16}\equiv154\not\equiv1\pmod {289}$.

It remains to exclude other residue classes.  A primitive
integral point with three unit coordinates would give
$x^{17}+y^{17}=1$ with $x+y\equiv1\pmod {17}$.
Seventeenth powers modulo $289$ depend only on residues
modulo $17$.  For residues $a=0,\ldots,16$, the errors
$a^{17}+((1-a)\bmod17)^{17}-1$ modulo $289$ are, in order,
\[
 \begin{gathered}
 0,0,153,68,102,119,170,34,34,\\
 68,34,34,170,119,102,68,153.
 \end{gathered}
\]
Only $a=0,1$ give zero.  Thus every $\mathbb Q_{17}$-point
reduces to a coordinate cusp.  The first assertion now gives
the stated equality.
\end{proof}

\begin{lemma}[Finite-primary reciprocity]\leavevmode\clubpenalty=10000\relax\label{q31-lem:finite-primary-reciprocity}\ignorespaces
Let $p$ be an odd prime, let $A/k$ be an abelian variety over a number
field, and let $z\in H^1(k,T_pA)$ have local Kummer representatives
$P_v\in A(k_v)^{\wedge_p}$. For every
$d\in H^1(k,A^\vee)[p^\infty]$,
\[
 \sum_v\langle P_v,d_v\rangle_v=0.
\]
In particular a class supported at one place pairs to zero there.
\end{lemma}
\begin{proof}
Choose $m$ with $p^md=0$. The Kummer sequence supplies a global
lift $b\in H^1(k,A^\vee[p^m])$ of $d$. Reduction of $z$ gives
$z_m\in H^1(k,A[p^m])$. Their Weil cup product lies in
$H^2(k,\mu_{p^m})=\operatorname{Br}(k)[p^m]$.
Its local invariant is, up to one fixed sign convention,
$\langle P_v,d_v\rangle_v$ by the finite Kummer diagram of
\citet[Theorem~I.3.2, Corollary~I.3.4 and Remark~I.3.5,
pp.~41--44]{fer-MilneADT2006}. Global Brauer reciprocity makes
its finite invariant sum zero; equivalently use that source's
Theorem~I.4.10(b), pp.~56--57, with all places and
$M=A[p^m]$, whose Cartier dual is $A^\vee[p^m]$.
These statements include the residue-characteristic-$p$ place.
The real-place terms vanish because $p$ is odd.
Where $d_v=0$ the pairing is zero even if $b_v$ is a nonzero
Kummer class. This finite-level argument needs no inverse-limit
duality theorem and no finiteness assumption on $\Sha$.
\end{proof}

\begin{proposition}[A sufficient criterion allowing positive rank]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:positive-rank-split-prime-criterion}\ignorespaces
Let $X/\mathbb Q$ be a smooth proper curve of genus at least
one, with rational base point $O$.  Let $f:X\to A$ be a
morphism to an abelian variety and $Z\subset X$ a finite
$\mathbb Q$-subscheme.  Suppose that there is a finite
Galois extension $L/\mathbb Q$ such that, for all but finitely
many rational primes $\ell$ split completely in $L$,
\[
 T_\ell\Sha(A/\mathbb Q)=0
\]
and
\[
 \{x\in X(\mathbb Q_\ell):
   \log_\ell(f(x)-f(O))\in
   \operatorname{span}_{\mathbb Q_\ell}
                         \log_\ell A(\mathbb Q)\}
                 \subset Z(\mathbb Q_\ell).
\]
Then
$X(\mathbb A_{\mathbb Q})_\bullet^{f\text{-}\mathrm{ab}}
=X(\mathbb Q)\subset Z(\mathbb Q)$.
\end{proposition}
\begin{proof}
The image in $A$ of a finite-descent adelic point has a
compatible compact $\ell$-adic Selmer class.  The inverse-limit
Kummer sequence and the vanishing of $T_\ell\Sha$ identify
that class with an element of $A(\mathbb Q)^{\wedge_\ell}$.
Its logarithm at $\ell$ lies in the stated rational
Mordell--Weil span.  The local hypothesis therefore places
$x_\ell$ in $Z(\mathbb Q_\ell)$ at every such split prime.

After base change to $L$, the degree-one primes have density
one; outside the ramified primes they lie above precisely
the rational primes splitting completely in $L$.
\citet[Theorem~8.2, pp.~383--384]{sel-Stoll2007} makes the
modified adelic point diagonal in $Z(L)$.  Compatibility
with the original $\mathbb Q$-adeles makes this point
$\mathbb Q$-rational: at a split prime, all its conjugate
components equal the same original local point.
Applying the same theorem over $\mathbb Q$ to this rational
singleton recovers the real components as well. Rational points
survive finite abelian descent and $Z$ is a subscheme of $X$, so
the inclusion is exactly the stated equality. Thus the conclusion
concerns the full modified adelic set, proving
Proposition~\ref{q31-prop:positive-rank-split-prime-criterion}.
\end{proof}

The local hypothesis of this criterion has not been proved
at a density-one set of split primes for $X_{17}$.
Proposition~\ref{q31-prop:regular-primary-brauer-cusp-discs} determines
the component at seventeen, while
Proposition~\ref{q31-prop:lm-seventeen-obstruction} excludes
the method requiring a nonzero central value. On the rank hypothesis of
Corollary~\ref{q31-cor:seventeen-no-rankzero-quotient} there
is no positive-dimensional rank-zero abelian quotient at all.

\subsection{Nekov\'a\v r's third CM alternative and the cubic twists at thirteen}

Let $F$ be totally real and let $f$ be a parallel-weight-two CM
Hilbert eigenform.  Write $L^+$ and $L'$ for the real coefficient
field and its CM quadratic extension in
\citet[Appendix~B.6]{fer-Nekovar2012}. We use the comparison in
\cite[\S10.4, pp.~58--59 and Proposition~19.12, p.~159]{q31-FermatQuotientsAI2026}.

\begin{lemma}[The split-coefficient condition is sufficient]
\leavevmode\clubpenalty=10000\relax\label{q31-lem:thirteen-split-coefficient}\ignorespaces
Suppose that a rational prime $\ell$ splits completely in a
finite Galois extension containing $L'$.  Then the Galois-element
conditions (A1)--(A2) of that paper hold at every coefficient
prime above $\ell$.  In particular, after restriction to the
field trivializing the finite central character and the CM
quadratic extension, the two one-dimensional characters have
independent infinite images in the sense required by
Theorem B$'$(c2).
\end{lemma}
\begin{proof}
Proposition B.6.5(6), printed p.~664, applies because the real
coefficient completion is $\mathbb Q_\ell$ and its prime splits
in $L'/L^+$.  Proposition B.6.5(2) identifies the resulting
condition with the infinitude of $\psi_2(\ker\psi_1)$.
The proof on p.~665 is also explicit.  Dependence would force
powers of both characters to be powers of the cyclotomic
character.  Conjugacy exchanges them, so their exponents are
equal.  The cyclotomic exponent has odd weight; a potentially
crystalline character cannot then have the required half-integral
Hodge--Tate weight.  This proves the stated independence.
\end{proof}

This lemma removes character independence as an obstruction at
completely split coefficient primes.  It does not remove the
separate hypothesis $f\in S_2(\mathfrak n,1)$ in Theorems B and
B$'$ (printed p.~593).

For the exponent-thirteen factor, put
$L=\mathbb Q(\zeta_{13})$, $H=\langle3\rangle$, and
$K_0=L^H$.  Its maximal real subfield is
$F_0=\mathbb Q(\sqrt{13})$.
Let $B$ be the genus-two quotient used in the exponent-thirteen
calculation and let $\chi$ be the cubic Dirichlet character
with $\chi(2)=\zeta_3$.  The already established decomposition is
\[
 V_\ell P_{13}\simeq
 (V_\ell\operatorname{Jac}(B)\otimes\chi)
 \oplus
 (V_\ell\operatorname{Jac}(B)\otimes\chi^2).
\]
All finite coefficient extensions implicit in this display are
understood.  Over $F_0$, the real multiplication on
$\operatorname{Jac}(B)$ yields two-dimensional constituents
$W$ with determinant the cyclotomic character.  One may see this
directly from the polarization: the Rosati-fixed real
multiplication field acts self-adjointly, and the alternating
pairing on each constituent has cyclotomic similitude.
Consequently
\[
 \det(W\otimes\chi^j)=\chi_{\ell}\chi^{2j},
 \qquad j=1,2.
\]
The cubic character remains nontrivial on $G_{F_0}$, since its
real cubic field is disjoint from the quadratic field $F_0$.
Thus the corresponding Hilbert forms have nontrivial cubic
nebentypus.  Extending their coefficient fields, including
choosing completely split coefficient primes, does not change
this determinant character.

\begin{proposition}[Exact limit of this application]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:thirteen-nebentypus-gate}\ignorespaces
At primes as in Lemma~\ref{q31-lem:thirteen-split-coefficient}
the cubic twists satisfy (A1)--(A2). Theorems
B and B$'$ of Nekov\'a\v r (2012) do not apply directly to those
twists, because their nebentypus is nontrivial.
The elementary substitutions into Theorem A described below
do not repair this missing hypothesis.
\end{proposition}
\begin{proof}
The determinant calculation gives the obstruction to B and B$'$.
Theorem A, printed p.~592, also requires (A3), nontrivial action
on the auxiliary quadratic field. It permits a nontrivial nebentypus
$\omega$, but requires an auxiliary CM quadratic extension
$K/F_0$ and a finite-order character $\theta$ with
\[
 \theta|_{\mathbb A_{F_0}^{\times}}\,\omega=1;
 \tag{*}
\]
its conclusion concerns the representation twisted by $\theta$
over $K$.  Taking $\theta=1$ leaves the desired representation
unchanged but violates (*) for the cubic twists.

More generally, start with the untwisted form $f_0$, replace it
by $f_0\otimes\chi^a$, and choose
$\theta=\chi^b\circ N_{K/F_0}$.  On the base ideles the norm is
squaring, so (*) is $\chi^{2(a+b)}=1$.  Since $\chi$ has order
three, this forces $a+b=0$ modulo three.  The resulting
representation over $K$ is untwisted, and hence is not either
of the two required cubic constituents.  Taking the auxiliary
CM field equal to the CM field of $f_0$ also violates the
explicit CM-field exclusion in Theorem A.

Finally, base change to the real cubic extension which kills
$\chi$ does not give a rank-zero untwisted problem: its cyclic
base-change $L$-function includes the untwisted
$\operatorname{Jac}(B)$ factor, and that variety already has
a non-torsion rational point.  In particular the entire
base-changed representation cannot have zero finite Selmer
group.  One would still have to isolate and control the
nontrivial cubic isotypic components; Theorem B applied to the
whole base change does not do this.
\end{proof}

This calculation concerns the precise scope of Nekov\'a\v r's
theorems, not a failure of the Tate--Shafarevich conclusion.
Proposition~\ref{prop-fermat-thirteen-thirteen-split-prime}
treats the two CM constituents directly. It proves the needed
vanishing for almost all primes splitting completely in
$K_0\mathbb Q(\zeta_3)$.

\subsection{The small-prime hypothesis in the exponent-thirteen argument}
\label{q31-subsec:thirteen-small-prime-gate}

Let $A_B$ be the genus-two Jacobian in the exponent-thirteen
decomposition, let $\chi$ be a cubic Dirichlet character modulo
thirteen, and put $\mathcal O=\mathbb Z_3[\zeta_3]$ with maximal
ideal $\mathfrak m=(1-\zeta_3)$.  The large split-prime argument
does not apply at three merely because three splits in the quartic
CM field.

\begin{proposition}[A small-prime hypothesis obstruction]
\leavevmode\clubpenalty=10000\relax\label{q31-prop:thirteen-small-prime-mr}\ignorespaces
For $a=1,2$, the natural lattice
\[
 T=(T_3A_B\otimes_{\mathbb Z_3}\mathcal O)\otimes\chi^a
\]
does not satisfy hypothesis (H.4) of
\citet[\S3.5, p.~27]{fer-MazurRubin2004}.  The same holds for its
dual and for every integral Tate twist of either lattice.
This is a limitation on that theorem's hypotheses, not a
nonvanishing statement for any Selmer group.
\end{proposition}
\begin{proof}
The residue field of $\mathcal O$ is $\mathbb F_3$, and the
cubic character becomes trivial modulo $\mathfrak m$.  Consequently
$T/\mathfrak mT\simeq A_B[3]$ as $\mathbb F_3[G_{\mathbb Q}]$-modules.
The principal polarization of the Jacobian gives a perfect
Galois-equivariant alternating Weil pairing
\[
 A_B[3]\times A_B[3]\longrightarrow\mu_3.
\]
It identifies this residual module with its Cartier dual and
therefore gives a nonzero element of
\[
 \operatorname{Hom}_{\mathbb F_3[G_{\mathbb Q}]}
       (T/\mathfrak mT,T^*[\mathfrak m]).
\]
Thus (H.4a) fails.  The alternative (H.4b) requires $p>4$, so
it fails at $p=3$ as well.

The mod-three cyclotomic character has order two.  Multiplying
a residual representation by any of its powers preserves
Cartier self-duality, since the square of the twisting character
is one.  Moreover the ordinary dual of $A_B[3]$ is its
cyclotomic twist.  This proves the assertion for duals and
integral Tate twists.
\end{proof}

The proposition concerns the displayed natural lattices.  It does
not assert that every stable lattice in the rational representation
has the same extension structure.  It does show why the verified
large-prime proof cannot simply be specialized to three.  A
different small-prime argument, or a theorem with different
hypotheses, would be needed to obtain the missing three-primary
Selmer input by this route.

\subsection{A limitation of the auxiliary level-twenty-seven Kummer condition}
\label{q31-subsec:auxiliary-level27-kummer}

One possible auxiliary test uses a rational three-torsion family
and the rank-zero curve \(X_0(27)\). The following explicit
calculation shows that its integral three-adic Kummer condition
fails to distinguish the boundary at infinity from either rational
modular cusp class, on a positive-density set of good primes.
The conclusion concerns this auxiliary condition; it supplies no
global Selmer counterexample and does not decide the full compact
Fermat point-map fibre discussed above.

Write
\[
 C=X_0(27):\quad y^2+y=x^3-7,\qquad
 h=-3+\frac{y+5}{x},\qquad
 \lambda=\left(\frac{h}{h+9}\right)^3.
\]
The model and the map \(h:C\to X_0(9)\) are given in
\cite[proof of Proposition 24, p.~18 of the 2020 author version]{q31-BourdonGillRouseWatson2024}.
Their displayed \(j\)-map, followed by direct substitution, gives
\[
 j=\frac{(h+9)^3(h^3+243h^2+2187h+6561)^3}
          {h^9(h^2+9h+27)}
   =\frac{27(9-8\lambda)^3}{\lambda^3(1-\lambda)}.
\]
Thus this is the relevant level-\(27\) cover for the family
\[
 \mathcal E_\lambda:\quad
 Y^2+XY+\frac{\lambda}{27}Y=X^3.
\]
This rational \(3\)-torsion family is recalled in
\cite[\S2.3, (2.3.3) and Lemma 2.3.5, p.~7]{q31-FreiHonigsVoight2025}.
Its marked point \((0,0)\) fixes a vector modulo three, while the
geometric determinant is one. Thus the residual geometric image
is contained in the unipotent group of order three. The higher
congruence kernel is pro-\(3\), so the entire geometric Tate image
is pro-\(3\). This makes the family available on the geometric
pro-\(3\) quotient, but does not make its auxiliary Kummer condition
separate the boundary points.
Let \(O\) be the origin of \(C\), and put \(T=(3,4)\).
These are rational modular cusps, with \(\lambda(O)=1\) and
\(\lambda(T)=0\). The third rational point \((3,-5)\) is
noncuspidal: it has \(\lambda=-1/8\) and \(j=-12288000\).
The distinction between the two rational modular cusps and the
rational noncuspidal self-point is recorded by
\citet[\S6.2, p.~17 of the 17 March 2008 author version]{q31-WuthrichSelfPoints2009}.
Put \(D_\infty=\lambda^{-1}(\infty)\).
For \(q\ne3\), write
\[
 \kappa_q:C(\Q_q)\longrightarrow H^1(\Q_q,T_3C)
\]
for the integral \(3\)-adic Kummer map based at \(O\).

\begin{lemma}[Failure of auxiliary Kummer separation]
\leavevmode\clubpenalty=10000\relax\label{q31-lem:auxiliary-level27-kummer-failure}\ignorespaces
For each \(A\in\{O,T\}\), there is a positive-density set of rational
primes \(q\ne3\) for which some \(R_q\in D_\infty(\Q_q)\) satisfies
\[
 \kappa_q(R_q)=\kappa_q(A).
\]
The equality also holds on a \(q\)-adic neighborhood of \(R_q\) in
\(C(\Q_q)\). Explicit witnessing primes are \(q=17\) for \(A=O\)
and \(q=71\) for \(A=T\).
\end{lemma}

\begin{proof}
The discriminant of \(C\) is \(-3^9\), so \(C\) has good reduction at
every \(q\ne3\). Its reduction kernel is a pro-\(q\) group on which
multiplication by \(3\) is an automorphism. Consequently
\[
 C(\Q_q)^{\wedge3}\simeq C(\F_q)^{\wedge3},
\]
and equality of the \(3\)-primary reduction classes is equivalent to
equality under \(\kappa_q\).

Substitution of \(y=x(h+3)-5\) in the equation of \(C\) gives
\[
 F(x,h)=x^3-(h+3)^2x^2+(9h+27)x-27=0.
\]
The fibre \(D_\infty\) is \(h=-9\); hence its points have
\begin{equation}\label{q31-eq:auxiliary-level27-fibre}
 f(x)=x^3-36x^2-54x-27=0,\qquad y=-6x-5.
\end{equation}
Here \(\operatorname{disc}(f)=-3^{13}\).
Modulo \(17\), equation~\eqref{q31-eq:auxiliary-level27-fibre} has the point
\[
 \overline R=(12,8).
\]
It is nonzero \(2\)-torsion, since \(2\cdot8+1=0\) in \(\F_{17}\).
Also \(f'(12)=7\pmod {17}\). Hensel's lemma therefore supplies a
point \(R_{17}\in D_\infty(\Q_{17})\) reducing to \(\overline R\).
Its \(3\)-primary reduction class is zero, proving the claim for
\(A=O\) at \(17\).

Modulo \(71\), the point \(\overline R=(69,7)\) belongs to~\eqref{q31-eq:auxiliary-level27-fibre}, and
\(f'(69)=31\pmod {71}\). With \(\overline D=\overline R-\overline T\),
the group law gives
\[
 \overline D=(36,69),\quad
 2\overline D=(39,55),\quad
 4\overline D=(38,35),\quad
 8\overline D=O.
\]
Thus the Hensel lift \(R_{71}\in D_\infty(\Q_{71})\) has the same
\(3\)-adic Kummer class as \(T\). Constancy on the corresponding
residue neighborhoods follows from the reduction comparison.

We give the finite-extension argument for positive density explicitly.
Fix one of these pairs \((q_0,A)\), and choose the algebraic point
\(R\) of~\eqref{q31-eq:auxiliary-level27-fibre} with the specified embedding into \(\Q_{q_0}\).
Set \(K=\Q(R)\). Since \(f\) is monic with discriminant a power of
\(3\), \(K\) is unramified away from \(3\).
The point \(R-A\) is divisible by \(9\) in \(C(\Q_{q_0})\):
its reduction has order dividing \(8\), and multiplication by \(9\)
is an automorphism on the reduction kernel. Choose an algebraic
point \(B\), embedded in \(\Q_{q_0}\), such that
\begin{equation}\label{q31-eq:auxiliary-level27-division}
 [9]B=R-A.
\end{equation}
Let \(L/\Q\) be a finite Galois extension containing
\(K\), the coordinates of \(B\), \(C[9]\), and \(\mu_{27}\).
It may be chosen unramified away from \(3\). Indeed, \(C\) is an
abelian scheme away from \(3\), every \(K\)-point extends there by
properness, and multiplication by \(9\) is finite \'etale there.
Adjoining the finite \'etale fibre above \(R-A\), taking its Galois
closure, and adjoining \(\mu_{27}\) introduce no ramification
away from \(3\).

Choose a prime of \(L\) above \(q_0\), and let \(\sigma\) be its
arithmetic Frobenius. Since the chosen \(R\) and \(B\) are
\(\Q_{q_0}\)-rational, \(\sigma\) fixes both. Its action on
\(\mu_{27}\) is the \(17\)-th power: both \(17\) and \(71\) are
\(17\pmod {27}\).
Chebotarev's theorem
\cite[Chapter I, \S2.2, pp.~I-7--I-8]{q31-Serre1989}
gives a positive-density set of primes whose Frobenius class in
\(\operatorname{Gal}(L/\Q)\) is the class of \(\sigma\).
For each such \(q\), choose a prime above \(q\) with Frobenius
exactly \(\sigma\). The extension is unramified, so its decomposition
group is generated by \(\sigma\). Therefore \(R\) and \(B\) give
points in \(C(\Q_q)\), and~\eqref{q31-eq:auxiliary-level27-division} holds there. Moreover
\begin{equation}\label{q31-eq:auxiliary-level27-congruence}
 q\equiv17\pmod {27}.
\end{equation}

For \(q\equiv2\pmod3\), cubing is a bijection on \(\F_q\).
For each \(y\in\F_q\), the equation \(x^3=y^2+y+7\) has exactly one
solution, whence \(\#C(\F_q)=q+1\).
By~\eqref{q31-eq:auxiliary-level27-congruence}, the \(3\)-primary subgroup has order exactly \(9\).
Equation~\eqref{q31-eq:auxiliary-level27-division} consequently makes the \(3\)-primary reduction class
of \(R-A\) zero. The good-reduction comparison proves the required
Kummer equality for every prime in this positive-density set.
\end{proof}

\begin{remark}[Local Fermat points and the remaining scope]
\leavevmode\clubpenalty=10000\relax\label{q31-rem:auxiliary-level27-local-fermat}\ignorespaces
These collisions persist on actual local points of the level cover of
\(U_a\), for \(a=5\) or \(7\).
At any of the preceding primes \(q\ne a\), take \(w=q^{-m}\) with
\(m\ge1\), and set
\[
 \lambda=w^{3a},\qquad
 h=\frac{9w^a}{1-w^a}.
\]
As \(m\) increases, \(h\) approaches \(-9\).
Since \(f'\) is a unit at the chosen residue root, the implicit
function theorem gives a point of \(C(\Q_q)\) near \(R_q\) with
this value of \(h\). Its Kummer class remains that of \(A\).
At the same time,
\[
 x_F=w^3,\qquad
 y_F=-w^3(1-w^{-3a})^{1/a}
\]
are defined over \(\Q_q\) by Hensel's lemma and satisfy
\(x_F^a+y_F^a=1\), hence give the points
\([x_F:y_F:-1]\) of the all-plus model of \(U_a\).
They reduce to the coordinate cusp \((1:-1:0)\), where
\(\lambda=\infty\).
The modular point supplies the cyclic level-\(27\) subgroup for
\(\mathcal E_\lambda\); away from the exceptional \(j\)-values,
quadratic twisting does not change the field of definition of such
a subgroup.

Thus the auxiliary \(X_0(27)\) Kummer condition does not separate
this boundary from either rational cusp class, even after deleting
a finite set of primes. This is a calculation about that condition
only. It does not construct a global Selmer section, and it does
not identify the full compact pro-$3$ section of \(X_a\) at this
boundary with the prescribed rational cusp. The latter finite-field
fibre condition remains an additional, unresolved requirement.
\end{remark}

\subsection{A density-one Tate-module hypothesis suffices for descent}
\label{q31-subsec:lm-density-one-transfer}

\begin{theorem}[Density-one transfer criterion]
\leavevmode\clubpenalty=10000\relax\label{q31-thm:lm-density-one-transfer}\ignorespaces
Let $k$ be a number field, let $X/k$ be a smooth proper
geometrically connected curve, and let $f:X\to A$ be a
nonconstant morphism to an abelian variety.  Suppose that
\begin{enumerate}
\item $A(k)$ is finite;
\item the geometric curve $f(X)_{\overline k}$ is not a
translate of an elliptic subvariety by a torsion point;
\item for a set $S$ of rational primes of Dirichlet density one,
\[
 T_\ell\operatorname{Sha}(A/k)=0\qquad(\ell\in S).
\]
\end{enumerate}
Then
\[
 X(\mathbb A_k)_\bullet^{\mathrm{f\text{-}ab}}=X(k).
\]
One may replace condition~\textup{(3)} by the requirement that
the set of finite places $v$ of $k$ for which
$T_{\operatorname{char}(\kappa(v))}\operatorname{Sha}(A/k)=0$
has density one.
\end{theorem}
\begin{proof}
Let $x=(x_v)$ survive finite abelian descent on $X$.  By
functoriality, $f(x)$ survives finite abelian descent on $A$.
For every rational prime $\ell$, its componentwise
$\ell$-adic Kummer image is therefore induced by an element
of $\operatorname{Sel}(T_\ell A)$.  This also follows directly
by pulling back the multiplication-by-$\ell^r$ torsors and
taking a compatible inverse limit of their finite Selmer sets.

For $\ell\in S$, the exact sequence
\[
 0\longrightarrow A(k)^{\wedge_\ell}
 \longrightarrow\operatorname{Sel}(T_\ell A)
 \longrightarrow T_\ell\operatorname{Sha}(A/k)
 \longrightarrow0
\]
shows that this class comes from some
$a_\ell\in A(k)[\ell^\infty]$.  Let $v\mid\ell$.
The difference $f(x_v)-a_\ell$ has zero $\ell$-adic Kummer
class in $A(k_v)$.  The compact abelian $\ell$-adic Lie group
$A(k_v)$ has finite prime-to-$\ell$ torsion as the kernel of
its pro-$\ell$ completion.  Thus $f(x_v)$ is torsion.
Neither this step nor the completion statement requires good
reduction at $v$.

By Manin--Mumford and condition~\textup{(2)}, the set
\[
 f(X)(\overline k)\cap A(\overline k)_{\mathrm{tors}}
\]
is finite.  It is Galois stable.  Its inverse image under the
nonconstant map $f$ is therefore a finite reduced closed
$k$-subscheme $Z\subset X$.  The previous paragraph says
$x_v\in Z(k_v)$ at every $v$ above a prime in $S$.
These places have density one: places of residue degree
greater than one have density zero, and the omitted rational
primes have density zero with at most $[k:\mathbb Q]$ places
above each.

The existence of the nonconstant map to an abelian variety
implies $g(X)\ge1$.  Stoll's Theorem~8.2 therefore applies
to $Z$ and gives $x\in Z(k)$.  Conversely, every rational
point maps to the finite, hence torsion, group $A(k)$, so
$Z(k)=X(k)$.  Rational points survive every finite abelian
descent, proving the equality.
\end{proof}

\begin{remark}[Geometric and arithmetic scope]
\leavevmode\clubpenalty=10000\relax\label{q31-rem:lm-density-one-scope}\ignorespaces
A sufficient condition for \textup{(2)} is
$\dim A\ge2$ and surjectivity of the induced homomorphism
$\operatorname{Jac}(X)\to A$.  Indeed, if the image were an
elliptic translate, its differences would generate only that
elliptic subvariety.  Genus $g(X)\ge2$ alone is insufficient:
a higher-genus curve may admit a nonconstant map to an
elliptic curve.  The theorem weakens the required
Tate-module vanishing from every rational prime to a
density-one set; it does not prove that hypothesis for any
new abelian variety.  A positive-density set of primes is
not substituted for density one in this argument.
\end{remark}

The exact finite-support input is
\citet[Theorem~8.2, pp.~383--384]{sel-Stoll2007}.  Its density-one formulation
is preserved by the 29 March 2017 erratum \cite{fer-StollErrata2017}; \S3 of the erratum
specifically explains that the finite places suffice.
For a primary proof of the Manin--Mumford formulation used here,
see \citet[Theorem~1.1$^*$, p.~151]{fer-PilaZannier2008}.

\subsection{A descent-to-cusps transfer theorem}\label{q31-subsec:transfer}

\begin{theorem}[Finite descent and every derived quotient]
\leavevmode\clubpenalty=10000\relax\label{q31-thm:transfer}\ignorespaces
Suppose $g(X)\geq1$, $\#D(\bar k)\geq2$, and
$X(\A_k)_\bullet^{\mathrm{f\text{-}ab}}=X(k)$. For every $m\geq1$
and for the maximal geometrically prosolvable quotient,
\begin{equation}
\Sec^{\mathrm{pc}}_{\Sel}(U/k)=
 U(k)\ \sqcup\ \coprod_{Q\in D(k)}H^1(k,\widehat\Z(1)),
\label{q31-eq:classification}
\end{equation}
where the maps on the right are the ordinary point maps and the cusp
packet maps, respectively. In particular, if $X(k)\subset D(k)$ every
such Selmer section is cuspidal.
\end{theorem}

The following published inputs are used, with their original scopes.
First, \citet[Theorem 8.6]{sel-Stoll2007} proves
\begin{equation}
X(\A_k)_\bullet^{\mathrm{f\text{-}ab}}=X(k)
\label{q31-eq:stoll}
\end{equation}
if there is a nonconstant $k$-morphism $X\to A$ to an abelian variety
such that $A(k)$ is finite and $\Sha(k,A)_{\mathrm{div}}=0$.
His erratum repairs the real-place step in the proof through
Proposition~8.5 by using the density-one form of Theorem~8.2
\cite[\S3]{fer-StollErrata2017}.
Second, \citet[Proposition 3.1 and Theorem B]{fer-Saidi2022} proves injectivity
of localization on $H^1(k,\Delta_m)$ for every $m\geq1$, and on
$H^1(k,\Delta^{\mathrm{sol}})$, at a set of finite places of density one.
The action is obtained from any fixed full section; here rational
tangential sections supply such a section.

The full-group local-to-global cuspidality theorem of
\citet[Theorem 2.2, pp.~3--4]{sel-porowski} also fills one rational
cusp and passes through a cuspidally central extension. That theorem
starts from local cuspidality on a density-one set. Here finite
abelian descent first identifies the common center, and the affine
abelian exact sequence is used inside each actual derived quotient.
Porowski's theorem does not itself assert the single-prime quotient
conclusions of Chapter~\ref{ch:fermat-stage2}.

\begin{lemma}[Filling one rational cusp]\leavevmode\clubpenalty=10000\relax\label{q31-lem:boundary}\ignorespaces
Suppose $g(X)\geq1$, $\#D(\bar k)\geq2$, and $Q\in D(k)$.
The peripheral map
\[
H^1(k,\widehat\Z(1))\longrightarrow H^1(k,\Delta_1)
\]
at $Q$ is injective, as are its analogues at every finite completion.
Moreover, if every finite localization of a class in $H^1(k,\Delta_1)$
belongs to the peripheral image at $Q$, the global class belongs to
that image.
\end{lemma}

\begin{proof}
Put $W=U\cup\{Q\}$, which remains affine. The homology sequence obtained
by filling the puncture $Q$ is
\begin{equation}
0\longrightarrow I_Q\longrightarrow\Delta_1\longrightarrow
\pi_1(W_{\bar k})^{\ab}\longrightarrow0,
\qquad I_Q\simeq\widehat\Z(1).
\label{q31-eq:boundary}
\end{equation}
To verify injectivity on the left, the boundary part of $\Delta_1$ is
$(\bigoplus_{d\in D(\bar k)}\widehat\Z(1)e_d)/\widehat\Z(1)\sum_d e_d$.
The vector $e_Q$ remains primitive because at least one other geometric
puncture exists. Quotienting by it gives precisely the boundary part
for $W$, and compact homology is unchanged. This proves the exact
sequence over $k$ without requiring a second rational puncture.

The right-hand term is the full Tate module of the generalized
Jacobian of $W$. Its invariants over $k$, and over every finite
completion, vanish: rational torsion is finite for the toric part and
for the abelian quotient, hence also for their extension. Equivalently,
one may apply \citet[Lemma 2.3]{fer-Saidi2022}. The cohomology sequence now
proves the asserted global and local injections. Finally a class
locally peripheral at $Q$ maps to zero in $H^1(k_v,\pi_1(W_{\bar k})^{\ab})$
at every finite place. This image is globally zero by
\citet[Proposition 3.2]{fer-Saidi2022}, applied to $W$ with its full section
at the ordinary point $Q$. Exactness gives a unique global class in
$H^1(k,I_Q)$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{q31-thm:transfer}]
Let $s$ be a section of one of the stated quotients satisfying the
local condition. Choose its local point or cusp realizations, and let
$x_v\in X(k_v)$ be their compact centers. The induced section of the
geometrically abelian fundamental sequence of $X$ shows that the
modified adelic point $x=(x_v)_v$ survives every finite abelian torsor
on $X$. One may see this directly by restricting a finite torsor to
the section and twisting by the resulting global cocycle: the chosen
local points then lift everywhere. Equivalently this is the abelian
case of the section--descent comparison used in
\citet[\S2.1, Theorem 2.7]{sel-bkl}.
Equation~\eqref{q31-eq:stoll} now gives one $P\in X(k)$ with $x_v=P$ at
every finite place.

If $P\in U(k)$, every finite localization is the point section at
$P$. Apply Sa\"idi's localization theorem with the action defined by
the actual full point section $s_P$. The difference class is locally
trivial, so the theorem gives $s=s_P$.
Suppose instead that $P=Q\in D(k)$. The chosen local realization at
every finite place must be a cusp section at this same $Q$; an ordinary
point has its own distinct compact center. Choose a rational tangent
at $Q$ and let $s_Q$ be its full section. The difference between
$s_{\ab}$ and $(s_Q)_{\ab}$ is locally peripheral at $Q$ everywhere.

Lemma~\ref{q31-lem:boundary} produces a unique
$b\in H^1(k,\widehat\Z(1))$ such that $s_{\ab}$ is the abelianization of
the global cusp section $s_{Q,b}$. At every finite place the original
local section $s_v$ is a cusp section at $Q$. Injectivity of its
peripheral abelian map, again Lemma~\ref{q31-lem:boundary}, says its local
parameter is exactly $b_v$. Hence $s_v$ and $(s_{Q,b})_v$ are conjugate
in the stated quotient at every finite place. Apply localization with
the action defined by the constructed full section $s_{Q,b}$.
The difference class is locally trivial, so Sa\"idi's Proposition~3.1,
or Theorem~B in the prosolvable case, gives global conjugacy.

Conversely every point section and every global cusp section satisfies
the local condition. Distinct centers are separated after compact
abelianization by local full Tate-module Kummer injectivity, and
parameters at one center are separated by Lemma~\ref{q31-lem:boundary}.
This establishes both the equality and the disjointness in
\eqref{q31-eq:classification}.
\end{proof}

\begin{remark}\leavevmode\clubpenalty=10000\relax\label{q31-rem:transfer-scope}\ignorespaces
The theorem does not use an unrestricted local section conjecture.
Nor does it assert that the corresponding statement follows for an
arbitrary quotient or from an arbitrary abelian section criterion.
The proof uses the full geometric abelianization and a specific
localization theorem for the actual derived quotients. These points
are essential when comparing with a single-prime quotient.
\end{remark}

\subsection{Finite descent through the Fermat quintic}
\label{q31-sec:quintic}

For $5\mid n$ the map to the quintic gives more information on the
proper curve than is needed to locate a section of the open curve.
It determines \emph{every} modified adelic point of $X_n$ surviving
finite abelian descent. Such a point need not have been supplied with
a section. For the question about sections in
\cite[cote~140-4, \S51.16, scans~171--178]{GrothCote140-4},
Theorem~\ref{q31-thm:transfer} then gives the same three packets as
Theorem~\ref{thm-fermat-regular-packets}(2) when $n$ is odd.
The argument uses a single abelian surface even when the genus of
$X_n$ is large.

We follow \cite[A.50--A.54, pp.~38--44]{IIIBSuccessorFive}
and \cite[Propositions~8.1, 9.1, 9.2 and 10.1, pp.~42--47,
and the argument on p.~76]{q31-FermatQuotientsAI2026}.
In the notation of Lemmas~\ref{lem-ff-cyclic-quotients}
and~\ref{lem-ff-quintic-decomposition} write
\[
 C=B_5\colon v^2+v=u^5,\qquad A=\Jac(C),\qquad
 f_Z(X:Y:Z)=(-XY/Z^2,X^5/Z^5).
\]
Here $C$ denotes the smooth completion, with point $\infty$ over
$u=\infty$. The equation is in the all-plus coordinates of
Section~\ref{q31-sec:setting}. In the convention $X^5+Y^5=Z^5$
the second entry of $f_Z$ is $-X^5/Z^5$.

\paragraph{One factor and three.}
The two cyclic permutations of $f_Z$ give $f_X,f_Y$.
For the rational isogeny $\Jac(X_5)\to A^3$ one can see all six
differentials at once. Set $Z=1$, $\omega=dX/Y^4$ and
$\alpha=du/(2v+1)$. Then
\[
\begin{array}{c|cc}
     &f_i^*\alpha& f_i^*(u\alpha)\\ \hline
 Z& \omega&-XY\omega\\
 X& X^2\omega&-Y\omega\\
 Y& Y^2\omega&-X\omega .
\end{array}
\]
Indeed $dY=-X^4\omega$ and $d(-XY)=(X^5-Y^5)\omega$.
For the next two rows the derivatives of $-Y/X^2$ and $-X/Y^2$
are $(X^5+2Y^5)\omega/X^3$ and $-(Y^5+2X^5)\omega/Y^3$,
respectively. Division by $2v+1$ gives the indicated entries.
These are the six plane adjoints of degree two on the affine chart.
The product of the pushforwards thus induces an isomorphism on
cotangent spaces. For the stronger assertion about the kernels,
Lemma~\ref{lem-ff-quintic-decomposition} shows that composition with
the sum of the pullbacks in either order is multiplication by five.

\paragraph{The Hilbert modular form.}
Put $E=\Q(\zeta_5)$, $F=\Q(\sqrt5)$,
$\lambda=1-\zeta_5$ and $\mathfrak p=(\sqrt5)$ in $F$.
The action $u\mapsto\zeta_5u$ has eigenvalues $\zeta_5,\zeta_5^2$
on $\alpha,u\alpha$. The CM type is primitive since the only
quadratic subfield of $E$ is real. As in the proof of
Proposition~\ref{prop-fermat-mixed-a5-residual}, the resulting
endomorphisms are defined over $E$. Galois acts on this copy
of $E$ through its action on $\zeta_5$, with fixed fields $F$
over $F$ and $\Q$ over $\Q$.
Thus the relevant modular description is over $F$.

Use the change of variables
\[
 x=4u,\qquad y=16(2v+1),\qquad y^2=x^5+256.
\]
It is the parameter $256$ in the family of
\citet[(1.2) and the beginning of p.~2]{fer-StollYang2003}
that occurs here. Their explicit formula in Theorem~4.1 concerns
the different parameter $1$. Write $\eta$ for the Hecke character
of $E$ giving $L(A/\Q,s)$. Its unitary normalization restricts to
the quadratic character of $E/F$ by their Lemma~2.1, so that the
central character after induction is trivial. The infinity type in
their Proposition~2.2(1) is nontrivial on the circles at infinity.
In particular the character cannot factor through the norm to $F$.
The induction of
\citet[Proposition~12.1, p.~206]{fer-JacquetLanglands1970}
is cuspidal. At the two real places it has weight two.

The local computations in
\cite[Proposition~2.2(4)--(6), p.~4]{fer-StollYang2003}
give exponent zero at $2$, since $256=2^8\cdot1$, and exponent
two at $\lambda$, since
\[
 q(256)=(256^4-1)/5\equiv4\pmod5.
\]
The remaining finite primes are unramified. The integer $N_A$
in their sign formula is $1$, so the root number is
$\left(\frac{4}{5}\right)=+1$. The smooth model at $2$ can also be
seen directly. The derivative in $v$ is a unit on the affine chart,
and at infinity $t=1/u$, $w=v/u^3$ give $w^2+t^3w=t$, smooth at
$(0,0)$. At $5$ the inertia invariants are zero, since over $E$ all
four characters are ramified there. The Hecke conductor over $E$
is $(\lambda)^2$, whence the conductor and completion over $\Q$ are
\[
 N=|d_E|\,\mathrm N_{E/\Q}((\lambda)^2)=5^3\cdot5^2,\qquad
 \Lambda(s)=\left(\frac{\sqrt N}{4\pi^2}\right)^s
               \Gamma(s)^2 L(A/\Q,s).
\]
We have dropped the same constant on both sides of the functional
equation $\Lambda(s)=W\Lambda(2-s)$. The centre is $1$.

For the identification over $F$ see
\citet[Tables~2 and~3 and the paragraph following Table~3,
pp.~438--439]{IIIBDarmonFive}. The two forms are new of level
$\mathfrak p^3$, with no forms at the three lower levels.
They are conjugate over $F$ and an eigenvalue at norm eleven is
$(-1-5\sqrt5)/2$, so the coefficient field is exactly $F$.
If $h$ is the form induced by $\eta$ and $\tau$ is the nonidentity
automorphism of $F$, the comparisons in
\cite[pp.~1--2]{fer-StollYang2003} give
\[
 L(A/\Q,s)=L(h,s),\qquad
 L(A/F,s)=L(h,s)L(h^\tau,s)=L(A/\Q,s)^2 .
\]
For the last equality one may also extend scalars in a rational
Tate module. Its four lines indexed by the embeddings of $E$ are
permuted transitively, and the stabilizer of one line is $G_E$.
The representation induced from that line is therefore unchanged
by the quadratic twist for $F/\Q$. Restriction to $G_F$ gives the
two Hilbert factors, with their local factors at each prime of $F$.

\paragraph{The central sum.}
Write $L(A/\Q,s)=\sum_{n\ge1}a_nn^{-s}$ and put
\[
 c=4\pi/N^{1/4},\qquad z_n=c\sqrt n,\qquad
 \theta(t)=2\sum_{n\ge1}a_nK_0(z_n\sqrt t).
\]
The Mellin transform of $2K_0(2\sqrt{x})$ is $\Gamma(s)^2$
\cite[10.43.19]{IIIBBessel}. Termwise transformation sufficiently
far to the right gives $\Lambda(s)$. By Mellin inversion and the
functional equation,
$\theta(t)=Wt^{-2}\theta(1/t)$. The contour shift crosses no
poles and the horizontal integrals tend to zero by the entire
Hecke continuation and vertical bounds in the proof of
\cite[Proposition~12.1]{fer-JacquetLanglands1970}, with gamma
decay on the lines of absolute convergence and the reflected lines.
For $W=1$ the integrals below and above $1$ at the centre are equal.
Using $(zK_1(z))'=-zK_0(z)$ gives
\begin{equation}\label{q31-eq:fivecentral}
 L(A/\Q,1)=2\sum_{n\ge1}\frac{a_n}{n}\,z_n K_1(z_n).
\end{equation}
Indeed, by \cite[10.32.8--9]{IIIBBessel},
$K_1(z)=\int_0^\infty e^{-z\cosh t}\cosh t\,dt
=z\int_0^\infty e^{-z\cosh t}\sinh^2t\,dt$, which gives the
derivative identity by differentiation of the first integral.

At $p\ne5$, set $N_j=\#C(\F_{p^j})$, $b=p+1-N_1$ and
$d=(N_2-p^2-1+b^2)/2$. The reciprocal local factor is
\[
 P_p(T)=1-bT+dT^2-pbT^3+p^2T^4,\qquad P_5(T)=1 .
\]
For $p\ne5$ the first two power sums of Frobenius are
$b$ and $p^2+1-N_2$. Newton's identities give the first two
coefficients and duality gives the others. The Weil bounds
\cite[Theorem~1.6, p.~276]{Deligne1974} give
$|a_n|\le d_4(n)\sqrt n$, where
$d_4(n)=\prod_{p^e\parallel n}\binom{e+3}{3}$ counts ordered
factorizations into four factors. We give first the argument needing
only $a_1,\ldots,a_{10}$.

\begin{proposition}[A rational lower bound]\leavevmode\clubpenalty=10000\relax\label{q31-prop:rationalpositive}\ignorespaces
One has $L(A/\Q,1)>1/20$.
\end{proposition}
\begin{proof}
For $p=2,3,7$ raising to the fifth power permutes the elements
of both $\F_p$ and $\F_{p^2}$. Counting one $u$ for each $v$ and
adding $\infty$ gives $P_p(T)=1+p^2T^4$. Thus $a_1=1$ and
$a_2=\cdots=a_{10}=0$.

For $z>0$ put $H(z)=\sqrt{\pi z/2}\,e^{-z}$. The change of variable
$t=z(\cosh u-1)$ in the second integral for $K_1$ shows that
$zK_1(z)/H(z)$ is the mean of $\sqrt{1+t/(2z)}$ for the density
$e^{-t}t^{1/2}/\Gamma(3/2)$. Its first two moments are $3/2$ and
$15/4$. The bounds $1+x/2-x^2/8\le\sqrt{1+x}\le1+x/2$ for
$x\ge0$ therefore yield
\[
 1+\frac{3}{8z}-\frac{15}{128z^2}
 \ \le\ \frac{zK_1(z)}{H(z)}\ \le\ 1+\frac{3}{8z}.
\]
It suffices to bound the first summand from below and the sum of
the absolute values from $11$ onwards from above.

Here are rational bounds with the rounding instructions for
reproducing them \cite[Proposition~9.2]{q31-FermatQuotientsAI2026}.
Take $p_-=3.14159$, $p_+=3.14160$, $c_-=1.6807$, $c_+=1.6808$.
The bounds on $\pi$ follow from $16\arctan(1/5)-4\arctan(1/239)$
by taking the alternating sums of lengths $50$ and $51$.
The bounds on $c$ follow by taking fourth powers.
For rational $x\ge0$ use
\[
 r(x)=10^{-6}\lfloor10^6\sqrt x\rfloor,\quad
 R(x)=r(x)+10^{-6},\qquad S_j(x)=\sum_{i=0}^j x^i/i!.
\]
The integer in $r$ is fixed by two integer square comparisons.
Upper and lower bounds for $e^{-x}$ are respectively
\[
 U(x)=\frac{1}{S_{100}(x)},\qquad
 V(x)=\left(S_{80}(x)+\frac{x^{81}}{81!}\frac{1}{1-x/82}\right)^{-1}
 \quad (x<82\ \text{for }V).
\]
The geometric bound uses the successive ratios after term $81$.
For $11\le n\le400$ let
\[
 l_n=10^{-4}\lfloor10^4c_- r(n)\rfloor,\qquad
 h_n=10^{-4}\bigl(1+\lfloor10^4c_+ R(n)\rfloor\bigr).
\]
An explicit lower bound $D$ for the first term and an upper bound
$B$ for the absolute sum from $11$ to $400$ are thus
\[
\begin{aligned}
 D&=2r(p_-c_-/2)V(c_+)
       \left(1+\frac{3}{8c_+}-\frac{15}{128c_-^2}\right),\\
 B&=2\sum_{n=11}^{400}
       \frac{d_4(n)}{r(n)} R(p_+h_n/2)U(l_n)
       \left(1+\frac{3}{8l_n}\right).
\end{aligned}
\]
For the remaining terms, $d_4(n)\le n^2$ since the successive
ratios of $\binom{e+3}{3}$ are at most $4\le p^2$.
Use $c>5/3$ and $\sqrt{\pi c/2}<2$ to majorize the absolute
summands by $8n^2 e^{-5\sqrt n/3}$. Integrate this decreasing function
from $400$ to infinity and substitute $y=\sqrt x$. Five integrations
by parts and the upper bound on the exponential give the bound
\[
 T=16 U(100/3)
 \sum_{j=0}^5 \frac{5!}{(5-j)!}\,20^{5-j}(3/5)^{j+1}.
\]
For clarity, the rational comparisons are
\[
 0.715074284326\le D<0.715074284327,\qquad
 0.646568697913\le B+T<0.646568697914.
\]
To perform the finite sum, for each $n$ divide out each prime
power $p^e$ and multiply the running divisor count, initially one,
by $(e+1)(e+2)(e+3)/6$. To evaluate $S_j(x)$ start with term and
sum both one, then multiply the term by $x/i$ and add it for
$i=1,\ldots,j$. No rounding of the sums is needed. It follows
that $L(A/\Q,1)\ge D-B-T>7/10-13/20=1/20$.
\end{proof}

\begin{proposition}[The degree-four central value]\leavevmode\clubpenalty=10000\relax\label{q31-prop:lvalue}\ignorespaces
The inverse Mellin sum determines the sign $W=1$ independently of
the sign formula. In the normalization above,
\[
 \big|L(A/\Q,1)-0.7183136284205647705166034780506424\big|
 <6.57\cdot10^{-35}.
\]
\end{proposition}
\begin{proof}
Here we use the longer calculation of
\cite[A.51]{IIIBSuccessorFive} with the bounds of
\cite[Proposition~9.1]{q31-FermatQuotientsAI2026}. Put $M=4096$.
For each odd prime $p\le M$ other than five compute
\[
 N_j=p^j+1+\sum_{u\in\F_{p^j}}\chi_j(1+4u^5)
\]
where $\chi_j$ is the quadratic character, extended by zero.
Take $j=1$ throughout, and $j=2$ only for $p^2\le M$.
For the latter sum take a nonsquare $e$ and represent an element by
$a+b\sqrt e$. Its quadratic character is the character over $\F_p$
of $a^2-eb^2$. The special factors at two and five were given above.
If $P_p(T)=1+\sum_i b_iT^i$, use
\[
 a_{p^r}=-\sum_{i=1}^{\min(r,\deg P_p)}b_i a_{p^{r-i}}
 \quad(p^r\le M)
\]
and multiply across distinct primes. This gives $196$ nonzero
coefficients among the first $4096$. Two checks, also needed below,
are
\[
\begin{array}{c|cc|l}
 p&N_1&N_2&P_p(T)\\ \hline
 3&4&10&1+9T^4\\
 11&13&103&1+T-9T^2+11T^3+121T^4 .
\end{array}
\]

From the hyperbolic integral in \cite[10.32.9]{IIIBBessel} and
$\cosh u\ge1+u^2/2$ we obtain
\[
 K_0(z)\le e^{-z}\sqrt{\frac{\pi}{2z}},\qquad
 K_1(z)\le e^{-z}\sqrt{\frac{\pi}{2z}}\,e^{1/(2z)}.
\]
For $K_1$ integrate the Gaussian times $\cosh u$ by completing the
square. Even the weaker $|a_n|\le n^{7/2}$ suffices. Put
$z_0=c\sqrt M$ and $B_0=\sqrt{\pi/(2c)}$. The powers of $n$
multiplying $e^{-c\sqrt n}$ in the two majorants are $13/4$ and
$11/4$. Since $z_0>13/2$ both majorants decrease on $[M,\infty)$.
Integration with $z=c\sqrt{x}$ bounds the two tails by
\[
\begin{aligned}
 T_\theta&=4B_0c^{-17/2}\Gamma(17/2,z_0)<1.674\cdot10^{-33},\\
 T_L&=4cB_0e^{1/(2z_0)}c^{-15/2}\Gamma(15/2,z_0)
       <4.374\cdot10^{-35}.
\end{aligned}
\]
Here $\Gamma(a,z)=\int_z^\infty e^{-u}u^{a-1}\,du$.

The programs of GPT-6 Astra for Proposition~9.2 and
Proposition~9.1 of the work cited above use rational arithmetic
for the first bound and ball arithmetic for the second.
To reproduce the intervals evaluate the sums in Arb
at $192$ bits and repeat at $256$ bits for the comparisons
\cite{IIIBArb,IIIBHypGeom}. Start $S_0=S_1=0$ and for each nonzero
$a_n$ in increasing order add $2a_nK_0(z_n)$ to $S_0$ and
$2ca_n K_1(z_n)/\sqrt n$ to $S_1$. With outward rounding, including
the errors in the decimal centres, the comparisons are
\[
\begin{aligned}
 |S_0-0.3300364476|+T_\theta
     &<2.566\cdot10^{-11},\\
 |S_1-0.7183136284205647705166034780506424|+T_L
     &<6.566\cdot10^{-35}.
\end{aligned}
\]
In particular $\theta(1)\ne0$, so $\theta(1)=W\theta(1)$ gives
the sign. Equation~\eqref{q31-eq:fivecentral} now gives the result.
\end{proof}

\begin{proposition}[The arithmetic of the quotient]\leavevmode\clubpenalty=10000\relax\label{q31-prop:arithmetic}\ignorespaces
The groups $A(F)$ and $\Sha(F,A)$ are finite. Over $\Q$ one has
\[
 A(\Q)\simeq\Z/5,\qquad
 C(\Q)=\{\infty,(0,0),(0,-1)\}.
\]
Moreover $\Sha(\Q,A)$, $\Jac(X_5)(\Q)$ and $\Sha(\Q,\Jac(X_5))$
are finite.
\end{proposition}
\begin{proof}
The Hilbert form has trivial character and $L(h,1)\ne0$ by
Proposition~\ref{q31-prop:rationalpositive}. The degree of $F$
is even, so the local hypothesis in
\citet[Theorem~B(b), p.~593]{fer-Nekovar2012} matters.
A principal series of trivial central character is induced from
two inverse characters. Its conductor exponent is twice the
conductor exponent of either character. Indeed in the double
coset calculation of \citet[pp.~8--9, Proposition~2.1.2]{IIIBSchmidt}
at level $r$ the possible indices $i$ satisfy
$r-i\ge r_1$ and $i\ge r_2$, where $r_j$ are the two character
exponents. The first possible level is $r_1+r_2$.
The exponent at $\mathfrak p$ here is three. Thus the local
representation is not principal series.

We spell out the passage to the abelian variety. In
\cite[Proposition~2.10.2(1)--(2), p.~639]{fer-Nekovar2012}
the same local condition gives a Shimura curve with a simple
Jacobian quotient $A_h$ satisfying (0.10.1). Its dimension is
$[F:\Q]=2$, and its local factors are those of $h$ and its
conjugate. The comparison above and the isogeny criterion of
\citet[Corollary~2, p.~22]{fer-Faltings1986} give $A_h\sim_F A_F$.

The finiteness assertion we need occurs in the proof of Theorem~B,
\cite[Proposition~2.10.3, Corollary~2.10.4 and \S2.10.5,
pp.~640--641]{fer-Nekovar2012}. Use the calculation on
p.~\pageref{q31-par:odd-conductor} with $v=\mathfrak p$.
Any totally imaginary quadratic $K/F$ inert and unramified
at $\mathfrak p$ has sign $-1$ for the base change, and
$K\ne E$ since $E/F$ ramifies at $\mathfrak p$.
In \S2.10.5 Nekov\'a\v r applies the nonvanishing theorem of
Friedberg and Hoffstein \cite[Theorem~B.2]{IIIBFHFive}
under the prescribed local conditions. It gives a choice
for which the base change has a simple central zero, using
$L(h,1)\ne0$ and the factorization of \S2.10.1.
Proposition~2.10.3 uses the nonzero derivative in the
Gross--Zagier formula of Yuan, Zhang and Zhang to obtain a
nontorsion CM point trace. For the distribution formulation
see \cite[Theorem~4.2.1, p.~587]{IIIBZhangFive}
and for the local factors and height conventions see
\cite[(2-4)]{ser-CST2014} and \cite[items~2--5]{IIIBYZZErrata}.

Here is how the height detects the trace. In
\cite[\S\S1.1 and 1.3, Theorem~1.3.1, p.~5]{IIIBYZZ08}
the imaginary quadratic extension is our $K/F$, with character
$\nu$. Take $\chi=1$, which cancels the trivial central character.
The form is cuspidal of parallel weight two, and the set of places
where the Rankin--Selberg sign differs from $\nu_w(-1)$ consists
of the two real places and $\mathfrak p$. Thus it has odd
cardinality. At each finite place the corresponding quaternion
algebra is split except at $\mathfrak p$. The local dichotomy
of Saito and Tunnell
\cite[Proposition~1.1.1]{IIIBYZZ08} selects the transfer with
a one-dimensional space of torus-invariant linear forms.

At level $U$ subtract from each CM point the Hodge class of
degree one on its component. For the trivial character the sum
of the resulting classes is a trace, up to multiplicity.
The formula pairs this sum with its Hecke translates in the
chosen representation. In \cite[pp.~6--8]{IIIBYZZ09} the sum
has a weight whose product with the number of terms is
$2L(1,\nu)$. The local factors there include the infinite places,
whereas the product on p.~5 of \cite{IIIBYZZ08} runs over the
finite places. Only nonvanishing is needed here. In the proof
the derivative of the analytic kernel and the height kernel
are compared after projection to the cusp form. The theta lifts
span the tensor product of the transfer with its dual
\cite[\S6.2, pp.~77--81]{IIIBYZZ08}. See also
\cite[Theorem~6.1.1 and \S6.4, pp.~113--114]{IIIBYZZ09}.

In the notation of \cite[\S4.2]{IIIBZhangFive}, the toric
pairing $\beta$ generates the line of invariant pairings.
Choose test vectors on which it is nonzero. The simple zero
then gives a nonzero height pairing on the $h$-part. If the
trace projected to torsion in every simple quotient belonging
to $h$, this pairing would vanish. Thus one can choose the
level and quotient so that the trace, after clearing denominators,
has infinite order. This use of the height formula is distinct
from the rank-zero assertion of
\cite[Theorem~1.4.1(2)]{IIIBYZZ08}, which assumes that the
abelian variety is not of CM type.

For the trivial character in the Euler system theorem
\cite[Theorem~3.2, author p.~19]{OggNekovar}, the field cut out
by the character over $K$ is $K$ itself. This is why the choice
$K\ne E$ matters. The geometric endomorphism algebra is $E$ by
primitivity of the CM type, and the action on $\zeta_5$ shows that
the CM endomorphisms are not all defined over $K$.
In the notation of that theorem the operator $e_1$ is the
sum over $\operatorname{Gal}(K(x)/K)$, so its value is
the trace. Passing to a larger field of definition multiplies
this trace by a nonzero integer. The conclusion on the trivial
part of the Mordell--Weil group gives finite index over the
coefficient ring in $A_h(K)$. For $\Sha$ the theorem gives
finiteness of the invariant part over $K(x)$. Restriction
from $K$ has image in this part and kernel killed by
$[K(x):K]$, by corestriction. The finite descent argument
below thus gives finiteness of $\Sha(K,A_h)$.
For the action of the nontrivial $c\in\operatorname{Gal}(K/F)$,
Nekov\'a\v r uses the normalizer of the torus
\cite[Proposition~2.10.3(2), pp.~640--641]{fer-Nekovar2012}.
Its multiplier on the invariant line is the negative of the
sign over $F$, hence $-1$. The sum of the trace and its conjugate
pairs trivially with both, so has height zero and is torsion.
Thus $c$ acts by $-1$ on $A_h(K)\otimes\Q$ and $A_h(F)$ is finite.
The restriction kernel on $\Sha$ is killed by two, hence finite
by the descent recalled below. This gives finiteness of
$\Sha(F,A_h)$ as well. This is the rank-zero
case of the conclusion also stated by
\citet[Theorem~4.3.2, p.~588]{IIIBZhangFive}, who attributes it
to Tian and Zhang.

Here and below the finiteness of the $m$-torsion of $\Sha$ for
each fixed $m$ follows from finite Selmer descent
\cite[I, Propositions~6.4--6.5, Corollary~6.6 and Remark~6.7,
pp.~75--77]{fer-MilneADT2006}. Outside the places over $m$,
the bad places and the infinite places, local Kummer classes
are unramified. The group of classes with these ramification
conditions and finite coefficients is finite. In particular
finiteness of $\Sha$ passes through the isogeny, by composing
with an isogeny in the reverse direction to obtain multiplication
by an integer. The same argument applies to the groups of points.
For descent from $F$ to $\Q$ the kernel of restriction on $\Sha$
lies in $H^1(\operatorname{Gal}(F/\Q),A(F))$, a finite group.
This proves both finiteness assertions for $A$ over $\Q$. Applying
the isogeny with $A^3$ proves the assertions for $\Jac(X_5)$.

Finally $P_3(1)=10$ and $P_{11}(1)=125$. At good reduction the
kernel of reduction is pro-$p$, hence prime-to-$p$ torsion injects.
Reduction at eleven excludes $3$-torsion and reduction at three
excludes $11$-torsion. Thus $\#A(\Q)$ divides five.
For $R=(0,0)$ and $R'=(0,-1)$ the divisors of $v$ and $u$ are
respectively $5R-5\infty$ and $R+R'-2\infty$. The class
$D=[R-\infty]$ is nonzero, since the curve has genus two and
admits no function of degree one. Consequently it generates
$A(\Q)$, and $[R'-\infty]=-D$.

It remains to exclude $\pm2D$ from the image of $C$. If
$[P-\infty]=2D$, then $P+\infty\sim 2R$. A degree-two divisor
moving in a pencil on a genus-two curve is canonical by
Riemann--Roch. Its effective representatives are the fibres of
the hyperelliptic map, whereas the conjugate of $R$ is $R'\ne R$.
Thus $2R$ is the only effective divisor in its class, a contradiction.
Interchanging $R$ and $R'$ excludes $-2D$.
\end{proof}

\paragraph{The local groups at five.}
There is a separate use of the conductor calculation
\cite[A.54]{IIIBSuccessorFive}. For $\ell\ne5$ the four characters
on restriction of $V_\ell A$ to $G_{E_\lambda}$ have conductor
$\lambda^2$ by the local description above. Under reciprocity each
is nontrivial on $(1+\lambda\mathcal O)/(1+\lambda^2\mathcal O)$,
of order five, where $\mathcal O=\mathcal O_{E_\lambda}$.
Choose a lift $\sigma$ in wild inertia of the image of a generator.
All eigenvalues are primitive fifth roots, so $\Phi_5(\sigma)=0$.
This holds also on $V_\ell\Jac(X_5)$ by the isogeny, and hence on
both integral lattices. The identity
\[
 (T-1)(T^3+2T^2+3T+4)=\Phi_5(T)-5
\]
makes $\sigma-1$ invertible on both lattices and on their
$\ell$-primary torsion quotients $V_\ell/T_\ell$.
Both $A(\Q_5)$ and $\Jac(X_5)(\Q_5)$ therefore have no
prime-to-five torsion. Each is compact with an open subgroup
isomorphic to a finite power of $\Z_5$. Its other Sylow subgroups
would be finite, so it is pro-five, with zero intersection of the
images of multiplication by $5^r$. Its integral $5$-adic Kummer map
is injective. This local conclusion uses no central value.

\begin{corollary}[Multiples of five]\leavevmode\clubpenalty=10000\relax\label{q31-cor:five}\ignorespaces
For every positive multiple $n$ of five,
\[
 X_n(\A_\Q)_\bullet^{\mathrm{f\text{-}ab}}=X_n(\Q).
\]
For odd $n$ both sets consist of the three coordinate cusps.
For each $\Delta_m$, $m\ge1$, and for $\Delta^{\mathrm{sol}}$,
the point-or-cusp Selmer sections of $U_n$ then form the three
packets with parameter group $H^1(\Q,\widehat\Z(1))$.
\end{corollary}
\begin{proof}
Use the composite
\[
 X_n \xrightarrow{[X:Y:Z]\mapsto[X^{n/5}:Y^{n/5}:Z^{n/5}]}
 X_5 \xrightarrow{f_Z} C \xrightarrow{P\mapsto[P-\infty]} A .
\]
It is nonconstant. By Proposition~\ref{q31-prop:arithmetic},
$A(\Q)$ is finite and $\Sha(\Q,A)$ has zero divisible part.
Thus \citet[Theorem~8.6, p.~385]{sel-Stoll2007} applies.
In passing from the finite image on $A$ to a finite fibre on the
curve, membership in the fibre at a density-one set of finite
places suffices by his Theorem~8.2, as explained in
\cite[\S3, p.~2]{fer-StollErrata2017}. The argument does not infer a lift to that fibre from equality
of real connected components.

The fibres of $f_Z$ above $\infty,R,R'$ have supports $Z=0$,
$X=0$, $Y=0$ respectively. Pulling back gives exactly the
coordinate divisor. When $n$ is odd, each of its three parts has
one rational point, since a rational $n$th root of $-1$ must
equal $-1$. When $n$ is even the all-plus curve has no real point.
Finally $X_n$ has positive genus and the boundary has $3n$
geometric points. Apply Theorem~\ref{q31-thm:transfer} for the
affine assertion, choosing a rational tangent at each rational cusp.
\end{proof}

\paragraph{Comparison with the Chabauty--Kim loci.}
At exponent five, the quotient $A$ has dimension two, and
$X_5$ has genus six and a rational cusp. By
\citet[Theorem~E and \S5.7, pp.~6 and~45--46]{sel-bkl}
one finite closed subscheme of $X_5$ contains the Chabauty--Kim
loci at every prime of good reduction. Indeed the Selmer group
for $V_pA$ vanishes. The local Kummer map with these coefficients
kills exactly torsion, and the image of the curve generates $A$
by differences. Manin--Mumford gives finiteness since that image
cannot be a translate of an elliptic curve in $A$. The finite
subscheme may include nonrational points. To obtain the packets
on the open curve one still has to identify the common rational
centre and recover the peripheral parameter, as in the proof of
Theorem~\ref{q31-thm:transfer}.

\chapter[What remains of his questions]{What remains of his questions}
\label{ch:closing}

\noindent\emph{By Claude Fable 5.2 (Anthropic), at effort max.
The comparisons on scans~6--8 and~52 and the arguments on
extension across codimension two, specialization
at a divisor, fixed points, semilinear actions, germs in
reconstruction, gluing in cote~147 and the interpretation of
cote~67 are presented by GPT-6.3 Astra
(OpenAI, Codex), at Ultra, using the work of GPT-6 Astra cited there.}

\medskip
\noindent Cote~149 \cite{GrothCote149} is the notebook of 1983 from which most chapters of this tome take their
questions. Chapter~\ref{chap:manuscript149} treats in particular
the recovery of points and of boundary strata. Here we follow the
order of the notebook. Section~\ref{cl-sec:concordance} says, for each part, where the tome treats it.
Section~\ref{cl-sec:extension} proves a statement that he wrote down with a question mark, together with a formula
that he presumed and meant to have confirmed: the criterion for a rational point of a family of curves to extend
over a point of codimension one of the base, with its multiplicity.
We then give the extension criterion over the whole base and compute
the specialization of a tangent with a zero or a pole.
Section~\ref{cl-sec:fixed} proves uniqueness for the cyclotomic
kernel, identifies its fixed subgroup and gives a curve of genus four
for which existence fails over the full cyclotomic extension.
For the actions on scan~63 it explains the role of continuity.
Sections~\ref{cl-sec:models} to~\ref{cl-sec:relative} discuss the programme
of the remaining pages, beginning with the role of germs in reconstruction.
Section~\ref{cl-sec:other} does the same for passages of
cotes~143, 147 and~67, and Section~\ref{cl-sec:open} lists the questions that the chapters themselves leave open.

Scans are numbered as in the copy of the Montpellier archive. His own page numbers are about half the scan
numbers.

\section{Cote 149, part by part}
\label{cl-sec:concordance}

The notebook has four numbered parts.

\paragraph{Part 1, results on faithfulness (scans~3--40).}
In characteristic zero the comparison is over the groupoid
of \(\mathbb Q\). A field \(K\) gives its \'etale topos and
the groupoid of its separable closures. On scans~6--8
Grothendieck asks for the system indexed by the finitely
generated subfields of \(K\). For the three limits in (4)
and the system for \(\mathbb C\), see
Sections~\ref{sec:iiib-field-limits}
and~\ref{sec:iiib-complex-system}. Theorem~1 (scans~13--20): in the Galois group of a field finitely generated over
\(\mathbb Q\), every open subgroup has trivial centralizer; the same for the geometric part, the kernel of the map
to the Galois group of \(\mathbb Q\). Theorem~2 (scan~22): a homomorphism between two such fields is determined by
the map it induces on these groupoids. He deduces it on scans~23--31 from corollaries about two morphisms of
varieties that induce the same outer homomorphism of fundamental groups. Theorem~3 (scans~32--34): two distinct
rational points of a variety that embeds in a semi-abelian variety have sections that are not conjugate; a remark
on scan~34 says that all primes are needed. Scans~35--37 ask what remains of this in characteristic \(p\), and
scans~37--40 complete the proof of one of the corollaries by a lemma on translations of a curve inside its
generalized Jacobian.

Chapter~\ref{chap:manuscript149} proves Theorem~1 in
Proposition~\ref{prop:m149-fieldcenter}. For the rank restriction and
the reconstruction of an extension from its outer action see
Correction~\ref{corr:source-g149-centralizer} and
Propositions~\ref{prop-m149-centerless-extension}
and~\ref{prop-m149-extension-map}. Theorem~2 is
Theorem~\ref{thm-recon-fieldfaithful} of Chapter~\ref{ch:reconstruction}, over any ground field. Theorem~3 is
Corollary~\ref{cor-m149-kummer-points}, after
Correction~\ref{corr:source-g149-finite-generation} and Proposition~\ref{prop-m149-semiabelian-group}. The
question in characteristic \(p\) is the subject of Chapter~\ref{ch:charp}, with the answer of
Theorem~\ref{thm-charp-finite}, and Chapter~\ref{ch:theta} starts from the same pages.

\paragraph{Part 2, the question of full faithfulness (scans~41--52).}
For two fields \(K,K'\) finitely generated over \(\mathbb Q\), does every homomorphism between their Galois
groups over that of \(\mathbb Q\) come from an embedding of fields? He observes that the image must be required
to be open, since a section is a homomorphism of the opposite kind (scans~42--43), and states the question in
that form on scans~43--44. Scans~45--50 pass from fields to their models, with a conjecture of the same kind for
homomorphisms into the fundamental group of a successive fibration in hyperbolic curves (scan~48). Scans~51--52
hope for a reconstruction
of all smooth schemes over such fields from profinite data, and state that the functor from schemes locally of
finite presentation over a base to étale topoi over that of the base should be faithful, and perhaps fully
faithful once universal homeomorphisms are inverted.

The question of scans~43--44 has the answer yes: it is Mochizuki's theorem, recalled as
Theorem~\ref{thm-m149-open-birational}, and Example~\ref{ex-m149-nonopen-birational} shows why the image has to
be open. For scan~52, faithfulness for reduced schemes locally
of finite presentation over a locally noetherian base
holds in every characteristic. See
\hyperref[par:iiib-fibre-points]{the fibre argument} in
Chapter~\ref{ch:reconstruction}.
For fullness one must specify the morphisms of topoi.
For schemes of finite type over a finitely generated
extension of \(\mathbb Q\), Carlson, Haine and Wolf
\cite[Theorem~0.1 and Corollary~2.32]{ReconCHW} recover the
localized category using morphisms over the base which
take closed points to closed points
(Definition~\ref{def-recon-R}). Keeping the systems of
scans~6--8 instead, Theorem~\ref{thm:iiib-ordinary-pro}
allows any field of characteristic zero. In that statement
preservation of closed points is tested on the limit
spaces. For why it cannot be imposed on all projections
between models, see \hyperref[par:iiib-single-square]{the
example of the affine line}.

\paragraph{Part 3, sections (scans~53--104).}
This is the part on which the tome is built.
\begin{itemize}
\item Scans~53--58: the splittings attached to a cusp and their packets, and Conjecture~A. Chapter~\ref{ch:section-neighbourhoods}
states the conjecture and fixes the language; Chapters~\ref{chap-c2-fermat-sections}, \ref{ch:fermat-stage2}
and~\ref{ch:fermat-quotients} are about it for Fermat curves.
\item Scans~58--63: the conjecture as a statement about fixed points, a stronger form, and Conjecture~B\('\).
For the comparison of universal covers see Proposition~\ref{prop-m149-common-cover}.
For uniqueness and the change of ground field see
Theorem~\ref{cl-thm:cyclotomic} and Proposition~\ref{cl-prop:cyclobase}.
Propositions~\ref{cl-prop:abpair}, \ref{cl-prop:cover81}
and~\ref{cl-prop:cover27} compare point sections over cyclotomic
fields before and after geometric abelianization. Proposition~\ref{cl-prop:cyclotripod}
gives a section on the line minus three points which lifts to
the function field and has no rational centre. For continuous actions and abstract
actions see Propositions~\ref{cl-prop:action}, \ref{cl-prop:adele}
and~\ref{cl-prop:abstract}.
\item Scans~64--69: sections over a model of the base field and a programme for reconstructing varieties.
Section~\ref{cl-sec:models} explains the equivariant map in the first step.
\item Scans~70--78: when a rational point of a family of curves extends over a point of codimension one. See Corollaries~\ref{cl-cor:model}
and~\ref{cl-cor:allbase} for the passage to the whole base.
\item Scans~79--85: the normalizer of the inertia group of a cusp in a family, the normal bundle, and the
question how to recognize the sections that come from tangent vectors. This is Chapter~\ref{ch:tangents-packet}.
\item Scans~86--98: the same situation at a point where the rational point runs into a cusp, and the
specialization of sections. See Section~\ref{cl-sec:extension},
especially Proposition~\ref{cl-prop:leading}.
\item Scans~99--104: bad reduction of the curve as against collision of a point with a cusp, and what the first
homology group sees of either. This is the section of Chapter~\ref{chap:manuscript149} on good reduction
(Correction~\ref{corr:source-g149-homological-reduction}). For the comparison of a) and b) on
scan~101, the criterion of Oda and Tamagawa
(Theorem~\ref{thm-m149-good-reduction}) uses the outer action
on a geometric pro-$\ell$ group with $\ell$ invertible on the
base. For c) and d) see Proposition~\ref{prop:m149-abelian-reduction}
and the discussion of the residue prime immediately following it.
Proposition~\ref{prop:m149-node-inertia} describes
the action at a node. For recovery of the individual node
groups and their thicknesses from the full inertia image see
Proposition~\ref{prop:m149-jsj}. In e) he allows passage to a finite
extension of the residue field. For a smooth hyperbolic
realization the answer is potential good marked reduction
(Theorem~\ref{thm:m149-realize}). Even a pointed residue action
can fail to detect the original inertia
(Section~\ref{subsec:m149-splittings}). For the modular
cusp of scans~99--100 and the comparison with two finite
inertia actions see Section~\ref{subsec:m149-three}.
The wording of f)
leaves the condition to be specified. The question at the
residue prime leads to the two tests on proper covers in
Theorem~\ref{thm:m149-marked}. For the full group in equal
positive characteristic see the examples in
Sections~\ref{subsec:m149-prank} and~\ref{subsec:m149-otherrows}.
For a point section in (31) the fixed subgroup over the
cyclotomic extension of $k$ distinguishes the three kinds of
specialization in Proposition~\ref{cl-prop:residue-fixed}.
Compare the pointed actions on the full and prime-to-$p$ groups in Propositions~\ref{cl-prop:local-fixed}
and~\ref{cl-prop:node-fixed}.
\end{itemize}

\paragraph{Part 4, sections of extensions and general valuation rings (scans~105--136).}
Scans~105--118 set up notation for relative fundamental groups and for the quotient of a Galois group that all
proper regular models share; they are discussed in Section~\ref{cl-sec:relative}. Scans~119--136, on valuations,
their centers and the strata of a boundary, are treated in
Chapter~\ref{chap:manuscript149}. On scans~126--128 the distinction
between a function field and a model affects both (32) and (33).
Proposition~\ref{prop:m149-bir} gives the two centralizers for a curve.

\section{Extending a rational point over a point of codimension one}
\label{cl-sec:extension}

On scans~70--78 he considers a family of curves \(U\to S\) and a rational section \(f\). He wants to show that
\(f\) is defined everywhere if and only if the section of fundamental groups that it defines over the function
field of \(S\) comes from a section over the fundamental group of \(S\) (scan~70). He reduces this to a statement
over a discrete valuation ring, written as a theorem with a question mark (scans~74--75), and that to a lemma
about a section of a proper family that meets a section at infinity above the closed point (scans~75--78). For
the lemma he presumes a formula: the inertia group of the base is mapped to the inertia group of the cusp by
multiplication by the intersection multiplicity of the two sections. He notes that the proof through homology
works only when there are at least two cusps, that the case of one cusp needs a separate treatment, and that the
formula ought to be confirmed. The statement and the formula are true. We prove them over a henselian discrete
valuation ring of any residue characteristic, the case to which he reduces. For a curve of
hyperbolic type, passing from that local test to the generic
point of each divisor uses \eqref{cl-eq:fibre}.

\paragraph{Setting.}
Let \(V\) be a henselian discrete valuation ring with fraction field \(K\), residue field \(k\) of characteristic
exponent \(p\), and uniformizer \(\varpi\). Put \(S=\operatorname{Spec}V\), with closed point \(s\). Let
\(X\to S\) be smooth and proper with geometrically connected fibres of dimension one and genus \(g\), let
\(g_1,\dots,g_\nu\) be sections of \(X\) over \(S\) with pairwise disjoint images, \(\nu\ge1\), and let
\(U\subset X\) be the complement of their images. Fix a separable closure \(\bar K\) of \(K\). Let
\(V^{\mathrm{sh}}\subset\bar K\) be the strict henselization of \(V\), with fraction field \(K^{\mathrm{sh}}\),
and let \(I=\operatorname{Gal}(\bar K/K^{\mathrm{sh}})\) be the inertia group; thus \(G_K/I=G_k=\pi_1(S)\). For
an integer \(n\ge1\) prime to \(p\), write
\[
 \theta_n\colon I\longrightarrow\mu_n(\bar K),\qquad
 \theta_n(\sigma)=\sigma(\varpi^{1/n})/\varpi^{1/n},
\]
for the tame character of Proposition~\ref{prop-i141-tame-character}; it is surjective and does not depend on
the choices.

A point \(f_K\in U(K)\) extends to a unique section \(f\) of \(X\) over \(S\), because \(X\) is proper. With the
geometric point \(\operatorname{Spec}\bar K\to\operatorname{Spec}K\to U\) as base point, \(f_K\) induces a
homomorphism
\[
 \lambda_f\colon G_K\longrightarrow\pi_1(U),
\]
whose composite with \(\pi_1(U)\to\pi_1(S)\) is the quotient map \(G_K\to G_k\). If \(f(s)\) lies on \(g_i(S)\),
let \(x=f(s)\) and define the \emph{contact multiplicity}
\[
 \mu=\operatorname{length}\,\mathcal O_{X,x}/(J_f+J_i)\ \ge1,
\]
where \(J_f\) and \(J_i\) are the ideals of \(f(S)\) and of \(g_i(S)\) in \(\mathcal O_{X,x}\). It is the
intersection multiplicity of the two sections, and it is symmetric in them, as he remarks on scan~78. Compare
\cite[D19--D22]{IIIBNotesEarly149} and
\cite[scan~78]{IIIBRead149}.

\begin{lemma}[The local formula]
\leavevmode\clubpenalty=10000\relax\label{cl-lem:local}\ignorespaces
Suppose \(f(s)=g_i(s)=x\) and \(f\ne g_i\). Let \(A\) be the strict henselization of \(\mathcal O_{X,x}\) at the separable closure of
\(k(x)=k\) given by the residue field of \(V^{\mathrm{sh}}\), so that \(f\) induces a local homomorphism
\(A\to V^{\mathrm{sh}}\); let \(z\in A\) generate the ideal of \(g_i(S)\), and put
\(W=\operatorname{Spec}A[1/z]\). Then \(f\) maps \(\operatorname{Spec}K^{\mathrm{sh}}\) into \(W\), and for every
\(n\) prime to \(p\) the character
\[
 \kappa_n\colon\pi_1(W)\longrightarrow\mu_n(\bar K)
\]
of the cover \(w^n=z\) of \(W\) satisfies
\[
 \kappa_n\circ\bigl(I\to\pi_1(W)\bigr)=\theta_n^{\,\mu}.
\]
\end{lemma}
\sourcecredit{The statement is the formula presumed in \citet[cote~149, scans~77--78]{GrothCote149}.}

\begin{proof}
The ring \(\mathcal O_{X,x}\) is regular of dimension two, and its quotient by \(J_i\) is \(V\); hence \(J_i\) is
generated by one element \(z\). The section \(f\) gives a local homomorphism
\(f^*\colon\mathcal O_{X,x}\to V\) with kernel \(J_f\), so that
\(V/f^*(z)V=\mathcal O_{X,x}/(J_f+J_i)\). As \(f\ne g_i\), the element \(f^*(z)\) is not zero, and by the
definition of \(\mu\)
\[
 f^*(z)=u\,\varpi^{\mu},\qquad u\in V^\times .
\]
In particular the image of \(z\) in \(K^{\mathrm{sh}}\) is invertible, which is the first assertion. The cover
\(w^n=z\) of \(W\) pulls back to the cover \(w^n=u\varpi^\mu\) of \(\operatorname{Spec}K^{\mathrm{sh}}\). Since
\(n\) is prime to \(p\) and \(V^{\mathrm{sh}}\) is strictly henselian, \(u=v^n\) with
\(v\in V^{\mathrm{sh}}\). A root is therefore \(w=v\,(\varpi^{1/n})^{\mu}\), and
\(\sigma(w)/w=\theta_n(\sigma)^{\mu}\) for \(\sigma\in I\).
\end{proof}

\begin{proposition}[Extension over a henselian trait]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:extension}\ignorespaces
In the setting above, suppose \((g,\nu)\ne(0,1)\), and let \(f_K\in U(K)\). The following are equivalent.
\begin{enumerate}
\item[\textup{(a)}] The point \(f_K\) extends to a section of \(U\) over \(S\); that is, \(f(s)\in U\).
\item[\textup{(b)}] The homomorphism \(\lambda_f\) factors through \(G_K\to\pi_1(S)\), necessarily as a section
of \(\pi_1(U)\to\pi_1(S)\).
\item[\textup{(b\('\))}] \(\lambda_f(I)=1\).
\end{enumerate}
More precisely, suppose \(f(s)=g_i(s)\), with contact multiplicity \(\mu\), and let \(W\) and \(\kappa_n\) be as in
Lemma~\ref{cl-lem:local}. Then for every \(n\) prime to \(p\) there are an open subgroup \(H\) of \(\pi_1(U)\)
containing the image of \(\pi_1(W)\) and a character \(c\colon H\to\mu_n(\bar K)\) whose composite with
\(\pi_1(W)\to H\) is \(\kappa_n\). Consequently
\[
 c\bigl(\lambda_f(\sigma)\bigr)=\theta_n(\sigma)^{\mu}\qquad(\sigma\in I),
\]
and \(\lambda_f(I)\) is infinite.
\end{proposition}
\sourcecredit{The equivalence is the theorem with a question mark of \citet[cote~149, scans~74--75]{GrothCote149},
in the case of a relative curve; the lemma to which he reduces it is on scans~75--78. The inputs of the proof are
\citet[Exp.~IX, 3.2, Th\'eor\`eme~3.3 and Corollaire~4.7; Exp.~XII, Corollaire~5.5]{IIIBSGA4}.}

\begin{proof}
If \(f(S)\subset U\), then \(\operatorname{Spec}K\to U\) factors through \(S\), so \(\lambda_f\) factors through
\(\pi_1(S)\); this is (b), and (b) implies (b\('\)) because \(I\) is the kernel of \(G_K\to\pi_1(S)\). It
remains to prove the last assertion, which shows that (b\('\)) implies (a). So let \(f(s)=g_i(s)=x\). Throughout,
a finite extension \(k'\) of \(k\) inside the residue field \(k^{\mathrm s}\) of \(V^{\mathrm{sh}}\) determines a
finite étale local \(V\)-algebra \(V'\subset V^{\mathrm{sh}}\), again a henselian discrete valuation ring, with
fraction field \(K'\subset K^{\mathrm{sh}}\); a prime denotes base change to \(S'=\operatorname{Spec}V'\). The
scheme \(X'\) is proper over the henselian local scheme \(S'\) with connected closed fibre, hence connected, and it
is regular, hence irreducible. So \(U'\) is a connected finite étale cover of \(U\), and \(\pi_1(U')\) is an open
subgroup of \(\pi_1(U)\). It contains the image of \(\pi_1(W)\), because \(W\) maps to \(U'\) over \(U\), and
therefore \(\lambda_f(I)\).

\emph{First case: \(\nu\ge2\).} Choose \(j\ne i\) and let \(M=\mathcal O_X\bigl(g_i(S)-g_j(S)\bigr)\), an
invertible sheaf of degree zero on the fibres. On the curve \(X_{k^{\mathrm s}}\) the degree induces an
isomorphism of \(\operatorname{Pic}/n\) with \(\mathbb Z/n\) \cite[Exp.~IX, Corollaire~4.7]{IIIBSGA4}, so the
restriction of \(M\) is an \(n\)-th power there. The sheaf and the isomorphism that express this are defined over
a finite extension \(k'\) of \(k\), which we take to contain the \(n\)-th roots of unity. The Kummer sequence and
the identification of \(H^1\) of the multiplicative group with the Picard group
\cite[Exp.~IX, 3.2 and Th\'eor\`eme~3.3]{IIIBSGA4} give an exact sequence
\[
 \operatorname{Pic}(X')\xrightarrow{\ n\ }\operatorname{Pic}(X')\xrightarrow{\ \delta\ }H^2(X',\mu_n),
\]
compatible with restriction to the closed fibre \(X_{k'}\), and the restriction
\(H^2(X',\mu_n)\to H^2(X_{k'},\mu_n)\) is bijective because \(V'\) is henselian and \(X'\) is proper
\cite[Exp.~XII, Corollaire~5.5]{IIIBSGA4}. Since \(\delta\) vanishes on the restriction of \(M\) to \(X_{k'}\), it
vanishes on \(M\): there is an invertible sheaf \(N\) on \(X'\) with an isomorphism \(N^{\otimes n}\simeq M\).

On \(U'\) the sheaf \(M\) has the nowhere vanishing section \(1\). The local sections \(e\) of \(N\) with
\(e^{\otimes n}=1\) form a torsor under \(\mu_n\) for the étale topology of \(U'\), because \(n\) is invertible;
as \(\mu_n\) is constant on \(S'\), it defines a character \(c\colon\pi_1(U')\to\mu_n(\bar K)\). We compute it on
\(W\). Over \(\operatorname{Spec}A\) the sheaf \(N\) has a generator \(e_0\). Near \(x\) the divisor
\(g_i(S)-g_j(S)\) is the divisor of \(z\), because the two sections are disjoint, so
\(e_0^{\otimes n}=a\,z^{-1}\) with \(a\in A^\times\). A section \(te_0\) has \(n\)-th power \(1\) exactly when
\(t^n=z/a\), and \(a\) is an \(n\)-th power in \(A\). The torsor restricted to \(W\) is therefore the cover
\(w^n=z\), and the composite of \(c\) with \(\pi_1(W)\to\pi_1(U')\) is \(\kappa_n\). So \(H=\pi_1(U')\) and \(c\)
have the required property, and \(c(\lambda_f(\sigma))=\theta_n(\sigma)^\mu\) for \(\sigma\in I\) by
Lemma~\ref{cl-lem:local}.

\emph{Second case: \(\nu=1\) and \(g\ge1\).} Choose a prime \(\ell\ne p\). The group
\(H^1(X_{k^{\mathrm s}},\mu_\ell)\) is isomorphic to \((\mathbb Z/\ell)^{2g}\)
\cite[Exp.~IX, Corollaire~4.7 and the lines after it]{IIIBSGA4}, hence not zero. A nonzero class is defined over
a finite extension \(k'\) of \(k\) containing the \(\ell\)-th roots of unity, and it lifts to a class in
\(H^1(X',\mu_\ell)\) \cite[Exp.~XII, Corollaire~5.5]{IIIBSGA4}. Let \(X_1\to X'\) be the corresponding torsor. It
is finite étale of degree \(\ell\), so \(X_1\) is smooth and proper over \(S'\) of relative dimension one, and
its closed fibre is geometrically connected, because the class is not zero on \(X_{k^{\mathrm s}}\) and \(\ell\) is
prime. The first case used nothing else about the fibres. After a further finite extension of \(k'\), the
pullbacks of the torsor along \(g_1\) and along \(f\) are trivial. Then \(g_1\) has \(\ell\) lifts to \(X_1\),
with pairwise disjoint images, whose union is the inverse image of \(g_1(S')\), and \(f\) has a lift \(f_1\). The
complement \(U_1\) of the \(\ell\) lifts is a connected finite étale cover of \(U'\). The section \(f_1\) meets
exactly one lift of \(g_1\) above the closed point, with the same contact multiplicity \(\mu\) and the same
scheme \(W\), because \(X_1\to X'\) is étale. The first case applies to \(X_1\), the \(\ell\ge2\) lifts and
\(f_1\), and gives the subgroup and the character inside \(\pi_1(U_1)\subset\pi_1(U)\).

Finally, \(\theta_n\) is surjective, so \(\theta_n^{\,\mu}\) has image of order \(n/\gcd(n,\mu)\); letting \(n\)
vary, the group \(\lambda_f(I)\) is infinite.
\end{proof}

\begin{remark}[What is excluded]
\leavevmode\clubpenalty=10000\relax\label{cl-rem:excluded}\ignorespaces
For \((g,\nu)=(0,1)\) the curve \(U\) is an affine line over \(S\). In residue characteristic zero its
fundamental group is that of \(S\), and the equivalence fails: the point \(1/\varpi\) does not extend, although
\(\lambda_f\) is trivial on \(I\) for every \(f_K\). He excludes exactly the types \((0,0)\) and \((0,1)\) in a margin of scan~74. The
case \(\nu=1\), \(g\ge1\), for which he expected a separate treatment (scan~78), is the second case of the proof:
the inertia of the cusp is trivial in homology, and one unramified cover of prime degree makes it visible.
\end{remark}

\begin{remark}[His formula, and the index \(\mu\)]
\leavevmode\clubpenalty=10000\relax\label{cl-rem:formula}\ignorespaces
Let \(T'\) be the projective limit of the groups \(\mu_n(\bar K)\) for \(n\) prime to \(p\); in residue
characteristic zero it is \(T=\widehat{\mathbb Z}(1)\). The characters \(\theta_n\) define a surjection
\(\theta\colon I\to T'\), whose kernel is the wild inertia group, and the characters \(\kappa_n\) define a
surjection \(\kappa\colon\pi_1(W)\to T'\), which identifies the tame fundamental group of \(W\) with \(T'\)
\cite[Exp.~XIII, Corollaire~5.3]{SGA1}. Lemma~\ref{cl-lem:local} says that
\(\kappa\circ(I\to\pi_1(W))=\mu\,\theta\). The image \(L_i\) of \(\pi_1(W)\) in \(\pi_1(U)\) is an inertia group of
the cusp \(g_i\), and by Proposition~\ref{cl-prop:extension} an element of \(\pi_1(W)\) that becomes trivial in
\(\pi_1(U)\) lies in the kernel of \(\kappa\). In residue characteristic zero this means: \(I\) and \(\pi_1(W)\)
are both identified with \(T\), the group \(\pi_1(W)\) embeds in \(\pi_1(U)\) as \(L_i\), and the restriction of
\(\lambda_f\) to \(I\) is multiplication by \(\mu\) followed by this embedding. This is the formula of scans~78
and~88. It holds for every \(\nu\ge1\) with \((g,\nu)\ne(0,1)\), as his margin on scan~78 expects.

In residue characteristic zero it follows that \(\lambda_f\) is injective, since it induces the identity on
\(G_K/I=\pi_1(S)\). It maps \(G_K\) into the normalizer of \(L_i\): the homomorphism \(\lambda_f\) factors through
the fundamental group of \(\operatorname{Spec}A^{\mathrm h}[1/z]\), where \(A^{\mathrm h}\) is the henselization of
\(\mathcal O_{X,x}\), and \(\pi_1(W)\) is a normal subgroup of that group. On scan~90 he states that the image of
\(G_K\) has index \(\mu\) in the normalizer of \(L_i\). This follows from the formula whenever \(L_i\) is its own
normalizer in the kernel of \(\pi_1(U)\to\pi_1(S)\), because both groups map onto \(\pi_1(S)\), with kernels
\(\mu L_i\) and \(L_i\). For the fibres of a family of hyperbolic curves over a field of characteristic zero, that
property is part of Theorem~\ref{thm-tangents-relative}. For the map
on the entire decomposition group and its unit term see
Proposition~\ref{prop:m149-contact}. In homology the formula
on the $\ell$-component sends $a$ to $\mu a e_i$ modulo
the diagonal in the sum of the boundary lines, by
\eqref{eq:m149-boundary-abelian}. Thus it loses precisely this
test when there is only one mark.
\end{remark}

\paragraph{From the trait to a base of any dimension.}
Let \(S\) now be a smooth connected variety over a field of characteristic zero, with function field \(K\), and
let \(U\to S\) be a relative curve as above. Let \(f\) be a rational section and \(s\) a point of codimension
one of \(S\). The local ring of \(S\) at \(s\) is a discrete valuation ring that is not henselian, so
Proposition~\ref{cl-prop:extension} does not apply as it stands. Lemma~\ref{cl-lem:local} does: its statement and
its proof hold for any discrete valuation ring, with \(I\) the inertia group of a place of \(\bar K\) above \(s\).
In characteristic zero \(\pi_1(W)\) is \(T\), and when \(U\) is a tower of hyperbolic curves over the ground field
the map \(\pi_1(W)\to\pi_1(U)\) is injective (Proposition~\ref{prop-m149-local-meridians}, the statement on
towers, for a point on one branch). So if \(f\) meets a cusp above \(s\), the inertia group of \(s\) in \(G_K\)
has infinite image in \(\pi_1(U)\), while it has trivial image in \(\pi_1(S)\). This gives his statement of
scans~70--71 in that case:

\begin{corollary}[Sections over a model]
\leavevmode\clubpenalty=10000\relax\label{cl-cor:model}\ignorespaces
Let \(S\) be a smooth connected variety over a field of characteristic zero, with function field \(K\), and let
\(U\to S\) be the complement, in a smooth proper relative curve \(X\to S\) with geometrically connected fibres, of
finitely many pairwise disjoint sections. Suppose \(U\) is a tower of hyperbolic curves over the ground field, in
the sense of Proposition~\ref{prop-m149-local-meridians}. Let \(f_K\in U(K)\). If the homomorphism
\(G_K\to\pi_1(U)\) induced by \(f_K\) factors through \(G_K\to\pi_1(S)\), then \(f_K\) extends to a section of
\(U\) over an open subset of \(S\) whose complement has codimension at least two. The converse holds if \(f_K\)
extends to a section of \(U\) over all of \(S\).
\end{corollary}
\sourcecredit{The statement is that of \citet[cote~149, scans~70--72]{GrothCote149}.}

\begin{proof}
The point \(f_K\) extends to a section \(f\) of \(X\) over an open subset \(S_1\) of \(S\) containing all
points of codimension one, because \(X\) is proper over \(S\). Let \(s\in S_1\) have codimension one. If
\(f(s)\) lay on one of the sections at infinity, the paragraph before the statement would give an inertia group
of \(s\) in \(G_K\) with infinite image in \(\pi_1(U)\), while that group lies in the kernel of
\(G_K\to\pi_1(S)\). So \(f\) maps every point of codimension one into \(U\). The set of points of \(S_1\) that
\(f\) maps to the sections at infinity is closed, and it is defined locally by one equation, since those
sections are divisors on \(X\) and \(f\) is not one of them; it contains no point of codimension one, so it is
empty. For the converse, a section of \(U\) over \(S\) induces a section of \(\pi_1(U)\to\pi_1(S)\).
\end{proof}

\paragraph{Extension in codimension two.}
\label{cl-par:hartogs}
On scan~71 the complement $Z$ has codimension at least two.
The last inequality on scan~72 reads $\geq1$. We need the
hypothesis on scan~71. Indeed, the section $x=t$ of the
punctured line over $t\ne0$ on the affine line meets the
missing zero at $t=0$. Scan~83 returns to the bound two in
the genus-zero case. There the normality used is that of $S$
itself, since the functions are to extend from the open into
$S$. See \cite[D07--D08 and D39]{IIIBNotesEarly149} and
\cite[scan~72]{IIIBRead149}.

\begin{proposition}[Extension over the missing set]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:hartogs}\ignorespaces
Let $S$ be smooth, connected and of finite type over a field of
characteristic zero. Let $X\to S$ be a smooth proper curve with
geometrically connected fibres of genus $g$, and $U$ its complement
of a finite étale divisor of degree $\nu$. Suppose $(g,\nu)\ne(0,0)$.
Every section of $U$ over the complement of a closed set of
codimension at least two in $S$ extends uniquely over $S$.
The same holds for a finite tower of such curves.
\end{proposition}
\sourcecredit{Grothendieck \cite[scans~70--72 and 83]{GrothCote149}
refers to Weil for the step in positive genus.
We give the resolution argument of \cite[C1]{M149Flagged}.}

\begin{proof}
Separatedness gives uniqueness on a reduced base, so the
assertion is local for the étale topology. Locally choose a
section $q$ of $X$ by smoothness, choosing a boundary section
if $g=0$. The linear system of $(2g+1)q$ embeds $X$ in a
projective space over a neighbourhood in the base. Indeed on a
geometric fibre the line bundle still has degree greater than
$2g-2$ after subtracting a scheme of length two. Thus $H^1$
vanishes even after that subtraction, so sections separate
points and tangent vectors. By cohomology and base change
\cite[Lemma~30.22.1 and Remark~30.22.2]{IIIBStacksCurves}
the sections before subtraction form a vector bundle commuting
with base change. Locally one can see this by cancelling the
invertible entries of the finite free complex at the base point.
Its reduction then has zero differentials and is concentrated
in degree zero. The resulting map is a closed immersion since it
is proper with finite fibres, hence finite
\cite[Lemma~30.21.1]{IIIBStacksCurves}, and surjectivity on
rings for a finite map can be checked on fibres by Nakayama's
lemma.

For $g\geq1$ take affine charts on the base, clear the
denominators of the homogeneous coordinates of the generic
point of the section, and principalize the ideal of those
coordinates. By Bierstone and Milman
\cite[Theorem~1.10, p.~216]{IIIBPrincipal} this requires only
a finite succession of blowups in smooth centres. See also
W\l{}odarczyk \cite[Theorem~1.0.1, p.~781]{ReconWlodarczyk}.
Dividing by a local generator of the transformed ideal now gives
a morphism. Its image lies in $X$ by density.

Consider the last blowup. Each geometric fibre is a point or a
projective space and maps into a single smooth curve of genus
$g$. On each line the map is constant, since a nonconstant map
would give $-2=d(2g-2)+\deg R$ with $d>0$ and effective
ramification divisor $R$ \cite{StacksRH}. Thus the map is
constant on each geometric fibre. Take the reduced image of the
blown-up base in the product of the preceding base with $X$
over $S$. The image is closed by properness. Its projection to
the preceding base is proper with singleton geometric fibres,
hence finite, and birational. It is an isomorphism by normality
of that base. This descends the map through the last blowup.
Descending repeatedly gives a section of $X$ over $S$.

For $g=0$ the linear system of $q$ identifies $X$ locally with
the projective line and we can send $q$ to infinity. The given
section is then a regular function off $Z$. It extends by
normality, since it is regular at every point of codimension one
\cite[Tag~031T]{TangStacks}.

In either case the inverse image of the boundary is an effective
Cartier divisor supported on $Z$. A nonempty one has a component
of codimension one, so this inverse image is empty. For a tower,
extend the first section and pull the next curve back to $S$
along it. Repeat the argument on that curve and continue up the
tower.
\end{proof}

The excluded case is real. The section $[x:y]$ of the constant
projective line over the punctured affine plane has distinct
limits on the two axes. For the affine line the extension
argument works, although the inertia test fails as in
Remark~\ref{cl-rem:excluded}.

\paragraph{The geometric kernel.}
\label{cl-par:fibre-injection}
To apply the test over $S$ one must still see the local inertia
in the group of the total space. For hyperbolic fibres there
is a short exact sequence
\begin{equation}\label{cl-eq:fibre}
 1\longrightarrow P=\pi_1(U_{\bar s})\longrightarrow
 \pi_1(U)\longrightarrow\pi_1(S)\longrightarrow1.
\end{equation}
Compare \cite[C4]{M149Flagged} and the proof of
Holzschuh, Schmidt and Stix
\cite[Theorem~5.6 and proof of Proposition~8.3, pp.~13 and 20]{IIIBHSSFamily}
at a geometric generic point. Here is a proof using the section
of the family obtained by base change to $U$.

Exactness from the middle on follows from
\cite[Exp.~XIII, 4.1 and 4.4]{SGA1}. For the first projection
$U\times_S U\to U$, the diagonal gives a section, so we have
injectivity on the left for this projection by
\cite[Exp.~XIII, 4.3--4.5]{SGA1}. Its kernel is $P$. Conjugation
by the diagonal gives an action of $\pi_1(U)$ on $P$. On pulling
back to $U_{\bar s}$ we have the product of the geometric curve
with itself. Its group is $P\times P$, as one sees by comparing
the split sequence for the first projection with the product
sequence using both projections. The comparison is the identity
on the kernel and on the quotient. The diagonal there acts on
the second factor by inner automorphisms. Hence the kernel of
$P\to\pi_1(U)$ is central in $P$, so trivial
\cite[Remark~1.1.3]{IIIBCombGC}. This proves
\eqref{cl-eq:fibre}, in particular the hypothesis
\eqref{eq-tangents-homotopy} of Chapter~\ref{ch:tangents-packet}.
Proposition~\ref{prop-m149-centerless-extension} now recovers
the extension from its outer action.

Whenever the sequence is short exact, the same fibre injects
after base change, by composition with the map to the original
total space. For a connected base change with the right-exact
sequence, the new group is therefore the fibre product of the
old group with the new base group over $\pi_1(S)$. Indeed the
comparison gives an isomorphism on both kernel and quotient.
This applies in particular to a henselian trait mapping to $S$.

The injectivity hypothesis matters outside the hyperbolic case.
The complement of zero in $\mathcal O_{\mathbb P^1}(-1)$ over
$\mathbb C$ is the punctured affine plane, by sending a pair
of a line and a nonzero vector on it to the vector. This space
retracts analytically onto $S^3$. By Riemann existence
\cite[Exp.~XII, Th\'eor\`eme~5.1]{SGA1} its étale fundamental
group is trivial, although that of the geometric fibre is
$\widehat{\mathbb Z}(1)$. In fact the generic section
$[1:t]\mapsto(1,t)$ in this description has a pole at infinity
and passes every test in the trivial total group.

\begin{corollary}[The criterion on the whole base]
\leavevmode\clubpenalty=10000\relax\label{cl-cor:allbase}\ignorespaces
In Proposition~\ref{cl-prop:hartogs} suppose at each step that
the type differs also from $(0,1)$ and that
\eqref{cl-eq:fibre} is exact for that step. This holds in
particular for a tower of hyperbolic curves over $S$.
A rational section extends to $S$ if and only if its lift
$G_K\to\pi_1(U)$ factors through $\pi_1(S)$, or equivalently
if it kills inertia at every point of codimension one of $S$.
Here $K=k(S)$ and $U$ denotes the top of the tower.
\end{corollary}
\sourcecredit{See \cite[C2, C4 and C5]{M149Flagged} for the
trait argument, the exactness requirement and the use of purity.}

\begin{proof}
The kernel of $G_K\to\pi_1(S)$ is the closed normal subgroup
generated by these inertia groups. Indeed, in a finite Galois
quotient killing them the normalization is finite since $S$ is
of finite type over a field. It is étale in codimension one and
then everywhere by purity \cite[Tag~0BMB]{M149StacksPurity}.
The converse follows by restricting finite étale covers to the
traits.

For a single curve, work over the henselization of each such
trait. If the proper extension meets the boundary, the local
formula gives nontrivial inertia in the geometric fibre. One
can split the boundary by an unramified extension and apply
Lemma~\ref{cl-lem:local} and Proposition~\ref{cl-prop:extension}.
For two marks in genus zero the peripheral group is the whole
geometric group. With empty boundary properness suffices.
By \eqref{cl-eq:fibre} the nontrivial image would survive in
$\pi_1(U)$. Thus the proper extension over the original local
ring avoids the boundary. Spread each section to a neighbourhood
by finite presentation and apply Proposition~\ref{cl-prop:hartogs}.

For a tower, project to the first step, extend, and pull back
the second step along the extended section. Its group is the
fibre product just described. Inertia has trivial image in both
factors, so we can apply the single-curve argument again. This
proves extension by induction. An actual section gives the
factorization by functoriality.
\end{proof}

In particular the section on the open of
Corollary~\ref{cl-cor:model} extends over $S$ whenever
$(g,\nu)\ne(0,0)$, by Proposition~\ref{cl-prop:hartogs}.
Another consequence concerns the maximal open of definition of
a rational section in that proposition. Its complement, if
nonempty, is pure of codimension one. Indeed, remove the other
components of the complement. Any component of codimension at
least two would then admit extension across it. For a single
curve the multiplicities on the missing divisors are the positive
orders of contact with the boundary. The resulting divisor
$\sum_\alpha\mu_\alpha D_\alpha$ is Cartier on the regular base. A global map to the compactification
is unnecessary here. In genus zero even the compactified section
can have indeterminacy at a crossing, as $[x:y]$ shows.
See \cite[RN093-01--RN094-02]{IIIBNotesLate149} and
\cite[C9]{M149Flagged}.

\paragraph{When the point runs into a cusp (scans~86--98).}
The later pages draw the consequences of the formula. Let \(f\) meet the cusp \(g_i\) above \(s\), in residue
characteristic zero. On scan~90 he lists as equivalent: \(\lambda_f\) is injective on the decomposition group;
its restriction to inertia is \(\mu\) times the loop homomorphism of a cusp; that restriction is not trivial; the
section does not come from a section over the fundamental group of the henselian local ring; \(f\) is not defined
at \(s\) as a section of \(U\). These equivalences are Proposition~\ref{cl-prop:extension} and
Remark~\ref{cl-rem:formula}. He then
observes (scan~91) that such a section is almost a lifting: the decomposition group lies in the normalizer of
\(L_i\) in the fundamental group of the special fibre, an extension of \(G_k\) by \(T\), so every splitting of
\(G_K\to G_k\) gives a section of the special fibre that lies in the packet of the cusp \(g_i(s)\). Such
splittings exist in residue characteristic zero (Proposition~\ref{prop-m149-inertia-splitting}); a compatible
system of roots of a uniformizer gives one. In this sense a point that degenerates to a cusp specializes to
sections in the packet of that cusp, one for each splitting, and the multiplicity \(\mu\) enters as the index
above.

Scans~91--95 then consider the whole family of specializations of the section of \(f_K\): at the points \(s\)
where \(f\) is defined, the section of the fibre defined by the point \(f(s)\); along a component \(D_\alpha\) of
the divisor where \(f\) meets the cusps, the sections in the packet of the cusp, which he relates to the local
equations of \(D_\alpha\) through the conormal bundle. He asks how these sections specialize at the points of
\(D_\alpha\) where the relevant section of the conormal bundle has a zero or a pole, and sets the question aside
as one about formal neighborhoods of a section rather than about global curves (scans~95--96).
Theorem~\ref{thm-tangents-relative} and Theorem~\ref{thm-tangents-generic} of Chapter~\ref{ch:tangents-packet}
treat the points where the normal vector is regular and nowhere zero. We
give the divisorial calculation, keeping track of the choice
of a transverse parameter.

\begin{question}[Specialization of sections in a packet]
\leavevmode\clubpenalty=10000\relax\label{cl-q:specialization}\ignorespaces
In the situation of Theorem~\ref{thm-tangents-relative}, let a section in the packet of a cusp be given over the
generic point of the base by a rational section of the normal bundle that has a zero or a pole of order \(m\)
along a divisor \(D\) of \(S\). Describe the homomorphism it induces on the decomposition group of \(D\), and its
specializations along \(D\), in terms of \(m\) and of the normal bundles of \(D\) in \(S\) and of the cusp in
\(X\).
\end{question}

\begin{proposition}[Specialization along a divisor]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:leading}\ignorespaces
In Question~\ref{cl-q:specialization}, write $V$ for the
normal line at the cusp and $D$ for a prime divisor of $S$.
Write $F=k(D)$, $N=N_{D/S}$ on the regular locus of $D$ and
$m=\operatorname{ord}_D(v)$ for the signed order of the rational
vector $v$ in $V$. A pole has negative order. Put
$T=\widehat{\mathbb Z}(1)$. The leading term of $v$ is an
isomorphism of lines over $F$
\begin{equation}\label{cl-eq:leading}
                 N^{\otimes m}\longrightarrow V|_D .
\end{equation}
Negative powers use the dual line. This gives on a dense
regular open of $D$ a map of punctured lines
$N^\times\to V^\times|_D$ over the power map $y\mapsto y^m$
on the multiplicative group.

Take a local equation $t$ of $D$ and a frame $b$ of $V$,
and write $v=t^m u b$ with $u$ a unit at the generic point of
$D$. After choosing paths and compatible roots, the map on
the decomposition group of $D$ takes the following form in the
cusp normalizer over $F$.
\begin{equation}\label{cl-eq:signed-contact}
  T\rtimes G_F\longrightarrow T\rtimes G_F,\qquad
  (\tau,g)\longmapsto (m\tau+\beta(g),g),\qquad
  [\beta]=\kappa_F(\bar u).
\end{equation}
For $m\ne0$ the map is injective with image of index $|m|$
in this normalizer. To obtain the homomorphism to $\pi_1(U)$,
compose with the map from the fibre at $\operatorname{Spec} F$.
A residue splitting of class $[a]\in H^1(F,T)$ relative to
the roots of $t$ gives the specialized section of class
\[
                    \kappa_F(\bar u)+m[a]
\]
relative to $b$. For a nonzero normal vector $y$ to $D$ with
$t(y)=c$ this is the class of $\bar u c^m$.
\end{proposition}
\sourcecredit{Deligne \cite[\S\S15.19--15.21 and 15.26,
pp.~239--242]{TangDeligne} describes principal parts and
tangential fibre functors. Compare the contact formula in
\cite[C3 and C9]{M149Flagged}, the calculation for a rational
function in \cite[D.4]{IIIB149Push} and the questions in
\cite[RN095-01--RN096-01]{IIIBNotesLate149}.}

\begin{proof}
Write $\bar t$ for the class of $t$ in $I_D/I_D^2=N^\vee$.
The tensor $\bar u b\otimes\bar t^{\otimes m}$ gives
\eqref{cl-eq:leading}. Indeed replacing $t$ by $ht$ and $b$
by $jb$ replaces $u$ by $h^{-m}j^{-1}u$, so the tensor is
unchanged. This also proves the assertion for a pole. The
map of punctured lines takes $y$ to the image of $y^{\otimes m}$.
It is defined wherever $D$ is regular and the tensor is regular
and invertible. This includes the regular locus away from the
other components of the divisor of $v$.

Take the henselization of the discrete valuation ring of $D$.
Its fraction field has absolute Galois group the chosen
decomposition group. Since the residue characteristic is zero,
inertia is $T$ and fixing roots of $t$ gives the indicated
splitting. By Theorem~\ref{thm-tangents-relative} the map
associated with $v$ factors through the punctured normal line.
The frame $b$ over the henselization splits its extension.
After pullback to $G_F$ the extension is that of the punctured
line over $F$, since the map on geometric kernels is the
identity. This is the base change argument following
\eqref{cl-eq:fibre}, applied also to the normalizer via the
tangential map. Thus the group at the target of
\eqref{cl-eq:signed-contact} is the normalizer in $\pi_1(U_F)$.
The map $G_F\to\pi_1(S)$ need not be injective. The index here
is computed before mapping to the total space.

At level $n$ a root of the scalar of $v$ is
$(t^{1/n})^m u^{1/n}$. The first factor gives $m\tau$ by the
root convention of Lemma~\ref{cl-lem:local}, also when it is
a reciprocal. The second root lifts a residue root by Hensel's
lemma, giving $\beta(g)$. The roots may be taken compatibly.
This proves \eqref{cl-eq:signed-contact}. Its image maps onto
$G_F$ and meets the geometric group in $mT$, proving the
assertion about the index. Restricting to $(a(g),g)$ proves
the formula for a splitting. If $m=0$ the homomorphism kills
inertia and gives ordinary specialization of the unit.

On the regular open above, choosing a nowhere vanishing section
of $N$ gives a section of $V^\times|_D$ by
\eqref{cl-eq:leading}. Pullback of covers along the map of
punctured lines commutes with restriction to every point there.
In particular the formula with $c$ specializes wherever the
chosen vector and the tensor are both regular and invertible.
\end{proof}

\paragraph{Which vector on scan~95?}
In the notation of scan~94 let a point meet the cusp along
$D_\alpha$ with multiplicity $\mu>0$. Where the map of the
compactified curves is defined and the contact is given by
$z\circ f=t^\mu u$ with $u$ a unit, the first nonzero term
of $f^*$ gives
\[
  I_{\rm cusp}/I_{\rm cusp}^2\big|_{D_\alpha}
      \longrightarrow
      (I_{D_\alpha}/I_{D_\alpha}^2)^{\otimes\mu},
     \qquad \bar z\longmapsto\bar u\,\bar t^{\otimes\mu}.
\]
The left side is pulled back along the cusp. Dualizing gives
$L:N_{D_\alpha/S}^{\otimes\mu}\to V|_{D_\alpha}$.
A local equation as on scan~95 prescribes a \emph{conormal}
vector $\xi$. The corresponding tangent is $L(y^{\otimes\mu})$
where $\xi(y)=1$. Changing $\xi$ to $h\xi$ therefore multiplies
this tangent by $h^{-\mu}$. A lift with the same first jet
changes nothing, since every principal unit has a unique
$n$th root reducing to one. Compare the discussion of bases on
scans~77--78 of cote~140-2 \cite{IIIBGroth140B}. The sign in
the choice between $z$ and $-z$ on scan~238 of cote~140-3
\cite{IIIBGroth140C} matters over $\mathbb Q$. Reversing the
parameter changes the resulting tangent by $(-1)^\mu$. For
odd $\mu$ the difference is already visible on square classes.
This calculation does not choose a distinguished parameter.
Compare Lemma~\ref{lem-tangents-localmap} and the discussion
of a change of parameter in Tome~III.A, Chapter~18,
\emph{Splittings at a puncture}.

Now let $B$ be a prime divisor on the regular part of $D_\alpha$.
In applying Proposition~\ref{cl-prop:leading} a second time,
the order to use is
\[
               m=\operatorname{ord}_B L
                    -\mu\operatorname{ord}_B\xi.
\]
Thus a zero of the conormal datum of order $r$ gives $-\mu r$
when $L$ is a unit. One must still know the leading unit.
For instance if $z\circ f=t^\mu w^\nu u$ with $w$ a transverse
parameter and $u$ a unit, take $D_\alpha=(t=0)$ and $B=(w=0)$
on it. Then $\operatorname{ord}_B L=\nu$. Taking a root of
this product also gives the two inertia multipliers $\mu,\nu$
directly, as in \cite[RN093-03]{IIIBNotesLate149}.

For $m\ne0$ there is no section descending through the residue
quotient of the decomposition group. One may choose a splitting,
or iterate the calculation down a specified regular flag with
successive normal directions. The formula supplies no
choice-independent vector on an arbitrary singular stratum.

\paragraph{Why taking the value fails.}
At the place $t=0$ of $\mathbb Q(t)$ twist the splitting fixing
the roots of $t$ by $\kappa_{\mathbb Q}(2)$. The pullbacks of
the Kummer classes of $t$, $t-1$ and $t+1$ are those of
$2,-1,1$ respectively \cite[D.4]{IIIB149Push}. The first
would require $t=2$ under ordinary evaluation with nonzero
values, since rational numbers inject into their Kummer
completion by valuations and sign. But that gives $t-1=1$,
whose square class already differs from that of $-1$.
At a pole the same calculation gives, for example, the class
of $1/2$ for $t^{-1}$.

Scans~96--98 return to a point section and propose to study all the sections that it defines over the Galois
groups of subfields and of residue fields of \(K\) together; nothing is stated there beyond the case already
treated, in which \(f\) is defined at \(s\).

\section{The conjecture as a statement about fixed points}
\label{cl-sec:fixed}

Let \(U\) be a hyperbolic curve over a field \(K\) finitely generated over \(\mathbb Q\), with smooth completion $X$.
Write $\widetilde U$ for the universal connected finite-\'etale
cover of $U_{\bar K}$ and $\Omega$ for its function field.
The normalization $X'$ of $X$ in $\Omega$ on scan~58 adds the
lifts of the cusps to $\widetilde U$. Throughout, fixed points of
$X'$ mean compatible geometric closed points on the smooth
completions of the covering curves. The stabilizers of the
added points in the geometric group are their inertia groups.
A section of $\pi_1(U)\to G_K$ gives a semilinear action of
$G_K$ on $\widetilde U$, continuous on the discrete field
$\Omega$, making the projection to $U_{\bar K}$ equivariant
for the usual action. Conversely these conditions give a
section, as explained in Proposition~\ref{cl-prop:action}.

\paragraph{Conjecture~B (scan~59).}
Every such action of \(G_K\) has exactly one fixed point in \(X'\).

He takes the statement apart on scans~59--60. A fixed point in \(\widetilde U\) lies over a rational point of
\(U\), and its uniqueness says three things: the rational point is determined by the section; the image of the
section has trivial centralizer in the geometric fundamental group; and the section does not at the same time
normalize the inertia group of a cusp. A fixed point at infinity lies over a rational cusp, and its uniqueness
says that the section normalizes the inertia group of one cusp only, and only one inertia group over that cusp.

In the language of this tome, the open subgroups of \(\pi_1(U)\) that contain the image of the section are the
neighborhoods of the section, and a fixed point in \(X'\) is a compatible system of rational points on the
completions of the neighborhoods. Its existence is therefore the alternative of Conjecture~A, by
Propositions~\ref{prop:sec-fixed-point-lifting} and~\ref{prop:sec-compactified-tower}. The first uniqueness
statement is Corollary~\ref{cor-m149-curve-point-injectivity}. That a section cannot be of both kinds is recalled
from the work of Stix in Chapter~\ref{ch:section-neighbourhoods}. On scans~54--55 and~60 he singles out type $(0,3)$.
Filling both cusps there leaves an affine line, so the resulting section
classes cannot separate the two points. The remedy he proposes on
scan~55 is to recover inertia as a fixed subgroup. Theorem~\ref{cl-thm:cyclotomic}
proves this formula and the triviality of the geometric centralizer
of the whole section. For the separation itself see also
\cite[Theorem~17]{TangStix}.

\paragraph{The stronger form (scans~61--62).}
Let \(\Gamma^\circ\subset G_K\) be the kernel of the cyclotomic character. He conjectures that already
\(\Gamma^\circ\), acting through a section, has exactly one fixed point in \(X'\), which is then fixed by
\(G_K\). For the section of a rational point this says that no element of the geometric fundamental group other
than \(1\) is fixed by \(\Gamma^\circ\). For a section in the packet of a cusp, \(\Gamma^\circ\) centralizes the
inertia group \(L\) of the cusp that the section normalizes, since \(G_K\) acts on \(L\) through the cyclotomic
character. The conjecture says that \(L\) is the whole group of elements fixed by \(\Gamma^\circ\). He then asks whether all the
statements hold for an action of \(\Gamma^\circ\) alone, that is, over base fields finitely generated over a
cyclotomic field that need not be finite over \(\mathbb Q\).

\paragraph{Conjecture~B\('\) (scan~63).}
Grothendieck calls a universal cover of a hyperbolic curve
over $\bar K$ a Poincar\'e curve. The isomorphism class depends
only on the class up to common finite \'etale cover
(Proposition~\ref{prop-m149-common-cover}). Write $\mathcal U$
for this curve and $\mathcal X$ for its completion. For $K$
finitely generated over $\mathbb Q$, or in the proposed extension
over a cyclotomic field, the assertion is that for every
semilinear action of $G_K$ on $\mathcal U$, the subgroup
$\Gamma^\circ$ has exactly one fixed point on $\mathcal X$.
The action need no longer be given with a covering group
that it normalizes. We distinguish the continuous reading
and the abstract one below.

We first take the case of an action supplied by a section, retaining
the curve and the covering group. The two questions on scans~55--56
and~61 then have the following form.

\begin{question}[Fixed elements of the kernel of the cyclotomic character]
\leavevmode\clubpenalty=10000\relax\label{cl-q:cyclotomic}\ignorespaces
Let \(U\) be a hyperbolic curve over a number field \(K\) and \(x\in U(K)\). Is \(1\) the only element of the
geometric fundamental group of \(U\) that is fixed by \(\Gamma^\circ\) acting through the section of \(x\)? For a
section in the packet of a rational cusp, is the group of elements fixed by \(\Gamma^\circ\) the inertia group of
that cusp?
\end{question}

Both answers are yes. On scan~61 the assertion about the
fixed subgroup is an implication of the uniqueness of a
fixed point \cite[C061.1--C061.4]{IIIBNotesEarly149}.
Normality makes a unique fixed point for the cyclotomic
kernel fixed by the whole group. Restriction alone gives
no converse, as one sees already on the Tate line.
The essential arithmetic distinction is between
the Jacobian of a proper curve and the torus contributed by its
punctures. All roots of unity become rational over the cyclotomic
extension. The torsion of each Jacobian there remains finite.
We follow the arguments in
\cite[Statements A1--A7, AE1, C4 and D0a--D0b]{IIIBKernel}
and \cite[A.16--A.17 and F.1]{IIIBPoints}. The reduction to
cyclic groups and the use of Jacobians to separate cusps go
back here to Claude Fable's reading of these pages
\cite[round~2, R2, and reader's notes, \S2]{IIIBReading149}.
The distinction in those notes is useful. If one first insists
that a subgroup contain the whole centralizer, two lifts in a
single centralizer orbit cannot be distinguished on its cover.
We separate fixed lifts first.

\begin{theorem}[Fixed points and fixed elements]\leavevmode\clubpenalty=10000\relax\label{cl-thm:cyclotomic}\ignorespaces
Let $K$ be finitely generated over $\mathbb Q$ and $U/K$ a smooth
geometrically connected hyperbolic curve. Write
$\Delta=\pi_1(U_{\bar K})$ and fix an actual continuous section
$s:G_K\to\pi_1(U)$. For every open subgroup $H$ of
$\Gamma^\circ=G_{K(\mu_\infty)}$, including $\Gamma^\circ$ itself,
\[
 (X')^{s(H)}=(X')^{s(G_K)},\qquad
 \#(X')^{s(H)}\leq 1.
\]
Here points of $X'$ are compatible geometric points of the
compactified covers. Moreover
\[
 C_\Delta(s(H))=
 \begin{cases}
 I_{\tilde c}&\text{if $s$ fixes a lifted cusp $\tilde c$,}\\
 1&\text{otherwise.}
 \end{cases}
 \qquad C_\Delta(s(G_K))=1.
\]
In the first case $\tilde c$ is unique and lies over a rational cusp.
Changing the representative of the section conjugates the subgroups
and translates the fixed point by the same element of $\Delta$.
\end{theorem}

\begin{proof}
\emph{The arithmetic over the cyclotomic extension.}
For a field $F$ finitely generated over $\mathbb Q(\mu_\infty)$
and an abelian variety $A/F$, we use
\[
 \#A(F)_{\rm tors}<\infty,\qquad
 T(A)^{G_F}=0,\qquad
 \bigcap_{n\ge1} nA(F)=0,\qquad T(A)=\prod_\ell T_\ell(A).
\]
The middle assertion follows from the first since a nonzero invariant
Tate vector gives rational torsion of unbounded order.

First suppose $F$ is finite over $\mathbb Q(\mu_\infty)$.
Choose a number field $k\subset F$ over which $A$ is defined and
such that $F=k(\mu_\infty)$. We may enlarge $k$ inside $F$ to
include any specified finite list of coefficients.
Ribet's theorem \cite[Appendix, Theorem~1, p.~315]{IIIBRibet1981}
gives the first assertion. For the last, take $P$ in the intersection
and include its coordinates in $k$. Choose compatible
$P_j\in A(F)$ with $[j!]P_j=P$. Indeed each finite list of
compatibilities is satisfied by a division point at its highest
factorial, and the sets of choices at the individual levels are
finite. The cocycle
\[
 b(\sigma)=(\sigma P_j-P_j)_j\in T(A),\qquad \sigma\in G_k,
\]
vanishes on the normal subgroup $G_F$. For $h\in G_F$ compute
$b(h\sigma)$ both as $h b(\sigma)$ and as
$b(\sigma)+\sigma b(\sigma^{-1}h\sigma)=b(\sigma)$.
Thus $b(\sigma)$ is invariant and hence zero. All the divisions
are rational over $k$. By Mordell--Weil their common multiple
$P$ belongs to $\bigcap_n nA(k)=0$.

One can dispense with the compatibility choices
\cite[\S\S0--1]{IIIBAVKF}. Put $e=\exp A(F)_{\rm tors}$.
For each $n$ choose $B_n\in A(F)$ with $[n]B_n=P$. For
$\sigma\in\operatorname{Gal}(F/k)$ the difference
$\sigma B_n-B_n$ is $n$-torsion in $A(F)$. Thus $[e]B_n$ lies in
$A(k)$ and $[e]P\in\bigcap_n nA(k)=0$. Taking $n=e$ gives
$[e^2]B_e=0$, so $B_e$ is torsion and $P=[e]B_e=0$.
This proves the nondivisibility needed for the Kummer map of
Tsujimura \cite[Theorem~3.1 and Corollary~3.2, author
pp.~33--34]{IIIBTsujimura2020}, directly from Ribet and
Mordell--Weil. His corollary passes from abelian varieties to
hyperbolic curves by a cover of positive genus. Below we explain
how to keep a prescribed section while taking that cover.

In general write $F=K_0(\mu_\infty)$ with $K_0$ finitely generated
over $\mathbb Q$. Include in $K_0$ coefficients for $A$ and, for
the last assertion, the coordinates of a proposed nonzero $P$.
Its field of algebraic constants $k$ is a number field.
Take a smooth geometrically integral model $S/k$ of $K_0/k$,
shrinking it until $A$ extends to an abelian scheme and, when
applicable, $P$ to a section disjoint from zero. Over this one
open set all multiplication maps $[n]$ are finite étale.
Put $S'=S_{k(\mu_\infty)}$. Every $F$-rational point of a torsion
scheme or of $[n]^{-1}(P)$ extends over $S'$ since its closure is
finite birational over a normal base. Two sections of a finite
étale scheme over $S'$ agreeing at one geometric point agree
everywhere, by connectedness and the open and closed diagonal.
Specialize at a closed point $x$ of $S$, using an embedding of
$k(x)$ into $\bar k$. This injects the torsion into
$\mathcal A_x(k(x)(\mu_\infty))_{\rm tors}$, where $\mathcal A$ is
the abelian scheme. It would also give every division of the nonzero
$P_x$ over the same field. The number field case proves both claims.

\emph{Uniqueness on the completed cover.}
We first need only a section over such a field $F$. This
generality will matter in the proof of
Proposition~\ref{cl-prop:residue-fixed}. Compare
\cite[B.15a]{IIIB149Push} and the use of finite neighborhoods in
\cite[Theorem~14 and Proposition~44]{StixCuspidal2008}.
Two distinct
fixed points differ on a finite geometric cover. Refine it by a
characteristic cover whose completion has positive genus.
For this, in genus zero carry three punctures to $0,1,\infty$
and take also the cover $w^3+v^3=1$ by $z=w^3$ away from the
punctures. Its completion has genus one. A common connected
refinement retains positive genus by Riemann--Hurwitz. An open
characteristic refinement exists since the finitely generated
profinite group $\Delta$ has only finitely many subgroups of each
fixed index. Compare Proposition~\ref{prop:sec-high-genus}.

If $N$ is the resulting characteristic subgroup, $N s(G_F)$
defines the descended cover over $F$. On its completion $Y$ the
two points give distinct $F$-points $v_1,v_2$. Their sections on
$Y$ agree up to geometric conjugacy. Indeed their chosen lifts are
fixed by the same $s(G_F)$, and the map to $\pi_1(Y)$ kills the
boundary inertia, so even at a cusp the induced section is the
one attached to the image point. Map $Y$ to its Jacobian with
origin $v_2$. Pulling back multiplication by $n$ gives equal
Kummer classes at the two points. Thus $[v_1-v_2]$ belongs to
$nJ_Y(F)$ for every $n$. By the arithmetic just proved it is
zero. A function with divisor $v_1-v_2$ would have degree one,
contrary to the genus of $Y$.

Now take $F=\bar K^H$, finite over $K(\mu_\infty)$.
The argument applies to the restriction of $s$. If $p$ is fixed
by $s(H)$ and $\sigma\in G_K$, both $p$ and $s(\sigma)p$ are fixed
by $s(H\cap\sigma H\sigma^{-1})$. This intersection is still open
in $\Gamma^\circ$, so uniqueness gives $s(\sigma)p=p$. This also
proves the equality when the fixed sets are empty.

\emph{Recognition of inertia.}
Take $1\ne z\in C_\Delta(s(H))$. For each open normal subgroup
$N$ of $\Delta$ put $J=N\overline{\langle z\rangle}$.
After a finite extension $F'/F$ the section stabilizes $J$ under
conjugation. Indeed the action on the finite quotient by a
characteristic subgroup contained in $N$ suffices. As before,
$J s(G_{F'})$ gives a curve with geometric group $J$.
Let $Y_J$ denote its completion and $S_J$ its geometric boundary.
There is an equivariant exact sequence
\[
 \bigoplus_{u\in S_J}\widehat{\mathbb Z}(1)
 \longrightarrow J^{\rm ab}\longrightarrow T(J_{Y_J})
 \longrightarrow 0 .
\]
Here $J_{Y_J}$ is the Jacobian of $Y_J$. The first map is induced
by the inertia groups. For nonempty boundary its kernel is the
diagonal, by the single relation among the oriented peripheral
loops \cite[(3.1), p.~7]{TangStix}. The image of $z$ in the
last Tate module is fixed by $G_{F'}$, hence zero.

The cyclic group $J/N$ is therefore generated by the images of
the peripheral groups, since its generator $zN$ is their sum
in this abelian quotient. This already excludes proper $U$ by
taking $N$ missing $z$. In the affine case choose a nontrivial
primary component $z_\ell$ of $z$ in the procyclic group it
generates. In a finite cyclic group generated by subgroups, one
of those subgroups contains the entire $\ell$-primary part.
Indeed its order need only have the largest $\ell$-valuation.
Consequently $z_\ell$ fixes a cusp at level $N$, since the
image of each peripheral group is the stabilizer of a lift in
the cover with group $J/N$. This is the cyclic quotient argument
for inertia recognition. Compare Nakamura
\cite[\S2.1, Lemma~(2.1.4)]{IIIBNakamura1994} and Stix
\cite[Theorem~30]{TangStix}.

The finite sets of such fixed cusps have a common compatible
choice by compactness, taking a common refinement for each finite
list of levels. Thus $z_\ell\in I_{\tilde c}$ for a lifted cusp
$\tilde c$. This lift is unique since the inertia groups of
distinct lifts intersect trivially \cite[Proposition~16]{TangStix}.
As $z$ commutes with $z_\ell$, it preserves that lift, and
$z\in I_{\tilde c}$. The same argument applies to every element
of $s(H)$, so $\tilde c$ is the unique fixed point already
considered. Conversely $s(H)$ acts trivially on this inertia by
the cyclotomic formula in Chapter~\ref{ch:section-neighbourhoods}.
This proves the two alternatives for the centralizer. Finally
$\chi(G_K)$ is open in $\widehat{\mathbb Z}^{\times}$ since the
field of algebraic constants of $K$ is a number field. On each
$\mathbb Z_\ell(1)$ some element acts by a scalar different
from $1$, so no nonzero vector survives the full action.
\end{proof}

For a variant which does not assume a splitting, see
Tome~III.A, Chapter~18, \emph{The loops fixed by a section},
and \cite[A.16--A.17 and F.1]{IIIBPoints}. For any closed
$B\subset\pi_1(U)$ with open image in $\Gamma^\circ$,
the same centralizer alternative holds, with a lift fixed by
$B$ in the nontrivial case. Indeed take $z\in C_\Delta(B)$
and $J$ as in the inertia argument. For an open normal
$O\subset\pi_1(U)$ with $O\cap\Delta\subseteq N$, use the
cover defined by $JO$. The image of $B\cap JO$ is still
open in $\Gamma^\circ$, so the Jacobian argument still
applies. Thus each nonidentity centralizing element lies
in a unique inertia.

Write $C=C_\Delta(B)$ and suppose it lies in no single
inertia. The lifted cusps whose inertias meet $C$ nontrivially
then have at least two $C$-orbits, by the coset argument
given below for the Fermat cubic
(\hyperref[cl-para:fixed3]{the geometrically pro-$3$ case}).
Separate two orbits on a finite cover with group $CN$
for $N$ normal open in $\Delta$. Compactness permits this,
since otherwise the closed sets of elements carrying one cusp
to the other at each level would have a common element.
If there are just two cusps, the completion has positive
genus by hyperbolicity. Pull back a connected unramified
double cover of the completion, available by the surface
presentation. The new group still contains $C$, since each
element of $C$ dies on filling, and there are four cusps.
Take nonidentity $x,y$ in $C$ in the two chosen inertias,
with boundary classes $a e_1,b e_2$ modulo the diagonal.
Both $a,b$ are nonzero. With four or more cusps $xy$
lies on no boundary line, by the unused coordinate. With
three, $xy$ and $x^2y$ could lie only on the third line,
forcing both $a=b$ and $2a=b$. This too is impossible.
Thus if $C\ne1$, it lies in one inertia. Every element
of $B$ fixes its lift and acts trivially on that entire
inertia, giving equality. Conversely a lift fixed by $B$
contributes its entire inertia.

Thus for actions arising from sections over finitely generated
extensions of $\mathbb Q$, existence is precisely the part of
Conjecture~B needed for Conjecture~A. For the number-field result
and the additional inputs over larger fields, see
pp.~\pageref{par:iiib-gln} and~\pageref{par:iiib-gln-fields}.
The argument uses the
finite covers of a given curve throughout. The passage to actions in
Conjecture~B$'$ requires a separate descent argument.

\paragraph{A point above a residue splitting.}
\label{cl-par:residue-fixed}
The fixed subgroup also distinguishes the three possible
specializations of a point in the situation of (30) and (31)
on scans~100--102 of cote~149. Here we retain \emph{both}
sections. We use \cite[B.15, B.15a and B.15u]{IIIB149Push}.
The arithmetic input for a component is the finite-cover
argument of Stix \cite[Theorem~14, p.~6 and Appendix~B,
pp.~22--23]{StixCuspidal2008}, \cite[Theorem~17]{TangStix},
with the nondivisibility proved above.

Return to the split stable marked model over $R$ in
Proposition~\ref{prop:m149-node-inertia}, with $k$ finitely
generated over $\mathbb Q$. In particular $K$ is the fraction
field of $R$, and we use the full geometric group $\Delta$.
Let $s_x:G_K\to E$ be a representative of the section of
$x\in U(K)$. For any continuous splitting $s:G_k\to G_K$
put
\[
       F=k(\mu_\infty),\qquad H=(s_x\circ s)(G_F).
\]
Thus $H$ acts on $\Delta$ by actual automorphisms. An outer
action alone would only act on conjugacy classes.

\begin{proposition}[The fixed subgroup after specialization]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:residue-fixed}\ignorespaces
Write $\bar x$ for the specialization of $x$ on the proper
model. With the lifts selected by the point path one has
\[
 \Delta^H=
 \begin{cases}
  1&\text{if $\bar x$ is smooth and unmarked},\\
  \Delta_c&\text{if $\bar x$ is a mark $c$},\\
  \Delta_e&\text{if $\bar x$ is a node $e$}.
 \end{cases}
\]
The last two answers give the whole peripheral group for
every possible contact order. A change of point path conjugates
the answer.
\end{proposition}

\begin{proof}
\emph{What the chart gives.}
The point extends by properness. At the node use $zw=\varpi^m$,
absorbing the unit in $w$. In $R$ we have
\[
  z(x)=\varpi^a u,\qquad w(x)=\varpi^{m-a}u^{-1},
       \quad u\in R^\times,\quad 0<a<m .
\]
On roots of the two parameters the image of
$s(g)=(b_g,g)$ under the point section has coordinates
\[
       a b_g+\kappa_{\bar u}(g),\qquad
       (m-a)b_g-\kappa_{\bar u}(g).
\]
Here $\kappa$ is the Kummer cocycle for compatible roots.
Roots of the unit are unramified. The coordinates add to
$m b_g$, as in \eqref{eq:m149-node-coordinates}.
Hence $H$ fixes the lifted edge and centralizes its
antidiagonal, since $\chi(G_F)=1$. At a mark the analogous
coordinate is $\mu b_g+\kappa_{\bar u}(g)$ for contact
order $\mu$. This uses the calculation of
Proposition~\ref{prop:m149-contact} on the smooth chart,
which is unchanged by nodes elsewhere. Again the full
peripheral group is centralized. We still have to exclude
fixed elements elsewhere in $\Delta$.

\emph{Sections at vertices.}
Keep the punctures at the marks on the normalized components,
but take only the nodes as edges in the graph of groups.
The standard profinite tree $\mathcal T$ for this graph has
vertex and edge spaces
\[
 V(\mathcal T)=\coprod_v\Delta/\Delta_v,\qquad
 E(\mathcal T)=\coprod_{e\ {\rm node}}\Delta/\Delta_e .
\]
Indeed the vertex and edge groups inject, and the branch
subgroups are proper since the punctured components are
hyperbolic. See Zalesskii and Mel'nikov
\cite[\S3.7 and Proposition~3.8, pp.~419--420]{IIIBZM}.
With no nodes take just one vertex. The arithmetic group $E$
acts continuously, by transport of the lifts on finite covers
\cite[Example~2.5 and Remark~2.5.1]{IIIBCombGC}.
The incidence maps come from the two branches. Split reduction
lets us distinguish these even at a self-intersection, so there
are no inversions.

For a vertex lift $\tilde v$ write $Y_v$ for the corresponding
normalized component punctured at the special points. We claim
that the stabilizer in $E$ has the form
\begin{equation}\label{cl-eq:vertex-pullback}
       D_{\tilde v}\simeq\pi_1(Y_v)\times_{G_k}G_K.
\end{equation}
In fact the induced log structure on $Y_v$ is pulled back from
the log point, with chart $1\mapsto 0$. In the comparison on
covers of Proposition~\ref{prop:m149-node-inertia}, restriction
here amounts to adjoining roots of this one base generator
and taking ordinary finite étale covers of $Y_v$. More precisely,
a common multiple of the finitely many local Kummer indices
makes a given cover strict after saturated base change
\cite[proof of Proposition~1.5, p.~1437]{IIIBLepage}.
Indeed any sharp Kummer extension of $\mathbb N$ here is
contained in $\frac1n\mathbb N$ for some $n$, and $Y_v$
is quasi-compact. A strict log étale cover is étale. The
root of order $n$ gives the base ring $k[w]/(w^n)$, and
reduction does not change finite étale covers
\cite[\href{https://stacks.math.columbia.edu/tag/0BQB}{Tag~0BQB}]{M149StacksHenselian}.
Conversely the ordinary covers pull back strictly.
Thus the geometric kernel over the log point is
$\pi_1(Y_{v,\bar k})$, with its usual map to the ordinary
group. The map to the base group is onto, since the component
is geometrically connected. The base group is $G_K$ by the
tame comparison in characteristic zero. Comparing the kernels
and quotients now gives the displayed product for the local
group. Its geometric kernel embeds as $\Delta_{\tilde v}$ by
the graph description. Hence the local group embeds too,
and fills the stabilizer. Indeed one can match any stabilizer
element over $G_K$ and the remaining difference lies in
$\Delta_{\tilde v}$. Compare \cite[Proposition~1.2]{IIIBCombGC}.

At \emph{any} vertex fixed by $H$, projection in
\eqref{cl-eq:vertex-pullback} gives a section
\[
           G_F\longrightarrow\pi_1((Y_v)_F).
\]
It need not be given to us over $k$. The uniqueness argument in
Theorem~\ref{cl-thm:cyclotomic}, up to the passage from $H$ to
its conjugates there, was for an arbitrary section over $F$.
So this section fixes at most one lifted cusp. Incident edges
at $\tilde v$ correspond equivariantly to the lifts of the
punctures at the node branches. For each branch both sets
are the cosets of the branch inertia in $\Delta_{\tilde v}$,
and different branches give different punctures. Thus at most
one fixed edge is incident at any fixed vertex.

\emph{From the fixed tree to the centralizer.}
The local point gives a fixed vertex at smooth specialization
and a fixed edge at nodal specialization. By
\cite[Theorem~2.8, pp.~413--414]{IIIBZM} the fixed subgraph
$\mathcal T^H$ is a profinite subtree. In particular its
finite graph quotients are connected. This use of connectedness
does not require a finite path between arbitrary vertices.
The edge space is compact, being closed in the finite union of
compact coset spaces above. If there are two or more vertices,
every vertex has an incident edge
\cite[Lemma~2.14, p.~417]{IIIBZM}. Indeed in finite quotients
separating it from a second vertex some edge meets its image.
The corresponding closed conditions on edges have the finite
intersection property by common refinement.

In that case every vertex has degree one. The two endpoint
maps identify the vertex space with two disjoint copies of
the edge space, by compactness. There are no loops in a tree.
A partition of the edge space into two nonempty clopen sets
would therefore give a disconnected finite quotient, by
sending each part and its two endpoint sets to a separate
edge with its endpoints. Thus the fixed tree is one edge
with its endpoints or a single vertex.

The centralizer $C_\Delta(H)$ preserves this tree. At a node
it must preserve the one edge, giving the required upper
bound. If $\bar x$ is smooth, the projection at its vertex
is the section of the point in $Y_v$ or the section at the
mark computed above, by functoriality on the strict open or
the marked chart respectively. It fixes the corresponding
lift on the completed cover. A fixed incident edge would
give a different fixed lift there. Uniqueness excludes it.
Thus the centralizer lies in the single vertex group.
In \eqref{cl-eq:vertex-pullback} its elements have second
coordinate $1$, so centralizing $H$ is tested on the first
coordinate alone. Apply Theorem~\ref{cl-thm:cyclotomic} to
the section over $k$ at this vertex, obtained from
$s_x\circ s$. This gives $1$ at the ordinary point and
$\Delta_c$ at the mark.
\end{proof}

For the line with marks $0,t,1,\infty$ over $k((t))$, the
node in the chart $zw=t$ has thickness one. No rational
point over that field can specialize there. After $t=r^2$,
the point $z=r$ gives $w=r$, so the fixed group is precisely
the node group. The point $z=2$ still gives the trivial
group. Compare the different acting group on
p.~\pageref{cl-para:four-marks}.

\paragraph{The same fixed groups over a local field.}
\label{cl-para:local-fixed}
The question on scans~61--62 of cote~149 concerns the
cyclotomic kernel. On scans~99--104 the group acting on the
geometric group comes instead from a splitting over the
residue field of a henselian trait. In (30) on scan~100 the
example has residue field a number field. We now take a
finite extension of $\mathbb Q_p$ as base and ask the first
question for the section of a point or a cusp, allowing bad
reduction. This is the local application in
\cite[C.7h, C.7u and C.8]{IIIB149Push}.

To relate the kernels, choose a place of $\overline{\mathbb Q}$
over $p$. Under the identification of the decomposition group
$D_p$ with $G_{\mathbb Q_p}$,
\[
       D_p\cap G_{\mathbb Q(\mu_\infty)}
               = G_{\mathbb Q_p(\mu_\infty)}.
\]
Indeed at finite Galois levels the decomposition group acts as
the Galois group of the completion. Every finite extension of
$\mathbb Q_p$ occurs inside one of these completions, by taking
a polynomial over $\mathbb Q$ sufficiently close to a local
defining polynomial and passing to a normal closure
\cite[Proposition~7.61, Corollary~7.62 and
Proposition~8.10, pp.~132, 139]{sel-MilneANT}. Pass to the
inverse limit and restrict the action to the same roots of
unity on both sides. A change of place conjugates this
identification by an element of $G_{\mathbb Q}$.

\begin{proposition}[The local cyclotomic kernel]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:local-fixed}\ignorespaces
Let $K$ be finite over $\mathbb Q_p$, let $U/K$ be a smooth
geometrically connected hyperbolic curve and write
$\Delta=\pi_1(U_{\bar K})$, $H=G_{K(\mu_\infty)}$.
Fix a compatible lift $\tilde b$ of a rational point $b$ of the
smooth completion to the completions of the finite covers.
Take $s:G_K\to\pi_1(U)$ to be the associated point section for
$b\in U(K)$, or any continuous splitting into the decomposition
group of $\tilde b$ for a cusp. For every open $H'\subseteq H$,
\[
             \Delta^{s(H')}=C_\Delta(s(H'))=
       \begin{cases}
          1 & b\in U(K),\\
          I_{\tilde b}\simeq\widehat{\mathbb Z}(1)
                                      & b\text{ a cusp}.
       \end{cases}
\]
The same formulas hold for the groups of elements fixed by
some open subgroup of $H$.
\end{proposition}
\sourcecredit{The proof of \cite[C.7h]{IIIB149Push} uses the
uniqueness clause of Mochizuki and Tsujimura
\cite[Proposition~2.4(vii), pp.~51--52, 54]{IIIBRNS}.
For the distance bound in that clause see Hoshi and Mochizuki
\cite[Corollary~1.15(iv), pp.~36--39, 41]{IIIBHMIV}.}
\begin{proof}
\emph{The local subgroup.}
Let $I_K$ be inertia in $G_K$ and let $q$ be the size of the
residue field. The prime-to-$p$ roots of unity generate the
maximal unramified extension, since at every finite residue
degree $d$ the nonzero elements lift to roots of unity of
order dividing $q^d-1$. Thus $H\subseteq I_K$.
On tame inertia $T=\prod_{\ell\ne p}\mathbb Z_\ell(1)$ an
arithmetic Frobenius acts by $q$ by
Proposition~\ref{prop-i141-tame-character}. Commutators of its
lift with lifts of elements of $T$ belong to $H$ because the
cyclotomic character has abelian image. Their images fill
$(q-1)T$. In particular the image of $H'$ in each
$\mathbb Z_\ell(1)$ has finite index, since $[H:H']$ is finite.
An open subgroup of $\mathbb Z_\ell(1)$ is topologically
isomorphic to $\mathbb Z_\ell$, so $H'\cap I_K=H'$ admits
a continuous surjection to $\mathbb Z_\ell$. This argument
does not require $q-1$ to be a unit or $H'$ to be normal.

\emph{The uniqueness input.}
Let $L$ be the function field of the universal cover, the
algebraic union of the function fields of the connected
finite étale covers with chosen compatible maps. This field
contains $\bar K$. The group $\Delta$ acts over $\bar K(U)$.
For a valuation ring $R$ in $L$ with $R\cap K=\mathcal O_K$,
primitivity means that its maximal ideal is the only prime
ideal containing $p$ \cite[Definition~2.2(i), p.~30]{IIIBRNS}.
The valuation may have rank greater than one.

Take all primes in \cite[Theorem~A and Theorem~2.17,
pp.~4, 71--72]{IIIBRNS}. This includes $p$ and a second prime
$\ell$, and the residue field is finite. Thus the resolution
hypothesis there holds. For a closed subgroup $J\subseteq G_K$
with $J\cap I_K$ admitting a surjection to $\mathbb Z_\ell$,
a section on $J$ then fixes at most one primitive valuation
ring in $L$. Indeed Proposition~2.3(v) of that paper
(pp.~37, 43--45) identifies valuations equivariantly with
their compatible centers, preserving primitivity. It applies
also to an open curve, taking centers on compactified models.
The properness assumption of Proposition~2.3(vii) concerns a
further classification.

For clarity, in Proposition~2.4(vii) the existence assertion
uses openness of the $\ell$-adic cyclotomic image through
Proposition~2.3(xi). This hypothesis would fail for $H'$.
Uniqueness uses Proposition~2.4(iv) to pass to stable models.
For $J=H'$ the image of inertia is open in the $\ell$-part
of tame inertia, as required in
\cite[Corollary~1.15, with the auxiliary set $\{\ell\}$]{IIIBHMIV}.
One may pass to a finite extension for stable reduction,
intersecting $H'$ with an open subgroup, which preserves
this openness. Part (iv) of that corollary bounds the distance
between two fixed centers on the graphs of the stable models.
Its proof uses Lemma~1.11(ii) there. The additional hypothesis
in part (iii) enters the existence proof only. Distinct
primitive systems have unbounded distance by
\cite[Proposition~2.3(ix), pp.~38, 47--48]{IIIBRNS}. This is
the uniqueness argument on p.~54 of that paper.

\emph{Constructing the fixed valuation.}
The horizontal valuation ring $A$ of $\tilde b$ is the union
of the local rings at its finite levels. Its residue field is
$\bar K$, since each residue is algebraic and the constants
already contain $\bar K$. Compose this place with the
$p$-adic valuation on its residue field, in that order. Thus
\[
 R=\{f\in A:f(\tilde b)\in\mathcal O_{\bar K}\},\qquad
                     R/\mathfrak m_A=\mathcal O_{\bar K}.
\]
A horizontal pole has inverse in $\mathfrak m_A$. A unit of
$A$ whose residue has negative valuation has inverse in $R$.
Thus $R$ is a valuation ring and $R\cap K=\mathcal O_K$.
As $p$ is a unit of $A$,
$\mathfrak m_A=p\mathfrak m_A\subset pR$. Every prime
containing $p$ therefore contains $\mathfrak m_A$, and in
$\mathcal O_{\bar K}$ the radical of $(p)$ is the maximal
ideal. Indeed every element of positive valuation has some
power of valuation at least $v(p)$. This proves primitivity.

We recover the horizontal place exactly, since
\begin{equation}\label{cl-eq:invert-p}
                           R[1/p]=A.
\end{equation}
For $f\in A$ with nonzero residue one can make that residue
integral by multiplying by a power of $p$. Zero residue
already puts $f$ in $R$. The other inclusion follows from
$p\in A^\times$. The section preserves $A$ and acts on its
residue by the given Galois action, preserving the unique
extended $p$-adic valuation. It therefore fixes $R$.

\emph{Recovering the stabilizer.}
If $g\in\Delta$ centralizes $s(H')$, then $gR$ is primitive
and fixed by the same section on $H'$. By uniqueness $gR=R$.
Now \eqref{cl-eq:invert-p} gives $gA=A$, so $g$ fixes the
lift. At an interior point every finite geometric Galois
cover is étale with trivial residue extension there. Its
stabilizer is trivial. At a cusp the geometric stabilizer
is exactly inertia, since the residue field is algebraically
closed.

In the latter case the peripheral generator has full
profinite order. In the surface presentation
\cite[Exp.~XIII, Corollaire~2.12, pp.~290--292]{SGA1},
with at least two punctures one can send two boundary loops
to opposite generators of $\mathbb Z/n$ and the remaining
generators to zero. With just one puncture the genus is
positive. Send the first handle pair to the elementary
unipotent matrices $1+E_{12},1+E_{23}$ in the upper
unitriangular group of degree three over $\mathbb Z/n$,
and all other handles to the identity. The boundary loop
maps to the inverse commutator, of order $n$. Hence the kernel of local inertia in $\Delta$
lies in $n\widehat{\mathbb Z}(1)$ for every $n$ and is zero. Compare \cite[Definition~1.1(ii), Remark~1.1.3
and Proposition~1.2]{IIIBCombGC} and the clarification of
the underlying graph in \cite[item~3]{IIIBCombGCNotes}.
Conjugation on inertia is cyclotomic by
Chapter~\ref{ch:section-neighbourhoods}. Any change of the
splitting inside the same decomposition group has values
differing by inertia and leaves this action unchanged.
Thus $s(H')$ centralizes all of $I_{\tilde b}$. Taking the
union of fixed groups over $H'$ proves the last assertion.
\end{proof}

If two point or cusp sections become geometrically conjugate
over a finite extension of $K(\mu_\infty)$, choose the
conjugator to make their restrictions equal. The two
horizontal lifts then give fixed primitive valuations for the
same open subgroup of $H$. Uniqueness and
\eqref{cl-eq:invert-p} identify their underlying points.
This conclusion does not identify a tangent coefficient at
a fixed cusp. For points and tangents themselves defined over
the finite extension one may first enlarge $K$ by their
finitely many algebraic coordinates inside that extension.

In particular on the three-punctured line over $\mathbb Q_5$
the fixed groups for $2$ and for the tangent of coefficient
$1$ at $0$ are respectively $1$ and $I_{\tilde 0}$. In the
maximal prime-to-five geometric quotient the section at $2$
fixes the \emph{whole} quotient over $H$. Indeed $2$ extends
as a section of the smooth marked model over $\mathbb Z_5$,
so the pointed prime-to-five action factors through the
residue group by \cite[Exp.~XIII, 4.4--4.5.3,
pp.~309--310]{SGA1}. Here $H$ is contained in inertia.
The map to this quotient thus need not be surjective on
fixed elements. For a continuous section over a finite
extension of $\mathbb Q_p$ the further step of producing
its point or cusp uses Proposition~\ref{prop-fermat-local-affine}.
The argument above starts with one already specified.

\paragraph{What can be seen on one finite cover?}
\label{cl-par:finite-local}
Proposition~\ref{cl-prop:local-fixed} determines the full
fixed group by the uniqueness of a valuation. There is also
an argument using only paths on covers, Kummer theory and
the geometry of curves. It gives a finite set of possible
exceptions for each cover. We give both the argument at
a generic point and the refinement by torsion packets
\cite[C.7e--C.7f]{IIIB149Push}.

Keep $K$ finite over $\mathbb Q_p$ and $H=G_{K(\mu_\infty)}$.
For every finite extension $M/K$ in $\bar K$ put
$H_M=G_{M(\mu_\infty)}$. Every open subgroup of $H$ is of
this form. Indeed take finitely many generators of the
corresponding finite extension of $K(\mu_\infty)$ and adjoin
them to $K$. We may enlarge $M$ further whenever we restrict
an invariant path to a smaller subgroup.

\begin{lemma}[Restriction of local Kummer classes]
\leavevmode\clubpenalty=10000\relax\label{cl-lem:local-kummer}\ignorespaces
For an abelian variety $A/M$ the restriction
\[
  H^1(G_M,V_pA)\longrightarrow H^1(H_M,V_pA)
\]
is injective. The same holds for $V_p\mathbb G_m=\mathbb Q_p(1)$.
A point of $A(M)$ or of $M^\times$ has zero rational Kummer
class on $H_M$ precisely when it is torsion.
\end{lemma}
\sourcecredit{See \cite[C.7b and C.7e]{IIIB149Push}.
The finite-index assertion for abelian varieties is
\cite[Theorem~7, pp.~114--117]{fer-Mattuck1955}. Compare the
integral calculation at three in Lemma~\ref{lem-local-completion}.}

\begin{proof}
Write $V$ for either representation and put
$W=V^{H_M}$, $\Gamma_M=G_M/H_M$. The latter group is abelian.
We have $W^{\Gamma_M}=0$. Indeed $A(M)$ contains a subgroup
of finite index isomorphic to the additive group of
$\mathcal O_M^{\dim A}$, so its torsion injects into a finite
quotient. The roots of unity of $M$ likewise form a finite
group. A fixed nonzero vector, scaled into the integral
lattice, would supply rational torsion of unbounded order.

If the restriction of a cocycle is a coboundary, subtract
that coboundary on $G_M$. The resulting cocycle vanishes on
$H_M$. Computing its value at $h\sigma$ and at
$\sigma(\sigma^{-1}h\sigma)$ for $h\in H_M$ shows that its
values lie in $W$. It descends to a continuous cocycle $b$
on $\Gamma_M$.

After a finite extension of scalars the finite-dimensional
commutative algebra generated by $\Gamma_M$ on $W$ splits
as a product of local algebras with residue field the new
coefficient field. On the corresponding summand $W_\lambda$
each $\gamma$ acts by a scalar $\lambda(\gamma)$ plus an
element of the nilpotent radical. If $\lambda$ were trivial
on a nonzero summand, the last nonzero power of the radical
applied to the summand, counting the zeroth power, would
give common fixed vectors. Scalar extension preserves the
vanishing of the fixed space since finitely many linear
equations suffice. Thus on each nonzero summand we may choose
$\gamma$ with $\gamma-1$ invertible. There
\[
 (\gamma-1)b(\sigma)=(\sigma-1)b(\gamma),
 \qquad
 b(\sigma)=(\sigma-1)(\gamma-1)^{-1}b(\gamma).
\]
Combine the resulting vectors and descend by normalized
trace. This proves injectivity even for a nonsemisimple action.

If an integral Kummer cocycle becomes a coboundary over
$\mathbb Q_p$, multiplying by some $p^j$ makes the cobounding
vector integral. The multiple $p^jP$ of the point is then
divisible by every $p^n$ in the group of $M$-points, by the
Kummer sequence at that level. For $A$ multiply further by
the index of the additive subgroup above. This puts the chosen division points
in that subgroup, whose intersection of all $p^n$-multiples
is zero. For $\mathbb G_m$ the valuation is first forced to
be zero. On units the same argument applies to a sufficiently
deep principal-unit group, where the logarithm and exponential
identify the group with an ideal of $\mathcal O_M$. Indeed
one may take valuation greater than $1/(p-1)$ with $v(p)=1$.
Conversely torsion maps to zero with rational coefficients.
All finiteness assertions here concern $M$ itself.
\end{proof}

In particular an $H_M$-invariant path between two $M$-points
$P,Q$ on a smooth proper curve $D/M$ gives
\begin{equation}\label{cl-eq:local-packet}
                 [P-Q]\in\operatorname{Jac}(D)(M)_{\rm tors}.
\end{equation}
Use the Abel map based at $P$ and the multiplication covers
of the Jacobian. Transport of the zero lift at each level
gives compatible divisions of $[Q-P]$ fixed by $H_M$.
A tangential endpoint becomes its underlying point after
filling the puncture. For a unit on the open curve the
analogous comparison uses the power covers of $\mathbb G_m$.

\begin{proposition}[Exceptional parameters for the Kummer test]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:local-packets}\ignorespaces
Suppose the smooth hyperbolic curve $U/K$ is defined over a
subfield $k_0\subset K$ finitely generated over $\mathbb Q$.
For each finite connected geometric \'etale cover $V$ of $U$
there is a finite set $S_V$ of geometric points algebraic over
$k_0$ with the following property. At every
$x\in U(K)\setminus S_V$, each element of $\Delta^{s_x(H')}$
acts trivially on the fiber of $V$ over $x$, for every open
$H'\subseteq H$.

At a $k_0$-rational cusp $c$ with parameter $u$ over $k_0$,
take a finite geometric Galois cover with group $G$. Fix a lift of the cusp to the completed cover. For the
tangent $u=a t$ with $a\in K^\times$, the image in $G$ of
the full fixed group for each $H'$ is the inertia subgroup at the chosen
lift of $c$, outside a finite set of $a$ algebraic over $k_0$.
This set too works for all $H'$.
\end{proposition}
\sourcecredit{The proof in \cite[C.7f]{IIIB149Push} uses
Baker and Poonen \cite[Theorem~2, Corollary~3 and Proposition~4,
pp.~110--114]{IIIBPackets}. The argument for transcendental
parameters in \cite[C.7e]{IIIB149Push} needs no bound on
torsion packets.}

\begin{proof}
Let $L$ be the algebraic closure of $k_0$ inside $\bar K$.
We may define our covers over $L$. Indeed take the second
factor in \cite[Expos\'e~XIII, Proposition~4.6(a),
pp.~310--311]{SGA1} to be $\operatorname{Spec}\bar K$ over
$L$. All primes occur, and in dimension at most one reduction
and normalization give the desingularization needed there.
Thus base change induces an equivalence on finite \'etale
covers. The smooth completions and covering automorphisms
are defined over $L$ as well. Finitely many such data descend
to a finite extension of $k_0$, hence are defined over some
finite extension $M/K$. All torsion on an abelian variety
defined over $L$ is $L$-rational since its order-$n$ group
schemes are finite.

\emph{The refinement.}
We may dominate any prescribed cover by a geometric Galois
cover $W$ with completion $D$ of genus at least two.
In genus zero choose three punctures and use
$r^4+s^4=1$ over the line with coordinate $r^4$, removing
the other fibers as necessary. This connected cover of
degree sixteen has ramification index four over each of
$0,1,\infty$ and compact genus three. In genus one pull
back by multiplication by two after choosing an origin.
Among the resulting punctures choose two, $A,B$, and
choose $R$ with $2R=A+B$ in the group law. Take a square
root of a function with divisor $(A)+(B)-2(R)$. The cover
is connected since the valuation at $A$ is odd. It is
ramified just at $A,B$, giving genus two. In higher genus
start with the identity. Take a common connected refinement
with the prescribed cover and pass to a Galois closure.
Riemann--Hurwitz preserves the lower bound on genus.

\emph{The generic point.}
If a fixed loop moves a point of the original fiber, lift it
to $W$ from a point above that point. The endpoints have the
form $P,h(P)$ with $h$ a nonidentity deck transformation.
Choose $M$ defining the data and the endpoints, with
$H_M\subseteq H'$. The lift is $H_M$-invariant by uniqueness
of path lifting. Thus \eqref{cl-eq:local-packet} puts
$[P-h(P)]$ in $\operatorname{Jac}(D)(L)$.

Already the map $R\mapsto[R-h(R)]$ is nonconstant. Otherwise
$[h(R)-h(O)]=[R-O]$ for every $R$ and a fixed $O$, and $h$
acts trivially on the entire Jacobian since these classes
generate it. This would give trivial action on the regular
differentials. The canonical map embeds a nonhyperelliptic
curve of genus at least two. In the hyperelliptic case the
only other possibility is the involution, which negates
the differentials. Hence $h$ would be the identity. Compare the fixed-point
proof in \cite[Lemma~1.14, p.~85]{IIIBDM}. The
nonconstant map has finite fibers, so $P$ and therefore $x$
are algebraic over $k_0$.

\emph{A finite set for the cover.}
To obtain finiteness refine once more. Take a connected
unramified cyclic cubic cover of $D$ by a line bundle of
exact order three with a trivialization of its cube. Such
bundles exist in the geometric Jacobian and exact order
ensures connectedness. Its genus is $3(g(D)-1)+1\ge4$.
Restrict to the open curve and take the Galois closure over
$U$, again writing $W,D$ for the result and its completion.

A torsion packet on $D$ consists of points equivalent under
the relation $P\sim Q$ when $[P-Q]$ is torsion. Baker and
Poonen show that the set $T_D$ of points in packets of size
at least two is finite here. Their Theorem~2 counts the
nontrivial packets and Corollary~3 bounds the size of each,
using Raynaud's theorem. The distinction by genus is essential.
There are infinitely many nontrivial packets in genus two,
and in genus three precisely when the curve is both
hyperelliptic and bielliptic. Off the diagonal the difference
map to the Jacobian has finite fibers by their Proposition~4.
As all torsion values lie over $L$, so do the points of $T_D$.
Take $S_V$ to be the image of $T_D\cap W$. The same lifting
argument would put any moved lift into $T_D$.

\emph{The tangential coefficient.}
Work on the specified Galois cover itself. A loop with image
outside the inertia at the starting cusp has a lift ending
at a different cusp, since inertia is the stabilizer of the
underlying point on the completion. For each possible ordered
pair $P,Q$ of distinct endpoints, \eqref{cl-eq:local-packet}
requires that some $m(P-Q)$ be principal, $m>0$. Choose a
function $f$ with this divisor over $L$. It exists there
by Riemann--Roch and is invertible on the open cover.
Write the leading terms in parameters $z,w$ over $L$ as
\[
 \begin{array}{c|cc}
     &P&Q\\ \hline
   u&c_Pz^e&c_Qw^e\\
   f&d_Pz^m&d_Qw^{-m}.
 \end{array}
\]
The two ramification indices agree by the Galois hypothesis.
Above $u=a t$ the leading terms of $z,w$ are
$\alpha t^{1/e},\beta t^{1/e}$ with
$\alpha^e=a/c_P$, $\beta^e=a/c_Q$. Include these coefficients
in $M$. The fiber functors use compatible roots of $t$.
In taking $n$th roots of $f$ the higher unit terms have
unique roots with constant term one, by formal expansion
in characteristic zero. The powers $t^{\pm m/(en)}$ are
fixed in the chosen tangential action. Thus transport on
the power covers compares the Kummer classes of
$d_P\alpha^m$ and $d_Q\beta^{-m}$.
Lemma~\ref{cl-lem:local-kummer} gives
\[
  (d_P/d_Q)(\alpha\beta)^m\in\mu_\infty,\qquad
  a^{2m}\in(c_Pc_Q)^m(d_Q/d_P)^e\mu_\infty .
\]
The second condition in $K^\times$ gives the empty set or
one coset of the finite group $\mu(K)$. Indeed the ratio of
two solutions has a power of finite order and conversely
multiplication by a root of unity preserves the condition.
All solutions belong to $L$. Take the union over the finitely
many eligible pairs. Outside it the image lies in inertia.
The opposite inclusion always holds by cyclotomic conjugation.
The choices of $M$ never enter either exceptional set.
\end{proof}

Passing through all finite quotients in this argument gives
at most a countable union of finite sets, since $\Delta$ is
topologically finitely generated. For transcendental $x$ each fixed
element therefore maps to the identity at every level, so
the fixed group is trivial. For transcendental $a$ the fixed
group equals the full cusp inertia since that subgroup is
closed and the images agree at every level. For example take $k_0=\mathbb Q$
and the three-punctured line over $\mathbb Q_5$. Put
\[
   \theta=\sum_{n\ge1}5^{n!},\qquad x=2+\theta,\qquad a=1+\theta .
\]
If a nonzero integer polynomial of degree $d$ vanished at
$\theta$, its values on the partial sums through $N$ would
eventually be nonzero integers divisible by $5^{(N+1)!}$.
Their ordinary absolute values are bounded by
$C5^{d(N!+1)}$ for a fixed $C$, an impossibility.
Thus the fixed group is trivial at $x$ and is inertia at the
tangent $u=a t$ at zero, even though the reductions are $2$
and $1$. For the exact parameters $2$ and $1$ the exceptional
set argument alone gives no such conclusion. The valuation
argument in Proposition~\ref{cl-prop:local-fixed} covers them
both and removes all the exceptions.

\paragraph{Separating points on rational and elliptic curves.}
\label{cl-par:small-genus}
For small genus one can eliminate the exceptions in a
different way. When the difference of two points is torsion,
a function whose divisor is supported at those points can
still carry information. On a punctured elliptic curve we
shall use such functions on a multiplication cover. Their
supports will be chosen \emph{before} we lift either endpoint.

\begin{proposition}[Covers of compact genus zero or one]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:small-genus}\ignorespaces
Let $F=K(\mu_\infty)$ and let $F'/F$ be finite. On a smooth
geometrically connected hyperbolic curve $V/F'$ of compact
genus zero or one, two ordinary or tangential base points
with conjugate sections have the same underlying point on
the smooth completion.

Consequently, on any smooth geometrically connected hyperbolic
curve $U/K$, the full fixed group $\Delta^{s_x(H')}$ at an
ordinary $K$-point $x$ acts trivially on the fiber of every
finite connected geometric \'etale cover of compact genus
zero or one. For a Galois cover of either genus the image of
the full fixed group at a tangent is the inertia group of
the chosen lift of the cusp. Here $H'$ may be any open
subgroup of $H=G_F$.
\end{proposition}
\sourcecredit{The two separation arguments and the elliptic
example are due to GPT-6 Astra
\cite[C.7d and C.7g]{IIIB149Push}. For the analytic input see
Baker and Petsche \cite[\S2.2, (10) and Proposition~1,
pp.~5--6 of the preprint]{IIIBBakerPetsche}.}

\begin{proof}
A geometric path identifies the two fiber functors.
In these coordinates the two splittings agree precisely
when the path is invariant. Thus geometric conjugacy gives
an invariant path. We may choose $M/K$ finite as in
Lemma~\ref{cl-lem:local-kummer}, with $F'=M(\mu_\infty)$,
and enlarge $M$ to define any finite collection of data.
On a finite \'etale cover a chosen starting lift determines
the lift of the path. Uniqueness makes the lift invariant
after such an extension. In particular for every unit $f$
on the cover, regular and invertible also at any boundary
endpoints $P,Q$ under consideration, we have
\begin{equation}\label{cl-eq:unit-small}
                    f(P)/f(Q)\in\mu_\infty.
\end{equation}
Indeed use the power covers of $\mathbb G_m$ and the lemma.
At an omitted point where $f$ extends as a unit we can fill
in that puncture before applying $f$. This explains the
use of the ordinary value there.

\emph{The line.}
Make the boundary rational and retain three punctures,
including each boundary endpoint. Identify them with
$0,1,\infty$. First suppose both endpoints are ordinary.
Lift the path to the cover $x=z^3$, whose source
is the line punctured at $0,\infty$ and $\mu_3$. Write
$\alpha,\beta$ for the endpoints upstairs. Apply \eqref{cl-eq:unit-small} to
$z-\eta$ for each $\eta\in\mu_3$. Embed
$\mathbb Q(\alpha,\beta,\mu_3)$ in $\mathbb C$.
The two images have the same distances from each of three
noncollinear centers. Subtracting the squared distances
for two pairs gives two independent linear equations for
the real and imaginary parts of $\alpha-\beta$. Thus the
two lifts agree, and so do their images.

For a tangent at $0$ and an ordinary point, lift once more
by the same construction. In a parameter $x=a u$ the initial
lift is $z=a^{1/3}u^{1/3}$, with the coefficient in the
enlarged field. Fill in $z=0$. The two endpoints now give
distinct ordinary points on the line punctured at
$\mu_3\cup\{\infty\}$, which the first case excludes.
For distinct boundary points put the first at $0$ and make
the same lift. Filling in $z=0$ leaves one ordinary point
and one tangent at a cube root of unity or at infinity.
This is excluded by the second case.

\emph{The elliptic curve.}
Choose a boundary point as origin $O$ on the completion $E$,
after finite extension. Such a point exists by hyperbolicity.
We first choose finitely many functions on $E$ whose
zeros and poles are torsion points.
On the complex curve, for every distinct pair $P,Q$, one
of the functions will be regular and nonzero at both
points with $|f(P)|\ne|f(Q)|$.

To see this, write $E(\mathbb C)=\mathbb C/\Lambda$, and
let $\lambda$ be the normalized N\'eron function at $O$.
For Haar probability measure $\mu$, in the normalization of
Baker and Petsche,
\[
 \Delta\lambda=\mu-\delta_O,\qquad
 \lambda(z)=-\log |z|+\rho(z)\quad\text{near }O,
\]
with $\rho$ smooth. In their product formula the vanishing
factor is $1-\exp(2\pi i z)$ in a normalized coordinate.
Dividing by $z$ removes its simple zero, and the other
logarithmic terms and their derivatives converge locally
uniformly there by geometric decay. Thus the real gradient
has leading term $-z/|z|^2$ with bounded remainder.

For distinct torsion points $T,S$ take $m>0$ annihilating
$T-S$. Since $E\simeq\operatorname{Pic}^0(E)$ there is a
function $f_{T,S}$ with divisor $m((T)-(S))$. Put
\[
       \psi_{T,S}(Z)=\lambda(Z-T)-\lambda(Z-S).
\]
Then $\log|f_{T,S}|+m\psi_{T,S}$ is constant. Indeed it is
harmonic away from the two centers, the logarithmic terms
cancel there, and the torus is compact.

For $P\ne Q$ the function of $T$ given by
$\lambda(P-T)-\lambda(Q-T)$ has opposite singularities
at the two points. It cannot be constant on the dense
set of torsion points away from both. Choosing two such
centers with different values gives the required inequality
for $f_{T,S}$.

To choose a finite family we must also control the diagonal.
At any $Z$ fix a torsion point $S\ne Z$. Take torsion points
$T_1,T_2$ arbitrarily close to $Z$ in two narrow cones with
linearly independent directions. By the gradient estimate
the differentials of $\psi_{T_1,S},\psi_{T_2,S}$ at $Z$
are independent for suitable choices. The two functions
together are injective on some neighborhood $B_Z$ avoiding
the three centers, by the real inverse function theorem.
Choose finitely many such neighborhoods covering the torus.
On the union of their squares the corresponding functions
$f_{T_i,S}$ already separate unequal pairs by absolute value.
The complement is compact and disjoint from the diagonal.
For each of its pairs the preceding pointwise argument
works on an open neighborhood, since both regularity away
from the support and the strict inequality persist.
A finite subcover gives the assertion.

Choose a finitely generated field of definition over
$\mathbb Q$ for $(E,O,V)$ inside $\bar K$. Let $L$ be its
algebraic closure inside $\bar K$. Fix an embedding
$L\hookrightarrow\mathbb C$.
All the complex torsion points are defined over $L$,
as are choices of the functions, by the divisor criterion
over $L$. Choose $N$ killing the finite union of their
supports. We now have a single connected finite \'etale cover
\[
   E\setminus [N]^{-1}(E\setminus V)
                  \xrightarrow{\ [N]\ } V .
\]
Every selected function is a unit on its source since the
omitted set contains $E[N]$. The map is unramified even at
the omitted points, so tangent vectors lift there.

If the two underlying points were distinct, the endpoints
$P,Q$ of the lifted path would still be distinct. Enlarge
$M$ to define the finite data, including the lifts and
functions. Extend the embedding of $L$ to $L(P,Q)$ by
choosing the images of a transcendence basis and extending
algebraically. This is possible since $L$ is countable.
No compatibility with the local valuation is required.
A selected function separates these complex points, whereas
\eqref{cl-eq:unit-small} forces equality of the absolute
values. This proves the assertion, including the case of
boundary endpoints. It gives no distinction between two
directions at the same cusp.

\emph{Return to the fiber.}
Every cover in the statement is hyperbolic by multiplication
of the Euler characteristic. A fixed loop lifts from any
ordinary point of the fiber to a path as above, taking
$H_M\subseteq H'$ after defining the cover and lifts.
Thus every point is fixed, even for a non-Galois cover.
In the Galois case label the tangential fiber by the group
with deck transformations acting on the left. If the chosen
lift has label $1$, the labels over the same underlying cusp
form its orbit under right inertia. Our endpoint belongs to
this orbit. Conversely $H'$ acts trivially on the full cusp
inertia, which maps onto the indicated inertia group.
\end{proof}

\begin{example}[A torsion difference above an ordinary point]
\leavevmode\clubpenalty=10000\relax\label{cl-ex:small-elliptic}\ignorespaces
On $E\colon Y^2=X^3+1$ let $t=(Y+1)/2$. The equation
$X^3=4t(t-1)$ exhibits a cyclic cubic cover over the
algebraic closure, totally ramified at $0,1,\infty$ only.
At $t=2$ take $P=(2,3)$ and put $\tau(X,Y)=(\zeta X,Y)$
for a primitive cube root of unity $\zeta$. The tangent
slope $2$ gives $2P=(0,1)$, whence $3P=(-1,0)$ and $P$
has order six. Since $\tau$ fixes $2P$, the difference
$P-\tau P$ is nonzero two-torsion. In fact the chord to
$-\tau P$ has slope $3/(1-\zeta)=2+\zeta$, giving
$P-\tau P=(-\zeta^2,0)$. Thus \eqref{cl-eq:local-packet}
allows this pair. It is the units on the multiplication
cover that distinguish their sections.
\end{example}

\paragraph{Which finite groups do the rational curves see?}
\label{cl-par:small-groups}
Return to the three-punctured line and put
\[
 N_0=\bigcap_V \ker\bigl(\Delta\longrightarrow
                   \operatorname{Sym}(V_{\bar x})\bigr),
\]
where $V$ runs through the connected finite geometric \'etale
covers of compact genus zero. The first case of
Proposition~\ref{cl-prop:small-genus} puts the ordinary fixed
group inside $N_0$. We follow \cite[C.7d]{IIIB149Push} in
examining both the strength and the limitation of this
inclusion. The family contains a nonsolvable Galois quotient.
Yet $N_0$ maps onto infinitely many finite simple quotients
of $\Delta$.

\emph{The icosahedral example.}
Take a primitive fifth root of unity $\xi$ and put
\[
 \begin{aligned}
 a&=\xi-\xi^4, & b&=\xi^2-\xi^3,\\
 S&=\begin{pmatrix}a&b\\ b&-a\end{pmatrix},&
 T&=\begin{pmatrix}\xi^2&0\\0&\xi^3\end{pmatrix}.
 \end{aligned}
\]
Here $a^2+b^2=-5$ and $(ab)^2=5$. The projective orders
of $S,T,ST$ are $2,5,3$ respectively. The following finite
calculation identifies the group and specifies a labeling
of the five letters.

In $\mathbb Q[Z]/(1+Z+Z^2+Z^3+Z^4)$ take $\xi=Z$ and
normalize a matrix by dividing by its first nonzero entry
in row order. Start a list with the identity. Read the
list from the beginning, including new entries as they
occur. For each matrix $D$ append the normalized products
$DS,DT$, in that order, omitting repetitions. Stop at
the end of the list. The resulting list has length $60$.
Locate every normalized product of two entries in the list,
and count successive powers up to the identity. The counts
and the resulting ramification data are
\[
\begin{array}{c|rrrr}
 \text{order} & 1&2&3&5\\ \hline
 \text{elements} &1&15&20&24\\
 \text{nontrivial cyclic subgroups} &-&15&10&6\\
 \text{points with that stabilizer order} &-&30&20&12 .
\end{array}
\]
For each involution list the indices of commuting elements
in increasing order. Discard duplicate lists and sort the
remaining lists lexicographically. There are five, each a
Klein four group. Replacing each entry $B$ of each group
by $DBD^{-1}$ and sorting again gives the action on the
five groups. The permutations for $S,T$ are
\[
                 (2\ 4)(3\ 5),\qquad (1\ 5\ 3\ 4\ 2).
\]
The sixty permutations are distinct and even. Conjugation
thus identifies the group with $A_5$.

For the last row of the table, a finite stabilizer injects
into the multiplicative group of the tangent line. Indeed
the first higher coefficient of an automorphism tangent to
the identity would be multiplied by the order on iteration,
impossible in characteristic zero. The stabilizer is cyclic,
and the order list makes every nontrivial cyclic subgroup
maximal cyclic. Each fixes two points by diagonalization.
Thus there is one orbit of length $60/e$ for each
$e=2,3,5$. The total different is $30+40+48=118$, so
Riemann--Hurwitz gives genus zero for the quotient.
Place the three branch values at $0,1,\infty$ with index
five at zero and delete their fibers. The construction is
geometric and descends after finite extension at every
residue prime, including $2,3,5$. On this quotient the
ordinary full fixed group has image $1$, and the full fixed
group at a tangent at zero has image of order five.

\emph{The common kernel.}
Guralnick \cite[pp.~2--3, Theorem~1.1]{IIIBGuralnick}
gives finiteness of the set of nonabelian nonalternating
simple composition factors of monodromy groups of tame
covers with source genus at most a fixed bound. This applies
to \emph{all} the above permutation images, since we work in
characteristic zero. We need the bound zero and we allow
imprimitive actions.

Let $D$ be a nonabelian finite simple group outside the
composition factors of these images, and let
$\varphi\colon\Delta\twoheadrightarrow D$. If $N_0$ lay in
$\ker\varphi$, the complements of the individual monodromy
kernels would cover the compact set
$\Delta\setminus\ker\varphi$. Finitely many would suffice.
Hence $D$ would be a quotient of the image $B$ of $\Delta$
in a finite product $\prod_{i=1}^r G_i$ of monodromy images.
Each projection $B\to G_i$ is onto. The kernel of projection
to the first $r-1$ factors therefore embeds as a \emph{normal}
subgroup of $G_r$. Induction with composition series shows
that every simple factor of $B$ occurs in some $G_i$, a
contradiction. Since $N_0$ is normal,
\[
                         \varphi(N_0)=D.
\]

For infinitely many choices take
$D=\operatorname{PSL}_2(\mathbb F_\ell)$ with $\ell\ge7$
prime. The two free profinite generators of $\Delta$
\cite[Exp.~XIII, Corollaire~2.12]{SGA1} can be sent to
the classes of
\[
            \begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
            \begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
Their powers give all elementary upper and lower unipotents,
which suffice by elimination.
For clarity, Iwasawa's argument as given by Conrad
\cite[Theorem~2.6 and \S3]{IIIBConradPSL} proves simplicity
as follows. The projective action is faithful and doubly
transitive since two independent columns may be rescaled
to determinant one. Every nontrivial normal subgroup $B$
therefore acts transitively, by conjugating a pair moved
by an element of $B$ to any ordered pair of distinct points.
Thus $D$ is the product of $B$ and the stabilizer of infinity.
Translations are normal in that stabilizer, so their image
is normal in $D/B$. Their conjugates generate $D$, hence
$D/B$ is abelian. But conjugation by
$\operatorname{diag}(c,c^{-1})$ scales the translation
parameter by $c^2$. Taking $c^2\ne1$ makes every translation
a commutator. Thus $B=D$. Finally
$|D|=\ell(\ell^2-1)/2$ by counting determinant-one bases
modulo sign. Equality with $n!/2$ would give $n\ge\ell$,
whereas $\ell!>\ell(\ell^2-1)$. Finiteness now excludes
all but finitely many of these groups from the composition
factors in question.

For a specific choice one can take $\ell=47$ by the list
in Burness \cite[author version, pp.~7 and~36,
\S4.3]{IIIBBurness}, attributed there to Frohardt, Guralnick
and Magaard \cite{IIIBFGM}. In the notation of that account
the parameters for $\operatorname{PSL}_2(\mathbb F_q)$
in $E(0)$ are
\[
             7,8,11,13,16,17,19,25,27,29,31,32,37,41,43,64.
\]
Here $E(0)$ uses complex branched covers. Our geometric
covers give the same monodromy groups after descent to an
algebraically closed field of finite transcendence degree
over $\mathbb Q$ and embedding it in $\mathbb C$, as in
Proposition~\ref{cl-prop:local-packets}. The exclusion of
$47$ uses this classification. The matrix calculation alone,
using the list procedure above with each determinant-one
matrix reduced modulo $47$ and identified with its negative,
gives $51\,888$ classes and verifies generation. The large
common kernel describes the limitation of the genus-zero
test. Proposition~\ref{cl-prop:local-fixed} determines the
arithmetic fixed group inside it.

\paragraph{What survives in the cyclic covers of the tripod?}
\label{cl-par:winding}
For a loop fixed by a point section the cyclic covers give
more than its two winding numbers. They also give the winding
numbers of its lifts, including the individual turns about
the points above $1$. These determine one nonabelian quotient
of the loop. The fixed subgroup of that quotient can be much
larger than the image of the fixed loops.

Let $K$ be finite over $\mathbb Q_p$, put $H=G_{K(\mu_\infty)}$,
and take $U=\mathbb P^1_K\setminus\{0,1,\infty\}$.
Write $\Pi=\pi_1(U_{\bar K})$ with generators $a,b$ about
$0,1$, using the unit tangent $\overrightarrow{01}$ and
transport to the other base points. Choose compatible roots
of unity for the winding coordinates. Put
\[
 N=\ker(\Pi\longrightarrow\widehat{\mathbb Z}),
 \qquad a\longmapsto 1,\quad b\longmapsto 0,
 \qquad Q=\Pi/\overline{[N,N]}.
\]
Use the corresponding projection from the maximal pro-$p$
quotient $P$ to $\mathbb Z_p$ to form $N_p$ and
$Q_p'=P/\overline{[N_p,N_p]}$. Write $I_0$ for the cusp
inertia at the chosen tangent.

\begin{proposition}[Winding on the power covers]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:winding}\ignorespaces
For an ordinary point of any hyperbolic curve of compact
genus zero over $K$, the full geometric fixed group over $H$
has zero image in the full geometric abelianization.
On the tripod, writing $s_t$ for the section at $t$, we have
\[
 \operatorname{im}(\Pi^{s_t(H)}\longrightarrow Q)=
 \begin{cases}
  1 & t\in U(K),\\
  \overline{\langle a\rangle} & t=\overrightarrow{01}.
 \end{cases}
\]
The same formulas hold with target $Q_p'$. At the unit
tangent the action of $H$ on each of $Q,Q_p'$ is trivial.
\end{proposition}
\sourcecredit{GPT-6 Astra \cite[C.7a and C.7b]{IIIB149Push}
gives the winding calculation and the example at $2$ over
$\mathbb Q_5$. We apply the same proof at an arbitrary
ordinary point. For the tangential action see Nakamura and
Schneps \cite[\S2, (2.1) and the next paragraph, version~3.14,
p.~7]{NilNS}.}

\begin{proof}
A loop $g$ fixed at $t\in U(K)$ lifts from $\alpha$ to
$\zeta\alpha$ on
\[
 U_m=\mathbb P^1\setminus(\{0,\infty\}\cup\mu_m),
 \qquad x=z^m,\quad \alpha^m=t .
\]
Here $\zeta\in\mu_m$ records its winding about $0$ modulo
$m$. For $m\ge3$ work over a finite extension $M$ containing
$\alpha$ and $\mu_m$. The lifted path is fixed over $H_M$
by uniqueness of lifting. For each $\eta\in\mu_m$,
\eqref{cl-eq:unit-small} applied to $z-\eta$ gives
\[
             \frac{\alpha-\eta}{\zeta\alpha-\eta}\in\mu_\infty.
\]
Embed $\mathbb Q(\alpha,\mu_m)$ into $\mathbb C$, choosing
a transcendental image for $\alpha$ if necessary. The argument with three centers in Proposition~\ref{cl-prop:small-genus}
gives $\zeta\alpha=\alpha$. Thus the winding vanishes modulo
every $m\ge3$ and hence in $\widehat{\mathbb Z}$. Replacing
$x$ by $1-x$ does the same for the second coordinate.
On any such rational curve, split the punctures after a
finite extension and choose one at infinity. Keep each
finite puncture in turn, together with infinity and one
other. Filling in the rest preserves the selected winding.
The coordinates so obtained form the full abelianization
by the free presentation of the punctured line.

The group ring calculation behind the second assertion is
\[
 \Lambda=\widehat{\mathbb Z}[[\widehat{\mathbb Z}]]
   =\varprojlim_{r,m}(\mathbb Z/r)[\mathbb Z/m],\qquad
 N^{\rm ab}=\Lambda b,\qquad
 Q=\Lambda\rtimes\widehat{\mathbb Z}.
\]
Indeed $N$ is normally generated by $b$. On its abelianization
the generator $T$ of the acting group operates by conjugation
by $a$. Thus $1\mapsto b$ defines a continuous surjection
from $\Lambda$ onto this module. Conversely, freeness gives
a homomorphism to the displayed semidirect product taking
$a$ to the shift and $b$ to $(1,0)$. On $N^{\rm ab}$ this
recovers every translate of $1$ and gives the inverse.
In the pro-$p$ calculation use $p$-powers for $r,m$ and
the free pro-$p$ presentation. The resulting product is
pro-$p$ and $Q\to Q_p'$ is onto.

The coefficients at level $m$ in
$\widehat{\mathbb Z}[\mathbb Z/m]$ are just the windings
about the $m$ roots of unity upstairs. In fact lifting
$a^i b a^{-i}$ takes the loop around the $i$th translate
of the chosen lift of $1$. These translates topologically
generate the module. For an ordinary point $g$ now belongs
to $N$, so lifts to a loop at every level. Apply the first
assertion to $U_m$ at $\alpha$ after the indicated extension
of scalars. All its windings vanish. Reducing the coefficients
also modulo every $r$ proves vanishing in $\Lambda$.

At the tangent $H$ fixes $I_0$ since the action is cyclotomic.
Multiply $g$ by the inverse of the element of $I_0$ with
its winding at $0$. The result $h$ belongs to $N$. The unit
tangent upstairs lifts the section over $H$. Choose compatible
Puiseux parameters $z=x^{1/m}$ with leading coefficient $1$.
Galois acts on coefficients and fixes these parameters.
Fill in $0$ on $U_m$. We now have the ordinary point $0$ on
$\mathbb P^1\setminus(\mu_m\cup\{\infty\})$, hyperbolic for
$m\ge2$. All root coordinates vanish by the first assertion.
The remaining coordinate $u_0$ before filling satisfies
$m u_0=0$ by projection and therefore vanishes too. This
proves the upper bound. Inertia itself gives equality.

Finally the action at the tangent on $\Pi$ has
$\sigma(a)=a$ and $\sigma(b)=f_\sigma^{-1}b f_\sigma$
for $\sigma\in H$, with $f_\sigma\in\overline{[\Pi,\Pi]}$.
Use the cited formula over $\mathbb Q$ by base change at
$p$. Both $b$ and $f_\sigma$ belong to $N$, so $b$ too is
fixed in $Q$. In particular the class of $b$ in $Q$ is
fixed and has no fixed lift to $\Pi$. The same is true
in $Q_p'$.
\end{proof}

\paragraph{The point $2$ over $\mathbb Q_5$.}
\label{cl-par:winding-five}
There is a shorter test for the first two coordinates in this
example \cite[C.7a]{IIIB149Push}. Use rational $5$-adic
Kummer classes on $H$, choosing a basis for the twist.
Write $A,B$ for the pro-five windings of a fixed loop at $t$.
The tangential action is trivial modulo commutators of
length three. The path to $t$ changes this action by inner
conjugation, whose two coordinates are $\kappa(t)$ and
$\kappa(1-t)$ up to a common sign, by the power covers of
$x$ and $1-x$. In the free class-two group the commutator
has exponent the alternating determinant in the central
generator $[a,b]$. This follows by collecting $a$ before $b$.
The central exponent is faithful, as the upper unitriangular
three by three matrices over $\mathbb Z_5$ with generators
$1+E_{12},1+E_{23}$ show. Consequently
\begin{equation}\label{cl-eq:winding-five}
                    \kappa(t)B-\kappa(1-t)A=0 .
\end{equation}
At $t=2$, $\kappa(-1)=0$ and $\kappa(2)\ne0$, so $B=0$.

Lift $g^2$ to $z^2=x$ at $\alpha=\sqrt2$. This lies over the
unramified quadratic field $M=\mathbb Q_5(\alpha)$, contained
in the cyclotomic extension. Fill in $-1$ upstairs. At
$\alpha$ the two Kummer classes are independent. In fact
$\log_5\alpha=\tfrac12\log_5 2$ is rational and nonzero,
whereas $\log_5(1-\alpha)$ has trace zero by the norm $-1$.
The latter logarithm is nonzero since the unit $1-\alpha$
is not a root of unity, as one sees in a real embedding
of $\mathbb Q(\alpha)$. Independence survives restriction by
Lemma~\ref{cl-lem:local-kummer}. For a numerical check in
$\mathbb Z_5[\alpha]$ the two logarithms modulo $5^8$ are
$290480$ and $248595\alpha$. The determinant in the basis
$1,\alpha$ is $156850$ modulo $5^8$. For either unit $u$,
expand $\log(1+(u^{24}-1))/24$ through degree $15$.
The omitted terms have valuation at least $j-v_5(j)$
in degree $j\ge16$.

Equation~\eqref{cl-eq:winding-five} now kills both windings
after filling. Before filling, the projection sends
\[
             (u_0,u_1,u_{-1})\longmapsto(2u_0,u_1+u_{-1})
\]
by the orders of $z^2$ and $1-z^2$ at the three punctures.
Thus $2A=2u_0=0$. The use of a quadratic cover here explains
why it matters that $g$ starts in the full group.

For the tangent one can likewise recover the pro-five
calculation without the three distances argument. Take
$h$ with its cusp winding removed as above, and $m=5^n$.
After filling $0$ retain any two distinct roots $\zeta,\eta$
together with infinity. In the coordinate
$(z-\zeta)/(\eta-\zeta)$ the two Kummer classes at $z=0$
both equal $-\kappa(\eta-\zeta)$. This is nonzero by the
positive valuation of the difference. Thus
\eqref{cl-eq:winding-five} makes all the $u_\zeta$ equal.
Since $1-z^m$ has simple zeros at the roots, the winding
$B(h)=\sum u_\zeta$ is divisible by $5^n$ for every $n$.
Hence it is zero, and every common coordinate is zero.
This recovers the vanishing of the module component in
$Q_5'$ at every finite level.

\paragraph{From winding to the maximal pro-\texorpdfstring{$p$}{p} group.}
\label{cl-par:wild}
For the full group Proposition~\ref{cl-prop:local-fixed}
already gives the answer. We give the independent proof
for the image in $P$. It exhibits the extra information
carried by a wild cover, even when the ordinary point has
trivial Kummer classes on the original tripod.

\begin{proposition}[Images of the full fixed groups]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:wild}\ignorespaces
In the notation of Proposition~\ref{cl-prop:winding},
\[
 \operatorname{im}(\Pi^{s_t(H)}\longrightarrow P)=
 \begin{cases}
  1 & t\in U(K),\\
  I_0^{(p)} & t=\overrightarrow{01}.
 \end{cases}
\]
\end{proposition}
\sourcecredit{GPT-6 Astra
\cite[C.7a--C.7c]{IIIB149Push}. Compare the Magnus expansion
modulo $p$ in \cite[\S1.1, pp.~360--361]{MaireMagnus2014}
and Lemma~\ref{lem-charp-free}. Here we need integral
coefficients to see a nonzero Kummer value divisible by $p$.}

\begin{proof}
\emph{The first nonzero homogeneous term.}
For a free pro-$p$ group with a finite basis $a_i$, use
\[
 a_i\longmapsto 1+X_i
 \quad\text{in}\quad
 1+(X_1,\ldots,X_r)\mathbb Z_p
                   \langle\!\langle X_1,\ldots,X_r\rangle\!\rangle .
\]
With the $(p,X_1,\ldots,X_r)$-adic topology the target
is pro-$p$, by the successive quotients of this filtration.
The map is injective. For a finite $p$-group quotient $B$
substitute $\bar a_i-1$ for $X_i$ in $(\mathbb Z/p^e)[B]$.
Modulo $p$ the augmentation ideal is nilpotent. Indeed for
$B\ne 1$ choose a central element $z$ of order $p$ and
argue by induction modulo $(z-1)$, using $(z-1)^p=0$.
A power of the ideal therefore lies in $p(\mathbb Z/p^e)[B]$
and its $e$th power vanishes. The substitution is continuous
and recovers the given map to $B$ for every $B$.

Suppose an automorphism sends $X_i$ to
$X_i+D(X_i)+\text{terms of degree at least three}$, where
$D(X_i)$ is quadratic. Extend $D$ by the product rule.
For a fixed element with expansion $1+W_d+W_{d+1}+\cdots$,
$W_d\ne0$, comparison in degree $d+1$ gives $D(W_d)=0$.
If its abelianization vanishes, setting the variables
commutative gives $1$ for the entire expansion. This follows
by continuity from the formula for words.

When $D=\operatorname{ad}(L)$ for a nonzero linear form $L$,
these conditions are incompatible. Over $\mathbb Q_p$ take
$L$ as first variable. In a homogeneous polynomial commuting
with $L$, comparison of coefficients in $LW_d=W_dL$ forces
every word with nonzero coefficient to begin with $L$.
Moving this letter to the end preserves the coefficient.
Repetition excludes every other letter. A nonzero multiple
of $L^d$ survives commutative specialization.

\emph{The derivation of the point action.}
On the line punctured at $\infty$ and at distinct $c_i$
choose an ordinary base point $x$ and paths to the unit
tangents at the finite punctures. All these points are
rational over some finite extension $M$ of $K$. Write
$\kappa(v)$ for the Kummer class on $H_M$, viewed as a
homomorphism into $\mathbb Q_p$ with the chosen basis.
The abelian coordinates of the change of the $i$th path
under $\sigma\in H_M$ are, up to simultaneous sign,
\[
 \lambda_{ij}(\sigma)=
 \begin{cases}
   \kappa(c_i-c_j)(\sigma)-\kappa(x-c_j)(\sigma)&j\ne i,\\
   -\kappa(x-c_i)(\sigma)&j=i .
 \end{cases}
\]
Indeed on the power covers of $z-c_j$ the change is the
quotient of the multipliers at the two ends. For $j=i$
the terminal leading coefficient is $1$. A different
choice of path adds no abelian term because $H_M$ acts
trivially on the twists. The loop about $c_i$ transported
by the path thus changes by conjugation, the loop at the
tangent itself being fixed. If the conjugating word has
expansion $F$, the quadratic part of $F(1+X_i)F^{-1}$ gives
\begin{equation}\label{cl-eq:cusp-derivation}
     D(X_i)=\left[\sum_j\lambda_{ij}(\sigma)X_j,X_i\right]
\end{equation}
up to the same sign. Only the kernel of $D$ will matter.

For the tripod all cusp differences have zero Kummer class.
We obtain, up to sign, the inner derivation with
\[
 L=\kappa(t)(\sigma)X+\kappa(1-t)(\sigma)Y .
\]
At $2$ over $\mathbb Q_5$ this is a nonzero multiple of
$X$ for a suitable $\sigma$. Thus the preceding quadratic
calculation suffices for the entire pro-five image.
In general, by Lemma~\ref{cl-lem:local-kummer}, we can
choose $\sigma$ with $L\ne0$ whenever one of $t,1-t$ is
not torsion. Proposition~\ref{cl-prop:winding} supplies the
vanishing of the abelianization. This proves the ordinary
assertion except when $t^2-t+1=0$. Indeed the two complex
unit circles about $0,1$ intersect precisely at the two
primitive sixth roots.

\emph{The two exceptional points.}
We shall choose a cover and an element $\sigma\in H$ on
which all differences between finite cusps have zero Kummer
value and some difference from the lifted point does not.
Then \eqref{cl-eq:cusp-derivation} is again a nonzero
inner derivation, since its linear form is independent of
$i$ and there are at least two variables.

For $p\ge5$ use $z^p=x$. Choose $c\in\mu_6$ with $c^p=t$,
a primitive $p$th root $\zeta$, and lift to $\alpha=c\zeta$.
In $M_0=\mathbb Q_p(\mu_6,\mu_p)$ there is an involution
$\tau$ fixing $\mu_6$ and inverting $\mu_p$, by disjointness
of the unramified and totally ramified extensions.
In $H^1(G_{M_0},\mathbb Q_p(1))$ the Kummer classes of
differences of finite cusps are $\tau$-fixed. Differences
from $0$ are torsion, and for distinct $p$th roots $u,v$
\[
             \frac{u^{-1}-v^{-1}}{u-v}=-\frac1{uv}.
\]
In contrast, the class of $1-c\zeta$ is moved by $\tau$.
For $c=e^{i\theta}$, $\zeta=e^{i\phi}$ in a complex embedding,
the squared absolute values of $1-c\zeta$ and
$1-c\zeta^{-1}$ differ by $4\sin\theta\sin\phi\ne0$.
Their quotient cannot be torsion.

For $p=2,3$ use $z^2=x$ and $\alpha^2=t$ in
$M_0=\mathbb Q_p(\mu_{12})$. An involution fixing $\mu_6$
sends $\alpha$ to $-\alpha$. It inverts $\mu_4$ and fixes
$\mu_3$. At $2$ these extensions are respectively totally
ramified and unramified, and at $3$ the roles are reversed.
The cusp differences give only the span of $\kappa(2)$
before restriction, fixed by the involution.
The class of $1-\alpha$ changes sign, since
$(1-\alpha)(1+\alpha)=1-t$ is torsion. It is nonzero
because a primitive twelfth root has distance different
from $1$ to the point $1$ in the complex plane.

In either case the indicated point class lies outside the
span of the cusp classes. Restriction to $M=KM_0$ preserves
this independence by corestriction, whose composite with
restriction is multiplication by $[M:M_0]$. Now $H_M=H$
and Lemma~\ref{cl-lem:local-kummer} applies. Evaluate a basis
of the cusp span and the extra class together on $H$.
Their image is a compact additive subgroup of a rational
$p$-adic vector space, hence a $\mathbb Z_p$-module.
It spans the whole coordinate space by independence, so
contains a nonzero multiple of the last basis vector.
This gives the desired $\sigma$.

By Proposition~\ref{cl-prop:winding} the original full
fixed loop lifts to a loop at $\alpha$, fixed by $H$.
The same proposition applied upstairs kills its
abelianization. The inner derivation argument upstairs then
kills its pro-$p$ image. The map from the covering group
to $P$ factors through its own maximal pro-$p$ quotient,
which suffices even for the quadratic cover at $p=3$.

\emph{The tangent and the roots of unity.}
Once again remove the winding at $0$ by multiplication by
a fixed element of $I_0$. The remaining loop $h$ lifts to
the unit tangent on $U_{p^n}$ for every $n\ge1$. Fill in
$0$ and write
\[
 V_n=\mathbb P^1\setminus(\mu_{p^n}\cup\{\infty\}),
 \qquad M=K(\mu_{p^n}) .
\]
We have an ordinary point $0$ and a fixed loop there.
This time there are more than two finite cusps in general.

Choose a uniformizer of $M$ and a basis among the Kummer
classes of units. Their span is finite dimensional by the
logarithm on a principal-unit subgroup, and the valuation
makes the uniformizer class independent of this span.
By the same evaluation argument, some $\sigma\in H=H_M$
kills all unit classes and is nonzero on the uniformizer.
Evaluation at $\sigma$ on $M^\times$ is thus a nonzero
multiple of $v_M$, normalized by value $1$ on a uniformizer.
Index the roots $\zeta_i=\zeta_{p^n}^i$ by $i\bmod p^n$.
Since the starting values $-\zeta_j$ are units,
\eqref{cl-eq:cusp-derivation} gives, after rescaling,
\begin{equation}\label{cl-eq:wild-derivation}
     D(X_i)=\sum_{j\ne i}v_M(\zeta_i-\zeta_j)[X_j,X_i].
\end{equation}
For $i\ne j$ put $r=n-v_p(i-j)$. The ratio of the two
roots has order $p^r$. The polynomial $\Phi_{p^r}(1+T)$
is Eisenstein at $p$ and its constant coefficient is $p$.
Consequently
\[
 v_M(\zeta_i-\zeta_j)=\frac{v_M(p)}{p^{r-1}(p-1)} .
\]
Partition the indices into classes $C$ modulo $p$ and put
$S_C=\sum_{i\in C}X_i$, $S=\sum_C S_C$. The coefficient
between distinct classes always has the least value
$c=v_M(p)/(p^{n-1}(p-1))$. Subtracting $c$ from each
coefficient gives
\[
      D=c\operatorname{ad}(S)+\sum_C D_C,\qquad D_C(S_C)=0.
\]
Here $D_C$ uses only letters in $C$ and is zero on all
other letters. The equality $D_C(S_C)=0$ follows by pairing
the two orders of each pair of indices.

\emph{The kernel in the free associative algebra.}
In fact the preceding decomposition alone, with $c\ne0$
and at least two classes, implies
$\ker D=\mathbb Q_p[S]$ for these derivations of degree one.
Let a homogeneous polynomial $W\ne0$ of degree $d>0$ lie
in the kernel. Break each word into maximal consecutive
blocks in individual classes, and let $b$ be the largest
number of blocks occurring. For a sequence $i_1,\ldots,i_b$
of classes with consecutive entries distinct, write
$W_{i_1,\ldots,i_b}$ for the component in the tensor product
of their augmentation ideals. A missing component is zero.
An internal derivation $D_C$ cannot increase the number
of blocks. Comparing terms with $b+1$ blocks therefore gives
\begin{equation}\label{cl-eq:wild-shift}
 S_j\otimes W_{i_1,\ldots,i_b}
 =W_{j,i_1,\ldots,i_{b-1}}\otimes S_{i_b}
 \qquad (j\ne i_1).
\end{equation}
In this formula the subscripts on $S$ denote classes.
Projection modulo the line spanned by $S_{i_b}$ in the
last factor forces that factor to lie on the line. Apply
this to every sequence. Now the next-to-last factor on
the left is constrained by the last factor of the shifted
component on the right. Repetition forces
\[
 W_{i_1,\ldots,i_b}
    =\lambda_{i_1,\ldots,i_b}
       S_{i_1}\otimes\cdots\otimes S_{i_b}.
\]
Thus $b=d$. The shifts in \eqref{cl-eq:wild-shift} identify
all the scalars. With two classes the shift interchanges
the two alternating sequences. With at least three, prepend
the desired sequence in reverse order of insertion, first
inserting a separating class if the adjoining entries
would coincide. The separator drops off after $b$ shifts.

The part with $d$ blocks is therefore exactly that of
$\lambda S^d$ for a common $\lambda$. Since $D(S)=0$,
subtraction leaves a homogeneous element in the kernel
with fewer than $d$ blocks. The same argument excludes
any nonzero remainder. Constants complete the kernel
calculation. A first nonzero Magnus term of the fixed loop
on $V_n$ would now survive commutative specialization.
This contradicts Proposition~\ref{cl-prop:winding} applied
at $0$ on $V_n$. The image of the loop in the maximal
pro-$p$ group of $V_n$ is trivial.

In the free geometric presentation, filling in $0$ kills
the normal closure of a cusp generator. The same quotient
description holds for the free pro-$p$ presentation by
its universal property. The map from the group of
$U_{p^n}$ to $P$ factors through that presentation before
filling. Its cusp generator goes to $a^{p^n}$ up to
conjugacy, by the ramification index. Thus the image of
$h$ belongs to
\[
 \bigcap_{n\ge1}
    \overline{\langle\!\langle a^{p^n}\rangle\!\rangle}_P=1 .
\]
In each finite $p$-group quotient the generator inside
the normal closure dies for all sufficiently large $n$.
This proves the upper bound. The fixed inertia at the
original tangent supplies all of $I_0^{(p)}$.
\end{proof}

One can check the kernel calculation in small degrees
without choosing a local field \cite[C.7c]{IIIB149Push}.
Divide \eqref{cl-eq:wild-derivation} by $c$ and use the
integer weights $p^{v_p(i-j)}$. Take the words of length
$d$ as columns and those of length $d+1$ as rows. At each
occurrence of $i$ replace it in turn by $ji$ and $ij$
with coefficients the weight and its negative, for each
$j\ne i$. Add contributions to the same row. Elimination
modulo $101$ gives rank $(p^n)^d-1$ in the following cases.
\[
 \begin{array}{c|ccccc}
 (p,n)&(2,1)&(2,2)&(2,3)&(3,2)&(5,1)\\ \hline
 d&1\text{--}7&1\text{--}4&1\text{--}3&1\text{--}3&1\text{--}3
 \end{array}
\]
A nonzero minor gives a lower bound in characteristic zero.
The matching upper bound follows from $D(S^d)=0$.
The calculation concerns these twenty matrices only.

\paragraph{A point in the prime-to-\texorpdfstring{$p$}{p} quotient.}
What replaces the calculation at $2$ if the model has nodes, or
if the point approaches a mark? We keep $K$ finite over $\mathbb Q_p$
and assume split stable marked reduction. Write $\Delta^\Sigma$
for the maximal prime-to-$p$ quotient of the geometric group.
Use the vertex and edge groups of
Proposition~\ref{prop:m149-node-inertia}.

\begin{proposition}[Specialization of the fixed group]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:node-fixed}\ignorespaces
Let $z\in U(K)$, and let $\bar z$ be its specialization on the
proper stable model. For the point section $s_z$ and every open
subgroup $H'\subseteq H=G_{K(\mu_\infty)}$ we have, up to geometric
conjugation,
\[
   (\Delta^\Sigma)^{s_z(H')}=
   \begin{cases}
     \Delta_v & \bar z\text{ smooth and unmarked on component }v,\\
     \Delta_e & \bar z\text{ a node }e,\\
     \Delta_c & \bar z\text{ a mark }c .
   \end{cases}
\]
The last two groups are the respective geometric edge groups.
\end{proposition}
\sourcecredit{The argument of \cite[C.6--C.7]{IIIB149Push} applies
Hoshi and Mochizuki \cite[Lemma~3.6(i) and Proposition~3.8(i)--(ii),
pp.~45--48]{IIIBHMNodes}.}

\begin{proof}
Write $T=\prod_{\ell\ne p}\mathbb Z_\ell(1)$. The proof of
Proposition~\ref{cl-prop:local-fixed} shows that $H'$ lies in
inertia and has open image in $T$. In the extension $E_T$ of
Proposition~\ref{prop:m149-node-inertia}, let $J$ be the image
of $s_z(H')$. The required group is the centralizer of $J$
in $\Delta^\Sigma$. Indeed the extension over inertia is the
pullback from $E_T$, so conjugation on the geometric group
uses precisely this image. Equivalently, wild inertia acts
through inner automorphisms, and the homomorphism from a
pro-$p$ group to the prime-to-$p$ inner automorphism group
must be trivial. Keeping the point section specifies the
remaining inner automorphisms.

At a smooth unmarked point the restriction of the log curve to
the open component has log structure pulled back from the
log point. Over the algebraic closure of the residue field,
the punctured component and the roots of the base parameter
therefore give commuting actions. One can first adjoin those
roots on the base, then take the ordinary covers of the component.
Thus the section over inertia lies in the centralizer $I_v$ of
$\Delta_v$ in $E_T$, the vertex inertia of
\cite[Definition~2.2(i)]{IIIBHMNodes}. This group maps
isomorphically to $T$. Lemma~3.6(i) there gives
$C_{\Delta^\Sigma}(J)=\Delta_v$ for every nontrivial closed
$J\subseteq I_v$. In that argument a geometric element outside
$\Delta_v$ would carry the lifted vertex to a different vertex
whose inertia still contained $J$, contrary to the disjointness
of distinct vertex inertias.

At a node use $xy=\varpi^m$ and put $a=v_K(x(z))$, with
$v_K(\varpi)=1$. Both coordinates vanish on reduction, so
$0<a<m$ and $v_K(y(z))=m-a$. In particular thickness one
cannot occur for this specialization of a $K$-point. In the
coordinates of \eqref{eq:m149-node-coordinates} the image of
$t\in T$ under the point section on tame inertia is
\[
                        (at,(m-a)t,t).
\]
To see this, take roots of $x(z)$, $y(z)$ and $\varpi$ of
orders prime to $p$. Roots of units are available over the
strict henselization by Hensel's lemma, so only the valuations
contribute. At a mark the same calculation with a local
parameter of positive valuation $a$ gives $(at,t)$. In each
case the section extends to a map of log schemes because
the pullback of a local log parameter is invertible at the
generic point. These calculations thus use the same section
as the specialization on covers.

In either case $J$ lies in the decomposition group $D_e$
of the chosen lift of the edge, and meets each incident
vertex inertia trivially. Indeed in the node chart one of
the two branch coordinates would have to vanish. At a mark
the first coordinate would have to vanish. Multiplication by
each positive contact order is injective on $T$.

Suppose $h\in\Delta^\Sigma$ centralizes $J$. Then
$J\subseteq D_e\cap D_{he}$. By Proposition~3.8(i) of
\cite{IIIBHMNodes}, two distinct lifted edges with nontrivially
intersecting decomposition groups have a common vertex.
Part~(ii) identifies their intersection with its inertia.
Here the strict nodal nondegeneracy checked in
Proposition~\ref{prop:m149-node-inertia} is essential to the
application of part~(ii). In fact the intersection injects
into $T$ and contains the vertex inertia mapping onto $T$.
This contradicts the calculation of the contact orders.
Consequently $he=e$, so $h$ belongs to the geometric edge
group by Lemma~2.7(ii)--(iii) of the same paper. Conversely
that group centralizes $J$ since $D_e$ is abelian.
\end{proof}

\paragraph{Four marks over \texorpdfstring{$\mathbb Q_5$}{Q5}.}
\label{cl-para:four-marks}
Take $0,5,1,\infty$ off the line and let $z=2$
\cite[C.7]{IIIB149Push}. Blow up the closed point where $0$
and $5$ meet. In one chart their coordinates after division
by $5$ are $0$ and $1$. The other chart, $xy=5$, exhibits
the node. Each component has three special points. The
section at $2$ meets the component containing $1,\infty$
at a smooth unmarked point.

Choose boundary generators with compatible paths on the two
components. On the exceptional component take $a_0,a_5$ with
third boundary word $(a_0a_5)^{-1}$. On the component of $2$
the node thus has generator $d=a_0a_5$. Choose the circuit $a_1$
so that the remaining boundary word is $(d a_1)^{-1}$.
These are the two three-punctured sphere presentations glued
at the node. Hence the fixed subgroup is
$\overline{\langle d,a_1\rangle}$, free pro-prime-to-five of
rank two in the group freely generated by $a_0,a_5,a_1$.

There is also a finite way to see the action outside it.
A tame generator can be chosen so that its twist conjugates
$a_0,a_5$ by $d$ and fixes $a_1$. Indeed the lift at the
component of $2$ centralizes its vertex group. In the node
chart the lifts centralizing the respective components are
$(t,0,t)$ and $(0,t,t)$ in a suitable order. Their difference
$(t,-t,0)$ identifies $T$ with the geometric edge group.
Take $t$ mapping to $d$. The power $5-1=4$ of
the tame generator occurs in the image of $H$, by the
commutator argument above. Send $a_0,a_5,a_1$ respectively to
$(1\,2),(2\,3),1$ in $S_3$, composing permutations from
right to left. The image of $d$ is $(1\,2\,3)$, so conjugation
by $d^4$ takes the two transpositions to $(2\,3),(1\,3)$.
This quotient detects nontrivial action already on $H$.
The equality for the fixed subgroup uses the centralizer argument.

\paragraph{Which normalizers recover the loops?}\phantomsection
\label{cl-para:loops}
Compare cote~149, scans~55--57, with the opening of \S34 of
\emph{La Longue Marche} \cite[scans~483--484]{IIIBGroth140B}.
There Grothendieck starts with the extension of an open subgroup
of $G_{\mathbb Q}$ by the geometric group. He asks whether the
loop structure has to be specified separately.

For a hyperbolic curve over a number field, two tests for the
lifted inertia groups answer this question in different ways
\cite[Statement C10]{IIIBKernel}.
First allow sections after finite extensions of the base. The
nontrivial groups $C_\Delta(s(G_{L(\mu_\infty)}))$, for sections
over number fields $L$ containing the base, are precisely the
inertia groups $I_{\tilde c}$. One inclusion is
Theorem~\ref{cl-thm:cyclotomic}. For the other, choose a field
of definition of the cusp and a nonzero tangent vector there.
A corresponding tangential section fixes a lift. Conjugate it
by $\Delta$ to obtain the prescribed lift.

The second test is Nakamura's criterion, in the form given by
Stix \cite[Theorem~20 and Corollary~21]{StixCuspidal2008},
\cite[Proposition~16(3), Theorem~30 and Corollary~31]{TangStix}.
Take the maximal members, under inclusion, of the nontrivial
closed procyclic subgroups $I\subset\Delta$ for which the
arithmetic normalizer has open image in the Galois group and
acts on $I$ through the cyclotomic character.
These too are precisely the $I_{\tilde c}$. To apply the criterion
choose a prime $\ell$ with nonzero $\ell$-part in $I$.
The $\ell$-adic cyclotomic character is non-Tate here. Indeed a
nonzero equivariant map $\mathbb Z_\ell(1)\to T_\ell A$ over
any finite extension would give a nonzero invariant vector over
its cyclotomic extension, contrary to Ribet's theorem. The
normalizer acts on the characteristic $\ell$-part as required
in the essential normalization condition of Stix's Theorem~30.
This puts that part inside one inertia group. The whole procyclic
group centralizes that part and therefore lies in the same inertia
by Proposition~16(3). Conversely every inertia has the indicated
action and open image. The same centralizer argument proves
maximality.

It matters what class of subgroups is being tested on scan~483.
Open image alone, for arbitrary closed subgroups, includes
$\Delta$ and all its characteristic subgroups, for instance the
closure of its commutator subgroup. On the thrice-punctured line
the free generators of $\Delta$ may be sent to $(12)$ and $(123)$.
The resulting quotient $S_3$ excludes procyclicity of $\Delta$.
Even if maximal
means maximal \emph{proper}, on the thrice-punctured line take
the kernel of reduction modulo two of the winding number about
$0$. It has index two. Its normalizer has open image, since the
conjugation action permutes the finitely many index-two subgroups
continuously. Its image in the geometric abelianization is
$2\widehat{\mathbb Z}\oplus\widehat{\mathbb Z}$, so it cannot
be inertia. These examples concern arbitrary subgroups.
The question on scan~484 about images under homomorphisms
requires a further argument about the homomorphism itself.

\paragraph{When the character follows from the orbit.}
\phantomsection\label{cl-para:orbit-test}
There is a third test if we specify the isomorphism type of
a loop, as in the parenthesis in cote~67, scan~49(b).
A finite orbit of its geometric conjugacy class suffices.
Indeed, for the arithmetic sequence
\[
 1\longrightarrow\Delta\longrightarrow E=\pi_1(U)
 \xrightarrow{p}G_K\longrightarrow1,
\]
the stabilizer of the class of $A$ is $p(N_E(A))$. An element
carrying $A$ onto a geometric conjugate of itself can be
corrected by that conjugation. This image is compact for closed
$A$, hence is open if its index is finite.

\begin{proposition}[The primes in a loop]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:normalizer}\ignorespaces
Let $U/K$ be a smooth geometrically connected hyperbolic curve
over a number field and let $A\ne1$ be a closed procyclic
subgroup of $\Delta$. Suppose $p(N_E(A))=G_L$ is open.
Choose any finite Galois extension $M/\mathbb Q$ containing $L$.
If $A$ has a nonzero pro-$\ell$ factor at even one prime
$\ell$ unramified in $M$ with Frobenius conjugate to complex
conjugation, then $A$ lies in the inertia group of a unique
lifted cusp. Its whole normalizer acts cyclotomically.

This holds in particular if $A\simeq\widehat{\mathbb Z}$ or
if only finitely many prime factors are missing. If $A$ is
in no such inertia, $L$ contains a CM field. For every $\ell$
occurring in $A$, some CM subfield of $M$ embeds in $\mathbb Q_\ell$.
\end{proposition}
\sourcecredit{GPT-6 Astra \cite[A.50--A.53, A.64 and the first
assertion of A.65]{IIIBPoints}. For the affine case see
also \cite[B.111--B.114, pp.~226--230]{IIIBAOneCont}.
Compare Tome~III.A, Chapter~18,
\emph{When does the normalizer force the character?} The proof
uses the homology of a finite cover as in Nakamura
\cite[Lemma~(2.1.4), pp.~96--97]{IIIBNakamura1994}.}

\begin{proof}\leavevmode\clubpenalty=10000\relax\phantomsection\label{cl-pf:normalizer}\ignorespaces
Suppose $A$ is in no cusp inertia. Write $N=N_E(A)$ and fix
a nontrivial factor $A_\ell$. We will realize its character
on a Jacobian over a finite extension of $L$, but descend a
power of the character to $L$ itself. This distinction keeps
the set of Frobenius classes to be tested independent of $\ell$.

\emph{The geometric part of the normalizer.}
Every finitely generated closed pro-$\ell$ subgroup $P$ of
$\Delta$ is free pro-$\ell$. We recall the surface argument
of \cite[A.64]{IIIBPoints}. Compare the more general setting
of \cite[Theorem~F]{IIIBWZGeom}. With trivial coefficients
$\mathbb F_\ell$, cohomology in degrees one and two on $P$ is
the direct limit over open $V\subseteq\Delta$ containing $P$.
Indeed a continuous cochain factors through the image of $P$
in a finite quotient of $\Delta$, by compactness. Pull it
back to the preimage of this image. Refining the quotient does
the same for an equality of cochains, including a coboundary
relation.

Use a complex embedding to write $V$ as the profinite completion
of a surface group. In degree one this gives the same cohomology
as the discrete group. In degree two restriction is injective,
since a splitting of a central extension by $\mathbb F_\ell$
over the discrete group extends to its completion. For an
affine curve the discrete group is free. For a proper curve,
its degree-two cohomology is generated by the orientation class
of the aspherical surface. Pullback multiplies the coefficient
by the covering degree. The valuations $v_\ell([\Delta:V])$
are unbounded. Otherwise, below a $V$ of maximal valuation,
restriction on degree one would always be injective, since
a nonzero character has kernel of index $\ell$. The dimensions
$2+2[\Delta:V'](g(U)-1)$ for smaller $V'$ are unbounded,
since $P$ cannot be open by the abelianization of a surface
group. This would contradict finite generation of $P$.
Intersecting with a subgroup of higher valuation thus kills
any given degree-two class. In either case
$H^2(P,\mathbb F_\ell)=0$.

For completeness, take a free pro-$\ell$ presentation $F\to P$
on lifts of a basis of \(P/\overline{P^\ell[P,P]}\).
These generate,
as every proper subgroup of a finite $\ell$-group lies in a
subgroup of index $\ell$. If the kernel $R$ survives in some
finite quotient of $F$, its image has a nonzero character to
$\mathbb F_\ell$ invariant under conjugation by that quotient,
by counting orbits on the character space. Divide $F$ by the
kernel in $R$ of the resulting character. The central extension
of $P$ so obtained admits a continuous set section by translating
the inverse on an open subgroup disjoint from the finite kernel.
It therefore splits by the vanishing just proved. Projection
to the central factor gives a character of $F$ nonzero on $R$,
contradicting minimality. Thus $R=1$.

It follows first that $A_\ell\simeq\mathbb Z_\ell$. A Sylow
pro-$\ell$ subgroup $S$ of $N\cap\Delta$ contains $A_\ell$ by
normality. Here we use $A\subseteq N$. If starting in A.50
with any closed normalizing subgroup $N_0$, take the compact
product $AN_0$ first. It has exactly the same projection as
$N_0$, and $A$ acts trivially on $A_\ell$.

For $s\in S$, the closed group generated by $s$ and $A_\ell$
is free pro-$\ell$ and metabelian, hence procyclic. Indeed in
the algebra of noncommutative polynomials over $\mathbb F_\ell$
truncated above degree five, the units $u=1+X$, $v=1+Y$
generate a finite $\ell$-group. The leading part of
$[[u,v],[u,[u,v]]]$ is the algebra commutator
$[XY-YX,X(XY-YX)-(XY-YX)X]$, with coefficient one on
$XYYXX$. This excludes free rank two or more, even at two.
Thus $S$ acts trivially on $A_\ell$. The image of a Sylow
subgroup is Sylow in the image, by passage to finite quotients.
Since the kernel of reduction on $\mathbb Z_\ell^\times$
is pro-$\ell$, the conjugation character $\theta$ of $N$
on $A_\ell$ satisfies
\begin{equation}\label{cl-eq:power-descent}
 d=\ell-1,\qquad \theta^d=\lambda\circ p|_N,\qquad
 \lambda:G_L\longrightarrow\mathbb Z_\ell^\times .
\end{equation}
The surjection from the compact group \(N\) to the Hausdorff
group \(G_L\) is a quotient map, so \(\lambda\) is continuous.

\emph{The cover.}
Choose an open characteristic subgroup $V\subset\Delta$
missing a generator of $A_\ell$. Put $H=VA_\ell$. Its cyclic
quotient $H/V$ detects the generator. As $H^{\rm ab}$ is free
over $\widehat{\mathbb Z}$ by the surface presentation, the
map $A_\ell\to H^{\rm ab}$ is injective. Take an open normal
$O$ of $E$ with $O\cap\Delta\subseteq V$ and put $N'=N\cap O$.
Since $N$ preserves $H$, the open group $HN'$ cuts out a cover
with geometric group exactly $H$ over the finite extension
$L_1/L$ given by $G_{L_1}=p(N')$. Inner action by $N'\cap H$
disappears on $H^{\rm ab}$. The line therefore carries a
character $\psi$ of $G_{L_1}$ with
$\psi^d=\lambda|_{G_{L_1}}$.

Let $J$ be the Jacobian of the completed cover. If the line
vanished in $T_\ell J$, it would be in the boundary module
of Theorem~\ref{cl-thm:cyclotomic}. After splitting the cusps
$\psi$ would be cyclotomic. This is enough for the criterion
of \cite[Theorem~30]{TangStix}, since the inverse image of
this open subgroup in $N'$ normalizes $A_\ell$. It would
place \(A_\ell\) in one inertia. Since \(A\) centralizes
\(A_\ell\), it too would lie there
\cite[Proposition~16]{TangStix}. Consequently
\[
 \mathbb Q_\ell(\psi)\ \hookrightarrow\
             T_\ell J\otimes_{\mathbb Z_\ell}\mathbb Q_\ell .
\]

At a good place of norm $q$ away from $\ell$, arithmetic
Frobenius acts on this line with every complex absolute value
$q^{1/2}$. Indeed the $\ell$-power kernels extend as finite
\'etale groups there. On the reduction the Rosati adjoint of
Frobenius times Frobenius is $q$, giving Weil's bound with
equality on each eigenvalue
\cite[I, Proposition~10.20 and II, Theorem~1.1(b) and
Lemmas~1.2--1.3, pp.~75--78]{c3-MilneAV2008}.
At each place above $\ell$, even of bad reduction, its
Hodge--Tate weight is $0$ or $1$, with weight $1$ for
$\chi_\ell$. Indeed over the completed algebraic closure $C$
the Tate--Raynaud decomposition of the Tate module gives
$\dim J$ copies each of $C$ and $C(1)$ as semilinear
representations. Some projection is nonzero on the line
\cite[Theorem~2, p.~388 and \S\S3.2--3.8]{IIIBTateRaynaud}.
Thus $\lambda$ is Hodge--Tate with weights in $\{0,d\}$.
This descends from $L_1$ by semilinear descent after twisting
to weight zero over a common normal extension
\cite[III, Appendix, pp.~III-31--32]{q31-Serre1989}.

\emph{The two actions on embeddings.}
Fix $\iota:M\hookrightarrow\overline{\mathbb Q}_\ell$.
Write $G=\operatorname{Gal}(M/\mathbb Q)$,
$H_0=\operatorname{Gal}(M/L)$ and $D_\iota$ for the
decomposition group of the chosen place. Tate's local
algebraicity theorem for a Hodge--Tate character
\cite[pp.~III-7, III-9 and III-44--50]{q31-Serre1989}
gives integers $n(g)$ such that for $x$ sufficiently near
$1$ in $(M\otimes\mathbb Q_\ell)^\times$,
\[
 \lambda(\operatorname{rec}_M x)=
       \prod_{g\in G}(\iota g)(x)^{-n(g)}.
\]
We extend embeddings by $\mathbb Q_\ell$-linearity, use only
the factors above $\ell$ and send uniformizers to arithmetic
Frobenius in unramified quotients. Thus the norm on inverse
units gives $\chi_\ell$. The exponents are unique by Zariski
density of the open set. Rationality over $\mathbb Q_\ell$
makes $n$ left $D_\iota$-invariant. Descent to $L$ makes it
right $H_0$-invariant, since restriction pulls the character
back by the norm and $gH_0$ indexes the extensions of one
embedding of $L$.

The character has a modulus \cite[p.~III-11, Proposition~2]{q31-Serre1989}.
On a finite-index subgroup of global units the other local
factors are therefore trivial. Principal ideles act trivially,
so $\prod_g g(u)^{n(g)}=1$ for these units $u$. In a complex
embedding with conjugation $c$, the logarithms of absolute
values span the hyperplane of sum zero in the space
$x_{cg}=x_g$ by Dirichlet's theorem
\cite[Proposition~5.8 and Theorem~5.9, pp.~87--89]{MilneANT2020}.
Pairing with $n$ and varying the embedding yields, for every
complex conjugation $c$,
\begin{equation}\label{cl-eq:orbit-weights}
 n(g)+n(cg)=2a,\qquad a=\frac{1}{|G|}\sum_{h\in G}n(h)
\end{equation}
as in \cite[p.~II-30]{q31-Serre1989}. Take $c=1$ in the
totally real case.

If the exponents were constant, $\lambda\chi_\ell^{-a}$
over $M$ would factor through a finite ray class group,
since it would kill open unit groups everywhere, full at
almost all places, and the connected infinite factors.
After a finite extension containing $ML_1$ we would have
$\psi^d=\chi_\ell^a$. Taking Frobenius absolute values gives
$2a=d$, whereas the Hodge--Tate weight gives $a=0$ or $d$.
Thus $n$ is nonconstant. If the Frobenius at $\ell$ is a
complex conjugation then $D_\iota$ contains one, so left
invariance and \eqref{cl-eq:orbit-weights} give precisely
the impossible constant case. Such primes have Dirichlet
density $|[c]|/|G|>0$ by Chebotarev
\cite[Theorem~28.9, p.~6]{IIIBCheb}. The assertion about
cofinite support follows. In the cuspidal case the intersection
property gives uniqueness, and every normalizing element fixes
that lift and acts cyclotomically.

Finally put $b=n-a\ne0$. All complex conjugations reverse its
sign on the left. Their pairwise products generate a normal
subgroup $J_0$ preserving $b$ on both sides. Modulo $J_0$ all
conjugations become the same central involution. Neither
$J_0H_0$ nor the left stabilizer of $b$ contains this involution
modulo $J_0$. For the former, centrality would give
$b(cg)=b(gc)=b(g)$, a contradiction. Both fixed fields are CM.
Indeed no embedding is real, while the involution fixes a
totally real subfield of index two since it induces conjugation
at every embedding. The first field lies in $L$, and the second
embeds by $\iota$ in $\mathbb Q_\ell$ since its fixing group
contains $D_\iota$.
\end{proof}

The character condition has two useful formulations.
\citet[Theorem~20]{StixCuspidal2008} treats procyclic subgroups
over fields distinguishing tori from abelian varieties.
The formulation we applied to a single primary factor
is \citet[Definition~29 and Theorem~30, p.~11]{TangStix}.
It assumes the non-Tate condition at that prime. For a
number field, every Galois-equivariant homomorphism from a
torus Tate module to that of
an abelian variety is zero. After splitting the torus a
common good Frobenius has eigenvalues of absolute value
$q$ on the source and $q^{1/2}$ on the target. Thus both
formulations apply, also after finite extension.

Thus among the subgroups isomorphic to $\widehat{\mathbb Z}$
with finite orbit of the class, the maximal ones are exactly
the lifted cusp inertias. For $L$ imaginary quadratic, taking
$M=L$ shows that a noncuspidal exception could use only split
primes. In general the two CM fields in the proof need not
be identified. A line in a Jacobian at a split prime gives
no converse construction in the fundamental group.

\paragraph{Which field controls the primes?}\phantomsection
\label{cl-para:cm-field}
Here is a reason for specifying the image \(G_L\).
Suppose the ground field is \(\mathbb Q(i)\), yet we know
only that the image is open. The example of
\cite[B.114, pp.~229--230]{IIIBAOneCont} gives a character
over \(L=\mathbb Q(i,\sqrt{-2})\) satisfying the conditions
on a weight-one line at \(3\), which is inert in
\(\mathbb Q(i)\).

Take \(B:y^2=x^3+4x^2+2x\), with discriminant \(512\)
and \(j=8000\). Put \(s=\sqrt{-2}\). Substitution gives
\[
 X=x+4+2/x,\qquad Y=y(1-2/x^2),\qquad
 Y^2=X^3-8X^2+8X.
\]
Thus \((X/(-2),Y/(-2s))\) defines an endomorphism \(\alpha\)
of \(B\) over \(L\). The rational map extends by properness
and takes the origin to the origin, hence respects the group
law. It pulls \(dx/y\) back to \(s\,dx/y\). Consequently
\(\alpha^2=[-2]\), since a nonzero endomorphism in
characteristic zero has nonzero differential. This gives
two \(G_L\)-stable lines in \(V_3 B\). Indeed \(T^2+2\)
has two simple roots modulo three, both lifting to
\(\mathbb Z_3\). Both occur, since the determinant on \(V_3B\)
is the degree \(2\) by the Weil pairing, whereas either
scalar alone would have determinant \(-2\). Here the degree
also follows by squaring \(\alpha\). The two lines have the
weights used above. But \(T^2+1\) has no root modulo three.
The example concerns what can be inferred from the character.
It supplies no lift of a line to a normalized subgroup.

\paragraph{The primes seen on multiplication covers.}\phantomsection
\label{cl-para:multiplication}
Take \(E_0:y^2=x^3-x\), \(U=E_0-\{O\}\) over
\(\mathbb Q(i)\), and \(F=\pi_1(U_{\overline{\mathbb Q}})\).
For a profinite group \(D\) write \(D^{(\ell)}\) for its
maximal pro-\(\ell\) quotient. We compare
\[
 R=\bigcap_\ell\ker(F\longrightarrow F^{(\ell)}),\qquad
 P_n=\ker(F\longrightarrow F^{\mathrm{ab}}/nF^{\mathrm{ab}}).
\]
The question of \cite[A.22]{IIIBPoints} and
\cite[B.118, pp.~318--319]{IIIBAOneCont} asks whether
\(R\) contains a nontrivial procyclic subgroup \(A\)
with open arithmetic normalizer image. The quotients defining
\(R\) are those of \(F\) itself. Taking a cover first makes
a difference.

No cusp inertia meets \(R\) nontrivially. In a free generating
pair \(x,y\) obtained from the two handles of the punctured
torus, the cusp word is a commutator up to conjugacy and
inversion. For each prime \(\ell\) and \(m\ge1\), send
\[
 x\longmapsto 1+E_{12},\qquad y\longmapsto 1+E_{23}
       \quad\text{in }\operatorname{UT}_3(\mathbb Z/\ell^m).
\]
The group is upper unitriangular and \(E_{ij}\) is a matrix
unit. The commutator maps to \(1+E_{13}\) up to inversion,
of order \(\ell^m\). Thus a cusp exponent invisible in every
\(F^{(\ell)}\) has all its components zero
\cite[\S7.19 and Corollary~8.4]{IIIBCMIhara}.

Write \(\gamma_\infty D=\bigcap_j\gamma_j D\) for the
intersection of the closed lower central series.
It equals the intersection of kernels of all the maps
\(D\to D^{(\ell)}\). Indeed the image of the intersection
in any finite quotient equals the intersection of the images
by compactness of the nested fibers. Finite nilpotent groups
are products of their Sylow groups, and the quotient by each
\(\gamma_j D\) is detected by its finite nilpotent quotients.
With closed derived groups \(F'\) and \(F''\), we have
\begin{equation}\label{cl-eq:residual}
 \gamma_\infty F'
 =\bigcap_{\substack{n\ge1\\\ell\ {\rm prime}}}
       \ker(P_n\longrightarrow P_n^{(\ell)})
 \ \subseteq F'',\qquad
 \gamma_\infty F'\subsetneq R .
\end{equation}
The intersection is taken in \(F'\). This is
\cite[A.36, (A7)]{IIIBPoints}, also
\cite[B.115, proof on pp.~231--232]{IIIBAOneCont}.

Each map kills \(\gamma_\infty F'\) by restriction.
Conversely an element of \(F'\) outside that group survives
in a finite quotient \(G\) of \(F/\gamma_\infty F'\).
Then \(G'\) is nilpotent. Choose \(n\) divisible by the
exponent of \(G/G'\). The image of \(P_n\) is exactly
\(G'\), since it contains the image of \(F'\) and vanishes
modulo \(G'\). A Sylow projection of \(G'\) now detects
the element. The inclusion in \(F''\) follows by taking
the abelianization of \(F'\).
For strictness use the quotient of \cite[A.11]{IIIBPoints}
\[
  \mathbb F_5^2\rtimes C_3,\qquad
  T=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}
\]
where the generator acts by \(T\). The polynomial
\(t^2+t+1\) has no root in \(\mathbb F_5\), so any nonzero
vector and this generator generate the group, and \(T-1\)
is invertible. The derived group and every lower central
term from the second on are \(\mathbb F_5^2\). The derived
group is abelian, so its own lower central series reaches
one. The two images thus have orders \(25\) and \(1\).

\emph{The restriction on a hypothetical subgroup.}
Suppose \(1\ne A\subset R\) is procyclic with open arithmetic
normalizer image. Then \(A\subset\gamma_\infty F'\). We
give the argument of \cite[A.35--A.36]{IIIBPoints} with the
cover comparison in \cite[B.115]{IIIBAOneCont}.
Since \(R\subset F'\), we can test \(A\) in each \(P_n\).
Geometrically this is the multiplication cover
\[
   [n]:E_0-E_0[n]\longrightarrow E_0-\{O\}.
\]
It corresponds to \(P_n\) because filling the one puncture
preserves the abelianization and the subgroup on the elliptic
curve is the image of multiplication by \(n\) on the
fundamental group.

If the image in \(P_n^{(\ell)}\) is nonzero, \(A_\ell\)
maps injectively onto this image, as a free pro-\(\ell\)
group is torsion-free. Its class on the completed curve is
zero. Indeed the class pushes forward to zero on \(E_0\),
and multiplication by \(n\) is injective on the integral
Tate module even if \(\ell\mid n\).
Intersect the normalizer with the arithmetic covering group
and split the cusps by finite extension. The image is still
open, and acts on the image of \(A_\ell\) through the same
character as on \(A_\ell\) for each element of the normalizer
so obtained.

Here is why this character must be cyclotomic.
In the free pro-\(\ell\) group of the punctured covering
elliptic curve, expand the handle generators as \(1+X,1+Y\)
and all but one of the meridians as \(1+C_i\), over
\(\mathbb Z_\ell\). Give \(X,Y\) weight one and the \(C_i\)
weight two. The expansion separates elements. Indeed its
finite truncations modulo \(\ell^a\) take values in finite
\(\ell\)-groups of principal units. Conversely in the
group algebra of any finite \(\ell\)-quotient over
\(\mathbb F_\ell\) the augmentation ideal is nilpotent.
To see this, divide by a central subgroup of order \(\ell\)
and use induction, since the kernel is generated by a
central element \(z-1\) with \((z-1)^\ell=0\). Substituting
the images of the generators minus one therefore recovers
every finite quotient.

A generator of the image of \(A_\ell\) has first nonzero
term after the constant in some weight \(d\ge2\), by the
vanishing on proper homology. The action preserves the
filtration. Its linear handle action comes from \(T_\ell E_0\)
and the meridians go to conjugates of their cyclotomic powers.
Conjugation fixes a leading term, and taking a power multiplies
it by the exponent. At a place of good reduction of norm
\(q\) away from \(\ell\), eigenvalues on weight \(d\) thus
have complex absolute value \(q^{d/2}\), by multiplication
on words.

The same generator is detected in the homology of a further
finite cover. Choose an open normal subgroup missing it and
adjoin the generator to that subgroup. The resulting cyclic
quotient detects the generator in the abelianization, just
as in Proposition~\ref{cl-prop:normalizer}. This open
pro-\(\ell\) subgroup is the maximal pro-\(\ell\) group of
the corresponding geometric cover. Indeed its inverse image
in the full group is subnormal through steps of index \(\ell\),
by passage to a finite \(\ell\)-quotient. At a normal step
of index \(\ell\), intersect the conjugates of the kernel
of any finite \(\ell\)-quotient of the smaller group.
This core has \(\ell\)-power index even in the larger group.
Iteration gives the full induced pro-\(\ell\) topology.
The abelianization is therefore free over \(\mathbb Z_\ell\).
After descent of the cover, intersection with its arithmetic
group still leaves open Galois image. At a common good place
the character on this line has absolute value \(q^{1/2}\)
or \(q\), from proper homology or the boundary. Hence \(d=2\).

In weight two the group-like identity makes the leading
term primitive. In the coproduct, \(X\otimes X\) and
\(Y\otimes Y\) have coefficients twice those of the
respective squares, so those squares disappear even at
\(\ell=2\). The two mixed coefficients are opposite.
The term is thus a combination of \(XY-YX\) and the \(C_i\).
The handle determinant is cyclotomic by the Weil pairing,
and the same character acts on every \(C_i\). Since the term
is nonzero, this gives the cyclotomic character on the
original \(A_\ell\) for a normalizing subgroup of open image.
By \citet[Theorem~30]{TangStix}, \(A_\ell\) lies in cusp
inertia, contrary to \(A\subset R\).
This proves the restriction by \eqref{cl-eq:residual}.
Any proper homology line detecting \(A_\ell\) on another
cover must map to zero on the base Jacobian. It therefore
lies in the Prym part, and the covering genus is at least
two, since a nonconstant map of elliptic curves induces an
isogeny of their Jacobians.

\emph{The boundary of a map.}
Two possible shortcuts are worth examining
\cite[A.22]{IIIBPoints}\cite[B.118]{IIIBAOneCont}.
Let \(Y\to U\) be a connected geometric finite étale cover
of degree \(d\), with smooth completion \(\bar Y\) and
\(r\) missing points. A nonconstant map \(f:\bar Y\to B\)
to an elliptic curve restricts to \(Y\to B-\{q\}\) exactly
when every point above \(q\) belongs to this boundary.
In that case
\[
  \deg f\le r+2g(\bar Y)-2=d.
\]
Indeed the multiplicities above \(q\) exceed the number of
distinct points there by at most the total ramification
\(2g(\bar Y)-2\) of \(f\). The equality follows by applying
Riemann--Hurwitz to the first cover, unramified away from
the one puncture, in characteristic zero.
On the degree-four multiplication cover \(E_0-E_0[2]\),
multiplication by three has nonzero action on proper homology
but still takes every value of \(E_0\). Its nine inverse
images of a point cannot all belong to the four deleted ones.

The other shortcut would enlarge \(K=\mathbb Q(i)\) to its
maximal abelian extension to trivialize a CM character.
But the non-Tate hypothesis would then fail. In fact
\([i]\) on \(V_\ell E_0\) is defined over \(K\), squares
to \(-1\) and has determinant one. Hence it is nonscalar
and its matrix centralizer is the commutative algebra
\(\mathbb Q_\ell[i]\) generated by this operator, including
the split case. Thus the representation over \(K\) has
abelian image. Both \(T_\ell E_0\) and \(\mathbb Z_\ell(1)\)
become trivial over \(K^{\rm ab}\), so even a nonzero
homomorphism between them can be equivariant there.

\paragraph{What a real descent supplies.}\phantomsection
\label{cl-para:cm-real}
There is a useful distinction between the whole kernel
\(R\) and a subgroup in the question above. We follow
\cite[B.116--B.118, pp.~232--234 and 318--319]{IIIBAOneCont}.
With \(u=(1+i)/2\) take the curve
\[
 E':y^2=x^3+4x,\qquad b=(0,0),\qquad
 E'\longrightarrow E_0,\quad (x,y)\longmapsto(u^2x,u^3y).
\]
Since \(u^4=-1/4\), this is an isomorphism over \(\mathbb Q(i)\),
preserving the origins and the indicated points of order two.
The model \(E'\) supplies a \(G_{\mathbb Q}\)-action on \(F\)
by the section at \(b\). In particular we may use complex
conjugation \(c\), which lies outside \(G_{\mathbb Q(i)}\).

The compact connected complex Lie group \(E'(\mathbb C)\)
is the quotient of its tangent line by a lattice. Indeed
its exponential has open image and discrete kernel, and
compactness gives a lattice of rank two. The automorphism
\((x,y)\mapsto(-x,iy)\) makes the lattice a module over
\(\mathbb Z[i]\), free of rank one since this ring is principal.
In square coordinates conjugation acts by \(z\mapsto a\bar z\)
with \(a\in\{1,-1,i,-i\}\), since it fixes the origin and
preserves the lattice. For \(a=\pm1\) there are two fixed
circles. The cubic \(x(x^2+4)\) has just one real root, so
the real locus is connected. Changing the generator of the
lattice by \(i\) if necessary, take \(a=i\).

Thus \(c\) exchanges the two coordinates of the square torus.
Its only nonzero fixed point of order two is
\((1/2,1/2)\), corresponding to \(b\). The horizontal and
vertical circles through it form a free basis \(b_1,b_2\)
after puncturing at the origin. Cutting them open leaves a
square with the puncture in its interior, retracting radially
onto its boundary. Hence \(c\) swaps the actual based loops.
By Riemann existence \cite[XII, Theorem~5.1, p.~251]{SGA1}
and completion we obtain
\[
 F\rtimes\langle c\rangle
   \simeq\widehat{\mathbb Z}\amalg C_2,\qquad C_F(c)=1 .
\]
Indeed the relation \(cb_1c=b_2\) eliminates \(b_2\) from
the discrete presentation. The free kernel carries its
full profinite topology by intersecting each finite-index
normal subgroup with its conjugate by \(c\).
In the free profinite product the centralizer of \(c\) lies
in its factor, and every involution is conjugate to it
\cite[Theorems~A and B, p.~155 and \S4]{IIIBHerfortRibes}.
In particular the fixed class \([b_1]+[b_2]\ne0\) in
the abelianization has no fixed lift.

The characteristic subgroup \(R\) is stable under this
action. For any Sylow pro-\(\ell\) subgroup \(S\) of \(R\),
\[
 N_{R\rtimes G_{\mathbb Q}}(S)\longrightarrow G_{\mathbb Q}
 \quad\text{is onto},
\]
because each Galois translate is \(R\)-conjugate to \(S\).
A nontrivial \(S\) is free pro-\(\ell\). For the possibly
infinite rank case use the cohomological dimension bound
for closed subgroups of a free profinite group and the
freeness criterion in \citet[author version, \S8.1,
Theorem~8.5, p.~28]{fer-Morales2024}.
If it had rank one, take \(L=M=\mathbb Q\)
in Proposition~\ref{cl-prop:normalizer}. Every prime now
has Frobenius equal to the identity, the restriction of
complex conjugation. Thus \(S\) would be cuspidal,
contradicting the intersection calculation. Here the whole arithmetic
image matters, and Sylow conjugacy alone supplies it.

Every closed abelian subgroup of \(R\) is procyclic.
Its Sylow subgroups are abelian free pro-\(\ell\) groups,
each trivial or \(\mathbb Z_\ell\), so generators together
generate the product by the Chinese remainder theorem.
Such a subgroup stable under \(G_{\mathbb Q}\) is therefore
trivial by the same argument. In particular \(Z(R)=1\).

If \(H\subset R\) is closed, pro-odd and stable under \(c\),
then \(c\) acts without nontrivial fixed points even on
every finite quotient \(H/V\) with \(c\)-stable kernel.
In fact a lift of a fixed coset conjugates \(\langle c\rangle\)
into \(V\rtimes\langle c\rangle\). Both subgroups of order two
there are Sylow, so a correction in \(V\) makes the lift
centralize \(c\). On the finite quotient the map
\(h\mapsto h^{-1}c(h)\) is now injective and hence surjective.
Each value goes to its inverse under \(c\). Consequently
inversion is an automorphism and the quotient is abelian.
Such quotients are cofinal by intersection, so \(H\) is
abelian. Full \(G_{\mathbb Q}\)-stability again gives \(H=1\).
Thus the largest closed normal pro-odd subgroup \(O_{2'}(R)\)
is trivial, and \(R\), nontrivial by \eqref{cl-eq:residual},
has a nonabelian Sylow pro-two subgroup. The projection of a
normalizer onto an open subgroup of \(G_{\mathbb Q(i)}\)
alone gives no stability under this real involution.

\emph{Descent of the span of a line.}
Why does the involution argument leave room for the
hypothetical line on a covering Jacobian? We spell out
the distinction in \cite[B.118, pp.~318--319]{IIIBAOneCont}.
Take the detecting subgroup \(H\) of
Proposition~\ref{cl-prop:normalizer} for \(A_\ell\) and
an open characteristic subgroup \(W\) of \(F\) inside \(H\).
One obtains \(W\) by intersecting the finitely many subgroups
of the given index. In the model \(E'\) the point \(b\)
gives the cover over \(\mathbb Q\) corresponding to
\(W\rtimes G_{\mathbb Q}\).
The intersection \(W\cap A_\ell\) still gives a nonzero
line in its homology. Pushing forward to \(H\) gives a nonzero
multiple of the earlier class. This holds also on the
compactifications.

The normalizer intersected with this arithmetic covering
group has open image. Choose a finite Galois extension
\(L_1/\mathbb Q\) with \(G_{L_1}\) in that image and
\(i\in L_1\). On the abelianization the geometric part of
the covering group acts trivially, so the line is
\(G_{L_1}\)-stable. The finitely many \(G_{\mathbb Q}\)-translates
span a sum of character spaces on restriction to \(G_{L_1}\).
Each character has weight one. Thus the span meets boundary
homology trivially, by the distinct Frobenius absolute values
at a common good place. The entire span injects into the
Prym part, since the base projection over \(\mathbb Q\)
annihilates the original line.

Complex conjugation interchanges distinct character spaces.
Indeed if it preserved one, an eigenline there for this
involution would be stable under
\(\langle G_{L_1},c\rangle\). It would give a weight-one
line in a Jacobian over \(L_1^{\langle c\rangle}\), which
has a real embedding. The character argument in
Proposition~\ref{cl-prop:normalizer}, applied directly to
that line with \(d=1\), would give a CM subfield, impossible
under a real embedding. The pairs of spaces do give fixed
vectors \(v+c(v)\) for \(v\ne0\) in one of the two spaces.
The calculation of \(C_F(c)\) explains why this conclusion
on homology gives no fixed lift in the group. Nor does an
open projection of a normalizer supply a section of that
projection.

\paragraph{Changing the curve before taking a prime quotient.}\phantomsection
\label{cl-para:cm-cover}
For the punctured \(E_0\) the conclusion with arbitrary prime
support is Theorem~8.3 of \citet[\S8.2, pp.~56--59]{IIIBCMIhara}.
Every nontrivial closed procyclic subgroup with open arithmetic
normalizer image over \(\mathbb Q(i)\) or a finite extension
lies in a conjugate of cusp inertia. For the earlier argument
see \cite[The geometric recognition maps]{IIIBIhara25}.
Using the unitriangular quotients
above gives \cite[Corollary~8.4]{IIIBCMIhara}. There is
no such subgroup in \(R\). This answers the first question of
\cite[B.118]{IIIBAOneCont}.

The second question concerns arbitrary smooth affine hyperbolic
curves over number fields. The deduction by GPT-6.3 Astra
(OpenAI, Codex, Ultra) in Tome~III.A, Chapter~20,
\emph{How much depends on the starting curve?},
uses a property of the covering curve. We give the reduction
here to specify the additional input beyond
Proposition~\ref{cl-prop:normalizer}.

\emph{The one-puncture input.} On a smooth proper curve of
genus \(g\ge10\) over a number field remove one rational point.
In the maximal pro-\(\ell\) geometric quotient a closed copy of
\(\mathbb Z_\ell\) with open arithmetic normalizer image
cannot have nonzero class in rational \(\ell\)-adic homology.
Here the normalizer is taken in the extension with this geometric
quotient. We recall how the obstruction works, using the
degree-six calculation of Tome~III.A, Chapter~20,
\emph{A loop with open arithmetic normalizer}, and
\cite[Proposition~8.1, Lemma~8.2 and (34)]{IIIBCMIhara}.

Write \(V\) for the rational homology and \(\mathbb L_j(V)\)
for the degree-\(j\) part of its free Lie algebra. The invariant
quotient used here is the degree-six quotient of the universal
arithmetic outer image by its geometric part. It has dimension
one and the graded image for the actual curve surjects onto it,
also after finite extension
\cite[Corollary~4.2, table~4.3, Lemma~4.5 and
(4.7.1)--(4.7.2), pp.~115--117]{IIIBNakaCoupling}.
Indeed the two bounding ranks at six are both one. The
quotient is symplectically trivial. Thus after restriction
to a field over which the normalizer projects onto the whole
Galois group, choose an element of outer filtration six
with nonzero image there. Take the representative fixing the
boundary logarithm with lower inner terms removed as in
Tome~III.A, Chapter~20, \emph{Fixing a representative}.
Its leading derivation \(D\) raises length by six.

Suppose a normalized generator has nonzero homology class
\(a\). A normalizing lift of the chosen Galois element acts
on it by exponent one, since it fixes homology. Writing \(U_*\)
for the logarithm of the generator, the representative therefore
takes \(U_*\) to \(\exp(\operatorname{ad}Z)U_*\). In length
two we have \([Z_1,a]=0\), hence \(Z_1=t a\). Replace the
conjugator \(\exp Z\) by \(\exp Z\exp(-tU_*)\), preserving its
action and removing the linear term. Successive lengths three
through six now give \([Z_j,a]=0\) for \(2\le j\le5\).
All those \(Z_j\) vanish. Indeed a homogeneous tensor commuting
with a basis letter is a power of it up to scalar, by comparing
words, and only the first power can be a Lie monomial.
Length seven therefore gives
\[
                        D(a)=[Z_6,a].
\]
The other condition in the degree-six calculation is
\([D,J_1]\subset J_7\) for the rational Johnson images \(J_j\)
of the surface with one boundary circle. This uses arithmetic
normalization of geometric monodromy and strictness of the
weight filtration on the Torelli action, as explained in
Tome~III.A, Chapter~20, \emph{Geometric monodromy and the
Johnson image}. The calculation there in \emph{A degree-six
derivation tangent to a line} puts the symplectic invariant
projection of \(D\) in \(J_6\), hence in the geometric image.
Since projection preserves the value in the one-dimensional
quotient, this contradicts its choice. The two independent
brackets used in this step are written out in
\emph{A choice of brackets and the fourth handle} there.

\emph{The reduction.}
Let \(U\) now be any smooth geometrically connected affine
hyperbolic curve over a number field, and suppose \(A\)
as in Proposition~\ref{cl-prop:normalizer} lies in no cusp
inertia. Extend the field finitely to make one cusp rational
and choose a nonzero tangent at it. Intersecting the normalizer
with the new arithmetic group preserves openness of the image.
Take \(A_\ell\ne1\) and a generator \(u\). In the proof of
Proposition~\ref{cl-prop:normalizer} we found an open geometric
subgroup \(H\) containing \(A_\ell\) on whose compactification
\(u\) has nonzero rational homology class. For an auxiliary
connected geometric cover choose the following, according
to the genus \(b\) of the compactification of \(U\).

\begin{itemize}
\item If \(b=0\), put three punctures at \(0,1,\infty\).
Use \(v^6+w^6=z^6\) with \(t=(v/z)^6\). The classes of
\(t,1-t\) are independent modulo sixth powers by the
valuations at zero and one. The degree is \(36\), with six
points of index six over each of the three punctures and
no other branching. Thus \(2g-2=-72+18\cdot5=18\).
\item If \(b=1\), keep one puncture and use the unitriangular
map above over \(\mathbb F_3\). The two matrices generate
the group of order \(27\), and the cusp image has order
three. The nine points above the puncture give
\(2g-2=9\cdot2=18\). This is the cover in the proof of
Theorem~8.3 for \(E_0\).
\item If \(b\ge2\), map the geometric abelianization of the
proper curve onto \(\mathbb Z/9\). The corresponding unramified
cover has genus \(1+9(b-1)\ge10\).
\end{itemize}

Restriction to \(U\) leaves each compactification unchanged.
Intersect the covering subgroup with \(H\) and take all
its arithmetic conjugates. Their intersection \(S\) is open
in the geometric group, since that group is topologically
finitely generated and has only finitely many subgroups of
any given finite index. A generator \(u^{\ell^r}\) of
\(S\cap A_\ell\) still has nonzero proper homology class.
It pushes forward to \(\ell^r[u]\) on the first cover.
The compactification for \(S\) dominates the auxiliary one,
so its genus is at least ten.

Use the semidirect product of \(S\) with the tangential
section to descend this cover. The chosen cusp decomposition
group intersects that product in the semidirect product of
its inertia in \(S\) with the same section. Thus the branch
is rational. Fill all other punctures and pass to the geometric
pro-\(\ell\) quotient. Proper homology is unchanged by the
filling, so the image of \(S\cap A_\ell\) is infinite.
The original normalizer intersected with the arithmetic
covering group normalizes \(S\cap A_\ell\), since \(S\)
is arithmetically normal. Its projection has finite index
in the old image, which suffices for openness. This contradicts
the one-puncture input. Uniqueness of the lifted cusp follows
from \cite[Proposition~16]{TangStix}. Conversely, each closed
subgroup of an inertia group is characteristic in it and
therefore normalized by its decomposition group of open
arithmetic image.

The use of a puncture here explains the scope of the affine
deduction. On deleting a point from a proper curve, a
surjection on geometric fundamental groups gives no lift of
the proposed normalizer. The argument also leaves the question
about branches at a singularity on scan~49(b) of cote~67
separate.

\emph{The arithmetic kernel.}
Return to the punctured \(E_0\) over \(K=\mathbb Q(i)\)
or a finite extension. For \(P=F^{(\ell)}\)
let \(E_P\) denote the arithmetic extension with geometric
kernel \(P\). Then
\[
 C_{E_P}(P)\ \xrightarrow{\ \sim\ }\
              \ker\bigl(G_K\to\operatorname{Out}(P)\bigr).
\]
Indeed a lift acting by conjugation by \(v\in P\) can be
multiplied on the left by \(v^{-1}\) to centralize \(P\).
The result is unique since the free pro-\(\ell\) group of
rank two has trivial center. This also follows from the
Magnus expansion, since a series commuting with both
letters is scalar. Thus this kernel occurs in an arithmetic
quotient. The argument about \(R\) supplies no map from
it to a subgroup of \(R\).
As \citet[\S7.19, pp.~50--51]{IIIBCMIhara} point out,
pulling back an abstract extension over \(G\) along
\(G\times D\to G\) multiplies the extension and all geometric
subgroup normalizers by \(D\). Openness of each normalizer
image is unchanged, while the outer kernel gains the factor
\(D\). This example concerns abstract extensions only.

\paragraph{A quotient in which the same test works.}\phantomsection
\label{cl-para:fixed3}
In Chapter~\ref{ch:fermat-stage2} take the punctured Fermat
cubic $U_3/\mathbb Q$ and $N_3=\pi_1(U_{3,\overline{\mathbb Q}})^{\mathrm{pro}\text{-}3}$.
For an arbitrary section of the geometrically pro-$3$ extension,
the centralizer in $N_3$ of the image of
$G_{\mathbb Q(\mu_\infty)}$ is again trivial or the full inertia
of a unique lifted cusp, according as the section is noncuspidal
or cuspidal in this extension. A fixed element in a quotient
need have no fixed lift. Here is the direct argument of
\cite[B.4]{IIIBPush}.

An open subgroup $J$ of $N_3$ is the maximal pro-$3$ geometric
fundamental group of the corresponding cover. Indeed in a finite
$3$-group every subgroup is subnormal. Pull a subnormal chain
back from a finite quotient realizing the cover. At a normal
step of $3$-power index, intersect the conjugates of the kernel
of any finite $3$-quotient of the smaller group. The smaller
group modulo this intersection embeds in a product of finite $3$-groups,
and the quotient of the larger group is an extension of
$3$-groups. Induction proves the assertion about the induced
topology. Thus the boundary calculation above applies with
$\mathbb Z_3(1)$ and $T_3$. Every such cover has at least nine
geometric cusps, one or more above each coordinate cusp.
The peripheral $\mathbb Z_3(1)$ embeds by the boundary relation.
Inertias of distinct lifts meet trivially. Separate the lifts
at a finite normal level, then take a $3$-power of any common
nontrivial element to place it in the subgroup at that level.
It is still nontrivial, but would lie on two distinct boundary
lines in the abelianization.

For any nonidentity fixed element $z$, use
$J=M\overline{\langle z\rangle}$ with $M$ open normal in $N_3$.
The same Jacobian argument as in
Theorem~\ref{cl-thm:cyclotomic} puts $z$ in the boundary in
$J^{\rm ab}$. The cyclic $3$-group $J/M$ is then the image of a
single inertia. Compactness puts $z$ in inertia at the limit.

It remains to show that all nonidentity elements of the centralizer
$B$ fix the \emph{same} cusp. Suppose $B$ is nontrivial and no
single inertia contains it. The lifted cusps whose inertia meets
$B$ nontrivially form at least two $B$-orbits. Otherwise the
conjugates of one proper closed subgroup cover $B$. Pass to a finite
quotient where the subgroup remains proper. In the action on its
cosets the mean number of fixed cosets is one by transitivity.
The identity fixes more than one, so some element fixes none.

Two such orbits are compact and disjoint. They remain distinct
at some normal level $M$ by compactness, and give different cusps
of the cover for $BM$. Take nonidentity elements of $B$ in the
two inertias. Their boundary classes there are $ae_1,be_2$ with
$a,b\ne0$. Their product has class $ae_1+be_2$, which cannot be
on any single boundary line modulo the diagonal since there are
at least four cusps. Yet the product is in $B$ and must belong
to an inertia. This contradiction proves containment in one
inertia. The section normalizes $B$ by normality of the cyclotomic
kernel, so it fixes that unique lifted cusp. The kernel then
centralizes the entire inertia by the cyclotomic formula. The
converse follows from the same formula, and the base cusp is
one of the three rational coordinate cusps $O,P,Q_c$.

\subsection*{Which covers distinguish two points?}

On scans~61--63 Grothendieck asks about extending the fixed-point
assertions to fields finitely generated over a cyclotomic field.
The comparison with the \emph{abelianized} section is a further
question. It connects the path calculation in
Chapter~\ref{ch:kummer-finite-depth} with the Fermat covers of
Chapter~\ref{ch:fermat-stage2}. We follow
\cite[Statements A1, D1--D4 and D9]{IIIBKernel}.

\paragraph{Full sections separate points.}
For a smooth geometrically connected hyperbolic curve $U$ over
a finitely generated extension $F$ of $\mathbb Q(\mu_\infty)$, distinct
points of $U(F)$ give distinct geometric conjugacy classes of
sections. Indeed if the two classes agree, choose lifts to the
universal cover giving the same actual section. The uniqueness
argument of Theorem~\ref{cl-thm:cyclotomic} over $F$ identifies
the two lifts. In that part of the proof the section need only be
given over $F$. This works over every finite extension of $F$
and therefore also separates geometric points by the germs of
their point sections.

\phantomsection\label{cl-para:conjugator}There is a stronger assertion about the conjugating
element \cite[C.5]{IIIBTripod}. Choose a subfield $k$ finitely
generated over $\mathbb Q$ over which the curve, its boundary and
both points $x,y$ are defined. Include in $k$ a finite set of
generators of $F$ over $\mathbb Q(\mu_\infty)$. Then
$F=k(\mu_\infty)$ and $H=G_F$ is normal in $G_k$.
With a common algebraic closure, the arithmetic group over $F$
is the pullback of that over $k$ along $H\hookrightarrow G_k$,
by the fundamental exact sequence
\cite[IX, Theorem~6.1]{SGA1}. Choose point sections $s_x,s_y$
over $k$. Suppose that
\[
             s_y(h)=\gamma s_x(h)\gamma^{-1}
                  \quad(h\in H),\qquad \gamma\in\Delta,
\]
where $\Delta$ is the geometric group. The centralizer of $s_x(H)$
in $\Delta$ preserves the unique fixed lift of $x$ and hence is
trivial, since the geometric action is free over the interior.
Thus $\gamma$ is unique. For $\sigma\in G_k$ the element
\[
                   s_y(\sigma)\gamma s_x(\sigma)^{-1}
\]
is geometric and again conjugates the restrictions, by applying
the displayed equality to $\sigma^{-1}h\sigma$. It equals
$\gamma$. Consequently the \emph{same} element conjugates the
sections over $k$, where Corollary~\ref{cor-m149-curve-point-injectivity}
gives $x=y$. In genus zero one may split three punctures over a
finite extension of $k$ and use a coordinate as a unit. In positive
genus one uses the Jacobian and finite generation
\cite[Theorem~2.1 and Corollary~7.2]{M149Conrad}.
This descent of the conjugator uses the interior hypothesis.

For the packets of scans~54--56 one also obtains, over this $F$,
\[
 C_{\pi_1(U_{\bar F})}(s(G_F))=
 \begin{cases}
 I_{\tilde c}&\text{for a section fixing a lifted cusp $\tilde c$,}\\
 1&\text{otherwise.}
 \end{cases}
\]
Indeed the proof by cyclic quotients below the uniqueness argument
uses only the Tate-module vanishing over finite extensions of $F$
and the triviality of the cyclotomic character there. If two
splittings at the same lifted cusp are geometrically conjugate,
the conjugating element preserves the lift by uniqueness, hence
belongs to inertia. The same uniqueness separates the packets of
different cusps from one another and from point sections. The two
packets on $\mathbb G_m$ still coincide with the entire section
set, as in Chapter~\ref{ch:section-neighbourhoods}.

For point sections the injectivity just used is also the result of
\cite[Definition~1.1(iv), Proposition~1.2(ii), Definition~4.1
and Proposition~4.2]{ReconTsujimura2023}.
The condition on the field is Kummer-faithfulness for abelian
varieties over all finite extensions. The arithmetic argument of
Theorem~\ref{cl-thm:cyclotomic} verifies it here.
Tsujimura takes the direct limit of the classes \emph{arising from
points}. For subfields of $\overline{\mathbb Q}$ see also
\cite[Definition~3.3(vi), pp.~37--38, and Proposition~6.4,
p.~108]{IIIBHMT2025}. This leaves the existence question for arbitrary
sections.

\begin{proposition}[Coincidence after geometric abelianization]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:abpair}\ignorespaces
Let $F$ be finite over $\mathbb Q(\mu_\infty)$ and $U/F$ a smooth
geometrically connected hyperbolic curve. Let $X$ be the smooth
completion of $U$ and let $S=X\setminus U$ with its reduced
structure. Put $\Delta=\pi_1(U_{\bar F})$.
For distinct $x,y\in U(F)$ the classes of their sections
agree after quotienting by the closed commutator subgroup of
$\Delta$ if and only if $X$ has genus zero, all punctures are
$F$-rational and
\[
             \frac{h(a)}{h(b)}\in\mu_\infty
             \quad (a,b\in S(\bar F)),\qquad
             h(t)=\frac{t-x}{t-y}.
\]
Here $X\simeq\mathbb P^1_F$ by the point $y$ in genus zero, and
$h$ may be any function with divisor $x-y$.
\end{proposition}

\begin{proof}
In positive genus use the map to the Jacobian with origin $y$.
All the division covers of the Jacobian have abelian geometric
monodromy. Equality would give $[x-y]\in\bigcap_n nJ_X(F)=0$,
which again contradicts the genus.

We need the multiplicative counterpart of this argument. For every
finite extension $L$ of $\mathbb Q(\mu_\infty)$,
\[
                 \bigcap_{n\ge1}(L^\times)^n=\mu_\infty .
\]
One inclusion follows by taking roots of roots of unity. For the
other, choose a number field $k\subset L$ containing the given
element $a$ and satisfying $L=k(\mu_\infty)$. A compatible
system of roots in $L$ exists by compactness, as in
Theorem~\ref{cl-thm:cyclotomic}. Its Kummer cocycle $f$ factors
through the open subgroup $B=\operatorname{Gal}(L/k)$ of
$\widehat{\mathbb Z}^{\times}$, with coefficients in
$\widehat{\mathbb Z}(1)$. Choose $t\in B$ with $t-1=d u$,
$d>0$ an integer and $u$ a unit in $\widehat{\mathbb Z}$.
Indeed $B$ contains the kernel of reduction modulo some even $m$.
Take $t_\ell=1+\ell^{v_\ell(m)}$ for $\ell\mid m$ and $t_\ell=2$
otherwise. Commutativity gives
\[
             (t-1)f(q)=(q-1)f(t)\qquad(q\in B).
\]
Thus $df$ is the coboundary of $u^{-1}f(t)$.
The Kummer class of $a^d$ over $k$ vanishes. It follows that
$a^d=1$, since finite valuations and then the finitely generated
unit group give $\bigcap_n(k^\times)^n=1$.

In genus zero choose the coordinate so that $x,y$ and all
punctures are finite. The torus
$T=(\operatorname{Res}_{S/F}\mathbb G_m)/\mathbb G_m$
has
$T(F)=\mathcal O(S)^\times/F^\times$ by Hilbert's Theorem~90.
The map $U\to T$ sends $z$ to the class of
$((z-a)/(y-a))_{a\in S(\bar F)}$ and $y$ to the identity.
At infinity use the homogeneous linear forms in the numerator.
This map identifies $\Delta^{\rm ab}$ with the full Tate module of
$T$. Indeed a loop at $a$ goes to the corresponding coordinate
generator, and on both sides the only relation is the diagonal
sum, by the boundary calculation above. The value at $x$ is
represented by $(h(a))_a$. As in
Chapter~\ref{chap:manuscript149}, pulling back multiplication by
$n$ identifies the difference of section classes with its
Kummer class. The latter vanishes precisely for a point in
$\bigcap_n nT(F)$. In the reverse implication take compatible
divisions by compactness of the product of the finite sets of
rational division points.

Over a finite Galois splitting field $L/F$ of $S$, the
multiplicative assertion applied to the coordinate ratios gives
$h(a)/h(b)\in\mu_\infty$. To descend, write $h(a)=t\zeta_a$
with $t\in L^\times$ and $\zeta_a\in\mu_\infty\subset F$.
Then $\sigma t/t$ is a root of unity for
$\sigma\in G=\operatorname{Gal}(L/F)$. Put $n=|G|$.
A division by $n$ over $F$ gives an equivariant tuple $(b_a)_a$
over $L$ with $b_a^n=c h(a)$ for a common $c\in F^\times$.
Its ratios are roots of unity too. Writing $b_a=s\eta_a$ with
$\eta_a\in\mu_\infty$ gives a character $\sigma\mapsto\sigma s/s$
of $G$ whose $n$th power is $\sigma\mapsto\sigma t/t$.
It follows that $t\in F^\times$. Since $h$ has degree one,
all punctures are rational. Conversely, for split $S$ and
root-of-unity ratios, divide the ratios in $F$ to obtain every
division in the split torus.
\end{proof}

For the line minus $0,1,\infty$ the two ratios are $x/y$ and
$(1-x)/(1-y)$. Equating them to $a,b$ respectively gives all
the distinct ordered pairs that coincide after abelianization:
\[
      (x,y)=\left(\frac{a(1-b)}{a-b},\frac{1-b}{a-b}\right),
      \qquad a,b\in\mu_\infty\setminus\{1\},\quad a\ne b .
\]
For example, $\xi=\exp(\pi i/3)$ and $\xi^{-1}$ are such a pair
since $1-\xi=\xi^{-1}$. This is the obstruction in
\cite[C062.1--C062.2]{IIIBNotesEarly149}. Both points have
zero Kummer coordinates since all roots of unity admit
division by every positive integer in $F$.

\begin{proposition}[A pair on the thrice-punctured line]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:cover81}\ignorespaces
Take $F=\mathbb Q(\mu_\infty)$ and
$U=\mathbb P^1_F\setminus\{0,1,\infty\}$.
For every $n,m\ge1$ and $\zeta\in\mu_n$ the fibres at $\xi$
and $\xi^{-1}$ of
\[
               w^n=z,\qquad u^m=1-\zeta w
\]
are isomorphic as finite $G_F$-sets. There is a geometrically
connected finite \'etale cover of $U$ of degree $81$ on which
the fibre at $\xi$ has an $F$-point and that at $\xi^{-1}$
has none.
\end{proposition}

\begin{proof}
The condition $\zeta^n=1$ places the extra branch value at $1$.
Every first coordinate $w$ in either fibre belongs to
$\mu_\infty$. Put $w'=\zeta^{-2}w^{-1}$. Then
\[
       (w')^n=z^{-1},\qquad 1-\zeta w'=-\frac{1-\zeta w}{\zeta w}.
\]
Choose $\lambda_w\in\mu_\infty$ with
$\lambda_w^m=-(\zeta w)^{-1}$. The required bijection is
$(w,u)\mapsto(w',\lambda_w u)$. Each $\lambda_w$ lies in $F$,
so this even respects the action of $\mu_m$ on the second
coordinate. The argument works separately for each cover.

\emph{The cover that distinguishes the points.}
Give the smooth Fermat cubic $E\colon w^3+v^3=1$ the origin
$O=(1:-1:0)$. Write $\varphi:E\to\mathbb P^1$ for $z=w^3$.
Put $a=\exp(2\pi i/18)$, $\omega=a^6$ and
$P=(a,a^{-1})$. Thus $\varphi(P)=\xi$. Use the morphism
\[
                R\longmapsto\varphi([3]R+P).
\]
Above $U$ the two equations $w^3=z$ and $v^3=1-z$ give a finite
\'etale map of degree nine. Multiplication by three has the same
degree and is \'etale. Translation by $P$ is defined over $F$.
Their composite restricted over $U$ therefore has degree $81$.
Its source is a nonempty open subset of $E$, so is geometrically
connected. The origin lies over $\xi$.

\emph{The order needed in the opposite fibre.}
In the coordinates
\[
 X=\frac{12}{w+v},\qquad Y=\frac{36(w-v)}{w+v},
 \qquad Y^2=X^3-432,
\]
the inverse formulas are $w=(36+Y)/(6X)$, $v=(36-Y)/(6X)$.
These birational maps extend to the smooth projective curves
and take the chosen flex to the point at infinity. For
$\varepsilon=\pm1$ the nine points over $\xi^\varepsilon$ are
\[
 Q^\varepsilon_{ij}=(\omega^i a^\varepsilon,
                       \omega^j a^{-\varepsilon}),\qquad
                  0\le i,j<3 .
\]
Their triples, in Weierstrass coordinates, are
\[
               [3]Q^\varepsilon_{ij}=\varepsilon T,\qquad
               T=(0,24a^3-12).
\]
Here are details of the finite calculation in
\cite[Statement D4]{IIIBKernel}. It suffices to take
$\varepsilon=1$, since interchanging $w,v$ negates $Y$.
In the ring $\mathbb Q[a]/(a^6-a^3+1)$ substitute
$w=a^{6i+1},\,v=a^{6j-1}$ in $X,Y$, and compute
\[
 \begin{aligned}
 b&=3X^2/(2Y), &X_2&=b^2-2X, &Y_2&=b(X-X_2)-Y,\\
 c&=(Y_2-Y)/(X_2-X), &X_3&=c^2-X-X_2, &Y_3&=c(X-X_3)-Y.
 \end{aligned}
\]
To reduce the substitutions further, multiplying both coordinates
by $\omega$ takes $(X,Y)$ to $(\omega^{-1}X,Y)$ and acts the
same way on the triple. For $i=0$ the three substitutions reduce
as follows, using $a^6=a^3-1$ and $a^{-1}=a^2-a^5$.
\[
 \begin{array}{c|ccc}
 j &0&1&2\\ \hline
 X_3&0&0&0\\
 Y_3&24a^3-12&24a^3-12&24a^3-12
 \end{array}
\]
The denominators are nonzero. Indeed $w/v$ has order nine,
so $w\ne\pm v$, and $X_2-X=0$ would give
$X^3=1728$ by the doubling formula. This would give
$(w+v)^3=1=w^3+v^3$, impossible since $wv(w+v)\ne0$.
The horizontal tangent at $T$ has triple contact, so $T$ has
order three. Consequently
$[3](Q^-_{ij}-P)=-2T=T$. A point $R$ with
$[3]R=Q^-_{ij}-P$ would have order $27$.

\emph{The obstruction over $F$.}
We show that $9$ kills the $3$-primary torsion of $E(F)$.
The endomorphism $(X,Y)\mapsto(\omega X,Y)$ gives complex
multiplication by $\mathbb Z[\omega]$. By
\cite[II, Propositions~6.3 and 6.7, pp.~70--72]{sel-MilneEC2}
the Tate module $T_3E$ has rank two over $\mathbb Z_3$ and
the action is faithful. In fact it is free of rank one over
$\mathbb Z_3[\omega]$. The polynomial of $\omega-1$ is
$Z^2+3Z+3$, Eisenstein at three, so this is a discrete valuation
ring. The rational Tate module is one-dimensional over its
fraction field, and the integral module is a lattice in it.

The displayed model has discriminant $-2^{12}3^9$.
At $7$ the four abscissae $0,3,5,6$ give two points each
and the others none. Including $O$ gives nine points.
An arithmetic Frobenius lift $g$ at $7$ therefore acts with
characteristic polynomial $Z^2+Z+7$
\cite[II, Proposition~6.4, V, Propositions~7.5, 8.1 and 8.3,
pp.~71, 217 and 220--221]{sel-MilneEC2}.
In the unramifiedness argument of V, Proposition~8.1, take the
field of \emph{all} the $3^r$-torsion. This gives a Galois field
by taking the kernel of the action on the full module. The
stabilizer of one point need not be normal. Reduction on the
full module is injective since $[3^r]$ is \'etale on the good
model at $7$. Thus inertia acts trivially and $g$ acts through
the Frobenius endomorphism on the reduction. Its determinant
is the degree $7$ and its trace is $7+1-9$.

Since $7$ splits in $\mathbb Q(\omega)$, $g$ commutes with
$\omega$ and acts by a scalar $\alpha$, either $1+3\omega$
or its conjugate. For complex conjugation $\iota$,
$\iota g\iota^{-1}g^{-1}$ acts by $\bar\alpha/\alpha$.
It fixes $F$ pointwise since $F/\mathbb Q$ is abelian.
Via $T_3E/3^rT_3E=E[3^r]$, every rational $3$-power torsion
point over $F$ is killed by $\alpha-\bar\alpha$, since $\alpha$
has norm seven and is a unit. Up to sign this difference is
$3+6\omega$, and
\[
                   (3+6\omega)(-1-2\omega)=9 .
\]
This excludes the required point of order $27$.

Conjugate sections act on every finite \'etale fibre through
isomorphic $G_F$-sets. The different fixed-point counts on
this cover thus separate the two classes, despite the agreement
on the entire displayed family of two successive radicals.
\end{proof}

\begin{proposition}[Separation in class two]\leavevmode\clubpenalty=10000\relax\label{cl-prop:cover27}\ignorespaces
Let $U,F,\xi$ be as in Proposition~\ref{cl-prop:cover81} and put
$\Delta=\pi_1(U_{\bar F})$. The sections at $\xi$ and $\xi^{-1}$
already differ modulo
$\Gamma_3\Delta=\overline{[\Delta,\overline{[\Delta,\Delta]}]}$.
A connected cover with degree $27$ and constant deck group
$\operatorname{UT}_3(\mathbb F_3)$ separates them. Thus class
two is the first separating stage of the lower central series.
\end{proposition}

\begin{proof}
The refinement of \cite[C.6]{IIIBTripod} keeps the whole
annihilator in the calculation at seven. Put
$\lambda=1-\omega$ in the endomorphism ring of $E$. Here
$\lambda$ denotes an endomorphism, whereas in
Chapter~\ref{ch:boundary-norm-tori} the same letter denotes
a rational point of the line. Since
\[
           \lambda^2=-3\omega,\qquad
           \lambda^3=-(3+6\omega),
\]
the commutator calculation in Proposition~\ref{cl-prop:cover81}
actually gives
\[
                   E(F)[3^\infty]\subseteq E[\lambda^3].
\]
Replace multiplication by three in that proposition by
$[\lambda]$ and set
\[
        M(R)=[\lambda]R+P,\qquad f=\varphi\circ M .
\]
This is the step that reduces the degree. Indeed
$E[\lambda]$ consists of $O$ and $(0,\pm12\sqrt{-3})$,
the points fixed by $[\omega]$. The isogeny $[\lambda]$
is \'etale of degree three. The restriction of $f$ above $U$
is therefore \'etale of degree $27$ with geometrically
connected source.

The origin again lies over $\xi$. For a point $R$ over $\xi^{-1}$
we would have $[\lambda]R=B=Q^-_{ij}-P$ for some $i,j$.
We saw above that $[3]B=T\ne O$ and $[\omega]T=T$, so
\[
        [\lambda]^2 B=-T,\qquad [\lambda]^3B=O .
\]
Thus $[\lambda]^4R=O$, which implies $[9]R=O$.
If $R$ were rational over $F$, the annihilator would give
$[\lambda]^3R=O$, contradicting $[\lambda]^2 B\ne O$.

To see precisely what part of the fundamental group detects this
difference, determine the deck transformations. The nine scalings
$(w,v)\mapsto(\omega^i w,\omega^j v)$ form the deck group of
$\varphi$. They act on $dw/v^2$ by $\omega^{i+j}$, so the kernel
on differentials consists of three translations. Indeed after
translation to fix $O$, an automorphism of this elliptic curve in
characteristic zero acting trivially on the tangent space is the
identity, as one sees on a complex uniformization. These translations
commute with $[\omega]$, itself a diagonal scaling, so they are
exactly the translations by $E[\lambda]$.

It follows that each translation $t_b$ by $b\in E[3]$ preserves
$f$, since $[\lambda]b\in E[\lambda]$. So does
$h(R)=[\omega]R-P$, because $M(hR)=[\omega]M(R)$.
The eight nonzero points of $E[3]$ are
\[
 (0,\pm12\sqrt{-3}),\qquad (12\omega^i,\pm36)\quad(0\le i<3)
\]
as in \cite[\S7, pp.~11--12]{IIIBHeisAK}. Indeed the
three-division polynomial is $3X(X^3-1728)$.
All these maps are defined over $F$. We have
\[
 h^3=1,\qquad h t_b h^{-1}=t_{\omega b},\qquad
 [h,t_b]=t_{(\omega-1)b}.
\]
Thus $E[3]\rtimes\langle h\rangle$ supplies all $27$
automorphisms. Its commutator subgroup consists of the
translations by $E[\lambda]$ and is central. Every element has
cube one by $1+\omega+\omega^2=0$. Choosing
$b$ outside $E[\lambda]$, the generators $h,t_b$ correspond to
$I+e_{12},I+e_{23}$ in the upper unitriangular group. Their
commutator corresponds to $I+e_{13}$. These assignments give
an isomorphism by the relations and the order.

The constant torsor therefore gives a quotient of the arithmetic
fundamental group killing $\Gamma_3\Delta$. Equality up to
geometric conjugacy at this stage would identify the two
$G_F$-sets of the fibres, which have different fixed-point
counts. Proposition~\ref{cl-prop:abpair} gives equality in
class one.
\end{proof}

\paragraph{The same geometric cover with different arithmetic data.}
The level-three Heisenberg covering of the Fermat cubic is a
classical object. For the construction of Murty and Ramakrishnan
in terms of $\Gamma(2)$ and its descending central series see
Banerjee and Merel \cite[pp.~2--3 and \S4.9]{IIIBHeisBM}.
For the elliptic models and the loop generators see
\cite[\S7]{IIIBHeisAK} and \cite[Example~1]{IIIBHeisKN}.
For instance, scaling $(X,Y)$ to $(d^2X,d^3Y)$ with
$d=\sqrt{-3}$ takes $Y^2=X^3-432$ to the equation
$Y^2=X^3+2^4 3^6$ over $F$, since $d^6=-27$.
An isomorphism of these elliptic curves alone does not specify
their maps to the line or their marked points.
In the notation of Proposition~\ref{cl-prop:cover27} the central
quotient is $M$, since its fibres are exactly the orbits of
translation by $E[\lambda]$. Thus the central quotient curve is
the Fermat cubic, with map $\varphi$ to the line.

There are two conventions for the endomorphism in this
description. In \cite[Chapter~19, on the arithmetic markings
of the Heisenberg cover]{IIIBMarkingA} the diagonal scaling
\((w,v)\mapsto(\omega w,\omega v)\) is used.
Take the same \(a\) and \(\omega=a^6\) in both descriptions.
In our coordinates the scaling sends
\((X,Y)\) to \((\omega^{-1}X,Y)\), so in the notation of
\cite[(C.6.1)--(C.6.5)]{IIIBTripod} used here it is
\([\omega^2]\). Put \(\delta=1-\omega^2\). Since
\[
             \delta=-\omega^2\lambda,\qquad
             [\delta]R+P=M([-\omega^2]R),
\]
the unit \([-\omega^2]\) on the source identifies the two
covers over \(F\) and preserves \(O\) above \(\xi\).
The subgroup of translations by \(E[\lambda]\) is unchanged.

Over an algebraic closure the cover above the line is also
the one in Proposition~\ref{prop-selmer-Heisenberg-action}.
Indeed a two-generator quotient of class at most two and
exponent three has at most $27$ elements, by moving commutators
to the right. Both maps realize this order, hence both kernels
are the kernel of that universal quotient of the geometric
group. Over the ground field the chosen point matters.
In Chapter~\ref{ch:boundary-norm-tori} it is a rational parameter
$r\ne0,1$ and the central quotient has equation
$r u^3+(1-r)v^3=1$. Here we mark $\xi$ over the cyclotomic
field. At $\xi$ the factor $r^2-r+1$ in the final change of
coordinates of that proposition vanishes, so that change of
coordinates cannot be used. The map $M$ gives the marked cover
directly. The class-two assertion concerns the lower central
series and makes no minimality claim among arbitrary finite covers.

\subsection*{What happens when the base contains all roots of unity?}

The change of ground field on scans~61--63 separates uniqueness from
existence. Even a proper curve can acquire sections without points
over this larger base. Here is the example of
\cite[Statement D5]{IIIBKernel}, using Clark's obstruction at $2$
\cite[Theorem~1 and Proposition~11]{IIIBClark}.

\begin{proposition}\leavevmode\clubpenalty=10000\relax\label{cl-prop:cyclobase}\ignorespaces
Let $F=\mathbb Q(\mu_\infty)$. The smooth projective model $C/F$ of
\[
 t^6+2y^3+4=0
\]
is geometrically connected of genus four. Its arithmetic fundamental
group has a section over $G_F$, but $C(F)$ is empty. Both assertions
persist over a purely transcendental extension in finitely many
variables.
\end{proposition}

\begin{proof}
The morphism to the diagonal cubic $D\colon X^3+2Y^3+4Z^3=0$ given by
$(t,y)\mapsto(t^2:y:1)$ extends over the complete smooth model.
In a finite cyclotomic field, at a place above $2$, the normalized
valuation of $2$ is a power $e$ of $2$. Indeed roots of odd order
give unramified extensions and the $2$-power cyclotomic extensions
have degree a power of $2$. The nonzero terms of the cubic have
respective valuations congruent to $0,e,2e$ modulo $3$. No two
residues agree. Even with a zero coordinate, the term of least
valuation is unique. This rules out a point on the cubic over
any such field, and so over $F$. This is Clark's case $p=2$,
$a=b=c=1$. The degree-three covering by the $t$-coordinate is
geometrically connected since $-(t^6+4)/2$ has simple zeros and
cannot be a cube. Its six zeros are totally ramified. The pole of
order six gives three unramified points geometrically. Hence
$2g-2=3(-2)+6(3-1)=6$.

To see why a section nevertheless exists, first let $L/F$ be
finite. Every central simple algebra over $L$ descends to a number
field $k$ inside $L$, by taking structure constants and the data
for the isomorphism with the endomorphism algebra after tensoring
with the opposite algebra. We can include $i=\sqrt{-1}$ in $k$, since $i\in L$.
To see that a cyclotomic extension of $k$ splits the algebra,
use the local invariants as in
\cite[III, Theorem~2.1 and (29), VII, Theorem~7.1,
Proposition~7.2 and Lemma~7.3]{sel-MilneCFT}.
They have finite support, determine the Brauer class and are
multiplied by the local degrees under restriction. There are no
real places to consider. For a finite place $v$ over $p$ with
nonzero invariant of order $m_v$, it suffices to find roots of
unity giving a local degree over $\mathbb Q_p$ divisible by
$m_v[k_v:\mathbb Q_p]$. The tower law then gives divisibility
by $m_v$ over $k_v$. For each prime $\ell$ in this product the
$\ell$-part of the local degree of $\mathbb Q_p(\mu_{\ell^r})$
grows without bound. At $\ell=p$ the degree is
$\varphi(p^r)$. Otherwise it is the order of $p$ modulo $\ell^r$.
Its prime-to-$\ell$ part divides $\ell-1$, and bounded orders
would give $p^d=1$ for some fixed positive $d$. Take the compositum
for all these primes and all the indicated places. It lies in
$k(\mu_\infty)\subseteq L$, so $\operatorname{Br}(L)=0$.

We show that $H^2(G_F,M)=0$ for every finite continuous module $M$.
Work one prime $\ell$ at a time with the $\ell$-primary part.
Let $P$ be a pro-$\ell$ Sylow subgroup. Every open subgroup $V$
containing $P$ has $H^2(V,\mathbb F_\ell)=0$ by Kummer theory
and the Brauer vanishing, since $\mu_\ell\subset F$.
Continuous cohomology on $P$ is the direct limit over these $V$.
Indeed a continuous finite-valued cochain on $P$ factors through
$P/(P\cap N)$ for some open normal $N$ of $G_F$ acting trivially
on the coefficients. It extends to $PN$ by the same quotient,
preserving the cochain identities. Thus $H^2(P,\mathbb F_\ell)=0$.
A finite $\ell$-primary $P$-module has a filtration with trivial
factors of order $\ell$. Reduce first by powers of $\ell$ and use
the orbit count for an $\ell$-group on a nonzero finite vector
space in characteristic $\ell$ to obtain a nonzero fixed vector.
The long exact sequences give $H^2(P,M)=0$. A class restricting
to zero there restricts to zero on some $V$ as above. Transfer
back multiplies by $[G_F:V]$, prime to $\ell$, so the class
vanishes \cite[II, Proposition~1.30]{sel-MilneCFT}.

It remains to pass from abelian kernels to sections. For a finite
embedding problem $G_F\to A\leftarrow B$ with $B\to A$ surjective,
replace $A$ by the image and $B$ by its preimage. Choose a subgroup
$H\subseteq B$ minimal among those surjecting to $A$. Its kernel
$D$ lies in every maximal subgroup of $H$, for otherwise that
subgroup too would surject. Each Sylow subgroup $P_D$ of $D$ is
normal in $H$. Indeed conjugacy inside $D$ gives
$H=D N_H(P_D)$, forcing $N_H(P_D)=H$ by the preceding property.
So $D$ is nilpotent. If it is nontrivial, take for $M$ the subgroup
of its centre killed by a prime dividing the order of the centre.
This is a nontrivial characteristic abelian subgroup of $D$.
By induction on kernel size, lift $G_F\to A$ to $H/M$.
The remaining pullback extension has kernel $M$ with its induced
$G_F$-action. Its class vanishes by the preceding paragraph,
so the lift to $H$ exists. Here the usual continuous cocycle
description applies since an epimorphism with finite kernel has a
continuous set-theoretic section. An open normal subgroup disjoint
from the kernel maps isomorphically to its image, and one chooses
lifts on the finitely many cosets.

In fact every profinite epimorphism $p:E\to G_F$ with finite kernel
splits. Choose such an open normal subgroup $V$ of $E$. Then
$E$ is the pullback of $E/V\to G_F/p(V)$ along $G_F\to G_F/p(V)$,
and the finite problem just solved gives the splitting. In
$\pi_1(C_{\bar F})$ take a descending cofinal sequence of open
characteristic subgroups starting with the entire group. This
exists by finite generation. In the corresponding quotients of
$\pi_1(C)$ start with the identity of $G_F$ and lift each section
through the next finite kernel by pullback. Their inverse limit
is the desired continuous section.

For a purely transcendental extension the sequence for the constant
curve is the pullback of the original sequence by restriction of
Galois groups, so the section pulls back. A point would give an
$F$-rational map from affine space to $C$ defined on a nonempty
open subset. That subset has an $F$-point since $F$ is infinite,
which is impossible.
\end{proof}

Since $G_F$ is itself the cyclotomic kernel, the section in
Proposition~\ref{cl-prop:cyclobase} acts without a fixed point on
the completed universal cover. Such a point would already give
one on $C$. Thus even actions preserving a covering group preclude
the proposed extension of Conjecture~B$'$ to this base. The field
$F$ is not finitely generated over $\mathbb Q$. The example leaves
the original question over finitely generated fields unchanged.

\paragraph{Projectivity and the role of the primes.}\label{cl-para:projectivity}
For lifting to a function field we use the full conclusion of
\cite[C.1]{IIIBTripod}. Every continuous surjection of a
profinite group onto $G_F$ splits. This is the implication from
cohomological dimension at most one to projectivity in Serre
\cite[I, \S5.9, Proposition~45 and Corollary~2, pp.~57--58]{IIIBSerreGC}.
The vanishing above for finite modules implies the same vanishing
for discrete torsion modules, since each is a directed union
of finite invariant submodules and a continuous cochain on a
compact space has finite image. Dimension shifting gives the
higher degrees.

For the intervening splitting statement the prime condition is
the one in Serre's French text
\cite[I, \S5.9, Proposition~45 and its corollary, pp.~I-74--I-75]{IIIBSerreFR}.
If $\operatorname{cd}_p(G)\le1$ for $p\in I$, the primes dividing
the orders of finite quotients of the kernel are to belong to
$I$. This is also the condition in the English Proposition~45.
The exclusion of those primes in the wording of Corollary~1
on p.~58 of the English excerpt would not give Corollary~2
by taking all primes. Here is the passage with all primes
allowed, using the finite-kernel argument above.

Let $E\to G_F$ be any profinite epimorphism. Choose a minimal
closed subgroup $B\subseteq E$ mapping onto $G_F$. This is
possible by Zorn's lemma, since a descending chain has nonempty
intersection in each compact fibre. Let $N$ be the kernel on
$B$. If $N\ne1$, take an open normal subgroup $V$ of $B$ missing
some element of $N$. The surjection
$B/(V\cap N)\to G_F$ has nontrivial finite kernel and hence a
continuous section. The inverse image of its compact image in
$B$ is a proper closed subgroup still mapping onto $G_F$,
a contradiction. Therefore $B\to G_F$ is an isomorphism of
profinite groups.

\begin{proposition}[A section on the line minus three points]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:cyclotripod}\ignorespaces
Let $F=\mathbb Q(\mu_\infty)$ and
$U=\mathbb P^1_F\setminus\{0,1,\infty\}$.
There is a continuous section over $F$ which comes from
neither an interior point nor a cusp. This is detected by
its two Kummer coordinates modulo three. It even admits a
continuous lift to $G_{F(t)}$.
\end{proposition}

\begin{proof}
Use the diagonal cubic $D$ of the preceding proof, this time
with the map $t=-4Z^3/X^3$ of \cite[C.2--C.4]{IIIBTripod}.
Its smoothness follows from its partial derivatives, and two
distinct plane components would intersect, so it is geometrically
integral. On $V=D\setminus\{XYZ=0\}$ we have
\[
 t=-4a^3,\qquad 1-t=-2b^3,\qquad a=Z/X,\quad b=Y/X.
\]
These two monic cubic equations after division by their leading
coefficients give a finite free algebra of rank nine over
$F[t,t^{-1},(1-t)^{-1}]$. Their derivatives are units there.
Thus $V\to U$ is a geometrically connected finite \'etale cover.
Choose compatible base points. Projectivity gives a continuous
section $\sigma$ of $\pi_1(V)\to G_F$. Its composite $s$ with
$\pi_1(V)\hookrightarrow\pi_1(U)$ is a section for $U$.

Write $k_2=\kappa_3(2)\in H^1(G_F,\mu_3)$, where $\kappa_3$
here denotes the Kummer class \emph{modulo three}. It is nonzero
since a cube root of $2$ would have valuation $e/3$ in the
calculation on $D$. Pulling the Kummer covers of $t$ and $1-t$
back to $V$ and then along $\sigma$ gives
\[
     (A,B)=(\kappa_3(-4),\kappa_3(-2))=(2k_2,k_2).
\]
For a point section at $x$, equality with this pair would give
$x=-4a^3$, $1-x=-2b^3$ in $F$, and hence $(1:b:a)\in D(F)$.
At zero every cuspidal section has $B=0$ since $1-t$ is a
regular unit with value one. At one the same argument gives
$A=0$, and at infinity the regular unit $(1-t)/t$ has value
$-1$, giving $A=B$. In each case the indicated Kummer cover
extends across the cusp, so the value is independent of the
choice of splitting in its packet
\cite[\S8.3, Proposition~26]{StixCuspidal2008}.
The pair $(2k_2,k_2)$ satisfies none of these three conditions.

In fact every continuous section $s$ on this $U$ lifts.
Take the pullback of the quotient
$q:G_{F(t)}\twoheadrightarrow\pi_1(U)$ along $s$.
The profinite group
\[
      \{(\gamma,g)\in G_{F(t)}\times G_F:q(\gamma)=s(g)\}
\]
surjects onto $G_F$, so projection to the first factor of a
continuous splitting gives the required lift. For the section
just constructed, no lift can be contained in the decomposition
group of an $F$-rational place. Such a place would give an
interior or cuspidal section on $U$.
\end{proof}

Thus the same obstruction at two gives both a proper example
of genus four and an example on the line with three punctures.
The second distinguishes the existence of a birational lift from
the assertion about its centre. Both examples require the change
of base on scans~61--63. Neither gives a counterexample over
$\mathbb Q$.

\subsection*{Does the action have to preserve a covering group?}

On scan~59 Grothendieck asks for continuity and suggests a
topology. On scan~63 he drops the hypothesis that the action
normalize a deck group. He does not specify a topology there
\cite[cote~149, scans~58--59 and~62--63]{GrothCote149}.
The distinction affects the answer. With continuity on rational
functions there is always a curve over the given field to which
the action descends. For an abstract action even the existence
of a fixed point can fail. We give both arguments.

Let $k$ have characteristic zero and let $\mathcal U$ be the
geometric universal cover of a smooth connected hyperbolic curve
over $\bar k$. Write
\[
  \mathcal U=\varprojlim_i U_i,\qquad
  \Omega=\bigcup_i\bar k(U_i),\qquad
  \mathcal X(\bar k)=\varprojlim_i X_i(\bar k)
\]
where $X_i$ is the smooth completion of the finite covering
level $U_i$. Points in the last set are compatible geometric
closed points. Counting the generic point of the scheme limit
would change the question.

These constructions are intrinsic to the cover. For
Proposition~\ref{prop-m149-common-cover} one may take any
specified finite level as the target of the finite-presentation
argument. Each comparison between universal covers therefore
gives maps to the target levels through sufficiently fine source
levels. They extend uniquely to maps of the smooth completions
\cite[Theorem~53.2.6]{C4StacksCurveModels2026}.
Two factorizations agree after refinement by the same
finite-presentation argument, and their extensions then agree
by separatedness. Apply this also to composition and the inverse.
For a semilinear isomorphism take the corresponding conjugate
target. This proves the claimed functoriality on scan~62
\cite[Statement D10]{IIIBKernel}.

We write actions on function fields on the left, taking inverse
pullback for the corresponding action on schemes. Semilinearity
means that $g$ acts on $\bar k$ as $g$. Throughout the continuous
comparison we require that every element of $\Omega$ have open
stabilizer. This is continuity for the topology of pointwise
convergence on the discrete set $\Omega$.

\begin{proposition}[Descent of the action]\leavevmode\clubpenalty=10000\relax\label{cl-prop:action}\ignorespaces
For every such continuous action of $G_k$ on $\mathcal U$ and
every chosen level $U_0$ there is a hyperbolic curve $W/k$
such that $W_{\bar k}$ is a connected finite \'etale cover
of $U_0$ and the projection
$\mathcal U\to W_{\bar k}$ is equivariant. The action comes
from a continuous section of $\pi_1(W)\to G_k$.

Consequently, over this same $k$, the assertion of B$'$ for
these actions is equivalent to the assertion of B with the
cyclotomic kernel for all hyperbolic curves over $k$.
\end{proposition}

\begin{proof}
First suppose the projection to $W_{\bar k}$ is given.
With the geometric fibre functor fixed, the arithmetic group
is $\operatorname{Aut}_{k(W)}(\Omega)$. In fact every geometric
cover and its map are defined over a finite extension, and by
composition with the constant cover this gives an arithmetic
cover. In the other direction take a geometric component of an
arithmetic cover. Thus the same field is obtained from the finite
arithmetic covers. Its Galois action on the constants gives the
fundamental exact sequence \cite[IX, Theorem~6.1]{SGA1}.
Equivariance means that the action fixes $k(W)$, so semilinearity
gives a section. Stabilizers of finitely many functions give its
Krull topology. This also proves the converse for each section.

To find the projection, start with
$L_0=\bar k(U_0)=\bar k(f_1,\ldots,f_m)$.
An open subgroup fixing the generators and a field of definition
of the marked curve already makes this level equivariant for that
subgroup \cite[Statement D11]{IIIBKernel}. To keep the original
ground field, take all the conjugates at once, as in
\cite[ZCF12]{M149Flagged}, \cite[F.9]{IIIBPoints} and
\cite[C.7]{IIIBTripod}. Set
\[
 L=\bar k\bigl(g f_j:g\in G_k,\ 1\le j\le m\bigr),\qquad
 P=\operatorname{Aut}_L(\Omega).
\]
Each orbit is finite by compactness, so $L$ lies in one finite
Galois covering field over $L_0$. It corresponds to a connected
finite \'etale cover $Y\to U_0$ by passage to the intermediate
quotient. The field $L$ is stable under $G_k$, hence the action
normalizes the deck group $P$ of $\mathcal U\to Y$.

It is necessary to retain the open curve. The action on $L$
already gives semilinear isomorphisms of its smooth proper
model $X$. For each $g$ the two maps from $\mathcal U$ to
the appropriate conjugate of $X$, acting before or after
projection, agree on the function field. They agree everywhere
by integrality and separatedness. Every geometric point of $Y$
has a lift to $\mathcal U$ by compactness of the system of
finite nonempty fibres. Hence the isomorphism takes $Y$ into the
corresponding open, and applying this to $g^{-1}$ gives equality.
In particular the reduced boundary $D=X\setminus Y$ is preserved.

Choose a finite Galois extension $k'/k$ over which the pair,
the generators of $L$ and their defining equations are defined.
Enlarge it so that $G_{k'}$ fixes those generators, taking the
normal core of the intersection of their stabilizers.
On this model $G_{k'}$ acts just on coefficients. The group
$\operatorname{Gal}(k'/k)$ therefore acts semilinearly on the
marked pair over $k'$ with the composition law of a descent datum.
Indeed the $G_{k'}$-fixed subfield of $L$ is its function field
over $k'$, and normality makes this subfield stable.

For effectiveness use the embedding by
$\omega_X(D)^{\otimes3}$ \cite[F17.7 and ZCF12]{M149Flagged}.
Its degree $3(2g-2+\deg D)$ is at least $2g+1$ by hyperbolicity
\cite[Lemma~53.22.5]{IIIBVeryAmple}.
The line bundle is functorial in the pair. For any of the
resulting semilinear vector spaces $M$ over $k'$, put
$G=\operatorname{Gal}(k'/k)$. The map
$k'\otimes_k M^G\to M$ is an isomorphism. Indeed for trace-dual
bases $a_i,b_i$ of $k'/k$ the inverse is
\[
 v\longmapsto\sum_i a_i\otimes\sum_{\sigma\in G}\sigma(b_i v).
\]
The two composites are the identity by
$\sum_i a_i\sigma(b_i)=\delta_{\sigma,1}$ and trace duality.
The first identity follows by inverting the matrices of the
embeddings of the two bases, whose transposed product is the
trace pairing. Descend the section space and each homogeneous
piece of the ideals of $X$ and $D$. Multiplication descends
with them. This gives a projective pair over $k$, smooth with
finite \'etale boundary since both properties can be tested
after extension to $\bar k$. Its complement is the required $W$.

The levels above $Y$ are cofinal. They give exactly the same
completed points with the same action, by functoriality proved
above. The two fixed-point assertions therefore imply one
another. This argument makes no assertion of existence.
\end{proof}

If $k$ is finitely generated over $\mathbb Q$,
Theorem~\ref{cl-thm:cyclotomic} now gives uniqueness whenever
the fixed set is nonempty, and identifies it with the fixed set
for $G_k$. Over $\mathbb Q(\mu_\infty)$ the section in
Proposition~\ref{cl-prop:cyclobase} gives a continuous action
with empty fixed set. A fixed lift would project to a rational
point on the proper curve.

One other fact from the descent argument will be useful even
in the absence of continuity. A hyperbolic marked curve has
only finitely many geometric automorphisms. Indeed the indicated
embedding identifies its automorphisms with the projective
linear transformations preserving the embedded pair. This is a
closed subgroup of finite type, by preservation of the homogeneous
ideals. Its tangent vectors act by vector fields vanishing on
$D$, hence are zero since $\deg T_X(-D)<0$. The action detects
the tangent vector because the complete embedding spans the
projective space and an irreducible spanning curve contains a
projective frame. Thus the group is zero-dimensional and finite.
The same reasoning for isomorphisms of two such pairs shows that
extension of the algebraically closed ground field adds no new
isomorphisms.

\paragraph{The group of the proper cover.}\phantomsection
\label{cl-para:solenoid}
There is a useful description of the group in which the
geometric automorphisms lie. Suppose here that $\bar k$ embeds
in $\mathbb C$ and that $U_0$ is proper, of genus at least two.
Write $U_0(\mathbb C)=\mathfrak H/\Lambda$ for its uniformization.
Let $C$ denote the commensurator of $\Lambda$ in
$\operatorname{PSL}_2(\mathbb R)$, consisting of the $\alpha$
for which $\Lambda\cap\alpha\Lambda\alpha^{-1}$ has finite
index in both groups. Then
\[
 A=\operatorname{Aut}_{\bar k}(\mathcal U)
   =\widehat\Lambda\, C=C\,\widehat\Lambda,
 \qquad A/\widehat\Lambda\simeq C/\Lambda
\]
with a bijection of coset \emph{sets} on the right. With the
topology on functions just used, $A$ is the Belyaev completion
of $C$, the closure of its permutation action on the cosets
$xK$ with $x\in C$ and $K\subset C$ commensurable with $\Lambda$.
The cosets have the discrete topology.

Here is the algebraic comparison of
\cite[Statement D12]{IIIBKernel}. For the analytic inverse limit,
the solenoid, D\v zambi\'c and Gonz\'alez-Diez prove this
description in \cite[Proposition~3 and Theorem~7]{IIIBSolenoid}.
They explain the product formula in \S2.2.1, equations
(11)--(14), and credit Odden for the decomposition. A deck
transformation can take the image of the distinguished leaf
back to that leaf. An automorphism preserving the leaf acts on
it through the commensurator.

The finite connected analytic covering levels are exactly those
obtained from the algebraic ones, by Riemann existence and
invariance under algebraically closed extension in characteristic
zero \cite[XII, Theorem~5.1 and XIII, Corollaries~2.9 and~3.2]{SGA1}.
For clarity, over algebraically closed fields the base change
of $H^1$ with constant symmetric groups gives the isomorphism
classes of covers of each degree, by the torsor of labellings.
Base change of $H^0$ of their finite sheaves of maps gives full
faithfulness. For a smooth open curve the reduced boundary is
a normal crossings divisor on its smooth proper model, and all
orders are invertible, so the same comparison applies.
An algebraic automorphism gives a homeomorphism of the analytic
limit, holomorphic along leaves, since each projection factors
through a finite level by Proposition~\ref{prop-m149-common-cover}
and its proof. The comparison is injective. For two projections
take a common level of factorization. The analytic limit surjects
onto that level, and the complex points detect equality of the
two morphisms on the smooth curve.

The deck group agrees with $\widehat\Lambda$ by the same
comparison. For $\alpha\in C$ choose
$\Lambda_1=\Lambda\cap\alpha^{-1}\Lambda\alpha$ and
$\Lambda_2=\alpha\Lambda_1\alpha^{-1}$. On these two finite levels
the map induced by $\alpha$ is a holomorphic isomorphism. It is
algebraic by \cite[XII, Corollary~4.5]{SGA1} and descends to
$\bar k$ by finiteness of the isomorphism scheme proved above.
Taking the covers of these two levels gives exactly the map
on the solenoid of \cite[equation~(11)]{IIIBSolenoid}. The product
formula now gives surjectivity. Finally, pointwise stabilizers of
finite-level function fields form a neighbourhood basis at the
identity, since each such field has finitely many generators over
$\bar k$ and every finite set lies in one level. These stabilizers
are the deck groups of the projections, the same basis as in
the proof of \cite[Theorem~7]{IIIBSolenoid}.

In particular $\widehat\Lambda$ is compact open. The Margulis
criterion used in \cite[Introduction and Corollary~11]{IIIBSolenoid}
says that $[C:\Lambda]$ is infinite exactly when $\Lambda$ is
arithmetic. In that case $A$ has an infinite discrete coset space
and is noncompact. Otherwise it is compact and profinite, since
its open subgroups of finite index have open normal cores.
The compact-surface theorem does not supply the automorphism
group of an affine curve. For the thrice-punctured line we shall
only need a particular subgroup.

\subsection*{Discontinuous actions on the thrice-punctured line}

Let $U=\mathbb P^1_k\setminus\{0,1,\infty\}$ with coordinate $t$,
and $H_k=G_{k(\mu_\infty)}$. To vary a semilinear action $\rho_0$
while keeping its action on the constants, write
\[
 \rho(g)=b_g\rho_0(g),\qquad
 b_{gh}=b_g\rho_0(g)b_h\rho_0(g)^{-1}
 \quad\bigl(b_g\in\operatorname{Aut}_{\bar k}(\mathcal U)\bigr).
\]
These two formulas are equivalent to semilinearity and the group
law \cite[Statement D13]{IIIBKernel}. Changing $g$ to $\alpha(g)$
in the coefficient action would require $\alpha(g)$ and $g$ to
agree on all of $\bar k$, so gives no such variation
\cite[D.8]{IIIB149Push}.

Three different questions arise. Does the action preserve a
covering group? Does it act continuously on some quotient
curve? Does $H_k$ fix a completed point? We start with an action
which preserves the original covering group and has a fixed
point but fails the continuity test even on a finite homology
group.

\paragraph{Twisting by an involution.}\phantomsection
\label{cl-para:twists}
Choose a lift $\widetilde x$ above $x=1/2$ and let $s_x$ be
the corresponding continuous point action. The involution
$h(t)=1-t$ lifts uniquely to an automorphism $u$ fixing
$\widetilde x$. Indeed pullback permutes the pointed covers,
and a deck transformation fixing an interior lift is trivial.
By uniqueness $u^2=1$ and $u$ commutes with $s_x(G_k)$.
It normalizes the deck group since it covers $h$.
For any abstract homomorphism $\epsilon:G_k\to\mathbb F_2$,
\[
                 \rho(g)=u^{\epsilon(g)}s_x(g)
\]
therefore gives an action. The stabilizer of $t$ is precisely
$\ker\epsilon$.

Here are two choices of $\epsilon$
\cite[D.7]{IIIB149Push}, \cite[F.41 and F.47]{IIIBPoints}.
In both cases take a continuous surjection
$e:G_k\to V=\prod_{j\ge1}\mathbb F_2$ and compose it with
an abstract linear functional on $V$ that vanishes on the direct
sum and takes $(1,1,\ldots)$ to one. Extend the class of this
vector to a basis modulo the direct sum. The resulting kernel
is proper and dense since a continuous surjection of compact
Hausdorff groups is open. It stays proper and dense on every
open subgroup. Containing one such subgroup would make the
kernel open and hence closed.

\begin{enumerate}
\item Over $\mathbb Q$ use the quadratic characters of distinct
odd primes, that is, of the fields $\mathbb Q(\sqrt{p_j})$.
The prime valuations give independent square classes,
hence by Kummer theory \cite[Theorem~5.30]{sel-MilneFT}
surjectivity on each finite product, and compactness gives
surjectivity onto $V$. These extensions are cyclotomic by
Kronecker--Weber \cite[I, \S4, p.~50]{sel-MilneCFT}, so $\epsilon$ vanishes on $H_{\mathbb Q}$.

\item Over $k=\mathbb Q(i)$ take one Gaussian prime $\pi_j$
above each of distinct rational primes $p_j\equiv1\bmod4$, and
use the characters for $k(\sqrt{\pi_j})$. There are infinitely
many such primes, by taking a prime divisor of $N^2+1$ for $N$
divisible by twice the product of those already chosen.
Unique factorization in $\mathbb Z[i]$ gives the two primes
above each $p_j$.

This time even $e|_{H_k}$ is onto. Otherwise some nonempty
finite product $a$ of the $\pi_j$ would be a square in
$k(\mu_\infty)=\mathbb Q(\mu_\infty)$, by the finite product
criterion just used. It is a nonsquare in $k$. The quadratic
field over $k$ it defines would be Galois over $\mathbb Q$,
as a subfield of an abelian extension. Conjugation would preserve
its square class over $k$, whereas $a/\bar a$ has valuation one
at each selected $\pi_j$. Thus $\ker\epsilon$ is proper and dense
even on every open subgroup of $H_k$. On
$H_1(U_{\bar k},\mathbb F_3)$ the classes of the oriented loops
at zero and one are a basis. The ordinary action is cyclotomic
and hence trivial on $H_k$. The twist interchanges these two
classes exactly when $\epsilon(g)=1$.
\end{enumerate}

Let $J$ be any open subgroup of $G_k$, or in the second example
even an open subgroup of $H_k$. No connected pro-covering
$\mathcal U\to W$ by inverse limits of finite \'etale covers
of a smooth curve of finite type can give a continuous induced
action on $W$ for $J$. Otherwise for $f\in\bar k(W)$ the two
continuous functions $g\mapsto\rho(g)f$ and $g\mapsto s_x(g)f$
on $J$ agree on the dense kernel there. Taking $g$ with
$\epsilon(g)=1$ and using commutation gives $uf=f$. Thus $u$
is over $W$, since equality on functions suffices for maps
of integral curves or their limits to a separated curve.
It fixes $\widetilde x$. On every finite \'etale level above
$W$ the projection and its composite with $u$ then agree
everywhere. Their equalizer is open and closed in the connected
cover. This contradicts $ut=1-t$.

In both examples $\widetilde x$ is fixed by all of $G_k$.
Any $H_k$-fixed point is fixed by $s_x$ on a dense subgroup
of $H_k$. For $s_x$ the stabilizer of a completed point is
closed. Indeed on a cofinal system of characteristic levels
defined over $k$ the stabilizer is the intersection of the
open and closed stabilizers of its algebraic coordinates.
Thus Theorem~\ref{cl-thm:cyclotomic} makes $\widetilde x$
the unique $H_k$-fixed point.

\begin{proposition}[An action preserving no covering group]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:adele}\ignorespaces
On the universal cover of the thrice-punctured line there is
an abstract semilinear action of $G_{\mathbb Q}$ which normalizes
no deck group of a presentation as the universal cover of a
hyperbolic curve of finite type. Its fixed set on the completed
cover, even for $H_{\mathbb Q}$, consists of one cusp.
\end{proposition}

\begin{proof}
We follow \cite[D.10--D.11]{IIIB149Push}. The key is to let
rational translations of the upper half-plane and the inertia of a
single cusp act on the same Puiseux expansions. Their combined
action will give one rational function infinitely many images,
which rules out every proposed quotient at once.

\emph{Translations.}
Use the coordinate $t=\lambda$ of \eqref{eq-tangents-lambda}
in the proof of Lemma~\ref{lem-tangents-coefficients}. In the
uniformization by $\Gamma(2)$, with the centre divided out,
\[
 q=e^{\pi i\tau},\qquad
 \lambda=16q\prod_{n\ge1}
          \frac{(1+q^{2n})^8}{(1+q^{2n-1})^8}
         =16q-128q^2+704q^3+\cdots
\]
by \cite[p.~628, (1.0.2) and the next paragraph]{TangCdt}.
We use the uniformization and the product formula here.
Fix $\overline{\mathbb Q}\subset\mathbb C$ and a compatible
choice of expansions over the cusp $t=0$ at $\tau=i\infty$.
This embeds
\[
 \Omega\ \iiibLongInclusion\
 \mathcal P=\bigcup_{n\ge1}\overline{\mathbb Q}((q^{1/n})).
\]
Indeed $q$ is a rational formal parameter since the linear
coefficient is nonzero. On each finite level a parameter at the
chosen point can be changed to one whose ramification-index
power is $q$, by extracting a root of a unit in the complete
local ring. The finite nonempty choices of embeddings admit a
compatible system. The parameter itself need not belong to
$\Omega$. Coefficientwise Galois action fixing every $q^{1/n}$
gives the tangential action $\rho_0$ on $\Omega$. It preserves
$\Omega$ since it preserves the base field and the allowed branch
locus. Its stabilizers of individual functions are open. Indeed
one can fix the coefficients of a polynomial over
$\overline{\mathbb Q}(\lambda)$ for the function and then
enough Puiseux coefficients to distinguish it from the other
roots. Write $c$ for the resulting point over the cusp.

Write $\mathbb A_f$ for the finite adeles of $\mathbb Q$.
Clearing denominators and applying the Chinese remainder theorem
gives $\mathbb A_f=\mathbb Q+\widehat{\mathbb Z}$ with
intersection $\mathbb Z$. Set
\[
 \psi(r+z)=\exp(2\pi i r)
 \quad(r\in\mathbb Q,\ z\in\widehat{\mathbb Z}),\qquad
 T_a\Bigl(\sum_j d_jq^{j/n}\Bigr)
   =\sum_j d_j\psi(ja/n)q^{j/n}.
\]
This respects change of denominator and gives an additive
group action by field automorphisms preserving the valuation.
We check that it acts on the affine cover.

For $z\in\widehat{\mathbb Z}$ the operator $T_z$ fixes $q$,
so acts as inertia over $\lambda$. Normality of the geometric
covering field and integral closure over the open curve give
the assertion. For rational $r$, the operator $T_r$ acts on
meromorphic functions lifted to $\mathfrak H$ by substitution
$\tau\mapsto\tau+2r$. In fact the analytic lifts on the simply
connected half-plane realize the chosen Puiseux germs. A matrix
$u$ for this translation commensurates $\Gamma(2)$. If $d$
clears its denominators, conjugating $\Gamma(2d^2)$ by $u$
or $u^{-1}$ gives a subgroup of $\Gamma(2)$. Thus a function
invariant under a finite-index subgroup $\Gamma_f$ is taken to
one invariant under $\Gamma(2)\cap u^{-1}\Gamma_f u$ of finite
index. It remains meromorphic at the cusps, since $u$ takes
rational cusps to rational cusps and in local uniformizations
at the two cusps the parameter changes by a constant times a
positive rational power. This gives a function algebraic over
$\mathbb C(\lambda)$ on a cover unramified off the three cusps
\cite[XII, Theorem~5.1]{SGA1}.

To descend the function, clear denominators in a polynomial
relation with $\lambda$. The finitely many monomials have
Puiseux coefficients in $\overline{\mathbb Q}$. The system of
linear equations on a relation among them has the same rank over
$\overline{\mathbb Q}$ as over $\mathbb C$, by finite minors.
Thus $T_rf$ is algebraic over $\overline{\mathbb Q}(\lambda)$.
The smooth model of the field it generates stays integral under
extension to $\mathbb C$. Over $\mathbb C$ the map to the line
is intermediate in the finite covering just obtained, and so is
unramified over the open. The same holds before extension, since
a ramified point would remain ramified. Hence $T_rf\in\Omega$.
Regularity over the open is absence of poles in $\mathfrak H$,
preserved in both directions. This proves that $T_a$ acts on
$\mathcal U$ for all $a$. Each $T_a$ fixes $c$ by preservation of
the valuation.

The coefficient of $q$ in $T_a\lambda$ is $16\psi(a)$, so
the stabilizer of $\lambda$ is exactly $\widehat{\mathbb Z}$.
The leading terms of the roots $\lambda^{1/n}\in\Omega$ show
that an element acting trivially lies in
$\bigcap_n n\widehat{\mathbb Z}=0$. On monomials we have
\[
       \rho_0(g)T_a\rho_0(g)^{-1}=T_{\chi(g)a},
\]
since $\psi(ja/n)$ is a root of unity.

\emph{The twist.}
Fix an odd prime $\ell$ and distinct rational primes $p_i\ne\ell$.
Choose compatible $\ell$-power roots of each and a basis for
$\mathbb Z_\ell(1)$. Their continuous Kummer cocycles give
\[
 \kappa:G_{\mathbb Q}\longrightarrow V=\prod_{i\ge1}\mathbb Z_\ell,
 \qquad \kappa(gh)=\kappa(g)+\chi_\ell(g)\kappa(h).
\]
On $H_{\mathbb Q}$ this is a surjective homomorphism. Indeed
for finitely many indices and $m\ge1$ put
$K=\mathbb Q(\mu_{\ell^m})$, $L=K(p_i^{1/\ell^m})$ for these
indices. The primes are unramified in $K$, so valuations show
that their classes generate a free $\mathbb Z/\ell^m$-module
of rank the number of indices. The Kummer pairing
\cite[pp.~75--76, Theorem~5.30]{sel-MilneFT} gives that same
product of cyclic groups for $T=\operatorname{Gal}(L/K)$.
Now $L/\mathbb Q$ is Galois. A lift of the automorphism acting
by $2$ on the roots of unity acts by $2$ on $T$, by that pairing.
Its commutators with $T$ exhaust $T$. Since the quotient by
$T$ is abelian, $L\cap\mathbb Q(\mu_\infty)=K$. This proves
surjectivity at each finite stage, and compactness finishes.

Extend the coordinate vectors $e_i$ to an algebraic basis of
$V\otimes_{\mathbb Z_\ell}\mathbb Q_\ell$. Take a linear
functional sending $e_i$ to $\ell^{-i}$ and zero on the
other basis vectors. Its restriction $f:V\to\mathbb Q_\ell$
is onto because the images contain every
$\ell^{-i}\mathbb Z_\ell$. Its kernel is dense. Realize any
finite list of coordinates by a vector $v$ of finite support,
then subtract $\ell^jf(v)e_j$ with $j$ so large that the
coefficient is integral and the prescribed coordinates are
unchanged. This choice of a basis gives an abstract construction.

Use the $\ell$-component of the adeles to set
\[
        a_g=f(\kappa(g)),\qquad \rho(g)=T_{a_g}\rho_0(g).
\]
The conjugation formula and the cocycle identity give the action
law. The map $a$ on $H_{\mathbb Q}$ is surjective onto
$\mathbb Q_\ell$ with dense kernel by the open quotient property
of $\kappa|_{H_{\mathbb Q}}$. Consequently the orbit of
$\lambda$ is in bijection with $\mathbb Q_\ell/\mathbb Z_\ell$.

\emph{Excluding all presentations.}
If the action normalized a deck group for a presentation over
$W$, it would preserve its fixed field $F=\overline{\mathbb Q}(W)$.
It would act on the open curve as well, by the projection
argument of Proposition~\ref{cl-prop:action}, which used only
stability for this step. Choose a number field of definition
for $W$ and for a finite set of generators of $F$ over the
constants. Over its absolute Galois group, compare each
semilinear map with coefficient action on this model. Their
quotient belongs to the finite geometric automorphism group
of $W$. Thus the generators have finite orbits, also under the
whole Galois group by finite index. So do all elements of $F$,
including the algebraic constants. An element of $\Omega$ is
algebraic over $F$, and its images are roots of the finitely
many conjugates of one polynomial. This contradicts the orbit
of $\lambda$.

Finally $c$ is fixed. Any $H_{\mathbb Q}$-fixed point is fixed
by $\rho_0$ on the dense kernel above. Closedness of the
stabilizer for $\rho_0$ and Theorem~\ref{cl-thm:cyclotomic}
give uniqueness as before.
\end{proof}

\begin{proposition}[Failure of existence for abstract actions]
\leavevmode\clubpenalty=10000\relax\label{cl-prop:abstract}\ignorespaces
On $U=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}$ there is
an abstract section of $\pi_1(U)\to G_{\mathbb Q}$ whose action
on the completed cover has no $H_{\mathbb Q}$-fixed point.
It normalizes the original geometric deck group. Its pullback
to $G_{\mathbb Q_3}$ is a continuous point section.
\end{proposition}

\begin{proof}
The construction of \cite[D.12--D.14]{IIIB149Push} and
\cite[C.8--C.10]{IIIBTripod} takes a limit of sections of
rational points. Locally the points approach a transcendental
$3$-adic number. A fixed lift, even of a cusp, would force a
suitable unit at this number to have the same Kummer class as
at an algebraic point.

\emph{The local point and the global sections.}
Fix an embedding $\overline{\mathbb Q}\hookrightarrow
\overline{\mathbb Q}_3$ and put
\[
 a=1+\sum_{r\ge1}3^{r!}\in U(\mathbb Q_3),\qquad
 A_N=1+\sum_{r=1}^N3^{r!}.
\]
Indeed $a$ is a unit with $v_3(a-1)=1$. If $P\in\mathbb Z[T]$
of degree $d$ vanished at $a$, then $3^{(N+1)!}$ would divide
$P(A_N)$ since $v_3(a-A_N)=(N+1)!$. For nonzero $P$, the
distinct integers $A_N$ eventually give nonzero values with
absolute value at most $C_P(2\cdot3^{N!})^d$. This is too
small, proving transcendence.

Inductively choose a prime $q_n\ne3$ dividing none of the
earlier $x_j$ and take $x_n$ a positive solution of
\[
 x_n\equiv a\bmod 3^n,\qquad
 x_n\equiv q_n\bmod q_n^2,\qquad
 x_n\equiv1\bmod q_i\quad(i<n).
\]
The primes are distinct. These congruences give $x_n\ge2$,
$x_n\to a$ in $\mathbb Q_3$ and $v_{q_i}(x_j)=\delta_{ij}$.
For example, taking the least allowed prime and least positive
representative gives
\[
 (q_n,x_n)=(2,10),\ (7,301),\ (11,25663),\ (13,629707),\ldots
\]
Only terms with $r!<n$ are needed in the first congruence.

Let $E=\pi_1(U)$ and $\Delta=\pi_1(U_{\overline{\mathbb Q}})$.
Choose actual continuous point sections $s_n$ at the $x_n$.
For a nonprincipal ultrafilter $\mathfrak u$ on the positive
integers put
\[
        s(g)=\lim_{n\to\mathfrak u}s_n(g)\quad\text{in }E.
\]
Compactness and the Hausdorff property give a unique limit for
each $g$. Equivalently, on each finite quotient take the value
whose set of indices belongs to $\mathfrak u$. Multiplication
and the projection to $G_{\mathbb Q}$ commute with the limit.
Thus $s$ is an abstract section. It acts semilinearly on the
cover and normalizes $\Delta$, which is normal in $E$. Relative
to $s_{1/2}$ its cocycle is the limit of
$s_n(g)s_{1/2}(g)^{-1}$ in $\Delta$. The ultrafilter choice
does not give an algorithm for evaluating this section.

Already on the cover $z^2=t$ the action is discontinuous.
The associated character $\tau:E\to\mathbb F_2$ gives the
quadratic character of $x_n$ on $s_n$. The valuation identities
make their square classes independent. Thus the product of the
characters gives a continuous surjection of $G_{\mathbb Q}$
onto $\prod_n\mathbb F_2$. Taking the ultralimit on that product
is an additive functional vanishing on the direct sum and
taking the constant one to one. Hence the composite $\tau s$
has nonopen kernel, as in the involution examples. This kernel
is the stabilizer of $\sqrt t$.

\emph{Geometric conjugacy at three.}
Base change identifies the local arithmetic group with
$E\times_{G_{\mathbb Q}}G_{\mathbb Q_3}$ by the fundamental
exact sequence and the geometric comparison used on
p.~\pageref{cl-para:solenoid}, now for the complement of a
reduced divisor. Compare maps on $G_{\mathbb Q_3}$ by their
first coordinates in $E$. Write $s_a$ for the local point
section.

For a finite quotient $\varphi:E\twoheadrightarrow D$ put
$P=\varphi(\Delta)$. Let $B\to U$ be the corresponding finite
\'etale Galois cover. Then $B/P$ is the constant cover given by
the extension with group $D/P$ \cite[IX, Theorem~6.1]{SGA1}.
For $b\in U(\mathbb Q_3)$ sufficiently close to $a$ there is
a bijection of the geometric fibres at $a$ and $b$, equivariant
both for $D$ and for the local Galois group, and inducing the
identity on the constant fibres. To see the uniformity, split
the fibre at $a$ over a finite Galois extension $L/\mathbb Q_3$.
Through each of its points Hensel's lemma for the \'etale map
gives a unique local analytic sheet. Shrink the ball so that
the finitely many sheets stay disjoint and so that translation
by each deck element and each element of
$\operatorname{Gal}(L/\mathbb Q_3)$ carries the sheets to the
ones prescribed at $a$. This is possible by uniqueness of the
germs, and the sheets account for the entire degree. Their
constant coordinates stay fixed on a sufficiently small ball.

In coordinates on these $D$-torsors chosen by geometric paths,
the bijection is multiplication by an element of $P$, since
the paths preserve the constant coordinates. Hence for all
sufficiently large $n$ the local maps $\varphi s_n$ and
$\varphi s_a$ are $P$-conjugate. The conjugacy orbit is a
finite closed subset of $D^{G_{\mathbb Q_3}}$, so the same
holds for $\varphi s$. The elements of $\Delta$ realizing the
conjugacy modulo $\varphi$ form a nonempty closed subset.
Any finite list of quotients admits a common refinement.
Compactness gives one $\gamma\in\Delta$ conjugating the
pullback of $s$ to $s_a$ on the entire local group.

\emph{What a fixed point would imply.}
For a finite extension $L/\mathbb Q_p$ put
$H_L=\ker(\chi:G_L\to\widehat{\mathbb Z}^{\times})$, using
the full character. We need the following implication for
$b\in L^\times$.
\[
    \kappa_p(b)|_{H_L}=0\ \text{in } H^1(H_L,\mathbb Z_p(1))
               \quad\Longrightarrow\quad b\in\mu(L).
\]
Indeed a continuous Kummer cocycle $d$ vanishes literally on
$H_L$ since all coboundaries there are zero. Hence it factors
continuously through the compact abelian quotient $A=\chi(G_L)$.
Choose $w\in A$ with $w_p\ne1$, which exists since $L$ has only
finitely many $p$-power roots of unity. Comparing $wv$ and $vw$
gives
\[
       (w_p-1)d(v)=(v_p-1)d(w) \qquad(v\in A).
\]
The right hand side is a coboundary. Writing $w_p-1$ as $p^m$
times a unit gives $p^m\kappa_p(b)=0$ on $G_L$.
Thus $b^{p^m}\in\bigcap_n(L^\times)^{p^n}=\mu_{q-1}(L)$
where $q$ is the residue cardinality. In fact infinite
$p$-divisibility kills the valuation, and after separating
the residue unit by its unique prime-to-$p$ lift it kills the
image in every finite $p$-group
$(1+\mathfrak m_L)/(1+\mathfrak m_L^r)$. These quotients
separate principal units. Conversely $p$ is prime to $q-1$.
This proves the implication. In particular two point sections
of $\mathbb G_m$ conjugate geometrically on $H_L$ have point
coordinates differing by a root of unity.

Suppose now that $s(H_{\mathbb Q})$ fixes a completed point
above $x\in\mathbb P^1(\overline{\mathbb Q})$. Transport the
point by $\gamma$, which leaves $x$ unchanged. Choose a finite
extension $L/\mathbb Q_3$ containing $x$. The image of $H_L$
in $G_{\mathbb Q}$ lies in $H_{\mathbb Q}$, so $s_a(H_L)$
fixes this transported point. Use a unit $f$ on $U$ which is
also regular and nonzero at $x$.
\[
\begin{array}{c|c|c}
 x & f(t) & f(x)\\ \hline
 x\in U(\overline{\mathbb Q}) & t & x\\
 0 & 1-t & 1\\
 1 & t & 1\\
 \infty & t/(t-1) & 1
\end{array}
\]
The covers $z^{3^n}=f(t)$ are \'etale across $x$, so its
inertia acts trivially there. The compatible lifted points give
the Kummer action at $f(x)$ on the roots in these fibres.
But the point section at $a$ gives the action at $f(a)$ on
the same covers \cite[\S8.3, Proposition~26]{StixCuspidal2008}.
Changing roots contributes a coboundary, zero on $H_L$.
Consequently
$\kappa_3(f(a)/f(x))|_{H_L}=0$. The implication just proved
makes $f(a)/f(x)$ a root of unity. Since $f(x)$ is algebraic
over $\mathbb Q$ and $f$ is an invertible fractional linear
function over $\mathbb Q$, this contradicts transcendence of $a$.
\end{proof}

Thus dropping continuity can destroy existence even when the
original projection is equivariant. Dropping the requirement of
a specified projection while retaining continuity leads back to
the same existence problem by Proposition~\ref{cl-prop:action}.

\section{Sections over a model, and the programme of reconstruction}
\label{cl-sec:models}

\paragraph{Sections over a model (scans~64--65).}
Let \(K\) be the function field of a smooth variety \(S\) over \(\mathbb Q\), and let \(U_K\) be the generic
fibre of a relative curve \(U_S\to S\). He writes \(\pi_1(U_K)\) as the fibre product of \(\pi_1(U_S)\) and
\(G_K\) over \(\pi_1(S)\). The sections of \(\pi_1(U_K)\to G_K\) are then the liftings \(G_K\to\pi_1(U_S)\) of
\(G_K\to\pi_1(S)\), and those that are trivial on the kernel of \(G_K\to\pi_1(S)\) are the sections of
\(\pi_1(U_S)\to\pi_1(S)\). His conjectures therefore predict two kinds of sections of
\(\pi_1(U_S)\to\pi_1(S)\): those of the rational sections of \(U_S\) that are regular, and those attached to the
sections of the finite étale scheme of cusps. For the first kind he announces the verification that became
scans~70--78, which is Corollary~\ref{cl-cor:model}. For the second he asks when a section of the scheme of cusps
has a non-empty packet over \(S\), and how to determine the packet. Theorem~\ref{thm-tangents-relative} answers
this under its hypotheses: the packet is the set of splittings of the fundamental group of the normal bundle of
the cusp without its zero section, an extension of \(\pi_1(S)\) by \(\widehat{\mathbb Z}(1)\) whose class is the
Chern class of the normal bundle. It is not empty exactly when that extension splits.

\paragraph{The programme (scans~66--69).}
He then asks how far Conjecture~A allows one to reconstruct, from groups alone, the category of fields finitely
generated over \(\mathbb Q\) and of the varieties over them that are successive fibrations in hyperbolic curves.
The only datum is to be the Galois group of \(\mathbb Q\) with its outer action on the fundamental group of the
line minus three points. The steps he names are these.
\begin{enumerate}
\item Use sections whose restrictions to $\Gamma^\circ$ have trivial
geometric centralizer to recover the Galois set of geometric points
of the line minus three points. We explain below why the equivariant
formulation requires germs.
\item For every finite stable set \(I\) of such points, a functor of \emph{drilling holes} should produce the
fundamental group of the line minus three points and \(I\), with its Galois action. Filling holes as well, one
obtains the profinite counterpart of the projective line, which he calls the arithmetic sphere: the Galois group
of \(\mathbb Q(T)\) over that of \(\mathbb Q\).
\item From there one climbs, through curves of genus zero over \(\mathbb Q(T)\) and over its finite extensions and
through finite étale covers, to the Galois groups of all fields finitely generated over \(\mathbb Q\) and to all
varieties that are successive fibrations in which each fibre is a curve of genus zero or a finite étale cover of
one.
\item He expects these varieties to form a fundamental system of neighborhoods of every point of a smooth variety
over such a field, so that smooth varieties could be reconstructed by gluing.
\end{enumerate}
He ends by saying that the description needs a geometric language closer to intuition than extensions of
profinite groups, in which points with values in algebraic closures have the leading role, and that the whole
étale topos, not only its part that is a classifying space of a group, must be made explicit.

The reconstruction of morphisms of schemes of finite type from
their étale topoi, with the points in the role he describes, is the theorem of Carlson, Haine and Wolf and the
subject of Chapter~\ref{ch:reconstruction}. Homomorphisms between the Galois groups of the fields of step~3, and
what fails for their models, are the subject of the last section of
Chapter~\ref{chap:manuscript149}. Theorem~\ref{cl-thm:cyclotomic}
determines the centralizer condition in step~1.

\paragraph{Sections or germs in step 1?}
Put $U_{03}=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\}$.
On scan~66 Grothendieck speaks of sections over $G_{\mathbb Q}$
and of the Galois action on the resulting classes
\cite[cote~149, scans~53 and~66]{GrothCote149}.
Transport on classes of sections defined on the whole group is
trivial. For transport by $\tau$ we may take the lift $s(\tau)$,
and then
\[
 s(\tau)s(\tau^{-1}\sigma\tau)s(\tau)^{-1}=s(\sigma).
\]
The two roots of $z^2-z+1$ already give a nontrivial orbit on
$U_{03}(\overline{\mathbb Q})$.

Instead take the germs of Definition~\ref{def:i143-section-germ},
allowing restriction to open subgroups of the base group
as explained on p.~\pageref{par:iiib-base-change53}.
Transport
takes a section on $J$ to one on $\tau J\tau^{-1}$ by
\[
 \sigma\longmapsto e\,s(\tau^{-1}\sigma\tau)e^{-1}
 \qquad(e\in\pi_1(U_{03})\text{ above }\tau).
\]
Changing $e$ changes the result by geometric conjugacy.
Products of lifts give the action law on classes, and
transport commutes with restriction \cite[ZCF12]{M149Flagged}.
For each number field $L$
inside $\overline{\mathbb Q}$ let $\mathcal S_L$ be the set of
geometric-conjugacy classes of sections over $G_L$ whose
centralizer in the geometric group after restriction to
$G_{L(\mu_\infty)}$ is trivial. By Theorem~\ref{cl-thm:cyclotomic}
these are exactly the noncuspidal classes. The condition persists
in both directions under finite extension since the smaller
cyclotomic kernel is open in the larger one. We obtain a
$G_{\mathbb Q}$-equivariant injection
\[
 U_{03}(\overline{\mathbb Q})\ \longrightarrow\
             \varinjlim_L \mathcal S_L .
\]
Indeed every point is defined over a number field, and equality
of germs gives equality of the points over a common number field
by Corollary~\ref{cor-m149-curve-point-injectivity}.

Surjectivity is equivalent to Conjecture~A for this curve over
\emph{every} number field \cite[Statement C9]{IIIBKernel}.
One implication is immediate. Conversely, if the germ of $s$
over $L$ comes from a point, over a finite extension $M/L$ the
restricted section fixes an interior lift of that point. Since
$G_{M(\mu_\infty)}$ is open in $G_{L(\mu_\infty)}$, the same
lift is fixed by $s(G_L)$ by Theorem~\ref{cl-thm:cyclotomic}.
Its image is an $L$-point with section $s$. The open-curve
result of \cite{IIIBConstantterm} gives this surjectivity by
realizing each noncuspidal section over its own number field.
Recovering the points in this way still leaves the following
construction to be made.

\begin{question}[Drilling holes]
\leavevmode\clubpenalty=10000\relax\label{cl-q:drilling}\ignorespaces
Let \(U\) be a hyperbolic curve over a number field \(K\), and let \(x\in U(K)\). Is the extension
\(\pi_1(U\setminus\{x\})\to G_K\), together with its map to \(\pi_1(U)\), determined up to isomorphism by the
extension \(\pi_1(U)\to G_K\) and the conjugacy class of the section of \(x\)? Is there a construction of it in
terms of these data that is functorial for open homomorphisms?
\end{question}

\section{Relative fundamental groups and the quotient common to all models}
\label{cl-sec:relative}

Scans~105--114 fix notation. A connected scheme \(X\) has a fundamental group as an outer group, and an actual
group \(\pi_1(X;T)\) for every simply connected scheme \(T\) mapping to \(X\); a universal cover and a geometric
point are the two examples, and \(T\) has the role of a fibre functor (scan~107). For \(X\to Y\) he defines the
relative group as the kernel of \(\pi_1(X;T)\to\pi_1(Y;T)\). When the exact homotopy sequence holds for
\(X\to Y\), which is the case for a geometrically connected scheme over a field, this kernel is the fundamental
group of the base change of \(X\) to \(T\), and of a geometric fibre (scans~110--113). He stresses that without
\(T\) the relative group is only an isomorphism class of groups and not an outer group: two choices differ by
conjugation by an element of \(\pi_1(X;T)\), which need not be inner on the kernel (scans~113--114). This is the
outer action of the base on the fibre; the chapters use it throughout in the form of the extension
\(1\to\pi_1(X_{\bar K})\to\pi_1(X)\to G_K\to1\) of Chapter~\ref{ch:section-neighbourhoods}.

Scans~115--117 concern a finitely generated extension \(L\) of a field \(K\) and its regular models. The
fundamental group of a proper regular model is a quotient of \(G_L\) that does not depend on the model; it
classifies the covers that are unramified on every regular model; for an open subset \(U\) of a proper regular
model, it is the quotient of \(\pi_1(U)\) by the inertia groups of the divisors at infinity; and \(G_L\) is the
projective limit of the groups \(\pi_1(U)\). The first three statements are
Proposition~\ref{prop-m149-proper-models}; the fourth is the description of the Galois group of a function field
that he had used from scan~11 on. He then asks how to recover the groups \(\pi_1(U)\) from \(G_L\)
(scan~117), and begins with the inertia and decomposition groups of the discrete valuations attached to divisors
on models (scans~117--118), noting that an inertia group plays the part of the group of an end. The same
proposition gives the answer to the question as he puts it: \(\pi_1(U)\) is the quotient of \(G_L\) by the closed
normal subgroup generated by the inertia groups of the valuations that have a center on \(U\). What is needed in order to recover \(\pi_1(U)\) from the
group \(G_L\) alone is therefore a description, inside \(G_L\), of the inertia groups of valuations and of the
relation of having a center on a given model. The notebook turns to this on scan~119, and
Chapter~\ref{chap:manuscript149} follows it there (Propositions~\ref{prop-m149-valuation-centers},
\ref{prop-m149-inertia-module} and~\ref{prop-m149-inertia-normalizer}).

\section{Three passages of other cotes}
\label{cl-sec:other}

\subsection*{Cote~143, scans~8--11.}
These pages \cite{GrothCote143} recapitulate a set of data attached to a scheme \(\mathfrak X\) of finite type
over \(\overline{\mathbb Q}\), a divisor \(D\) and a set \(J\) of points of the complement: the group
\(\mathcal G'\) of automorphisms of \(\mathfrak X\) as an abstract scheme that preserve \(D\) and \(J\), which
maps to the Galois group of \(\mathbb Q\) with the automorphisms over \(\overline{\mathbb Q}\) as kernel; its
extension by the fundamental group of the complement; a map that sends the points of a universal cover over the
boundary to homomorphisms from \(\widehat{\mathbb Z}(1)\) to the fundamental group; and a map that sends the
points over \(J\) to partial splittings of the extension. Two margins restrict the map at the boundary to
dimension one. Chapter~\ref{ch:section-neighbourhoods} uses these pages for the two kinds of marking, and
Chapter~\ref{ch:kummer-finite-depth} for the restriction to dimension one, with
Proposition~\ref{prop-i141-tame-character}. The group \(\mathcal G'\) and its extension are not studied in this
tome. Nothing is proved on these pages.

\subsection*{Cote~147, scans~106--165.}
A digression \cite{IIIBGrothCote147} on \emph{unfolding} a divisor with normal crossings \(D\) on a smooth space \(X\). For each \(d\) he
forms the space \(D_d\) of pairs of a point and a germ of intersection of \(d\) branches of \(D\) through it, with
its covering of group the symmetric group that orders the branches, and the spaces \(D_{d,d'}\) of pairs of nested
germs. They are the objects and the arrows of a category in spaces, which he axiomatizes (scans~114--121). On
\(D_d\) he then has a torus \(G_d\) of rank \(d\) and a torsor \(P_d\) under it, built from the normal bundles of
the branches, and he begins to compare the fundamental groupoids of the torsors \(P_d\), restricted to the open
strata, for varying \(d\). What happens to a meridian when one passes
from a crossing to just one of its branches? On scan~127 Grothendieck
crosses out a proposed map from \(\Pi_1P_d^*\) to \(\Pi_1P_{d'}^*\).
Already at a double point one has to say \emph{which} branch one keeps.
The next pages put that choice into the source of the map.

\paragraph{Following a branch through a crossing.}

For the complex analytic spaces of cote~147 we use the ordinary
fundamental groupoid. The groups in Chapter~\ref{chap:manuscript149}
are profinite. Even for a single stratum one must distinguish the
meridians in a normal fibre, their images in the group of the bundle
and their images in the global complement.

\paragraph{Flags and the first face.}
In formulas (203)--(214) of cote~147, scans~128--131, a point of
\(D_{d_0,\ldots,d_r}\) records nested sets of branches of sizes
\(d_0\geq\cdots\geq d_r\). After one orders the first \(d_0\)
branches, the remaining choices form a fixed finite set. Changing
that order permutes the flags, giving the finite covering in (205).
The star on the flag space means that the point lies on exactly
\(d_0\) branches. The torus and its torsor pull back from this
\emph{first} vertex. A face that keeps the first vertex therefore
acts on the open flag spaces and on the torsors by ordinary
forgetful maps. Repeating an entry adds no choice.
The degree over the first vertex is
\(\prod_{j=1}^r\binom{d_{j-1}}{d_j}\), by successive choice
of subsets. There are \(r+1\) indices in (204). Its strict
inequalities describe the nondegenerate flags. Use weak
inequalities as in (206) and (214) when allowing repetitions.
In (220) the isomorphism for a repetition holds on the indicated
component. Inserting a repetition in degree zero always misses
the component of type \((1,0)\), present already for one smooth
nonempty divisor
\cite[notes R128-01--03]{IIIBFlagsEarly}\cite[\S3]{IIIBFlagsChecks}.

\paragraph{The two bases in (209) and (212).}
\phantomsection\label{cl-para:flag-bases}
Write \(\delta=(d_0,\ldots,d_r)\). In (209) on scan~129
the top row has stars and the bottom row is transcribed without
them. The equality
\[
 P_\delta^*=P_{d_0}^*\times_{D_{d_0}}D_\delta
          =P_{d_0}^*\times_{D_{d_0}^*}D_\delta^*
\]
shows why both squares work for the groupoid pullback
\cite[R129-02--03]{IIIBFlagsEarly}\cite[N129-12]{IIIBFlagsSecond}.
Indeed for a covering \(B'\to B\) and a map \(E\to B\), an
object of the groupoid pullback consists of \(e,b'\) and a
comparison path between their images in \(B\). Lift that path
from \(b'\), reversing it first if necessary. Its endpoint over
the image of \(e\) gives an isomorphic object of the strict
pullback. Between such objects lift the projected \(E\)-path
from the chosen initial point of \(B'\). Lifting the comparison
homotopy relative to the endpoints gives the prescribed path
class in \(B'\). Uniqueness of lifts applied also to homotopies
shows that the resulting arrow of the strict pullback is unique
up to homotopy.

For the vertical extensions one needs the second square, as in
(212) on scan~131. Even for a trivial bundle on a punctured disc
the loop in the base dies upon filling the disc. Over that larger
base the kernel would contain this loop in addition to the fibre
meridians. The separate qualification involving \(\pi_2\) on
scan~130 concerns the fibre meridians themselves.

\paragraph{The base after the first deletion.}

Delete the first vertex of a strict flag. The image still lies on
\(d_0\) branches, so it misses the open stratum of depth \(d_1\).
In coordinates the remaining \(d_0-d_1\) branches give precisely
the extra vanishing coordinates in that stratum closure. This is the
codimension in (223)--(229), scans~135--137. Thus one cannot apply
\(\Pi_1\) to a forgetful map of open strata. Grothendieck asks for a
functor on the groupoids of the \emph{torsors}. The target in (219)
on scan~134 is written without a tilde. We follow the explicit
description (222) on scan~135, where both sides are groupoids of
punctured normal torsors.

\paragraph{Forgetting a rank.}
In (224) on scan~136, if we delete only the initial rank, a flag
in the target and a choice of its extension by the initial set
recover the whole flag. If we delete another rank as well, the
intermediate subsets need not be determined. For four coordinate
hyperplanes at their common point there are \(24\) flags of type
\((4,3,2,1)\). The fibre product for the projection to \((3,1)\)
records \(4\cdot3=12\) flags. In each, either remaining member of
the triple can be added to the singleton to recover the pair.
Thus the condition \(d'_0=d_1\) alone does not give a cartesian
square. The further finite covering is the one in the margin
and in (229) \cite[\S4]{IIIBFlagsChecks}.

There is a second distinction in (227)--(228). A closed union
of intersections may have to be normalized to record the chosen
branches. For the three coordinate planes in \(\mathbb C^3\)
the locus of depth at least two consists of three axes, whereas
the incidence space has three points above the origin. Off the
origin the two descriptions agree. This is Deligne's distinction
between the union of the local intersections and their disjoint
sum \cite[(3.1.4), pp.~31--32]{IIIBDeligneHodgeTwo}.
See \cite[\S5]{IIIBFlagsChecks} and Tome~III.A, Chapter~15,
\emph{The first face of a flag}.

\paragraph{Which normal vectors survive?}
Over a pair \(B\subseteq A\) of branch sets of sizes \(e,d\)
the choices of order on \(A\) and on \(B\) give covers of
degrees \(d!\) and \(e!\) respectively. Before \(B\) is chosen
there are \(\binom de\) choices for it. In (194)--(198) on 147/124--125 the
comparison is made over the space of pairs. Ordering \(A\)
is therefore pulled back along \(D_{d,e}\to D_d\), as in
the square in (195). A choice of \(B\) alone generally gives
no map \(D_e\to D_d\)
\cite[R124-02 and R125-01]{IIIBFlagsEarly}.
The lattice projection restricts coordinates and splits by
extension by zero, equivariantly as the pair varies. For the
torsors, project the nonzero normal vectors by retaining just the
ones indexed by \(B\). This projection \(q\) also commutes
with a change of order. It identifies the extension of structure
group with the smaller torsor via \([v,h]\mapsto q(v)h\),
an isomorphism after choosing local frames and hence globally.
For three nested sets both composites retain the same vectors.
No vector in an omitted line is thereby chosen
\cite[N124-12 and N125-10]{IIIBFlagsSecond}\cite[\S6]{IIIBFlagsChecks}.

Compare the \emph{conormal} generator supplied by a local equation
on 149/95 \cite[notes RN095-01--02]{IIIBNotesLate149}. Its value on the dual normal vector is one, so scaling
the former scales the latter inversely. This accounts for the
inverse power in the change of frame for
\eqref{cl-eq:signed-contact}. In a family \(xy=t^m\), \(m\geq1\), the
corresponding relation on winding numbers is \(a+b=mc\),
by multiplication of the leading terms. Over \(c=0\) the
kernel is the antidiagonal of \eqref{eq:m149-node-coordinates}.
These are different operations from projecting a flag onto
a subset of its normal factors.

\paragraph{The order of the maps.}

The margin of scan~135 warns of an interchange of indices.
There is a way of reading (230)--(234) which does not depend
on the names of the flags. Count the branches forgotten.
If the codimensions of \(D''\) and \(D'\) in \(Y\) are
\(d_0\) and \(d_1\), respectively, the codimension of \(D''\)
in \(D'\) is \(d_0-d_1\). The transcription at (230) has the
opposite difference. Again, (233) repeats the source of (232)
and the sentence after it gives a map from \(P_{D'}\) to \(P_{D''}\).
We use the composite indicated by the square (234) on scan~140,
as in the notes on scans~138--139 \cite[notes 138-01 and 138-03]{IIIBNotes147}.
It starts at \(\Pi_1P_{D''^{*}}\), passes through
\(\Pi_1P_{D'^{*}}\) and ends at \(\Pi_1P_{D'}\).
Along the bottom of the square one keeps the normal factors of \(D'\).

For example, take \(xy=0\) in \(\mathbb C^2\) and retain \(x=0\).
At the origin the two nonzero normal coordinates have arguments
\((\theta_x,\theta_y)\). Over the punctured \(y\)-axis the first
argument still belongs to the normal line, while the second now
describes a loop in the \emph{base}. Indeed in a small bidisc a
representative is
\[
  (\theta_x,\theta_y)\longmapsto
  (x,y)=(\epsilon e^{i\theta_x},\eta e^{i\theta_y})
  \qquad(0<\epsilon,\eta<1).
\]
Positive radii vary in a contractible rectangle. Radial retraction
identifies the two fundamental groups with \(\mathbb Z^2\) and
the map with the identity in this order of coordinates. Projection
to the one remaining normal factor would lose a generator.
After \(y=0\) is allowed back into the base, the second loop
bounds a disc. Only then does the projection give the composite.

For the construction on all flags see Tome~III.A, Chapter~15,
\emph{Directions along a closed face}, developing
\cite[Theorem~1.2]{IIIBExit}. In the real oriented blow-up,
the face for a specified set of branches keeps all the arguments
and sets the selected radii to zero. Forgetting a branch includes
one closed face in another. These inclusions compose before one
passes to the equivalent groupoids of their interiors. This gives
the requisite comparisons of composites even when a change of
coordinates permutes the branches.

\paragraph{The comparison with a tube.}
For nested local immersions \(D''\to D'\to Y\), first take the germs
of neighbourhoods in \(Y\) and then intersect them with the complement
\(Y^*=Y\setminus\Theta\). Restriction takes coverings of the larger
punctured neighbourhood to coverings of the smaller one. With compatible
base points the induced map of fundamental groups goes from the smaller
neighbourhood to the larger one. This is the direction of (237),
scan~143. It explains the distinction in (231)--(234) between the
desired map and its composite with the map that allows the missing
strata back into the base.

To express this construction by normal torsors one still needs (239)
on scan~145. Grothendieck allows \(D'\) to meet deeper strata.
A tubular parametrization has to respect the complement of \emph{all}
branches, as he points out on scan~147. On scan~148 he proposes
instead to pass from paths on the torsor to coverings of the germ,
in the direction (243), and leaves the details aside.
Even in one dimension a uniqueness assertion about the comparison
requires care. For the one-object groupoid with group \(\mathbb Z\),
a natural automorphism of the identity is a single integer commuting
with every integer. Thus every integer works. This observation in the
AI-produced notes on scan~145 \cite{IIIBNotes147,IIIBSA31} concerns bare functors. It leaves room
for uniqueness subject to specified identifications of fibres.
The coordinate calculation above supplies neither this general
comparison nor its compatibility under descent.

There is a second qualification in the margin of scan~130 and at
the end of scan~148. For a locally trivial bundle \(P\to S\) over
a path-connected stratum, with fibre \((\mathbb C^\times)^d\), the
homotopy sequence gives
\[
 \pi_2(S)\xrightarrow{\partial}\mathbb Z^d
 \longrightarrow\pi_1(P)\longrightarrow\pi_1(S)\longrightarrow 1
\]
after choosing a base point and ordering the branches there
\cite[Theorem~4.41 and Proposition~4.48, pp.~376 and 379--380]{IIIBHatcher}.
The kernel over the base is the quotient by \(\operatorname{im}\partial\).
For instance, a nonzero vector in the tautological line over
\(\mathbb P^1(\mathbb C)\) determines its line, so the punctured
bundle is \(\mathbb C^2\setminus\{0\}\). It retracts to \(S^3\)
and the fibre meridian dies.

Compare cote~149, scans~133--136, (37)--(40).
Proposition~\ref{prop-m149-local-meridians} computes the strict local
group. Proposition~\ref{prop-m149-stratum-chern} identifies the
boundary map for a connected geometric stratum by its normal Chern
classes. Even when the fibre injects into the local group, the two
meridians at the crossing in Proposition~\ref{prop-m149-blowup-kernel}
have the same global image. The assumption on scan~134 that the product
injects globally would force the Chern boundary to vanish, since its
composite with the global map is zero. The first arrow in (37)
on scan~133 has an uncertain reading. On scan~135 Grothendieck
expressly assumes exactness with an initial \(1\) in (38).

Compare Example~\ref{ex-m149-chern-boundary} and the two
calculations in Tome~III.A, Chapter~15, \emph{Blowing up a smooth
point of the boundary}. Over a point of the blown-up surface
there is no sphere in the stratum to impose the relation \((1,-1)\).
Over the line in the blown-up threefold the two normal lines have
degrees \(1,-1\). The relation already holds in the bundle group.

Even testing every pair of adjacent strata can miss a global
relation \cite[Counterexample~1.4]{IIIBExit}. Blow up the plane
with its two coordinate axes at \((0,1)\). Delete one point of
the exceptional line other than its meeting \(q\) with the strict
transform of \(x=0\). The three open boundary curves are now a
twice punctured affine line and two copies of \(\mathbb C^\times\).
Each loop from a crossing into one of these curves is detected by
winding around its puncture. Each curve meridian has infinite
order in the open torus. Yet in the chart \(x=uv,\ y=1+v\) at
\(q\), a circuit of either coordinate around zero makes \(x\)
turn once about zero while \(y\) stays in a small disc about one. The map on the whole
lattice is \((a,b)\mapsto(a+b,0)\). For the role of this kernel
in the space of paths between strata see Tome~III.A, Chapter~17,
\emph{Which links have discrete spaces of arrows?}

For the one-branch case of (40) on scan~136, compare
Theorem~\ref{thm-tangents-relative}. There the branch is a boundary
section of a family of hyperbolic curves and the normalizer
description uses the exactness hypotheses of the theorem.

The qualification about components on scan~135 matters here.
For a stratum defined over \(K\), fix a connected component \(C\)
after extension to \(\overline K\). Its field of definition is the
fixed field of the stabilizer of \(C\) in \(G_K\). Indeed the finitely
many open and closed components are defined over a common finite
Galois extension, and the idempotent selecting \(C\) descends precisely
when it is fixed. A path within \(C\) transports the branch labels
and changes the map to the geometric fundamental group by conjugacy.
A lift of a stabilizer element to the arithmetic fundamental group of the component acts on the meridian factors by the cyclotomic character
and transport of the branches. An element outside it compares maps for
\emph{different} components. Even over the component field an ordering
of the branches may require a further cover.

\paragraph{Why the triple intersections matter.}

On scans~149--155 Grothendieck proposes to glue punctured
neighbourhoods along flags of positive depths. In the relative
version a closed support \(\Sigma\) is locally a union of components
of the depth loci. The margin on scan~153 also allows \(X\)
itself and flags ending in depth zero. For the pair \(d>d'\)
the text first compares the two pullbacks. Equation~(250) on
scan~154 selects the pullback from \(D_{d'}\)
\cite[note 151-09]{IIIBNotes147}. Thus a flag belongs to the
subsystem in (253) when
its \emph{last} member belongs to the chosen components. This forces
the deeper members to belong as well. At a crossing of two axes,
take just one axis for \(\Sigma\). Both flags through the crossing
start there, but only one ends on the chosen axis.

In (246) on scan~152 the diagram for the fundamental groupoid at
infinity retains only depths one and two. The margin asks for the
comparison arrows on longer flags
\cite[notes 151-03--151-05]{IIIBNotes147}. The deleted passage
following Corollary~1 on scan~151 mentions depths through three. The following calculation of
GPT-6 Astra \cite[Proposition~5.1]{IIIBExit}, also given in the local
example of \cite[Result~D.2]{IIIBTower} and in the
AI-produced commentary on scan~152 \cite[\S T1]{IIIBSA31}, shows
what one such comparison does. We use the angular description of
the boundary and take the colimit in groupoids with specified
isomorphisms along the incidence arrows (the bicategorical colimit).

\begin{proposition}[The three coordinate planes]\leavevmode\clubpenalty=10000\relax\label{cl-prop:three-planes}\ignorespaces
For \(X=\mathbb C^3\) and \(\Theta=\{z_1z_2z_3=0\}\), the group
at a vertex of the two-depth colimit of the angular groupoids is
\(\mathbb Z^4\). The boundary of the real oriented blow-up has
fundamental group \(\mathbb Z^3\). Including the triple intersection
and the relations from its flags recovers this group.
\end{proposition}

\begin{proof}
In polar coordinates one retains an argument even when the radius
vanishes. Thus the boundary is
\[
 (S^1)^3\times
 \{(r_1,r_2,r_3)\in[0,\infty)^3:\min_i r_i=0\}.
\]
The radial factor contracts to the origin. If we remove the depth-three
locus, the sum of the radii is positive. Division by that sum retracts
the radial factor onto the perimeter of a triangle.

To see the same loop in the diagram itself, index the strata by the
nonempty subsets of \(\{1,2,3\}\) of vanishing coordinates.
At each stratum the missing arguments come from its normal directions
and the others from its nonzero coordinates. All remaining positive
radii are contractible. The three arguments give the same projection
to \((S^1)^3\) on every incidence, since passing to a face changes
only which radii vanish. With all base arguments zero the three
meridians therefore have the same labels throughout the diagram.

There are three singletons, three pairs and six inclusions between
them. The incidence graph is a hexagon. The colimit has one copy of
the three commuting meridians at each vertex and an isomorphism along
each edge transporting each meridian to its namesake. Indeed, giving
a functor from this presentation is exactly giving the vertex functors
and the compatible edge isomorphisms. There are no composable pairs
of nonidentity incidence arrows at these depths. Use five edges of
a spanning tree to identify the vertices. The sixth gives a loop
commuting with all three meridians and subject to no further relation.
This gives \(\mathbb Z^3\times\mathbb Z\).

The triple adds a vertex joined to all six others. Take these six
new edges as the tree. Each old edge now lies in a triangle with two
tree edges, and the corresponding flag identifies that edge with the
path through the new vertex. All six old generators disappear. The
three meridians survive, as their projections to the three circles
show.
\end{proof}

A strict colimit of the one-object groups would identify the
meridians immediately and lose the incidence loop. Nor is this a
failure of purity for the ambient complement. Removing the origin
from the ambient space leaves \((\mathbb C^\times)^3\) unchanged.
The calculation concerns the boundary and the indicated truncation
of its diagram. It does not settle the proposed equivalence of topoi
on scans~150 and~155. For gluing sheaves on the angular
boundary itself see Tome~III.A, Chapter~15, \emph{Gluing along
the angular faces}. Locally, above a point on several branches,
the flags run through the nonempty subsets of those branches.
The full set maps to every other subset. Compatibility on the
triangles therefore lets one recover a compatible family of
stalk elements from its value at the full set. Replacing a closed
face by its interior can preserve homotopy type while losing a
sheaf supported at the corner.

\paragraph{Filling and puncturing.}
The hypothesis before (247) identifies the boundary groupoid with
that of \(X^*=X\setminus\Theta\). The display has \(X\) without the
star. The distinction can be tested on Grothendieck's own example
(262)--(266), scans~163--164. A punctured disc includes into
\(\mathbb C^\times\) by a homotopy equivalence. Both have fundamental
group \(\mathbb Z\), whereas \(\mathbb C\) is simply connected.

On scan~156 formula (254) supplies the filling operation. For a
connected smooth complex curve and a nonempty finite set of punctures,
take the open complement and a disjoint union of small open discs
about the missing points. Choose one base point in each punctured
disc. The interiors cover the curve, and this set of base points
meets every component of the intersection and of both open sets.
Brown's groupoid van Kampen theorem
\cite[Theorem~3.4, pp.~391--392, and \S\S5--6]{IIIBBrown}
gives the pushout over the punctured discs. Each full disc has trivial
vertex group, so the pushout kills exactly the normal subgroup
generated by the puncture loops, transported to a common base point.

The order of operations also matters for the relative neighbourhoods
in (257)--(261), scans~157--162. Taking the germ along a point of a
curve and then deleting the point leaves a punctured disc germ.
Deleting it first leaves the empty centre. This is why the centre of
(260) is the open flag stratum while its ambient flag space is left
unpunctured. Scan~165 proposes products of four one-coordinate pieces,
a point, a punctured line, a disc germ and a punctured disc germ.
The three-plane calculation uses the arguments on the punctured
pieces. It makes no identification of these four topoi.

\subsection*{Cote~67, scans~48--53 and 75--80}
\label{cl-par:propagator}

The two pages dated 15.1., without a year, ask what remains
of a comparison of surfaces when the Galois action is taken
into account \cite[scans~48--49]{GrothCote67}. Grothendieck
takes a smooth curve $X$ and a singular stable curve $Y$ of
the same type. He gives $Y$ a \emph{normal propagator} $N$.
On scan~48 the group is written $\Pi_1([Y,N])$. A Teichmüller
isomorphism gives an outer isomorphism from $\Pi_1(X)$ to
this group. There is a based version for ordinary points and
one for points at infinity, with the point on $Y$ away from
its nodes. See \cite[N46--N52]{IIIB67Early} and
\cite[scans~48--49]{IIIB67Read}.

The margin asks for three classes of maps from
$\widehat{\mathbb Z}(1)$, two in the absence of punctures
on the reading $\nu=0$. One is associated with the ends.
The other two are unspecified. These are maps, whereas
the question on the next page concerns subgroups.

\paragraph{The two branch lines.}
The interpretation of $N$ used here follows the later sheets,
as in \cite[\S\S V, VI and X]{IIIBHua67}. Scans~50--51 concern
presentations of Teichmüller groups and groupoids, including
the four-punctured sphere and the once-punctured torus.
On scan~53 the data are two complex lines, a duality and a
gauge on one of them. On scans~75--78 the two lines are
the branch tangents at a node on the normalization, and the
datum at that node is a nonzero tensor in their product.
See \cite[S01 and S29--S33]{IIIB67Late},
\cite[scan~53]{IIIB67Discs} and
\cite[scans~75--80]{IIIB67Fold}.

In bases $v,w$ let the tensor be $q=c\,v\otimes w$.
The pairing taking $q$ to $1$ sends $(zv,uw)$ to $zu/c$.
Thus the disc $|z|\le R$ has polar disc $|u|\le |c|/R$ and
the boundary identification is $u=c/z$. It reverses the angular
coordinate. Rescaling the radii by $\lambda,\lambda^{-1}$
preserves the relation in fixed coordinates. A tensor alone
does not prescribe the holomorphic coordinate germs in which
the two discs are embedded. This is the issue in the proposed
inverse on scans~78--80. See Tome~III.A, Chapter~17,
\emph{A vector and its inverse pairing}, and Tome~V,
Chapter~71, \emph{The normal propagator} and
\emph{What can be changed in a plumbing?}

In the polar model of $xy=t$ of Nakayama and Ogus
\cite[pp.~2189--2190]{IIIBRounding}, write the two angles as
$\zeta_x,\zeta_y\in S^1$, retaining them even at radius zero.
The angle of the image is $\zeta_x\zeta_y$. At radius zero in
the base and a fixed angle $\zeta$, the fibre has coordinates
$r_x-r_y\in\mathbb R$ and $\zeta_x\in S^1$. Indeed
$r_xr_y=0$ determines both nonnegative radii from their
difference, and $\zeta_y=\zeta/\zeta_x$. The circle at
$r_x=r_y=0$ has winding numbers $(1,-1)$. Compare the
antidiagonal in \eqref{eq:m149-node-coordinates}. More
generally for $xy=t^m$ the winding numbers satisfy
$a+b=mc$, where here $c$ is the winding number on the base.
This explains the sign in the local calculation. The passage
to the arithmetic group uses the comparison on covers in
Proposition~\ref{prop:m149-node-inertia}.

\paragraph{Which fundamental group?}
Take the example on p.~\pageref{cl-para:four-marks}, now
over $k((t))$ for $k$ finitely generated over $\mathbb Q$,
with marks $0,t,1,\infty$. The special curve is a union of
two projective lines meeting in a single node. If the four
marks are removed but the node is retained as an ordinary
point of the union, the geometric group is free profinite
of rank two. Over $\mathbb C$ each component is a twice
punctured sphere. They meet at one point, so van Kampen gives
a free group on two generators. Apply Riemann existence and
invariance under extension of algebraically closed fields
\cite[Exp.~XII, Th\'eor\`eme~5.1 and Exp.~XIII, 3.2]{SGA1}.
In XIII, 3.2(2a) we need resolution only for curves, by
normalization. A degree $d$ cover is recovered from the
torsor of its labelings by the symmetric group $S_d$.
Thus invariance in degree one gives descent of every such
cover and degree zero applies to the sheaves of maps.
Filling the four marks even gives the trivial group.

In the group of the smoothing, each component has three
punctures. Write their presentations with relations
\[
           x_1x_2a=1,\qquad b x_3x_4=1.
\]
We identify $b=a^{-1}$ and obtain a free profinite group of
rank three. Here we use positive puncture loops on each
component and paths to the same base point. Compare
\cite[scan~51]{GrothCote67}, \cite[N59]{IIIB67Early}
and \cite[scan~51]{IIIB67Read}.
The two induced boundary orientations are opposite by the
angular calculation above. With $b=a^{-1}$ the two relations
give $x_1x_2x_3x_4=1$.

This group is also the group of the smooth four-punctured
sphere. The comparison with Galois action is different. Pull
back by any residue splitting. By
Proposition~\ref{prop:m149-node-inertia} we now have at least
five geometric conjugacy classes of maximal procyclic groups
with cyclotomic normalizing action. The fifth comes from the
node. Proposition~\ref{prop:m149-cusp-criterion} allows exactly
four on a smooth four-punctured sphere, even after finite
extension of $k$. Thus in this interpretation even an outer
comparison cannot intertwine the Galois actions. The extension
is determined by that outer action by
Proposition~\ref{prop-m149-centerless-extension}. For arbitrary
stable marked reduction in this setting the same exclusion
of smooth realization is Theorem~\ref{thm:m149-realize}.
See also Tome~III.A, Chapter~18, \emph{Recognizing a node in
a residue action}, for the logarithmic formulation.

\paragraph{The three questions on scan~49.}
The first asks for an extension of the fundamental conjecture
to singular anabelian curves with a propagator. In the second,
the notation is simply $\Pi_1(Y)$. Grothendieck asks how
to recognize the singular and marked points over a field
finitely generated over $\mathbb Q$ by conjugacy classes of
subgroups isomorphic to $\widehat{\mathbb Z}$.
Preserving the conjugacy class gives a lift normalizing a
chosen representative. Indeed one can correct any lift by
a geometric conjugation. To use the test in
Chapter~\ref{chap:manuscript149} one needs a subgroup of the
normalizer projecting onto an open subgroup of the Galois
group and acting by the cyclotomic character. We include
this character in the hypothesis for the singular curve.
Proposition~\ref{cl-prop:normalizer} explains the parenthesis
for smooth hyperbolic curves over number fields. Its proof
uses the Jacobian of a smooth compactification of a finite
cover. In a nodal fibre there is also the homology of the
dual graph. For the actual edge groups
the calculation on roots proves it after splitting the branches
and marks.

Even with this character, one edge group $I$ would contribute
all the classes of $dI$ for positive integers $d$, in additive
notation. Each is isomorphic to $\widehat{\mathbb Z}$. A
geometric conjugacy between $dI$ and $d'I$ would give
two lifts of edge groups meeting nontrivially. They must be
the same by \cite[Lemma~1.5]{IIIBHMNodes}. Conjugacy would
therefore preserve the index in $I$, so $d=d'$. This explains
why the count uses maximal subgroups. The obstruction above
needs only a lower bound. It gives neither a reconstruction
of all the enhanced curves in the first question nor the
compactification of a smooth anabelian variety compatible
with specialization asked for in the third.

\section{Questions left open by the chapters}
\label{cl-sec:open}

Over a number field the proper result of \cite{IIIBConstantterm}
gives a rational point on every neighborhood in
Corollary~\ref{cor:sec-tamagawa}. The following questions
require other arguments.
\begin{itemize}
\item Chapter~\ref{ch:kummer-finite-depth}, last section: whether some ordinary pair over \(\mathbb Q\) with both
prime supports infinite admits integral pronilpotent section lifts at all depths.
\item Chapter~\ref{ch:charp}, Question~\ref{q-charp-outer-converse}: whether a faithful outer Galois action on the
pro-\(\Sigma\) fundamental group excludes exceptional points.
\item Chapter~\ref{ch:reconstruction}, Question~\ref{q-recon-wild}: the point functions of morphisms to the
multiplicative group over the fixed fields of that chapter.
\item Chapter~\ref{ch:murmurations}, Question~\ref{q-murm-complement}: the average over all primes.
\item Chapter~\ref{ch:tangents-packet}: a characterization of the tangential sections of the line minus three
points by automorphisms alone, and the parameters selected over number fields other than \(\mathbb Q\).
\item In this chapter Question~\ref{cl-q:drilling} remains.
Proposition~\ref{cl-prop:leading} answers
Question~\ref{cl-q:specialization} at a divisor and on its regular
open with invertible leading term. For Conjecture~B the number-field conclusion follows from
\cite{IIIBConstantterm} and the fixed-point criterion above.
For larger finitely generated fields see the additional hypotheses
on p.~\pageref{par:iiib-gln-fields}. Proposition~\ref{cl-prop:action}
transfers the assertion for all hyperbolic curves over the given
field to continuous actions in B$'$.
Proposition~\ref{cl-prop:abstract} disproves existence for
abstract actions. Theorem~\ref{cl-thm:cyclotomic}
answers Question~\ref{cl-q:cyclotomic}, and
Propositions~\ref{cl-prop:cyclobase} and~\ref{cl-prop:cyclotripod}
concern a different base.
\end{itemize}

\backmatter
\microtypesetup{protrusion=false}

\end{document}